\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[french,english]{babel}
\frenchsetup{StandardLayout=true,AutoSpacePunctuation=false,ShowOptions=false}\NoAutoSpacing
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Niels Henrik Abel, Œuvres complètes, edited by L. Sylow and S. Lie (1881), both volumes. Original text with an AI translation into English},
pdfsubject={The papers, posthumous papers and letters of Abel on algebraic equations, elliptic functions, integrals of algebraic functions and series, in French with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Niels Henrik Abel},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Abel-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Here}{fr}
\newcommand{\Other}{en}
\newcommand{\HereName}{French}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{fr,en}
\csdef{L@fr@code}{FR}\csdef{L@en@code}{EN}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Niels Henrik Abel}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Niels Henrik Abel}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-17mm\relax}\@for\LC:=\Languages\do{\addtolength{\TitleCol}{-\PageCol}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}Print\hfil\@for\LC:=\Languages\do{\makebox[\PageCol][r]{\csname L@\LC @code\endcsname}}}\par\vskip 6pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[5]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother

\input{abel}
\UnitName{fr}{vol-I}{Tome I}
\UnitName{fr}{toc-I}{Tome I. Table des matières}
\UnitName{fr}{vol-II}{Tome II}
\UnitName{fr}{toc-II}{Tome II. Table des matières}
\UnitName{en}{vol-I}{Volume I}
\UnitName{en}{toc-I}{Volume I. Contents}
\UnitName{en}{vol-II}{Volume II}
\UnitName{en}{toc-II}{Volume II. Contents}
\UnitName{fr}{P}{Préface des éditeurs}
\UnitName{fr}{I-1}{I, I. Méthode générale pour trouver des fonctions}
\UnitName{fr}{I-2}{I, II. Problèmes résolus par des intégrales définies}
\UnitName{fr}{I-3}{I, III. L'équation générale du cinquième degré (1824)}
\UnitName{fr}{I-4}{I, IV. L'intégrale finie $\textstyle\sum^n\varphi x$}
\UnitName{fr}{I-5}{I, V. Quelques fonctions transcendantes}
\UnitName{fr}{I-6}{I, VI. Fonctions de deux quantités variables}
\UnitName{fr}{I-7}{I, VII. L'impossibilité de la résolution algébrique (1826)}
\UnitName{fr}{I-8}{I, VIII. Remarque sur un mémoire}
\UnitName{fr}{I-9}{I, IX. Résolution d'un problème de mécanique}
\UnitName{fr}{I-10}{I, X. Une généralisation de la formule binôme}
\UnitName{fr}{I-11}{I, XI. L'intégration de $\varrho dx/\sqrt{R}$}
\UnitName{fr}{I-12}{I, XII. Le mémoire présenté à l'Académie de Paris (1826)}
\UnitName{fr}{I-13}{I, XIII. La racine commune à deux équations}
\UnitName{fr}{I-14}{I, XIV. Recherches sur la série du binôme}
\UnitName{fr}{I-15}{I, XV. Sur quelques intégrales définies}
\UnitName{fr}{I-16}{I, XVI. Recherches sur les fonctions elliptiques}
\UnitName{fr}{I-17}{I, XVII. L'équation $\varphi x+\varphi y=\psi(xfy+yfx)$}
\UnitName{fr}{I-18}{I, XVIII. Note sur un mémoire de M. Olivier}
\UnitName{fr}{I-19}{I, XIX. La transformation des fonctions elliptiques}
\UnitName{fr}{I-20}{I, XX. Addition au mémoire précédent}
\UnitName{fr}{I-21}{I, XXI. Propriétés générales de fonctions transcendantes}
\UnitName{fr}{I-22}{I, XXII. Le nombre des transformations différentes}
\UnitName{fr}{I-23}{I, XXIII. Théorème général sur la transformation}
\UnitName{fr}{I-24}{I, XXIV. Note sur quelques formules elliptiques}
\UnitName{fr}{I-25}{I, XXV. Une classe d'équations résolubles algébriquement}
\UnitName{fr}{I-26}{I, XXVI. Théorèmes sur les fonctions elliptiques}
\UnitName{fr}{I-27}{I, XXVII. Une propriété générale de fonctions transcendantes}
\UnitName{fr}{I-28}{I, XXVIII. Précis d'une théorie des fonctions elliptiques}
\UnitName{fr}{I-29}{I, XXIX. Théorèmes et problèmes}
\UnitName{fr}{I-errata}{I. Errata du tome I}
\UnitName{fr}{II-1}{II, I. Les fonctions $\textstyle\sum 1/a^n$ exprimées par des intégrales}
\UnitName{fr}{II-2}{II, II. Sur une intégrale définie}
\UnitName{fr}{II-3}{II, III. Sommation d'une série}
\UnitName{fr}{II-4}{II, IV. L'équation $dy+(p+qy+ry^2)dx=0$}
\UnitName{fr}{II-5}{II, V. L'équation $(y+s)dy+(p+qy+ry^2)dx=0$}
\UnitName{fr}{II-6}{II, VI. Détermination d'une fonction par une équation}
\UnitName{fr}{II-7}{II, VII. Propriétés remarquables d'une fonction}
\UnitName{fr}{II-8}{II, VIII. Une propriété remarquable de fonctions transcendantes}
\UnitName{fr}{II-9}{II, IX. Extension de la théorie précédente}
\UnitName{fr}{II-10}{II, X. Sur la comparaison des fonctions transcendantes}
\UnitName{fr}{II-11}{II, XI. Les fonctions génératrices et leurs déterminantes}
\UnitName{fr}{II-12}{II, XII. Sur quelques intégrales définies}
\UnitName{fr}{II-13}{II, XIII. Théorie des transcendantes elliptiques}
\UnitName{fr}{II-14}{II, XIV. Note sur une fonction $\psi x$}
\UnitName{fr}{II-15}{II, XV. Démonstration de quelques formules elliptiques}
\UnitName{fr}{II-16}{II, XVI. Sur les séries}
\UnitName{fr}{II-17}{II, XVII. Les fonctions transcendantes $\int y dx$}
\UnitName{fr}{II-18}{II, XVIII. Sur la résolution algébrique des équations}
\UnitName{fr}{II-19}{II, XIX. Fragmens sur les fonctions elliptiques}
\UnitName{fr}{II-20}{II. Lettres à Holmboe}
\UnitName{fr}{II-21}{II. Lettre à Hansteen}
\UnitName{fr}{II-22}{II. Lettres à Crelle}
\UnitName{fr}{II-23}{II. Lettre à Legendre}
\UnitName{fr}{II-mss}{II. Aperçu des manuscrits d'Abel}
\UnitName{fr}{II-notes1}{II. Notes des éditeurs, tome I}
\UnitName{fr}{II-notes2}{II. Notes des éditeurs, tome II}
\UnitName{fr}{II-table}{II. Table des citations}
\UnitName{fr}{II-errata}{II. Errata du tome II}
\UnitName{en}{P}{Preface of the editors}
\UnitName{en}{I-1}{I, I. General method for finding functions}
\UnitName{en}{I-2}{I, II. Problems solved by definite integrals}
\UnitName{en}{I-3}{I, III. The general equation of the fifth degree (1824)}
\UnitName{en}{I-4}{I, IV. The finite integral $\textstyle\sum^n\varphi x$}
\UnitName{en}{I-5}{I, V. Some transcendental functions}
\UnitName{en}{I-6}{I, VI. Functions of two variable quantities}
\UnitName{en}{I-7}{I, VII. The impossibility of the algebraic solution (1826)}
\UnitName{en}{I-8}{I, VIII. Remark on a memoir}
\UnitName{en}{I-9}{I, IX. Solution of a problem of mechanics}
\UnitName{en}{I-10}{I, X. A generalization of the binomial formula}
\UnitName{en}{I-11}{I, XI. The integration of $\varrho dx/\sqrt{R}$}
\UnitName{en}{I-12}{I, XII. The memoir presented to the Paris Academy (1826)}
\UnitName{en}{I-13}{I, XIII. The common root of two equations}
\UnitName{en}{I-14}{I, XIV. Researches on the binomial series}
\UnitName{en}{I-15}{I, XV. On some definite integrals}
\UnitName{en}{I-16}{I, XVI. Researches on elliptic functions}
\UnitName{en}{I-17}{I, XVII. The equation $\varphi x+\varphi y=\psi(xfy+yfx)$}
\UnitName{en}{I-18}{I, XVIII. Note on a memoir by Mr. Olivier}
\UnitName{en}{I-19}{I, XIX. The transformation of elliptic functions}
\UnitName{en}{I-20}{I, XX. Addition to the preceding memoir}
\UnitName{en}{I-21}{I, XXI. General properties of transcendental functions}
\UnitName{en}{I-22}{I, XXII. The number of different transformations}
\UnitName{en}{I-23}{I, XXIII. General theorem on transformation}
\UnitName{en}{I-24}{I, XXIV. Note on some elliptic formulas}
\UnitName{en}{I-25}{I, XXV. A class of algebraically solvable equations}
\UnitName{en}{I-26}{I, XXVI. Theorems on elliptic functions}
\UnitName{en}{I-27}{I, XXVII. A general property of transcendental functions}
\UnitName{en}{I-28}{I, XXVIII. Outline of a theory of elliptic functions}
\UnitName{en}{I-29}{I, XXIX. Theorems and problems}
\UnitName{en}{I-errata}{I. Errata of volume I}
\UnitName{en}{II-1}{II, I. The functions $\textstyle\sum 1/a^n$ expressed by integrals}
\UnitName{en}{II-2}{II, II. On a definite integral}
\UnitName{en}{II-3}{II, III. Summation of a series}
\UnitName{en}{II-4}{II, IV. The equation $dy+(p+qy+ry^2)dx=0$}
\UnitName{en}{II-5}{II, V. The equation $(y+s)dy+(p+qy+ry^2)dx=0$}
\UnitName{en}{II-6}{II, VI. Determination of a function by an equation}
\UnitName{en}{II-7}{II, VII. Remarkable properties of a function}
\UnitName{en}{II-8}{II, VIII. A remarkable property of transcendental functions}
\UnitName{en}{II-9}{II, IX. Extension of the preceding theory}
\UnitName{en}{II-10}{II, X. On the comparison of transcendental functions}
\UnitName{en}{II-11}{II, XI. Generating functions and their determining functions}
\UnitName{en}{II-12}{II, XII. On some definite integrals}
\UnitName{en}{II-13}{II, XIII. Theory of the elliptic transcendental functions}
\UnitName{en}{II-14}{II, XIV. Note on a function $\psi x$}
\UnitName{en}{II-15}{II, XV. Proof of some elliptic formulas}
\UnitName{en}{II-16}{II, XVI. On series}
\UnitName{en}{II-17}{II, XVII. The transcendental functions $\int y dx$}
\UnitName{en}{II-18}{II, XVIII. On the algebraic solution of equations}
\UnitName{en}{II-19}{II, XIX. Fragments on elliptic functions}
\UnitName{en}{II-20}{II. Letters to Holmboe}
\UnitName{en}{II-21}{II. Letter to Hansteen}
\UnitName{en}{II-22}{II. Letters to Crelle}
\UnitName{en}{II-23}{II. Letter to Legendre}
\UnitName{en}{II-mss}{II. Survey of Abel's manuscripts}
\UnitName{en}{II-notes1}{II. Notes of the editors, volume I}
\UnitName{en}{II-notes2}{II. Notes of the editors, volume II}
\UnitName{en}{II-table}{II. Table of citations}
\UnitName{en}{II-errata}{II. Errata of volume II}

\begin{document}
\Drop{cover}{0}{Niels Henrik Abel}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1823 to 1829}\par
\vspace*{9mm}
\noindent{\LARGE\color{Ink}Niels Henrik Abel}\par
\vskip 7mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Œuvres complètes\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Complete Works\par}
\vskip 5mm
\noindent{\large\color{Ink}Both volumes of the edition of Ludwig Sylow and Sophus Lie, Christiania 1881\par}
\vskip 6mm\Rule\vskip 5mm
\noindent{\large The papers that Abel published, the papers and letters he left, and the notes of his editors, whole. He died at twenty-six. Here are his proof that the general equation of the fifth degree cannot be solved by radicals, his proof of the binomial formula for every exponent, real or imaginary, the elliptic functions with their two periods, the theorem on integrals of algebraic functions that bears his name, and the equations now called abelian. In the letters he tells his old teacher what he thinks of divergent series, of Cauchy and of Paris.\par}
\vskip 6mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{fr-1}{Original text, AI-transcribed}{French, after the print of 1881}
\ReadingChoice{en-1}{English translation}{AI translation of both volumes}
\endgroup
\vskip 7mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents, in both languages}\par\smallskip
\Go{en-I-3}{The equation of the fifth degree (1824)}\par\smallskip
\Go{en-I-14}{The binomial series (1826)}\par\smallskip
\Go{en-I-16}{Researches on elliptic functions}\par\smallskip
\Go{en-II-20}{Letters}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{French–English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{norwegian}{Abel in Norwegian}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{All papers and letters in both languages}
\THead
\DRow{vol-I}{Tome I: les mémoires publiés par Abel}{Volume I: the memoirs published by Abel}
\URow{P}{I–V}{Préface}{Preface}
\URow{I-1}{1–10}{I.~Méthode générale pour trouver des fonctions d'une seule quantité variable, lorsqu'une propriété de ces fonctions est exprimée par une équation entre deux variables}{I.~General method for finding functions of a single variable quantity when a property of these functions is expressed by an equation between two variables}
\URow{I-2}{11–27}{II.~Solution de quelques problèmes à l'aide d'intégrales définies}{II.~Solution of some problems by means of definite integrals}
\URow{I-3}{28–33}{III.~Mémoire sur les équations algébriques, où l'on démontre l'impossibilité de la résolution de l'équation générale du cinquième degré}{III.~Memoir on algebraic equations, in which it is proved that the general equation of the fifth degree cannot be solved}
\URow{I-4}{34–39}{IV.~L'intégrale finie $\sum^n\varphi x$ exprimée par une intégrale définie simple}{IV.~The finite integral $\sum^n\varphi x$ expressed by a single definite integral}
\URow{I-5}{40–60}{V.~Petite contribution à la théorie de quelques fonctions transcendantes}{V.~A small contribution to the theory of some transcendental functions}
\URow{I-6}{61–65}{VI.~Recherche des fonctions de deux quantités variables indépendantes $x$ et $y$, telles que $f(x,y)$, qui ont la propriété que $f(z,f(x,y))$ est une fonction symétrique de $z$, $x$ et $y$}{VI.~Investigation of the functions $f(x,y)$ of two independent variable quantities $x$ and $y$ which have the property that $f(z,f(x,y))$ is a symmetric function of $z$, $x$ and $y$}
\URow{I-7}{66–94}{VII.~Démonstration de l'impossibilité de la résolution algébrique des équations générales qui passent le quatrième degré}{VII.~Proof that the general equations beyond the fourth degree cannot be solved algebraically}
\URow{I-8}{95–96}{VIII.~Remarque sur le mémoire n\textsuperscript{o} 4 du premier cahier du Journal de M. Crelle}{VIII.~Remark on memoir no. 4 in the first number of Mr. Crelle's Journal}
\URow{I-9}{97–101}{IX.~Résolution d'un problème de mécanique}{IX.~Solution of a problem of mechanics}
\URow{I-10}{102–103}{X.~Démonstration d'une expression de laquelle la formule binôme est un cas particulier}{X.~Proof of an expression of which the binomial formula is a particular case}
\URow{I-11}{104–144}{XI.~Sur l'intégration de la formule différentielle $\frac{\varrho dx}{\sqrt{R}}$, $R$ et $\varrho$ étant des fonctions entières}{XI.~On the integration of the differential formula $\frac{\varrho dx}{\sqrt{R}}$, where $R$ and $\varrho$ are integral functions}
\URow{I-12}{145–211}{XII.~Mémoire sur une propriété générale d'une classe très-étendue de fonctions transcendantes}{XII.~Memoir on a general property of a very extensive class of transcendental functions}
\URow{I-13}{212–218}{XIII.~Recherche de la quantité qui satisfait à la fois à deux équations algébriques données}{XIII.~Finding the quantity that satisfies two given algebraic equations at the same time}
\URow{I-14}{219–250}{XIV.~Recherches sur la série $1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\frac{m(m-1)(m-2)}{1.2.3}x^3+\cdots$}{XIV.~Researches on the series $1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\frac{m(m-1)(m-2)}{1.2.3}x^3+\cdots$}
\URow{I-15}{251–262}{XV.~Sur quelques intégrales définies}{XV.~On some definite integrals}
\URow{I-16}{263–388}{XVI.~Recherches sur les fonctions elliptiques}{XVI.~Researches on elliptic functions}
\URow{I-17}{389–398}{XVII.~Sur les fonctions qui satisfont à l'équation $\varphi x+\varphi y=\psi(xfy+yfx)$}{XVII.~On the functions that satisfy the equation $\varphi x+\varphi y=\psi(xfy+yfx)$}
\URow{I-18}{399–402}{XVIII.~Note sur un mémoire de M. L. Olivier, ayant pour titre ”Remarques sur les séries infinies et leur convergence”}{XVIII.~Note on a memoir by Mr. L. Olivier entitled “Remarks on infinite series and their convergence”}
\URow{I-19}{403–428}{XIX.~Solution d'un problème général concernant la transformation des fonctions elliptiques}{XIX.~Solution of a general problem concerning the transformation of elliptic functions}
\URow{I-20}{429–443}{XX.~Addition au mémoire précédent}{XX.~Addition to the preceding memoir}
\URow{I-21}{444–456}{XXI.~Remarques sur quelques propriétés générales d'une certaine sorte de fonctions transcendantes}{XXI.~Remarks on some general properties of a certain sort of transcendental functions}
\URow{I-22}{457–465}{XXII.~Sur le nombre des transformations différentes qu'on peut faire subir à une fonction elliptique par la substitution d'une fonction rationnelle dont le degré est un nombre premier donné}{XXII.~On the number of different transformations that an elliptic function can undergo when a rational function whose degree is a given prime number is substituted}
\URow{I-23}{466}{XXIII.~Théorème général sur la transformation des fonctions elliptiques de la seconde et de la troisième espèce}{XXIII.~General theorem on the transformation of elliptic functions of the second and third kind}
\URow{I-24}{467–477}{XXIV.~Note sur quelques formules elliptiques}{XXIV.~Note on some elliptic formulas}
\URow{I-25}{478–507}{XXV.~Mémoire sur une classe particulière d'équations résolubles algébriquement}{XXV.~Memoir on a particular class of algebraically solvable equations}
\URow{I-26}{508–514}{XXVI.~Théorèmes sur les fonctions elliptiques}{XXVI.~Theorems on elliptic functions}
\URow{I-27}{515–517}{XXVII.~Démonstration d'une propriété générale d'une certaine classe de fonctions transcendantes}{XXVII.~Proof of a general property of a certain class of transcendental functions}
\URow{I-28}{518–617}{XXVIII.~Précis d'une théorie des fonctions elliptiques}{XXVIII.~Outline of a theory of elliptic functions}
\URow{I-29}{618–619}{XXIX.~Théorèmes et problèmes}{XXIX.~Theorems and problems}
\URow{I-errata}{620–621}{Errata du tome I}{Errata of volume I}
\DRow{vol-II}{Tome II: les mémoires posthumes d'Abel}{Volume II: the posthumous memoirs of Abel}
\URow{II-1}{1–6}{I.~Les fonctions transcendantes $\sum\frac{1}{a^2}$, $\sum\frac{1}{a^3}$, $\sum\frac{1}{a^4}$, $\ldots\sum\frac{1}{a^n}$ exprimées par des intégrales définies}{I.~The transcendental functions $\sum\frac{1}{a^2}$, $\sum\frac{1}{a^3}$, $\sum\frac{1}{a^4}$, $\ldots\sum\frac{1}{a^n}$ expressed by definite integrals}
\URow{II-2}{7–13}{II.~Sur l'intégrale définie $\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx$}{II.~On the definite integral $\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx$}
\URow{II-3}{14–18}{III.~Sommation de la série $y=\varphi(0)+\varphi(1)x+\varphi(2)x^2+\varphi(3)x^3+\cdots+\varphi(n)x^n$, $n$ étant un nombre entier positif fini ou infini, et $\varphi(n)$ une fonction algébrique rationnelle de $n$}{III.~Summation of the series $y=\varphi(0)+\varphi(1)x+\varphi(2)x^2+\varphi(3)x^3+\cdots+\varphi(n)x^n$, where $n$ is a positive integer, finite or infinite, and $\varphi(n)$ is a rational algebraic function of $n$}
\URow{II-4}{19–25}{IV.~Sur l'équation différentielle $dy+(p+qy+ry^2)dx=0$, où $p$, $q$ et $r$ sont des fonctions de $x$ seul}{IV.~On the differential equation $dy+(p+qy+ry^2)dx=0$, where $p$, $q$ and $r$ are functions of $x$ alone}
\URow{II-5}{26–35}{V.~Sur l'équation différentielle $(y+s)dy+(p+qy+ry^2)dx=0$}{V.~On the differential equation $(y+s)dy+(p+qy+ry^2)dx=0$}
\URow{II-6}{36–39}{VI.~Détermination d'une fonction au moyen d'une équation qui ne contient qu'une seule variable}{VI.~Determination of a function by means of an equation that contains only a single variable}
\URow{II-7}{40–42}{VII.~Propriétés remarquables de la fonction $y=\varphi x$ déterminée par l'équation $fy\,dy-dx\sqrt{(a-y)(a_1-y)(a_2-y)\ldots(a_m-y)}\allowbreak=0$, $fy$ étant une fonction quelconque de $y$ qui ne devient pas nulle ou infinie lorsque $y=a$, $a_1$, $a_2,\ldots a_m$}{VII.~Remarkable properties of the function $y=\varphi x$ determined by the equation $fy\,dy-dx\sqrt{(a-y)(a_1-y)(a_2-y)\ldots(a_m-y)}\allowbreak=0$, where $fy$ is any function of $y$ that does not become zero or infinite when $y=a$, $a_1$, $a_2,\ldots a_m$}
\URow{II-8}{43–46}{VIII.~Sur une propriété remarquable d'une classe très étendue de fonctions transcendantes}{VIII.~On a remarkable property of a very extensive class of transcendental functions}
\URow{II-9}{47–54}{IX.~Extension de la théorie précédente}{IX.~Extension of the preceding theory}
\URow{II-10}{55–66}{X.~Sur la comparaison des fonctions transcendantes}{X.~On the comparison of transcendental functions}
\URow{II-11}{67–81}{XI.~Sur les fonctions génératrices et leurs déterminantes}{XI.~On generating functions and their determining functions}
\URow{II-12}{82–86}{XII.~Sur quelques intégrales définies}{XII.~On some definite integrals}
\URow{II-13}{87–188}{XIII.~Théorie des transcendantes elliptiques}{XIII.~Theory of the elliptic transcendental functions}
\URow{II-14}{189–193}{XIV.~Note sur la fonction $\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots+\frac{x^n}{n^2}+\cdots$}{XIV.~Note on the function $\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots+\frac{x^n}{n^2}+\cdots$}
\URow{II-15}{194–196}{XV.~Démonstration de quelques formules elliptiques}{XV.~Proof of some elliptic formulas}
\URow{II-16}{197–205}{XVI.~Sur les séries}{XVI.~On series}
\URow{II-17}{206–216}{XVII.~Mémoire sur les fonctions transcendantes de la forme $\int y dx$, où $y$ est une fonction algébrique de $x$}{XVII.~Memoir on the transcendental functions of the form $\int y dx$, where $y$ is an algebraic function of $x$}
\URow{II-18}{217–243}{XVIII.~Sur la résolution algébrique des équations}{XVIII.~On the algebraic solution of equations}
\URow{II-19}{244–253}{XIX.~Fragmens sur les fonctions elliptiques}{XIX.~Fragments on elliptic functions}
\URow{II-20}{254–262}{Extraits de quelques lettres à Holmboe}{Extracts from some letters to Holmboe}
\URow{II-21}{263–265}{Extrait d'une lettre à Hansteen}{Extract from a letter to Hansteen}
\URow{II-22}{266–270}{Extraits de quelques lettres à Crelle}{Extracts from some letters to Crelle}
\URow{II-23}{271–279}{Lettre à Legendre}{Letter to Legendre}
\URow{II-mss}{283–289}{Aperçu des manuscrits d'Abel conservés jusqu'à présent}{Survey of the manuscripts of Abel that have been preserved}
\URow{II-notes1}{290–323}{Notes aux mémoires du tome I}{Notes to the memoirs of volume I}
\URow{II-notes2}{324–338}{Notes aux mémoires du tome II}{Notes to the memoirs of volume II}
\URow{II-table}{339–340}{Table pour faciliter la recherche des citations}{Table to help in finding citations}
\URow{II-errata}{341}{Errata du tome II}{Errata of volume II}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{fr}{en}{French}{English}
\bookmark[dest=Abel-fr-1,level=0]{AI-transcribed original text}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\clearpage\VolumeStart{I}{Tome I}
\VolumeTitle{ŒUVRES}{COMPLÈTES}{DE NIELS HENRIK ABEL}{NOUVELLE ÉDITION}{PUBLIÉE AUX FRAIS DE L'ÉTAT NORVÉGIEN}{PAR MM. L. SYLOW ET S. LIE}{TOME PREMIER}{CONTENANT LES MÉMOIRES PUBLIÉS PAR ABEL}{CHRISTIANIA\\IMPRIMERIE DE GRØNDAHL \& SØN\\[4pt]M DCCC LXXXI}

\PaperStart{P}{2}{Préface des éditeurs}{1}
\NFolio{P}{I}\PaperTitle{PREFACE.}
\ShortRule
L'édition des Œuvres d'Abel faite par \emph{Holmboe} et publiée en 1839, était devenue très rare trente ans après. C'est pourquoi plusieurs mathématiciens étrangers, surtout allemands et français, en demandaient une nouvelle édition à leurs confrères norvégiens. C'étaient MM. \emph{Clebsch}, \emph{Kronecker} et \emph{Weierstrass} qui firent les premiers cette proposition, dont la \emph{Société Mathématique de France} déclara hautement l'utilité par son président \emph{Chasles.} Dans ces circonstances, le Gouvernement Norvégien, sollicité par la \emph{Société des Sciences} de Christiania, crut devoir inviter le Corps Législatif à voter la somme nécessaire pour faire une nouvelle édition revue et complète des Œuvres d'Abel. Le \emph{Storthing} accorda promptement la somme voulue, et conformément à la proposition émise l'édition nous fut confiée. Pendant l'exécution de cette tâche importante, nous avons profité des sages conseils et du précieux concours de beaucoup de personnes autorisées. Outre les mathématiciens déjà nommés nous devons remercier spécialement M. \emph{O. J. Broch}, de Christiania, M. \emph{C. Jordan}, de Paris, et M. \emph{E. Schering}, de Gottingue. L'illustre \emph{Académie} de Berlin mit à notre disposition, avec une bienveillance extrême, les manuscrits de plusieurs mémoires, imprimés dans le Journal de \emph{Crelle}, et les dates de publication des mémoires d'Abel insérés dans les tomes II--IV dudit Journal, nous ont été obligeamment fournies par \emph{Borchardt.}

\NFolio{P}{II}Nous avons cru de notre devoir d'admettre tout travail publié par Abel dans notre édition; à ceci nous n'avons fait qu'une seule exception, dont nous parlerons aussitôt. En outre nous avons cherché à recueillir tous les manuscrits et toutes les lettres d'Abel encore existantes, en les soumettant à un examen minutieux pour en extraire tout ce qui pût avoir de l'intérêt scientifique. La Bibliothèque de notre Université avait acquis quelques-uns des manuscrits d'Abel; d'autres, moins importans, il est vrai, étaient devenus la propriété de quelques mathématiciens norvégiens. Sollicitée par nous, la veuve de \emph{Holmboe} a revu soigneusement les papiers de son défunt mari, avec l'heureux résultat que toute une série des manuscrits d'Abel fut retrouvée et donnée à la Bibliothèque de l'Université. Néanmoins beaucoup des documens qui étaient sous les mains de \emph{Holmboe} nous manquent, étant probablement détruits par un incendie survenu peu après sa mort. Cependant il nous semble probable que la plus grande partie de ce qui date des dernières années d'Abel est encore conservé. Dans ces manuscrits nous n'avons relevé, il est vrai, aucun résultat nouveau à la science; cependant ils ont montré que plusieurs théorèmes importans, trouvés plus tard par d'autres, étaient déjà connus à Abel et se cachaient dans ses papiers quand ils furent publiés pour la première fois. Outre les théorèmes, déjà connus par l'édition de \emph{Holmboe}, sur les équations résolubles par radicaux, nous pouvons mentionner comme tels: un théorème fondamental sur les relations qui peuvent avoir lieu entre des intégrales de différentielles algébriques, qu'Abel avait bien énoncé dans une lettre adressée à \emph{Legendre}, mais dont il n'avait pas donné la démonstration; en outre une proposition très-générale sur la convergence des séries, laquelle fut publiée pour la première fois par M. \emph{Bertrand.}

Le Tome I de notre édition contient, dans l'ordre chronologique, tous les mémoires publiés par Abel, à l'exception d'un opuscule imprimé dans le \emph{Magasin des Sciences Naturelles}, année 1824, dans lequel il s'était glissé, par inadvertance, une faute grave. Or comme Abel a expressément retracté ce mémoire, nous croyons avec \emph{Holmboe} devoir l'exclure des Œuvres Complètes. Notre édition contient quatre mémoires publiés par Abel qui manquent à celle de \emph{Holmboe}, savoir les mémoires III, V, XII, et XIII de notre premier volume. \NFolio{P}{III}Les deux premiers furent omis par \emph{Holmboe}, parce que le contenu s'en retrouve dans d'autres travaux d'Abel. Le mémoire XII, présenté par Abel à \emph{L'Académie des Sciences} de Paris en 1826, ne put être inséré dans l'édition de \emph{Holmboe;} ce n'est qu'en 1841 qu'il fut imprimé dans les \emph{Mémoires des Savans étrangers.} Le mémoire XIII semble avoir échappé à l'attention de \emph{Holmboe.}

Les mémoires publiés par Abel dans les revues norvégiennes, furent rédigés en norvégien; par égard à la plupart des lecteurs nous les rendons en français. Tous les autres travaux d'Abel furent, d'après ce que nous dit \emph{Holmboe} dans sa préface, rédigés en français; mais les mémoires publiés dans les deux premiers volumes du \emph{Journal für die reine und angewandte Mathematik}, furent traduits en allemand par \emph{Crelle}, à l'exception des \emph{Recherches sur les fonctions elliptiques.} Pour ce qui est des mémoires imprimés dans le quatrième volume du même journal, il existe encore, comme il est dit plus haut, des copies des manuscrits originaux d'Abel; elles font voir que \emph{Crelle} a fait plusieurs corrections du style en partie inutiles; il y en a même qui ont modifié le sens. Ainsi les traductions allemandes de \emph{Crelle} ne pouvant être considérées comme des versions absolument exactes du texte original, nous avons cru, avec \emph{Holmboe}, devoir rendre ces mémoires en français afin de conserver l'unité linguistique de notre édition.

Le Tome II de notre édition comprend les Œuvres posthumes, des extraits de lettres d'Abel, et les notes des éditeurs. Tout en reconnaissant le grand mérite de \emph{Holmboe}, comme l'habile maître et le fidèle ami d'Abel, et aussi comme le zélé éditeur de ses Œuvres, nous ne pouvons nous empêcher de faire observer qu'à notre avis l'éditeur n'a pas toujours traité les manuscrits laissés par Abel avec toute la critique désirable. En effet, dans le second volume de son édition, il a imprimé, à côté de plusieurs mémoires précieux, un certain nombre de travaux de jeunesse, datant d'une période où la critique d'Abel ne s'était pas encore complètement développée. Et même quand Abel parle plus tard des faux résultats auxquels conduit un raisonnement peu rigoureux, il nous paraît évident qu'il pense, entre autres, aux erreurs auxquelles il avait été porté lui-même dans ses anciens travaux, depuis longtemps \NFolio{P}{IV}rejetés par lui; or ce sont ceux-là qu'a admis \emph{Holmboe}, après la mort de l'auteur, parmi ses Œuvres Complètes. Si nous avions à faire la première édition des Œuvres d'Abel, nous aurions renoncé à publier plusieurs travaux imprimés dans le second volume de l'édition de \emph{Holmboe.} Cependant, comme ces travaux sont déjà connus au public et souvent cités, nous ne nous sommes décidés à omettre que trois des travaux publiés par \emph{Holmboe}, lesquels nous semblent n'avoir plus aucun intérêt même historique. D'autre part nous avons cru devoir mettre au jour plusieurs parties inédites des manuscrits d'Abel, dont quelques-uns offrent un grand intérêt.

Tome II, \Go{fr-f-II-283}{p. 283}--289 nous donnons un aperçu de tous les manuscrits d'Abel encore existans. Ici nous nous bornons à faire remarquer que dans un protocole rempli depuis août 1826 à la fin de la même année ou au commencement de 1827, nous avons trouvé des endroits qui prouvent qu'Abel s'occupait de la \emph{Théorie de la transformation des fonctions elliptiques} à Paris, à la fin de 1826, ce qui d'ailleurs s'accorde avec ce qu'il a dit à \emph{Holmboe}, cité par nous dans le second volume.

Des lettres d'Abel nous donnons des extraits plus complets que ne le faisait \emph{Holmboe.} Nous signalons à l'attention des lecteurs la première lettre d'Abel à \emph{Holmboe.} Cette lettre prouve que, déjà en 1823, Abel avait considéré la fonction inverse de l'intégrale elliptique de la première espèce, mais elle fait voir aussi qu'à cette époque il ne savait pas encore maîtriser les paradoxes apparens qu'il avait rencontrés dans ses recherches.

A l'édition nous avons ajouté quelques notes, dans lesquelles nous donnons tantôt des renseignemens sur les divers mémoires, tantôt sur les endroits où nous avons cru devoir nous écarter du texte original, pourvu toutefois que ce ne soient pas de simples corrections de fautes de calcul ou d'impression; tantôt nous faisons observer des inexactitudes que nous ne nous croyions pas autorisés à corriger. Quelquefois nous donnons notre interprétation de passages obscurs, ou bien nous indiquons comment selon nous Abel a déduit des propositions qu'il a avancées sans preuve. Nous faisons observer expressément, que si dans les notes nous citons quelquefois des auteurs postérieurs, ce n'est que pour éclaircir le texte, et nullement pour montrer comment les découvertes d'Abel ont été développées par ses successeurs.

\NFolio{P}{V}Au moment où nous achevons cette édition, M. \emph{Bjerknes}, professeur à l'Université de Christiania, vient de publier une biographie détaillée d'Abel, fondée sur des recherches étendues, dans laquelle il a tenu compte des matériaux recueillis pour cette édition. Dans ce travail intéressant on trouve réuni à peu près toutes les données accessibles de la vie d'Abel. Tout en exprimant le vœu que cette biographie soit bientôt traduite dans une langue plus généralement connue, nous devons faire observer que nous ne partageons pas toutes les vues de l'auteur, bien que nous reconnaissions avec lui que c'est à Abel en première ligne que la science doit la découverte des fonctions elliptiques proprement dites.

En présentant, un demi-siècle après la mort d'Abel, cette nouvelle édition de ses Œuvres au public mathématique, nous osons espérer qu'elle contribuera fortement à ce que ces travaux qui ont tant guidé le mouvement mathématique de notre temps, soient étudiés dans l'original par la génération actuelle de mathématiciens. Abel a eu de grands successeurs; mais pour qui veut continuer dans la voie frayée par lui, il sera toujours profitable de remonter à la source même: les immortelles Œuvres d'Abel.

Christiania, août 1881.

\Right{Les Éditeurs.}
\clearpage\TocStart{I}{Table des matières}
\TocHead{TABLE DES MATIÈRES DU TOME PREMIER.}{PAGES}
\TocEntry{I-1}{I-1}{I.\enspace Méthode générale pour trouver des fonctions d'une seule quantité variable, lorsqu'une propriété de ces fonctions est exprimée par une équation entre deux variables}{1.}
\TocEntry{I-2}{I-11}{II.\enspace Solution de quelques problèmes à l'aide d'intégrales définies}{11.}
\TocEntry{I-3}{I-28}{III.\enspace Mémoire sur les équations algébriques, où l'on démontre l'impossibilité de la résolution de l'équation générale du cinquième degré}{28.}
\TocEntry{I-4}{I-34}{IV.\enspace L'intégrale finie $\sum^n\varphi x$ exprimée par une intégrale définie simple}{34.}
\TocEntry{I-5}{I-40}{V.\enspace Petite contribution à la théorie de quelques fonctions transcendantes}{40.}
\TocEntry{I-6}{I-61}{VI.\enspace Recherche des fonctions de deux quantités variables indépendantes $x$ et $y$, telles que $f(x,y)$, qui ont la propriété que $f(z,f(x,y))$ est une fonction symétrique de $z$, $x$ et $y$}{61.}
\TocEntry{I-7}{I-66}{VII.\enspace Démonstration de l'impossibilité de la résolution algébrique des équations générales qui passent le quatrième degré}{66.}
\TocEntry{I-7}{I-87}{\hspace*{1.6em}Appendice. Analyse du mémoire précédent}{87.}
\TocEntry{I-8}{I-95}{VIII.\enspace Remarque sur le mémoire n\textsuperscript{o} 4 du premier cahier du Journal de M. Crelle}{95.}
\TocEntry{I-9}{I-97}{IX.\enspace Résolution d'un problème de mécanique}{97.}
\TocEntry{I-10}{I-102}{X.\enspace Démonstration d'une expression de laquelle la formule binôme est un cas particulier}{102.}
\TocEntry{I-11}{I-104}{XI.\enspace Sur l'intégration de la formule différentielle $\frac{\varrho dx}{\sqrt{R}}$, $R$ et $\varrho$ étant des fonctions entières}{104.}
\TocEntry{I-12}{I-145}{XII.\enspace Mémoire sur une propriété générale d'une classe très-étendue de fonctions transcendantes}{145.}
\TocEntry{I-13}{I-212}{XIII.\enspace Recherche de la quantité qui satisfait à la fois à deux équations algébriques données}{212.}
\TocEntry{I-14}{I-219}{XIV.\enspace Recherches sur la série $1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\frac{m(m-1)(m-2)}{1.2.3}x^3+\cdots$}{219.}
\TocEntry{I-15}{I-251}{XV.\enspace Sur quelques intégrales définies}{251.}
\TocEntry{I-16}{I-263}{XVI.\enspace Recherches sur les fonctions elliptiques}{263.}
\TocEntry{I-17}{I-389}{XVII.\enspace Sur les fonctions qui satisfont à l'équation $\varphi x+\varphi y=\psi(xfy+yfx)$}{389.}
\TocEntry{I-18}{I-399}{XVIII.\enspace Note sur un mémoire de M. L. Olivier, ayant pour titre ”Remarques sur les séries infinies et leur convergence”}{399.}
\TocEntry{I-19}{I-403}{XIX.\enspace Solution d'un problème général concernant la transformation des fonctions elliptiques}{403.}
\TocEntry{I-20}{I-429}{XX.\enspace Addition au mémoire précédent}{429.}
\TocEntry{I-21}{I-444}{XXI.\enspace Remarques sur quelques propriétés générales d'une certaine sorte de fonctions transcendantes}{444.}
\TocEntry{I-22}{I-457}{XXII.\enspace Sur le nombre des transformations différentes qu'on peut faire subir à une fonction elliptique par la substitution d'une fonction rationnelle dont le degré est un nombre premier donné}{457.}
\TocEntry{I-23}{I-466}{XXIII.\enspace Théorème général sur la transformation des fonctions elliptiques de la seconde et de la troisième espèce}{466.}
\TocEntry{I-24}{I-467}{XXIV.\enspace Note sur quelques formules elliptiques}{467.}
\TocEntry{I-25}{I-478}{XXV.\enspace Mémoire sur une classe particulière d'équations résolubles algébriquement}{478.}
\TocEntry{I-26}{I-508}{XXVI.\enspace Théorèmes sur les fonctions elliptiques}{508.}
\TocEntry{I-27}{I-515}{XXVII.\enspace Démonstration d'une propriété générale d'une certaine classe de fonctions transcendantes}{515.}
\TocEntry{I-28}{I-518}{XXVIII.\enspace Précis d'une théorie des fonctions elliptiques}{518.}
\TocEntry{I-29}{I-618}{XXIX.\enspace Théorèmes et problèmes}{618.}

\PaperStart{I-1}{2}{I, I. Méthode générale pour trouver des fonctions}{1}
\NFolio{I}{1}\PaperNo{I.}
\PaperTitle{MÉTHODE GÉNÉRALE POUR TROUVER DES FONCTIONS D'UNE SEULE QUANTITÉ VARIABLE, LORSQU'UNE PROPRIÉTÉ DE CES FONCTIONS EST EXPRIMÉE PAR UNE ÉQUATION ENTRE DEUX VARIABLES.}
\ShortRule
\Center{Magazin for Naturvidenskaberne, Aargang I, Bind 1, Christiania 1823.}
\ShortRule
Soient \(x\) et \(y\) deux quantités variables indépendantes, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) etc. des fonctions données de \(x\) et \(y\), et \(\varphi\), \(f\), \(F\) etc. des fonctions cherchées entre lesquelles une relation est exprimée par une équation \(V=0\), contenant d'une manière quelconque les quantités \(x\), \(y\), \(\varphi\alpha\), \(f\beta\), \(F\gamma\) etc. et leurs différentielles. On pourra, en général, à l'aide de cette seule équation, trouver toutes les fonctions inconnues dans les cas où le problème est possible.

Pour trouver l'une des fonctions, il est clair qu'on doit chercher une équation où cette fonction soit la seule inconnue et par conséquent chasser toutes les autres. Cherchons donc d'abord à chasser une fonction inconnue par exemple \(\varphi\alpha\) et ses différentielles. Les quantités \(x\) et \(y\) étant indépendantes, on peut regarder l'une d'elles, ou une fonction donnée des deux, comme constante. On peut donc différentier l'équation \(V=0\) par rapport à l'une des variables \(x\), en considérant \(\alpha\) comme constant, et dans ce cas l'autre variable \(y\) doit être considérée comme fonction de \(x\) et de \(\alpha\). Or en différentiant l'équation \(V=0\) plusieurs fois de suite, en supposant \(\alpha\) constant, il ne se trouvera pas dans les équations résultantes, d'autres fonctions de \(\alpha\) que celles qui sont comprises dans l'équation \(V=0\), savoir \(\varphi\alpha\) et ses différentielles. Donc si la fonction \(V\) contient
\[\varphi\alpha, d\varphi\alpha, d^2\varphi\alpha,\ldots d^n\varphi\alpha,\] \NFolio{I}{2}on obtiendra, en différentiant l'équation \(V=0\) \(n+1\) fois de suite dans la supposition de \(\alpha\) constant, les \(n+2\) équations suivantes:
\[V=0, \quad dV=0, \quad d^2V=0,\ldots d^{n+1}V=0.\]
Éliminant de ces \(n+2\) équations les \(n+1\) quantités inconnues
\[\varphi\alpha, d\varphi\alpha, d^2\varphi\alpha \quad\text{etc.,}\]
il en résultera une équation \(V_1=0\) qui ne contiendra ni la fonction \(\varphi\alpha\) ni ses différentielles, mais seulement les fonctions \(f\beta\), \(F\gamma\), etc. et leurs différentielles.

Cette équation \(V_1=0\) pourra maintenant être traitée de la même manière, par rapport à l'une des autres fonctions inconnues \(f\beta\), et l'on obtiendra une équation \(V_2=0\) qui ne contiendra ni \(\varphi\alpha\) ou ses différentielles, ni \(f\beta\) ou ses différentielles, mais seulement \(F\gamma\) etc. et les différentielles de ces fonctions.

De cette manière, on peut continuer l'élimination des fonctions inconnues, jusqu'à ce qu'on soit parvenu à une équation qui ne contienne qu'une seule fonction inconnue avec ses différentielles, et en regardant maintenant l'une des quantités variables comme constante, on a, entre la fonction inconnue et l'autre variable, une équation différentielle d'où l'on pourra tirer cette fonction par intégration.

On peut remarquer, qu'il suffit d'éliminer jusqu'à ce qu'on ait obtenu une équation qui ne contienne que deux fonctions inconnues et leurs différentielles; car, si par exemple ces fonctions sont \(\varphi\alpha\) et \(f\beta\), on pourra, en supposant \(\beta\) constant, exprimer \(x\) et \(y\) en fonction de \(\alpha\) à l'aide des deux équations \(\alpha=\alpha\) et \(\beta=c\), et arriver de cette manière à une équation différentielle entre \(\varphi\alpha\) et \(\alpha\), d'où l'on pourra par conséquent déduire \(\varphi\alpha\). De la même manière, on trouvera une équation entre \(f\beta\) et \(\beta\) en déterminant \(x\) et \(y\) par les équations \(\alpha=c\) et \(\beta=\beta\). Ces fonctions étant ainsi trouvées, on trouvera aisément les autres fonctions à l'aide des équations qui restent.

De cette manière, on pourra donc en général trouver toutes les fonctions inconnues, toutes les fois que le problème sera possible. Pour s'en rendre compte il faut substituer les valeurs trouvées dans l'équation donnée, et voir si elle est satisfaite.

Ce qui précède dépend, comme nous venons de le voir, de la différentiation d'une fonction de \(x\) et \(y\) par rapport à \(x\), en supposant constante une fonction donnée de \(x\) et \(y\); \(y\) est donc fonction de \(x\) et dans les différentielles \NFolio{I}{3}se trouvent les expressions \(\frac{dy}{dx}\), \(\frac{d^2y}{dx^2}\), \(\frac{d^3y}{dx^3}\), etc. Ces expressions se trouvent aisément en différentiant l'équation \(\alpha=c\) par rapport à \(x\), et en supposant \(y\) fonction de \(x\). En effet, on obtiendra les équations suivantes:
\[\begin{gathered} \frac{d\alpha}{dx}+\frac{d\alpha}{dy}\frac{dy}{dx}=0, \\ \frac{d^2\alpha}{dx^2}+2\frac{d^2\alpha}{dx dy}\frac{dy}{dx}+\frac{d^2\alpha}{dy^2}\frac{dy^2}{dx^2}+\frac{d\alpha}{dy}\frac{d^2y}{dx^2}=0 \quad\text{etc.,} \end{gathered}\]
d'où l'on tire
\[\begin{gathered} \frac{dy}{dx}=-\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}, \\ \frac{d^2y}{dx^2}=-\frac{\frac{d^2\alpha}{dx^2}}{\frac{d\alpha}{dy}}+2\frac{\frac{d^2\alpha}{dx dy}\frac{d\alpha}{dx}}{\left(\frac{d\alpha}{dy}\right)^2}-\frac{\frac{d^2\alpha}{dy^2}\left(\frac{d\alpha}{dx}\right)^2}{\left(\frac{d\alpha}{dy}\right)^3} \quad\text{etc.} \end{gathered}\]

La méthode générale de résoudre l'équation \(V=0\) est applicable dans tous les cas où l'élimination peut s'effectuer, mais il peut arriver que cela ne soit pas possible, et alors il faut avoir recours au calcul des différences; mais pour n'être pas trop long, je passerai ce cas sous silence, d'autant plus qu'on peut voir dans le traité du calcul différentiel et du calcul intégral de M. \emph{Lacroix} t. III, p. 208, comment on doit s'y prendre.

Nous allons appliquer la théorie générale à quelques exemples.

1. Trouver la fonction \(\varphi\) qui satisfasse à l'équation
\[\varphi\alpha=f(x, y, \varphi\beta, \varphi\gamma),\]
\(f\) étant une fonction quelconque donnée.

En différentiant cette équation par rapport à \(x\), en supposant \(\alpha\) constant, on aura
\[0=f'x+f'y\frac{dy}{dx}+f'(\varphi\beta)\varphi'\beta\left(\frac{d\beta}{dx}+\frac{d\beta}{dy}\frac{dy}{dx}\right)+f'(\varphi\gamma)\varphi'\gamma\left(\frac{d\gamma}{dx}+\frac{d\gamma}{dy}\frac{dy}{dx}\right),\]
or nous avons vu que
\[\frac{dy}{dx}=-\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}};\]
cette valeur étant substituée dans l'équation ci-dessus, on obtiendra, après \NFolio{I}{4}avoir multiplié par \(\frac{d\alpha}{dy}\):
\[0=f'x\frac{d\alpha}{dy}-f'y\frac{d\alpha}{dx}+f'(\varphi\beta)\varphi'\beta\left(\frac{d\beta}{dx}\frac{d\alpha}{dy}-\frac{d\alpha}{dx}\frac{d\beta}{dy}\right)+f'(\varphi\gamma)\varphi'\gamma\left(\frac{d\gamma}{dx}\frac{d\alpha}{dy}-\frac{d\alpha}{dx}\frac{d\gamma}{dy}\right).\]
Faisant maintenant \(\gamma\) constant, déterminant \(x\) et \(y\) en \(\beta\) par les deux équations \(\gamma=c\), \(\beta=\beta\) et substituant leurs valeurs, on obtiendra entre \(\varphi\beta\) et \(\beta\) une équation différentielle du premier ordre, d'où l'on tirera la fonction \(\varphi\beta\).

Soit
\[f(x, y, \varphi\beta, \varphi\gamma)=\varphi\beta+\varphi\gamma,\]
on aura
\[f'x=0, \quad f'y=0, \quad f'(\varphi\beta)=1, \quad f'(\varphi\gamma)=1.\]
L'équation deviendra donc
\[0=\varphi'\beta\left(\frac{d\beta}{dx}\frac{d\alpha}{dy}-\frac{d\alpha}{dx}\frac{d\beta}{dy}\right)+\varphi'\gamma\left(\frac{d\gamma}{dx}\frac{d\alpha}{dy}-\frac{d\alpha}{dx}\frac{d\gamma}{dy}\right);\]
on tire de là en intégrant
\[\varphi\beta=\varphi'\gamma\int\frac{\frac{d\alpha}{dx}\frac{d\gamma}{dy}-\frac{d\alpha}{dy}\frac{d\gamma}{dx}}{\frac{d\beta}{dx}\frac{d\alpha}{dy}-\frac{d\alpha}{dx}\frac{d\beta}{dy}}d\beta.\]
On voit aisément que sans diminuer la généralité du problème on peut faire \(\beta=x\) et \(\gamma=y\); on aura ainsi
\[\frac{d\beta}{dx}=1, \quad \frac{d\beta}{dy}=0, \quad \frac{d\gamma}{dx}=0, \quad \frac{d\gamma}{dy}=1.\]
Donc, ayant
\[\varphi\alpha=\varphi x+\varphi y,\]
on en conclut
\[\varphi x=\varphi'y\int\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}dx,\]
où \(y\) est supposé constant après la différentiation.

Appliquons cela à la recherche du logarithme. On a
\[\log(xy)=\log x+\log y,\]
donc
\[\alpha=xy, \quad \frac{d\alpha}{dx}=y, \quad \frac{d\alpha}{dy}=x;\] \NFolio{I}{5}substituant ces valeurs on obtient
\[\varphi x=\varphi'y\int\frac{y}{x}dx=c\int\frac{dx}{x},\]
donc
\[\log x=c\int\frac{dx}{x}.\]

Si l'on veut trouver \(\operatorname{arc\,tang}x\), on a
\[\operatorname{arc\,tang}\frac{x+y}{1-xy}=\operatorname{arc\,tang}x+\operatorname{arc\,tang}y,\]
donc
\[\alpha=\frac{x+y}{1-xy}\]
et par suite
\[\begin{aligned} \frac{d\alpha}{dx}&=\frac{1}{1-xy}+\frac{y(x+y)}{(1-xy)^2}=\frac{1+y^2}{(1-xy)^2}, \\ \frac{d\alpha}{dy}&=\frac{1}{1-xy}+\frac{x(y+x)}{(1-xy)^2}=\frac{1+x^2}{(1-xy)^2}. \end{aligned}\]
On tire de là
\[\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}=\frac{1+y^2}{1+x^2},\]
par conséquent
\[\varphi x=\varphi'y\int\frac{1+y^2}{1+x^2}dx,\]
d'où
\[\operatorname{arc\,tang}x=c\int\frac{dx}{1+x^2}=\int\frac{dx}{1+x^2}, \quad\text{en faisant}\quad c=1.\]

Supposons maintenant
\[f(x, y, \varphi\beta, \varphi\gamma)=\varphi\beta.\varphi\gamma=\varphi x.\varphi y,\]
en faisant \(\beta=x\), \(\gamma=y\). On aura
\[\begin{gathered} f'x=f'y=0, \quad f'(\varphi x)=\varphi y, \quad f'(\varphi y)=\varphi x, \\ \frac{d\beta}{dx}=\frac{d\gamma}{dy}=1, \quad \frac{d\beta}{dy}=\frac{d\gamma}{dx}=0. \end{gathered}\]
L'équation deviendra donc
\[\varphi y.\varphi'x\frac{d\alpha}{dy}-\varphi x.\varphi'y\frac{d\alpha}{dx}=0,\] \NFolio{I}{6}donc
\[\frac{\varphi'x}{\varphi x}=\frac{\varphi'y}{\varphi y}\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}},\]
et en intégrant
\[\log\varphi x=\frac{\varphi'y}{\varphi y}\int\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}dx.\]
Soit
\[\int\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}dx=T,\]
on aura
\[\varphi x=e^{cT}.\]

Soit par exemple \(\alpha=x+y\), on aura \(\frac{d\alpha}{dx}=1=\frac{d\alpha}{dy}\), donc
\[T=\int dx=x,\]
et
\[\varphi x=e^{cx}.\]
Soit \(\alpha=xy\), on aura
\[\frac{d\alpha}{dx}=y, \quad \frac{d\alpha}{dy}=x, \quad T=y\int\frac{dx}{x},\]
donc
\[\varphi x=e^{c\log x},\]
c'est-à-dire
\[\varphi x=x^c.\]

Si l'on cherche la résultante \(R\) de deux forces égales \(P\), dont les directions font un angle égal à \(2x\), on trouvera que \(R=P\varphi x\), où \(\varphi x\) est une fonction qui satisfait à l'équation
\[\varphi x.\varphi y=\varphi(x+y)+\varphi(x-y).\]\Fn{Voyez \emph{Poisson} traité de mécanique t. I, \Go{fr-f-I-14}{p. 14}.} Pour déterminer cette fonction, il faut différentier l'équation par rapport à \(x\), en supposant \(y+x=\text{const.}\), et l'on aura
\[\varphi'x.\varphi y+\varphi x.\varphi'y\frac{dy}{dx}=\varphi'(x-y)\left(1-\frac{dy}{dx}\right).\] \NFolio{I}{7}Mais de l'équation \(x+y=c\) on tire \(\frac{dy}{dx}=-1\); substituant cette valeur, on obtient
\[\varphi'x.\varphi y-\varphi x.\varphi'y=2\varphi'(x-y).\]
Différentiant maintenant par rapport à \(x\), en supposant \(x-y=\text{const.}\), on aura
\[\varphi''x.\varphi y+\varphi'x.\varphi'y\frac{dy}{dx}-\varphi'x.\varphi'y-\varphi x.\varphi''y\frac{dy}{dx}=0;\]
or l'équation \(x-y=c\) donne \(\frac{dy}{dx}=1\), donc
\[\varphi''x.\varphi y-\varphi x.\varphi''y=0.\]
La supposition de \(y\) constant donne
\[\varphi''x+c\varphi x=0,\]
d'où l'on tire en intégrant
\[\varphi x=\alpha\cos(\beta x+\gamma),\]
\(\alpha\), \(\beta\) et \(\gamma\) étant des constantes. En déterminant celles-ci par les conditions du problème, on trouvera
\[\alpha=2, \quad \beta=1, \quad \gamma=0,\]
donc
\[\varphi x=2\cos x, \quad\text{et par suite}\quad R=2P\cos x.\]

2. Déterminer les trois fonctions \(\varphi\), \(f\) et \(\psi\) qui satisfassent à l'équation
\[\psi\alpha=F(x, y, \varphi x, \varphi'x,\ldots fy, f'y,\ldots),\]
où \(\alpha\) est une fonction donnée de \(x\) et de \(y\), et \(F\) une fonction donnée des quantités entre les parenthèses.

Différentiant l'équation par rapport à \(x\), en supposant \(\alpha\) constant, et écrivant ensuite \(-\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}\) au lieu de \(\frac{dy}{dx}\), on obtiendra l'équation suivante
\[\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}=\frac{F'x+F'(\varphi x)\varphi'x+\ldots}{F'y+F'(fy)f'y+\ldots}.\] \NFolio{I}{8}Si dans cette équation on fait \(y\) constant, on a une équation différentielle entre \(\varphi x\) et \(x\), d'où l'on peut tirer \(\varphi x\), et si l'on fait \(x\) constant, on a une équation différentielle d'où l'on peut tirer \(fy\); ces deux fonctions étant trouvées, la fonction \(\psi\alpha\) se trouvera sans difficulté par l'équation proposée.

\emph{Exemples.} Trouver les trois fonctions qui satisfassent à l'équation
\[\psi(x+y)=\varphi x.f'y+fy.\varphi'x.\]
On a ici
\[F(x, y, \varphi x, \varphi'x, fy, f'y)=\varphi x.f'y+fy.\varphi'x,\]
donc
\[\begin{gathered} F'x=F'y=0, \quad F'(\varphi x)=f'y, \quad F'(\varphi'x)=fy, \\ F'(fy)=\varphi'x, \quad F'(f'y)=\varphi x; \end{gathered}\]
de plus
\[\alpha=x+y,\]
donc
\[\frac{d\alpha}{dx}=1, \quad \frac{d\alpha}{dy}=1.\]
Ces valeurs étant substituées, on aura
\[1=\frac{f'y.\varphi'x+fy.\varphi''x}{\varphi'x.f'y+\varphi x.f''y},\]
ou bien
\[\varphi x.f''y-fy.\varphi''x=0.\]
Faisant \(y\) constant, on trouvera
\[\varphi x=a\sin(bx+c),\]
et si l'on fait \(x\) constant,
\[fy=a'\sin(by+c').\]
On tire de là
\[\begin{aligned} \varphi'x&=ab\cos(bx+c), \\ f'y&=a'b\cos(by+c'). \end{aligned}\]
Ces valeurs étant substituées dans l'équation proposée, on obtiendra
\[\begin{aligned} \psi(x+y)&=aa'b\left(\sin(bx+c)\cos(by+c')+\sin(by+c')\cos(bx+c)\right) \\ &=aa'b\sin\left(b(x+y)+c+c'\right). \end{aligned}\] \NFolio{I}{9}Les trois fonctions cherchées sont donc
\[\begin{aligned} \varphi x&=a\sin(bx+c), \\ fy&=a'\sin(by+c'), \\ \psi\alpha&=aa'b\sin(b\alpha+c+c'). \end{aligned}\]
Si l'on fait \(a=a'=b=1\) et \(c=c'=0\), on aura
\[\varphi x=\sin x, \quad fy=\sin y, \quad \psi\alpha=\sin\alpha,\]
et par suite
\[\sin(x+y)=\sin x.\sin'y+\sin y.\sin'x.\]

Trouver les trois fonctions qui sont déterminées par l'équation
\[\psi(x+y)=f(xy)+\varphi(x-y).\]
Différentiant par rapport à \(x\), en supposant \(x+y\) constant, on aura
\[0=f'(xy)(y-x)+2\varphi'(x-y).\]
Maintenant pour trouver \(\varphi\), soit \(xy=c\) et \(x-y=\alpha\), on aura
\[\varphi'\alpha=k\alpha,\]
donc
\[\varphi\alpha=k'+\frac{k}{2}\alpha^2.\]
Pour trouver \(f\), soit \(xy=\beta\) et \(x-y=c\), on aura
\[f'\beta=c',\]
donc
\[f\beta=c''+c'\beta.\]
Ces valeurs de \(\varphi\alpha\) et \(f\beta\) étant substituées dans l'équation donnée, on obtiendra
\[\psi(x+y)=c''+c'xy+k'+\frac{k}{2}(x-y)^2.\]
Pour déterminer \(\psi\), soit \(x+y=\alpha\), d'où l'on tire \(y=\alpha-x\), d'où
\[\psi\alpha=c''+c'x(\alpha-x)+k'+\frac{k}{2}(2x-\alpha)^2=c''+\frac{k}{2}\alpha^2+k'+x\alpha(c'-2k)+(2k-c')x^2.\]
Pour que cette équation soit possible, il faut que \(x\) disparaisse; alors on aura
\[2k-c'=0, \quad\text{et}\quad c'=2k.\]
Cette valeur étant substituée, on obtient
\[\psi\alpha=k'+c''+\frac{k}{2}\alpha^2, \quad f\beta=c''+2k\beta, \quad \varphi\gamma=k'+\frac{k}{2}\gamma^2,\]
qui sont les trois fonctions cherchées.

\NFolio{I}{10}Comme dernier exemple je prendrai le suivant: Déterminer les fonctions \(\varphi\) et \(f\) par l'équation
\[\varphi(x+y)=\varphi x.fy+fx.\varphi y.\]
En supposant \(x+y=c\), et en différentiant, on obtiendra
\[0=\varphi'x.fy-\varphi x.f'y+f'x.\varphi y-fx.\varphi'y.\]
Supposons de plus que \(f(0)=1\) et \(\varphi(0)=0\), nous aurons en posant \(y=0\):
\[0=\varphi'x-\varphi x.c+fx.c',\]
donc
\[fx=k\varphi x+k'\varphi'x.\]
Substituant cette valeur de \(fx\), et faisant \(y\) constant, on aura
\[\varphi''x+a\varphi'x+b\varphi x=0,\]
et en intégrant,
\[\varphi x=c'e^{\alpha x}+c''e^{\alpha'x}.\]
Connaissant \(\varphi x\), on connaît aussi \(fx\), et en substituant les valeurs de ces fonctions, on pourra déterminer les valeurs des quantités constantes. On peut supposer
\[c'=-c''=\frac{1}{2\sqrt{-1}}, \quad \alpha=-\alpha'=\sqrt{-1},\]
ce qui donnera
\[\varphi x=\frac{e^{x\sqrt{-1}}-e^{-x\sqrt{-1}}}{2\sqrt{-1}}=\sin x, \quad fx=\cos x.\]

\PaperStart{I-2}{2}{I, II. Problèmes résolus par des intégrales définies}{1}
\NFolio{I}{11}\PaperNo{II.}
\PaperTitle{SOLUTION DE QUELQUES PROBLÈMES À L'AIDE D'INTÉGRALES DÉFINIES.}
\ShortRule
\Center{Magazin for Naturvidenskaberne, Aargang I, Bind 2, Christiania 1823.}
\ShortRule
\Head{1.}
C'est bien connu qu'on résout à l'aide d'intégrales définies, beaucoup de problèmes qui autrement ne peuvent point se résoudre, ou du moins sont très-difficiles à traiter. Elles ont surtout été appliquées avec avantage à la solution de plusieurs problèmes difficiles de la mécanique, par exemple, à celui du mouvement d'une surface élastique, des problèmes de la théorie des ondes etc. Je vais en montrer une nouvelle application en résolvant le problème suivant.

\FigCurve KLCBMPA
Soit \(CB\) une ligne horizontale, \(A\) un point donné, \(AB\) perpendiculaire à \(BC\), \(AM\) une courbe dont les coordonnées rectangulaires sont \(AP=x\), \(PM=y\). Soit de plus \(AB=a\), \(AM=s\). Si l'on conçoit maintenant qu'un corps se meut sur l'arc \(CA\), la vitesse initiale étant nulle, le temps \(T\) qu'il emploie pour le parcourir dépendra de la forme de la courbe, et de \(a\). Il s'agit de déterminer la courbe \(KCA\) pour que le temps \(T\) soit égal à une fonction donnée de \(a\), p. ex. \(\psi a\).

Si l'on désigne par \(h\) la vitesse du corps au point \(M\), et par \(t\) le temps qu'il emploie pour parcourir l'arc \(CM\), on a comme on sait
\[h=\sqrt{BP}=\sqrt{a-x}, \quad dt=-\frac{ds}{h},\] \NFolio{I}{12}donc
\[dt=-\frac{ds}{\sqrt{a-x}},\]
et en intégrant
\[t=-\int\frac{ds}{\sqrt{a-x}}.\]
Pour avoir \(T\) on doit prendre l'intégrale depuis \(x=a\) jusqu'à \(x=0\), on a donc
\[T=\int_{x=0}^{x=a}\frac{ds}{\sqrt{a-x}}.\]
Or comme \(T\) est égal à \(\psi a\), l'équation devient
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{\sqrt{a-x}}.\]
Au lieu de résoudre cette équation, je vais montrer comment on peut tirer \(s\) de l'équation plus générale
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{(a-x)^n},\]
où \(n\) est supposé moindre que l'unité, afin que l'intégrale ne devienne pas infinie entre les limites données; \(\psi a\) est une fonction quelconque qui n'est pas infinie quand \(a\) est égal à zéro.

Posons
\[s=\sum\alpha^{(m)}x^m,\]
où \(\sum\alpha^{(m)}x^m\) a la valeur suivante:
\[\sum\alpha^{(m)}x^m=\alpha^{(m')}x^{m'}+\alpha^{(m'')}x^{m''}+\alpha^{(m''')}x^{m'''}+\ldots\]
En différentiant on obtient
\[ds=\sum m\alpha^{(m)}x^{m-1}dx,\]
donc
\[\frac{ds}{(a-x)^n}=\frac{\sum m\alpha^{(m)}x^{m-1}dx}{(a-x)^n}=\sum m\alpha^{(m)}\frac{x^{m-1}dx}{(a-x)^n}.\]
En intégrant on a
\[\int_{x=0}^{x=a}\frac{ds}{(a-x)^n}=\int_{x=0}^{x=a}\sum m\alpha^{(m)}\frac{x^{m-1}dx}{(a-x)^n}.\]
Or
\[\int\sum m\alpha^{(m)}\frac{x^{m-1}dx}{(a-x)^n}=\sum m\alpha^{(m)}\int\frac{x^{m-1}dx}{(a-x)^n},\] \NFolio{I}{13}donc, puisque \(\int_{x=0}^{x=a}\frac{ds}{(a-x)^n}=\psi a\):
\[\psi a=\sum m\alpha^{(m)}\int_0^a\frac{x^{m-1}dx}{(a-x)^n}.\]
La valeur de l'intégrale
\[\int_0^a\frac{x^{m-1}dx}{(a-x)^n}\]
se trouve aisément de la manière suivante: Si l'on pose \(x=at\), on a
\[\begin{gathered} x^m=a^mt^m, \quad mx^{m-1}dx=ma^mt^{m-1}dt \\ (a-x)^n=(a-at)^n=a^n(1-t)^n, \end{gathered}\]
donc
\[\frac{mx^{m-1}dx}{(a-x)^n}=\frac{ma^{m-n}t^{m-1}dt}{(1-t)^n},\]
et en intégrant
\[m\int_0^a\frac{x^{m-1}dx}{(a-x)^n}=ma^{m-n}\int_0^1\frac{t^{m-1}dt}{(1-t)^n}.\]
Or on a
\[\int_0^1\frac{t^{m-1}dt}{(1-t)^n}=\frac{\Gamma(1-n)\Gamma m}{\Gamma(m-n+1)},\]
où \(\Gamma m\) est une fonction déterminée par les équations
\[\Gamma(m+1)=m\Gamma m, \quad \Gamma(1)=1.\]\Fn{Les propriétés de cette fonction remarquable ont été largement développées par M. \emph{Legendre} dans son ouvrage, Exercices de calcul intégral t. I et II.} En substituant cette valeur pour l'intégrale \(\int_0^1\frac{t^{m-1}dt}{(1-t)^n}\), et remarquant que \(m\Gamma m=\Gamma(m+1)\) on a
\[m\int_0^a\frac{x^{m-1}dx}{(a-x)^n}=\frac{\Gamma(1-n)\Gamma(m+1)}{\Gamma(m-n+1)}a^{m-n}.\]
En substituant cette valeur dans l'expression pour \(\psi a\), on obtient
\[\psi a=\Gamma(1-n)\sum\alpha^{(m)}a^{m-n}\frac{\Gamma(m+1)}{\Gamma(m-n+1)}.\]

Soit
\[\psi a=\sum\beta^{(k)}a^k,\]
on a
\[\sum\beta^{(k)}a^k=\sum\frac{\Gamma(1-n)\Gamma(m+1)}{\Gamma(m-n+1)}\alpha^{(m)}a^{m-n}.\] \NFolio{I}{14}Pour que cette équation soit satisfaite il faut que \(m-n=k\), donc \(m=n+k\), et que
\[\beta^{(k)}=\frac{\Gamma(1-n)\Gamma(m+1)}{\Gamma(m-n+1)}\alpha^{(m)}=\frac{\Gamma(1-n)\Gamma(n+k+1)}{\Gamma(k+1)}\alpha^{(m)},\]
donc
\[\alpha^{(m)}=\frac{\Gamma(k+1)}{\Gamma(1-n)\Gamma(n+k+1)}\beta^{(k)}.\]
Or on a
\[\int_0^1\frac{t^kdt}{(1-t)^{1-n}}=\frac{\Gamma n.\Gamma(k+1)}{\Gamma(n+k+1)},\]
par conséquent
\[\alpha^{(m)}=\frac{\beta^{(k)}}{\Gamma n.\Gamma(1-n)}\int_0^1\frac{t^kdt}{(1-t)^{1-n}}.\]
En multipliant par \(x^m=x^{n+k}\) on obtient
\[\alpha^{(m)}x^m=\frac{x^n}{\Gamma n.\Gamma(1-n)}\int_0^1\frac{\beta^{(k)}(xt)^kdt}{(1-t)^{1-n}},\]
d'où
\[\sum\alpha^{(m)}x^m=\frac{x^n}{\Gamma n.\Gamma(1-n)}\int_0^1\frac{\sum\beta^{(k)}(xt)^kdt}{(1-t)^{1-n}}.\]
Mais on a \(\sum\alpha^{(m)}x^m=s\), \(\sum\beta^{(k)}(xt)^k=\psi(xt)\), donc
\[s=\frac{x^n}{\Gamma n.\Gamma(1-n)}\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}}.\]
En remarquant ensuite qu'on a \(\Gamma n.\Gamma(1-n)=\frac{\pi}{\sin n\pi}\), on trouve
\[s=\frac{\sin n\pi.x^n}{\pi}\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}}.\]

De ce qui précède découle ce théorème remarquable:

Si l'on a
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{(a-x)^n},\]
on a aussi
\[s=\frac{\sin n\pi}{\pi}x^n\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}}.\]

Appliquons maintenant cela à l'équation
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{\sqrt{a-x}}.\] \NFolio{I}{15}On a dans ce cas \(n=\frac{1}{2}\), donc \(1-n=\frac{1}{2}\) et par conséquent
\[s=\frac{\sqrt{x}}{\pi}\int_0^1\frac{\psi(xt)dt}{\sqrt{1-t}}.\]

Voilà donc l'équation qui détermine l'arc \(s\) de la courbe cherchée par l'abscisse correspondante \(x\); on en tirera facilement une équation entre les coordonnées rectangulaires, en remarquant que l'on a \(ds^2=dx^2+dy^2\).

Appliquons maintenant la solution précédente à quelques cas spéciaux.

1) Trouver la courbe qui a la propriété, que le temps qu'un corps emploie pour parcourir un arc quelconque, soit proportionel\Sic{M0003} à la \(n\)\textsuperscript{ième} puissance de la hauteur que le corps a parcourue.

Dans ce cas on a \(\psi a=ca^n\), où \(c\) est une constante, donc \(\psi(xt)=cx^nt^n\), par suite:
\[s=\frac{\sqrt{x}}{\pi}\int_0^1\frac{cx^nt^ndt}{\sqrt{1-t}}=x^{n+\frac{1}{2}}\frac{c}{\pi}\int_0^1\frac{t^ndt}{\sqrt{1-t}},\]
donc en faisant
\[\frac{c}{\pi}\int_0^1\frac{t^ndt}{\sqrt{1-t}}=C,\]
on a
\[s=Cx^{n+\frac{1}{2}};\]
on tire de là
\[ds=(n+\frac{1}{2})Cx^{n-\frac{1}{2}}dx,\]
et
\[ds^2=(n+\frac{1}{2})^2C^2x^{2n-1}dx^2=dy^2+dx^2,\]
d'où l'on déduit en posant \((n+\frac{1}{2})^2C^2=k\)
\[dy=dx\sqrt{kx^{2n-1}-1};\]
l'équation de la courbe cherchée devient donc
\[y=\int dx\sqrt{kx^{2n-1}-1}.\]

Si l'on fait \(n=\frac{1}{2}\), on a \(x^{2n-1}=1\), donc
\[y=\int dx\sqrt{k-1}=k'+x\sqrt{k-1},\]
la courbe cherchée est donc une droite.

\NFolio{I}{16}2) Trouver l'équation de l'isochrone.

Puisque le temps doit être indépendant de l'espace parcouru, on a \(\psi a=c\) et par conséquent
\[s=\frac{\sqrt{x}}{\pi}c\int_0^1\frac{dt}{\sqrt{1-t}},\]
donc
\[s=k\sqrt{x},\]
où
\[k=\frac{c}{\pi}\int_0^1\frac{dt}{\sqrt{1-t}},\]
ce qui est l'équation connue de la cycloide.

Nous avons vu que si l'on a
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{(a-x)^n},\]
on a aussi
\[s=\frac{\sin n\pi}{\pi}x^n\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}}.\]
On peut aussi exprimer \(s\) d'une autre manière, que je vais rapporter à cause de sa singularité, savoir
\[s=\frac{1}{\Gamma(1-n)}\int^n\psi x.dx^n=\frac{1}{\Gamma(1-n)}\frac{d^{-n}\psi x}{dx^{-n}},\]
c'est-à-dire, si l'on a
\[\psi a=\int_{x=0}^{x=a}ds(a-x)^n,\]
on a aussi
\[s=\frac{1}{\Gamma(1+n)}\frac{d^n\psi x}{dx^n};\]
en d'autres termes, on a
\[\psi a=\frac{1}{\Gamma(1+n)}\int_{x=0}^{x=a}\frac{d^{n+1}\psi x}{dx^{n+1}}(a-x)^ndx.\]

Cette proposition se démontre aisément comme il suit. Si l'on pose
\[\psi x=\sum\alpha^{(m)}x^m,\]
on obtient en différentiant:
\[\frac{d^k\psi x}{dx^k}=\sum\alpha^{(m)}m(m-1)(m-2)\ldots(m-k+1)x^{m-k};\]
mais
\[m(m-1)(m-2)\ldots(m-k+1)=\frac{\Gamma(m+1)}{\Gamma(m-k+1)},\] \NFolio{I}{17}donc
\[\frac{d^k\psi x}{dx^k}=\sum\alpha^{(m)}\frac{\Gamma(m+1)}{\Gamma(m-k+1)}x^{m-k}.\]
Or on a
\[\frac{\Gamma(m+1)}{\Gamma(m-k+1)}=\frac{1}{\Gamma(-k)}\int_0^1\frac{t^mdt}{(1-t)^{1+k}},\]
par conséquent
\[\frac{d^k\psi x}{dx^k}=\frac{1}{x^k\Gamma(-k)}\int_0^1\frac{\sum\alpha^{(m)}(xt)^mdt}{(1-t)^{1+k}};\]
mais \(\sum\alpha^{(m)}(xt)^m=\psi(xt)\), donc
\[\frac{d^k\psi x}{dx^k}=\frac{1}{x^k\Gamma(-k)}\int_0^1\frac{\psi(xt)dt}{(1-t)^{1+k}}.\]
En posant \(k=-n\), on en tire
\[\frac{d^{-n}\psi x}{dx^{-n}}=\frac{x^n}{\Gamma n}\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}}.\]
Or nous avons vu que
\[s=\frac{x^n}{\Gamma n.\Gamma(1-n)}\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}},\]
donc on a
\[s=\frac{1}{\Gamma(1-n)}\frac{d^{-n}\psi x}{dx^{-n}},\]
si
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{(a-x)^n},\]

\Center{c. q. f. d.}
En différentiant \(n\) fois de suite la valeur de \(s\), on obtient
\[\frac{d^ns}{dx^n}=\frac{1}{\Gamma(1-n)}\psi x,\]
et par conséquent, en faisant \(s=\varphi x\),
\[\frac{d^n\varphi a}{da^n}=\frac{1}{\Gamma(1-n)}\int_0^a\frac{\varphi'x.dx}{(a-x)^n}.\]
On doit remarquer que, dans ce qui précède, \(n\) doit toujours être moindre que l'unité.

Si l'on fait \(n=\frac{1}{2}\), on a
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{\sqrt{a-x}}\] \NFolio{I}{18}et
\[s=\frac{1}{\sqrt{\pi}}\frac{d^{-\frac{1}{2}}\psi x}{dx^{-\frac{1}{2}}}=\frac{1}{\sqrt{\pi}}\int^{\frac{1}{2}}\psi x.dx^{\frac{1}{2}}.\]
C'est là l'équation de la courbe cherchée, quand le temps est égal à \(\psi a\).

De cette équation on tire
\[\psi x=\sqrt{\pi}\frac{d^{\frac{1}{2}}s}{dx^{\frac{1}{2}}},\]
donc:

Si l'équation d'une courbe est \(s=\varphi x\), le temps qu'un corps emploie pour en parcourir un arc, dont la hauteur est \(a\), est égal à \(\sqrt{\pi}\frac{d^{\frac{1}{2}}\varphi a}{da^{\frac{1}{2}}}\).

Je remarquerai enfin que de la même manière, qu'en partant de l'équation
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{(a-x)^n}\]
j'ai trouvé \(s\), de même en partant de l'équation
\[\psi a=\int\varphi(xa)fx.dx\]
j'ai trouvé la fonction \(\varphi\), \(\psi\) et \(f\) étant des fonctions données, et l'intégrale étant prise entre des limites quelconques; mais la solution de ce problème est trop longue pour être donnée ici.

\Head{2.}
\Head{\emph{Valeur de l'expression \(\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})\).}}
Lorsque \(\varphi\) est une fonction algébrique, logarithmique, exponentielle ou circulaire, on peut, comme on sait, toujours exprimer la valeur réelle de \(\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})\) sous forme réelle et finie. Si au contraire \(\varphi\) conserve sa généralité, on n'a pas que je sache, jusqu'à présent pu l'exprimer sous forme réelle et finie. On peut le faire à l'aide d'intégrales définies de la manière suivante.

Si l'on développe \(\varphi(x+y\sqrt{-1})\) et \(\varphi(x-y\sqrt{-1})\) d'après le théorème de \emph{Taylor}, on obtient
\[\begin{aligned} \varphi(x+y\sqrt{-1})&=\varphi x+\varphi'x.y\sqrt{-1}-\frac{\varphi''x}{1.2}y^2-\frac{\varphi'''x}{1.2.3}y^3\sqrt{-1}+\frac{\varphi''''x}{1.2.3.4}y^4+\ldots \\ \varphi(x-y\sqrt{-1})&=\varphi x-\varphi'x.y\sqrt{-1}-\frac{\varphi''x}{1.2}y^2+\frac{\varphi'''x}{1.2.3}y^3\sqrt{-1}+\frac{\varphi''''x}{1.2.3.4}y^4-\ldots \end{aligned}\] \NFolio{I}{19}donc
\[\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})=2\left(\varphi x-\frac{\varphi''x}{1.2}y^2+\frac{\varphi''''x}{1.2.3.4}y^4-\ldots\right).\]
Pour trouver la somme de cette série, considérons la série
\[\varphi(x+t)=\varphi x+t\varphi'x+\frac{t^2}{1.2}\varphi''x+\frac{t^3}{1.2.3}\varphi'''x+\ldots\]
En multipliant les deux membres de cette équation par \(e^{-v^2t^2}dt\), et prenant ensuite l'intégrale depuis \(t=-\infty\) jusqu'à \(t=+\infty\), on aura
\[\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt=\varphi x\int_{-\infty}^{+\infty}e^{-v^2t^2}dt+\varphi'x\int_{-\infty}^{+\infty}e^{-v^2t^2}tdt+\frac{1}{2}\varphi''x\int_{-\infty}^{+\infty}e^{-v^2t^2}t^2dt+\ldots\]
Or \(\int_{-\infty}^{+\infty}e^{-v^2t^2}t^{2n+1}dt=0\), donc
\[\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt=\varphi x\int_{-\infty}^{+\infty}e^{-v^2t^2}dt+\frac{\varphi''x}{1.2}\int_{-\infty}^{+\infty}e^{-v^2t^2}t^2dt+\frac{\varphi''''x}{1.2.3.4}\int_{-\infty}^{+\infty}e^{-v^2t^2}t^4dt+\ldots\]
Considérons l'intégrale
\[\int_{-\infty}^{+\infty}e^{-v^2t^2}t^{2n}dt.\]
Soit \(t=\frac{\alpha}{v}\), on a \(e^{-v^2t^2}=e^{-\alpha^2}\), \(t^{2n}=\frac{\alpha^{2n}}{v^{2n}}\), \(dt=\frac{d\alpha}{v}\), donc
\[\int_{-\infty}^{+\infty}e^{-v^2t^2}t^{2n}dt=\frac{1}{v^{2n+1}}\int_{-\infty}^{+\infty}e^{-\alpha^2}\alpha^{2n}d\alpha=\frac{\Gamma\left(\frac{2n+1}{2}\right)}{v^{2n+1}},\]
c'est-à-dire
\[\int_{-\infty}^{+\infty}e^{-v^2t^2}t^{2n}dt=\frac{1.3.5\ldots(2n-1)\sqrt{\pi}}{2^nv^{2n+1}}=\frac{\sqrt{\pi}}{v^{2n+1}}A_n.\]

Cette valeur étant substituée ci-dessus, on obtient
\[\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt=\frac{\sqrt{\pi}}{v}\left(\varphi x+\frac{A_1}{2}\frac{\varphi''x}{v^2}+\frac{A_2}{2.3.4}\frac{\varphi''''x}{v^4}+\ldots\right).\]
En multipliant par \(e^{-v^2y^2}vdv\), et prenant l'intégrale depuis \(v=-\infty\) jusqu'à \(v=+\infty\), on obtiendra
\[\frac{1}{\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-v^2y^2}vdv\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt=\varphi x\int_{-\infty}^{+\infty}e^{-v^2y^2}dv+\frac{A_1\varphi''x}{2}\int_{-\infty}^{+\infty}e^{-v^2y^2}\frac{dv}{v^2}+\ldots\] \NFolio{I}{20}Soit \(vy=\beta\), on a
\[\int_{-\infty}^{+\infty}e^{-v^2y^2}v^{-2n}dv=y^{2n-1}\int_{-\infty}^{+\infty}e^{-\beta^2}\beta^{-2n}d\beta.\]
Or \(\int_{-\infty}^{+\infty}e^{-\beta^2}\beta^{-2n}d\beta=\Gamma\left(\frac{1-2n}{2}\right)=\frac{(-1)^n2^n\sqrt{\pi}}{1.3.5\ldots(2n-1)}=\frac{(-1)^n\sqrt{\pi}}{A_n}\), donc
\[\int_{-\infty}^{+\infty}e^{-v^2y^2}v^{-2n}dv=\frac{(-1)^n\sqrt{\pi}y^{2n-1}}{A_n},\]
et par suite
\[A_n\int_{-\infty}^{+\infty}e^{-v^2y^2}v^{-2n}dv=(-1)^ny^{2n-1}\sqrt{\pi}.\]
En substituant cette valeur, et divisant par \(\frac{\sqrt{\pi}}{2y}\), on obtiendra
\[\frac{2y}{\pi}\int_{-\infty}^{+\infty}e^{-v^2y^2}vdv\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt=2\left(\varphi x-\frac{\varphi''x}{2}y^2+\frac{\varphi''''x}{2.3.4}y^4-\ldots\right).\]
Le second membre de cette équation est égal à
\[\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1}),\]
donc
\[\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})=\frac{2y}{\pi}\int_{-\infty}^{+\infty}e^{-v^2y^2}vdv\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt.\]

Posant \(x=0\), on a
\[\varphi(y\sqrt{-1})+\varphi(-y\sqrt{-1})=\frac{2y}{\pi}\int_{-\infty}^{+\infty}e^{-v^2y^2}vdv\int_{-\infty}^{+\infty}\varphi t.e^{-v^2t^2}dt.\]
Soit par exemple \(\varphi t=e^t\), on aura
\[\varphi(y\sqrt{-1})+\varphi(-y\sqrt{-1})=e^{y\sqrt{-1}}+e^{-y\sqrt{-1}}=2\cos y,\]
donc
\[\cos y=\frac{y}{\pi}\int_{-\infty}^{+\infty}e^{-v^2y^2}vdv\int_{-\infty}^{+\infty}e^{t-v^2t^2}dt;\]
or \(\int_{-\infty}^{+\infty}e^{t-v^2t^2}dt=\frac{\sqrt{\pi}}{v}e^{\frac{1}{4v^2}}\), donc
\[\cos y=\frac{y}{\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-v^2y^2+\frac{1}{4v^2}}dv.\]
Si l'on fait \(v=\frac{t}{y}\), on aura \NFolio{I}{21}\[\cos y=\frac{1}{\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-t^2+\frac{1}{4}\frac{y^2}{t^2}}dt.\]
En donnant d'autres valeurs à \(\varphi t\), on peut déduire la valeur d'autres intégrales définies, mais comme mon but était seulement de déterminer la valeur de \(\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})\) je ne m'en occuperai pas.

\Head{3.}
\Head{\emph{Nombres de Bernoulli exprimés par des intégrales définies, d'où l'on a ensuite déduit l'expression de l'intégrale finie \(\sum\varphi x\).}}
Si l'on développe la fonction \(1-\frac{u}{2}\cot\frac{u}{2}\) en série suivant les puissances entières de \(u\), en posant
\[1-\frac{u}{2}\cot\frac{u}{2}=A_1\frac{u^2}{2}+A_2\frac{u^4}{2.3.4}+\ldots+A_n\frac{u^{2n}}{2.3.4\ldots2n}+\ldots,\]
les coefficiens \(A_1\), \(A_2\), \(A_3\) etc. sont, comme on sait, les nombres de \emph{Bernoulli.}\Fn{Voyez \emph{Euleri} Institutiones calc. diff. p. 426.}

On a\Fn{Voyez \emph{Euleri} Institutiones calc. diff. p. 423.}
\[1-\frac{u}{2}\cot\frac{u}{2}=2u^2\left(\frac{1}{4\pi^2-u^2}+\frac{1}{4.4\pi^2-u^2}+\frac{1}{9.4\pi^2-u^2}+\ldots\right);\]
et en développant le second membre en série:
\[\begin{aligned} 1-\frac{u}{2}\cot\frac{u}{2}=&\frac{u^2}{2\pi^2}\left(1+\frac{1}{2^2}+\frac{1}{3^2}+\ldots\right) \\ +&\frac{u^4}{2^3\pi^4}\left(1+\frac{1}{2^4}+\frac{1}{3^4}+\ldots\right) \\ +&\frac{u^6}{2^5\pi^6}\left(1+\frac{1}{2^6}+\frac{1}{3^6}+\ldots\right) \\ &\Dots \\ +&\frac{u^{2n}}{2^{2n-1}\pi^{2n}}\left(1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots\right) \\ +&\Dots \end{aligned}\]
En comparant ce développement au précédent, on aura
\[\frac{A_n}{1.2.3\ldots2n}=\frac{1}{2^{2n-1}\pi^{2n}}\left(1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots\right).\]

\NFolio{I}{22}Considérons maintenant l'intégrale \(\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^t-1}\). On a
\[\frac{1}{e^t-1}=e^{-t}+e^{-2t}+e^{-3t}+\ldots,\]
donc
\[\int\frac{t^{2n-1}dt}{e^t-1}=\int e^{-t}t^{2n-1}dt+\int e^{-2t}t^{2n-1}dt+\ldots+\int e^{-kt}t^{2n-1}dt+\ldots\]
Or \(\int_0^{\frac{1}{0}}e^{-kt}t^{2n-1}dt=\frac{\Gamma(2n)}{k^{2n}}\)\Fn{Cette expression se déduit de l'équation fondamentale \(\Gamma a=\int_0^1dx\left(\log\frac{1}{x}\right)^{a-1}\), en y faisant \(a=2n\) et \(x=e^{-kt}\). \emph{Legendre}, Exercices de calc. int. t. I, \Go{fr-f-I-277}{p. 277}.}, donc
\[\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^t-1}=\Gamma(2n)\left(1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots\right);\]
mais d'après ce qui précède, on a
\[1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots=\frac{2^{2n-1}\pi^{2n}}{1.2.3\ldots2n}A_n=\frac{2^{2n-1}\pi^{2n}}{\Gamma(2n+1)}A_n,\]
donc
\[\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^t-1}=\frac{\Gamma(2n)}{\Gamma(2n+1)}2^{2n-1}\pi^{2n}A_n=\frac{2^{2n-1}\pi^{2n}}{2n}A_n,\]
et par conséquent
\[A_n=\frac{2n}{2^{2n-1}\pi^{2n}}\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^t-1}.\]
En mettant \(t\pi\) au lieu de \(t\), on obtiendra enfin
\[A_n=\frac{2n}{2^{2n-1}}\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^{\pi t}-1}.\]
Ainsi les nombres de \emph{Bernoulli} peuvent être exprimés d'une manière très simple, par des intégrales définies.

D'un autre côté on voit aussi, lorsque \(n\) est un nombre entier, que l'expression \(\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^{\pi t}-1}\) est toujours rationnelle et égale à \(\frac{2^{2n-1}}{2n}A_n\), ce qui est assez remarquable. Ainsi on aura par exemple en faisant \(n=1\), \(2\), \(3\) etc.
\[\begin{aligned} \int_0^{\frac{1}{0}}\frac{tdt}{e^{\pi t}-1}&=\frac{1}{6}, \\ \int_0^{\frac{1}{0}}\frac{t^3dt}{e^{\pi t}-1}&=\frac{1}{30}.\frac{2^3}{4}=\frac{1}{15}, \end{aligned}\] \NFolio{I}{23}\[\int_0^{\frac{1}{0}}\frac{t^5dt}{e^{\pi t}-1}=\frac{1}{42}.\frac{2^5}{6}=\frac{8}{63} \quad\text{etc.}\]

Maintenant à l'aide de ce qui précède, on pourra très facilement exprimer la fonction \(\sum\varphi x\) par une intégrale définie. On a
\[\sum\varphi x=\int\varphi x.dx-\frac{1}{2}\varphi x+A_1\frac{\varphi'x}{1.2}-A_2\frac{\varphi'''x}{1.2.3.4}+\ldots\]
En substituant les valeurs de \(A_1\), \(A_2\), \(A_3\) etc., on aura
\[\sum\varphi x=\int\varphi x.dx-\frac{1}{2}\varphi x+\frac{\varphi'x}{1.2}\int_0^{\frac{1}{0}}\frac{tdt}{e^{\pi t}-1}-\frac{\varphi'''x}{1.2.3.2^3}\int_0^{\frac{1}{0}}\frac{t^3dt}{e^{\pi t}-1}+\ldots\]
c'est-à-dire
\[\sum\varphi x=\int\varphi x.dx-\frac{1}{2}\varphi x+\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-1}\left(\varphi'x\frac{t}{2}-\frac{\varphi'''x}{1.2.3}\frac{t^3}{2^3}+\ldots\right).\]
Or
\[\begin{aligned} \varphi\left(x+\frac{t}{2}\sqrt{-1}\right)=&\varphi x-\frac{\varphi''x}{1.2}\frac{t^2}{2^2}+\frac{\varphi''''x}{1.2.3.4}\frac{t^4}{2^4}-\ldots \\ &+\sqrt{-1}\left(\varphi'x\frac{t}{2}-\frac{\varphi'''x}{1.2.3}\frac{t^3}{2^3}+\ldots\right), \\ \varphi\left(x-\frac{t}{2}\sqrt{-1}\right)=&\varphi x-\frac{\varphi''x}{1.2}\frac{t^2}{2^2}+\frac{\varphi''''x}{1.2.3.4}\frac{t^4}{2^4}-\ldots \\ &-\sqrt{-1}\left(\varphi'x\frac{t}{2}-\frac{\varphi'''x}{1.2.3}\frac{t^3}{2^3}+\ldots\right). \end{aligned}\]
On tire de là
\[\varphi'x.\frac{t}{2}-\frac{\varphi'''x}{1.2.3}\frac{t^3}{2^3}+\ldots=\frac{1}{2\sqrt{-1}}\left[\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)-\varphi\left(x-\frac{t}{2}\sqrt{-1}\right)\right].\]
Cette valeur étant substituée dans l'expression de \(\sum\varphi x\), on obtient
\[\sum\varphi x=\int\varphi x.dx-\frac{1}{2}\varphi x+\int_0^{\frac{1}{0}}\frac{\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)-\varphi\left(x-\frac{t}{2}\sqrt{-1}\right)}{2\sqrt{-1}}\frac{dt}{e^{\pi t}-1}.\]
Cette expression de l'intégrale finie d'une fonction quelconque me paraît très remarquable, et je ne crois pas qu'elle ait été trouvée auparavant.

De l'équation précédente on tire
\[\int_0^{\frac{1}{0}}\frac{\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)-\varphi\left(x-\frac{t}{2}\sqrt{-1}\right)}{2\sqrt{-1}}\frac{dt}{e^{\pi t}-1}=\sum\varphi x-\int\varphi x.dx+\frac{1}{2}\varphi x.\] \NFolio{I}{24}On a ainsi l'expression d'une intégrale définie très générale. Je vais en faire voir l'application à quelques cas particuliers.

1. Soit \(\varphi x=e^x\). Dans ce cas on a
\[\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)=e^xe^{\frac{t}{2}\sqrt{-1}}=e^x\left(\cos\frac{t}{2}+\sqrt{-1}\sin\frac{t}{2}\right),\]
donc
\[\frac{\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)-\varphi\left(x-\frac{t}{2}\sqrt{-1}\right)}{2\sqrt{-1}}=e^x\sin\frac{t}{2},\]
et par conséquent
\[\int_0^{\frac{1}{0}}\frac{\sin\frac{t}{2}dt}{e^{\pi t}-1}=e^{-x}\sum e^x-e^{-x}\int e^xdx+\frac{1}{2};\]
mais \(\sum e^x=\frac{e^x}{e-1}\), et \(\int e^xdx=e^x\), donc
\[\int_0^{\frac{1}{0}}\frac{\sin\frac{t}{2}dt}{e^{\pi t}-1}=\frac{1}{e-1}-\frac{1}{2}.\]
Si l'on fait \(\varphi x=e^{mx}\), on obtiendra de la même manière
\[\int_0^{\frac{1}{0}}\frac{\sin\frac{mt}{2}dt}{e^{\pi t}-1}=\frac{1}{e^m-1}-\frac{1}{m}+\frac{1}{2}.\]
Si l'on met \(2t\) à la place de \(t\), on aura
\[\int_0^{\frac{1}{0}}\frac{\sin mt.dt}{e^{2\pi t}-1}=\frac{1}{4}\frac{e^m+1}{e^m-1}-\frac{1}{2m},\]
formule trouvée d'une autre manière par M. \emph{Legendre}. (Exerc. de calc. int. t. II, \Go{fr-f-II-189}{p. 189}.)

2. Soit \(\varphi x=\frac{1}{x}\), on trouvera
\[\frac{\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)-\varphi\left(x-\frac{t}{2}\sqrt{-1}\right)}{2\sqrt{-1}}=-\frac{t}{2(x^2+\frac{1}{4}t^2)},\]
et
\[\int\varphi x.dx=\int\frac{dx}{x}=\log x+C,\] \NFolio{I}{25}donc
\[\int_0^{\frac{1}{0}}\frac{tdt}{(x^2+\frac{1}{4}t^2)(e^{\pi t}-1)}=2\log x-\frac{1}{x}-2\sum\frac{1}{x}+C.\]
On détermine \(C\) en posant \(x=1\), ce qui donne
\[C=3+\int_0^{\frac{1}{0}}\frac{tdt}{(1+\frac{1}{4}t^2)(e^{\pi t}-1)}.\]

3. Soit \(\varphi x=\sin ax\), on aura
\[\begin{gathered} \sin\left(ax+\frac{at}{2}\sqrt{-1}\right)-\sin\left(ax-\frac{at}{2}\sqrt{-1}\right)=2\cos ax.\sin\frac{at}{2}\sqrt{-1}=\cos ax\frac{e^{-\frac{at}{2}}-e^{\frac{at}{2}}}{\sqrt{-1}}, \\ \sum\sin ax=-\frac{\cos(ax-\frac{1}{2}a)}{2\sin\frac{1}{2}a}, \quad \int\sin ax.dx=-\frac{1}{a}\cos ax, \end{gathered}\]
donc
\[\frac{\cos ax}{2}\int_0^{\frac{1}{0}}\frac{e^{\frac{at}{2}}-e^{-\frac{at}{2}}}{e^{\pi t}-1}dt=-\frac{\cos(ax-\frac{1}{2}a)}{2\sin\frac{1}{2}a}+\frac{1}{a}\cos ax+\frac{1}{2}\sin ax,\]
et en écrivant \(2a\) au lieu de \(a\), et réduisant
\[\int_0^{\frac{1}{0}}\frac{e^{at}-e^{-at}}{e^{\pi t}-1}dt=\frac{1}{a}-\operatorname{cotg}a.\]
En supposant d'autres formes pour la fonction \(\varphi x\) on pourra de la même manière trouver la valeur d'autres intégrales définies.

\Head{4.}
\Head{\emph{Sommation de la série infinie \(S=\varphi(x+1)-\varphi(x+2)+\varphi(x+3)-\varphi(x+4)+\ldots\) à l'aide d'intégrales définies.}}
On voit aisément que \(S\) pourra être exprimé comme il suit,
\[S=\frac{1}{2}\varphi x+A_1\varphi'x+A_2\varphi''x+A_3\varphi'''x+\ldots\]
Si l'on suppose \(\varphi x=e^{ax}\) on obtient
\[S=\frac{1}{2}e^{ax}+e^{ax}(A_1a+A_2a^2+A_3a^3+\ldots).\]
Mais on a aussi
\[S=e^{ax+a}-e^{ax+2a}+e^{ax+3a}-\ldots=\frac{e^{ax}e^a}{1+e^a},\] \NFolio{I}{26}donc
\[\frac{e^a}{1+e^a}-\frac{1}{2}=A_1a+A_2a^2+A_3a^3+\ldots\]
En faisant \(a=c\sqrt{-1}\), on trouve
\[\frac{e^{c\sqrt{-1}}}{1+e^{c\sqrt{-1}}}-\frac{1}{2}=\sqrt{-1}(A_1c-A_3c^3+A_5c^5-\ldots)+P,\]
où \(P\) désigne la somme de tous les termes réels. Mais
\[\frac{e^{c\sqrt{-1}}}{1+e^{c\sqrt{-1}}}-\frac{1}{2}=\frac{1}{2}\frac{e^{\frac{c}{2}\sqrt{-1}}-e^{-\frac{c}{2}\sqrt{-1}}}{e^{\frac{c}{2}\sqrt{-1}}+e^{-\frac{c}{2}\sqrt{-1}}}=\frac{1}{2}\sqrt{-1}\operatorname{tang}\frac{1}{2}c,\]
donc
\[\frac{1}{2}\operatorname{tang}\frac{1}{2}c=A_1c-A_3c^3+A_5c^5-\ldots\]
Or on a (\emph{Legendre} Exerc. de calc. int. t. II, \Go{fr-f-II-186}{p. 186})
\[\frac{1}{2}\operatorname{tang}\frac{1}{2}c=\int_0^{\frac{1}{0}}\frac{e^{ct}-e^{-ct}}{e^{\pi t}-e^{-\pi t}}dt,\]
donc, puisque
\[e^{ct}-e^{-ct}=2\left\{ct+\frac{c^3}{2.3}t^3+\frac{c^5}{2.3.4.5}t^5+\ldots\right\},\]
on obtient
\[\begin{gathered} \frac{1}{2}\operatorname{tang}\frac{1}{2}c=A_1c-A_3c^3+A_5c^5-\ldots \\ =2c\int_0^{\frac{1}{0}}\frac{tdt}{e^{\pi t}-e^{-\pi t}}+2\frac{c^3}{2.3}\int_0^{\frac{1}{0}}\frac{t^3dt}{e^{\pi t}-e^{-\pi t}}+2\frac{c^5}{2.3.4.5}\int_0^{\frac{1}{0}}\frac{t^5dt}{e^{\pi t}-e^{-\pi t}}+\ldots \end{gathered}\]
On en conclut,
\[\begin{gathered} A_1=2\int_0^{\frac{1}{0}}\frac{tdt}{e^{\pi t}-e^{-\pi t}}, \\ A_3=-\frac{2}{2.3}\int_0^{\frac{1}{0}}\frac{t^3dt}{e^{\pi t}-e^{-\pi t}}, \\ A_5=\frac{2}{2.3.4.5}\int_0^{\frac{1}{0}}\frac{t^5dt}{e^{\pi t}-e^{-\pi t}}, \\ \text{etc.} \end{gathered}\]

En substituant ces valeurs dans l'expression pour \(S\), on trouve
\[S=\frac{1}{2}\varphi x+2\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-e^{-\pi t}}\left\{t\varphi'x-\frac{t^3}{2.3}\varphi'''x+\frac{t^5}{2.3.4.5}\varphi^{(V)}x-\ldots\right\};\]
mais on a \NFolio{I}{27}\[t\varphi'x-\frac{t^3}{2.3}\varphi'''x+\frac{t^5}{2.3.4.5}\varphi^{(V)}x-\ldots=\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}},\]
donc
\[\begin{aligned} &\varphi(x+1)-\varphi(x+2)+\varphi(x+3)-\varphi(x+4)+\ldots \\ &=\frac{1}{2}\varphi x+2\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-e^{-\pi t}}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}. \end{aligned}\]

Si l'on pose \(x=0\), on obtient
\[\begin{aligned} &\varphi(1)-\varphi(2)+\varphi(3)-\varphi(4)+\ldots\text{in inf.} \\ &=\frac{1}{2}\varphi(0)+2\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-e^{-\pi t}}\frac{\varphi(t\sqrt{-1})-\varphi(-t\sqrt{-1})}{2\sqrt{-1}}. \end{aligned}\]
Supposons par exemple \(\varphi x=\frac{1}{x+1}\), on a
\[\frac{\varphi(t\sqrt{-1})-\varphi(-t\sqrt{-1})}{2\sqrt{-1}}=-\frac{t}{1+t^2},\]
donc
\[\frac{1}{2}-\frac{1}{3}+\frac{1}{4}-\frac{1}{5}+\ldots=\frac{1}{2}-2\int_0^{\frac{1}{0}}\frac{tdt}{(1+t^2)(e^{\pi t}-e^{-\pi t})};\]
or on a
\[\frac{1}{2}-\frac{1}{3}+\frac{1}{4}-\frac{1}{5}+\ldots=1-\log2,\]
par conséquent
\[\int_0^{\frac{1}{0}}\frac{tdt}{(1+t^2)(e^{\pi t}-e^{-\pi t})}=\frac{1}{2}\log2-\frac{1}{4}.\]

\PaperStart{I-3}{2}{I, III. L'équation générale du cinquième degré (1824)}{1}
\NFolio{I}{28}\PaperNo{III.}
\PaperTitle{MÉMOIRE SUR LES ÉQUATIONS ALGÉBRIQUES, OU L'ON DÉMONTRE L'IMPOSSIBILITÉ DE LA RÉSOLUTION DE L'ÉQUATION GÉNÉRALE DU CINQUIÈME DEGRÉ.}
\ShortRule
\Center{Brochure imprimée chez Grøndahl, Christiania 1824.}
\ShortRule
Les géomètres se sont beaucoup occupés de la résolution générale des équations algébriques, et plusieurs d'entre eux ont cherché à en prouver l'impossibilité; mais si je ne me trompe pas, on n'y a pas réussi jusqu'à présent. J'ose donc espérer que les géomètres recevront avec bienveillance ce mémoire qui a pour but de remplir cette lacune dans la théorie des équations algébriques.

Soit
\[y^5-ay^4+by^3-cy^2+dy-e=0\]
l'équation générale du cinquième degré, et supposons qu'elle soit résoluble algébriquement, c'est-à-dire qu'on puisse exprimer \(y\) par une fonction des quantités \(a\), \(b\), \(c\), \(d\) et \(e\), formée par des radicaux. Il est clair qu'on peut dans ce cas mettre \(y\) sous la forme:
\[y=p+p_1R^{\frac{1}{m}}+p_2R^{\frac{2}{m}}+\ldots+p_{m-1}R^{\frac{m-1}{m}},\]
\(m\) étant un nombre premier et \(R\), \(p\), \(p_1\), \(p_2\) etc. des fonctions de la même forme que \(y\), et ainsi de suite jusqu'à ce qu'on parvienne à des fonctions rationnelles des quantités \(a\), \(b\), \(c\), \(d\) et \(e\). On peut aussi supposer qu'il soit impossible d'exprimer \(R^{\frac{1}{m}}\) par une fonction rationnelle des quantités \(a\), \(b\) etc. \(p\), \(p_1\), \(p_2\) etc., et en mettant \(\frac{R}{p_1^m}\) au lieu de \(R\) il est clair qu'on peut faire \(p_1=1\). On aura donc, \NFolio{I}{29}\[y=p+R^{\frac{1}{m}}+p_2R^{\frac{2}{m}}+\ldots+p_{m-1}R^{\frac{m-1}{m}}.\]

En substituant cette valeur de \(y\) dans l'équation proposée, on obtiendra en réduisant un résultat de cette forme,
\[P=q+q_1R^{\frac{1}{m}}+q_2R^{\frac{2}{m}}+\ldots+q_{m-1}R^{\frac{m-1}{m}}=0,\]
\(q\), \(q_1\), \(q_2\) etc. étant des fonctions rationnelles et entières des quantités \(a\), \(b\), \(c\), \(d\), \(e\), \(p\), \(p_2\) etc. et \(R\). Pour que cette équation puisse avoir lieu il faut que \(q=0\), \(q_1=0\), \(q_2=0\) etc. \(q_{m-1}=0\). En effet, en désignant \(R^{\frac{1}{m}}\) par \(z\), on aura les deux équations
\[z^m-R=0\quad\text{et}\quad q+q_1z+\ldots+q_{m-1}z^{m-1}=0.\]
Si maintenant les quantités \(q\), \(q_1\) etc. ne sont pas égales à zéro, ces équations ont nécessairement une ou plusieurs racines communes. Soit \(k\) le nombre de ces racines, on sait qu'on peut trouver une équation du degré \(k\) qui a pour racines les \(k\) racines mentionnées, et dans laquelle tous les coefficiens sont des fonctions rationnelles de \(R\), \(q\), \(q_1\) et\Sic{M0008} \(q_{m-1}\). Soit
\[r+r_1z+r_2z^2+\ldots+r_kz^k=0\]
cette équation. Elle a ces racines communes avec l'équation \(z^m-R=0\); or toutes les racines de cette équation sont de la forme \(\alpha_\mu z\), \(\alpha_\mu\) désignant une des racines de l'équation \(\alpha_\mu^m-1=0\). On aura donc en substituant les équations suivantes,
\[\begin{gathered} r+r_1z+r_2z^2+\ldots+r_kz^k=0,\\ r+\alpha r_1z+\alpha^2r_2z^2+\ldots+\alpha^kr_kz^k=0,\\ \Dots\\ r+\alpha_{k-2}r_1z+\alpha_{k-2}^2r_2z^2+\ldots+\alpha_{k-2}^kr_kz^k=0. \end{gathered}\]
De ces \(k\) équations, on peut toujours tirer la valeur de \(z\) exprimée par une fonction rationnelle des quantités \(r\), \(r_1\), \(r_2\) etc. \(r_k\), et comme ces quantités sont elles-mêmes des fonctions rationnelles de \(a\), \(b\), \(c\), \(d\), \(e\), \(R\ldots p\), \(p_2\) etc., il s'en suit que \(z\) est aussi une fonction rationnelle de ces dernières quantités; mais cela est contre l'hypothèse. Il faut donc que
\[q=0,\quad q_1=0\quad\text{etc.}\quad q_{m-1}=0.\]

Si maintenant ces équations ont lieu, il est clair que l'équation proposée est satisfaite par toutes les valeurs qu'on obtiendra pour \(y\), en donnant à \(R^{\frac{1}{m}}\) toutes les valeurs
\[R^{\frac{1}{m}},\quad\alpha R^{\frac{1}{m}},\quad\alpha^2R^{\frac{1}{m}},\quad\alpha^3R^{\frac{1}{m}},\quad\text{etc.}\quad\alpha^{m-1}R^{\frac{1}{m}};\] \NFolio{I}{30}\(\alpha\) étant une racine de l'équation
\[\alpha^{m-1}+\alpha^{m-2}+\ldots+\alpha+1=0.\]
On voit aussi que toutes ces valeurs de \(y\) sont différentes; car dans le cas contraire on aurait une équation de la même forme que l'équation \(P=0\), et une telle équation conduit comme on vient de le voir à un résultat qui ne peut avoir lieu. Le nombre \(m\) ne peut donc dépasser 5. En désignant donc par \(y_1\), \(y_2\), \(y_3\), \(y_4\) et \(y_5\) les racines de l'équation proposée, on aura
\[\begin{gathered} y_1=p+R^{\frac{1}{m}}+p_2R^{\frac{2}{m}}+\ldots+p_{m-1}R^{\frac{m-1}{m}},\\ y_2=p+\alpha R^{\frac{1}{m}}+\alpha^2p_2R^{\frac{2}{m}}+\ldots+\alpha^{m-1}p_{m-1}R^{\frac{m-1}{m}},\\ \Dots\\ y_m=p+\alpha^{m-1}R^{\frac{1}{m}}+\alpha^{m-2}p_2R^{\frac{2}{m}}+\ldots+\alpha p_{m-1}R^{\frac{m-1}{m}}. \end{gathered}\]
De ces équations on tirera sans peine
\[\begin{aligned} p&=\frac{1}{m}(y_1+y_2+\ldots+y_m),\\ R^{\frac{1}{m}}&=\frac{1}{m}(y_1+\alpha^{m-1}y_2+\ldots+\alpha y_m),\\ p_2R^{\frac{2}{m}}&=\frac{1}{m}(y_1+\alpha^{m-2}y_2+\ldots+\alpha^2y_m),\\ &\Dots\\ p_{m-1}R^{\frac{m-1}{m}}&=\frac{1}{m}(y_1+\alpha y_2+\ldots+\alpha^{m-1}y_m). \end{aligned}\]
On voit par là que \(p\), \(p_2\) etc. \(p_{m-1}\), \(R\) et \(R^{\frac{1}{m}}\) sont des fonctions rationnelles des racines de l'équation proposée.

Considérons maintenant l'une quelconque de ces quantités, par exemple \(R\). Soit
\[R=S+v^{\frac{1}{n}}+S_2v^{\frac{2}{n}}+\ldots+S_{n-1}v^{\frac{n-1}{n}}.\]
En traitant cette quantité de la même manière que \(y\), on obtiendra un résultat pareil savoir que les quantités \(v^{\frac{1}{n}}\), \(v\), \(S\), \(S_2\) etc. sont des fonctions rationnelles des différentes valeurs de la fonction \(R\); et comme celles-ci sont des fonctions rationnelles de \(y_1\), \(y_2\) etc., les fonctions \(v^{\frac{1}{n}}\), \(v\), \(S\), \(S_2\) etc. le sont de même. En poursuivant ce raisonnement on conclura que toutes \NFolio{I}{31}les fonctions irrationnelles contenues dans l'expression de \(y\) sont des fonctions rationnelles des racines de l'équation proposée.

Cela posé, il n'est pas difficile d'achever la démonstration. Considérons d'abord les fonctions irrationnelles de la forme \(R^{\frac{1}{m}}\), \(R\) étant une fonction rationnelle de \(a\), \(b\), \(c\), \(d\) et \(e\). Soit \(R^{\frac{1}{m}}=r\), \(r\) est une fonction rationnelle \Sic{M0010}\(y_1\), \(y_2\), \(y_3\), \(y_4\) et \(y_5\), et \(R\) une fonction symétrique de ces quantités. Maintenant comme il s'agit de la résolution de l'équation générale du cinquième degré, il est clair qu'on peut considérer \(y_1\), \(y_2\), \(y_3\), \(y_4\) et \(y_5\) comme des variables indépendantes; l'équation \(R^{\frac{1}{m}}=r\) doit donc avoir lieu dans cette supposition. Par conséquent on peut échanger les quantités \(y_1\), \(y_2\), \(y_3\), \(y_4\) et \(y_5\) entre elles dans l'équation \(R^{\frac{1}{m}}=r\); or par ce changement \(R^{\frac{1}{m}}\) obtient nécessairement \(m\) valeurs différentes en remarquant que \(R\) est une fonction symétrique. La fonction \(r\) doit donc avoir la propriété qu'elle obtient \(m\) valeurs différentes en permutant de toutes les manières possibles les cinq variables qu'elle contient. Or pour cela il faut que \(m=5\) ou \(m=2\) en remarquant que \(m\) est un nombre premier. (Voyez un mémoire de M. \emph{Cauchy} inséré dans le Journal de l'école polytechnique, XVII\textsuperscript{e} Cahier). Soit d'abord \(m=5\). La fonction \(r\) a donc cinq valeurs différentes, et peut par conséquent être mise sous la forme
\[R^{\frac{1}{5}}=r=p+p_1y_1+p_2y_1^2+p_3y_1^3+p_4y_1^4,\]
\(p\), \(p_1\), \(p_2\ldots\) étant des fonctions symétriques de \(y_1\), \(y_2\) etc. Cette équation donne en changeant \(y_1\) en \(y_2\)
\[p+p_1y_1+p_2y_1^2+p_3y_1^3+p_4y_1^4=\alpha p+\alpha p_1y_2+\alpha p_2y_2^2+\alpha p_3y_2^3+\alpha p_4y_2^4\]
où
\[\alpha^4+\alpha^3+\alpha^2+\alpha+1=0;\]
mais cette équation ne peut avoir lieu; le nombre \(m\) doit par conséquent être égal à deux. Soit donc
\[R^{\frac{1}{2}}=r,\]
\(r\) doit avoir deux valeurs différentes et de signe contraire; on aura donc (voyez le mémoire de M. \emph{Cauchy})
\[R^{\frac{1}{2}}=r=v(y_1-y_2)(y_1-y_3)\ldots(y_2-y_3)\ldots(y_4-y_5)=vS^{\frac{1}{2}},\]
\(v\) étant une fonction symétrique.

\NFolio{I}{32}Considérons maintenant les fonctions irrationnelles de la forme
\[\left(p+p_1R^{\frac{1}{\nu}}+p_2R_1^{\frac{1}{\mu}}+\ldots\right)^{\frac{1}{m}},\]
\(p\), \(p_1\), \(p_2\) etc., \(R\), \(R_1\) etc. étant des fonctions rationnelles de \(a\), \(b\), \(c\), \(d\) et \(e\) et par conséquent des fonctions symétriques de \(y_1\), \(y_2\), \(y_3\), \(y_4\) et \(y_5\). Comme on l'a vu, on doit avoir \(\nu=\mu=\) etc. \(=2\), \(R=v^2S\), \(R_1=v_1^2S\) etc. La fonction précédente peut donc être mise sous la forme
\[\left(p+p_1S^{\frac{1}{2}}\right)^{\frac{1}{m}}.\]

Soit
\[\begin{aligned} r&=\left(p+p_1S^{\frac{1}{2}}\right)^{\frac{1}{m}},\\ r_1&=\left(p-p_1S^{\frac{1}{2}}\right)^{\frac{1}{m}}, \end{aligned}\]
on aura en multipliant,
\[rr_1=\left(p^2-p_1^2S\right)^{\frac{1}{m}}.\]
Si maintenant \(rr_1\) n'est pas une fonction symétrique, le nombre \(m\) doit être égal à deux; mais dans ce cas \(r\) aura quatre valeurs différentes, ce qui est impossible; il faut donc que \(rr_1\) soit une fonction symétrique. Soit \(v\) cette fonction, on aura
\[r+r_1=\left(p+p_1S^{\frac{1}{2}}\right)^{\frac{1}{m}}+v\left(p+p_1S^{\frac{1}{2}}\right)^{-\frac{1}{m}}=z.\]
Cette fonction a \(m\) valeurs différentes, il faut donc que \(m=5\), en remarquant que \(m\) est un nombre premier. On aura par conséquent
\[z=q+q_1y+q_2y^2+q_3y^3+q_4y^4=\left(p+p_1S^{\frac{1}{2}}\right)^{\frac{1}{5}}+v\left(p+p_1S^{\frac{1}{2}}\right)^{-\frac{1}{5}},\]
\(q\), \(q_1\), \(q_2\) etc. étant des fonctions symétriques de \(y_1\), \(y_2\), \(y_3\) etc. et par conséquent des fonctions rationnelles de \(a\), \(b\), \(c\), \(d\) et \(e\). En combinant cette équation avec l'équation proposée, on en tirera la valeur de \(y\) exprimée par une fonction rationnelle de \(z\), \(a\), \(b\), \(c\), \(d\) et \(e\). Or une telle fonction est toujours réductible à la forme
\[y=P+R^{\frac{1}{5}}+P_2R^{\frac{2}{5}}+P_3R^{\frac{3}{5}}+P_4R^{\frac{4}{5}},\]
où \(P\), \(R\), \(P_2\), \(P_3\) et \(P_4\) sont des fonctions de la forme \(p+p_1S^{\frac{1}{2}}\), \(p\), \(p_1\), et \(S\) étant des fonctions rationnelles de \(a\), \(b\), \(c\), \(d\) et \(e\). De cette valeur de \(y\) on tire \NFolio{I}{33}\[R^{\frac{1}{5}}=\frac{1}{5}(y_1+\alpha^4y_2+\alpha^3y_3+\alpha^2y_4+\alpha y_5)=\left(p+p_1S^{\frac{1}{2}}\right)^{\frac{1}{5}}\]
où
\[\alpha^4+\alpha^3+\alpha^2+\alpha+1=0.\]
Or le premier membre a 120 valeurs différentes et le second membre seulement 10; par conséquent \(y\) ne peut avoir la forme que nous venons de trouver; mais nous avons démontré que \(y\) doit nécessairement avoir cette forme, si l'équation proposée est résoluble; nous concluons donc

\emph{qu'il est impossible de résoudre par des radicaux l'équation générale du cinquième degré.}

Il suit immédiatement de ce théorème qu'il est de même impossible de résoudre par des radicaux les équations générales des degrés supérieurs au cinquième.

\PaperStart{I-4}{2}{I, IV. L'intégrale finie ∑ⁿφx}{1}
\NFolio{I}{34}\PaperNo{IV.}
\PaperTitle{L'INTÉGRALE FINIE \(\sum^n\varphi x\) EXPRIMÉE PAR UNE INTÉGRALE DÉFINIE SIMPLE.}
\ShortRule
\Center{Magazin for Naturvidenskaberne, Aargang III, Bind 2, Christiania 1825.}
\ShortRule
On peut comme on sait, au moyen du théorème de \emph{Parseval} exprimer l'intégrale finie \(\sum^n\varphi x\) par une intégrale définie double, mais si je ne me trompe, on n'a pas exprimé la même intégrale par une intégrale définie simple. C'est ce qui est l'objet de ce mémoire.

En désignant par \(\varphi x\) une fonction quelconque de \(x\), il est aisé de voir qu'on peut toujours supposer
\[\varphi x=\int e^{vx}fv.dv,\tag{1}\]
l'intégrale étant prise entre deux limites quelconques de \(v\), indépendantes de \(x\). La fonction \(fv\) désigne une fonction de \(v\), dont la forme dépend de celle de \(\varphi x\). En supposant \(\Delta x=1\), on aura en prenant l'intégrale finie des deux membres de l'équation (1)
\[\sum\varphi x=\int e^{vx}\frac{fv}{e^v-1}dv,\tag{2}\]
où il faut ajouter une constante arbitraire. En prenant une seconde fois l'intégrale finie, on obtiendra
\[\sum^2\varphi x=\int e^{vx}\frac{fv}{(e^v-1)^2}dv.\]
En général on trouvera
\[\sum^n\varphi x=\int e^{vx}\frac{fv}{(e^v-1)^n}dv.\tag{3}\] \NFolio{I}{35}Pour compléter cette intégrale il faut ajouter au second membre une fonction de la forme
\[C+C_1x+C_2x^2+\ldots+C_{n-1}x^{n-1},\]
\(C\), \(C_1\), \(C_2\) etc. étant des constantes arbitraires.

Il s'agit maintenant de trouver la valeur de l'intégrale définie \(\int e^{vx}\frac{fv}{(e^v-1)^n}dv\). Pour cela je me sers d'un théorème dû à M. \emph{Legendre} (Exerc. de calc. int. t. II, \Go{fr-f-II-189}{p. 189}), savoir que
\[\frac{1}{4}\frac{e^v+1}{e^v-1}-\frac{1}{2v}=\int_0^{\frac{1}{0}}\frac{dt.\sin vt}{e^{2\pi t}-1}.\]
On tire de cette équation
\[\frac{1}{e^v-1}=\frac{1}{v}-\frac{1}{2}+2\int_0^{\frac{1}{0}}\frac{dt.\sin vt}{e^{2\pi t}-1}.\tag{4}\]
En substituant cette valeur de \(\frac{1}{e^v-1}\) dans l'équation (2), on aura
\[\sum\varphi x=\int e^{vx}\frac{fv}{v}dv-\frac{1}{2}\int e^{vx}fv.dv+2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\int e^{vx}fv.\sin vt.dv.\]
L'intégrale \(\int e^{vx}fv.\sin vt.dv\) se trouve de la manière suivante. En remplaçant dans l'équation (1) \(x\) successivement par \(x+t\sqrt{-1}\) et \(x-t\sqrt{-1}\), on obtiendra
\[\begin{aligned} \varphi(x+t\sqrt{-1})&=\int e^{vx}e^{vt\sqrt{-1}}fv.dv,\\ \varphi(x-t\sqrt{-1})&=\int e^{vx}e^{-vt\sqrt{-1}}fv.dv, \end{aligned}\]
d'où l'on tire, en retranchant et divisant par \(2\sqrt{-1}\),
\[\int e^{vx}\sin vt.fv.dv=\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}.\]
Ainsi l'expression de \(\sum\varphi x\) devient
\[\sum\varphi x=\int\varphi x.dx-\frac{1}{2}\varphi x+2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}.\]

Maintenant pour trouver la valeur de l'intégrale générale
\[\sum^n\varphi x=\int e^{vx}fv\frac{dv}{(e^v-1)^n},\]
posons
\[\frac{1}{(e^v-1)^n}=(-1)^{n-1}\left(A_{0,n}p+A_{1,n}\frac{dp}{dv}+A_{2,n}\frac{d^2p}{dv^2}+\ldots+A_{n-1,n}\frac{d^{n-1}p}{dv^{n-1}}\right)\] \NFolio{I}{36}où \(p\) est égal à \(\frac{1}{e^v-1}\), \(A_{0,n}\), \(A_{1,n}\ldots\) étant des coefficiens numériques qui doivent être déterminés. Si l'on différentie l'équation précédente, on a
\[\frac{ne^v}{(e^v-1)^{n+1}}=(-1)^n\left(A_{0,n}\frac{dp}{dv}+A_{1,n}\frac{d^2p}{dv^2}+\ldots+A_{n-1,n}\frac{d^np}{dv^n}\right).\]
Or
\[\frac{ne^v}{(e^v-1)^{n+1}}=\frac{n}{(e^v-1)^n}+\frac{n}{(e^v-1)^{n+1}},\]
donc
\[\begin{aligned} \frac{ne^v}{(e^v-1)^{n+1}}&=n(-1)^{n-1}\left(A_{0,n}p+A_{1,n}\frac{dp}{dv}+\ldots+A_{n-1,n}\frac{d^{n-1}p}{dv^{n-1}}\right)\\ &+n(-1)^n\left(A_{0,n+1}p+A_{1,n+1}\frac{dp}{dv}+\ldots+A_{n,n+1}\frac{d^np}{dv^n}\right). \end{aligned}\]
En comparant ces deux expressions de \(\frac{ne^v}{(e^v-1)^{n+1}}\), on en déduit les équations suivantes:
\[\begin{array}{lll} A_{0,n+1}-A_{0,n}=0&\text{ɔ:}&\Delta A_{0,n}=0,\\ A_{1,n+1}-A_{1,n}=\frac{1}{n}A_{0,n}&\text{ɔ:}&\Delta A_{1,n}=\frac{1}{n}A_{0,n},\\ A_{2,n+1}-A_{2,n}=\frac{1}{n}A_{1,n}&\text{ɔ:}&\Delta A_{2,n}=\frac{1}{n}A_{1,n},\\ \Dots&&\Dots\\ A_{n-1,n+1}-A_{n-1,n}=\frac{1}{n}A_{n-2,n}&\text{ɔ:}&\Delta A_{n-1,n}=\frac{1}{n}A_{n-2,n},\\ \quad\quad A_{n,n+1}=\frac{1}{n}A_{n-1,n},&& \end{array}\]
d'où l'on tire
\[\begin{gathered} A_{0,n}=1,\quad A_{1,n}=\sum\frac{1}{n},\quad A_{2,n}=\sum\left(\frac{1}{n}\sum\frac{1}{n}\right),\quad A_{3,n}=\sum\left[\frac{1}{n}\sum\left(\frac{1}{n}\sum\frac{1}{n}\right)\right]\quad\text{etc.}\\ A_{n,n+1}=\frac{1}{n}\frac{1}{n-1}\frac{1}{n-2}\ldots\frac{1}{2}.\frac{1}{1}.A_{0,1}=\frac{1}{\Gamma(n+1)}. \end{gathered}\]
Cette dernière équation servira à déterminer les constantes qui rentrent dans les expressions de \(A_{1,n}\), \(A_{2,n}\), \(A_{3,n}\) etc.

Ayant ainsi déterminé les coefficiens \(A_{0,n}\), \(A_{1,n}\), \(A_{2,n}\) etc., on aura, en substituant dans l'équation (3) au lieu de \(\frac{1}{(e^v-1)^n}\) sa valeur,
\[\sum^n\varphi x=(-1)^{n-1}\int e^{vx}fv.dv\left(A_{0,n}p+A_{1,n}\frac{dp}{dv}+\ldots+A_{n-1,n}\frac{d^{n-1}p}{dv^{n-1}}\right);\]
maintenant on a \NFolio{I}{37}\[p=\frac{1}{v}-\frac{1}{2}+2\int_0^{\frac{1}{0}}\frac{dt.\sin vt}{e^{2\pi t}-1},\]
d'où l'on tire en différentiant
\[\begin{aligned} \frac{dp}{dv}&=-\frac{1}{v^2}+2\int_0^{\frac{1}{0}}\frac{tdt.\cos vt}{e^{2\pi t}-1},\\ \frac{d^2p}{dv^2}&=\frac{2}{v^3}-2\int_0^{\frac{1}{0}}\frac{t^2dt.\sin vt}{e^{2\pi t}-1},\\ \frac{d^3p}{dv^3}&=-\frac{2.3}{v^4}-2\int_0^{\frac{1}{0}}\frac{t^3dt.\cos vt}{e^{2\pi t}-1}\quad\text{etc.}; \end{aligned}\]
donc en substituant
\[\begin{aligned} \sum^n\varphi x&=\int\left(A_{n-1,n}\frac{\Gamma n}{v^n}-A_{n-2,n}\frac{\Gamma(n-1)}{v^{n-1}}+\ldots+(-1)^{n-1}A_{0,n}\frac{1}{v}+(-1)^n.\frac{1}{2}\right)e^{vx}fv.dv\\ &+2(-1)^{n-1}\iint_0^{\frac{1}{0}}\frac{P\sin vt.dt}{e^{2\pi t}-1}e^{vx}fv.dv+2(-1)^{n-1}\iint_0^{\frac{1}{0}}\frac{Q\cos vt.dt}{e^{2\pi t}-1}e^{vx}fv.dv. \end{aligned}\]
De l'équation \(\varphi x=\int e^{vx}fv.dv\) on tire en intégrant:
\[\begin{aligned} \int\varphi x.dx&=\int e^{vx}fv\frac{dv}{v},\\ \int^2\varphi x.dx^2&=\int e^{vx}fv\frac{dv}{v^2},\\ \int^3\varphi x.dx^3&=\int e^{vx}fv\frac{dv}{v^3}\quad\text{etc.}; \end{aligned}\]
de plus on a
\[\begin{aligned} \int\sin vt.e^{vx}fv.dv&=\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}},\\ \int\cos vt.e^{vx}fv.dv&=\frac{\varphi(x+t\sqrt{-1})+\varphi(x-t\sqrt{-1})}{2}, \end{aligned}\]
donc on aura en substituant
\[\begin{aligned} \sum^n\varphi x&=A_{n-1,n}\Gamma n\int^n\varphi x.dx^n-A_{n-2,n}\Gamma(n-1)\int^{n-1}\varphi x.dx^{n-1}+\ldots+(-1)^{n-1}\int\varphi x.dx\\ &+(-1)^n.\frac{1}{2}\varphi x+2(-1)^{n-1}\int_0^{\frac{1}{0}}\frac{Pdt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}\\ &+2(-1)^{n-1}\int_0^{\frac{1}{0}}\frac{Qdt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})+\varphi(x-t\sqrt{-1})}{2} \end{aligned}\]
où
\[\begin{aligned} P&=A_{0,n}-A_{2,n}t^2+A_{4,n}t^4-\ldots,\\ Q&=A_{1,n}t-A_{3,n}t^3+A_{5,n}t^5-\ldots. \end{aligned}\]

\NFolio{I}{38}En faisant p. ex. \(n=2\), on aura
\[\begin{aligned} \sum^2\varphi x=\iint\varphi x.dx^2-\int\varphi x.dx+\frac{1}{2}\varphi x&-2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}\\ &-2\int_0^{\frac{1}{0}}\frac{tdt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})+\varphi(x-t\sqrt{-1})}{2}. \end{aligned}\]
Soit p. ex. \(\varphi x=e^{ax}\), on aura
\[\varphi(x\pm t\sqrt{-1})=e^{ax}e^{\pm at\sqrt{-1}},\quad\int e^{ax}dx=\frac{1}{a}e^{ax},\quad\iint e^{ax}dx^2=\frac{1}{a^2}e^{ax},\]
donc, en substituant et divisant par \(e^{ax}\),
\[\frac{1}{(e^a-1)^2}=\frac{1}{2}-\frac{1}{a}+\frac{1}{a^2}-2\int_0^{\frac{1}{0}}\frac{dt.\sin at}{e^{2\pi t}-1}-2\int_0^{\frac{1}{0}}\frac{tdt.\cos at}{e^{2\pi t}-1}.\]

Le cas le plus remarquable est celui où \(n=1\). On a alors, comme on l'a vu précédemment:
\[\sum\varphi x=C+\int\varphi x.dx-\frac{1}{2}\varphi x+2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}.\]
En supposant que les deux intégrales \(\sum\varphi x\) et \(\int\varphi xdx\) s'annulent pour \(x=a\), il est clair qu'on aura:
\[C=\frac{1}{2}\varphi a-2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}};\]
donc
\[\begin{aligned} \sum\varphi x=\int\varphi x.dx-\frac{1}{2}(\varphi x-\varphi a)&+2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}\\ &-2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}. \end{aligned}\]

Si l'on fait \(x=\infty\), en supposant que \(\varphi x\) et \(\int\varphi x.dx\) s'annulent pour cette valeur de \(x\), on aura:
\[\begin{aligned} &\varphi a+\varphi(a+1)+\varphi(a+2)+\varphi(a+3)+\ldots\text{in inf.}\\ &=\int_a^{\frac{1}{0}}\varphi x.dx+\frac{1}{2}\varphi a-2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}. \end{aligned}\]

\NFolio{I}{39}Soit p. ex. \(\varphi x=\frac{1}{x^2}\), on aura
\[\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}=\frac{-2at}{(a^2+t^2)^2},\]
donc
\[\frac{1}{a^2}+\frac{1}{(a+1)^2}+\frac{1}{(a+2)^2}+\ldots=\frac{1}{2a^2}+\frac{1}{a}+4a\int_0^{\frac{1}{0}}\frac{tdt}{(e^{2\pi t}-1)(a^2+t^2)^2},\]
et en faisant \(a=1\)
\[1+\frac{1}{4}+\frac{1}{9}+\frac{1}{16}+\frac{1}{25}+\ldots=\frac{\pi^2}{6}=\frac{3}{2}+4\int_0^{\frac{1}{0}}\frac{tdt}{(e^{2\pi t}-1)(1+t^2)^2}.\]

\PaperStart{I-5}{2}{I, V. Quelques fonctions transcendantes}{1}
\NFolio{I}{40}\PaperNo{V.}
\PaperTitle{PETITE CONTRIBUTION A LA THÉORIE DE QUELQUES FONCTIONS TRANSCENDANTES.}
\ShortRule
\Center{Présenté à la société royale des sciences à Throndhjem le 22 mars 1826. Imprimé dans Det kongelige norske Videnskabers Selskabs Skrifter t. 2. Throndhjem 1824--1827.}
\ShortRule
\Head{1.}
Considérons l'intégrale
\[p=\int\frac{qdx}{x-a},\]
\(q\) étant une fonction de \(x\) qui ne contient pas \(a\). En différentiant \(p\) par rapport à \(a\) on trouve
\[\frac{dp}{da}=\int\frac{qdx}{(x-a)^2}.\]
Si maintenant \(q\) est choisi tel que \(\int\frac{qdx}{(x-a)^2}\) puisse être exprimé par l'intégrale \(\int\frac{qdx}{x-a}\), on trouvera une équation différentielle linéaire entre \(p\) et \(a\) d'où l'on pourra tirer \(p\) en fonction de \(a\). On obtiendra ainsi une relation entre plusieurs intégrales prises les unes par rapport à \(x\), les autres par rapport à \(a\). Comme on est conduit par ce procédé à plusieurs théorèmes intéressants, je vais les développer pour un cas très étendu où la réduction mentionnée de l'intégrale \(\int\frac{qdx}{(x-a)^2}\) est possible, savoir le cas où l'on a \(q=\varphi x.e^{fx}\), \(fx\) étant une fonction algébrique rationnelle de \(x\), et \(\varphi x\) étant déterminé par l'équation
\[\varphi x=k(x+\alpha)^\beta(x+\alpha')^{\beta'}(x+\alpha'')^{\beta''}\ldots(x+\alpha^{(n)})^{\beta^{(n)}}\] \NFolio{I}{41}où \(\alpha\), \(\alpha'\), \(\alpha''\ldots\) sont des constantes, \(\beta\), \(\beta'\), \(\beta''\ldots\) des nombres rationnels quelconques. Dans ce cas on a
\[\begin{aligned} p&=\int\frac{e^{fx}\varphi x.dx}{x-a},\\ \frac{dp}{da}&=\int\frac{e^{fx}\varphi x.dx}{(x-a)^2}. \end{aligned}\]

\Head{2.}
La dernière de ces intégrales peut être réduite de deux manières. a) Si l'on différentie la quantité \(\frac{e^{fx}\varphi x}{x-a}\) on trouve
\[-\frac{e^{fx}\varphi x.dx}{(x-a)^2}+\frac{(e^{fx}\varphi'x+e^{fx}f'x.\varphi x)dx}{x-a}=d\left(\frac{e^{fx}\varphi x}{x-a}\right).\]
En intégrant cette équation de sorte que les intégrales s'annulent pour \(x=c\), on obtient
\[\int\frac{e^{fx}\varphi x.dx}{(x-a)^2}=\frac{e^{fx}\varphi x}{a-x}-\frac{e^{fc}\varphi c}{a-c}+\int\frac{e^{fx}(\varphi'x+\varphi x.f'x)dx}{x-a}.\]

Si l'on différentie l'expression de \(\varphi x\) on obtient
\[\varphi'x=\left(\frac{\beta}{x+\alpha}+\frac{\beta'}{x+\alpha'}+\frac{\beta''}{x+\alpha''}+\ldots+\frac{\beta^{(n)}}{x+\alpha^{(n)}}\right)\varphi x=\sum\frac{\beta^{(p)}}{x+\alpha^{(p)}}\varphi x,\]
où la somme doit être étendue aux valeurs \(p=0,1,2,3\ldots n\). On tire de là
\[\frac{\varphi'x}{x-a}=\sum\frac{\beta^{(p)}}{(x+\alpha^{(p)})(x-a)}\varphi x;\]
or on a
\[\frac{\beta^{(p)}}{(x+\alpha^{(p)})(x-a)}=-\frac{\beta^{(p)}}{(x+\alpha^{(p)})(a+\alpha^{(p)})}+\frac{\beta^{(p)}}{(x-a)(a+\alpha^{(p)})},\]
donc
\[\frac{\varphi'x}{x-a}=-\varphi x\sum\frac{\beta^{(p)}}{(x+\alpha^{(p)})(a+\alpha^{(p)})}+\frac{\varphi x}{x-a}\sum\frac{\beta^{(p)}}{a+\alpha^{(p)}}.\]

Considérons maintenant la quantité \(\frac{f'x}{x-a}\). Comme \(fx\) est une fonction rationnelle de \(x\) on peut faire
\[fx=\sum\gamma^{(p)}x^p+\sum\frac{\delta^{(p)}}{(x+\varepsilon^{(p)})^{\mu^{(p)}}},\] \NFolio{I}{42}la somme étant étendue à toute valeur entière de \(p\), et \(\mu^{(p)}\) désignant un nombre entier. En différentiant on obtient
\[f'x=\sum p\gamma^{(p)}x^{p-1}-\sum\frac{\delta^{(p)}\mu^{(p)}}{(x+\varepsilon^{(p)})^{\mu^{(p)}+1}},\]
donc
\[\frac{f'x}{x-a}=\sum p\gamma^{(p)}\frac{x^{p-1}}{x-a}-\sum\frac{\delta^{(p)}\mu^{(p)}}{(x-a)(x+\varepsilon^{(p)})^{\mu^{(p)}+1}}.\]
Or on a
\[\frac{x^{p-1}}{x-a}=x^{p-2}+ax^{p-3}+\ldots+a^{p'}x^{p-p'-2}+\ldots+a^{p-2}+\frac{a^{p-1}}{x-a},\]
donc
\[\sum p\gamma^{(p)}\frac{x^{p-1}}{x-a}=\sum\sum p\gamma^{(p)}a^{p'}x^{p-p'-2}+\frac{1}{x-a}\sum p\gamma^{(p)}a^{p-1}.\]

Pour réduire l'expression \(\sum\frac{\delta^{(p)}\mu^{(p)}}{(x-a)(x+\varepsilon^{(p)})^{\mu^{(p)}+1}}\) posons
\[\frac{1}{(x-a)(x+c)^m}=\frac{A}{x-a}+\frac{A_1}{x+c}+\frac{A_2}{(x+c)^2}+\ldots+\frac{A_m}{(x+c)^m};\]
si l'on multiplie de part et d'autre par \(x-a\), et qu'on fasse ensuite \(x=a\), on obtient
\[A=\frac{1}{(a+c)^m}.\]
Pour trouver \(A_{p'}\) on multiplie les deux membres de l'équation par \((x+c)^m\),
\[\begin{aligned} \frac{1}{x-a}&=\left(\frac{A}{x-a}+\frac{A_1}{x+c}+\ldots+\frac{A_{p'-1}}{(x+c)^{p'-1}}\right)(x+c)^m\\ &+A_{p'}(x+c)^{m-p'}+A_{p'+1}(x+c)^{m-p'-1}+\ldots, \end{aligned}\]
puis on différentie \(m-p'\) fois de suite, ce qui donne
\[(-1)^{m-p'}\frac{1.2.3\ldots(m-p')}{(x-a)^{m-p'+1}}=(x+c)R+1.2.3\ldots(m-p')A_{p'}.\]
En faisant \(x=-c\), on tire
\[A_{p'}=-\frac{1}{(a+c)^{m-p'+1}},\]
donc
\[\frac{1}{(x-a)(x+c)^m}=\frac{1}{(a+c)^m(x-a)}-\sum\frac{1}{(a+c)^{m-p'+1}(x+c)^{p'}}.\] \NFolio{I}{43}En écrivant maintenant \(\varepsilon^{(p)}\) au lieu de \(c\), \(\mu^{(p)}+1\) au lieu de \(m\), et multipliant par \(\mu^{(p)}\delta^{(p)}\) on a
\[\frac{\mu^{(p)}\delta^{(p)}}{(x-a)(x+\varepsilon^{(p)})^{\mu^{(p)}+1}}=\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}+1}(x-a)}-\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}(x+\varepsilon^{(p)})^{p'}},\]
donc
\[\sum\frac{\mu^{(p)}\delta^{(p)}}{(x-a)(x+\varepsilon^{(p)})^{\mu^{(p)}+1}}=\frac{1}{x-a}\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}+1}}-\sum\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}(x+\varepsilon^{(p)})^{p'}}.\]
En substituant dans l'expression de \(\frac{f'x}{x-a}\) cette valeur, de même que celle trouvée plus haut pour \(\sum p\gamma^{(p)}\frac{x^{p-1}}{x-a}\), on obtient
\[\begin{aligned} \frac{f'x}{x-a}&=\frac{1}{x-a}\left(\sum p\gamma^{(p)}a^{p-1}-\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}+1}}\right)\\ &+\sum\sum p\gamma^{(p)}a^{p'}x^{p-p'-2}+\sum\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}(x+\varepsilon^{(p)})^{p'}}. \end{aligned}\]
Si l'on multiplie les deux membres de cette équation par \(\varphi x\), et qu'on remarque que le coefficient de \(\frac{1}{x-a}\) est égal à \(f'a\) on a
\[\frac{\varphi x.f'x}{x-a}=\frac{\varphi x.f'a}{x-a}+\varphi x\sum\sum p\gamma^{(p)}a^{p'}x^{p-p'-2}+\varphi x\sum\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}(x+\varepsilon^{(p)})^{p'}}.\]
En y ajoutant la valeur trouvée pour \(\frac{\varphi'x}{x-a}\), multipliant ensuite par \(e^{fx}dx\) et intégrant, on en tire
\[\begin{aligned} \int\frac{e^{fx}(\varphi'x+\varphi x.f'x)dx}{x-a}&=\left(f'a+\frac{\varphi'a}{\varphi a}\right)\int\frac{e^{fx}\varphi x.dx}{x-a}+\sum\sum p\gamma^{(p)}a^{p'}\int e^{fx}\varphi x.x^{p-p'-2}dx\\ &-\sum\frac{\beta^{(p)}}{a+\alpha^{(p)}}\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}}+\sum\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}}\int\frac{e^{fx}\varphi x.dx}{(x+\varepsilon^{(p)})^{p'}}. \end{aligned}\]
Si l'on substitue cette valeur dans l'expression de \(\int\frac{e^{fx}\varphi x.dx}{(x-a)^2}\) ou \(\frac{dp}{da}\), et qu'on écrive \(p\) au lieu de \(\int\frac{e^{fx}\varphi x.dx}{x-a}\), on trouve
\[\begin{aligned} \frac{dp}{da}-\left(f'a+\frac{\varphi'a}{\varphi a}\right)p&=-\frac{e^{fx}\varphi x}{x-a}+\frac{e^{fc}\varphi c}{c-a}+\sum\sum p\gamma^{(p)}a^{p'}\int e^{fx}\varphi x.x^{p-p'-2}dx\\ &-\sum\frac{\beta^{(p)}}{a+\alpha^{(p)}}\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}}+\sum\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}}\int\frac{e^{fx}\varphi x.dx}{(x+\varepsilon^{(p)})^{p'}}. \end{aligned}\tag{1}\]

\NFolio{I}{44}b) Je vais maintenant exposer la seconde méthode de réduction; mais comme celle-ci est assez longue et compliquée quand \(fx\) est une fonction rationnelle quelconque de \(x\), je me bornerai au cas où \(fx\) est une fonction entière. On a donc
\[fx=\sum\gamma^{(p)}x^p.\]
En différentiant l'expression \(\frac{e^{fx}\varphi x.\psi x}{x-a}\) où
\[\psi x=(x+\alpha)(x+\alpha')\ldots(x+\alpha^{(n)}),\]
on obtient
\[-\frac{e^{fx}\varphi x.\psi x}{(x-a)^2}dx+\frac{e^{fx}\varphi x\left[\psi'x+\psi x\left(\frac{\varphi'x}{\varphi x}+f'x\right)\right]dx}{x-a}=d\left(\frac{e^{fx}\varphi x.\psi x}{x-a}\right).\]
Pour réduire cette expression, considérons l'équation
\[\frac{Fx}{x-a}=\frac{F+F'.x+\frac{F''}{2}x^2+\frac{F'''}{2.3}x^3+\ldots+\frac{F^{(m)}}{2.3\ldots m}x^m}{x-a},\]
où \(F\), \(F'\), \(F''\ldots\) désignent les valeurs que prennent \(Fx\), \(F'x\), \(F''x\ldots\) quand on fait \(x=0\). On a ainsi
\[\frac{Fx}{x-a}=\sum\frac{F^{(p)}}{2.3\ldots p}\frac{x^p}{x-a}=\frac{\sum\frac{F^{(p)}}{2.3\ldots p}a^p}{x-a}+\sum\sum\frac{F^{(p)}}{2.3\ldots p}a^{p'}x^{p-p'-1}\]
ou, en remarquant que \(\sum\frac{F^{(p)}}{2.3\ldots p}a^p=Fa\),
\[\frac{Fx}{x-a}=\frac{Fa}{x-a}+\sum\sum\frac{F^{(p+p'+1)}}{2.3\ldots(p+p'+1)}a^{p'}x^p,\]
où l'on a mis \(p+p'+1\) au lieu de \(p\). En différentiant cette formule par rapport à \(a\) on obtient
\[\frac{Fx}{(x-a)^2}=\frac{Fa}{(x-a)^2}+\frac{F'a}{x-a}+\sum\sum\frac{p'F^{(p+p'+1)}}{2.3\ldots(p+p'+1)}a^{p'-1}x^p.\]
Si dans cette formule on pose \(Fx=\psi x\), on a
\[\frac{\psi x}{(x-a)^2}=\frac{\psi a}{(x-a)^2}+\frac{\psi'a}{x-a}+\sum\sum\frac{(p'+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}a^{p'}x^p.\]
En mettant dans la première formule, pour \(Fx\) la fonction entière \(\psi'x+\psi x\left(\frac{\varphi'x}{\varphi x}+f'x\right)\), on obtient \NFolio{I}{45}\[\begin{aligned} \frac{\psi'x+\psi x\left(\frac{\varphi'x}{\varphi x}+f'x\right)}{x-a}&=\frac{\psi'a+\psi a\left(\frac{\varphi'a}{\varphi a}+f'a\right)}{x-a}+\sum\sum\frac{\psi^{(p+p'+2)}}{2.3\ldots(p+p'+1)}a^{p'}x^p\\ &+\sum\sum\frac{\left(\psi\frac{\varphi'}{\varphi}+f'\Sic{M0014}\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)}a^{p'}x^p. \end{aligned}\]
Si l'on substitue ces valeurs dans l'expression de \(d\left(\frac{e^{fx}\varphi x.\psi x}{x-a}\right)\), on obtient
\[\begin{aligned} d\left(\frac{e^{fx}\varphi x.\psi x}{x-a}\right)&=-\psi a\frac{e^{fx}\varphi x.dx}{(x-a)^2}+\psi a\left(\frac{\varphi'a}{\varphi a}+f'a\right)\frac{e^{fx}\varphi x.dx}{x-a}\\ &+\sum\sum\frac{(p+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}a^{p'}e^{fx}\varphi x.x^pdx\\ &+\sum\sum\frac{\left(\psi\frac{\varphi'}{\varphi}+f'\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)}a^{p'}e^{fx}\varphi x.x^pdx. \end{aligned}\]
En intégrant cette équation, divisant de part et d'autre par \(\psi a\), et écrivant \(p\) au lieu de \(\int\frac{e^{fx}\varphi x.dx}{x-a}\), \(\frac{dp}{da}\) au lieu de \(\int\frac{e^{fx}\varphi x.dx}{(x-a)^2}\), on trouve
\[\begin{aligned} \frac{dp}{da}-\left(\frac{\varphi'a}{\varphi a}+f'a\right)p&=\frac{e^{fx}\varphi x.\psi x}{\psi a(a-x)}-\frac{e^{fc}\varphi c.\psi c}{\psi a(a-c)}\\ &+\sum\sum\frac{(p+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}\frac{a^{p'}}{\psi a}\int e^{fx}\varphi x.x^pdx\\ &+\sum\sum\frac{\left(\psi\frac{\varphi'}{\varphi}+f'\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)}\frac{a^{p'}}{\psi a}\int e^{fx}\varphi x.x^pdx, \end{aligned}\]
ou bien
\[\begin{gathered} \frac{dp}{da}-\left(\frac{\varphi'a}{\varphi a}+f'a\right)p=\frac{e^{fx}\varphi x.\psi x}{\psi a(a-x)}-\frac{e^{fc}\varphi c.\psi c}{\psi a(a-c)}+\sum\sum\varphi(p,p')\frac{a^{p'}}{\psi a}\int e^{fx}\varphi x.x^pdx\\ \text{où}\quad\varphi(p,p')=\frac{(p+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}+\frac{\left(\psi\frac{\varphi'}{\varphi}+f'\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)}. \end{gathered}\tag{2}\]

\Head{3.}
Les équations (1) et (2) deviennent immédiatement intégrables quand on les multiplie par \(\frac{e^{-fa}}{\varphi a}\); on obtient de cette manière, en remarquant qu'on a
\[\int\left(dp-\left(\frac{\varphi'a}{\varphi a}+f'a\right)pda\right)\frac{e^{-fa}}{\varphi a}=\frac{pe^{-fa}}{\varphi a},\] \NFolio{I}{46}les deux formules suivantes:
\[\begin{aligned} \frac{pe^{-fa}}{\varphi a}&=e^{fx}\varphi x\int\frac{e^{-fa}da}{(a-x)\varphi a}-e^{fc}\varphi c\int\frac{e^{-fa}da}{(a-c)\varphi a}\\ &+\sum\sum p\gamma^{(p)}\int\frac{e^{-fa}a^{p'}da}{\varphi a}.\int e^{fx}\varphi x.x^{p-p'-2}dx-\sum\beta^{(p)}\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}}\\ &+\sum\sum\mu^{(p)}\delta^{(p)}\int\frac{e^{-fa}da}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}\varphi a}.\int\frac{e^{fx}\varphi x.dx}{(x+\varepsilon^{(p)})^{p'}}+C(x),\\ \frac{pe^{-fa}}{\varphi a}&=e^{fx}\varphi x.\psi x\int\frac{e^{-fa}da}{(a-x)\varphi a.\psi a}-e^{fc}\varphi c.\psi c\int\frac{e^{-fa}da}{(a-c)\varphi a.\psi a}\\ &+\sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{\varphi a.\psi a}.\int e^{fx}\varphi x.x^pdx+C(x). \end{aligned}\]
La quantité \(c\) étant arbitraire, nous ferons dans la première formule \(e^{fc}\varphi c=0\), dans la seconde \(e^{fc}\varphi c.\psi c=0\). Si de plus on suppose que les intégrales prises par rapport à \(a\) s'annulent pour \(\frac{e^{-fa}}{\varphi a}=0\), on voit aisément qu'on a \(C(x)=0\); on obtient ainsi, en remettant pour \(p\) sa valeur \(\int\frac{e^{fx}\varphi x.dx}{x-a}\), les deux formules suivantes:
\[\begin{aligned} \frac{e^{-fa}}{\varphi a}\int\frac{e^{fx}\varphi x.dx}{x-a}-e^{fx}\varphi x\int\frac{e^{-fa}da}{(a-x)\varphi a}&=\sum\sum p\gamma^{(p)}\int\frac{e^{-fa}a^{p'}da}{\varphi a}.\int e^{fx}\varphi x.x^{p-p'-2}dx\\ &-\sum\beta^{(p)}\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}}\\ &+\sum\sum\mu^{(p)}\delta^{(p)}\int\frac{e^{-fa}da}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}\varphi a}.\int\frac{e^{fx}\varphi x.dx}{(x+\varepsilon^{(p)})^{p'}}; \end{aligned}\tag{3}\]
\[\begin{aligned} &\frac{e^{-fa}}{\varphi a}\int\frac{e^{fx}\varphi x.dx}{x-a}-e^{fx}\varphi x.\psi x\int\frac{e^{-fa}da}{(a-x)\varphi a.\psi a}\\ &\quad\quad=\sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{\varphi a.\psi a}.\int e^{fx}\varphi x.x^pdx. \end{aligned}\tag{4}\]

Si dans la première de ces formules, \(fx\) est une fonction entière, on a \(\delta^{(p)}=0\), donc
\[\begin{aligned} &\frac{e^{-fa}}{\varphi a}\int\frac{e^{fx}\varphi x.dx}{x-a}-e^{fx}\varphi x.\int\frac{e^{-fa}da}{(a-x)\varphi a}\\ &\quad\quad=\sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int\frac{e^{-fa}a^{p'}da}{\varphi a}.\int e^{fx}\varphi x.x^pdx\\ &\quad\quad-\sum\beta^{(p)}\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^{fx}\varphi xdx}{x+\alpha^{(p)}}. \end{aligned}\tag{5}\]

\NFolio{I}{47}\Head{4.}
Je vais maintenant appliquer les formules générales à quelques cas spéciaux.

a) Si l'on fait \(\varphi a=1\), la formule (3) donne
\[\begin{aligned} e^{-fa}\int\frac{e^{fx}dx}{x-a}-e^{fx}\int\frac{e^{-fa}da}{a-x}&=\sum\sum p\gamma^{(p)}\int e^{-fa}a^{p'}da.\int e^{fx}x^{p-p'-2}dx.\Sic{M0015}\\ &+\sum\sum\mu^{(p)}\delta^{(p)}\int\frac{e^{-fa}da}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}}.\int\frac{e^{fx}dx}{(x+\varepsilon^{(p)})^{p'}}. \end{aligned}\]
Si de plus \(fx\) est une fonction entière, on a \(\delta^{(p)}=0\); dans ce cas la formule devient
\[e^{-fa}\int\frac{e^{fx}dx}{x-a}-e^{fx}\int\frac{e^{-fa}da}{a-x}=\sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int e^{-fa}a^{p'}da.\int e^{fx}x^pdx.\tag{6}\]

En développant le second membre, on obtient
\[\begin{aligned} e^{-fa}\int\frac{e^{fx}dx}{x-a}-e^{fx}\int\frac{e^{-fa}da}{a-x}&=2\gamma^{(2)}\int e^{-fa}da.\int e^{fx}dx\\ &+3\gamma^{(3)}\left(\int e^{-fa}ada.\int e^{fx}dx+\int e^{-fa}da.\int e^{fx}xdx\right)\\ &+4\gamma^{(4)}\left(\int e^{-fa}a^2da\int e^{fx}dx+\int e^{-fa}ada.\int e^{fx}xdx\right.\\ &\quad\quad\left.+\int e^{-fa}da.\int e^{fx}x^2dx\right)\\ &+\Dots\\ &+n\gamma^{(n)}\left(\int e^{-fa}a^{n-2}da.\int e^{fx}dx+\int e^{-fa}a^{n-3}da.\int e^{fx}xdx+\ldots\right.\\ &\quad\quad\left.+\int e^{-fa}da.\int e^{fx}x^{n-2}dx\right). \end{aligned}\]

Si par exemple \(fx=x^n\), on a \(\gamma^{(2)}=\gamma^{(3)}=\ldots=\gamma^{(n-1)}=0\), \(\gamma^{(n)}=1\); la formule ci-dessus devient
\[\begin{aligned} e^{-a^n}\int\frac{e^{x^n}dx}{x-a}-e^{x^n}\int\frac{e^{-a^n}da}{a-x}&=n\left(\int e^{-a^n}a^{n-2}da.\int e^{x^n}dx\right.\\ &\left.+\int e^{-a^n}a^{n-3}da.\int e^{x^n}xdx+\ldots+\int e^{-a^n}da.\int e^{x^n}x^{n-2}dx\right); \end{aligned}\]
par exemple pour \(n=2\), \(n=3\), on a respectivement
\[\begin{aligned} e^{-a^2}\int\frac{e^{x^2}dx}{x-a}-e^{x^2}\int\frac{e^{-a^2}da}{a-x}&=2\int e^{-a^2}da.\int e^{x^2}dx,\\ e^{-a^3}\int\frac{e^{x^3}dx}{x-a}-e^{x^3}\int\frac{e^{-a^3}da}{a-x}&=3\left(\int e^{-a^3}ada.\int e^{x^3}dx+\int e^{-a^3}da.\int e^{x^3}xdx\right). \end{aligned}\]

\NFolio{I}{48}b) Posons maintenant dans la formule (3) \(fx=0\), nous aurons
\[\varphi x\int\frac{da}{(a-x)\varphi a}-\frac{1}{\varphi a}\int\frac{\varphi x.dx}{x-a}=\sum\beta^{(p)}\int\frac{da}{(a+\alpha^{(p)})\varphi a}.\int\frac{\varphi x.dx}{x+\alpha^{(p)}},\tag{7}\]
ou bien, en développant le second membre,
\[\begin{aligned} &\varphi x\int\frac{da}{(a-x)\varphi a}-\frac{1}{\varphi a}\int\frac{\varphi x.dx}{x-a}=\beta\int\frac{da}{(a+\alpha)\varphi a}.\int\frac{\varphi x.dx}{x+\alpha}\\ &\quad+\beta'\int\frac{da}{(a+\alpha')\varphi a}.\int\frac{\varphi x.dx}{x+\alpha'}+\ldots+\beta^{(n)}\int\frac{da}{(a+\alpha^{(n)})\varphi a}.\int\frac{\varphi x.dx}{x+\alpha^{(n)}} \end{aligned}\]
où il faut se rappeler qu'on a
\[\begin{aligned} \varphi x&=(x+\alpha)^\beta(x+\alpha')^{\beta'}\ldots(x+\alpha^{(n)})^{\beta^{(n)}}\\ \varphi a&=(a+\alpha)^\beta(a+\alpha')^{\beta'}\ldots(a+\alpha^{(n)})^{\beta^{(n)}}. \end{aligned}\]

c) En faisant dans la formule (4) \(fx=0\), on obtient
\[\begin{gathered} \frac{1}{\varphi a}\int\frac{\varphi x.dx}{x-a}-\varphi x.\psi x\int\frac{da}{(a-x)\varphi a.\psi a}=\sum\sum\varphi(p,p')\int\frac{a^{p'}da}{\varphi a.\psi a}.\int\varphi x.x^pdx\\ \text{où}\quad\varphi(p,p')=\frac{(p+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}+\frac{\left(\psi\frac{\varphi'}{\varphi}\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)},\\ \psi x=(x+\alpha)(x+\alpha')\ldots(x+\alpha^{(n)}). \end{gathered}\tag{8}\]

d) Posons dans la formule (8) \(\beta=\beta'=\ldots=\beta^{(n)}=m\), nous aurons
\[\begin{gathered} \varphi x=(\psi x)^m,\quad\varphi x.\psi x=(\psi x)^{m+1},\\ \varphi'x=m(\psi x)^{m-1}\psi'x,\quad\frac{\psi x.\varphi'x}{\varphi x}=m\psi'x,\\ \left(\psi\frac{\varphi'}{\varphi}\right)^{(p+p'+1)}=m\psi^{(p+p'+2)}; \end{gathered}\]
donc en posant
\[\psi x=k+k'x+k''x^2+\ldots+k^{(n)}x^n,\]
nous avons
\[\varphi(p,p')=\frac{(p+1+m(p+p'+2))\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}=\left(p+1+m(p+p'+2)\right)k^{(p+p'+2)}.\]
En substituant ces valeurs, on trouve
\[\begin{aligned} &\frac{1}{(\psi a)^m}\int\frac{(\psi x)^mdx}{x-a}-(\psi x)^{m+1}\int\frac{da}{(a-x)(\psi a)^{m+1}}\\ &\quad\quad=\sum\sum k^{(p+p'+2)}\left(p+1+m(p+p'+2)\right)\int\frac{a^{p'}da}{(\psi a)^{m+1}}.\int(\psi x)^mx^pdx. \end{aligned}\tag{9}\]

\NFolio{I}{49}Le cas où \(m=-\frac{1}{2}\) a cela de remarquable, que les intégrales par rapport à \(x\) et à \(a\) prennent la même forme; en effet on a
\[(\psi a)^{m+1}=(\psi a)^{\frac{1}{2}}=\sqrt{\psi a},\quad\frac{1}{(\psi a)^m}=\sqrt{\psi a},\]
donc
\[\sqrt{\psi a}\int\frac{dx}{(x-a)\sqrt{\psi x}}-\sqrt{\psi x}\int\frac{da}{(a-x)\sqrt{\psi a}}=\frac{1}{2}\sum\sum(p-p')k^{(p+p'+2)}\int\frac{a^{p'}da}{\sqrt{\psi a}}.\int\frac{x^pdx}{\sqrt{\psi x}}.\]
Si l'on suppose, par exemple que \(\psi x=1+\alpha x^n\), on a \(k^{(n)}=\alpha\); \(k^{(p+p'+2)}\) sera égal à zéro, à moins que \(p+p'+2=n\), c'est-à-dire que \(p=n-p'-2\); donc
\[\begin{aligned} &\sqrt{1+\alpha a^n}\int\frac{dx}{(x-a)\sqrt{1+\alpha x^n}}-\sqrt{1+\alpha x^n}\int\frac{da}{(a-x)\sqrt{1+\alpha a^n}}\\ &\quad\quad=\frac{\alpha}{2}\sum(n-2p'-2)\int\frac{a^{p'}da}{\sqrt{1+\alpha a^n}}.\int\frac{x^{n-p'-2}dx}{\sqrt{1+\alpha x^n}}. \end{aligned}\]
En développant le second membre, on a
\[\begin{aligned} &\sqrt{1+\alpha a^n}\int\frac{dx}{(x-a)\sqrt{1+\alpha x^n}}-\sqrt{1+\alpha x^n}\int\frac{da}{(a-x)\sqrt{1+\alpha a^n}}\\ &\quad\quad=\frac{\alpha}{2}(n-2)\left[\int\frac{da}{\sqrt{1+\alpha a^n}}.\int\frac{x^{n-2}dx}{\sqrt{1+\alpha x^n}}-\int\frac{a^{n-2}da}{\sqrt{1+\alpha a^n}}.\int\frac{dx}{\sqrt{1+\alpha x^n}}\right]\\ &\quad\quad+\frac{\alpha}{2}(n-4)\left[\int\frac{ada}{\sqrt{1+\alpha a^n}}.\int\frac{x^{n-3}dx}{\sqrt{1+\alpha x^n}}-\int\frac{a^{n-3}da}{\sqrt{1+\alpha a^n}}.\int\frac{xdx}{\sqrt{1+\alpha x^n}}\right]\\ &\quad\quad+\frac{\alpha}{2}(n-6)\left[\int\frac{a^2da}{\sqrt{1+\alpha a^n}}.\int\frac{x^{n-4}dx}{\sqrt{1+\alpha x^n}}-\int\frac{a^{n-4}da}{\sqrt{1+\alpha a^n}}.\int\frac{x^2dx}{\sqrt{1+\alpha x^n}}\right]\\ &\quad\quad+\Dots \end{aligned}\]
Par exemple si \(n=3\), on a
\[\begin{aligned} &\sqrt{1+\alpha a^3}\int\frac{dx}{(x-a)\sqrt{1+\alpha x^3}}-\sqrt{1+\alpha x^3}\int\frac{da}{(a-x)\sqrt{1+\alpha a^3}}\\ &\quad\quad=\frac{\alpha}{2}\left[\int\frac{da}{\sqrt{1+\alpha a^3}}.\int\frac{xdx}{\sqrt{1+\alpha x^3}}-\int\frac{ada}{\sqrt{1+\alpha a^3}}.\int\frac{dx}{\sqrt{1+\alpha x^3}}\right]. \end{aligned}\]

Comme second exemple je prends
\[\psi x=(1-x^2)(1-\alpha x^2);\]
alors on a \(k=1\), \(k'=0=k'''\), \(k''=-(1+\alpha)\), \(k''''=\alpha\). Si l'on écrit \(-a\) pour \(a\), la formule devient \NFolio{I}{50}\[\begin{aligned} &\sqrt{(1-a^2)(1-\alpha a^2)}\int\frac{dx}{(x+a)\sqrt{(1-x^2)(1-\alpha x^2)}}\\ &\quad\quad-\sqrt{(1-x^2)(1-\alpha x^2)}\int\frac{da}{(a+x)\sqrt{(1-a^2)(1-\alpha a^2)}}\\ &\quad\quad=\Sic{E050}\alpha\int\frac{da}{\sqrt{(1-a^2)(1-\alpha a^2)}}.\int\frac{x^2dx}{\sqrt{(1-x^2)(1-\alpha x^2)}}\\ &\quad\quad-\alpha\int\frac{a^2da}{\sqrt{(1-a^2)(1-\alpha a^2)}}.\int\frac{dx}{\sqrt{(1-x^2)(1-\alpha x^2)}}. \end{aligned}\]
En posant
\[x=\sin\varphi,\quad a=\sin\psi,\]
on a
\[\begin{aligned} \sqrt{(1-x^2)(1-\alpha x^2)}&=\cos\varphi\sqrt{1-\alpha\sin^2\varphi},\\ \sqrt{(1-a^2)(1-\alpha a^2)}&=\cos\psi\sqrt{1-\alpha\sin^2\psi},\\ \frac{dx}{\sqrt{(1-x^2)(1-\alpha x^2)}}&=\frac{d\varphi}{\sqrt{1-\alpha\sin^2\varphi}},\\ \frac{da}{\sqrt{(1-a^2)(1-\alpha a^2)}}&=\frac{d\psi}{\sqrt{1-\alpha\sin^2\psi}},\\ \frac{x^2dx}{\sqrt{(1-x^2)(1-\alpha x^2)}}&=\frac{\sin^2\varphi d\varphi}{\sqrt{1-\alpha\sin^2\varphi}},\\ \frac{a^2da}{\sqrt{(1-a^2)(1-\alpha a^2)}}&=\frac{\sin^2\psi d\psi}{\sqrt{1-\alpha\sin^2\psi}}. \end{aligned}\]
En substituant ces valeurs, on trouve
\[\begin{aligned} &\cos\psi\sqrt{1-\alpha\sin^2\psi}\int\frac{d\varphi}{(\sin\varphi+\sin\psi)\sqrt{1-\alpha\sin^2\varphi}}\\ &\quad-\cos\varphi\sqrt{1-\alpha\sin^2\varphi}\int\frac{d\psi}{(\sin\psi+\sin\varphi)\sqrt{1-\alpha\sin^2\psi}}\\ &\quad=\Sic{E050b}\alpha\int\frac{d\psi}{\sqrt{1-\alpha\sin^2\psi}}.\int\frac{\sin^2\varphi d\varphi}{\sqrt{1-\alpha\sin^2\varphi}}-\alpha\int\frac{\sin^2\psi d\psi}{\sqrt{1-\alpha\sin^2\psi}}.\int\frac{d\varphi}{\sqrt{1-\alpha\sin^2\varphi}}. \end{aligned}\]
Cette formule répond à celle que M. \emph{Legendre} a donnée dans ses Exercices de calcul intégral t. I p. 136, et elle peut en être déduite.

e) Si dans la formule (5) on pose \(fx=x\), on obtient
\[\frac{e^{-a}}{\varphi a}\int\frac{e^x\varphi xdx}{x-a}-e^x\varphi x\int\frac{e^{-a}da}{(a-x)\varphi a}=-\sum\beta^{(p)}\int\frac{e^{-a}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^x\varphi x.dx}{x+\alpha^{(p)}},\tag{10}\] \NFolio{I}{51}d'où en développant le second membre on tire
\[\begin{aligned} &e^x\varphi x\int\frac{e^{-a}da}{(a-x)\varphi a}-\frac{e^{-a}}{\varphi a}\int\frac{e^x\varphi x.dx}{x-a}=\beta\int\frac{e^{-a}da}{(a+\alpha)\varphi a}.\int\frac{e^x\varphi x.dx}{x+\alpha}\\ &\quad+\beta'\int\frac{e^{-a}da}{(a+\alpha')\varphi a}.\int\frac{e^x\varphi x.dx}{x+\alpha'}+\cdots+\beta^{(n)}\int\frac{e^{-a}da}{(a+\alpha^{(n)})\varphi a}.\int\frac{e^x\varphi x.dx}{x+\alpha^{(n)}}. \end{aligned}\]
Par exemple si \(\varphi x=\sqrt{x^2-1}\), on a \(\beta=\beta'=\frac{1}{2}\), \(\alpha=1\), \(\alpha'=-1\), donc
\[\begin{aligned} &e^x\sqrt{x^2-1}\int\frac{e^{-a}da}{(a-x)\sqrt{a^2-1}}-\frac{e^{-a}}{\sqrt{a^2-1}}\int\frac{e^xdx\sqrt{x^2-1}}{x-a}\\ &\quad=\frac{1}{2}\int\frac{e^{-a}da}{(a+1)\sqrt{a^2-1}}.\int\frac{e^xdx\sqrt{x^2-1}}{x+1}+\frac{1}{2}\int\frac{e^{-a}da}{(a-1)\sqrt{a^2-1}}.\int\frac{e^xdx\sqrt{x^2-1}}{x-1}. \end{aligned}\]

f) En posant dans la formule (4) \(\beta=\beta'=\beta''=\ldots=\beta^{(n)}=m\), on a \(\varphi x=(\psi x)^m\), \(\varphi x.\psi x=(\psi x)^{m+1}\), donc
\[\begin{aligned} &\frac{e^{-fa}}{(\psi a)^m}\int\frac{e^{fx}(\psi x)^mdx}{x-a}-e^{fx}(\psi x)^{m+1}\int\frac{e^{-fa}da}{(a-x)(\psi a)^{m+1}}\\ &\quad\quad=\sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{(\psi a)^{m+1}}.\int e^{fx}(\psi x)^mx^pdx. \end{aligned}\tag{11}\]
Or on trouve
\[\varphi(p,p')=\frac{f^{(p+p'+2)}}{2.3\ldots(p+p'+1)}+\left(p+1+m(p+p'+2)\right)\frac{\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)};\]
donc, en faisant
\[\begin{aligned} fx&=\gamma+\gamma'x+\gamma''x^2+\cdots+\gamma^{(n')}x^{n'},\\ \psi x&=k+k'x+k''x^2+\cdots+k^{(n)}x^n, \end{aligned}\]
on a
\[\varphi(p,p')=(p+p'+2)\gamma^{(p+p'+2)}+\left(p+1+m(p+p'+2)\right)k^{(p+p'+2)}.\]
Par conséquent on a
\[\begin{aligned} &\frac{e^{-fa}}{(\psi a)^m}\int\frac{e^{fx}(\psi x)^mdx}{x-a}-e^{fx}(\psi x)^{m+1}\int\frac{e^{-fa}da}{(a-x)(\psi a)^{m+1}}\\ &\quad\quad=\sum\sum\left[(p+p'+2)\gamma^{(p+p'+2)}\right.\\ &\quad\quad\left.+\left(p+1+m(p+p'+2)\right)k^{(p+p'+2)}\right]\int\frac{e^{-fa}a^{p'}da}{(\psi a)^{m+1}}.\int e^{fx}(\psi x)^mx^pdx. \end{aligned}\tag{12}\] \NFolio{I}{52}Si l'on fait \(m=-\frac{1}{2}\), on trouve
\[\begin{aligned} &e^{-fa}\sqrt{\psi a}\int\frac{e^{fx}dx}{(x-a)\sqrt{\psi x}}-e^{fx}\sqrt{\psi x}\int\frac{e^{-fa}da}{(a-x)\sqrt{\psi a}}\\ &\quad=\sum\sum\left[(p+p'+2)\gamma^{(p+p'+2)}+\frac{1}{2}(p-p')k^{(p+p'+2)}\right]\int\frac{e^{-fa}a^{p'}da}{\sqrt{\psi a}}\int\frac{e^{fx}x^pdx}{\sqrt{\psi x}}. \end{aligned}\]
Soit par exemple \(fx=x\) et \(\psi x=1-x^2\), on a
\[\gamma^{(p+p'+2)}=0,\quad\frac{1}{2}(p-p')k^{(p+p'+2)}=0,\]
donc
\[e^{-a}\sqrt{1-a^2}\int\frac{e^xdx}{(x-a)\sqrt{1-x^2}}=e^x\sqrt{1-x^2}\int\frac{e^{-a}da}{(a-x)\sqrt{1-a^2}}.\]
En écrivant \(-a\) au lieu de \(a\), on obtient
\[e^a\sqrt{1-a^2}\int\frac{e^xdx}{(x+a)\sqrt{1-x^2}}=e^x\sqrt{1-x^2}\int\frac{e^ada}{(a+x)\sqrt{1-a^2}};\]
en posant \(x=\sin\varphi\), et \(a=\sin\psi\), on trouve
\[\cos\psi e^{\sin\psi}\int\frac{e^{\sin\varphi}d\varphi}{\sin\varphi+\sin\psi}=\cos\varphi e^{\sin\varphi}\int\frac{e^{\sin\psi}d\psi}{\sin\psi+\sin\varphi},\]
les intégrales devant s'annuler pour \(\varphi=\frac{\pi}{2}\), \(\psi=\frac{\pi}{2}\).

Je vais maintenant faire une autre application des équations générales. Nous avons jusqu'à présent regardé \(x\) et \(a\) comme des indéterminées, sans nous occuper des valeurs spéciales de ces quantités qui simplifieraient les formules. Nous allons maintenant chercher de telles valeurs.

a) Considérons en premier lieu l'équation (5). Le premier membre de cette équation contient deux intégrales, mais comme chacune d'elles est multipliée par une quantité dépendant respectivement de \(a\) et de \(x\), il est clair qu'on peut donner à ces quantités des valeurs telles, que les intégrales disparaissent, ou l'une, ou toutes les deux, pourvu seulement que chacune des équations \(\frac{e^{-fa}}{\varphi a}=0\), \(e^{fx}\varphi x=0\), ait au moins deux racines différentes; car nous avons déjà supposé que les intégrales s'annulent pour des valeurs de \(x\) et de \(a\) qui satisfont à ces équations.

Supposons d'abord \(e^{fx}\varphi x=0\), nous aurons après avoir multiplié par \(e^{fa}\varphi a\), \NFolio{I}{53}\[\begin{gathered} \begin{aligned} \int\frac{e^{fx}\varphi x.dx}{x-a}&=e^{fa}\varphi a\sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int\frac{e^{-fa}a^{p'}da}{\varphi a}.\int e^{fx}\varphi x.x^pdx\\ &-e^{fa}\varphi a\sum\beta^{(p)}\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a}\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}} \end{aligned}\\ (x=x',\quad x=x'',\quad a=a'), \end{gathered}\tag{13}\]
les équations entre parenthèses indiquant les limites entre lesquelles les intégrales doivent être prises; ces limites doivent satisfaire aux équations
\[e^{fx'}\varphi x'=0,\quad e^{fx''}\varphi x''=0;\quad\frac{e^{-fa'}}{\varphi a'}=0.\]
De la formule précédente découle le théorème suivant:

”La valeur de l'intégrale \(\int\frac{e^{fx}\varphi x.dx}{x-a}\), entre des limites qui annulent la fonction \(e^{fx}\varphi x\) peut être exprimée par des intégrales des formes suivantes:
\[\int e^{fx}\varphi x.x^pdx,\quad\int\frac{e^{-fa}a^{p'}da}{\varphi a},\quad\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}},\quad\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a},\]
les intégrales par rapport à \(x\) étant prises entre les mêmes limites que la première intégrale.”

Ce théorème a cela de remarquable, que la même réduction est impossible, quand l'intégrale \(\int\frac{e^{fx}\varphi x.dx}{x-a}\) est prise entre des limites indéterminées. En posant \(fx=0\), on obtient
\[\begin{gathered} \int\frac{\varphi x.dx}{x-a}=-\varphi a\sum\beta^{(p)}\int\frac{da}{(a+\alpha^{(p)})\varphi a}.\int\frac{\varphi x.dx}{x+\alpha^{(p)}}\\ (x=x',\quad x=x'',\quad a=a'). \end{gathered}\tag{14}\]
Si l'on pose \(\varphi x=1\), on aura
\[\begin{gathered} \int\frac{e^{fx}dx}{x-a}=e^{fa}\sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int e^{-fa}a^{p'}da.\int e^{fx}x^pdx.\\ (x=x',\quad x=x'',\quad a=a'). \end{gathered}\tag{15}\]

Supposons maintenant qu'on donne en même temps à \(a\) une valeur qui annule la quantité \(\frac{e^{-fa}}{\varphi a}\), et soit \(a''\) cette valeur, la formule (13) donnera
\[\begin{gathered} \begin{aligned} &\sum\beta^{(p)}\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}}\\ &\quad\quad=\sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int\frac{e^{-fa}a^{p'}da}{\varphi a}.\int e^{fx}\varphi x.x^pdx. \end{aligned}\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{16}\] \NFolio{I}{54}En supposant \(fx=kx\), on en tire
\[\begin{gathered} \sum\beta^{(p)}\int\frac{e^{-ka}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^{kx}\varphi x.dx}{x+\alpha^{(p)}}=0\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{17}\]
En faisant \(k=0\), on obtient
\[\begin{gathered} \sum\beta^{(p)}\int\frac{da}{(a+\alpha^{(p)})\varphi a}.\int\frac{\varphi x.dx}{x+\alpha^{(p)}}=0\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{18}\]
Posons par exemple \(\varphi x=\sqrt{x^2-1}=\sqrt{(x-1)(x+1)}\), on a
\[\beta=\beta'=\frac{1}{2};\quad\alpha=-1,\quad\alpha'=1;\quad x'=1,\quad x''=-1;\quad a'=\infty,\quad a''=-\infty;\]
donc
\[\begin{gathered} \int\frac{da}{(a-1)\sqrt{a^2-1}}.\int\frac{dx\sqrt{x^2-1}}{x-1}+\int\frac{da}{(a+1)\sqrt{a^2-1}}.\int\frac{dx\sqrt{x^2-1}}{x+1}=0\\ (x'=1,\quad x''=-1;\quad a'=+\infty,\quad a''=-\infty), \end{gathered}\]
ce qui a lieu en effet, car on a
\[\begin{aligned} \int\frac{da}{(a-1)\sqrt{a^2-1}}&=-\sqrt{\frac{a+1}{a-1}}=0\quad(a'=+\infty,\quad a''=-\infty),\\ \int\frac{da}{(a+1)\sqrt{a^2-1}}&=-\Sic{M0019}\sqrt{\frac{a-1}{a+1}}=0\quad(a'=+\infty,\quad a''=-\infty). \end{aligned}\]

Si dans la formule (16) on fait \(\varphi x=1\), on obtient
\[\begin{gathered} \sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int e^{-fa}a^{p'}da.\int e^{fx}x^pdx=0\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{19}\]

b) Considérons en second lieu la formule (4). En supposant \(e^{fx}\varphi x.\psi x=0\), on trouve après avoir multiplié par \(e^{fa}\varphi a\)
\[\begin{gathered} \int\frac{e^{fx}\varphi x.dx}{x-a}=e^{fa}\varphi a\sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{\varphi a.\psi a}.\int e^{fx}\varphi x.x^pdx\\ (x=x',\quad x=x'';\quad a=a'), \end{gathered}\tag{20}\]
où l'on a
\[e^{fx'}\varphi x'.\psi x'=0,\quad e^{fx''}\varphi x''.\psi x''=0,\quad\frac{e^{-fa'}}{\varphi a'}=0.\] \NFolio{I}{55}Cette formule se traduit en théorème comme suit:

”La valeur de l'intégrale \(\int\frac{e^{fx}\varphi x.dx}{x-a}\), prise entre des limites qui annulent la quantité \(e^{fx}\varphi x.\psi x\), peut être exprimée par des intégrales de ces formes: \(\int\frac{e^{-fa}a^{p'}da}{\varphi a.\psi a}\), \(\int e^{fx}\varphi x.x^pdx\).”

Pour des valeurs indéterminées de \(x\) au contraire, cette réduction de \(\int\frac{e^{fx}\varphi x.dx}{x-a}\) est impossible.

En faisant \(\beta=\beta'=\ldots=\beta^{(n)}=m\), on obtient la formule suivante
\[\begin{gathered} \int\frac{e^{fx}(\psi x)^mdx}{x-a}=e^{fa}(\psi a)^m\sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{(\psi a)^{m+1}}.\int e^{fx}(\psi x)^mx^pdx\\ (x=x',\quad x=x'';\quad a=a'), \end{gathered}\tag{21}\]
où
\[\psi x=(x+\alpha)(x+\alpha')\ldots(x+\alpha^{(n)}).\]
Si de plus on suppose \(fx=0\), on obtient
\[\begin{gathered} \int\frac{(\psi x)^mdx}{x-a}=(\psi a)^m\sum\sum\varphi(p,p')\int\frac{a^{p'}da}{(\psi a)^{m+1}}.\int(\psi x)^mx^pdx\\ (x=x',\quad x=x'';\quad a=a'). \end{gathered}\tag{22}\]

On a donc le théorème suivant, qui n'est qu'un cas spécial du précédent:

”La valeur de l'intégrale \(\int\frac{(\psi x)^mdx}{x-a}\), prise entre des limites qui satisfont à l'équation \((\psi x)^{m+1}=0\), peut être exprimée par des intégrales des formes \(\int\frac{a^{p'}da}{(\psi a)^{m+1}}\), \(\int(\psi x)^mx^pdx\), \(\psi x\) étant une fonction entière de \(x\).”

En faisant \(m=-\frac{1}{2}\), on obtient
\[\begin{gathered} \int\frac{dx}{(x-a)\sqrt{\psi x}}=\frac{1}{2\sqrt{\psi a}}\sum\sum(p-p')k^{(p+p'+2)}\int\frac{a^{p'}da}{\sqrt{\psi a}}.\int\frac{x^pdx}{\sqrt{\psi x}}\\ (x=x',\quad x=x'';\quad a=a'), \end{gathered}\tag{23}\]
d'où le théorème suivant:

”La valeur de l'intégrale \(\int\frac{dx}{(x-a)\sqrt{\psi x}}\), prise entre des limites qui annulent \NFolio{I}{56}la fonction \(\psi x\), peut être exprimée par des intégrales de la forme \(\int\frac{x^pdx}{\sqrt{\psi x}}\).”

Faisons par exemple \(\psi x=(1-x^2)(1-\alpha x^2)\), nous aurons \(x'=1\), \(x'=-1\), \(x'=\sqrt{\frac{1}{\alpha}}\), \(x'=-\sqrt{\frac{1}{\alpha}}\); \(a'=1\), \(-1\), \(\sqrt{\frac{1}{\alpha}}\), \(-\sqrt{\frac{1}{\alpha}}\); donc
\[\begin{gathered} \begin{aligned} &\sqrt{(1-a^2)(1-\alpha a^2)}\int\frac{dx}{(x-a)\sqrt{(1-x^2)(1-\alpha x^2)}}\\ &\quad\quad=\alpha\int\frac{da}{\sqrt{(1-a^2)(1-\alpha a^2)}}.\int\frac{x^2dx}{\sqrt{(1-x^2)(1-\alpha x^2)}}\\ &\quad\quad-\alpha\int\frac{a^2da}{\sqrt{(1-a^2)(1-\alpha a^2)}}.\int\frac{dx}{\sqrt{(1-x^2)(1-\alpha x^2)}} \end{aligned}\\ \left(x=1,\quad x=-1;\quad a=\pm1,\quad\pm\sqrt{\frac{1}{\alpha}}\right)\\ \left(x=1,\quad x=\pm\sqrt{\frac{1}{\alpha}};\quad a=\pm1,\quad\pm\sqrt{\frac{1}{\alpha}}\right)\\ \left(x=-1,\quad x=\pm\sqrt{\frac{1}{\alpha}};\quad a=\pm1,\quad\pm\sqrt{\frac{1}{\alpha}}\right)\\ \left(x=\sqrt{\frac{1}{\alpha}},\quad x=-\sqrt{\frac{1}{\alpha}};\quad a=\pm1,\quad\pm\sqrt{\frac{1}{\alpha}}\right). \end{gathered}\]
Si dans la formule (22) on suppose \(\psi x=1-x^{2n}\), on trouve
\[\begin{gathered} \int\frac{(1-x^{2n})^mdx}{x-a}=(1-a^{2n})^m\sum\sum\varphi(p,p')\int(1-x^{2n})^mx^pdx.\int\frac{a^{p'}da}{(1-a^{2n})^{m+1}}\\ (x=1,\quad x=-1,\quad a=1), \end{gathered}\]
où \(m+1\) doit être moindre que l'unité, c'est-à-dire que \(m<0\). On a
\[\varphi(p,p')=\left(p+1+m(p+p'+2)\right)k^{(p+p'+2)}:\]
puisque \(k^{(p+p'+2)}=0\), à moins que \(p+p'+2=2n\), et comme \(k^{2n\Sic{M0022}}=-1\), on en tire
\[\varphi(p,p')=-(p+1+2mn).\]
L'intégrale \(\int(1-x^{2n})^mx^pdx\) peut être exprimée par la fonction \(\Gamma\). On a en effet \NFolio{I}{57}\[\int_{+1}^{-1}(1-x^{2n})^mx^pdx=-\int_0^1(1-x^{2n})^mx^pdx+\int_0^{-1}(1-x^{2n})^mx^pdx.\]
Mais on a
\[\int_0^{-1}(1-x^{2n})^mx^pdx=(-1)^{p+1}\int_0^1(1-x^{2n})^mx^pdx,\]
comme on le voit en mettant \(-x\) au lieu de \(x\). Donc
\[\int_{+1}^{-1}(1-x^{2n})^mx^pdx=\left((-1)^{p+1}-1\right)\int_0^1(1-x^{2n})^mx^pdx,\]
c'est-à-dire qu'on a
\[\begin{aligned} &\int_{+1}^{-1}(1-x^{2n})^mx^{2p}dx=-2\int_0^1(1-x^{2n})\Sic{M0025}x^{2p}dx,\\ &\int_{+1}^{-1}(1-x^{2n})^mx^{2p+1}dx=0. \end{aligned}\]
Or on déduit aisément d'une formule connue (\emph{Legendre} Exercices de calcul intégral t. I p. 279) l'équation suivante
\[\int_0^1(1-x^{2n})^mx^{2p}dx=\frac{\Gamma(m+1)\Gamma\left(\frac{1+2p}{2n}\right)}{2n\Gamma\left(m+1+\frac{1+2p}{2n}\right)};\]
on a donc
\[\int_{+1}^{-1}(1-x^{2n})^mx^{2p}dx=-\frac{\Gamma(m+1)\Gamma\left(\frac{1+2p}{2n}\right)}{n\Gamma\left(m+1+\frac{1+2p}{2n}\right)}.\]
En substituant cette valeur, et écrivant ensuite \(-m\) pour \(m\), on obtient
\[\begin{gathered} \int\frac{dx}{(x-a)(1-x^{2n})^m}=\frac{\Gamma(-m+1)}{n(1-a^{2n})^m}\sum(2p+1-2mn)\frac{\Gamma\left(\frac{1+2p}{2n}\right)}{\Gamma\left(-m+1+\frac{1+2p}{2n}\right)}\int\frac{a^{2n-2p-2}da}{(1-a^{2n})^{1-m}}\\ (x=1,\quad x=-1;\quad a=1). \end{gathered}\tag{24}\]
Si l'on fait \(m=\frac{1}{2}\), on trouve
\[\begin{gathered} \int\frac{dx}{(x-a)\sqrt{1-x^{2n}}}=\frac{\Gamma(\frac{1}{2})}{n\sqrt{1-a^{2n}}}\sum(2p+1-n)\frac{\Gamma\left(\frac{1+2p}{2n}\right)}{\Gamma\left(\frac{1}{2}+\frac{1+2p}{2n}\right)}\int\frac{a^{2n-2p-2}da}{\sqrt{1-a^{2n}}}\\ (x=1,\quad x=-1;\quad a=1,\quad a=a). \end{gathered}\] \NFolio{I}{58}Par exemple si \(n=3\), on trouve
\[\begin{gathered} \int\frac{dx}{(x-a)\sqrt{1-x^6}}=-\frac{2}{3}\frac{\Gamma(\frac{1}{2})\Gamma(\frac{1}{6})}{\Gamma(\frac{2}{3})\sqrt{1-a^6}}\int\frac{a^4da}{\sqrt{1-a^6}}+\frac{2}{3}\frac{\Gamma(\frac{1}{2})\Gamma(\frac{5}{6})}{\Gamma(\frac{4}{3})\sqrt{1-a^6}}\int\frac{da}{\sqrt{1-a^6}}\\ (x=1,\quad x=-1;\quad a=1). \end{gathered}\]
Or on a \(\Gamma(\frac{1}{2})=\sqrt{\pi}\), en substituant cette valeur on obtient
\[\begin{gathered} \int\frac{dx}{(x-a)\sqrt{1-x^6}}=-\frac{2}{3}\frac{\sqrt{\pi}}{\sqrt{1-a^6}}\frac{\Gamma(\frac{1}{6})}{\Gamma(\frac{2}{3})}\int\frac{a^4da}{\sqrt{1-a^6}}+\frac{2}{3}\frac{\sqrt{\pi}}{\sqrt{1-a^6}}\frac{\Gamma(\frac{5}{6})}{\Gamma(\frac{4}{3})}\int\frac{da}{\sqrt{1-a^6}}\\ (x=1,\quad x=-1;\quad a=1). \end{gathered}\]

Dans ce qui précède nous avons supposé \(e^{fx}\varphi x.\psi x=0\); supposons maintenant qu'on ait en même temps \(\frac{e^{-fa}}{\varphi a}=0\), et désignons par \(a''\) une valeur de \(a\) qui satisfait à cette condition. L'équation (4) devient dans ce cas:
\[\begin{gathered} \sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{\varphi a.\psi a}.\int e^{fx}\varphi x.x^pdx=0\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{25}\]
Si \(fx=0\), on a
\[\begin{gathered} \sum\sum\varphi(p,p')\int\frac{a^{p'}da}{\varphi a.\psi a}.\int\varphi x.x^pdx=0\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{26}\]

Supposons que \(\beta\), \(\beta'\), \(\beta''\ldots\) soient négatifs, mais que leurs valeurs absolues soient moindres que l'unité, nous aurons \(\varphi x.\psi x=0\) pour \(x=-\alpha^{(p)}\), et \(\frac{1}{\varphi a}=0\) pour \(a=-\alpha^{(q)}\). On obtient ainsi la formule suivante
\[\begin{gathered} \sum\sum\varphi(p,p')\int\frac{a^{p'}da}{\psi a}.\int\frac{x^pdx}{\varphi x}=0\\ (x=-\alpha^{(p)},\quad x=-\alpha^{(p')};\quad a=-\alpha^{(q)},\quad a=-\alpha^{(q')}), \end{gathered}\tag{27}\]
où l'on a fait
\[\begin{aligned} \varphi x&=(x+\alpha)^\beta(x+\alpha')^{\beta'}(x+\alpha'')^{\beta''}\ldots\\ \psi a&=(a+\alpha)^{1-\beta}(a+\alpha')^{1-\beta'}(a+\alpha'')^{1-\beta''}\ldots, \end{aligned}\]
\(\beta\), \(\beta'\), \(\beta''\ldots\) étant positifs et moindres que l'unité. \NFolio{I}{59}En faisant \(\beta=\beta'=\beta''=\cdots=\frac{1}{2}\), on obtient
\[\begin{gathered} \sum\sum(p-p')k^{(p+p'+2)}\int\frac{a^{p'}da}{\sqrt{\varphi a}}.\int\frac{x^pdx}{\sqrt{\varphi x}}=0\\ (x=-\alpha^{(p)},\quad x=-\alpha^{(p')};\quad a=-\alpha^{(q)},\quad a=-\alpha^{(q')}). \end{gathered}\tag{28}\]
Dans cette formule on a
\[\varphi x=(x+\alpha)(x+\alpha')(x+\alpha'')\cdots=k+k'x+k''x^2+\cdots\]

Par exemple si l'on pose \(\varphi x=(1-x)(1+x)(1-cx)(1+cx)\), on a \(\alpha=1\), \(\alpha'=-1\), \(\alpha''=\frac{1}{c}\), \(\alpha'''=-\frac{1}{c}\), donc
\[\begin{gathered} \int\frac{da}{\sqrt{(1-a^2)(1-c^2a^2)}}.\int\frac{x^2dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\int\frac{a^2da}{\sqrt{(1-a^2)(1-c^2a^2)}}.\int\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\\ \begin{array}{ll} (x=1,\quad x=-1;\quad a=1,\quad a=-1)&\text{(1)}\\ \left(x=1,\quad x=-1;\quad a=1,\quad a=\frac{1}{c}\right)&\text{(2)}\\ \left(x=1,\quad x=-1;\quad a=1,\quad a=-\frac{1}{c}\right)&\text{(3)}\\ \left(x=1,\quad x=-1;\quad a=\frac{1}{c},\quad a=-\frac{1}{c}\right)&\text{(4)}\\ \left(x=1,\quad x=\frac{1}{c};\quad a=1,\quad a=\frac{1}{c}\right)&\text{(5)}\\ \left(x=1,\quad x=\frac{1}{c};\quad a=1,\quad a=-\frac{1}{c}\right)&\text{(6)}\\ \left(x=1,\quad x=\frac{1}{c};\quad a=\frac{1}{c},\quad a=-\frac{1}{c}\right)&\text{(7)}\\ \left(x=\frac{1}{c},\quad x=-\frac{1}{c};\quad a=\frac{1}{c},\quad a=-\frac{1}{c}\right)&\text{(8)} \end{array} \end{gathered}\]
Désignons par \(Fx\) la valeur de l'intégrale \(\int\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\) prise depuis \(x=0\), et par \(Ex\) celle de \(\int\frac{x^2dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\) depuis \(x=0\), nous aurons
\[\begin{aligned} \int_\alpha^{\alpha'}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}&=F\alpha'-F\alpha,\\ \int_\alpha^{\alpha'}\frac{x^2dx}{\sqrt{(1-x^2)(1-c^2x^2)}}&=E\alpha'-E\alpha. \end{aligned}\] \NFolio{I}{60}En substituant ces valeurs, on aura la formule suivante
\[F(1)E\left(\frac{1}{c}\right)=E(1)F\left(\frac{1}{c}\right).\]
On n'obtient pas d'autres relations quel que soit le système de limites qu'on emploie, excepté seulement les systèmes qui donnent des identités, savoir le 1\textsuperscript{er}, le 5\textsuperscript{ième} et le 8\textsuperscript{ième}.

Si l'on désigne en général par \(F(p,x)\) la valeur de l'intégrale \(\int\frac{x^pdx}{\sqrt{\varphi x}}\) prise d'une limite inférieure arbitraire, on a
\[\int_\alpha^{\alpha'}\frac{x^pdx}{\sqrt{\varphi x}}=F(p,\alpha')-F(p,\alpha).\]
En substituant cette valeur dans la formule (28), on obtient la suivante:
\[\begin{aligned} &\sum\sum(p-p')k^{(p+p'+2)}F(p,\alpha)F(p',\alpha')+\sum\sum(p-p')k^{(p+p'+2)}F(p,\alpha'')F(p',\alpha''')\\ &=\sum\sum(p-p')k^{(p+p'+2)}F(p,\alpha)F(p',\alpha''')+\sum\sum(p-p')k^{(p+p'+2)}F(p,\alpha'')F(p',\alpha'). \end{aligned}\tag{29}\]
De cette formule on peut en déduire beaucoup d'autres plus spéciales en supposant \(\varphi x\) paire ou impaire, mais pour ne pas m'étendre trop au long je les passe sous silence.

Il faut se rappeler que \(\alpha\), \(\alpha'\), \(\alpha''\), \(\alpha'''\) peuvent désigner des racines quelconques de l'équation \(\varphi x=0\). On peut aussi supposer \(\alpha=\alpha'\), \(\alpha''=\alpha'''\).

\PaperStart{I-6}{2}{I, VI. Fonctions de deux quantités variables}{1}
\NFolio{I}{61}\PaperNo{VI.}
\PaperTitle{RECHERCHE DES FONCTIONS DE DEUX QUANTITÉS VARIABLES INDÉPENDANTES \(x\) ET \(y\), TELLES QUE \(f(x,y)\), QUI ONT LA PROPRIÉTÉ QUE \(f(z,f(x,y))\) EST UNE FONCTION SYMÉTRIQUE DE \(z\), \(x\) ET \(y\).}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. I, Berlin 1826.}
\ShortRule
Si l'on désigne p. ex. les fonctions \(x+y\) et \(xy\) par \(f(x,y)\), on a pour la première, \(f(z,f(x,y))=z+f(x,y)=z+x+y\), et pour la seconde, \(f(z,f(x,y))=zf(x,y)=zxy\). La fonction \(f(x,y)\) a donc dans l'un et l'autre cas la propriété remarquable que \(f(z,f(x,y))\) est une fonction symétrique des trois variables indépendantes \(z\), \(x\) et \(y\). Je vais chercher dans ce mémoire la forme générale des fonctions qui jouissent de cette propriété.

L'équation fondamentale est celle-ci:
\[f(z,f(x,y))=\text{une fonction symétrique de } x, y \text{ et } z.\tag{1}\]

Une fonction symétrique reste la même lorsqu'on y échange entre elles d'une manière quelconque, les quantités variables dont elle dépend. On a donc les équations suivantes:
\[\begin{aligned} f(z,f(x,y))&=f(z,f(y,x)),\\ f(z,f(x,y))&=f(x,f(z,y)),\\ f(z,f(x,y))&=f(x,f(y,z)),\\ f(z,f(x,y))&=f(y,f(x,z)),\\ f(z,f(x,y))&=f(y,f(z,x)). \end{aligned}\tag{2}\] \NFolio{I}{62}La première équation ne peut avoir lieu à moins qu'on n'ait
\[f(x,y)=f(y,x),\]
c'est-à-dire que \(f(x,y)\) doit être une fonction symétrique de \(x\) et \(y\). Par cette raison les équations (2) se réduisent aux deux suivantes:
\[\begin{aligned} f(z,f(x,y))&=f(x,f(y,z)),\\ f(z,f(x,y))&=f(y,f(z,x)). \end{aligned}\tag{3}\]
Soit pour abréger \(f(x,y)=r\), \(f(y,z)=v\), \(f(z,x)=s\), on aura
\[f(z,r)=f(x,v)=f(y,s).\tag{4}\]
En différentiant successivement par rapport à \(x\), \(y\), \(z\), on aura
\[\begin{aligned} f'r\frac{dr}{dx}&=f's\frac{ds}{dx},\\ f'v\frac{dv}{dy}&=f'r\frac{dr}{dy},\\ f's\frac{ds}{dz}&=f'v\frac{dv}{dz}. \end{aligned}\]
Si l'on multiplie ces équations membre à membre et qu'on divise les produits par \(f'r.f'v.f's\), on obtiendra cette équation
\[\frac{dr}{dx}\frac{dv}{dy}\frac{ds}{dz}=\frac{dr}{dy}\frac{dv}{dz}\frac{ds}{dx}\tag{5}\]
ou bien
\[\frac{dr}{dx}\frac{\frac{dv}{dy}}{\frac{dv}{dz}}=\frac{dr}{dy}\frac{\frac{ds}{dx}}{\frac{ds}{dz}}.\]
Si l'on fait \(z\) invariable, \(\frac{dv}{dy}:\frac{dv}{dz}\) se réduira à une fonction de \(y\) seule. Soit \(\varphi y\) cette fonction, on aura en même temps \(\frac{ds}{dx}:\frac{ds}{dz}=\varphi x\); car \(s\) est la même fonction de \(z\) et \(x\) que \(v\) l'est de \(z\) et \(y\). Donc
\[\frac{dr}{dx}\varphi y=\frac{dr}{dy}\varphi x.\tag{6}\]
On en tirera, en intégrant, la valeur générale de \(r\),
\[r=\psi(\int\varphi x.dx+\int\varphi y.dy),\] \NFolio{I}{63}\(\psi\) étant une fonction arbitraire. En écrivant pour abréger \(\varphi x\) pour \(\int\varphi xdx\), et \(\varphi y\) pour \(\int\varphi ydy\), on aura
\[r=\psi(\varphi x+\varphi y),\quad\text{ou}\quad f(x,y)=\psi(\varphi x+\varphi y).\tag{7}\]
Voilà donc la forme que doit avoir la fonction cherchée. Mais elle ne peut pas dans toute sa généralité satisfaire à l'équation (4). En effet l'équation (5), qui donne la forme de la fonction \(f(x,y)\), est beaucoup plus générale que l'équation (4), à laquelle elle doit satisfaire. Il s'agit donc des restrictions auxquelles l'équation générale est assujettie. On a
\[f(z,r)=\psi(\varphi z+\varphi r).\]
Or \(r=\psi(\varphi x+\varphi y)\), donc
\[f(z,r)=\psi(\varphi z+\varphi\psi(\varphi x+\varphi y)).\]
Cette expression doit être symétrique par rapport à \(x\), \(y\) et \(z\). Donc
\[\varphi z+\varphi\psi(\varphi x+\varphi y)=\varphi x+\varphi\psi(\varphi y+\varphi z).\]
Soit \(\varphi z=0\) et \(\varphi y=0\), on aura
\[\varphi\psi\varphi x=\varphi x+\varphi\psi(0)=\varphi x+c,\]
donc en faisant \(\varphi x=p\),
\[\varphi\psi p=p+c.\]
En désignant donc par \(\varphi_1\) la fonction inverse de celle qui est exprimée par \(\varphi\), de sorte que
\[\varphi\varphi_1x=x,\]
on trouvera
\[\psi p=\varphi_1(p+c).\]

La forme générale de la fonction cherchée \(f(x,y)\) sera donc
\[f(x,y)=\varphi_1(c+\varphi x+\varphi y),\]
et cette fonction a en effet la propriété demandée. On tire de là
\[\varphi f(x,y)=c+\varphi x+\varphi y\]
ou, en mettant \(\psi x-c\) à la place de \(\varphi x\), et par conséquent \(\psi y-c\) à la place de \(\varphi y\) et \(\psi f(x,y)-c\) à la place de \(\varphi f(x,y)\),
\[\psi f(x,y)=\psi x+\psi y.\] \NFolio{I}{64}Cela donne le théorème suivant:

\emph{Lorsqu'une fonction \(f(x,y)\) de deux quantités variables indépendantes \(x\) et \(y\) a la propriété que \(f(z,f(x,y))\) est une fonction symétrique de \(x\), \(y\) et \(z\), il y aura toujours une fonction \(\psi\) pour laquelle on a}
\[\psi f(x,y)=\psi x+\psi y.\]

La fonction \(f(x,y)\) étant donnée, on trouvera aisément la fonction \(\psi x\). En effet on aura en différentiant l'équation ci-dessus, par rapport à \(x\) et par rapport à \(y\), et faisant pour abréger \(f(x,y)=r\)
\[\begin{aligned} \psi'r\frac{dr}{dx}&=\psi'x,\\ \psi'r\frac{dr}{dy}&=\psi'y, \end{aligned}\]
donc en éliminant \(\psi'r\),
\[\frac{dr}{dy}\psi'x=\frac{dr}{dx}\psi'y,\]
d'où
\[\psi'x=\psi'y\frac{\frac{dr}{dx}}{\frac{dr}{dy}}.\]
Multipliant donc par \(dx\) et intégrant, on aura
\[\psi x=\psi'y\int\frac{\frac{dr}{dx}}{\frac{dr}{dy}}dx.\]

Soit par exemple
\[r=f(x,y)=xy,\]
il se trouvera une fonction \(\psi\) pour laquelle
\[\psi(xy)=\psi x+\psi y.\]
Comme \(r=xy\), on a \(\frac{dr}{dx}=y\), \(\frac{dr}{dy}=x\), donc
\[\psi x=\psi'y\int\frac{y}{x}dx=y\psi'y.\log cx,\]
ou, puisque la quantité \(y\) est supposée constante,
\[\psi x=a\log cx.\] \NFolio{I}{65}Cela donne \(\psi y=a\log cy\), \(\psi(xy)=a\log cxy\); on doit donc avoir:
\[a\log cxy=a\log cx+a\log cy,\]
ce qui a effectivement lieu pour \(c=1\).

Par un procédé semblable au précédent, on peut en général trouver des fonctions de deux quantités variables, qui satisfassent à des équations données à trois variables. En effet, par des différentiations successives par rapport aux différentes quantités variables, on trouvera des équations, desquelles on peut éliminer autant de fonctions inconnues qu'on voudra, jusqu'à ce qu'on soit parvenu à une équation qui ne contienne qu'une seule fonction inconnue. Cette équation sera une équation différentielle partielle à deux variables indépendantes. L'expression que donne cette équation contiendra donc un certain nombre de fonctions arbitraires d'une seule quantité variable. Lorsque les fonctions inconnues trouvées de cette manière seront substituées dans l'équation donnée, on trouvera une équation entre plusieurs fonctions d'une seule quantité variable. Pour trouver ces fonctions, on doit différentier de nouveau et l'on parviendra ainsi à des équations différentielles ordinaires, au moyen desquelles on trouvera les fonctions, qui ne sont plus arbitraires. De cette manière on trouvera la forme de toutes les fonctions inconnues, à moins qu'il ne soit impossible de satisfaire à l'équation donnée.

\PaperStart{I-7}{2}{I, VII. L'impossibilité de la résolution algébrique (1826)}{1}
\NFolio{I}{66}\PaperNo{VII.}
\PaperTitle{DÉMONSTRATION DE L'IMPOSSIBILITÉ DE LA RÉSOLUTION ALGÉBRIQUE DES ÉQUATIONS GÉNÉRALES QUI PASSENT LE QUATRIÈME DEGRÉ.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 1, Berlin 1826.}
\ShortRule
On peut, comme on sait, résoudre les équations générales jusqu'au quatrième degré, mais les équations d'un degré plus élevé, seulement dans des cas particuliers, et, si je ne me trompe, on n'a pas encore répondu d'une manière satisfaisante à la question: ”Est-il possible de résoudre en général les équations qui passent le quatrième degré?” Ce mémoire a pour but de répondre à cette question.

Résoudre algébriquement une équation ne veut dire autre chose, que d'exprimer ses racines par des fonctions algébriques des coefficiens. Il faut donc considérer d'abord la forme générale des fonctions algébriques, et chercher ensuite s'il est possible de satisfaire à l'équation donnée, en mettant l'expression d'une fonction algébrique au lieu de l'inconnue.

\Head{\SecMark{I-7-s7}{§ I. Sur la forme générale des fonctions algébriques.}§ I.}
\Head{\emph{Sur la forme générale des fonctions algébriques.}}
Soient \(x'\), \(x''\), \(x'''\ldots\) un nombre fini de quantités quelconques. On dit que \(v\) est une fonction \emph{algébrique} de ces quantités, s'il est possible d'exprimer \(v\) en \(x'\), \(x''\), \(x'''\ldots\) à l'aide des opérations suivantes: 1) par l'addition; 2) par la multiplication, soit de quantités dépendant de \(x'\), \(x''\), \(x'''\ldots\), soit de quantités qui n'en dépendent pas; 3) par la division; 4) par l'extraction de racines d'indices premiers. Parmi ces opérations \NFolio{I}{67}nous n'avons pas compté la soustraction, l'élévation à des puissances entières et l'extraction de racines de degrés composés, car elles sont évidemment comprises dans les quatre opérations mentionnées.

Lorsque la fonction \(v\) peut se former par les trois premières des opérations ci-dessus, elle est dite \emph{algébrique et rationnelle}, ou seulement \emph{rationnelle}; et si les deux premières opérations sont seules nécessaires, elle est dite \emph{algébrique, rationnelle et entière}, ou seulement \emph{entière}.

Soit \(f(x',x'',x'''\ldots)\) une fonction quelconque qui peut s'exprimer par la somme d'un nombre fini de termes de la forme
\[Ax'^{m_1}x''^{m_2}\ldots\]
où \(A\) est une quantité indépendante de \(x'\), \(x''\) etc. et où \(m_1\), \(m_2\) etc. désignent des nombres entiers positifs; il est clair que les deux premières opérations ci-dessus sont des cas particuliers de l'opération désignée par \(f(x',x'',x'''\ldots)\). On peut donc considérer les fonctions entières, suivant leur définition, comme résultant d'un nombre limité de répétitions de cette opération. En désignant par \(v'\), \(v''\), \(v'''\) etc. plusieurs fonctions des quantités \(x'\), \(x''\)\Sic{M0029} \(x'''\ldots\) de la même forme que \(f(x',x''\ldots)\), la fonction \(f(v',v''\ldots)\) sera évidemment de la même forme que \(f(x',x''\ldots)\). Or \(f(v',v''\ldots)\) est l'expression générale des fonctions qui résultent de l'opération \(f(x',x''\ldots)\) deux fois répétée. On trouvera donc toujours le même résultat en répétant cette opération autant de fois qu'on voudra. Il suit de là, que toute fonction entière de plusieurs quantités \(x'\), \(x''\ldots\) peut être exprimée par une somme de plusieurs termes de la forme \(Ax'^{m_1}x''^{m_2}\ldots\)

Considérons maintenant les fonctions rationnelles. Lorsque \(f(x',x''\ldots)\) et \(\varphi(x',x''\ldots)\) sont deux fonctions entières, il est évident, que les trois premières opérations sont des cas particuliers de l'opération désignée par
\[\frac{f(x',x''\ldots)}{\varphi(x',x''\ldots)}.\]
On peut donc considérer une fonction rationnelle comme le résultat de la répétition de cette opération. Si l'on désigne par \(v'\), \(v''\), \(v'''\) etc. plusieurs fonctions de la forme \(\frac{f(x',x''\ldots)}{\varphi(x',x''\ldots)}\), on voit aisément que la fonction \(\frac{f(v',v''\ldots)}{\varphi(v',v''\ldots)}\) peut être réduite à la même forme. Il suit de là, que toute fonction rationnelle de plusieurs quantités \(x'\), \(x''\ldots\) peut toujours être réduite à la forme
\[\frac{f(x',x''\ldots)}{\varphi(x',x''\ldots)},\]
où le numérateur et le dénominateur sont des fonctions entières.

\NFolio{I}{68}Enfin nous allons chercher la forme générale des fonctions algébriques. Désignons par \(f(x',x''\ldots)\) une fonction rationnelle quelconque, il est clair que toute fonction algébrique peut être composée à l'aide de l'opération désignée par \(f(x',x''\ldots)\) combinée avec l'opération \(\sqrt[m]{r}\), où \(m\) est un nombre premier. Donc, si \(p'\), \(p''\ldots\) sont des fonctions rationnelles de \(x'\), \(x''\ldots\),
\[p_1=f(x',x''\ldots\sqrt[n']{p'},\sqrt[n'']{p''}\ldots)\]
sera la forme générale des fonctions algébriques de \(x'\), \(x''\ldots\), dans lesquelles l'opération exprimée par \(\sqrt[m]{r}\) affecte seulement des fonctions rationnelles. Les fonctions de la forme \(p_1\) seront dites fonctions algébriques \emph{du premier ordre}. En désignant par \(p_1'\), \(p_1''\ldots\) plusieurs quantités de la forme \(p_1\), l'expression
\[p_2=f(x',x''\ldots\sqrt[n']{p'},\sqrt[n'']{p''}\ldots\sqrt[n_1']{p_1'},\sqrt[n_1'']{p_1''}\ldots)\]
sera la forme générale des fonctions algébriques de \(x'\), \(x''\ldots\), dans lesquelles l'opération \(\sqrt[m]{r}\) affecte seulement des fonctions rationnelles, et des fonctions algébriques du premier ordre. Les fonctions de la forme \(p_2\) seront dites fonctions algébriques \emph{du deuxième ordre}. De la même manière l'expression
\[p_3=f(x',x''\ldots\sqrt[n']{p'},\sqrt[n'']{p''}\ldots\sqrt[n_1']{p_1'},\sqrt[n_1'']{p_1''},\ldots\sqrt[n_2']{p_2'},\sqrt[n_2'']{p_2''}\ldots),\]
dans laquelle \(p_2'\), \(p_2''\ldots\) sont des fonctions du deuxième ordre, sera la forme générale des fonctions algébriques de \(x'\), \(x''\ldots\), dans lesquelles l'opération \(\sqrt[m]{r}\) n'affecte que des fonctions rationnelles, et des fonctions algébriques du premier et du deuxième ordre.

En continuant de cette manière, on obtiendra des fonctions algébriques du troisième, du quatrième \(\ldots\) du \(\mu\)\textsuperscript{\emph{ième}} ordre, et il est clair, que l'expression des fonctions du \(\mu\)\textsuperscript{\emph{ième}} ordre, sera l'expression \emph{générale} des fonctions algébriques.

Donc en désignant par \(\mu\) l'ordre d'une fonction algébrique quelconque et par \(v\) la fonction même, on aura
\[v=f(r',r''\ldots\sqrt[n']{p'},\sqrt[n'']{p''}\ldots),\] \NFolio{I}{69}où \(p'\), \(p''\ldots\) sont des fonctions de l'ordre \(\mu-1\); \(r'\), \(r''\ldots\) des fonctions de l'ordre \(\mu-1\) ou des ordres moins élevés, et \(n'\), \(n''\ldots\) des nombres premiers; \(f\) désigne toujours une fonction rationnelle des quantités comprises entre les parenthèses.

On peut évidemment supposer qu'il est impossible d'exprimer l'une des quantités \(\sqrt[n']{p'}\), \(\sqrt[n'']{p''}\ldots\) par une fonction rationnelle des autres et des quantités \(r'\), \(r''\ldots\); car dans le cas contraire, la fonction \(v\) aurait cette forme plus simple,
\[v=f(r',r''\ldots\sqrt[n']{p'},\sqrt[n'']{p''}\ldots),\]
où le nombre des quantités \(\sqrt[n']{p'}\), \(\sqrt[n'']{p''}\ldots\) serait diminué au moins d'une unité. En réduisant de cette manière l'expression de \(v\) autant que possible, on parviendrait, ou à une expression irréductible, ou à une expression de la forme
\[v=f(r',r'',r'''\ldots);\]
mais cette fonction serait seulement de l'ordre \(\mu-1\), tandis que \(v\) doit être du \(\mu\)\textsuperscript{\emph{ième}} ordre, ce qui est une contradiction.

Si dans l'expression de \(v\) le nombre des quantités \(\sqrt[n']{p'}\), \(\sqrt[n'']{p''}\ldots\) est égal à \(m\), nous dirons que la fonction \(v\) est du \(\mu\)\textsuperscript{\emph{ième}} \emph{ordre} et du \(m\)\textsuperscript{\emph{ième}} \emph{degré}. On voit donc qu'une fonction de l'ordre \(\mu\) et du degré \(0\) est la même chose qu'une fonction de l'ordre \(\mu-1\), et qu'une fonction de l'ordre \(0\) est la même chose qu'une fonction rationnelle.

Il suit de là, qu'on peut poser
\[v=f(r',r''\ldots\sqrt[n]{p}),\]
où \(p\) est une fonction de l'ordre \(\mu-1\), mais \(r'\), \(r''\ldots\) des fonctions du \(\mu\)\textsuperscript{\emph{ième}} ordre et tout au plus du degré \(m-1\), et qu'on peut toujours supposer qu'il est impossible d'exprimer \(\sqrt[n]{p}\) par une fonction rationnelle de ces quantités.

Dans ce qui précède nous avons vu qu'une fonction rationnelle de plusieurs quantités peut toujours être réduite à la forme
\[\frac{s}{t},\]
où \(s\) et \(t\) sont des fonctions entières des mêmes quantités variables. On \NFolio{I}{70}conclut de là que \(v\) peut toujours être exprimé comme il suit,
\[v=\frac{\varphi(r',r''\ldots\sqrt[n]{p})}{\tau(r',r''\ldots\sqrt[n]{p})},\]
où \(\varphi\) et \(\tau\) désignent des fonctions entières des quantités \(r'\), \(r''\ldots\) et \(\sqrt[n]{p}\). En vertu de ce que nous avons trouvé plus haut, toute fonction entière de plusieurs quantités \(s\), \(r'\), \(r''\ldots\) peut s'exprimer par la forme
\[t_0+t_1s+t_2s^2+\cdots+t_ms^m,\]
\(t_0\), \(t_1\ldots t_m\) étant des fonctions entières de \(r'\), \(r''\), \(r'''\ldots\) sans \(s\). On peut donc poser
\[v=\frac{t_0+t_1p^{\frac{1}{n}}+t_2p^{\frac{2}{n}}+\cdots+t_mp^{\frac{m}{n}}}{v_0+v_1p^{\frac{1}{n}}+v_2p^{\frac{2}{n}}+\cdots+v_{m'}p^{\frac{m'}{n}}}=\frac{T}{V},\]
où \(t_0\), \(t_1\ldots t_m\) et \(v_0\), \(v_1\ldots v_{m'}\) sont des fonctions entières de \(r'\), \(r''\), \(r'''\) etc.

Soient \(V_1\), \(V_2\ldots V_{n-1}\) les \(n-1\) valeurs de \(V\) qu'on trouve en mettant successivement \(\alpha p^{\frac{1}{n}}\), \(\alpha^2p^{\frac{1}{n}}\), \(\alpha^3p^{\frac{1}{n}}\ldots\alpha^{n-1}p^{\frac{1}{n}}\) au lieu de \(p^{\frac{1}{n}}\), \(\alpha\) étant une racine différente de l'unité de l'équation \(\alpha^n-1=0\); on trouvera en multipliant le numérateur et le dénominateur de \(\frac{T}{V}\) par \(V_1V_2V_3\ldots V_{n-1}\)
\[v=\frac{TV_1V_2\ldots V_{n-1}}{VV_1V_2\ldots V_{n-1}}.\]
Le produit \(VV_1\ldots V_{n-1}\) peut, comme on sait, s'exprimer par une fonction entière de \(p\) et des quantités \(r'\), \(r''\ldots\), et le produit \(TV_1\ldots V_{n-1}\) est, comme on le voit, une fonction entière de \(\sqrt[n]{p}\) et de \(r'\), \(r''\ldots\). En supposant ce produit égal à
\[s_0+s_1p^{\frac{1}{n}}+s_2p^{\frac{2}{n}}+\cdots+s_kp^{\frac{k}{n}},\]
on trouve
\[v=\frac{s_0+s_1p^{\frac{1}{n}}+s_2p^{\frac{2}{n}}+\cdots+s_kp^{\frac{k}{n}}}{m},\]
ou, en écrivant \(q_0\), \(q_1\), \(q_2\ldots\) au lieu de \(\frac{s_0}{m}\), \(\frac{s_1}{m}\), \(\frac{s_2}{m}\) etc., \NFolio{I}{71}\[v=q_0+q_1p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_kp^{\frac{k}{n}},\]
où \(q_0\), \(q_1\ldots q_k\) sont des fonctions rationnelles des quantités \(p\), \(r'\), \(r''\ldots\) etc.

Soit \(\mu\) un nombre entier quelconque, on peut toujours poser
\[\mu=an+\alpha,\]
\(a\) et \(\alpha\) étant deux nombres entiers, et \(\alpha<n\). Il suit de là, que
\[p^{\frac{\mu}{n}}=p^{\frac{an+\alpha}{n}}=p^ap^{\frac{\alpha}{n}}.\]
En mettant donc cette expression au lieu de \(p^{\frac{\mu}{n}}\) dans l'expression de \(v\), on obtiendra
\[v=q_0+q_1p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}},\]
\(q_0\), \(q_1\), \(q_2\) étant encore des fonctions rationnelles de \(p\), \(r'\), \(r''\ldots\), et par conséquent des fonctions du \(\mu\)\textsuperscript{\emph{ième}} ordre et au plus du degré \(m-1\), et telles qu'il soit impossible d'exprimer \(p^{\frac{1}{n}}\) rationnellement par ces quantités.

Dans l'expression de \(v\) ci-dessus, on peut toujours faire \(q_1=1\). Car si \(q_1\) n'est pas nul, on obtiendra, en faisant \(p_1=pq_1^n\),
\[p=\frac{p_1}{q_1^n},\quad p^{\frac{1}{n}}=\frac{p_1^{\frac{1}{n}}}{q_1},\]
donc
\[v=q_0+p_1^{\frac{1}{n}}+\frac{q_2}{q_1^2}p_1^{\frac{2}{n}}+\cdots+\frac{q_{n-1}}{q_1^{n-1}}p_1^{\frac{n-1}{n}},\]
expression de la même forme que la précédente, sauf que \(q_1=1\). Si \(q_1=0\), soit \(q_\mu\) une des quantités \(q_1\), \(q_2\ldots q_{n-1}\), qui ne soit pas nulle, et soit \(q_\mu^np^\mu=p_1\). On déduit de là \(q_\mu^\alpha p^{\frac{\alpha\mu}{n}}=p_1^{\frac{\alpha}{n}}\). Donc en prenant deux nombres entiers \(\alpha\) et \(\beta\), qui satisfassent à l'équation \(\alpha\mu-\beta n=\mu'\), \(\mu'\) étant un nombre entier, on aura
\[q_\mu^\alpha p^{\frac{\beta n+\mu'}{n}}=p_1^{\frac{\alpha}{n}}\quad\text{et}\quad p^{\frac{\mu'}{n}}=q_\mu^{-\alpha}p^{-\beta}p_1^{\frac{\alpha}{n}}.\]
En vertu de cela et en remarquant que \(q_\mu p^{\frac{\mu}{n}}=p_1^{\frac{1}{n}}\), \(v\) aura la forme
\[v=q_0+p_1^{\frac{1}{n}}+q_2p_1^{\frac{2}{n}}+\cdots+q_{n-1}p_1^{\frac{n-1}{n}}.\]

\NFolio{I}{72}De tout ce qui précède on conclut: Si \(v\) est une fonction algébrique de l'ordre \(\mu\) et du degré \(m\), on peut toujours poser:
\[v=q_0+p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+q_3p^{\frac{3}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}},\]
\(n\) étant un nombre premier, \(q_0\), \(q_2\ldots q_{n-1}\) des fonctions algébriques de l'ordre \(\mu\) et du degré \(m-1\) au plus, \(p\) une fonction algébrique de l'ordre \(\mu-1\), et telle que \(p^{\frac{1}{n}}\) ne puisse s'exprimer rationnellement en \(q_0\), \(q_1\ldots q_{n-1}\).

\Head{\SecMark{I-7-s24}{§ II. Propriétés des fonctions algébriques qui satisfont à une équation donnée.}§ II.}
\Head{\emph{Propriétés des fonctions algébriques qui satisfont à une équation donnée.}}
Soit
\[c_0+c_1y+c_2y^2+\cdots+c_{r-1}y^{r-1}+y^r=0\tag{1}\]
une équation quelconque du degré \(r\), où \(c_0\), \(c_1\ldots\) sont des fonctions rationnelles de \(x'\), \(x''\ldots\), \(x'\), \(x''\ldots\) étant des quantités indépendantes quelconques. Supposons qu'on puisse satisfaire à cette équation, en mettant au lieu de \(y\) une fonction algébrique de \(x'\), \(x''\ldots\). Soit
\[y=q_0+p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}}\tag{2}\]
cette fonction. En substituant cette expression de \(y\), dans l'équation proposée, on obtiendra, en vertu de ce qui précède, une expression de la forme
\[r_0+r_1p^{\frac{1}{n}}+r_2p^{\frac{2}{n}}+\cdots+r_{n-1}p^{\frac{n-1}{n}}=0,\tag{3}\]
où \(r_0\), \(r_1\), \(r_2\ldots r_{n-1}\) sont des fonctions rationnelles des quantités \(p\), \(q_0\), \(q_1\ldots q_{n-1}\).

Or je dis que l'équation (3) ne peut avoir lieu, à moins qu'on n'ait séparement\Sic{M0030}
\[r_0=0,\quad r_1=0\ldots r_{n-1}=0.\]
En effet, dans le cas contraire, on aurait en posant \(p^{\frac{1}{n}}=z\) les deux équations
\[z^n-p=0\]
et
\[r_0+r_1z+r_2z^2+\cdots+r_{n-1}z^{n-1}=0,\] \NFolio{I}{73}qui auraient une ou plusieurs \emph{racines communes}. Soit \(k\) le nombre de ces racines, on peut, comme on sait, trouver une équation qui a pour racines les \(k\) racines mentionnées, et dont les coefficiens sont des fonctions rationnelles de \(p\), \(r_0\), \(r_1\ldots r_{n-1}\). Soit
\[s_0+s_1z+s_2z^2+\cdots+s_{k-1}z^{k-1}+z^k=0\]
cette équation, et
\[t_0+t_1z+t_2z^2+\cdots+t_{\mu-1}z^{\mu-1}+z^\mu\]
un facteur de son premier membre, où \(t_0\), \(t_1\) etc. sont des fonctions rationnelles de \(p\), \(r_0\), \(r_1\ldots r_{n-1}\), on aura de même
\[t_0+t_1z+t_2z^2+\cdots+t_{\mu-1}z^{\mu-1}+z^\mu=0,\]
et il est clair qu'on peut supposer qu'il est impossible de trouver une équation de la même forme d'un degré moins élevé. Cette équation a ses \(\mu\) racines communes avec l'équation \(z^n-p=0\). Or toutes les racines de l'équation \(z^n-p=0\), sont de la forme \(\alpha z\), où \(\alpha\) est une racine quelconque de l'unité. Donc en remarquant que \(\mu\) ne peut être moindre que \(2\), parce qu'il est impossible d'exprimer \(z\) en fonction rationnelle des quantités \(p\), \(r_0\), \(r_1\ldots r_{n-1}\), il s'ensuit, que deux équations de la forme
\[t_0+t_1z+t_2z^2+\cdots+t_{\mu-1}z^{\mu-1}+z^\mu=0,\]
et
\[t_0+\alpha t_1z+\alpha^2t_2z^2+\cdots+\alpha^{\mu-1}t_{\mu-1}z^{\mu-1}+\alpha^\mu z^\mu=0\]
doivent avoir lieu. De ces équations on tire, en éliminant \(z^\mu\),
\[t_0(1-\alpha^\mu)+t_1(\alpha-\alpha^\mu)z+\cdots+t_{\mu-1}(\alpha^{\mu-1}-\alpha^\mu)z^{\mu-1}=0.\]
Mais cette équation étant du degré \(\mu-1\), et l'équation
\[z^\mu+t_{\mu-1}z^{\mu-1}+\cdots=0\]
étant irréductible, et par conséquent \(t_0\) ne pouvant être égal à zéro, on doit avoir \(\alpha^\mu-1=0\), ce qui n'a pas lieu. On doit donc avoir
\[r_0=0,\quad r_1=0\ldots r_{n-1}=0.\]

Maintenant, ces équations ayant lieu, il est clair que l'équation proposée sera satisfaite par toutes les valeurs de \(y\) qu'on obtient en attribuant à \(p^{\frac{1}{n}}\) toutes les valeurs \(\alpha p^{\frac{1}{n}}\), \(\alpha^2p^{\frac{1}{n}}\ldots\alpha^{n-1}p^{\frac{1}{n}}\). On voit aisément que toutes \NFolio{I}{74}ces valeurs de \(y\) seront différentes entre elles; car dans le cas contraire on aurait une équation de la même forme que (3), mais une telle équation conduit, comme on vient de le voir, à des contradictions.

En désignant donc par \(y_1\), \(y_2\ldots y_n\) \(n\) racines différentes de l'équation (1), on aura
\[\begin{aligned} y_1&=q_0+p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}},\\ y_2&=q_0+\alpha p^{\frac{1}{n}}+\alpha^2q_2p^{\frac{2}{n}}+\cdots+\alpha^{n-1}q_{n-1}p^{\frac{n-1}{n}},\\ &\Dots\\ y_n&=q_0+\alpha^{n-1}p^{\frac{1}{n}}+\alpha^{n-2}q_2p^{\frac{2}{n}}+\cdots+\alpha q_{n-1}p^{\frac{n-1}{n}}. \end{aligned}\]
De ces \(n\) équations on tirera sans peine
\[\begin{aligned} q_0&=\frac{1}{n}(y_1+y_2+y_3+\cdots+y_n),\\ p^{\frac{1}{n}}&=\frac{1}{n}(y_1+\alpha^{n-1}y_2+\alpha^{n-2}y_3+\cdots+\alpha y_n),\\ q_2p^{\frac{2}{n}}&=\frac{1}{n}(y_1+\alpha^{n-2}y_2+\alpha^{n-4}y_3+\cdots+\alpha^2y_n),\\ &\Dots\\ q_{n-1}p^{\frac{n-1}{n}}&=\frac{1}{n}(y_1+\alpha y_2+\alpha^2y_3+\cdots+\alpha^{n-1}y_n). \end{aligned}\]

On voit par là que toutes les quantités \(p^{\frac{1}{n}}\), \(q_0\), \(q_2\ldots q_{n-1}\) sont des fonctions rationnelles des racines de l'équation proposée. En effet on a
\[q_\mu=n^{\mu-1}\frac{y_1+\alpha^{-\mu}y_2+\alpha^{-2\mu}y_3+\cdots+\alpha^{-(n-1)\mu}y_n}{(y_1+\alpha^{-1}y_2+\alpha^{-2}y_3+\cdots+\alpha^{-(n-1)}y_n)^\mu}.\]

Considérons maintenant l'équation générale du degré \(m\),
\[0=a+a_1x+a_2x^2+\cdots+a_{m-1}x^{m-1}+x^m,\]
et supposons qu'elle soit résoluble algébriquement. Soit
\[x=s_0+v^{\frac{1}{n}}+s_2v^{\frac{2}{n}}+\cdots+s_{n-1}v^{\frac{n-1}{n}};\]
en vertu de ce qui précède, les quantités \(v\), \(s_0\), \(s_2\) etc. peuvent s'exprimer rationnellement en \(x_1\), \(x_2\ldots x_m\), en désignant par \(x_1\), \(x_2\ldots x_m\) les racines de l'équation proposée.

\NFolio{I}{75}Considérons l'une quelconque des quantités \(v\), \(s_0\), \(s_2\) etc. par exemple \(v\). Si l'on désigne par \(v_1\), \(v_2\ldots v_{n'}\) les valeurs différentes de \(v\), qu'on trouve lorsqu'on échange entre elle\Sic{M0031} les racines \(x_1\), \(x_2\ldots x_m\) de toutes les manières possibles, on pourra former une équation du degré \(n'\) dont les coefficiens sont des fonctions rationnelles de \(a\), \(a_1\ldots a_{m-1}\), et dont les racines sont les quantités \(v_1\), \(v_2\ldots v_{n'}\), qui sont des fonctions rationnelles des quantités \(x_1\), \(x_2\ldots x_m\).

Donc si l'on pose
\[v=t_0+u^{\frac{1}{\nu}}+t_2u^{\frac{2}{\nu}}+\cdots+t_{\nu-1}u^{\frac{\nu-1}{\nu}},\]
toutes les quantités \(u^{\frac{1}{\nu}}\), \(t_0\), \(t_2\ldots t_{\nu-1}\) seront des fonctions rationnelles de \(v_1\), \(v_2\ldots v_{n'}\), et par conséquent de \(x_1\), \(x_2\ldots x_m\). En traitant les quantités \(u\), \(t_0\), \(t_2\) etc. de la même manière, on en conclut que

si une équation est résoluble algébriquement, on peut toujours donner à la racine une forme telle, que toutes les fonctions algébriques dont elle est composée puissent s'exprimer par des fonctions rationnelles des racines de l'équation proposée.

\Head{\SecMark{I-7-s35}{§ III. Sur le nombre des valeurs différentes qu'une fonction de plusieurs quantités peut acquérir, lorsqu'on échange entre elles les quantités qu'elle renferme.}§ III.}
\Head{\emph{Sur le nombre des valeurs différentes qu'une fonction de plusieurs quantités peut acquérir, lorsqu'on échange entre elles les quantités qu'elle renferme.}}
Soit \(v\) une fonction rationnelle de plusieurs quantités indépendantes \(x_1\), \(x_2\ldots x_n\). Le nombre des valeurs différentes dont cette fonction est susceptible par l'échange des quantités dont elle dépend, ne peut surpasser le produit \(1.2.3\ldots n\). Soit \(\mu\) ce produit.

Soit maintenant
\[v\begin{pmatrix}\alpha\beta\gamma\delta\ldots\\ abcd\ldots\end{pmatrix}\]
la valeur qu'une fonction quelconque \(v\) reçoit, lorsqu'on y substitue \(x_a\), \(x_b\), \(x_c\), \(x_d\) etc. au lieu de \(x_\alpha\), \(x_\beta\), \(x_\gamma\), \(x_\delta\) etc., il est clair qu'en désignant par \(A_1\), \(A_2\ldots A_\mu\) les diverses permutations en nombre de \(\mu\) que l'on peut former avec les indices \(1\), \(2\), \(3\ldots n\), les valeurs différentes de \(v\) pourront être exprimées par
\[v\begin{pmatrix}A_1\\ A_1\end{pmatrix},\quad v\begin{pmatrix}A_1\\ A_2\end{pmatrix},\quad v\begin{pmatrix}A_1\\ A_3\end{pmatrix}\ldots v\begin{pmatrix}A_1\\ A_\mu\end{pmatrix}.\] \NFolio{I}{76}Supposons que le nombre des valeurs différentes de \(v\) soit moindre que \(\mu\), il faudra que plusieurs valeurs de \(v\) soient égales entre elles, en sorte qu'on ait par exemple
\[v\begin{pmatrix}A_1\\ A_1\end{pmatrix}=v\begin{pmatrix}A_1\\ A_2\end{pmatrix}=\cdots=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}.\]
Si l'on fait subir à ces quantités la substitution désignée par \(\begin{pmatrix}A_1\\ A_{m+1}\end{pmatrix}\), on aura cette nouvelle série de valeurs égales
\[v\begin{pmatrix}A_1\\ A_{m+1}\end{pmatrix}=v\begin{pmatrix}A_1\\ A_{m+2}\end{pmatrix}=\cdots=v\begin{pmatrix}A_1\\ A_{2m}\end{pmatrix},\]
valeurs qui sont différentes des premières, mais en même nombre. En changeant de nouveau ces quantités par la substitution désignée par \(\begin{pmatrix}A_1\\ A_{2m+1}\end{pmatrix}\), on aura un nouveau système de quantités égales, mais différentes des précédentes. En continuant ce procédé jusqu'à ce qu'on ait épuisé toutes les permutations possibles, les \(\mu\) valeurs de \(v\) seront partagées en plusieurs systèmes, dont chacun contiendra un nombre de \(m\) valeurs égales. Il suit de là que si l'on représente le nombre des valeurs différentes de \(v\) par \(\varrho\), nombre égal à celui des systèmes, on aura
\[\varrho m=1.2.3\ldots n,\]
c'est-à-dire:

Le nombre des valeurs différentes qu'une fonction de \(n\) quantités peut acquérir par toutes les substitutions possibles entre ces quantités, est nécessairement un diviseur du produit \(1.2.3\ldots n\). Cela est connu.

Soit maintenant \(\begin{pmatrix}A_1\\ A_m\end{pmatrix}\) une substitution quelconque. Supposons qu'en appliquant celle-ci plusieurs fois de suite à la fonction \(v\) on obtienne la suite des valeurs
\[v, v_1, v_2\ldots v_{p-1}, v_p,\]
il est clair que \(v\) sera nécessairement répété plusieurs fois. Lorsque \(v\) revient après un nombre \(p\) de substitutions, nous disons que \(\begin{pmatrix}A_1\\ A_m\end{pmatrix}\) est une \emph{substitution récurrente de l'ordre \(p\)}. On a donc cette série périodique
\[v, v_1, v_2\ldots v_{p-1}, v, v_1, v_2\ldots\]
ou bien, si l'on représente par \(v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^r\) la valeur de \(v\) qu'on obtient après \NFolio{I}{77}avoir répété \(r\) fois de suite la substitution désignée par \(\begin{pmatrix}A_1\\ A_m\end{pmatrix}\), on a la série
\[v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^0,\quad v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^1,\quad v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^2\ldots v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{p-1},\quad v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^0\ldots\]
Il suit de là que
\[\begin{aligned} v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{\alpha p+r}&=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^r\\ v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{\alpha p}&=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^0=v. \end{aligned}\]
Or soit \(p\) le plus grand nombre premier contenu dans \(n\), si le nombre des valeurs différentes de \(v\) est moindre que \(p\), il faut qu'entre \(p\) valeurs quelconques, deux soient égales entre elles.

Il faut donc que des \(p\) valeurs,
\[v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^0,\quad v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^1,\quad v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^2\ldots v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{p-1},\]
deux soient égales entre elles. Soit par exemple
\[v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^r=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{r'},\]
on en conclut que
\[v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{r+p-r}=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{r'+p-r}.\]
Écrivant \(r\) au lieu de \(r'+p-r\) et remarquant que \(v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^p=v\), on en tire
\[v=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^r,\]
où \(r\) évidemment n'est pas multiple de \(p\). La valeur de \(v\) n'est donc pas changée par la substitution \(\begin{pmatrix}A_1\\ A_m\end{pmatrix}^r\), ni par conséquent non plus par la répétition de la même substitution. On a donc
\[v=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{r\alpha},\]
\(\alpha\) étant un nombre entier. Maintenant si \(p\) est un nombre premier, on pourra évidemment toujours trouver deux nombres entiers \(\alpha\) et \(\beta\) tels que
\[r\alpha=p\beta+1,\] \NFolio{I}{78}donc
\[v=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{p\beta+1},\]
et puisque
\[v=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{p\beta},\]
on aura
\[v=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}.\]
La valeur de \(v\) ne sera donc pas changée par la substitution récurrente \(\begin{pmatrix}A_1\\ A_m\end{pmatrix}\) de l'ordre \(p\).

Or il est clair que
\[\begin{pmatrix}\alpha\beta\gamma\delta\ldots\zeta\eta\\ \beta\gamma\delta\varepsilon\ldots\eta\alpha\end{pmatrix}\quad\text{et}\quad\begin{pmatrix}\beta\gamma\delta\varepsilon\ldots\eta\alpha\\ \gamma\alpha\beta\delta\ldots\zeta\eta\end{pmatrix}\]
sont des substitutions récurrentes de l'ordre \(p\), lorsque \(p\) est le nombre des indices \(\alpha\), \(\beta\), \(\gamma\ldots\eta\). La valeur de \(v\) ne sera donc pas changée non plus par la combinaison de ces deux substitutions. Ces deux substitutions sont évidemment équivalentes à cette unique
\[\begin{pmatrix}\alpha\beta\gamma\\ \gamma\alpha\beta\end{pmatrix},\]
et celle-ci aux deux suivantes, appliquées successivement,
\[\begin{pmatrix}\alpha\beta\\ \beta\alpha\end{pmatrix}\quad\text{et}\quad\begin{pmatrix}\beta\gamma\\ \gamma\beta\end{pmatrix}.\]
La valeur de \(v\) ne sera donc pas changée par la combinaison de ces deux substitutions. Donc
\[v=v\begin{pmatrix}\alpha\beta\\ \beta\alpha\end{pmatrix}\begin{pmatrix}\beta\gamma\\ \gamma\beta\end{pmatrix};\]
de même
\[v=v\begin{pmatrix}\beta\gamma\\ \gamma\beta\end{pmatrix}\begin{pmatrix}\gamma\delta\\ \delta\gamma\end{pmatrix},\]
d'où l'on tire
\[v=v\begin{pmatrix}\alpha\beta\\ \beta\alpha\end{pmatrix}\begin{pmatrix}\gamma\delta\\ \delta\gamma\end{pmatrix}.\]

On voit par là que la fonction \(v\) n'est pas changée par deux substitutions successives de la forme \(\begin{pmatrix}\alpha\beta\\ \beta\alpha\end{pmatrix}\), \(\alpha\) et \(\beta\) étant deux indices quelconques. \NFolio{I}{79}Si l'on désigne une telle substitution par le nom de \emph{transposition}, on peut conclure qu'une valeur quelconque de \(v\) ne sera pas changée par un nombre pair de transpositions, et que par conséquent toutes les valeurs de \(v\) qui résultent d'un nombre impair de transpositions sont égales. Tout échange des élémens d'une fonction peut s'opérer à l'aide d'un certain nombre de transpositions; donc la fonction \(v\) ne peut avoir plus de deux valeurs différentes. De là on tire le théorème suivant:

Le nombre des valeurs différentes que peut obtenir une fonction de \(n\) quantités, ne peut être abaissé au dessous du plus grand nombre premier qui ne surpasse pas \(n\), à moins qu'il ne se réduise à \(2\) ou à \(1\).

Il est donc impossible de trouver une fonction de \(5\) quantités qui ait \(3\) ou \(4\) valeurs différentes.

La démonstration de ce théorème est prise d'un mémoire de M. \emph{Cauchy} inséré dans le 17\textsuperscript{\emph{ième}} cahier du Journal de l'école polytechnique p. 1.

Soient \(v\) et \(v'\) deux fonctions dont chacune ait deux valeurs différentes, il suit de ce qui précède qu'en désignant par \(v_1\), \(v_2\) et \(v_1'\), \(v_2'\) ces doubles valeurs, les deux expressions
\[v_1+v_2\quad\text{et}\quad v_1v_1'+v_2v_2'\]
seront des fonctions symétriques. Soit
\[v_1+v_2=t\quad\text{et}\quad v_1v_1'+v_2v_2'=t_1,\]
on en tire
\[v_1=\frac{tv_2'-t_1}{v_2'-v_1'}.\]
Soit maintenant le nombre des quantités \(x_1\), \(x_2\ldots x_m\) égal à cinq, le produit
\[\varrho=(x_1-x_2)(x_1-x_3)(x_1-x_4)(x_1-x_5)(x_2-x_3)(x_2-x_4)(x_2-x_5)(x_3-x_4)(x_3-x_5)(x_4-x_5)\]
sera évidemment une fonction qui a deux valeurs différentes; la seconde valeur étant la même fonction avec le signe opposé. Donc en posant \(v_1'=\varrho\), on aura \(v_2'=-\varrho\). L'expression de \(v_1\) sera donc
\[v_1=\frac{t_1+\varrho t}{2\varrho},\]
ou bien
\[v_1=\frac{1}{2}t+\frac{t_1}{2\varrho^2}\varrho,\]
où \(\frac{1}{2}t\) est une fonction symétrique; \(\varrho\) a deux valeurs qui ne différent\Sic{M0033} que par le signe, de sorte que \(\frac{t_1}{2\varrho^2}\) est également une fonction symétrique. \NFolio{I}{80}Donc, en posant \(\frac{1}{2}t=p\) et \(\frac{t_1}{2\varrho^2}=q\), il s'ensuit que

toute fonction de cinq quantités qui a deux valeurs différentes pourra être mise sous la forme \(p+q\varrho\), où \(p\) et \(q\) sont deux fonctions symétriques et \(\varrho=(x_1-x_2)(x_1-x_3)\ldots(x_4-x_5)\).

Pour atteindre notre but nous avons encore besoin de la forme générale des fonctions de cinq quantités qui ont cinq valeurs différentes. On peut la trouver comme il suit:

Soit \(v\) une fonction rationnelle des quantités \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\), qui ait la propriété d'être invariable lorsqu'on échange entre elles quatre des cinq quantités, par exemple \(x_2\), \(x_3\), \(x_4\), \(x_5\). Dans cette condition \(v\) sera évidemment symétrique par rapport à \(x_2\), \(x_3\), \(x_4\), \(x_5\). On peut donc exprimer \(v\) par une fonction rationnelle de \(x_1\) et par des fonctions symétriques de \(x_2\), \(x_3\), \(x_4\), \(x_5\). Mais toute fonction symétrique de ces quantités peut s'exprimer par une fonction rationnelle des coefficiens d'une équation du quatrième degré, dont les racines sont \(x_2\), \(x_3\), \(x_4\), \(x_5\). Donc en posant
\[(x-x_2)(x-x_3)(x-x_4)(x-x_5)=x^4-px^3+qx^2-rx+s,\]
la fonction \(v\) peut s'exprimer rationnellement en \(x_1\), \(p\), \(q\), \(r\), \(s\). Mais si l'on pose
\[(x-x_1)(x-x_2)(x-x_3)(x-x_4)(x-x_5)=x^5-ax^4+bx^3-cx^2+dx-e,\]
on aura
\[\begin{aligned} &(x-x_1)(x^4-px^3+qx^2-rx+s)=x^5-ax^4+bx^3-cx^2+dx-e\\ &=x^5-(p+x_1)x^4+(q+px_1)x^3-(r+qx_1)x^2+(s+rx_1)x-sx_1, \end{aligned}\]
d'où l'on tire
\[\begin{aligned} p&=a-x_1,\\ q&=b-ax_1+x_1^2,\\ r&=c-bx_1+ax_1^2-x_1^3,\\ s&=d-cx_1+bx_1^2-ax_1^3+x_1^4; \end{aligned}\]
la fonction \(v\) peut donc s'exprimer rationnellement en \(x_1\), \(a\), \(b\), \(c\), \(d\).

Il suit de là que la fonction \(v\) peut être mise sous la forme
\[v=\frac{t}{\varphi x_1},\]
où \(t\) et \(\varphi x_1\) sont deux fonctions entières de \(x_1\), \(a\), \(b\), \(c\), \(d\). En multipliant \NFolio{I}{81}le numérateur et le dénominateur de cette fonction par \(\varphi x_2.\varphi x_3.\varphi x_4.\varphi x_5\), on aura
\[v=\frac{t.\varphi x_2.\varphi x_3.\varphi x_4.\varphi x_5}{\varphi x_1.\varphi x_2.\varphi x_3.\varphi x_4.\varphi x_5}.\]
Or \(\varphi x_2.\varphi x_3.\varphi x_4.\varphi x_5\) est, comme on le voit, une fonction entière et symétrique de \(x_2\), \(x_3\), \(x_4\), \(x_5\). On peut donc exprimer ce produit en fonction entière de \(p\), \(q\), \(r\), \(s\) et par suite en fonction entière de \(x_1\), \(a\), \(b\), \(c\), \(d\). Le numérateur de la fraction ci-dessus est donc une fonction entière des mêmes quantités; le dénominateur est une fonction symétrique de \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\) et par conséquent il peut s'exprimer en fonction rationnelle de \(a\), \(b\), \(c\), \(d\), \(e\). On peut donc poser
\[v=r_0+r_1x_1+r_2x_1^2+\cdots+r_mx_1^m.\]
En multipliant l'équation
\[x_1^5=ax_1^4-bx_1^3+cx_1^2-dx_1+e\]
successivement par \(x_1\), \(x_1^2\ldots x_1^{m-5}\), il est clair qu'on obtiendra \(m-4\) équations, desquelles on tirera pour \(x_1^5\), \(x_1^6\ldots x_1^m\) des expressions de la forme
\[\alpha+\beta x_1+\gamma x_1^2+\delta x_1^3+\varepsilon x_1^4,\]
où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) sont des fonctions rationnelles de \(a\), \(b\), \(c\), \(d\), \(e\).

On peut donc réduire \(v\) à la forme
\[v=r_0+r_1x_1+r_2x_1^2+r_3x_1^3+r_4x_1^4,\tag{a}\]
où \(r_0\), \(r_1\), \(r_2\) etc. sont des fonctions rationnelles de \(a\), \(b\), \(c\), \(d\), \(e\), c'est-à-dire des fonctions symétriques de \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\).

Voilà la forme générale des fonctions qui ne sont pas altérées lorsqu'on y échange entre elles les quantités \(x_2\), \(x_3\), \(x_4\), \(x_5\). Ou elles ont cinq valeurs différentes, ou elles sont symétriques.

Soit maintenant \(v\) une fonction rationnelle de \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\), qui ait les cinq valeurs suivantes \(v_1\), \(v_2\), \(v_3\), \(v_4\), \(v_5\). Considérons la fonction \(x_1^mv\). En y échangeant entre elles de toutes les manières possibles les quatre quantités \(x_2\), \(x_3\), \(x_4\), \(x_5\), la fonction \(x_1^mv\) aura toujours une des valeurs suivantes
\[x_1^mv_1,\quad x_1^mv_2,\quad x_1^mv_3,\quad x_1^mv_4,\quad x_1^mv_5.\]

Or je dis, que le nombre des valeurs distinctes de \(x_1^mv\) résultant de ces changements sera moindre que cinq. En effet, si toutes les cinq valeurs \NFolio{I}{82}avaient lieu, on tirerait de ces valeurs en échangeant \(x_1\) successivement avec \(x_2\), \(x_3\), \(x_4\), \(x_5\), 20 valeurs nouvelles, qui seraient nécessairement différentes entre elles et des précédentes. La fonction aurait donc en tout 25 valeurs différentes, ce qui est impossible, car 25 n'est pas diviseur du produit \(1.2.3.4.5\). En désignant donc par \(\mu\) le nombre des valeurs que peut prendre \(v\) lorsqu'on y échange entre elles les quantités \(x_2\), \(x_3\), \(x_4\), \(x_5\) de toutes les manières possibles, \(\mu\) doit avoir l'une des quatre valeurs suivantes 1, 2, 3, 4.

1. Soit \(\mu=1\), d'après ce qui précède \(v\) sera de la forme (a).

2. Soit \(\mu=4\), la somme \(v_1+v_2+v_3+v_4\) sera une fonction de la forme (a). Or on a \(v_5=(v_1+v_2+v_3+v_4+v_5)-(v_1+v_2+v_3+v_4)=\) une fonction symétrique moins \((v_1+v_2+v_3+v_4)\); donc \(v_5\) est de la forme (a).

3. Soit \(\mu=2\), \(v_1+v_2\) sera une fonction de la forme (a). Soit donc
\[v_1+v_2=r_0+r_1x_1+r_2x_1^2+r_3x_1^3+r_4x_1^4=\varphi x_1.\]
En échangeant successivement \(x_1\) avec \(x_2\), \(x_3\), \(x_4\), \(x_5\), on aura
\[\begin{aligned} v_1&+v_2=\varphi x_1,\\ v_2&+v_3=\varphi x_2,\\ &\Dots\\ v_{m-1}&+v_m=\varphi x_{m-1},\\ v_m&+v_1=\varphi x_m, \end{aligned}\]
où \(m\) est un des nombres 2, 3, 4, 5. Pour \(m=2\), on aura \(\varphi x_1=\varphi x_2\), ce qui est impossible, car le nombre des valeurs de \(\varphi x_1\) doit être cinq. Pour \(m=3\) on aura
\[v_1+v_2=\varphi x_1,\quad v_2+v_3=\varphi x_2,\quad v_3+v_1=\varphi x_3,\]
d'où l'on tire
\[2v_1=\varphi x_1-\varphi x_2+\varphi x_3.\]
Mais le second membre de cette équation a plus de 5 valeurs, car il en a 30. On prouvera de la même manière que \(m\) ne peut être égal à 4 ni à 5. Il suit de là que \(\mu\) n'est pas égal à 2.

4. Soit \(\mu=3\). Dans ce cas \(v_1+v_2+v_3\) et par conséquent \(v_4+v_5=(v_1+v_2+v_3+v_4+v_5)-(v_1+v_2+v_3)\) aura cinq valeurs. Mais on vient de voir que cette supposition est inadmissible. Donc \(\mu\) ne peut non plus être égal à 3.

\NFolio{I}{83}De tout cela on déduit ce théorème:

Toute fonction rationnelle de cinq quantités, qui a cinq valeurs différentes, aura nécessairement la forme
\[r_0+r_1x+r_2x^2+r_3x^3+r_4x^4,\]
où \(r_0\), \(r_1\), \(r_2\) etc. sont des fonctions symétriques, et \(x\) l'une quelconque des cinq quantités.

De l'équation
\[r_0+r_1x+r_2x^2+r_3x^3+r_4x^4=v\]
on déduira aisément, en faisant usage de l'équation proposée, pour la valeur de \(x\), une expression de la forme suivante
\[x=s_0+s_1v+s_2v^2+s_3v^3+s_4v^4,\]
où \(s_0\), \(s_1\), \(s_2\) etc., de même que \(r_0\), \(r_1\), \(r_2\) etc., sont des fonctions symétriques.

Soit \(v\) une fonction rationnelle qui ait \(m\) valeurs différentes \(v_1\), \(v_2\), \(v_3\ldots v_m\). En posant
\[\begin{aligned} (v-v_1)&(v-v_2)(v-v_3)\ldots(v-v_m)\\ &=q_0+q_1v+q_2v^2+\cdots+q_{m-1}v^{m-1}+v^m=0, \end{aligned}\]
on sait que \(q_0\), \(q_1\), \(q_2\ldots\) sont des fonctions symétriques, et que les \(m\) racines de l'équation sont \(v_1\), \(v_2\), \(v_3\ldots v_m\). Or je dis, qu'il est impossible d'exprimer la valeur de \(v\) comme racine d'une équation de la même forme, mais d'un degré moins élevé. En effet soit
\[t_0+t_1v+t_2v^2+\cdots+t_{\mu-1}v^{\mu-1}+v^\mu=0\]
une telle équation, \(t_0\), \(t_1\) etc. étant des fonctions symétriques, et soit \(v_1\) une valeur de \(v\) qui satisfasse à cette équation, on aura
\[v^\mu+t_{\mu-1}v^{\mu-1}+\cdots=(v-v_1)P_1.\]
En échangeant entre eux les élémens de la fonction, on trouvera la série suivante d'équations:
\[\begin{aligned} v^\mu+t_{\mu-1}v^{\mu-1}+\cdots&=(v-v_2)P_2,\\ v^\mu+t_{\mu-1}v^{\mu-1}+\cdots&=(v-v_3)P_3,\\ &\Dots\\ v^\mu+t_{\mu-1}v^{\mu-1}+\cdots&=(v-v_m)P_m. \end{aligned}\] \NFolio{I}{84}On en conclut que \(v-v_1\), \(v-v_2\), \(v-v_3\ldots v-v_m\) seront des facteurs de \(v^\mu+t_{\mu-1}v^{\mu-1}+\cdots\) et que par conséquent \(\mu\) doit nécessairement être égal à \(m\). On en tire le théorème suivant:

Lorsqu'une fonction de plusieurs quantités a \(m\) valeurs différentes, on peut toujours trouver une équation du degré \(m\), dont les coefficiens soient des fonctions symétriques, et qui ait ces valeurs pour racines; mais il est impossible de trouver une équation de la même forme d'un degré moins élevé qui ait une ou plusieurs de ces valeurs pour racines.

\Head{\SecMark{I-7-s65}{§ IV. Démonstration de l'impossibilité de la résolution générale de l'équation du cinquième degré.}§ IV.}
\Head{\emph{Démonstration de l'impossibilité de la résolution générale de l'équation du cinquième degré.}}
En vertu des propositions trouvées plus haut on peut énoncer ce théorème:

”Il est impossible de résoudre en général les équations du cinquième degré.”

D'après le § II, toutes les fonctions algébriques dont une expression algébrique des racines est composée, peuvent s'exprimer par des fonctions rationnelles des racines de l'équation proposée.

Comme il est impossible d'exprimer d'une manière générale la racine d'une équation par une fonction rationnelle des coefficiens, on doit avoir
\[R^{\frac{1}{m}}=v,\]
où \(m\) est un nombre premier et \(R\) une fonction rationnelle des coefficiens de l'équation proposée, c'est-à-dire une fonction symétrique des racines; \(v\) est une fonction rationnelle des racines. On en conclut
\[v^m-R=0.\]
En vertu du § II, il est impossible d'abaisser le degré de cette équation; la fonction \(v\) doit donc, d'après le dernier théorème du paragraphe précédent, avoir \(m\) valeurs différentes. Le nombre \(m\) devant être diviseur du produit \(1.2.3.4.5\), ce nombre peut être égal à 2 ou à 3 ou à 5. Or (§ III) il n'existe pas de fonction de cinq variables qui ait 3 valeurs: il faut donc qu'on ait \(m=5\), ou \(m=2\). Soit \(m=5\), on aura, ainsi qu'il résulte du paragraphe précédent \NFolio{I}{85}\[\sqrt[5]{R}=r_0+r_1x+r_2x^2+r_3x^3+r_4x^4,\]
d'où
\[x=s_0+s_1R^{\frac{1}{5}}+s_2R^{\frac{2}{5}}+s_3R^{\frac{3}{5}}+s_4R^{\frac{4}{5}}.\]
On en tire (§ II)
\[s_1R^{\frac{1}{5}}=\frac{1}{5}(x_1+\alpha^4x_2+\alpha^3x_3+\alpha^2x_4+\alpha x_5)\]
où \(\alpha^5=1\). Cette équation est impossible, attendu que le second membre a 120 valeurs et que pourtant il doit être racine d'une équation du cinquième degré \(z^5-s_1^5R=0\). On doit donc avoir \(m=2\).

On aura donc (§ II)
\[\sqrt{R}=p+qs,\]
où \(p\) et \(q\) sont des fonctions symétriques, et
\[s=(x_1-x_2)\ldots(x_4-x_5).\]
On en tire, en échangeant \(x_1\) et \(x_2\) entre eux,
\[-\sqrt{R}=p-qs,\]
d'où l'on déduit \(p=0\) et \(\sqrt{R}=qs\). On voit par là, que toute fonction algébrique du premier ordre qui se trouve dans l'expression de la racine, doit nécessairement avoir la forme \(\alpha+\beta\sqrt{s^2}=a\Sic{U0034}+\beta s\), où \(\alpha\) et \(\beta\) sont des fonctions symétriques. Or il est impossible d'exprimer les racines par une fonction de la forme \(\alpha+\beta\sqrt{R}\); il doit donc y avoir une équation de la forme
\[\sqrt[m]{\alpha+\beta\sqrt{s^2}}=v,\]
où \(\alpha\) et \(\beta\) ne sont pas nuls, \(m\) est un nombre premier, \(\alpha\) et \(\beta\) sont des fonctions symétriques, et \(v\) est une fonction rationnelle des racines. Cela donne
\[\sqrt[m]{\alpha+\beta s}=v_1,\quad\sqrt[m]{\alpha-\beta s}=v_2,\]
où \(v_1\) et \(v_2\) sont des fonctions rationnelles. On aura en multipliant \(v_1\) par \(v_2\),
\[v_1v_2=\sqrt[m]{\alpha^2-\beta^2s^2}.\]
Or \(\alpha^2-\beta^2s^2\) est une fonction symétrique. Si maintenant \(\sqrt[m]{\alpha^2-\beta^2s^2}\) \NFolio{I}{86}n'est pas une fonction symétrique, le nombre \(m\), d'après ce qui précède, doit être égal à deux. Mais dans ce cas \(v\) sera égal à \(\sqrt{\alpha+\beta\sqrt{s^2}}\); \(v\) aura donc quatre valeurs différentes, ce qui est impossible.

Il faut donc que \(\sqrt[m]{\alpha^2-\beta^2s^2}\) soit une fonction symétrique. Soit \(\gamma\) cette fonction, on aura
\[v_2v_1=\gamma,\quad\text{et}\quad v_2=\frac{\gamma}{v_1}.\]
Soit
\[v_1+v_2=\sqrt[m]{\alpha+\beta\sqrt{s^2}}+\frac{\gamma}{\sqrt[m]{\alpha+\beta\sqrt{s^2}}}=p=\sqrt[m]{R}+\frac{\gamma}{\sqrt[m]{R}}=R^{\frac{1}{m}}+\frac{\gamma}{R}R^{\frac{m-1}{m}}.\]
Désignons par \(p_1\), \(p_2\), \(p_3\ldots p_m\) les valeurs différentes de \(p\) qui résultent de la substitution successive de \(\alpha R^{\frac{1}{m}}\), \(\alpha^2R^{\frac{1}{m}}\), \(\alpha^3R^{\frac{1}{m}}\ldots\alpha^{m-1}R^{\frac{1}{m}}\) à la place de \(R^{\frac{1}{m}}\), \(\alpha\) satisfaisant à l'équation
\[\alpha^{m-1}+\alpha^{m-2}+\cdots+\alpha+1=0,\]
et faisons le produit
\[(p-p_1)(p-p_2)\ldots(p-p_m)=p^m-Ap^{m-1}+A_1p^{m-2}-\cdots=0.\]
On voit sans peine que \(A\), \(A_1\) etc. sont des fonctions rationnelles des coefficiens de l'équation proposée et par conséquent des fonctions symétriques des racines. Cette équation est évidemment irréductible. Il faut donc d'après le dernier théorème du paragraphe précédent que \(p\), consideré\Sic{M0035} comme fonction des racines, ait \(m\) valeurs différentes. On en conclut que \(m=5\). Mais dans ce cas \(p\) sera de la forme (a) du paragraphe précédent. Donc on aura
\[\sqrt[5]{R}+\frac{\gamma}{\sqrt[5]{R}}=r_0+r_1x+r_2x^2+r_3x^3+r_4x^4=p,\]
d'où
\[x=s_0+s_1p+s_2p^2+s_3p^3+s_4p^4,\]
c'est-à-dire, en mettant \(R^{\frac{1}{5}}+\frac{\gamma}{R}R^{\frac{4}{5}}\) à la place de \(p\),
\[x=t_0+t_1R^{\frac{1}{5}}+t_2R^{\frac{2}{5}}+t_3R^{\frac{3}{5}}+t_4R^{\frac{4}{5}}\] \NFolio{I}{87}où \(t_0\), \(t_1\), \(t_2\) etc. sont des fonctions rationnelles de \(R\) et des coefficiens de l'équation proposée. On en tire (§ II)
\[t_1R^{\frac{1}{5}}=\frac{1}{5}(x_1+\alpha^4x_2+\alpha^3x_3+\alpha^2x_4+\alpha x_5)=p',\]
où
\[\alpha^4+\alpha^3+\alpha^2+\alpha+1=0.\]
De l'équation \(p'=t_1R^{\frac{1}{5}}\) on tire \(p'^5=t_1^5R\). Or \(t_1^5R\) étant de la forme \(u+u'\sqrt{s^2}\) on aura \(p'^5=u+u'\sqrt{s^2}\), ce qui donne
\[(p'^5-u)^2=u'^2s^2.\]
Cette équation donne \(p'\) par une équation du dixième degré, dont tous les coefficiens sont des fonctions symétriques; mais d'après le dernier théorème du paragraphe précédent cela est impossible; car puisque
\[p'=\frac{1}{5}(x_1+\alpha^4x_2+\alpha^3x_3+\alpha^2x_4+\alpha x_5),\]
\(p'\) aurait 120 valeurs différentes, ce qui est une contradiction.

Nous concluons donc qu'il est impossible de résoudre algébriquement l'équation générale du cinquième degré.

Il suit immédiatement de ce théorème, qu'il est de même impossible de résoudre algébriquement les équations générales des degrés supérieurs au cinquième. Donc les équations des quatre premiers degrés sont les seules qui puissent être résolues algébriquement d'une manière générale.

\ShortRule
\Head{\SecMark{I-7-s76}{APPENDICE. ANALYSE DU MÉMOIRE PRÉCÉDENT.}APPENDICE.}
\Head{ANALYSE DU MÉMOIRE PRÉCÉDENT.}
\ShortRule
\Center{Bulletin des sciences math., astr., phys. et chim. publié par le B\textsuperscript{on} \emph{de Férussac}, t. 6, p. 347; Paris 1826.}
\ShortRule
L'auteur démontre, dans ce mémoire, qu'il est impossible de résoudre algébriquement l'équation générale du cinquième degré; car toute fonction \NFolio{I}{88}algébrique des coefficiens de la proposée, étant substituée à la place de l'inconnue, conduit à une absurdité. Dans un premier paragraphe, l'auteur cherche l'expression générale des fonctions algébriques de plusieurs quantités, d'après la définition qu'une fonction algébrique résulte, 1\textsuperscript{o} d'additions, 2\textsuperscript{o} de multiplications, 3\textsuperscript{o} de divisions, et 4\textsuperscript{o} d'extractions de racines dont les exposans sont des nombres \emph{premiers}. Les soustractions, les élévations aux puissances et l'extraction des racines avec des exposans \emph{composés} rentrent dans les opérations précédentes. D'où il résulte, 1\textsuperscript{o} que toute fonction \emph{rationnelle et entière} des quantités \(x_1\), \(x_2\), \(x_3\) etc. c'est-à-dire, toute fonction qui peut être formée au moyen des \emph{deux} premières opérations mentionnées, peut s'exprimer par une somme d'un nombre \emph{fini} de termes de la forme \(Ax_1^{m_1}x_2^{m_2}\ldots\), \(A\) étant une constante et \(m_1\), \(m_2\), \(\ldots\) des nombres entiers; 2\textsuperscript{o} que toute fonction \emph{rationnelle} des mêmes quantités, c'est-à-dire, toute fonction qui peut être formée au moyen des \emph{trois} premières opérations, peut s'exprimer par un quotient de deux fonctions \emph{entières}; 3\textsuperscript{o} que toute fonction algébrique peut être formée par des répétitions des opérations indiquées par
\[p'=f(x_1,x_2,x_3\ldots p_1^{\frac{1}{n_1}},p_2^{\frac{1}{n_2}},\ldots),\tag{1}\]
où \(f\) désigne une fonction rationnelle des quantités entre les parenthèses; \(p_1\), \(p_2\), \(\ldots\) des fonctions rationnelles de \(x_1\), \(x_2\ldots\), et \(n_1\), \(n_2\ldots\) des nombres premiers. On nommera, pour abréger, \emph{fonction algébrique du premier ordre}, une fonction telle que \(p'\). Si maintenant on formait une nouvelle fonction dans laquelle des fonctions du premier ordre entrassent de la même manière que \(p_1\), \(p_2\ldots\) entrent dans \(p'\), on aurait une \emph{fonction algébrique du second ordre}; et, en général, une fonction de l'ordre \(\mu\) serait celle qui pourrait contenir des fonctions de tous les ordres, jusqu'à l'ordre \(\mu-1\), combinées entre elles \emph{algébriquement}. Bien entendu que cette fonction de l'ordre \(\mu\) ne peut pas s'abaisser à un ordre inférieur, par des réductions des fonctions qui la composent. En outre, si cette même fonction de l'ordre \(\mu\) contient \(m\) quantités de cet ordre, on dira qu'elle est du \(m\)\textsuperscript{\emph{ième}} \emph{degré}; et en la désignant par \(v\), on pourra poser
\[v=q_0+p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}}\tag{2}\]
c'est-à-dire que l'on a ce premier \emph{théorème}: \emph{Toute fonction algébrique \(v\) de l'ordre \(\mu\) et du degré \(m\), peut être représentée par la formule (2), où \(n\) est un nombre premier, \(q_0\), \(q_2\), \(\ldots\) \(q_{n-1}\) des fonctions algébriques de l'ordre \(\mu\) et du degré \(m-1\) tout au plus, et \(p\) une fonction algébrique de l'ordre \(\mu-1\),} \NFolio{I}{89}\emph{telle qu'il est impossible d'exprimer \(p^{\frac{1}{n}}\) par une fonction rationnelle de \(p\), \(q_0\), \(q_2\ldots q_{n-1}\).}

Après avoir ainsi trouvé l'expression générale des fonctions algébriques, l'auteur considère, dans un deuxième paragraphe, une équation quelconque dont les coefficiens sont des fonctions rationnelles des quantités \(x_1\), \(x_2\ldots\) et qu'on suppose résoluble algébriquement. En désignant donc par \(y\) l'inconnue, et par
\[\varphi(x_1,x_2,x_3\ldots y)=0\tag{3}\]
l'équation même, il faut que le premier membre se réduise à zéro, en mettant pour \(y\) une certaine fonction de la forme (2). Par cette substitution l'équation (3) se changera en une autre de la forme
\[r_0+r_1p^{\frac{1}{n}}+r_2p^{\frac{2}{n}}+\cdots+r_{n-1}p^{\frac{n-1}{n}}=0,\tag{4}\]
où \(r_0\), \(r_1\), \(r_2\), \(r_3\ldots\) sont des fonctions rationnelles de \(x_1\), \(x_2\), \(x_3\ldots\) et de \(q_0\), \(q_2\), \(q_3\ldots\) Cette équation entraine\Sic{M0039} les suivantes:
\[r_0=0,\quad r_1=0,\quad r_2=0,\ldots r_{n-1}=0;\tag{5}\]
car dans le cas contraire, l'équation (4) pourrait donner la valeur de \(p^{\frac{1}{n}}\) en fonction \emph{rationnelle} de \(p\), \(r_0\), \(r_1\ldots r_{n-1}\), ce qui est contre l'énoncé du théorème précédent. Si les équations (5) ont lieu, l'équation (4) et par suite l'équation (3), seront de même satisfaites par toutes les valeurs de \(y\) qu'on obtiendra en mettant, au lieu de \(p^{\frac{1}{n}}\) les \(n-1\) valeurs \(\alpha p^{\frac{1}{n}}\), \(\alpha^2p^{\frac{1}{n}}\), \(\ldots\) \(\alpha^{n-1}p^{\frac{1}{n}}\), où \(\alpha\) est une racine imaginaire de l'unité. Par là on aura les valeurs de \(n\) racines de l'équation (3), savoir
\[\begin{aligned} y_1&=q_0+p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}},\\ y_2&=q_0+\alpha p^{\frac{1}{n}}+\alpha^2q_2p^{\frac{2}{n}}+\cdots+\alpha^{n-1}q_{n-1}p^{\frac{n-1}{n}},\\ &\Dots\\ y_n&=q_0+\alpha^{n-1}p^{\frac{1}{n}}+\alpha^{n-2}q_2p^{\frac{2}{n}}+\cdots+\alpha q_{n-1}p^{\frac{n-1}{n}}; \end{aligned}\]
ces équations donnent les \(n\) quantités \(p^{\frac{1}{n}}\), \(q_0\), \(q_2\ldots q_{n-1}\) en fonctions \emph{rationnelles} des racines \(y_1\), \(y_2\ldots y_n\).

Si maintenant \(fx=0\) est une équation algébrique générale, résoluble \emph{algébriquement}, et \(x_1\), \(x_2\ldots\) les racines de cette équation, on doit avoir \NFolio{I}{90}\[x=s_0+v^{\frac{1}{n}}+s_2v^{\frac{2}{n}}+\cdots+s_{n-1}v^{\frac{n-1}{n}},\]
cette formule étant analogue à la formule (2). D'après ce qu'on vient de voir \(v^{\frac{1}{n}}\), \(s_0\), \(s_2\ldots s_{n-1}\) seront des fonctions rationnelles des racines de l'équation proposée. Cela posé, considérons l'une quelconque des quantités \(v\), \(s_0\), \(s_2\ldots s_{n-1}\), par exemple \(v\); en désignant par \(n'\) le nombre de toutes les valeurs \emph{différentes} de \(v\), qu'on obtiendra en échangeant entre elles de toutes les manières possibles les racines de l'équation proposée, on peut former une équation du degré \(n'\) qui ait toutes ces valeurs pour racines, et dont les coefficiens soient des fonctions rationnelles et symétriques des valeurs de \(v\), et par suite des fonctions rationnelles de \(x_1\), \(x_2\ldots\) En faisant donc
\[v=t_0+u^{\frac{1}{\nu}}+t_2u^{\frac{2}{\nu}}+\cdots+t_{\nu-1}u^{\frac{\nu-1}{\nu}},\]
toutes les quantités \(u\), \(t_0\), \(t_2\ldots t_{\nu-1}\) seront des fonctions rationnelles des valeurs de \(v\), et par suite de \(x_1\), \(x_2\ldots\) En poursuivant ce raisonnement, on établira le théorème suivant:

\emph{Deuxième théorème: Si une équation algébrique est résoluble algébriquement, on peut toujours donner à la racine une forme telle, que toutes les expressions algébriques dont elle est composée pourront s'exprimer par des fonctions rationnelles des racines de l'équation proposée.}

Dans le troisième paragraphe on démontre, d'après un mémoire de M. \emph{Cauchy}, inséré dans le cahier XVII\textsuperscript{e} du \emph{Journal de l'École Polytechnique}, que, 1\textsuperscript{o} le nombre des valeurs d'une fonction rationnelle de \(n\) quantités, ne peut s'abaisser au-dessous du plus grand nombre premier contenu dans \(n\), sans devenir égal à 2 ou à 1; 2\textsuperscript{o} que toute fonction rationnelle qui a deux valeurs différentes aura la forme
\[p+q(x_1-x_2)(x_1-x_3)\cdots(x_2-x_3)\cdots(x_3-x_4)\cdots\]
et que, si elle contient 5 quantités, elle deviendra
\[\begin{gathered} p+q(x_1-x_2)(x_1-x_3)(x_1-x_4)(x_1-x_5)(x_2-x_3)(x_2-x_4)\\ (x_2-x_5)(x_3-x_4)(x_3-x_5)(x_4-x_5), \end{gathered}\]
où \(p\) et \(q\) sont des fonctions invariables.

On démontre ensuite que toute fonction rationnelle de cinq quantités qui a cinq valeurs différentes peut être mise sous la forme \NFolio{I}{91}\[v=r_0+r_1x+r_2x^2+r_3x^3+r_4x^4,\]
où \(r_0\), \(r_1\ldots r_4\) sont des fonctions invariables, et \(x\) une des cinq quantités en question.

En combinant cette équation avec l'équation
\[\begin{aligned} (x-x_1)(x-x_2)&(x-x_3)(x-x_4)(x-x_5)\\ &=x^5-ax^4+bx^3-cx^2+dx-e=0, \end{aligned}\]
on en peut tirer les valeurs de \(x\) sous la forme
\[x=s_0+s_1v+s_2v^2+s_3v^3+s_4v^4,\]
\(s_0\), \(s_1\ldots\) étant des fonctions invariables de \(x_1\), \(x_2\ldots\) Finalement on arrive à ce théorème connu: \emph{Troisième théorème: Si une fonction rationnelle de plusieurs quantités \(x_1\), \(x_2\ldots\) a \(m\) valeurs différentes, on pourra toujours trouver une équation du degré \(m\) dont tous les coefficiens sont des fonctions invariables de \(x_1\), \(x_2\ldots\) et qui ont\Sic{M0040} les \(m\) valeurs de la fonction pour racines; mais il est impossible de trouver une équation de la même forme d'un degré moins élevé, qui aura une ou plusieurs de ces valeurs pour racines.}

Au moyen des théorèmes établis dans les trois premiers paragraphes, l'auteur démontre ensuite, dans le quatrième, qu'il est impossible de résoudre algébriquement l'équation générale du cinquième degré.

En effet, en supposant que l'équation générale du cinquième degré soit résoluble algébriquement, on pourra, en vertu du théorème (1), exprimer toutes les fonctions algébriques dont une racine est composée, par des fonctions rationnelles des racines; donc, puisqu'il est impossible d'exprimer une racine d'une équation générale par une fonction rationnelle des coefficiens, il faut qu'on ait
\[R^{\frac{1}{m}}=v,\]
où \(R^{\frac{1}{m}}\) est une des fonctions du premier ordre qui se trouvent dans l'expression de la racine, \(R\) étant une fonction rationnelle des coefficiens de l'équation proposée, c'est-à-dire, une fonction invariable des racines, et \(v\) une fonction rationnelle des mêmes racines. Cette équation donne \(v^m-R=0\); et pour \(v\), \(m\) valeurs différentes, résultant du changement des racines entre elles. Maintenant le nombre des valeurs d'une fonction rationnelle de cinq variables, doit être diviseur du produit \(2.3.4.5\); il faut donc que \(m\), qui est un nombre premier, soit un des trois nombres 2, 3, 5; mais selon le \NFolio{I}{92}théorème cité de M. \emph{Cauchy}, le nombre 3 sera exclu, et par conséquent il ne restera pour \(m\) que les deux valeurs 5 et 2.

1. Soit d'abord \(m=5\); on aura, d'après ce qu'on a vu précédemment,
\[v=R^{\frac{1}{5}}=r_0+r_1x+r_2x^2+r_3x^3+r_4x^4,\]
et de là
\[x=s_0+s_1R^{\frac{1}{5}}+s_2R^{\frac{2}{5}}+s_3R^{\frac{3}{5}}+s_4R^{\frac{4}{5}},\]
\(s_0\), \(s_1\), \(\ldots\) étant, de même que \(R\), des fonctions invariables des racines. Cette valeur donne, selon ce qui a été établi dans le deuxième paragraphe, pour \(s_1R^{\frac{1}{5}}\), une fonction rationnelle des racines, savoir:
\[s_1R^{\frac{1}{5}}=\frac{1}{5}(x_1+\alpha^4x_2+\alpha^3x_3+\alpha^2x_4+\alpha x_5)=z,\]
\(\alpha\) étant une racine imaginaire de l'équation \(\alpha^5-1=0\); mais cela est impossible, car le second membre a 120 valeurs différentes, tandis qu'il doit être racine de l'équation \(z^5-s_1^5R=0\), qui n'est que du cinquième degré. Le nombre \(m\) ne peut donc être égal à 5.

2. Soit \(m=2\). Alors \(v\) aura deux valeurs qui, selon ce que M. \emph{Cauchy} a démontré, doivent avoir la forme
\[v=p+qs=\sqrt{R},\]
où
\[s=(x_1-x_2)(x_1-x_3)\cdots(x_4-x_5),\]
et \(p\) et \(q\) sont des fonctions invariables.

En échangeant entre elles les deux racines \(x_1\) et \(x_2\), on aura \(p-qs=-\sqrt{R}\), et par conséquent \(p=0\), et par suite
\[\sqrt{R}=qs.\]

De là il suit que toutes les fonctions algébriques du premier ordre qui se trouvent dans l'expression de la racine, doivent être de la forme \(\alpha+\beta\sqrt{s^2}\), où \(\alpha\) et \(\beta\) sont des fonctions invariables. Maintenant il est impossible d'exprimer une racine de l'équation générale du cinquième degré, par une fonction de cette forme; par conséquent il faut qu'il y ait, dans l'expression de la racine, des fonctions du deuxième ordre, et qui doivent contenir un radical de la forme \NFolio{I}{93}\[\sqrt[m]{\alpha+\beta\sqrt{s^2}}=v,\]
où \(\beta\) n'est pas égal à zéro; \(m\) est un nombre premier et \(v\) une fonction rationnelle des racines. En changeant \(x_1\) en \(x_2\) on aura
\[\sqrt[m]{\alpha-\beta\sqrt{s^2}}=v_1,\]
ce qui donne \(vv_1=\sqrt[m]{\alpha^2-\beta^2s^2}\). Maintenant \(\alpha^2-\beta^2s^2\) est une fonction invariable; si donc \(vv_1\) n'est pas de même une fonction invariable, il faut que \(m\) soit égal à 2; mais alors on aura \(v=\sqrt{\alpha+\beta\sqrt{s^2}}\), ce qui donne pour \(v\) quatre valeurs différentes; or cela est impossible: donc il faut que \(vv_1\) soit une fonction invariable. Soit cette fonction représentée par \(\gamma\), on aura \(v_1=\frac{\gamma}{v}\). Cela posé, considérons l'expression
\[v+v_1=\sqrt[m]{\alpha+\beta\sqrt{s^2}}+\frac{\gamma}{\sqrt[m]{\alpha+\beta\sqrt{s^2}}}=p=\sqrt[m]{R}+\frac{\gamma}{\sqrt[m]{R}}.\]
Cette valeur de \(p\) peut être racine d'une équation du \(m\)\textsuperscript{\emph{ième}} degré, et, comme cette équation sera nécessairement irréductible, \(p\) aura \(m\) valeurs différentes; donc \(m\) sera égal à 5.

Alors on aura
\[R^{\frac{1}{5}}+\gamma R^{-\frac{1}{5}}=r_0+r_1x+r_2x^2+r_3x^3+r_4x^4=p,\]
d'où
\[x=s_0+s_1p+\cdots+s_4p^4=t_0+t_1R^{\frac{1}{5}}+t_2R^{\frac{2}{5}}+t_3R^{\frac{3}{5}}+t_4R^{\frac{4}{5}},\]
\(t_0\), \(t_1\ldots t_4\) étant des fonctions invariables. De là on tire, comme auparavant,
\[\begin{gathered} t_1R^{\frac{1}{5}}=\frac{1}{5}(x_1+\alpha^4x_2+\alpha^3x_3+\alpha^2x_4+\alpha x_5)=y,\\ y^5=t_1^5R=t_1^5(\alpha+\beta\sqrt{s^2}), \end{gathered}\]
et
\[(y^5-\alpha t_1^5)^2-t_1^{10}\beta^2s^2=0.\]

\NFolio{I}{94}Cette équation, dont les coefficiens sont des fonctions invariables, est du dixième degré par rapport à \(y\); mais cela est contraire au théorème (3), parce que \(y\) a 120 valeurs différentes.

Nous concluons donc en dernier lieu, qu'il est impossible de résoudre algébriquement l'équation \emph{générale} du cinquième degré. De là il suit immédiatement qu'il est, en général, impossible de résoudre algébriquement les équations générales d'un degré supérieur au quatrième.

\PaperStart{I-8}{2}{I, VIII. Remarque sur un mémoire}{1}
\NFolio{I}{95}\PaperNo{VIII.}
\PaperTitle{REMARQUE SUR LE MÉMOIRE N\textsuperscript{o} 4 DU PREMIER CAHIER DU JOURNAL DE M. CRELLE.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. I, Berlin 1826.}
\ShortRule
L'objet du mémoire est de trouver l'effet d'une force sur trois points donnés. Les résultats de l'auteur sont très justes, quand les trois points ne sont pas placés sur une même ligne droite; mais dans ce cas ils ne le sont pas. Les trois équations, par lesquelles les trois inconnues \(Q\), \(Q'\), \(Q''\) se déterminent, sont les suivantes
\[\left\{\begin{aligned} &P=Q+Q'+Q'',\\ &Q'b\sin\alpha=Q''c\sin\beta,\\ &Qa\sin\alpha=-Q''c\sin(\alpha+\beta). \end{aligned}\right.\tag{1}\]
Celles-ci ont lieu pour des valeurs quelconques de \(P\), \(a\), \(b\), \(c\), \(\alpha\) et \(\beta\). Elles donnent en général, comme l'auteur l'a trouvé,
\[\left\{\begin{aligned} Q&=-\frac{bc\sin(\alpha+\beta)}{r}P,\\ Q'&=\frac{ac\sin\beta}{r}P,\\ Q''&=\frac{ab\sin\alpha}{r}P, \end{aligned}\right.\tag{2}\]
où
\[r=ab\sin\alpha+ac\sin\beta-bc\sin(\alpha+\beta).\]
Or les équations (2) cessent d'être déterminées lorsque l'une ou l'autre des \NFolio{I}{96}quantités \(Q\), \(Q'\), \(Q''\) prend la forme \(\frac{0}{0}\), ce qui a lieu, comme on le voit aisément pour
\[\alpha=\beta=180^0.\]
Dans ce cas il faut recourir aux équations fondamentales (1), qui donnent alors
\[\begin{aligned} &P=Q+Q'+Q'',\\ &Q'b\sin 180^0=Q''c\sin 180^0,\\ &Qa\sin 180^0=-Q''c\sin 360^0. \end{aligned}\]
Or les deux dernières équations sont identiques puisque
\[\sin 180^0=\sin 360^0=0.\]
Donc dans le cas où
\[\alpha=\beta=180^0,\]
il n'existe qu'une seule équation, savoir
\[P=Q+Q'+Q'',\]
et, par suite, les valeurs de \(Q\), \(Q'\), \(Q''\) ne peuvent alors se tirer des équations établies par l'auteur.

\PaperStart{I-9}{2}{I, IX. Résolution d'un problème de mécanique}{1}
\NFolio{I}{97}\PaperNo{IX.}
\PaperTitle{RÉSOLUTION D'UN PROBLÈME DE MECANIQUE.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. I, Berlin 1826.}
\ShortRule
\FigCurve BCDEMPA
Soit \(BDMA\) une courbe quelconque. Soit \(BC\) une droite horizontale et \(CA\) une droite verticale. Supposons qu'un point sollicité par la pesanteur se meuve sur la courbe, un point quelconque \(D\) étant son point de départ. Soit \(\tau\) le temps qui s'est écoulé quand le mobile est parvenu à un point donné \(A\), et soit \(a\) la hauteur \(EA\). La quantité \(\tau\) sera une certaine fonction de \(a\), qui dépendra de la forme de la courbe. Réciproquement la forme de la courbe dépendra de cette fonction. Nous allons examiner comment, à l'aide d'une intégrale définie, on peut trouver l'équation de la courbe pour laquelle \(\tau\) est une fonction continue donnée de \(a\).

Soit \(AM=s\), \(AP=x\), et soit \(t\) le temps que le mobile emploie à parcourir l'arc \(DM\). D'après les règles de la mécanique on a \(-\frac{ds}{dt}=\sqrt{a-x}\), donc \(dt=-\frac{ds}{\sqrt{a-x}}\). Il s'ensuit, lorsqu'on prend l'intégrale depuis \(x=a\) jusqu'à \(x=0\),
\[\tau=-\int_a^0\frac{ds}{\sqrt{a-x}}=\int_0^a\frac{ds}{\sqrt{a-x}},\]
\(\int_\alpha^\beta\) désignant que les limites de l'intégrale sont \(x=\alpha\) et \(x=\beta\). Soit maintenant
\[\tau=\varphi a\] \NFolio{I}{98}la fonction donnée, on aura
\[\varphi a=\int_0^a\frac{ds}{\sqrt{a-x}},\]
équation de laquelle on doit tirer \(s\) en fonction de \(x\). Au lieu de cette équation, nous allons considérer cette autre plus générale
\[\varphi a=\int_0^a\frac{ds}{(a-x)^n},\]
de laquelle nous chercherons à déduire l'expression de \(s\) en \(x\).

Désignons par \(\Gamma\alpha\) la fonction
\[\Gamma\alpha=\int_0^1 dx\left(\log\frac{1}{x}\right)^{\alpha-1},\]
on a comme on sait
\[\int_0^1 y^{\alpha-1}(1-y)^{\beta-1}dy=\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(a\Sic{M0044}+\beta)},\]
où \(\alpha\) et \(\beta\) doivent être supérieurs à zéro. Soit \(\beta=1-n\), on trouvera
\[\int_0^1\frac{y^{\alpha-1}dy}{(1-y)^n}=\frac{\Gamma\alpha.\Gamma(1-n)}{\Gamma(\alpha+1-n)},\]
d'où l'on tire, en faisant \(z=ay\),
\[\int_0^a\frac{z^{\alpha-1}dz}{(a-z)^n}=\frac{\Gamma\alpha.\Gamma(1-n)}{\Gamma(\alpha+1-n)}a^{\alpha-n}.\]
En multipliant par \(\frac{da}{(x-a)^{1-n}}\) et prenant l'intégrale depuis \(a=0\) jusqu'à \(a=x\), on trouve
\[\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{z^{\alpha-1}dz}{(a-z)^n}=\frac{\Gamma\alpha.\Gamma(1-n)}{\Gamma(\alpha+1-n)}\int_0^x\frac{a^{\alpha-n}da}{(x-a)^{1-n}}.\]
En faisant \(a=xy\), on aura
\[\int_0^x\frac{a^{\alpha-n}da}{(x-a)^{1-n}}=x^\alpha\int_0^1\frac{y^{\alpha-n}dy}{(1-y)^{1-n}}=x^\alpha\frac{\Gamma(\alpha-n+1)\Gamma n}{\Gamma(\alpha+1)},\]
donc
\[\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{z^{\alpha-1}dz}{(a-z)^n}=\Gamma n.\Gamma(1-n)\frac{\Gamma\alpha}{\Gamma(\alpha+1)}x^\alpha.\] \NFolio{I}{99}Or d'après une propriété connue de la fonction \(\Gamma\), on a
\[\Gamma(\alpha+1)=\alpha\Gamma\alpha;\]
on aura donc en substituant:
\[\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{z^{\alpha-1}dz}{(a-z)^n}=\frac{x^\alpha}{\alpha}\Gamma n.\Gamma(1-n).\]
En multipliant par \(\alpha\varphi\alpha.d\alpha\), et intégrant par rapport à \(\alpha\), on trouve
\[\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{(\int\varphi\alpha.\alpha z^{\alpha-1}d\alpha)dz}{(a-z)^n}=\Gamma n.\Gamma(1-n)\int\varphi\alpha.x^\alpha d\alpha.\]
Soit
\[\int\varphi\alpha.x^\alpha d\alpha=fx,\]
on en tire en différentiant,
\[\int\varphi\alpha.\alpha x^{\alpha-1}d\alpha=f'x,\]
donc
\[\int\varphi\alpha.\alpha z^{\alpha-1}d\alpha=f'z;\]
par conséquent
\[\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{f'z.dz}{(a-z)^n}=\Gamma n.\Gamma(1-n)fx,\]
ou, puisque \(\Gamma n.\Gamma(1-n)=\frac{\pi}{\sin n\pi}\),
\[fx=\frac{\sin n\pi}{\pi}\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{f'z.dz}{(a-z)^n}.\tag{1}\]

A l'aide de cette équation, il sera facile de tirer la valeur de \(s\) de l'équation
\[\varphi a=\int_0^a\frac{ds}{(a-x)^n}.\]
Qu'on multiplie cette équation par \(\frac{\sin n\pi}{\pi}\frac{da}{(x-a)^{1-n}}\), et qu'on prenne l'intégrale depuis \(a=0\) jusqu'à \(a=x\), on aura
\[\frac{\sin n\pi}{\pi}\int_0^x\frac{\varphi a.da}{(x-a)^{1-n}}=\frac{\sin n\pi}{\pi}\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{ds}{(a-x)^n},\]
donc en vertu de l'équation (1) \NFolio{I}{100}\[s=\frac{\sin n\pi}{\pi}\int_0^x\frac{\varphi a.da}{(x-a)^{1-n}}.\]

Soit maintenant \(n=\frac{1}{2}\), on obtient
\[\varphi a=\int_0^a\frac{ds}{\sqrt{a-x}}\]
et
\[s=\frac{1}{\pi}\int_0^x\frac{\varphi a.da}{\sqrt{x-a}}.\]
Cette équation donne l'arc \(s\) par l'abscisse \(x\), et par suite la courbe est entièrement déterminée.

Nous allons appliquer l'expression trouvée à quelques exemples.

I. Soit
\[\varphi a=\alpha_0a^{\mu_0}+\alpha_1a^{\mu_1}+\cdots+\alpha_ma^{\mu_m}=\sum\alpha a^\mu,\]
la valeur de \(s\) sera
\[s=\frac{1}{\pi}\int_0^x\frac{da}{\sqrt{x-a}}\sum\alpha a^\mu=\frac{1}{\pi}\sum\left(\alpha\int_0^x\frac{a^\mu da}{\sqrt{x-a}}\right).\]
Si l'on fait \(a=xy\), on aura
\[\int_0^x\frac{a^\mu da}{\sqrt{x-a}}=x^{\mu+\frac{1}{2}}\int_0^1\frac{y^\mu dy}{\sqrt{1-y}}=x^{\mu+\frac{1}{2}}\frac{\Gamma(\mu+1)\Gamma(\frac{1}{2})}{\Gamma(\mu+\frac{3}{2})},\]
donc
\[s=\frac{\Gamma(\frac{1}{2})}{\pi}\sum\frac{\alpha\Gamma(\mu+1)}{\Gamma(\mu+\frac{3}{2})}x^{\mu+\frac{1}{2}},\]
ou, puisque \(\Gamma(\frac{1}{2})=\sqrt{\pi}\),
\[s=\sqrt{\frac{x}{\pi}}\left[\alpha_0\frac{\Gamma(\mu_0+1)}{\Gamma(\mu_0+\frac{3}{2})}x^{\mu_0}+\alpha_1\frac{\Gamma(\mu_1+1)}{\Gamma(\mu_1+\frac{3}{2})}x^{\mu_1}+\cdots+\alpha_m\frac{\Gamma(\mu_m+1)}{\Gamma(\mu_m+\frac{3}{2})}x^{\mu_m}\right].\]

Si l'on suppose p. ex. que \(m=0\), \(\mu_0=0\), c'est-à-dire que la courbe cherchée soit isochrone, on trouve
\[s=\sqrt{\frac{x}{\pi}}\alpha_0\frac{\Gamma(1)}{\Gamma(\frac{3}{2})}=\frac{\alpha_0}{\frac{1}{2}\Gamma(\frac{1}{2})}\sqrt{\frac{x}{\pi}}=\frac{2\alpha_0}{\pi}\sqrt{x},\]
or \(s=\frac{2\alpha_0}{\pi}\sqrt{x}\) est l'équation connue de la cycloide.

\NFolio{I}{101}II. Soit
\[\begin{aligned} &\varphi a\quad\text{depuis}\quad a=0\quad\text{jusqu'à}\quad a=a_0,\quad\text{égal à}\quad\varphi_0a\\ &\varphi a\quad\text{depuis}\quad a=a_0\quad\text{jusqu'à}\quad a=a_1,\quad\text{égal à}\quad\varphi_1a\\ &\varphi a\quad\text{depuis}\quad a=a_1\quad\text{jusqu'à}\quad a=a_2,\quad\text{égal à}\quad\varphi_2a\\ &\Dots\\ &\varphi a\quad\text{depuis}\quad a=a_{m-1}\quad\text{jusqu'à}\quad a=a_m,\quad\text{égal à}\quad\varphi_ma, \end{aligned}\]
on aura
\[\begin{aligned} &\pi s=\int_0^x\frac{\varphi_0a.da}{\sqrt{a-x\Sic{M0046}}},\quad\text{depuis}\quad x=0\quad\text{jusqu'à}\quad x=a_0,\\ &\pi s=\int_0^{a_0}\frac{\varphi_0a.da}{\sqrt{a-x}}+\int_{a_0}^x\frac{\varphi_1a.da}{\sqrt{a-x}},\quad\text{depuis}\quad x=a_0\quad\text{jusqu'à}\quad x=a_1,\\ &\pi s=\int_0^{a_0}\frac{\varphi_0a.da}{\sqrt{a-x}}+\int_{a_0}^{a_1}\frac{\varphi_1a.da}{\sqrt{a-x}}+\int_{a_1}^x\frac{\varphi_2a.da}{\sqrt{a-x}},\quad\text{depuis}\quad x=a_1\quad\text{jusqu'à}\quad x=a_2,\\ &\Dots\\ &\pi s=\int_0^{a_0}\frac{\varphi_0a.da}{\sqrt{a-x}}+\int_{a_0}^{a_1}\frac{\varphi_1a.da}{\sqrt{a-x}}+\cdots+\int_{a_{m-2}}^{a_{m-1}}\frac{\varphi_{m-1}a.da}{\sqrt{a-x}}+\int_{a_{m-1}}^x\frac{\varphi_ma.da}{\sqrt{a-x}},\\ &\qquad\text{depuis}\quad x=a_{m-1}\quad\text{jusqu'à}\quad x=a_m, \end{aligned}\]
où il faut remarquer que les fonctions \(\varphi_0a\), \(\varphi_1a\), \(\varphi_2a\ldots\varphi_ma\) doivent être telles que
\[\varphi_0a_0=\varphi_1a_0,\quad\varphi_1a_1=\varphi_2a_1,\quad\varphi_2a_2=\varphi_3a_2,\quad\text{etc.,}\]
car la fonction \(\varphi a\) doit nécessairement être continue.

\PaperStart{I-10}{2}{I, X. Une généralisation de la formule binôme}{1}
\NFolio{I}{102}\PaperNo{X.}
\PaperTitle{DÉMONSTRATION D'UNE EXPRESSION DE LAQUELLE LA FORMULE BINOME EST UN CAS PARTICULIER.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 1, Berlin 1826.}
\ShortRule
Cette expression est la suivante:
\[\begin{aligned} (x+\alpha)^n=x^n&+\frac{n}{1}\alpha(x+\beta)^{n-1}+\frac{n(n-1)}{1.2}\alpha(\alpha-2\beta)(x+2\beta)^{n-2}+\cdots\\ &+\frac{n(n-1)\ldots(n-\mu+1)}{1.2\ldots\mu}\alpha(\alpha-\mu\beta)^{\mu-1}(x+\mu\beta)^{n-\mu}+\cdots\\ &+\frac{n}{1}\alpha(\alpha-(n-1)\beta)^{n-2}(x+(n-1)\beta)+\alpha(\alpha-n\beta)^{n-1}; \end{aligned}\]
\(x\), \(\alpha\) et \(\beta\) sont des quantités quelconques, \(n\) est un nombre entier positif.

Lorsque \(n=0\), l'expression donne
\[(x+\alpha)^0=x^0,\]
qu'il fallait. Or on peut, comme il suit, démontrer que si l'expression subsiste pour \(n=m\), elle doit aussi subsister pour \(n=m+1\), c'est-à-dire qu'elle est vraie en général.

Soit
\[\begin{aligned} (x+\alpha)^m=x^m&+\frac{m}{1}\alpha(x+\beta)^{m-1}+\frac{m(m-1)}{1.2}\alpha(\alpha-2\beta)(x+2\beta)^{m-2}+\cdots\\ &+\frac{m}{1}\alpha(\alpha-(m-1)\beta)^{m-2}(x+(m-1)\beta)+\alpha(\alpha-m\beta)^{m-1}. \end{aligned}\]
En multipliant par \((m+1)dx\) et intégrant, on trouve \NFolio{I}{103}\[\begin{aligned} (x+\alpha)^{m+1}=x^{m+1}&+\frac{m+1}{1}\alpha(x+\beta)^m+\frac{(m+1)m}{1.2}\alpha(\alpha-2\beta)(x+2\beta)^{m-1}+\cdots\\ &+\frac{m+1}{1}\alpha(\alpha-m\beta)^{m-1}(x+m\beta)+C, \end{aligned}\]
\(C\) étant la constante arbitraire. Pour trouver sa valeur posons \(x=-(m+1)\beta\), les deux dernières équations donneront
\[\begin{gathered} (\alpha-(m+1)\beta)^m=(-1)^m\left[(m+1)^m\beta^m-m^m\alpha\beta^{m-1}\right.\\ \left.+\frac{m}{2}(m-1)^{m-1}\alpha(\alpha-2\beta)\beta^{m-2}-\frac{m(m-1)}{2.3}(m-2)^{m-2}\alpha(\alpha-3\beta)^2\beta^{m-3}+\cdots\right],\\ (\alpha-(m+1)\beta)^{m+1}=(-1)^{m+1}\left[(m+1)^{m+1}\beta^{m+1}-(m+1)m^m\alpha\beta^m\right.\\ \left.+\frac{(m+1)m}{2}(m-1)^{m-1}\alpha(a\Sic{M0051}-2\beta)\beta^{m-1}-\cdots\right]+C. \end{gathered}\]
Multipliant la première de ces équations par \((m+1)\beta\) et ajoutant le produit à la seconde, on trouve
\[C=(\alpha-(m+1)\beta)^{m+1}+(m+1)\beta(\alpha-(m+1)\beta)^m,\]
ou bien
\[C=\alpha(\alpha-(m+1)\beta)^m.\]

Il s'ensuit que l'équation proposée subsiste de même pour \(n=m+1\). Or elle a lieu pour \(n=0\); donc elle aura lieu pour \(n=0\), \(1\), \(2\), \(3\) etc. c'est-à-dire pour toute valeur entière et positive de \(n\).

Si l'on fait \(\beta=0\), on obtient la formule binome. Si l'on fait \(\alpha=-x\), on trouve
\[\begin{aligned} 0=x^n-\frac{n}{1}x(x+\beta)^{n-1}&+\frac{n(n-1)}{1.2}x(x+2\beta)^{n-1}\\ &-\frac{n(n-1)(n-2)}{1.2.3}x(x+3\beta)^{n-1}+\cdots \end{aligned}\]
ou en divisant par \(x\),
\[\begin{aligned} 0=x^{n-1}-\frac{n}{1}(x+\beta)^{n-1}&+\frac{n(n-1)}{1.2}(x+2\beta)^{n-1}\\ &-\frac{n(n-1)(n-2)}{1.2.3}(x+3\beta)^{n-1}+\cdots \end{aligned}\]
ce qui est d'ailleurs connu; car le second membre de cette équation n'est autre chose que
\[(-1)^n\Delta^n(x^{n-1}),\]
en faisant la différence constante égale à \(\beta\).

\ShortRule
\PaperStart{I-11}{2}{I, XI. L'intégration de ϱdx/√R}{1}
\NFolio{I}{104}\PaperNo{XI.}
\PaperTitle{SUR L'INTÉGRATION DE LA FORMULE DIFFÉRENTIELLE \(\frac{\varrho dx}{\sqrt{R}}\), \(R\) ET \(\varrho\) ÉTANT DES FONCTIONS ENTIÈRES.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 1, Berlin 1826.}
\ShortRule
\Head{1.}
Si l'on différentie par rapport à \(x\) l'expression
\[z=\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}},\tag{1}\]
où \(p\), \(q\) et \(R\) sont des fonctions entières d'une quantité variable \(x\), on obtiendra
\[dz=\frac{dp+d(q\sqrt{R})}{p+q\sqrt{R}}-\frac{dp-d(q\sqrt{R})}{p-q\sqrt{R}},\]
ou
\[dz=\frac{(p-q\sqrt{R})[dp+d(q\sqrt{R})]-(p+q\sqrt{R})[dp-d(q\sqrt{R})]}{p^2-q^2R},\]
c'est-à-dire,
\[dz=\frac{2pd(q\sqrt{R})-2dp.q\sqrt{R}}{p^2-q^2R}.\]
Or
\[d(q\sqrt{R})=dq\sqrt{R}+\frac{1}{2}q\frac{dR}{\sqrt{R}},\]
donc par substitution
\[dz=\frac{pqdR+2(pdq-qdp)R}{(p^2-q^2R)\sqrt{R}},\] \NFolio{I}{105}par conséquent, en faisant
\[\begin{gathered} pq\frac{dR}{dx}+2\left(p\frac{dq}{dx}-q\frac{dp}{dx}\right)R=M,\\ p^2-q^2R=N, \end{gathered}\tag{2}\]
on aura
\[dz=\frac{Mdx}{N\sqrt{R}},\tag{3}\]
où, comme on le voit aisément, \(M\) et \(N\) sont des fonctions entières de \(x\). Or, \(z\) étant égal à \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\), on aura en intégrant
\[\int\frac{Mdx}{N\sqrt{R}}=\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}.\tag{4}\]

Il s'ensuit que dans la différentielle \(\frac{\varrho dx}{\sqrt{R}}\) on peut trouver une infinité de formes différentes pour la fonction rationnelle \(\varrho\), qui rendent cette différentielle intégrable par des logarithmes, savoir par une expression de la forme \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\). La fonction \(\varrho\) contient, comme on le voit par les équations (2), outre \(R\), encore deux fonctions indéterminées \(p\) et \(q\); c'est par ces fonctions qu'elle sera déterminée.

On peut renverser la question et demander s'il est possible de supposer les fonctions \(p\) et \(q\) telles, que \(\varrho\) ou \(\frac{M}{N}\) prenne une forme déterminée donnée. La solution de ce problème conduit à une foule de résultats intéressants, que l'on doit considérer comme autant de propriétés des fonctions de la forme \(\int\frac{\varrho dx}{\sqrt{R}}\). Dans ce mémoire je me bornerai au cas où \(\frac{M}{N}\) est une fonction entière de \(x\), en essayant de résoudre ce problème général:

„Trouver toutes les différentielles de la forme \(\frac{\varrho dx}{\sqrt{R}}\), où \(\varrho\) et \(R\) sont des fonctions entières de \(x\), dont les intégrales puissent s'exprimer par une fonction de la forme \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\).

\NFolio{I}{106}\Head{2.}
En différentiant l'équation
\[N=p^2-q^2R,\]
on obtient
\[dN=2pdp-2qdq.R-q^2dR;\]
donc en multipliant par \(p\),
\[pdN=2p^2dp-2pqdq.R-pq^2dR,\]
c'est-à-dire, lorsqu'on remet à la place de \(p^2\) sa valeur \(N+q^2R\),
\[pdN=2Ndp+2q^2dp.R-2pqdq.R-pq^2dR,\]
ou
\[pdN=2Ndp-q[2(pdq-qdp)R+pqdR],\]
donc, puisque (2)
\[2(pdq-qdp)R+pqdR=Mdx,\]
on a
\[pdN=2Ndp-qMdx,\]
ou bien
\[qM=2N\frac{dp}{dx}-p\frac{dN}{dx},\]
donc
\[\frac{M}{N}=\left(2\frac{dp}{dx}-p\frac{dN}{Ndx}\right):q.\tag{5}\]
Maintenant \(\frac{M}{N}\) doit être une fonction entière de \(x\); en désignant cette fonction par \(\varrho\), on aura
\[q\varrho=2\frac{dp}{dx}-p\frac{dN}{Ndx}.\]
Il s'ensuit que \(p\frac{dN}{Ndx}\) doit être une fonction entière de \(x\). En faisant
\[N=(x+a)^m(x+a_1)^{m_1}\cdots(x+a_n)^{m_n},\]
on aura
\[\frac{dN}{Ndx}=\frac{m}{x+a}+\frac{m_1}{x+a_1}+\cdots+\frac{m_n}{x+a_n},\] \NFolio{I}{107}donc l'expression
\[p\left(\frac{m}{x+a}+\frac{m_1}{x+a_1}+\cdots+\frac{m_n}{x+a_n}\right)\]
doit de même être une fonction entière, ce qui ne peut avoir lieu à moins que le produit \((x+a)\cdots(x+a_n)\) ne soit facteur de \(p\). Il faut donc que
\[p=(x+a)\cdots(x+a_n)p_1,\]
\(p_1\) étant une fonction entière. Or
\[N=p^2-q^2R,\]
donc
\[(x+a)^m\cdots(x+a_n)^{m_n}=p_1^2(x+a)^2(x+a_1)^2\cdots(x+a_n)^2-q^2R.\]
Comme \(R\) n'a pas de facteur de la forme \((x+a)^2\), et comme on peut toujours supposer que \(p\) et \(q\) n'ont pas de facteur commun, il est clair que
\[m=m_1=\cdots=m_n=1,\]
et que
\[R=(x+a)(x+a_1)\cdots(x+a_n)R_1,\]
\(R_1\) étant une fonction entière. On a donc
\[N=(x+a)(x+a_1)\cdots(x+a_n),\quad R=NR_1,\]
c'est-à-dire que \(N\) doit être facteur de \(R\). On a de même \(p=Np_1\). En substituant ces valeurs de \(R\) et de \(p\) dans les équations (2), on trouvera les deux équations suivantes
\[\begin{gathered} p_1^2N-q^2R_1=1,\\ \frac{M}{N}=p_1q\frac{dR}{dx}+2\left(p\frac{dq}{dx}-q\frac{dp}{dx}\right)R_1=\varrho. \end{gathered}\tag{6}\]
La première de ces équations détermine la forme des fonctions \(p_1\), \(q\), \(N\) et \(R_1\); celles-ci étant déterminées, la seconde équation donnera ensuite la fonction \(\varrho\). On peut aussi trouver cette dernière fonction par l'équation (5).

\Head{3.}
Maintenant tout dépend de l'équation
\[p_1^2N-q^2R_1=1.\tag{7}\]
Cette équation peut bien être résolue par la méthode ordinaire des coefficiens \NFolio{I}{108}indéterminés, mais l'application de cette méthode serait ici extrêmement prolixe, et ne conduirait guère à un résultat général. Je vais donc prendre une autre route, semblable à celle qu'on emploie pour la résolution des équations indéterminées du second degré à deux inconnues. La seule différence est, qu'au lieu de nombres entiers, on aura à traiter des fonctions entières. Comme dans la suite nous aurons souvent besoin de parler du degré d'une fonction, je me servirai de la lettre \(\delta\) pour désigner ce degré, en sorte que \(\delta P\) désignera le degré de la fonction \(P\), par exemple,
\[\begin{gathered} \delta(x^m+ax^{m-1}+\cdots)=m,\\ \delta\left(\frac{x^5+cx}{x^3+e}\right)=2,\\ \delta\left(\frac{x+e}{x^2+k}\right)=-1,\quad\text{etc.} \end{gathered}\]
D'ailleurs, il est clair que les équations suivantes auront lieu:
\[\begin{aligned} \delta(PQ)&=\delta P+\delta Q,\\ \delta\left(\frac{P}{Q}\right)&=\delta P-\delta Q,\\ \delta(P^m)&=m\delta P; \end{aligned}\]
de plus
\[\delta(P+P')=\delta P,\]
si \(\delta P'\) est moindre que \(\delta P\). De même je désignerai, pour abréger, la partie entière d'une fonction rationnelle \(u\) par \(Eu\), en sorte que
\[u=Eu+u',\]
où \(\delta u'\) est négatif. Il est clair que
\[E(s+s')=Es+Es',\]
donc, lorsque \(\delta s'\) est négatif,
\[E(s+s')=Es.\]
Relativement à ce signe, on aura le théorème suivant:

„Lorsque les trois fonctions rationnelles \(u\), \(v\) et \(z\) ont la propriété que
\[u^2=v^2+z,\] \NFolio{I}{109}on aura, si \(\delta z<\delta v\),
\[Eu=\pm Ev.\]

En effet, on a par définition
\[\begin{aligned} u&=Eu+u',\\ v&=Ev+v', \end{aligned}\]
\(\delta u'\) et \(\delta v'\) étant négatifs; donc en substituant ces valeurs dans l'équation \(u^2=v^2+z\),
\[(Eu)^2+2u'Eu+u'^2=(Ev)^2+2v'Ev+v'^2+z.\]
Il s'ensuit
\[(Eu)^2-(Ev)^2=z+v'^2-u'^2+2v'Ev-2u'Eu=t,\]
ou bien,
\[(Eu+Ev)(Eu-Ev)=t.\]
On voit aisément que \(\delta t<\delta v\); au contraire \(\delta(Eu+Ev)(Eu-Ev)\) est au moins égal à \(\delta v\), si \((Eu+Ev)(Eu-Ev)\) n'est pas égal à zéro. Il faut donc nécessairement que \((Eu+Ev)(Eu-Ev)\) soit nul, ce qui donne
\[Eu=\pm Ev\quad\text{c. q. f. d.}\]

Il est clair que l'équation (7) ne saurait subsister à moins qu'on n'ait
\[\delta(Np_1^2)=\delta(R_1q^2),\]
c'est-à-dire,
\[\delta N+2\delta p_1=\delta R_1+2\delta q,\]
d'où
\[\delta(NR_1)=2(\delta q-\delta p_1+\delta R_1).\]
Le plus grand exposant de la fonction \(R\) doit donc être un nombre pair. Soit \(\delta N=n-m\), \(\delta R_1=n+m\).

\Head{4.}
Cela posé, au lieu de l'équation
\[p_1^2N-q^2R_1=1,\]
je vais proposer la suivante
\[p_1^2N-q^2R_1=v,\tag{8}\] \NFolio{I}{110}où \(v\) est une fonction entière dont le degré est moindre que \(\frac{\delta N+\delta R_1}{2}\). Cette équation, comme on le voit, est plus générale; elle peut être résolue par le même procédé.

Soit \(t\) la partie entière de la fonction fractionnaire \(\frac{R_1}{N}\), et soit \(t'\) le reste; cela posé, on aura
\[R_1=Nt+t',\tag{9}\]
et il est clair que \(t\) doit être du degré \(2m\), lorsque \(\delta N=n-m\) et \(\delta R_1=n+m\). En substituant cette expression de \(R_1\) dans l'équation (8), on en tirera
\[(p_1^2-q^2t)N-q^2t'=v.\tag{10}\]

Soit maintenant
\[t=t_1^2+t_1',\tag{11}\]
on peut toujours déterminer \(t_1\) de manière que le degré de \(t_1'\) soit moindre que \(m\). A cet effet, faisons
\[\begin{aligned} t&=\alpha_0+\alpha_1x+\cdots+\alpha_{2m}x^{2m},\\ t_1&=\beta_0+\beta_1x+\cdots+\beta_mx^m,\\ t_1'&=\gamma_0+\gamma_1x+\cdots+\gamma_{m-1}x^{m-1}; \end{aligned}\]
cela posé, l'équation (11) donnera
\[\begin{aligned} &\alpha_{2m}x^{2m}+\alpha_{2m-1}x^{2m-1}+\alpha_{2m-2}x^{2m-2}+\cdots+\alpha_{m-1}x^{m-1}+\cdots+\alpha_1x+\alpha_0\\ &\quad=\beta_m^2x^{2m}+2\beta_m\beta_{m-1}x^{2m-1}+(\beta_{m-1}^2+2\beta_m\beta_{m-2})x^{2m-2}+\cdots\\ &\qquad+\gamma_{m-1}x^{m-1}+\gamma_{m-2}x^{m-2}+\cdots+\gamma_1x+\gamma_0. \end{aligned}\]
De cette équation on déduira, en comparant les coefficiens entre eux,
\[\begin{aligned} \alpha_{2m}&=\beta_m^2,\\ \alpha_{2m-1}&=2\beta_m\beta_{m-1},\\ \alpha_{2m-2}&=2\beta_m\beta_{m-2}+\beta_{m-1}^2,\\ \alpha_{2m-3}&=2\beta_m\beta_{m-3}+2\beta_{m-1}\beta_{m-2},\\ \alpha_{2m-4}&=2\beta_m\beta_{m-4}+2\beta_{m-1}\beta_{m-3}+\beta_{m-2}^2,\\ &\Dots\\ \alpha_m&=2\beta_m\beta_0+2\beta_{m-1}\beta_1+2\beta_{m-2}\beta_2+\cdots,\\ \gamma_{m-1}&=\alpha_{m-1}-2\beta_{m-1}\beta_0-2\beta_{m-2}\beta_1-\cdots, \end{aligned}\] \NFolio{I}{111}\[\begin{aligned} \gamma_{m-2}&=\alpha_{m-2}-2\beta_{m-2}\beta_0-2\beta_{m-3}\beta_1-\cdots,\\ &\Dots\\ \gamma_2&=\alpha_2-2\beta_2\beta_0-\beta_1^2,\\ \gamma_1&=\alpha_1-2\beta_1\beta_0,\\ \gamma_0&=\alpha_0-\beta_0^2. \end{aligned}\]
Les \(m+1\) premières équations donnent toujours, comme il est aisé de le voir, les valeurs des \(m+1\) quantités \(\beta_m\), \(\beta_{m-1}\cdots\beta_0\), et les \(m\) dernières équations donnent les valeurs de \(\gamma_0\), \(\gamma_1\), \(\gamma_2\ldots\gamma_{m-1}\). L'équation supposée (11) est donc toujours possible.

Substituant dans l'équation (10), au lieu de \(t\), sa valeur tirée de l'équation (11), on aura
\[(p_1^2-q^2t_1^2)N-q^2(Nt_1'+t')=v;\tag{12}\]
d'où l'on tire
\[\left(\frac{p_1}{q}\right)^2=t_1^2+t_1'+\frac{t'}{N}+\frac{v}{q^2N}.\]
En remarquant que
\[\delta\left(t_1'+\frac{t'}{N}+\frac{v}{q^2N}\right)<\delta t_1,\]
on aura, par ce qui précède,
\[E\left(\frac{p_1}{q}\right)=\pm Et_1=\pm t_1,\]
donc
\[p_1=\pm t_1q+\beta,\quad\text{où}\quad\delta\beta<\delta q,\]
ou bien, comme on peut prendre \(t_1\) avec le signe qu'on voudra,
\[p_1=t_1q+\beta.\]
En substituant cette expression, au lieu de \(p_1\) dans l'équation (12), elle se changera en
\[(\beta^2+2\beta t_1q)N-q^2s=v,\tag{13}\]
où, pour abréger, on a fait
\[Nt_1'+t'=s.\]
De cette équation il est facile de tirer \NFolio{I}{112}\[\left(\frac{q}{\beta}-\frac{t_1N}{s}\right)^2=\frac{N(t_1^2N+s)}{s^2}-\frac{v}{s\beta^2},\]
ou, puisque \(t_1^2N+s=R_1\) (car \(R_1=tN+t'\), \(s=Nt_1'+t'\), et \(t=t_1^2+t_1'\)),
\[\left(\frac{q}{\beta}-\frac{t_1N}{s}\right)^2=\frac{R_1N}{s^2}-\frac{v}{s\beta^2}.\]

Soit maintenant
\[R_1N=r^2+r',\quad\text{où}\quad\delta r'<\delta r,\]
on aura
\[\left(\frac{q}{\beta}-\frac{t_1N}{s}\right)^2=\left(\frac{r}{s}\right)^2+\frac{r'}{s^2}-\frac{v}{s\beta^2}.\]
Or, on voit aisément que
\[\delta\left(\frac{r'}{s^2}-\frac{v}{s\beta^2}\right)<\delta\left(\frac{r}{s}\right),\]
donc
\[E\left(\frac{q}{\beta}-\frac{t_1N}{s}\right)=E\left(\frac{r}{s}\right),\]
et par suite
\[E\left(\frac{q}{\beta}\right)=E\left(\frac{r+t_1N}{s}\right);\]
donc en faisant
\[E\left(\frac{r+t_1N}{s}\right)=2\mu,\]
on aura
\[q=2\mu\beta+\beta_1,\quad\text{où}\quad\delta\beta_1<\delta\beta.\]
En substituant cette expression de \(q\) dans l'équation (13), on aura
\[\beta^2N+2\beta t_1N(2\mu\beta+\beta_1)-s(4\mu^2\beta^2+4\mu\beta_1\beta+\beta_1^2)=v,\]
c'est-à-dire,
\[\beta^2(N+4\mu t_1N-4s\mu^2)+2(t_1N-2\mu s)\beta\beta_1-s\beta_1^2=v.\]
Faisant pour abréger
\[\begin{gathered} s_1=N+4\mu t_1N-4s\mu^2,\\ t_1N-2\mu s=-r_1, \end{gathered}\tag{14}\]
on obtient
\[s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=v.\tag{15}\]
Puisque \(E\left(\frac{r+t_1N}{s}\right)=2\mu\), on a \NFolio{I}{113}\[r+t_1N=2s\mu+\varepsilon,\quad\text{où}\quad\delta\varepsilon<\delta s,\]
par suite la dernière des équations (14) donnera
\[r_1=r-\varepsilon.\]

En multipliant l'expression de \(s_1\) par \(s\), on obtient
\[ss_1=Ns+4\mu t_1Ns-4s^2\mu^2=Ns+t_1^2N^2-(2s\mu-t_1N)^2.\]
Or \(2s\mu-t_1N=r_1\), donc
\[ss_1=Ns+t_1^2N^2-r_1^2,\quad\text{et}\quad r_1^2+ss_1=N(s+t_1^2N);\]
de plus on a
\[s+t_1^2N=R_1,\]
donc
\[r_1^2+ss_1=NR_1=R.\tag{16}\]
D'après ce qui précède on a \(R=r^2+r'\), donc
\[r^2-r_1^2=ss_1-r',\quad(r+r_1)(r-r_1)=ss_1-r'.\]
Or puisque \(\delta r'<\delta r\), il suit de cette équation que
\[\delta(ss_1)=\delta(r+r_1)(r-r_1),\]
c'est-à-dire, puisque \(r-r_1=\varepsilon\), où \(\delta\varepsilon<\delta r\),
\[\delta s+\delta s_1=\delta r+\delta\varepsilon.\]
Or \(\delta s>\delta\varepsilon\), donc
\[\delta s_1<\delta r.\]
On a de plus \(s=Nt_1'+t'\), où \(\delta t'<\delta N\) et \(\delta t_1'<\delta t_1\), donc
\[\delta s<\delta N+\delta t_1.\]
Mais \(R=N(s+t_1^2N)\), par conséquent,
\[\delta R=2\delta t_1+2\delta N,\]
et puisque \(\delta R=2\delta r=2\delta r_1\), on aura
\[\delta t_1+\delta N=\delta r_1.\]
On en conclut
\[\delta s<\delta r_1.\]

\NFolio{I}{114}L'équation \(p_1^2N-q^2R_1=v\) est donc transformée en celle-ci:
\[s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=v,\]
où
\[\delta r_1=\frac{1}{2}\delta R=n,\quad\delta\beta_1<\delta\beta,\quad\delta s<n,\quad\delta s_1<n.\]
On obtient cette équation, comme on vient de le voir, en faisant
\[\begin{aligned} p_1&=t_1q+\beta,\\ q&=2\mu\beta+\beta_1, \end{aligned}\tag{17}\]
\(t_1\) étant déterminé par l'équation
\[t=t_1^2+t_1',\quad\text{où}\quad\delta t_1'<\delta t_1,\quad t=E\left(\frac{R_1}{N}\right),\]
et \(\mu\) par l'équation,
\[2\mu=E\left(\frac{r+t_1N}{s}\right),\]
où
\[r^2+r'=R_1N,\quad s=Nt_1'+R_1-Nt.\]
De plus on a
\[\left\{\begin{aligned} &r_1=2\mu s-t_1N,\\ &s_1=N+4\mu t_1N-4s\mu^2,\\ &r_1^2+ss_1=R_1N=R. \end{aligned}\right.\tag{18}\]
Il s'agit maintenant de l'équation (15).

\Head{5.}
\Head{\emph{Résolution de l'équation: \(s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=v\), où \(\delta s<\delta r_1\), \(\delta s_1<\delta r_1\), \(\delta v<\delta r_1\), \(\delta\beta_1<\delta\beta\).}}
En divisant l'équation
\[s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=v,\tag{19}\]
par \(s_1\beta_1^2\), on obtient
\[\frac{\beta^2}{\beta_1^2}-2\frac{r_1}{s_1}\frac{\beta}{\beta_1}-\frac{s}{s_1}=\frac{v}{s_1\beta_1^2},\]
donc
\[\left(\frac{\beta}{\beta_1}-\frac{r_1}{s_1}\right)^2=\left(\frac{r_1}{s_1}\right)^2+\frac{s}{s_1}+\frac{v}{s_1\beta_1^2}.\] \NFolio{I}{115}On tire de là, en remarquant que \(\delta\left(\frac{s}{s_1}+\frac{v}{s_1\beta_1^2}\right)<\delta\left(\frac{r_1}{s_1}\right)\),
\[E\left(\frac{\beta}{\beta_1}-\frac{r_1}{s_1}\right)=\pm E\left(\frac{r_1}{s_1}\right),\]
donc
\[E\left(\frac{\beta}{\beta_1}\right)=E\left(\frac{r_1}{s_1}\right)\cdot(1\pm 1),\]
où l'on doit prendre le signe \(+\), car l'autre signe donnerait \(E\left(\frac{\beta}{\beta_1}\right)=0\); donc
\[E\left(\frac{\beta}{\beta_1}\right)=2E\left(\frac{r_1}{s_1}\right),\]
par conséquent, en faisant
\[E\left(\frac{r_1}{s_1}\right)=\mu_1,\]
on aura
\[\beta=2\beta_1\mu_1+\beta_2,\quad\text{où}\quad\delta\beta_2<\delta\beta_1.\]
Substituant cette valeur de \(\beta\) dans l'équation proposée, on a
\[s_1(\beta_2^2+4\beta_1\beta_2\mu_1+4\mu_1^2\beta_1^2)-2r_1\beta_1(\beta_2+2\mu_1\beta_1)-s\beta_1^2=v,\]
ou bien
\[s_2\beta_1^2-2r_2\beta_1\beta_2-s_1\beta_2^2=-v,\tag{20}\]
où
\[r_2=2\mu_1s_1-r_1,\quad s_2=s+4r_1\mu_1-4s_1\mu_1^2.\]

L'équation \(E\left(\frac{r_1}{s_1}\right)=\mu_1\) donne
\[r_1=\mu_1s_1+\varepsilon_1,\quad\text{où}\quad\delta\varepsilon_1<\delta s_1.\]
On obtient par là,
\[\begin{aligned} r_2&=r_1-2\varepsilon_1,\\ s_2&=s+4\varepsilon_1\mu_1, \end{aligned}\]
donc, comme il est facile de le voir,
\[\delta r_2=\delta r_1,\quad\delta s_2<\delta r_2.\]
L'équation (19) a par conséquent la même forme que l'équation (20); on peut donc appliquer à celle-ci la même opération, c'est-à-dire en faisant \NFolio{I}{116}\[\mu_2=E\left(\frac{r_2}{s_2}\right),\quad r_2=s_2\mu_2+\varepsilon_2,\quad\beta_1=2\mu_2\beta_2+\beta_3,\]
on aura
\[s_3\beta_2^2-2r_3\beta_2\beta_3-s_2\beta_3^2=v,\]
où
\[\begin{gathered} r_3=2\mu_2s_2-r_2=r_2-2\varepsilon_2,\\ s_3=s_1+4r_2\mu_2-4s_2\mu_2^2=s_1+4\varepsilon_2\mu_2,\\ \delta\beta_3<\delta\beta_2. \end{gathered}\]

En continuant ce procédé, on obtiendra, après \(n-1\) transformations, cette équation:
\[\begin{gathered} s_n\beta_{n-1}^2-2r_n\beta_{n-1}\beta_n-s_{n-1}\beta_n^2=(-1)^{n-1}v,\\ \text{où}\quad\delta\beta_n<\delta\beta_{n-1}. \end{gathered}\tag{21}\]
Les quantités \(s_n\), \(r_n\), \(\beta_n\), sont déterminées par les équations suivantes:
\[\begin{aligned} \beta_{n-1}&=2\mu_n\beta_n+\beta_{n+1},\\ \mu_n&=E\left(\frac{r_n}{s_n}\right),\\ r_n&=2\mu_{n-1}s_{n-1}-r_{n-1},\\ s_n&=s_{n-2}+4r_{n-1}\mu_{n-1}-4s_{n-1}\mu_{n-1}^2. \end{aligned}\]
A ces équations on peut ajouter celles-ci:
\[\begin{aligned} r_n&=\mu_ns_n+\varepsilon_n,\\ r_n&=r_{n-1}-2\varepsilon_{n-1},\\ s_n&=s_{n-2}+4\varepsilon_{n-1}\mu_{n-1}. \end{aligned}\]
Or, les nombres \(\delta\beta\), \(\delta\beta_1\), \(\delta\beta_2\ldots\delta\beta_n\), etc. formant une série décroissante, on doit nécessairement, après un certain nombre de transformations, trouver un \(\beta_n\) égal à zéro. Soit donc
\[\beta_m=0,\]
l'équation (21) donnera, en posant \(n=m\),
\[s_m\beta_{m-1}^2=(-1)^{m-1}v.\tag{22}\]

Voilà l'équation générale de condition pour la résolubilité de l'équation (19); \(s_m\) dépend des fonctions \(s\), \(s_1\), \(r_1\), et \(\beta_{m-1}\) doit être pris de manière à satisfaire à la condition \NFolio{I}{117}\[\delta s_m+2\delta\beta_{m-1}<\delta r.\]
L'équation (22) fait voir, que pour tous les \(s\), \(s_1\) et \(r_1\), on peut trouver une infinité de valeurs de \(v\), qui satisfont à l'équation (19).

En substituant dans l'équation proposée, au lieu de \(v\), sa valeur \((-1)^{m-1}s_m\beta_{m-1}^2\), on obtiendra
\[s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=(-1)^{m-1}s_m\beta_{m-1}^2,\]
équation toujours résoluble. On voit aisément que \(\beta\) et \(\beta_1\) ont le facteur commun \(\beta_{m-1}\). Donc, si l'on suppose que \(\beta\) et \(\beta_1\) n'ont pas de facteur commun, \(\beta_{m-1}\) sera indépendant de \(x\). On peut donc faire \(\beta_{m-1}=1\), d'où résulte cette équation,
\[s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=(-1)^{m-1}s_m.\]

Les fonctions \(\beta\), \(\beta_1\), \(\beta_2\ldots\) sont déterminées par l'équation
\[\beta_{n-1}=2\mu_n\beta_n+\beta_{n+1},\]
en posant successivement \(n=1\), \(2\), \(3\ldots m-1\) et en remarquant que \(\beta_m=0\). On obtient par là
\[\begin{aligned} \beta_{m-2}&=2\mu_{m-1}\beta_{m-1},\\ \beta_{m-3}&=2\mu_{m-2}\beta_{m-2}+\beta_{m-1},\\ \beta_{m-4}&=2\mu_{m-3}\beta_{m-3}+\beta_{m-2},\\ &\Dots\\ \beta_3&=2\mu_4\beta_4+\beta_5,\\ \beta_2&=2\mu_3\beta_3+\beta_4,\\ \beta_1&=2\mu_2\beta_2+\beta_3,\\ \beta&=2\mu_1\beta_1+\beta_2. \end{aligned}\]
Ces équations donnent
\[\begin{aligned} \frac{\beta}{\beta_1}&=2\mu_1+\frac{1}{\frac{\beta_1}{\beta_2}},\\ \frac{\beta_1}{\beta_2}&=2\mu_2+\frac{1}{\frac{\beta_2}{\beta_3}},\\ &\Dots \end{aligned}\] \NFolio{I}{118}\[\begin{aligned} \frac{\beta_{m-3}}{\beta_{m-2}}&=2\mu_{m-2}+\frac{1}{\frac{\beta_{m-2}}{\beta_{m-1}}},\\ \frac{\beta_{m-2}}{\beta_{m-1}}&=2\mu_{m-1}. \end{aligned}\]
On en tire par des substitutions successives:
\[\frac{\beta}{\beta_1}=2\mu_1+\cfrac{1}{2\mu_2+\cfrac{1}{2\mu_3+\ddots+\cfrac{1}{2\mu_{m-2}+\cfrac{1}{2\mu_{m-1}}}}}.\]
On aura donc les valeurs de \(\beta\) et de \(\beta_1\) en transformant cette fraction continue en fraction ordinaire.

\Head{6.}
En substituant dans l'équation
\[p_1^2N-q^2R_1=v\]
pour \(v\) sa valeur \((-1)^{m-1}s_m\), on aura
\[p_1^2N-q^2R_1=(-1)^{m-1}s_m,\]
où
\[\begin{aligned} q&=2\mu\beta+\beta_1,\\ p_1&=t_1q+\beta, \end{aligned}\]
donc
\[\frac{p_1}{q}=t_1+\frac{\beta}{q}=t_1+\frac{1}{\frac{q}{\beta}};\]
or
\[\frac{q}{\beta}=2\mu+\frac{\beta_1}{\beta};\]
par conséquent,
\[\frac{p_1}{q}=t_1+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\cfrac{1}{2\mu_2+\ddots+\cfrac{1}{2\mu_{m-1}}}}}.\]

L'équation
\[p_1^2N-q^2R_1=v\] \NFolio{I}{119}donne
\[\begin{aligned} \left(\frac{p_1}{q}\right)^2&=\frac{R_1}{N}+\frac{v}{q^2N},\\ \frac{p_1}{q}&=\sqrt{\frac{R_1}{N}+\frac{v}{q^2N}}; \end{aligned}\]
donc en supposant \(m\) infini
\[\frac{p_1}{q}=\sqrt{\frac{R_1}{N}};\]
donc
\[\sqrt{\frac{R_1}{N}}=t_1+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\cfrac{1}{2\mu_2+\cfrac{1}{2\mu_3+\text{etc.}}}}}\]
On trouve donc les valeurs de \(p_1\) et de \(q\) par la transformation de la fonction \(\sqrt{\frac{R_1}{N}}\) en fraction continue.\Fn{L'équation ci-dessus n'exprime pas une égalité absolue. Elle indique seulement d'une manière abrégée, comment on peut trouver les quantités \(t_1\), \(\mu\), \(\mu_1\), \(\mu_2\ldots\) Si toutefois la fraction continue a une valeur, celle-ci sera toujours égale à \(\sqrt{\frac{R_1}{N}}\).}

\Head{7\Sic{M0057}}
Soit maintenant \(v=a\), l'on aura
\[s_m=(-1)^{m-1}a.\]
Donc si l'équation
\[p_1^2N-q^2R_1=a,\]
est résoluble, il faut qu'au moins une des quantités,
\[s,\quad s_1,\quad s_2\ldots s_m,\quad\text{etc.,}\]
soit indépendante de \(x\).

D'autre part, lorsqu'une de ces quantités est indépendante de \(x\), il est toujours possible de trouver deux fonctions entières \(p_1\) et \(q\) qui satisfassent à cette équation. En effet, lorsque \(s_m=a\), on aura les valeurs de \(p_1\) et de \(q\) en transformant la fraction continue \NFolio{I}{120}\[\frac{p_1}{q}=t_1+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\cfrac{1}{2\mu_2+\ddots+\cfrac{1}{2\mu_{m-1}}}}}\]
en fraction ordinaire. Les fonctions \(s\), \(s_1\), \(s_2\), etc., sont en général, comme il est aisé de le voir, du degré \(n-1\), lorsque \(NR_1\) est du degré \(2n\). L'équation de condition
\[s_m=a,\]
donnera donc \(n-1\) équations entre les coefficiens des fonctions \(N\) et \(R_1\); il n'y a donc que \(n+1\) de ces coefficiens qu'on puisse prendre arbitrairement, les autres sont déterminés par les équations de condition.

\Head{8.}
De ce qui précède, il s'ensuit qu'on trouve toutes les valeurs de \(R_1\) et de \(N\), qui rendent la différentielle \(\frac{\varrho dx}{\sqrt{R_1N}}\) intégrable par une expression de la forme
\[\log\frac{p+q\sqrt{R_1N}}{p-q\sqrt{R_1N}},\]
en faisant successivement les quantités \(s\), \(s_1\), \(s_2\ldots s_m\), indépendantes de \(x\).

Puisque \(p=p_1N\), on a de même,
\[\int\frac{\varrho dx}{\sqrt{R_1N}}=\log\frac{p_1\sqrt{N}+q\sqrt{R_1}}{p_1\sqrt{N}-q\sqrt{R_1}};\]
ou bien
\[\left\{\begin{aligned} &\int\frac{\varrho dx}{\sqrt{R_1N}}=\log\frac{y\sqrt{N}+\sqrt{R_1}}{y\sqrt{N}-\sqrt{R_1}},\\ &\text{où}\\ &y=t_1+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\cfrac{1}{2\mu_2+\ddots+\cfrac{1}{2\mu_{m-1}}}}}, \end{aligned}\right.\tag{23}\]
en supposant \(s_m\) égal à une constante.

Les quantités \(R_1\), \(N\), \(p_1\) et \(q\) étant ainsi déterminées, on trouve \(\varrho\) \NFolio{I}{121}par l'équation (5). Cette équation donne, en mettant \(p_1N\) au lieu de \(p\), et \(\varrho\) au lieu de \(\frac{M}{N}\),
\[\varrho=\left(p_1\frac{dN}{dx}+2N\frac{dp_1}{dx}\right):q.\]
Il s'ensuit que
\[\delta\varrho=\delta p_1+\delta N-1-\delta q=\delta p-\delta q-1.\]
Or on a vu que \(\delta p-\delta q=n\), donc
\[\delta\varrho=n-1.\]
Donc si la fonction \(R\) ou \(R_1N\) est du degré \(2n\), la fonction \(\varrho\) sera nécessairement du degré \(n-1\).

\Head{9.}
Nous avons vu plus haut que
\[R=R_1N;\]
mais on peut toujours supposer que la fonction \(N\) est constante. En effet on a
\[\int\frac{\varrho dx}{\sqrt{R_1N}}=\log\frac{p_1\sqrt{N}+q\sqrt{R_1}}{p_1\sqrt{N}-q\sqrt{R_1}},\]
et par conséquent,
\[\int\frac{\varrho dx}{\sqrt{R_1N}}=\frac{1}{2}\log\left(\frac{p_1\sqrt{N}+q\sqrt{R_1}}{p_1\sqrt{N}-q\sqrt{R_1}}\right)^2=\frac{1}{2}\log\frac{p_1^2N+q^2R_1+2p_1q\sqrt{R_1N}}{p_1^2N+q^2R_1-2p_1q\sqrt{R_1N}};\]
ou, en faisant \(p_1^2N+q^2R_1=p'\) et \(2p_1q=q'\),
\[\int\frac{2\varrho dx}{\sqrt{R}}=\log\frac{p'+q'\sqrt{R}}{p'-q'\sqrt{R}}.\]
Il est clair que \(p'\) et \(q'\) n'ont pas de facteur commun; on peut donc toujours poser
\[N=1.\]
Au lieu de l'équation \(p_1^2N-q_2\Sic{M0058}R_1=1\), on a alors celle-ci,
\[p'^2-q'^2R=1,\] \NFolio{I}{122}dont on obtient la solution en faisant \(N=1\) et mettant \(R\) au lieu de \(R_1\).

Ayant \(N=1\), on voit aisément que
\[t=R;\quad t_1=r;\quad R=r^2+s;\]
donc
\[\left\{\begin{aligned} &\frac{p'}{q'}=r+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\cfrac{1}{2\mu_2+\ddots+\cfrac{1}{2\mu_{m-1}}}}},\\ &R=r^2+s,\\ &\mu=E\left(\frac{r}{s}\right),\quad r=s\mu+\varepsilon,\\ &r_1=r-2\varepsilon,\quad s_1=1+4\varepsilon\mu,\\ &\mu_1=E\left(\frac{r_1}{s_1}\right),\quad r_1=s_1\mu_1+\varepsilon_1,\\ &r_2=r_1-2\varepsilon_1,\quad s_2=s+4\varepsilon_1\mu_1,\\ &\Dots\\ &\mu_n=E\left(\frac{r_n}{s_n}\right),\quad r_n=\mu_ns_n+\varepsilon_n,\\ &r_{n+1}=r_n-2\varepsilon_n,\quad s_{n+1}=s_{n-1}+4\varepsilon_n\mu_n,\\ &\Dots\\ &\mu_{m-1}=E\left(\frac{r_{m-1}}{s_{m-1}}\right),\quad r_{m-1}=\mu_{m-1}s_{m-1}+\varepsilon_{m-1},\\ &r_m=r_{m-1}-2\varepsilon_{m-1},\quad s_m=s_{m-2}+4\varepsilon_{m-1}\mu_{m-1}=a. \end{aligned}\right.\tag{24}\]
Ayant déterminé les quantités \(R\), \(r\), \(\mu\), \(\mu_1\ldots\mu_{m-1}\) par ces équations, on aura
\[\left\{\begin{aligned} &\int\frac{\varrho dx}{\sqrt{R}}=\log\frac{p'+q'\sqrt{R}}{p'-q'\sqrt{R}},\\ &\text{où}\\ &\varrho=\frac{2}{q'}\frac{dp'}{dx}, \end{aligned}\right.\tag{25}\]
ce qui résulte de l'équation (5) en y posant \(N=1\).

\NFolio{I}{123}\Head{10.}
On peut donner à l'expression \(\log\frac{p_1\sqrt{N}+q\sqrt{R_1}}{p_1\sqrt{N}-q\sqrt{R_1}}\) une forme plus simple, savoir,
\[\begin{aligned} \log\frac{p_1\sqrt{N}+q\sqrt{R_1}}{p_1\sqrt{N}-q\sqrt{R_1}}&=\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}\\ &+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\log\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}, \end{aligned}\]
ce qu'on peut démontrer comme il suit. Soit
\[\frac{\alpha_m}{\beta_m}=t_1+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\ddots+\cfrac{1}{2\mu_{m-1}}}},\]
on a par la théorie des fractions continues,
\[\alpha_m=\alpha_{m-2}+2\mu_{m-1}\alpha_{m-1},\tag{a}\]
\[\beta_m=\beta_{m-2}+2\mu_{m-1}\beta_{m-1}.\tag{b}\]
De ces équations on tire, en éliminant \(\mu_{m-1}\),
\[\alpha_m\beta_{m-1}-\beta_m\alpha_{m-1}=-(\alpha_{m-1}\beta_{m-2}-\beta_{m-1}\alpha_{m-2}),\]
donc
\[\alpha_m\beta_{m-1}-\beta_m\alpha_{m-1}=(-1)^{m-1},\]
ce qui est connu.

Les deux équations (a) et (b) donnent encore
\[\begin{aligned} \alpha_m^2&=\alpha_{m-2}^2+4\alpha_{m-1}\alpha_{m-2}\mu_{m-1}+4\mu_{m-1}^2\alpha_{m-1}^2,\\ \beta_m^2&=\beta_{m-2}^2+4\beta_{m-1}\beta_{m-2}\mu_{m-1}+4\mu_{m-1}^2\beta_{m-1}^2. \end{aligned}\]
Il s'ensuit que
\[\begin{gathered} \alpha_m^2N-\beta_m^2R_1=\alpha_{m-2}^2N-\beta_{m-2}^2R_1\\ +4\mu_{m-1}(\alpha_{m-1}\alpha_{m-2}N-\beta_{m-1}\beta_{m-2}R_1)+4\mu_{m-1}^2(\alpha_{m-1}^2N-\beta_{m-1}^2R_1). \end{gathered}\]
Or on a
\[\begin{aligned} \alpha_m^2N-\beta_m^2R_1&=(-1)^{m-1}s_m,\\ \alpha_{m-1}^2N-\beta_{m-1}^2R_1&=(-1)^{m-2}s_{m-1},\\ \alpha_{m-2}^2N-\beta_{m-2}^2R_1&=(-1)^{m-3}s_{m-2}, \end{aligned}\] \NFolio{I}{124}donc, en substituant,
\[s_m=s_{m-2}+4(-1)^{m-1}\mu_{m-1}(\alpha_{m-1}\alpha_{m-2}N-\beta_{m-1}\beta_{m-2}R_1)-4\mu_{m-1}^2s_{m-1}.\]
Mais, d'après ce qui précède, on a
\[s_m=s_{m-2}+4\mu_{m-1}r_{m-1}-4s_{m-1}\mu_{m-1}^2,\]
donc
\[r_{m-1}=(-1)^{m-1}(\alpha_{m-1}\alpha_{m-2}N-\beta_{m-1}\beta_{m-2}R_1).\]

Soit
\[z_m=\alpha_m\sqrt{N}+\beta_m\sqrt{R_1},\quad\text{et}\quad z_m'=\alpha_m\sqrt{N}-\beta_m\sqrt{R_1},\]
on aura en multipliant,
\[z_mz_{m-1}'=\alpha_m\alpha_{m-1}N-\beta_m\beta_{m-1}R_1-(\alpha_m\beta_{m-1}-\alpha_{m-1}\beta_m)\sqrt{NR_1};\]
mais on vient de voir qu'on a
\[\alpha_m\beta_{m-1}-\alpha_{m-1}\beta_m=(-1)^{m-1},\quad\alpha_m\alpha_{m-1}N-\beta_m\beta_{m-1}R_1=(-1)^mr_m;\]
on tire de là
\[z_mz_{m-1}'=(-1)^m(r_m+\sqrt{R}),\]
et de la même manière,
\[z_m'z_{m-1}=(-1)^m(r_m-\sqrt{R});\]
on en tire en divisant,
\[\frac{z_m}{z_m'}\frac{z_{m-1}'}{z_{m-1}}=\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}};\]
ou, en multipliant par \(\frac{z_{m-1}}{z_{m-1}'}\),
\[\frac{z_m}{z_m'}=\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}\frac{z_{m-1}}{z_{m-1}'},\Sic{M0060}\]

En faisant successivement \(m=1\), \(2\), \(3\ldots m\), on aura,
\[\begin{aligned} \frac{z_1}{z_1'}&=\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}\frac{z_0}{z_0'}\\ \frac{z_2}{z_2'}&=\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}\frac{z_1}{z_1'}\\ &\Dots \end{aligned}\] \NFolio{I}{125}\[\frac{z_m}{z_m'}=\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}\frac{z_{m-1}}{z_{m-1}'},\]
d'où l'on tire,
\[\frac{z_m}{z_m'}=\frac{z_0}{z_0'}\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}\frac{r_3+\sqrt{R}}{r_3-\sqrt{R}}\cdots\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}.\]
Or on a
\[\begin{aligned} z_0&=\alpha_0\sqrt{N}+\beta_0\sqrt{R_1}=t_1\sqrt{N}+\sqrt{R_1},\\ z_0'&=\alpha_0\sqrt{N}-\beta_0\sqrt{R_1}=t_1\sqrt{N}-\sqrt{R_1}, \end{aligned}\]
et
\[\frac{z_m}{z_m'}=\frac{\alpha_m\sqrt{N}+\beta_m\sqrt{R_1}}{\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}},\]
donc
\[\frac{\alpha_m\sqrt{N}+\beta_m\sqrt{R_1}}{\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}}=\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}\cdot\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}\cdot\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}\cdots\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}},\]
et en prenant les logarithmes
\[\begin{gathered} \log\frac{\alpha_m\sqrt{N}+\beta_m\sqrt{R_1}}{\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}}\\ =\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\log\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}, \end{gathered}\tag{26}\]
ce qu'il fallait démontrer.

\Head{11.}
En différentiant l'expression \(z=\log\frac{\alpha_m\sqrt{N}+\beta_m\sqrt{R_1}}{\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}}\), on aura, après les réductions convenables,
\[dz=\frac{2(\alpha_md\beta_m-\beta_md\alpha_m)NR_1-\alpha_m\beta_m(R_1dN-NdR_1)}{(\alpha_m^2N-\beta_m^2R_1)\sqrt{NR_1}}.\]
Or on a
\[\alpha_m^2N-\beta_m^2R_1=(-1)^{m-1}s_m,\]
donc en faisant
\[(-1)^{m-1}\varrho_m=2\left(\alpha_m\frac{d\beta_m}{dx}-\beta_m\frac{d\alpha_m}{dx}\right)NR_1-\alpha_m\beta_m\left(\frac{R_1dN-NdR_1}{dx}\right),\tag{27}\] \NFolio{I}{126}on aura
\[dz=\frac{\varrho_m}{s_m}\frac{dx}{\sqrt{NR_1}},\]
et
\[z=\int\frac{\varrho_m}{s_m}\frac{dx}{\sqrt{NR_1}},\]
donc
\[\int\frac{\varrho_m}{s_m}\frac{dx}{\sqrt{NR_1}}=\log\frac{\alpha_m\sqrt{N}+\beta_m\sqrt{R_1}}{\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}},\]
ou bien
\[\int\frac{\varrho_m}{s_m}\frac{dx}{\sqrt{R}}=\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}.\tag{28}\]

Dans cette expression \(s_m\) est tout au plus du degré \((n-1)\) et \(\varrho_m\) est nécessairement du degré \((n-1+\delta s_m)\), ce dont on peut se convaincre de la manière suivante. En différentiant l'équation
\[\alpha_m^2N-\beta_m^2R_1=(-1)^{m-1}s_m,\tag{29}\]
on trouvera la suivante
\[2\alpha_md\alpha_mN+\alpha_m^2dN-2\beta_md\beta_m.R_1-\beta_m^2dR_1=(-1)^{m-1}ds_m,\]
ou, en multipliant par \(\alpha_mN\),
\[\alpha_m^2N(2Nd\alpha_m+\alpha_mdN)-2\alpha_m\beta_md\beta_mNR_1-\beta_m^2\alpha_mNdR_1=(-1)^{m-1}\alpha_mNds_m.\]
Mettant ici à la place de \(\alpha_m^2N\), sa valeur tirée de l'équation (29), on aura
\[\begin{aligned} (-1)^{m-1}s_m(2Nd\alpha_m+\alpha_mdN)+\beta_m[2NR_1\beta_md\alpha_m&+\alpha_m\beta_mR_1dN-2\alpha_md\beta_mNR_1\\ &-\beta_m\alpha_mNdR_1]=(-1)^{m-1}\alpha_mNds_m, \end{aligned}\]
c'est-à-dire,
\[\begin{aligned} \beta_m[2(\alpha_md\beta_m-\beta_md\alpha_m)&NR_1-\alpha_m\beta_m(R_1dN-NdR_1)]\\ &=(-1)^{m-1}[s_m(2Nd\alpha_m+\alpha_mdN)-\alpha_mNds_m]. \end{aligned}\]
En vertu de l'équation (27) le premier membre de cette équation est égal à \(\beta_m(-1)^{m-1}\varrho_mdx\); donc on aura
\[\beta_m\varrho_m=s_m\left(\frac{2Nd\alpha_m}{dx}+\frac{\alpha_mdN}{dx}\right)-\alpha_m\frac{Nds_m}{dx}.\tag{30}\] \NFolio{I}{127}Puisque \(\delta s_m<n\), le second membre de cette équation sera nécessairement du degré \((\delta s_m+\delta N+\delta\alpha_m-1)\), comme il est facile de le voir; donc
\[\delta\varrho_m=\delta s_m+\delta N+\delta\alpha_m-\delta\beta_m-1.\]
Or de l'équation (29) il suit que
\[2\delta\alpha_m+\delta N=2\delta\beta_m+\delta R_1,\]
donc
\[\delta\varrho_m=\delta s_m+\frac{\delta N+\delta R_1}{2}-1;\]
ou, puisque \(\delta N+\delta R_1=2n\),
\[\delta\varrho_m=\delta s_m+n-1,\]
c'est-à-dire que \(\varrho_m\) est nécessairement du degré \((\delta s_m+n-1)\). Il suit de là que la fonction \(\frac{\varrho_m}{s_m}\) est du degré \((n-1)\).

Faisant dans la formule (28) \(N=1\), on aura \(t_1=r\), et par conséquent
\[\int\frac{\varrho_mdx}{s_m\sqrt{R}}=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}},\tag{31}\]
où, suivant l'équation (30),
\[\beta_m\varrho_m=2s_m\frac{d\alpha_m}{dx}-\alpha_m\frac{ds_m}{dx}.\]

L'équation (28) donne, en faisant \(s_m=a\),
\[\begin{gathered} \int\frac{\varrho_mdx}{a\sqrt{R}}=\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}\\ \text{où}\quad\beta_m\varrho_m=a\left(2N\frac{d\alpha_m}{dx}+\alpha_m\frac{dN}{dx}\right), \end{gathered}\tag{32}\]
et lorsque \(N=1\),
\[\begin{gathered} \int\frac{\varrho_mdx}{\sqrt{R}}=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}},\\ \text{où}\quad\varrho_m=\frac{2}{\beta_m}\frac{d\alpha_m}{dx}. \end{gathered}\tag{33}\]

D'après ce qui précède, cette formule a la même généralité que la formule \NFolio{I}{128}(32), et donne toutes les intégrales de la forme \(\int\frac{\varrho dx}{\sqrt{R}}\), où \(\varrho\) et \(R\) sont des fonctions entières, qui sont exprimables par une fonction logarithmique de la forme \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\).

\Head{12.}
Dans l'équation (28) la fonction \(\frac{\varrho_m}{s_m}\) est donnée par l'équation (30). Mais on peut exprimer cette fonction d'une manière plus commode à l'aide des quantités \(t_1\), \(r_1\), \(r_2\), etc. \(\mu\), \(\mu_1\), \(\mu_2\), etc. En effet, soit
\[z_m=\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}},\]
on aura en différentiant,
\[dz_m=\frac{dr_m+\frac{1}{2}\frac{dR}{\sqrt{R}}}{r_m+\sqrt{R}}-\frac{dr_m-\frac{1}{2}\frac{dR}{\sqrt{R}}}{r_m-\sqrt{R}},\]
ou en réduisant,
\[dz_m=\frac{r_mdR-2Rdr_m}{r_m^2-R}\frac{1}{\sqrt{R}}.\tag{33'}\]
Or nous avons trouvé plus haut
\[s_m=s_{m-2}+4\mu_{m-1}r_{m-1}-4s_{m-1}\mu_{m-1}^2,\]
donc en multipliant par \(s_{m-1}\),
\[s_ms_{m-1}=s_{m-1}s_{m-2}+4\mu_{m-1}s_{m-1}r_{m-1}-4s_{m-1}^2\mu_{m-1}^2,\]
c'est-à-dire,
\[s_ms_{m-1}=s_{m-1}s_{m-2}+r_{m-1}^2-(2s_{m-1}\mu_{m-1}-r_{m-1})^2.\]
Mais on a
\[r_m=2s_{m-1}\mu_{m-1}-r_{m-1},\]
donc en substituant cette quantité,
\[s_ms_{m-1}=s_{m-1}s_{m-2}+r_{m-1}^2-r_m^2,\]
d'où l'on déduit par transposition,
\[r_m^2+s_ms_{m-1}=r_{m-1}^2+s_{m-1}s_{m-2}.\]

\NFolio{I}{129}Il suit de cette équation que \(r_m^2+s_ms_{m-1}\) a la même valeur pour tous les \(m\) et par conséquent que
\[r_m^2+s_ms_{m-1}=r_1^2+ss_1;\]
or nous avons vu plus haut que \(r_1^2+ss_1=R\), et par suite,
\[R=r_m^2+s_ms_{m-1}.\tag{34}\]
Substituant cette expression pour \(R\) dans l'équation (33'), on aura après les réductions convenables
\[dz_m=\frac{2dr_m}{\sqrt{R}}-\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}-\frac{ds_{m-1}}{s_{m-1}}\frac{r_m}{\sqrt{R}};\]
mais puisque \(r_m=2s_{m-1}\mu_{m-1}-r_{m-1}\), le terme \(-\frac{ds_{m-1}}{s_{m-1}}\frac{r_m}{\sqrt{R}}\) se transforme en \(-2\mu_{m-1}\frac{ds_{m-1}}{\sqrt{R}}+\frac{ds_{m-1}}{s_{m-1}}\frac{r_{m-1}}{\sqrt{R}}\). On obtient donc
\[dz_m=(2dr_m-2\mu_{m-1}ds_{m-1})\frac{1}{\sqrt{R}}-\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}+\frac{ds_{m-1}}{s_{m-1}}\frac{r_{m-1}}{\sqrt{R}},\]
et en intégrant
\[\int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}=-z_m+\int(2dr_m-2\mu_{m-1}ds_{m-1})\frac{1}{\sqrt{R}}+\int\frac{ds_{m-1}}{s_{m-1}}\frac{r_{m-1}}{\sqrt{R}}.\tag{35}\]

Cette expression est, comme on le voit, une formule de réduction pour les intégrales de la forme \(\int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}\). Car elle donne l'intégrale \(\int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}\) par une autre intégrale de la même forme et par une intégrale de la forme \(\int\frac{tdx}{\sqrt{R}}\) où \(t\) est une fonction entière. Mettant dans cette formule à la place de \(m\) successivement \(m\), \(m-1\), \(m-2\ldots3\), \(2\), \(1\), on obtiendra \(m\) équations semblables, dont la somme donnera la formule suivante (en remarquant que \(r_0=2s\mu-r_1=t_1N\) en vertu de l'équation \(r_1+t_1N=2s\mu\))
\[\begin{gathered} \int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}=-(z_1+z_2+z_3+\cdots+z_m)+\int\frac{ds}{s}\frac{t_1N}{\sqrt{R}}\\ +\int2(dr_1+dr_2+\cdots+dr_m-\mu ds-\mu_1ds_1-\cdots-\mu_{m-1}ds_{m-1})\frac{1}{\sqrt{R}}. \end{gathered}\]

On peut encore réduire l'intégrale \(\int\frac{ds}{s}\frac{t_1N}{\sqrt{R}}\). En différentiant l'expression \NFolio{I}{130}\[z=\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}},\]
on aura après quelques réductions,
\[dz=\frac{-2dt_1NR_1-t_1(R_1dN-NdR_1)}{(t_1^2N-R_1)\sqrt{R}}.\]
Or on a
\[R_1=t_1^2N+s;\]
substituant donc cette valeur de \(R_1\) dans l'équation ci-dessus, on trouve
\[dz=(2Ndt_1+t_1dN)\frac{1}{\sqrt{R}}-\frac{ds}{s}\frac{t_1N}{\sqrt{R}},\]
donc en intégrant
\[\int\frac{ds}{s}\frac{t_1N}{\sqrt{R}}=-z+\int(2Ndt_1+t_1dN)\frac{1}{\sqrt{R}}.\]
L'expression de \(\int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}\) se transforme par là en celle-ci,
\[\begin{gathered} \int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}=-(z+z_1+z_2+\cdots+z_m)\\ +\int\frac{2}{\sqrt{R}}(Ndt_1+\frac{1}{2}t_1dN+dr_1+\cdots+dr_m-\mu ds-\mu_1ds_1-\cdots-\mu_{m-1}ds_{m-1}), \end{gathered}\]
ou, en mettant à la place des quantités \(z\), \(z_1\), \(z_2\ldots\) leurs valeurs,
\[\begin{gathered} \int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}\\ =\int\frac{2}{\sqrt{R}}(Ndt_1+\frac{1}{2}t_1dN+dr_1+\cdots+dr_m-\mu ds-\mu_1ds_1-\cdots-\mu_{m-1}ds_{m-1})\\ -\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}-\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}-\log\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}-\cdots-\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}. \end{gathered}\tag{36}\]
Cette formule est entièrement la même que la formule (28); elle donne
\[\begin{aligned} &\frac{\varrho_m}{s_m}dx=-\frac{r_mds_m}{s_m}\\ &+2(Ndt_1+\frac{1}{2}t_1dN+dr_1+\cdots+dr_m-\mu ds-\cdots-\mu_{m-1}ds_{m-1}). \end{aligned}\tag{37}\]
Mais l'expression ci-dessus dispense du calcul des fonctions \(\alpha_m\) et \(\beta_m\).

\NFolio{I}{131}Si maintenant \(s_m\) est indépendant de \(x\), l'intégrale \(\int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}\) disparaît et l'on obtient la formule suivante:
\[\begin{gathered} \int\frac{2}{\sqrt{R}}(\frac{1}{2}t_1dN+Ndt_1+dr_1+\cdots+dr_m-\mu ds-\cdots-\mu_{m-1}ds_{m-1})\\ =\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\log\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}. \end{gathered}\tag{38}\]
Si dans l'expression (36) on fait \(N=1\), on a \(t_1=r\), et par suite
\[\begin{aligned} \int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}=\int\frac{2}{\sqrt{R}}&(dr+dr_1+\cdots+dr_m-\mu ds-\cdots-\mu_{m-1}ds_{m-1})\\ &-\log\frac{r+\sqrt{R}}{r-\sqrt{R}}-\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}-\cdots-\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}, \end{aligned}\tag{39}\]
et si l'on fait \(s_m=a\):
\[\begin{aligned} \int\frac{2}{\sqrt{R}}&(dr+dr_1+\cdots+dr_m-\mu ds-\mu_1ds_1-\cdots-\mu_{m-1}ds_{m-1})\\ &=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}. \end{aligned}\tag{40}\]

En vertu de ce qui précède, cette formule a la même généralité que (38); elle donne par conséquent toutes les intégrales de la forme \(\int\frac{tdx}{\sqrt{R}}\), où \(t\) est une fonction entière, qui peuvent être exprimées par une fonction de la forme \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\).

\Head{13.}
Nous avons vu ci-dessus que
\[\sqrt{\frac{R_1}{N}}=t_1+\frac{1}{2\mu+\frac{1}{2\mu_1+\frac{1}{2\mu_2+\frac{1}{2\mu_3+\ddots}}}}\]
donc, lorsque \(N=1\), \NFolio{I}{132}\[\sqrt{R}=r+\frac{1}{2\mu+\frac{1}{2\mu_1+\frac{1}{2\mu_2+\frac{1}{2\mu_3+\ddots}}}}\]
En général les quantités \(\mu\), \(\mu_1\), \(\mu_2\), \(\mu_3\ldots\) sont différentes entre elles. Mais lorsqu'une des quantités \(s\), \(s_1\), \(s_2\ldots\) est indépendante de \(x\), la fraction continue devient \emph{périodique}. On peut le démontrer comme il suit.

On a
\[r_{m+1}^2+s_ms_{m+1}=R=r^2+s,\]
donc, lorsque \(s_m=a\),
\[r_{m+1}^2-r^2=s-as_{m+1}=(r_{m+1}+r)(r_{m+1}-r).\]
Or \(\delta r_{m+1}=\delta r\), \(\delta s<\delta r\), \(\delta s_{m+1}<\delta r\), donc cette équation ne peut subsister à moins qu'on n'ait en même temps,
\[r_{m+1}=r,\quad s_{m+1}=\frac{s}{a}.\]
Or, puisque \(\mu_{m+1}=E\left(\frac{r_{m+1}}{s_{m+1}}\right)\) on a de même
\[\mu_{m+1}=aE\left(\frac{r}{s}\right);\]
mais \(E\left(\frac{r}{s}\right)=\mu\), donc
\[\mu_{m+1}=a\mu.\]

On a de plus
\[s_{m+2}=s_m+4\mu_{m+1}r_{m+1}-4\mu_{m+1}^2s_{m+1},\]
donc ayant \(s_m=a\), \(r_{m+1}=r\), \(\mu_{m+1}=a\mu\), on en conclut
\[s_{m+2}=a(1+4\mu r-4\mu^2s);\]
or \(s_1=1+4\mu r-4\mu^2s\), donc
\[s_{m+2}=as_1.\]

On a de même
\[r_{m+2}=2\mu_{m+1}s_{m+1}-r_{m+1}=2\mu s-r,\]
donc, puisque \(r_1=2\mu s-r\),
\[r_{m+2}=r_1,\] \NFolio{I}{133}d'où l'on tire
\[\mu_{m+2}=E\left(\frac{r_{m+2}}{s_{m+2}}\right)=\frac{1}{a}E\left(\frac{r_1}{s_1}\right),\]
donc
\[\mu_{m+2}=\frac{\mu_1}{a}.\]

En continuant ce procédé on voit sans peine qu'on aura en général
\[\left\{\begin{aligned} &r_{m+n}=r_{n-1},\quad s_{m+n}=a^{\pm1}s_{n-1},\\ &\mu_{m+n}=a^{\mp1}\mu_{n-1}. \end{aligned}\right.\tag{41}\]
Le signe supérieur doit être pris lorsque \(n\) est pair et le signe inférieur dans le cas contraire.

Mettant dans l'équation
\[r_m^2+s_{m-1}s_m=r^2+s\]
\(a\) à la place de \(s_m\), on aura
\[(r_m-r)(r_m+r)=s-as_{m-1}.\]
Il s'ensuit que
\[r_m=r,\quad s_{m-1}=\frac{s}{a}.\]
Or on a \(\mu_m=E\left(\frac{r_m}{s_m}\right)\), donc
\[\mu_m=\frac{1}{a}Er;\]
c'est-à-dire
\[\mu_m=\frac{1}{a}r.\]
On a de plus
\[r_m+r_{m-1}=2s_{m-1}\mu_{m-1},\]
c'est-à-dire, puisque \(r_m=r\), \(s_{m-1}=\frac{s}{a}\),
\[r+r_{m-1}=\frac{2s}{a}\mu_{m-1}.\]
Mais \(r+r_1=2s\mu\), donc
\[r_{m-1}-r_1=\frac{2s}{a}(\mu_{m-1}-a\mu).\] \NFolio{I}{134}On a
\[r_{m-1}^2+s_{m-1}s_{m-2}=r_1^2+ss_1,\]
c'est-à-dire, puisque \(s_{m-1}=\frac{s}{a}\),
\[(r_{m-1}+r_1)(r_{m-1}-r_1)=\frac{s}{a}(as_1-s_{m-2}).\]
Or nous avons vu que
\[r_{m-1}-r_1=\frac{2s}{a}(\mu_{m-1}-a\mu),\]
donc en substituant,
\[2(r_{m-1}+r_1)(\mu_{m-1}-a\mu)=as_1-s_{m-2}.\]
Cette équation donne, en remarquant que \(\delta(r_{m-1}+r_1)>\delta(as_1-s_{m-2})\),
\[\mu_{m-1}=a\mu,\quad s_{m-2}=as_1,\]
et par conséquent
\[r_{m-1}=r_1.\]

Par un procédé semblable on trouvera aisément,
\[r_{m-2}=r_2,\quad s_{m-3}=\frac{1}{a}s_2,\quad \mu_{m-2}=\frac{\mu_1}{a},\]
et en général
\[\left\{\begin{aligned} &r_{m-n}=r_n,\quad s_{m-n}=a^{\pm1}s_{n-1},\\ &\mu_{m-n}=a^{\mp1}\mu_{n-1}. \end{aligned}\right.\tag{42}\]

\Head{14.}
\Center{A. Soit \(m\) un nombre pair, \(2k\).}
Dans ce cas on voit aisément, en vertu des équations (41) et (42), que les quantités \(r\), \(r_1\), \(r_2\ldots s\), \(s_1\), \(s_2\ldots\mu\), \(\mu_1\), \(\mu_2\ldots\) forment les séries suivantes:
\[\begin{array}{cccccccccccc|ccc} 0&1&\ldots&2k-2&2k-1&2k&2k+1&2k+2&\ldots&4k-1&4k&\multicolumn{1}{c}{4k+1}&4k+2&4k+3&\text{etc.}\\ r&r_1&\ldots&r_2&r_1&r&r&r_1&\ldots&r_2&r_1&r&r&r_1&\text{etc.}\\ s&s_1&\ldots&as_1&\frac{s}{a}&a&\frac{s}{a}&as_1&\ldots&s_1&s&1&s&s_1&\text{etc.}\\ \mu&\mu_1&\ldots&\frac{\mu_1}{a}&a\mu&\frac{r}{a}&a\mu&\frac{\mu_1}{a}&\ldots&\mu_1&\mu&r&\mu&\mu_1&\text{etc.} \end{array}\]

\NFolio{I}{135}\Center{B. Soit \(m\) un nombre impair, \(2k-1\).}
Dans ce cas l'équation
\[s_{m-n}=a^{\pm1}s_{n-1}\quad\text{ou}\quad s_{2k-n-1}=a^{\pm1}s_{n-1}\]
donne, pour \(n=k\),
\[s_{k-1}=a^{\pm1}s_{k-1},\quad\text{donc}\quad a=1.\]
Les quantités \(r\), \(r_1\) etc. \(s\), \(s_1\) etc. \(\mu\), \(\mu_1\) etc. forment les séries suivantes:
\[\begin{array}{cccccccccc|ccc} 0&1&\ldots&k-2&k-1&k&k+1&\ldots&2k-2&\multicolumn{1}{c}{2k-1}&2k&2k+1&\text{etc.}\\ r&r_1&\ldots&r_{k-2}&r_{k-1}&r_{k-1}&r_{k-2}&\ldots&r_1&r&r&r_1&\text{etc.}\\ s&s_1&\ldots&s_{k-2}&s_{k-1}&s_{k-2}&s_{k-3}&\ldots&s&1&s&s_1&\text{etc.}\\ \mu&\mu_1&\ldots&\mu_{k-2}&\mu_{k-1}&\mu_{k-2}&\mu_{k-3}&\ldots&\mu&r&\mu&\mu_1&\text{etc.} \end{array}\]

On voit par là que, lorsqu'une des quantités \(s\), \(s_1\), \(s_2\ldots\) est indépendante de \(x\), la fraction continue résultant de \(\sqrt{R}\) est toujours périodique et de la forme suivante, lorsque \(s_m=a\):
\[\sqrt{R}=r+\frac{1}{2\mu+\frac{1}{2\mu_1+\ddots+\frac{1}{\frac{2\mu_1}{a}+\frac{1}{2a\mu+\frac{1}{\frac{2r}{a}+\frac{1}{2a\mu+\frac{1}{\frac{2\mu_1}{a}+\ddots+\frac{1}{2\mu+\frac{1}{2r+\frac{1}{2\mu+\ddots}}}}}}}}}}\]
Lorsque \(m\) est impair, on a de plus \(a=1\), et par suite
\[\sqrt{R}=r+\frac{1}{2\mu+\frac{1}{2\mu_1+\ddots+\frac{1}{2\mu_1+\frac{1}{2\mu+\frac{1}{2r+\frac{1}{2\mu+\frac{1}{2\mu_1+\ddots}}}}}}}\]

La réciproque a également lieu; c'est-à-dire que, lorsque la fraction continue résultant de \(\sqrt{R}\) a la forme ci-dessus, \(s_m\) sera indépendant de \(x\). En effet, soit \NFolio{I}{136}\[\mu_m=\frac{r}{a},\]
on tire de l'équation \(r_m=s_m\mu_m+\varepsilon_m\),
\[r_m=\frac{r}{a}s_m+\varepsilon_m.\]
Or, puisque \(r_m=r_{m-1}-2\varepsilon_{m-1}\), où \(\delta\varepsilon_{m-1}<\delta r\), il est clair que
\[r_m=r+\gamma_m,\quad\text{où}\quad\delta\gamma_m<\delta r.\]
On en tire
\[r\left(1-\frac{s_m}{a}\right)=\varepsilon_m-\gamma_m,\]
et par conséquent \(s_m=a\), ce qu'il fallait démontrer. En combinant cela avec ce qui précède, on trouve la proposition suivante:

”Lorsqu'il est possible de trouver pour \(\varrho\) une fonction entière telle, que
\[\int\frac{\varrho dx}{\sqrt{R}}=\log\frac{y+\sqrt{R}}{y-\sqrt{R}},\]
la fraction continue résultant de \(\sqrt{R}\) est périodique, et a la forme suivante:
\[\sqrt{R}=r+\frac{1}{2\mu+\frac{1}{2\mu_1+\ddots+\frac{1}{2\mu_1+\frac{1}{2\mu+\frac{1}{2r+\frac{1}{2\mu+\frac{1}{2\mu_1+\text{etc.}}}}}}}}\]
et réciproquement, lorsque la fraction continue résultant de \(\sqrt{R}\) a cette forme, il est toujours possible de trouver pour \(\varrho\) une fonction entière qui satisfasse à l'équation,
\[\int\frac{\varrho dx}{\sqrt{R}}=\log\frac{y+\sqrt{R}}{y-\sqrt{R}}.\]
La fonction \(y\) est donnée par l'expression suivante:
\[y=r+\frac{1}{2\mu+\frac{1}{2\mu_1+\frac{1}{2\mu_2+\ddots+\frac{1}{2\mu+\frac{1}{2r}}\Sic{L01}}}}.\]

\NFolio{I}{137}Dans cette proposition est contenue la solution complète du problème proposé au commencement de ce mémoire.

\Head{15.}
Nous venons de voir que, lorsque \(s_{2k-1}\) est indépendant de \(x\), on aura toujours \(s_k=s_{k-2}\), et lorsque \(s_{2k}\) est indépendant de \(x\), on aura \(s_k=cs_{k-1}\), où \(c\) est constant. La réciproque a également lieu, ce qu'on peut démontrer comme il suit.

I. Soit d'abord \(s_k=s_{k-2}\), on a
\[r_{k-1}^2+s_{k-1}s_{k-2}=r_k^2+s_ks_{k-1};\]
or \(s_k=s_{k-2}\), donc
\[r_k=r_{k-1}.\]
De plus
\[\begin{gathered} r_k=\mu_ks_k+\varepsilon_k,\\ r_{k-2}=\mu_{k-2}s_{k-2}+\varepsilon_{k-2}, \end{gathered}\]
donc
\[r_k-r_{k-2}=s_k(\mu_k-\mu_{k-2})+\varepsilon_k-\varepsilon_{k-2}.\]
Mais
\[r_k=r_{k-1},\quad r_{k-2}=r_{k-1}+2\varepsilon_{k-2},\]
donc, en substituant, on trouve
\[0=s_k(\mu_k-\mu_{k-2})+\varepsilon_k+\varepsilon_{k-2}.\]
Cette équation donne, en remarquant que \(\delta\varepsilon_k<\delta s_k\), \(\delta\varepsilon_{k-2}<\delta s_{k-2}\),
\[\mu_k=\mu_{k-2},\quad\varepsilon_k=-\varepsilon_{k-2}.\]
Or \(r_{k+1}=r_k-2\varepsilon_k\), donc, en vertu de la dernière équation,
\[r_{k+1}=r_{k-1}+2\varepsilon_{k-2},\]
et, puisque \(r_{k-1}=r_{k-2}-2\varepsilon_{k-2}\), on en conclut
\[r_{k+1}=r_{k-2}.\]

\NFolio{I}{138}On a
\[r_{k+1}^2+s_ks_{k+1}=r_{k-2}^2+s_{k-2}s_{k-3},\]
donc, puisque \(r_{k+1}=r_{k-2}\), \(s_k=s_{k-2}\), on a aussi
\[s_{k+1}=s_{k-3}.\]

En combinant cette équation avec celles-ci,
\[r_{k+1}=\mu_{k+1}s_{k+1}+\varepsilon_{k+1},\quad r_{k-3}=\mu_{k-3}s_{k-3}+\varepsilon_{k-3},\]
on obtiendra
\[r_{k+1}-r_{k-3}=s_{k+1}(\mu_{k+1}-\mu_{k-3})+\varepsilon_{k+1}-\varepsilon_{k-3}.\]
Or on a \(r_{k+1}=r_{k-2}\), et \(r_{k-2}=r_{k-3}-2\varepsilon_{k-3}\), par conséquent
\[0=s_{k+1}(\mu_{k+1}-\mu_{k-3})+\varepsilon_{k+1}+\varepsilon_{k-3}.\]
Il s'ensuit que
\[\mu_{k+1}=\mu_{k-3},\quad\varepsilon_{k+1}=-\varepsilon_{k-3}.\]

En continuant de cette manière, on voit aisément qu'on aura en général
\[r_{k+n}=r_{k-n-1},\quad\mu_{k+n}=\mu_{k-n-2},\quad s_{k+n}=s_{k-n-2}.\]
En posant dans la dernière équation \(n=k-1\), on trouvera
\[s_{2k-1}=s_{-1}.\]
Or il est clair que \(s_{-1}\) est la même chose que \(1\); car on a en général
\[R=r_m^2+s_ms_{m-1},\]
donc en faisant \(m=0\),
\[R=r^2+ss_{-1};\]
mais \(R=r^2+s\), donc \(s_{-1}=1\), et par conséquent
\[s_{2k-1}=1.\]

II. Soit en second lieu \(s_k=cs_{k-1}\), on a
\[\begin{gathered} r_k=\mu_ks_k+\varepsilon_k,\\ r_{k-1}=\mu_{k-1}s_{k-1}+\varepsilon_{k-1}, \end{gathered}\] \NFolio{I}{139}donc
\[r_k-r_{k-1}=s_{k-1}(c\mu_k-\mu_{k-1})+\varepsilon_k-\varepsilon_{k-1}.\]
Or \(r_k-r_{k-1}=-2\varepsilon_{k-1}\), donc
\[0=s_{k-1}(c\mu_k-\mu_{k-1})+\varepsilon_k+\varepsilon_{k-1}.\]
Cette équation donne
\[\mu_k=\frac{1}{c}\mu_{k-1},\quad\varepsilon_k=-\varepsilon_{k-1}.\]
Donc des équations
\[r_k-r_{k-1}=-2\varepsilon_{k-1},\quad r_{k+1}-r_k=-2\varepsilon_k,\]
on déduit en ajoutant
\[r_{k+1}=r_{k-1}.\]

On a de plus
\[r_{k+1}^2+s_ks_{k+1}=r_{k-1}^2+s_{k-1}s_{k-2},\]
et, puisque \(r_{k+1}=r_{k-1}\) et \(s_k=cs_{k-1}\), on en conclut
\[s_{k+1}=\frac{1}{c}s_{k-2}.\]

En continuant de cette manière, on aura,
\[s_{2k}=c^{\pm1},\]
c'est-à-dire que \(s_{2k}\) est indépendant de \(x\).

Cette propriété des quantités \(s\), \(s_1\), \(s_2\) etc. fait voir que l'équation \(s_{2k}=a\) est identique avec l'équation \(s_k=a^{\pm1}s_{k-1}\) et que l'équation \(s_{2k-1}=1\) est identique avec l'équation \(s_k=s_{k-2}\). Il s'ensuit que, lorsqu'on cherche la forme de \(R\) qui convient à l'équation \(s_{2k}=a\), on peut au lieu de cette équation poser \(s_k=a^{\pm1}s_{k-1}\), et que, lorsqu'on cherche la forme de \(R\) qui convient à l'équation \(s_{2k-1}=1\), il suffit de faire \(s_k=s_{k-2}\), ce qui abrége beaucoup le calcul.

\Head{16.}
En vertu des équations (41) et (42) on peut donner à l'expression (40) une forme plus simple.

\NFolio{I}{140}\Center{a) Lorsque \(m\) est pair et égal à \(2k\), on a}
\noindent \[\left\{\begin{aligned} &\int\frac{2}{\sqrt{R}}(dr+dr_1+\cdots+dr_{k-1}+\frac{1}{2}dr_k-\mu ds-\mu_1ds_1-\cdots-\mu_{k-1}ds_{k-1})\\ &=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_{k-1}+\sqrt{R}}{r_{k-1}-\sqrt{R}}+\frac{1}{2}\log\frac{r_k+\sqrt{R}}{r_k-\sqrt{R}}. \end{aligned}\right.\tag{43}\]

\Center{b) Lorsque \(m\) est impair et égal à \(2k-1\), on a}
\noindent \[\left\{\begin{aligned} &\int\frac{2}{\sqrt{R}}(dr+dr_1+\cdots+dr_{k-1}-\mu ds-\mu_1ds_1-\cdots-\mu_{k-2}ds_{k-2}-\frac{1}{2}\mu_{k-1}ds_{k-1})\\ &\quad=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_{k-1}+\sqrt{R}}{r_{k-1}-\sqrt{R}}. \end{aligned}\right.\tag{44}\]

\Head{17.}
Pour appliquer ce qui précède à un exemple, prenons l'intégrale
\[\int\frac{\varrho dx}{\sqrt{x^4+\alpha x^3+\beta x^2+\gamma x+\delta}}.\]
On a ici \(\delta R=4\), donc les fonctions \(s\), \(s_1\), \(s_2\), \(s_3\ldots\) sont du premier degré, et par suite l'équation \(s_m=\text{const.}\) ne donne qu'une seule équation de condition entre les quantités, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\)\Sic{M0061}.

Faisant
\[x^4+\alpha x^3+\beta x^2+\gamma x+\delta=(x^2+ax+b)^2+c+ex,\]
on aura
\[r=x^2+ax+b,\quad s=c+ex.\]
Pour abréger le calcul, nous ferons \(c=0\). Dans ce cas on a \(s=ex\), et par conséquent,
\[\mu=E\left(\frac{r}{s}\right)=E\left(\frac{x^2+ax+b}{ex}\right);\]
c'est-à-dire
\[\mu=\frac{x}{e}+\frac{a}{e},\quad\varepsilon=b.\]
De plus
\[r_1=r-2\varepsilon=x^2+ax+b-2b=x^2+ax-b,\] \NFolio{I}{141}\[\begin{gathered} s_1=1+4\varepsilon\mu=1+4b\frac{x+a}{e}=\frac{4b}{e}x+\frac{4ab}{e}+1,\\ \mu_1=E\left(\frac{r_1}{s_1}\right)=E\frac{x^2+ax-b}{\frac{4b}{e}x+\frac{4ab}{e}+1}=\frac{e}{4b}x-\frac{e^2}{16b^2},\\ \varepsilon_1=r_1-\mu_1s_1=\frac{ae}{4b}+\frac{e^2}{16b^2}-b,\\ s_2=s+4\varepsilon_1\mu_1=\left(\frac{ae^2}{4b^2}+\frac{e^3}{16b^3}\right)x-\frac{e^2}{4b^2}\left(\frac{ae}{4b}+\frac{e^2}{16b^2}-b\right). \end{gathered}\]

Soit maintenant en premier lieu \(s_1\) constant. Alors l'équation
\[s_1=\frac{4b}{e}x+\frac{4ab}{e}+1\]
donne
\[b=0,\]
par conséquent,
\[\begin{gathered} r=x^2+ax,\\ \int\frac{2}{\sqrt{R}}(dr-\frac{1}{2}\mu ds)=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}, \end{gathered}\]
ou, puisque \(\mu=\frac{x+a}{e}\), \(s=ex\),
\[\int\frac{(3x+a)dx}{\sqrt{(x^2+ax)^2+ex}}=\log\frac{x^2+ax+\sqrt{R}}{x^2+ax-\sqrt{R}}.\]
Cette intégrale se trouve aussi facilement en divisant le numérateur et le dénominateur de la différentielle par \(\sqrt{x}\).

Soit en deuxième lieu \(s_2\) constant. Dans ce cas la formule (43) donne, \(k\) étant égal à l'unité,
\[\int\frac{2}{\sqrt{R}}(dr+\frac{1}{2}dr_1-\mu ds)=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\frac{1}{2}\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}.\]
Or l'équation \(s_2=\text{const.}\) donne \(s_1=cs\), donc
\[\frac{4b}{e}x+\frac{4ab}{e}+1=cex.\] \NFolio{I}{142}L'équation de condition sera donc \(\frac{4ab}{e}+1=0\), c'est-à-dire
\[e=-4ab,\]
donc
\[R=(x^2+ax+b)^2-4abx.\]
De plus, ayant \(\mu=\frac{x+a}{e}\), \(r=x^2+ax+b\), \(r_1=x^2+ax-b\), on aura la formule,
\[\int\frac{(4x+a)dx}{\sqrt{(x^2+ax+b)^2-4abx}}=\log\frac{x^2+ax+b+\sqrt{R}}{x^2+ax+b-\sqrt{R}}+\frac{1}{2}\log\frac{x^2+ax-b+\sqrt{R}}{x^2+ax-b-\sqrt{R}}.\]

Soit en troisième lieu \(s_3\) constant. Cette équation donne \(s=s_2\), c'est-à-dire
\[\frac{ae}{4b}+\frac{e^2}{16b^2}-b=0.\]
On en tire
\[e=-2b(a\pm\sqrt{a^2+4b}).\]
La formule (44) donne par conséquent, puisque \(k=2\),
\[\begin{aligned} &\int\frac{(5x+\frac{3}{2}a\mp\frac{1}{2}\sqrt{a^2+4b})dx}{\sqrt{(x^2+ax+b)^2-2bx(a\pm\sqrt{a^2+4b})}}\\ &\quad=\log\frac{x^2+ax+b+\sqrt{R}}{x^2+ax+b-\sqrt{R}}+\log\frac{x^2+ax-b+\sqrt{R}}{x^2+ax-b-\sqrt{R}}. \end{aligned}\]
Si par exemple \(a=0\), \(b=1\), on aura cette intégrale:
\[\int\frac{(5x-1)dx}{\sqrt{(x^2+1)^2-4x}}=\log\frac{x^2+1+\sqrt{(x^2+1)^2-4x}}{x^2+1-\sqrt{(x^2+1)^2-4x}}+\log\frac{x^2-1+\sqrt{(x^2+1)^2-4x}}{x^2-1-\sqrt{(x^2+1)^2-4x}}.\]

Soit en quatrième lieu \(s_4\) constant. Cela donne \(s_2=cs_1\), c'est-à-dire
\[\left(\frac{ae^2}{4b^2}+\frac{e^3}{16b^3}\right)x-\frac{e^2}{4b^2}\left(\frac{ae}{4b}+\frac{e^2}{16b^2}-b\right)=\frac{4cb}{e}x+\left(\frac{4ab}{e}+1\right)c.\]
On en tire, en comparant les coefficiens et éliminant ensuite \(c\),
\[\frac{e}{16b^3}(e+4ab)^2=-\frac{e}{b}\left(\frac{ae}{4b}+\frac{e^2}{16b^2}-b\right),\] \NFolio{I}{143}\[\begin{gathered} (e+4ab)^2=16b^3-e(e+4ab),\\ e^2+6abe=8b^3-8a^2b^2,\\ e=-3ab\mp\sqrt{8b^3+a^2b^2}=-b(3a\pm\sqrt{a^2+8b}). \end{gathered}\]
En vertu de cette expression la formule (43) donne,
\[\begin{aligned} &\int\frac{(6x+\frac{3}{2}a-\frac{1}{2}\sqrt{a^2+8b}\Sic{L02})dx}{\sqrt{(x^2+ax+b)^2-b(3a+\sqrt{a^2+8b})x}}=\log\frac{x^2+ax+b+\sqrt{R}}{x^2+ax+b-\sqrt{R}}\\ &\quad+\log\frac{x^2+ax-b+\sqrt{R}}{x^2+ax-b-\sqrt{R}}+\frac{1}{2}\log\frac{x^2+ax+\frac{1}{4}a(a-\sqrt{a^2+8b})+\sqrt{R}}{x^2+ax+\frac{1}{4}a(a-\sqrt{a^2+8b})-\sqrt{R}}. \end{aligned}\]
Si l'on fait par exemple \(a=0\), \(b=\frac{1}{2}\), on obtiendra
\[\begin{aligned} &\int\frac{(x+\frac{1}{6})dx}{\sqrt{x^4+x^2+x+\frac{1}{4}}}=\frac{1}{6}\log\frac{x^2+\frac{1}{2}+\sqrt{x^4+x^2+x+\frac{1}{4}}}{x^2+\frac{1}{2}-\sqrt{x^4+x^2+x+\frac{1}{4}}}\\ &\quad+\frac{1}{6}\log\frac{x^2-\frac{1}{2}+\sqrt{x^4+x^2+x+\frac{1}{4}}}{x^2-\frac{1}{2}-\sqrt{x^4+x^2+x+\frac{1}{4}}}+\frac{1}{12}\log\frac{x^2+\sqrt{x^4+x^2+x+\frac{1}{4}}}{x^2-\sqrt{x^4+x^2+x+\frac{1}{4}}}. \end{aligned}\]

On peut continuer de cette manière et trouver un plus grand nombre d'intégrales. Ainsi par exemple l'intégrale
\[\int\frac{\left(x+\frac{\sqrt{5}+1}{14}\right)dx}{\sqrt{\left(x^2+\frac{\sqrt{5}-1}{2}\right)^2+(\sqrt{5}-1)^2x}}\]
peut s'exprimer par des logarithmes.

\ShortRule
Nous avons ici cherché les intégrales de la forme \(\int\frac{\varrho dx}{\sqrt{R}}\) qui peuvent s'exprimer par une fonction logarithmique de la forme \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\). On pourrait rendre le problème encore plus général, et chercher en général toutes les intégrales de la forme ci-dessus qui pourraient s'exprimer d'une manière \NFolio{I}{144}quelconque par des logarithmes; mais on ne trouverait pas d'intégrales nouvelles. On a en effet ce théorème remarquable:

„Lorsqu'une intégrale de la forme \(\int\frac{\varrho dx}{\sqrt{R}}\), où \(\varrho\) et \(R\) sont des fonctions entières de \(x\), est exprimable par des logarithmes, on peut toujours l'exprimer de la manière suivante:
\[\int\frac{\varrho dx}{\sqrt{R}}=A\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}},\]
où \(A\) est constant, et \(p\) et \(q\) des fonctions entières de \(x\).“

Je démontrerai ce théorème dans une autre occasion.

\PaperStart{I-12}{2}{I, XII. Le mémoire présenté à l'Académie de Paris (1826)}{1}
\NFolio{I}{145}\PaperNo{XII.}
\PaperTitle{MÉMOIRE SUR UNE PROPRIÉTÉ GÉNÉRALE D'UNE CLASSE TRÈS-ÉTENDUE DE FONCTIONS TRANSCENDANTES.}
\ShortRule
\Center{Présenté à l'Académie des sciences à Paris le 30 Octobre 1826. Mémoires présentés par divers savants t. VII, Paris 1841.}
\ShortRule
Les fonctions transcendantes considérées jusqu'à présent par les géomètres sont en très-petit nombre. Presque toute la théorie des fonctions transcendantes se réduit à celle des fonctions logarithmiques, exponentielles et circulaires, fonctions qui, dans le fond, ne forment qu'une seule espèce. Ce n'est que dans les derniers temps qu'on a aussi commencé à considérer quelques autres fonctions. Parmi celles-ci, les transcendantes elliptiques, dont M. Legendre a developpé\Sic{M0063} tant de propriétés remarquables et élégantes, tiennent le premier rang. L'auteur a considéré, dans le mémoire qu'il a l'honneur de présenter à l'Académie, une classe très-étendue de fonctions, savoir: toutes celles dont les dérivées peuvent être exprimées au moyen d'équations algébriques, dont tous les coefficients sont des fonctions rationnelles d'une même variable, et il a trouvé pour ces fonctions des propriétés analogues à celles des fonctions logarithmiques et elliptiques.

Une fonction dont la dérivée est rationnelle a, comme on le sait, la propriété qu'on peut exprimer la somme d'un nombre quelconque de semblables fonctions par une fonction algébrique et logarithmique, quelles que soient d'ailleurs les variables de ces fonctions. De même une fonction elliptique quelconque, c'est-à-dire une fonction dont la dérivée ne contient d'autres irrationnalités qu'un radical du second degré, sous lequel la variable ne passe pas le quatrième degré, aura encore la propriété qu'on peut exprimer une \NFolio{I}{146}somme quelconque de semblables fonctions par une fonction algébrique et logarithmique, pourvu qu'on établisse entre les variables de ces fonctions une certaine relation algébrique. Cette analogie entre les propriétés de ces fonctions a conduit l'auteur à chercher s'il ne serait pas possible de trouver des propriétés analogues de fonctions plus générales, et il est parvenu au théorème suivant:

„Si l'on a plusieurs fonctions dont les dérivées peuvent être racines d'une \emph{même équation algébrique}, dont tous les coefficients sont des fonctions \emph{rationnelles} d'une même variable, on peut toujours exprimer la somme d'un nombre quelconque de semblables fonctions par une fonction \emph{algébrique} et \emph{logarithmique}, pourvu qu'on établisse entre les variables des fonctions en question un certain nombre de relations \emph{algébriques}.“

Le nombre de ces relations ne dépend nullement du nombre des fonctions, mais seulement de la nature des fonctions particulières qu'on considère. Ainsi, par exemple, pour une fonction elliptique ce nombre est 1; pour une fonction dont la dérivée ne contient d'autres irrationnalités qu'un radical du second degré, sous lequel la variable ne passe pas le cinquième ou sixième degré, le nombre des relations nécessaires est 2, et ainsi de suite.

Le même théorème subsiste encore lorsqu'on suppose les fonctions multipliées par des nombres rationnels quelconques positifs ou négatifs.

On en déduit encore le théorème suivant:

„On peut toujours exprimer la somme d'un nombre \emph{donné} de fonctions, qui sont multipliées chacune par un nombre rationnel, et dont les variables sont arbitraires, par une somme semblable en nombre \emph{déterminé} de fonctions, dont les variables sont des fonctions \emph{algébriques} des variables des fonctions données.“

A la fin du mémoire on donne l'application de la théorie à une classe particulière de fonctions, savoir, à celles qui sont exprimées comme intégrales de formules différentielles, qui ne contiennent d'autres irrationnalités qu'un radical quelconque.

\Head{1.}
Soit
\[0=p_0+p_1y+p_2y^2+\cdots+p_{n-1}y^{n-1}+y^n=\chi y \tag{1}\]
une équation algébrique quelconque, dont tous les coefficients sont des fonctions \NFolio{I}{147}rationnelles et entières d'une même quantité variable \(x\). Cette équation, supposée irréductible, donne pour la fonction \(y\) un nombre \(n\) de formes différentes; nous les désignerons par \(y'\), \(y''\ldots y^{(n)}\), en conservant la lettre \(y\) pour indiquer l'une quelconque d'entre elles.

Soit de même
\[\theta y=q_0+q_1y+q_2y^2+\cdots+q_{n-1}y^{n-1} \tag{2}\]
une fonction rationnelle entière de \(y\) et \(x\), en sorte que les coefficients \(q_0\), \(q_1\), \(q_2\ldots q_{n-1}\), soient des fonctions entières de \(x\). Un certain nombre des coefficients des diverses puissances de \(x\) dans ces fonctions seront supposés indéterminés; nous les désignerons par \(a\), \(a'\), \(a''\), etc.

Cela posé, si l'on met dans la fonction \(\theta y\), au lieu de \(y\), successivement \(y'\), \(y''\ldots y^{(n)}\), et si l'on désigne par \(r\) le produit de toutes les fonctions ainsi formées, c'est-à-dire si l'on fait
\[r=\theta y'.\theta y''\ldots\theta y^{(n)}, \tag{3}\]
la quantité \(r\) sera, comme on sait par la théorie des équations algébriques, une fonction rationnelle et entière de \(x\) et des quantités \(a\), \(a'\), \(a''\), etc.

Supposons que l'on ait
\[r=F_0x.Fx, \tag{4}\]
\(F_0x\) et \(Fx\) étant deux fonctions entières de \(x\), dont la première, \(F_0x\), est indépendante des quantités \(a\), \(a'\), \(a''\), etc.; et soit
\[Fx=0. \tag{5}\]
Cette équation, dont les coefficients sont des fonctions rationnelles des quantités \(a\), \(a'\), \(a''\), etc., donnera \(x\) en fonction de ces quantités, et on aura, pour cette fonction, autant de formes que l'équation \(Fx=0\) a de racines. Désignons ces racines par \(x_1\), \(x_2\ldots x_\mu\), et par \(x\), l'une quelconque d'entre elles.

L'équation \(Fx=0\), que nous venons de former, entraîne nécessairement la suivante \(r=0\), et celle-ci en amène une autre de la forme
\[\theta y=0. \tag{6}\]
En mettant dans cette dernière, au lieu de \(x\), successivement \(x_1\), \(x_2\ldots x_\mu\), \NFolio{I}{148}et désignant les valeurs correspondantes de \(y\) par \(y_1\), \(y_2\ldots y_\mu\), on aura les \(\mu\) équations suivantes:
\[\theta y_1=0,\quad\theta y_2=0\ldots\theta y_\mu=0. \tag{7}\]

\Head{2.}
Cela posé, je dis que si l'on désigne par \(f(x,y)\) une fonction quelconque rationnelle de \(x\) et \(y\), et si l'on fait
\[dv=f(x_1,y_1)dx_1+f(x_2,y_2)dx_2+\cdots+f(x_\mu,y_\mu)dx_\mu, \tag{8}\]
la différentielle \(dv\) sera une fonction \emph{rationnelle} des quantités \(a\), \(a'\), \(a''\), etc.

En effet, en combinant les équations \(\theta y=0\) et \(\chi y=0\), on en peut tirer la valeur de \(y\), exprimée en fonction rationnelle de \(x\) et des quantités \(a\), etc.; en désignant cette fonction par \(\varrho\), on aura donc
\[y=\varrho\quad\text{et}\quad f(x,y)=f(x,\varrho). \tag{9}\]
Mais en différentiant l'équation \(Fx=0\), on aura
\[F'x.dx+\delta Fx=0,\]
en désignant, pour abréger, par \(F'x\) la dérivée de \(Fx\) par rapport à \(x\) seul, et par \(\delta Fx\) la différentielle de la même fonction par rapport aux quantités \(a\), \(a'\), \(a''\), etc. De là on tire
\[dx=-\frac{\delta Fx}{F'x}; \tag{10}\]
et par conséquent
\[f(x,y)dx=-\frac{f(x,\varrho)}{F'x}\delta Fx=\varphi_2x, \tag{11}\]
où il est clair que \(\varphi_2x\) est une fonction rationnelle de \(x\), \(a\), \(a'\), \(a''\), etc. Au moyen de cette expression de la différentielle \(f(x,y)dx\), la valeur de \(dv\) deviendra
\[dv=\varphi_2x_1+\varphi_2x_2+\cdots+\varphi_2x_\mu.\]

Or, le second membre de cette équation est une fonction rationnelle des \NFolio{I}{149}quantités \(a\), \(a'\), \(a''\ldots x_1\), \(x_2\ldots x_\mu\), et en outre symétrique par rapport à \(x_1\), \(x_2\ldots x_\mu\); donc \(dv\) peut s'exprimer par une fonction \emph{rationnelle} de \(a\), \(a'\), \(a''\ldots\) et des coefficients de l'équation \(Fx=0\); mais ces coefficients sont eux-mêmes des fonctions \emph{rationnelles} de \(a\), \(a'\), etc.; donc \(dv\) le sera de même, comme on vient de le dire.

Si maintenant \(dv\) est une fonction différentielle rationnelle des quantités \(a\), \(a'\)\Sic{M0066} \(a''\ldots\) son intégrale ou la quantité \(v\) sera une fonction algébrique et logarithmique de \(a\), \(a'\), \(a''\ldots\). L'équation (8) donnera donc, en intégrant entre certaines limites des quantités \(a\), \(a'\), \(a''\ldots\)
\[\int f(x_1,y_1)dx_1+\int f(x_2,y_2)dx_2+\cdots+\int f(x_\mu,y_\mu)dx_\mu=v, \tag{12}\]
ou bien, en faisant
\[\int f(x_1,y_1)dx_1=\psi_1x_1;\quad\int f(x_2,y_2)dx_2=\psi_2x_2\ldots\int f(x_\mu,y_\mu)dx_\mu=\psi_\mu x_\mu, \tag{13}\]
\[\psi_1x_1+\psi_2x_2+\psi_3x_3+\cdots+\psi_\mu x_\mu=v. \tag{14}\]

Voilà la propriété générale des fonctions \(\psi_1x_1\), \(\psi_2x_2\), etc., que nous avons énoncée au commencement de ce mémoire.

\Head{3.}
Les formes des fonctions \(\psi_1x_1\), \(\psi_2x_2\), etc., dépendent, en vertu des équations (13), de celles des fonctions \(y_1\), \(y_2\ldots y_\mu\). Ces dernières ne peuvent être choisies arbitrairement parmi celles qui satisfont à l'équation \(\chi y=0\); elles doivent en outre satisfaire aux équations (7); mais comme on a plusieurs variables indépendantes, \(a\), \(a'\), \(a''\ldots\) il est clair qu'on peut établir entre les formes des fonctions \(y_1\), \(y_2\ldots y_\mu\), un nombre de relations égal à celui de ces variables. On peut donc choisir arbitrairement les formes d'un certain nombre de fonctions \(y_1\), \(y_2\ldots y_\mu\); mais alors celles des autres fonctions dépendront, en vertu des équations (7), de celles-ci et de la grandeur des quantités \(a\), \(a',\ldots\). Il se peut donc que la quantité constante d'intégration contenue dans la fonction \(v\) change de valeur pour des valeurs différentes des quantités \(a\), \(a'\), \(a''\ldots\); mais par la nature de cette quantité, elle doit rester la même pour des valeurs de \(a\), \(a'\), \(a''\ldots\) contenues entre certaines limites.

Les fonctions \(x_1\), \(x_2\ldots x_\mu\), sont déterminées par l'équation \(Fx=0\); \NFolio{I}{150}cette équation dépend de la forme de la fonction \(\theta y\); mais comme on peut varier celle-ci d'une infinité de manières, il s'ensuit que l'équation (14) est susceptible d'une infinité de formes différentes pour la même espèce de fonctions. Les fonctions \(x_1\), \(x_2\ldots x_\mu\), ont encore cela de très-remarquable que les mêmes valeurs répondent à une infinité de fonctions différentes. En effet la forme de la fonction \(f(x,y)\), de laquelle ces quantités sont entièrement indépendantes, est assujettie à la seule condition d'être une fonction rationnelle de \(x\) et \(y\).

\Head{4.}
Nous avons montré dans ce qui précède comment on peut toujours former la différentielle rationnelle \(dv\); mais comme la méthode indiquée sera en général très-longue, et pour des fonctions un peu composées, presque impraticable, je vais en donner une autre, par laquelle on obtiendra immédiatement l'expression de la fonction \(v\) dans tous les cas possibles.

On a par l'équation (3)
\[r=\theta y'.\theta y''\ldots\theta y^{(n)},\]
donc, en différentiant par rapport aux quantités \(a\), \(a'\), \(a''\), etc., on obtiendra
\[\delta r=\frac{r}{\theta y'}\delta\theta y'+\frac{r}{\theta y''}\delta\theta y''+\cdots+\frac{r}{\theta y^{(n)}}\delta\theta y^{(n)};\]
or, on a \(\theta y=0\), donc le second membre de l'équation précédente se réduira à \(\frac{r}{\theta y}\delta\theta y\), et l'on aura par conséquent
\[\delta r=\frac{r}{\theta y}\delta\theta y.\]
Maintenant on a
\[r=F_0x.Fx,\]
où \(F_0x\) est indépendante de \(a\), \(a'\), \(a''\), etc.; donc, en différentiant, on obtiendra
\[\delta r=F_0x.\delta Fx\] \NFolio{I}{151}et, par conséquent, en substituant et divisant par \(F_0x\), on trouvera
\[\delta Fx=\frac{r.\delta\theta y}{F_0x.\theta y}.\]
Par là, la valeur de
\[dx=-\frac{\delta Fx}{F'x}\]
deviendra
\[dx=-\frac{1}{F_0x.F'x}\frac{r}{\theta y}\delta\theta y,\]
et en multipliant par \(f(x,y)\)
\[f(x,y)dx=-\frac{1}{F_0x.F'x}f(x,y)\frac{r}{\theta y}\delta\theta y.\]

En remarquant maintenant que \(\frac{r}{\theta y^{(k)}}\) s'évanouit, car autrement on aurait \(y^{(k)}=y\), il est clair que l'expression de \(f(x,y)dx\) peut s'écrire comme il suit:
\[\begin{gathered}f(x,y)dx=\\-\frac{1}{F_0x.F'x}\left\{f(x,y')\frac{r}{\theta y'}\delta\theta y'+f(x,y'')\frac{r}{\theta y''}\delta\theta y''+\cdots+f(x,y^{(n)})\frac{r}{\theta y^{(n)}}\delta\theta y^{(n)}\right\}.\end{gathered}\]
Pour abréger, nous désignerons dans la suite par \(\sum F_1y\) toute fonction de la forme
\[F_1y'+F_1y''+F_1y'''+\cdots+F_1y^{(n)};\]
et par là la valeur précédente de \(f(x,y)dx\) deviendra
\[f(x,y)dx=-\frac{1}{F_0x.F'x}\sum f(x,y)\frac{r}{\theta y}\delta\theta y. \tag{15}\]
Cela posé, soit \(\chi'y\) la dérivée de \(\chi y\) prise par rapport à \(y\) seul, le produit \(f(x,y)\chi'y\) sera une fonction rationnelle de \(x\) et \(y\). On peut donc faire
\[f(x,y)\chi'y=\frac{P_1y}{Py},\]
où \(P\) et \(P_1\) sont deux fonctions entières de \(x\) et \(y\). Mais si l'on désigne par \(T\) le produit \(Py'.Py''\ldots Py^{(n)}\), on aura \NFolio{I}{152}\[\frac{P_1y}{Py}=\frac{1}{T}P_1y\frac{T}{Py},\]
or \(\frac{T}{Py}\) peut toujours s'exprimer par une fonction entière de \(x\) et \(y\), et \(T\) par une fonction entière de \(x\), donc on aura
\[\frac{P_1y}{Py}=\frac{T_1}{T},\]
où \(T_1\) est une fonction entière de \(x\) et \(y\); mais toute fonction entière de \(x\) et \(y\) peut se mettre sous la forme
\[t_0+t_1y+t_2y^2+\cdots+t_{n-1}y^{n-1}=f_1(x,y), \tag{16}\]
où \(t_0\), \(t_1\ldots t_{n-1}\), sont des fonctions entières de \(x\) seul. On peut donc supposer
\[f(x,y)\chi'y=\frac{f_1(x,y)}{f_2x},\]
\(f_2x\) étant une fonction entière de \(x\) sans \(y\).

De là on tire
\[f(x,y)=\frac{f_1(x,y)}{f_2x.\chi'y}. \tag{17}\]
En substituant maintenant cette valeur de \(f(x,y)\) dans l'expression de \(f(x,y)dx\) trouvée plus haut, il viendra
\[\frac{f_1(x,y)}{f_2x.\chi'y}dx=-\frac{1}{F_0x.F'x.f_2x}\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y. \tag{18}\]

Dans le second membre de cette équation la quantité \(f_1(x,y)\frac{r}{\theta y}\) est une fonction entière par rapport à \(x\) et \(y\); on peut donc supposer
\[f_1(x,y)\frac{r}{\theta y}\delta\theta y=R^{(1)}y+Rx.y^{n-1},\]
où \(R^{(1)}y\) est une fonction entière de \(x\) et \(y\), dans laquelle les puissances de \(y\) ne montent qu'au \((n-2)\)\textsuperscript{e} degré; \(Rx\) étant une fonction entière de \(x\) sans \(y\). On aura donc
\[\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y=\sum\frac{R^{(1)}y}{\chi'y}+Rx.\sum\frac{y^{n-1}}{\chi'y}.\] \NFolio{I}{153}Or, on a
\[\begin{aligned}\chi'y'&=(y'-y'')(y'-y''')\cdots(y'-y^{(n)}),\\ \chi'y''&=(y''-y')(y''-y''')\cdots(y''-y^{(n)}),\quad\text{etc.};\end{aligned}\]
donc, d'après des formules connues,
\[\sum\frac{R^{(1)}y}{\chi'y}=0;\quad\sum\frac{y^{n-1}}{\chi'y}=1.\]
Par conséquent
\[\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y=Rx. \tag{19}\]
La fonction \(\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y\) peut donc s'exprimer par une fonction \emph{entière} de \(x\) seul sans \(y\). Les quantités \(a\), \(a'\), \(a''\) etc. d'ailleurs y entrent rationnellement.

Par là l'équation (18) donnera
\[\frac{f_1(x,y)}{f_2x.\chi'y}dx=-\frac{Rx}{f_2x.F_0x.F'x}. \tag{20}\]
En mettant dans cette équation au lieu de \(x\) successivement \(x_1\), \(x_2\ldots x_\mu\), on obtiendra \(\mu\) équations qui, ajoutées ensemble, donneront la suivante:
\[\begin{aligned}dv=\frac{f_1(x_1,y_1)dx_1}{f_2x_1.\chi'y_1}&+\frac{f_1(x_2,y_2)dx_2}{f_2x_2.\chi'y_2}+\cdots+\frac{f_1(x_\mu,y_\mu)dx_\mu}{f_2x_\mu.\chi'y_\mu}=\\&-\frac{Rx_1}{f_2x_1.F_0x_1.F'x_1}-\frac{Rx_2}{f_2x_2.F_0x_2.F'x_2}-\cdots-\frac{Rx_\mu}{f_2x_\mu.F_0x_\mu.F'x_\mu}.\end{aligned} \tag{21}\]
Si donc on désigne par \(\sum F_1x\) une somme de la forme
\[F_1x_1+F_1x_2+F_1x_3+\cdots+F_1x_\mu,\]
l'expression de \(dv\) pourra s'écrire comme il suit:
\[dv=-\sum\frac{Rx}{f_2x.F_0x.F'x}. \tag{22}\]
Cela posé, soient
\[\left\{\begin{aligned}F_0x&=(x-\beta_1)^{\mu_1}(x-\beta_2)^{\mu_2}\ldots(x-\beta_\alpha)^{\mu_\alpha},\\ f_2x&=(x-\beta_1)^{m_1}(x-\beta_2)^{m_2}\ldots(x-\beta_\alpha)^{m_\alpha}A,\\ Rx&=(x-\beta_1)^{k_1}(x-\beta_2)^{k_2}\ldots(x-\beta_\alpha)^{k_\alpha}R_1x,\end{aligned}\right. \tag{23}\] \NFolio{I}{154}\(\beta_1\), \(\beta_2\ldots\beta_\alpha\), étant des quantités indépendantes de \(a\), \(a'\), \(a''\) etc.; \(\mu_1\), \(\mu_2\ldots m_1\), \(m_2\ldots k_1\), \(k_2\), etc., étant des nombres entiers, zéro y compris; et \(R_1x\) étant une fonction entière de \(x\).

En substituant ces valeurs de \(F_0x\), \(f_2x\), \(Rx\) dans l'expression de \(dv\), elle deviendra
\[dv=-\sum\frac{R_1x}{AF'x.(x-\beta_1)^{\mu_1+m_1-k_1}(x-\beta_2)^{\mu_2+m_2-k_2}\ldots(x-\beta_\alpha)^{\mu_\alpha+m_\alpha-k_\alpha}},\]
ou bien en faisant, pour abréger,
\[\mu_1+m_1-k_1=\nu_1,\quad\mu_2+m_2-k_2=\nu_2,\ldots\mu_\alpha+m_\alpha-k_\alpha=\nu_\alpha, \tag{24}\]
\[A(x-\beta_1)^{\nu_1}(x-\beta_2)^{\nu_2}\cdots(x-\beta_\alpha)^{\nu_\alpha}=\theta_1x: \tag{25}\]
\[dv=-\sum\frac{R_1x}{\theta_1x.F'x}. \tag{26}\]
Maintenant on peut toujours supposer
\[\frac{R_1x}{\theta_1x}=R_2x+\frac{R_3x}{\theta_1x},\]
où \(R_2x\) et \(R_3x\) sont deux fonctions entières de \(x\), le degré de la dernière étant plus petit que celui de la fonction \(\theta_1x\); en substituant, il viendra donc
\[dv=-\sum\frac{R_2x}{F'x}-\sum\frac{R_3x}{\theta_1x.F'x}. \tag{27}\]
La fonction \(-\sum\frac{R_2x}{F'x}\) peut se trouver de la manière suivante.

Puisque \(x_1\), \(x_2\ldots x_\mu\) sont les racines de l'équation \(Fx=0\), on aura, en désignant par \(\alpha\) une quantité indéterminée quelconque,
\[\frac{1}{F\alpha}=\frac{1}{\alpha-x_1}\frac{1}{F'x_1}+\frac{1}{\alpha-x_2}\frac{1}{F'x_2}+\cdots+\frac{1}{\alpha-x_\mu}\frac{1}{F'x_\mu},\]
c'est-à-dire
\[\frac{1}{F\alpha}=\sum\frac{1}{\alpha-x}\frac{1}{F'x}, \tag{28}\]
d'où l'on tire, en développant \(\frac{1}{a\Sic{D0068}-x}\) suivant les puissances descendantes de \(\alpha\), \NFolio{I}{155}\[\frac{1}{F\alpha}=\frac{1}{\alpha}\sum\frac{1}{F'x}+\frac{1}{\alpha^2}\sum\frac{x}{F'x}+\cdots+\frac{1}{\alpha^{m+1}}\sum\frac{x^m}{F'x}+\cdots,\]
d'où il suit que \(\sum\frac{x^m}{F'x}\) est égal au coefficient de \(\frac{1}{\alpha^{m+1}}\) dans le développement de la fonction \(\frac{1}{F\alpha}\), ou, ce qui revient au même, à celui de \(\frac{1}{\alpha}\) dans le développement de \(\frac{\alpha^m}{F\alpha}\). En désignant donc par \(\Pi F_1x\) le coefficient de \(\frac{1}{x}\) dans le développement d'une fonction quelconque \(F_1x\), suivant les puissances descendantes de \(x\), on aura
\[\sum\frac{x^m}{F'x}=\Pi\frac{x^m}{Fx}.\]
De là il suit que
\[\sum\frac{F_1x}{F'x}=\Pi\frac{F_1x}{Fx},\]
en désignant par \(F_1x\) une fonction quelconque entière de \(x\). On aura donc, en mettant \(R_2x\),
\[\sum\frac{R_2x}{F'x}=\Pi\frac{R_2x}{Fx}; \tag{29}\]
mais ayant
\[\frac{R_1x}{\theta_1x.Fx}=\frac{R_3x}{\theta_1x.Fx}+\frac{R_2x}{Fx},\]
on aura aussi
\[\Pi\frac{R_1x}{\theta_1x.Fx}=\Pi\frac{R_3x}{\theta_1x.Fx}+\Pi\frac{R_2x}{Fx}.\]
Or, le degré de \(R_3x\) étant moindre que celui de \(\theta_1x\), il est clair qu'on aura
\[\Pi\frac{R_3x}{\theta_1x.Fx}=0,\]
donc
\[\sum\frac{R_2x}{F'x}=\Pi\frac{R_1x}{\theta_1x.Fx}.\]

\NFolio{I}{156}Le second terme du second membre de l'équation (27), savoir la quantité \(\sum\frac{R_3x}{\theta_1x.F'x}\), se trouve comme il suit:

Soit
\[\begin{aligned}\frac{R_3x}{\theta_1x}=\frac{A_1^{(1)}}{x-\beta_1}&+\frac{A_1^{(2)}}{(x-\beta_1)^2}+\cdots+\frac{A_1^{(\nu_1)}}{(x-\beta_1)^{\nu_1}}\\&+\frac{A_2^{(1)}}{x-\beta_2}+\frac{A_2^{(2)}}{(x-\beta_2)^2}+\cdots+\frac{A_2^{(\nu_2)}}{(x-\beta_2)^{\nu_2}}+\text{etc.};\end{aligned}\]
ou bien, pour abréger,
\[\frac{R_3x}{\theta_1x}=\sum'\left\{\frac{A_1}{x-\beta}+\frac{A_2}{(x-\beta)^2}+\cdots+\frac{A_\nu}{(x-\beta)^\nu}\right\},\]
on aura
\[A_1=\frac{d^{\nu-1}p}{\Gamma\nu.d\beta^{\nu-1}},\quad A_2=\frac{d^{\nu-2}p}{\Gamma(\nu-1)d\beta^{\nu-2}},\cdots A_\nu=p,\]
où
\[p=\frac{(x-\beta)^\nu R_3x}{\theta_1x}\]
pour \(x=\beta\); c'est-à-dire
\[p=\frac{\Gamma(\nu+1)R_3\beta}{\theta_1^{(\nu)}\beta},\]
en désignant par \(\theta_1^{(\nu)}x\) la \(\nu\)\textsuperscript{e} dérivée de la fonction \(\theta_1x\) par rapport à \(x\), et par \(\Gamma(\nu+1)\) le produit \(1.2.3\ldots(\nu-1).\nu\).

En substituant ces valeurs des quantités \(A_1\), \(A_2\ldots A_\nu\), il viendra
\[\frac{R_3x}{\theta_1x}=\sum'\left\{\begin{aligned}&\frac{d^{\nu-1}p}{(x-\beta)d\beta^{\nu-1}}+(\nu-1)\frac{d^{\nu-2}p}{(x-\beta)^2d\beta^{\nu-2}}\\&+(\nu-1)(\nu-2)\frac{d^{\nu-3}p}{(x-\beta)^3d\beta^{\nu-3}}+\text{etc.}\end{aligned}\right\}\frac{1}{\Gamma\nu}.\]
Maintenant on a, en désignant \(\frac{1}{x-\beta}\) par \(q\),
\[\frac{1}{(x-\beta)^2}=\frac{dq}{d\beta},\quad\frac{1}{(x-\beta)^3}=\frac{1}{2}\frac{d^2q}{d\beta^2},\cdots\frac{1}{(x-\beta)^\nu}=\frac{1}{\Gamma\nu}\frac{d^{\nu-1}q}{d\beta^{\nu-1}};\]
donc l'expression de \(\frac{R_3x}{\theta_1x}\) peut s'écrire comme il suit: \NFolio{I}{157}\[\frac{R_3x}{\theta_1x}=\sum'\frac{1}{\Gamma\nu}\left\{\begin{gathered}\frac{d^{\nu-1}p}{d\beta^{\nu-1}}q+\frac{\nu-1}{1}\frac{d^{\nu-2}p}{d\beta^{\nu-2}}\frac{dq}{d\beta}\\+\frac{(\nu-1)(\nu-2)}{1.2}\frac{d^{\nu-3}p}{d\beta^{\nu-3}}\frac{d^2q}{d\beta^2}+\cdots+p\frac{d^{\nu-1}q}{d\beta^{\nu-1}}\end{gathered}\right\}.\]
Or la quantité entre les accolades est égale à \(\frac{d^{\nu-1}(pq)}{d\beta^{\nu-1}}\), donc
\[\frac{R_3x}{\theta_1x}=\sum'\frac{1}{\Gamma\nu}\frac{d^{\nu-1}(pq)}{d\beta^{\nu-1}},\]
d'où l'on tirera, en substituant les valeurs de \(p\) et \(q\), et remarquant que \(\Gamma(\nu+1)=\nu\Gamma\nu\),
\[\frac{R_3x}{\theta_1x}=\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_3\beta}{\theta_1^{(\nu)}\beta.(x-\beta)}\right\}.\]
En substituant cette expression au lieu de \(\frac{R_3x}{\theta_1x}\) dans la fonction \(\sum\frac{R_3x}{\theta_1x.F'x}\), il viendra
\[\sum\frac{R_3x}{\theta_1x.F'x}=\sum\frac{1}{F'x}\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_3\beta}{\theta_1^{(\nu)}\beta.(x-\beta)}\right\}; \tag{30}\]
ou bien
\[\sum\frac{R_3x}{\theta_1x.F'x}=\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_3\beta}{\theta_1^{(\nu)}\beta}\sum\frac{1}{(x-\beta)F'x}\right\}. \tag{31}\]
Or, comme nous avons vu plus haut (28),
\[\sum\frac{1}{(x-\beta)F'x}=-\frac{1}{F\beta},\]
donc
\[\sum\frac{R_3x}{\theta_1x.F'x}=-\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_3\beta}{\theta_1^{(\nu)}\beta.F\beta}\right\};\]
mais l'équation
\[\frac{R_1x}{\theta_1x}=R_2x+\frac{R_3x}{\theta_1x}\]
donne, si l'on multiplie les deux membres par \((x-\beta)^\nu\), et qu'on fasse ensuite \(x=\beta\), \NFolio{I}{158}\[\frac{R_1\beta}{\theta_1^{(\nu)}\beta}=\frac{R_3\beta}{\theta_1^{(\nu)}\beta},\]
donc, en substituant,
\[\sum\frac{R_3x}{\theta_1x.F'x}=-\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_1\beta}{\theta_1^{(\nu)}\beta.F\beta}\right\}. \tag{32}\]
Ayant ainsi trouvé les valeurs de \(\sum\frac{R_2x}{F'x}\) et \(\sum\frac{R_3x}{\theta_1x.F'x}\), l'équation (27) donnera, pour la différentielle \(dv\), l'expression suivante,
\[dv=-\Pi\frac{R_1x}{\theta_1x.Fx}+\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_1\beta}{\theta_1^{(\nu)}\beta.F\beta}\right\}, \tag{33}\]
ou bien
\[\begin{gathered}dv=-\Pi\frac{R_1x}{\theta_1x.Fx}+\sum'\nu\frac{d^{\nu-1}}{dx^{\nu-1}}\left\{\frac{R_1x}{\theta_1^{(\nu)}x.Fx}\right\}\\(x=\beta_1,\beta_2\ldots\beta_\alpha).\end{gathered} \tag{34}\]
Maintenant on a (19)
\[Rx=\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y=F_0x.Fx.\sum\frac{f_1(x,y)}{\chi'y}\frac{\delta\theta y}{\theta y}\]
et (23)
\[R_1x=Rx.(x-\beta_1)^{-k_1}(x-\beta_2)^{-k_2}\ldots(x-\beta_\alpha)^{-k_\alpha};\]
donc en faisant, pour abréger,
\[\begin{aligned}F_0x.(x-\beta_1)^{-k_1}&(x-\beta_2)^{-k_2}\ldots(x-\beta_\alpha)^{-k_\alpha}\\&=(x-\beta_1)^{\mu_1-k_1}(x-\beta_2)^{\mu_2-k_2}\ldots(x-\beta_\alpha)^{\mu_\alpha-k_\alpha}=F_2x:\end{aligned} \tag{35}\]
\[R_1x=F_2x.Fx.\sum\frac{f_1(x,y)}{\chi'y}\frac{\delta\theta y}{\theta y},\]
et en substituant cette valeur de \(R_1x\) dans l'expression précédente de \(dv\), on obtiendra
\[dv=-\Pi\frac{F_2x}{\theta_1x}\sum\frac{f_1(x,y)}{\chi'y}\frac{\delta\theta y}{\theta y}+\sum'\nu\frac{d^{\nu-1}}{dx^{\nu-1}}\left\{\frac{F_2x}{\theta_1^{(\nu)}x}\sum\frac{f_1(x,y)}{\chi'y}\frac{\delta\theta y}{\theta y}\right\}. \tag{36}\]

Sous cette forme la valeur de \(dv\) est immédiatement intégrable, car \(F_2x\), \(\theta_1x\), \(f_1(x,y)\) et \(\chi'y\) sont toutes indépendantes des quantités \(a\), \(a'\), \(a''\ldots\), auxquelles la différentiation se rapporte. On aura donc, en intégrant, pour \(v\) l'expression suivante: \NFolio{I}{159}\[\begin{gathered}v=C-\Pi\frac{F_2x}{\theta_1x}\sum\frac{f_1(x,y)}{\chi'y}\log\theta y+\sum'\nu\frac{d^{\nu-1}}{dx^{\nu-1}}\left\{\frac{F_2x}{\theta_1^{(\nu)}x}\sum\frac{f_1(x,y)}{\chi'y}\log\theta y\right\}\\(x=\beta_1,\beta_2\ldots\beta_\alpha);\end{gathered} \tag{37}\]
ou bien en faisant, pour abréger,
\[\begin{gathered}\sum\frac{f_1(x,y)}{f_2x.\chi'y}\log\theta y=\varphi x,\\ \frac{F_2x}{\theta_1^{(\nu)}x}\sum\frac{f_1(x,y)}{\chi'y}\log\theta y=\varphi_1x,\end{gathered} \tag{38}\]
et remarquant que d'après (23), (24), (25) et (35),
\[F_2x=\frac{\theta_1x}{f_2x}:\]
\[v=C-\Pi\varphi x+\sum'\nu\frac{d^{\nu-1}\varphi_1x}{dx^{\nu-1}}; \tag{39}\]
voilà l'expression de la fonction \(v\) dans tous les cas possibles. Elle contient, comme on le voit, en général, des fonctions logarithmiques; mais dans des cas particuliers elle peut aussi devenir seulement algébrique et même constante.

En substituant cette valeur au lieu de \(v\) dans la formule (14), il viendra
\[\psi_1x_1+\psi_2x_2+\cdots+\psi_\mu x_\mu=C-\Pi\varphi x+\sum'\nu\frac{d^{\nu-1}\varphi_1x}{dx^{\nu-1}}, \tag{40}\]
ou bien pour abréger:
\[\sum\psi x=C-\Pi\varphi x+\sum\nu\frac{d^{\nu-1}\varphi_1x}{dx^{\nu-1}} \tag{41}\]
lorsqu'on fait
\[\psi_1x_1+\psi_2x_2+\cdots+\psi_\mu x_\mu=\sum\psi x\quad\text{et}\quad\sum'=\sum. \tag{42}\]

\Head{5.}
Nous avons supposé dans ce qui précède que la fonction \(r\) aurait pour facteur la fonction
\[F_0x=(x-\beta_1)^{\mu_1}(x-\beta_2)^{\mu_2}\ldots(x-\beta_\alpha)^{\mu_\alpha}.\]
Sinon tous les exposants \(\mu_1\), \(\mu_2\ldots\mu_\alpha\) sont égaux à zéro, il en résultera \NFolio{I}{160}nécessairement certaines relations entre les coefficients des fonctions \(q_0\), \(q_1\), \(q_2\ldots q_{n-1}\), relations qui peuvent toujours s'exprimer par des équations linéaires entre ces coefficients; car si \(r=0\) pour \(x=\beta\), il faut aussi qu'on ait une équation de la forme \(\theta y=0\) pour la même valeur de \(x\); mais cette équation est linéaire. En général donc la fonction \(r\) n'aura pas de facteur comme \(F_0x\), c'est-à-dire indépendant des quantités \(a\), \(a'\), \(a''\ldots\). Ce cas mérite d'être remarqué:

Ayant (19)
\[Rx=\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y,\]
on aura en général, si \(F_0x=1\), \(k_1=k_2=k_3=\cdots=k_\alpha=0\) (on peut faire la même supposition dans tous les cas); on aura donc en vertu de (35) et (25)
\[F_2x=1,\quad\theta_1x=F_2x.f_2x=f_2x,\]
la valeur (38) de \(\varphi_1x\) deviendra donc (en remarquant que \(\nu_1=m_1\), \(\nu_2=m_2\), etc., et désignant \(\nu\) par \(m\))
\[\varphi_1x=\frac{1}{f_2^{(m)}x}\sum\frac{f_1(x,y)}{\chi'y}\log\theta y,\]
et par conséquent la formule (41) (en désignant par \(B\) la valeur de \(y\) pour \(x=\beta\))
\[\sum\int\frac{f_1(x,y)dx}{f_2x.\chi'y}=\left\{\begin{aligned}&C-\Pi\sum\frac{f_1(x,y)}{f_2x.\chi'y}\log\theta y\\&+\sum m\frac{d^{m-1}}{d\beta^{m-1}}\left(\frac{1}{f_2^{(m)}\beta}\sum\frac{f_1(\beta,B)}{\chi'B}\log\theta B\right).\end{aligned}\right. \tag{43}\]

Pour le cas particulier où \(f_2x=(x-\beta)^m\), on aura \(f_2^{(m)}\beta=1.2\ldots m\), donc en substituant
\[\sum\int\frac{f_1(x,y)dx}{(x-\beta)^m\chi'y}=\left\{\begin{aligned}&C-\Pi\sum\frac{f_1(x,y)}{(x-\beta)^m\chi'y}\log\theta y\\&+\frac{1}{1.2\ldots(m-1)}\frac{d^{m-1}}{d\beta^{m-1}}\left(\sum\frac{f_1(\beta,B)}{\chi'B}\log\theta B\right).\end{aligned}\right. \tag{44}\]

Si \(m=1\), il vient
\[\sum\int\frac{f_1(x,y)dx}{(x-\beta)\chi'y}=C-\sum\Pi\frac{f_1(x,y)}{(x-\beta)\chi'y}\log\theta y+\sum\frac{f_1(\beta,B)}{\chi'B}\log\theta B, \tag{45}\]
et si \(m=0\), \NFolio{I}{161}\[\sum\int\frac{f_1(x,y)dx}{\chi'y}=C-\sum\Pi\frac{f_1(x,y)}{\chi'y}\log\theta y. \tag{46}\]

Dans la formule (43), le second membre est en général une fonction des quantités \(a\), \(a'\), \(a''\), etc. Si on le suppose égal à une constante, il en résultera donc en général certaines relations entre ces quantités; mais il y a aussi certains cas pour lesquels le second membre se réduit à une constante, quelles que soient d'ailleurs les valeurs des quantités \(a\), \(a'\)\Sic{M0072} \(a''\), etc. Cherchons ces cas:

D'abord il est évident que la fonction \(f_2x\) doit être constante, car dans le cas contraire le second membre contiendrait nécessairement les quantités \(a\), \(a'\), \(a''\ldots\), vu les valeurs arbitraires de ces quantités.

En faisant donc \(f_2x=1\), il viendra
\[\sum\int\frac{f_1(x,y)}{\chi'y}dx=C-\sum\Pi\frac{f_1(x,y)}{\chi'y}\log\theta y.\]
Or, en observant que ces quantités \(a\), \(a'\), \(a'',\ldots\) sont toutes arbitraires, il est clair que la fonction \(\sum\frac{f_1(x,y)}{\chi'y}\log\theta y\), développée suivant les puissances descendantes de \(x\), aura la forme suivante:
\[R\log x+A_0x^{\mu_0}+A_1x^{\mu_0-1}+\cdots+A_{\mu_0}+\frac{A_{\mu_0+1}}{x}+\frac{A_{\mu_0+2}}{x^2}+\cdots,\]
\(R\) étant une fonction de \(x\) indépendante de \(a\), \(a'\), \(a''\), etc., \(\mu_0\) un nombre entier, et \(A_0\), \(A_1,\ldots A_{\mu_0}\), \(A_{\mu_0+1}\), etc., des fonctions de \(a\), \(a'\), \(a''\), etc.; donc pour que la fonction dont il s'agit soit constante, il faut que \(\mu_0\) soit moindre que \(-1\); et par conséquent la plus grande valeur de ce nombre est \(-2\).

Cela posé, en désignant par le symbole \(hR\) le plus haut exposant de \(x\) dans le développement d'une fonction quelconque \(R\) de cette quantité, suivant les puissances descendantes, il est clair que \(\mu_0\) sera égal au nombre entier le plus grand contenu dans les nombres:
\[h\frac{f_1(x,y')}{\chi'y'},\quad h\frac{f_1(x,y'')}{\chi'y''},\ldots h\frac{f_1(x,y^{(n)})}{\chi'y^{(n)}};\]
il faut donc que tous ces nombres soient inférieurs à l'unité prise négativement.

Or, si \(\frac{R}{R_1}\) est une fonction de \(x\), on aura, comme il est aisé de le voir, \NFolio{I}{162}\[h\frac{R}{R_1}=hR-hR_1,\]
par conséquent
\[\begin{aligned}hf_1(x,y')<h\chi'y'-1,\quad hf_1(x,y'')&<h\chi'y''-1,\\&\ldots hf_1(x,y^{(n)})<h\chi'y^{(n)}-1.\end{aligned} \tag{47}\]

De ces inégalités on déduira facilement dans chaque cas particulier la forme la plus générale de la fonction \(f_1(x,y)\).

Comme on a
\[\begin{aligned}\chi'y'&=(y'-y'')(y'-y''')\cdots(y'-y^{(n)})\\ \chi'y''&=(y''-y')(y''-y''')\cdots(y''-y^{(n)}),\quad\text{etc.},\end{aligned}\]
il s'ensuit que
\[\begin{aligned}h\chi'y'&=h(y'-y'')+h(y'-y''')+\cdots+h(y'-y^{(n)})\\ h\chi'y''&=h(y''-y')+h(y''-y''')+\cdots+h(y''-y^{(n)}),\quad\text{etc.}\end{aligned} \tag{48}\]

Supposons, ce qui est permis, que l'on ait
\[hy'\geqq hy'',\quad hy''\geqq hy''',\quad hy'''\geqq hy'''',\ldots hy^{(n-1)}\geqq hy^{(n)}, \tag{49}\]
de sorte que les quantités \(hy'\), \(hy''\), \(hy''',\ldots\) suivent l'ordre de leurs grandeurs en commençant par la plus grande. Alors on aura, en général, excepté quelques cas particuliers que je me dispense de considérer:
\[\left\{\begin{aligned}&h(y'-y'')=hy',\quad h(y'-y''')=hy',\quad h(y'-y'''')=hy'\\&\qquad\qquad\qquad\ldots h(y'-y^{(n)})=hy',\\&h(y''-y')=hy',\quad h(y''-y''')=hy'',\quad h(y''-y'''')=hy''\\&\qquad\qquad\qquad\ldots h(y''-y^{(n)})=hy'',\\&h(y'''-y')=hy',\quad h(y'''-y'')=hy'',\quad h(y'''-y'''')=hy'''\\&\qquad\qquad\qquad\ldots h(y'''-y^{(n)})=hy''',\\&\text{etc., etc.}\end{aligned}\right. \tag{50}\]

Si ces équations ont lieu, on se convaincra sans peine, en supposant
\[f_1(x,y)=t_0+t_1y+t_2y^2+\cdots+t_{n-1}y^{n-1}, \tag{51}\]
que les inégalités (47) entraînent nécessairement les suivantes:
\[\begin{aligned}h(t_my'^m)<h\chi'y'-1,\quad h(t_my''^m)&<h\chi'y''-1,\\&h(t_my'''^m)<h\chi'y'''-1,\ldots\end{aligned} \tag{52}\]
\(m\) étant l'un quelconque des nombres \(0\), \(1\), \(2,\ldots n-1\).

\NFolio{I}{163}D'où l'on tire, en remarquant que
\[h(t_my^m)=ht_m+hy^m=ht_m+mhy,\]
les inégalités
\[\begin{aligned}ht_m<h\chi'y'-mhy'-1,\quad ht_m&<h\chi'y''-mhy''-1,\\&\ldots ht_m<h\chi'y^{(n)}-mhy^{(n)}-1.\end{aligned}\]

Or, au moyen des équations (48) et (50), on aura
\[\begin{aligned}h\chi'y'-mhy'-1&=(n-m-1)hy'-1,\\ h\chi'y''-mhy''-1&=(n-m-2)hy''+hy'-1,\\ h\chi'y'''-mhy'''-1&=(n-m-3)hy'''+hy'+hy''-1,\\ \text{etc.},&\\ h\chi'y^{(n-m-1)}-mhy^{(n-m-1)}-1&=hy^{(n-m-1)}+hy'+hy''+\cdots+hy^{(n-m-2)}-1,\\ h\chi'y^{(n-m)}-mhy^{(n-m)}-1&=hy'+hy''+\cdots+hy^{(n-m-1)}-1,\\ h\chi'y^{(n-m+1)}-mhy^{(n-m+1)}-1&=-hy^{(n-m+1)}+hy'+hy''+\cdots+hy^{(n-m)}-1,\\ \text{etc.},&\\ h\chi'y^{(n)}-mhy^{(n)}-1&=-mhy^{(n)}+hy'+hy''+\cdots+hy^{(n-1)}-1.\end{aligned}\]

En remarquant donc que les quantités \(hy'\), \(hy'',\ldots\) suivent l'ordre de leurs grandeurs, il est clair que le plus petit des nombres
\[h\chi'y'-mhy'-1,\quad h\chi'y''-mhy''-1,\quad\text{etc.},\quad h\chi'y^{(n)}-mhy^{(n)}-1\]
est égal à
\[hy'+hy''+hy'''+\cdots+hy^{(n-m-1)}-1.\]

Donc la plus grande valeur de \(ht_m\) est égale au nombre entier immédiatement inférieur à cette quantité, et on aura
\[ht_m=hy'+hy''+\cdots+hy^{(n-m-1)}-2+\varepsilon_{n-m-1}, \tag{53}\]
où \(\varepsilon_{n-m-1}\) est le nombre positif moindre que l'unité qui rend possible cette équation.

Cela posé, soit \(hy'=\frac{m'}{\mu'}\), \(m'\) et \(\mu'\) étant deux nombres entiers et la fraction \(\frac{m'}{\mu'}\) réduite à sa plus simple expression, alors il faudra que l'on ait
\[hy'=hy''=hy'''=\cdots=hy^{(m\Sic{M0074})}=\frac{m'}{\mu'}.\]

\NFolio{I}{164}Car si une équation de la forme \(\chi y=0\) est satisfaite par une fonction de la forme
\[y=Ax^{\frac{m'}{\mu'}}+\text{etc.},\]
cette même équation est aussi satisfaite par les \(\mu'\) valeurs de \(y\) qu'on obtiendra en mettant au lieu de \(x^{\frac{1}{\mu'}}\),
\[\alpha_1x^{\frac{1}{\mu'}},\quad\alpha_2x^{\frac{1}{\mu'}},\ldots\alpha_{\mu'-1}x^{\frac{1}{\mu'}},\]
\(1\), \(\alpha_1\), \(\alpha_2,\ldots\alpha_{\mu'-1}\) étant les \(\mu'\) racines de l'équation \(a^{\mu'}-1=0\).

Parmi les quantités \(hy'\), \(hy'',\ldots hy^{(n)}\), il y en a donc \(\mu'\) qui sont égales entre elles. De même le nombre total des exposants qui sont égaux à une fraction réduite doit être un multiple du dénominateur.

On peut donc supposer
\[\left\{\begin{aligned}&hy'=hy''=\cdots=hy^{(k')}=\frac{m'}{\mu'},\\&hy^{(k'+1)}=hy^{(k'+2)}=\cdots=hy^{(k'')}=\frac{m''}{\mu''},\\&hy^{(k''+1)}=hy^{(k''+2)}=\cdots=hy^{(k''')}=\frac{m'''}{\mu'''},\\&\text{etc.},\\&hy^{(k^{(\varepsilon-1)}+1)}=hy^{(k^{(\varepsilon-1)}+2)}=\cdots=hy^{(n)}=\frac{m^{(\varepsilon)}}{\mu^{(\varepsilon)}},\end{aligned}\right. \tag{54}\]
où
\[\left\{\begin{aligned}&k'=n'\mu';\quad k''=n'\mu'+n''\mu'';\quad k'''=n'\mu'+n''\mu''+n'''\mu''';\quad\text{etc.}\\&n=n'\mu'+n''\mu''+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)};\end{aligned}\right. \tag{55}\]
les fractions \(\frac{m'}{\mu'}\), \(\frac{m''}{\mu''},\cdots\frac{m^{(\varepsilon)}}{\mu^{(\varepsilon)}}\) sont réduites à leur plus simple expression, et \(n'\), \(n''\), \(n''',\ldots n^{(\varepsilon)}\) sont des nombres entiers.

Supposons maintenant dans l'expression de \(ht_m\), que \(m=n-k^{(\alpha)}-\beta-1\), \(\beta\) étant un nombre moindre que \(k^{(\alpha+1)}-k^{(\alpha)}\), c'est-à-dire moindre que \(n^{(\alpha+1)}\mu^{(\alpha+1)}\), il viendra alors \NFolio{I}{165}\[ht_{n-k^{(\alpha)}-\beta-1}=\left\{\begin{aligned}&hy'+hy''+\cdots+hy^{(k')}\\&+hy^{(k'+1)}+hy^{(k'+2)}+\cdots+hy^{(k'')}\\&+\text{etc.}\\&+hy^{(k^{(\alpha-1)}+1)}+hy^{(k^{(\alpha-1)}+2)}+\cdots+hy^{(k^{(\alpha)})}\\&+hy^{(k^{(\alpha)}+1)}+hy^{(k^{(\alpha)}+2)}+\cdots+hy^{(k^{(\alpha)}+\beta)}\\&+\varepsilon_{(k^{(\alpha)}+\beta)}-2;\end{aligned}\right.\]
or, les équations (54) et (55) donnent
\[\begin{gathered}hy'+hy''+\cdots+hy^{(k')}=k'\frac{m'}{\mu'}=n'm',\\hy^{(k'+1)}+hy^{(k'+2)}+\cdots+hy^{(k'')}=(k''-k')\frac{m''}{\mu''}=n''m'',\\ \text{etc.},\\hy^{(k^{(\alpha)}+1)}+\cdots+hy^{(k^{(\alpha)}+\beta)}=\beta\frac{m^{(\alpha+1)}}{\mu^{(\alpha+1)}},\end{gathered}\]
donc, en substituant
\[ht_{n-k^{(\alpha)}-\beta-1}=\left\{\begin{aligned}&n'm'+n''m''+n'''m'''+\cdots+n^{(\alpha)}m^{(\alpha)}\\&+\beta\frac{m^{(\alpha+1)}}{\mu^{(\alpha+1)}}+\varepsilon_{k^{(\alpha)}+\beta}-2.\end{aligned}\right. \tag{56}\]

Quant à la valeur de \(\varepsilon_{k^{(\alpha)}+\beta}\), il est clair qu'en faisant
\[\mu^{(\alpha+1)}.\varepsilon_{k^{(\alpha)}+\beta}=A_\beta^{(\alpha+1)},\]
cette quantité \(A_\beta^{(\alpha+1)}\) sera le plus petit nombre entier positif, qui rend le nombre \(\beta m^{(\alpha+1)}+A_\beta^{(\alpha+1)}\) divisible par \(\mu^{(\alpha+1)}\); on aura donc
\[ht_{n-k^{(\alpha)}-\beta-1}=\left\{\begin{aligned}&-2+n'm'+n''m''+n'''m'''+\cdots+n^{(\alpha)}m^{(\alpha)}\\&+\frac{\beta m^{(\alpha+1)}+A_\beta^{(\alpha+1)}}{\mu^{(\alpha+1)}}.\end{aligned}\right. \tag{57}\]

En faisant dans cette équation \(\alpha=0\), il viendra
\[ht_{n-\beta-1}=-2+\frac{\beta m'+A'_\beta}{\mu'};\]
donc si \(\frac{\beta m'+A'_\beta}{\mu'}<2\), \(ht_{n-\beta-1}\) est négatif, et par conséquent il faut faire \(t_{n-\beta-1}=0\); car, pour toute fonction entière \(t\), \(ht\) est nécessairement positif, zéro y compris. Or, en faisant \(\beta=0\), on a toujours \(\frac{\beta m'+A'_\beta}{\mu'}<2\); donc \NFolio{I}{166}\(t_{n-1}\) est toujours égal à zéro, c'est-à-dire que la fonction \(f_1(x,y)\) doit être de la forme
\[f_1(x,y)=t_0+t_1y+t_2y^2+\cdots+t_{n-\beta'-1}y^{n-\beta'-1}, \tag{58}\]
où \(\beta'\), étant plus grand que zéro, est déterminé par l'équation
\[\frac{\beta'm'+A'_{\beta'}}{\mu'}=2,\]
d'où il suit que \(\beta'\) est égal au plus grand nombre entier contenu dans la fraction \(\frac{\mu'}{m'}+1\).

Une fonction telle que \(f_1(x,y)\) existe donc toujours à moins que \(\beta'\) ne surpasse \(n-1\). Pour que cela puisse avoir lieu, il faut que
\[\frac{\mu'}{m'}+1=n+\varepsilon,\]
où \(\varepsilon\) est une quantité positive, zéro y compris; de là il suit
\[\frac{m'}{\mu'}=\frac{1}{n-1+\varepsilon}.\]
Or, la plus grande valeur de \(\mu'\) est \(n\), donc cette équation donne
\[\frac{m'}{\mu'}=\frac{1}{n-1}\quad\text{ou}\quad\frac{m'}{\mu'}=\frac{1}{n}.\]

Or, je dis que dans ces deux cas l'intégrale \(\int f(x,y)dx\) peut s'exprimer au moyen de fonctions algébriques et logarithmiques. En effet, pour que \(\frac{m'}{\mu'}\), qui est le plus grand des exposants \(hy'\), \(hy'',\ldots hy^{(n)}\), ait une des deux valeurs \(\frac{1}{n-1}\), \(\frac{1}{n}\), il faut que l'équation \(\chi y=0\), qui donne la fonction \(y\), ne contienne la variable \(x\) que sous une forme linéaire. On aura donc
\[\chi y=P+xQ,\]
où \(P\) et \(Q\) sont des fonctions entières de \(y\); de là il suit
\[x=-\frac{P}{Q},\quad dx=\frac{PdQ-QdP}{Q^2},\]
et
\[f(x,y)dx=f\left(-\frac{P}{Q},y\right)\frac{PdQ-QdP}{Q^2}=Rdy,\] \NFolio{I}{167}où il est clair que \(R\) est une fonction rationnelle de \(y\); par conséquent l'intégrale \(\int Rdy\), et par suite \(\int f(x,y)dx\), peut être exprimée au moyen de fonctions logarithmiques et algébriques.

Excepté ce cas donc, la fonction \(f_1(x,y)\) existe toujours; en la substituant dans l'équation (46), elle deviendra
\[\sum\int\frac{(t_0+t_1y+\cdots+t_{n-\beta'-1}y^{(n-\beta'-1)\Sic{M0078}})dx}{\chi'y}=C. \tag{59}\]
Un cas particulier de cette équation est le suivant:
\[\sum\int\frac{x^ky^mdx}{\chi'y}=C. \tag{60}\]
où \(k\) et \(m\) sont deux nombres entiers et positifs, tels que
\[\begin{gathered}m<n-\frac{\mu'}{m'}-1;\\k<-1+n'm'+n''m''+\cdots+n^{(\alpha)}m^{(\alpha)}+\frac{\beta m^{(\alpha+1)}}{\mu^{(\alpha+1)}};\\m=n-k^{(\alpha)}-\beta-1;\quad\beta<\mu^{(\alpha+1)}n^{(\alpha+1)};\end{gathered} \tag{61}\]
et il est clair que cette formule peut remplacer la formule (59) dans toute sa généralité.

Puisque le degré de la fonction entière \(t_m\) est égal à \(ht_m\), cette même fonction contiendra un nombre de constantes arbitraires égal à \(ht_m+1\). La fonction \(f_1(x,y)\) en contiendra donc un nombre exprimé par
\[ht_0+ht_1+\cdots+ht_{n-\beta'-1}+n-\beta',\]
ou bien, comme il est aisé de le voir,
\[ht_0+ht_1+\cdots+ht_{n-\beta'-1}+\cdots+ht_{n-2}+n-1.\]

En désignant ce nombre par \(\gamma\), on trouvera aisément, en vertu de l'équation qui donne la valeur générale de \(ht_m\),
\[\gamma=\left\{\begin{aligned}&\frac{A_0'}{\mu'}+\frac{m'+A_1'}{\mu'}+\frac{2m'+A_2'}{\mu'}+\cdots+\frac{(n'\mu'-1)m'+A'_{n'\mu'-1}}{\mu'}\\&+\frac{A_0''}{\mu''}+\frac{m''+A_1''}{\mu''}+\frac{2m''+A_2''}{\mu''}+\cdots+\frac{(n''\mu''-1)m''+A''_{n''\mu''-1}}{\mu''}\\&\qquad\qquad\qquad\qquad+n'm'n''\mu''\\&+\frac{A_0'''}{\mu'''}+\frac{m'''+A_1'''}{\mu'''}+\frac{2m'''+A_2'''}{\mu'''}+\cdots+\frac{(n'''\mu'''-1)m'''+A'''_{n'''\mu'''-1}}{\mu'''}\\&\qquad\qquad\qquad\qquad+(n'm'+n''m'')n'''\mu'''\\&+\Dots\\&-n+1;\end{aligned}\right.\] \NFolio{I}{168}or, en remarquant que \(m'\) et \(\mu'\) sont premiers entre eux, on sait par la théorie des nombres que la suite \(A_0'\), \(A_1'\), \(A_2'\), \(A_3'\ldots A'_{n'\mu'-1}\), contiendra \(n'\) fois la suite des nombres naturels \(0\), \(1\), \(2\), \(3,\ldots\mu'-1\), donc
\[\begin{aligned}A_0'+A_1'+A_2'+\cdots+A'_{n'\mu'-1}&=n'(0+1+2+\cdots+\mu'-1)\\&=n'\frac{\mu'(\mu'-1)}{2};\end{aligned}\]
de même
\[\begin{aligned}A_0''+A_1''+A_2''+\cdots+A''_{n''\mu''-1}&=n''(0+1+2+\cdots+\mu''-1)\\&=n''\frac{\mu''(\mu''-1)}{2},\\ \text{etc.}&\end{aligned}\]

En substituant ces valeurs et réduisant, la valeur de \(\gamma\) deviendra
\[\gamma=\left\{\begin{aligned}&-n+1+\frac{1}{2}m'n'(n'\mu'-1)+\frac{1}{2}n'(\mu'-1)+\frac{1}{2}m''n''(n''\mu''-1)\\&\qquad\qquad\qquad\qquad+\frac{1}{2}n''(\mu''-1)\\&+\cdots+\frac{1}{2}n^{(\varepsilon)}m^{(\varepsilon)}(n^{(\varepsilon)}\mu^{(\varepsilon)}-1)+\frac{1}{2}n^{(\varepsilon)}(\mu^{(\varepsilon)}-1)+\cdots\\&+n'm'n''\mu''+(n'm'+n''m'')n'''\mu'''+(n'm'+n''m''+n'''m''')n''''\mu''''\\&+\cdots+(n'm'+n''m''+\cdots+n^{(\varepsilon-1)}m^{(\varepsilon-1)})n^{(\varepsilon)}\mu^{(\varepsilon)};\end{aligned}\right.\]
ou bien en remarquant que
\[\begin{gathered}n=n'\mu'+n''\mu''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)},\\ \gamma=\left\{\begin{aligned}&n'\mu'\left(\frac{m'n'-1}{2}\right)+n''\mu''\left(m'n'+\frac{m''n''-1}{2}\right)+n'''\mu'''\left(m'n'+m''n''+\frac{m'''n'''-1}{2}\right)\\&+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\left(m'n'+m''n''+\cdots+m^{(\varepsilon-1)}n^{(\varepsilon-1)}+\frac{m^{(\varepsilon)}n^{(\varepsilon)}-1}{2}\right)\\&-\frac{n'(m'+1)}{2}-\frac{n''(m''+1)}{2}-\frac{n'''(m'''+1)}{2}-\cdots-\frac{n^{(\varepsilon)}(m^{(\varepsilon)}+1)}{2}+1.\end{aligned}\right.\end{gathered} \tag{62}\]

Comme cas particuliers on doit remarquer les deux suivants:

1. Lorsque
\[hy'=hy''=\cdots=hy^{(n)}=\frac{m'}{\mu'}.\]
Dans ce cas \(\varepsilon=1\), et par conséquent
\[\gamma=n'\mu'\frac{n'm'-1}{2}-n'\frac{m'+1}{2}+1. \tag{63}\]

Si en outre \(\mu'=n\), on aura \(n'=1\), et
\[\gamma=(n-1)\frac{m'-1}{2}. \tag{64}\]

\NFolio{I}{169}2. Lorsque toutes les quantités \(hy'\), \(hy'',\cdots hy^{(n)}\) sont des nombres entiers. Alors on aura
\[\mu'=\mu''=\mu'''=\cdots=\mu^{(\varepsilon)}=1;\]
et si l'on fait de plus
\[n'=n''=\cdots=n^{(\varepsilon)}=1,\]
on aura \(\varepsilon=n\), et par conséquent en substituant,
\[\begin{aligned}\gamma=(n-1)m'+(n-2)m''&+(n-3)m'''+\cdots\\&+2m^{(n-2)}+m^{(n-1)}-n+1;\end{aligned} \tag{65}\]
c'est-à-dire, en remarquant que \(m'=hy'\), \(m''=hy''\), etc.
\[\begin{aligned}\gamma=(n-1)hy'+(n-2)hy''&+(n-3)hy'''+\cdots\\&+2hy^{(n-2)}+hy^{(n-1)}-n+1.\end{aligned} \tag{66}\]

Dans le cas où tous les nombres \(hy'\), \(hy'',\ldots hy^{(n-1)}\) sont égaux entre eux, la valeur de \(\gamma\) deviendra
\[\gamma=\frac{n(n-1)}{2}hy'-n+1=(n-1)\left(\frac{nhy'}{2}-1\right). \tag{67}\]

La formule (59) a généralement lieu pour des valeurs quelconques des quantités \(a\), \(a'\), \(a'',\ldots\) toutes les fois que la fonction \(r\) n'a pas un facteur de la forme \(F_0x\); mais dans ce cas elle a encore lieu, sinon \(F_0x\) et \(\frac{\chi'y}{f_1(x,y)}\) s'évanouissent pour une même valeur de \(x\). Alors la formule dont il s'agit cesse d'avoir lieu, et on aura au lieu d'elle la formule (40), qui deviendra, en faisant \(f_2x=1\),
\[\sum\int\frac{f_1(x,y)dx}{\chi'y}=\left\{\begin{aligned}&C-\Pi\sum\frac{f_1(x,y)}{\chi'y}\log\theta y\\&+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{\theta_1\beta}{\theta_1^{(\nu)}\beta}\sum\frac{f_1(\beta,B)}{\chi'B}\log\theta B\right),\end{aligned}\right. \tag{68}\]
c'est-à-dire, en remarquant que
\[\Pi\sum\frac{f_1(x,y)}{\chi'y}\log\theta y=0,\]
\[\sum\int\frac{f_1(x,y)dx}{\chi'y}=C+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{\theta_1\beta}{\theta_1^{(\nu)}\beta}\sum\frac{f_1(\beta,B)}{\chi'B}\log\theta B\right). \tag{69}\]

Maintenant on a (19)
\[Rx=\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y,\] \NFolio{I}{170}d'où il suit que si \(\frac{f_1(x,y)}{\chi'y}\) conserve une valeur finie pour \(x=\beta_1\), la fonction entière \(Rx\) aura \((x-\beta_1)^{\mu_1}\) pour facteur, donc
\[k_1=\mu_1\quad\text{et}\quad\nu_1=\mu_1-k_1=0.\]
Par là on voit que, dans le second membre de l'équation précédente, tous les termes relatifs à des valeurs de \(\beta\), qui ne rendent point infinie la valeur de \(\frac{f_1(\beta,B)}{\chi'B}\), s'évanouiront; par conséquent ledit nombre\Sic{M0081} se réduit à une constante, si \(F_0x\) n'a pas de facteur commun avec \(\frac{\chi'y}{f_1(x,y)}\).

\Head{6.}
Reprenons maintenant la formule générale (14), et considérons les fonctions \(x_1\), \(x_2\), \(x_3,\ldots x_\mu\). Ces quantités sont données, par l'équation \(Fx=0\), en fonctions des quantités indépendantes \(a\), \(a'\), \(a''\), etc.; soient
\[x_1=f_1(a,a',a'',\ldots);\quad x_2=f_2(a,a',a'',\ldots);\ldots x_\mu=f_\mu(a,a',a'',\ldots).\]

Si maintenant on désigne par \(\alpha\) le nombre des quantités \(a\), \(a'\), \(a'',\ldots\) on peut en général tirer de ces équations les valeurs de \(a\), \(a'\), \(a'',\ldots\) en fonctions d'un nombre \(\alpha\) des quantités \(x_1\), \(x_2\ldots x_\mu\); par exemple, en fonctions de \(x_1\), \(x_2,\ldots x_\alpha\). En substituant les valeurs de \(a\), \(a'\), \(a'',\ldots\) ainsi déterminées, dans les expressions de \(x_{\alpha+1}\), \(x_{\alpha+2},\ldots x_\mu\), ces dernières quantités deviendront des fonctions de \(x_1\), \(x_2,\ldots x_\alpha\); et alors celles-ci seront indéterminées. La formule (14) deviendra donc
\[v=\left\{\begin{aligned}\psi_1x_1+\psi_2x_2&+\cdots+\psi_\alpha x_\alpha\\&+\psi_{\alpha+1}x_{\alpha+1}+\psi_{\alpha+2}x_{\alpha+2}+\cdots+\psi_\mu x_\mu,\end{aligned}\right. \tag{70}\]
où \(x_1\), \(x_2,\ldots x_\alpha\) sont des quantités quelconques, \(x_{\alpha+1}\), \(x_{\alpha+2},\ldots x_\mu\) des fonctions algébriques de \(x_1\), \(x_2,\ldots x_\alpha\), et \(v\) une fonction algébrique et logarithmique des mêmes quantités.

Les quantités \(a\), \(a'\), \(a'',\ldots\) et \(x_{\alpha+1}\), \(x_{\alpha+2},\ldots x_\mu\) se trouvent de la manière suivante. Les équations (7) donnent les suivantes:
\[\theta y_1=0,\quad\theta y_2=0,\ldots\theta y_\alpha=0, \tag{71}\]
qui toutes sont linéaires par rapport aux quantités \(a\), \(a'\), \(a'',\ldots\). Elles donneront donc ces quantités en fonctions rationnelles de \(x_1,y_1\); \(x_2,y_2\); \(x_3,y_3\); \NFolio{I}{171}\(\ldots x_\alpha,y_\alpha\). Maintenant si l'on substitue ces fonctions au lieu de \(a\), \(a'\), \(a'',\ldots\) dans l'équation \(Fx=0\), la fonction \(Fx\) deviendra divisible par le produit \((x-x_1)(x-x_2)\cdots(x-x_\alpha)\); car on a
\[Fx=B(x-x_1)(x-x_2)\cdots(x-x_\alpha)(x-x_{\alpha+1})\cdots(x-x_\mu).\]

En désignant donc le quotient \(\frac{Fx}{(x-x_1)(x-x_2)\cdots(x-x_\alpha)}\) par \(F^{(1)}x\), l'équation
\[F^{(1)}x=0 \tag{72}\]
sera du degré \(\mu-\alpha\), et aura pour racines les quantités \(x_{\alpha+1},\ldots x_\mu\). Quant aux coefficients de cette équation, il est aisé de voir qu'ils seront des fonctions rationnelles des quantités
\[x_1,y_1;\quad x_2,y_2;\ldots x_\alpha,y_\alpha.\]
De cette manière donc les \(\mu-\alpha\) quantités \(x_{\alpha+1},\ldots x_\mu\) sont déterminées en fonctions de \(x_1\), \(x_2,\ldots x_\alpha\) par une même équation du \((\mu-\alpha)\)\textsuperscript{e} degré.

Les équations (71) sont en général en nombre suffisant pour déterminer les \(\alpha\) quantités \(a\), \(a'\), \(a'',\ldots\), mais il y a un cas où plusieurs d'entre elles deviendront identiques. C'est ce qui arrive lorsqu'on a à la fois
\[x_1=x_2=\cdots=x_k;\quad y_1=y_2=\cdots=y_k;\]
car alors
\[\theta y_1=\theta y_2=\cdots=\theta y_k.\]
Or dans ce cas on aura, d'après les principes du calcul différentiel, au lieu des \(k\) équations identiques,
\[\theta y_1=0,\quad\theta y_2=0,\ldots,\quad\theta y_k=0,\]
les suivantes
\[\theta y_1=0,\quad\frac{d\theta y_1}{dx_1}=0,\quad\frac{d^2\theta y_1}{dx_1^2}=0,\cdots\frac{d^k\theta y_1}{dx_1^k}\Sic{M0082}=0, \tag{73}\]
qui, jointes aux équations
\[\theta y_{k+1}=0,\ldots\theta y_\alpha=0,\]
détermineront les valeurs de \(a\), \(a',\ldots a^{(\alpha-1)}\).

La formule (70) montre qu'on peut exprimer une somme quelconque de la forme
\[\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha\] \NFolio{I}{172}par une fonction connue \(v\) et une somme semblable d'autres fonctions; en effet elle donnera
\[\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha=v-(\psi_{\alpha+1}x_{\alpha+1}+\cdots+\psi_\mu x_\mu). \tag{74}\]

\Head{7.}
Dans cette formule le nombre des fonctions \(\psi_{\alpha+1}x_{\alpha+1}\), \(\psi_{\alpha+2}x_{\alpha+2},\ldots\psi_\mu x_\mu\) est très-remarquable. Plus il est petit, plus la formule est simple. Nous allons, dans ce qui suit, chercher la moindre valeur dont ce nombre, qui est exprimé par \(\mu-\alpha\), est susceptible.

Si la fonction \(F_0x\) se réduit à l'unité, tous les coefficients dans les fonctions \(q_0\), \(q_1\), \(q_2,\ldots q_{n-1}\) seront arbitraires; dans ce cas donc on aura (en remarquant que, d'après la forme des équations (71), un des coefficients dans les fonctions \(q_0\), \(q_1,\ldots\) peut être pris à volonté sans nuire à la généralité),
\[\alpha=hq_0+hq_1+hq_2+\cdots+hq_{n-1}+n-1.\]

Si \(F_0x\) n'est pas égal à l'unité, il faut en général un nombre \(hF_0x\) de conditions différentes pour que l'équation
\[F_0x.Fx=r\]
soit satisfaite; mais la forme particulière de la fonction \(y\) pourrait rendre moindre ce nombre de conditions nécessaires. Supposons donc qu'il soit égal à
\[hF_0x-A, \tag{75}\]
le nombre des quantités indéterminées \(a\), \(a'\), \(a'',\ldots\) deviendra
\[\alpha=hq_0+hq_1+hq_2+\cdots+hq_{n-1}+n-1-hF_0x+A; \tag{76}\]
maintenant on a
\[hr=hF_0x+hFx=hF_0x+\mu,\]
donc
\[\mu=hr-hF_0x, \tag{77}\]
et par conséquent
\[\mu-\alpha=hr-(hq_0+hq_1+hq_2+\cdots+hq_{n-1})-n+1-A. \tag{78}\] \NFolio{I}{173}Mais comme on a (3)
\[r=\theta y'.\theta y''\ldots\theta y^{(n)},\]
il est clair que
\[hr=h\theta y'+h\theta y''+\cdots+h\theta y^{(n)}; \tag{79}\]
donc
\[\begin{aligned}\mu-\alpha=h\theta y'&+h\theta y''+\cdots+h\theta y^{(n)}\\&-(hq_0+hq_1+\cdots+hq_{n-1})-n+1-A.\end{aligned} \tag{80}\]
Ayant maintenant (2)
\[\theta y=q_0+q_1y+q_2y^2+\cdots+q_{n-1}y^{n-1},\]
on aura nécessairement, pour toutes les valeurs de \(m\),
\[h\theta y>h(q_my^m),\]
où le signe \(>\) n'exclut pas l'égalité.

Donc en faisant
\[y=y',y'',y''',\ldots y^{(n)},\]
et remarquant que
\[h(q_my^m)=hq_m+mhy,\]
on aura aussi
\[h\theta y'>hq_m+mhy';\quad h\theta y''>hq_m+mhy'',\ldots h\theta y^{(n)}>hq_m+mhy^{(n)}. \tag{81}\]

Cela posé, désignons par \(n'\), \(m'\), \(\mu'\), \(k'\); \(n''\), \(m''\), \(\mu''\), \(k''\); etc. les mêmes choses que plus haut dans le numéro (5), et supposons que \(h(q_{\varrho_1}y'^{\varrho_1})\) soit la plus grande des \(n'\mu'\) quantités
\[h(q_{n-1}y'^{n-1});\quad h(q_{n-2}y'^{n-2});\ldots h(q_{n-k'}y'^{n-k'}),\]
en sorte que
\[hq_{\varrho_1}+\varrho_1hy'>hq_{n-\beta-1}+(n-\beta-1)hy'. \tag{82}\]

En désignant, pour abréger, \(hq_m\) par \(fm\), et mettant \(\frac{m'}{\mu'}\) au lieu de \(hy'\), il est clair que cette formule donne
\[\begin{gathered}f\varrho_1-f(n-\beta-1)=(n-\beta-1-\varrho_1)\frac{m'}{\mu'}+\varepsilon'_\beta+A'_\beta\\(\text{depuis}\quad\beta=0,\quad\text{jusqu'à}\quad\beta=k'-1),\end{gathered} \tag{83}\]
où \(A_\beta'\) est un nombre positif moindre que l'unité, et \(\varepsilon'_\beta\) un nombre entier positif, zéro y compris.

Soient de même \NFolio{I}{174}\[\left\{\begin{aligned}f\varrho_2-f(n-\beta-1)&=(n-\beta-1-\varrho_2)\frac{m''}{\mu''}+\varepsilon_\beta''+A_\beta''\\&(\text{depuis}\quad\beta=k',\quad\text{jusqu'à}\quad\beta=k''-1),\\f\varrho_3-f(n-\beta-1)&=(n-\beta-1-\varrho_3)\frac{m'''}{\mu'''}+\varepsilon_\beta'''+A_\beta'''\\&(\text{depuis}\quad\beta=k'',\quad\text{jusqu'à}\quad\beta=k'''-1),\\ \text{etc.},&\\f\varrho_m-f(n-\beta-1)&=(n-\beta-1-\varrho_m)\frac{m^{(m)}}{\mu^{(m)}}+\varepsilon_\beta^{(m)}+A_\beta^{(m)}\\&(\text{depuis}\quad\beta=k^{(m-1)},\quad\text{jusqu'à}\quad\beta=k^{(m)}-1),\\ \text{etc.},&\\f\varrho_\varepsilon-f(n-\beta-1)&=(n-\beta-1-\varrho_\varepsilon)\frac{m^{(\varepsilon)}}{\mu^{(\varepsilon)}}+\varepsilon_\beta^{(\varepsilon)}+A_\beta^{(\varepsilon)}\\&(\text{depuis}\quad\beta=k^{(\varepsilon-1)},\quad\text{jusqu'à}\quad\beta=n-1).\end{aligned}\right. \tag{84}\]
\(A_\beta''\), \(A_\beta''',\ldots A_\beta^{(\varepsilon)}\) étant des nombres positifs et moindres que l'unité, et \(\varepsilon_\beta''\), \(\varepsilon_\beta'''\), etc. des nombres entiers positifs, en y comprenant zéro.

Considérons l'une quelconque de ces équations, par exemple la \((m-1)\)\textsuperscript{e}; en donnant à \(\beta\) les \(k^{(m)}-k^{(m-1)}\) valeurs,
\[\beta=k^{(m-1)},\quad k^{(m-1)}+1,\quad k^{(m-1)}+2,\ldots k^{(m)}-1,\]
on obtiendra un nombre \(k^{(m)}-k^{(m-1)}\) d'équations semblables; et en les ajoutant il viendra
\[(k^{(m)}-k^{(m-1)})\left(f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}\right)=\left\{\begin{aligned}&\frac{1}{2}(2n-k^{(m)}-k^{(m-1)}-1)(k^{(m)}-k^{(m-1)})\frac{m^{(m)}}{\mu^{(m)}}\\&+A_0^{(m)}+A_1^{(m)}+\cdots+A_{k^{(m)}-k^{(m-1)}-1}^{(m)}\\&+\varepsilon_0^{(m)}+\varepsilon_1^{(m)}+\cdots+\varepsilon_{k^{(m)}-k^{(m-1)}-1}^{(m)}\\&+f(n-1-k^{(m-1)})+f(n-2-k^{(m-1)})+\cdots\\&\qquad\qquad+f(n-k^{(m)}).\end{aligned}\right.\]
Or
\[k^{(m)}-k^{(m-1)}=n^{(m)}\mu^{(m)},\]
donc en substituant,
\[n^{(m)}\mu^{(m)}\left(f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}\right)=\left\{\begin{aligned}\frac{1}{2}(2n&-k^{(m)}-k^{(m-1)}-1)n^{(m)}m^{(m)}\\&+A_0^{(m)}+A_1^{(m)}+\cdots+A_{n^{(m)}\mu^{(m)}-1}^{(m)}\\&+\varepsilon_0^{(m)}+\varepsilon_1^{(m)}+\cdots+\varepsilon_{n^{(m)}\mu^{(m)}-1}^{(m)}\\&+f(n-1-k^{(m-1)})+\cdots+f(n-k^{(m)}).\end{aligned}\right.\] \NFolio{I}{175}Or, en remarquant que \(A_\beta^{(m)}\) est le nombre, moindre que l'unité, qui, ajouté à \((n-\beta-1-\varrho_m)\frac{m^{(m)}}{\mu^{(m)}}\), rend cette quantité égale à un nombre entier, on voit sans peine que la suite
\[A_0^{(m)}+A_1^{(m)}+\cdots+A_{n^{(m)}\mu^{(m)}-1}^{(m)},\]
qui est composée de \(n^{(m)}\mu^{(m)}\) termes, contiendra \(n^{(m)}\) fois la suite des nombres
\[\frac{0}{\mu^{(m)}},\quad\frac{1}{\mu^{(m)}},\quad\frac{2}{\mu^{(m)}},\cdots\frac{\mu^{(m)}-1}{\mu^{(m)}};\]
donc
\[\begin{aligned}A_0^{(m)}+A_1^{(m)}+\cdots+A_{n^{(m)}\mu^{(m)}-1}^{(m)}&=\frac{n^{(m)}(0+1+\cdots+\mu^{(m)}-1)}{\mu^{(m)}}\\&=\frac{n^{(m)}\mu^{(m)}(\mu^{(m)}-1)}{2\mu^{(m)}}=\frac{1}{2}n^{(m)}(\mu^{(m)}-1).\end{aligned} \tag{85}\]

En substituant cette valeur, et faisant pour abréger,
\[\varepsilon_0^{(m)}+\varepsilon_1^{(m)}+\cdots+\varepsilon_{n^{(m)}\mu^{(m)}-1}^{(m)}=C_m,\]
il viendra
\[n^{(m)}\mu^{(m)}\left(f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}\right)=\left\{\begin{aligned}&\frac{1}{2}(2n-k^{(m)}-k^{(m-1)}-1)n^{(m)}m^{(m)}\\&+\frac{1}{2}n^{(m)}(\mu^{(m)}-1)+C_m\\&+f(n-k^{(m-1)}-1)+\cdots+f(n-k^{(m)}).\end{aligned}\right. \tag{86}\]
Maintenant on a, en désignant \(h\theta y^{(m)}\) par \(\varphi m\),
\[\varphi(k^{(m-1)}+1)=\varphi(k^{(m-1)}+2)=\varphi(k^{(m-1)}+3)=\cdots=\varphi(k^{(m)}); \tag{87}\]
en remarquant que \(hy^{(m)}\) conserve la même valeur pour toutes les valeurs de \(m\), de \(k^{(m-1)}+1\) à \(k^{(m)}\). Les inégalités (81) donneront donc
\[\begin{aligned}\varphi(k^{(m-1)}+1)&+\varphi(k^{(m-1)}+2)+\varphi(k^{(m-1)}+3)+\cdots+\varphi(k^{(m)})\\&>\left(f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}\right)(k^{(m)}-k^{(m-1)})>n^{(m)}\mu^{(m)}\left(f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}\right),\end{aligned}\]
donc on aura, en vertu de l'équation précédente,
\[\begin{aligned}\varphi(k^{(m-1)}&+1)+(\Sic{M0084}\varphi(k^{(m-1)}+2)+\varphi(k^{(m-1)}+3)+\cdots+\varphi(k^{(m)})\\&>\left\{\begin{aligned}&\frac{1}{2}n^{(m)}m^{(m)}(2n-k^{(m)}-k^{(m-1)}-1)+\frac{1}{2}n^{(m)}(\mu^{(m)}-1)+C_m\\&+f(n-k^{(m-1)}-1)+f(n-k^{(m-1)}-2)+\cdots+f(n-k^{(m)}).\end{aligned}\right.\end{aligned}\]
En faisant dans cette formule successivement \(m=1,2,3,\ldots\) et puis ajoutant les équations qu'on obtiendra, il viendra \NFolio{I}{176}\[\begin{aligned}\varphi(1)&+\varphi(2)+\varphi(3)+\cdots+\varphi(n)\\&>\left\{\begin{aligned}&f(n-1)+f(n-2)+f(n-3)+\cdots+f(1)+f(0)\\&+\frac{1}{2}n'm'(2n-k'-1)+\frac{1}{2}n'(\mu'-1)+C_1\\&+\frac{1}{2}n''m''(2n-k''-k'-1)+\frac{1}{2}n''(\mu''-1)+C_2\\&+\frac{1}{2}n'''m'''(2n-k'''-k''-1)+\frac{1}{2}n'''(\mu'''-1)+C_3\\&+\Dots\\&+\frac{1}{2}n^{(\varepsilon)}m^{(\varepsilon)}(2n-k^{(\varepsilon)}-k^{(\varepsilon-1)}-1)+\frac{1}{2}n^{(\varepsilon)}(\mu^{(\varepsilon)}-1)+C_\varepsilon.\end{aligned}\right.\end{aligned}\]

En substituant les valeurs des quantités \(k'\), \(k''\), \(k''',\ldots\) savoir,
\[k'=n'\mu';\quad k''=n'\mu'+n''\mu'';\quad k'''=n'\mu'+n''\mu''+n'''\mu''',\quad\text{etc.},\]
et pour \(n\) sa valeur (55)
\[n=n'\mu'+n''\mu''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)},\]
on obtiendra
\[\begin{aligned}h\theta y'+h\theta y''&+h\theta y'''+\cdots+h\theta y^{(n)}-(hq_0+hq_1+hq_2+\cdots+hq_{n-1})\\&>\gamma'+C_1+C_2+\cdots+C_\varepsilon,\end{aligned}\]
où l'on a fait pour abréger
\[\gamma'=\left\{\begin{aligned}&n'm'\left(\frac{n'\mu'-1}{2}+n''\mu''+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right)+n'\frac{\mu'-1}{2}\\&+n''m''\left(\frac{n''\mu''-1}{2}+n'''\mu'''+n''''\mu''''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right)+n''\frac{\mu''-1}{2}\\&+\Dots\\&+n^{(\varepsilon-1)}m^{(\varepsilon-1)}\left(\frac{n^{(\varepsilon-1)}\mu^{(\varepsilon-1)}-1}{2}+n^{(\varepsilon)}\mu^{(\varepsilon)}\right)+n^{(\varepsilon-1)}\left(\frac{\mu^{(\varepsilon-1)}-1}{2}\right)\\&+n^{(\varepsilon)}m^{(\varepsilon)}\frac{n^{(\varepsilon)}\mu^{(\varepsilon)}-1}{2}+n^{(\varepsilon)}\frac{\mu^{(\varepsilon)}-1}{2}.\end{aligned}\right. \tag{88}\]
De cette formule combinée avec l'équation (80) on déduira
\[\mu-\alpha>\gamma'-n+1-A+C_1+C_2+\cdots+C_\varepsilon. \tag{89}\]

Or, je remarque que le nombre \(\gamma'-n+1\) est précisément égal à celui que nous avons désigné précédemment par \(\gamma\), équation (62), donc
\[\mu-\alpha>\gamma-A+C_1+C_2+\cdots+C_\varepsilon. \tag{90}\]

Cette formule nous montre que \(\mu-\alpha\) ne peut être moindre que \(\gamma-A\), or je dis qu'il peut être précisément égal à ce nombre.

En effet c'est ce qui arrive lorsqu'on a \NFolio{I}{177}\[\left\{\begin{gathered}\varphi k^{(m)}=f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}},\\ \text{et}\quad C_1+C_2+C_3+\cdots+C_\varepsilon=0;\end{gathered}\right. \tag{91}\]
or on peut démontrer de la manière suivante que ces équations pourront avoir lieu.

En se rappelant la valeur de \(C_m\), il est clair que l'équation (91) entraîne la suivante:
\[\varepsilon_\beta^{(m)}=0\quad(\text{depuis}\quad\beta=k^{(m-1)},\quad\text{jusqu'à}\quad\beta=k^{(m)}-1);\]
donc en vertu des équations (83) et (84)
\[\begin{gathered}f(n-\beta-1)=f\varrho_m-(n-\beta-1-\varrho_m)\frac{m^{(m)}}{\mu^{(m)}}-A_\beta^{(m)},\\(\text{depuis}\quad\beta=k^{(m-1)},\quad\text{jusqu'à}\quad\beta=k^{(m)}-1).\end{gathered} \tag{92}\]

Il s'agit maintenant de trouver la valeur de \(f\varrho_m\).

Or l'équation (91) donne
\[f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}>f\varrho_\alpha+\varrho_\alpha\frac{m^{(m)}}{\mu^{(m)}} \tag{93}\]
pour toutes les valeurs de \(m\) et de \(\alpha\).

De là on tire, en désignant pour abréger
\[\frac{m^{(\alpha)}}{\mu^{(\alpha)}}\quad\text{par}\quad\sigma_\alpha, \tag{94}\]
\[f\varrho_m-f\varrho_\alpha>(\varrho_\alpha-\varrho_m)\sigma_m. \tag{95}\]

En faisant \(m=\alpha-1\), et changeant ensuite \(\alpha\) en \(m\), de même que \(\alpha\) en \(m-1\), on obtiendra les deux formules
\[\left\{\begin{aligned}f\varrho_m-f\varrho_{m-1}&<(\varrho_{m-1}-\varrho_m)\sigma_{m-1},\\f\varrho_m-f\varrho_{m-1}&>(\varrho_{m-1}-\varrho_m)\sigma_m.\end{aligned}\right. \tag{96}\]
Par là on voit que la différence entre la plus grande et la plus petite valeur de \(f\varrho_m-f\varrho_{m-1}\) ne peut surpasser \((\varrho_{m-1}-\varrho_m)(\sigma_{m-1}-\sigma_m)\). Par conséquent on doit avoir
\[f\varrho_m-f\varrho_{m-1}=(\varrho_{m-1}-\varrho_m)\sigma_m+\theta_{m-1}(\varrho_{m-1}-\varrho_m)(\sigma_{m-1}-\sigma_m),\]
où \(\theta_{m-1}\) est une quantité positive qui ne peut surpasser l'unité.

Cette équation peut s'écrire comme il suit:
\[f\varrho_m-f\varrho_{m-1}=(\varrho_{m-1}-\varrho_m)[\theta_{m-1}\sigma_{m-1}+(1-\theta_{m-1})\sigma_m]. \tag{97}\]

\NFolio{I}{178}De là on tire sans peine
\[f\varrho_m=\left\{\begin{aligned}&f\varrho_1+(\varrho_1-\varrho_2)[\theta_1\sigma_1+(1-\theta_1)\sigma_2]\\&+(\varrho_2-\varrho_3)[\theta_2\sigma_2+(1-\theta_2)\sigma_3]+\cdots\\&\cdots+(\varrho_{m-1}-\varrho_m)[\theta_{m-1}\sigma_{m-1}+(1-\theta_{m-1})\sigma_m].\end{aligned}\right. \tag{98}\]

Si \(f\varrho_m\) a cette valeur, il n'est pas difficile de voir que la condition
\[f\varrho_m-f\varrho_\alpha>(\varrho_\alpha-\varrho_m)\sigma_m\]
est satisfaite pour toute valeur de \(\alpha\) et \(m\), quelle que soit la valeur de \(f\varrho_1\) et celles des quantités \(\theta_1\), \(\theta_2,\cdots\theta_{m-1}\), pourvu qu'elles ne surpassent pas l'unité.

Connaissant ainsi la valeur de \(f\varrho_m\), on aura celle de \(f(n-\beta-1)\) par l'équation (92).

Après avoir de cette manière déterminé les valeurs de toutes les quantités \(f(0)\), \(f(1)\), \(f(2),\ldots f(n-1)\), voyons à présent si elles satisfont en effet à l'équation (91)
\[\varphi k^{(m)}=f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}=f\varrho_m+\varrho_m\sigma_m.\]
Pour que cette équation ait lieu, il est nécessaire et il suffit que l'équation
\[f\varrho_m+\varrho_m\sigma_m>f\alpha+\alpha\sigma_m \tag{99}\]
soit satisfaite pour toutes les valeurs de \(\alpha\) et \(m\). Il faut donc que
\[P_m^{(\delta)}=f\varrho_m-f\alpha_\delta+(\varrho_m-\alpha_\delta)\sigma_m>0. \tag{100}\]
Soit \(\alpha_\delta=n-\beta-1\), où \(\beta\) a une valeur quelconque comprise entre \(k^{(\delta-1)}\) et \(k^{(\delta)}-1\) inclusivement, l'équation (92) donnera
\[f\alpha_\delta=f\varrho_\delta-(\alpha_\delta-\varrho_\delta)\sigma_\delta-A_\beta^{(\delta)};\]
et par conséquent
\[P_m^{(\delta)}=f\varrho_m-f\varrho_\delta+(\varrho_m-\alpha_\delta)\sigma_m+(\alpha_\delta-\varrho_\delta)\sigma_\delta+A_\beta^{(\delta)}. \tag{101}\]
En mettant \(m+1\) au lieu de \(m\), il viendra
\[P_{m+1}^{(\delta)}-P_m^{(\delta)}=f\varrho_{m+1}-f\varrho_m+\varrho_{m+1}\sigma_{m+1}-\varrho_m\sigma_m+\alpha_\delta(\sigma_m-\sigma_{m+1}).\]

On a par l'équation (97)
\[f\varrho_{m+1}-f\varrho_m=(\varrho_m-\varrho_{m+1})[\theta_m\sigma_m+(1-\theta_m)\sigma_{m+1}];\]
donc, en substituant et réduisant,
\[P_{m+1}^{(\delta)}-P_m^{(\delta)}=\left(\alpha_\delta-[\varrho_m(1-\theta_m)+\varrho_{m+1}\theta_m]\right)(\sigma_m-\sigma_{m+1}); \tag{102}\] \NFolio{I}{179}or, en remarquant que \(\alpha_\delta\) est compris entre \(n-1-k^{(\delta-1)}\) et \(n-k^{(\delta)}\), que \(\varrho_m(1-\theta_m)+\varrho_{m+1}\theta_m\) l'est entre \(\varrho_m\) et \(\varrho_{m+1}\), c'est-à-dire entre \(n-k^{(m-1)}-1\) et \(n-k^{(m+1)}\), il est clair que le second membre de cette équation sera toujours positif si \(m\geqq\delta+1\), et toujours négatif si \(m\leqq\delta-2\).

De là il suit: 1\textsuperscript{o} que \(P_{m+1+\delta}>0\) si \(P_{\delta+1}>0\); 2\textsuperscript{o} que \(P_{\delta-1-m}>0\) si \(P_{\delta-1}>0\). Donc pour que \(P_m^{(\delta)}\) soit positif pour toutes les valeurs de \(m\), il suffit qu'il le soit pour \(m=\delta+1\), \(\delta\), \(\delta-1\).

Or, en faisant dans l'équation (102) \(m=\delta\), \(m=\delta-1\), il viendra
\[\begin{aligned} P_{\delta+1}^{(\delta)}-P_\delta^{(\delta)}&=\left(\alpha_\delta-[\varrho_\delta(1-\theta_\delta)+\varrho_{\delta+1}\theta_\delta]\right)(\sigma_\delta-\sigma_{\delta+1}),\\ P_\delta^{(\delta)}-P_{\delta-1}^{(\delta)}&=\left(\alpha_\delta-[\varrho_{\delta-1}(1-\theta_{\delta-1})+\varrho_\delta\theta_{\delta-1}]\right)(\sigma_{\delta-1}-\sigma_\delta). \end{aligned}\]
Mais l'équation (101) donne pour \(m=\delta\),
\[P_\delta^{(\delta)}=A_\beta^{(\delta)},\]
donc \(P_\delta^{(\delta)}\) est toujours positif, et en substituant cette valeur, les deux équations précédentes donneront, en mettant \(\delta+1\) au lieu de \(\delta\) dans la dernière,
\[\begin{aligned} P_{\delta+1}^{(\delta)}&=[\alpha_\delta-\varrho_\delta+\theta_\delta(\varrho_\delta-\varrho_{\delta+1})](\sigma_\delta-\sigma_{\delta+1})+A_\beta^{(\delta)},\\ P_\delta^{(\delta+1)}&=[\varrho_\delta-\alpha_{\delta+1}-\theta_\delta(\varrho_\delta-\varrho_{\delta+1})](\sigma_\delta-\sigma_{\delta+1})+A_\beta^{(\delta+1)}. \end{aligned}\]
De ces équations on tire (en remarquant qu'on doit avoir pour \(P_{\delta+1}^{(\delta)}\) et \(P_\delta^{(\delta+1)}\) des valeurs positives),
\[\left\{\begin{aligned} \theta_\delta&>\frac{\varrho_\delta-\alpha_\delta}{\varrho_\delta-\varrho_{\delta+1}}-\frac{A_\beta^{(\delta)}}{(\varrho_\delta-\varrho_{\delta+1})(\sigma_\delta-\sigma_{\delta+1})}=B_\delta,\\ \theta_\delta&<\frac{\varrho_\delta-\alpha_{\delta+1}}{\varrho_\delta-\varrho_{\delta+1}}+\frac{A_\beta^{(\delta+1)}}{(\varrho_\delta-\varrho_{\delta+1})(\sigma_\delta-\sigma_{\delta+1})}=C_\delta, \end{aligned}\right.\tag{103}\]
Maintenant \(\theta_\delta\) est compris entre \(0\) et \(1\); par conséquent il faut que \(B_\delta\) ne surpasse pas l'unité, et que \(C_\delta\) soit positif. Or c'est ce qui a toujours lieu. En effet on trouve
\[1-B_\delta=\frac{\alpha_\delta-\varrho_{\delta+1}}{\varrho_\delta-\varrho_{\delta+1}}+\frac{A_\beta^{(\delta)}}{(\varrho_\delta-\varrho_{\delta+1})(\sigma_\delta-\sigma_{\delta+1})};\]
donc \(1-B_\delta\) est toujours positif en remarquant que \(\alpha_\delta>\varrho_{\delta+1}\); par conséquent \(B_\delta\) ne peut surpasser l'unité. De même \(\varrho_\delta>\alpha_{\delta+1}\); donc \(C_\delta\) est toujours positif.

La condition
\[P_m^{(\delta)}>0\] \NFolio{I}{180}est donc satisfaite pour toute valeur de \(\delta\) et \(m\); d'où résulte l'équation
\[\varphi k^{(\delta)}=f\varrho_\delta+\varrho_\delta\frac{m^{(\delta)}}{\mu^{(\delta)}}.\]
On aura donc, comme on vient de le dire,
\[\mu-\alpha=\gamma-A,\tag{104}\]
qui est la moindre valeur que peut avoir \(\mu-\alpha\).

Si l'on suppose que tous les coefficients dans les fonctions \(q_0\), \(q_1\), \(\ldots q_{n-1}\), soient des quantités indéterminées, alors \(F_0x=1\), et par suite \(A=0\); donc dans ce cas
\[\mu-\alpha=\gamma.\tag{105}\]
C'est ce qui a lieu généralement, car c'est seulement pour des fonctions d'une forme particulière que le nombre \(A\) a une valeur plus grande que zéro.

Dans ce qui précède nous avons supposé que tous les coefficients dans \(q_0\), \(q_1\), \(\ldots q_{n-1}\), étaient indéterminés, excepté ceux qui sont déterminés par la condition que \(r\) ait pour diviseur la fonction \(F_0x\). Dans ce cas on a toujours, comme nous l'avons supposé plus haut (87),
\[\varphi(k^{(m-1)}+1)=\varphi(k^{(m-1)}+2)=\cdots=\varphi(k^{(m)})=f\varrho_m+\varrho_m\sigma_m,\]
et par suite
\[hr=\left\{\begin{aligned} &n'\mu'(f\varrho_1+\varrho_1\sigma_1)+n''\mu''(f\varrho_2+\varrho_2\sigma_2)+\cdots\\ &\qquad\qquad+n^{(\varepsilon)}\mu^{(\varepsilon)}(f\varrho_\varepsilon+\varrho_\varepsilon\sigma_\varepsilon). \end{aligned}\right.\tag{106}\]
C'est la valeur de \(hr\) en général. Supposons maintenant que les quantités \(a\), \(a'\), \(a''\), \(\ldots\) ne soient pas toutes indéterminées, mais qu'un certain nombre d'elles soient déterminées par la condition que la valeur de \(hr\) soit de \(A'\) unités moindre que la valeur précédente. En général, un nombre \(A'\) des quantités \(a\), \(a'\), \(a''\), \(\ldots\) sera déterminé par cette condition, et alors \(\mu-\alpha\) ne change pas de valeur; mais il est possible que, pour les fonctions d'une forme particulière, la condition dont il s'agit n'entraîne qu'un nombre moindre d'équations différentes entre \(a\), \(a'\), \(a''\), \(\ldots\) Soit donc ce nombre \(A'-B\), la valeur de \(\mu-\alpha\) deviendra
\[(\mu-A')-[\alpha-(A'-B)]-A,\]
c'est-à-dire
\[\mu-\alpha=\gamma-A-B.\tag{107}\]

\NFolio{I}{181}\Head{8.}
Pour donner un exemple de l'application de la théorie précédente, supposons que \(n=13\), en sorte que \(y\) soit déterminé par l'équation
\[0=\left\{\begin{aligned} &p_0+p_1y+p_2y^2+p_3y^3+p_4y^4+p_5y^5+p_6y^6+p_7y^7\\ &\quad+p_8y^8+p_9y^9+p_{10}y^{10}+p_{11}y^{11}+p_{12}y^{12}+y^{13}, \end{aligned}\right.\]
et
\[\theta y=q_0+q_1y+q_2y^2+\cdots+q_{12}y^{12}.\]

Supposons que les degrés des fonctions entières
\[p_0, p_1, p_2, p_3, p_4, p_5, p_6, p_7, p_8, p_9, p_{10}, p_{11}, p_{12},\]
soient respectivement
\[2, 3, 2, 3, 4, 5, 3, 4, 2, 3, 4, 1, 1,\]
D'abord, il faut chercher les valeurs de \(hy'\), \(hy''\), \(\ldots hy^{(13)}\). Or, pour cela, il suffit de faire dans l'équation proposée,
\[y=Ax^m,\]
et de déterminer ensuite \(A\) et \(m\) de manière que l'équation soit satisfaite pour \(x=\infty\).

On obtiendra l'équation
\[0=\left\{\begin{aligned} &A^{13}x^{13m}+B_{12}A^{12}x^{12m+1}+B_{11}A^{11}x^{11m+1}+B_{10}A^{10}x^{10m+4}\\ &\qquad\qquad+\cdots+B_2A^2x^{2m+2}+B_1Ax^{m+3}+B_0x^2. \end{aligned}\right.\]

Pour y satisfaire il faut qu'un certain nombre des exposants soient égaux et en même temps plus grands que les autres, et que la somme des termes correspondants soit égale à zéro.

Or on trouve qu'en faisant

1\textsuperscript{o} \(13m=10m+4\), d'où \(m=\frac{4}{3}\), les deux exposants \(13m\), \(10m+4\), seront les plus grands;

2\textsuperscript{o} \(10m+4=5m+5\), d'où \(m=\frac{1}{5}\), \(10m+4\), \(5m+5\);

3\textsuperscript{o} \(5m+5=m+3\), d'où \(m=-\frac{1}{2}\), \(5m+5\), \(m+3\),

4\textsuperscript{o} \(m+3=2\), d'où \(m=-1\), \(m+3\), \(2\). On a donc
\[y=Ax^{\frac{4}{3}},\quad A^{13}+B_{10}A^{10}=0,\] \NFolio{I}{182}donc
\[A=-\sqrt[3]{B_{10}}\quad\text{et}\quad hy'=hy''=hy'''=\frac{m'}{\mu'}=\frac{4}{3},\quad n'=1;\]
\[y=Ax^{\frac{1}{5}},\quad B_{10}A^{10}+B_5A^5=0,\]
donc
\[A=-\sqrt[5]{\frac{B_5}{B_{10}}}\quad\text{et}\quad hy^{(4)}=hy^{(5)}=hy^{(6)}=hy^{(7)}=hy^{(8)}=\frac{m''}{\mu''}=\frac{1}{5},\quad n''=1;\]
\[y=Ax^{-\frac{1}{2}},\quad B_5A^5+B_1A=0,\]
donc
\[A=\sqrt[4]{-\frac{B_1}{B_5}}\quad\text{et}\quad hy^{(9)}=hy^{(10)}=hy^{(11)}=hy^{(12)}=\frac{m'''}{\mu'''}=\frac{-1}{2},\quad n'''=2;\]
\[y=Ax^{-1},\quad B_1A+B_0=0,\]
donc
\[A=-\frac{B_0}{B_1}\quad\text{et}\quad hy^{(13)}=\frac{m''''}{\mu''''}=-1,\quad n''''=1.\]

Ayant ainsi trouvé les valeurs des nombres \(m'\), \(\mu'\), \(n'\), \(m''\), \(\mu''\), \(n''\), \(m'''\), \(\mu'''\), \(n'''\), \(m''''\), \(\mu''''\), \(n''''\), on aura
\[\begin{gathered} k'=n'\mu'=3,\quad k''=n'\mu'+n''\mu''=8,\quad k'''=n'\mu'+n''\mu''+n'''\mu'''=12,\\ k''''=n'\mu'+n''\mu''+n'''\mu'''+n''''\mu''''=13=n. \end{gathered}\]
Maintenant le nombre \(\varrho_1\) doit être compris entre \(n-1\) et \(n-k'\), \(\varrho_2\) entre \(n-k'-1\) et \(n-k''\), etc.; donc on trouvera pour ces quantités, les valeurs suivantes:
\[\varrho_1=12, 11, 10,\quad \varrho_2=9, 8, 7, 6, 5,\quad \varrho_3=4, 3, 2, 1,\quad \varrho_4=0.\]
Connaissant \(\varrho_1\), \(\varrho_2\), \(\varrho_3\), \(\varrho_4\), on aura \(A_\beta'\), \(A_\beta''\), \(A_\beta'''\), \(A_\beta''''\) par l'équation (92); ensuite \(\theta_1\), \(\theta_2\), \(\theta_3\), \(\theta_4\)\Sic{L03} par les équations (103); \(f\varrho_2\), \(f\varrho_3\), \(f\varrho_4\) par l'équation (98); et enfin \(f(0)\), \(f(1)\), \(f(2)\), \(\ldots f(12)\) par l'équation (92).

La valeur de \(\gamma\), qui est toujours la même, deviendra par l'équation (88) et la relation \(\gamma=\gamma'-n+1\),
\[\gamma=\left\{\begin{aligned} &1.4.\left(\frac{3-1}{2}+5+4+1\right)+1.\frac{3-1}{2}\\ &+1.1.\left(\frac{5-1}{2}+4+1\right)+1.\frac{5-1}{2}\\ &+2.(-1).\left(\frac{4-1}{2}+1\right)+2.\frac{2-1}{2}\\ &+1.(-1).\left(\frac{1-1}{2}\right)+1.\frac{1-1}{2}-13+1, \end{aligned}\right.\] \NFolio{I}{183}c'est-à-dire, en réduisant,
\[\gamma=38.\]
Pour pouvoir déterminer numériquement les valeurs de \(\alpha\) et de \(\mu\), supposons, par exemple,
\[\varrho_1=11,\quad \varrho_2=6,\quad \varrho_3=4,\quad \varrho_4=0.\]
Alors l'équation (92) donnera les suivantes:
\[\begin{aligned} f(12)&=f(11)-\frac{4}{3}-A_0',&\quad\text{donc}\quad A_0'&=\frac{2}{3},&\quad f(12)&=f(11)-2\\ f(10)&=f(11)+\frac{4}{3}-A_2',&\quad\text{donc}\quad A_2'&=\frac{1}{3},&\quad f(10)&=f(11)+1\\ f(9)&=f(6)-\frac{3}{5}-A_3'',&\quad\text{donc}\quad A_3''&=\frac{2}{5},&\quad f(9)&=f(6)-1\\ f(8)&=f(6)-\frac{2}{5}-A_4'',&\quad\text{donc}\quad A_4''&=\frac{3}{5},&\quad f(8)&=f(6)-1\\ f(7)&=f(6)-\frac{1}{5}-A_5'',&\quad\text{donc}\quad A_5''&=\frac{4}{5},&\quad f(7)&=f(6)-1\\ f(5)&=f(6)+\frac{1}{5}-A_7'',&\quad\text{donc}\quad A_7''&=\frac{1}{5},&\quad f(5)&=f(6)\\ f(3)&=f(4)-\frac{1}{2}-A_9''',&\quad\text{donc}\quad A_9'''&=\frac{1}{2},&\quad f(3)&=f(4)-1\\ f(2)&=f(4)-1-A_{10}''',&\quad\text{donc}\quad A_{10}'''&=0,&\quad f(2)&=f(4)-1\\ f(1)&=f(4)-\frac{3}{2}-A_{11}''',&\quad\text{donc}\quad A_{11}'''&=\frac{1}{2},&\quad f(1)&=f(4)-2. \end{aligned}\]

Pour trouver maintenant \(f(0)\), \(f(4)\), \(f(6)\), \(f(11)\), il faut chercher les limites de \(\theta_1\), \(\theta_2\), \(\theta_3\), \(\theta_4\)\Sic{L04}.

Or les équations (103), qui déterminent ces limites, donnent
\[\begin{aligned} \theta_1&>\frac{11-\alpha_1}{5}-\frac{3A_\beta'}{17},\quad\text{d'où}\quad \theta_1>-\frac{1}{5}-\frac{2}{17},\quad 0,\quad \frac{1}{5}-\frac{1}{17};\\ \theta_1&<\frac{11-\alpha_2}{5}+\frac{3A_\beta''}{17},\quad\text{d'où}\quad \theta_1<\frac{2}{5}+\frac{6}{5.17},\quad \frac{3}{5}+\frac{9}{5.17},\\ &\qquad\qquad\frac{4}{5}+\frac{12}{5.17},\quad 1,\quad \frac{6}{5}+\frac{3}{5.17}. \end{aligned}\]
Il suit de là que
\[\theta_1>\frac{12}{85},\quad \theta_1<\frac{8}{17}.\]
On trouve de la même manière
\[\theta_2>\frac{5}{14},\quad \theta_2<1,\quad \theta_3>\frac{1}{2},\quad \theta_3<1.\]
Maintenant l'équation (97) donne
\[\begin{aligned} f\varrho_m-f\varrho_{m-1}&>(\varrho_{m-1}-\varrho_m)[\theta''_{m-1}\sigma_{m-1}+(1-\theta''_{m-1})\sigma_m],\\ f\varrho_m-f\varrho_{m-1}&<(\varrho_{m-1}-\varrho_m)[\theta'_{m-1}\sigma_{m-1}+(1-\theta'_{m-1})\sigma_m], \end{aligned}\] \NFolio{I}{184}où \(\theta''_{m-1}\) est la plus petite et \(\theta'_{m-1}\) la plus grande valeur de \(\theta_{m-1}\); donc on trouvera, en faisant,
\[m=2, 3, 4,\]
\[\begin{aligned} f(6)-f(11)&>5.\left[\frac{12}{85}.\frac{4}{3}+\left(1-\frac{12}{85}\right).\frac{1}{5}\right]\quad\left(=1+\frac{68}{85}\right)\\ f(6)-f(11)&<5.\left[\frac{8}{17}.\frac{4}{3}+\left(1-\frac{8}{17}\right).\frac{1}{5}\right]\quad\left(=3+\frac{2}{3}\right)\\ f(4)-f(6)&>2.\left[\frac{5}{14}.\frac{1}{5}-\left(1-\frac{5}{14}\right).\frac{1}{2}\right]\quad\left(=-\frac{1}{2}\right)\\ f(4)-f(6)&<2.\left[1.\frac{1}{5}-(1-1).\frac{1}{2}\right]\quad\left(=\frac{2}{5}\right)\\ f(0)-f(4)&>4.\left[\frac{1}{2}.\left(-\frac{1}{2}\right)+\left(1-\frac{1}{2}\right).(-1)\right]\quad(=-3)\\ f(0)-f(4)&<4.\left[1.\left(-\frac{1}{2}\right)+(1-1).(-1)\right]\quad(=-2); \end{aligned}\]
donc on aura pour \(f(6)-f(11)\), \(f(4)-f(6)\), \(f(0)-f(4)\), les valeurs suivantes:
\[f(6)-f(11)=2, 3,\quad f(4)-f(6)=0,\quad f(0)-f(4)=-3, -2;\]
d'où
\[\begin{aligned} f(6)&=f(11)+2, f(11)+3,\quad f(4)=f(11)+2, f(11)+3;\\ f(0)&=f(11)-1, f(11), f(11)+1;\\ f(12)&=f(11)-2;\quad f(10)=f(11)+1;\quad f(9)=f(11)+1, f(11)+2;\\ f(8)&=f(11)+1, f(11)+2;\quad f(7)=f(11)+1, f(11)+2;\\ f(5)&=f(11)+2, f(11)+3;\quad f(3)=f(11)+1, f(11)+2;\\ f(2)&=f(11)+1, f(11)+2;\quad f(1)=f(11), f(11)+1. \end{aligned}\]
En exprimant donc toutes ces quantités par \(f(12)\), on voit que les fonctions \(q_{12}\), \(q_{11}\), \(q_{10}\), \(\ldots q_0\), sont respectivement des degrés suivants
\[\begin{gathered} \overset{(12)}{\theta},\quad \overset{(11)}{\theta+2},\quad \overset{(10)}{\theta+3},\quad \overset{(9)}{[\theta+3, \theta+4]},\quad \overset{(8)}{[\theta+3, \theta+4]},\quad \overset{(7)}{[\theta+3, \theta+4]},\\ \overset{(6)}{[\theta+4, \theta+5]},\quad \overset{(5)}{[\theta+4, \theta+5]},\quad \overset{(4)}{[\theta+4, \theta+5]},\quad \overset{(3)}{[\theta+3, \theta+4]},\\ \overset{(2)}{[\theta+3, \theta+4]},\quad \overset{(1)}{[\theta+2, \theta+3]},\quad \overset{(0)}{\left[\begin{array}{l}\theta+1, \theta+2\\ \theta+2, \theta+3\end{array}\right]}, \end{gathered}\]
où \(\theta\) est le degré de la fonction \(q_{12}\).

De là suit que
\[\begin{aligned} \alpha=f(0)+f(1)+\cdots+f(12)+12=13\theta+47, 13\theta+48,&\\ 13\theta+57, 13\theta+58,& \end{aligned}\] \NFolio{I}{185}et
\[\begin{aligned} \mu&=n'\mu'\left(f\varrho_1+\varrho_1\frac{m'}{\mu'}\right)+n''\mu''\left(f\varrho_2+\varrho_2\frac{m''}{\mu''}\right)\\ &\qquad+n'''\mu'''\left(f\varrho_3+\varrho_3\frac{m'''}{\mu'''}\right)+n''''\mu''''\left(f\varrho_4+\varrho_4\frac{m''''}{\mu''''}\right)\\ &=3\left(f(11)+11.\frac{4}{5\Sic{M0103}}\right)+5.\left(f(6)+6.\frac{1}{5}\right)+4\left(f(4)-4.\frac{1}{2}\right)+1.(f(0)-0); \end{aligned}\]
c'est-à-dire,
\[\mu=13\theta+85,\quad 13\theta+86,\quad 13\theta+95,\quad 13\theta+96.\]

La valeur de \(\mu-\alpha\) deviendra donc
\[\mu-\alpha=38,\]
comme nous avons trouvé plus haut pour la valeur de \(\gamma\).

\Head{9.}
Par les équations (92) et (98) établies précédemment, on aura les valeurs de toutes les quantités \(f(0)\), \(f(1)\), \(f(2)\ldots f(n-1)\), exprimées de la manière suivante:
\[fm=f\varrho_1+M_m,\tag{108}\]
où \(M_m\) est indépendant de \(f\varrho_1\). Cette dernière quantité est entièrement arbitraire. Le nombre des coefficients dans \(q_0\), \(q_1\), \(q_2\ldots q_{n-1}\), sera donc égal à
\[nf\varrho_1+M_0+M_1+M_2+\cdots+M_{n-1};\tag{109}\]
mais \(\alpha\), ou le nombre des quantités indéterminées \(a\), \(a'\), \(a''\ldots\), est égal au nombre des coefficients déjà mentionnés diminué d'un certain nombre. On aura donc
\[\alpha=nf\varrho_1+M,\tag{110}\]
où \(M\) est indépendant de \(f\varrho_1\).

De là il suit qu'on peut prendre \(\alpha\) aussi grand qu'on voudra, le nombre \(\mu-\alpha\) restant toujours le même.

L'équation (74) nous met donc en état d'exprimer une somme d'un nombre quelconque de fonctions données, de la forme \(\psi x\), par une somme d'un nombre déterminé de fonctions. Le dernier nombre peut toujours être supposé égal à \(\gamma\), qui, en général, sera sa plus petite valeur.

De la formule (74) on peut en déduire une autre qui est plus générale encore, et dont elle est un cas particulier.

\NFolio{I}{186}En effet, soient
\[\begin{aligned} &\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha=v-(\psi_{\alpha+1}x_{\alpha+1}+\psi_{\alpha+2}x_{\alpha+2}+\cdots+\psi_\mu x_\mu),\\ &\psi_1'x_1'+\psi_2'x_2'+\cdots+\psi'_{\alpha'}x'_{\alpha'}=\\ &\qquad\qquad v'-(\psi'_{\alpha'+1}x'_{\alpha'+1}+\psi'_{\alpha'+2}x'_{\alpha'+2}+\cdots+\psi'_{\mu'}x'_{\mu'}), \end{aligned}\tag{111}\]
où \(\psi_1'\), \(\psi_2'\), \(\ldots\) sont des fonctions semblables à \(\psi_1\), \(\psi_2\), \(\ldots\)

Supposons, ce qui est permis, que
\[x'_{\alpha'}=x_\mu,\quad x'_{\alpha'-1}=x_{\mu-1},\quad x'_{\alpha'-2}=x_{\mu-2},\quad \ldots x'_{\alpha'-\mu+\alpha+1}=x_{\alpha+1},\]
et
\[\psi'_{\alpha'}x'_{\alpha'}=\psi_\mu x_\mu,\quad \psi'_{\alpha'-1}x'_{\alpha'-1}=\psi_{\mu-1}x_{\mu-1},\quad \ldots \psi'_{\alpha'-\mu+\alpha+1}x'_{\alpha'-\mu+\alpha+1}=\psi_{\alpha+1}x_{\alpha+1};\]
les équations précédentes donneront
\[\begin{aligned} &\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha-\psi_1'x_1'-\psi_2'x_2'-\cdots-\psi'_{\alpha'-\mu+\alpha}x'_{\alpha'-\mu+\alpha}\\ &\qquad\qquad=v-v'+\psi'_{\alpha'+1}x'_{\alpha'+1}+\cdots+\psi'_{\mu'}x'_{\mu'}; \end{aligned}\]
donc en mettant \(V\) au lieu de \(v-v'\), \(\alpha'\) au lieu de \(\alpha'-\mu+\alpha\),
\[\begin{gathered} \psi_1'',\quad \psi_2'',\quad \ldots \psi_k''\quad\text{au lieu de}\quad \psi'_{\alpha'+1},\quad \psi'_{\alpha'+2},\quad \ldots \psi'_{\mu'},\\ x_1'',\quad x_2'',\quad \ldots x_k''\quad\text{au lieu de}\quad x'_{\alpha'+1},\quad x'_{\alpha'+2},\quad \ldots x'_{\mu'}, \end{gathered}\]
et enfin \(k\) au lieu de \(\mu'-\alpha'\), il viendra
\[\begin{aligned} &\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha-\psi_1'x_1'-\psi_2'x_2'-\cdots-\psi'_{\alpha'}x'_{\alpha'}\\ &\qquad\qquad=V+\psi_1''x_1''+\psi_2''x_2''+\psi_3''x_3''+\cdots+\psi_k''x_k''. \end{aligned}\tag{112}\]

Le nombre \(k\), qui est égal à \(\mu'-\alpha'\), est indépendant de \(\alpha\) et \(\alpha'\), qui sont des nombres quelconques.

Si l'on suppose
\[x_1''=c_1,\quad x_2''=c_2,\quad \ldots x_k''=c_k,\tag{113}\]
\(c_1\), \(c_2\), \(\ldots c_k\) étant des constantes, alors la formule (112) deviendra
\[\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha-\psi_1'x_1'-\psi_2'x_2'-\cdots-\psi'_{\alpha'}x'_{\alpha'}=C+V,\tag{114}\]
où un nombre \(k\) des quantités \(x_1\), \(x_2\), \(\ldots x_\alpha\), \(x_1'\), \(x_2'\), \(\ldots x'_{\alpha'}\) sont fonctions des autres, en vertu des équations (113). Il est clair qu'on peut prendre \(c_1\), \(c_2\), \(\ldots c_k\) de manière que \(C\) deviendra égal à zéro.

Supposons maintenant qu'on ait dans la formule précédente \NFolio{I}{187}\[\left\{\begin{aligned} &x_1=x_2=x_3=\cdots=x_{\varepsilon_1}=z_1\\ &x_{\varepsilon_1+1}=x_{\varepsilon_1+2}=x_{\varepsilon_1+3}=\cdots=x_{\varepsilon_1+\varepsilon_2}=z_2,\\ &x_{\varepsilon_1+\varepsilon_2+1}=x_{\varepsilon_1+\varepsilon_2+2}=\cdots=x_{\varepsilon_1+\varepsilon_2+\varepsilon_3}=z_3,\\ &\Dots\\ &x_{\alpha-\varepsilon_m+1}=x_{\alpha-\varepsilon_m+2}=\cdots=x_\alpha=z_m,\\ &\psi_1=\psi_2=\cdots=\psi_{\varepsilon_1}=\pi_1,\\ &\psi_{\varepsilon_1+1}=\psi_{\varepsilon_1+2}=\cdots=\psi_{\varepsilon_1+\varepsilon_2}=\pi_2,\\ &\psi_{\varepsilon_1+\varepsilon_2+1}=\psi_{\varepsilon_1+\varepsilon_2+2}=\cdots=\psi_{\varepsilon_1+\varepsilon_2+\varepsilon_3}=\pi_3,\\ &\Dots\\ &\psi_{\alpha-\varepsilon_m+1}=\psi_{\alpha-\varepsilon_m+2}=\cdots=\psi_\alpha=\pi_m; \end{aligned}\right.\tag{115}\]
en sorte que
\[\alpha=\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_m.\]

Supposons les mêmes choses relativement aux quantités \(x'_1\), \(x'_2\), \(\ldots \psi'_1\), \(\psi'_2\), \(\ldots \alpha'\), en accentuant les lettres \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots \varepsilon_m\), \(z_1\), \(z_2\), \(\ldots z_m\), \(\pi_1\), \(\pi_2\), \(\ldots \pi_m\) et \(m\). Alors la formule (114) deviendra:
\[V=\left\{\begin{aligned} &\varepsilon_1\pi_1z_1+\varepsilon_2\pi_2z_2+\varepsilon_3\pi_3z_3+\cdots+\varepsilon_m\pi_mz_m-\varepsilon_1'\pi_1'z_1'\\ &\qquad\qquad-\varepsilon_2'\pi_2'z_2'-\cdots-\varepsilon'_{m'}\pi'_{m'}z'_{m'}, \end{aligned}\right.\tag{116}\]
où un nombre \(k\) des fonctions \(\pi_1z_1\), \(\pi_2z_2\), \(\ldots \pi_1'z_1'\), \(\ldots\) dépendent des formes et des valeurs des autres.

En divisant les deux membres de cette équation par un nombre quelconque \(A\) et désignant les nombres rationnels
\[\frac{\varepsilon_1}{A},\quad \frac{\varepsilon_2}{A},\quad \ldots\frac{\varepsilon_m}{A},\quad -\frac{\varepsilon_1'}{A},\quad -\frac{\varepsilon_2'}{A},\quad \ldots-\frac{\varepsilon'_{m'}}{A},\]
par \(h_1\), \(h_2\), \(h_3\), \(\ldots h_\alpha\), et mettant \(\psi\) au lieu de \(\pi\), \(x\) au lieu de \(z\), et \(v\) au lieu de \(\frac{V}{A}\), il viendra:
\[h_1\psi_1x_1+h_2\psi_2x_2+\cdots+h_\alpha\psi_\alpha x_\alpha=v,\tag{117}\]
où il est clair que \(h_1\), \(h_2\), \(\ldots h_\alpha\) peuvent être des nombres rationnels quelconques, positifs ou négatifs.

En remarquant que \(k\) des quantités \(x_1\), \(x_2\), \(\ldots x_\alpha\) sont déterminées en fonctions des autres, on peut écrire cette formule comme il suit:
\[\begin{aligned} &h_1\psi_1x_1+h_2\psi_2x_2+\cdots+h_m\psi_mx_m\\ &\qquad\qquad=v+k_1\psi_1'x_1'+k_2\psi_2'x_2'+\cdots+k_k\psi_k'x_k', \end{aligned}\tag{118}\]
\[h_1,\quad h_2,\quad \ldots h_m,\quad k_1,\quad k_2,\quad \ldots k_k\] \NFolio{I}{188}étant des nombres \emph{rationnels} quelconques;
\[x_1,\quad x_2,\quad \ldots x_m\]
étant des quantités indéterminées en nombre arbitraire;
\[x_1',\quad x_2',\quad \ldots x_k'\]
étant des fonctions de ces quantités, qui peuvent se trouver algébriquement, et \(k\) étant un nombre indépendant de \(m\).

Si l'on prend, par exemple,
\[k_1=k_2=\cdots=k_k=1,\]
on aura la formule
\[\begin{aligned} &h_1\psi_1x_1+h_2\psi_2x_2+\cdots+h_m\psi_mx_m\\ &\qquad\qquad=v+\psi_1'x_1'+\psi_2'x_2'+\cdots+\psi_k'x_k'. \end{aligned}\tag{119}\]

\Head{10.}
Après avoir ainsi, dans ce qui précède, considéré les fonctions en général, je vais maintenant appliquer la théorie à une classe de fonctions qui méritent une attention particulière. Ce sont les fonctions de la forme
\[\int f(x,y)dx,\tag{120}\]
où \(y\) est donné par l'équation
\[\chi y=y^n+p_0=0,\tag{121}\]
\(p_0\) étant une fonction entière de \(x\).

Quelle que soit la fonction entière \(p_0\), on peut toujours supposer
\[-p_0=r_1^{\mu_1}r_2^{\mu_2}r_3^{\mu_3}\ldots r_\varepsilon^{\mu_\varepsilon},\tag{122}\]
où \(\mu_1\), \(\mu_2\), \(\ldots \mu_\varepsilon\) sont des nombres entiers et positifs, et \(r_1\), \(r_2\), \(\ldots r_\varepsilon\) des fonctions entières qui n'ont point de facteurs égaux.

En substituant cette expression de \(-p_0\) dans l'équation (121), on en tirera la valeur de \(y\), savoir:
\[y=r_1^{\frac{\mu_1}{n}}r_2^{\frac{\mu_2}{n}}r_3^{\frac{\mu_3}{n}}\ldots r_\varepsilon^{\frac{\mu_\varepsilon}{n}}.\tag{123}\]

Si l'on désigne cette valeur de \(y\) par \(R\), et par \(1\), \(\omega\), \(\omega^2\), \(\ldots \omega^{n-1}\) les \(n\) racines de l'équation \(\omega^n-1=0\), les \(n\) valeurs de \(y\) seront
\[R,\quad \omega R,\quad \omega^2R,\quad \omega^3R,\quad \ldots \omega^{n-1}R;\tag{124}\] \NFolio{I}{189}on aura, par conséquent,
\[\begin{aligned} r=\theta y'.\theta y''\ldots \theta y^{(n)}=(q_0+q_1R+q_2R^2+\cdots+q_{n-1}R^{n-1})&\\ \times(q_0+\omega q_1R+\omega^2q_2R^2+\cdots+\omega^{n-1}q_{n-1}R^{n-1})&\\ \times(q_0+\omega^2q_1R+\omega^4q_2R^2+\cdots+\omega^{2n-2}q_{n-1}R^{n-1})&\\ \times(q_0+\omega^3q_1R+\omega^6q_2R^2+\cdots+\omega^{3n-3}q_{n-1}R^{n-1})&\\ \Dots&\\ \times(q_0+\omega^{n-1}q_1R+\omega^{2n-2}q_2R^2+\cdots+\omega^{(n-1)^2}q_{n-1}R^{n-1});& \end{aligned}\tag{125}\]
attendu que
\[\left\{\begin{aligned} \theta y'&=q_0+q_1R+q_2R^2+\cdots+q_{n-1}R^{n-1},\\ \theta y''&=q_0+\omega q_1R+\omega^2q_2R^2+\cdots+\omega^{n-1}q_{n-1}R^{n-1},\\ \theta y'''&=q_0+\omega^2q_1R+\omega^4q_2R^2+\cdots+\omega^{2n-2}q_{n-1}R^{n-1},\\ \text{etc.,}&\quad\text{etc.} \end{aligned}\right.\tag{126}\]

Cela posé, soit
\[f(x,y)=\frac{f_1(x,y)}{f_2x.\chi'y},\tag{127}\]
et supposons
\[f_1(x,y)=nf_3x.y^{n-m-1},\]
où \(f_2x\) et \(f_3x\) sont deux fonctions entières de \(x\); alors on aura, en vertu de l'équation \(\chi y=y^n+p_0\), qui donne \(\chi'y=ny^{n-1}\),
\[f(x,y)=\frac{f_3x}{f_2x.y^m};\tag{128}\]
d'où
\[\psi x=\int\frac{f_3x.dx}{y^mf_2x}.\tag{129}\]

L'une quelconque des valeurs de \(y\) est de la forme \(\omega^eR\), donc
\[\psi x=\omega^{-em}\int\frac{f_3x.dx}{R^mf_2x}.\tag{130}\]

En indiquant donc par \(\psi x\) la fonction \(\int\frac{f_3x.dx}{R^mf_2x}\), toutes les fonctions \(\psi_1x\), \(\psi_2x\ldots \psi_\mu x\) seront de la forme \(\omega^{-em}\psi x\). Soient donc
\[\psi_1x=\omega^{-e_1m}\psi x,\quad \psi_2x=\omega^{-e_2m}\psi x,\quad \ldots \psi_\mu x=\omega^{-e_\mu m}\psi x,\tag{131}\]
où
\[\psi x=\int\frac{f_3x.dx}{R^mf_2x}.\]

Maintenant les équations (38) donnent pour \(\varphi x\) et \(\varphi_1x\) les expressions suivantes: \NFolio{I}{190}\[\varphi x=\sum\frac{f_3x}{f_2x.y^m}\log\theta y,\quad \varphi_1x=\frac{F_2x}{\theta_1^{(\nu)}x}\sum\frac{f_3x}{y^m}\log\theta y,\]
c'est-à-dire
\[\varphi x=\frac{f_3x}{f_2x}\sum\frac{\log\theta y}{y^m},\quad \varphi_1x=\frac{F_2x.f_3x}{\theta_1^{(\nu)}x}\sum\frac{\log\theta y}{y^m},\]
où il est clair que
\[\sum\frac{\log\theta y}{y^m}=\frac{\log\theta R}{R^m}+\omega^{-m}\frac{\log\theta(\omega R)}{R^m}+\cdots+\omega^{-(n-1)m}\frac{\log\theta(\omega^{n-1}R)}{R^m},\]
ou bien
\[\sum\frac{\log\theta y}{y^m}=\frac{1}{R^m}\left\{\begin{aligned} &\log\theta R+\omega^{-m}\log\theta(\omega R)+\omega^{-2m}\log\theta(\omega^2R)\\ &+\cdots+\omega^{-(n-1)m}\log\theta(\omega^{n-1}R). \end{aligned}\right\}\]

En faisant donc, pour abréger,
\[\varphi_2x=\frac{f_3x}{R^m}\left\{\begin{aligned} &\log\theta R+\omega^{-m}\log\theta(\omega R)+\omega^{-2m}\log\theta(\omega^2R)\\ &+\cdots+\omega^{-(n-1)m}\log\theta(\omega^{n-1}R) \end{aligned}\right\}\tag{132}\]
on aura
\[\varphi x=\frac{\varphi_2x}{f_2x},\quad \varphi_1x=\frac{F_2x}{\theta_1^{(\nu)}x}\varphi_2x.\tag{133}\]

La formule (41) deviendra donc
\[\begin{aligned} &\omega^{-e_1m}\psi x_1+\omega^{-e_2m}\psi x_2+\cdots+\omega^{-e_\mu m}\psi x_\mu\\ &\qquad\qquad=C-\Pi\frac{\varphi_2x}{f_2x}+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{F_2\beta.\varphi_2\beta}{\theta_1^{(\nu)}\beta}\right). \end{aligned}\tag{134}\]

Les équations
\[\theta y_1=0,\quad \theta y_2=0,\quad \ldots \theta y_\mu=0,\]
qui ont lieu entre les quantités \(a\), \(a'\), \(a''\), \(\ldots x_1\), \(x_2\), \(\ldots x_\mu\), \(y_1\), \(y_2\), \(\ldots y^\mu\Sic{M0107}\), peuvent, dans les cas que nous considérons, s'écrire comme il suit:
\[\begin{aligned} \theta(x_1,\omega^{e_1}R_1)=0,\quad \theta(x_2,\omega^{e_2}R_2)=0,\quad \theta(x_3,\omega^{e_3}R_3)=0,&\\ \ldots \theta(x_\mu,\omega^{e_\mu}R_\mu)=0,& \end{aligned}\]
où
\[\theta(x,y)=q_0+q_1y+q_2y^2+\cdots+q_{n-1}y^{n-1},\]
et \(R_1\), \(R_2\), \(R_3\), \(\ldots R_\mu\) désignent les valeurs de \(R\) pour \(x=x_1\), \(x_2\), \(x_3\), \(\ldots x_\mu\).

Cela posé, supposons d'abord que tous les coefficients dans \(q_0\), \(q_1\), \(\ldots q_{n-1}\) soient des quantités indéterminées, en sorte que le nombre des quantités \(a\), \(a'\), \(a''\), \(\ldots\) serait
\[\alpha=hq_0+hq_1+hq_2+\cdots+hq_{n-1}+n-1,\tag{135}\]
et cherchons la plus petite valeur de \(\mu-\alpha\).

\NFolio{I}{191}Comme toutes les fonctions \(y'\), \(y''\), \(y'''\), \(\ldots y^{(n)}\) sont du même degré, on aura
\[hy'=hy''=hy'''=\cdots=hy^{(n)}=\frac{m'}{\mu'};\]
par conséquent
\[\varepsilon=1,\quad n=n'\mu'=k'.\]

L'équation (92) donne donc
\[fm=f\varrho_1+(\varrho_1-m)\frac{m'}{\mu'}-A_m',\tag{136}\]
où \(m\) est un nombre entier quelconque depuis zéro jusqu'à \(n-1\), et \(A_m'\) une quantité positive moindre que l'unité.

On a de même par (106)
\[\mu=hr=n'\mu'\left(f\varrho_1+\varrho_1\frac{m'}{\mu'}\right),\]
donc
\[\mu=nf\varrho_1+n'm'\varrho_1,\tag{137}\]
et par l'équation (62) la valeur de \(\gamma\), qui sera celle de \(\mu-\alpha\), savoir:
\[\mu-\alpha=\gamma=n'\mu'\frac{n'm'-1}{2}-n'\frac{m'+1}{2}+1,\tag{138}\]
ou bien en remarquant que \(n=n'\mu'\), \(n'm'=nhR\):
\[\mu-\alpha=\gamma=\frac{n-1}{2}n.hR-\frac{n+n'}{2}+1.\tag{139}\]

C'est là la moindre valeur de \(\mu-\alpha\) lorsque toutes les quantités \(a\), \(a'\), \(a''\), \(\ldots\) sont indéterminées; mais dans le cas qui nous occupe, on peut rendre ce nombre beaucoup plus petit en déterminant convenablement quelques-unes des quantités \(a\), \(a'\), \(a''\), \(\ldots\)

Désignons, pour abréger, par \(EA\) le plus grand nombre entier contenu dans un nombre quelconque \(A\), et par \(\varepsilon A\) le reste, on aura:
\[A=EA+\varepsilon A,\tag{140}\]
où il est clair que \(\varepsilon A\) est positif et plus petit que l'unité.

Cela posé, soient
\[\theta_m=E\frac{\mu_m}{n}+E\frac{2\mu_m}{n}+E\frac{3\mu_m}{n}+\cdots+E\frac{(n-1)\mu_m}{n},\tag{141}\]
et
\[\delta_{m,\pi}=\theta_m-E\left(\frac{\pi\mu_m}{n}-\frac{\alpha_m}{n}\right),\tag{142}\] \NFolio{I}{192}où \(m\) est l'un quelconque des nombres \(1\), \(2\), \(3\), \(\ldots \varepsilon\), \(\pi\) un des nombres \(0\), \(1\), \(2\), \(\ldots n-1\), et \(\alpha_1\), \(\alpha_2\), \(\ldots \alpha_\varepsilon\) des nombres entiers positifs.

Supposons
\[q_\pi=v_\pi r_1^{\delta_{1,\pi}}r_2^{\delta_{2,\pi}}\ldots r_\varepsilon^{\delta_{\varepsilon,\pi}},\tag{143}\]
\(v_\pi\) étant une fonction entière de \(x\).

De là on tire
\[q_\pi R^\pi=v_\pi r_1^{\frac{\pi\mu_1}{n}+\delta_{1,\pi}}r_2^{\frac{\pi\mu_2}{n}+\delta_{2,\pi}}\ldots r_\varepsilon^{\frac{\pi\mu_\varepsilon}{n}+\delta_{\varepsilon,\pi}};\]
or
\[\frac{\pi\mu_m}{n}+\delta_{m,\pi}=\frac{\pi\mu_m}{n}+\theta_m-E\left(\frac{\pi\mu_m}{n}-\frac{\alpha_m}{n}\right);\]
mais en vertu de l'équation (140),
\[E\left(\frac{\pi\mu_m}{n}-\frac{\alpha_m}{n}\right)=\frac{\pi\mu_m}{n}-\frac{\alpha_m}{n}-\varepsilon\left(\frac{\pi\mu_m-\alpha_m}{n}\right),\]
donc en substituant:
\[\frac{\pi\mu_m}{n}+\delta_{m,\pi}=\theta_m+\frac{\alpha_m}{n}+\varepsilon\frac{\pi\mu_m-a_m\Sic{U0111}}{n};\tag{144}\]
en faisant donc, pour abréger,
\[\varepsilon\frac{\pi\mu_m-\alpha_m}{n}=k_{m,\pi},\tag{145}\]
on aura
\[q_\pi R^\pi=v_\pi r_1^{\theta_1+\frac{\alpha_1}{n}}r_2^{\theta_2+\frac{\alpha_2}{n}}\ldots r_\varepsilon^{\theta_\varepsilon+\frac{\alpha_\varepsilon}{n}}\times r_1^{k_{1,\pi}}r_2^{k_{2,\pi}}\ldots r_\varepsilon^{k_{\varepsilon,\pi}},\tag{146}\]
ou bien en faisant
\[r_1^{k_{1,\pi}}r_1^{k_{2,\pi}}r_3^{k_{3,\pi}}\Sic{M0110}\ldots r_\varepsilon^{k_{\varepsilon,\pi}}=R^{(\pi)}:\tag{147}\]
\[q_\pi R^\pi=v_\pi r_1^{\theta_1+\frac{\alpha_1}{n}}r_2^{\theta_2+\frac{\alpha_2}{n}}\ldots r_\varepsilon^{\theta_\varepsilon+\frac{\alpha_\varepsilon}{n}}R^{(\pi)}.\tag{148}\]

Par là il est évident qu'on aura
\[\left\{\begin{aligned} &q_0+q_1R+q_2R^2+\cdots+q_\pi R^\pi+\cdots+q_{n-1}R^{n-1}\\ &=(v_0R^{(0)}+v_1R^{(1)}+v_2R^{(2)}+\cdots+v_\pi R^{(\pi)}+\cdots+v_{n-1}R^{(n-1)})\\ &\qquad\qquad\times r_1^{\theta_1+\frac{\alpha_1}{n}}r_2^{\theta_2+\frac{\alpha_2}{n}}\ldots r_\varepsilon^{\theta_\varepsilon+\frac{\alpha_\varepsilon}{n}}; \end{aligned}\right.\tag{149}\]
et en général (126) \NFolio{I}{193}\[\left\{\begin{aligned} \theta y^{(e)}&=q_0+\omega^eq_1R+\omega^{2e}q_2R^2+\cdots+\omega^{(n-1)e}q_{n-1}R^{n-1},\\ &=(v_0R^{(0)}+\omega^ev_1R^{(1)}+\omega^{2e}v_2R^{(2)}+\cdots+\omega^{(n-1)e}v_{n-1}R^{(n-1)})\\ &\qquad\qquad\times r_1^{\theta_1+\frac{\alpha_1}{n}}r_2^{\theta_2+\frac{\alpha_2}{n}}\ldots r_\varepsilon^{\theta_\varepsilon+\frac{\alpha_\varepsilon}{n}}; \end{aligned}\right.\tag{150}\]
Soit, pour abréger,
\[v_0R^{(0)}+\omega^ev_1R^{(1)}+\omega^{2e}v_2R^{(2)}+\cdots+\omega^{(n-1)e}v_{n-1}R^{(n-1)}=\theta'(x,e),\tag{151}\]
il est clair que
\[\begin{aligned} &r=\theta y'.\theta y''\ldots \theta y^{(n)}\\ &=\theta'(x,0)\theta'(x,1)\theta'(x,2)\ldots \theta'(x,n-1)r_1^{n\theta_1+\alpha_1}r_2^{n\theta_2+\alpha_2}\ldots r_\varepsilon^{n\theta_\varepsilon+\alpha_\varepsilon}; \end{aligned}\tag{152}\]
donc en supposant que tous les coefficients dans \(v_0\), \(v_1\), \(\ldots v_{n-1}\) soient des quantités indéterminées, on aura
\[\begin{aligned} F_0x&=r_1^{n\theta_1+\alpha_1}r_2^{n\theta_2+\alpha_2}\ldots r_\varepsilon^{n\theta_\varepsilon+\alpha_\varepsilon},\\ Fx&=\theta'(x,0)\theta'(x,1)\theta'(x,2)\ldots \theta'(x,n-1). \end{aligned}\tag{153}\]

Maintenant l'équation (19) donne, en substituant les valeurs de \(f_1(x,y)=nf_3x.y^{n-m-1}\) et de \(\chi'y=ny^{n-1}\),
\[Rx=\sum\frac{f_3x}{y^m}\frac{r.\delta\theta y}{\theta y};\]
or, par l'équation (150),
\[\frac{\delta\theta y^{(e)}}{\theta y^{(e)}}=\frac{\delta\theta'(x,e)}{\theta'(x,e)},\]
donc, en substituant et mettant au lieu de \(r\) sa valeur,
\[r=F_0x.Fx:\]
\[Rx=F_0x\sum\frac{f_3x}{y^m}\frac{Fx.\delta\theta'(x,e)}{\theta'(x,e)},\tag{154}\]
où
\[y=y^{(e)};\]
or, on a par (123)
\[y^m=r_1^{\frac{m\mu_1}{n}}r_2^{\frac{m\mu_2}{n}}\ldots r^{\frac{m\mu_\varepsilon}{n}}\Sic{M0113},\]
donc
\[y^m=r_1^{E\frac{m\mu_1}{n}}r_2^{E\frac{m\mu_2}{n}}\ldots r_\varepsilon^{E\frac{m\mu_\varepsilon}{n}}\times r_1^{\varepsilon\frac{m\mu_1}{n}}r_2^{\varepsilon\frac{m\mu_2}{n}}\ldots r_\varepsilon^{\varepsilon\frac{m\mu_\varepsilon}{n}};\tag{155}\]
en faisant donc pour abréger
\[s_m=r_1^{\varepsilon\frac{m\mu_1}{n}}r_2^{\varepsilon\frac{m\mu_2}{n}}\ldots r_\varepsilon^{\varepsilon\frac{m\mu_\varepsilon}{n}},\tag{156}\] \NFolio{I}{194}et posant ensuite
\[f_3x=fx.r_1^{E\frac{m\mu_1}{n}}r_2^{E\frac{m\mu_2}{n}}\ldots r_\varepsilon^{E\frac{m\mu_\varepsilon}{n}},\tag{157}\]
on aura
\[\frac{f_3x}{y^m}=\frac{fx}{s_m};\]
donc
\[\frac{f_3x}{(y^{(e)})^m}=\omega^{-em}\frac{fx}{s_m},\]
et par conséquent la valeur de \(Rx\) deviendra
\[\begin{aligned} &Rx=\frac{fx.F_0x}{s_m}\sum\omega^{-em}\frac{Fx}{\theta'(x,e)}\delta\theta'(x,e)\\ &=\frac{F_0x.fx}{s_m}\left\{\begin{aligned} &\frac{Fx}{\theta'(x,0)}\delta\theta'(x,0)+\omega^{-m}\frac{Fx}{\theta'(x,1)}\delta\theta'(x,1)+\omega^{-2m}\frac{Fx}{\theta'(x,2)}\delta\theta'(x,2)\\ &\qquad\qquad+\cdots+\omega^{-(n-1)m}\frac{Fx}{\theta'(x,n-1)}\delta\theta'(x,n-1) \end{aligned}\right\}. \end{aligned}\tag{158}\]

Maintenant il est clair que
\[\frac{Fx}{\theta'(x,0)}\delta\theta'(x,0),\]
qui est égal à (153)
\[\theta'(x,1)\theta'(x,2)\ldots \theta'(x,n-1)\delta\theta'(x,0)\]
et par conséquent une fonction entière de \(x\) et de \(R^{(0)}\), \(R^{(1)}\), \(\ldots R^{(n-1)}\), peut être mise sous la forme
\[M_0+M_1s_1+M_2s_2+\cdots+M_ms_m+\cdots+M_{n-1}s_{n-1},\]
où \(M_0\), \(M_1\), \(\ldots M_{n-1}\) sont des fonctions entières de \(x\).

De là il suit que la fonction \(Rx\), qui doit être entière, sera égale à
\[nF_0x.fx.M_m.\]

La fonction \(F_0x\) est donc un facteur de \(Rx\), et par conséquent
\[Rx=F_0x.R_1x.\tag{159}\]

Par là il est clair, en vertu des équations (23), (25) et (35), qu'on aura
\[F_2x=1,\quad \theta_1x=f_2x.\tag{160}\]

Cela posé, la valeur (132) de \(\varphi_2x\) deviendra, en mettant \(\frac{fx}{s_m}\) au lieu \NFolio{I}{195}de \(\frac{f_3x}{R^m}\), substituant les valeurs de \(\theta(R)\), \(\theta(\omega R)\), etc., données par l'équation (150), en remarquant que
\[1+\omega^{-m}+\omega^{-2m}+\cdots+\omega^{-(n-1)m}=0:\]
\[\varphi_2x=\frac{fx}{s_m}\left\{\begin{aligned} &\log\theta'(x,0)+\omega^{-m}\log\theta'(x,1)+\omega^{-2m}\log\theta'(x,2)\\ &\qquad\qquad+\cdots+\omega^{-(n-1)m}\log\theta'(x,n-1) \end{aligned}\right\},\tag{161}\]
et les valeurs (133) de \(\varphi x\) et \(\varphi_1x\):
\[\varphi x=\frac{\varphi_2x}{f_2x},\quad \varphi_1x=\frac{\varphi_2x}{f_2^{(\nu)}x},\]
et par suite la formule (134) donnera
\[\begin{aligned} &\omega^{-e_1m}\psi x_1+\omega^{-e_2m}\psi x_2+\cdots+\omega^{-e_\mu m}\psi x_\mu\\ &\qquad\qquad=C-\Pi\frac{\varphi_2x}{f_2x}+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{\varphi_2\beta}{f_2^{(\nu)}\beta}\right\}; \end{aligned}\tag{162}\]
on a
\[f_2x=(x-\beta_1)^{\nu_1}(x-\beta_2)^{\nu_2}\ldots(x-\beta_k)^{\nu_k}.\]

Il nous reste à trouver la valeur de \(\mu\) et le nombre des quantités indéterminées; or, on a par l'équation (153)
\[hF_0x=(n\theta_1+\alpha_1)hr_1+(n\theta_2+\alpha_2)hr_2+\cdots+(n\theta_\varepsilon+\alpha_\varepsilon)hr_\varepsilon;\tag{163}\]
mais
\[hr=nf\varrho_1+n'm'\varrho_1,\]
donc
\[\mu=nf\varrho_1+n'm'\varrho_1-[(n\theta_1+\alpha_1)hr_1+(n\theta_2+\alpha_2)hr_2+\cdots+(n\theta_\varepsilon+\alpha_\varepsilon)hr_\varepsilon];\]
or
\[\begin{aligned} n'm'=n.hR=n\left(\frac{\mu_1}{n}hr_1+\frac{\mu_2}{n}hr_2+\cdots+\frac{\mu_\varepsilon}{n}hr_\varepsilon\right)&\\ =\mu_1hr_1+\mu_2hr_2+\cdots+\mu_\varepsilon hr_\varepsilon,& \end{aligned}\]
donc en substituant,
\[\mu=\left\{\begin{aligned} &nf\varrho_1+(\mu_1\varrho_1-n\theta_1-\alpha_1)hr_1\\ &+(\mu_2\varrho_1-n\theta_2-\alpha_2)hr_2+\cdots+(\mu_\varepsilon\varrho_1-n\theta_\varepsilon-\alpha_\varepsilon)hr_\varepsilon. \end{aligned}\right.\tag{164}\]

Maintenant l'équation (143) donne
\[hq_\pi=f\pi=\delta_{1,\pi}.hr_1+\delta_{2,\pi}.hr_2+\cdots+\delta_{\varepsilon,\pi}.hr_\varepsilon+hv_\pi,\tag{165}\]
donc, en écrivant \(\varrho\) au lieu de \(\varrho_1\),
\[\mu=nhv_\varrho+(n\delta_{1,\varrho}-n\theta_1+\varrho\mu_1-\alpha_1)hr_1+(n\delta_{2,\pi\Sic{M0116}}-n\theta_2+\varrho\mu_2-\alpha_2)hr_2+\cdots;\] \NFolio{I}{196}mais en vertu de (144) on aura
\[n\delta_{m,\varrho}-n\theta_m+\varrho\mu_m-\alpha_m=n.\varepsilon\frac{\varrho\mu_m-\alpha_m}{n},\]
donc
\[\mu=nhv_\varrho+n.\varepsilon\frac{\varrho\mu_1-\alpha_1}{n}hr_1+n.\varepsilon\frac{\varrho\mu_2-\alpha_2}{n}hr_2+\cdots+n.\varepsilon\frac{\varrho\mu_\varepsilon-\alpha_\varepsilon}{n}hr_\varepsilon.\tag{166}\]

Cherchons maintenant la valeur de \(\alpha\) ou le nombre des indéterminées.

On a
\[\alpha=hv_0+hv_1+hv_2+\cdots+hv_{n-1}+n-1,\]
donc en vertu de (165)
\[\alpha=\left\{\begin{aligned} &hq_0+hq_1+hq_2+\cdots+hq_{n-1}+n-1\\ &-(\delta_{1,0}+\delta_{1,1}+\delta_{1,2}+\cdots+\delta_{1,n-1})hr_1\\ &-(\delta_{2,0}+\delta_{2,1}+\delta_{2,2}+\cdots+\delta_{2,n-1})hr_2\\ &\Dots\\ &-(\delta_{\varepsilon,0}+\delta_{\varepsilon,1}+\delta_{\varepsilon,2}+\cdots+\delta_{\varepsilon,n-1})hr_\varepsilon. \end{aligned}\right.\tag{167}\]

On a d'après (136) et (85)
\[\begin{aligned} &\qquad\qquad hq_0+hq_1+\cdots+hq_{n-1}\\ &=n.hq_\varrho+[\varrho+(\varrho-1)+\cdots+(\varrho-n+1)]\frac{m'}{\mu'}-(A_0'+A_1'+\cdots+A'_{n-1})\\ &=n(hv_\varrho+\delta_{1,\varrho}hr_1+\delta_{2,\varrho}hr_2+\cdots+\delta_{\varepsilon,\varrho}hr_\varepsilon)+\left(n\varrho-\frac{n(n-1)}{2}\right)\frac{m'}{\mu'}-\frac{n'(\mu'-1)}{2}, \end{aligned}\tag{168}\]
et d'après (142)
\[\begin{aligned} &\delta_{m,0}+\delta_{m,1}+\cdots+\delta_{m,n-1}=n\theta_m\\ &-\left(E\frac{-\alpha_m}{n}+E\frac{\mu_m-\alpha_m}{n}+E\frac{2\mu_m-\alpha_m}{n}+\cdots+E\frac{(n-1)\mu_m-\alpha_m}{n}\right). \end{aligned}\tag{169}\]

En désignant le second membre par
\[n\theta_m-P_m,\]
on aura
\[P_m=\left\{\begin{aligned} &\frac{-\alpha_m}{n}+\frac{\mu_m-\alpha_m}{n}+\frac{2\mu_m-\alpha_m}{n}+\cdots+\frac{(n-1)\mu_m-\alpha_m}{n}\\ &-\left(\varepsilon\frac{-\alpha_m}{n}+\varepsilon\frac{\mu_m-\alpha_m}{n}+\cdots+\varepsilon\frac{(n-1)\mu_m-\alpha_m}{n}\right); \end{aligned}\right.\]
or, la suite
\[\varepsilon\frac{-\alpha_m}{n}+\varepsilon\frac{\mu_m-\alpha_m}{n}+\cdots+\varepsilon\frac{(n-1)\mu_m-\alpha_m}{n}\] \NFolio{I}{197}contiendra \(k_m\) fois la suivante
\[\frac{0}{n_m}+\frac{1}{n_m}+\frac{2}{n_m}+\cdots+\frac{n_m-1}{n_m},\]
si l'on suppose
\[\frac{\mu_m}{n}=\frac{\mu_m'}{n_m}\quad\text{et}\quad n=k_mn_m\]
et
\[\alpha_m=\varepsilon_mk_m,\tag{170}\]
\(\varepsilon_m\) étant un nombre entier.

La somme dont il s'agit sera donc
\[k_m\frac{n_m-1}{2},\]
et par conséquent
\[P_m=-\alpha_m+\frac{n-1}{2}\mu_m-\frac{n_m-1}{2}k_m.\]
En faisant \(\alpha_m=0\), on aura d'après (141) \(P_m=\theta_m\), donc
\[\theta_m=\frac{n-1}{2}\mu_m-\frac{n_m-1}{2}k_m;\]
de là il suit:
\[\delta_{m,0}+\delta_{m,1}+\cdots+\delta_{m,n-1}=\alpha_m+(n-1)\theta_m;\]
la valeur de \(\alpha\) deviendra donc
\[\alpha=\left\{\begin{aligned} &nhv_\varrho+[n\delta_{1,\varrho}-\alpha_1-(n-1)\theta_1]hr_1\\ &\quad+[n\delta_{2,\varrho}-\alpha_2-(n-1)\theta_2]hr_2+\cdots\\ &\quad+n-1-\frac{n'(\mu'-1)}{2}+\left(n\varrho-\frac{n(n-1)}{2}\right)\frac{m'}{\mu'}; \end{aligned}\right.\]
or
\[n\delta_{m,\varrho}-\alpha_m-n\theta_m=n.\varepsilon\frac{\varrho\mu_m-\alpha_m}{n}-\varrho\mu_m,\quad n'\mu'=n\]
et
\[\frac{m'}{\mu'}=hR=\frac{1}{n}(\mu_1hr_1+\mu_2hr_2+\cdots+\mu_\varepsilon hr_\varepsilon),\]
donc en substituant
\[\alpha=\left\{\begin{aligned} &nhv_\varrho+\left(n.\varepsilon\frac{\varrho\mu_1-\alpha_1}{n}+\theta_1-\frac{n-1}{2}\mu_1\right)hr_1\\ &\quad+\left(n.\varepsilon\frac{\varrho\mu_2-\alpha_2}{n}+\theta_2-\frac{n-1}{2}\mu_2\right)hr_2+\cdots\\ &\quad+\left(n.\varepsilon\frac{\varrho\mu_\varepsilon-\alpha_\varepsilon}{n}+\theta_\varepsilon-\frac{n-1}{2}\mu_\varepsilon\right)hr_\varepsilon-1+\frac{n+n'}{2}; \end{aligned}\right.\] \NFolio{I}{198}mais nous avons vu que
\[\theta_m=\frac{n-1}{2}\mu_m-\frac{n_m-1}{2}k_m=\frac{n-1}{2}\mu_m-\frac{n-k_m}{2},\]
donc
\[\alpha=\left\{\begin{aligned} &nhv_\varrho+\left(n.\varepsilon\frac{\varrho\mu_1-\alpha_1}{n}-\frac{n-k_1}{2}\right)hr_1\\ &\quad+\left(n.\varepsilon\frac{\varrho\mu_2-\alpha_2}{n}-\frac{n-k_2}{2}\right)hr_2+\cdots\\ &\quad+\left(n.\varepsilon\frac{\varrho\mu_\varepsilon-\alpha_\varepsilon}{n}-\frac{n-k_\varepsilon}{2}\right)hr_\varepsilon-1+\frac{n+n'}{2}. \end{aligned}\right.\tag{171}\]

Ayant ainsi trouvé les valeurs de \(\mu\) et \(\alpha\) on aura celle de \(\mu-\alpha\), savoir:
\[\begin{aligned} \mu-\alpha=\frac{n-k_1}{2}hr_1+\frac{n-k_2}{2}hr_2+\frac{n-k_3}{2}hr_3+\cdots&\\ +\frac{n-k_\varepsilon}{2}hr_\varepsilon+1-\frac{n'+n}{2}=\theta;& \end{aligned}\tag{172}\]
\(\mu-\alpha\) est donc, comme on le voit, indépendant de \(\varrho\) et \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\ldots \alpha_\varepsilon\).

En vertu des équations (145) et (147), il est clair qu'on aura aussi
\[\mu=n.hv_\varrho+n.hR^{(\varrho)},\tag{173}\]
\[\alpha=n.hv_\varrho+n.hR^{(\varrho)}-\theta.\tag{174}\]

Les quantités \(hv_0\), \(hv_1\), \(\ldots hv_{n-1}\) peuvent s'exprimer en \(hv_\varrho\) au moyen des équations (136) et (165).

On a
\[\begin{aligned} fm&=\delta_{1,m}hr_1+\delta_{2,m}hr_2+\cdots+\delta_{\varepsilon,m}hr_\varepsilon+hv_m\\ f\varrho&=\delta_{1,\varrho}hr_1+\delta_{2,\varrho}hr_2+\cdots+\delta_{\varepsilon,\varrho}hr_\varepsilon+hv_\varrho \end{aligned}\]
et
\[fm=f\varrho+(\varrho-m)\frac{m'}{\mu'}-A_m';\]
donc en éliminant \(fm\) et \(f\varrho\),
\[hv_m=\left\{\begin{aligned} &hv_\varrho+(\varrho-m)\frac{m'}{\mu'}+(\delta_{1,\varrho}-\delta_{1,m})hr_1+(\delta_{2,\varrho}-\delta_{2,m})hr_2+\cdots\\ &\qquad\qquad+(\delta_{\varepsilon,\varrho}-\delta_{\varepsilon,m})hr_\varepsilon-A_m'. \end{aligned}\right.\]

Or,
\[\frac{m'}{\mu'}=\frac{1}{n}(\mu_1hr_1+\mu_2hr_2+\cdots+\mu_\varepsilon hr_\varepsilon),\]
et par (142) \NFolio{I}{199}\[\begin{aligned} \delta_{k,\varrho}-\delta_{k,m}&=\theta_k-E\left(\frac{\varrho\mu_k}{n}-\frac{\alpha_k}{n}\right)-\left\{\theta_k-E\left(\frac{m\mu_k}{n}-\frac{\alpha_k}{n}\right)\right\}\\ &=(m-\varrho)\frac{\mu_k}{n}+\varepsilon\frac{\varrho\mu_k-\alpha_k}{n}-\varepsilon\frac{m\mu_k-\alpha_k}{n}=(m-\varrho)\frac{\mu_k}{n}+k_{k,\varrho}-k_{k,m}; \end{aligned}\]
donc en substituant et réduisant
\[hv_m=\left\{\begin{aligned} &hv_\varrho+(k_{1,\varrho}-k_{1,m})hr_1+(k_{2,\varrho}-k_{2,m})hr_2+\cdots\\ &\qquad\qquad+(k_{\varepsilon,\varrho}-k_{\varepsilon,m})hr_\varepsilon-A_m'; \end{aligned}\right.\]
c'est-à-dire en remarquant que \(A_m'\) est positif et plus petit que l'unité,
\[hv_m=hv_\varrho+E\left\{\begin{aligned} &(k_{1,\varrho}-k_{1,m})hr_1+(k_{2,\varrho}-k_{2,m})hr_2+\cdots\\ &\qquad\qquad+(k_{\varepsilon,\varrho}-k_{\varepsilon,m})hr_\varepsilon \end{aligned}\right\}.\tag{175}\]

D'après l'équation (147), qui donne la valeur de \(R^{(\pi)}\), on peut aussi écrire
\[hv_m=hv_\varrho+Eh\frac{R^{(\varrho)}}{R^{(m)}}.\tag{176}\]

Cela posé, soient
\[\left\{\begin{aligned} &x_{\alpha+1}=z_1,\quad x_{\alpha+2}=z_2,\quad x_{\alpha+3}=z_3,\quad \ldots x_{\mu-1}=z_{\theta-1},\quad x_\mu=z_\theta,\\ &e_{\alpha+1}=\varepsilon_1,\quad e_{\alpha+2}=\varepsilon_2,\quad e_{\alpha+3}=\varepsilon_3,\quad \ldots e_{\mu-1}=\varepsilon_{\theta-1},\quad e_\mu=\varepsilon_\theta, \end{aligned}\right.\tag{177}\]
et pour abréger
\[\omega^{-e_\mu}=\omega_\mu,\quad \omega^{-\varepsilon_\mu}=\pi_\mu.\tag{178}\]
La formule (134) deviendra, en mettant \(s_m(x)\) au lieu de \(s_m\), et \(\frac{fx.\varphi x}{s_m(x)}\) au lieu de \(\varphi_2x\),
\[\begin{aligned} &\omega_1^m\psi x_1+\omega_2^m\psi x_2+\cdots+\omega_\alpha^m\psi x_\alpha+\pi_1^m\psi z_1+\pi_2^m\psi z_2+\cdots+\pi_\theta^m\psi z_\theta\\ &\qquad=C-\Pi\frac{fx.\varphi x}{s_m(x).f_2x}+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{f\beta.\varphi\beta}{s_m(\beta).f_2^{(\nu)}\beta}\right\}. \end{aligned}\tag{179}\]

Dans cette formule on a
\[\psi x=\int\frac{fx.dx}{f_2x.s_m(x)},\tag{180}\]
où \(fx\) est une fonction entière quelconque, et
\[f_2x=A(x-\beta_1)^{\nu_1}(x-\beta_2)^{\nu_2}\ldots\]

Les quantités \(x_1\), \(x_2\), \(\ldots x_\alpha\), sont des variables indépendantes; \(\omega_1\), \(\omega_2\), \(\ldots \omega_\alpha\), des racines quelconques de l'équation
\[\omega^n-1=0.\]

\NFolio{I}{200}Les fonctions \(z_1\), \(z_2\), \(\ldots z_\theta\), sont les \(\theta\) racines de l'équation
\[\frac{\theta'(z,0)\theta'(z,1)\theta'(z,2)\ldots \theta'(z,n-1)}{(z-x_1)(z-x_2)(z-x_3)\ldots(z-x_\alpha)}=0.\tag{181}\]

Les quantités \(a\), \(a'\), \(a''\), \(\ldots\) sont déterminées par les \(\alpha\) équations
\[\theta'(x_1,e_1)=0,\quad \theta'(x_2,e_2)=0,\quad \theta'(x_3,e_3)=0,\quad \ldots \theta'(x_\alpha,e_\alpha)=0;\tag{182}\]
et les nombres \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots \varepsilon_\theta\), par les \(\theta\) équations
\[\theta'(z_1,\varepsilon_1)=0,\quad \theta'(z_2,\varepsilon_2)=0,\quad \theta'(z_3,\varepsilon_3)=0,\quad \ldots \theta'(z_\theta,\varepsilon_\theta)=0.\tag{183}\]
La fonction \(\theta'(x,e)\) est donnée par l'équation
\[\theta'(x,e)=v_0R^{(0)}+\omega^ev_1R^{(1)}+\omega^{2e}v_2R^{(2)}+\cdots+\omega^{(n-1)e}v_{n-1}R^{(n-1)},\tag{184}\]
et la fonction \(\varphi x\) par
\[\begin{aligned} \varphi(x)=\log\theta'(x,0)+\omega^{-m}\log\theta'(x,1)+\omega^{-2m}\log\theta'(x,2)+\cdots&\\ +\omega^{-(n-1)m}\log\theta'(x,n-1).& \end{aligned}\tag{185}\]

Si les fonctions \(v_0\), \(v_1\), \(\ldots v_{n-1}\) sont déterminées d'après l'équation (175), les quantités \(\theta\), \(\mu\) et \(\alpha\) auront les valeurs que leur donnent les équations (172), (173), (174), et dans le même cas la valeur de \(\mu-\alpha\) ou le nombre des fonctions dépendantes est le plus petit possible. Mais si les fonctions \(v_0\), \(v_1\), \(\ldots v_{n-1}\) ont des formes quelconques, alors on a toujours
\[\theta=\mu-\alpha,\quad \mu=h[\theta'(x,0).\theta'(x,1).\theta'(x,2)\ldots \theta'(x,n-1)];\tag{186}\]
\(\alpha\) ou le nombre des indéterminées \(a\), \(a'\)\Sic{M0118} \(a''\), \(\ldots\) est arbitraire, mais sa valeur ne peut pas surpasser le nombre
\[hv_0+hv_1+hv_2+\cdots+hv_{n-1}+n-1,\]
ou celui des coefficients dans \(v_0\), \(v_1\), \(\ldots v_{n-1}\) moins un.

Comme cas particuliers on doit remarquer les suivants:

1\textsuperscript{o} Lorsque \(f_2x=(x-\beta)^\nu\).

Alors la formule (179) deviendra, en faisant pour abréger,
\[\begin{aligned} \omega_1^m\psi x_1+\omega_2^m\psi x_2+\cdots+\omega_\alpha^m\psi x_\alpha&=\sum\omega^m\psi x,\\ \pi_1^m\psi z_1+\pi_2^m\psi z_2+\cdots+\pi_\theta^m\psi z_\theta&=\sum\pi^m\psi z, \end{aligned}\]
\[\sum\omega^m\psi x+\sum\pi^m\psi z=C-\Pi\frac{fx.\varphi x}{s_m(x)(x-\beta)^\nu}+\frac{1}{\Gamma\nu}\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{f\beta.\varphi\beta}{s_m(\beta)}\right\},\tag{187}\]
et
\[\psi x=\int\frac{fx.dx}{(x-\beta)^\nu s_m(x)};\]

\NFolio{I}{201}2\textsuperscript{o} Lorsque \(f_2x=x-\beta\),
\[\sum\omega^m\psi x+\sum\pi^m\psi z=C-\Pi\frac{fx.\varphi x}{s_m(x).(x-\beta)}+\frac{f\beta.\varphi\beta}{s_m(\beta)},\tag{188}\]
où
\[\psi x=\int\frac{fx.dx}{(x-\beta).s_m(x)};\]

3\textsuperscript{o} Lorsque \(f_2x=1\).

Alors on aura la formule
\[\sum\omega^m\psi x+\sum\pi^m\psi z=C-\Pi\frac{fx.\varphi x}{s_m(x)}.\tag{189}\]

Si le degré de la fonction \(\frac{fx.\varphi x}{s_m(x)}\) est moindre que \(-1\), alors \(\Pi\frac{fx.\varphi x}{s_m(x)}\) s'évanouira, et on aura
\[\sum\omega^m\psi x+\sum\pi^m\psi z=C.\tag{190}\]

D'après la valeur de \(\varphi x\), il est clair que le degré de la fonction \(\frac{fx.\varphi x}{s_m(x)}\) ou le nombre \(h\frac{fx.\varphi x}{s_m(x)}\) est toujours un nombre entier; or \(\varphi x\) est du degré zéro en général, et ne peut pas être d'un degré plus élevé, donc \(h\frac{fx.\varphi x}{s_m(x)}\) ne peut pas surpasser le plus grand nombre entier contenu dans \(h\frac{fx}{s_m(x)}\), c'est-à-dire que, d'après la notation adoptée, on aura en général
\[h\frac{fx.\varphi x}{s_m(x)}\leqq Eh\frac{fx}{s_m(x)}\leqq E(hfx)+E[-hs_m(x)]\leqq hfx+E[-hs_m(x)].\]
Si donc
\[hfx\leqq-E[-hs_m(x)]-2,\tag{191}\]
le nombre \(h\frac{fx.\varphi x}{s_m(x)}\) sera toujours moindre que \(-1\), et par conséquent la formule (190) aura lieu.

La détermination de la fonction \(\varphi x\), qui dépend de celle des quantités \(a\), \(a'\), \(a''\), etc., est en général assez longue; mais il y a un cas dans lequel on peut déterminer cette fonction d'une manière assez simple; c'est celui où l'on suppose
\[\theta'(x,0)=v_tR^{(t)}+R^{(t_1)}.\tag{192}\]

En effet, en faisant
\[v_t=\theta x,\quad \frac{R^{(t_1)}}{R^{(t)}}=-\theta_1x,\tag{193}\] \NFolio{I}{202}les équations
\[\theta'(x_1,e_1)=0,\quad \theta'(x_2,e_2)=0,\quad \ldots \theta'(x_\alpha,e_\alpha)=0\]
peuvent s'écrire comme il suit:
\[\theta x_1=\omega_1^{t_1-t\Sic{XI_202}}\theta_1x_1,\quad \theta x_2=\omega_2^{t_1-t}\theta_1x_2,\quad \ldots \theta x_\alpha=\omega_\alpha^{t_1-t}\theta_1x_\alpha.\tag{194}\]

En supposant maintenant que tous les coefficients dans \(\theta x\) soient des quantités indéterminées, la fonction \(\theta x\) sera du degré \(\alpha-1\); il s'agit donc de trouver une fonction entière de \(x\) du degré \(\alpha-1\), qui, pour les \(\alpha\) valeurs particulières de \(x\): \(x_1\), \(x_2\), \(\ldots x_\alpha\), auront\Sic{M0120} les \(\alpha\) valeurs correspondantes
\[\omega_1^{t_1-t}\theta_1x_1,\quad \omega_2^{t_1-t}\theta_1x_2,\quad \ldots \omega_\alpha^{t_1-t}\theta_1x_\alpha.\]
Or, comme on sait, la fonction \(\theta x\) aura alors la valeur suivante:
\[\theta x=\left\{\begin{aligned} &\frac{(x-x_2)(x-x_3)\cdots(x-x_\alpha)}{(x_1-x_2)(x_1-x_3)\cdots(x_1-x_\alpha)}\omega_1^{t_1-t}\theta_1x_1\\ +&\frac{(x-x_1)(x-x_3)\cdots(x-x_\alpha)}{(x_2-x_1)(x_2-x_3)\cdots(x_2-x_\alpha)}\omega_2^{t_1-t}\theta_1x_2+\cdots\\ +&\frac{(x-x_1)(x-x_2)\cdots(x-x_{\alpha-1})}{(x_\alpha-x_1)(x_\alpha-x_2)\cdots(x_\alpha-x_{\alpha-1})}\omega_\alpha^{t_1-t}\theta_1x_\alpha. \end{aligned}\right.\tag{195}\]

En désignant cette fonction par \(\theta'x\), la fonction la plus générale qui peut satisfaire aux équations (194) sera
\[\theta x=\theta'x+(x-x_1)(x-x_2)\cdots(x-x_\alpha)\theta''x,\tag{196}\]
\(\theta''x\) étant une fonction entière quelconque.

Ayant ainsi déterminé \(\theta x\), on aura \(\theta'(x,m)\) d'après l'équation
\[\theta\Sic{M0121}(x,m)=\omega^{tm}\theta xR^{(t)}+\omega^{mt_1}R^{(t_1)},\tag{197}\]
et la fonction \(\varphi x\) par l'équation (185).

Dans ce qui précède nous avons exposé ce qui concerne les fonctions \(\int\frac{fx.dx}{f_2x.s_m}\) en général, quelle que soit la forme de la fonction \(s_m\).

Considérons maintenant quelques cas particuliers:

A) soit d'abord \(n=1\).

Dans ce cas, le nombre des fonctions \(s_0\), \(s_1\), \(s_2\), \(\ldots s_{n-1}\) se réduit à l'unité, c'est-à-dire qu'on aura la seule fonction \(s_0\), qui, d'après l'équation (156), se réduit à l'unité.

\NFolio{I}{203}On aura donc
\[s_0=1,\quad \psi x=\int\frac{fx.dx}{f_2x}.\]

L'équation (147) donne \(R^{(0)}=1\), et l'équation (184)
\[\theta'(x,0)=v_0R^{(0)}=v_0(x);\]
on aura ensuite la fonction \(\varphi x\) par (185), savoir:
\[\varphi x=\log v_0(x).\]

Les équations (182) qui détermineront
\[x_1,\quad x_2,\quad \ldots x_\alpha,\]
seront
\[v_0(x_1)=0,\quad v_0(x_2)=0,\quad \ldots v_0(x_\alpha)=0,\tag{198}\]
et celle qui donne \(z_1\), \(z_2\), \(\ldots z_\theta\),
\[\frac{v_0(z)}{(z-x_1)(z-x_2)\cdots(z-x_\alpha)}=0.\tag{199}\]

Cela posé, la formule générale (179) deviendra, en remarquant que \(m=0\),
\[\begin{aligned} &\psi x_1+\psi x_2+\cdots+\psi x_\alpha+\psi z_1+\psi z_2+\cdots+\psi z_\theta\\ &\qquad\qquad=C-\Pi\frac{fx}{f_2x}\log v_0(x)+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{f\beta}{f_2^{(\nu)}\beta}\log v_0(\beta)\right). \end{aligned}\tag{200}\]
Les équations (198) et (199) donnent
\[v_0(x)=a(x-x_1)(x-x_2)(x-x_3)\ldots(x-x_\alpha).(x-z_1)(x-z_2)\ldots(x-z_\theta).\]

D'après l'équation (172) il est clair qu'on peut faire \(\theta=0\). Alors on aura, en faisant en même temps \(\nu=1\),
\[\sum\psi x=\left\{\begin{aligned} &C-\Pi\frac{fx}{f_2x}[\log a+\log(x-x_1)+\log(x-x_2)+\cdots+\log(x-x_\alpha)]\\ &\quad+\sum\frac{f\beta}{f_2\Sic{M0124}\beta}[\log a+\log(\beta-x_1)+\log(\beta-x_2)+\cdots+\log(\beta-x_\alpha)]. \end{aligned}\right.\]

En faisant \(\alpha=1\), il viendra
\[\int\frac{fx_1.dx_1}{f_2x_1}=C-\Pi\frac{fx}{f_2x}\log(x-x_1)+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{f\beta}{f_2^{(\nu)}\beta}\log(\beta-x_1)\right),\tag{201}\]
formule qu'il est aisé de vérifier. Elle donne, comme on le voit, l'intégrale de toute différentielle rationnelle.

\NFolio{I}{204}B) soit en second lieu \(n=2\), \(R=r_1^{\frac{1}{2}}r_2^{\frac{1}{2}}\), \(\alpha_1=1\), \(\alpha_2=0\). Dans ce cas on aura
\[\begin{gathered} s_0=1,\quad s_1=(r_1r_2)^{\frac{1}{2}},\quad R^{(0)}=r_1^{\frac{1}{2}},\quad R^{(1)}=r_2^{\frac{1}{2}},\\ \theta'(x,0)=v_0r_1^{\frac{1}{2}}+v_1r_2^{\frac{1}{2}},\quad \theta'(x,1)=v_0r_1^{\frac{1}{2}}-v_1r_2^{\frac{1}{2}},\quad \omega=-1. \end{gathered}\]

La fonction \(\varphi x\) sera, en faisant \(m=1\),
\[\varphi x=\log\theta'(x,0)-\log\theta'(x,1)=\log\frac{\theta'(x,0)}{\theta'(x,1)},\]
donc
\[\varphi x=\log\frac{v_0r_1^{\frac{1}{2}}+v_1r_2^{\frac{1}{2}}}{v_0r_1^{\frac{1}{2}}-v_1r_2^{\frac{1}{2}}}.\]

Cela posé, en mettant \(v_0(x)\) et \(v_1(x)\) au lieu de \(v_0\) et \(v_1\), et faisant
\[r_1=\varphi_0x,\quad r_2=\varphi_1x,\]
la formule (179) deviendra, en faisant \(m=1\),
\[\begin{aligned} &\sum\omega\psi x+\sum\pi\psi z=C-\Pi\frac{fx}{f_2x\sqrt{\varphi_0x.\varphi_1x}}\log\left(\frac{v_0(x)\sqrt{\varphi_0x}+v_1(x)\sqrt{\varphi_1x}}{v_0(x)\sqrt{\varphi_0x}-v_1(x)\sqrt{\varphi_1x}}\right)\\ &\qquad\qquad+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\frac{f\beta}{f_2^{(\nu)}\beta.\sqrt{\varphi_0\beta.\varphi_1\beta}}\log\left(\frac{v_0(\beta)\sqrt{\varphi_0\beta}+v_1(\beta)\sqrt{\varphi_1\beta}}{v_0(\beta)\sqrt{\varphi_0\beta}-v_1(\beta)\sqrt{\varphi_1\beta}}\right), \end{aligned}\tag{202}\]
où
\[\psi x=\int\frac{fx.dx}{f_2x\sqrt{\varphi_0x.\varphi_1x}}.\]

Les fonctions \(v_0(x)\) et \(v_1(x)\) sont déterminées par les équations:
\[\begin{aligned} &v_0(x_1)\sqrt{\varphi_0x_1}+\omega_1v_1(x_1)\sqrt{\varphi_1x_1}=0,\\ &v_0(x_2)\sqrt{\varphi_0x_2}+\omega_2v_1(x_2)\sqrt{\varphi_1x_2}=0,\quad\text{etc.} \end{aligned}\]
et \(z_1\), \(z_2\), \(\ldots z_\theta\), par l'équation (181), qui deviendra
\[\frac{[v_0(z)]^2\varphi_0z-[v_1(z)]^2\varphi_1z}{(z-x_1)(z-x_2)\cdots(z-x_\alpha)}=0.\tag{203}\]

Les quantités \(\omega_1\), \(\omega_2\), \(\ldots \omega_\alpha\) sont toutes égales à \(+1\) ou à \(-1\), et \(\pi_1\), \(\pi_2\), \(\ldots \pi_\theta\), qui sont aussi de la même forme, sont déterminées par
\[\pi_1=-\frac{v_0(z_1)\sqrt{\varphi_0z_1}}{v_1(z_1)\sqrt{\varphi_1z_1}},\quad \pi_2=-\frac{v_0(z_2)\sqrt{\varphi_0z_2}}{v_1(z_2)\sqrt{\varphi_1z_2}},\quad \ldots\]

\NFolio{I}{205}La plus petite valeur de \(\theta\) se trouve par l'équation (172), en remarquant que
\[k_1=1,\quad k_2=1;\]
on aura
\[\theta=\frac{1}{2}hr_1+\frac{1}{2}hr_2-\frac{n'}{2}=\frac{1}{2}[h(r_1r_2)-n'],\]
où \(n'\) est le plus grand commun diviseur de \(2\) et \(hr_1+hr_2\); si donc
\[h(\varphi_0x.\varphi_1x)=2m-1,\]
ou
\[h(\varphi_0x.\varphi_1x)=2m,\]
on aura pour \(\theta\) la même valeur, savoir:
\[\theta=m-1;\]
quant aux valeurs de \(v_0\) et \(v_1\), on aura l'équation (176), savoir, si \(\varrho=1\),
\[hv_0=hv_1+Eh\frac{R^{(1)}}{R^{(0)}}=hv_1+E\frac{1}{2}(h\varphi_1x-h\varphi_0x);\]
donc dans le cas où \(h(\varphi_0x.\varphi_1x)=2m-1\),
\[hv_0=hv_1+\frac{1}{2}(h\varphi_1x-h\varphi_0x)-\frac{1}{2},\]
et dans le cas où \(h(\varphi_0x.\varphi_1x)=2m\),
\[hv_0=hv_1+\frac{1}{2}(h\varphi_1x-h\varphi_0x).\]

Pour les valeurs de \(\mu\) et \(\alpha\) on aura, d'après les équations (173) et (174),
\[\begin{aligned} \mu&=2hv_1+h\varphi_1x,\\ \alpha&=2hv_1+h\varphi_1x-m+1. \end{aligned}\]

Si \(m=1\), on a \(\theta=0\), donc alors:
\[\sum\omega\psi x=v.\]
Dans ce cas:
\[\psi x=\int\frac{fx.dx}{f_2x.\sqrt{R}},\]
où \(R\) est du premier ou du second degré.

Cette intégrale peut donc s'exprimer par des fonctions algébriques et logarithmiques, comme on le voit, en faisant
\[\begin{gathered} \varphi_0x=\varepsilon_0x+\delta_0,\quad \varphi_1x=\varepsilon_1x+\delta_1,\quad f_2x=(x-\beta)^\nu,\\ v_1(x)=1,\quad v_0(x)=a; \end{gathered}\] \NFolio{I}{206}on aura
\[a=-\frac{\omega_1\sqrt{\varphi_1x_1}}{\sqrt{\varphi_0x_1}}=v_0(x),\]
donc en substituant et faisant \(\omega_1=1\),
\[\begin{aligned} &\qquad\qquad\int\frac{fx_1.dx_1}{(x_1-\beta)^\nu\sqrt{(\varepsilon_0x_1+\delta_0)(\varepsilon_1x_1+\delta_1)}}=C\\ &+\Pi\left(\frac{fx}{(x-\beta)^\nu.\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1x+\delta_1)}}\log\frac{\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1x_1+\delta_1)}+\sqrt{(\varepsilon_0x_1+\delta_0)(\varepsilon_1x+\delta_1)}}{\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1x_1+\delta_1)}-\sqrt{(\varepsilon_0x_1+\delta_0)(\varepsilon_1x+\delta_1)}}\right)\\ &-\frac{1}{\Gamma\nu}\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{f\beta}{\sqrt{(\varepsilon_0\beta+\delta_0)(\varepsilon_1\beta+\delta_1)}}\log\frac{\sqrt{(\varepsilon_0\beta+\delta_0)(\varepsilon_1x_1+\delta_1)}+\sqrt{(\varepsilon_1\beta+\delta_1)(\varepsilon_0x_1+\delta_0)}}{\sqrt{(\varepsilon_0\beta+\delta_0)(\varepsilon_1x_1+\delta_1)}-\sqrt{(\varepsilon_1\beta+\delta_1)(\varepsilon_0x_1+\delta_1\Sic{D0125})}}\right); \end{aligned}\tag{204}\]
soit, par exemple, \(\nu=0\), \(fx_1=1\), on aura, en mettant \(z\) au lieu de \(x_1\),
\[\begin{aligned} &\int\frac{dz}{\sqrt{(\varepsilon_0z+\delta_0)(\varepsilon_1z+\delta_1)}}=\\ &\quad C+\Pi\left(\frac{1}{\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1x+\delta_1)}}\log\frac{\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1z+\delta_1)}+\sqrt{(\varepsilon_1x+\delta_1)(\varepsilon_0z+\delta_0)}}{\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1z+\delta_1)}-\sqrt{(\varepsilon_1x+\delta_1)(\varepsilon_0z+\delta_0)}}\right)\\ &\quad=C+\Pi\left\{\left(\frac{1}{x}\frac{1}{\sqrt{\varepsilon_0\varepsilon_1}}+\cdots\right)\log\left(\frac{\sqrt{\varepsilon_0}\sqrt{\varepsilon_1z+\delta_1}+\sqrt{\varepsilon_1}\sqrt{\varepsilon_0z+\delta_0}}{\sqrt{\varepsilon_0}\sqrt{\varepsilon_1z+\delta_1}-\sqrt{\varepsilon_1}\sqrt{\varepsilon_0z+\delta_0}}+\cdots\right)\right\}. \end{aligned}\]
donc
\[\int\frac{dz}{\sqrt{(\varepsilon_0z+\delta_0)(\varepsilon_1z+\delta_1)}}=C+\frac{1}{\sqrt{\varepsilon_0\varepsilon_1}}\log\frac{\sqrt{\varepsilon_0}\sqrt{\varepsilon_1z+\delta_1}+\sqrt{\varepsilon_1}\sqrt{\varepsilon_0z+\delta_0}}{\sqrt{\varepsilon_0}\sqrt{\varepsilon_1z+\delta_1}-\sqrt{\varepsilon_1}\sqrt{\varepsilon_0z+\delta_0}}.\]

Si \(m=2\), on aura \(\theta=1\),
\[h(\varphi_0x.\varphi_1x)=3\quad\text{ou}\quad 4.\]

Dans ce cas on aura donc
\[\sum\omega\psi x=v-\pi_1\psi z_1=\omega_1\psi x_1+\omega_2\psi x_2+\cdots+\omega_\alpha\psi x_\alpha,\tag{205}\]
et la fonction \(\psi x\) sera une fonction elliptique.

On aura immédiatement la valeur de \(z_1\) par l'équation (203).

En effet, en faisant
\[(v_0z)^2\varphi_0z-(v_1z)^2\varphi_1z=A+\cdots+Bz^{\alpha+1},\]
on aura
\[x_1x_2\ldots x_\alpha z_1=\frac{A}{B}(-1)^{\alpha+1},\]
donc
\[z_1=\frac{A}{B}\frac{(-1)^{\alpha+1}}{x_1x_2\ldots x_\alpha};\] \NFolio{I}{207}il est clair que \(\frac{A}{B}\) est une fonction rationnelle de \(x_1\), \(x_2\), \(\ldots x_\alpha\), \(\sqrt{\varphi_0x_1}\), \(\sqrt{\varphi_0x_2}\), \(\ldots \sqrt{\varphi_0x_\alpha}\), \(\sqrt{\varphi_1x_1}\), \(\sqrt{\varphi_1x_2}\), \(\ldots \sqrt{\varphi_1x_\alpha}\).

Soit, par exemple,
\[\varphi_0x=1,\quad \varphi_1x=\alpha_0+\alpha_1x+\alpha_2x^2+\alpha_3x^3,\quad v_1x=1,\quad v_0x=a_0+a_1x,\]
on trouvera les équations:
\[\begin{gathered} v_0(x_1)=-\omega_1\sqrt{\varphi_1x_1},\quad v_0x_2=-\omega_2\sqrt{\varphi_1x_2},\\ v_0(x)=-\omega_1\frac{x-x_2}{x_1-x_2}\sqrt{\varphi_1x_1}-\omega_2\frac{x-x_1}{x_2-x_1}\sqrt{\varphi_1x_2},\\ a_0=\omega_1\frac{x_2}{x_1-x_2}\sqrt{\varphi_1x_1}+\omega_2\frac{x_1}{x_2-x_1}\sqrt{\varphi_1x_2}=\frac{\omega_1x_2\sqrt{\varphi_1x_1}-\omega_2x_1\sqrt{\varphi_1x_2}}{x_1-x_2},\\ a_1=-\omega_1\frac{1}{x_1-x_2}\sqrt{\varphi_1x_1}-\omega_2\frac{1}{x_2-x_1}\sqrt{\varphi_1x_2}=\frac{\omega_2\sqrt{\varphi_1x_2}-\omega_1\sqrt{\varphi_1x_1}}{x_1-x_2}; \end{gathered}\]
on trouve de même:
\[A=a_0^2-\alpha_0,\quad B=-\alpha_3,\]
donc
\[z_1=\frac{1}{x_1x_2}\frac{(a_0^2-\alpha_0)}{\alpha_3}=\frac{1}{\alpha_3x_1x_2}\left(\frac{x_2^2\varphi_1x_1+x_1^2\varphi_1x_2-2\omega_1\omega_2.x_1x_2\sqrt{\varphi_1x_1.\varphi_1x_2}}{(x_1-x_2)^2}-\alpha_0\right);\]
si l'on fait
\[\omega_1=1,\quad \omega_2=\pm1,\]
l'équation (205) deviendra donc
\[\begin{aligned} &\psi x_1\pm\psi x_2=\pm\psi z+C\\ &\qquad-\Pi\left(\frac{fx}{f_2x.\sqrt{\varphi x}}\log Fx\right)+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{f\beta}{f_2^{(\nu)}\beta\sqrt{\varphi\beta}}\log F\beta\right), \end{aligned}\tag{206}\]
où
\[\begin{gathered} \psi x=\int\frac{fx.dx}{f_2x.\sqrt{\alpha_0+\alpha_1x+\alpha_2x^2+\alpha_3x^3}},\quad \varphi x=\alpha_0+\alpha_1x+\alpha_2x^2+\alpha_3x^3,\\ z=\frac{(x_2\sqrt{\varphi x_1}\pm\Sic{L05} x_1\sqrt{\varphi x_2})^2-\alpha_0(x_1-x_2)^2}{\alpha_3x_1x_2(x_1-x_2)^2},\\ Fx=\frac{-\frac{x-x_2}{x_1-x_2}\sqrt{\varphi x_1}\mp\frac{x-x_1}{x_2-x_1}\sqrt{\varphi x_2}+\sqrt{\varphi x}}{-\frac{x-x_2}{x_1-x_2}\sqrt{\varphi x_1}\mp\frac{x-x_1}{x_2-x_1}\sqrt{\varphi x_2}-\sqrt{\varphi x}}, \end{gathered}\]
ou bien
\[Fx=\frac{\frac{\sqrt{\varphi x_1}}{(x_1-x)(x_1-x_2)}\pm\frac{\sqrt{\varphi x_2}}{(x_2-x)(x_2-x_1)}+\frac{\sqrt{\varphi x}}{(x-x_1)(x-x_2)}}{\frac{\sqrt{\varphi x_1}}{(x_1-x)(x_1-x_2)}\pm\frac{\sqrt{\varphi x_2}}{(x_2-x)(x_2-x_1)}-\frac{\sqrt{\varphi x}}{(x-x_1)(x-x_2)}}.\] \NFolio{I}{208}Pour \(f_2x=x-\beta\), \(fx=1\), on a
\[\psi x_1\pm\psi x_2=\pm\psi z+C+\frac{1}{\sqrt{\varphi\beta}}\log F\beta,\quad\text{où}\quad \psi x=\int\frac{dx}{(x-\beta)\sqrt{\varphi x}};\]
et pour \(f_2x=1\), \(fx=1\),
\[\psi x_1\pm\psi x_2=\pm\psi z+C,\quad\text{où}\quad \psi x=\int\frac{dx}{\sqrt{\varphi x}}.\]

Soit encore \(m=3\), on aura \(\theta=2\), et \(h(\varphi_0x.\varphi_1x)=5\) ou \(6\). Dans ce cas donc on a
\[\psi x=\int\frac{fx.dx}{f_2x\sqrt{R}},\]
où \(R\) est un polynome du cinquième ou sixième degré, et
\[\omega_1\psi x_1+\omega_2\psi x_2+\cdots+\omega_\alpha\psi x_\alpha=v-\pi_1\psi z_1-\pi_2\psi z_2.\]

Ces fonctions \(z_1\), \(z_2\) sont les deux racines d'une équation du second degré, dont les coefficients sont des fonctions rationnelles de \(x_1\), \(x_2\), \(x_3\ldots\) et \(\sqrt{R_1}\), \(\sqrt{R_2}\), \(\sqrt{R_3}\ldots\), en désignant par \(R_1\), \(R_2\), \(R_3\ldots\), les valeurs de \(R\) correspondant à \(x_1\), \(x_2\), \(x_3\ldots\).

Comme cas particuliers je citerai seulement les suivants:

1\textsuperscript{o} Lorsque \(fx=A_0+A_1x\), \(f_2x=1\). Alors on aura
\[\psi x=\int\frac{(A_0+A_1x)dx}{\sqrt{\alpha_0+\alpha_1x+\cdots+\alpha_5x^5+\alpha_6x^6}}\]
et
\[\pm\psi x_1\pm\psi x_2\pm\psi x_3\pm\ldots\pm\psi x_\alpha=\pm\psi z_1\pm\psi z_2+C.\]

2\textsuperscript{o} Lorsque \(\varphi_0x=1\), \(\varphi_1x=\alpha_0+\alpha_1x+\alpha_2x^2+\alpha_3x^3+\alpha_4x^4+\alpha_5x^5=\varphi x\), \(v_0x=a_0+a_1x+a_2x^2\), \(v_1x=1\).

Alors on trouvera facilement
\[v_0x=\mp\frac{(x-x_2)(x-x_3)}{(x_1-x_2)(x_1-x_3)}\sqrt{\varphi x_1}\mp\frac{(x-x_1)(x-x_3)}{(x_2-x_1)(x_2-x_3)}\sqrt{\varphi x_2}\mp\frac{(x-x_1)(x-x_2)}{(x_3-x_1)(x_3-x_2)}\sqrt{\varphi x_3}\]
et
\[\begin{aligned} &\pm\psi x_1\pm\psi x_2\pm\psi x_3=\pm\psi z_1\pm\psi z_2+C\\ &\qquad\qquad-\Pi\frac{fx}{f_2x\sqrt{\varphi x}}\log\frac{F_0x}{F_1x}+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{f\beta}{f_2^{(\nu)}\beta\sqrt{\varphi\beta}}\log\frac{F_0\beta}{F_1\beta}\right\}, \end{aligned}\]
où
\[\psi x=\int\frac{fx.dx}{f_2x.\sqrt{\varphi x}}\] \NFolio{I}{209}et
\[\frac{F_0x}{F_1x}=\frac{\frac{\pm\sqrt{\varphi x_1}}{(x_1-x)(x_1-x_2)(x_1-x_3)}+\frac{\pm\sqrt{\varphi x_2}}{(x_2-x)(x_2-x_1)(x_2-x_3)}+\frac{\pm\sqrt{\varphi x_3}}{(x_3-x)(x_3-x_1)(x_3-x_2)}+\frac{\sqrt{\varphi x}}{(x-x_1)(x-x_2)(x-x_3)}}{\frac{\pm\sqrt{\varphi x_1}}{(x_1-x)(x_1-x_2)(x_1-x_3)}+\frac{\pm\sqrt{\varphi x_2}}{(x_2-x)(x_2-x_1)(x_2-x_3)}+\frac{\pm\sqrt{\varphi x_3}}{(x_3-x)(x_3-x_1)(x_3-x_2)}-\frac{\sqrt{\varphi x}}{(x-x_1)(x-x_2)(x-x_3)}};\]
\(z_1\) et \(z_2\) sont les racines de l'équation
\[\frac{(v_0z)^2-\varphi z}{(z-x_1)(z-x_2)(z-x_3)}=0.\]

En faisant dans la formule générale (202) \(v_1=1\), on aura
\[v_0x=\left\{\begin{aligned} &-\omega_1\frac{(x-x_2)\cdots(x-x_\alpha)}{(x_1-x_2)\cdots(x_1-x_\alpha)}\sqrt{\frac{\varphi_1x_1}{\varphi_0x_1}}-\omega_2\frac{(x-x_1)(x-x_3)\cdots(x-x_\alpha)}{(x_2-x_1)(x_2-x_3)\cdots(x_2-x_\alpha)}\sqrt{\frac{\varphi_1x_2}{\varphi_0x_2}}\\ &\qquad\qquad-\cdots-\omega_\alpha\frac{(x-x_1)\cdots(x-x_{\alpha-1})}{(x_\alpha-x_1)\cdots(x_\alpha-x_{\alpha-1})}\sqrt{\frac{\varphi_1x_\alpha}{\varphi_0x_\alpha}}, \end{aligned}\right.\]
et d'après cela
\[\sum\omega\psi x+\sum\pi\psi z=\left\{\begin{aligned} &C-\Pi\left(\frac{fx}{f_2x.\sqrt{\varphi_0x.\varphi_1x}}\log\frac{F_0x}{F_1x}\right)\\ &+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{f\beta}{f_2^{(\nu)}\beta.\sqrt{\varphi_0\beta.\varphi_1\beta}}\log\frac{F_0\beta}{F_1\beta}\right), \end{aligned}\right.\]
où
\[F_0x=\left\{\begin{aligned} &\frac{\omega_1\sqrt{\frac{\varphi_1x_1}{\varphi_0x_1}}}{(x_1-x)(x_1-x_2)\cdots(x_1-x_\alpha)}+\frac{\omega_2\sqrt{\frac{\varphi_1x_2}{\varphi_0x_2}}}{(x_2-x)(x_2-x_1)\cdots(x_2-x_\alpha)}+\cdots\\ +&\frac{\omega_\alpha\sqrt{\frac{\varphi_1x_\alpha}{\varphi_0x_\alpha}}}{(x_\alpha-x)(x_\alpha-x_1)\cdots(x_\alpha-x_{\alpha-1})}+\frac{\sqrt{\frac{\varphi_1x}{\varphi_0x}}}{(x-x_1)(x-x_2)\cdots(x-x_\alpha)}, \end{aligned}\right.\]
\[F_1x=\left\{\begin{aligned} &\frac{\omega_1\sqrt{\frac{\varphi_1x_1}{\varphi_0x_1}}}{(x_1-x)(x_1-x_2)\cdots(x_1-x_\alpha)}+\frac{\omega_2\sqrt{\frac{\varphi_1x_2}{\varphi_0x_2}}}{(x_2-x)(x_2-x_1)\cdots(x_2-x_\alpha)}+\cdots\\ +&\frac{\omega_\alpha\sqrt{\frac{\varphi_1x_\alpha}{\varphi_0x_\alpha}}}{(x_\alpha-x)(x_\alpha-x_1)\cdots(x_\alpha-x_{\alpha-1})}-\frac{\sqrt{\frac{\varphi_1x}{\varphi_0x}}}{(x-x_1)(x-x_2)\cdots(x-x_\alpha)}; \end{aligned}\right.\]
\(z_1\), \(z_2\), \(\ldots z_\theta\) sont les racines de l'équation
\[\frac{v_0^2.\varphi_0z-\varphi_1z}{(z-x_1)(z-x_2)\cdots(z-x_\alpha)}=0.\]

En faisant dans la même formule générale \(f_2x=1\), on aura
\[\sum\omega\psi x+\sum\pi\psi z=C-\Pi\left(\frac{fx}{\sqrt{\varphi_0x.\varphi_1x}}\log\frac{v_0x\sqrt{\varphi_0x}+v_1x\sqrt{\varphi_1x}}{v_0x\sqrt{\varphi_0x}-v_1x\sqrt{\varphi_1x}}\right),\] \NFolio{I}{210}où
\[\psi x=\int\frac{fx.dx}{\sqrt{\varphi_0x.\varphi_1x}}.\]
Si \(fx\) est du \((m-2)\)\textsuperscript{e} degré, on aura
\[\sum\omega\psi x+\sum\pi\psi z=C;\]
Si l'on fait \(f_2x=x-\beta\), \(fx=1\), on aura
\[\sum\omega\psi x+\sum\pi\psi z=C+\frac{1}{\sqrt{\varphi_0\beta.\varphi_1\beta}}\log\frac{v_0\beta\sqrt{\varphi_0\beta}+v_1\beta\sqrt{\varphi_1\beta}}{v_0\beta\sqrt{\varphi_0\beta}-v_1\beta\sqrt{\varphi_1\beta}},\]
où
\[\psi x=\int\frac{dx}{(x-\beta)\sqrt{\varphi_0x.\varphi_1x}}.\]

C) Soit en troisième lieu \(n=3\), \(R=r_1^{\frac{1}{3}}r_2^{\frac{2}{3}}\), \(\alpha_1=0\), \(\alpha_2=0\).

Alors on aura
\[\begin{gathered} s_0=1,\quad s_1=r_1^{\frac{1}{3}}r_2^{\frac{2}{3}},\quad s_2=r_1^{\frac{2}{3}}r_2^{\frac{1}{3}},\quad R^{(0)}=s_0,\quad R^{(1)}=s_1,\quad R^{(2)}=s_2,\\ \theta'(x,0)=v_0+v_1r_1^{\frac{1}{3}}r_2^{\frac{2}{3}}+v_2r_1^{\frac{2}{3}}r_2^{\frac{1}{3}},\\ \theta'(x,1)=v_0+\omega v_1r_1^{\frac{1}{3}}r_2^{\frac{2}{3}}+\omega^2v_2r_1^{\frac{2}{3}}r_2^{\frac{1}{3}},\\ \theta'(x,2)=v_0+\omega^2v_1r_1^{\frac{1}{3}}r_2^{\frac{2}{3}}+\omega v_2r_1^{\frac{2}{3}}r_2^{\frac{1}{3}},\\ \varphi x=\log\theta'(x,0)+\omega^m\log\theta'(x,1)+\omega^{2m}\Sic{M0130}\log\theta'(x,2),\\ \theta'(x,0)\theta'(x,1)\theta'(x,2)=v_0^3+v_1^3r_1r_2^2+v_2^3r_1^2r_2-3v_0v_1v_2r_1r_2. \end{gathered}\]

En faisant donc \(m=1\), \(r_1=\varphi_0x\), \(r_2=\varphi_1x\), \(v_0=v_0(x)\), \(v_1=v_1(x)\), \(v_2=v_2(x)\), la formule (179) deviendra
\[\begin{aligned} &\sum\omega\psi x+\sum\pi\psi z\\ &\quad=C-\Pi\frac{fx}{f_2x.(\varphi_0x)^{\frac{1}{3}}(\varphi_1x)^{\frac{2}{3}}}[\log(F_0x)+\omega\log(F_1x)+\omega^2\Sic{XI_210}\log(F_2x)]\\ &+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{f\beta}{f_2^{(\nu)}\beta.(\varphi_0\beta)^{\frac{1}{3}}(\varphi_1\beta)^{\frac{2}{3}}}[\log(F_0\beta)+\omega\log(F_1\beta)+\omega^2\log(F_2\beta)]\right\}, \end{aligned}\]
où
\[\psi x=\int\frac{fx.dx}{f_2x.(\varphi_0x)^{\frac{1}{3}}(\varphi_1x)^{\frac{2}{3}}},\] \NFolio{I}{211}\[\begin{aligned} F_0x&=v_0(x)+v_1(x)(\varphi_0x)^{\frac{1}{3}}(\varphi_1x)^{\frac{2}{3}}+v_2(x)(\varphi_0x)^{\frac{2}{3}}(\varphi_1x)^{\frac{1}{3}},\\ F_1x&=v_0(x)+\omega v_1(x)(\varphi_0x)^{\frac{1}{3}}(\varphi_1x)^{\frac{2}{3}}+\omega^2v_2(x)(\varphi_0x)^{\frac{2}{3}}(\varphi_1x)^{\frac{1}{3}},\\ F_2x&=v_0(x)+\omega^2v_1(x)(\varphi_0x)^{\frac{1}{3}}(\varphi_1x)^{\frac{2}{3}}+\omega v_2(x)(\varphi_0x)^{\frac{2}{3}}(\varphi_1x)^{\frac{1}{3}}. \end{aligned}\]
Pour les mêmes valeurs de \(x_1\), \(x_2\), \(x_3\), \(\ldots z_1\), \(z_2\), \(\ldots F_0x\), \(F_1x\), \(F_2x\), on aura aussi
\[\begin{aligned} &\quad\sum\omega\psi x+\sum\pi\psi z\Sic{L06}=\\ &\qquad C-\Pi\frac{fx}{f_2x.(\varphi_0x)^{\frac{2}{3}}(\varphi_1x)^{\frac{1}{3}}}[\log(F_0x)+\omega^2\log(F_1x)+\omega\Sic{XI_211}\log(F_2x)]\\ &+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{f\beta}{f_2^{(\nu)}\beta.(\varphi_0\beta)^{\frac{2}{3}}(\varphi_1\beta)^{\frac{1}{3}}}[\log(F_0\beta)+\omega^2\log(F_1\beta)+\omega\log(F_2\beta)]\right\}. \end{aligned}\]

Les fonctions \(z_1\), \(z_2\), \(\ldots z_\theta\), sont les racines de l'équation
\[\frac{[v_0(z)]^3+[v_1(z)]^3\varphi_0z(\varphi_1z)^2+[v_2(z)]^3(\varphi_0z)^2(\varphi_1z)-3v_0(z).v_1(z).v_2(z).\varphi_0z.\varphi_1z}{(z-x_1)(z-x_2)(z-x_3)\cdots(z-x_{\alpha-1})(z-x_\alpha)}=0.\]

D'après l'équation (172), la plus petite valeur sera
\[\theta=hr_1+hr_2+1-\frac{3+n'}{2};\]
en remarquant que \(k_1=1\), \(k_2=1\), \(n'\) est le plus grand commun diviseur de \(3\) et \(hr_1+2hr_2\).

Soit d'abord \(hr_1+2hr_2=3m\), on aura \(n'=3\) et \(\theta=h(\varphi_0x.\varphi_1x)-2\).

Si \(hr_1+2hr_2=3m-1\) ou \(3m-2\), on aura \(n'=1\), et par suite \(\theta=h(\varphi_0x.\varphi_1x)-1\).

Ainsi, par exemple, on aura pour
\[\begin{aligned} h(\varphi_0x.\varphi_1x)&=1, 2, 3, 4, 5, 6\ldots\\ \theta&=0, 1, 2, 3, 4, 5\ldots\quad\text{lorsque}\quad h\varphi_0x+2h\varphi_1x=3m\pm1\\ \text{et}\quad \theta&=\phantom{0, }0, 1, 2, 3, 4\ldots\quad\text{lorsque}\quad h\varphi_0x+2h\varphi_1x=3m. \end{aligned}\]

\PaperStart{I-13}{2}{I, XIII. La racine commune à deux équations}{1}
\NFolio{I}{212}\PaperNo{XIII.}
\PaperTitle{RECHERCHE DE LA QUANTITÉ QUI SATISFAIT A LA FOIS A DEUX ÉQUATIONS ALGÉBRIQUES DONNÉES.}
\ShortRule
\Center{Annales de Mathématiques pures et appliquées rédigées par M. \emph{J. D. Gergonne}, t. XVII, Paris 1827.}
\ShortRule
Lorsqu'une quantité satisfait, à la fois, à deux équations algébriques données, ces deux équations ont un facteur commun du premier degré. En supposant quelles\Sic{M0131} n'ont pas d'autre facteur commun que celui-là, on peut toujours, comme l'on sait, exprimer rationnellement l'inconnue en fonction des coefficiens des deux équations. On y parvient d'ordinaire à l'aide de l'élimination; mais je vais faire voir, dans ce qui va suivre, que, dans tous les cas, on peut calculer immédiatement la valeur de l'inconnue, ou, plus généralement encore, la valeur d'une fonction rationnelle quelconque de cette inconnue.

Soient
\[\varphi y=p_0+p_1y+p_2y^2+\cdots+p_{m-1}y^{m-1}+y^m=0,\tag{1}\]
\[\psi y=q_0+q_1y+q_2y^2+\cdots+q_{n-1}y^{n-1}+y^n=0,\tag{2}\]
les deux équations proposées, la première du \(m\)\textsuperscript{ième} et l'autre du \(n\)\textsuperscript{ième} degré.

Désignons les \(n\) racines de (2) par \(y\), \(y_1\), \(y_2\), \(\ldots y_{n-1}\); en les substituant tour à tour dans (1), on aura les \(n\) fonctions
\[\varphi y,\quad\varphi y_1,\quad\varphi y_2,\ldots\varphi y_{n-1}.\tag{3}\]

\NFolio{I}{213}Soient
\[\left\{\begin{aligned} R&=\varphi y_1.\varphi y_2.\varphi y_3\ldots\varphi y_{n-2}.\varphi y_{n-1},\\ R_1&=\varphi y.\varphi y_2.\varphi y_3\ldots\varphi y_{n-2}.\varphi y_{n-1},\\ R_2&=\varphi y.\varphi y_1.\varphi y_3\ldots\varphi y_{n-2}.\varphi y_{n-1},\\ &\Dots\\ R_{n-2}&=\varphi y.\varphi y_1.\varphi y_2\ldots\varphi y_{n-3}.\varphi y_{n-1},\\ R_{n-1}&=\varphi y.\varphi y_1.\varphi y_2\ldots\varphi y_{n-3}.\varphi y_{n-2}. \end{aligned}\right.\tag{4}\]

Cela posé, soit \(fy\) la fonction rationnelle de \(y\) dont on veut déterminer la valeur, et désignons par \(\theta y\) une autre fonction rationnelle quelconque de \(y\). On aura l'équation identique
\[fy.\theta y.R=fy.\theta y.R.\tag{5}\]

Maintenant, ayant \(\varphi y=0\), on aura
\[R_1=0,\quad R_2=0,\quad R_3=0,\ldots R_{n-1}=0,\]
et, par suite,
\[tR+t_1R_1+t_2R_2+t_3R_3+\cdots+t_{n-2}R_{n-2}+t_{n-1}R_{n-1}=tR,\]
où \(t\), \(t_1\), \(t_2\), \(\ldots t_{n-2}\), \(t_{n-1}\) sont des quantités quelconques.

En faisant donc d'abord
\[t=\theta y,\quad t_1=\theta y_1,\quad t_2=\theta y_2,\ldots t_{n-1}=\theta y_{n-1},\]
et ensuite
\[t=fy.\theta y,\quad t_1=fy_1.\theta y_1,\quad t_2=fy_2.\theta y_2,\ldots t_{n-1}=fy_{n-1}.\theta y_{n-1},\]
on obtiendra les deux équations
\[\left\{\begin{aligned} \theta y.R&=\theta y.R+\theta y_1.R_1+\theta y_2.R_2+\cdots+\theta y_{n-1}.R_{n-1},\\ fy.\theta y.R&=fy.\theta y.R+fy_1.\theta y_1.R_1+fy_2.\theta y_2.R_2+\cdots\\ &\quad+fy_{n-1}.\theta y_{n-1}.R_{n-1}; \end{aligned}\right.\tag{6}\]
par là, l'équation (5) deviendra
\[\begin{aligned} &fy(\theta y.R+\theta y_1.R_1+\theta y_2.R_2+\cdots+\theta y_{n-1}.R_{n-1})\\ &\quad=\theta y.fy.R+\theta y_1.fy_1.R_1+\theta y_2.fy_2.R_2+\cdots+\theta y_{n-1}.fy_{n-1}.R_{n-1}; \end{aligned}\]
équation qui, en posant, pour abréger,
\[\left\{\begin{aligned} &\theta y.R+\theta y_1.R_1+\theta y_2.R_2+\cdots+\theta y_{n-1}.R_{n-1}=\sum\theta y.R,\\ &fy.\theta y.R+fy_1.\theta y_1.R_1+fy_2.\theta y_2.R_2+\cdots\\ &\quad+fy_{n-1}.\theta y_{n-1}.R_{n-1}=\sum fy.\theta y.R, \end{aligned}\right.\tag{7}\] \NFolio{I}{214}deviendra
\[fy\sum\theta y.R=\sum fy.\theta y.R,\]
et de là
\[fy=\frac{\sum fy.\theta y.R}{\sum\theta y.R}.\tag{8}\]

Maintenant il est clair que le numérateur et le dénominateur de cette valeur de \(fy\) sont des fonctions rationnelles et symétriques des racines \(y\), \(y_1\), \(y_2\), \(y_3\), \(\ldots y_{n-1}\); on peut donc en vertu des formules connues, les exprimer rationnellement par les coefficiens des équations (1) et (2). Il en est donc de même de la fonction \(fy\).

La fonction rationnelle \(\theta y\) étant arbitraire, on peut en disposer pour simplifier l'expression de \(fy\). Pour cela, soit
\[fy=\frac{Fy}{\chi y},\]
où \(Fy\) et \(\chi y\) sont deux fonctions entières; on aura, en substituant,
\[\frac{Fy}{\chi y}=\frac{\sum\frac{Fy.\theta y.R}{\chi(y)}}{\sum\theta y.R};\]
si donc on suppose \(\theta y=\chi y\), on aura
\[\frac{Fy}{\chi y}=\frac{\sum Fy.R}{\sum\chi y.R};\tag{9}\]
et alors le numérateur et le dénominateur de cette fonction seront des fonctions entières des coefficiens des équations proposées.

Si \(\chi y=1\), on aura, pour une fonction entière quelconque \(Fy\),
\[Fy=\frac{\sum Fy.R}{\sum R};\tag{10}\]
ou bien
\[Fy=\frac{Fy.R+Fy_1.R_1+Fy_2.R_2+\cdots+Fy_{n-1}.R_{n-1}}{R+R_1+R_2+\cdots+R_{n-1}}.\]
Mais on peut encore simplifier beaucoup l'expression de \(Fy\) de la manière suivante:

Désignons par \(\psi'y\) la dérivée de \(\psi y\), par rapport à \(y\), et faisons
\[\theta y=\frac{1}{\psi'y},\]
l'équation (8) donnera \NFolio{I}{215}\[Fy=\frac{\sum\frac{FyR}{\psi'y}}{\sum\frac{R}{\psi'y}}.\tag{11}\]
Cela posé, on peut d'abord exprimer \(R\) par une fonction entière de \(y\). En effet, si l'on fait
\[(z-y_1)(z-y_2)\cdots(z-y_{n-1})=z^{n-1}+v_{n-2}z^{n-2}+v_{n-3}z^{n-3}+\cdots+v_0=0,\]
on peut transformer \(R\), qui est une fonction entière et symétrique de \(y_1\), \(y_2\), \(y_3\), \(\ldots y_{n-1}\), en fonction entière des coefficiens \(v_0\), \(v_1\), \(v_2\), \(\ldots v_{n-2}\).

Maintenant, on a
\[\begin{aligned} &\Sic{M0133}v_0+v_1z+v_2z^2+\cdots+v_{n-2}z^{n-2}+z^{n-1})(z-y)\\ &\quad=q_0+q_1z+q_2z^2+\cdots+q_{n-1}z^{n-1}+z^n=z^n+(v_{n-2}-y)z^{n-1}\\ &\quad\quad+(v_{n-3}-yv_{n-2})z^{n-2}+(v_{n-4}-yv_{n-3})z^{n-3}+\cdots \end{aligned}\]
donc
\[\begin{aligned} v_{n-2}&=q_{n-1}+y,\\ v_{n-3}&=q_{n-2}+y.v_{n-2},\\ v_{n-4}&=q_{n-3}+y.v_{n-3},\\ &\Dots \end{aligned}\]
d'où il suit que \(v_0\), \(v_1\), \(v_2\), \(\ldots v_{n-2}\) sont des fonctions entières de \(y\); la fonction \(R\) l'est donc aussi; elle est donc de la forme
\[R=\varrho_0+\varrho_1y+\varrho_2y^2+\varrho_3y^3+\cdots+\varrho_\mu y^\mu,\tag{12}\]
où il est évident que \(\varrho_0\), \(\varrho_1\), \(\varrho_2\), \(\ldots\varrho_\mu\) seront des fonctions \emph{entières} des coefficiens des équations (1) et (2).

La fonction \(R\) sera d'un degré supérieur à \(n-1\); mais il est clair qu'on peut, en vertu de l'équation (2), en éliminer toutes les puissances de \(y\) supérieures à la \((n-1)\)\textsuperscript{ième}, et de cette manière mettre \(R\) sous la forme
\[R=\varrho_0+\varrho_1y+\varrho_2y^2+\varrho_3y^3+\cdots+\varrho_{n-1}y^{n-1},\]
où \(\varrho_0\), \(\varrho_1\), \(\varrho_2\), \(\ldots\varrho_{n-1}\) sont toujours des fonctions entières de \(p_0\), \(p_1\), \(p_2\), \(\ldots p_{m-1}\), \(q_0\), \(q_1\), \(q_2\), \(\ldots q_{n-1}\).

En multipliant \(R\) par la fonction entière \(Fy\) on aura la fonction \(Fy.R\), qui est de même une fonction entière de \(y\). On peut donc la mettre sous la même forme que \(R\), c'est-à-dire qu'on peut poser
\[Fy.R=t_0+t_1y+t_2y^2+t_3y^3+\cdots+t_{n-1}y^{n-1},\tag{13}\] \NFolio{I}{216}\(t_0\), \(t_1\), \(t_2\), \(\ldots t_{n-1}\) étant encore des fonctions entières de \(p_0\), \(p_1\), \(p_2\ldots p_{m-1}\), \(q_0\), \(q_1\), \(q_2\), \(\ldots q_{n-1}\).

Dès que \(R\) sera déterminé par l'équation (12), il est clair qu'on aura
\[\begin{aligned} R_1&=\varrho_0+\varrho_1y_1+\varrho_2y_1^2+\varrho_3y_1^3+\cdots+\varrho_{n-1}y_1^{n-1},\\ R_2&=\varrho_0+\varrho_1y_2+\varrho_2y_2^2+\varrho_3y_2^3+\cdots+\varrho_{n-1}y_2^{n-1},\\ &\Dots\\ R_{n-1}&=\varrho_0+\varrho_1y_{n-1}+\varrho_2y_{n-1}^2+\varrho_3y_{n-1}^3+\cdots+\varrho_{n-1}y_{n-1}^{n-1}. \end{aligned}\]
On aura de même
\[\begin{aligned} Fy_1.R_1&=t_0+t_1y_1+t_2y_1^2+t_3y_1^3+\cdots+t_{n-1}y_1^{n-1},\\ Fy_2.R_2&=t_0+t_1y_2+t_2y_2^2+t_3y_2^3+\cdots+t_{n-1}y_2^{n-1},\\ &\Dots\\ Fy_{n-1}.R_{n-1}&=t_0+t_1y_{n-1}+t_2y_{n-1}^2+t_3y_{n-1}^3+\cdots+\mathrm{t}\Sic{U0135}_{n-1}y_{n-1}^{n-1}. \end{aligned}\]
Maintenant je dis qu'on aura
\[Fy=\frac{t_{n-1}}{\varrho_{n-1}}.\]
En effet, on a d'abord
\[\sum\frac{R}{\psi'y}=\frac{R}{\psi'y}+\frac{R_1}{\psi'y_1}+\frac{R_2}{\psi'y_2}+\cdots+\frac{R_{n-1}}{\psi'y_{n-1}};\]
donc, en substituant les valeurs de \(R\), \(R_1\), \(R_2\), \(\ldots R_{n-1}\),
\[\begin{aligned} \sum\frac{R}{\psi'y}=&\varrho_0\left(\frac{1}{\psi'y}+\frac{1}{\psi'y_1}+\frac{1}{\psi'y_2}+\cdots+\frac{1}{\psi'y_{n-1}}\right)\\ &+\varrho_1\left(\frac{y}{\psi'y}+\frac{y_1}{\psi'y_1}+\frac{y_2}{\psi'y_2}+\cdots+\frac{y_{n-1}}{\psi'y_{n-1}}\right)\\ &+\varrho_2\left(\frac{y^2}{\psi'y}+\frac{y_1^2}{\psi'y_1}+\frac{y_2^2}{\psi'y_2}+\cdots+\frac{y_{n-1}^2}{\psi'y_{n-1}}\right)\\ &+\Dots\\ &+\varrho_{n-1}\left(\frac{y^{n-1}}{\psi'y}+\frac{y_1^{n-1}}{\psi'y_1}+\frac{y_2^{n-1}}{\psi'y_2}+\cdots+\frac{y_{n-1}^{n-1}}{\psi'y_{n-1}}\right). \end{aligned}\]

Or, \(y\), \(y_1\), \(y_2\), \(\ldots y_{n-1}\), étant les racines de l'équation (2) on a
\[\begin{aligned} \psi'y&=(y-y_1)(y-y_2)(y-y_3)\cdots(y-y_{n-1}),\\ \psi'y_1&=(y_1-y)(y_1-y_2)(y_1-y_3)\cdots(y_1-y_{n-1}),\\ \psi'y_2&=(y_2-y)(y_2-y_1)(y_2-y_3)\cdots(y_2-y_{n-1}),\\ &\Dots \end{aligned}\] \NFolio{I}{217}\[\psi'y_{n-1}=(y_{n-1}-y)(y_{n-1}-y_1)(y_{n-1}-y_2)\cdots(y_{n-1}-y_{n-2});\]
donc, d'après une formule connue, les coefficiens de \(\varrho_0\), \(\varrho_1\), \(\varrho_2\), \(\ldots\varrho_{n-1}\), dans l'expression de \(\sum\frac{R}{\psi'y}\), s'évanouiront tous, excepté celui de \(\varrho_{n-1}\), qui se réduira à l'unité; on aura donc
\[\sum\frac{R}{\psi'y}=\varrho_{n-1}.\]
On prouvera exactement de la même manière que
\[\sum\frac{R.Fy}{\psi'y}=t_{n-1};\]
donc, en vertu de l'équation (11),
\[Fy=\frac{t_{n-1}}{\varrho_{n-1}},\]
ou bien, en écrivant \(t\) et \(\varrho\), au lieu de \(t_{n-1}\) et \(\varrho_{n-1}\),
\[Fy=\frac{t}{\varrho}.\tag{14}\]

Soit maintenant \(F'y\) une autre fonction entière de \(y\); en supposant
\[F'y.R=t'y^{n-1}+t_{n-2}'y^{n-2}+t_{n-3}'y^{n-3}+\cdots+t_1'y+t_0',\tag{15}\]
\(t'\), \(t_{n-2}'\), \(t_{n-3}'\), \(\ldots t_0'\) étant des fonctions entières des quantités \(p_0\), \(p_1\), \(p_2\), \(\ldots p_{m-1}\), \(q_0\), \(q_1\), \(q_2\), \(\ldots q_{n-1}\), on aura
\[F'y=\frac{t'}{\varrho};\tag{16}\]
d'où, en comparant (14) à (16),
\[\frac{Fy}{F'y}=\frac{t}{t'}.\tag{17}\]
Ainsi on aura la valeur d'une fonction rationnelle quelconque \(\frac{Fy}{F'y}\) par le développement des deux fonctions
\[Fy.R\quad\text{et}\quad F'y.R.\]

La formule (17) peut facilement être traduite en théorème.

Le cas le plus simple est celui où l'on cherche uniquement la valeur de \(y\). Alors on a
\[y=\frac{t}{\varrho}\]
où
\[R=\varrho y^{n-1}+\varrho'y^{n-2}+\cdots\quad\text{et}\quad Ry=ty^{n-1}+t'y^{n-2}+\cdots\]

\NFolio{I}{218}On peut exprimer \(t\) en \(\varrho\) et \(\varrho'\). En effet en substituant la valeur de \(R\), il viendra
\[Ry=\varrho y^n+\varrho'y^{n-1}+\cdots;\]
or, en vertu de l'équation (2), on a
\[y^n=-q_{n-1}y^{n-1}-q_{n-2}y^{n-2}-\cdots;\]
donc, en substituant
\[Ry=(\varrho'-\varrho q_{n-1})y^{n-1}+\cdots.\]
Dans le développement de \(Ry\), le coefficient de \(y^{n-1}\) est donc
\[\varrho'-\varrho q_{n-1}=t;\]
donc
\[y=\frac{\varrho'-\varrho q_{n-1}}{\varrho},\]
ou bien
\[y=-q_{n-1}+\frac{\varrho'}{\varrho}.\tag{18}\]
De cette manière, on n'a besoin de connaître que les coefficiens de \(y^{n-1}\) et \(y^{n-2}\) dans le développement de
\[R=\varrho y^{n-1}+\varrho'y^{n-2}+\cdots=\varphi y_1.\varphi y_2.\varphi y_3\ldots\varphi y_{n-1}.\]

\Right{Paris, le 2 novembre 1826}
\PaperStart{I-14}{2}{I, XIV. Recherches sur la série du binôme}{1}
\NFolio{I}{219}\PaperNo{XIV.}
\PaperTitle{RECHERCHES SUR LA SÉRIE \(1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\frac{m(m-1)(m-2)}{1.2.3}x^3+\cdots\)}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. I, Berlin 1826.}
\ShortRule
\Head{1.}
Si l'on fait subir au raisonnement dont on se sert en général quand il s'agit des séries infinies, un examen plus exact, on trouvera qu'il est, à tout prendre, peu satisfaisant, et que par conséquent le nombre des théorèmes, concernant les séries infinies, qui peuvent être considérés comme rigoureusement fondés, est très limité. On applique ordinairement les opérations de l'analyse aux séries infinies de la même manière que si les séries étaient finies, ce qui ne me semble pas permis sans démonstration particulière. Si par exemple on doit multiplier deux séries infinies l'une par l'autre, on pose
\[\begin{aligned} &(u_0+u_1+u_2+u_3+\cdots)(v_0+v_1+v_2+v_3+\cdots)=u_0v_0+(u_0v_1+u_1v_0)\\ &+(u_0v_2+u_1v_1+u_2v_0)+\cdots+(u_0v_n+u_1v_{n-1}+u_2v_{n-2}+\cdots+u_nv_0)+\cdots \end{aligned}\]
Cette équation est très juste lorsque les séries \(u_0+u_1+\cdots\) et \(v_0+v_1+\cdots\) sont finies. Mais si elles sont infinies, il est d'abord nécessaire qu'elles convergent, car une série divergente n'a pas de somme; ensuite la série du second membre doit de même converger. C'est seulement avec cette restriction que l'expression ci-dessus est juste; mais, si je ne me trompe, jusqu'à présent on n'y a pas eu égard. C'est ce qu'on se propose de faire dans ce mémoire. Il y a encore plusieurs opérations semblables à justifier p. ex. \NFolio{I}{220}le procédé ordinaire pour diviser une quantité par une série infinie, celui de l'élévation d'une série infinie à une puissance, celui de la détermination de son logarithme, de son sinus, de son cosinus, etc.

Un autre procédé qu'on trouve fréquemment dans l'analyse, et qui assez souvent conduit à des contradictions, c'est qu'on se sert des séries divergentes pour l'évaluation des valeurs numériques des séries. Une série divergente ne peut jamais être égale à une quantité déterminée; c'est seulement une expression jouissant de certaines propriétés qui se rapportent aux opérations auxquelles la série est soumise.

Les séries divergentes peuvent quelquefois servir avec succès de symboles pour exprimer telle ou telle proposition d'une manière abrégée; mais on ne saurait jamais les mettre à la place de quantités déterminées. Par un tel procédé on peut démontrer tout ce qu'on veut, l'impossible aussi bien que le possible.

Une des séries les plus remarquables dans l'analyse algébrique est celle-ci:
\[\begin{aligned} 1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\frac{m(m-1)(m-2)}{1.2.3}x^3+\cdots&\\ +\frac{m(m-1)(m-2)\cdots[m-(n-1)]}{1.2.3\ldots n}x^n+\cdots& \end{aligned}\]
Lorsque \(m\) est un nombre entier positif, on sait que la somme de cette série, qui dans ce cas est finie, peut s'exprimer par \((1+x)^m\). Lorsque \(m\) n'est pas un nombre entier, la série ira à l'infini, et elle sera convergente ou divergente, selon les différentes valeurs qu'on attribuera à \(m\) et à \(x\). Dans ce cas on pose de même l'équation
\[(1+x)^m=1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots,\]
mais alors l'égalité exprime seulement que les deux expressions
\[(1+x)^m \quad\text{et}\quad 1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots\]
ont certaines propriétés communes desquelles, pour certaines valeurs de \(m\) et de \(x\), dépend l'égalité numérique des expressions. On suppose que l'égalité numérique aura toujours lieu, lorsque la série est convergente; mais c'est ce qui jusqu'à présent n'est pas encore démontré. On n'a même pas examiné tous les cas où la série est convergente. Lors même \NFolio{I}{221}qu'on suppose l'existence de l'équation ci-dessus, il reste encore à chercher la valeur de \((1+x)^m\), car cette expression a en général une infinité de valeurs différentes, tandis que la série \(1+mx+\cdots\) n'en a qu'une seule.

Le but de ce mémoire est d'essayer de remplir une lacune par la solution complète du problème suivant:

”Trouver la somme de la série
\[1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\frac{m(m-1)(m-2)}{1.2.3}x^3+\cdots\]
pour toutes les valeurs réelles ou imaginaires de \(x\) et de \(m\) pour lesquelles la série est convergente.”

\Head{2.}
Nous allons d'abord établir quelques théorèmes nécessaires sur les séries. L'excellent ouvrage de M. \emph{Cauchy} ”Cours d'analyse de l'école polytechnique”, qui doit être lu par tout analyste qui aime la rigueur dans les recherches mathématiques, nous servira de guide.

\emph{Définition.} Une série quelconque
\[v_0+v_1+v_2+\cdots+v_m+\cdots\]
sera dite convergente, si pour des valeurs toujours croissantes de \(m\), la somme \(v_0+v_1+\cdots+v_m\) s'approche indéfiniment d'une certaine limite. Cette limite s'appellera \emph{la somme de la série.} Dans le cas contraire la série sera dite divergente, et elle n'a pas de somme. D'après cette définition, pour qu'une série soit convergente, il est nécessaire et il suffit que pour des valeurs toujours croissantes de \(m\), la somme \(v_m+v_{m+1}+\cdots+v_{m+n}\) s'approche indéfiniment de zéro, quelle que soit la valeur de \(n\).

Donc, dans une série convergente quelconque, le terme général \(v_m\) s'approchera indéfiniment de zéro\Fn{Pour abréger, on représentera dans ce mémoire par \(\omega\) une quantité qui peut être plus petite que toute quantité donnée.}.

\emph{Théorème} I. Si en désignant par \(\varrho_0\), \(\varrho_1\), \(\varrho_2\ldots\) une série de quantités positives, le quotient \(\frac{\varrho_{m+1}}{\varrho_m}\), pour des valeurs toujours croissantes de \(m\), s'approche indéfiniment d'une limite \(\alpha\) plus grande que 1, la série \NFolio{I}{222}\[\varepsilon_0\varrho_0+\varepsilon_1\varrho_1+\varepsilon_2\varrho_2+\cdots+\varepsilon_m\varrho_m+\cdots,\]
où \(\varepsilon_m\) est une quantité qui pour des valeurs toujours croissantes de \(m\) ne s'approche pas indéfiniment de zéro, sera nécessairement divergente.

\emph{Théorème} II. Si dans une série de quantités positives \(\varrho_0+\varrho_1+\varrho_2+\cdots+\varrho_m+\cdots\) le quotient \(\frac{\varrho_{m+1}}{\varrho_m}\), pour des valeurs toujours croissantes de \(m\), s'approche indéfiniment d'une limite \(\alpha\) plus petite que 1, la série
\[\varepsilon_0\varrho_0+\varepsilon_1\varrho_1+\varepsilon_2\varrho_2+\cdots+\varepsilon_m\varrho_m+\cdots,\]
où \(\varepsilon_0\), \(\varepsilon_1\), \(\varepsilon_2\) etc. sont des quantités qui ne surpassent pas l'unité, sera nécessairement convergente.

En effet, d'après la supposition, on peut toujours prendre \(m\) assez grand pour que \(\varrho_{m+1}<\alpha\varrho_m\), \(\varrho_{m+2}<\alpha\varrho_{m+1}\), \(\ldots\varrho_{m+n}<\alpha\varrho_{m+n-1}\). Il suit de là que \(\varrho_{m+k}<\alpha^k\varrho_m\) et par suite
\[\varrho_m+\varrho_{m+1}+\cdots+\varrho_{m+n}<\varrho_m(1+\alpha+\alpha^2+\cdots+\alpha^n)<\frac{\varrho_m}{1-\alpha},\]
donc, à plus forte raison
\[\varepsilon_m\varrho_m+\varepsilon_{m+1}\varrho_{m+1}+\cdots+\varepsilon_{m+n}\varrho_{m+n}<\frac{\varrho_m}{1-\alpha}.\]

Or, puisque \(\varrho_{m+k}<\alpha^k\varrho_m\) et \(\alpha<1\), il est clair que \(\varrho_m\) et par conséquent la somme
\[\varepsilon_m\varrho_m+\varepsilon_{m+1}\varrho_{m+1}+\cdots+\varepsilon_{m+n}\varrho_{m+n}\]
aura zéro pour limite. La série ci-dessus est donc convergente.

\emph{Théorème} III. En désignant par \(t_0\), \(t_1\), \(t_2\), \(\ldots t_m\ldots\) une série de quantités quelconques, si \(p_m=t_0+t_1+t_2+\cdots+t_m\) est toujours moindre qu'une quantité déterminée \(\delta\), on aura
\[r=\varepsilon_0t_0+\varepsilon_1t_1+\varepsilon_2t_2+\cdots+\varepsilon_mt_m<\delta\varepsilon_0,\]
où \(\varepsilon_0\), \(\varepsilon_1\), \(\varepsilon_2\ldots\) sont des quantités positives décroissantes.

En effet, on a
\[t_0=p_0,\quad t_1=p_1-p_0,\quad t_2=p_2-p_1\quad\text{etc.}\]
donc
\[r=\varepsilon_0p_0+\varepsilon_1(p_1-p_0)+\varepsilon_2(p_2-p_1)+\cdots+\varepsilon_m(p_m-p_{m-1}),\]
ou bien
\[r=p_0(\varepsilon_0-\varepsilon_1)+p_1(\varepsilon_1-\varepsilon_2)+\cdots+p_{m-1}(\varepsilon_{m-1}-\varepsilon_m)+p_m\varepsilon_m.\] \NFolio{I}{223}Or les différences \(\varepsilon_0-\varepsilon_1\), \(\varepsilon_1-\varepsilon_2\), \(\ldots\) étant positives, la quantité \(r\) sera évidemment moindre que \(\delta\varepsilon_0\).

\emph{Définition.} Une fonction \(fx\) sera dite \emph{fonction continue} de \(x\) entre les limites \(x=a\) et \(x=b\), si pour une valeur quelconque de \(x\) comprise entre ces limites, la quantité \(f(x-\beta)\), pour des valeurs toujours décroissantes de \(\beta\), s'approche indéfiniment de la limite \(fx\).

\emph{Théorème} IV. Si la série
\[f\alpha=v_0+v_1\alpha+v_2\alpha^2+\cdots+v_m\alpha^m+\cdots\]
est convergente pour une certaine valeur \(\delta\) de \(\alpha\), elle sera aussi convergente pour toute valeur moindre que \(\delta\), et, pour des valeurs toujours décroissantes de \(\beta\), la fonction \(f(\alpha-\beta)\) s'approchera indéfiniment de la limite \(f\alpha\), en supposant que \(\alpha\) soit égal ou inférieur à \(\delta\).

Soit
\[\begin{gathered} v_0+v_1\alpha+\cdots+v_{m-1}\alpha^{m-1}=\varphi\alpha,\\ v_m\alpha^m+v_{m+1}\alpha^{m+1}+\cdots=\psi\alpha, \end{gathered}\]
on aura
\[\psi\alpha=\left(\frac{\alpha}{\delta}\right)^mv_m\delta^m+\left(\frac{\alpha}{\delta}\right)^{m+1}v_{m+1}\delta^{m+1}+\cdots;\]
donc, d'après le théorème III, \(\psi\alpha<\left(\frac{\alpha}{\delta}\right)^mp\), \(p\) désignant la plus grande des quantités \(v_m\delta^m\), \(v_m\delta^m+v_{m+1}\delta^{m+1}\), \(v_m\delta^m+v_{m+1}\delta^{m+1}+v_{m+2}\delta^{m+2}\) etc. On pourra donc pour toute valeur de \(\alpha\), égale ou inférieure à \(\delta\), prendre \(m\) assez grand pour qu'on ait
\[\psi\alpha=\omega.\]
Or \(f\alpha=\varphi\alpha+\psi\alpha\), donc \(f\alpha-f(\alpha-\beta)=\varphi\alpha-\varphi(\alpha-\beta)+\omega\).

De plus, \(\varphi\alpha\) étant une fonction entière de \(\alpha\), on peut prendre \(\beta\) assez petit pour que
\[\varphi\alpha-\varphi(\alpha-\beta)=\omega;\]
donc on a de même
\[f\alpha-f(\alpha-\beta)=\omega,\]
ce qu'il fallait démontrer.

\emph{Théorème} V. Soit
\[v_0+v_1\delta+v_2\delta^2+\cdots\]
une série convergente, dans laquelle \(v_0\), \(v_1\), \(v_2\ldots\) sont des fonctions continues \NFolio{I}{224}d'une même quantité variable \(x\) entre les limites \(x=a\) et \(x=b\), la série
\[fx=v_0+v_1\alpha+v_2\alpha^2+\cdots,\]
où \(\alpha<\delta\), sera convergente et fonction continue de \(x\) entre les mêmes limites.

Il est déjà démontré que la série \(fx\) est convergente. On peut démontrer comme il suit, que la fonction \(fx\) est continue.

Soit
\[\begin{gathered} v_0+v_1\alpha+\cdots+v_{m-1}\alpha^{m-1}=\varphi x,\\ v_m\alpha^m+v_{m+1}\alpha^{m+1}+\cdots=\psi x, \end{gathered}\]
on aura
\[fx=\varphi x+\psi x.\]
Or
\[\psi x=\left(\frac{\alpha}{\delta}\right)^mv_m\delta^m+\left(\frac{\alpha}{\delta}\right)^{m+1}v_{m+1}\delta^{m+1}+\left(\frac{\alpha}{\delta}\right)^{m+2}v_{m+2}\delta^{m+2}+\cdots;\]
donc en désignant par \(\theta x\) la plus grande des quantités \(v_m\delta^m\), \(v_m\delta^m+v_{m+1}\delta^{m+1}\), \(v_m\delta^m+v_{m+1}\delta^{m+1}+v_{m+2}\delta^{m+2}\) etc., on aura en vertu du théorème III:
\[\psi x<\left(\frac{\alpha}{\delta}\right)^m\theta x.\]
Il s'ensuit qu'on peut prendre \(m\) assez grand pour qu'on ait \(\psi x=\omega\), et que par conséquent on ait aussi
\[fx=\varphi x+\omega,\]
où \(\omega\) est moindre que toute quantité assignable.

On a de même
\[f(x-\beta)=\varphi(x-\beta)+\omega,\]
donc
\[fx-f(x-\beta)=\varphi x-\varphi(x-\beta)+\omega.\]
Or d'après la forme de \(\varphi x\) il est clair qu'on peut prendre \(\beta\) assez petit pour qu'on ait
\[\varphi x-\varphi(x-\beta)=\omega,\]
d'où l'on tire
\[fx-f(x-\beta)=\omega.\]

Donc la fonction \(fx\) est continue\Fn{Dans l'ouvrage cité de M. \emph{Cauchy} on trouve (p. 131) le théorème suivant: ”Lorsque les différens termes de la série, \(u_0+u_1+u_2+\cdots\) sont des fonctions d'une même variable \(x\), continues par rapport à cette variable dans le voisinage d'une valeur particulière pour laquelle la série est convergente, la somme \(s\) de la série est aussi, dans le voisinage de cette valeur particulière, fonction continue de \(x\).” Mais il me semble que ce théorème admet des exceptions. Par exemple la série \[\sin x-\frac{1}{2}\sin 2x+\frac{1}{3}\sin 3x-\cdots\] est discontinue pour toute valeur \((2m+1)\pi\) de \(x\), \(m\) étant un nombre entier. Il y a, comme on sait, beaucoup de séries de cette espèce.}.

\NFolio{I}{225}\emph{Théorème} VI. Lorsqu'on désigne par \(\varrho_0\), \(\varrho_1\), \(\varrho_2\) etc. \(\varrho_0'\), \(\varrho_1'\), \(\varrho_2'\) etc. les valeurs numériques des membres respectifs des deux séries convergentes
\[\begin{gathered} v_0+v_1+v_2+\cdots=p,\\ v_0'+v_1'+v_2'+\cdots=p', \end{gathered}\]
si les séries
\[\begin{gathered} \varrho_0+\varrho_1+\varrho_2+\cdots\\ \varrho_0'+\varrho_1'+\varrho_2'+\cdots \end{gathered}\]
sont de même convergentes, la série \(r_0+r_1+r_2+\cdots\), dont le terme général est,
\[r_m=v_0v_m'+v_1v'_{m-1}+v_2v'_{m-2}+\cdots+v_mv_0',\]
sera de même convergente, et aura pour somme
\[(v_0+v_1+v_2+\cdots)(v_0'+v_1'+v_2'+\cdots).\]

\emph{Démonstration.} En faisant,
\[\begin{aligned} p_m&=v_0+v_1+\cdots+v_m,\\ p_m'&=v_0'+v_1'+\cdots+v_m', \end{aligned}\]
on voit aisément que
\[\begin{aligned} r_0+r_1+r_2+\cdots+r_{2m}=p_mp_m'+[p_0v_{2m}'+p_1v'_{2m-1}+\cdots+p_{m-1}v'_{m+1}(=t)&\\ +p_0'v_{2m}+p_1'v_{2m-1}+\cdots+p'_{m-1}v_{m+1}(=t')]&. \end{aligned}\tag{a}\]

Soit
\[\begin{gathered} \varrho_0+\varrho_1+\varrho_2+\cdots=u,\\ \varrho_0'+\varrho_1'+\varrho_2'+\cdots=u', \end{gathered}\]
il est clair que, sans égard au signe, on aura,
\[\begin{aligned} t&<u(\varrho'_{2m}+\varrho'_{2m-1}+\cdots+\varrho'_{m+1})\\ t'&<u'(\varrho_{2m}+\varrho_{2m-1}+\cdots+\varrho_{m+1}). \end{aligned}\] \NFolio{I}{226}Or les séries \(\varrho_0+\varrho_1+\varrho_2+\cdots\) et \(\varrho_0'+\varrho_1'+\varrho_2'+\cdots\) étant convergentes, les quantités \(t\) et \(t'\), pour des valeurs toujours croissantes de \(m\), s'approcheront indéfiniment de la limite zéro. Donc en faisant dans l'équation (a) \(m\) infini, on aura
\[r_0+r_1+r_2+r_3+\cdots=(v_0+v_1+v_2+\cdots)(v_0'+v_1'+v_2'+\cdots).\]

Soient \(t_0\), \(t_1\), \(t_2\), \(\ldots\), \(t_0'\), \(t_1'\), \(t_2'\ldots\) deux séries de quantités positives ou négatives, dont les termes généraux s'approchent indéfiniment de zéro, il suit du théorème II que les séries \(t_0+t_1\alpha+t_2\alpha^2+\cdots\) et \(t_0'+t_1'\alpha+t_2'\alpha^2+\cdots\), où \(\alpha\) désigne une quantité inférieure à l'unité, doivent être convergentes. Il en sera de même en attribuant à chaque terme sa valeur numérique, donc en vertu du théorème précédent:
\[\left\{\begin{aligned} &\Sic{M0138}t_0+t_1\alpha+t_2\alpha^2+\cdots)(t_0'+t_1'\alpha+t_2'\alpha^2+\cdots)\\ &\quad=t_0t_0'+(t_1t_0'+t_0t_1')\alpha+(t_2t_0'+t_1t_1'+t_0t_2')\alpha^2+\cdots\\ &\quad\quad+(t_mt_0'+t_{m-1}t_1'+t_{m-2}t_2'+\cdots+t_0t_m')\alpha^m+\cdots \end{aligned}\right.\tag{b}\]
Maintenant si l'on suppose que les trois séries,
\[\begin{gathered} t_0+t_1+t_2+\cdots\\ t_0'+t_1'+t_2'+\cdots\\ t_0t_0'+(t_1t_0'+t_0t_1')+(t_2t_0'+t_1t_1'+t_0t_2')+\cdots \end{gathered}\]
soient convergentes, on trouvera, en vertu du théorème IV, en faisant dans l'équation (b) \(\alpha\) converger vers l'unité:
\[\begin{aligned} &(t_0+t_1+t_2+\cdots)(t_0'+t_1'+t_2'+\cdots)\\ &\quad=t_0t_0'+(t_1t_0'+t_0t_1')+(t_2t_0'+t_1t_1'+t_0t_2')+\cdots \end{aligned}\]

\Head{3.}
Examinons maintenant la série proposée,
\[1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots.\]
En la désignant par \(\varphi m\), et faisant pour abréger, \(1=m_0\), \(\frac{m}{1}=m_1\), \(\frac{m(m-1)}{1.2}=m_2\), et en général \(\frac{m(m-1)\ldots(m-\mu+1)}{1.2\ldots\mu}=m_\mu\), on aura \NFolio{I}{227}\[\varphi m=m_0+m_1x+m_2x^2+\cdots+m_\mu x^\mu+\cdots\tag{1}\]

Il s'agit d'abord de trouver les valeurs de \(m\) et de \(x\) pour lesquelles la série est convergente.

Les quantités \(m\) et \(x\) étant généralement imaginaires, soit\Fn{Pour abréger les formules nous écrivons partout dans ce mémoire \(i\) au lieu de \(\sqrt{-1}\). \Right{Note des éd.}}
\[x=a+bi,\quad m=k+k'i,\]
où \(a\), \(b\), \(k\), \(k'\) sont des quantités réelles. En substituant ces valeurs dans l'équation (1), elle prendra la forme
\[\varphi m=p+qi,\]
où \(p\) et \(q\) sont des séries dont les termes ont des valeurs réelles. On peut trouver ces séries de la manière suivante: Soit
\[(a^2+b^2)^{\frac{1}{2}}=\alpha,\quad \frac{a}{\alpha}=\cos\varphi,\quad \frac{b}{\alpha}=\sin\varphi,\]
l'on aura
\[x=\alpha(\cos\varphi+i\sin\varphi),\]
où \(\alpha\) et \(\varphi\) sont des quantités réelles, \(\alpha\) étant en outre positif. Si l'on fait de plus
\[\frac{m-\mu+1}{\mu}=\delta_\mu(\cos\gamma_\mu+i\sin\gamma_\mu)=\frac{k+k'i-\mu+1}{\mu},\]
on trouvera
\[\delta_\mu=\left[\left(\frac{k-\mu+1}{\mu}\right)^2+\left(\frac{k'}{\mu}\right)^2\right]^{\frac{1}{2}};\quad \cos\gamma_\mu=\frac{k-\mu+1}{\mu\delta_\mu};\quad \sin\gamma_\mu=\frac{k'}{\mu\delta_\mu}.\]
Si dans l'expression
\[\frac{m-\mu+1}{\mu}=\delta_\mu(\cos\gamma_\mu+i\sin\gamma_\mu),\]
on fait successivement \(\mu\) égal à 1, 2, 3, \(\ldots\mu\), on obtiendra \(\mu\) équations qui multipliées terme à terme donneront
\[\begin{aligned} m_\mu&=\frac{m(m-1)(m-2)\ldots(m-\mu+1)}{1.2.3\ldots\mu}\\ &=\delta_1\delta_2\delta_3\ldots\delta_\mu[\cos(\gamma_1+\gamma_2+\cdots+\gamma_\mu)+i\sin(\gamma_1+\gamma_2+\cdots+\gamma_\mu)]. \end{aligned}\]
On tire de là, en multipliant par \NFolio{I}{228}\[x^\mu=\alpha^\mu(\cos\varphi+i\sin\varphi)^\mu=\alpha^\mu(\cos\mu\varphi+i\sin\mu\varphi):\]
\[\begin{aligned} m_\mu x^\mu=\alpha^\mu\delta_1\delta_2\delta_3\ldots\delta_\mu[\cos(\mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu)&\\ +i\sin(\mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu)]&, \end{aligned}\]
ou bien en faisant pour abréger
\[\begin{gathered} \delta_1\delta_2\delta_3\ldots\delta_\mu=\lambda_\mu,\quad \mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu=\theta_\mu:\\ m_\mu x^\mu=\lambda_\mu\alpha^\mu(\cos\theta_\mu+i\sin\theta_\mu). \end{gathered}\]
L'expression (1) se change par là en celle-ci,
\[\begin{aligned} \varphi m=1+\lambda_1\alpha(\cos\theta_1+i\sin\theta_1)+\lambda_2\alpha^2(\cos\theta_2+i\sin\theta_2)&\\ +\cdots+\lambda_\mu\alpha^\mu(\cos\theta_\mu+i\sin\theta_\mu)+\cdots&, \end{aligned}\]
ou en celle-ci,
\[\begin{aligned} \varphi m=1&+\lambda_1\alpha\cos\theta_1+\lambda_2\alpha^2\cos\theta_2+\cdots+\lambda_\mu\alpha^\mu\cos\theta_\mu+\cdots\\ &+i(\lambda_1\alpha\sin\theta_1+\lambda_2\alpha^2\sin\theta_2+\cdots+\lambda_\mu\alpha^\mu\sin\theta_\mu+\cdots). \end{aligned}\]
On a donc
\[\left\{\begin{aligned} p&=1+\lambda_1\alpha\cos\theta_1+\lambda_2\alpha^2\cos\theta_2+\cdots+\lambda_\mu\alpha^\mu\cos\theta_\mu+\cdots\\ q&=\lambda_1\alpha\sin\theta_1+\lambda_2\alpha^2\sin\theta_2+\cdots+\lambda_\mu\alpha^\mu\sin\theta_\mu+\cdots \end{aligned}\right.\tag{2}\]
Or je dis que ces séries seront \emph{divergentes} ou \emph{convergentes}, selon que \(\alpha\) est \emph{supérieur} ou \emph{inférieur} à l'unité.

De l'expression de \(\lambda_\mu\) on tire \(\lambda_{\mu+1}=\delta_{\mu+1}\lambda_\mu\), donc
\[\lambda_{\mu+1}\alpha^{\mu+1}=\alpha\delta_{\mu+1}\lambda_\mu\alpha^\mu,\]
et
\[\frac{\lambda_{\mu+1}\alpha^{\mu+1}}{\lambda_\mu\alpha^\mu}=\alpha\delta_{\mu+1};\]
mais on a
\[\delta_{\mu+1}=\left[\left(\frac{k-\mu}{\mu+1}\right)^2+\left(\frac{k'}{\mu+1}\right)^2\right]^{\frac{1}{2}},\]
donc pour des valeurs toujours croissantes de \(\mu\), \(\delta_\mu\) s'approchera de la limite 1, et par suite \(\frac{\lambda_{\mu+1}\alpha^{\mu+1}}{\lambda_\mu\alpha^\mu}\) de la limite \(\alpha\). Donc en vertu des théorèmes I et II du paragraphe précédent les séries \(p\) et \(q\) seront divergentes ou convergentes, suivant que \(\alpha\) est supérieur ou inférieur à l'unité. Il en est donc de même de la série proposée \(\varphi m\).

Le cas où \(\alpha=1\), sera traité plus bas.

Comme la série \(\varphi m\) est convergente pour toute valeur de \(\alpha\) inférieure \NFolio{I}{229}à l'unité, la somme en sera une certaine fonction de \(m\) et de \(x\). On peut, comme il suit, établir une propriété de cette fonction à l'aide de laquelle on peut la trouver: On a
\[\begin{aligned} \varphi m&=m_0+m_1x+m_2x^2+\cdots+m_\mu x^\mu+\cdots,\\ \varphi n&=n_0+n_1x+n_2x^2+\cdots+n_\mu x^\mu+\cdots, \end{aligned}\]
où \(n_\mu\) désigne la valeur de \(m_\mu\) pour \(m=n\). On en conclut d'après le théorème VI:
\[\begin{aligned} \varphi m.\varphi n&=t_0t_0'+(t_0t_1'+t_1t_0')+(t_0t_2'+t_1t_1'+t_2t_0')+\cdots\\ &\quad+(t_0t_\mu'+t_1t'_{\mu-1}+t_2t'_{\mu-2}+\cdots+t_\mu t_0')+\cdots, \end{aligned}\]
où \(t_\mu=m_\mu x^\mu\), \(t_\mu'=n_\mu x^\mu\), en supposant que la série du second membre soit convergente. En substituant les valeurs de \(t_\mu\) et \(t_\mu'\), on aura
\[\begin{aligned} \varphi m.\varphi n&=m_0n_0+(m_0n_1+m_1n_0)x+(m_0n_2+m_1n_1+m_2n_0)x^2+\cdots\\ &\quad+(m_0n_\mu+m_1n_{\mu-1}+m_2n_{\mu-2}+\cdots+m_\mu n_0)x^\mu+\cdots \end{aligned}\]
Or, d'après une propriété connue de la fonction \(m_\mu\), on a
\[(m+n)_\mu=m_0n_\mu+m_1n_{\mu-1}+m_2n_{\mu-2}+\cdots+m_\mu n_0,\]
\((m+n)_\mu\) désignant la valeur de \(m_\mu\) lorsqu'on y substitue \(m+n\) pour \(m\). On aura donc par substitution
\[\varphi m.\varphi n=(m+n)_0+(m+n)_1x+(m+n)_2x^2+\cdots+(m+n)_\mu x^\mu+\cdots\]
Or d'après ce qui précède, le second membre de cette équation est une série convergente et précisément la même chose que \(\varphi(m+n)\); donc
\[\varphi m.\varphi n=\varphi(m+n).\tag{3}\]
Cette équation exprime une propriété fondamentale de la fonction \(\varphi m\). De cette propriété nous déduirons une expression de la fonction sous forme finie à l'aide des fonctions exponentielles, logarithmiques et circulaires.

Comme on l'a vu plus haut, la fonction \(\varphi m\) est de la forme \(p+qi\), \(p\) et \(q\) étant toujours réels et fonctions des quantités \(k\), \(k'\), \(\alpha\) et \(\varphi\), et \(m=k+k'i\), \(x=\alpha(\cos\varphi+i\sin\varphi)\). Soit
\[p+qi=r(\cos s+i\sin s),\]
on trouvera
\[(p^2+q^2)^{\frac{1}{2}}=r,\quad \frac{p}{r}=\cos s,\quad \frac{q}{r}=\sin s,\] \NFolio{I}{230}\(r\) étant toujours positif et \(s\) une quantité réelle. Soit
\[r=f(k,k'),\quad s=\psi(k,k'),\]
on aura
\[p+qi=\varphi(k+k'i)=f(k,k')[\cos\psi(k,k')+i\sin\psi(k,k')].\tag{3'}\]
On en tire, en mettant successivement \(l\), \(l'\) et \(k+l\), \(k'+l'\) à la place de \(k\) et \(k'\),
\[\begin{aligned} &\quad\quad\varphi(l+l'i)=f(l,l')[\cos\psi(l,l')+i\sin\psi(l,l')],\\ &\varphi[k+l+(k'+l')i]\\ &\quad=f(k+l,k'+l')[\cos\psi(k+l,k'+l')+i\sin\psi(k+l,k'+l')]. \end{aligned}\]
Or en vertu de l'équation \(\varphi m.\varphi n=\varphi(m+n)\), on a
\[\varphi[k+l+(k'+l')i]=\varphi(k+k'i)\varphi(l+l'i),\]
en faisant \(m=k+k'i\), \(n=l+l'i\). Donc en substituant, on obtient
\[\begin{aligned} &f(k+l,k'+l')[\cos\psi(k+l,k'+l')+i\sin\psi(k+l,k'+l')]\\ &\quad=f(k,k')f(l,l')[\cos(\psi(k,k')+\psi(l,l'))+i\sin(\psi(k,k')+\psi(l,l'))]. \end{aligned}\]
Cette équation donne, lorsqu'on sépare les termes réels des termes imaginaires,
\[\begin{aligned} f(k+l,k'+l')\cos\psi(k+l,k'+l')&=f(k,k')f(l,l')\cos[\psi(k,k')+\psi(l,l')],\\ f(k+l,k'+l')\sin\psi(k+l,k'+l')&=f(k,k')f(l,l')\sin[\psi(k,k')+\psi(l,l')]. \end{aligned}\]
En faisant les carrés et ajoutant les équations membre à membre, on aura
\[[f(k+l,k'+l')]^2=[f(k,k')f(l,l')]^2,\]
d'où
\[f(k+l,k'+l')=f(k,k')f(l,l').\tag{4}\]
En vertu de cette équation les précédentes se transforment en celles-ci:
\[\begin{aligned} \cos\psi(k+l,k'+l')&=\cos[\psi(k,k')+\psi(l,l')],\\ \sin\psi(k+l,k'+l')&=\sin[\psi(k,k')+\psi(l,l')], \end{aligned}\]
d'où l'on tire,
\[\psi(k+l,k'+l')=2m\pi+\psi(k,k')+\psi(l,l'),\tag{5}\]
\(m\) étant un nombre entier positif ou négatif.

Maintenant il s'agit de tirer les fonctions \(f(k,k')\) et \(\psi(k,k')\) des \NFolio{I}{231}équations (4) et (5). D'abord je dis qu'elles sont des fonctions continues de \(k\) et \(k'\) entre des limites quelconques de ces variables. En effet, d'après le théorème V, \(p\) et \(q\) sont évidemment des fonctions continues. Or on a
\[f(k,k')=(p^2+q^2)^{\frac{1}{2}},\quad \cos\psi(k,k')=\frac{p}{f(k,k')},\quad \sin\psi(k,k')=\frac{q}{f(k,k')};\]
donc \(f(k,k')\), de même que \(\cos\psi(k,k')\) et \(\sin\psi(k,k')\), est une fonction continue. On peut donc supposer que \(\psi(k,k')\) est aussi une fonction continue. Nous allons d'abord examiner l'équation (5). \(\psi(k,k')\) étant une fonction continue, il faut que \(m\) ait la même valeur pour toutes les valeurs de \(k\), \(k'\), \(l\), \(l'\). En faisant donc successivement \(l=0\), \(k=0\), on obtient
\[\begin{aligned} \psi(k,k'+l')&=2m\pi+\psi(k,k')+\psi(0,l'),\\ \psi(l,k'+l')&=2m\pi+\psi(0,k')+\psi(l,l'). \end{aligned}\]
En éliminant entre ces équations et l'équation (5) les deux quantités \(\psi(k,k')\) et \(\psi(l,l')\), on trouvera
\[\psi(k,k'+l')+\psi(l,k'+l')=2m\pi+\psi(0,k')+\psi(0,l')+\psi(k+l,k'+l').\]
Soit pour abréger
\[\left\{\begin{aligned} &\psi(k,k'+l')=\theta k,\\ &2m\pi+\psi(0,k')+\psi(0,l')=a, \end{aligned}\right.\tag{6}\]
on aura
\[\theta k+\theta l=a+\theta(k+l).\tag{7}\]
En faisant ici successivement \(l=k\), \(2k\), \(\ldots\varrho k\Sic{M0141}\), on aura
\[\begin{aligned} 2\theta k&=a+\theta(2k),\\ \theta k+\theta(2k)&=a+\theta(3k),\\ \theta k+\theta(3k)&=a+\theta(4k),\\ \Dots\\ \theta k+\theta(\varrho-1)k&=a+\theta(\varrho k). \end{aligned}\]
En ajoutant ces équations, on trouve
\[\varrho\theta k=(\varrho-1)a+\theta(\varrho k).\tag{7'}\]
On en tire, en faisant \(k=1\),
\[\theta\varrho=\varrho[\theta(1)-a]+a,\] \NFolio{I}{232}ou bien en faisant \(\theta(1)-a=c\),
\[\theta\varrho=c\varrho+a.\tag{8}\]

Voilà donc la valeur de la fonction \(\theta k\), lorsque \(k\) est un nombre entier. Mais la fonction \(\theta k\) aura la même forme pour toute valeur de \(k\), ce qu'on peut démontrer aisément comme il suit. Si l'on pose dans l'équation (7') \(k=\frac{\mu}{\varrho}\), \(\mu\) étant un nombre entier, on en tire \(\varrho.\theta\left(\frac{\mu}{\varrho}\right)=(\varrho-1)a+\theta\mu\). Or en vertu de l'équation (8)
\[\theta\mu=c\mu+a,\]
donc en substituant et divisant par \(\varrho\), on trouve
\[\theta\left(\frac{\mu}{\varrho}\right)=c\left(\frac{\mu}{\varrho}\right)+a.\]
L'équation (8) a donc lieu pour toute valeur positive et rationnelle de \(\varrho\).

Soit \(l=-k\), l'équation (7) deviendra,
\[\theta k+\theta(-k)=a+\theta(0).\]
Il s'ensuit, en posant \(k=0\),
\[\theta(0)=a,\]
et par conséquent
\[\theta(-k)=2a-\theta k.\]
Or \(k\) étant rationnel et positif, on a \(\theta k=ck+a\), donc
\[\theta(-k)=-ck+a.\]
L'équation
\[\theta k=ck+a,\tag{9}\]
a donc lieu pour toute valeur rationnelle de \(k\) et par conséquent, puisque \(\theta k\) est une fonction continue, pour toute valeur réelle de \(k\).

Or \(\theta k=\psi(k,k'+l')\), et \(a=2m\pi+\psi(0,k')+\psi(0,l')\); faisant donc \(c=\theta(k',l')\), on obtient
\[\psi(k,k'+l')=\theta(k',l').k+2m\pi+\psi(0,k')+\psi(0,l').\tag{10}\]
On tire de là, en faisant \(k=0\),
\[\psi(0,k'+l')=2m\pi+\psi(0,k')+\psi(0,l').\]
Cette équation étant de la même forme que l'équation (7), elle donnera de la même manière \NFolio{I}{233}\[\psi(0,k')=\beta'k'-2m\pi,\]
\(\beta'\) étant une quantité indépendante de \(k'\).

En mettant \(l'\) à la place de \(k'\), on obtient \(\psi(0,l')=-2m\pi+\beta'l'\). En substituant ces valeurs de \(\psi(0,k')\) et de \(\psi(0,l')\) dans l'équation (10) on en tirera
\[\psi(k,k'+l')=\theta(k',l').k+\beta'(k'+l')-2m\pi.\]
On voit par là que \(\theta(k',l')\) est une fonction de \(k'+l'\). En la désignant par \(F(k'+l')\), on aura
\[\psi(k,k'+l')=F(k'+l').k+\beta'(k'+l')-2m\pi,\]
et par conséquent, en faisant \(l'=0\),
\[\psi(k,k')=Fk'.k+\beta'k'-2m\pi.\]
En remarquant que
\[\begin{gathered} \psi(k,k'+l')=2m\pi+\psi(k,k')+\psi(0,l'),\\ \psi(0,l')=\beta'l'-2m\pi, \end{gathered}\]
l'équation précédente donne
\[F(k'+l').k+\beta'(k'+l')-2m\pi=2m\pi+Fk'.k+\beta'k'-2m\pi+\beta'l'-2m\pi,\]
c'est-à-dire:
\[F(k'+l')=Fk'.\]
Donc faisant \(k'=0\), on obtient \(Fl'=F(0)=\beta=Fk'\). Par suite la valeur de \(\psi(k,k')\) prend la forme,
\[\psi(k,k')=\beta k+\beta'k'-2m\pi,\tag{11}\]
\(\beta\) et \(\beta'\) étant deux constantes. Cette valeur de \(\psi(k,k')\) satisfera à l'équation (5) dans toute sa généralité comme il est aisé de le voir.

Maintenant, examinons l'équation,
\[f(k+l,k'+l')=f(k,k')f(l,l').\]
Puisque \(f(k,k')\) est toujours une quantité positive, on peut poser
\[f(k,k')=e^{F(k,k')},\]
\(F(k,k')\) désignant une fonction réelle continue de \(k\) et \(k'\). En substituant et en prenant les logarithmes des deux membres, on trouvera
\[F(k+l,k'+l')=F(k,k')+F(l,l').\] \NFolio{I}{234}Comme cette équation coïncide avec l'équation (5), en mettant \(F\) à la place de \(\psi\), et 0 à la place de \(m\), elle donnera en vertu de l'équation (11)
\[F(k,k')=\delta k+\delta'k',\tag{12}\]
\(\delta\) et \(\delta'\), de même que \(\beta\) et \(\beta'\), étant deux quantités indépendantes de \(k\) et de \(k'\). La fonction \(f(k,k')\) prendra donc la forme,
\[f(k,k')=e^{\delta k+\delta'k'}.\]

Les fonctions \(\psi(k,k')\) et \(f(k,k')\) étant trouvées de cette manière, on aura, d'après l'équation (3'),
\[\varphi(k+k'i)=e^{\delta k+\delta'k'}[\cos(\beta k+\beta'k')+i\sin(\beta k+\beta'k')],\tag{13}\]
où il reste encore à trouver les quantités \(\delta\), \(\delta'\), \(\beta\), \(\beta'\), qui ne peuvent être que des fonctions de \(\alpha\) et de \(\varphi\). On a
\[\varphi(k+k'i)=p+qi,\]
\(p\) et \(q\) étant donnés par les équations (2). En séparant les quantités réelles des imaginaires, on aura
\[\left\{\begin{aligned} e^{\delta k+\delta'k'}\cos(\beta k+\beta'k')&=1+\lambda_1\alpha\cos\theta_1+\lambda_2\alpha^2\cos\theta_2+\cdots\\ &\quad+\lambda_\mu\alpha^\mu\cos\theta_\mu+\cdots\\ e^{\delta k+\delta'k'}\sin(\beta k+\beta'k')&=\lambda_1\alpha\sin\theta_1+\lambda_2\alpha^2\sin\theta_2+\cdots\\ &\quad+\lambda_\mu\alpha^\mu\sin\theta_\mu+\cdots \end{aligned}\right.\tag{14}\]

Nous allons d'abord considérer le cas où \(m\) est réel, c'est-à-dire où \(k'=0\). Alors les expressions (14) prennent la forme,
\[\left\{\begin{aligned} e^{\delta k}\cos\beta k&=1+\frac{k}{1}\alpha\cos\varphi+\frac{k(k-1)}{1.2}\alpha^2\cos 2\varphi\\ &\quad+\frac{k(k-1)(k-2)}{1.2.3}\alpha^3\cos 3\varphi+\cdots=f\alpha\\ e^{\delta k}\sin\beta k&=\frac{k}{1}\alpha\sin\varphi+\frac{k(k-1)}{1.2}\alpha^2\sin 2\varphi\\ &\quad+\frac{k(k-1)(k-2)}{1.2.3}\alpha^3\sin 3\varphi+\cdots=\theta\alpha. \end{aligned}\right.\tag{15}\]
Pour trouver \(\delta\) et \(\beta\), posons \(k=1\), on aura
\[e^\delta\cos\beta=1+\alpha\cos\varphi;\quad e^\delta\sin\beta=\alpha\sin\varphi.\]
On en tire
\[e^\delta=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{1}{2}},\] \NFolio{I}{235}\[\begin{gathered} \cos\beta=\frac{1+\alpha\cos\varphi}{(1+2\alpha\cos\varphi+\alpha^2)^{\frac{1}{2}}},\quad \sin\beta=\frac{\alpha\sin\varphi}{(1+2\alpha\cos\varphi+\alpha^2)^{\frac{1}{2}}},\\ \operatorname{tang}\beta=\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}. \end{gathered}\]
Cette dernière équation donne, en désignant par \(s\) la plus petite de toutes les valeurs de \(\beta\) qui y satisfasse, et qui est toujours renfermée entre les limites \(-\frac{\pi}{2}\) et \(\frac{\pi}{2}\),
\[\beta=s+\mu\pi,\]
\(\mu\) étant un nombre entier positif ou négatif. Donc les équations (15) se changent en celles-ci:
\[\begin{aligned} f\alpha&=e^{\delta k}\cos k(s+\mu\pi)=e^{\delta k}\cos ks\cos k\mu\pi-e^{\delta k}\sin ks.\sin k\mu\pi,\\ \theta\alpha&=e^{\delta k}\sin k(s+\mu\pi)=e^{\delta k}\sin ks\cos k\mu\pi+e^{\delta k}\cos ks.\sin k\mu\pi. \end{aligned}\]
De ces équations on tire
\[\begin{aligned} \cos k\mu\pi&=e^{-\delta k}(f\alpha.\cos ks+\theta\alpha.\sin ks),\\ \sin k\mu\pi&=e^{-\delta k}(\theta\alpha.\cos ks-f\alpha.\sin ks). \end{aligned}\]
Or, d'après le théorème IV, \(\theta\alpha\) et \(f\alpha\) sont des fonctions continues de \(\alpha\); par conséquent il faut que \(\cos k\mu\pi\) et \(\sin k\mu\pi\) conservent les mêmes valeurs pour toute valeur de \(\alpha\). Il suffit donc pour les trouver, d'attribuer à \(\alpha\) une valeur quelconque. Soit \(\alpha=0\), on aura, en remarquant qu'alors \(e^\delta=1\), \(f\alpha=1\), \(\theta\alpha=0\), \(s=0\),
\[\cos k\mu\pi=1,\quad \sin k\mu\pi=0.\]
En substituant ces valeurs dans les expressions de \(f\alpha\) et \(\theta\alpha\), et en se rappelant que \(e^\delta=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{1}{2}}\), on obtiendra
\[f\alpha=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{k}{2}}\cos ks,\quad \theta\alpha=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{k}{2}}\sin ks.\]
Donc enfin les expressions (15) deviendront:
\[\left\{\begin{aligned} 1+\frac{k}{1}\alpha\cos\varphi+\frac{k(k-1)}{1.2}\alpha^2\cos 2\varphi+\frac{k(k-1)(k-2)}{1.2.3}\alpha^3\cos 3\varphi+\cdots&\\ =(1+2\alpha\cos\varphi+\alpha^2)^{\frac{k}{2}}\cos ks&,\\ \frac{k}{1}\alpha\sin\varphi+\frac{k(k-1)}{1.2}\alpha^2\sin 2\varphi+\frac{k(k-1)(k-2)}{1.2.3}\alpha^3\sin 3\varphi+\cdots&\\ =(1+2\alpha\cos\varphi+\alpha^2)^{\frac{k}{2}}\sin ks&, \end{aligned}\right.\tag{16}\] \NFolio{I}{236}\(s\) étant renfermé entre les limites \(-\frac{\pi}{2}\) et \(+\frac{\pi}{2}\) et satisfaisant à l'équation
\[\operatorname{tang}s=\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}.\]
Les expressions (16) ont été établies pour la première fois par M. \emph{Cauchy} dans l'ouvrage cité plus haut.

On a supposé ici la quantité \(\alpha\) moindre que l'unité. On verra plus bas que \(\alpha\) peut aussi être égal à l'unité, lorsqu'on donne à la quantité \(k\) une valeur convenable.

Dans ce qui précède nous avons trouvé les quantités \(\delta\) et \(\beta\). Maintenant nous allons montrer comment on peut trouver les deux autres quantités inconnues \(\delta'\) et \(\beta'\). Faisant à cet effet dans les équations (14) \(k=0\) et \(k'=n\), on obtiendra
\[\begin{aligned} e^{\delta'n}\cos\beta'n&=1+\lambda_1\alpha\cos\theta_1+\lambda_2\alpha^2\cos\theta_2+\cdots,\\ e^{\delta'n}\sin\beta'n&=\lambda_1\alpha\sin\theta_1+\lambda_2\alpha^2\sin\theta_2+\cdots, \end{aligned}\]
où \(\lambda_\mu=\delta_1\delta_2\delta_3\ldots\delta_\mu\), \(\theta_\mu=\mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu\), \(\delta_\mu\) et \(\gamma_\mu\) étant déterminés par les équations
\[\delta_\mu=\left[\left(\frac{\mu-1}{\mu}\right)^2+\left(\frac{n}{\mu}\right)^2\right]^{\frac{1}{2}},\quad \cos\gamma_\mu=-\frac{\mu-1}{\mu\delta_\mu},\quad \sin\gamma_\mu=\frac{n}{\mu\delta_\mu}.\]
De ces équations on déduit les suivantes:
\[\begin{aligned} \frac{e^{\delta'n}\cos\beta'n-1}{n}&=\frac{\lambda_1}{n}\alpha\cos\theta_1+\frac{\lambda_2}{n}\alpha^2\cos\theta_2+\cdots,\\ \frac{e^{\delta'n}\sin\beta'n}{n}&=\frac{\lambda_1}{n}\alpha\sin\theta_1+\frac{\lambda_2}{n}\alpha^2\sin\theta_2+\cdots. \end{aligned}\]
Or en supposant \(n\) positif on a \(\lambda_1=\delta_1=n\), donc \(\frac{\lambda_\mu}{n}=\delta_2\delta_3\ldots\delta_\mu\), et par suite
\[\begin{aligned} \frac{e^{\delta'n}\cos\beta'n-1}{n}&=\alpha\cos\theta_1+\delta_2\alpha^2\cos\theta_2+\delta_2\delta_3\alpha^3\cos\theta_3+\cdots,\\ \frac{e^{\delta'n}\sin\beta'n}{n}&=\alpha\sin\theta_1+\delta_2\alpha^2\sin\theta_2+\delta_2\delta_3\alpha^3\sin\theta_3+\cdots. \end{aligned}\]
Ces séries sont convergentes pour toute valeur de \(n\), zéro y compris, ce qu'on voit aisément par le théorème II. En faisant donc converger \(n\) vers la limite zéro, et remarquant que, d'après le théorème V, les séries sont des fonctions continues, on obtient \NFolio{I}{237}\[\begin{aligned} \delta'&=\alpha\cos\theta_1'+\delta_2'\alpha^2\cos\theta_2'+\delta_2'\delta_3'\alpha^3\cos\theta_3'+\cdots,\\ \beta'&=\alpha\sin\theta_1'+\delta_2'\alpha^2\sin\theta_2'+\delta_2'\delta_3'\alpha^3\sin\theta_3'+\cdots, \end{aligned}\]
puisque \(\delta'\) et \(\beta'\) sont les limites des quantités \(\frac{e^{\delta'n}\cos\beta'n-1}{n}\) et \(\frac{e^{\delta'n}\sin\beta'n}{n}\); \(\theta_\mu'\) est la limite de \(\theta_\mu\) et \(\delta_\mu'\) celle de \(\delta_\mu\). Or, d'après l'expression de \(\delta_\mu\), on a \(\delta_\mu'=\frac{\mu-1}{\mu}\); donc \(\cos\gamma_\mu=-1\); \(\sin\gamma_\mu=0\) (lorsque \(\mu>1\)), donc
\[\begin{aligned} \cos\theta_\mu'&=\cos(\mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu)=+\sin\mu\varphi.(-1)^\mu,\\ \sin\theta_\mu'&=\sin(\mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu)=-\cos\mu\varphi.(-1)^\mu, \end{aligned}\]
où il faut se rappeler qu'en vertu de l'équation
\[ni=\delta_1(\cos\gamma_1+i\sin\gamma_1),\]
on a \(\cos\gamma_1=0\), \(\sin\gamma_1=1\). Donc les valeurs de \(\beta'\) et \(\delta'\) seront celles-ci:
\[\begin{aligned} \beta'&=\alpha\cos\varphi-\frac{1}{2}\alpha^2\cos 2\varphi+\frac{1}{3}\alpha^3\cos 3\varphi-\cdots,\\ \delta'&=-\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin 2\varphi+\frac{1}{3}\alpha^3\sin 3\varphi-\cdots\Sic{M0143}. \end{aligned}\]
De cette manière on a trouvé les quantités \(\beta'\) et \(\delta'\) par des séries infinies. On peut aussi les exprimer sous forme finie. Car on tire de l'équation (15):
\[\begin{aligned} \frac{e^{\delta k}\cos\beta k-1}{k}&=\alpha\cos\varphi+\frac{k-1}{1.2}\alpha^2\cos 2\varphi+\frac{(k-1)(k-2)}{1.2.3}\alpha^3\cos 3\varphi+\cdots,\\ \frac{e^{\delta k}\sin\beta k}{k}&=\alpha\sin\varphi+\frac{k-1}{1.2}\alpha^2\sin 2\varphi+\frac{(k-1)(k-2)}{1.2.3}\alpha^3\sin 3\varphi+\cdots. \end{aligned}\]
On en déduit, en faisant converger \(k\) vers zéro,
\[\left\{\begin{aligned} \delta&=\alpha\cos\varphi-\frac{1}{2}\alpha^2\cos 2\varphi+\frac{1}{3}\alpha^3\cos 3\varphi-\cdots,\\ \beta&=\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin 2\varphi+\frac{1}{3}\alpha^3\sin 3\varphi-\cdots, \end{aligned}\right.\tag{17}\]
donc \(\beta'=\delta\), \(\delta'=-\beta\). Donc les expressions (14) prennent la forme
\[\left\{\begin{aligned} 1+\lambda_1\alpha\cos\theta_1+\lambda_2\alpha^2\cos\theta_2+\cdots+\lambda_\mu\alpha^\mu\cos\theta_\mu+\cdots&\\ =e^{\delta k-\beta k'}\cos(\beta k+\delta k')=p&,\\ \lambda_1\alpha\sin\theta_1+\lambda_2\alpha^2\sin\theta_2+\cdots+\lambda_\mu\alpha^\mu\sin\theta_\mu+\cdots&\\ =e^{\delta k-\beta k'}\sin(\beta k+\delta k')=q&, \end{aligned}\right.\tag{18}\]
où
\[\delta=\frac{1}{2}\log(1+2\alpha\cos\varphi+\alpha^2),\quad \beta=\operatorname{arc.\,tang}\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi};\] \NFolio{I}{238}or la somme de la série proposée étant égale à \(p+qi\), on aura
\[\begin{aligned} 1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots+\frac{m(m-1)\ldots(m-\mu+1)}{1.2\ldots\mu}x^\mu+\cdots&\\ =e^{\delta k-\beta k'}[\cos(\beta k+\delta k')+i\sin(\beta k+\delta k')]&. \end{aligned}\]
Maintenant on a
\[m=k+k'i,\quad x=\alpha(\cos\varphi+i\sin\varphi)=a+bi;\]
donc
\[\begin{gathered} \alpha=\sqrt{a^2+b^2},\quad \alpha\cos\varphi=a,\quad \alpha\sin\varphi=b,\\ \delta=\frac{1}{2}\log(1+2a+a^2+b^2)=\frac{1}{2}\log[(1+a)^2+b^2],\quad \beta=\operatorname{arc\,tang}\frac{b}{1+a}. \end{gathered}\]
En substituant et en écrivant \(m\) pour \(k\) et \(n\) pour \(k'\), l'expression ci-dessus prend la forme:
\[\begin{aligned} &1+\frac{m+ni}{1}(a+bi)+\frac{(m+ni)(m-1+ni)}{1.2}(a+bi)^2\\ &+\frac{(m+ni)(m-1+ni)(m-2+ni)}{1.2.3}(a+bi)^3+\cdots\\ &+\frac{(m+ni)(m-1+ni)(m-2+ni)\ldots(m-\mu+1+ni)}{1.2.3\ldots\mu}(a+bi)^\mu+\cdots\\ &=\left[\cos\left(m\operatorname{arc\,tang}\frac{b}{1+a}+\frac{1}{2}n\log[(1+a)^2+b^2]\right)+i\sin\left(m\operatorname{arc\,tang}\frac{b}{1+a}+\frac{1}{2}n\log[(1+a)^2+b^2]\right)\right]\\ &\quad\quad\times[(1+a)^2+b^2]^{\frac{m}{2}}e^{-n\operatorname{arc\,tang}\frac{b}{1+a}}. \end{aligned}\tag{19}\]
Cette expression a lieu comme nous l'avons vu, de même que l'expression (18), pour toute valeur de \(\alpha=\sqrt{a^2+b^2}\) inférieure à l'unité.

En faisant p. ex. \(b=0\), \(n=0\), on a l'expression
\[1+\frac{m}{1}a+\frac{m(m-1)}{1.2}a^2+\cdots=(1+a)^m,\tag{20}\]
de laquelle nous tirerons parti ci-après.

\NFolio{I}{239}\Head{4.}
Dans ce qui précède on a trouvé la somme de la série proposée toutes les fois que \(\alpha=\sqrt{a^2+b^2}\) est inférieur à l'unité. Il reste encore à examiner le cas où cette quantité est égale à 1.

Nous avons vu par le théorème IV que lorsque \(\alpha\) s'approche indéfiniment de l'unité, la série
\[v_0+v_1\alpha+v_2\alpha^2+\cdots\]
s'approchera en même temps de la limite \(v_0+v_1+v_2+\cdots\), en supposant que cette dernière série soit convergente. En faisant donc converger \(\alpha\) vers l'unité dans les équations (18), on aura
\[\left\{\begin{aligned} 1+\lambda_1\cos\theta_1+\lambda_2\cos\theta_2+\cdots+\lambda_\mu\cos\theta_\mu+\cdots&=e^{\delta_1k-\beta_1k'}\cos(\beta_1k+\delta_1k'),\\ \lambda_1\sin\theta_1+\lambda_2\sin\theta_2+\cdots+\lambda_\mu\sin\theta_\mu+\cdots&=e^{\delta_1k-\beta_1k'}\sin(\beta_1k+\delta_1k'), \end{aligned}\right.\tag{21}\]
où \(\delta_1\) et \(\beta_1\) sont les limites des quantités \(\delta\) et \(\beta\), en supposant que les séries, contenues dans ces équations, soient convergentes. Or il est clair que \(\frac{1}{2}\log(2+2\cos\varphi)\) est la limite de \(\delta\), et que
\[\operatorname{arc\,tang}\frac{\sin\varphi}{1+\cos\varphi}=\operatorname{arc\,tang}\frac{2\cos\frac{1}{2}\varphi\sin\frac{1}{2}\varphi}{2(\cos\frac{1}{2}\varphi)^2}=\operatorname{arc\,tang}(\operatorname{tang}\frac{1}{2}\varphi)\]
est celle de \(\beta\); on a donc
\[\delta_1=\frac{1}{2}\log(2+2\cos\varphi),\quad \beta_1=\operatorname{arc\,tang}(\operatorname{tang}\frac{1}{2}\varphi).\tag{22}\]
Nous n'avons donc qu'à examiner dans quels cas les séries sont convergentes. A cet effet il faut distinguer trois cas: lorsque \(k\) est égal à \(-1\), ou compris entre \(-1\) et \(-\infty\); lorsque \(k\) est égal à zéro ou compris entre 0 et \(+\infty\), et lorsque \(k\) est compris entre 0 et \(-1\)\Sic{E239}.

\emph{Premier cas}, lorsque \(k\) est égal à \(-1\) ou compris entre \(-1\) et \(-\infty\). On a
\[\delta_\mu=\left[\left(\frac{k-\mu+1}{\mu}\right)^2+\left(\frac{k'}{\mu}\right)^2\right]^{\frac{1}{2}}.\]
En faisant donc \(k=-1-n\), on a
\[\delta_\mu=\left[\left(\frac{n+\mu}{\mu}\right)^2+\left(\frac{k'}{\mu}\right)^2\right]^{\frac{1}{2}},\] \NFolio{I}{240}d'où l'on voit que \(\delta_\mu\) est toujours égal ou supérieur à l'unité. Or on a \(\lambda_\mu=\delta_1\delta_2\delta_3\ldots\delta_\mu\), donc pour des valeurs toujours croissantes de \(\mu\), \(\lambda_\mu\) ne convergera pas vers zéro, donc en vertu du théorème I les séries (21) sont divergentes.

\emph{Deuxième cas}, lorsque \(k\) est positif. Supposons que \(c\) soit une quantité positive inférieure à \(k\), on aura
\[(\mu-k-1+c)^2=(\mu-k-1)^2+2c(\mu-k-1)+c^2,\]
donc
\[(\mu-k-1)^2+k'^2=(\mu-k-1+c)^2+k'^2-c^2-2c(\mu-k-1).\]
Si l'on fait
\[\mu>k+1-\frac{1}{2}c+\frac{k'^2}{2c},\]
il s'ensuit que \(k'^2-c^2-2c(\mu-k-1)\) est négatif; par conséquent
\[(\mu-k-1)^2+k'^2<(\mu-k-1+c)^2,\]
c'est-à-dire:
\[\delta_\mu<\frac{\mu-k-1+c}{\mu},\quad \delta_\mu<1-\frac{1+k-c}{\mu}.\]
Si dans l'équation (20) on fait \(a=\frac{1}{\mu}\), \(m=-n\), on aura
\[\begin{aligned} \left(1+\frac{1}{\mu}\right)^{-n}&=1-\frac{n}{\mu}+\frac{n(1+n)}{1.2}\frac{1}{\mu^2}-\cdots\\ &=1-\frac{n}{\mu}+\frac{n(n+1)}{1.2}\frac{1}{\mu^2}\left(1-\frac{2+n}{3\mu}\right)+\cdots \end{aligned}\]
Donc en faisant \(n=1+k-c\), on voit aisément que
\[\left(1+\frac{1}{\mu}\right)^{-1-k+c}>1-\frac{1+k-c}{\mu};\]
par conséquent
\[\delta_\mu<\left(\frac{\mu}{1+\mu}\right)^{1+k-c},\quad\text{où}\quad \mu>k+1-\frac{1}{2}c+\frac{k'^2}{2c}(=\varrho),\]
donc
\[\delta_{\varrho+\mu}<\left(\frac{\varrho+\mu}{\varrho+\mu+1}\right)^{1+k-c},\quad\text{où}\quad \mu>0.\]
En posant successivement \(\mu=1\), 2, \(3\ldots\mu\), et en faisant le produit des résultats, on obtiendra \NFolio{I}{241}\[\delta_{\varrho+1}\delta_{\varrho+2}\ldots\delta_{\varrho+\mu}<\left(\frac{\varrho+1}{\varrho+\mu+1}\right)^{1+k-c};\]
or \(\lambda_{\mu+\varrho}=\delta_1\delta_2\delta_3\ldots\delta_{\mu+\varrho}\), donc
\[\lambda_{\mu+\varrho}<\delta_1\delta_2\ldots\delta_\varrho\left(\frac{\varrho+1}{\varrho+\mu+1}\right)^{1+k-c},\]
par conséquent lorsqu'on fait \(\mu=0\), 1, \(2\ldots\mu\),
\[\begin{aligned} \lambda_\varrho+\lambda_{\varrho+1}+\cdots+\lambda_{\varrho+\mu}<\delta_1\delta_2\ldots\delta_\varrho(\varrho+1)^{1+k-c}\left(\frac{1}{(\varrho+1)^{1+k-c}}+\frac{1}{(\varrho+2)^{1+k-c}}\right.&\\ \left.+\cdots+\frac{1}{(\varrho+\mu+1)^{1+k-c}}\right)&. \end{aligned}\]
Si maintenant dans l'expression (20) on fait \(a=-\frac{1}{\varrho+\mu+1}\), \(m=-k+c\), on aura
\[\left(1-\frac{1}{\varrho+\mu+1}\right)^{c-k}=1+\frac{k-c}{\varrho+\mu+1}+\frac{(k-c)(k-c+1)}{1.2(\varrho+\mu+1)^2}+\cdots,\]
donc en se rappelant que \(k>c\):
\[\left(\frac{\varrho+\mu}{\varrho+\mu+1}\right)^{c-k}>1+\frac{k-c}{\varrho+\mu+1}.\]
Il s'ensuit, en divisant par \((k-c)(\varrho+\mu+1)^{k-c}\),
\[\frac{1}{(\varrho+\mu+1)^{1+k-c}}<\frac{1}{k-c}\left(\frac{1}{(\varrho+\mu)^{k-c}}-\frac{1}{(\varrho+\mu+1)^{k-c}}\right).\]
Cela donne, en faisant \(\mu=0\), 1, \(2\ldots\mu\) et ajoutant,
\[\begin{aligned} \frac{1}{(\varrho+1)^{1+k-c}}+\frac{1}{(\varrho+2)^{1+k-c}}+\cdots+\frac{1}{(\varrho+\mu+1)^{1+k-c}}&\\ <\frac{1}{k-c}\left(\frac{1}{\varrho^{k-c}}-\frac{1}{(\varrho+\mu+1)^{k-c}}\right)<\frac{1}{k-c}\cdot\frac{1}{\varrho^{k-c}}&. \end{aligned}\]
Il s'ensuit que
\[\lambda_\varrho+\lambda_{\varrho+1}+\cdots+\lambda_{\varrho+\mu}<\delta_1\delta_2\delta_3\ldots\delta_\varrho\frac{(\varrho+1)^{1+k-c}}{(k-c)\varrho^{k-c}},\]
pour toute valeur de \(\mu\). Donc la série \(1+\lambda_0+\lambda_1+\lambda_2+\cdots\)\Sic{L07}, dont tous les termes sont positifs, est convergente, et par conséquent, d'après le théorème II, les séries
\[\begin{aligned} 1+\lambda_1\cos\theta_1+\lambda_2\cos\theta_2+\cdots+\lambda_\mu\cos\theta_\mu+\cdots&\\ \lambda_1\sin\theta_1+\lambda_2\sin\theta_2+\cdots+\lambda_\mu\sin\theta_\mu+\cdots& \end{aligned}\]
seront de même convergentes.

\NFolio{I}{242}\emph{Troisième cas}, lorsque \(k\) est égal à zéro ou compris entre zéro et \(-1\). Dans ce cas les séries ci-dessus seront convergentes pour toute valeur de \(k\), pourvu que \(\varphi\) ne soit pas égal à \((2n+1)\pi\). Cela peut se démontrer comme il suit: Soit
\[\begin{gathered} m=k+k'i,\quad x=\cos\varphi+i\sin\varphi,\\ 1+m_1x+m_2x^2+m_3x^3+\cdots+m_nx^n=p_n. \end{gathered}\]
En multipliant par \(1+x\), on obtient
\[1+(m_1+1)x+(m_2+m_1)x^2+\cdots+(m_n+m_{n-1})x^n+m_nx^{n+1}=p_n(1+x).\]
Or on sait que
\[m_1+1=(m+1)_1,\quad m_2+m_1=(m+1)_2\ldots,\quad m_n+m_{n-1}=(m+1)_n,\]
donc en substituant:
\[1+(m+1)_1x+(m+1)_2x^2+\cdots+(m+1)_nx^n=-m_nx^{n+1}+p_n(1+x).\]
Maintenant, si l'on fait \(n=\infty\), le premier membre de cette équation sera, d'après le cas précédent, une série convergente. En la désignant par \(s\), on aura
\[s=p_n(1+x)-m_n[\cos(n+1)\varphi+i\sin(n+1)\varphi],\]
où \(n\) est infini. Or on peut démontrer comme dans le deuxième cas que \(m_n=0\) pour \(n=\infty\). On a donc
\[s=p(1+x),\quad\text{où}\quad p=1+m_1x+m_2x^2+\cdots\]
Cette équation donne, si \(x+1\) n'est pas égal à zéro,
\[p=\frac{s}{1+x}.\]
La série \(p\) est donc alors convergente, et par conséquent les séries ci-dessus le sont également.

Si \(x+1=0\), on a \(1+\cos\varphi+i\sin\varphi=0\), donc \(\sin\varphi=0\), \(1+\cos\varphi=0\), d'où \(\varphi=(2n+1)\pi\), \(n\) étant un nombre entier positif ou négatif. Donc les séries en question sont convergentes pour toute valeur de \(k\) égale à zéro ou comprise entre 0 et \(-1\), si \(\varphi\) n'est pas égal à \((2n+1)\pi\).

Lorsque \(\varphi=(2n+1)\pi\), les séries sont nécessairement divergentes, car si elles étaient convergentes, elles auraient pour somme les limites des fonctions
\[e^{k\delta-k'\beta}[\cos(k\beta+k'\delta)+i\sin(k\beta+k'\delta)],\] \NFolio{I}{243}en y faisant converger \(\alpha\) vers l'unité, et faisant \(\varphi=(2n+1)\pi\). Or
\[\delta=\frac{1}{2}\log(1+2\alpha\cos\varphi+\alpha^2),\quad \beta=\operatorname{arc.\,tang}\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi},\]
donc pour \(\varphi=(2n+1)\pi\) on a
\[\delta=\log(1-\alpha),\quad \beta=0.\]
La fonction en question prendra donc la forme
\[(1-\alpha)^k[\cos(k'\log(1-\alpha))+i\sin(k'\log(1-\alpha))].\]
Or, \(k\) étant égal à zéro ou négatif, il est clair qu'en faisant converger \(\alpha\) vers l'unité, on n'obtiendra pas pour cette fonction une limite finie et déterminée. Donc les séries sont divergentes.

De ce qui précède il s'ensuit, que les séries (21) ont lieu pour toute valeur de \(\varphi\), lorsque \(k\) est positif, et pour toute valeur de \(\varphi\) pour laquelle \(\cos\frac{\varphi}{2}\) n'est pas zéro, lorsque \(k\) est égal à zéro ou compris entre \(-1\) et 0, quelle que soit d'ailleurs la valeur de \(k'\). Dans tout autre cas les séries sont divergentes. Dans le cas que nous examinons, la série générale (19), lorsqu'on y fait \(b^2+a^2=1\), ou \(b=\sqrt{1-a^2}\), prend la forme:
\[\left\{\begin{aligned} &1+\frac{m+ni}{1}(a+\sqrt{a^2-1})+\frac{(m+ni)(m-1+ni)}{1.2}(a+\sqrt{a^2-1})^2\\ &+\frac{(m+ni)(m-1+ni)(m-2+ni)}{1.2.3}(a+\sqrt{a^2-1})^3+\cdots\\ &=(2+2a)^{\frac{m}{2}}e^{-n\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}}\left[\cos\left(m\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}+\frac{1}{2}n\log(2+2a)\right)\right.\\ &\quad\quad\left.+i\sin\left(m\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}+\frac{1}{2}n\log(2+2a)\right)\right]. \end{aligned}\right.\tag{23}\]

Voici un résumé des résultats précédents:

I. Lorsque la série,
\[1+\frac{m+ni}{1}(a+bi)+\frac{(m+ni)(m-1+ni)}{1.2}(a+bi)^2+\cdots\]
est convergente, elle a pour somme
\[\begin{aligned} &[(1+a)^2+b^2]^{\frac{m}{2}}e^{-n\operatorname{arc.\,tang}\frac{b}{1+a}}\left[\cos\left(m\operatorname{arc.\,tang}\frac{b}{1+a}+\frac{n}{2}\log[(1+a)^2+b^2]\right)\right.\\ &\quad\quad\left.+i\sin\left(m\operatorname{arc.\,tang}\frac{b}{1+a}+\frac{n}{2}\log[(1+a)^2+b^2]\right)\right]. \end{aligned}\]

\NFolio{I}{244}II. La série est convergente pour toute valeur de \(m\) et \(n\), lorsque la quantité \(\sqrt{a^2+b^2}\) est inférieure à l'unité. Si \(\sqrt{a^2+b^2}\) est égal à l'unité, la série est convergente pour toute valeur de \(m\) comprise entre \(-1\) et \(+\infty\), si l'on n'a pas en même temps \(a=-1\). Si \(a=-1\), \(m\) doit être positif. Dans tout autre cas la série proposée est divergente.

Comme cas particuliers on doit considérer les suivants:

\Head{A. Lorsque \(n=0\). On a alors}
\noindent \[\left\{\begin{aligned} &1+\frac{m}{1}(a+bi)+\frac{m(m-1)}{1.2}(a+bi)^2+\cdots\\ &=[(1+a)^2+b^2]^{\frac{m}{2}}\left[\cos\left(m\operatorname{arc.\,tang}\frac{b}{1+a}\right)+i\sin\left(m\operatorname{arc.\,tang}\frac{b}{1+a}\right)\right]. \end{aligned}\right.\tag{24}\]
Cette expression donne, en faisant \(a=\alpha\cos\varphi\), \(b=\alpha\sin\varphi\) et en séparant les termes réels des imaginaires:
\[\left\{\begin{aligned} &1+\frac{m}{1}\alpha\cos\varphi+\frac{m(m-1)}{1.2}\alpha^2\cos 2\varphi+\cdots\\ &\quad\quad=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{m}{2}}\cos\left(m\operatorname{arc.\,tang}\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}\right),\\ &\quad\frac{m}{1}\alpha\sin\varphi+\frac{m(m-1)}{1.2}\alpha^2\sin 2\varphi+\cdots\\ &\quad\quad=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{m}{2}}\sin\left(m\operatorname{arc.\,tang}\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}\right). \end{aligned}\right.\tag{25}\]

\Head{B. Lorsque \(b=0\).}
Dans ce cas l'expression générale prend la forme suivante:
\[\left\{\begin{aligned} &1+\frac{m+ni}{1}a+\frac{(m+ni)(m-1+ni)}{1.2}a^2+\cdots\\ &\quad\quad=(1+a)^m[\cos(n.\log(1+a))+i\sin(n.\log(1+a))]. \end{aligned}\right.\tag{26}\]

\Head{C. Lorsque \(n=0\), \(b=0\).}
Alors on a
\[1+\frac{m}{1}a+\frac{m(m-1)}{1.2}a^2+\frac{m(m-1)(m-2)}{1.2.3}a^3+\cdots=(1+a)^m.\tag{27}\]
Cette expression a lieu pour toute valeur de \(m\) lorsque la valeur numérique de \(a\) est inférieure à l'unité, de plus pour toute valeur de \(m\) comprise entre \NFolio{I}{245}\(-1\) et \(+\infty\), lorsque \(a=1\), et pour toute valeur positive de \(m\), lorsque \(a=-1\). Pour toute autre valeur de \(a\) et de \(m\) le premier membre est une série divergente.

Faisant p. ex. \(a=1\), \(a=-1\), on a
\[\begin{aligned} &1+\frac{m}{1}+\frac{m(m-1)}{1.2}+\cdots=2^m,\\ &1-\frac{m}{1}+\frac{m(m-1)}{1.2}-\cdots=0. \end{aligned}\]
La première équation a lieu pour toute valeur de \(m\) comprise entre \(-1\) et \(+\infty\), et la seconde pour toute valeur positive de \(m\).

\Head{D. Lorsque \(\sqrt{a^2+b^2}=1\).}
Alors on a
\[\left\{\begin{aligned} &1+\frac{m+ni}{1}(a+\sqrt{a^2-1})+\frac{(m+ni)(m-1+ni)}{1.2}(a+\sqrt{a^2-1})^2+\cdots\\ &=(2+2a)^{\frac{m}{2}}e^{-n\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}}\left[\cos\left(m\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}+\frac{n}{2}\log(2+2a)\right),\Sic{M0147}\right.\\ &\quad\quad\left.+i\sin\left(m\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}+\frac{n}{2}\log(2+2a)\right)\right]. \end{aligned}\right.\tag{28}\]
Si l'on fait ici \(a=\cos\varphi\), on obtient
\[\left\{\begin{aligned} &1+\frac{m+ni}{1}(\cos\varphi+i\sin\varphi)+\frac{(m+ni)(m-1+ni)}{1.2}(\cos 2\varphi+i\sin 2\varphi)+\cdots\\ &=(2+2\cos\varphi)^{\frac{m}{2}}e^{-n(\frac{1}{2}\varphi-\varrho\pi)}\left[\cos\left(m(\frac{1}{2}\varphi-\varrho\pi)+\frac{n}{2}\log(2+2\cos\varphi)\right)\right.\\ &\quad\quad\left.+i\sin\left(m(\frac{1}{2}\varphi-\varrho\pi)+\frac{n}{2}\log(2+2\cos\varphi)\right)\right], \end{aligned}\right.\tag{29}\]
en remarquant qu'on a
\[\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}=\operatorname{arc.\,tang}\sqrt{\frac{1-\cos\varphi}{1+\cos\varphi}}=\operatorname{arc.\,tang}(\operatorname{tang}\frac{1}{2}\varphi)=\frac{1}{2}\varphi-\varrho\pi,\]
si l'on suppose \(\frac{1}{2}\varphi\) compris entre \(\varrho\pi-\frac{\pi}{2}\) et \(\varrho\pi+\frac{\pi}{2}\).

\NFolio{I}{246}\Head{E. Lorsque \(\sqrt{a^2+b^2}=1\), \(a=\cos\varphi\), \(b=\sin\varphi\), \(n=0\).}
Dans ce cas l'expression précédente donne
\[\left\{\begin{aligned} &1+\frac{m}{1}(\cos\varphi+i\sin\varphi)+\frac{m(m-1)}{1.2}(\cos 2\varphi+i\sin 2\varphi)+\cdots\\ &=(2+2\cos\varphi)^{\frac{m}{2}}[\cos m(\frac{1}{2}\varphi-\varrho\pi)+i\sin m(\frac{1}{2}\varphi-\varrho\pi)]\\ &\quad\text{depuis}\quad \frac{1}{2}\varphi=\varrho\pi-\frac{\pi}{2}\quad\text{jusqu'à}\quad \frac{1}{2}\varphi=\varrho\pi+\frac{\pi}{2}, \end{aligned}\right.\tag{30}\]
ou, en séparant la partie réelle de l'imaginaire,
\[\left\{\begin{aligned} 1+\frac{m}{1}\cos\varphi+\frac{m(m-1)}{1.2}\cos 2\varphi+\cdots&=(2+2\cos\varphi)^{\frac{m}{2}}\cos m(\frac{1}{2}\varphi-\varrho\pi)\\ \frac{m}{1}\sin\varphi+\frac{m(m-1)}{1.2}\sin 2\varphi+\cdots&=(2+2\cos\varphi)^{\frac{m}{2}}\sin m(\frac{1}{2}\varphi-\varrho\pi)\\ \text{depuis}\quad \frac{1}{2}\varphi=\varrho\pi-\frac{\pi}{2}\quad&\text{jusqu'à}\quad \frac{1}{2}\varphi=\varrho\pi+\frac{\pi}{2}. \end{aligned}\right.\tag{31}\]

\Head{F. Lorsque \(a=0\), \(b=\operatorname{tang}\varphi\).}
Dans ce cas on obtient, lorsque \(\varphi\) est compris entre \(+\frac{\pi}{4}\) et \(-\frac{\pi}{4}\),
\[\left\{\begin{aligned} &1+\frac{m+ni}{1}i\operatorname{tang}\varphi+\frac{(m+ni)(m-1+ni)}{1.2}(i\operatorname{tang}\varphi)^2+\cdots\\ &\quad=(\cos\varphi)^{-m}e^{-n\varphi}[\cos(m\varphi-n\log\cos\varphi)+i\sin(m\varphi-n\log\cos\varphi)]. \end{aligned}\right.\tag{32}\]

\Head{5.}
Des expressions précédentes on peut, par des transformations convenables, en déduire plusieurs autres, parmi lesquelles il s'en trouve de très remarquables. Nous allons en développer quelques unes. Pour plus de détail on peut consulter l'ouvrage cité de M. \emph{Cauchy.}

\Head{A.}
\Head{\emph{Sommation des séries} \(\alpha\cos\varphi-\frac{1}{2}\alpha^2\cos 2\varphi+\frac{1}{3}\alpha^3\cos 3\varphi-\cdots\), \(\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin 2\varphi+\frac{1}{3}\alpha^3\sin 3\varphi-\cdots\).}
Lorsque \(\alpha\) est supérieur à l'unité, on voit aisément que ces séries sont divergentes. Si \(\alpha\) est inférieur à l'unité, nous avons vu plus haut qu'elles \NFolio{I}{247}sont convergentes; leurs sommes sont les quantités \(\beta\) et \(\delta\) du § 3, c'est-à-dire, en mettant pour \(\beta\) et \(\delta\) leurs valeurs données par les équations (18),
\[\left\{\begin{aligned} \frac{1}{2}\log(1+2\alpha\cos\varphi+\alpha^2)&=\alpha\cos\varphi-\frac{1}{2}\alpha^2\cos 2\varphi+\frac{1}{3}\alpha^3\cos 3\varphi-\cdots,\\ \operatorname{arc.\,tang}\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}&=\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin 2\varphi+\frac{1}{3}\alpha^3\sin 3\varphi-\cdots \end{aligned}\right.\tag{33}\]
Pour avoir les sommes de ces séries lorsque \(\alpha=+1\) ou \(-1\), il faut seulement faire converger \(\alpha\) vers cette limite. La première expression donne de cette manière
\[\left\{\begin{aligned} \frac{1}{2}\log(2+2\cos\varphi)&=\cos\varphi-\frac{1}{2}\cos 2\varphi+\frac{1}{3}\cos 3\varphi-\cdots,\\ \frac{1}{2}\log(2-2\cos\varphi)&=-\cos\varphi-\frac{1}{2}\cos 2\varphi-\frac{1}{3}\cos 3\varphi-\cdots, \end{aligned}\right.\tag{34}\]
en supposant que les seconds membres de ces équations soient des séries convergentes, ce qui a lieu, d'après le théorème II, pour toute valeur de \(\varphi\), excepté pour \(\varphi=(2\mu+1)\pi\) dans la première expression, et pour \(\varphi=2\mu\pi\) dans la seconde, \(\mu\) étant un nombre entier quelconque positif ou négatif.

La seconde formule donne, en supposant \(\varphi\) compris entre \(\pi\) et \(-\pi\), et en se rappelant qu'on a alors
\[\operatorname{arc.\,tang}\frac{\sin\varphi}{1+\cos\varphi}=\operatorname{arc.\,tang}(\operatorname{tang}\frac{1}{2}\varphi)=\frac{1}{2}\varphi:\]
\[\frac{1}{2}\varphi=\sin\varphi-\frac{1}{2}\sin 2\varphi+\frac{1}{3}\sin 3\varphi-\cdots\quad(\text{depuis}\quad \varphi=+\pi\quad\text{jusqu'à}\quad \varphi=-\pi).\tag{35}\]
Lorsque \(\varphi=\pi\) ou \(=-\pi\), la série se réduit à zéro, comme on le voit aisément. Il s'ensuit que la fonction:
\[\sin\varphi-\frac{1}{2}\sin 2\varphi+\frac{1}{3}\sin 3\varphi-\cdots\]
a la propriété remarquable d'être discontinue pour les valeurs \(\varphi=\pi\) et \(\varphi=-\pi\). En effet, lorsque \(\varphi=\pm\pi\), la fonction se réduit à zéro; si au contraire \(\varphi=\pm(\pi-\alpha)\), \(\alpha\) étant positif et moindre que \(\pi\), la valeur de la fonction est
\[\pm\left(\frac{\pi}{2}-\frac{\alpha}{2}\right).\]
La formule (33) contient comme cas particulier la suivante:
\[\operatorname{arc.\,tang}\alpha=\alpha-\frac{1}{3}\alpha^3+\frac{1}{5}\alpha^5-\cdots\tag{36}\]
ce qu'on trouve en faisant \(\varphi=\frac{\pi}{2}\). Cette formule sera applicable pour toute valeur de \(\alpha\), depuis \(-1\) jusqu'à \(+1\), les limites y comprises.

\NFolio{I}{248}\Head{B.}
\Head{\emph{Développement de \(\cos m\varphi\) et de \(\sin m\varphi\) suivant les puissances de \(\operatorname{tang}\varphi\).}}
On peut déduire ces développemens de l'expression (32). En effet, en faisant \(n=0\), et séparant les parties réelles des parties imaginaires, on obtient, après avoir multiplié par \((\cos\varphi)^m\),
\[\left\{\begin{aligned} \cos m\varphi&=(\cos\varphi)^m\left(1-\frac{m(m-1)}{1.2}(\operatorname{tang}\varphi)^2\right.\\ &\quad\quad\left.+\frac{m(m-1)(m-2)(m-3)}{1.2.3.4}(\operatorname{tang}\varphi)^4-\cdots\right),\\ \sin m\varphi&=(\cos\varphi)^m\left(m(\operatorname{tang}\varphi)-\frac{m(m-1)(m-2)}{1.2.3}(\operatorname{tang}\varphi)^3+\cdots\right), \end{aligned}\right.\tag{37}\]
depuis \(\varphi=\frac{\pi}{4}\) jusqu'à \(\varphi=-\frac{\pi}{4}\), et ces équations ont lieu pour toute valeur de \(m\) lorsque \(\operatorname{tang}\varphi\) est moindre que 1. Si \(\operatorname{tang}\varphi=\pm 1\), elles ont lieu pour tout \(m\) compris entre \(-1\) et \(+\infty\). Elles sont alors:
\[\left\{\begin{aligned} \cos\left(m\frac{\pi}{4}\right)&=\left(\frac{1}{2}\right)^{\frac{m}{2}}\left(1-\frac{m(m-1)}{1.2}+\frac{m(m-1)(m-2)(m-3)}{1.2.3.4}-\cdots\right)\\ \sin\left(m\frac{\pi}{4}\right)&=\left(\frac{1}{2}\right)^{\frac{m}{2}}\left(m-\frac{m(m-1)(m-2)}{1.2.3}+\cdots\right). \end{aligned}\right.\tag{38}\]

\Head{C.}
\Head{\emph{Développement de \((\cos x)^n\) et \((\sin x)^n\) en séries ordonnées suivant les cosinus et les sinus des arcs multiples.}}
Depuis quelque temps plusieurs analystes se sont occupés du développement de \((\cos x)^n\) et \((\sin x)^n\). Mais jusqu'à présent, si je ne me trompe, ces efforts n'ont pas entièrement réussi. On est bien parvenu à des expressions justes sous certaines restrictions, mais ces expressions n'ont pas été rigoureusement fondées. On peut les déduire assez simplement des expressions démontrées ci-dessus. En effet, si l'on ajoute les deux équations (31), après avoir multiplié la première par \(\cos\alpha\) et la seconde par \(\sin\alpha\), on obtient \NFolio{I}{249}\[\begin{aligned} &\cos\alpha+\frac{m}{1}\cos(\alpha-\varphi)+\frac{m(m-1)}{1.2}\cos(\alpha-2\varphi)+\cdots\\ &\quad\quad=(2+2\cos\varphi)^{\frac{m}{2}}\cos\left(\alpha-\frac{m\varphi}{2}+m\varrho\pi\right)\\ &\quad\left(\text{depuis}\quad \frac{1}{2}\varphi=\varrho\pi-\frac{\pi}{2}\quad\text{jusqu'à}\quad \frac{1}{2}\varphi=\varrho\pi+\frac{\pi}{2}\right). \end{aligned}\]
Or puisque \(2+2\cos\varphi=4(\cos\frac{1}{2}\varphi)^2\), on aura, en faisant \(\varphi=2x\),
\[\begin{gathered} \cos\alpha+\frac{m}{1}\cos(\alpha-2x)+\frac{m(m-1)}{1.2}\cos(\alpha-4x)+\cdots=(2\cos x)^m\cos(\alpha-mx+2m\varrho\pi)\\ \text{depuis}\quad x=2\varrho\pi-\frac{\pi}{2}\quad\text{jusqu'à}\quad x=2\varrho\pi+\frac{\pi}{2}\\ \cos\alpha+\frac{m}{1}\cos(\alpha-2x)+\frac{m(m-1)}{1.2}\cos(\alpha-4x)+\cdots=(-2\cos x)^m\cos[\alpha-mx+m(2\varrho+1)\pi]\\ \text{depuis}\quad x=2\varrho\pi+\frac{\pi}{2}\quad\text{jusqu'à}\quad x=2\varrho\pi+\frac{3\pi}{2}. \end{gathered}\]
Si l'on fait ici 1) \(\alpha=mx\); 2) \(\alpha=mx+\frac{\pi}{2}\); 3) \(\alpha=my\), \(x=y-\frac{\pi}{2}\); 4) \(\alpha=my-\frac{\pi}{2}\), \(x=y-\frac{\pi}{2}\), on obtiendra
\[\begin{gathered} \text{1)}\quad (2\cos x)^m\cos 2m\varrho\pi=\cos mx+\frac{m}{1}\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x+\cdots,\\ \text{2)}\quad (2\cos x)^m\sin 2m\varrho\pi=\sin mx+\frac{m}{1}\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x+\cdots,\\ \text{depuis}\quad x=2\varrho\pi-\frac{\pi}{2}\quad\text{jusqu'à}\quad x=2\varrho\pi+\frac{\pi}{2};\\ \text{3)}\quad (2\sin x)^m\cos m(2\varrho+\frac{1}{2})\pi=\cos mx-\frac{m}{1}\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x-\cdots,\\ \text{4)}\quad (2\sin x)^m\sin m(2\varrho+\frac{1}{2})\pi=\sin mx-\frac{m}{1}\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x-\cdots,\\ \text{depuis}\quad x=2\varrho\pi\quad\text{jusqu'à}\quad x=(2\varrho+1)\pi;\\ \text{5)}\quad (-2\cos x)^m\cos m(2\varrho+1)\pi=\cos mx+\frac{m}{1}\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x+\cdots,\\ \text{6)}\quad (-2\cos x)^m\sin m(2\varrho+1)\pi=\sin mx+\frac{m}{1}\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x+\cdots,\\ \text{depuis}\quad x=(2\varrho+\frac{1}{2})\pi\quad\text{jusqu'à}\quad x=(2\varrho+\frac{3}{2})\pi;\\ \text{7)}\quad (-2\sin x)^m\cos m(2\varrho+\frac{3}{2})\pi=\cos mx-\frac{m}{1}\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x-\cdots,\\ \text{8)}\quad (-2\sin x)^m\sin m(2\varrho+\frac{3}{2})\pi=\sin mx-\frac{m}{1}\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x-\cdots,\\ \text{depuis}\quad x=(2\varrho+1)\pi\quad\text{jusqu'à}\quad x=(2\varrho+2)\pi. \end{gathered}\]

\NFolio{I}{250}Ces formules ont encore lieu pour les valeurs limites de \(x\), lorsque \(m\) est positif. Lorsque \(m\) est compris entre \(-1\) et 0 ces valeurs sont exclues.

Comme cas particuliers on peut considérer les deux suivants:
\[\begin{gathered} \begin{aligned} (2\cos x)^m&=\cos mx+\frac{m}{1}\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x+\cdots,\\ 0&=\sin mx+\frac{m}{1}\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x+\cdots, \end{aligned}\\ \left(\text{depuis}\quad x=-\frac{\pi}{2}\quad\text{jusqu'à}\quad x=\frac{\pi}{2}\right). \end{gathered}\]

\PaperStart{I-15}{2}{I, XV. Sur quelques intégrales définies}{1}
\NFolio{I}{251}\PaperNo{XV.}
\PaperTitle{SUR QUELQUES INTÉGRALES DÉFINIES.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. II, Berlin 1827.}
\ShortRule
Lorsque une intégrale définie contient une quantité constante indéterminée, on peut souvent en déduire, par différentiation, une équation différentielle par laquelle l'intégrale définie peut se déterminer en fonction de la quantité constante. Le plus souvent cette équation différentielle est linéaire; si elle est en même temps du premier ordre, elle peut, comme on sait, s'intégrer. Quoique cela n'ait pas lieu en général, lorsque l'équation est du second ordre ou d'un ordre plus élevé, on peut pourtant quelquefois déduire de ces équations plusieurs relations intéressantes entre les intégrales définies. Montrer cela sera l'objet de ce mémoire.

Soit \(\frac{d^2y}{da^2}+p\frac{dy}{da}+qy=0\) une équation différentielle linéaire du second ordre entre \(y\) et \(a\), \(p\) et \(q\) étant deux fonctions de \(a\). Supposons qu'on connaisse deux intégrales particulières de cette équation, savoir \(y=y_1\) et \(y=y_2\), on aura
\[\frac{d^2y_1}{da^2}+p\frac{dy_1}{da}+qy_1=0;\quad \frac{d^2y_2}{da^2}+p\frac{dy_2}{da}+qy_2=0.\]
De ces équations on tire, en éliminant \(q\),
\[y_2\frac{d^2y_1}{da^2}-y_1\frac{d^2y_2}{da^2}=\frac{d\left(y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}\right)}{da}=-p\left(y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}\right),\] \NFolio{I}{252}donc en intégrant
\[y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}=e^{-\int p da},\tag{0}\]
\(e\) étant la base des logarithmes Népériens.

Supposons que les deux fonctions \(y_1\) et \(y_2\) soient exprimées en intégrales définies, de sorte que \(y_1=\int v dx\), \(y_2=\int u dx\), \(v\) et \(u\) étant des fonctions de \(x\) et de \(a\), cette relation entre \(y_1\) et \(y_2\) donne en substituant,
\[\int u dx\int\frac{dv}{da}dx-\int v dx\int\frac{du}{da}dx=e^{-\int p da}.\tag{1}\]
Cette équation exprime, comme on le voit, une relation entre les quatre intégrales \(\int u dx\), \(\int v dx\), \(\int\frac{du}{da}dx\), \(\int\frac{dv}{da}dx\). Il s'agit maintenant de trouver des intégrales qui puissent satisfaire à une équation différentielle du second ordre. Il y a plusieurs intégrales qui jouissent de cette propriété, et que nous allons considérer successivement.

I. Soit \(v=\frac{(x+a)^{\gamma+1}}{x^{1-\alpha}(1-x)^{1-\beta}}\) et \(y=\int_0^1\frac{(x+a)^{\gamma+1}dx}{x^{1-\alpha}(1-x)^{1-\beta}}\),
\[\frac{dy}{da}=(\gamma+1)\int_0^1\frac{(x+a)^{\gamma}dx}{x^{1-\alpha}(1-x)^{1-\beta}},\quad \frac{d^2y}{da^2}=\gamma(\gamma+1)\int_0^1\frac{(x+a)^{\gamma-1}dx}{x^{1-\alpha}(1-x)^{1-\beta}},\]
le signe \(\int_0^1\) dénotant que l'intégrale est prise depuis \(x=0\) jusqu'à \(x=1\). En différentiant la quantité \((x+a)^{\gamma}x^{\alpha}(1-x)^{\beta}=r\) par rapport à \(x\), on obtient
\[dr=dx.x^{\alpha-1}(1-x)^{\beta-1}(x+a)^{\gamma-1}[\gamma x(1-x)+\alpha(x+a)(1-x)-\beta(x+a)x].\]
Or
\[\begin{aligned}&\gamma x(1-x)+\alpha(x+a)(1-x)-\beta(x+a)x\\ &=-\gamma(a^2+a)+[a(\beta+\gamma)+(a+1)(\alpha+\gamma)](x+a)-(\alpha+\beta+\gamma)(x+a)^2,\end{aligned}\]
donc en intégrant entre les limites \(x=0\), \(x=1\), on obtient
\[\begin{aligned}&0=-\gamma(a^2+a)\int_0^1\frac{(x+a)^{\gamma-1}dx}{x^{1-\alpha}(1-x)^{1-\beta}}\\ &+[(\beta+\gamma)a+(\alpha+\gamma)(a+1)]\int_0^1\frac{(x+a)^{\gamma}dx}{x^{1-\alpha}(1-x)^{1-\beta}}-(\alpha+\beta+\gamma)\int_0^1\frac{(x+a)^{\gamma+1}dx}{x^{1-\alpha}(1-x)^{1-\beta}}.\end{aligned}\] \NFolio{I}{253}De cette équation on tire, en divisant par \(\frac{a^2+a}{\gamma+1}\) et substituant à la place des intégrales leurs valeurs en \(y\),
\[\frac{d^2y}{da^2}-\left(\frac{\alpha+\gamma}{a}+\frac{\beta+\gamma}{1+a}\right)\frac{dy}{da}+\frac{(\gamma+1)(\alpha+\beta+\gamma)}{a(a+1)}y=0.\tag{2}\]

Si l'on met à la place de \(\alpha\), \(\beta\), \(\gamma\) respectivement \(1-\beta\), \(1-\alpha\), \(\alpha+\beta+\gamma-1\), on aura la même équation, donc
\[y_1=\int_0^1\frac{(x+a)^{\gamma+1}dx}{x^{1-\alpha}(1-x)^{1-\beta}}\quad\text{et}\quad y_2=\int_0^1\frac{(x+a)^{\alpha+\beta+\gamma}dx}{x^{\beta}(1-x)^{\alpha}}\tag{3}\]
sont deux intégrales particulières de cette équation.

Or \(p=-\frac{\alpha+\gamma}{a}-\frac{\beta+\gamma}{1+a}\), et par conséquent \(e^{-\int p da}=Ca^{\alpha+\gamma}(1+a)^{\beta+\gamma}\), donc l'équation (0) donne
\[y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}=Ca^{\alpha+\gamma}(1+a)^{\beta+\gamma}.\tag{4}\]
Pour déterminer la quantité constante \(C\), soit \(a=\infty\), on trouvera facilement
\[C=-(\alpha+\beta-1)\int_0^1dx.x^{\alpha-1}(1-x)^{\beta-1}.\int_0^1dx.x^{-\beta}(1-x)^{-\alpha},\]
c'est-à-dire
\[C=\pi[\cot(\alpha\pi)+\cot(\beta\pi)].\]
Par suite l'équation (4) donne
\[\left\{\begin{aligned}&(\alpha+\beta+\gamma)\int_0^1\frac{dx(x+a)^{\gamma+1}}{x^{1-\alpha}(1-x)^{1-\beta}}\cdot\int_0^1\frac{dx(x+a)^{\alpha+\beta+\gamma-1}}{x^{\beta}(1-x)^{\alpha}}\\ &-(\gamma+1)\int_0^1\frac{dx(x+a)^{\gamma}}{x^{1-\alpha}(1-x)^{1-\beta}}\cdot\int_0^1\frac{dx(x+a)^{\alpha+\beta+\gamma}}{x^{\beta}(1-x)^{\alpha}}\\ &=-\pi[\cot(\alpha\pi)+\cot(\beta\pi)]a^{\alpha+\gamma}(1+a)^{\beta+\gamma}.\end{aligned}\right.\tag{5}\]
Le cas où \(\gamma=-\alpha-\beta\) mérite d'être remarqué. On a alors, comme on le voit aisément,
\[\int_0^1\frac{dx}{x^{1-\alpha}(1-x)^{1-\beta}(x+a)^{\alpha+\beta}}=\frac{1}{a^{\beta}(1+a)^{\alpha}}\int_0^1\frac{dx}{x^{1-\alpha}(1-x)^{1-\beta}}.\]
Or
\[\int_0^1\frac{dx}{x^{1-\alpha}(1-x)^{1-\beta}}=\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)},\] \NFolio{I}{254}\(\Gamma m\) étant égal à \(\int_0^{\infty}x^{m-1}e^{-x}dx\), donc
\[\int_0^1\frac{dx}{x^{1-\alpha}(1-x)^{1-\beta}(x+a)^{\alpha+\beta}}=\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)}\frac{1}{a^{\beta}(1+a)^{\alpha}}.\]

Soit p. ex. \(\beta=1-\alpha\), on aura
\[\int_0^1\frac{dx}{(1-x)^{\alpha}x^{1-\alpha}(x+a)}=\frac{\Gamma\alpha.\Gamma(1-\alpha)}{\Gamma(1)}\frac{1}{a^{1-\alpha}(1+a)^{\alpha}},\]
or \(\Gamma(1)=1\), \(\Gamma\alpha.\Gamma(1-\alpha)=\frac{\pi}{\sin\alpha\pi}\), donc
\[\int_0^1\frac{dx}{(x+a)x^{1-\alpha}(1-x)^{\alpha}}=\frac{\pi}{\sin\alpha\pi}\frac{1}{a^{1-\alpha}(1+a)^{\alpha}}.\]

II. Soit \(y=\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma}}\). En différentiant on obtient
\[\begin{aligned}\frac{dy}{da}&=-\gamma\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+1}},\\ \frac{d^2y}{da^2}&=\gamma(\gamma+1)\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+2}}.\end{aligned}\]
Lorsqu'on différentie la fonction \(x^{1-\alpha}(1+x)^{1-\beta}(x+a)^{-\gamma-1}=r\), on obtient
\[\begin{aligned}dr&=\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+2}}[(1-\alpha)(1+x)(x+a)+(1-\beta)x(x+a)-(\gamma+1)x(1+x)]\\ &=\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+2}}q,\end{aligned}\]
donc, puisque
\[\begin{aligned}q=(\gamma+1)(1-a)a-[(\alpha+\gamma)(1-a)-(\gamma+\beta)a](x+a)&\\ +(1-\alpha-\beta-\gamma)(x+a)^2&:\end{aligned}\]
\[\begin{aligned}&dr=(\gamma+1)a(1-a)\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+2}}\\ &-[(\alpha+\gamma)(1-a)-(\beta+\gamma)a]\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+1}}+(1-\alpha-\beta-\gamma)\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma}}.\end{aligned}\]
On tire de là en intégrant
\[\frac{d^2y}{da^2}+\left(\frac{\alpha+\gamma}{a}-\frac{\beta+\gamma}{1-a}\right)\frac{dy}{da}+\frac{\gamma(1-\alpha-\beta-\gamma)}{a(1-a)}y=0.\tag{6}\]

En mettant respectivement \(1-\beta\), \(1-\alpha\), \(\gamma+\alpha+\beta-1\) à la place de \(\alpha\), \(\beta\), \(\gamma\), il en résulte la même équation, donc \NFolio{I}{255}\[y_1=\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma}}\quad\text{et}\quad y_2=\int_0^{\infty}\frac{x^{\beta-1}dx}{(1+x)^{1-\alpha}(x+a)^{\alpha+\beta+\gamma-1}},\]
sont deux intégrales particulières de cette équation.

Or, puisque \(p=\frac{\alpha+\gamma}{a}-\frac{\beta+\gamma}{1-a}\) et par suite \(e^{-\int p da}=\frac{C}{a^{\alpha+\gamma}(1-a)^{\beta+\gamma}}\), on a en vertu de l'équation (0)
\[y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}=\frac{C}{a^{\alpha+\gamma}(1-a)^{\beta+\gamma}}.\]
En faisant \(a=1\), on trouve \(C=0\), et par conséquent
\[y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}=0,\]
c'est-à-dire \(y_1=Cy_2\), \(C\) étant une constante. Pour la trouver on fera \(a=1\); on aura
\[\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta+\gamma}}=C\int_0^{\infty}\frac{x^{\beta-1}dx}{(1+x)^{\beta+\gamma}}.\]
Or
\[\begin{aligned}\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta+\gamma}}&=\frac{\Gamma(1-\alpha)\Gamma(\alpha+\beta+\gamma-1)}{\Gamma(\beta+\gamma)}\\ \int_0^{\infty}\frac{x^{\beta-1}dx}{(1+x)^{\beta+\gamma}}&=\frac{\Gamma\beta.\Gamma\gamma}{\Gamma(\beta+\gamma)},\end{aligned}\]
donc
\[C=\frac{\Gamma(1-\alpha)\Gamma(\alpha+\beta+\gamma-1)}{\Gamma\beta.\Gamma\gamma}.\]
Par conséquent l'équation \(y_1=Cy_2\) donne
\[\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma}}=\frac{\Gamma(1-\alpha)\Gamma(\alpha+\beta+\gamma-1)}{\Gamma\beta.\Gamma\gamma}\int_0^{\infty}\frac{x^{\beta-1}dx}{(1+x)^{1-\alpha}(x+a)^{\alpha+\beta+\gamma-1}}.\]

Si dans l'équation (6) on met \((1-a)\) à la place de \(a\), \(\beta\) et \(\alpha\) à la place de \(\alpha\) et \(\beta\), elle ne change pas de forme.

Il s'ensuit que
\[y_3=\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\alpha}(x+1-a)^{\gamma}}\]
est de même une intégrale particulière de la même équation. On a donc
\[y_3\frac{dy_1}{da}-y_1\frac{dy_3}{da}=\frac{C}{a^{\alpha+\gamma}(1-a)^{\beta+\gamma}}.\] \NFolio{I}{256}En mettant \(xa\) à la place de \(x\) dans l'expression de \(y_1\), on obtient
\[y_1=a^{-\alpha-\gamma+1}\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma}(1+ax)^{\beta}};\quad \frac{dy_1}{da}=-\gamma a^{-\alpha-\gamma}\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma+1}(1+ax)^{\beta}}.\]
On trouve de même, en mettant \((1-a)x\) à la place de \(x\),
\[\begin{aligned}y_3&=(1-a)^{-\beta-\gamma+1}\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\gamma}[1+(1-a)x]^{\alpha}},\\ \frac{dy_3}{da}&=\gamma(1-a)^{-\beta-\gamma}\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\gamma+1}[1+(1-a)x]^{\alpha}}.\end{aligned}\]
En substituant ces valeurs, multipliant par \(a^{\alpha+\gamma}(1-a)^{\beta+\gamma}\) et écrivant \(C\) au lieu de \(-\frac{C}{\gamma}\), on trouve
\[\left\{\begin{aligned}&C=a\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma}(1+ax)^{\beta}}\cdot\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\gamma+1}[1+(1-a)x]^{\alpha}}\\ &+(1-a)\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\gamma}[1+(1-a)x]^{\alpha}}\cdot\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma+1}(1+ax)^{\beta}}.\end{aligned}\right.\tag{7}\]
Pour trouver \(C\), soit \(a=0\), on aura
\[C=\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\gamma+\alpha}}\cdot\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma+1}}=\frac{\Gamma(1-\alpha)\Gamma(1-\beta)}{\Gamma(\gamma+1)}\Gamma(\alpha+\beta+\gamma-1).\]

Si l'on fait p. ex. \(\beta=1-\alpha\), on aura en remarquant que
\[\Gamma(1-\alpha)\Gamma\alpha=\frac{\pi}{\sin\alpha\pi},\quad \Gamma(\gamma+1)=\gamma.\Gamma\gamma:\]
\[\begin{aligned}\frac{\pi}{\gamma.\sin\alpha\pi}&=a\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma}(1+ax)^{1-\alpha}}\cdot\int_0^{\infty}\frac{x^{\alpha-1}dx}{(1+x)^{\gamma+1}[1+(1-a)x]^{\alpha}}\\ &+(1-a)\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma+1}(1+ax)^{1-\alpha}}\cdot\int_0^{\infty}\frac{x^{\alpha-1}dx}{(1+x)^{\gamma}[1+(1-a)x]^{\alpha}}.\end{aligned}\]
Lorsque \(\alpha=\gamma=\frac{1}{2}\) on a
\[\begin{aligned}2\pi&=a\int_0^{\infty}\frac{dx}{\sqrt{x(1+x)(1+ax)}}\cdot\int_0^{\infty}\frac{dx}{\sqrt{x(1+x)^3[1+(1-a)x]}}\\ &+(1-a)\int_0^{\infty}\frac{dx}{\sqrt{x(1+x)[1+(1-a)x]}}\cdot\int_0^{\infty}\frac{dx}{\sqrt{x(1+x)^3(1+ax)}}.\end{aligned}\]

\NFolio{I}{257}Toutes ces intégrales peuvent s'exprimer par des fonctions elliptiques. En effet, soit \(x=(\operatorname{tang}\varphi)^2\), on aura après quelques transformations légères
\[\begin{aligned}\frac{\pi}{2}=a\int_0^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-(1-a)\sin^2\varphi}}\cdot\int_0^{\frac{\pi}{2}}\frac{d\varphi.\cos^2\varphi}{\sqrt{1-a.\sin^2\varphi}}&\\ +(1-a)\int_0^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-a\sin^2\varphi}}\cdot\int_0^{\frac{\pi}{2}}\frac{d\varphi.\cos^2\varphi}{\sqrt{1-(1-a)\sin^2\varphi}}&,\end{aligned}\]
c'est-à-dire, lorsqu'on fait \(a=c^2\), \(b^2=1-c^2\),
\[\frac{\pi}{2}=F^1(c)E^1(b)+F^1(b)E^1(c)-F^1(c)F^1(b),\]
où, d'après la notation de M. \emph{Legendre},
\[F^1(c)=\int_0^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-c^2\sin^2\varphi}},\quad E^1(c)=\int_0^{\frac{\pi}{2}}d\varphi.\sqrt{1-c^2\sin^2\varphi}.\]

La formule ci-dessus se trouve dans les \emph{Exercices de Calcul intégral par M. Legendre}, t. I, \Go{fr-f-I-61}{p. 61}.

Dans la formule générale (7) les intégrales peuvent s'exprimer par d'autres dont les limites sont \(0\) et \(1\). Soit à cet effet \(x=\frac{y}{1-y}\); on aura
\[\left\{\begin{aligned}\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(\alpha+\beta+\gamma-1)}{\Gamma(\gamma+1)}=a\int_0^1\frac{dy(1-y)^{\alpha+\beta+\gamma-2}}{y^{\alpha}[1-(1-a)y]^{\beta}}\cdot\int_0^1\frac{dy(1-y)^{\alpha+\beta+\gamma-1}}{y^{\beta}(1-ay)^{\alpha}}&\\ +(1-a)\int_0^1\frac{dy(1-y)^{\alpha+\beta+\gamma-1}}{y^{\alpha}[1-(1-a)y]^{\beta}}\cdot\int_0^1\frac{dy(1-y)^{\alpha+\beta+\gamma-2}}{y^{\beta}(1-ay)^{\alpha}}&.\end{aligned}\right.\tag{8}\]

Nous avons vu plus haut que
\[\int_0^1\frac{dx}{x^{1-\alpha}(1-x)^{1-\beta}(x+a)^{\alpha+\beta}}=\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)}\cdot\frac{1}{a^{\beta}(1+a)^{\alpha}}.\]

On peut trouver, comme il suit, une expression plus générale de laquelle celle-ci est un cas particulier. En différentiant l'intégrale
\[y=\int_0^x\frac{dx.x^{\alpha-1}(1-x)^{\beta-1}}{(x+a)^{\alpha+\beta}}\]
par rapport à \(a\), on obtient
\[\frac{dy}{da}=-(\alpha+\beta)\int_0^x\frac{dx.x^{\alpha-1}(1-x)^{\beta-1}}{(x+a)^{\alpha+\beta+1}}.\]

\NFolio{I}{258}Il s'ensuit que
\[\frac{dy}{da}+\left(\frac{\alpha}{1+a}+\frac{\beta}{a}\right)y=-\frac{x^{\alpha}(1-x)^{\beta}}{a(1+a)(x+a)^{\alpha+\beta}}.\]
En multipliant cette équation par \(a^{\beta}(1+a)^{\alpha}\), le premier membre devient une différentielle complète, égale à \(d[y.a^{\beta}(1+a)^{\alpha}]\), on aura donc en intégrant
\[y.a^{\beta}(1+a)^{\alpha}=C-x^{\alpha}(1-x)^{\beta}\int_0^a\frac{da.a^{\beta-1}(1+a)^{\alpha-1}}{(a+x)^{\alpha+\beta}}.\]

Pour trouver \(C\), qui peut être une fonction de \(x\), nous ferons \(a=\infty\). On aura
\[y.a^{\beta}(1+a)^{\alpha}=\int_0^xdx.x^{\alpha-1}(1-x)^{\beta-1},\]
et par conséquent,
\[C=\int_0^xdx.x^{\alpha-1}(1-x)^{\beta-1}+x^{\alpha}(1-x)^{\beta}\int_0^{\infty}\frac{da.a^{\beta-1}(1+a)^{\alpha-1}}{(a+x)^{\alpha+\beta}}.\]
Si l'on fait \(a=\frac{x-xy}{y-x}\), et par suite \(y=\frac{x+ax}{a+x}\), on trouvera
\[\begin{aligned}&\int_0^{\infty}\frac{da.a^{\beta-1}(1+a)^{\alpha-1}}{(a+x)^{\alpha+\beta}}=-x^{-\alpha}(1-x)^{-\beta}\int_1^xdy.y^{\alpha-1}(1-y)^{\beta-1}\\ &=x^{-\alpha}(1-x)^{-\beta}\left(-\int_0^xdx.x^{\alpha-1}(1-x)^{\beta-1}+\int_0^1dx.x^{\alpha-1}(1-x)^{\beta-1}\right).\end{aligned}\]
En substituant cette valeur, on obtient
\[C=\int_0^1dx.x^{\alpha-1}(1-x)^{\beta-1}=\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)},\]
et par conséquent
\[\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)}=a^{\beta}(1+a)^{\alpha}\int_0^x\frac{dx.x^{\alpha-1}(1-x)^{\beta-1}}{(x+a)^{\alpha+\beta}}+x^{\alpha}(1-x)^{\beta}\int_0^a\frac{da.a^{\beta-1}(1+a)^{\alpha-1}}{(x+a)^{\alpha+\beta}}.\]

Si p. ex. \(\alpha+\beta=1\), on aura
\[\frac{\pi}{\sin\alpha\pi}=\frac{(1+a)^{\alpha}}{a^{\alpha-1}}\int_0^x\frac{dx.x^{\alpha-1}(1-x)^{-\alpha}}{x+a}+\frac{x^{\alpha}}{(1-x)^{\alpha-1}}\int_0^a\frac{da.a^{-\alpha}(1+a)^{\alpha-1}}{x+a}.\]
Si de plus \(\alpha=\frac{1}{2}\), on obtient
\[\pi=\sqrt{a+a^2}\int_0^x\frac{dx}{(x+a)\sqrt{x-x^2}}+\sqrt{x-x^2}\int_0^a\frac{da}{(a+x)\sqrt{a+a^2}},\] \NFolio{I}{259}ce qui est juste, car
\[\begin{aligned}\int_0^x\frac{dx}{(x+a)\sqrt{x-x^2}}&=\frac{2}{\sqrt{a+a^2}}\operatorname{arc.\,tang}\sqrt{\frac{x+xa}{a-ax}},\\ \int_0^a\frac{da}{(a+x)\sqrt{a+a^2}}&=\frac{2}{\sqrt{x-x^2}}\operatorname{arc.\,tang}\sqrt{\frac{a-ax}{x+xa}};\end{aligned}\]
et \(\operatorname{arc.\,tang}z+\operatorname{arc.\,tang}\frac{1}{z}=\frac{\pi}{2}\).

III. Soit \(y=\int_0^1e^{-ax}x^{\alpha-1}(1-x)^{\beta-1}dx\), où \(\alpha>0\), \(\beta>0\).

En différentiant par rapport à \(a\) on obtient
\[\begin{aligned}\frac{dy}{da}&=-\int_0^1e^{-ax}x^{\alpha}(1-x)^{\beta-1}dx,\\ \frac{d^2y}{da^2}&=\int_0^1e^{-ax}x^{\alpha+1}(1-x)^{\beta-1}dx.\end{aligned}\]

Lorsqu'on différentie la fonction \(r=e^{-ax}x^{\alpha}(1-x)^{\beta}\) par rapport à \(x\) on obtient
\[\begin{aligned}dr=\alpha e^{-ax}x^{\alpha-1}(1-x)^{\beta-1}dx-(\alpha+\beta+a)e^{-ax}x^{\alpha}(1-x)^{\beta-1}dx&\\ +ae^{-ax}x^{\alpha+1}(1-x)^{\beta-1}dx&,\end{aligned}\]
donc en intégrant depuis \(x=0\) jusqu'à \(x=1\), et substituant pour les intégrales leurs valeurs en \(y\), \(\frac{dy}{da}\) et \(\frac{d^2y}{da^2}\):
\[\frac{d^2y}{da^2}+\left(\frac{\alpha+\beta}{a}+1\right)\frac{dy}{da}+\frac{\alpha}{a}y=0.\]

On satisfait aussi à cette équation en faisant
\[y=y_1=\int_1^{\infty}e^{-ax}x^{\alpha-1}(x-1)^{\beta-1}dx,\]
\(a\) étant positif. Or on a \(p=\frac{\alpha+\beta}{a}+1\), donc \(e^{-\int p da}=\frac{C}{e^aa^{\alpha+\beta}}\). Donc l'équation (0) donne
\[y_1\frac{dy}{da}-y\frac{dy_1}{da}=\frac{C}{e^aa^{\alpha+\beta}}.\]

\NFolio{I}{260}Si dans l'expression de \(y_1\) on met \(x+1\) à la place de \(x\), on trouve
\[\begin{aligned}y_1&=e^{-a}\int_0^{\infty}e^{-ax}x^{\beta-1}(1+x)^{\alpha-1}dx,\\ \frac{dy_1}{da}&=-e^{-a}\int_0^{\infty}e^{-ax}x^{\beta-1}(1+x)^{\alpha}dx,\end{aligned}\]
ou bien, en mettant \(\frac{x}{a}\) à la place de \(x\),
\[\begin{aligned}y_1&=e^{-a}a^{-\alpha-\beta+1}\int_0^{\infty}e^{-x}x^{\beta-1}(a+x)^{\alpha-1}dx,\\ \frac{dy_1}{da}&=-e^{-a}a^{-\alpha-\beta}\int_0^{\infty}e^{-x}x^{\beta-1}(a+x)^{\alpha}dx.\end{aligned}\]
En substituant ces valeurs de \(y_1\), \(\frac{dy_1}{da}\) de même que celles de \(y\), \(\frac{dy}{da}\), en multipliant par \(e^aa^{\alpha+\beta}\), et faisant \(a=0\), on trouvera
\[C=\int_0^{\infty}e^{-x}dx.x^{\beta+\alpha-1}.\int_0^1dx.x^{\alpha-1}(1-x)^{\beta-1},\]
c'est-à-dire
\[C=\Gamma(\alpha+\beta)\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)}=\Gamma\alpha.\Gamma\beta.\]
On aura donc
\[\begin{aligned}\Gamma\alpha.\Gamma\beta=\int_0^1e^{-ax}dx.x^{\alpha-1}(1-x)^{\beta-1}.\int_0^{\infty}e^{-x}dx.x^{\beta-1}(a+x)^{\alpha}&\\ -a\int_0^1e^{-ax}dx.x^{\alpha}(1-x)^{\beta-1}.\int_0^{\infty}e^{-x}dx.x^{\beta-1}(a+x)^{\alpha-1}&.\end{aligned}\]
Lorsque \(\beta=1-\alpha\), on a
\[\begin{aligned}\frac{\pi}{\sin\alpha\pi}=\int_0^1\frac{dx}{x}e^{-ax}\left(\frac{x}{1-x}\right)^{\alpha}.\int_0^{\infty}e^{-x}dx\left(1+\frac{a}{x}\right)^{\alpha}&\\ -a\int_0^1dx.e^{-ax}\left(\frac{x}{1-x}\right)^{\alpha}.\int_0^{\infty}\frac{dx}{x+a}e^{-x}\left(1+\frac{a}{x}\right)^{\alpha}&.\end{aligned}\]

IV. Soit
\[y=\int_0^{\infty}e^{ax-x^2}x^{\alpha-1}dx,\quad\text{où}\quad \alpha>0.\]

En différentiant on aura \NFolio{I}{261}\[\frac{dy}{da}=\int_0^{\infty}e^{ax-x^2}x^{\alpha}dx,\quad \frac{d^2y}{da^2}=\int_0^{\infty}e^{ax-x^2}x^{\alpha+1}dx.\]
Or
\[d(e^{ax-x^2}x^{\alpha})=dx.e^{ax-x^2}x^{\alpha-1}(\alpha+ax-2x^2),\]
donc en intégrant depuis \(x=0\), jusqu'à \(x=\infty\), en substituant les valeurs des intégrales en \(y\), \(\frac{dy}{da}\) et \(\frac{d^2y}{da^2}\), et divisant par \(-2\), on aura
\[\frac{d^2y}{da^2}-\frac{1}{2}a\frac{dy}{da}-\frac{1}{2}\alpha y=0.\]
Cette équation conserve la même forme lorsqu'on remplace \(a\) par \(-a\), donc
\[y=y_1=\int_0^{\infty}e^{-ax-x^2}x^{\alpha-1}dx\]
est de même une intégrale particulière de cette équation. Puisque \(p\) est égal à \(-\frac{1}{2}a\), on a \(e^{-\int p da}=Ce^{\frac{a^2}{4}}\), et par conséquent,
\[y_1\frac{dy}{da}-y\frac{dy_1}{da}=Ce^{\frac{a^2}{4}}.\]

Si, pour trouver la quantité constante \(C\), on fait \(a=0\), on trouvera
\[\begin{aligned}y&=\int_0^{\infty}e^{-x^2}x^{\alpha-1}dx=\frac{1}{2}\Gamma\left(\frac{\alpha}{2}\right),\\ \frac{dy}{da}&=\int_0^{\infty}e^{-x^2}x^{\alpha}dx=\frac{1}{2}\Gamma\left(\frac{\alpha+1}{2}\right),\\ y_1&=\int_0^{\infty}e^{-x^2}x^{\alpha-1}dx=\frac{1}{2}\Gamma\left(\frac{\alpha}{2}\right),\\ \frac{dy_1}{da}&=-\int_0^{\infty}e^{-x^2}x^{\alpha}dx=-\frac{1}{2}\Gamma\left(\frac{\alpha+1}{2}\right),\end{aligned}\]
donc en substituant:
\[C=\frac{1}{2}\Gamma\left(\frac{\alpha+1}{2}\right)\Gamma\left(\frac{\alpha}{2}\right),\]
et par suite
\[\begin{aligned}\frac{1}{2}\Gamma\left(\frac{\alpha+1}{2}\right)\Gamma\left(\frac{\alpha}{2}\right)e^{\frac{a^2}{4}}=\int_0^{\infty}e^{ax-x^2}dx.x^{\alpha-1}.\int_0^{\infty}e^{-ax-x^2}dx.x^{\alpha}&\\ +\int_0^{\infty}e^{ax-x^2}dx.x^{\alpha}.\int_0^{\infty}e^{-ax-x^2}dx.x^{\alpha-1}&.\end{aligned}\] \NFolio{I}{262}Si l'on met \(a\sqrt{-1}\) à la place de \(a\), on obtient la formule suivante:
\[\begin{aligned}\frac{1}{4}\Gamma\left(\frac{\alpha+1}{2}\right)\Gamma\left(\frac{\alpha}{2}\right)e^{-\frac{a^2}{4}}&=\int_0^{\infty}dx.e^{-x^2}\cos ax.x^{\alpha-1}.\int_0^{\infty}dx.e^{-x^2}\cos ax.x^{\alpha}\\ &+\int_0^{\infty}dx.e^{-x^2}\sin ax x^{\alpha-1}.\int_0^{\infty}dx.e^{-x^2}\sin ax.x^{\alpha}.\end{aligned}\]

Note. Les quantités constantes (exposants), qui se trouvent dans les intégrales de ce mémoire, doivent avoir des valeurs telles que les intégrales ne deviennent pas infinies. Ces valeurs sont faciles à trouver.

\ShortRule
\PaperStart{I-16}{2}{I, XVI. Recherches sur les fonctions elliptiques}{1}
\NFolio{I}{263}\PaperNo{XVI.}
\PaperTitle{RECHERCHES SUR LES FONCTIONS ELLIPTIQUES.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 2, 3. Berlin 1827, 1828.}
\ShortRule
Depuis longtemps les fonctions logarithmiques, et les fonctions exponentielles et circulaires, ont été les seules fonctions transcendantes, qui ont attiré l'attention des géomètres. Ce n'est que dans ces derniers temps, qu'on a commencé à en considérer quelques autres. Parmi celles-ci il faut distinguer les fonctions nommées elliptiques, tant pour leur\Sic{M0151} belles propriétés analytiques, que pour leur application dans les diverses branches des mathématiques. La première idée de ces fonctions à\Sic{M0152} été donnée par l'immortel \emph{Euler}, en démontrant, que l'équation séparée
\[\frac{dx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}}+\frac{dy}{\sqrt{\alpha+\beta y+\gamma y^2+\delta y^3+\varepsilon y^4}}=0\]
est intégrable algébriquement. Après \emph{Euler}, \emph{Lagrange} y a ajouté quelque chose, en donnant son élégante théorie de la transformation de l'intégrale \(\int\frac{R.dx}{\sqrt{(1-p^2x^2)(1-q^2x^2)}}\), où \(R\) est une fonction rationnelle de \(x\). Mais le premier et, si je ne me trompe, le seul, qui ait approfondi la nature de ces fonctions, est M. \emph{Legendre}, qui, d'abord dans un mémoire sur les fonctions elliptiques, et ensuite dans ses excellents Exercices de mathématiques, a développé nombre de propriétés élégantes de ces fonctions, et en a montré l'application. Depuis la publication de cet ouvrage, rien n'a été ajouté à la \NFolio{I}{264}théorie de M. \emph{Legendre}. Je crois qu'on ne verra pas ici sans plaisir des recherches ultérieures sur ces fonctions.

En général on comprend sous la dénomination de fonctions elliptiques, toute fonction comprise dans l'intégrale
\[\int\frac{Rdx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}},\]
où \(R\) est une fonction rationnelle et \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) sont des quantités constantes et \emph{réelles}. M. \emph{Legendre} a démontré que par des substitutions convenables on peut toujours ramener cette intégrale à la forme
\[\int\frac{Pdy}{\sqrt{a+by^2+cy^4}},\]
où \(P\) est une fonction rationnelle de \(y^2\). Par des réductions convenables, cette intégrale peut être ensuite ramenée à la forme
\[\int\frac{A+By^2}{C+Dy^2}\frac{dy}{\sqrt{a+by^2+cy^4}},\]
et celle-ci à
\[\int\frac{A+B\sin^2\theta}{C+D\sin^2\theta}\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\]
où \(c\) est réel et moindre que l'unité.

Il suit de là, que toute fonction elliptique peut être réduite à l'une des trois formes:
\[\int\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}};\quad \int d\theta\sqrt{1-c^2\sin^2\theta},\quad \int\frac{d\theta}{(1+n\sin^2\theta)\sqrt{1-c^2\sin^2\theta}},\]
auxquelles M. \emph{Legendre} donne les noms de fonctions elliptiques de la première, seconde et troisième espèce. Ce sont ces trois fonctions que M. \emph{Legendre} a considérées, surtout la première, qui a les propriétés les plus remarquables et les plus simples.

Je me propose, dans ce mémoire, de considérer la fonction inverse, c'est-à-dire la fonction \(\varphi\alpha\), déterminée par les équations
\[\begin{gathered}\alpha=\int\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\\ \sin\theta=\varphi\alpha=x.\end{gathered}\]
La dernière équation donne
\[d\theta\sqrt{1-\sin^2\theta}=d(\varphi\alpha)=dx,\] \NFolio{I}{265}donc
\[\alpha=\int_0\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\]
M. \emph{Legendre} suppose \(c^2\) positif, mais j'ai remarqué que les formules deviennent plus simples, en supposant \(c^2\) négatif, égal à \(-e^2\). De même j'écris pour plus de symétrie \(1-c^2x^2\) au lieu de \(1-x^2\), en sorte que la fonction \(\varphi\alpha=x\) sera donnée par l'équation
\[\alpha=\int_0\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}},\]
ou bien
\[\varphi'\alpha=\sqrt{(1-c^2\varphi^2\alpha)(1+e^2\varphi^2\alpha)}.\]
Pour abréger, j'introduis deux autres fonctions de \(\alpha\), savoir
\[f\alpha=\sqrt{1-c^2\varphi^2\alpha};\quad F\alpha=\sqrt{1+e^2\varphi^2\alpha}.\]

Plusieurs propriétés de ces fonctions se déduisent immédiatement des propriétés connues de la fonction elliptique de la première espèce, mais d'autres sont plus cachées. Par exemple on démontre que les équations \(\varphi\alpha=0\), \(f\alpha=0\), \(F\alpha=0\) ont un nombre infini de racines, qu'on peut trouver toutes. Une des propriétés les plus remarquables est qu'on peut exprimer rationnellement \(\varphi(m\alpha)\), \(f(m\alpha)\), \(F(m\alpha)\) (\(m\) étant un nombre entier) en \(\varphi\alpha\), \(f\alpha\), \(F\alpha\). Aussi rien n'est plus facile que de trouver \(\varphi(m\alpha)\), \(f(m\alpha)\), \(F(m\alpha)\), lorsqu'on connaît \(\varphi\alpha\), \(f\alpha\), \(F\alpha\); mais le problème inverse, savoir de déterminer \(\varphi\alpha\), \(f\alpha\), \(Fa\Sic{E265}\) en \(\varphi(m\alpha)\), \(f(m\alpha)\), \(F(m\alpha)\), est plus difficile, parcequ'il dépend d'une équation d'un degré élevé (savoir du degré \(m^2\)).

La résolution de cette équation est l'objet principal de ce mémoire. D'abord on fera voir, comment on peut trouver toutes les racines, au moyen des fonctions \(\varphi\), \(f\), \(F\). On traitera ensuite de la résolution algébrique de l'équation en question, et on parviendra à ce résultat remarquable, que \(\varphi\frac{\alpha}{m}\), \(f\frac{\alpha}{m}\), \(F\frac{\alpha}{m}\) peuvent être exprimés en \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), par une formule qui, par rapport à \(\alpha\), ne contient d'autres irrationnalités que des radicaux. Cela donne une classe très générale d'équations qui sont résolubles algébriquement. Il est à remarquer que les expressions des racines contiennent des quantités constantes qui, en général, ne sont pas exprimables par des quantités algébriques. Ces quantités constantes dépendent d'une équation du degré \(m^2-1\). On fera voir comment, au moyen de fonctions algébriques, \NFolio{I}{266}on peut en ramener la résolution à celle d'une équation du degré \(m+1\). On donnera plusieurs expressions des fonctions \(\varphi(2n+1)\alpha\), \(f(2n+1)\alpha\), \(F(2n+1)\alpha\) en fonction de \(\varphi\alpha\), \(f\alpha\), \(F\alpha\). On en déduira ensuite les valeurs de \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) en fonction de \(\alpha\). On démontrera, que ces fonctions peuvent être décomposées en un nombre infini de facteurs, et même en une infinité de fractions partielles.

\Head{\SecMark{I-16-s11}{§ I. Propriétés fondamentales des fonctions φα, fα, Fα.}§ I.}
\Head{\emph{Propriétes\Sic{M0155} fondamentales des fonctions \(\varphi\alpha\), \(fa\Sic{G266}\), \(F\alpha\).}}
\Head{1.}
En supposant que
\[\varphi\alpha=x,\tag{1}\]
on aura en vertu de ce qui précède
\[\alpha=\int_0^x\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}.\tag{2}\]
Par là on voit que \(\alpha\), considéré comme fonction de \(x\), est positif depuis \(x=0\) jusqu'à \(x=\frac{1}{c}\). En faisant donc
\[\frac{\omega}{2}=\int_0^{\frac{1}{c}}\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}},\tag{3}\]
il est évident que \(\varphi\alpha\) est positif et va en augmentant depuis \(\alpha=0\) jusqu'à \(\alpha=\frac{\omega}{2}\), et qu'on aura
\[\varphi(0)=0,\quad \varphi\left(\frac{\omega}{2}\right)=\frac{1}{c}.\tag{4}\]
Comme \(\alpha\) change de signe, lorsqu'on écrit \(-x\) à la place de \(x\), il en est de même de la fonction \(\varphi\alpha\) par rapport à \(\alpha\), et par conséquent on aura l'équation
\[\varphi(-\alpha)=-\varphi\alpha.\tag{5}\]
En mettant dans (1) \(xi\) au lieu de \(x\) (où \(i\), pour abréger, représente la quantité imaginaire \(\sqrt{-1}\)) et désignant la valeur de \(\alpha\) par \(\beta i\), il viendra
\[xi=\varphi(\beta i)\quad\text{et}\quad \beta=\int_0^x\frac{dx}{\sqrt{(1+c^2x^2)(1-e^2x^2)}}.\tag{6}\] \NFolio{I}{267}\(\beta\) est réel et positif depuis \(x=0\) jusqu'à \(x=\frac{1}{e}\), donc en faisant
\[\frac{\varpi}{2}=\int_0^{\frac{1}{e}}\frac{dx}{\sqrt{(1-e^2x^2)(1+c^2x^2)}},\tag{7}\]
\(x\) sera positif, depuis \(\beta=0\) jusqu'à \(\beta=\frac{\varpi}{2}\), c'est-à-dire que la fonction \(\frac{1}{i}\varphi(\beta i)\) sera positive entre les mêmes limites. En faisant \(\beta=\alpha\) et \(y=\frac{\varphi(\alpha i)}{i}\), on a
\[\alpha=\int_0^y\frac{dy}{\sqrt{(1-e^2y^2)(1+c^2y^2)}},\]
donc on voit, qu'en supposant \(c\) au lieu de \(e\) et \(e\) au lieu de \(c\),
\[\frac{\varphi(\alpha i)}{i}\quad\text{se changera en}\quad \varphi\alpha.\]
Et comme
\[\begin{aligned}f\alpha&=\sqrt{1-c^2\varphi^2\alpha},\\ F\alpha&=\sqrt{1+e^2\varphi^2\alpha},\end{aligned}\]
on voit que par le changement de \(c\) en \(e\) et \(e\) en \(c\), \(f(\alpha i)\) et \(F(\alpha i)\) se changeront respectivement en \(F\alpha\) et \(f\alpha\). Enfin les équations (3) et (7) font voir que par la même transformation \(\omega\) et \(\varpi\) se changeront respectivement en \(\varpi\) et \(\omega\).

D'après la formule (7) on aura \(x=\frac{1}{e}\) pour \(\beta=\frac{\varpi}{2}\), donc en vertu de l'équation \(xi=\varphi(\beta i)\), il viendra
\[\varphi\left(\frac{\varpi i}{2}\right)=i\cdot\frac{1}{e}.\tag{8}\]

\Head{2.}
En vertu de ce qui précède, on aura les valeurs de \(\varphi\alpha\) pour toute valeur réelle de \(\alpha\), comprise entre \(-\frac{\omega}{2}\) et \(+\frac{\omega}{2}\), et pour toute valeur imaginaire de la forme \(\beta i\) de cette quantité, si \(\beta\) est une quantité contenue entre les limites \(-\frac{\varpi}{2}\) et \(+\frac{\varpi}{2}\). Il s'agit maintenant de trouver la valeur de cette fonction pour une valeur quelconque, réelle ou imaginaire, de la \NFolio{I}{268}variable. Pour y parvenir, nous allons d'abord établir les propriétés fondamentales des fonctions \(\varphi\), \(f\) et \(F\).

Ayant
\[\begin{aligned}f^2\alpha&=1-c^2\varphi^2\alpha,\\ F^2\alpha&=1+e^2\varphi^2\alpha,\end{aligned}\]
on aura, en différentiant
\[\begin{aligned}f\alpha.f'\alpha&=-c^2\varphi\alpha.\varphi'\alpha,\\ F\alpha.F'\alpha&=e^2\varphi\alpha.\varphi'\alpha.\end{aligned}\]
Or d'après (2) on a
\[\varphi'\alpha=\sqrt{(1-c^2\varphi^2\alpha)(1+e^2\varphi^2\alpha)}=f\alpha.F\alpha,\]
donc, en substituant cette valeur de \(\varphi'\alpha\) dans les deux équations précédentes, on trouvera que les fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) sont liées entre elles par les équations
\[\left\{\begin{aligned}\varphi'\alpha&=f\alpha.F\alpha,\\ f'\alpha&=-c^2\varphi\alpha.F\alpha,\\ F'\alpha&=e^2\varphi\alpha.f\alpha.\end{aligned}\right.\tag{9}\]
Cela posé, je dis qu'en désignant par \(\alpha\) et \(\beta\) deux indéterminées, on aura
\[\left\{\begin{aligned}\varphi(\alpha+\beta)&=\frac{\varphi\alpha.f\beta.F\beta+\varphi\beta.f\alpha.F\alpha}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta},\\ f(\alpha+\beta)&=\frac{f\alpha.f\beta-c^2\varphi\alpha.\varphi\beta.F\alpha.F\beta}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta},\\ F(\alpha+\beta)&=\frac{F\alpha.F\beta+e^2\varphi\alpha.\varphi\beta.f\alpha.f\beta}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta}.\end{aligned}\right.\tag{10}\]

Ces formules peuvent être déduites sur le champ des propriétés connues des fonctions elliptiques (\emph{Legendre} Exercices de Calcul intégral); mais on peut aussi les vérifier aisément de la manière suivante.

En désignant par \(r\) le second membre de la première des équations (10), on aura, en différentiant par rapport à \(\alpha\),
\[\begin{aligned}\frac{dr}{d\alpha}=\frac{\varphi'\alpha.f\beta.F\beta+\varphi\beta.F\alpha.f'\alpha+\varphi\beta.f\alpha.F'\alpha}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta}&\\ -\frac{(\varphi\alpha.f\beta.F\beta+\varphi\beta.f\alpha.F\alpha)2e^2c^2\varphi\alpha.\varphi^2\beta.\varphi'\alpha}{(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)^2}&.\end{aligned}\]
En substituant pour \(\varphi'\alpha\), \(f'\alpha\), \(F'\alpha\) leurs valeurs données par les équations (9), il viendra \NFolio{I}{269}\[\begin{aligned}\frac{dr}{d\alpha}&=\frac{f\alpha.F\alpha.f\beta.F\beta}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta}-\frac{2e^2c^2\varphi^2\alpha.\varphi^2\beta.f\alpha.f\beta.F\alpha.F\beta}{(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)^2}\\ &+\frac{\varphi\alpha.\varphi\beta.(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)(-c^2F^2\alpha+e^2f^2\alpha)-2e^2c^2\varphi\alpha.\varphi\beta.\varphi^2\beta.f^2\alpha.F^2\alpha}{(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)^2},\end{aligned}\]
d'où, en substituant pour \(f^2\alpha\) et \(F^2\alpha\) leurs valeurs \(1-c^2\varphi^2\alpha\), \(1+e^2\varphi^2\alpha\), et en réduisant, on tire
\[\frac{dr}{d\alpha}=\frac{(1-e^2c^2\varphi^2\alpha.\varphi^2\beta)[(e^2-c^2)\varphi\alpha.\varphi\beta+f\alpha.f\beta.F\alpha.F\beta]-2e^2c^2\varphi\alpha.\varphi\beta(\varphi^2\alpha+\varphi^2\beta)}{(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)^2}.\]
Maintenant \(\alpha\) et \(\beta\) entrent symétriquement dans l'expression de \(r\); donc on aura la valeur de \(\frac{dr}{d\beta}\), en permutant \(\alpha\) et \(\beta\) dans la valeur de \(\frac{dr}{d\alpha}\). Or par là l'expression de \(\frac{dr}{d\alpha}\) ne change pas de valeur, donc on aura
\[\frac{dr}{d\alpha}=\frac{dr}{d\beta}.\]

Cette équation aux différentielles partielles fait voir que \(r\) est fonction de \(\alpha+\beta\); donc on aura
\[r=\psi(\alpha+\beta).\]
La forme de la fonction \(\psi\) se trouvera en donnant à \(\beta\) une valeur particulière. En supposant par exemple \(\beta=0\), et en remarquant que \(\varphi(0)=0\), \(f(0)=1\), \(F(0)=1\), les deux valeurs de \(r\) deviendront
\[r=\varphi\alpha\quad\text{et}\quad r=\psi\alpha,\]
donc
\[\psi\alpha=\varphi\alpha,\]
d'où
\[r=\psi(\alpha+\beta)=\varphi(\alpha+\beta).\]
La première des formules (10) a donc effectivement lieu.

On vérifiera de la même manière les deux autres formules.

\Head{3.}
Des formules (10) on peut déduire une foule d'autres. Je vais rapporter quelques-unes des plus remarquables. Pour abréger je fais
\[1+e^2c^2\varphi^2\alpha.\varphi^2\beta=R.\tag{11}\]
En changeant d'abord le signe de \(\beta\), on obtiendra \NFolio{I}{270}\[\left\{\begin{aligned}\varphi(\alpha+\beta)+\varphi(\alpha-\beta)&=\frac{2\varphi\alpha.f\beta.F\beta}{R},\\ \varphi(\alpha+\beta)-\varphi(\alpha-\beta)&=\frac{2\varphi\beta.f\alpha.F\alpha}{R},\\ f(\alpha+\beta)+f(\alpha-\beta)&=\frac{2f\alpha.f\beta}{R},\\ f(\alpha+\beta)-f(\alpha-\beta)&=\frac{-2c^2.\varphi\alpha.\varphi\beta.F\alpha.F\beta}{R},\\ F(\alpha+\beta)+F(\alpha-\beta)&=\frac{2F\alpha.F\beta}{R},\\ F(\alpha+\beta)-F(\alpha-\beta)&=\frac{2e^2.\varphi\alpha.\varphi\beta.f\alpha.f\beta}{R}.\end{aligned}\right.\tag{12}\]

En formant le produit de \(\varphi(\alpha+\beta)\) et \(\varphi(\alpha-\beta)\), on trouvera
\[\begin{aligned}\varphi(\alpha+\beta).\varphi(\alpha-\beta)=\frac{\varphi\alpha.f\beta.F\beta+\varphi\beta.f\alpha.F\alpha}{R}\cdot\frac{\varphi\alpha.f\beta.F\beta-\varphi\beta.f\alpha.F\alpha}{R}&\\ =\frac{\varphi^2\alpha.f^2\beta.F^2\beta-\varphi^2\beta.f^2\alpha.F^2\alpha}{R^2}&,\end{aligned}\]
ou, en substituant les valeurs de \(f^2\beta\), \(F^2\beta\), \(f^2\alpha\), \(F^2\alpha\) en \(\varphi\beta\) et \(\varphi\alpha\),
\[\begin{aligned}\varphi(\alpha+\beta).\varphi(\alpha-\beta)=\frac{\varphi^2\alpha-\varphi^2\beta-e^2c^2\varphi^2\alpha.\varphi^4\beta+e^2c^2\varphi^2\beta.\varphi^4\alpha}{R^2}&\\ =\frac{(\varphi^2\alpha-\varphi^2\beta)(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)}{R^2}&;\end{aligned}\]
or \(R=1+e^2c^2\varphi^2\alpha.\varphi^2\beta\), donc
\[\varphi(\alpha+\beta).\varphi(\alpha-\beta)=\frac{\varphi^2\alpha-\varphi^2\beta}{R}.\tag{13}\]
On trouvera de même
\[\left\{\begin{aligned}&f(\alpha+\beta).f(\alpha-\beta)=\frac{f^2\alpha-c^2\varphi^2\beta.F^2\alpha}{R}=\frac{f^2\beta-c^2\varphi^2\alpha.F^2\beta}{R}\\ &=\frac{1-c^2\varphi^2\alpha-c^2\varphi^2\beta-c^2e^2\varphi^2\alpha.\varphi^2\beta}{R}=\frac{f^2\alpha.f^2\beta-c^2(c^2+e^2)\varphi^2\alpha.\varphi^2\beta}{R},\\ &F(\alpha+\beta).F(\alpha-\beta)=\frac{F^2\alpha+e^2\varphi^2\beta.f^2\alpha}{R}=\frac{F^2\beta+e^2\varphi^2\alpha.f^2\beta}{R}\\ &=\frac{1+e^2\varphi^2\alpha+e^2\varphi^2\beta-e^2c^2\varphi^2\alpha.\varphi^2\beta}{R}=\frac{F^2\alpha.F^2\beta-e^2(c^2+e^2)\varphi^2\alpha.\varphi^2\beta}{R}.\end{aligned}\right.\tag{14}\]

\NFolio{I}{271}\Head{4.}
En faisant dans les formules (10) \(\beta=\pm\frac{\omega}{2}\), \(\beta=\pm\frac{\varpi}{2}i\), et en remarquant que \(f\left(\pm\frac{\omega}{2}\right)=0\), \(F\left(\pm\frac{\varpi}{2}i\right)=0\), on aura
\[\left\{\begin{gathered}\varphi\left(\alpha\pm\frac{\omega}{2}\right)=\pm\varphi\frac{\omega}{2}\cdot\frac{f\alpha}{F\alpha};\quad f\left(\alpha\pm\frac{\omega}{2}\right)=\mp\frac{F\frac{\omega}{2}}{\varphi\frac{\omega}{2}}\cdot\frac{\varphi\alpha}{F\alpha};\\ F\left(\alpha\pm\frac{\omega}{2}\right)=\frac{F\frac{\omega}{2}}{F\alpha};\\ \varphi\left(\alpha\pm\frac{\varpi}{2}i\right)=\pm\varphi\left(\frac{\varpi}{2}i\right)\cdot\frac{F\alpha}{f\alpha};\quad F\left(\alpha\pm\frac{\varpi}{2}i\right)=\mp\frac{f\left(\frac{\varpi}{2}i\right)}{\varphi\left(\frac{\varpi}{2}i\right)}\cdot\frac{\varphi\alpha}{f\alpha};\\ f\left(\alpha\pm\frac{\varpi}{2}i\right)=\frac{f\left(\frac{\varpi}{2}i\right)}{f\alpha};\end{gathered}\right.\tag{15}\]
ou bien:
\[\left\{\begin{gathered}\varphi\left(\alpha\pm\frac{\omega}{2}\right)=\pm\frac{1}{c}\frac{f\alpha}{F\alpha};\quad f\left(\alpha\pm\frac{\omega}{2}\right)=\mp\sqrt{e^2+c^2}\frac{\varphi\alpha}{F\alpha};\\ F\left(\alpha\pm\frac{\omega}{2}\right)=\frac{\sqrt{e^2+c^2}}{c}\frac{1}{F\alpha};\\ \varphi\left(\alpha\pm\frac{\varpi}{2}i\right)=\pm\frac{i}{e}\frac{F\alpha}{f\alpha};\quad F\left(\alpha\pm\frac{\varpi}{2}i\right)=\pm i\sqrt{e^2+c^2}\frac{\varphi\alpha}{f\alpha};\\ f\left(\alpha\pm\frac{\varpi}{2}i\right)=\frac{\sqrt{e^2+c^2}}{e}\frac{1}{f\alpha}.\end{gathered}\right.\tag{16}\]
De là on tire sur le champ
\[\left\{\begin{gathered}\varphi\left(\frac{\omega}{2}+\alpha\right)=\varphi\left(\frac{\omega}{2}-\alpha\right);\quad f\left(\frac{\omega}{2}+\alpha\right)=-f\left(\frac{\omega}{2}-\alpha\right);\\ F\left(\frac{\omega}{2}+\alpha\right)=F\left(\frac{\omega}{2}-\alpha\right);\\ \varphi\left(\frac{\varpi}{2}i+\alpha\right)=\varphi\left(\frac{\varpi}{2}i-\alpha\right);\quad F\left(\frac{\varpi}{2}i+\alpha\right)=-F\left(\frac{\varpi}{2}i-\alpha\right);\\ f\left(\frac{\varpi}{2}i+\alpha\right)=f\left(\frac{\varpi}{2}i-\alpha\right).\end{gathered}\right.\tag{17}\] \NFolio{I}{272}\[\left\{\begin{gathered}\varphi\left(\alpha\pm\frac{\omega}{2}\right)\varphi\left(\alpha+\frac{\varpi}{2}i\right)=\pm\frac{i}{ce};\quad F\left(\alpha\pm\frac{\omega}{2}\right)F\alpha=\frac{\sqrt{e^2+c^2}}{c};\\ f\left(\alpha\pm\frac{\varpi}{2}i\right)f\alpha=\frac{\sqrt{e^2+c^2}}{e}.\end{gathered}\right.\tag{18}\]
En faisant \(\alpha=\frac{\omega}{2}\) et \(\frac{\varpi}{2}i\), on en déduit
\[\varphi\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0},\quad f\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0},\quad F\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}.\]
En mettant ensuite dans les trois premières équations (17) \(\alpha+\frac{\omega}{2}\) au lieu de \(\alpha\), et dans les trois dernières \(\alpha+\frac{\varpi}{2}i\) au lieu de \(\alpha\), on obtiendra les suivantes
\[\left\{\begin{aligned}&\varphi(\alpha+\omega)=-\varphi\alpha;\quad f(\alpha+\omega)=-f\alpha;\quad F(\alpha+\omega)=F\alpha;\\ &\varphi(\alpha+\varpi i)=-\varphi\alpha;\quad f(\alpha+\varpi i)=f\alpha;\quad F(\alpha+\varpi i)=-F\alpha;\end{aligned}\right.\tag{19}\]
et en mettant \(\alpha+\omega\) et \(\alpha+\varpi i\) au lieu de \(\alpha\):
\[\left\{\begin{aligned}&\varphi(2\omega+\alpha)=\varphi\alpha;\quad \varphi(2\varpi i+\alpha)=\varphi\alpha;\quad \varphi(\omega+\varpi i+\alpha)=\varphi\alpha;\\ &f(2\omega+\alpha)=f\alpha;\quad f(\varpi i+\alpha)=f\alpha;\\ &F(\omega+\alpha)=F\alpha;\quad F(2\varpi i+\alpha)=F\alpha.\end{aligned}\right.\tag{20}\]

Ces équations font voir que les fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) sont des fonctions \emph{périodiques}. On en déduira sans peine les suivantes, où \(m\) et \(n\) sont deux nombres entiers positifs ou négatifs:
\[\left\{\begin{aligned}&\varphi[(m+n)\omega+(m-n)\varpi i+\alpha]=\varphi\alpha;\\ &\varphi[(m+n)\omega+(m-n+1)\varpi i+\alpha]=-\varphi\alpha;\\ &f(2m\omega+n\varpi i+\alpha)=f\alpha;\quad f[(2m+1)\omega+n\varpi i+\alpha]=-f\alpha.\\ &F(m\omega+2n\varpi i+\alpha)=F\alpha;\quad F[m\omega+(2n+1)\varpi i+\alpha]=-F\alpha.\end{aligned}\right.\tag{21}\]
Ces formules peuvent aussi s'écrire comme il suit:
\[\left\{\begin{aligned}\varphi(m\omega+n\varpi i\pm\alpha)&=\pm(-1)^{m+n}\varphi\alpha,\\ f(m\omega+n\varpi i\pm\alpha)&=(-1)^mf\alpha,\\ F(m\omega+n\varpi i\pm\alpha)&=(-1)^nF\alpha.\end{aligned}\right.\tag{22}\]
On peut remarquer comme cas particuliers: \NFolio{I}{273}\[\left\{\begin{aligned}&\varphi(m\omega\pm\alpha)=\pm(-1)^m\varphi\alpha;\quad \varphi(n\varpi i\pm\alpha)=\pm(-1)^n\varphi\alpha;\\ &f(m\omega\pm\alpha)=(-1)^mf\alpha;\quad f(n\varpi i\pm\alpha)=f\alpha;\\ &F(m\omega\pm\alpha)=F\alpha;\quad F(n\varpi i\pm\alpha)=(-1)^nF\alpha.\end{aligned}\right.\tag{22'}\]

\Head{5.}
Les formules qu'on vient d'établir font voir qu'on aura les valeurs des fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) pour toutes les valeurs réelles ou imaginaires de la variable, si on les connaît pour les valeurs réelles de cette quantité, comprises entre \(\frac{\omega}{2}\) et \(-\frac{\omega}{2}\) et pour les valeurs imaginaires de la forme \(\beta i\), où \(\beta\) est compris entre \(\frac{\varpi}{2}\) et \(-\frac{\varpi}{2}\).

En effet, supposons qu'on demande la valeur des fonctions \(\varphi(\alpha+\beta i)\), \(f(\alpha+\beta i)\), \(F(\alpha+\beta i)\), où \(\alpha\) et \(\beta\) sont des quantités réelles quelconques. En mettant dans les formules (10) \(\beta i\) à la place de \(\beta\), il est clair qu'on aura les trois fonctions dont il s'agit, exprimées par les fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), \(\varphi(\beta i)\), \(f(\beta i)\), \(F(\beta i)\). Il ne reste donc qu'à déterminer ces dernières. Or, quelles que soient les valeurs de \(\alpha\) et \(\beta\), on peut toujours trouver deux nombres entiers \(m\) et \(n\), tels que \(\alpha=m\omega\pm\alpha'\), \(\beta=n\varpi\pm\beta'\), où \(\alpha'\) est une quantité comprise entre \(0\) et \(+\frac{\omega}{2}\), et \(\beta'\) entre \(0\) et \(+\frac{\varpi}{2}\). Donc on aura, en vertu des équations (22'), en substituant les valeurs précédentes de \(\alpha\) et \(\beta\),
\[\begin{aligned}\varphi\alpha&=\varphi(m\omega\pm\alpha')=\pm(-1)^m\varphi\alpha',\\ f\alpha&=f(m\omega\pm\alpha')=(-1)^mf\alpha',\\ F\alpha&=F(m\omega\pm\alpha')=F\alpha',\\ \varphi(\beta i)&=\varphi(n\varpi i\pm\beta'i)=\pm(-1)^n\varphi(\beta'i),\\ f(\beta i)&=f(n\varpi i\pm\beta'i)=f(\beta'i),\\ F(\beta i)&=F(n\varpi i\pm\beta'i)=(-1)^nF(\beta'i).\end{aligned}\]
Donc les fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), \(\varphi(\beta i)\), \(f(\beta i)\), \(F(\beta i)\) seront exprimées comme on vient de le dire, et par suite aussi les fonctions \(\varphi(\alpha+\beta i)\), \(f(\alpha+\beta i)\), \(F(\alpha+\beta i)\).

Nous avons vu précédemment, que \(\varphi\alpha\) est réel depuis \(\alpha=-\frac{\omega}{2}\) jusqu'à \NFolio{I}{274}\(\alpha=+\frac{\omega}{2}\), et que \(\frac{\varphi(\alpha i)}{i}\) est réel dépuis\Sic{M0156} \(\alpha=-\frac{\varpi}{2}\) jusqu'à \(\alpha=+\frac{\varpi}{2}\). Donc en vertu des équations (22) il est clair

1) que \(\varphi\alpha\) et \(\frac{\varphi(\alpha i)}{i}\) sont réels pour toute valeur réelle de \(\alpha\); \(\varphi\alpha\) est compris entre \(-\frac{1}{c}\) et \(+\frac{1}{c}\), et \(\frac{\varphi(\alpha i)}{i}\) entre \(-\frac{1}{e}\) et \(+\frac{1}{e}\);

2) que \(\varphi\alpha\) s'évanouit pour \(\alpha=m\omega\), et \(\frac{\varphi(\alpha i)}{i}\) pour \(\alpha=m\varpi\), \(m\) étant un nombre entier positif ou négatif; mais \(\varphi\alpha\) n'est pas nul pour aucune autre valeur réelle de \(\alpha\).

En remarquant, que \(f\alpha=\sqrt{1-c^2\varphi^2\alpha}\), \(F\alpha=\sqrt{1+e^2\varphi^2\alpha}\), il suit de ce que nous venons de dire

1) que les fonctions \(f\alpha\), \(F\alpha\), \(f(\alpha i)\), \(F(\alpha i)\) sont réelles pour toute valeur de \(\alpha\);

2) que \(f\alpha\) est compris entre les limites \(-1\) et \(+1\) et \(F\alpha\) entre les limites \(+1\) et \(+\sqrt{1+\frac{e^2}{c^2}}\), de sorte que \(F\alpha\) est positif pour toute valeur réelle de \(\alpha\);

3) que \(f(\alpha i)\) est positif et compris entre les limites \(+1\) et \(\sqrt{1+\frac{c^2}{e^2}}\) et \(F(\alpha i)\) entre les limites \(-1\) et \(+1\) pour toute valeur réelle de \(\alpha\);

4) que \(f\alpha\) s'évanouit pour \(\alpha=(m+\frac{1}{2})\omega\) et \(F(\alpha i)\) pour \(\alpha=(m+\frac{1}{2})\varpi\); mais que ces fonctions ne s'annulent pour aucune autre valeur de \(\alpha\).

On remarquera ce qui suit, comme corollaires des formules (22):

1) Soit \(\alpha=0\). Dans ce cas, en remarquant que \(\varphi(0)=0\), \(f(0)=1\), \(F(0)=1\), on aura
\[\left\{\begin{aligned}\varphi(m\omega+n\varpi i)&=0,\\ f(m\omega+n\varpi i)&=(-1)^m,\\ F(m\omega+n\varpi i)&=(-1)^n.\end{aligned}\right.\tag{23}\]

2) Soit \(\alpha=\frac{\omega}{2}\). En vertu des équations:
\[\varphi\left(\frac{\omega}{2}\right)=\frac{1}{c},\quad f\left(\frac{\omega}{2}\right)=0,\quad F\left(\frac{\omega}{2}\right)=\frac{\sqrt{e^2+c^2}}{c}=\frac{b}{c},\]
on aura
\[\left\{\begin{aligned}\varphi[(m+\frac{1}{2})\omega+n\varpi i]&=(-1)^{m+n}\frac{1}{c},\\ f[(m+\frac{1}{2})\omega+n\varpi i]&=0,\\ F[(m+\frac{1}{2})\omega+n\varpi i]&=(-1)^n\frac{b}{c}.\end{aligned}\right.\tag{24}\]

\NFolio{I}{275}3) Soit \(\alpha=\frac{\varpi}{2}i\). En vertu des équations
\[\varphi\left(\frac{\varpi}{2}i\right)=\frac{i}{e},\quad f\left(\frac{\varpi}{2}i\right)=\frac{b}{e},\quad F\left(\frac{\varpi}{2}i\right)=0,\]
on aura
\[\left\{\begin{aligned}\varphi[m\omega+(n+\frac{1}{2})\varpi i]&=(-1)^{m+n}\frac{i}{e},\\ f[m\omega+(n+\frac{1}{2})\varpi i]&=(-1)^m\frac{b}{e},\\ F[m\omega+(n+\frac{1}{2})\varpi i]&=0.\end{aligned}\right.\tag{25}\]

4) Soit \(\alpha=\frac{\omega}{2}+\frac{\varpi}{2}i\). En vertu des équations ci-dessus on aura
\[\left\{\begin{aligned}\varphi[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]&=\frac{1}{0},\\ f[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]&=\frac{1}{0},\\ F[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]&=\frac{1}{0}.\end{aligned}\right.\tag{26}\]

\Head{6.}
Les équations (23), (24), (25) font voir que la fonction \(\varphi\alpha\) s'évanouit toutes les fois que \(\alpha\) est de la forme \(\alpha=m\omega+n\varpi i\); que \(f\alpha\) s'évanouit toutes les fois que \(\alpha\) est de la forme \(\alpha=(m+\frac{1}{2})\omega+n\varpi i\), et que \(F\alpha\) s'évanouit toutes les fois que \(\alpha\) est de la forme \(\alpha=m\omega+(n+\frac{1}{2})\varpi i\). Or je dis que pour toute autre valeur de \(\alpha\), les fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) auront nécessairement une valeur différente de zéro. Supposons en effet qu'on ait
\[\varphi(\alpha+\beta i)=0,\]
\(\alpha\) et \(\beta\) étant des quantités réelles. En vertu de la première des formules (10), cette équation peut s'écrire comme il suit:
\[\frac{\varphi\alpha.f(\beta i)F(\beta i)+\varphi(\beta i)f\alpha.F\alpha}{1+e^2c^2\varphi^2\alpha.\varphi^2(\beta i)}=0.\]

Maintenant les quantités \(\varphi\alpha\), \(f(\beta i)\), \(F(\beta i)\) sont réelles et \(\varphi(\beta i)\) est de la forme \(iA\), où \(A\) est réel; donc cette équation ne peut subsister à moins qu'on n'ait séparément
\[\varphi\alpha.f(\beta i)F(\beta i)=0;\quad \varphi(\beta i)f\alpha.F\alpha=0.\] \NFolio{I}{276}Ces équations ne peuvent être satisfaites que de deux manières, savoir en faisant
\[\varphi\alpha=0,\quad \varphi(\beta i)=0,\]
ou
\[f(\beta i)F(\beta i)=0,\quad f\alpha.F\alpha=0.\]

Les deux premières équations donnent \(\alpha=m\omega\); \(\beta=n\varpi\). Les deux dernières, en remarquant que \(F\alpha\) et \(f(\beta i)\) ne peuvent jamais s'évanouir, donnent
\[f\alpha=0,\quad F(\beta i)=0,\]
d'où
\[\alpha=(m+\frac{1}{2})\omega,\quad \beta=(n+\frac{1}{2})\varpi.\]
Mais pour ces valeurs de \(\alpha\) et \(\beta\), la valeur de \(\varphi(\alpha+\beta i)\) deviendra infinie; donc les seules valeurs de \(\alpha\) et \(\beta\) sont \(\alpha=m\omega\) et \(\beta=n\varpi\), et par conséquent toutes les racines de l'équation
\[\varphi x=0,\]
peuvent être représentées par
\[x=m\omega+n\varpi i.\tag{27}\]
De la même manière on trouvera que toutes les racines de l'équation
\[fx=0,\]
peuvent être représentées par
\[x=(m+\frac{1}{2})\omega+n\varpi i,\tag{28}\]
et celles de l'équation
\[Fx=0,\]
par
\[x=m\omega+(n+\frac{1}{2})\varpi i.\tag{29}\]

\Head{7.}
Les formules (26) font voir qu'on satisfait aux trois équations
\[\varphi x=\frac{1}{0},\quad fx=\frac{1}{0},\quad Fx=\frac{1}{0},\]
en donnant à \(x\) une des valeurs de la forme
\[x=(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i.\tag{30}\] \NFolio{I}{277}Or on peut démontrer que les équations en question n'ont pas d'autres racines. En effet, ayant
\[\varphi x=\Sic{E277}\frac{i}{ec}\frac{1}{\varphi\left(x-\frac{\omega}{2}-\frac{\varpi}{2}i\right)},\quad fx=\frac{b}{e}\frac{1}{f\left(x-\frac{\varpi}{2}i\right)},\quad Fx=\frac{b}{c}\frac{1}{F\left(x-\frac{\omega}{2}\right)},\]
les équations en question entraîneront celles-ci:
\[\varphi\left(x-\frac{\omega}{2}-\frac{\varpi}{2}i\right)=0,\quad f\left(x-\frac{\varpi}{2}i\right)=0,\quad F\left(x-\frac{\omega}{2}\right)=0;\]
mais en vertu de ce qu'on vient de voir dans le numéro précédent, ces équations donnent respectivement
\[\begin{gathered}x-\frac{\omega}{2}-\frac{\varpi}{2}i=m\omega+n\varpi i;\quad x-\frac{\varpi}{2}i=(m+\frac{1}{2})\omega+n\varpi i,\\ x-\frac{\omega}{2}=m\omega+(n+\frac{1}{2})\varpi i;\end{gathered}\]
ces trois équations sont équivalentes à la suivante:
\[x=(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i,\]
c. q. f. d.

\Head{8.}
Ayant trouvé comme ci-dessus toutes les racines des équations
\[\begin{aligned}&\varphi x=0,\quad fx=0,\quad Fx=0,\\ &\varphi x=\frac{1}{0},\quad fx=\frac{1}{0},\quad Fx=\frac{1}{0};\end{aligned}\]
je vais maintenant chercher les racines des équations plus générales
\[\varphi x=\varphi a,\quad fx=fa,\quad Fx=Fa,\]
où \(a\) est une quantité quelconque réelle ou imaginaire. Considérons d'abord l'équation
\[\varphi x-\varphi a=0.\]
En faisant dans la seconde des formules (12)
\[\alpha=\frac{x+a}{2},\quad \beta=\frac{x-a}{2},\]
on trouvera
\[\varphi x-\varphi a=\frac{2\varphi\left(\frac{x-a}{2}\right)f\left(\frac{x+a}{2}\right)F\left(\frac{x+a}{2}\right)}{1+e^2c^2.\varphi^2\left(\frac{x+a}{2}\right)\varphi^2\left(\frac{x-a}{2}\right)}=0.\] \NFolio{I}{278}Cette équation ne peut subsister que dans l'un des cinq cas suivants:

1) si \(\varphi\left(\frac{x-a}{2}\right)=0\), d'où \(x=a+2m\omega+2n\varpi i\),

2) si \(f\left(\frac{x+a}{2}\right)=0\), d'où \(x=-a+(2m+1)\omega+2n\varpi i\),

3) si \(F\left(\frac{x+a}{2}\right)=0\), d'où \(x=-a+2m\omega+(2n+1)\varpi i\),

4) si \(\varphi\left(\frac{x-a}{2}\right)=\frac{1}{0}\), d'où \(x=a+(2m+1)\omega+(2n+1)\varpi i\),

5) si \(\varphi\left(\frac{x+a}{2}\right)=\frac{1}{0}\), d'où \(x=-a+(2m+1)\omega+(2n+1)\varpi i\). La résolution de ces cinq équations est contenue dans les formules (27), (28), (29), (30).

Des valeurs trouvées de \(x\) il faut rejeter celles que donne la formule
\[x=-a+(2m+1)\omega+(2n+1)\varpi i,\]
car une telle valeur de \(x\) donne, en vertu de l'équation (22),
\[\varphi x=-\varphi a,\]
tandis qu'on doit avoir \(\varphi x=\varphi a\); mais les autres valeurs de \(x\), exprimées par les quatre premières formules, peuvent être admises. Elles sont, comme on le voit, contenues dans la seule formule:
\[x=(-1)^{m+n}a+m\omega+n\varpi i.\tag{31}\]
Telle est donc l'expression générale de toutes les racines de l'équation
\[\varphi x=\varphi a.\]
On trouvera de la même manière que toutes les racines de l'équation
\[fx=fa\]
sont représentées par la formule
\[x=\pm a+2m\omega+n\varpi i,\tag{32}\]
et toutes celles de l'équation
\[Fx=Fa\]
par la formule
\[x=\pm a+m\omega+2n\varpi i.\tag{33}\]

\NFolio{I}{279}\Head{\SecMark{I-16-s59}{§ II. Formules qui donnent les valeurs de φ(nα), f(nα), F(nα) exprimées en fonctions rationnelles de φα, fα, Fα.}§ II.}
\Head{\emph{Formules qui donnent les valeurs de \(\varphi(n\alpha)\), \(f(n\alpha)\), \(F(n\alpha)\) exprimées en fonctions rationnelles de \(\varphi\alpha\), \(f\alpha\), \(F\alpha\).}}
\Head{9.}
Reprenons les formules (12). En faisant dans la 1\textsuperscript{e}, la 3\textsuperscript{e} et la 5\textsuperscript{e} \(\alpha=n\beta\), il viendra
\[\left\{\begin{aligned}\varphi(n+1)\beta&=-\varphi(n-1)\beta+\frac{2\varphi(n\beta)f\beta.F\beta}{R},\\ f(n+1)\beta&=-f(n-1)\beta+\frac{2f(n\beta)f\beta}{R},\\ F(n+1)\beta&=-F(n-1)\beta+\frac{2F(n\beta)F\beta}{R},\end{aligned}\right.\tag{34}\]
où \(R=1+c^2e^2\varphi^2(n\beta)\varphi^2\beta\).

Ces formules donnent la valeur de \(\varphi(n+1)\beta\) en \(\varphi(n-1)\beta\) et \(\varphi(n\beta)\); celle de \(f(n+1)\beta\) en \(f(n-1)\beta\) et \(f(n\beta)\), et celle de \(F(n+1)\beta\) en \(F(n-1)\beta\) et \(F(n\beta)\). Donc en faisant successivement \(n=1, 2, 3\ldots\), on trouvera successivement les valeurs des fonctions:
\[\begin{aligned}&\varphi(2\beta),\quad \varphi(3\beta),\quad \varphi(4\beta)\ldots\varphi(n\beta),\\ &f(2\beta),\quad f(3\beta),\quad f(4\beta)\ldots f(n\beta),\\ &F(2\beta),\quad F(3\beta),\quad F(4\beta)\ldots F(n\beta),\end{aligned}\]
exprimées en fonctions rationnelles des trois quantités
\[\varphi\beta,\quad f\beta,\quad F\beta.\]
En faisant p. ex. \(n=1\), on aura
\[\left\{\begin{aligned}\varphi(2\beta)&=\frac{2\varphi\beta.f\beta.F\beta}{1+e^2c^2\varphi^4\beta},\\ f(2\beta)&=-1+\frac{2f^2\beta}{1+e^2c^2\varphi^4\beta},\\ F(2\beta)&=-1+\frac{2F^2\beta}{1+e^2c^2\varphi^4\beta}.\end{aligned}\right.\tag{35}\]

Les fonctions \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\) étant des fonctions rationnelles de \(\varphi\beta\), \(f\beta\), \(F\beta\), on peut toujours les réduire à la forme \(\frac{P}{Q}\), où \(P\) et \(Q\) sont \NFolio{I}{280}des fonctions entières de \(\varphi\beta\), \(f\beta\), \(F\beta\). De même il est clair que le dénominateur \(Q\) aura la même valeur pour les trois fonctions que l'on considère. Soit donc
\[\varphi(n\beta)=\frac{P_n}{Q_n},\quad f(n\beta)=\frac{P_n'}{Q_n},\quad F(n\beta)=\frac{P_n''}{Q_n},\tag{35'}\]
on aura également
\[\begin{aligned}&\varphi(n+1)\beta=\frac{P_{n+1}}{Q_{n+1}},\quad f(n+1)\beta=\frac{P_{n+1}'}{Q_{n+1}},\quad F(n+1)\beta=\frac{P_{n+1}''}{Q_{n+1}},\\ &\varphi(n-1)\beta=\frac{P_{n-1}}{Q_{n-1}},\quad f(n-1)\beta=\frac{P_{n-1}'}{Q_{n-1}},\quad F(n-1)\beta=\frac{P_{n-1}''}{Q_{n-1}}.\end{aligned}\]
En substituant ces valeurs, la première des formules (34) deviendra
\[\frac{P_{n+1}}{Q_{n+1}}=-\frac{P_{n-1}}{Q_{n-1}}+\frac{2f\beta.F\beta\frac{P_n}{Q_n}}{1+c^2e^2\varphi^2\beta\frac{P_n^2}{Q_n^2}},\]
ou bien
\[\frac{P_{n+1}}{Q_{n+1}}=\frac{-P_{n-1}(Q_n^2+c^2e^2\varphi^2\beta.P_n^2)+2P_nQ_nQ_{n-1}f\beta.F\beta}{Q_{n-1}(Q_n^2+e^2c^2\varphi^2\beta.P_n^2)}.\]

En égalant les numérateurs et les dénominateurs de ces deux fractions, on aura
\[P_{n+1}=-P_{n-1}(Q_n^2+c^2e^2\varphi^2\beta.P_n^2)+2f\beta.F\beta.P_nQ_nQ_{n-1},\tag{36}\]
\[Q_{n+1}=Q_{n-1}(Q_n^2+e^2c^2\varphi^2\beta.P_n^2).\tag{37}\]
La seconde et la troisième des équations (34) donneront de la même manière
\[P_{n+1}'=-P_{n-1}'(Q_n^2+c^2e^2\varphi^2\beta.P_n^2)+2f\beta.P_n'Q_nQ_{n-1},\tag{38}\]
\[P_{n+1}''=-P_{n-1}''(Q_n^2+c^2e^2\varphi^2\beta.P_n^2)+2F\beta.P_n''Q_nQ_{n-1}.\tag{39}\]
En faisant dans ces quatre formules \(n=1, 2, 3\ldots\), et remarquant qu'on aura
\[\begin{aligned}&Q_0=1,\quad Q_1=1,\quad P_0=0,\quad P_1=\varphi\beta,\\ &P_0'=1,\quad P_1'=f\beta,\quad P_0''=1,\quad P_1''=F\beta,\end{aligned}\]
on trouvera successivement les fonctions entières \(Q_n\), \(P_n\), \(P_n'\), \(P_n''\), pour toutes les valeurs de \(n\).

Soient pour abréger:
\[\varphi\beta=x,\quad f\beta=y,\quad F\beta=z,\tag{40}\]
\[R_n=Q_n^2+e^2c^2x^2P_n^2,\tag{41}\] \NFolio{I}{281}les formules précédentes donneront
\[\left\{\begin{aligned}Q_{n+1}&=Q_{n-1}R_n,\\ P_{n+1}&=-P_{n-1}R_n+2yzP_nQ_nQ_{n-1},\\ P_{n+1}'&=-P_{n-1}'R_n+2yP_n'Q_nQ_{n-1},\\ P_{n+1}''&=-P_{n-1}''R_n+2zP_n''Q_nQ_{n-1}.\end{aligned}\right.\tag{42}\]
En posant \(n=1, 2\), on aura
\[\left\{\begin{aligned}R_1&=Q_1^2+e^2c^2x^2P_1^2=1+e^2c^2x^4,\\ Q_2&=Q_0R_1=1+e^2c^2x^4,\\ P_2&=-P_0R_1+2yzP_1Q_1Q_0=2xyz,\\ P_2'&=-P_0'R_1+2yP_1'Q_1Q_0=-1-e^2c^2x^4+2y^2,\\ P_2''&=-P_0''R_1+2zP_1''Q_1Q_0=-1-e^2c^2x^4+2z^2.\end{aligned}\right.\tag{43}\]
\[\left\{\begin{aligned}R_2&=Q_2^2+e^2c^2x^2P_2^2=(1+e^2c^2x^4)^2+e^2c^2x^2.4x^2y^2z^2,\\ Q_3&=Q_1R_2=R_2,\\ P_3&=-P_1R_2+2yzP_2Q_2Q_1=-xR_2+4y^2z^2xQ_2\\ &=x(4y^2z^2Q_2-R_2),\\ P_3'&=-P_1'R_2+2yP_2'Q_2Q_1=-yR_2+2yP_2'Q_2\\ &=y(2Q_2P_2'-R_2),\\ P_3''&=z(2Q_2P_2''-R_2).\end{aligned}\right.\tag{44}\]
En continuant de la sorte, et en remarquant que \(y^2=1-c^2x^2\), \(z^2=1+e^2x^2\), on verra aisément que les quantités
\[Q_n,\quad \frac{P_{2n}}{xyz},\quad \frac{P_{2n+1}}{x},\quad P_{2n}',\quad \frac{P_{2n+1}'}{y},\quad P_{2n}'',\quad \frac{P_{2n+1}''}{z}\]
sont des fonctions entières des trois quantités \(x^2\), \(y^2\), \(z^2\), et par conséquent aussi de l'une quelconque de ces quantités, pour une valeur entière quelconque de \(n\).

Cela fait voir que les expressions de \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\) seront de la forme suivante:
\[\left\{\begin{aligned}&\varphi(2n\beta)=\varphi\beta.f\beta.F\beta.T,\quad \varphi(2n+1)\beta=\varphi\beta.T',\\ &f(2n\beta)=T_1,\quad f(2n+1)\beta=f\beta.T'',\\ &F(2n\beta)=T_2,\quad F(2n+1)\beta=F\beta.T''',\end{aligned}\right.\tag{45}\]
où \(T\) etc. représentent des fonctions rationnelles des quantités \((\varphi\beta)^2\), \((f\beta)^2\), \((F\beta)^2\).

\NFolio{I}{282}\Head{\SecMark{I-16-s68}{§ III. Résolution des équations φ(nβ)=Pn/Qn, f(nβ)=Pn'/Qn, F(nβ)=Pn''/Qn.}§ III.}
\Head{\emph{Résolution des équations \(\varphi(n\beta)=\frac{P_n}{Q_n}\), \(f(n\beta)=\frac{P_n'}{Q_n}\), \(F(n\beta)=\frac{P_n''}{Q_n}\).}}
\Head{10.}
D'après ce qu'on a vu, les fonctions \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\) s'expriment rationnellement en \(x\), \(y\), \(z\). La réciproque n'a pas lieu, car les équations (35') sont en général d'un degré très-élevé. Elles ont par cette raison un certain nombre de racines. Nous allons voir comment on peut aisément exprimer toutes ces racines au moyen des fonctions \(\varphi\), \(f\), \(F\).

A. Considérons d'abord l'équation \(\varphi(n\beta)=\frac{P_n}{Q_n}\), ou \(Q_n.\varphi(n\beta)=P_n\), et cherchons toutes les valeurs de \(x\). Il faut distinguer deux cas, selon que \(n\) est pair ou impair:

1) \emph{Si \(n\) est un nombre pair.}

D'après ce qu'on a vu dans le paragraphe précédent (45), on aura dans ce cas
\[\varphi(2n\beta)=xyz.\psi(x^2),\]
ou, en vertu des formules
\[y=\sqrt{1-c^2x^2},\quad z=\sqrt{1+e^2x^2}:\]
\[\varphi(2n\beta)=x.\psi(x^2)\sqrt{(1-c^2x^2)(1+e^2x^2)}.\]
Donc l'équation en \(x\) deviendra,
\[\varphi^2(2n\beta)=x^2(\psi x^2)^2(1-c^2x^2)(1+e^2x^2).\]
En désignant le second membre par \(\theta(x^2)\), on aura
\[\varphi^2(2n\beta)=\theta(x^2).\]
\(\varphi\beta\) étant une des valeurs de \(x\), on aura
\[\varphi^2(2n\beta)=\theta(\varphi^2\beta),\tag{46}\]
équation qui a lieu, quelle que soit la valeur de \(\beta\). On trouvera comme il suit les autres valeurs de \(x\). Soit \(x=\varphi\alpha\) une racine quelconque, on doit avoir
\[\varphi^2(2n\beta)=\theta(\varphi^2\alpha).\] \NFolio{I}{283}Or, en mettant dans (46) \(\alpha\) au lieu de \(\beta\), il viendra
\[\varphi^2(2n\alpha)=\theta(\varphi^2\alpha),\]
donc
\[\varphi^2(2n\beta)=\varphi^2(2n\alpha),\tag{47}\]
équation qui revient à ces deux que voici:
\[\varphi(2n\alpha)=\varphi(2n\beta)\quad\text{et}\quad \varphi(2n\alpha)=-\varphi(2n\beta).\]
La première donne, en vertu de (31),
\[2n\alpha=(-1)^{m+\mu}2n\beta+m\omega+\mu\varpi i,\]
où \(m\) et \(\mu\) sont deux nombres entiers quelconques, positifs ou négatifs, zéro y compris.

La seconde donne les mêmes valeurs de \(2n\alpha\), mais de signe contraire, comme il est aisé de le voir, en l'écrivant comme il suit:
\[\varphi(-2n\alpha)=\varphi(2n\beta).\]
Toute valeur de \(2n\alpha\) qui satisfait à l'équation (47) peut donc être représentée par
\[2n\alpha=\pm[(-1)^{m+\mu}2n\beta+m\omega+\mu\varpi i].\]
De là on tire la valeur de \(\alpha\), en divisant par \(2n\), savoir
\[\alpha=\pm\left((-1)^{m+\mu}\beta+\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right).\]
Ayant la valeur de \(\alpha\), on aura
\[\varphi\alpha=\pm\varphi\left((-1)^{m+\mu}\beta+\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right)=x.\tag{48}\]
Donc toutes les valeurs de \(x\) sont contenues dans cette expression, et on les trouvera en donnant aux nombres \(m\) et \(\mu\) toutes les valeurs entières depuis \(-\infty\) jusqu'à \(+\infty\). Or pour avoir toutes celles qui sont différentes entre elles, il suffit de donner à \(m\) et \(\mu\) des valeurs entières moindres que \(2n\). En effet, quels que soient ces nombres, on peut toujours les supposer réduits à la forme:
\[m=2nk+m',\quad \mu=2nk'+\mu',\]
où \(k\), \(k'\) sont des nombres entiers, et \(m'\), \(\mu'\) des nombres entiers moindres que \(2n\). En substituant ces valeurs dans l'expression de \(x\), elle deviendra:
\[x=\pm\varphi\left((-1)^{m'+\mu'}\beta+\frac{m'}{2n}\omega+\frac{\mu'}{2n}\varpi i+k\omega+k'\varpi i\right);\] \NFolio{I}{284}or en vertu de (22) cette expression se réduit à
\[x=\pm\varphi\left((-1)^{m'+\mu'}\beta+\frac{m'}{2n}\omega+\frac{\mu'}{2n}\varpi i\right).\tag{49}\]
Cette valeur de \(x\) est de la même forme que la précédente (48), seulement \(m\) et \(\mu\) sont remplacés par \(m'\) et \(\mu'\), qui, tous les deux, sont positifs et moindres que \(2n\); donc on obtiendra toutes les valeurs différentes de \(x\), en donnant seulement à \(m\) et \(\mu\) toutes les valeurs entières depuis zéro jusqu'à \(2n\) exclusivement. Toutes ces valeurs sont nécessairement différentes entre elles. En effet, supposons par exemple qu'on ait
\[\begin{aligned}&\pm\varphi\left((-1)^{m'+\mu'}\beta+\frac{m'}{2n}\omega+\frac{\mu'}{2n}\varpi i\right)\\ &=\pm\varphi\left((-1)^{m+\mu}\beta+\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right),\end{aligned}\]
il s'ensuivrait, d'après (31),
\[(-1)^{m'+\mu'}\beta+\frac{m'}{2n}\omega+\frac{\mu'}{2n}\varpi i=\pm\left((-1)^{m+\mu}\beta+\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right)+k\omega+k'\varpi i,\]
\(k\) et \(k'\) étant des entiers. Cette équation donne
\[\mu'=k'.2n\pm\mu,\quad m'=k.2n\pm m,\quad (-1)^{m'+\mu'}=\pm(-1)^{m+\mu}.\]
Les deux premières équations ne peuvent subsister à moins qu'on n'ait \(k'=1\), \(k=1\), \(\mu'=2n-\mu\), \(m'=2n-m\), et alors la dernière deviendra
\[(-1)^{4n-m-\mu}=-(-1)^{m+\mu},\]
d'où l'on tire
\[(-1)^{2m+2\mu}=-1,\]
résultat absurde. Donc toutes les valeurs de \(x\), contenues dans la formule (48) sont différentes entre elles, si \(m\) et \(\mu\) sont positifs et moindres que \(2n\).

Le nombre total des valeurs de \(x\) est, comme il est aisé de le voir, égal à \(2(2n)^2=8n^2\); or l'équation \(\varphi^2(2n\beta)=\theta(x^2)\) ne peut avoir de racines égales, car dans ce cas on aurait \(\frac{d\theta(x^2)}{dx}=0\), ce qui donnerait pour \(x\) une valeur indépendante de \(\beta\). Donc le degré de l'équation \(\varphi^2(2n\beta))\Sic{M0159}=\theta(x^2)\) est égal au nombre des racines, c'est-à-dire à \(8n^2\). Si par exemple \(n=1\), on aura l'équation
\[\varphi^2(2\beta)=\theta(x^2)=\frac{4x^2(1-c^2x^2)(1+e^2x^2)}{(1+e^2c^2x^4)^2},\] \NFolio{I}{285}ou bien
\[(1+e^2c^2x^4)^2\varphi^2(2\beta)=4x^2(1-c^2x^2)(1+e^2x^2),\]
et, d'après la formule (48), les racines de cette équation, au nombre de huit, seront:
\[\begin{gathered} x=\pm\varphi\beta,\quad x=\pm\varphi\left(-\beta+\frac{\omega}{2}\right),\\ x=\pm\varphi\left(-\beta+\frac{\varpi}{2}i\right),\quad x=\pm\varphi\left(\beta+\frac{\omega}{2}+\frac{\varpi}{2}i\right). \end{gathered}\]

2) \emph{Si \(n\) est un nombre impair, égal à \(2n+1\).}

Dans ce cas \(\frac{P_{2n+1}}{Q_{2n+1}}\) est, comme nous l'avons vu, une fonction rationnelle de \(x\), et par conséquent l'équation en \(x\) sera:
\[\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}.\tag{50}\]

On trouvera, précisément comme dans le cas précédent, que toutes les racines de cette équation peuvent être représentées par
\[x=\varphi\left((-1)^{m+\mu}\beta+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right),\tag{51}\]
où il faut donner à \(m\) et \(\mu\) toutes les valeurs entières depuis \(-n\) jusqu'à \(+n\) inclusivement. Donc le nombre des racines différentes est \((2n+1)^2\). C'est aussi le degré de l'équation en question. On peut aussi exprimer les racines par
\[x=(-1)^{m+\mu}.\varphi\left(\beta+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right).\]

Si par exemple \(n=1\), on aura une équation du degré \(3^2=9\). La formule (51) donne pour \(x\) les 9 valeurs suivantes:
\[\begin{aligned} &\varphi(\beta);\\ &\varphi\left(-\beta-\frac{\omega}{3}\right),\\ &\varphi\left(-\beta+\frac{\omega}{3}\right),\\ &\varphi\left(-\beta-\frac{\varpi}{3}i\right),\\ &\varphi\left(-\beta+\frac{\varpi}{3}i\right), \end{aligned}\] \NFolio{I}{286}\[\begin{aligned} &\varphi\left(\beta-\frac{\omega}{3}-\frac{\varpi}{3}i\right),\\ &\varphi\left(\beta-\frac{\omega}{3}+\frac{\varpi}{3}i\right),\\ &\varphi\left(\beta+\frac{\omega}{3}-\frac{\varpi}{3}i\right),\\ &\varphi\left(\beta+\frac{\omega}{3}+\frac{\varpi}{3}i\right). \end{aligned}\]

B. Considérons maintenant l'équation
\[f(n\beta)=\frac{P_n'}{Q_n},\tag{52}\]
et cherchons les valeurs de \(y\) qui satisfont à cette équation. La fonction \(\frac{P_n'}{Q_n}\) étant, comme on l'a vu plus haut, rationnelle en \(y\), l'équation en \(y\), en faisant \(\frac{P_n'}{Q_n}=\psi y\), sera
\[f(n\beta)=\psi y.\]
Une des racines de cette équation est \(y=f\beta\), donc, quelle que soit la valeur de \(\beta\),
\[f(n\beta)=\psi(f\beta).\tag{53}\]
Pour trouver les autres valeurs de \(y\), désignons par \(\alpha\) une nouvelle inconnue, telle que \(y=f\alpha\); on aura
\[f(n\beta)=\psi(f\alpha);\]
or, en vertu de (53) le second membre est égal à \(f(n\alpha)\); donc pour déterminer \(\alpha\), on aura l'équation
\[f(n\alpha)=f(n\beta).\]
En vertu de la formule (32) cette équation donne pour expression générale de \(n\alpha\):
\[n\alpha=\pm n\beta+2m\omega+\mu\varpi i,\]
\(m\) et \(\mu\) étant deux nombres entiers positifs ou négatifs, zéro y compris. De là on tire
\[\alpha=\pm\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\]
et par conséquent:
\[f\alpha=f\left(\pm\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\right)=y.\]
C'est la valeur générale de \(y\).

\NFolio{I}{287}Maintenant pour avoir les valeurs différentes de \(y\), je dis qu'il suffit de prendre \(\beta\) avec le signe \(+\) et de donner à \(m\) et \(\mu\) toutes les valeurs entières, moindres que \(n\). En effet, comme on a \(f(+\alpha)=f(-\alpha)\), on aura d'abord
\[f\left(-\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\right)=f\left(\beta-\frac{2m}{n}\omega-\frac{\mu}{n}\varpi i\right).\]
Donc on peut toujours dans l'expression de \(y\) prendre \(\beta\) avec le signe \(+\). Ainsi toutes les valeurs de \(y\) sont contenues dans l'expression
\[y=f\left(\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\right).\tag{54}\]
Maintenant, quels que soient les nombres \(m\) et \(\mu\), on peut toujours supposer
\[m=k.n+m',\quad \mu=k'.n+\mu',\]
où \(k\), \(k'\), \(m'\), \(\mu'\) sont des nombres entiers, les deux derniers étant en même temps positifs et moindres que \(n\).

En substituant, il viendra
\[y=f\left(\beta+\frac{2m'}{n}\omega+\frac{\mu'}{n}\varpi i+2k\omega+k'\varpi i\right).\]
Or, en vertu de la formule (22), le second membre de cette équation est égal à
\[f\left(\beta+\frac{2m'}{n}\omega+\frac{\mu'}{n}\varpi i\right)=y,\tag{55}\]
quantité de la même forme que le second membre de (54); seulement \(m'\) et \(\mu'\) sont positifs et moindres que \(n\). Donc etc.

En donnant à \(m\) et \(\mu\) toutes les valeurs possibles, moindres que \(n\), on trouvera \(n^2\) valeurs de \(y\). Or, en général toutes ces quantités sont différentes entre elles. En effet, supposons par exemple
\[f\left(\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\right)=f\left(\beta+\frac{2m'}{n}\omega+\frac{\mu'}{n}\varpi i\right),\]
on aura en vertu de la formule (32), en désignant par \(k\), \(k'\) deux nombres entiers,
\[\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i=\pm\left(\beta+\frac{2m'}{n}\omega+\frac{\mu'}{n}\varpi i\right)+2k\omega+k'\varpi i.\]
Puisque \(\beta\) peut avoir une valeur quelconque, il est clair que cette équation \NFolio{I}{288}ne peut subsister à moins qu'on ne prenne dans le second membre le signe supérieur. Alors il viendra
\[\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i=\frac{2m'}{n}\omega+\frac{\mu'}{n}\varpi i+2k\omega+k'\varpi i,\]
d'où l'on tire, en égalant les parties réelles et les parties imaginaires,
\[m=m'+kn,\quad \mu=\mu'+k'n,\]
équations absurdes, en remarquant que les nombres \(m\), \(m'\), \(\mu\) et \(\mu'\) sont tous positifs et inférieurs à \(n\). Donc en général l'équation
\[f(n\beta)=\psi y\]
a \(n^2\) racines différentes entre elles et pas davantage. Or généralement toutes les racines de cette équation sont différentes entre elles. En effet, si deux d'entre elles étaient égales, on aurait à la fois
\[f(n\beta)=\psi y\quad\text{et}\quad 0=\psi'y,\]
et cela est impossible, car on remarquera que les coefficiens de \(y\) dans \(\psi y\) ne contiennent pas \(\beta\). Donc généralement l'équation (52) est nécessairement du degré \(n^2\).

C. L'équation
\[F(n\beta)=\frac{P_n''}{Q_n},\tag{56}\]
étant traitée par rapport à \(z\), absolument de la même manière que l'équation \(f(n\beta)=\frac{P_n'}{Q_n}\) l'a été par rapport à \(y\), donne pour expression générale des valeurs de \(z\)
\[z=F\left(\beta+\frac{m}{n}\omega+\frac{2\mu}{n}\varpi i\right),\tag{57}\]
où \(m\) et \(\mu\) sont entiers, positifs et moindres que \(n\). Le nombre des valeurs de \(z\) est \(n^2\), et elles sont en général toutes différentes entre elles.

Donc généralement l'équation (56) est du degré \(n^2\).

\Head{11.}
Nous avons trouvé ci-dessus toutes les racines des équations
\[\varphi(n\beta)=\frac{P_n}{Q_n},\quad f(n\beta)=\frac{P_n'}{Q_n},\quad F(n\beta)=\frac{P_n''}{Q_n},\] \NFolio{I}{289}racines, qui sont exprimées par les formules (48), (51), (54), (57). Toutes ces racines sont différentes entre elles, excepté pour des valeurs particulières de \(\beta\); mais pour ces valeurs, les racines différentes sont contenues dans les mêmes formules. --- Dans ce dernier cas un certain nombre des valeurs des quantités \(x\), \(y\), \(z\) seront égales; mais il est clair que toutes ces valeurs égales ou inégales seront néanmoins les racines des équations dont il s'agit. Cela se fait voir en faisant converger \(\beta\) vers une valeur particulière qui donne pour \(x\), ou \(y\), ou \(z\) des valeurs égales.

En faisant dans la formule (48) \(\beta=\frac{\alpha}{2n}\), on aura l'équation
\[\varphi^2\alpha=\frac{P_{2n}^2}{Q_{2n}^2},\]
dont les racines sont
\[x=\pm\varphi\left((-1)^{m+\mu}\frac{\alpha}{2n}+\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right),\tag{58}\]
où \(m\) et \(\mu\) ont toutes les valeurs entières et positives moindres que \(2n\).

En faisant de même dans la formule (50) \(\beta=\frac{\alpha}{2n+1}\), on aura l'équation \(\varphi\alpha=\frac{P_{2n+1}}{Q_{2n+1}}\), dont les racines sont
\[x=(-1)^{m+\mu}\varphi\left(\frac{\alpha}{2n+1}+\frac{m\omega+\mu\varpi i}{2n+1}\right),\tag{59}\]
\(m\) et \(\mu\) ayant pour valeurs tous les nombres entiers depuis \(-n\) jusqu'à \(+n\).

Enfin en faisant dans les formules (52), (56) \(\beta=\frac{\alpha}{n}\), on aura l'équation \(f\alpha=\frac{P_n'}{Q_n}\), dont les racines sont
\[y=f\left(\frac{\alpha}{n}+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\right),\tag{60}\]
et l'équation \(F\alpha=\frac{P_n''}{Q_n}\), dont les racines sont
\[z=F\left(\frac{\alpha}{n}+\frac{m}{n}\omega+\frac{2\mu}{n}\varpi i\right),\tag{61}\]
où \(m\) et \(\mu\) sont renfermés entre les limites \(0\) et \(n-1\) inclusivement. Si \(n\) est impair et égal à \(2n+1\), on peut aussi supposer
\[y=(-1)^mf\left(\frac{\alpha}{2n+1}+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right),\] \NFolio{I}{290}\[z=(-1)^\mu F\left(\frac{\alpha}{2n+1}+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right),\]
\(m\) et \(\mu\) ayant toutes les valeurs entières de \(-n\) à \(+n\).

Dans toutes ces équations la quantité \(\alpha\) peut avoir une valeur quelconque.

Comme cas particuliers on doit remarquer les suivants:

1) En faisant dans (58) et (59) \(\alpha=0\), on aura les équations
\[\left\{\begin{aligned} P_{2n}^2=0,&\quad\text{dont les racines sont}\quad x=\pm\varphi\left(\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right)\\ &\quad\text{(les limites de \(m\) et \(\mu\) étant \(0\) et \(2n-1\)),}\\ P_{2n+1}=0,&\quad\text{dont les racines sont}\quad x=\varphi\left(\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right)\\ &\quad\text{(les limites de \(m\) et \(\mu\) étant \(-n\) et \(+n\)).} \end{aligned}\right.\tag{62}\]

2) En faisant dans (60) \(\alpha=\frac{\omega}{2}\) et dans (61) \(\alpha=\frac{\varpi}{2}i\), et remarquant que \(f\left(\frac{\omega}{2}\right)=0\), \(F\left(\frac{\varpi}{2}i\right)=0\), on obtiendra les deux équations
\[P_n'=0,\quad\text{dont les racines sont}\quad y=f\left((2m+\frac{1}{2})\frac{\omega}{n}+\frac{\mu}{n}\varpi i\right)\tag{63}\]
\[\begin{aligned} P_n''=0,&\quad\text{dont les racines sont}\quad z=F\left(\frac{m}{n}\omega+(2\mu+\frac{1}{2})\frac{\varpi i}{n}\right)\\ &\quad\text{(les limites de \(m\) et \(\mu\) étant \(0\) et \(n-1\)).} \end{aligned}\tag{64}\]

3) En faisant dans (58) \(\alpha=\frac{\omega}{2}+\frac{\varpi}{2}i\), et en remarquant que \(\varphi\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}\), on aura l'équation
\[Q_{2n}^2=0,\]
dont les racines seront
\[x=\pm\varphi\left([m+\frac{1}{2}(-1)^{m+\mu}]\frac{\omega}{2n}+[\mu+\frac{1}{2}(-1)^{m+\mu}]\frac{\varpi i}{2n}\right).\]

Les valeurs de \(x\) doivent être égales deux à deux, et l'on verra aisément que les valeurs inégales peuvent être représentées par
\[x=\varphi\left((m+\frac{1}{2})\frac{\omega}{2n}+(\mu+\frac{1}{2})\frac{\varpi i}{2n}\right),\tag{65}\]
en donnant à \(m\) et à \(\mu\) toutes les valeurs entières depuis \(0\) jusqu'à \(2n-1\). Donc ce sont les racines de l'équation par rapport à \(x\)
\[Q_{2n}=0.\]

\NFolio{I}{291}En faisant de même dans (59) \(\alpha=\frac{\omega}{2}+\frac{\varpi}{2}i\), on aura l'équation
\[Q_{2n+1}=0,\]
dont les racines seront
\[\left\{\begin{aligned} x&=(-1)^{m+\mu}\varphi\left((m+\frac{1}{2})\frac{\omega}{2n+1}+(\mu+\frac{1}{2})\frac{\varpi i}{2n+1}\right),\\ y&=(-1)^mf\left((m+\frac{1}{2})\frac{\omega}{2n+1}+(\mu+\frac{1}{2})\frac{\varpi i}{2n+1}\right),\\ z&=(-1)^\mu F\left((m+\frac{1}{2})\frac{\omega}{2n+1}+(\mu+\frac{1}{2})\frac{\varpi i}{2n+1}\right), \end{aligned}\right.\tag{66}\]
\(m\) et \(\mu\) ayant pour valeurs tous les nombres entiers de \(-n\) à \(+n\).

Parmi les valeurs de \(x\), \(y\), \(z\), il faut remarquer celles qui répondent à \(m=n\), \(\mu=n\). Alors on a
\[\begin{aligned} x&=\varphi\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}.\\ y&=(-1)^nf\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}.\\ z&=(-1)^nF\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}. \end{aligned}\]

Ces valeurs infinies font voir que le degré de l'équation \(Q_{2n+1}=0\) est moindre d'une unité que celui des équations dont elle sort. En écartant ces valeurs, celles qui restent, au nombre de \((2n+1)^2-1\), seront les racines de l'équation \(Q_{2n+1}=0\).

\Head{\SecMark{I-16-s101}{§ IV. Résolution algébrique des équations φα=P2n+1Q2n+1, fα=P'2n+1Q2n+1, Fα=P''2n+1Q2n+1.}§ IV.}
\Head{\emph{Résolution algébrique des équations} \(\varphi\alpha=\frac{P_{2n+1}}{Q_{2n+1}}\), \(f\alpha=\frac{P'_{2n+1}}{Q_{2n+1}}\), \(F\alpha=\frac{P''_{2n+1}}{Q_{2n+1}}\).}
\Head{12.}
Nous avons vu dans le paragraphe précédent, comment on peut aisément exprimer les racines des équations en question au moyen des fonctions \(\varphi\), \(f\), \(F\). Nous allons maintenant en déduire la résolution de ces mêmes équations, ou la détermination des fonctions \(\varphi\frac{\alpha}{n}\), \(f\frac{\alpha}{n}\), \(F\frac{\alpha}{n}\) en fonctions de \(\varphi\alpha\), \(f\alpha\), \(F\alpha\).

\NFolio{I}{292}Comme on a
\[\varphi\frac{\alpha}{m\mu}=\varphi\left(\frac{1}{m}\frac{\alpha}{\mu}\right),\]
on peut supposer que \(n\) est un nombre premier. Nous considérerons d'abord le cas où \(n=2\), et ensuite celui où \(n\) est un nombre impair.

\Head{A. \emph{Expressions des fonctions \(\varphi\frac{\alpha}{2}\), \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\).}}
\Head{13.}
Les valeurs de \(\varphi\frac{\alpha}{2}\), \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\) peuvent être trouvées très facilement de la manière suivante. En supposant dans les formules (35) \(\beta=\frac{\alpha}{2}\), et en faisant
\[x=\varphi\frac{\alpha}{2},\quad y=f\frac{\alpha}{2},\quad z=F\frac{\alpha}{2},\]
il viendra
\[f\alpha=\frac{y^2-c^2x^2z^2}{1+e^2c^2x^4},\quad F\alpha=\frac{z^2+e^2y^2x^2}{1+e^2c^2x^4},\]
ou bien, en substituant les valeurs de \(y^2\) et \(z^2\) en \(x^2\),
\[f\alpha=\frac{1-2c^2x^2-c^2e^2x^4}{1+e^2c^2x^4},\quad F\alpha=\frac{1+2e^2x^2-e^2c^2x^4}{1+e^2c^2x^4}.\]
Ces équations donnent
\[\begin{gathered} 1+f\alpha=\frac{2(1-c^2x^2)}{1+e^2c^2x^4},\quad 1-f\alpha=\frac{2c^2x^2(1+e^2x^2)}{1+e^2c^2x^4},\\ F\alpha-1=\frac{2e^2x^2(1-c^2x^2)}{1+e^2c^2x^4},\quad F\alpha+1=\frac{2(1+e^2x^2)}{1+e^2c^2x^4}, \end{gathered}\]
d'où
\[\frac{F\alpha-1}{1+f\alpha}=e^2x^2,\quad \frac{1-f\alpha}{F\alpha+1}=c^2x^2,\]
et par suite, en remarquant que \(y^2=1-c^2x^2\), \(z^2=1+e^2x^2\),
\[z^2=\frac{F\alpha+f\alpha}{1+f\alpha},\quad y^2=\frac{F\alpha+f\alpha}{1+F\alpha}.\]

De ces équations on tire, en extrayant la racine carrée, et en remplaçant \(x\), \(y\), \(z\) par leurs valeurs \(\varphi\frac{\alpha}{2}\), \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\), \NFolio{I}{293}\[\left\{\begin{aligned} &\varphi\frac{\alpha}{2}=\frac{1}{c}\sqrt{\frac{1-f\alpha}{1+F\alpha}}=\frac{1}{e}\sqrt{\frac{F\alpha-1}{f\alpha+1}},\\ &f\frac{\alpha}{2}=\sqrt{\frac{F\alpha+f\alpha}{1+F\alpha}},\quad F\frac{\alpha}{2}=\sqrt{\frac{F\alpha+f\alpha}{1+f\alpha}}. \end{aligned}\right.\tag{67}\]
Telles sont les formes les plus simples qu'on puisse donner aux valeurs des fonctions \(\varphi\frac{\alpha}{2}\), \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\). De cette manière on peut exprimer algébriquement \(\varphi\frac{\alpha}{2}\), \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\) en \(f\alpha\), \(F\alpha\). De la même manière \(\varphi\frac{\alpha}{4}\), \(f\frac{\alpha}{4}\), \(F\frac{\alpha}{4}\) s'exprimeront en \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\), et ainsi de suite. Donc en général les fonctions \(\varphi\frac{\alpha}{2^n}\), \(f\frac{\alpha}{2^n}\), \(F\frac{\alpha}{2^n}\) peuvent être exprimées au moyen d'extractions de racines carrées, en fonctions des trois quantités \(\varphi\alpha\), \(f\alpha\), \(F\alpha\).

Pour appliquer les formules trouvées ci-dessus pour la \emph{bissection} à un exemple, supposons \(\alpha=\frac{\omega}{2}\). Alors on aura \(f\frac{\omega}{2}=0\), \(F\frac{\omega}{2}=\frac{\sqrt{e^2+c^2}}{c}\), donc en substituant,
\[\begin{aligned} \varphi\frac{\omega}{4}&=\frac{1}{c}\sqrt{\frac{1}{1+\frac{1}{c}\sqrt{e^2+c^2}}}=\frac{1}{e}\sqrt{\frac{1}{c}\sqrt{e^2+c^2}-1},\\ f\frac{\omega}{4}&=\sqrt{\frac{\frac{1}{c}\sqrt{e^2+c^2}}{1+\frac{1}{c}\sqrt{e^2+c^2}}},\\ F\frac{\omega}{4}&=\sqrt{\frac{1}{c}\sqrt{e^2+c^2}}, \end{aligned}\]
ou bien
\[\begin{aligned} \varphi\frac{\omega}{4}&=\frac{1}{\sqrt{c^2+c\sqrt{e^2+c^2}}}=\frac{\sqrt{c\sqrt{e^2+c^2}-c^2}}{ec},\\ f\frac{\omega}{4}&=\frac{\sqrt[4]{e^2+c^2}}{\sqrt{c+\sqrt{e^2+c^2}}}=\frac{1}{e}\sqrt{e^2+c^2-c\sqrt{e^2+c^2}},\\ F\frac{\omega}{4}&=\sqrt[4]{1+\frac{e^2}{c^2}}=\sqrt{F\frac{\omega}{2}}. \end{aligned}\]

\NFolio{I}{294}\Head{B. \emph{Expressions des fonctions \(\varphi\frac{\alpha}{2n+1}\), \(f\frac{\alpha}{2n+1}\), \(F\frac{\alpha}{2n+1}\) en fonction algébrique des quantités \(\varphi\alpha\), \(f\alpha\), \(F\alpha\).}}
\Head{14.}
Pour trouver les valeurs de \(\varphi\frac{\alpha}{2n+1}\), \(f\frac{\alpha}{2n+1}\), \(F\frac{\alpha}{2n+1}\) en \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), il faut résoudre les équations
\[\varphi\alpha=\frac{P_{2n+1}}{Q_{2n+1}},\quad f\alpha=\frac{P'_{2n+1}}{Q_{2n+1}},\quad F\alpha=\frac{P''_{2n+1}}{Q_{2n+1}},\]
qui toutes sont du degré \((2n+1)^2\). Nous allons voir qu'il est toujours possible d'effectuer algébriquement cette résolution.

Soient
\[\varphi_1\beta=\Sum{m}{-n}{+n}\varphi\left(\beta+\frac{2m\omega}{2n+1}\right)\tag{68}\]
et
\[\psi\beta=\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right),\quad \psi_1\beta=\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta-\frac{2\mu\varpi i}{2n+1}\right),\tag{69}\]
où \(\theta\) est une racine imaginaire quelconque de l'équation \(\theta^{2n+1}-1=0\). Cela posé, je dis que les deux quantités
\[\psi\beta.\psi_1\beta\quad\text{et}\quad (\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}\]
pourront être exprimées rationnellement en \(\varphi(2n+1)\beta\).

D'abord, en écrivant \(\varphi_1\beta\) comme il suit:
\[\begin{aligned} \varphi_1\beta&=\varphi\beta+\Sum{m}{1}{n}\left[\varphi\left(\beta+\frac{2m\omega}{2n+1}\right)+\varphi\left(\beta-\frac{2m\omega}{2n+1}\right)\right]\\ &=\varphi\beta+\Sum{m}{1}{n}\frac{2\varphi\beta.f\left(\frac{2m\omega}{2n+1}\right)F\left(\frac{2m\omega}{2n+1}\right)}{1+e^2c^2\varphi^2\left(\frac{2m\omega}{2n+1}\right)\varphi^2\beta}, \end{aligned}\]
on voit que \(\varphi_1\beta\) peut s'exprimer rationnellement en \(\varphi\beta\). Soit donc \(\varphi_1\beta=\chi(\varphi\beta)\), on a de même
\[\begin{aligned} \varphi_1\left(\beta\pm\frac{2\mu\varpi i}{2n+1}\right)&=\chi\left[\varphi\left(\beta\pm\frac{2\mu\varpi i}{2n+1}\right)\right]\\ &=\chi\left\{\frac{\varphi\beta.f\left(\frac{2\mu\varpi i}{2n+1}\right)F\left(\frac{2\mu\varpi i}{2n+1}\right)\pm\varphi\left(\frac{2\mu\varpi i}{2n+1}\right)f\beta.F\beta}{1+e^2c^2\varphi^2\left(\frac{2\mu\varpi i}{2n+1}\right)\varphi^2\beta}\right\}, \end{aligned}\] \NFolio{I}{295}ou bien, en faisant
\[\varphi\beta=x,\quad f\left(\frac{2\mu\varpi i}{2n+1}\right)F\left(\frac{2\mu\varpi i}{2n+1}\right)=a,\quad \varphi\left(\frac{2\mu\varpi i}{2n+1}\right)=b,\]
et en substituant pour \(f\beta\) et \(F\beta\) leurs valeurs \(\sqrt{1-c^2x^2}\) et \(\sqrt{1+e^2x^2}\):
\[\varphi_1\left(\beta\pm\frac{2\mu\varpi i}{2n+1}\right)=\chi\left(\frac{ax\pm b\sqrt{(1-c^2x^2)(1+e^2x^2)}}{1+e^2c^2b^2x^2}\right);\]
or, \(\chi\) désignant une fonction rationnelle, le second membre de cette équation peut se mettre sous la forme
\[R_\mu\pm R_\mu'\sqrt{(1-c^2x^2)(1+e^2x^2)},\]
où \(R_\mu\) et \(R_\mu'\) sont des fonctions rationnelles de \(x\). Donc on a
\[\varphi_1\left(\beta\pm\frac{2\mu\varpi i}{2n+1}\right)=R_\mu\pm R_\mu'\sqrt{(1-c^2x^2)(1+e^2x^2)}.\]
En substituant dans les expressions de \(\psi\beta\) et \(\psi_1\beta\), il viendra
\[\left\{\begin{aligned} \psi\beta&=\Sum{\mu}{-n}{+n}\theta^\mu R_\mu+\sqrt{(1-c^2x^2)(1+e^2x^2)}\Sum{\mu}{-n}{+n}\theta^\mu R_\mu',\\ \psi_1\beta&=\Sum{\mu}{-n}{+n}\theta^\mu R_\mu-\sqrt{(1-c^2x^2)(1+e^2x^2)}\Sum{\mu}{-n}{+n}\theta^\mu R_\mu'. \end{aligned}\right.\tag{70}\]
Maintenant, \(R_\mu\) et \(R_\mu'\) étant des fonctions rationnelles de \(x\), les quantités \(\Sum{\mu}{-n}{+n}\theta^\mu R_\mu\) et \(\Sum{\mu}{-n}{+n}\theta^\mu R_\mu'\) le sont également. En élevant donc \(\psi\beta\) et \(\psi_1\beta\) à la \((2n+1)\)\textsuperscript{ième} puissance, les deux quantités \((\psi\beta)^{2n+1}\) et \((\psi_1\beta)^{2n+1}\) pourront se mettre sous la forme:
\[\begin{aligned} (\psi\beta)^{2n+1}&=t+t'\sqrt{(1-c^2x^2)(1+e^2x^2)},\\ (\psi_1\beta)^{2n+1}&=t-t'\sqrt{(1-c^2x^2)(1+e^2x^2)}, \end{aligned}\]
\(t\) et \(t'\) étant des fonctions rationnelles de \(x\). En prenant la somme des valeurs de \((\psi\beta)^{2n+1}\) et \((\psi_1\beta)^{2n+1}\), on aura
\[(\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}=2t.\]
Donc la quantité \((\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}\) peut être exprimée rationnellement en \(x\). Il en est de même du produit \(\psi\beta.\psi_1\beta\), comme on le voit par les équations (70). Donc on peut faire
\[\left\{\begin{aligned} &\psi\beta.\psi_1\beta=\lambda x,\\ &(\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}=\lambda_1x, \end{aligned}\right.\tag{71}\] \NFolio{I}{296}\(\lambda x\) et \(\lambda_1x\) désignant des fonctions rationnelles de \(x\). Or ces fonctions ont la propriété de ne pas changer de valeur, lorsqu'on met à la place de \(x\) une autre racine quelconque de l'équation
\[\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}.\]

Considérons d'abord la fonction \(\lambda x\). En remettant la valeur de \(x=\varphi\beta\), on aura
\[\psi\beta.\psi_1\beta=\lambda(\varphi\beta),\]
d'où l'on tire, en mettant \(\beta+\frac{2k\omega}{2n+1}+\frac{2k'\varpi i}{2n+1}\) au lieu de \(\beta\),
\[\lambda\left[\varphi\left(\beta+\frac{2k\omega}{2n+1}+\frac{2k'\varpi i}{2n+1}\right)\right]=\psi\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right).\psi_1\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right).\]
Cela posé, en remarquant que
\[\Sum{m}{-n}{+n}\psi(m+k)=\Sum{m}{-n}{+n}\psi(m)+\Sum{m}{1}{k}[\psi(m+n)-\psi(m-n-1)],\tag{72}\]
on aura, en faisant, dans l'expression de \(\varphi_1\beta\), \(\beta=\beta+\frac{2k\omega}{2n+1}\),
\[\begin{aligned} \varphi_1\left(\beta+\frac{2k\omega}{2n+1}\right)&=\Sum{m}{-n}{+n}\varphi\left(\beta+\frac{2(k+m)}{2n+1}\omega\right)\\ &=\varphi_1\beta+\Sum{m}{1}{k}\left[\varphi\left(\beta+\frac{2(m+n)\omega}{2n+1}\right)-\varphi\left(\beta+\frac{2(m-n-1)\omega}{2n+1}\right)\right], \end{aligned}\]
or
\[\varphi\left(\beta+\frac{2(m-n-1)}{2n+1}\omega\right)=\varphi\left(\beta+\frac{2(m+n)}{2n+1}\omega-2\omega\right)=\varphi\left(\beta+\frac{2(m+n)}{2n+1}\omega\right),\]
donc
\[\varphi_1\left(\beta+\frac{2k\omega}{2n+1}\right)=\varphi_1\beta.\tag{73}\]

En mettant dans l'expression de \(\psi\beta\), \(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\) au lieu de \(\beta\), on trouvera
\[\psi\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right)=\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2(k'+\mu)\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right);\]
or en vertu de la formule (73) on a
\[\varphi_1\left(\beta+\frac{2(k'+\mu)\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right)=\varphi_1\left(\beta+\frac{2(k'+\mu)\varpi i}{2n+1}\right),\] \NFolio{I}{297}donc
\[\psi\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right)=\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2(k'+\mu)\varpi i}{2n+1}\right).\]
En vertu de la formule (72) on a
\[\begin{aligned} &\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2(k'+\mu)\varpi i}{2n+1}\right)\\ &\quad=\theta^{-k'}\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right)+\Sum{\mu}{1}{k'}\theta^{n+\mu-k'}\varphi_1\left(\beta+\frac{2(\mu+n)\varpi i}{2n+1}\right)\\ &\quad\quad-\Sum{\mu}{1}{k'}\theta^{\mu-n-1-k'}\varphi_1\left(\beta+\frac{2(\mu-n-1)\varpi i}{2n+1}\right), \end{aligned}\]
donc, en remarquant que \(\theta^{n+\mu-k'}=\theta^{\mu-n-1-k'}\) et que
\[\varphi_1\left(\beta+\frac{2(\mu-n-1)\varpi i}{2n+1}\right)=\varphi_1\left(\beta+\frac{2(\mu+n)\varpi i}{2n+1}-2\varpi i\right)=\varphi_1\left(\beta+\frac{2(\mu+n)\varpi i}{2n+1}\right),\]
il viendra
\[\psi\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right)=\theta^{-k'}\psi\beta.\tag{74}\]
On trouvera de même
\[\psi_1\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right)=\theta^{k'}\psi_1\beta.\]
Ces deux équations donneront
\[\begin{gathered} \psi\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right).\psi_1\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)=\psi\beta.\psi_1\beta,\\ \left[\psi\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)\right]^{2n+1}+\left[\psi_1\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)\right]^{2n+1}=(\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}. \end{gathered}\]
En vertu de ces équations on obtiendra, en mettant, dans les valeurs de \(\lambda(\varphi\beta)\) et \(\lambda_1(\varphi\beta)\), \(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\) au lieu de \(\beta\),
\[\begin{aligned} \lambda(\varphi\beta)&=\lambda\left[\varphi\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)\right],\\ \lambda_1(\varphi\beta)&=\lambda_1\left[\varphi\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)\right]. \end{aligned}\]
Or \(\varphi\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)\) exprime une racine quelconque de l'équation
\[\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}.\]

\NFolio{I}{298}Donc, comme nous l'avons dit, les fonctions \(\lambda x\) et \(\lambda_1x\) auront les mêmes valeurs, quelle que soit la racine qu'on mette à la place de \(x\). Soient \(x_0\), \(x_1\), \(x_2\ldots x_{2\nu}\) ces racines, on aura
\[\begin{aligned} \lambda x&=\frac{1}{2\nu+1}(\lambda x_0+\lambda x_1+\cdots+\lambda x_{2\nu}),\\ \lambda_1x&=\frac{1}{2\nu+1}(\lambda_1x_0+\lambda_1x_1+\cdots+\lambda_1x_{2\nu}). \end{aligned}\]
Or le second membre de ces équations est une fonction \emph{rationnelle et symétrique} des racines de l'équation \(\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}\), donc \(\lambda x\) et \(\lambda_1x\) pourront s'exprimer rationnellement en \(\varphi(2n+1)\beta\). En faisant
\[\lambda x=B,\quad \lambda_1x=2A,\]
les équations (71) donneront
\[(\psi\beta)^{2n+1}(\psi_1\beta)^{2n+1}=B^{2n+1},\quad (\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}=2A,\]
d'où l'on tire
\[\psi\beta=\sqrt[2n+1]{A+\sqrt{A^2-B^{2n+1}}}=\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right).\tag{75}\]

\Head{15.}
Ayant trouvé la valeur de \(\psi\beta\), on en déduira facilement celle de \(\varphi_1\beta\). En effet, en prenant pour \(\theta\) successivement toutes les racines imaginaires de l'équation \(\theta^{2n+1}-1=0\), et en désignant les valeurs correspondantes de \(A\) et \(B\) par \(A_1\), \(B_1\), \(A_2\), \(B_2\) etc., on obtiendra
\[\begin{aligned} \sqrt[2n+1]{A_1+\sqrt{A_1^2-B_1^{2n+1}}}&=\Sum{\mu}{-n}{+n}\theta_1^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right),\\ \sqrt[2n+1]{A_2+\sqrt{A_2^2-B_2^{2n+1}}}&=\Sum{\mu}{-n}{+n}\theta_2^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right),\\ \Dots\\ \sqrt[2n+1]{A_{2n}+\sqrt{A_{2n}^2-B_{2n}^{2n+1}}}&=\Sum{\mu}{-n}{+n}\theta_{2n}^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right). \end{aligned}\]
On connaît de même la somme des racines:
\[\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}\varphi\left(\beta+\frac{2m\omega}{2n+1}+\frac{2\mu\varpi i}{2n+1}\right)=\Sum{\mu}{-n}{+n}\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right),\] \NFolio{I}{299}qui est égale à \((2n+1)\varphi(2n+1)\beta\), comme nous le verrons dans la suite. En ajoutant ces équations membre à membre, après avoir multiplié la première par \(\theta_1^{-k}\), la seconde par \(\theta_2^{-k}\), la troisième par \(\theta_3^{-k}\ldots\) et la \((2n)\)\textsuperscript{ième} par \(\theta_{2n}^{-k}\), il viendra
\[\begin{aligned} &\Sum{\mu}{-n}{+n}(1+\theta_1^{\mu-k}+\theta_2^{\mu-k}+\cdots+\theta_{2n}^{\mu-k})\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right)\\ &\quad=(2n+1)\varphi(2n+1)\beta+\Sum{\mu}{1}{2n}\theta_\mu^{-k}\sqrt[2n+1]{A_\mu+\sqrt{A_\mu^2-B_\mu^{2n+1}}}; \end{aligned}\]
or la somme
\[1+\theta_1^{\mu-k}+\theta_2^{\mu-k}+\cdots+\theta_{2n}^{\mu-k}\]
se réduit à zéro pour toutes les valeurs de \(k\), excepté pour \(k=\mu\). Dans ce cas elle devient égale à \(2n+1\). Donc le premier membre de l'équation précédente devient
\[(2n+1)\varphi_1\left(\beta+\frac{2k\varpi i}{2n+1}\right),\]
donc, en substituant et divisant par \((2n+1)\), on a
\[\begin{aligned} &\varphi_1\left(\beta+\frac{2k\varpi i}{2n+1}\right)=\\ &\varphi(2n+1)\beta+\frac{1}{2n+1}\left[\theta_1^{-k}\sqrt[2n+1]{A_1+\sqrt{A_1^2-B_1^{2n+1}}}+\theta_2^{-k}\sqrt[2n+1]{A_2+\sqrt{A_2^2-B_2^{2n+1}}}\right.\\ &\quad\left.+\cdots+\theta_{2n}^{-k}\sqrt[2n+1]{A_{2n}+\sqrt{A_{2n}^2-B_{2n}^{2n+1}}}\right]. \end{aligned}\tag{76}\]
Pour \(k=0\), on a
\[\begin{aligned} \varphi_1\beta&=\varphi(2n+1)\beta+\frac{1}{2n+1}\left[\sqrt[2n+1]{A_1+\sqrt{A_1^2-B_1^{2n+1}}}+\sqrt[2n+1]{A_2+\sqrt{A_2^2-B_2^{2n+1}}}\right.\\ &\quad\left.+\cdots+\sqrt[2n+1]{A_{2n}+\sqrt{A_{2n}^2-B_{2n}^{2n+1}}}\right]. \end{aligned}\tag{77}\]

\Head{16.}
Ayant ainsi trouvé la valeur de \(\varphi_1\beta\), il s'agit d'en tirer celle de \(\varphi\beta\). Or cela peut se faire aisément comme il suit. Soit
\[\psi_2\beta=\Sum{m}{-n}{+n}\theta^m\varphi\left(\beta+\frac{2m\omega}{2n+1}\right),\quad \psi_3\beta=\Sum{m}{-n}{+n}\theta^m\varphi\left(\beta-\frac{2m\omega}{2n+1}\right),\tag{78}\] \NFolio{I}{300}on a
\[\varphi\left(\beta\pm\frac{2m\omega}{2n+1}\right)=\frac{\varphi\beta.f\left(\frac{2m\omega}{2n+1}\right)F\left(\frac{2m\omega}{2n+1}\right)\pm f\beta.F\beta.\varphi\left(\frac{2m\omega}{2n+1}\right)}{1+e^2c^2\varphi^2\left(\frac{2m\omega}{2n+1}\right)\varphi^2\beta}.\]
Il suit de là qu'on peut faire
\[\psi_2\beta=r+f\beta.F\beta.s,\quad \psi_3\beta=r-f\beta.F\beta.s,\]
où \(r\) et \(s\) sont des fonctions rationnelles de \(\varphi\beta\). De là on tire
\[\left\{\begin{aligned} \psi_2\beta.\psi_3\beta&=\chi(\varphi\beta),\\ (\psi_2\beta)^{2n+1}+(\psi_3\beta)^{2n+1}&=\chi_1(\varphi\beta), \end{aligned}\right.\tag{79}\]
\(\chi(\varphi\beta)\) et \(\chi_1(\varphi\beta)\) étant deux fonctions rationnelles de \(\varphi\beta\).

Cela posé, je dis que \(\chi(\varphi\beta)\) et \(\chi_1(\varphi\beta)\) pourront s'exprimer rationnellement en \(\varphi_1\beta\). On a vu que
\[\varphi_1\beta=\varphi\beta+\Sum{m}{1}{n}\frac{2\varphi\beta.f\left(\frac{2m\omega}{2n+1}\right)F\left(\frac{2m\omega}{2n+1}\right)}{1+e^2c^2\varphi^2\left(\frac{2m\omega}{2n+1}\right)\varphi^2\beta}.\tag{80}\]
En faisant \(\varphi\beta=x\), on aura une équation en \(x\) du degré \((2n+1)\). Une racine de cette équation est \(x=\varphi\beta\); or, en mettant \(\beta+\frac{2k\omega}{2n+1}\) au lieu de \(\beta\), \(\varphi_1\beta\) ne change pas de valeur; donc \(x=\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\) sera une racine, quel que soit le nombre entier \(k\). Or, en donnant à \(k\) toutes les valeurs entières depuis \(-n\) jusqu'à \(+n\), \(\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\) prendra \(2n+1\) valeurs différentes, donc ces \(2n+1\) quantités seront précisément les \(2n+1\) racines de l'équation en \(x\).

Cela posé, en mettant \(\beta+\frac{2k\omega}{2n+1}\) au lieu de \(\beta\) dans l'expression de \(\psi_2\beta\), il viendra en vertu de l'équation (72)
\[\begin{aligned} \psi_2\left(\beta+\frac{2k\omega}{2n+1}\right)&=\Sum{m}{-n}{+n}\theta^m\varphi\left(\beta+\frac{2(k+m)\omega}{2n+1}\right)\\ &=\theta^{-k}\psi_2\beta+\Sum{m}{1}{k}\theta^{m+n-k}\varphi\left(\beta+\frac{2(m+n)\omega}{2n+1}\right)\\ &\quad-\Sum{m}{1}{k}\theta^{m-n-1-k}\varphi\left(\beta+\frac{2(m-n-1)\omega}{2n+1}\right), \end{aligned}\]
donc, puisque \(\theta^{m+n-k}=\theta^{m-n-1-k}\) et \(\varphi\left(\beta+\frac{2(m-n-1)}{2n+1}\omega\right)=\varphi\left(\beta+\frac{2(m+n)\omega}{2n+1}\right)\), \NFolio{I}{301}on en tirera
\[\psi_2\left(\beta+\frac{2k\omega}{2n+1}\right)=\theta^{-k}\psi_2\beta.\tag{81}\]
De même on aura
\[\psi_3\left(\beta+\frac{2k\omega}{2n+1}\right)=\theta^{+k}\psi_3\beta.\]
On voit par ces relations que les équations qui donnent les valeurs des fonctions \(\chi(\varphi\beta)\) et \(\chi_1(\varphi\beta)\), conduisent à ces deux égalités:
\[\begin{aligned} \chi\left[\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\right]&=\chi(\varphi\beta),\\ \chi_1\left[\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\right]&=\chi_1(\varphi\beta). \end{aligned}\]
De là on tire
\[\begin{aligned} \chi(\varphi\beta)&=\frac{1}{2n+1}\Sum{k}{-n}{+n}\chi\left[\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\right],\\ \chi_1(\varphi\beta)&=\frac{1}{2n+1}\Sum{k}{-n}{+n}\chi_1\left[\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\right]. \end{aligned}\]
Or, ces valeurs de \(\chi(\varphi\beta)\) et \(\chi_1(\varphi\beta)\) sont des fonctions rationnelles et symétriques de toutes les racines de l'équation (80). Donc elles peuvent être exprimées rationnellement par les coefficiens de la même équation, c'est-à-dire rationnellement en \(\varphi_1\beta\).

Soit
\[\chi(\varphi\beta)=D,\quad \chi_1(\varphi\beta)=2C,\]
les équations (79) donneront
\[\psi_2\beta=\sqrt[2n+1]{C+\sqrt{C^2-D^{2n+1}}},\]
d'où, en remettant la valeur de \(\psi_2\beta\),
\[\sqrt[2n+1]{C+\sqrt{C^2-D^{2n+1}}}=\Sum{m}{-n}{+n}\theta^m\varphi\left(\beta+\frac{2m\omega}{2n+1}\right).\tag{82}\]
De là on tire, en mettant \(\theta_\mu\) au lieu de \(\theta\), et en désignant les valeurs correspondantes de \(C\) et \(D\) par \(C_\mu\) et \(D_\mu\),
\[\theta_\mu^{-k}\sqrt[2n+1]{C_\mu+\sqrt{C_\mu^2-D_\mu^{2n+1}}}=\Sum{m}{-n}{+n}\theta_\mu^{m-k}\varphi\left(\beta+\frac{2m\omega}{2n+1}\right).\]
En y joignant l'équation \NFolio{I}{302}\[\varphi_1\beta=\Sum{m}{-n}{+n}\varphi\left(\beta+\frac{2m\omega}{2n+1}\right),\]
on en tirera facilement
\[(2n+1).\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)=\varphi_1\beta+\Sum{\mu}{1}{2n}\theta_\mu^{-k}\sqrt[2n+1]{C_\mu+\sqrt{C_\mu^2-D_\mu^{2n+1}}}.\tag{83}\]
En supposant \(k=0\), il viendra
\[\varphi\beta=\frac{1}{2n+1}\left(\varphi_1\beta+\sqrt[2n+1]{C_1+\sqrt{C_1^2-D_1^{2n+1}}}+\cdots+\sqrt[2n+1]{C_{2n}+\sqrt{C_{2n}^2-D_{2n}^{2n+1}}}\right).\tag{84}\]
Cette équation donne \(\varphi\beta\) en fonction algébrique de \(\varphi_1\beta\); or nous avons trouvé précédemment \(\varphi_1\beta\) en fonction algébrique de \(\varphi(2n+1)\beta\). Donc en mettant \(\frac{\alpha}{2n+1}\) au lieu de \(\beta\), on aura \(\varphi\left(\frac{\alpha}{2n+1}\right)\) en fonction algébrique de \(\varphi\alpha\).

Par une analyse toute semblable on trouvera \(f\left(\frac{\alpha}{2n+1}\right)\) en fonction de \(f\alpha\) et \(F\left(\frac{\alpha}{2n+1}\right)\) en fonction de \(F\alpha\).

\Head{17.}
Les expressions que nous venons de trouver des quantités \(\varphi_1\beta\) et \(\varphi\beta\), la première en \(\varphi(2n+1)\beta\), et la seconde en \(\varphi_1\beta\), contiennent chacune la somme de \(2n\) radicaux différens du \((2n+1)\)\textsuperscript{ième} degré. Il en résultera pour \(\varphi\beta\), \(\varphi_1\beta\), \((2n+1)^{2n}\) valeurs, tandis que chacune de ces quantités est la racine d'une équation du \((2n+1)\)\textsuperscript{ième} degré. Mais on peut donner aux expressions de \(\varphi\beta\) et \(\varphi_1\beta\) une forme telle que le nombre des valeurs de ces quantités soit précisément égal à \(2n+1\). Pour cela soit
\[\theta=\cos\frac{2\pi}{2n+1}+i.\sin\frac{2\pi}{2n+1};\]
on peut faire
\[\theta_1=\theta,\quad \theta_2=\theta^2,\quad \theta_3=\theta^3,\ldots\theta_{2n}=\theta^{2n}.\]
Soient de même
\[\left\{\begin{aligned} \psi^k\beta&=\Sum{\mu}{-n}{+n}\theta^{k\mu}\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right),\\ \psi_1^k\beta&=\Sum{\mu}{-n}{+n}\theta^{k\mu}\varphi_1\left(\beta-\frac{2\mu\varpi i}{2n+1}\right), \end{aligned}\right.\tag{85}\] \NFolio{I}{303}on aura en vertu de l'équation (74)
\[\begin{aligned} \psi^k\left(\beta+\frac{2\nu\varpi i}{2n+1}\right)&=\theta^{-k\nu}\psi^k\beta,\\ \psi_1^k\left(\beta+\frac{2\nu\varpi i}{2n+1}\right)&=\theta^{+k\nu}\psi_1^k\beta,\\ \psi^1\left(\beta+\frac{2\nu\varpi i}{2n+1}\right)&=\theta^{-\nu}\psi^1\beta,\\ \psi_1^1\left(\beta+\frac{2\nu\varpi i}{2n+1}\right)&=\theta^{+\nu}\psi_1^1\beta. \end{aligned}\]
Soit maintenant
\[\left\{\begin{aligned} &\frac{\psi^k\beta}{(\psi^1\beta)^k}+\frac{\psi_1^k\beta}{(\psi_1^1\beta)^k}=P(\varphi\beta),\\ &\frac{\psi^k\beta}{(\psi^1\beta)^{k-2n-1}}+\frac{\psi_1^k\beta}{(\psi_1^1\beta)^{k-2n-1}}=Q(\varphi\beta), \end{aligned}\right.\tag{86}\]
\(P(\varphi\beta)\) et \(Q(\varphi\beta)\) seront des fonctions rationnelles de \(\varphi\beta\); or en mettant \(\beta+\frac{2m\omega+2\mu\varpi i}{2n+1}\) au lieu de \(\beta\), il est clair, en vertu des formules précédentes, que \(P\) et \(Q\) ne changent pas de valeur; donc on aura
\[P(\varphi\beta)=\frac{1}{(2n+1)^2}.\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}P\left[\varphi\left(\beta+\frac{2m\omega+2\mu\varpi i}{2n+1}\right)\right];\]
or, le second membre étant une fonction symétrique et rationnelle des racines de l'équation \(\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}\), \(P(\varphi\beta)\) pourra s'exprimer rationnellement en \(\varphi(2n+1)\beta\). Il en est de même de \(Q(\varphi\beta)\). Ces deux quantités étant connues, les équations (86) donneront
\[\frac{\psi^k\beta}{(\psi^1\beta)^k}\left[1-\left(\frac{\psi^1\beta}{\psi_1^1\beta}\right)^{2n+1}\right]=P(\varphi\beta)-\frac{Q(\varphi\beta)}{(\psi_1^1\beta)^{2n+1}};\]
or
\[\begin{aligned} (\psi^1\beta)^{2n+1}&=A_1+\sqrt{A_1^2-B_1^{2n+1}},\\ (\psi_1^1\beta)^{2n+1}&=A_1-\sqrt{A_1^2-B_1^{2n+1}}, \end{aligned}\]
donc
\[\frac{\psi^k\beta}{(\psi^1\beta)^k}2\sqrt{A_1^2-B_1^{2n+1}}=Q(\varphi\beta)-(A_1-\sqrt{A_1^2-B_1^{2n+1}})P(\varphi\beta).\]
Donc on aura
\[\psi^k\beta=(\psi^1\beta)^k.(F_k+H_k\sqrt{A_1^2-B_1^{2n+1}}),\]
où \(F_k\) et \(H_k\) sont des fonctions rationnelles de \(\varphi(2n+1)\beta\). En remplaçant \NFolio{I}{304}\(A_1\) et \(B_1\) par \(A\) et \(B\) et substituant les valeurs de \(\psi^k\beta\) et \((\psi^1\beta)^k\), il viendra
\[\sqrt[2n+1]{A_k+\sqrt{A_k^2-B_k^{2n+1}}}=(A+\sqrt{A^2-B^{2n+1}})^{\frac{k}{2n+1}}(F_k+H_k\sqrt{A^2-B^{2n+1}}),\]
donc la valeur de \(\varphi_1\beta\) deviendra
\[\begin{aligned} \varphi_1\beta=\varphi(2n+1)\beta+\frac{1}{2n+1}&\left[(A+\sqrt{A^2-B^{2n+1}})^{\frac{1}{2n+1}}\right.\\ &+(F_2+H_2\sqrt{A^2-B^{2n+1}})(A+\sqrt{A^2-B^{2n+1}})^{\frac{2}{2n+1}}\\ &\left.+\cdots+(F_{2n}+H_{2n}\sqrt{A^2-B^{2n+1}})(A+\sqrt{A^2-B^{2n+1}})^{\frac{2n}{2n+1}}\right]. \end{aligned}\tag{87}\]
Par un procédé tout semblable on trouvera
\[\begin{aligned} \varphi\beta=\frac{1}{2n+1}&\left[\varphi_1\beta+(C+\sqrt{C^2-D^{2n+1}})^{\frac{1}{2n+1}}\right.\\ &+(K_2+L_2\sqrt{C^2-D^{2n+1}})(C+\sqrt{C^2-D^{2n+1}})^{\frac{2}{2n+1}}\\ &\left.+\cdots+(K_{2n}+L_{2n}\sqrt{C^2-D^{2n+1}})(C+\sqrt{C^2-D^{2n+1}})^{\frac{2n}{2n+1}}\right].\Sic{M0173} \end{aligned}\tag{88}\]
où \(K_2\), \(L_2\), \(K_3\), \(L_3\ldots K_{2n}\), \(L_{2n}\) sont des fonctions rationnelles de \(\varphi_1\beta\).

Ces expressions de \(\varphi_1\beta\) et \(\varphi\beta\) n'ont que \(2n+1\) valeurs différentes, qu'on obtiendra en attribuant aux radicaux leurs \(2n+1\) valeurs. Il suit de notre analyse qu'on peut prendre \(\sqrt{A^2-B^{2n+1}}\) et \(\sqrt{C^2-D^{2n+1}}\) avec tel signe qu'on voudra.

\Head{18.}
La valeur que nous avons trouvée pour \(\varphi\beta\) ou \(\varphi\left(\frac{\alpha}{2n+1}\right)\) contient encore, outre la fonction \(\varphi\alpha\), les suivantes:
\[\begin{gathered} e,\quad c,\quad \theta,\\ \varphi\left(\frac{m\omega}{2n+1}\right),\quad \varphi\left(\frac{m\varpi i}{2n+1}\right),\quad f\left(\frac{m\omega}{2n+1}\right),\\ f\left(\frac{m\varpi i}{2n+1}\right),\quad F\left(\frac{m\omega}{2n+1}\right),\quad F\left(\frac{m\varpi i}{2n+1}\right), \end{gathered}\]
pour des valeurs quelconques de \(m\) depuis \(1\) jusqu'à \(2n\). Maintenant, quelle que soit la valeur de \(m\), on peut toujours exprimer algébriquement \(\varphi\left(\frac{m\omega}{2n+1}\right)\), \NFolio{I}{305}\(f\left(\frac{m\omega}{2n+1}\right)\), \(F\left(\frac{m\omega}{2n+1}\right)\) en \(\varphi\left(\frac{\omega}{2n+1}\right)\), et \(\varphi\left(\frac{m\varpi i}{2n+1}\right)\), \(f\left(\frac{m\varpi i}{2n+1}\right)\), \(F\left(\frac{m\varpi i}{2n+1}\right)\) en \(\varphi\left(\frac{\varpi i}{2n+1}\right)\). Tout est donc connu dans l'expression de \(\varphi\left(\frac{\alpha}{2n+1}\right)\), excepté les deux quantités indépendantes de \(\alpha\), \(\varphi\left(\frac{\omega}{2n+1}\right)\), \(\varphi\left(\frac{\varpi i}{2n+1}\right)\). Ces quantités dépendent seulement de \(c\) et \(e\), et elles peuvent être trouvées par la résolution d'une équation du degré \((2n+1)^2-1\), savoir de l'équation \(\frac{P_{2n+1}}{x}=0\). Nous allons voir dans le paragraphe suivant comment on peut en ramener la résolution à celle d'équations moins élevées.

\Head{\SecMark{I-16-s132}{§ V. C. Sur l'équation P2n+1=0.}§ V.}
\Head{C. \emph{Sur l'équation} \(P_{2n+1}=0\).}
\Head{19.}
L'expression que nous venons de trouver pour \(\varphi\left(\frac{\alpha}{2n+1}\right)\) contiendra, comme nous l'avons vu, les deux quantités constantes \(\varphi\left(\frac{\omega}{2n+1}\right)\) et \(\varphi\left(\frac{\varpi i}{2n+1}\right)\). On trouvera ces quantités en résolvant l'équation
\[P_{2n+1}=0,\]
dont les racines seront représentées par
\[x=\varphi\left(\frac{m\omega+\mu\varpi i}{2n+1}\right),\tag{89}\]
où \(m\) et \(\mu\) pourront être tous les nombres entiers depuis \(-n\) jusqu'à \(+n\). Une de ces racines, qui répond à \(m=0\), \(\mu=0\), est égale à zéro. Donc \(P_{2n+1}\) est divisible par \(x\). En écartant ce facteur, on aura une équation du degré \((2n+1)^2-1\),
\[R=0.\tag{90}\]
En faisant \(x^2=r\), l'équation en \(r\), \(R=0\), sera du degré \(\frac{(2n+1)^2-1}{2}=2n(n+1)\), et les racines de cette équation seront
\[r=\varphi^2\left(\frac{m\omega\pm\mu\varpi i}{2n+1}\right),\tag{91}\]
\(\mu\) et \(m\) ayant toutes les valeurs positives au dessous de \(n+1\), en faisant abstraction de la racine zéro.

\NFolio{I}{306}Nous allons voir maintenant, comment on peut ramener la résolution de l'équation \(R=0\) à celle de deux équations, l'une du degré \(n\) et l'autre du degré \(2n+2\). D'abord, je dis qu'on peut représenter toutes les valeurs de \(r\) par
\[\varphi^2\left(\frac{m\omega}{2n+1}\right)\quad\text{et}\quad \varphi^2\left(m.\frac{\mu\omega+\varpi i}{2n+1}\right),\tag{92}\]
en donnant à \(\mu\) toutes les valeurs entières depuis zéro jusqu'à \(2n\), et à \(m\) toutes celles depuis \(1\) jusqu'à \(n\). En effet \(\varphi^2\left(\frac{m\omega}{2n+1}\right)\) représente d'abord \(n\) valeurs de \(r\); or les autres peuvent être représentées par \(\varphi^2\left(m\frac{\mu\omega+\varpi i}{2n+1}\right)\). Soit, pour le démontrer, \(m\mu=(2n+1)k+m'\), où \(m'\) est un nombre entier compris entre les limites \(-n\) et \(+n\). En substituant, on aura
\[\begin{aligned} \varphi^2\left(m\frac{\mu\omega+\varpi i}{2n+1}\right)&=\varphi^2\left(k\omega+\frac{m'\omega+m\varpi i}{2n+1}\right)\\ &=\varphi^2\left(\frac{m'\omega+m\varpi i}{2n+1}\right)=\varphi^2\left(\frac{-m'\omega-m\varpi i}{2n+1}\right). \end{aligned}\]
\(\varphi^2\left(m\frac{\mu\omega+\varpi i}{2n+1}\right)\) est donc une valeur de \(r\); maintenant, à chaque valeur de \(\mu\) répond une valeur différente de \(m'\). Car si l'on avait
\[m\mu_1=(2n+1)k_1+m',\]
il s'ensuivrait
\[m(\mu-\mu_1)=(2n+1)(k-k_1),\]
ce qui est impossible, puisque \(2n+1\) est un nombre premier. Donc \(\varphi^2\left(m\frac{\mu\omega+\varpi i}{2n+1}\right)\), combiné avec \(\varphi^2\left(\frac{m\omega}{2n+1}\right)\), représente toutes les valeurs de \(r\).

Cela posé, soit
\[\begin{aligned} &\left[r-\varphi^2\left(\frac{\omega}{2n+1}\right)\right]\left[r-\varphi^2\left(\frac{2\omega}{2n+1}\right)\right]\ldots\left[r-\varphi^2\left(\frac{n\omega}{2n+1}\right)\right]\\ &\quad=r^n+p_{n-1}r^{n-1}+p_{n-2}r^{n-2}+\cdots+p_1r+p_0. \end{aligned}\tag{93}\]
Les quantités \(p_0\), \(p_1,\ldots p_{n-1}\), seront des fonctions rationnelles et symétriques de \(\varphi^2\left(\frac{\omega}{2n+1}\right)\), \(\varphi^2\left(\frac{2\omega}{2n+1}\right)\ldots\varphi^2\left(\frac{n\omega}{2n+1}\right)\); ces fonctions peuvent être trouvées au moyen d'une équation du degré \(2n+2\). Soit \(p\) une fonction rationnelle et symétrique quelconque de \(\varphi^2\left(\frac{\omega'}{2n+1}\right)\), \(\varphi^2\left(\frac{2\omega'}{2n+1}\right)\ldots\) \NFolio{I}{307}\(\varphi^2\left(\frac{n\omega'}{2n+1}\right)\), où \(\omega'\) désigne la quantité \(m\omega+\mu\varpi i\). En vertu des formules que nous avons données plus haut pour exprimer \(\varphi(n\beta)\) en \(\varphi\beta\), il est clair qu'on peut exprimer \(\varphi^2\left(m'\frac{\omega'}{2n+1}\right)\) en fonction rationnelle de \(\varphi^2\left(\frac{\omega'}{2n+1}\right)\). Donc on peut faire
\[p=\psi\left[\varphi^2\left(\frac{\omega'}{2n+1}\right)\right]=\theta\left[\varphi^2\left(\frac{\omega'}{2n+1}\right),\varphi^2\left(\frac{2\omega'}{2n+1}\right)\ldots\varphi^2\left(\frac{n\omega'}{2n+1}\right)\right],\tag{94}\]
\(\theta\) désignant une fonction symétrique et rationnelle. En mettant \(\nu\omega'\) au lieu de \(\omega'\), il viendra
\[\psi\left[\varphi^2\left(\frac{\nu\omega'}{2n+1}\right)\right]=\theta\left[\varphi^2\left(\frac{\nu\omega'}{2n+1}\right),\varphi^2\left(\frac{2\nu\omega'}{2n+1}\right)\ldots\varphi^2\left(\frac{n\nu\omega'}{2n+1}\right)\right];\tag{95}\]
or en faisant
\[a\nu=(2n+1)k_a'+k_a,\]
où \(k_a\) est entier et compris entre \(-n\) et \(+n\), la série
\[k_1,\quad k_2,\ldots k_n\]
aura au signe près les mêmes termes que celle-ci:
\[1,\quad 2,\quad 3\ldots n;\]
donc il est clair que le second membre de l'équation (95) aura la même valeur que \(p\). Donc
\[\psi\left[\varphi^2\left(\frac{\nu\omega'}{2n+1}\right)\right]=\psi\left[\varphi^2\left(\frac{\omega'}{2n+1}\right)\right],\tag{96}\]
équation qui, en faisant \(\omega'=\omega\) et \(\omega'=m\omega+\varpi i\), donnera les deux suivantes:
\[\left\{\begin{aligned} &\psi\left[\varphi^2\left(\frac{\nu\omega}{2n+1}\right)\right]=\psi\left[\varphi^2\left(\frac{\omega}{2n+1}\right)\right],\\ &\psi\left[\varphi^2\left(\nu\frac{m\omega+\varpi i}{2n+1}\right)\right]=\psi\left[\left.\varphi^2\frac{m\omega+\varpi i}{2n+1}\right)\Sic{M0176}\right], \end{aligned}\right.\tag{97}\]
donc, en faisant, pour abréger,
\[\varphi^2\left(\frac{\nu\omega}{2n+1}\right)=r_\nu,\quad \varphi^2\left(\nu\frac{m\omega+\varpi i}{2n+1}\right)=r_{\nu,m},\tag{98}\]
il viendra
\[\psi r_\nu=\psi r_1;\quad \psi r_{\nu,m}=\psi r_{1,m}.\tag{99}\]

Cela posé, soit \NFolio{I}{308}\[\left\{\begin{aligned} &(p-\psi r_1)(p-\psi r_{1,0})(p-\psi r_{1,1})(p-\psi r_{1,2})\ldots(p-\psi r_{1,2n})\\ &\quad=q_0+q_1.p+q_2.p^2+\cdots+q_{2n+1}.p^{2n+1}+p^{2n+2}. \end{aligned}\right.\tag{100}\]
Je dis qu'on peut exprimer les coefficiens \(q_0\), \(q_1\) etc. rationnellement en \(e\) et \(c\). D'abord, en vertu des formules connues, on peut exprimer rationnellement ces coefficiens en \(t_1\), \(t_2\ldots t_{2n+2}\), si l'on fait, pour abréger,
\[t_k=(\psi r_1)^k+(\psi r_{1,0})^k+(\psi r_{1,1})^k+\cdots+(\psi r_{1,2n})^k.\tag{101}\]
Il s'agit donc de trouver les quantités \(t_1\), \(t_2\ldots\); or cela pourra aisément se faire au moyen des relations (99). En effet, en y faisant successivement \(\nu=1\), \(2\ldots n\), après avoir élevé les deux membres à la \(k\)\textsuperscript{ième} puissance, on en tirera sur le champ:
\[\left\{\begin{aligned} (\psi r_1)^k&=\frac{1}{n}[(\psi r_1)^k+(\psi r_2)^k+\cdots+(\psi r_n)^k],\\ (\psi r_{1,m})^k&=\frac{1}{n}[(\psi r_{1,m})^k+(\psi r_{2,m})^k+\cdots+(\psi r_{n,m})^k]. \end{aligned}\right.\tag{102}\]
Donc en mettant pour \(m\) tous les nombres entiers \(0\), \(1\ldots 2n\), et en substituant ensuite dans l'expression de \(t_k\), il viendra:
\[\left\{\begin{aligned} n.t_k=&(\psi r_1)^k+(\psi r_2)^k+\cdots+(\psi r_n)^k\\ &+(\psi r_{1,0})^k+(\psi r_{2,0})^k+\cdots+(\psi r_{n,0})^k\\ &+(\psi r_{1,1})^k+(\psi r_{2,1})^k+\cdots+(\psi r_{n,1})^k\\ &+\cdots\\ &+(\psi r_{1,2n})^k+(\psi r_{2,2n})^k+\cdots+(\psi r_{n,2n})^k. \end{aligned}\right.\tag{103}\]
Cette valeur de \(t_k\) est, comme on le voit, une fonction rationnelle et symétrique des \(n(2n+2)\) quantités \(r_1\), \(r_2\ldots r_n\), \(r_{1,0}\), \(r_{2,0}\ldots r_{n,0}\ldots r_{1,2n}\), \(r_{2,2n}\ldots r_{n,2n}\), qui sont les \(n(2n+2)\) racines de l'équation \(R=0\). Donc, comme on sait, \(t_k\) pourra s'exprimer rationnellement par les coefficiens de cette équation, et par suite en fonction rationnelle de \(e\) et \(c\). Ayant ainsi trouvé les quantités \(t_k\), on en tire les valeurs de \(q_0\), \(q_1\ldots q_{2n+1}\), qui seront également des fonctions rationnelles de \(e\) et \(c\).

\Head{20.}
Cela posé, en faisant
\[0=q_0+q_1p+q_2p^2+\cdots+q_{2n+1}p^{2n+1}+p^{2n+2},\tag{104}\] \NFolio{I}{309}on aura une équation du \((2n+2)\)\textsuperscript{ième} degré, dont les racines seront
\[\psi r_1,\quad \psi r_{1,0},\quad \psi r_{1,1},\quad \psi r_{1,2}\ldots\psi r_{1,2n}.\]
La fonction \(\psi r_1\), c'est-à-dire une fonction quelconque rationnelle et symétrique des racines \(r_1\), \(r_2\), \(r_3\ldots r_n\) pourra donc être trouvée au moyen d'une équation du degré \(2n+2\). Donc on aura de cette manière les coefficiens \(p_0\), \(p_1\ldots p_{n-1}\), en résolvant \(n\) équations, chacune du \((2n+2)\)\textsuperscript{ième} degré.

Ayant déterminé \(p_0\), \(p_1\ldots\), on aura, en résolvant l'équation
\[0=p_0+p_1r+\cdots+p_{n-1}r^{n-1}+r^n,\tag{105}\]
les valeurs des quantités
\[r_1,\quad r_2\ldots r_n;\quad r_{1,0},\quad r_{2,0}\ldots r_{n,0};\quad r_{1,1},\quad r_{2,1}\ldots r_{n,1}\quad\text{etc.}\]
dont la première est égale à \(\varphi^2\left(\frac{\omega}{2n+1}\right)\). Donc la détermination de cette quantité, ou bien la résolution de l'équation \(R=0\), qui est du degré \((2n+2)n\), est réduite à celle d'équations des degrés \((2n+2)\) et \(n\).

Mais on peut encore simplifier le procédé précédent. En effet, comme nous le verrons, pour avoir les quantités \(p_0\), \(p_1\ldots\), il suffit de connaître l'une quelconque d'entre elles, et alors on peut exprimer les autres rationnellement par celle-là. Soient généralement \(p\), \(q\) deux fonctions rationnelles et symétriques des quantités \(r_1\), \(r_2\ldots r_n\), on peut faire, comme nous l'avons vu,
\[p=\psi r_1,\quad q=\theta r_1,\]
\(\psi r_1\) et \(\theta r_1\) désignant deux fonctions rationnelles de \(r_1\), qui ont cette propriété de rester les mêmes, si l'on change \(r_1\) en une autre quelconque des quantités \(r_1\), \(r_2\ldots r_n\). Supposons maintenant
\[s_k=(\psi r_1)^k\theta r_1+(\psi r_{1,0})^k\theta r_{1,0}+(\psi r_{1,1})^k\theta r_{1,1}+\cdots+(\psi r_{1,2n})^k\theta r_{1,2n},\]
je dis que \(s_k\) pourra être exprimé rationnellement en \(e\) et \(c\). En effet, on a
\[\begin{aligned} (\psi r_1)^k\theta r_1&=(\psi r_\nu)^k\theta r_\nu=\frac{1}{n}[(\psi r_1)^k\theta r_1+(\psi r_2)^k\theta r_2+\cdots+(\psi r_n)^k\theta r_n],\\ (\psi r_{1,m})^k\theta r_{1,m}&=(\psi r_{\nu,m})^k\theta r_{\nu,m}=\frac{1}{n}[(\psi r_{1,m})^k\theta r_{1,m}+(\psi r_{2,m})^k\theta r_{2,m}+\cdots\\ &\quad+(\psi r_{n,m})^k\theta r_{n,m}]. \end{aligned}\]
En faisant \(m=0\), \(1\), \(2\ldots 2n\), et en substituant dans l'expression de \(s_k\), on verra que \(s_k\) est une fonction rationnelle et symétrique des racines \(r_1\), \(r_2\) \NFolio{I}{310}\(\ldots r_{1,0}\ldots\) de l'équation \(R=0\); donc \(s_k\) pourra s'exprimer rationnellement en \(e\) et \(c\).

Connaissant \(s_k\), on obtiendra, en faisant \(k=0\), \(1\), \(2\ldots 2n\), \(2n+1\) équations, desquelles on tirera aisément la valeur de \(\theta r_1\), en fonction rationnelle de \(\psi r_1\). Donc, une fonction de la forme \(p\) étant donnée, on peut exprimer une autre fonction quelconque de la même forme en fonction rationnelle de \(p\). Donc, comme nous l'avons dit, on peut exprimer les coefficiens \(p_0\), \(p_1,\ldots p_{n-1}\) rationnellement par l'un quelconque d'entre eux. Donc enfin, pour en avoir les valeurs, il suffit de résoudre une seule équation du degré \(2n+2\), et par conséquent, pour avoir les racines de l'équation \(R=0\), il suffit de résoudre une équation du degré \(2n+2\), et \(2n+2\) équations du degré \(n\).

\Head{21.}
Maintenant, parmi les équations dont dépend la détermination des quantités \(\varphi\left(\frac{\omega}{2n+1}\right)\), \(\varphi\left(\frac{\varpi i}{2n+1}\right)\), celles du degré \(n\) peuvent être résolues algébriquement. Le procédé par lequel nous allons effectuer cette résolution est entièrement semblable à celui qui est dû à M. \emph{Gauss} pour la résolution de l'équation
\[\theta^{2n+1}-1=0.\]

Soit proposée l'équation
\[0=p_0+p_1r+p_2r^2+\cdots+p_{n-1}r^{n-1}+r^n,\tag{106}\]
dont les racines sont:
\[\varphi^2\left(\frac{\omega'}{2n+1}\right),\quad \varphi^2\left(\frac{2\omega'}{2n+1}\right),\ldots\varphi^2\left(\frac{n\omega'}{2n+1}\right),\]
où \(\omega'\) a une des valeurs \(\omega\), \(m\omega+\varpi i\). Désignons par \(\alpha\) une des racines primitives du nombre \(2n+1\), c'est-à-dire un nombre entier tel que \(\mu=2n+1\) soit le nombre le plus petit qui rende \(\alpha^{\mu-1}-1\) divisible par \(2n+1\): je dis que les racines de l'équation (106) peuvent aussi être représentées par
\[\varphi^2(\varepsilon),\quad \varphi^2(\alpha\varepsilon),\quad \varphi^2(\alpha^2\varepsilon),\quad \varphi^2(\alpha^3\varepsilon)\ldots\varphi^2(\alpha^{n-1}\varepsilon),\tag{107}\]
où \(\varepsilon=\frac{\omega'}{2n+1}\).

Soit \NFolio{I}{311}\[\alpha^m=(2n+1)k_m\pm a_m,\]
où \(k\)\Sic{L08} est entier, et \(a_m\) entier, positif et moindre que \(n+1\), je dis que les termes de la série
\[1,\quad a_1,\quad a_2\ldots a_{n-1}\]
seront tous différens entre eux. En effet, si l'on a
\[a_m=a_\mu,\]
il en résulte, ou
\[\alpha^m-\alpha^\mu=(2n+1)(k_m-k_\mu),\]
ou
\[\alpha^m+\alpha^\mu=(2n+1)(k_m+k_\mu).\]
Il faut donc que l'une des quantités \(\alpha^m-\alpha^\mu\), \(\alpha^m+\alpha^\mu\) soit divisible par \(2n+1\); or supposons \(m>\mu\), ce qui est permis, il faut que \(\alpha^{m-\mu}-1\) ou \(\alpha^{m-\mu}+1\) soit divisible par \(2n+1\); or cela est impossible, car \(m-\mu\) est moindre que \(n\). Donc les quantités \(1\), \(a_1\), \(a_2\ldots a_{n-1}\) sont différentes entre elles, et par conséquent elles coïncident, mais dans un ordre différent, avec les nombres \(1\), \(2\), \(3\), \(4\ldots n\). Donc, en remarquant que
\[\varphi^2[((2n+1)k_m\pm a_m)\varepsilon]=\varphi^2(a_m\varepsilon),\]
on voit que les quantités (107) sont les mêmes que celles-ci:
\[\varphi^2(\varepsilon),\quad \varphi^2(2\varepsilon)\ldots\varphi^2(n\varepsilon),\]
c'est-à-dire les racines de l'équation (106) c. q. f. d.

Il y a encore à remarquer, qu'ayant
\[\alpha^n=(2n+1)k_n-1,\]
on aura
\[\alpha^{n+m}=(2n+1)k_n\alpha^m-\alpha^m,\]
donc
\[a_{n+m}=-a_m\]
et
\[\varphi^2(\alpha^{n+m}\varepsilon)=\varphi^2(\alpha^m\varepsilon).\]

Cela posé, soit \(\theta\) une racine imaginaire quelconque de l'équation
\[\theta^n-1=0\]
et
\[\psi(\varepsilon)=\varphi^2(\varepsilon)+\varphi^2(\alpha\varepsilon)\theta+\varphi^2(\alpha^2\varepsilon)\theta^2+\cdots+\varphi^2(\alpha^{n-1}\varepsilon)\theta^{n-1}.\tag{108}\]
En vertu de ce que nous avons vu précédemment, le second membre de \NFolio{I}{312}cette équation peut être transformé en une fonction \emph{rationnelle} de \(\varphi^2(\varepsilon)\). Faisons
\[\psi\varepsilon=\chi(\varphi^2\varepsilon).\tag{109}\]
En mettant dans la première expression de \(\psi(\varepsilon)\), \(\alpha^m\varepsilon\) au lieu de \(\varepsilon\), il viendra
\[\begin{aligned} \psi(\alpha^m\varepsilon)&=\varphi^2(\alpha^m\varepsilon)+\varphi^2(\alpha^{m+1}\varepsilon)\theta+\varphi^2(\alpha^{m+2}\varepsilon)\theta^2+\cdots\\ &\quad+\varphi^2(\alpha^{n-1}\varepsilon)\theta^{n-m-1}+\varphi^2(\alpha^n\varepsilon)\theta^{n-m}+\cdots+\varphi^2(\alpha^{n+m-1}\varepsilon)\theta^{n-1}; \end{aligned}\]
mais nous avons vu que \(\varphi^2(\alpha^{n+m}\varepsilon)=\varphi^2(\alpha^m\varepsilon)\), donc
\[\begin{aligned} \psi(\alpha^m\varepsilon)&=\theta^{n-m}\varphi^2(\varepsilon)+\theta^{n-m+1}\varphi^2(\alpha\varepsilon)+\theta^{n-m+2}\varphi^2(\alpha^2\varepsilon)+\cdots\\ &\quad+\theta^{n-1}\varphi^2(\alpha^{m-1}\varepsilon)+\varphi^2(\alpha^m\varepsilon)+\theta\varphi^2(\alpha^{m+1}\varepsilon)+\cdots+\theta^{n-m-1}\varphi^2(\alpha^{n-1}\varepsilon). \end{aligned}\]
En multipliant par \(\theta^m\), le second membre deviendra égal à \(\psi\varepsilon\), donc
\[\psi(\alpha^m\varepsilon)=\theta^{-m}\psi\varepsilon,\tag{110}\]
ou bien
\[\psi\varepsilon=\theta^m\chi[\varphi^2(\alpha^m\varepsilon)],\]
d'où l'on tire, en élevant les deux membres à la \(n\)\textsuperscript{ième} puissance, et en tenant compte de la relation \(\theta^{mn}=1\),
\[(\psi\varepsilon)^n=[\chi(\varphi^2(\alpha^m\varepsilon))]^n.\tag{111}\]

Cette formule donne, en faisant successivement \(m=0\), \(1\), \(2\), \(3\ldots n-1\), \(n\) équations qui, ajoutées membre à membre donneront la suivante:
\[\begin{aligned} n(\psi\varepsilon)^n&=[\chi(\varphi^2\varepsilon)]^n+[\chi(\varphi^2(\alpha\varepsilon))]^n+[\chi(\varphi^2(\alpha^2\varepsilon))]^n+\cdots\\ &\quad+[\chi(\varphi^2(\alpha^{n-1}\varepsilon))]^n; \end{aligned}\tag{112}\]
or le second membre de cette équation est une fonction rationnelle et symétrique des quantités \(\varphi^2\varepsilon\), \(\varphi^2(\alpha\varepsilon)\ldots\varphi^2(\alpha^{n-1}\varepsilon)\), c'est-à-dire des racines de l'équation (106); donc \((\psi\varepsilon)^n\) peut être exprimé en fonction rationnelle de \(p_0\), \(p_1\ldots p_{n-1}\), par conséquent en fonction rationnelle de l'une quelconque de ces quantités. Soit \(v\) la valeur de \((\psi\varepsilon)^n\), on aura
\[\sqrt[n]{v}=\varphi^2\varepsilon+\theta\varphi^2(\alpha\varepsilon)+\theta^2\varphi^2(\alpha^2\varepsilon)+\cdots+\theta^{n-1}\varphi^2(\alpha^{n-1}\varepsilon).\tag{113}\]
Cela posé, soit \(\theta=\cos\frac{2\pi}{n}+i\sin\frac{2\pi}{n}\). Les racines imaginaires de l'équation \(\theta^n-1\)\Sic{M0178} peuvent être représentées par
\[\theta,\quad \theta^2,\ldots\theta^{n-1}.\] \NFolio{I}{313}Donc en faisant successivement \(\theta\) égal à chacune de ces racines et en désignant les valeurs correspondantes de \(v\) par \(v_1\), \(v_2\ldots v_{n-1}\), il viendra
\[\begin{aligned} \sqrt[n]{v_1}&=\varphi^2(\varepsilon)+\theta\varphi^2(\alpha\varepsilon)+\cdots+\theta^{n-1}\varphi^2(\alpha^{n-1}\varepsilon),\\ \sqrt[n]{v_2}&=\varphi^2(\varepsilon)+\theta^2\varphi^2(\alpha\varepsilon)+\cdots+\theta^{2n-2}\varphi^2(\alpha^{n-1}\varepsilon),\\ \Dots\\ \sqrt[n]{v_{n-1}}&=\varphi^2(\varepsilon)+\theta^{n-1}\varphi^2(\alpha\varepsilon)+\cdots+\theta^{(n-1)^2}\varphi^2(\alpha^{n-1}\varepsilon). \end{aligned}\]
En combinant ces équations avec la suivante:
\[-p_{n-1}=\varphi^2(\varepsilon)+\varphi^2(\alpha\varepsilon)+\cdots+\varphi^2(\alpha^{n-1}\varepsilon),\]
on en tire aisément
\[\begin{aligned} \varphi^2(\alpha^m\varepsilon)&=\frac{1}{n}(-p_{n-1}+\theta^{-m}\sqrt[n]{v_1}+\theta^{-2m}\sqrt[n]{v_2}+\theta^{-3m}\sqrt[n]{v_3}+\cdots\\ &\quad+\theta^{-(n-1)m}\sqrt[n]{v_{n-1}}), \end{aligned}\tag{114}\]
et pour \(m=0\),
\[\varphi^2(\varepsilon)=\frac{1}{n}(-p_{n-1}+\sqrt[n]{v_1}+\sqrt[n]{v_2}+\cdots+\sqrt[n]{v_{n-1}}).\tag{115}\]

\Head{22.}
Toutes les racines de l'équation (106) sont contenues dans la formule (115), mais puisque leur nombre n'est que \(n\), il reste encore à donner à \(\varphi^2(\varepsilon)\) une forme qui ne contienne pas de racines étrangères à la question. Or cela se fait aisément comme il suit. Soit
\[s_k=\frac{\sqrt[n]{v_k}}{(\sqrt[n]{v_1})^k}.\]
En posant ici \(\alpha^m\varepsilon\) au lieu de \(\varepsilon\), \(\sqrt[n]{v_k}\) se changera en \(\theta^{-km}\sqrt[n]{v_k}\), et \(v_1\) en \(\theta^{-m}v_1\)\Sic{M0180}, donc \(s_k\) se changera en
\[\frac{\theta^{-km}\sqrt[n]{v_k}}{(\theta^{-m}\sqrt[n]{v_1})^k}=\frac{\sqrt[n]{v_k}}{(\sqrt[n]{v_1})^k}.\]
La fonction \(s_k\), comme on le voit, ne change pas de valeur, en mettant \(\alpha^m\varepsilon\) \NFolio{I}{314}au lieu de \(\varepsilon\). Or \(s_k\) est une fonction rationnelle de \(\varphi^2(\varepsilon)\). Donc, en désignant \(s_k\) par \(\lambda[\varphi^2(\varepsilon)]\), on aura
\[s_k=\lambda[\varphi^2(\alpha^m\varepsilon)],\]
quel que soit le nombre entier \(m\). De là on tirera, de la même manière que nous avons trouvé \((\psi\varepsilon)^n\), la valeur de \(s_k\) en fonction rationnelle de l'une des quantités \(p_0\), \(p_1\ldots p_{n-1}\). Connaissant \(s_k\), on a
\[\sqrt[n]{v_k}=s_k(\sqrt[n]{v_1})^k.\]
Donc en mettant \(v\) au lieu de \(v_1\), l'expression de \(\varphi^2(\alpha^m\varepsilon)\) deviendra
\[\varphi^2(\alpha^m\varepsilon)=\frac{1}{n}\left(-p_{n-1}+\theta^{-m}v^{\frac{1}{n}}+s_2\theta^{-2m}v^{\frac{2}{n}}+\cdots+s_{n-1}\theta^{-(n-1)m}v^{\frac{n-1}{n}}\right);\tag{116}\]
pour \(m=0\):
\[\varphi^2(\varepsilon)=\frac{1}{n}\left(-p_{n-1}+v^{\frac{1}{n}}+s_2v^{\frac{2}{n}}+s_3v^{\frac{3}{n}}+\cdots+s_{n-1}v^{\frac{n-1}{n}}\right).\tag{117}\]
Cette expression n'a que \(n\) valeurs différentes, qui répondent aux \(n\) valeurs de \(v^{\frac{1}{n}}\). Donc en dernier lieu la résolution de l'équation \(P_{2n+1}=0\) est réduite à celle d'une seule équation du degré \(2n+2\); mais \emph{en général} cette équation ne paraît pas être résoluble algébriquement. Néanmoins on peut la résoudre complètement dans plusieurs cas particuliers, par exemple, lorsque \(e=c\), \(e=c\sqrt{3}\), \(e=c(2\pm\sqrt{3})\) etc. Dans le cours de ce mémoire je m'occuperai de ces cas, dont le premier surtout est remarquable, tant par la simplicité de la solution, que par sa belle application dans la géométrie.

En effet entre autres théorèmes je suis parvenu à celui-ci:

”On peut diviser la circonférence entière de la lemniscate en \(m\) parties égales \emph{par la règle et le compas seuls}, si \(m\) est de la forme \(2^n\) ou \(2^n+1\), ce dernier nombre étant en même temps premier; ou bien si \(m\) est un produit de plusieurs nombres de ces deux formes.”

Ce théorème est, comme on le voit, précisément le même que celui de M. \emph{Gauss}, relativement au cercle.

\NFolio{I}{315}\Head{\SecMark{I-16-s156}{§ VI. Expressions diverses des fonctions φ(nβ), f(nβ), F(nβ).}§ VI.}
\Head{\emph{Expressions diverses des fonctions \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\).}}
\Head{23.}
En faisant usage des formules connues, qui donnent les valeurs des coefficiens d'une équation algébrique en fonction des racines, on peut tirer plusieurs expressions des fonctions \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\) des formules du paragraphe précédent. Je vais considérer les plus remarquables. Pour abréger les formules, je me servirai des notations suivantes. Je désignerai

1) Par \(\Sum{m}{k}{k'}\psi m\) la somme, et par \(\Prod{m}{k}{k'}\psi m\) le produit de toutes les quantités de la forme \(\psi m\), qu'on obtiendra en donnant à \(m\) toutes les valeurs entières, depuis \(k\) jusqu'à \(k'\), les limites \(k\) et \(k'\) y comprises.

2) Par \(\Sum{m}{k}{k'}\Sum{\mu}{\nu}{\nu'}\psi(m,\mu)\) la somme, et par \(\Prod{m}{k}{k'}\Prod{\mu}{\nu}{\nu'}\psi(m,\mu)\) le produit de toutes les quantités de la forme \(\psi(m,\mu)\) qu'on obtiendra en donnant à \(m\) toutes les valeurs entières de \(k\) à \(k'\), et à \(\mu\) les valeurs entières de \(\nu\) à \(\nu'\), en y comprenant toujours les limites.

D'après cela il est clair qu'on aura
\[\Sum{m}{k}{k'}\psi(m)=\psi(k)+\psi(k+1)+\cdots+\psi(k'),\tag{119}\]
\[\Prod{m}{k}{k'}\psi(m)=\psi(k).\psi(k+1)\ldots\psi(k'),\tag{120}\]
\[\Sum{m}{k}{k'}\Sum{\mu}{\nu}{\nu'}\psi(m,\mu)=\Sum{\mu}{\nu}{\nu'}\psi(k,\mu)+\Sum{\mu}{\nu}{\nu'}\psi(k+1,\mu)+\cdots+\Sum{\mu}{\nu}{\nu'}\psi(k',\mu),\tag{121}\]
\[\Prod{m}{k}{k'}\Prod{\mu}{\nu}{\nu'}\psi(m,\mu)=\Prod{\mu}{\nu}{\nu'}\psi(k,\mu).\Prod{\mu}{\nu}{\nu'}\psi(k+1,\mu)\ldots\Prod{\mu}{\nu}{\nu'}\psi(k',\mu).\tag{122}\]

Cela posé, considérons les équations
\[\left\{\begin{aligned} \varphi(2n+1)\beta&=\frac{P_{2n+1}}{Q_{2n+1}},\\ f(2n+1)\beta&=\frac{P'_{2n+1}}{Q_{2n+1}},\\ F(2n+1)\beta&=\frac{P''_{2n+1}}{Q_{2n+1}}. \end{aligned}\right.\tag{123}\]

Nous avons vu que \(P_{2n+1}\) est une fonction rationnelle de \(x\) du degré \NFolio{I}{316}\((2n+1)^2\) et de la forme \(x.\psi(x^2)\). De même \(P'_{2n+1}\) et \(P''_{2n+1}\) sont des fonctions de cette même forme, la première par rapport à \(y\) et la seconde par rapport à \(z\). Enfin \(Q_{2n+1}\) est une fonction qui, exprimée indifféremment en \(x\), \(y\) ou \(z\), sera du degré \((2n+1)^2-1\), et contiendra seulement des puissances paires. Donc on aura
\[\begin{aligned} P_{2n+1}&=Ax^{(2n+1)^2}+\cdots+Bx,\\ P'_{2n+1}&=A'y^{(2n+1)^2}+\cdots+B'y,\\ P''_{2n+1}&=A''z^{(2n+1)^2}+\cdots+B''z,\\ Q_{2n+1}&=Cx^{(2n+1)^2-1}+\cdots+D,\\ Q_{2n+1}&=C'y^{(2n+1)^2-1}+\cdots+D',\\ Q_{2n+1}&=C''z^{(2n+1)^2-1}+\cdots+D''. \end{aligned}\]
En substituant ces valeurs dans l'équation (123), il viendra
\[\begin{aligned} (Ax^{(2n+1)^2}+\cdots+Bx)&=\varphi(2n+1)\beta.(Cx^{(2n+1)^2-1}+\cdots+D),\\ (A'y^{(2n+1)^2}+\cdots+B'y)&=f(2n+1)\beta.(C'y^{(2n+1)^2-1}+\cdots+D'),\\ (A''z^{(2n+1)^2}+\cdots+B''z)&=F(2n+1)\beta.(C''z^{(2n+1)^2-1}+\cdots+D''). \end{aligned}\]
Dans la première de ces équations \(A\) est le coefficient du premier terme, \(-\varphi(2n+1)\beta.C\) celui du second, et \(-\varphi(2n+1)\beta.D\) le dernier terme. Donc \(\frac{C}{A}\varphi(2n+1)\beta\) est égal à la somme, et \(\frac{D}{A}\varphi(2n+1)\beta\) égal au produit des racines de l'équation dont il s'agit, équation qui est la même que celle-ci:
\[\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}.\tag{124}\]
Donc en remarquant que \(A\), \(C\) et \(D\) (et en général tous les coefficiens) sont indépendants de \(\beta\), on voit que \(\varphi(2n+1)\beta\) est (à un coefficient constant près) égal à la somme et au produit de toutes les racines de l'équation (124).

De la même manière on voit que \(f(2n+1)\beta\) et \(F(2n+1)\beta\) sont respectivement égaux au produit ou à la somme des racines des équations
\[f(2n+1)\beta=\frac{P'_{2n+1}}{Q_{2n+1}},\quad F(2n+1)\beta=\frac{P''_{2n+1}}{Q_{2n+1}},\]
en ayant soin de multiplier le résultat par un coefficient constant, choisi convenablement.

Maintenant d'après le n\textsuperscript{o} 11 les racines des équations (123) sont respectivement: \NFolio{I}{317}\[\begin{aligned} x&=(-1)^{m+\mu}\varphi\left(\beta+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right),\\ y&=(-1)^mf\left(\beta+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right),\\ z&=(-1)^\mu F\left(\beta+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right), \end{aligned}\]
où les limites de \(m\) et \(\mu\) sont \(-n\) et \(+n\). Donc en vertu de ce qu'on vient de voir, et en faisant usage des notations adoptées, on aura les formules suivantes:
\[\left\{\begin{aligned} \varphi(2n+1)\beta&=A\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^{m+\mu}\varphi\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ f(2n+1)\beta&=A'\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^mf\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ F(2n+1)\beta&=A''\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^\mu F\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right);\\ \varphi(2n+1)\beta&=B\Prod{m}{-n}{+n}\Prod{\mu}{-n}{+n}\varphi\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ f(2n+1)\beta&=B'\Prod{m}{-n}{+n}\Prod{\mu}{-n}{+n}f\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ F(2n+1)\beta&=B''\Prod{m}{-n}{+n}\Prod{\mu}{-n}{+n}F\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right). \end{aligned}\right.\tag{125}\]

Pour déterminer les quantités constantes \(A\), \(A'\), \(A''\), \(B\), \(B'\), \(B''\), il faudra donner à \(\beta\) une valeur particulière. Ainsi en faisant dans les trois premières formules \(\beta=\frac{\omega}{2}+\frac{\varpi}{2}i\), après avoir divisé les deux membres par \(\varphi\beta\), il viendra, en remarquant que \(\varphi\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}\),
\[\left.\begin{aligned} A&=\frac{\varphi(2n+1)\beta}{\varphi\beta}\\ A'&=\frac{f(2n+1)\beta}{f\beta}\\ A''&=\frac{F(2n+1)\beta}{F\beta} \end{aligned}\right\}\quad\text{pour}\quad \beta=\frac{\omega}{2}+\frac{\varpi}{2}i.\]
Soit \(\beta=\frac{\omega}{2}+\frac{\varpi}{2}i+\alpha\), on a \NFolio{I}{318}\[\left.\begin{aligned} A&=\frac{\varphi\left((2n+1)\alpha+n\omega+n\varpi i+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{\varphi\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}\\ &=\frac{\varphi\left((2n+1)\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{\varphi\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}=\frac{\varphi\alpha}{\varphi(2n+1)\alpha},\\ A'&=\frac{f\left((2n+1)\alpha+n\omega+n\varpi i+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{f\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}\\ &=(-1)^n\frac{f\left((2n+1)\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{f\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}=(-1)^n\frac{f\left(\alpha+\frac{\omega}{2}\right)}{f\left((2n+1)\alpha+\frac{\omega}{2}\right)},\\ A''&=\frac{F\left((2n+1)\alpha+n\omega+n\varpi i+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{F\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}\\ &=(-1)^n\frac{F\left((2n+1)\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{F\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}=(-1)^n\frac{F\left(\alpha+\frac{\varpi}{2}i\right)}{F\left((2n+1)\alpha+\frac{\varpi}{2}i\right)}. \end{aligned}\right\}\quad\text{pour}\quad \alpha=0.\]

Ces expressions de \(A\), \(A'\), \(A''\) deviendront de la forme \(\frac{0}{0}\) en faisant \(\alpha=0\), donc on trouvera d'après les règles connues
\[A=\frac{1}{2n+1},\quad A'=A''=\frac{(-1)^n}{2n+1}.\]
D'après cela les trois premières formules deviendront
\[\left\{\begin{aligned} \varphi(2n+1)\beta&=\frac{1}{2n+1}\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^{m+\mu}\varphi\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ f(2n+1)\beta&=\frac{(-1)^n}{2n+1}\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^mf\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ F(2n+1)\beta&=\frac{(-1)^n}{2n+1}\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^\mu F\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right). \end{aligned}\right.\tag{126}\]

Pour avoir la valeur des constantes \(B\), \(B'\), \(B''\), je remarque qu'on aura
\[\begin{aligned} \Prod{m}{-n}{+n}\Prod{\mu}{-n}{+n}\psi(m,\mu)&=\psi(0,0)\Prod{m}{1}{n}\psi(m,0)\psi(-m,0)\Prod{\mu}{1}{n}\psi(0,\mu)\psi(0,-\mu)\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\psi(m,\mu)\psi(-m,-\mu)\Prod{m}{1}{n}\Prod{\mu}{1}{n}\psi(m,-\mu)\psi(-m,\mu). \end{aligned}\tag{127}\] \NFolio{I}{319}En appliquant cette transformation aux formules (125), en divisant la première par \(\varphi\beta\), la seconde par \(f\beta\) et la troisième par \(F\beta\), en faisant ensuite dans la première \(\beta=0\), dans la seconde \(\beta=\frac{\omega}{2}\) et dans la troisième \(\beta=\frac{\varpi}{2}i\), et en remarquant que \(\frac{\varphi(2n+1)\beta}{\varphi\beta}=2n+1\), pour \(\beta=0\), que \(\frac{f(2n+1)\beta}{f\beta}=(-1)^n(2n+1)\), pour \(\beta=\frac{\omega}{2}\), et que \(\frac{F(2n+1)\beta}{F\beta}=(-1)^n(2n+1)\), pour \(\beta=\frac{\varpi}{2}i\), on trouvera
\[\left\{\begin{aligned} (2n+1)&=B\Prod{m}{1}{n}\varphi^2\left(\frac{m\omega}{2n+1}\right)\Prod{\mu}{1}{n}\varphi^2\left(\frac{\mu\varpi i}{2n+1}\right)\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\varphi^2\left(\frac{m\omega+\mu\varpi i}{2n+1}\right)\varphi^2\left(\frac{m\omega-\mu\varpi i}{2n+1}\right),\\ (-1)^n(2n+1)&=B'\Prod{m}{1}{n}f^2\left(\frac{\omega}{2}+\frac{m\omega}{2n+1}\right)\Prod{\mu}{1}{n}f^2\left(\frac{\omega}{2}+\frac{\mu\varpi i}{2n+1}\right)\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}f^2\left(\frac{\omega}{2}+\frac{m\omega+\mu\varpi i}{2n+1}\right)f^2\left(\frac{\omega}{2}+\frac{m\omega-\mu\varpi i}{2n+1}\right),\\ (-1)^n(2n+1)&=B''\Prod{m}{1}{n}F^2\left(\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)\Prod{\mu}{1}{n}F^2\left(\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}F^2\left(\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)F^2\left(\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right). \end{aligned}\right.\tag{128}\]
En tirant de ces équations les valeurs de \(B\), \(B'\), \(B''\), et les substituant ensuite dans les formules transformées, il viendra \NFolio{I}{320}\[\left\{\begin{aligned} &\varphi(2n+1)\beta=\\ &\quad(2n+1)\varphi\beta\Prod{m}{1}{n}\frac{\varphi\left(\beta+\frac{m\omega}{2n+1}\right)\varphi\left(\beta-\frac{m\omega}{2n+1}\right)}{\varphi^2\left(\frac{m\omega}{2n+1}\right)}\Prod{\mu}{1}{n}\frac{\varphi\left(\beta+\frac{\mu\varpi i}{2n+1}\right)\varphi\left(\beta-\frac{\mu\varpi i}{2n+1}\right)}{\varphi^2\left(\frac{\mu\varpi i}{2n+1}\right)}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{\varphi\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right)\varphi\left(\beta-\frac{m\omega+\mu\varpi i}{2n+1}\right)}{\varphi^2\left(\frac{m\omega+\mu\varpi i}{2n+1}\right)}\frac{\varphi\left(\beta+\frac{m\omega-\mu\varpi i}{2n+1}\right)\varphi\left(\beta-\frac{m\omega-\mu\varpi i}{2n+1}\right)}{\varphi^2\left(\frac{m\omega-\mu\varpi i}{2n+1}\right)},\\ &f(2n+1)\beta=\\ &\quad(-1)^n(2n+1)f\beta\Prod{m}{1}{n}\frac{f\left(\beta+\frac{m\omega}{2n+1}\right)f\left(\beta-\frac{m\omega}{2n+1}\right)}{f^2\left(\frac{\omega}{2}+\frac{m\omega}{2n+1}\right)}\Prod{\mu}{1}{n}\frac{f\left(\beta+\frac{\mu\varpi i}{2n+1}\right)f\left(\beta-\frac{\mu\varpi i}{2n+1}\right)}{f^2\left(\frac{\omega}{2}+\frac{\mu\varpi i}{2n+1}\right)}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{f\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right)f\left(\beta-\frac{m\omega+\mu\varpi i}{2n+1}\right)}{f^2\left(\frac{\omega}{2}+\frac{m\omega+\mu\varpi i}{2n+1}\right)}\frac{f\left(\beta+\frac{m\omega-\mu\varpi i}{2n+1}\right)f\left(\beta-\frac{m\omega-\mu\varpi i}{2n+1}\right)}{f^2\left(\frac{\omega}{2}+\frac{m\omega-\mu\varpi i}{2n+1}\right)},\\ &F(2n+1)\beta=\\ &\quad(-1)^n(2n+1)F\beta\Prod{m}{1}{n}\frac{F\left(\beta+\frac{m\omega}{2n+1}\right)F\left(\beta-\frac{m\omega}{2n+1}\right)}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}\Prod{\mu}{1}{n}\frac{F\left(\beta+\frac{\mu\varpi i}{2n+1}\right)F\left(\beta-\frac{\mu\varpi i}{2n+1}\right)}{F^2\left(\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{F\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right)F\left(\beta-\frac{m\omega+\mu\varpi i}{2n+1}\right)}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}\frac{F\left(\beta+\frac{m\omega-\mu\varpi i}{2n+1}\right)F\left(\beta-\frac{m\omega-\mu\varpi i}{2n+1}\right)}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}. \end{aligned}\right.\tag{129}\]

On peut donner à ces expressions des formes plus simples, en faisant usage des formules suivantes:
\[\begin{gathered} \frac{\varphi(\beta+\alpha)\varphi(\beta-\alpha)}{\varphi^2\alpha}=-\frac{1-\frac{\varphi^2\beta}{\varphi^2\alpha}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}},\\ \frac{f(\beta+\alpha)f(\beta-\alpha)}{f^2\left(\frac{\omega}{2}+\alpha\right)}=-\frac{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\alpha\right)}}{1-\frac{f^2\beta}{f^2\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}},\\ \frac{F(\beta+\alpha)F(\beta-\alpha)}{F^2\left(\frac{\varpi}{2}i+\alpha\right)}=-\frac{1-\frac{F^2\beta}{F^2\left(\frac{\varpi}{2}i+\alpha\right)}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\alpha\right)}}, \end{gathered}\] \NFolio{I}{321}qu'on vérifiera aisément au moyen des formules (13), (16), (18).

En vertu de ces formules il est clair qu'on peut mettre les équations (129) sous la forme:
\[\left\{\begin{aligned} &\varphi(2n+1)\beta=\\ &\quad(2n+1)\varphi\beta\Prod{m}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{m\omega}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{m\omega+\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{m\omega-\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}},\\ &f(2n+1)\beta=\\ &\quad(-1)^n(2n+1)f\beta\Prod{m}{1}{n}\frac{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{m\omega}{2n+1}\right)}}{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}\Prod{\mu}{1}{n}\frac{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{\mu\varpi i}{2n+1}\right)}}{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}\frac{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}},\\ &F(2n+1)\beta=\\ &\quad(-1)^n(2n+1)F\beta\Prod{m}{1}{n}\frac{1-\frac{F^2\beta}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}\Prod{\mu}{1}{n}\frac{1-\frac{F^2\beta}{F^2\left(\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{F^2\beta}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}\frac{1-\frac{F^2\beta}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}. \end{aligned}\right.\tag{130}\]

\NFolio{I}{322}Ces formules donnent, comme on le voit, les valeurs de \(\varphi(2n+1)\beta\), \(f(2n+1)\beta\) et \(F(2n+1)\beta\), exprimées respectivement en fonction rationnelle de \(\varphi\beta\), \(f\beta\) et \(F\beta\) sous forme de produits.

Nous donnerons encore les valeurs de \(f(2n+1)\beta\), \(F(2n+1)\beta\) sous une autre forme, qui sera utile dans la suite.

On a \(f^2\beta=1-c^2\varphi^2\beta\), donc
\[1-\frac{f^2\beta}{f^2\alpha}=\frac{c^2(\varphi^2\beta-\varphi^2\alpha)}{f^2\alpha}\]
et
\[1-\frac{f^2\beta}{f^2\left(\frac{\varpi}{2}i+\alpha\right)}=\frac{c^2\left[\varphi^2\beta-\varphi^2\left(\frac{\varpi}{2}i+\alpha\right)\right]}{f^2\left(\frac{\varpi}{2}i+\alpha\right)};\]
or en vertu de l'équation (18) on a
\[f^2\left(\frac{\varpi}{2}i+\alpha\right)=\frac{e^2+c^2}{e^2}\cdot\frac{1}{f^2\alpha},\]
donc
\[\frac{1-\frac{f^2\beta}{f^2\alpha}}{1-\frac{f^2\beta}{f^2\left(\frac{\varpi}{2}i+\alpha\right)}}=\frac{1}{f^4\alpha}\frac{e^2+c^2}{e^2}\cdot\frac{\varphi^2\alpha}{\varphi^2\left(\frac{\varpi}{2}i+\alpha\right)}\frac{1-\frac{\varphi^2\beta}{\varphi^2\alpha}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\varpi}{2}i+\alpha\right)}}.\]
On trouvera de même
\[\frac{1-\frac{F^2\beta}{F^2\alpha}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\alpha\right)}}=\frac{1}{F^4\alpha}\frac{e^2+c^2}{c^2}\cdot\frac{\varphi^2\alpha}{\varphi^2\left(\frac{\omega}{2}+\alpha\right)}\frac{1-\frac{\varphi^2\beta}{\varphi^2\alpha}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\alpha\right)}}.\]

En vertu de ces formules, et en faisant \(\beta=0\) pour déterminer le facteur constant, il est clair qu'on peut écrire les expressions de \(f(2n+1)\beta\), \(F(2n+1)\beta\), comme il suit: \NFolio{I}{323}\[\left\{\begin{aligned} &f(2n+1)\beta=f\beta\Prod{m}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{m\omega}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}},\\ &F(2n+1)\beta=F\beta\Prod{m}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}. \end{aligned}\right.\tag{130'}\]

Dans ce paragraphe nous n'avons considéré les fonctions \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\) que dans le cas des valeurs impaires de \(n\). On pourrait trouver des expressions analogues de ces fonctions pour des valeurs paires de \(n\); mais comme il n'y a à cela aucune difficulté, et que d'ailleurs les formules auxquelles nous sommes parvenus sont celles qui nous seront les plus utiles dans la suite, je ne m'en occuperai pas.

\Head{\SecMark{I-16-s177}{§ VII. Développement des fonctions φα, fα, Fα en séries et en produits infinis.}§ VII.}
\Head{\emph{Développement des fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) en séries et en produits infinis.}}
\Head{24.}
En faisant dans les formules du paragraphe précédent \(\beta=\frac{\alpha}{2n+1}\), on obtiendra des expressions des fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), qui, à cause du nombre indéterminé \(n\), peuvent être variées d'une infinité de manières.

\NFolio{I}{324}Parmi toutes les formules qu'on obtiendra ainsi, celles qui résultent de la supposition de \(n\) infini sont les plus remarquables. Alors les fonctions \(\varphi\), \(f\), \(F\) disparaîtront des valeurs de \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), et on obtiendra pour ces fonctions des expressions algébriques, mais composées d'une infinité de termes. Pour avoir ces expressions, il faut faire, dans les formules (126), (130), \(\beta=\frac{\alpha}{2n+1}\), et ensuite chercher la limite du second membre de ces équations pour des valeurs toujours croissantes de \(n\). Pour abréger, soit \(v\) une quantité dont la limite est zéro pour des valeurs toujours croissantes de \(n\). Cela posé, considérons successivement les trois formules (126).

En faisant dans la première des formules (126) \(\beta=\frac{\alpha}{2n+1}\), et remarquant que
\[\begin{aligned} \Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}\theta(m,\mu)=\theta(0,0)&+\Sum{m}{1}{n}[\theta(m,0)+\theta(-m,0)]+\Sum{\mu}{1}{n}[\theta(0,\mu)+\theta(0,-\mu)]\\ &+\Sum{m}{1}{n}\Sum{\mu}{1}{n}[\theta(m,\mu)+\theta(-m,-\mu)+\theta(m,-\mu)+\theta(-m,\mu)], \end{aligned}\tag{131}\]
il est clair qu'on peut mettre la formule dont il s'agit sous la forme:
\[\begin{aligned} \varphi\alpha={}&\frac{1}{2n+1}\cdot\varphi\left(\frac{\alpha}{2n+1}\right)+\frac{1}{2n+1}\Sum{m}{1}{n}(-1)^m\left[\varphi\left(\frac{\alpha+m\omega}{2n+1}\right)+\varphi\left(\frac{\alpha-m\omega}{2n+1}\right)\right]\\ &+\frac{1}{2n+1}\Sum{\mu}{1}{n}(-1)^\mu\left[\varphi\left(\frac{\alpha+\mu\varpi i}{2n+1}\right)+\varphi\left(\frac{\alpha-\mu\varpi i}{2n+1}\right)\right]\\ &-\frac{i}{ec}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^{m+\mu}\psi(n-m,n-\mu)\\ &+\frac{i}{ec}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^{m+\mu}\psi_1(n-m,n-\mu), \end{aligned}\tag{132}\]
où l'on a fait pour abréger,
\[\left\{\begin{aligned} \psi(m,\mu)&=\frac{1}{2n+1}\cdot\left\{\frac{1}{\varphi\left(\frac{\alpha+(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\right)}+\frac{1}{\varphi\left(\frac{\alpha-(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i}{2n+1}\right)}\right\},\\ \psi_1(m,\mu)&=\frac{1}{2n+1}\cdot\left\{\frac{1}{\varphi\left(\frac{\alpha+(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i}{2n+1}\right)}+\frac{1}{\varphi\left(\frac{\alpha-(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\right)}\right\}. \end{aligned}\right.\tag{133}\]

Maintenant, en remarquant que
\[\varphi\left(\frac{\alpha+m\omega}{2n+1}\right)+\varphi\left(\frac{\alpha-m\omega}{2n+1}\right)=\frac{2\varphi\left(\frac{\alpha}{2n+1}\right).f\left(\frac{m\omega}{2n+1}\right).F\left(\frac{m\omega}{2n+1}\right)}{1+e^2c^2.\varphi^2\left(\frac{m\omega}{2n+1}\right).\varphi^2\left(\frac{\alpha}{2n+1}\right)}=\frac{A_m}{2n+1},\] \NFolio{I}{325}\[\varphi\left(\frac{\alpha+\mu\varpi i}{2n+1}\right)+\varphi\left(\frac{\alpha-\mu\varpi i}{2n+1}\right)=\frac{2\varphi\left(\frac{\alpha}{2n+1}\right).f\left(\frac{\mu\varpi i}{2n+1}\right).F\left(\frac{\mu\varpi i}{2n+1}\right)}{1+e^2c^2.\varphi^2\left(\frac{\mu\varpi i}{2n+1}\right).\varphi^2\left(\frac{\alpha}{2n+1}\right)}=\frac{B_\mu}{2n+1},\]
où \(A_m\) et \(B_\mu\) sont des quantités finies, le second membre de l'équation (132) jusqu'au terme qui a le signe \(-\), prendra la forme
\[\frac{1}{2n+1}\varphi\frac{\alpha}{2n+1}+\frac{1}{(2n+1)^2}\Sum{m}{1}{n}(-1)^m(A_m+B_m);\]
or la limite de cette quantité est évidemment zéro; donc, en prenant la limite de la formule (132), on aura
\[\begin{aligned} \varphi\alpha=&-\frac{i}{ec}\operatorname{lim.}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^{m+\mu}\psi(n-m,n-\mu)\\ &+\frac{i}{ec}\operatorname{lim.}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^{m+\mu}\psi_1(n-m,n-\mu), \end{aligned}\]
ou bien:
\[\begin{aligned} \varphi\alpha=&-\frac{i}{ec}\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi(m,\mu)\\ &+\frac{i}{ec}\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi_1(m,\mu). \end{aligned}\tag{134}\]

Il suffit de connaître l'une de ces limites, car on aura l'autre en changeant seulement le signe de \(i\). Cherchons la limite de
\[\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi(m,\mu).\]
Pour cela, il faut essayer de mettre la quantité précédente sous la forme
\[P+v,\]
où \(P\) est indépendant de \(n\), et \(v\) une quantité qui a zéro pour limite; car alors la quantité \(P\) sera précisément la limite dont il s'agit.

\Head{25.}
Considérons d'abord l'expression
\[\Sum{\mu}{0}{n-1}(-1)^\mu\psi(m,\mu).\]

Soit
\[\theta(m,\mu)=\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i]^2},\tag{135}\] \NFolio{I}{326}et faisons
\[\psi(m,\mu)-\theta(m,\mu)=\frac{2\alpha}{(2n+1)^2}R_\mu,\tag{136}\]
on aura
\[\Sum{\mu}{0}{n-1}(-1)^\mu\psi(m,\mu)-\Sum{\mu}{0}{n-1}(-1)^\mu\theta(m,\mu)=2\alpha\Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}.\tag{137}\]

Cela posé, je dis que le second membre de cette équation est une quantité de la forme \(\frac{v}{2n+1}\).

D'après les formules (12), (13) on aura
\[\frac{1}{\varphi(\beta+\varepsilon)}+\frac{1}{\varphi(\beta-\varepsilon)}=\frac{\varphi(\beta+\varepsilon)+\varphi(\beta-\varepsilon)}{\varphi(\beta+\varepsilon).\varphi(\beta-\varepsilon)}=\frac{2\varphi\beta.f\varepsilon.F\varepsilon}{\varphi^2\beta-\varphi^2\varepsilon},\]
donc, en faisant \(\beta=\frac{\alpha}{2n+1}\) et \(\varepsilon=\frac{(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}=\frac{\varepsilon_\mu}{2n+1}\) et \(f\varepsilon.F\varepsilon=\theta\varepsilon\), on a
\[\psi(m,\mu)=\frac{1}{2n+1}\cdot\frac{2\varphi\left(\frac{\alpha}{2n+1}\right).\theta\left(\frac{\varepsilon_\mu}{2n+1}\right)}{\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}.\]
Or on a
\[\varphi\left(\frac{\alpha}{2n+1}\right)=\frac{\alpha}{2n+1}+\frac{A\alpha^3}{(2n+1)^3},\]
donc
\[\psi(m,\mu)=\frac{\theta\left(\frac{\varepsilon_\mu}{2n+1}\right)}{\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}\left(\frac{2\alpha}{(2n+1)^2}+\frac{2A\alpha^3}{(2n+1)^4}\right),\]
et par conséquent
\[\begin{aligned} \psi(m,\mu)-\theta(m,\mu)=\frac{2\alpha}{(2n+1)^2}&\left\{\frac{\theta\left(\frac{\varepsilon_\mu}{2n+1}\right)}{\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}-\frac{1}{\left(\frac{\alpha}{2n+1}\right)^2-\left(\frac{\varepsilon_\mu}{2n+1}\right)^2}\right\}\\ &+\frac{2A\alpha^3}{(2n+1)^4}\cdot\frac{\theta\left(\frac{\varepsilon_\mu}{2n+1}\right)}{\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}. \end{aligned}\]
Donc la valeur de \(R_\mu\) deviendra
\[R_\mu=\frac{\theta\left(\frac{\varepsilon_\mu}{2n+1}\right)}{\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}\left(1+\frac{A\alpha^2}{(2n+1)^2}\right)-\frac{1}{\left(\frac{\alpha}{2n+1}\right)^2-\left(\frac{\varepsilon_\mu}{2n+1}\right)^2}.\tag{138}\]

\NFolio{I}{327}Cela posé, il y a deux cas à considérer, suivant que \(\frac{\varepsilon_\mu}{2n+1}\) a zéro pour limite ou non.

\emph{a}) Si \(\frac{\varepsilon_\mu}{2n+1}\) a zéro pour limite, on aura
\[\begin{gathered} \varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)=\frac{\varepsilon_\mu^2}{(2n+1)^2}+\frac{B_\mu\varepsilon_\mu^4}{(2n+1)^4},\\ \theta\left(\frac{\varepsilon_\mu}{2n+1}\right)=\sqrt{1-c^2\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}\sqrt{1+e^2\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}=1+\frac{C_\mu\varepsilon_\mu^2}{(2n+1)^2},\\ \varphi^2\left(\frac{\alpha}{2n+1}\right)=\frac{\alpha^2}{(2n+1)^2}+\frac{D\alpha^4}{(2n+1)^4}, \end{gathered}\]
où \(B_\mu\), \(C_\mu\), \(D\) ont des limites finies; donc, en substituant,
\[\begin{aligned} R_\mu=A\alpha^2.&\frac{\frac{1}{\varepsilon_\mu^2}+\frac{C_\mu}{(2n+1)^2}}{\frac{\alpha^2}{\varepsilon_\mu^2}-1+\frac{D\alpha^4}{(2n+1)^2.\varepsilon_\mu^2}-B_\mu\frac{\varepsilon_\mu^2}{(2n+1)^2}}\\ &+\frac{C_\mu\frac{\alpha^2}{\varepsilon_\mu^2}-\frac{D\alpha^4}{\varepsilon_\mu^4}-C_\mu+B_\mu}{\left(1-\frac{\alpha^2}{\varepsilon_\mu^2}\right)^2-\left(1-\frac{\alpha^2}{\varepsilon_\mu^2}\right)\left(\frac{D\alpha^4}{(2n+1)^2\varepsilon_\mu^2}-B_\mu\frac{\varepsilon_\mu^2}{(2n+1)^2}\right)}; \end{aligned}\tag{139}\]
or que \(\varepsilon_\mu\) soit fini ou infini, il est clair que cette quantité convergera toujours vers une quantité finie pour des valeurs toujours croissantes de \(n\). Donc on aura
\[R_\mu=r_\mu+v_\mu,\tag{140}\]
où \(r_\mu\) est une quantité finie indépendante de \(n\).

\emph{b}) Si \(\frac{\varepsilon_\mu}{2n+1}\) a pour limite une quantité finie, il est clair qu'en nommant cette limite \(\delta_\mu\), on aura
\[R_\mu=-\frac{\theta(\delta_\mu)}{\varphi^2(\delta_\mu)}+\frac{1}{\delta_\mu^2}+v_\mu'.\tag{141}\]
Cela posé, considérons l'expression \(\Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}\). On a
\[\begin{aligned} &\Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{1}{(2n+1)^2}\cdot[R_0-R_1+R_2-R_3+\cdots\\ &+(-1)^{\nu-1}R_{\nu-1}+(-1)^\nu(R_\nu-R_{\nu+1}+R_{\nu+2}-R_{\nu+3}+\cdots+(-1)^{n-\nu-1}R_{n-1})]. \end{aligned}\tag{142}\] \NFolio{I}{328}Supposons d'abord que \(\frac{\varepsilon_\mu}{2n+1}\) ait pour limite une quantité finie, quelle que soit la valeur de \(\mu\). Alors, en remarquant que
\[\delta_{\mu+1}=\delta_\mu,\]
on aura
\[R_\mu-R_{\mu+1}=v_\mu'-v'_{\mu+1},\]
donc
\[\begin{aligned} \Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{1}{(2n+1)^2}(&v_0'-v_1'+v_2'-v_3'+\cdots\\ &+v'_{k-2}-v'_{k-1})+\frac{B}{(2n+1)^2}, \end{aligned}\]
où \(k=n\) ou \(n-1\), selon que \(n\) est pair ou impair. La quantité \(B\) a toujours pour limite une quantité finie, savoir \(B=0\) si \(n\) est pair, et \(B=R_{n-1}\) si \(n\) est impair.

Maintenant on sait qu'une somme telle que
\[v_0'-v_1'+v_2'-\cdots+v'_{k-2}-v'_{k-1},\]
peut être mise sous la forme \(kv\), \(v\) ayant zéro pour limite. Donc en substituant
\[\sum\limits_0^{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{kv+B}{(2n+1)^2};\]
or, \(k\) étant égal à \(n\) ou à \(n-1\), et \(B\) fini, la limite de \(\frac{kv+B}{2n+1}\) sera zéro, donc
\[\sum\limits_0^{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{v}{2n+1}.\tag{143}\]

Supposons maintenant que \(\frac{m}{2n+1}\) ait zéro pour limite. Alors \(\frac{\varepsilon_\mu}{2n+1}\) a également zéro pour limite, à moins qu'en même temps \(\frac{\mu}{2n+1}\) n'ait pour limite une quantité finie. Soit dans ce cas \(\nu\) le nombre entier immédiatement inférieur à \(\sqrt{n}\), et considérons la somme
\[R_0-R_1+R_2-R_3+\cdots+(-1)^{\nu-1}R_{\nu-1}.\]
En supposant que \(\mu\) soit un des nombres \(0\), \(1\), \(\ldots\nu\), il est clair que \(\frac{\varepsilon_\mu}{(2n+1)}=\frac{(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\) a zéro pour limite; donc, selon ce qu'on a vu, \(R_\mu\) sera une quantité finie, et par conséquent
\[R_0-R_1+R_2-\cdots+(-1)^{\nu-1}R_{\nu-1}=\nu.R,\] \NFolio{I}{329}où \(R\) est également une quantité finie.

Considérons maintenant la somme
\[(-1)^\nu(R_\nu-R_{\nu+1}+R_{\nu+2}-\cdots+(-1)^{n-\nu-1}.R_{n-1}).\]
Si \(\frac{\varepsilon_\mu}{2n+1}\) a pour limite une quantité différente de zéro, on a, comme on l'a vu,
\[R_\mu-R_{\mu+1}=v_\mu'-v'_{\mu+1};\]
si au contraire \(\frac{\varepsilon_\mu}{2n+1}\) a pour limite zéro, on a
\[R_\mu=r_\mu+v_\mu';\]
or, si en même temps \(\mu>\sqrt{n}\), il est clair qu'en vertu de la valeur de \(R_\mu\),
\[r_\mu=B_\mu-C_\mu;\]
or il est clair que \(B_\mu\) et \(C_\mu\), tous deux, ont pour limites des quantités indépendantes de \(\mu\), donc en nommant ces limites \(B\) et \(C\), on aura
\[R_\mu=B-C+v_\mu,\]
et par suite, aussi dans ce cas,
\[R_\mu-R_{\mu+1}=v_\mu-v_{\mu+1}.\]
Donc, comme dans le cas où \(\frac{\varepsilon_\mu}{2n+1}\) aurait une limite différente de zéro pour toutes les valeurs de \(\mu\), on démontrera que
\[\frac{(-1)^\nu}{(2n+1)^2}(R_\nu-R_{\nu+1}+\cdots+(-1)^{n-\nu-1}R_{n-1})=\frac{v}{(2n+1)}.\]
Maintenant en combinant les équations ci-dessus, on en tirera
\[\Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{1}{(2n+1)^2}\cdot\nu R+\frac{v}{2n+1};\]
or \(\frac{\nu}{2n+1}\) a zéro pour limite, donc
\[\Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{v}{2n+1}.\]
Donc cette formule a toujours lieu, et par conséquent la formule (137) deviendra
\[\Sum{\mu}{0}{n-1}(-1)^\mu\psi(m,\mu)-\Sum{\mu}{0}{n-1}(-1)^\mu\theta(m,\mu)=\frac{v}{2n+1}.\tag{144}\]

\NFolio{I}{330}Cela posé, il s'agit de mettre \(\Sum{\mu}{0}{n-1}(-1)^\mu\theta(m,\mu)\) sous la forme \(P+\frac{v}{2n+1}\). Or c'est ce qu'on peut faire comme il suit. On a
\[\left\{\begin{aligned} &\Sum{\mu}{0}{n-1}(-1)^\mu\theta(m,\mu)=\Sum{\mu}{0}{\infty}(-1)^\mu\theta(m,\mu)-\Sum{\mu}{n}{\infty}(-1)^\mu\theta(m,\mu),\\ &\Sum{\mu}{n}{\infty}(-1)^\mu\theta(m,\mu)=(-1)^n[\theta(m,n)-\theta(m,n+1)+\theta(m,n+2)-\cdots]. \end{aligned}\right.\tag{145}\]
Or d'après une formule connue on a
\[\begin{aligned} &\theta(m,n)-\theta(m,n+1)+\theta(m,n+2)-\cdots\\ &\quad=\frac{1}{2}\theta(m,n)+A\frac{d\theta(m,n)}{dn}+B\frac{d^3\theta(m,n)}{dn^3}+\cdots, \end{aligned}\]
où \(A\), \(B\ldots\) sont des nombres; or
\[\theta(m,n)=\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]^2},\]
donc en substituant
\[\begin{aligned} &\theta(m,n)-\theta(m,n+1)+\cdots\\ &\quad=\frac{\alpha}{\alpha^2-[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]^2}+\frac{4A\alpha\varpi i[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]}{[\alpha^2-((m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i)^2]^2}+\cdots \end{aligned}\]
De là il suit que
\[\theta(m,n)-\theta(m,n+1)+\cdots=\frac{\alpha}{\varpi^2n^2}+\frac{v}{n^2}=\frac{v}{2n+1}.\]
Donc en vertu des équations (145)
\[\Sum{\mu}{0}{n-1}(-1)^\mu\theta(m,\mu)=\Sum{\mu}{0}{\infty}(-1)^\mu.\theta(m,\mu)+\frac{v}{2n+1},\]
et par conséquent
\[\Sum{\mu}{0}{n-1}(-1)^\mu\psi(m,\mu)=\Sum{\mu}{0}{\infty}(-1)^\mu.\theta(m,\mu)+\frac{v}{2n+1}.\tag{146}\]

\Head{26.}
Ayant transformé de cette sorte la quantité \(\Sum{\mu}{0}{n-1}(-1)^\mu.\psi(m,\mu)\), on tire de l'équation (146) \NFolio{I}{331}\[\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi(m,\mu)=\sum\limits_0^{n-1}(-1)^m.\varrho_m+\sum\limits_0^{n-1}\frac{v_m}{2n+1},\tag{147}\]
en faisant
\[\varrho_m=\Sum{\mu}{0}{\infty}(-1)^\mu.\theta(m,\mu);\tag{148}\]
or
\[\sum\limits_0^{n-1}\frac{v_m}{2n+1}=\frac{v_0+v_1+v_2+\cdots+v_{n-1}}{2n+1}=\frac{nv}{2n+1}=\frac{v}{2},\]
\(v\) ayant zéro pour limite. Donc l'équation (147) donnera, en faisant \(n\) infini,
\[\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi(m,\mu)=\sum\limits_0^{\infty}(-1)^m.\varrho_m.\tag{149}\]
De même, si l'on fait, pour abréger,
\[\left\{\begin{aligned} &\theta_1(m,\mu)=\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i]^2},\\ &\varrho_m'=\Sum{\mu}{0}{\infty}(-1)^\mu\theta_1(m,\mu), \end{aligned}\right.\tag{150}\]
on aura
\[\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi_1(m,\mu)=\sum\limits_0^{\infty}(-1)^m\varrho_m'.\tag{151}\]
Ayant trouvé les deux quantités dont l'expression de \(\varphi\alpha\) est composée, on aura en substituant
\[\varphi\alpha=-\frac{i}{ec}\sum\limits_0^{\infty}(-1)^m\varrho_m+\frac{i}{ec}\sum\limits_0^{\infty}(-1)^m\varrho_m'=\frac{i}{ec}\cdot\sum\limits_0^{\infty}(-1)^m(\varrho_m'-\varrho_m),\]
ou bien, en remettant les valeurs de \(\varrho_m'\) et \(\varrho_m\),
\[\begin{aligned} &\varphi\alpha=\\ &\frac{i}{ec}\Sum{m}{0}{\infty}(-1)^m\left[\Sum{\mu}{0}{\infty}(-1)^\mu\left(\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i]^2}-\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i]^2}\right)\right]. \end{aligned}\tag{152}\]
Maintenant
\[\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega\pm(\mu+\frac{1}{2})\varpi i]^2}=\frac{1}{\alpha-(m+\frac{1}{2})\omega\mp(\mu+\frac{1}{2})\varpi i}+\frac{1}{\alpha+(m+\frac{1}{2})\omega\pm(\mu+\frac{1}{2})\varpi i},\]
donc
\[\begin{aligned} &\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i]^2}-\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i]^2}\\ &\quad=\frac{(2\mu+1)\varpi i}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{(2\mu+1)\varpi i}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}, \end{aligned}\] \NFolio{I}{332}donc l'expression de \(\varphi\alpha\) prendra la forme réelle:
\[\begin{aligned} &\varphi\alpha=\\ &\frac{1}{ec}\cdot\Sum{m}{0}{\infty}(-1)^m\Sum{\mu}{0}{\infty}(-1)^\mu\left(\frac{(2\mu+1)\varpi}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{(2\mu+1)\varpi}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}\right), \end{aligned}\tag{153}\]
c'est-à-dire qu'on aura
\[\begin{aligned} \varphi\alpha=&\frac{\varpi}{ec}(\delta_0-\delta_1+\delta_2-\delta_3+\cdots+(-1)^m\delta_m\ldots)\\ &-\frac{\varpi}{ec}(\delta_0'-\delta_1'+\delta_2'-\delta_3'+\cdots+(-1)^m\delta_m'\ldots), \end{aligned}\tag{154}\]
où
\[\left\{\begin{aligned} \delta_m&=\frac{1}{[\alpha-(m+\frac{1}{2})\omega]^2+\frac{\varpi^2}{4}}-\frac{3}{[\alpha-(m+\frac{1}{2})\omega]^2+\frac{9\varpi^2}{4}}+\frac{5}{[\alpha-(m+\frac{1}{2})\omega]^2+\frac{25\varpi^2}{4}}-\cdots,\\ \delta_m'&=\frac{1}{[\alpha+(m+\frac{1}{2})\omega]^2+\frac{\varpi^2}{4}}-\frac{3}{[\alpha+(m+\frac{1}{2})\omega]^2+\frac{9\varpi^2}{4}}+\frac{5}{[\alpha+(m+\frac{1}{2})\omega]^2+\frac{25\varpi^2}{4}}-\cdots. \end{aligned}\right.\tag{155}\]

Si l'on commence la recherche de la limite de la fonction \(\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi(m,\mu)\) par celle de \(\sum\limits_0^{n-1}(-1)^m\psi(m,\mu)\) au lieu de celle de \(\sum\limits_0^{n-1}(-1)^\mu\psi(m,\mu)\), comme nous l'avons fait, on trouvera, au lieu de la formule (153), la suivante
\[\begin{aligned} &\varphi\alpha=\\ &\frac{1}{ec}\cdot\Sum{\mu}{0}{\infty}(-1)^\mu\Sum{m}{0}{\infty}(-1)^m\left(\frac{(2\mu+1)\varpi}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{(2\mu+1)\varpi}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}\right), \end{aligned}\tag{156}\]
c'est-à-dire
\[\begin{aligned} \varphi\alpha=&\frac{\varpi}{ec}(\varepsilon_0-3\varepsilon_1+5\varepsilon_2-7\varepsilon_3+\cdots+(-1)^\mu(2\mu+1)\varepsilon_\mu+\ldots)\\ &-\frac{\varpi}{ec}(\varepsilon_0'-3\varepsilon_1'+5\varepsilon_2'-7\varepsilon_3'+\cdots+(-1)^\mu(2\mu+1)\varepsilon_\mu'+\ldots), \end{aligned}\tag{157}\]
où
\[\left\{\begin{aligned} \varepsilon_\mu&=\frac{1}{\left(\alpha-\frac{\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{1}{\left(\alpha-\frac{3\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}+\frac{1}{\left(\alpha-\frac{5\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}-\cdots,\\ \varepsilon_\mu'&=\frac{1}{\left(\alpha+\frac{\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{1}{\left(\alpha+\frac{3\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}+\frac{1}{\left(\alpha+\frac{5\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}-\cdots. \end{aligned}\right.\tag{158}\]

\NFolio{I}{333}\Head{27.}
Cherchons maintenant l'expression de \(f\alpha\) au moyen de la deuxième des formules (126). En vertu de l'équation (131) le second membre prend la forme suivante:
\[\begin{aligned} \frac{(-1)^n}{2n+1}f\beta&+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega}{2n+1}\right)+f\left(\beta-\frac{m\omega}{2n+1}\right)\right]\\ &+\frac{(-1)^n}{2n+1}\Sum{\mu}{1}{n}\left[f\left(\beta+\frac{\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{\mu\varpi i}{2n+1}\right)\right]\\ &+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{m\omega+\mu\varpi i}{2n+1}\right)\right]\\ &+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega-\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{m\omega-\mu\varpi i}{2n+1}\right)\right]. \end{aligned}\]
En y faisant \(\beta=\frac{\alpha}{2n+1}\), et en remarquant qu'alors la limite des quantités contenues dans les deux premières lignes devient égale à zéro, on aura
\[\begin{aligned} f\alpha=&\operatorname{lim.}(-1)^n\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m.\psi(n-m,n-\mu)\\ &+\operatorname{lim.}(-1)^n\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m.\psi_1(n-m,n-\mu), \end{aligned}\tag{159}\]
où l'on a fait, pour abréger,
\[\begin{aligned} \psi(n-m,n-\mu)&=\frac{1}{2n+1}\left[f\left(\frac{\alpha+m\omega+\mu\varpi i}{2n+1}\right)+f\left(\frac{\alpha-m\omega-\mu\varpi i}{2n+1}\right)\right],\\ \psi_1(n-m,n-\mu)&=\frac{1}{2n+1}\left[f\left(\frac{\alpha+m\omega-\mu\varpi i}{2n+1}\right)+f\left(\frac{\alpha-m\omega+\mu\varpi i}{2n+1}\right)\right]. \end{aligned}\]
Maintenant on a
\[f(\beta+\varepsilon)+f(\beta-\varepsilon)=\frac{2f\beta.f\varepsilon}{1+e^2c^2\varphi^2\varepsilon.\varphi^2\beta}=\frac{f\varepsilon}{e^2c^2\varphi^2\varepsilon}\cdot\frac{2f\beta}{\varphi^2\beta+\frac{1}{e^2c^2\varphi^2\varepsilon}}.\]
Soit
\[\varepsilon=\frac{m\omega+\mu\varpi i}{2n+1},\]
on aura
\[\frac{1}{\varphi\varepsilon}=-iec.\varphi\left(\frac{\omega}{2}+\frac{\varpi}{2}i-\varepsilon\right)=-iec.\varphi\left(\frac{(n-m+\frac{1}{2})\omega+(n-\mu+\frac{1}{2})\varpi i}{2n+1}\right),\] \NFolio{I}{334}\[\begin{aligned} \frac{f\varepsilon}{\varphi\varepsilon}=-\frac{i\sqrt{e^2+c^2}}{F\left(\varepsilon-\frac{\varpi}{2}i\right)}&=-i\sqrt{e^2+c^2}\cdot\frac{c}{\sqrt{e^2+c^2}}\cdot F\left(\varepsilon-\frac{\omega}{2}-\frac{\varpi}{2}i\right)\\ &=-ci.F\left(\frac{(n-m+\frac{1}{2})\omega+(n-\mu+\frac{1}{2})\varpi i}{2n+1}\right). \end{aligned}\]
Donc on aura, en substituant et en mettant \(m\) et \(\mu\) respectivement au lieu de \(n-m\) et \(n-\mu\),
\[\psi(m,\mu)=-\frac{1}{e}\cdot\frac{2\varphi\left(\frac{(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\right).F\left(\frac{(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\right).f\left(\frac{\alpha}{2n+1}\right)}{(2n+1)\left[\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\right)\right]}.\]
On aura la valeur de \(\psi_1(m,\mu)\), en changeant seulement le signe de \(i\). En faisant maintenant
\[\theta(m,\mu)=-\frac{(2m+1)\omega+(2\mu+1)\varpi i}{\alpha^2-[(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i]^2}\]
et
\[\theta_1(m,\mu)=-\frac{(2m+1)\omega-(2\mu+1)\varpi i}{\alpha^2-[(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i]^2},\]
et en cherchant ensuite la limite de la fonction
\[\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^m.\psi(m,\mu),\]
de la même manière que précédemment, on trouvera
\[\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^m.\psi(m,\mu)=\frac{1}{e}\cdot\Sum{\mu}{0}{\infty}\left(\Sum{m}{0}{\infty}(-1)^m.\theta(m,\mu)\right)\]
et
\[\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^m.\psi_1(m,\mu)=\frac{1}{e}\cdot\Sum{\mu}{0}{\infty}\left(\Sum{m}{0}{\infty}(-1)^m.\theta_1(m,\mu)\right);\]
donc en substituant dans (159), et en remettant les valeurs de \(\theta(m,\mu)\) et \(\theta_1(m,\mu)\), on a
\[\begin{aligned} &f\alpha=\\ &-\frac{1}{e}\cdot\Sum{\mu}{0}{\infty}\Sum{m}{0}{\infty}(-1)^m\left(\frac{(2m+1)\omega+(2\mu+1)\varpi i}{\alpha^2-[(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i]^2}+\frac{(2m+1)\omega-(2\mu+1)\varpi i}{\alpha^2-[(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i]^2}\right). \end{aligned}\tag{160}\]

La quantité renfermée entre les crochets peut aussi se mettre sous la forme
\[\frac{2[\alpha-(m+\frac{1}{2})\omega]}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{2[\alpha+(m+\frac{1}{2})\omega]}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2},\] \NFolio{I}{335}donc on a aussi
\[\begin{aligned} &f\alpha=\\ &\frac{1}{e}\cdot\Sum{\mu}{0}{\infty}\left(\Sum{m}{0}{\infty}(-1)^m\frac{2[\alpha+(m+\frac{1}{2})\omega]}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}-\Sum{m}{0}{\infty}(-1)^m.\frac{2[\alpha-(m+\frac{1}{2})\omega]}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}\right). \end{aligned}\tag{161}\]

On aura de la même manière
\[\begin{aligned} &F\alpha=\\ &\frac{1}{c}\cdot\Sum{m}{0}{\infty}\left(\Sum{\mu}{0}{\infty}(-1)^\mu.\frac{(2\mu+1)\varpi}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}+\Sum{\mu}{0}{\infty}(-1)^\mu.\frac{(2\mu+1)\varpi}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}\right). \end{aligned}\tag{162}\]

\Head{28.}
Venons maintenant aux formules (130). Pour trouver la valeur du second membre, après avoir fait \(\beta=\frac{\alpha}{2n+1}\), et supposé \(n\) infini, nous allons d'abord chercher la limite de l'expression suivante:
\[t=\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}},\tag{163}\]
où \(k\) et \(l\) sont deux quantités indépendantes de \(n\), \(m\), \(\mu\).

En prenant le logarithme, et en faisant pour abréger
\[\psi(m,\mu)=\log\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}},\tag{164}\]
on aura
\[\log t=\Sum{m}{1}{n}\Sum{\mu}{1}{n}\psi(m,\mu).\tag{165}\]

Considérons d'abord l'expression \(\Sum{\mu}{1}{n}\psi(m,\mu)\). Soit \NFolio{I}{336}\[\theta(m,\mu)=\log\frac{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+l)^2}},\tag{166}\]
on aura
\[\psi(m,\mu)-\theta(m,\mu)=\log\left\{\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}\cdot\frac{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+l)^2}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}}\right\}.\]
Cela posé, je dis que le second membre de cette équation est pour toute valeur de \(m\) et \(\mu\) de la forme
\[\psi(m,\mu)-\theta(m,\mu)=\frac{v}{(2n+1)^2}.\]
Pour le démontrer, il faut distinguer deux cas, suivant que la limite de \(\frac{m\omega+\mu\varpi i}{2n+1}\) est une quantité différente de zéro, ou égale à zéro.

\emph{a}) Dans le premier cas on aura, en nommant \(a\) la limite dont il s'agit,
\[\begin{gathered} \varphi^2\left(\frac{m\omega+\mu\varpi i+k}{2n+1}\right)=\varphi^2a+v,\\ \varphi^2\left(\frac{m\omega+\mu\varpi i+l}{2n+1}\right)=\varphi^2a+v',\\ \varphi^2\left(\frac{\alpha}{2n+1}\right)=\frac{\alpha^2}{(2n+1)^2}+\frac{v''}{(2n+1)^2}, \end{gathered}\]
donc
\[\begin{gathered} 1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}=1-\frac{\alpha^2}{(2n+1)^2\varphi^2a}+\frac{v}{(2n+1)^2},\\ 1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}=1-\frac{\alpha^2}{(2n+1)^2\varphi^2a}+\frac{v'}{(2n+1)^2}. \end{gathered}\]
On a de même
\[\begin{aligned} &1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}=1-\frac{\alpha^2}{(2n+1)^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]^2}=1-\frac{\alpha^2}{(2n+1)^2a^2}+\frac{v}{(2n+1)^2},\\ &1-\frac{\alpha^2}{(m\omega+\mu\varpi i+l)^2}=1-\frac{\alpha^2}{(2n+1)^2a^2}+\frac{v'}{(2n+1)^2}. \end{aligned}\]

\NFolio{I}{337}En substituant ces valeurs, l'expression de \(\psi(m,\mu)-\theta(m,\mu)\) prendra la forme:
\[\psi(m,\mu)-\theta(m,\mu)=\log\left\{\frac{1-\frac{v}{(2n+1)^2}}{1-\frac{v'}{(2n+1)^2}}\cdot\frac{1-\frac{v_1}{(2n+1)^2}}{1-\frac{v_1'}{(2n+1)^2}}\right\},\]
les quantités \(v\), \(v'\), \(v_1\), \(v_1'\) ayant toutes zéro pour limite. On a
\[\log\left(1-\frac{v}{(2n+1)^2}\right)=\frac{v}{(2n+1)^2}\quad\text{etc.};\]
par conséquent
\[\psi(m,\mu)-\theta(m,\mu)=\frac{v}{(2n+1)^2}.\]

\emph{b}) Si la limite de la quantité \(\frac{m\omega+\mu\varpi i}{2n+1}\) est égale à zéro, on aura
\[\begin{gathered} \varphi^2\left(\frac{m\omega+\mu\varpi i+k}{2n+1}\right)=\frac{(m\omega+\mu\varpi i+k)^2}{(2n+1)^2}+A.\frac{(m\omega+\mu\varpi i+k)^4}{(2n+1)^4},\\ \varphi^2\left(\frac{\alpha}{2n+1}\right)=\frac{\alpha^2}{(2n+1)^2}+A'.\frac{\alpha^4}{(2n+1)^4}, \end{gathered}\]
donc
\[1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}=1-\frac{\alpha^2+A'\frac{\alpha^4}{(2n+1)^2}}{(m\omega+\mu\varpi i+k)^2+A\frac{(m\omega+\mu\varpi i+k)^4}{(2n+1)^2}}.\]

Si maintenant \(m\omega+\mu\varpi i\) ne va pas en augmentant indéfiniment avec \(n\), on aura
\[1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}=1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}+\frac{B}{(2n+1)^2};\]
de même
\[1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}=1-\frac{\alpha^2}{(m\omega+\mu\varpi i+l)^2}+\frac{C}{(2n+1)^2};\]
donc dans ce cas
\[\psi(m,\mu)-\theta(m,\mu)=\log\frac{1-\frac{B'}{(2n+1)^2}}{1-\frac{C'}{(2n+1)^2}},\]
\(B'\) et \(C'\) ayant des limites finies, ou bien \NFolio{I}{338}\[\psi(m,\mu)-\theta(m,\mu)=\frac{D}{(2n+1)^2},\]
la limite de \(D\) étant également une quantité finie.

Si au contraire la quantité \(m\omega+\mu\varpi i\) augmente indéfiniment avec \(n\), on a
\[\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}=1+\frac{\alpha^2}{(2n+1)^2}\cdot\frac{A-A'\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}{1+A\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]^2}\frac{1}{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}};\]
or les quantités \(\frac{1}{m\omega+\mu\varpi i+k}\), \(\frac{m\omega+\mu\varpi i+k}{2n+1}\) ont zéro pour limite; donc la quantité précédente sera de la forme
\[1+\frac{\alpha^2}{(2n+1)^2}\cdot A'',\]
\(A''\) ayant une quantité finie pour limite. En changeant \(k\) en \(l\), et désignant la valeur correspondante de \(A''\) par \(A_1''\), la valeur de \(\psi(m,\mu)-\theta(m,\mu)\) deviendra
\[\psi(m,\mu)-\theta(m,\mu)=\log\frac{1+\frac{\alpha^2}{(2n+1)^2}A''}{1+\frac{\alpha^2}{(2n+1)^2}A_1''}=\frac{\alpha^2(A''-A_1'')}{(2n+1)^2}+\frac{v}{(2n+1)^2}.\]
Maintenant la limite de \(A''\) est la même que celle de \(A\); or il est clair que cette dernière limite est indépendante de \(k\), \(m\), \(\mu\) (elle est en effet égale au coefficient de \(\alpha^4\) dans le développement de \(\varphi^2\alpha\)). Donc on aura
\[A''=M+v,\]
et en changeant \(k\) en \(l\),
\[A_1''=M+v',\]
d'où \(A''-A_1''=v-v'=v\). Donc \(A''-A_1''\) a zéro pour limite, et par conséquent on a
\[\psi(m,\mu)-\theta(m,\mu)=\frac{v}{(2n+1)^2}.\]

Donc nous avons démontré, qu'en faisant
\[\psi(m,\mu)-\theta(m,\mu)=\frac{A_{m,\mu}}{(2n+1)^2},\tag{167}\] \NFolio{I}{339}la limite de \(A_{m,\mu}\) sera égale à zéro toutes les fois que \(m\omega+\mu\varpi i\) augmente indéfiniment avec \(n\), et qu'elle sera égale à une quantité finie dans le cas contraire.

\Head{29.}
Cela posé, considérons la quantité \(\Sum{\mu}{1}{n}\psi(m,\mu)\). En substituant la valeur de \(\psi(m,\mu)\), il viendra:
\[\Sum{\mu}{1}{n}\psi(m,\mu)=\Sum{\mu}{1}{n}\theta(m,\mu)+\frac{1}{(2n+1)^2}\cdot\Sum{\mu}{1}{n}A_{m,\mu}.\tag{168}\]
Soit \(\nu\) le plus grand nombre entier contenu dans \(\sqrt{n}\), on peut faire
\[\begin{aligned} \Sum{\mu}{1}{n}A_{m,\mu}=&A_{m,1}+A_{m,2}+\cdots+A_{m,\nu}\\ &+A_{m,\nu+1}+A_{m,\nu+2}+\cdots+A_{m,n}. \end{aligned}\]
Or, d'après la nature des quantités \(A_{m,\mu}\), la somme contenue dans la première ligne sera égale à \(\nu.A_m\), et la seconde égale à \(A_m'(n-\nu)\), où \(A_m\) est une quantité finie et \(A_m'\) une quantité qui a zéro pour limite, donc
\[\Sum{\mu}{1}{n}A_{m,\mu}=\nu A_m+(n-\nu)A_m'=(2n+1)B_m,\]
où
\[B_m=\frac{\nu}{2n+1}A_m+\frac{n-\nu}{2n+1}A_m'.\]
Donc la quantité \(B_m\) a zéro pour limite, \(\nu\) ne surpassant pas \(\sqrt{n}\). Par là l'expression de \(\Sum{\mu}{1}{n}\psi(m,\mu)\) se change en
\[\Sum{\mu}{1}{n}\psi(m,\mu)=\Sum{\mu}{1}{n}\theta(m,\mu)+\frac{B_m}{2n+1}.\tag{169}\]

Pour avoir la limite de \(\Sum{\mu}{1}{n}\theta(m,\mu)\), j'écris
\[\Sum{\mu}{1}{n}\theta(m,\mu)=\Sum{\mu}{1}{\infty}\theta(m,\mu)-\Sum{\mu}{n+1}{\infty}\theta(m,\mu)=\Sum{\mu}{1}{\infty}\theta(m,\mu)-\Sum{\mu}{1}{\infty}\theta(m,\mu+n).\]
Or on peut trouver la valeur de \(\Sum{\mu}{1}{\infty}\theta(m,\mu+n)\) comme il suit. On a \NFolio{I}{340}\[\begin{aligned} \theta(m,\mu+n)=&\log\frac{1-\frac{\alpha^2}{[m\omega+(\mu+n)\varpi i+k]^2}}{1-\frac{\alpha^2}{[m\omega+(\mu+n)\varpi i+l]^2}}\\ =&\alpha^2\left(\frac{1}{[m\omega+(\mu+n)\varpi i+l]^2}-\frac{1}{[m\omega+(\mu+n)\varpi i+k]^2}\right)\\ &+\frac{1}{2}\alpha^4\left(\frac{1}{[m\omega+(\mu+n)\varpi i+l]^4}-\frac{1}{[m\omega+(\mu+n)\varpi i+k]^4}\right)+\cdots \end{aligned}\]
De là on tire
\[\Sum{\mu}{1}{\mu}\theta(m,\mu+n)=\frac{\alpha^2}{n}\cdot\sum\frac{1}{n}\theta\left(\frac{\mu}{n}\right)+\frac{\alpha^4}{2n^3}\cdot\sum\frac{1}{n}\theta_1\left(\frac{\mu}{n}\right)+\cdots,\]
où
\[\begin{aligned} \theta\left(\frac{\mu}{n}\right)&=\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i+\frac{\mu}{n}\varpi i\right]^2}-\frac{1}{\left[\frac{m\omega+k}{n}+\varpi i+\frac{\mu}{n}\varpi i\right]^2},\\ \theta_1\left(\frac{\mu}{n}\right)&=\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i+\frac{\mu}{n}\varpi i\right]^4}-\frac{1}{\left[\frac{m\omega+k}{n}+\varpi i+\frac{\mu}{n}\varpi i\right]^4},\quad\text{etc.} \end{aligned}\]
Or on sait que la limite de \(\Sum{\mu}{1}{\mu}\frac{1}{n}\theta\left(\frac{\mu}{n}\right)\) est égale à \(\int_0^x\theta x.dx\), donc
\[\begin{aligned} \Sum{\mu}{1}{\mu}\frac{1}{n}\theta\left(\frac{\mu}{n}\right)&=\int_0^x\theta x.dx+v,\\ \Sum{\mu}{1}{\mu}\frac{1}{n}\theta_1\left(\frac{\mu}{n}\right)&=\int_0^x\theta_1x.dx+v_1,\quad\text{etc.}, \end{aligned}\]
et par conséquent en substituant
\[\Sum{\mu}{1}{\mu}\theta(m,\mu+n)=\frac{\alpha^2}{n}\cdot\int_0^x\theta x.dx+\frac{\alpha^4}{2n^3}\cdot\int_0^x\theta_1x.dx+\cdots+\frac{v\alpha^2}{n}+\frac{v_1\alpha^4}{2n^3}+\cdots;\]
or
\[\theta x=\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i+x\varpi i\right]^2}-\frac{1}{\left[\frac{m\omega+k}{n}+\varpi i+x\varpi i\right]^2},\quad\text{etc.}\]
donc on aura
\[\begin{aligned} &\int_0^x\theta x.dx=\\ &\frac{1}{\varpi i}\cdot\left\{\frac{1}{\left[\frac{m\omega+k}{n}+\varpi i+x\varpi i\right]}-\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i+x\varpi i\right]}\right\}-\frac{1}{\varpi i}\cdot\left\{\frac{1}{\left[\frac{m\omega+k}{n}+\varpi i\right]}-\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i\right]}\right\}\\ &=\frac{1}{\varpi i}\frac{l-k}{n}\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i+x\varpi i\right]\left[\frac{m\omega+k}{n}+\varpi i+x\varpi i\right]}-\frac{1}{\varpi i}\frac{l-k}{n}\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i\right]\left[\frac{m\omega+k}{n}+\varpi i\right]}. \end{aligned}\]

\NFolio{I}{341}La limite de cette expression de \(\int_0^x\theta x.dx\) est zéro pour une valeur quelconque de \(x\). De même on trouvera que la limite de \(\int_0^x\theta_1x.dx\) est zéro, donc
\[\begin{aligned} \Sum{\mu}{1}{\mu}\theta(m,\mu+n)&=\frac{\alpha^2}{n}v+\frac{\alpha^4}{2n^3}v'+\frac{\alpha^6}{3n^5}v''+\cdots\\ &=\frac{\alpha^2}{2n+1}\cdot\left(v+\frac{\alpha^2}{2n^2}v'+\frac{\alpha^4}{3n^4}v''+\cdots\right)\frac{2n+1}{n}=\frac{v}{2n+1}, \end{aligned}\]
donc aussi, en faisant \(\mu=\infty\),
\[\Sum{\mu}{1}{\infty}\theta(m,\mu+n)=\frac{v}{2n+1},\]
d'où
\[\Sum{\mu}{1}{n}\theta(m,\mu)=\Sum{\mu}{1}{\infty}\theta(m,\mu)-\frac{v}{2n+1},\]
et
\[\Sum{\mu}{1}{n}\psi(m,\mu)=\Sum{\mu}{1}{\infty}\theta(m,\mu)+\frac{v_m}{2n+1},\tag{170}\]
\(v_m\) ayant zéro pour limite. De là on tire
\[\Sum{m}{1}{n}\Sum{\mu}{1}{n}\psi(m,\mu)=\Sum{m}{1}{n}\left(\Sum{\mu}{1}{\infty}\theta(m,\mu)\right)+\sum\limits_1^n\frac{v_m}{2n+1}.\]
En prenant la limite des deux membres et remarquant que
\[\sum\limits_1^n\frac{v_m}{2n+1}=\frac{v_1+v_2+\cdots+v_n}{2n+1}=v,\]
on aura
\[\operatorname{lim.}\Sum{m}{1}{n}\Sum{\mu}{1}{n}\psi(m,\mu)=\Sum{m}{1}{\infty}\left(\Sum{\mu}{1}{\infty}\theta(m,\mu)\right).\tag{171}\]
En remettant les valeurs de \(\psi(m,\mu)\) et \(\theta(m,\mu)\), et passant des logarithmes aux nombres, on en tire
\[\operatorname{lim.}\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}}=\Prod{m}{1}{\infty}\left\{\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+l)^2}}\right\}.\tag{172}\]

\NFolio{I}{342}Par une analyse toute semblable à la précédente, mais plus simple, on trouvera de même
\[\operatorname{lim.}\Prod{m}{1}{n}\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+k}{2n+1}\right]}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+l}{2n+1}\right]}}=\Prod{m}{1}{\infty}\frac{1-\frac{\alpha^2}{(m\omega+k)^2}}{1-\frac{\alpha^2}{(m\omega+l)^2}},\tag{173}\]
\[\operatorname{lim.}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{\mu\varpi i+l}{2n+1}\right]}}=\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{(\mu\varpi i+k)^2}}{1-\frac{\alpha^2}{(\mu\varpi i+l)^2}}.\tag{174}\]

\Head{30.}
Maintenant rien n'est plus facile que de trouver les valeurs de \(\varphi\alpha\), \(f\alpha\), \(F\alpha\). Considérons d'abord la première formule (130). On a
\[e^2c^2\varphi^2\left(\frac{m\omega+\mu\varpi i}{2n+1}\right)=-\frac{1}{\varphi^2\left[\frac{m\omega+\mu\varpi i}{2n+1}-\frac{\omega}{2}-\frac{\varpi}{2}i\right]}=-\frac{1}{\varphi^2\left[\frac{(n-m+\frac{1}{2})\omega+(n-\mu+\frac{1}{2})\varpi i}{2n+1}\right]},\]
donc
\[\begin{aligned} \Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left[\frac{m\omega+\mu\varpi i}{2n+1}\right]}}{1+e^2c^2\varphi^2\left[\frac{m\omega+\mu\varpi i}{2n+1}\right]\varphi^2\beta}&=\frac{\Prod{m}{1}{n}\Prod{\mu}{1}{n}\left\{1-\frac{\varphi^2\beta}{\varphi^2\left[\frac{m\omega+\mu\varpi i}{2n+1}\right]}\right\}}{\Prod{m}{1}{n}\Prod{\mu}{1}{n}\left\{1-\frac{\varphi^2\beta}{\varphi^2\left[\frac{(n-m+\frac{1}{2})\omega+(n-\mu+\frac{1}{2})\varpi i}{2n+1}\right]}\right\}}\\ &=\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left[\frac{m\omega+\mu\varpi i}{2n+1}\right]}}{1-\frac{\varphi^2\beta}{\varphi^2\left\{\frac{\left[m\omega+\mu\varpi i-\frac{\omega}{2}-\frac{\varpi}{2}i\right]}{2n+1}\right\}}}. \end{aligned}\]

Cela posé, si l'on fait \(\beta=\frac{\alpha}{2n+1}\) et qu'on suppose \(n\) infini, il viendra, \NFolio{I}{343}en faisant usage des formules (172), (173), (174), et en remarquant que la limite de \((2n+1)\varphi\left(\frac{\alpha}{2n+1}\right)\) est égale à \(\alpha\),
\[\begin{aligned} \varphi\alpha=&\alpha\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{(m\omega)^2}\right)\cdot\Prod{\mu}{1}{\infty}\left(1+\frac{\alpha^2}{(\mu\varpi)^2}\right)\\ &\times\Prod{m}{1}{\infty}\left\{\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{(m\omega+\mu\varpi i)^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega+(\mu-\frac{1}{2})\varpi i]^2}}\cdot\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{(m\omega-\mu\varpi i)^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega-(\mu-\frac{1}{2})\varpi i]^2}}\right\}. \end{aligned}\tag{175}\]

Les deux formules (130') donneront de la même manière, en faisant \(\beta=\frac{\alpha}{2n+1}\), et remarquant que \(f(0)=1\), \(F(0)=1\),
\[\begin{aligned} &f\alpha=\\ &\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{(m-\frac{1}{2})^2\omega^2}\right)\cdot\Prod{m}{1}{\infty}\left\{\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega+\mu\varpi i]^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega+(\mu-\frac{1}{2})\varpi i]^2}}\cdot\frac{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega-\mu\varpi i]^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega-(\mu-\frac{1}{2})\varpi i]^2}}\right\}, \end{aligned}\tag{176}\]
\[\begin{aligned} &F\alpha=\\ &\Prod{\mu}{1}{\infty}\left(1+\frac{\alpha^2}{(\mu-\frac{1}{2})^2\varpi^2}\right)\cdot\Prod{m}{1}{\infty}\left\{\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{[m\omega+(\mu-\frac{1}{2})\varpi i]^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega+(\mu-\frac{1}{2})\varpi i]^2}}\cdot\frac{1-\frac{\alpha^2}{[m\omega+\Sic{M0185}(\mu-\frac{1}{2})\varpi i]^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega-(\mu-\frac{1}{2})\varpi i]^2}}\right\}. \end{aligned}\tag{177}\]

On peut aussi donner une forme réelle aux expressions précédentes comme il suit,
\[\begin{aligned} \varphi\alpha=&\alpha.\Prod{\mu}{1}{\infty}\left(1+\frac{\alpha^2}{\mu^2\varpi^2}\right)\cdot\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{m^2\omega^2}\right)\\ &\times\Prod{m}{1}{\infty}\Prod{\mu}{1}{\infty}\frac{1+\frac{(\alpha+m\omega)^2}{\mu^2\varpi^2}}{1+\frac{[\alpha+(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\frac{1+\frac{(\alpha-m\omega)^2}{\mu^2\varpi^2}}{1+\frac{[\alpha-(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\left\{\frac{1+\frac{(m-\frac{1}{2})^2\omega^2}{(\mu-\frac{1}{2})^2\varpi^2}}{1+\frac{m^2\omega^2}{\mu^2\varpi^2}}\right\}^2, \end{aligned}\tag{178}\]
\[\begin{aligned} f\alpha=&\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{(m-\frac{1}{2})^2\omega^2}\right)\\ &\times\Prod{m}{1}{\infty}\Prod{\mu}{1}{\infty}\frac{1+\frac{[\alpha+(m-\frac{1}{2})\omega]^2}{\mu^2\varpi^2}}{1+\frac{[\alpha+(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\frac{1+\frac{[\alpha-(m-\frac{1}{2})\omega]^2}{\mu^2\varpi^2}}{1+\frac{[\alpha-(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\left\{\frac{1+\frac{(m-\frac{1}{2})^2\omega^2}{(\mu-\frac{1}{2})^2\varpi^2}}{1+\frac{(m-\frac{1}{2})^2\omega^2}{\mu^2\varpi^2}}\right\}^2, \end{aligned}\tag{179}\]
\[\begin{aligned} F\alpha=&\Prod{\mu}{1}{\infty}\left(1+\frac{\alpha^2}{(\mu-\frac{1}{2})^2\varpi^2}\right)\\ &\times\Prod{m}{1}{\infty}\Prod{\mu}{1}{\infty}\frac{1+\frac{(\alpha+m\omega)^2}{(\mu-\frac{1}{2})^2\varpi^2}}{1+\frac{[\alpha+(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\frac{1+\frac{(\alpha-m\omega)^2}{(\mu-\frac{1}{2})^2\varpi^2}}{1+\frac{[\alpha-(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\left\{\frac{1+\frac{(m-\frac{1}{2})^2\omega^2}{(\mu-\frac{1}{2})^2\varpi^2}}{1+\frac{m^2\omega^2}{(\mu-\frac{1}{2})^2\varpi^2}}\right\}^2. \end{aligned}\tag{180}\]

\NFolio{I}{344}Ces transformations s'opèrent aisément au moyen de la formule
\[\begin{aligned} &\left(1-\frac{\alpha^2}{(a+bi)^2}\right)\left(1-\frac{\alpha^2}{(a-bi)^2}\right)\\ &\quad=\left(1+\frac{\alpha}{a+bi}\right)\left(1+\frac{\alpha}{a-bi}\right)\left(1-\frac{\alpha}{a+bi}\right)\left(1-\frac{\alpha}{a-bi}\right)\\ &\quad=\frac{(\alpha+a)^2+b^2}{a^2+b^2}\cdot\frac{(\alpha-a)^2+b^2}{a^2+b^2}=\left(1+\frac{(\alpha+a)^2}{b^2}\right)\left(1+\frac{(\alpha-a)^2}{b^2}\right)\cdot\frac{1}{\left[1+\frac{a^2}{b^2}\right]^2}. \end{aligned}\]

\Head{31.}
Dans ce qui précède nous sommes parvenus à deux espèces d'expressions des fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\); les unes donnent ces fonctions décomposées en fractions partielles, dont la totalité forme des séries infinies doubles, les autres donnent ces mêmes fonctions décomposées en un nombre infini de facteurs, dont chacun est à son tour composé d'une infinité de facteurs. Or on peut beaucoup simplifier les formules précédentes au moyen des fonctions exponentielles et circulaires. C'est ce que nous allons voir par ce qui suit.

Considérons d'abord les équations (178), (179), (180). En vertu de formules connues, on a
\[\frac{\mathit{sin}y}{y}=\Prod{\mu}{1}{\infty}\left(1-\frac{y^2}{\mu^2\pi^2}\right);\quad\cos y=\Prod{\mu}{1}{\infty}\left(1-\frac{y^2}{(\mu-\frac{1}{2})^2\pi^2}\right);\]
donc
\[\Prod{\mu}{1}{\infty}\frac{\left[1-\frac{z^2}{\mu^2\pi^2}\right]}{\left[1-\frac{y^2}{(\mu-\frac{1}{2})^2\pi^2}\right]}=\frac{\sin z}{z\cos y};\quad\Prod{\mu}{1}{\infty}\left\{\frac{1-\frac{z^2}{(\mu-\frac{1}{2})^2\pi^2}}{1-\frac{y^2}{(\mu-\frac{1}{2})^2\pi^2}}\right\}=\frac{\cos z}{\cos y}.\]

En vertu de ces formules il est clair que les expressions de \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) peuvent être mises sous la forme
\[\begin{aligned} \varphi\alpha=&\frac{\varpi}{\pi}\frac{\sin\left[\alpha\frac{\pi i}{\varpi}\right]}{i}\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{m^2\omega^2}\right)\\ &\times\Prod{m}{1}{\infty}\left\{\frac{\sin(\alpha+m\omega)\frac{\pi i}{\varpi}\cdot\sin(\alpha-m\omega)\frac{\pi i}{\varpi}\cdot\cos^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}}{\cos[\alpha+(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cos[\alpha-(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\sin^2m\omega\frac{\pi i}{\varpi}}\cdot\frac{\left[m\omega\frac{\pi i}{\varpi}\right]^2}{(\alpha+m\omega)(\alpha-m\omega)\frac{\pi^2i^2}{\varpi^2}}\right\},\\ f\alpha=&\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{(m-\frac{1}{2})^2\omega^2}\right)\\ &\times\Prod{m}{1}{\infty}\left(\operatorname{tang}[\alpha+(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\operatorname{tang}[\alpha-(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cot^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}\cdot\frac{(m-\frac{1}{2})^2\omega^2}{\alpha^2-(m-\frac{1}{2})^2\omega^2}\right), \end{aligned}\] \NFolio{I}{345}\[F\alpha=\cos\alpha\frac{\pi i}{\varpi}\cdot\Prod{m}{1}{\infty}\frac{\cos(\alpha+m\omega)\frac{\pi i}{\varpi}\cdot\cos(\alpha-m\omega)\frac{\pi i}{\varpi}\cdot\cos^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}}{\cos[\alpha+(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cos[\alpha-(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cos^2m\omega\frac{\pi i}{\varpi}}.\]

On trouvera des expressions réelles, en substituant au lieu des fonctions circulaires leurs expressions en fonctions exponentielles. On a
\[\begin{gathered} \sin(a-b).\sin(a+b)=\sin^2a-\sin^2b,\\ \cos(a+b).\cos(a-b)=\cos^2a-\sin^2b, \end{gathered}\]
donc
\[\begin{gathered} \frac{\sin(\alpha+m\omega)\frac{\pi i}{\varpi}\cdot\sin(\alpha-m\omega)\frac{\pi i}{\varpi}}{\sin^2m\omega\frac{\pi i}{\varpi}}=-\left\{1-\frac{\sin^2\alpha\frac{\pi i}{\varpi}}{\sin^2m\omega\frac{\pi i}{\varpi}}\right\},\\ \frac{\cos[\alpha+(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cos[\alpha-(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}}{\cos^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}}=1-\frac{\sin^2\alpha\frac{\pi i}{\varpi}}{\cos^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}},\\ \operatorname{tang}[\alpha+(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\operatorname{tang}[\alpha-(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cot^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}\\ =-\frac{1-\frac{\sin^2\alpha\frac{\pi i}{\varpi}}{\sin^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}}}{1-\frac{\sin^2\alpha\frac{\pi i}{\varpi}}{\cos^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}}}. \end{gathered}\]
D'après cela, et en remarquant que
\[\frac{m^2\omega^2}{\alpha^2-m^2\omega^2}=-\frac{1}{1-\frac{\alpha^2}{m^2\omega^2}}\quad\text{et}\quad\frac{(m-\frac{1}{2})^2\omega^2}{\alpha^2-(m-\frac{1}{2})^2\omega^2}=-\frac{1}{1-\frac{\alpha^2}{(m-\frac{1}{2})^2\omega^2}},\]
il est clair qu'on aura
\[\varphi\alpha=\frac{\varpi}{\pi}\frac{\sin\frac{\alpha}{\varpi}\pi i}{i}\Prod{m}{1}{\infty}\frac{1-\frac{\sin^2\alpha\frac{\pi}{\varpi}i}{\sin^2m\omega\frac{\pi}{\varpi}i}}{1-\frac{\sin^2\alpha\frac{\pi}{\varpi}i}{\cos^2(m-\frac{1}{2})\omega\frac{\pi}{\varpi}i}},\tag{181}\] \NFolio{I}{346}\[f\alpha=\Prod{m}{0}{\infty}\frac{1-\frac{\sin^2\alpha\frac{\pi}{\varpi}i}{\sin^2(m+\frac{1}{2})\omega\frac{\pi}{\varpi}i}}{1-\frac{\sin^2\alpha\frac{\pi}{\varpi}i}{\cos^2(m+\frac{1}{2})\omega\frac{\pi}{\varpi}i}},\tag{182}\]
\[F\alpha=\cos\left(\frac{\alpha}{\varpi}\pi i\right)\Prod{m}{1}{\infty}\frac{1-\frac{\sin^2\frac{\alpha}{\varpi}\pi i}{\cos^2m\frac{\omega}{\varpi}\pi i}}{1-\frac{\sin^2\frac{\alpha}{\varpi}\pi i}{\cos^2(m-\frac{1}{2})\frac{\omega}{\varpi}\pi i}}.\tag{183}\]

En substituant au lieu des cosinus et sinus d'arcs imaginaires leurs valeurs en quantités exponentielles, ces formules deviendront
\[\varphi\alpha=\frac{1}{2}\frac{\varpi}{\pi}\left(h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}\right)\Prod{m}{1}{\infty}\frac{1-\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{m\frac{\omega}{\varpi}\pi}-h^{-m\frac{\omega}{\varpi}\pi}}\right\}^2}{1+\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{(m-\frac{1}{2})\frac{\omega}{\varpi}\pi}+h^{-(m-\frac{1}{2})\frac{\omega}{\varpi}\pi}}\right\}^2},\tag{184}\]
\[f\alpha=\Prod{m}{0}{\infty}\frac{1-\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{(m+\frac{1}{2})\frac{\omega}{\varpi}\pi}-h^{-(m+\frac{1}{2})\frac{\omega}{\varpi}\pi}}\right\}^2}{1+\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{(m+\frac{1}{2})\frac{\omega}{\varpi}\pi}+h^{-(m+\frac{1}{2})\frac{\omega}{\varpi}\pi}}\right\}^2},\tag{185}\]
\[F\alpha=\frac{1}{2}\left(h^{\frac{\alpha}{\varpi}\pi}+h^{-\frac{\alpha}{\varpi}\pi}\right)\Prod{m}{1}{\infty}\frac{1+\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{m\frac{\omega}{\varpi}\pi}+h^{-m\frac{\omega}{\varpi}\pi}}\right\}^2}{1+\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{(m-\frac{1}{2})\frac{\omega}{\varpi}\pi}+h^{-(m-\frac{1}{2})\frac{\omega}{\varpi}\pi}}\right\}^2},\tag{186}\]
où \(h\) est le nombre \(2,718281\ldots\)

On peut encore transformer ces formules de la manière suivante. Si l'on remplace \(\alpha\) par \(\alpha i\), on aura les valeurs de \(\varphi(\alpha i)\), \(f(\alpha i)\), \(F(\alpha i)\). En changeant maintenant \(c\) en \(e\) et \(e\) en \(c\), les quantités \NFolio{I}{347}\[\omega,\quad\varpi,\quad\varphi(\alpha i),\quad f(\alpha i),\quad F(\alpha i)\]
se changeront respectivement en
\[\varpi,\quad\omega,\quad i\varphi\alpha,\quad F\alpha,\quad f\alpha,\]
donc les formules précédentes donneront
\[\varphi\alpha=\frac{\omega}{\pi}\sin\frac{\alpha\pi}{\omega}\Prod{m}{1}{\infty}\frac{1+\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{m\varpi\pi}{\omega}}-h^{-\frac{m\varpi\pi}{\omega}}\right]^2}}{1-\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{(2m-1)\varpi\pi}{2\omega}}+h^{-\frac{(2m-1)\varpi\pi}{2\omega}}\right]^2}},\tag{187}\]
\[F\alpha=\Prod{m}{0}{\infty}\frac{1+\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{(2m+1)\varpi\pi}{2\omega}}-h^{-\frac{(2m+1)\varpi\pi}{2\omega}}\right]^2}}{1-\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{(2m+1)\varpi\pi}{2\omega}}+h^{-\frac{(2m+1)\varpi\pi}{2\omega}}\right]^2}},\tag{188}\]
\[f\alpha=\cos\left(\frac{\alpha\pi}{\omega}\right)\Prod{m}{1}{\infty}\frac{1-\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{m\varpi\pi}{\omega}}+h^{-\frac{m\varpi\pi}{\omega}}\right]^2}}{1-\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{(2m-1)\varpi\pi}{2\omega}}+h^{-\frac{(2m-1)\varpi\pi}{2\omega}}\right]^2}}.\tag{189}\]

\Head{32.}
Considérons maintenant les formules (160), (161), (162). On a
\[\Sum{\mu}{0}{\infty}(-1)^\mu\frac{(2\mu+1)\pi}{y^2+(\mu+\frac{1}{2})^2\pi^2}=\frac{2}{h^y+h^{-y}},\]
donc, en faisant
\[y=[\alpha\pm(m+\frac{1}{2})\omega]\frac{\pi}{\varpi}:\]
\[\Sum{\mu}{0}{\infty}(-1)^\mu\frac{(2\mu+1)\varpi}{[\alpha\pm(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}=\frac{2\pi}{\varpi}\cdot\frac{1}{h^{(\alpha\pm(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}+h^{-(\alpha\pm(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}}.\] \NFolio{I}{348}En vertu de cette formule il est aisé de voir que les expressions (153), (162) de \(\varphi\alpha\) et \(F\alpha\) deviendront
\[\begin{aligned} &\varphi\alpha=\\ &\frac{2}{ec}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}(-1)^m\left\{\frac{1}{h^{(\alpha-(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}+h^{-(\alpha-(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}}-\frac{1}{h^{(\alpha+(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}+h^{-(\alpha+(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}}\right\}, \end{aligned}\tag{190}\]
\[\begin{aligned} &F\alpha=\\ &\frac{2}{c}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}\left\{\frac{1}{h^{(\alpha-(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}+h^{-(\alpha-(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}}+\frac{1}{h^{(\alpha+(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}+h^{-(\alpha+(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}}\right\}. \end{aligned}\tag{191}\]

Les expressions précédentes de \(\varphi\alpha\), \(F\alpha\), peuvent être mises encore sous beaucoup d'autres formes; je vais rappeler les plus remarquables. D'abord en réunissant les termes du second membre, on trouvera
\[\varphi\alpha=\frac{2}{ec}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}(-1)^m\frac{\left[h^{\frac{\alpha\pi}{\varpi}}-h^{-\frac{\alpha\pi}{\varpi}}\right]\left[h^{(m+\frac{1}{2})\frac{\omega\pi}{\varpi}}-h^{-(m+\frac{1}{2})\frac{\omega\pi}{\varpi}}\right]}{h^{\frac{2\alpha\pi}{\varpi}}+h^{-\frac{2\alpha\pi}{\varpi}}+h^{(2m+1)\frac{\omega\pi}{\varpi}}+h^{-(2m+1)\frac{\omega\pi}{\varpi}}},\tag{192}\]
\[F\alpha=\frac{2}{c}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}\left\{\frac{\left[h^{\frac{\alpha\pi}{\varpi}}+h^{-\frac{\alpha\pi}{\varpi}}\right]\left[h^{(m+\frac{1}{2})\frac{\omega\pi}{\varpi}}+h^{-(m+\frac{1}{2})\frac{\omega\pi}{\varpi}}\right]}{h^{\frac{2\alpha\pi}{\varpi}}+h^{-\frac{2\alpha\pi}{\varpi}}+h^{(2m+1)\frac{\omega\pi}{\varpi}}+h^{-(2m+1)\frac{\omega\pi}{\varpi}}}\right\}.\tag{193}\]
Si, pour abréger, on suppose
\[h^{\frac{\alpha\pi}{\varpi}}=\varepsilon\quad\text{et}\quad h^{\frac{\omega\pi}{\varpi}}=r^2,\tag{194}\]
ces formules, en développant le second membre, deviendront
\[\begin{aligned} &\varphi\alpha=\\ &\frac{2}{ec}\frac{\pi}{\varpi}\left(\varepsilon-\frac{1}{\varepsilon}\right)\left\{\frac{r-\frac{1}{r}}{r^2+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^2}}-\frac{r^3-\frac{1}{r^3}}{r^6+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^6}}+\frac{r^5-\frac{1}{r^5}}{r^{10}+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^{10}}}-\cdots\right\}, \end{aligned}\tag{195}\]
\[\begin{aligned} &F\alpha=\\ &\frac{2}{c}\frac{\pi}{\varpi}\left(\varepsilon+\frac{1}{\varepsilon}\right)\left\{\frac{r+\frac{1}{r}}{r^2+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^2}}+\frac{r^3+\frac{1}{r^3}}{r^6+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^6}}+\frac{r^5+\frac{1}{r^5}}{r^{10}+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^{10}}}+\cdots\right\}, \end{aligned}\tag{196}\]

En mettant \(\alpha i\) au lieu de \(\alpha\) dans les formules (192), (193), en changeant ensuite \(c\) en \(e\) et \(e\) en \(c\), et remarquant que les quantités \NFolio{I}{349}\[\omega,\quad\varpi,\quad\varphi(\alpha i),\quad F(\alpha i),\quad h^{\alpha i\frac{\pi}{\varpi}}-h^{-\alpha i\frac{\pi}{\varpi}},\quad h^{\alpha i\frac{\pi}{\varpi}}+h^{-\alpha i\frac{\pi}{\varpi}},\]
se changeront respectivement en
\[\varpi,\quad\omega,\quad i\varphi(\alpha),\quad f\alpha,\quad 2i.\sin\alpha\frac{\pi}{\omega},\quad 2\cos\alpha\frac{\pi}{\omega},\]
il viendra
\[\varphi\alpha=\frac{4}{ec}\frac{\pi}{\omega}\Sum{m}{0}{\infty}(-1)^m\left\{\frac{\sin\frac{\alpha\pi}{\omega}\cdot\left[h^{(m+\frac{1}{2})\frac{\varpi\pi}{\omega}}-h^{-(m+\frac{1}{2})\frac{\varpi\pi}{\omega}}\right]}{h^{(2m+1)\frac{\varpi\pi}{\omega}}+2\cos2\alpha\frac{\pi}{\omega}+h^{-(2m+1)\frac{\varpi\pi}{\omega}}}\right\},\tag{197}\]
\[f\alpha=\frac{4}{e}\frac{\pi}{\omega}\Sum{m}{0}{\infty}\left\{\frac{\cos\frac{\alpha\pi}{\omega}\cdot\left[h^{(m+\frac{1}{2})\frac{\varpi\pi}{\omega}}+h^{-(m+\frac{1}{2})\frac{\varpi\pi}{\omega}}\right]}{h^{(2m+1)\frac{\varpi\pi}{\omega}}+2\cos2\alpha\frac{\pi}{\omega}+h^{-(2m+1)\frac{\varpi\pi}{\omega}}}\right\}.\tag{198}\]

En faisant pour abréger
\[h^{\frac{\varpi\pi}{2\omega}}=\varrho,\tag{199}\]
et en développant, on obtiendra
\[\begin{aligned} &\varphi\left(\alpha\frac{\omega}{2}\right)=\\ &\frac{4}{ec}\frac{\pi}{\omega}\sin\left(\alpha\frac{\pi}{2}\right)\left\{\frac{\varrho-\frac{1}{\varrho}}{\varrho^2+2\cos(\alpha\pi)+\frac{1}{\varrho^2}}-\frac{\varrho^3-\frac{1}{\varrho^3}}{\varrho^6+2\cos(\alpha\pi)+\frac{1}{\varrho^6}}+\frac{\varrho^5-\frac{1}{\varrho^5}}{\varrho^{10}+2\cos(\alpha\pi)+\frac{1}{\varrho^{10}}}-\cdots\right\}, \end{aligned}\tag{200}\]
\[\begin{aligned} &f\left(\alpha\frac{\omega}{2}\right)=\\ &\frac{4}{e}\frac{\pi}{\omega}\cos\left(\alpha\frac{\pi}{2}\right)\left\{\frac{\varrho+\frac{1}{\varrho}}{\varrho^2+2\cos(\alpha\pi)+\frac{1}{\varrho^2}}+\frac{\varrho^3+\frac{1}{\varrho^3}}{\varrho^6+2\cos(\alpha\pi)+\frac{1}{\varrho^6}}+\frac{\varrho^5+\frac{1}{\varrho^5}}{\varrho^{10}+2\cos(\alpha\pi)+\frac{1}{\varrho^{10}}}+\cdots\right\}. \end{aligned}\tag{201}\]

En substituant dans les formules (190), (191) au lieu de \(h^{\alpha\frac{\pi}{\varpi}}\) et \(h^{\frac{\omega\pi}{2\varpi}}\) leurs valeurs \(\varepsilon\) et \(r\), il viendra
\[\varphi\alpha=\frac{2}{ec}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}(-1)^m\left(\frac{1}{\varepsilon r^{-(2m+1)}+\varepsilon^{-1}r^{2m+1}}-\frac{1}{\varepsilon r^{2m+1}+\varepsilon^{-1}r^{-(2m+1)}}\right),\tag{202}\]
\[F\alpha=\frac{2}{c}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}\left(\frac{1}{\varepsilon r^{-2m-1}+\varepsilon^{-1}r^{2m+1}}+\frac{1}{\varepsilon r^{2m+1}+\varepsilon^{-1}r^{-2m-1}}\right).\tag{203}\]

En supposant maintenant \(\alpha<\frac{\omega}{2}\), on aura \NFolio{I}{350}\[\begin{gathered} \frac{1}{\varepsilon r^{-2m-1}+\varepsilon^{-1}r^{2m+1}}=\frac{\varepsilon r^{-2m-1}}{1+\varepsilon^2r^{-4m-2}}=\varepsilon r^{-2m-1}-\varepsilon^3r^{-6m-3}+\varepsilon^5r^{-10m-5}-\cdots,\\ \frac{1}{\varepsilon r^{2m+1}+\varepsilon^{-1}r^{-2m-1}}=\frac{\varepsilon^{-1}r^{-2m-1}}{1+\varepsilon^{-2}r^{-4m-2}}=\varepsilon^{-1}r^{-2m-1}-\varepsilon^{-3}r^{-6m-3}+\varepsilon^{-5}r^{-10m-5}-\cdots, \end{gathered}\]
donc
\[\begin{aligned} \varphi\alpha&=\frac{2}{ec}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}(-1)^m[(\varepsilon-\varepsilon^{-1})r^{-2m-1}-(\varepsilon^3-\varepsilon^{-3})r^{-6m-3}+(\varepsilon^5-\varepsilon^{-5})r^{-10m-5}-\cdots)\Sic{D0189}\\ &=\frac{2}{ec}\frac{\pi}{\varpi}\left[(\varepsilon-\varepsilon^{-1})\Sum{m}{0}{\infty}(-1)^mr^{-2m-1}-(\varepsilon^3-\varepsilon^{-3})\Sum{m}{0}{\infty}(-1)^mr^{-6m-3}+\cdots\right]. \end{aligned}\]
Or
\[\begin{gathered} \Sum{m}{0}{\infty}(-1)^mr^{-2m-1}=r^{-1}-r^{-3}+r^{-5}-\cdots=\frac{r^{-1}}{1+r^{-2}}=\frac{r}{r^2+1},\\ \Sum{m}{0}{\infty}(-1)^mr^{-6m-3}=r^{-3}-r^{-9}+r^{-15}-\cdots=\frac{r^{-3}}{1+r^{-6}}=\frac{r^3}{r^6+1},\quad\text{etc.}, \end{gathered}\]
donc
\[\varphi\alpha=\frac{2}{ec}\frac{\pi}{\varpi}\left(\frac{\varepsilon-\varepsilon^{-1}}{r+r^{-1}}-\frac{\varepsilon^3-\varepsilon^{-3}}{r^3+r^{-3}}+\frac{\varepsilon^5-\varepsilon^{-5}}{r^5+r^{-5}}-\cdots\right).\tag{204}\]
De la même manière on trouvera
\[F\alpha=\frac{2}{c}\frac{\pi}{\varpi}\left(\frac{\varepsilon+\varepsilon^{-1}}{r-r^{-1}}-\frac{\varepsilon^3+\varepsilon^{-3}}{r^3-r^{-3}}+\frac{\varepsilon^5+\varepsilon^{-5}}{r^5-r^{-5}}-\cdots\right).\tag{205}\]
En mettant \(\alpha\frac{\varpi}{2}i\) au lieu de \(\alpha\), et changeant ensuite \(e\) en \(c\) et \(c\) en \(e\),
\[\omega,\quad\varpi,\quad\varphi\left(\alpha\frac{\varpi}{2}i\right),\quad F\left(\alpha\frac{\varpi}{2}i\right),\quad r,\quad\varepsilon^m+\varepsilon^{-m},\quad\varepsilon^m-\varepsilon^{-m}\]
se changent en
\[\varpi,\quad\omega,\quad i\varphi\left(\alpha\frac{\varpi\Sic{M0192}}{2}\right),\quad f\left(\alpha\frac{\omega}{2}\right),\quad\varrho,\quad 2\cos\left(m\alpha\frac{\pi}{2}\right),\quad 2i\sin\left(m\alpha\frac{\pi}{2}\right);\]
donc
\[\varphi\left(\alpha\frac{\omega}{2}\right)=\frac{4}{ec}\frac{\pi}{\omega}\left\{\frac{\sin\left[\alpha\frac{\pi}{2}\right]}{\varrho+\frac{1}{\varrho}}-\frac{\sin\left[3\alpha\frac{\pi}{2}\right]}{\varrho^3+\frac{1}{\varrho^3}}+\frac{\sin\left[5\alpha\frac{\pi}{2}\right]}{\varrho^5+\frac{1}{\varrho^5}}-\cdots\right\},\tag{206}\]
\[f\left(\alpha\frac{\omega}{2}\right)=\frac{4}{e}\frac{\pi}{\omega}\left\{\frac{\cos\left[\alpha\frac{\pi}{2}\right]}{\varrho-\frac{1}{\varrho}}-\frac{\cos\left[3\alpha\frac{\pi}{2}\right]}{\varrho^3-\frac{1}{\varrho^3}}+\frac{\cos\left[5\alpha\frac{\pi}{2}\right]}{\varrho^5-\frac{1}{\varrho^5}}-\cdots\right\}.\tag{207}\]

Ces quatre dernières formules offrent des expressions très simples des fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\). Par différentiation ou intégration on peut en déduire une foule d'autres plus ou moins remarquables.

\NFolio{I}{351}\Head{33.}
Dans le cas où \(e=c\), les formules précédentes prennent une forme plus simple, à cause de la relation \(\omega=\varpi\), qui a lieu dans ce cas. Soit pour plus de simplicité \(e=c=1\). On a
\[r=h^{\frac{\omega\pi}{2\varpi}}=h^{\frac{\pi}{2}},\quad\varrho=h^{\frac{\varpi\pi}{2\omega}}=h^{\frac{\pi}{2}},\]
donc, en substituant, et faisant dans (204), (205) \(\alpha=\alpha\frac{\varpi}{2}\), il vient
\[\begin{aligned} \varphi\left(\alpha\frac{\omega}{2}\right)&=2\frac{\pi}{\omega}\left\{\frac{h^{\frac{\alpha\pi}{2}}-h^{-\frac{\alpha\pi}{2}}}{h^{\frac{\pi}{2}}+h^{-\frac{\pi}{2}}}-\frac{h^{\frac{3\alpha\pi}{2}}-h^{-\frac{3\alpha\pi}{2}}}{h^{\frac{3\pi}{2}}+h^{-\frac{3\pi}{2}}}+\frac{h^{\frac{5\alpha\pi}{2}}-h^{-\frac{5\alpha\pi}{2}}}{h^{\frac{5\pi}{2}}+h^{-\frac{5\pi}{2}}}-\cdots\right\},\\ F\left(\alpha\frac{\omega}{2}\right)&=2\frac{\pi}{\omega}\left\{\frac{h^{\frac{\alpha\pi}{2}}+h^{-\frac{\alpha\pi}{2}}}{h^{\frac{\pi}{2}}-h^{-\frac{\pi}{2}}}-\frac{h^{\frac{3\alpha\pi}{2}}+h^{-\frac{3\alpha\pi}{2}}}{h^{\frac{3\pi}{2}}-h^{-\frac{3\pi}{2}}}+\frac{h^{\frac{5\alpha\pi}{2}}+h^{-\frac{5\alpha\pi}{2}}}{h^{\frac{5\pi}{2}}-h^{-\frac{5\pi}{2}}}-\cdots\right\},\\ \varphi\left(\alpha\frac{\omega}{2}\right)&=\frac{4\pi}{\omega}\left\{\sin\left(\alpha\frac{\pi}{2}\right)\frac{h^{\frac{\pi}{2}}}{1+h^\pi}-\sin\left(3\alpha\frac{\pi}{2}\right)\frac{h^{3\frac{\pi}{2}}}{1+h^{3\pi}}+\sin\left(5\alpha\frac{\pi}{2}\right)\frac{h^{5\frac{\pi}{2}}}{1+h^{5\pi}}-\cdots\right\},\\ f\left(\alpha\frac{\omega}{2}\right)&=\frac{4\pi}{\omega}\left\{\cos\left(\alpha\frac{\pi}{2}\right)\frac{h^{\frac{\pi}{2}}}{h^\pi-1}-\cos\left(3\alpha\frac{\pi}{2}\right)\frac{h^{3\frac{\pi}{2}}}{h^{3\pi}-1}+\cos\left(5\alpha\frac{\pi}{2}\right)\frac{h^{5\frac{\pi}{2}}}{h^{5\pi}-1}-\cdots\right\}. \end{aligned}\]
Les fonctions \(\varphi\), \(f\), \(F\) sont déterminées par les équations
\[\begin{gathered} \alpha\frac{\omega}{2}=\int_0^x\frac{dx}{\sqrt{1-x^4}};\quad\frac{\omega}{2}=\int_0^1\frac{dx}{\sqrt{1-x^4}};\\ x=\varphi\left(\alpha\frac{\omega}{2}\right);\quad\sqrt{1-x^2}=f\left(\alpha\frac{\omega}{2}\right);\quad\sqrt{1+x^2}=F\left(\alpha\frac{\omega}{2}\right). \end{gathered}\]

Si dans les deux dernières formules on fait \(\alpha=0\), et qu'on remarque qu'alors la valeur de \(\frac{\varphi\left[\alpha\frac{\omega}{2}\right]}{\sin\left[\alpha\frac{\pi}{2}\right]}\) est égale à \(\frac{\omega}{\pi}\), et celle de \(\frac{\sin\left[m\alpha\frac{\pi}{2}\right]}{\sin\left[\alpha\frac{\pi}{2}\right]}\) égale à \(m\), on trouvera
\[\begin{gathered} \frac{\omega}{2}=2\pi\left\{\frac{h^{\frac{\pi}{2}}}{h^\pi-1}-\frac{h^{\frac{3\pi}{2}}}{h^{3\pi}-1}+\frac{h^{\frac{5\pi}{2}}}{h^{5\pi}-1}-\cdots\right\}=\int_0^1\frac{dx}{\sqrt{1-x^4}},\\ \frac{\omega^2}{4}=\pi^2\left\{\frac{h^{\frac{\pi}{2}}}{h^\pi+1}-3\frac{h^{\frac{3\pi}{2}}}{h^{3\pi}+1}+5\frac{h^{\frac{5\pi}{2}}}{h^{5\pi}+1}-\cdots\right\}=\left(\int_0^1\frac{dx}{\sqrt{1-x^4}}\right)^2. \end{gathered}\]

\NFolio{I}{352}\Head{\SecMark{I-16-s243}{§ VIII. Expression algébrique de la fonction φ(ω/n ) dans le cas où e=c=1. Application à la lemniscate*La première partie de ce mémoire contenant les sept premiers paragraphes a paru dans le deuxième tome du Journal für die reine und angewandte Mathematik, la seconde partie se trouve dans le troisième tome. Note des éditeurs..}§ VIII.}
\Head{\emph{Expression algébrique de la fonction \(\varphi\left(\frac{\omega}{n}\right)\) dans le cas où \(e=c=1\). Application à la lemniscate}\Fn{La première partie de ce mémoire contenant les sept premiers paragraphes a paru dans le deuxième tome du Journal für die reine und angewandte Mathematik, la seconde partie se trouve dans le troisième tome. \Right{Note des éditeurs.}}.}
\Head{34.}
Dans le cinquième paragraphe nous avons traité l'équation \(P_n=0\), d'où dépend la détermination des fonctions \(\varphi\left(\frac{\omega}{n}\right)\) et \(\varphi\left(\frac{\varpi i}{n}\right)\). Cette équation, prise dans toute sa généralité, ne paraît guère résoluble algébriquement pour des valeurs quelconques de \(e\) et \(c\); mais néanmoins il y a des cas particuliers, où on peut la résoudre complètement, et par suite obtenir des expressions algébriques des quantités \(\varphi\left(\frac{\omega}{n}\right)\) et \(\varphi\left(\frac{\varpi i}{n}\right)\) en fonction de \(e\) et \(c\). C'est ce qui arrive toujours, si \(\varphi\left(\frac{\varpi i}{n}\right)\) peut être exprimé rationnellement par \(\varphi\left(\frac{\omega}{n}\right)\) et des quantités connues, ce qui a lieu pour une infinité de valeurs de \(\frac{c}{e}\). Dans tous ces cas l'équation \(P_n=0\) peut être résolue par une seule et même méthode uniforme, qui est applicable à une infinité d'autres équations de tous les degrés. J'exposerai cette méthode dans un mémoire séparé, et je me contenterai pour le moment à considérer le cas le plus simple, et qui résulte de la supposition \(e=c=1\) et \(n=4\nu+1\). Dans ce cas on aura
\[\begin{gathered} \alpha=\int_0\frac{dx}{\sqrt{1-x^4}},\quad\text{où}\quad x=\varphi\alpha,\\ f\alpha=\sqrt{1-\varphi^2\alpha},\quad F\alpha=\sqrt{1+\varphi^2\alpha}. \end{gathered}\tag{208}\]
De même
\[\varphi(\alpha i)=i.\varphi\alpha,\tag{209}\]
ce qui se fait voir, en mettant \(xi\) au lieu de \(x\). Cette formule donne ensuite \NFolio{I}{353}\[f(\alpha i)=F\alpha;\quad F(\alpha i)=f\alpha.\tag{210}\]
Les deux quantités \(e\) et \(c\) étant égales entre elles, il est clair qu'il en sera de même des deux quantités que nous avons désignées par \(\omega\) et \(\varpi\). En effet on aura
\[\frac{\omega}{2}=\frac{\varpi}{2}=\int_0^1\frac{dx}{\sqrt{1-x^4}}.\tag{211}\]

\Head{35.}
En posant dans les formules (10) \(\beta i\) au lieu de \(\beta\), on en tirera, en ayant égard aux équations (209) et (210),
\[\left\{\begin{aligned} \varphi(\alpha+\beta i)&=\frac{\varphi\alpha.f\beta.F\beta+i.\varphi\beta.f\alpha.F\alpha}{1-\varphi^2\alpha.\varphi^2\beta},\\ f(\alpha+\beta i)&=\frac{f\alpha.F\beta-i.\varphi\alpha.\varphi\beta.F\alpha.f\beta}{1-\varphi^2\alpha.\varphi^2\beta},\\ F(\alpha+\beta i)&=\frac{F\alpha.f\beta+i.\varphi\alpha.\varphi\beta.f\alpha.F\beta}{1-\varphi^2\alpha.\varphi^2\beta}. \end{aligned}\right.\tag{212}\]

Donc, pour trouver les fonctions \(\varphi\), \(f\), \(F\) pour une valeur imaginaire quelconque de la variable, il suffira d'en connaître les valeurs pour des valeurs réelles.

En supposant \(\alpha=m\delta\), \(\beta=\mu\delta\), on voit que \(\varphi(m+\mu i)\delta\), \(f(m+\mu i)\delta\), \(F(m+\mu i)\delta\) pourront être exprimés rationnellement par les six fonctions suivantes:
\[\begin{gathered} \varphi(m\delta),\quad\varphi(\mu\delta),\quad f(m\delta),\\ f(\mu\delta),\quad F(m\delta),\quad F(\mu\delta), \end{gathered}\]
et par suite aussi par des fonctions rationnelles des trois fonctions \(\varphi\delta\), \(f\delta\), \(F\delta\), si \(m\) et \(\mu\) sont des nombres entiers. En suivant ce développement, on voit également, et sans peine, que dans le cas où \(m+\mu\) est un nombre impair, on aura
\[\varphi(m+\mu i)\delta=\varphi\delta.T,\]
où \(T\) est une fonction rationnelle de \((\varphi\delta)^2\), \((f\delta)^2\), \((F\delta)^2\), c'est-à-dire de \((\varphi\delta)^2\). Donc en faisant \(\varphi\delta=x\), on aura
\[\varphi(m+\mu i)\delta=x.\psi(x^2).\]

\NFolio{I}{354}En changeant \(\delta\) en \(\delta i\), \(\varphi\delta\) se changera en \(\varphi(\delta i)=i.\varphi\delta=ix\), et la fonction \(\varphi(m+\mu i)\delta\) en \(i\varphi(m+\mu i)\delta\), donc
\[\varphi(m+\mu i)\delta=x.\psi(-x^2);\]
par conséquent on doit avoir \(\psi(-x^2)=\psi(x^2)\), ce qui fait voir que la fonction \(\psi(x^2)\) ne contient que des puissances de la forme \(x^{4n}\). Donc on aura
\[\varphi(m+\mu i)\delta=x.T,\tag{213}\]
où \(T\) est une fonction rationnelle de \(x^4\).

Cherchons par exemple l'expression de \(\varphi(2+i)\delta\) en \(x\). On a d'après les formules (212), en faisant \(\alpha=2\delta\) et \(\beta=\delta\),
\[\varphi(2+i)\delta=\frac{\varphi(2\delta).f\delta.F\delta+i\varphi\delta.f(2\delta).F(2\delta)}{1-(\varphi2\delta)^2.\varphi^2\delta}.\]
Or les formules (10) donnent
\[\varphi(2\delta)=\frac{2\varphi\delta.f\delta.F\delta}{1+(\varphi\delta)^4};\quad f(2\delta)=\frac{(f\delta)^2-(\varphi\delta)^2.(F\delta)^2}{1+(\varphi\delta)^4};\quad F(2\delta)=\frac{(F\delta)^2+(\varphi\delta)^2.(f\delta)^2}{1+(\varphi\delta)^4};\]
c'est-à-dire, en remarquant que \(\varphi\delta=x\), \(f\delta=\sqrt{1-x^2}\) et \(F\delta=\sqrt{1+x^2}\),
\[\varphi(2\delta)=\frac{2x\sqrt{1-x^4}}{1+x^4};\quad f(2\delta)=\frac{1-2x^2-x^4}{1+x^4};\quad F(2\delta)=\frac{1+2x^2-x^4}{1+x^4}.\]
En substituant ces valeurs et en réduisant, il viendra
\[\varphi(2+i)\delta=x\frac{2-2x^8+i(1-6x^4+x^8)}{1-2x^4+5x^8}=xi\frac{1-2i-x^4}{1-(1-2i)x^4}.\tag{215}\]

\Head{\emph{Expression algébrique de \(\varphi\left(\frac{\omega}{4\nu+1}\right)\).}}
\Head{36.}
On peut, comme on sait, décomposer le nombre \(4\nu+1\) en deux carrés. Donc on peut supposer
\[\alpha^2+\beta^2=4\nu+1=(\alpha+\beta i)(\alpha-\beta i).\]
Nous chercherons d'abord la valeur de \(\varphi\left(\frac{\omega}{\alpha+\beta i}\right)\); car celle-ci étant trouvée, on en tirera facilement la valeur de \(\varphi\left(\frac{\omega}{4\nu+1}\right)\).

\NFolio{I}{355}La somme des deux carrés \(\alpha^2\) et \(\beta^2\) étant impaire, l'un des nombres \(\alpha\) et \(\beta\) sera pair et l'autre impair. Donc la somme \(\alpha+\beta\) est impaire. Donc en vertu de la formule (213), on aura
\[\varphi(\alpha+\beta i)\delta=x\frac{T}{S},\tag{216}\]
où \(T\) et \(S\) sont des fonctions entières de \(x^4=(\varphi\delta)^4\). En supposant \(\delta=\frac{\omega}{\alpha+\beta i}\), le premier membre de l'équation (216) se réduit à zéro, et par conséquent \(x=\varphi\left(\frac{\omega}{\alpha+\beta i}\right)\) sera une racine de l'équation
\[T=0.\tag{217}\]
Donc on aura la valeur de \(\varphi\left(\frac{\omega}{\alpha+\beta i}\right)\) au moyen de la résolution de cette équation.

D'abord on peut trouver toutes les racines de l'équation \(T=0\) à l'aide de la fonction \(\varphi\) de la manière suivante. Si \(T=0\), on doit avoir
\[\varphi(\alpha+\beta i)\delta=0,\]
d'où l'on tire, en vertu de (27),
\[(\alpha+\beta i)\delta=m\omega+\mu\varpi i=(m+\mu i)\omega,\]
et de là
\[\delta=\frac{m+\mu i}{\alpha+\beta i}\omega\]
et
\[x=\varphi\left(\frac{m+\mu i}{\alpha+\beta i}\omega\right).\tag{218}\]
Dans cette expression sont conséquemment contenues toutes les racines de l'équation \(T=0\). On les trouvera en donnant à \(m\) et \(\mu\) toutes les valeurs entières depuis \(-\infty\) jusqu'à \(+\infty\).

Or je dis que les valeurs de \(x\) qui sont différentes entre elles peuvent être représentées par la formule
\[x=\varphi\left(\frac{\varrho\omega}{\alpha+\beta i}\right),\tag{218'}\]
où \(\varrho\) a toutes les valeurs entières depuis \(-\frac{\alpha^2+\beta^2-1}{2}\) jusqu'à \(+\frac{\alpha^2+\beta^2-1}{2}\). Pour le démontrer, soient \(\lambda\) et \(\lambda'\) deux nombres entiers qui satisfont à l'équation indéterminée
\[\alpha.\lambda'-\beta.\lambda=1;\] \NFolio{I}{356}soit de plus \(t\) un nombre entier indéterminé, et faisons
\[k=\mu\lambda+t\alpha,\quad k'=-\mu\lambda'-t\beta;\]
on en déduira sans peine
\[\mu+\beta k+\alpha k'=0,\]
et si l'on fait
\[\varrho=m+\alpha k-\beta k',\]
on vérifiera aisément l'équation
\[\frac{m+\mu i}{\alpha+\beta i}=\frac{\varrho}{\alpha+\beta i}-k-k'i.\]
De là on tire
\[\varphi\left(\frac{m+\mu i}{\alpha+\beta i}\omega\right)=\varphi\left(\frac{\varrho\omega}{\alpha+\beta i}-k\omega-k'\omega i\right)\]
or d'après la relation (22) le second membre se réduit à
\[(-1)^{-k-k'}\varphi\left(\frac{\varrho\omega}{\alpha+\beta i}\right);\]
donc
\[\varphi\left(\frac{m+\mu i}{\alpha+\beta i}\omega\right)=(-1)^{-k-k'}\varphi\left(\frac{\varrho\omega}{\alpha+\beta i}\right)=\varphi\left(\frac{\pm\varrho\omega}{\alpha+\beta i}\right).\]
Maintenant l'expression de \(\varrho\) deviendra, en y substituant les valeurs de \(k\) et \(k'\),
\[\varrho=m+\mu(\lambda\alpha+\lambda'\beta)+t(\alpha^2+\beta^2),\]
d'où l'on voit qu'on peut prendre \(t\) tel que la valeur de \(\varrho\), positive ou négative, soit inférieure à \(\frac{\alpha^2+\beta^2}{2}\). Donc etc.

Toutes les racines de l'équation \(T=0\) seront représentées par la formule (218'); or toutes ces racines sont différentes entre elles. En effet si l'on avait par exemple
\[\varphi\left(\frac{\varrho\omega}{\alpha+\beta i}\right)=\varphi\left(\frac{\varrho'\omega}{\alpha+\beta i}\right),\]
on aurait d'après la formule (31), (en remarquant que \(\varpi=\omega\))
\[\frac{\varrho\omega}{\alpha+\beta i}=(-1)^{m+n}\frac{\varrho'\omega}{\alpha+\beta i}+(m+ni)\omega,\]
d'où l'on tire
\[\alpha n+\beta m=0;\quad \varrho=(-1)^{m+n}\varrho'+\alpha m-\beta n.\] \NFolio{I}{357}La première de ces équations donne \(n=-\beta t\); \(m=\alpha t\), où \(t\) est un entier indéterminé. En vertu de ces relations, l'expression de \(\varrho\) deviendrait
\[\varrho=(-1)^{m+n}\varrho'+(\alpha^2+\beta^2)t,\]
d'où l'on tire
\[\frac{\varrho\pm\varrho'}{\alpha^2+\beta^2}=t,\]
ce qui est impossible, car on remarquera que \(\varrho\), \(\varrho'\) sont tous deux inférieurs à \(\frac{\alpha^2+\beta^2}{2}\). Donc les racines différentes entre elles de l'équation \(T=0\) sont au nombre de \(\frac{\alpha^2+\beta^2-1}{2}\)\Sic{M0195}. Il faut voir encore, si l'équation en question a des racines égales. En différentiant l'équation (216) on en tirera, en remarquant que \(d\varphi\alpha=d\alpha.f\alpha.F\alpha\),
\[\begin{aligned}(\alpha+\beta i).f(\alpha+\beta i)\delta.F(\alpha+\beta i)\delta.S+\left(\frac{dS}{d\delta}\right)\cdot\varphi(\alpha+\beta i)\delta&\\=x\frac{dT}{dx}\cdot f\delta.F\delta+T.f\delta.F\delta.&\end{aligned}\]
Si maintenant \(T\) a des facteurs égaux, il faut que \(T\) et \(\frac{dT}{dx}\) soient égaux à zéro en même temps; donc l'équation précédente donnera
\[S.f(\alpha+\beta i)\delta.F(\alpha+\beta i)\delta=0;\]
or on a \(\varphi(\alpha+\beta i)\delta=0\), donc \(f(\alpha+\beta i)\delta=\pm 1=F(\alpha+\beta i)\delta\), et par conséquent
\[S=0,\]
ce qui est impossible, car nous supposons, ce qui est permis, que \(T\) et \(S\) n'aient point de facteurs communs. Par là on voit que l'équation
\[T=0\]
est du degré \(\alpha^2+\beta^2-1\) par rapport à \(x\), et aura pour racines les quantités:
\[\pm\varphi\left(\frac{\omega}{\alpha+\beta i}\right),\quad \pm\varphi\left(\frac{2\omega}{\alpha+\beta i}\right),\cdots\pm\varphi\left(\frac{\alpha^2+\beta^2-1}{2}\cdot\frac{\omega}{\alpha+\beta i}\right).\]
En faisant \(x^2=r\), on aura une équation
\[R=0\tag{219}\]
du degré \(\frac{\alpha^2+\beta^2-1}{2}=2\nu\), dont les racines seront \NFolio{I}{358}\[\varphi^2(\delta), \varphi^2(2\delta), \varphi^2(3\delta)\ldots\varphi^2(2\nu\delta),\tag{220}\]
où pour abréger on a supposé \(\delta=\frac{\omega}{\alpha+\beta i}\)

Cela posé, on peut aisément résoudre l'équation \(R=0\), à l'aide de la méthode de M. \emph{Gauss}.

Soit \(\varepsilon\) une racine primitive de \(\alpha^2+\beta^2\), je dis qu'on peut exprimer les racines comme il suit:
\[\varphi^2(\delta), \varphi^2(\varepsilon\delta), \varphi^2(\varepsilon^2\delta), \varphi^2(\varepsilon^3\delta)\ldots\varphi^2(\varepsilon^{2\nu-1}\delta).\tag{221}\]
En effet, en faisant
\[\varepsilon^m=\pm a_m+t(\alpha^2+\beta^2),\tag{222}\]
où \(a_m\) est moindre que \(\frac{\alpha^2+\beta^2}{2}\), on aura
\[\varphi(\varepsilon^m\delta)=\varphi\left(\pm a_m\delta+\frac{t(\alpha^2+\beta^2)}{\alpha+\beta i}\omega\right)=\varphi[\pm a_m\delta+t(\alpha-\beta i)\omega],\]
ou, en vertu de la formule (22),
\[\varphi(\varepsilon^m\delta)=\pm\varphi(a_m\delta),\]
et par suite
\[\varphi^2(\varepsilon^m\delta)=\varphi^2(a_m\delta).\]
Je dis maintenant que tous les nombres \(1\), \(a_1\), \(a_2\), \(a_3,\ldots a_{2\nu-1}\) sont inégaux entre eux. En effet soit par exemple \(a_m=a_n\), on aura
\[\varepsilon^n=\pm a_m+t'(\alpha^2+\beta^2).\tag{223}\]
Des deux équations (222) et (223) on tire, en éliminant \(a_m\),
\[\frac{\varepsilon^m\pm\varepsilon^n}{\alpha^2+\beta^2}=\text{un nombre entier}.\]
Donc en multipliant par \(\varepsilon^m\mp\varepsilon^n\), on trouve que \(\frac{\varepsilon^{2m}-\varepsilon^{2n}}{\alpha^2+\beta^2}\) est entier, et par suite \(\frac{\varepsilon^{2m-2n}-1}{\alpha^2+\beta^2}\), ce qui est impossible, car \(\varepsilon\) est une racine primitive de \(\alpha^2+\beta^2\), et \(2m-2n\) est moindre que \(\alpha^2+\beta^2-1\). Donc les \(2\nu\) nombres \(1\), \(a\Sic{XI_358}\), etc. sont différens entre eux, et par conséquent, pris dans un ordre différent, ils sont les mêmes que les suivans:
\[1, 2, 3, 4\ldots 2\nu-1\Sic{M0197}.\]
On voit par la formule \(\varphi^2(\varepsilon^m\delta)=\varphi^2(a_m\delta)\), que les quantités (220) et (221) coïncident, mais dans un ordre différent.

\NFolio{I}{359}Maintenant on pourra résoudre l'équation \(R=0\) exactement de la même manière que l'équation (106). On trouvera (116)
\[\begin{aligned}\varphi^2(\varepsilon^m\delta)=\frac{1}{2\nu}\Bigl(+A+\theta^{-m}.v^{\frac{1}{2\nu}}+s_2\theta^{-2m}.v^{\frac{2}{2\nu}}+\cdots&\\+s_{2\nu-1}\theta^{-(2\nu-1)m}.v^{\frac{2\nu-1}{2\nu}}\Bigr),&\end{aligned}\tag{224}\]
où \(\theta\) est une racine imaginaire de l'équation \(\theta^{2\nu}-1=0\), et \(v\), \(s_2\), \(s_3,\ldots s_{2\nu-1}\), \(A\) seront déterminés par les expressions
\[\begin{aligned}v&=[\varphi^2(\delta)+\theta.\varphi^2(\varepsilon\delta)+\theta^2.\varphi^2(\varepsilon^2\delta)+\cdots+\theta^{2\nu-1}.\varphi^2(\varepsilon^{2\nu-1}\delta)]^{2\nu},\\s_k&=\frac{\varphi^2(\delta)+\theta^k.\varphi^2(\varepsilon\delta)+\theta^{2k}.\varphi^2(\varepsilon^2\delta)+\cdots+\theta^{(2\nu-1)k}.\varphi^2(\varepsilon^{2\nu-1}\delta)}{[\varphi^2(\delta)+\theta.\varphi^2(\varepsilon\delta)+\theta^2\varphi^2(\varepsilon^2\delta)+\cdots+\theta^{2\nu-1}.\varphi^2(\varepsilon^{2\nu-1}\delta)]^k}.\Sic{M0198}\\A&=\varphi^2(\delta)+\varphi^2(\varepsilon\delta)+\varphi^2(\varepsilon^2\delta)+\cdots+\varphi^2(\varepsilon^{2\nu-1}\delta),\end{aligned}\]
qui, par le procédé p. 312, 313, 314, peuvent être exprimées \emph{rationnellement} par les coefficiens de l'équation \(R=0\), qui seront de la forme \(A+Bi\), où \(A\) et \(B\) sont des nombres rationnels. Donc la formule (224) donne l'expression algébrique de toutes les racines de l'équation \(R=0\), et par conséquent les valeurs des fonctions
\[\varphi\left(\frac{\omega}{\alpha+\beta i}\right),\quad \varphi\left(\frac{2\omega}{\alpha+\beta i}\right),\cdots\varphi\left(\frac{(2\nu-1)\omega}{\alpha+\beta i}\right),\quad \varphi\left(\frac{2\nu\omega}{\alpha+\beta i}\right).\]

\Head{37.}
Ayant trouvé par ce qui précède la valeur de \(\varphi\left(\frac{m\omega}{\alpha+\beta i}\right)\), on en tirera celle de la fonction
\[\varphi\left(\frac{\omega}{\alpha^2+\beta^2}\right)=\varphi\left(\frac{\omega}{4\nu+1}\right),\]
comme il suit. La valeur de \(\varphi\left(\frac{m\omega}{\alpha+\beta i}\right)\) donnera celle de \(\varphi\left(\frac{m\omega}{\alpha-\beta i}\right)\) en changeant seulement \(i\) en \(-i\). De là on tire la valeur de \(\varphi\left(\frac{m\omega}{\alpha+\beta i}+\frac{m\omega}{\alpha-\beta i}\right)\) par la formule (10), savoir
\[\begin{aligned}&\varphi\left(\frac{m\omega}{\alpha+\beta i}+\frac{m\omega}{\alpha-\beta i}\right)\\&\quad=\frac{\varphi\left(\frac{m\omega}{a\Sic{U0200}+\beta i}\right)\sqrt{1-\varphi^4\left(\frac{m\omega}{\alpha-\beta i}\right)}+\varphi\left(\frac{m\omega}{\alpha-\beta i}\right)\cdot\sqrt{1-\varphi^4\left(\frac{m\omega}{\alpha+\beta i}\right)}}{1+\varphi^2\left(\frac{m\omega}{\alpha+\beta i}\right)\cdot\varphi^2\left(\frac{m\omega}{\alpha-\beta i}\right)};\end{aligned}\tag{226}\] \NFolio{I}{360}or
\[\frac{m\omega}{\alpha+\beta i}+\frac{m\omega}{\alpha-\beta i}=\frac{2m\alpha\omega}{\alpha^2+\beta^2}=\frac{2m\alpha\omega}{4\nu+1},\]
donc on aura la valeur de la fonction
\[\varphi\left(\frac{2m\alpha\omega}{4\nu+1}\right).\]

Maintenant pour avoir la valeur de \(\varphi\left(\frac{n\omega}{4\nu+1}\right)\), où \(n\) a une valeur déterminée quelconque, il suffit de déterminer \(m\) et \(t\) de la manière que
\[n=2m\alpha-(4\nu+1)t,\]
ce qui est toujours possible, en remarquant que les deux nombres \(2\alpha\) et \(4\nu+1\) sont premiers entre eux; car alors on obtiendra
\[\varphi\left(\frac{2m\alpha\omega}{4\nu+1}\right)=\varphi\left(\frac{n\omega}{4\nu+1}+t\omega\right)=(-1)^t\varphi\left(\frac{n\omega}{4\nu+1}\right).\]
En posant par exemple \(n=1\), on aura la valeur de \(\varphi\left(\frac{\omega}{4\nu+1}\right)\).

\Head{38.}
Le cas, où \(4\nu+1\) a la forme \(1+2^n\), est le plus remarquable; car alors l'expression de \(\varphi\left(\frac{\omega}{4\nu+1}\right)\) ne contient que des racines carrées. En effet on a dans ce cas \(2\nu=2^{n-1}\), et par suite la formule (224) fait voir qu'on peut déduire \(\varphi(\varepsilon^m\delta)\) de \(\theta\) et \(v\), en extrayant seulement des racines carrées. Or \(v\) est une fonction rationnelle de \(\theta\) et de \(\sqrt{-1}\), et \(\theta\) est déterminée par l'équation \(\theta^{2^{n-1}}=1\), d'où l'on tire \(\theta\) par des racines carrées; donc on trouve aussi \(v\) et la fonction
\[\varphi(\varepsilon^m\delta)=\varphi\left(\frac{a_m\omega}{\alpha+\beta i}\right).\]
Connaissant de cette manière \(\varphi\left(\frac{m\omega}{\alpha+\beta i}\right)\), on aura de même \(\varphi\left(\frac{m\omega}{\alpha-\beta i}\right)\) et de là, par la formule (226) la valeur de \(\varphi\left(\frac{n\omega}{\alpha^2+\beta^2}\right)=\varphi\left(\frac{n\omega}{4\nu+1}\right)\), en extrayant des racines carrées.

\NFolio{I}{361}\Head{39.}
Un autre cas, où la valeur de \(\varphi\left(\frac{m\omega}{n}\right)\) peut être déterminée par des racines carrées est celui où \(n\) est une puissance de 2, comme nous l'avons vu n\textsuperscript{o} 13. Donc on connaît la fonction \(\varphi\left(\frac{m\omega}{2^n}\right)\), et l'on connaît de même la fonction \(\varphi\left(\frac{m\omega}{1+2^n}\right)\) si \(1+2^n\) est un nombre premier.

Soient maintenant \(1+2^n\), \(1+2^{n_1}\)\Sic{L09}, \(1+2^{n_2},\ldots 1+2^{n_\mu}\) plusieurs nombres premiers, on connaît les fonctions
\[\varphi\left(\frac{m\omega}{2^n}\right),\quad \varphi\left(\frac{m_1\omega}{1+2^{n_1}}\right),\quad \varphi\left(\frac{m_2\omega}{1+2^{n_2}}\right),\cdots\varphi\left(\frac{m_\mu\omega}{1+2^{n_\mu}}\right),\]
et par suite la fonction
\[\begin{aligned}\varphi\left(\frac{m}{2^n}+\frac{m_1}{1+2^{n_1}}+\frac{m_2}{1+2^{n_2}}+\cdots+\frac{m_\mu}{1+2^{n_\mu}}\right)\omega&\\=\varphi\left(\frac{m'\omega}{2^n(1+2^{n_1})(1+2^{n_2})\cdots(1+2^{n_\mu})}\right),&\end{aligned}\]
où \(m'\) est un nombre entier, qui, à cause des indéterminées \(m\), \(m_1\), \(m_2,\ldots m_\mu\) peut avoir une valeur quelconque. On peut donc établir le théorème suivant: ”La valeur de la fonction \(\varphi\left(\frac{m\omega}{n}\right)\) peut être exprimée par \emph{des racines carrées} toutes les fois que \(n\) est un nombre de la forme \(2^n\) ou un nombre premier de la forme \(1+2^n\), ou même un produit de plusieurs nombres de ces deux formes.”

\Head{40.}
\FigLemniscate
En appliquant ce qui précède à la lemniscate, on parviendra au théorème énoncé n\textsuperscript{o} 22.

Soit l'arc \(AM=\alpha\), la corde \(AM=x\) et l'angle \(MAP=\theta\), on aura
\[d\alpha=\frac{dx}{\sqrt{1-x^4}}.\] \NFolio{I}{362}En effet, l'équation polaire de la lemniscate est
\[x=\sqrt{\cos 2\theta},\]
d'où
\[d\theta=-\frac{dx.\sqrt{\cos 2\theta}}{\sin 2\theta}\]
et
\[d\alpha^2=dx^2+x^2d\theta^2,\]
donc
\[d\alpha^2=dx^2\left(1+\frac{x^2\cos 2\theta}{(\sin 2\theta)^2}\right);\]
mais de l'équation \(x=\sqrt{\cos 2\theta}\) on tire \(\cos 2\theta=x^2\), \(\cos^2 2\theta=x^4\), \(1-\cos^2 2\theta=1-x^4=(\sin 2\theta)^2\), donc
\[d\alpha^2=dx^2\left(1+\frac{x^4}{1-x^4}\right)=\frac{dx^2}{1-x^4},\]
et par suite
\[d\alpha=\frac{dx}{\sqrt{1-x^4}}\]
et
\[x=\varphi\alpha.\]

Si l'on suppose \(x=1\), on aura \(\alpha=AMB=\frac{\omega}{2}\). Donc la circonférence \(AMBN=\omega\). Supposons maintenant qu'il s'agisse de diviser cette circonférence en \(n\) parties égales, et soit l'arc \(AM=\frac{m}{n}\cdot AMBN=\frac{m}{n}\omega\), on aura
\[AM=\varphi\left(\frac{m\omega}{n}\right).\]
Donc on aura la corde, et par suite le \(m\)\textsuperscript{\emph{ième}} point de division, si l'on connaît la fonction \(\varphi\left(\frac{m\omega}{n}\right)\); or c'est ce qui a toujours lieu lorsque \(n\) est décomposable en nombres premiers de la forme \(2\) et \(1+2^n\), comme nous l'avons vu dans le numéro précédent. Donc dans ce cas on peut construire les points de division à l'aide de la règle et du compas seulement, ou ce qui revient au même, par l'intersection de lignes droites et de cercles.

\NFolio{I}{363}\Head{\SecMark{I-16-s276}{§ IX. Usage des fonctions φ, f, F dans la transformation des fonctions elliptiques.}§ IX.}
\Head{\emph{Usage des fonctions \(\varphi\), \(f\), \(F\) dans la transformation des fonctions elliptiques.}}
\Head{41.}
M. \emph{Legendre} a fait voir dans ses Exercices de calc. int., comment l'intégrale \(\int\frac{d\varphi}{\sqrt{1-c^2\sin^2\varphi}}\), qui, en faisant \(\sin\varphi=x\), se change en \(\int\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\), peut être transformée en d'autres intégrales de la même forme, avec un module différent. Je suis parvenu à généraliser cette théorie par le théorème suivant:

Si l'on désigne par \(\alpha\) la quantité \(\frac{(m+\mu)\omega+(m-\mu)\varpi i}{2n+1}\), où l'un au moins des deux nombres entiers \(m\) et \(\mu\) est premier avec \(2n+1\), on aura
\[\left\{\begin{aligned}&\int\frac{dy}{\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}}=\pm a\int\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}},\\&\text{où}\\&y=f.x.\frac{(\varphi^2\alpha-x^2)(\varphi^2 2\alpha-x^2)\cdots(\varphi^2n\alpha-x^2)}{(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^2 2\alpha.x^2)\cdots(1+e^2c^2\varphi^2n\alpha.x^2)},\\&\frac{1}{c_1}=\frac{f}{c}\left[\varphi\left(\frac{\omega}{2}+\alpha\right).\varphi\left(\frac{\omega}{2}+2\alpha\right)\ldots\varphi\left(\frac{\omega}{2}+n\alpha\right)\right]^2,\\&\frac{1}{e_1}=\frac{f}{e}\left[\varphi\left(\frac{\varpi i}{2}+\alpha\right).\varphi\left(\frac{\varpi i}{2}+2\alpha\right)\ldots\varphi\left(\frac{\varpi i}{2}+n\alpha\right)\right]^2,\\&a=f.(\varphi\alpha.\varphi 2\alpha.\varphi 3\alpha\ldots\varphi n\alpha)^2,\end{aligned}\right.\tag{227}\]
\(f\) étant une indéterminée, de sorte qu'il n'existe qu'une seule relation entre les quantités \(c_1\), \(e_1\), \(c\), \(e\). Les quantités \(e^2\) et \(c^2\) pourront être positives ou négatives.

Par ce théorème on peut trouver une infinité de transformations différentes entre elles et de celles de M. \emph{Legendre}.

\Head{42.}
Soient \(m\) et \(\mu\) deux nombres entiers, et faisons pour abréger
\[\alpha=\frac{(m+\mu)\omega+(m-\mu)\varpi i}{2n+1},\tag{228}\] \NFolio{I}{364}où l'on suppose que l'un des deux nombres \(m\), \(\mu\) soit premier avec \(2n+1\).

En désignant par \(\theta\) une quantité quelconque, il viendra, en vertu de la formule (22)
\[\varphi[\theta+(2n+1)\alpha]=\varphi\theta.\tag{229}\]
En mettant \(\theta-n\alpha\) au lieu de \(\theta\), on obtiendra
\[\varphi[\theta+(n+1)\alpha]=\varphi(\theta-n\alpha).\tag{230}\]

Cela posé, considérons l'expression suivante
\[\varphi_1\theta=\varphi\theta+\varphi(\theta+\alpha)+\cdots+\varphi(\theta+n\alpha)+\cdots+\varphi(\theta+2n\alpha).\tag{231}\]
En mettant \(\theta+\alpha\) au lieu de \(\theta\), il viendra à cause de l'équation (229)
\[\varphi_1(\theta+\alpha)=\varphi_1\theta,\tag{232}\]
donc si \(m\) désigne un nombre entier quelconque,
\[\varphi_1(\theta+m\alpha)=\varphi_1\theta.\tag{233}\]

En vertu de l'équation (230) on peut écrire l'expression de \(\varphi_1\theta\), comme il suit:
\[\begin{aligned}\varphi_1\theta=\varphi\theta+\varphi(\theta+\alpha)+\varphi(\theta-\alpha)+\varphi(\theta+2\alpha)+\varphi(\theta-2\alpha)+\cdots&\\+\varphi(\theta+n\alpha)+\varphi(\theta-n\alpha),&\end{aligned}\tag{234}\]
ou, en vertu de la formule
\[\varphi(\theta+\nu\alpha)+\varphi(\theta-\nu\alpha)=\frac{2\varphi\theta.f(\nu\alpha)F(\nu\alpha)}{1+e^2c^2(\varphi\theta)^2(\varphi\nu\alpha)^2}:\]
\[\begin{aligned}&\varphi_1\theta=\varphi\theta\\&\quad+\frac{2\varphi\theta.f\alpha.F\alpha}{1+e^2c^2\varphi^2\alpha.\varphi^2\theta}+\frac{2\varphi\theta.f2\alpha.F2\alpha}{1+e^2c^2\varphi^2 2\alpha.\varphi^2\theta}+\cdots+\frac{2\varphi\theta.fn\alpha.Fn\alpha}{1+e^2c^2\varphi^2n\alpha.\varphi^2\theta}.\end{aligned}\tag{235}\]
En faisant \(\varphi\theta=x\), \(\varphi_1\theta\) devient une fonction rationnelle de \(x\). En la désignant par \(\psi x\), on aura
\[\psi x=x.\left(1+\frac{2f\alpha.F\alpha}{1+e^2c^2\varphi^2\alpha.x^2}+\cdots+\frac{2fn\alpha.Fn\alpha}{1+e^2c^2\varphi^2n\alpha.x^2}\right).\tag{236}\]

\Head{43.}
Maintenant soit \(\varepsilon\) une quantité quelconque, je dis qu'on aura \NFolio{I}{365}\[1-\frac{\psi x}{\varphi_1\varepsilon}=\frac{\left(1-\frac{x}{\varphi\varepsilon}\right)\left(1-\frac{x}{\varphi(\varepsilon+\alpha)}\right)\left(1-\frac{x}{\varphi(\varepsilon+2\alpha)}\right)\cdots\left(1-\frac{x}{\varphi(\varepsilon+2n\alpha)}\right)}{(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^2 2\alpha.x^2)\cdots(1+e^2c^2\varphi^2n\alpha.x^2)}.\tag{237}\]
En effet il est clair que la fonction
\[R=\left(1-\frac{\psi x}{\varphi_1\varepsilon}\right)(1+e^2c^2\varphi^2\alpha.x^2)\ldots(1+e^2c^2\varphi^2n\alpha.x^2)\tag{238}\]
sera entière et du degré \(2n+1\); mais en faisant \(x=\varphi\varepsilon\), \(\psi x\) deviendra \(=\varphi_1\varepsilon\), et par suite \(R\) se réduira à zéro pour cette valeur de \(x\). De même en faisant \(x=\varphi(\varepsilon+m\alpha)\), où \(m\) est entier, on aura \(\psi x=\varphi_1(\varepsilon+m\alpha)\), ou, en vertu de l'équation (233), \(\psi x=\varphi_1\varepsilon\). Donc \(1-\frac{\psi x}{\varphi_1\varepsilon}=0\), et par conséquent \(x=\varphi(\varepsilon+m\alpha)\) sera une racine de l'équation \(R=0\), quel que soit le nombre entier \(m\). Or généralement toutes les quantités
\[\varphi\varepsilon, \varphi(\varepsilon+\alpha), \varphi(\varepsilon+2\alpha),\ldots\varphi(\varepsilon+2n\alpha)\tag{239}\]
sont différentes entre elles. En effet si l'on avait
\[\varphi(\varepsilon+m'\alpha)=\varphi(\varepsilon+\mu'\alpha),\]
il s'ensuivrait en vertu de la formule (31)
\[\varepsilon+m'\alpha=(-1)^{k+k'}(\varepsilon+\mu'\alpha)+k\omega+k'\varpi i,\]
d'où
\[\begin{aligned}&k+k'=2k'',\\&k=k''+l,\quad k'=k''-l,\\&(m'-\mu')\alpha=(k''+l)\omega+(k''-l)\varpi i.\end{aligned}\]
De là, en substituant la valeur de \(\alpha=\frac{(m+\mu)\omega+(m-\mu)\varpi i}{2n+1}\), on tire
\[\begin{aligned}&(m'-\mu')(m+\mu)=(2n+1)(k''+l),\\&(m'-\mu')(m-\mu)=(2n+1)(k''-l)\end{aligned}\]
et
\[m'-\mu'=(2n+1)\frac{k''}{m}=(2n+1)\frac{l}{\mu},\]
équation contradictoire, parce que nous avons supposé que l'un des deux nombres \(m\) et \(\mu\) soit premier avec \(2n+1\), et que \(m'-\mu'\) est toujours moindre que \(2n+1\). Maintenant les \(2n+1\) quantités (239) étant différentes entre elles, elles sont précisément les \(2n+1\) racines de l'équation \(R=0\). Donc on a \NFolio{I}{366}\[R=A\left(1-\frac{x}{\varphi\varepsilon}\right)\left(1-\frac{x}{\varphi(\varepsilon+\alpha)}\right)\cdots\left(1-\frac{x}{\varphi(\varepsilon+2n\alpha)}\right),\tag{240}\]
où \(A\) est un coefficient constant, qu'on trouvera en attribuant à \(x\) une valeur particulière; par exemple en faisant \(x=0\), on a \(R=A\); or l'équation (238) donne pour \(x=0\): \(R=1\), donc \(A=1\), et par conséquent l'équation (237) a lieu.

En multipliant cette équation par \(\varphi\varepsilon\) et faisant ensuite \(\varepsilon=0\), il viendra
\[\psi(x)=gx\frac{\left(1-\frac{x}{\varphi\alpha}\right)\left(1-\frac{x}{\varphi 2\alpha}\right)\cdots\left(1-\frac{x}{\varphi 2n\alpha}\right)}{(1+e^2c^2\varphi^2\alpha.x^2)\cdots(1+e^2c^2\varphi^2n\alpha.x^2)},\tag{241}\]
où \(g\) est la valeur de \(\frac{\varphi_1\varepsilon}{\varphi\varepsilon}\) pour \(\varepsilon=0\). En faisant, dans la formule (235), \(\theta=0\), après avoir divisé par \(\varphi\theta\), on trouve l'expression suivante de cette constante
\[g=1+2f\alpha.F\alpha+2f2\alpha.F2\alpha+\cdots+2fn\alpha.Fn\alpha.\tag{242}\]

En faisant dans la formule (230) \(\theta=n\alpha-(m'+1)\alpha\), on trouve
\[\varphi(2n\alpha-m'\alpha)=\varphi[-(m'+1)\alpha]=-\varphi(m'+1)\alpha.\]
Donc on peut écrire l'expression de \(\psi x\) comme il suit:
\[\psi x=gx\frac{\left(1-\frac{x^2}{\varphi^2\alpha}\right)\left(1-\frac{x^2}{\varphi^2 2\alpha}\right)\cdots\left(1-\frac{x^2}{\varphi^2n\alpha}\right)}{(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^2 2\alpha.x^2)\cdots(1+e^2c^2\varphi^2n\alpha.x^2)}.\tag{243}\]

\Head{44.}
Maintenant faisons dans l'expression de \(1-\frac{\psi x}{\varphi_1\varepsilon}\), \(\varepsilon=\frac{\omega}{2}\). En supposant pour abréger
\[\varrho=(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^2 2\alpha.x^2)\cdots(1+e^2c^2\varphi^2n\alpha.x^2),\tag{244}\]
on aura
\[1-\frac{\psi x}{\varphi_1\frac{\omega}{2}}=\left\{1-\frac{x}{\varphi\frac{\omega}{2}}\right\}\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+\alpha\right)}\right\}\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+2\alpha\right)}\right\}\cdots\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+2n\alpha\right)}\right\}\cdot\frac{1}{\varrho};\]
or, en faisant dans la formule (230) \NFolio{I}{367}\[\theta=\frac{\omega}{2}+(n-m'-1)\alpha,\]
on a
\[\varphi\left(\frac{\omega}{2}+(2n-m')\alpha\right)=\varphi\left(\frac{\omega}{2}-(m'+1)\alpha\right),\]
donc en vertu de la formule (17),
\[\varphi\left(\frac{\omega}{2}-\alpha\right)=\varphi\left(\frac{\omega}{2}+\alpha\right),\]
il viendra
\[\varphi\left(\frac{\omega}{2}+(2n-m')\alpha\right)=\varphi\left(\frac{\omega}{2}+(m'+1)\alpha\right).\]

Cette équation fait voir qu'on peut écrire l'expression de \(1-\frac{\psi x}{\varphi_1\frac{\omega}{2}}\) comme il suit:
\[\begin{aligned}&1-\frac{\psi x}{\varphi_1\frac{\omega}{2}}\\&=(1-cx)\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+\alpha\right)}\right\}^2\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+2\alpha\right)}\right\}^2\cdots\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+n\alpha\right)}\right\}^2\cdot\frac{1}{\varrho}.\end{aligned}\tag{245}\]
En mettant \(-x\) au lieu de \(+x\), on aura semblablement
\[\begin{aligned}&1+\frac{\psi x}{\varphi_1\frac{\omega}{2}}\\&=(1+cx)\left\{1+\frac{x}{\varphi\left(\frac{\omega}{2}+\alpha\right)}\right\}^2\left\{1+\frac{x}{\varphi\left(\frac{\omega}{2}+2\alpha\right)}\right\}^2\cdots\left\{1+\frac{x}{\varphi\left(\frac{\omega}{2}+n\alpha\right)}\right\}^2\cdot\frac{1}{\varrho}.\end{aligned}\tag{246}\]
Donc si l'on fait
\[y=k.\psi x,\quad c_1=\frac{1}{k.\varphi_1\frac{\omega}{2}},\tag{247}\]
où \(k\) est indéterminé, et
\[\left\{\begin{aligned}t&=\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+\alpha\right)}\right\}\cdots\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+n\alpha\right)}\right\},\\t_1&=\left\{1+\frac{x}{\varphi\left(\frac{\omega}{2}+\alpha\right)}\right\}\cdots\left\{1+\frac{x}{\varphi\left(\frac{\omega}{2}+n\alpha\right)}\right\},\end{aligned}\right.\tag{248}\] \NFolio{I}{368}on aura
\[1-c_1y=(1-cx)\frac{t^2}{\varrho};\quad 1+c_1y=(1+cx)\frac{t_1^2}{\varrho}.\tag{249}\]
De la même manière, en faisant
\[\left\{\begin{aligned}s&=\left\{1-\frac{x}{\varphi\left(\frac{\varpi}{2}i+\alpha\right)}\right\}\cdots\left\{1-\frac{x}{\varphi\left(\frac{\varpi}{2}i+n\alpha\right)}\right\},\\s_1&=\left\{1+\frac{x}{\varphi\left(\frac{\varpi}{2}i+\alpha\right)}\right\}\cdots\left\{1+\frac{x}{\varphi\left(\frac{\varpi}{2}i+n\alpha\right)}\right\},\end{aligned}\right.\tag{250}\]
et
\[e_1=\pm\frac{i}{k.\varphi_1\left(\frac{\varpi}{2}i\right)},\tag{251}\]
on trouvera ces deux équations:
\[1\mp e_1iy=(1-eix)\frac{s_1^2}{\varrho};\quad 1\pm e_1iy=(1+eix)\frac{s^2}{\varrho}.\tag{252}\]

Les équations (249) et (252) donneront
\[(1-c_1^2y^2)=(1-c^2x^2)\frac{t^2t_1^2}{\varrho^2};\quad (1+e_1^2y^2)=(1+e^2x^2)\frac{s^2s_1^2}{\varrho^2}\]
et par conséquent
\[\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}=\pm\frac{tt_1ss_1}{\varrho^2}\sqrt{(1-c^2x^2)(1+e^2x^2)}.\tag{253}\]
Maintenant l'expression de \(y\) donne \(dy=\frac{P}{\varrho^2}dx\), où \(P\) sera une fonction entière de \(x\) du degrè\Sic{M0201} \(4n\), donc
\[\frac{dy}{\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}}=\pm\frac{P}{tt_1ss_1}\cdot\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}.\]
Or je dis que la fonction \(\frac{P}{tt_1ss_1}\) se réduira à une quantité constante. En effet on a
\[1-c_1y=(1-cx)\frac{t^2}{\varrho};\]
en différentiant, et mettant pour \(dy\) sa valeur \(\frac{Pdx}{\varrho^2}\), on aura \NFolio{I}{369}\[P=\frac{t}{c_1}\left[ct\varrho-(1-cx)\left(2\varrho\frac{dt}{dx}-t\frac{d\varrho}{dx}\right)\right].\]
On voit de là que \(P\) est divisible par \(t\). De la même manière on prouvera que \(P\) est divisible par les trois fonctions \(t_1\), \(s\), \(s_1\). Donc si deux quelconques des quatre fonctions \(t\), \(t_1\), \(s\), \(s_1\) n'ont point de facteur commun, \(P\) sera divisible par leur produit. Or c'est ce qu'on peut voir aisément à l'aide des expressions de ces fonctions. Donc \(\frac{P}{tt_1ss_1}\) est une fonction entière de \(x\). Or \(P\) est du degré \(4n\), et chacune des fonctions \(t\), \(t_1\), \(s\), \(s_1\) est du degré \(n\). Donc il est prouvé que \(\frac{P}{tt_1ss_1}\) est une quantité constante. En la désignant par \(a\), il viendra
\[\frac{dy}{\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}}=\pm a\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}.\tag{254}\]
Pour déterminer \(a\) il suffit d'attribuer à \(x\) une valeur particulière. En faisant par exemple \(x=0\), on aura
\[t=t_1=s=s_1=1;\quad P=\varrho^2\frac{dy}{dx}=\frac{dy}{dx}=k\psi'x.\]
Or en différentiant l'expression de \(\psi x\), et faisant ensuite \(x=0\), il viendra \(\psi'x=g\), donc
\[a=kg.\tag{255}\]

On peut donner aux expressions de \(c_1\), \(e_1\), \(g\), \(a\) d'autres formes plus simples, et qui mettront en évidence plusieurs propriétés remarquables de ces quantités.

Par la formule (240) on voit que le coefficient de \(x^{2n+1}\) dans la fonction \(R\) est \(-\frac{A}{\varphi\varepsilon.\varphi(\varepsilon+\alpha)\ldots\varphi(\varepsilon+2n\alpha)}\); or d'après les équations (238) et (243) le même coefficient sera
\[-\frac{(-1)^n}{\varphi_1\varepsilon}\cdot\frac{g}{(\varphi\alpha.\varphi 2\alpha\ldots\varphi n\alpha)^2},\]
donc, puisque \(A=1\),
\[\varphi_1(\varepsilon)=\frac{(-1)^ng}{(\varphi\alpha.\varphi 2\alpha\ldots\varphi n\alpha)^2}\varphi\varepsilon.\varphi(\varepsilon+\alpha).\varphi(\varepsilon+2\alpha)\ldots\varphi(\varepsilon+2n\alpha).\]

\NFolio{I}{370}En faisant dans les équations (236), (243) \(x=\frac{1}{0}\), après avoir divisé par \(x\), on obtiendra deux valeurs de \(\frac{\psi x}{x}\), savoir
\[1\quad\text{et}\quad\frac{g(-1)^n}{(ec)^{2n}(\varphi\alpha.\varphi 2\alpha\ldots\varphi n\alpha)^4},\]
donc, en les égalant,
\[g=(-1)^n(ec)^{2n}(\varphi\alpha.\varphi 2\alpha\ldots\varphi n\alpha)^4,\tag{256}\]
et par conséquent
\[\begin{aligned}\varphi_1(\varepsilon)&=(ec)^{2n}(\varphi\alpha.\varphi 2\alpha\ldots\varphi n\alpha)^2\varphi\varepsilon.\varphi(\varepsilon+\alpha).\varphi(\varepsilon+2\alpha)\ldots\varphi(\varepsilon+2n\alpha)\\&=\varphi(\varepsilon)+\varphi(\varepsilon+\alpha)+\varphi(\varepsilon+2\alpha)+\cdots+\varphi(\varepsilon+2n\alpha).\end{aligned}\tag{257}\]
Cette équation exprime une propriété remarquable de la fonction \(\varphi\). En y posant \(\varepsilon=\frac{\omega}{2}\) et \(\varepsilon=\frac{\varpi}{2}i\), on obtiendra
\[\left\{\begin{aligned}\varphi_1\left(\frac{\omega}{2}\right)&=\frac{1}{kc_1}=(ec)^{2n}\delta^2.\varphi\left(\frac{\omega}{2}\right).\varphi\left(\frac{\omega}{2}+\alpha\right)\ldots\varphi\left(\frac{\omega}{2}+2n\alpha\right),\\\varphi_1\left(\frac{\varpi}{2}i\right)&=\frac{\pm i}{ke_1}=(ec)^{2n}\delta^2.\varphi\left(\frac{\varpi}{2}i\right).\varphi\left(\frac{\varpi}{2}i+\alpha\right)\ldots\varphi\left(\frac{\varpi}{2}i+2n\alpha\right),\end{aligned}\right.\tag{258}\]
où l'on a fait pour abréger
\[\delta=\varphi\alpha.\varphi 2\alpha.\varphi 3\alpha\ldots\varphi n\alpha.\tag{259}\]
En remarquant que
\[\varphi\left(\frac{\omega}{2}+(2n-m')\alpha\right)=\varphi\left(\frac{\omega}{2}+(m'+1)\alpha\right)\]
et
\[\varphi\left(\frac{\varpi}{2}i+(2n-m')\alpha\right)=\varphi\left(\frac{\varpi}{2}i+(m'+1)\alpha\right),\]
et en faisant
\[k(e^2c^2)^n\delta^2=f,\tag{260}\]
on tire de ces équations
\[\left\{\begin{aligned}\frac{1}{c_1}&=\frac{f}{c}\left[\varphi\left(\frac{\omega}{2}+\alpha\right).\varphi\left(\frac{\omega}{2}+2\alpha\right)\ldots\varphi\left(\frac{\omega}{2}+n\alpha\right)\right]^2,\\\frac{1}{e_1}&=\pm\frac{f}{e}\left[\varphi\left(\frac{\varpi}{2}i+\alpha\right).\varphi\left(\frac{\varpi}{2}i+2\alpha\right)\ldots\varphi\left(\frac{\varpi}{2}i+n\alpha\right)\right]^2,\end{aligned}\right.\tag{261}\]

Multipliant et remarquant qu'on a (18) \NFolio{I}{371}\[\varphi\left(\frac{\omega}{2}+\alpha\right)\varphi\left(\frac{\varpi}{2}i+\alpha\right)=\frac{i}{ec},\]
on obtiendra
\[\pm\frac{1}{c_1e_1}=\frac{(-1)^nf^2}{(ec)^{2n+1}},\]
d'où
\[c_1e_1=\pm\frac{(-1)^n.(ec)^{2n+1}}{f^2}.\tag{262}\]
De même en divisant on obtiendra
\[\left\{\begin{aligned}\pm\frac{e_1}{c_1}&=(-1)^n\frac{e}{c}(ec)^{2n}\left[\varphi\left(\frac{\omega}{2}+\alpha\right).\varphi\left(\frac{\omega}{2}+2\alpha\right)\ldots\varphi\left(\frac{\omega}{2}+n\alpha\right)\right]^4,\\\pm\frac{c_1}{e_1}&=(-1)^n\frac{c}{e}(ec)^{2n}\left[\varphi\left(\frac{\varpi}{2}i+\alpha\right).\varphi\left(\frac{\varpi}{2}i+2\alpha\right)\ldots\varphi\left(\frac{\varpi}{2}i+n\alpha\right)\right]^4.\end{aligned}\right.\tag{263}\]
Précédemment nous avons trouvé \(a=kg\), et \(g=(-1)^n(ec)^{2n}\delta^4\), donc
\[a=(-1)^nf.\delta^2.\tag{264}\]
Également nous avons \(y=k.\psi x\), donc en vertu de l'équation (243)
\[y=(-1)^nf.x\frac{(\varphi^2\alpha-x^2)(\varphi^2 2\alpha-x^2)(\varphi^2 3\alpha-x^2)\ldots(\varphi^2n\alpha-x^2)}{(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^2 2\alpha.x^2)\ldots(1+e^2c^2\varphi^2n\alpha.x^2)}.\tag{265}\]
Donc les valeurs précédentes de \(c_1\), \(e_1\), \(a\) et \(y\) donneront
\[\frac{dy}{\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}}=\pm\frac{adx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}},\tag{266}\]
d'où
\[\int\frac{dy}{\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}}=\pm a\int\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}.\tag{267}\]

\Head{45.}
Les formules (261) donnent les valeurs des quantités \(c_1\) et \(e_1\), exprimées en \(c\) et \(e\) à l'aide de la fonction \(\varphi\). Or on peut aussi les déterminer à l'aide d'une équation algébrique. En effet on a
\[\left[\varphi\left(\frac{\omega}{2}+\alpha\right)\right]^2=\frac{1}{c^2}\left(\frac{f\alpha}{F\alpha}\right)^2=\frac{1}{c^2}\cdot\frac{1-c^2\varphi^2\alpha}{1+e^2\varphi^2\alpha}\]
et
\[\left[\varphi\left(\frac{\varpi}{2}i+\alpha\right)\right]^2=-\frac{1}{e^2}\left(\frac{F\alpha}{f\alpha}\right)^2=-\frac{1}{e^2}\cdot\frac{1+e^2\varphi^2\alpha}{1-c^2\varphi^2\alpha};\] \NFolio{I}{372}donc il est clair que les valeurs de \(c_1\) et \(e_1\) pourront être exprimées en fonctions rationnelles et symétriques des quantités \(\varphi\alpha\), \(\varphi 2\alpha,\ldots\varphi n\alpha\). Donc si \(2n+1\) est un nombre premier, on peut, en vertu de ce qu'on a vu (§ V), déterminer \(c_1\) et \(e_1\) à l'aide d'une équation algébrique du \((2n+2)\)\textsuperscript{\emph{ième}} degré. On peut encore démontrer que la même chose aura lieu dans le cas où \(2n+1\) est un nombre composé. Alors on peut même déterminer \(c_1\) et \(e_1\) à l'aide d'une équation d'un degré moindre que \(2n+2\).

Donc on aura un certain nombre de transformations correspondantes à chaque valeur de \(2n+1\).

\Head{46.}
On a supposé dans ce qui précède que \(e\) et \(c\) soient des quantités réelles et positives; mais ayant exprimé \(c_1\) et \(e_1\) en \(e\) et \(c\) par des équations algébriques, il est clair que la formule (266) aura lieu également en donnant à \(e\) et \(c\) des valeurs réelles et imaginaires quelconques. Dans le cas où \(e^2\), \(c^2\) sont réelles, on peut même se servir des expressions (261), (265). Mais alors \(\omega\) et \(\varpi\) ne seront pas toujours des quantités réelles. Au reste l'une des quantités \(c_1\) et \(e_1\), à cause de l'indéterminée \(f\), peut être prise à volonté; seulement il faut excepter les valeurs zéro et l'infini.

\Head{47.}
Si l'on suppose \(c\) et \(e\) réels et \(2n+1\) premier, les valeurs de \(c_1\) et \(e_1\) seront imaginaires, excepté deux d'entre elles, dont l'une répond à
\[\alpha=\frac{2m\omega}{2n+1}\]
et l'autre à
\[\alpha=\frac{2\mu\varpi i}{2n+1}.\]

A. Supposons d'abord
\[\alpha=\frac{2m\omega}{2n+1}.\]
Dans ce cas on aura (261)
\[\frac{1}{c_1}=\frac{f}{c}\left[\varphi\left(\frac{\omega}{2}+\frac{2m\omega}{2n+1}\right)\cdot\varphi\left(\frac{\omega}{2}+2\frac{2m\omega}{2n+1}\right)\cdots\varphi\left(\frac{\omega}{2}+n\frac{2m\omega}{2n+1}\right)\right]^2.\] \NFolio{I}{373}Soit \(\mu.2m=(2n+1)t\pm a_\mu\), où \(t\) est entier, et \(a_\mu\) entier positif et moindre que \(\frac{2n+1}{2}\), on aura
\[\begin{aligned}\varphi\left(\frac{\omega}{2}+\mu\frac{2m\omega}{2n+1}\right)=\varphi\left(\frac{\omega}{2}\pm\frac{a_\mu\omega}{2n+1}+t\omega\right)=(-1)^t\varphi\left(\frac{\omega}{2}\pm\frac{a_\mu\omega}{2n+1}\right)&\\=\pm\varphi\left(\frac{2n+1-2a_\mu}{2n+1}\frac{\omega}{2}\right).&\end{aligned}\]
Or les nombres \(a_1\), \(a_2\), \(a_3,\ldots a_n\) seront les mêmes que les suivans \(1\), \(2\), \(3,\ldots n\), mais dans un ordre différent; donc l'expression de \(\frac{1}{c_1}\) pourra être mise sous la forme
\[\frac{1}{c_1}=\frac{f}{c}\left[\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^2.\tag{268}\]
De même l'équation (263) donnera
\[\frac{e_1}{c_1}=\pm(-1)^n\frac{e}{c}(ec)^{2n}\left[\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^4.\tag{269}\]
Soit maintenant \(c=1\), \(c_1=1\), on aura, en posant \(\pm(-1)^n=1\),
\[e_1=e^{2n+1}\left[\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^4,\tag{269'}\]
\[\int\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}=\pm a\int\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}+\text{Const.}\tag{270}\]
\[\begin{aligned}&y=\\&(-1)^nf.x\frac{\left[\varphi^2\left(\frac{\omega}{2n+1}\right)-x^2\right]\left[\varphi^2\left(\frac{2\omega}{2n+1}\right)-x^2\right]\ldots\left[\varphi^2\left(\frac{n\omega}{2n+1}\right)-x^2\right]}{\left[1+e^2\varphi^2\left(\frac{\omega}{2n+1}\right)x^2\right]\left[1+e^2\varphi^2\left(\frac{2\omega}{2n+1}\right)x^2\right]\ldots\left[1+e^2.\varphi^2\left(\frac{n\omega}{2n+1}\right)x^2\right]},\end{aligned}\tag{271}\]
\[f=\frac{e^{n+\frac{1}{2}}}{\sqrt{e_1}},\]
\[a=(-1)^nf.\left[\varphi\left(\frac{\omega}{2n+1}\right)\cdot\varphi\left(\frac{2\omega}{2n+1}\right)\cdots\varphi\left(\frac{n\omega}{2n+1}\right)\right]^2,\tag{272}\]
ou bien
\[a=(-1)^n\left\{\frac{\varphi\left(\frac{\omega}{2n+1}\right)\cdot\varphi\left(\frac{2\omega}{2n+1}\right)\cdots\varphi\left(\frac{n\omega}{2n+1}\right)}{\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\cdot\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)}\right\}^2.\tag{273}\]
Si l'on suppose \(e\) moindre que l'unité ou égal à l'unité, \(e_1\) sera toujours \NFolio{I}{374}moindre que \(e\), et lorsque \(2n+1\) est un très grand nombre, \(e_1\) sera extrèmement petit.

\Head{48.}
Le signe du second membre de l'équation (270) dépend de la grandeur de \(x\). Il pourra être jugé aisément comme il suit. On a par ce qui précède
\[\sqrt{(1-y^2)(1+e_1^2y^2)}=\pm\frac{tt_1ss_1}{\varrho^2}\sqrt{(1-x^2)(1+e^2x^2)}.\]
En supposant \(x\) réel, \(\varrho^2\) sera toujours fini et positif, de même que \(\sqrt{1+e_1^2y^2}\) et \(\sqrt{1+e^2x^2}\). Donc le signe du second membre de l'équation est le même que celui de la quantité
\[tt_1ss_1\sqrt{\frac{1-x^2}{1-y^2}};\]
maintenant on a
\[ss_1=\left\{1-\frac{x^2}{\varphi^2\left(\frac{\varpi}{2}i+\alpha\right)}\right\}\ldots\left\{1-\frac{x^2}{\varphi^2\left(\frac{\varpi}{2}i+n\alpha\right)}\right\};\]
or \(\varphi\left(\frac{\varpi}{2}i+\alpha\right)=\frac{i}{e}\cdot\frac{F\alpha}{f\alpha}\) etc., donc
\[ss_1=\left[1+\left(\frac{ef\alpha.x}{F\alpha}\right)^2\right]\cdots\left[1+\left(\frac{efn\alpha.x}{Fn\alpha}\right)^2\right];\]
donc, en remarquant que \(\alpha\) est réel dans le cas que nous considérons, on voit que \(ss_1\) sera toujours une quantité positive; or \(tt_1\) est réel, donc la quantité \(\sqrt{\frac{1-x^2}{1-y^2}}\) sera positive également, et par conséquent le signe dont il s'agit sera le même que celui de la quantité \(tt_1\). Il n'est pas difficile de voir qu'en se servant de la formule (248) et en mettant pour \(\alpha\) sa valeur \(\frac{2m\omega}{2n+1}\), on aura
\[tt_1=\left\{1-\frac{x^2}{\varphi^2\left(\frac{1}{2n+1}\frac{\omega}{2}\right)}\right\}\left\{1-\frac{x^2}{\varphi^2\left(\frac{3}{2n+1}\frac{\omega}{2}\right)}\right\}\cdots\left\{1-\frac{x^2}{\varphi^2\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)}\right\},\]
quantité qui est positive depuis \(x=0\) jusqu'à \(x=\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\), négative \NFolio{I}{375}depuis \(x=\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\) jusqu'à \(x=\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\), positive depuis \(x=\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\) jusqu'à \(x=\varphi\left(\frac{5}{2n+1}\frac{\omega}{2}\right)\) etc.

Si \(x\) est plus grand que l'unité \(tt_1\) aura toujours le même signe, savoir \((-1)^n\). Donc, dans ce cas, l'équation (270) donnera, en intégrant à partir de \(x=1\),
\[\int_1^y\frac{dy}{\sqrt{(y^2-1)(1+e_1^2y^2)}}=a\int_1^x\frac{dx}{\sqrt{(x^2-1)(1+e^2x^2)}}\Sic{L10}.\tag{274}\]

Si la valeur de \(x\) est moindre que l'unité, on aura
\[\int\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}=a\int\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}+\text{Const.}\tag{275}\]
entre les limites \(x=\varphi\left(\frac{4m-1}{2n+1}\frac{\omega}{2}\right)\) et \(x=\varphi\left(\frac{4m+1}{2n+1}\frac{\omega}{2}\right)\), et
\[-\int\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}=a\int\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}+\text{Const.}\tag{276}\]
entre les limites \(x=\varphi\left(\frac{4m+1}{2n+1}\frac{\omega}{2}\right)\) et \(x=\varphi\left(\frac{4m+3}{2n+1}\frac{\omega}{2}\right)\).

Si par exemple on suppose \(x\) renfermé entre les limites
\[-\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\quad\text{et}\quad+\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\]
on aura, en intégrant à partir de \(x=0\),
\[\int_0^y\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}=a\int_0^x\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}.\tag{277}\]
En faisant \(x=\varphi\left(\frac{\omega}{(2n+1).2}\right)\), on aura \(y=(-1)^n\), et par suite
\[\int_0^1\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}=\frac{a\omega}{2(2n+1)}(-1)^n,\]
d'où
\[(-1)^na=\frac{4n+2}{\omega}\int_0^1\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}.\tag{278}\]
Cette expression de \(a\) est très commode pour le calcul. En négligeant les quantités de l'ordre \(e_1^2\), on obtiendra \NFolio{I}{376}\[(-1)^na=(2n+1)\frac{\pi}{\omega}.\tag{279}\]
En substituant et négligeant toujours \(e_1^2\), la formule (277) donnera
\[\left\{\begin{aligned}&\int_0^x\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}=\frac{(-1)^n\omega}{(2n+1)\pi}\operatorname{arc.\,sin}(y),\\&y=(-1)^n(2n+1)\frac{\pi}{\omega}x\frac{\left\{1-\frac{x^2}{\varphi^2\left(\frac{\omega}{2n+1}\right)}\right\}\ldots\left\{1-\frac{x^2}{\varphi^2\left(\frac{n\omega}{2n+1}\right)}\right\}}{\left[1+e^2\varphi^2\left(\frac{\omega}{2n+1}\right)x^2\right]\ldots\left[1+e^2\varphi^2\left(\frac{n\omega}{2n+1}\right)x^2\right]}.\end{aligned}\right.\tag{280}\]

B. Dans le cas où \(\alpha=\frac{2\mu\varpi i}{2n+1}\), on trouvera de la même manière la formule suivante
\[\int_0^x\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}=a'\int_0^y\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}},\tag{281}\]
où
\[e_1=\frac{1}{e^{2n-1}\left[\varphi\left(\frac{1}{2n+1}\frac{\varpi i}{2}\right)\varphi\left(\frac{3}{2n+1}\frac{\varpi i}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\varpi i}{2}\right)\right]^4},\]
\[a'=\frac{1}{e^{2n}\left[\varphi\left(\frac{1}{2n+1}\frac{\varpi}{2}i\right).\varphi\left(\frac{2}{2n+1}\frac{\varpi}{2}i\right)\varphi\left(\frac{3}{2n+1}\frac{\varpi}{2}i\right)\ldots\varphi\left(\frac{2n}{2n+1}\frac{\varpi}{2}i\right)\right]^2},\]
\[y=\frac{e^{n+\frac{1}{2}}}{\sqrt{e_1}}x\frac{\left[x^2-\varphi^2\left(\frac{\varpi i}{2n+1}\right)\right]\left[x^2-\varphi^2\left(\frac{2\varpi i}{2n+1}\right)\right]\ldots\left[x^2-\varphi^2\left(\frac{n\varpi i}{2n+1}\right)\right]}{\left[1+e^2\varphi^2\left(\frac{\varpi i}{2n+1}\right)x^2\right]\left[1+e^2\varphi^2\left(\frac{2\varpi i}{2n+1}\right)x^2\right]\ldots\left[1+e^2\varphi^2\left(\frac{n\varpi i}{2n+1}\right)x^2\right]}.\]

La formule précédente a lieu pour toutes les valeurs de \(x\) moindres que l'unité.

\Head{49.}
Pour avoir une théorie complète de la transformation des fonctions elliptiques, il faudrait connaître toutes les transformations possibles; or je suis parvenu à démontrer qu'on les obtient toutes, en combinant celle de M. \emph{Legendre} avec celles contenues dans la formule ci-dessus, \emph{même en cherchant la relation la plus générale entre un nombre quelconque de fonctions elliptiques.}

\NFolio{I}{377}Ce théorème, dont les conséquences embrassent presque toute la théorie des fonctions elliptiques, m'a conduit à un très grand nombre de belles propriétés de ces fonctions.

\Head{\SecMark{I-16-s317}{§ X. Sur l'intégration de l'équation séparée dy/√((1-y²)(1+μy²))=adx/√((1-x²)(1+μx²)).}§ X.}
\Head{\emph{Sur l'intégration de l'équation séparée} \(\frac{dy}{\sqrt{(1-y^2)(1+\mu y^2)}}=a\frac{dx}{\sqrt{(1-x^2)(1+\mu x^2)}}.\)}
\Head{50.}
On peut toujours, comme on sait, présenter l'intégrale complète de cette équation sous une forme algébrique, lorsque la quantité constante \(a\) est un \emph{nombre rationnel}, quelle que soit d'ailleurs la valeur réelle ou imaginaire de \(\mu\). Mais si \(a\) n'est pas un nombre rationnel, cela n'a pas lieu. A cet égard je suis parvenu aux théorèmes suivants:

\emph{Théorème} I. En supposant \(a\) réel, et l'équation intégrable algébriquement, il faut nécessairement que \(a\) soit un nombre rationnel.

\emph{Théorème} II. En supposant \(a\) \emph{imaginaire}, et l'équation intégrable \emph{algébriquement}, il faut nécessairement que \(a\) soit de la forme \(m\pm\sqrt{-1}.\sqrt{n}\), où \(m\) et \(n\) sont des nombres rationnels. Dans ce cas la quantité \(\mu\) n'est pas arbitraire; il faut qu'elle satisfasse à une équation qui a une infinité de racines réelles et imaginaires. Chaque valeur de \(\mu\) satisfait à la question.

La démonstration de ces théorèmes fait partie d'une théorie très étendue des fonctions elliptiques dont je m'occupe actuellement, et qui paraîtra aussitôt qu'il me sera possible. Je me borne ici à considérer un cas particulier, qu'on peut tirer des formules du paragraphe précédent.

Si dans la formule (270) on pose
\[e_1=\frac{1}{e},\]
et si l'on remplace \(y\) par \(\frac{ey}{i}\), il viendra
\[\frac{dy}{\sqrt{(1-y^2)(1+e^2y^2)}}=a\sqrt{-1}\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}},\tag{282}\]
où \NFolio{I}{378}\[y=\pm\sqrt{-1}.e^nx\frac{\left[\varphi^2\left(\frac{\omega}{2n+1}\right)-x^2\right]\ldots\left[\varphi^2\left(\frac{n\omega}{2n+1}\right)-x^2\right]}{\left[1+e^2\varphi^2\left(\frac{\omega}{2n+1}\right)x^2\right]\ldots\left[1+e^2\varphi^2\left(\frac{n\omega}{2n+1}\right)x^2\right]};\tag{283}\]
\(e\) est déterminé par l'équation (269'), qui deviendra
\[\left\{\begin{aligned}&\quad 1=e^{n+1}\left[\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^2,\\&\text{et \(a\) par}\\&\quad a=\pm\frac{1}{e}\left\{\frac{\varphi\left(\frac{\omega}{2n+1}\right)\cdots\varphi\left(\frac{n\omega}{2n+1}\right)}{\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)}\right\}^2.\end{aligned}\right.\tag{284}\]

Donc on connaît une intégrale particulière de l'équation (282) et par conséquent on en pourra trouver l'intégrale complète.

Dans le cas que nous considérons, la valeur de \(a\) est \(\sqrt{2n+1}\), ce qu'on démontrera aisément comme il suit:

En mettant dans l'équation (282) \(y=z\sqrt{-1}\), et intégrant entre les limites zéro et \(\varphi\left(\frac{\omega}{4n+2}\right)\), il viendra
\[\frac{\varpi}{2}=\int_0^{\frac{1}{e}}\frac{dz}{\sqrt{(1+z^2)(1-e^2z^2)}}=a\frac{\omega}{4n+2},\]
en remarquant que les limites de \(z\) seront zéro et \(\frac{1}{e}\). En faisant de même \(x\sqrt{-1}=z\), et intégrant entre les limites zéro et \(\frac{1}{e}\), on trouvera que les limites de \(y\) seront zéro et l'unité et par conséquent
\[\int_0^1\frac{dy}{\sqrt{(1-y^2)(1+e^2y^2)}}=\frac{\omega}{2}=a\int_0^{\frac{1}{e}}\frac{dz}{\sqrt{(1+z^2)(1-e^2z^2)}}=a\frac{\varpi}{2}.\]

Donc on a
\[\frac{\varpi}{2}=\frac{a}{2n+1}\frac{\omega}{2}\]
et
\[\frac{\omega}{2}=a\frac{\varpi}{2},\]
d'où l'on tire
\[a=\sqrt{2n+1},\tag{285}\]
\[\frac{\omega}{\varpi}=\sqrt{2n+1}.\tag{286}\]

\NFolio{I}{379}Donc l'équation différentielle deviendra
\[\frac{dy}{\sqrt{(1-y^2)(1+e^2y^2)}}=\sqrt{-1}.\sqrt{2n+1}\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}.\tag{287}\]

\Head{51.}
Pour donner un exemple, considérons le cas où \(n=1\) et \(n=2\).

A. Si \(n=1\), on aura
\[\begin{gathered}\frac{dy}{\sqrt{(1-y^2)(1+e^2y^2)}}=\sqrt{-3}\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}},\\y=\sqrt{-1}.ex\frac{\varphi^2\left(\frac{\omega}{3}\right)-x^2}{1+e^2.\varphi^2\left(\frac{\omega}{3}\right).x^2},\end{gathered}\]
\(e\) est déterminée par l'équation
\[1=e^2\left[\varphi\left(\frac{1}{3}\frac{\omega}{2}\right)\right]^2.\]
On a
\[\varphi\left(\frac{\omega}{6}\right)=\varphi\left(\frac{\omega}{2}-\frac{\omega}{3}\right)=\varphi\left(\frac{\omega}{2}\right)\frac{f\left(\frac{\omega}{3}\right)}{F\left(\frac{\omega}{3}\right)}=\frac{\sqrt{1-\varphi^2\left(\frac{\omega}{3}\right)}}{\sqrt{1+e^2\varphi^2\left(\frac{\omega}{3}\right)}},\]
donc
\[\begin{gathered}1=e^2\frac{1-\varphi^2\left(\frac{\omega}{3}\right)}{1+e^2\varphi^2\left(\frac{\omega}{3}\right)}=\frac{e^2-e^2\varphi^2\left(\frac{\omega}{3}\right)}{1+e^2\varphi^2\left(\frac{\omega}{3}\right)},\\a=\frac{\varphi^2\left(\frac{\omega}{3}\right)}{\varphi^2\left(\frac{\omega}{6}\right)}\cdot\frac{1}{e}.\end{gathered}\]

Maintenant on trouvera, en combinant ces équations et remettant pour \(a\) sa valeur \(\sqrt{3}\),
\[\sqrt{3}=e\varphi^2\left(\frac{\omega}{3}\right),\]
donc
\[\varphi^2\left(\frac{\omega}{3}\right)=\frac{\sqrt{3}}{e},\]
et par suite \NFolio{I}{380}\[1=\frac{e^2-e\sqrt{3}}{1+e\sqrt{3}},\]
d'où
\[e^2-2\sqrt{3}.e=1,\]
et
\[e=\sqrt{3}+2.\]

Ayant trouvé \(e\), on aura
\[\varphi^2\left(\frac{\omega}{3}\right)=\frac{\sqrt{3}}{2+\sqrt{3}}=2\sqrt{3}-3.\]
Donc on aura l'équation différentielle
\[\frac{dy}{\sqrt{(1-y^2)[1+(2+\sqrt{3})^2y^2]}}=\sqrt{-3}.\frac{dx}{\sqrt{(1-x^2)[1+(2+\sqrt{3})^2x^2]}},\tag{288}\]
qui sera satisfaite par l'intégrale algébrique
\[y=\sqrt{-1}.x\frac{\sqrt{3}-(2+\sqrt{3})x^2}{1+\sqrt{3}(2+\sqrt{3})x^2}.\]

Si l'on pose \(x\sqrt{2-\sqrt{3}}\) au lieu de \(x\), et \(y\sqrt{2-\sqrt{3}}.\sqrt{-1}\) au lieu de \(y\), on obtiendra l'équation
\[\frac{dy}{\sqrt{1-2\sqrt{3}.y^2-y^4}}=\sqrt{3}\frac{dx}{\sqrt{1+2\sqrt{3}.x^2-x^4}},\tag{289}\]
qui sera satisfaite par
\[y=x\frac{\sqrt{3}-x^2}{1+\sqrt{3}.x^2}.\]

B. Si \(n=2\), on aura l'équation différentielle
\[\frac{dy}{\sqrt{(1-y^2)(1+e^2y^2)}}=\sqrt{-5}\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}},\]
où
\[y=\sqrt{-1}.e^2x\frac{\varphi^2\left(\frac{\omega}{5}\right)-x^2}{1+e^2\varphi^2\left(\frac{\omega}{5}\right).x^2}\cdot\frac{\varphi^2\left(\frac{2\omega}{5}\right)-x^2}{1+e^2\varphi^2\left(\frac{2\omega}{5}\right)\cdot x^2},\]
\[1=e^3\varphi^2\left(\frac{\omega}{10}\right)\varphi^2\left(\frac{3\omega}{10}\right);\quad \sqrt{5}=e^2\varphi^2\left(\frac{\omega}{5}\right)\varphi^2\left(\frac{2\omega}{5}\right).\tag{290}\]
On a \NFolio{I}{381}\[\left\{\begin{aligned}\varphi^2\left(\frac{\omega}{10}\right)&=\varphi^2\left(\frac{\omega}{2}-\frac{2\omega}{5}\right)=\frac{f^2\left(\frac{2\omega}{5}\right)}{F^2\left(\frac{2\omega}{5}\right)},\\\varphi^2\left(\frac{3\omega}{10}\right)&=\varphi^2\left(\frac{\omega}{2}-\frac{\omega}{5}\right)=\frac{f^2\left(\frac{\omega}{5}\right)}{F^2\left(\frac{\omega}{5}\right)},\end{aligned}\right.\tag{291}\]
\[\begin{aligned}\frac{f\left(\frac{2\omega}{5}+\frac{\omega}{5}\right)}{F\left(\frac{2\omega}{5}+\frac{\omega}{5}\right)}&=\frac{f\left(\frac{3\omega}{5}\right)}{F\left(\frac{3\omega}{5}\right)}=\frac{f\left(\frac{2\omega}{5}\right)f\left(\frac{\omega}{5}\right)-\varphi\left(\frac{2\omega}{5}\right)\varphi\left(\frac{\omega}{5}\right)F\left(\frac{2\omega}{5}\right)F\left(\frac{\omega}{5}\right)}{F\left(\frac{2\omega}{5}\right)F\left(\frac{\omega}{5}\right)+e^2\varphi\left(\frac{2\omega}{5}\right)\varphi\left(\frac{\omega}{5}\right)f\left(\frac{2\omega}{5}\right)f\left(\frac{\omega}{5}\right)},\\\frac{f\left(\frac{2\omega}{5}-\frac{\omega}{5}\right)}{F\left(\frac{2\omega}{5}-\frac{\omega}{5}\right)}&=\frac{f\left(\frac{\omega}{5}\right)}{F\left(\frac{\omega}{5}\right)}=\frac{f\left(\frac{2\omega}{5}\right)f\left(\frac{\omega}{5}\right)+\varphi\left(\frac{2\omega}{5}\right)\varphi\left(\frac{\omega}{5}\right)F\left(\frac{2\omega}{5}\right)F\left(\frac{\omega}{5}\right)}{F\left(\frac{2\omega}{5}\right)F\left(\frac{\omega}{5}\right)-e^2\varphi\left(\frac{2\omega}{5}\right)\varphi\left(\frac{\omega}{5}\right)f\left(\frac{2\omega}{5}\right)f\left(\frac{\omega}{5}\right)}.\end{aligned}\]
En multipliant ces valeurs de \(\frac{f\left(\frac{3\omega}{5}\right)}{F\left(\frac{3\omega}{5}\right)}\) et \(\frac{f\left(\frac{\omega}{5}\right)}{F\left(\frac{\omega}{5}\right)}\) entre elles, et remarquant que
\[\begin{aligned}f\left(\frac{3\omega}{5}\right)&=-f\left(\frac{2\omega}{5}\right),\\F\left(\frac{3\omega}{5}\right)&=F\left(\frac{2\omega}{5}\right),\end{aligned}\]
on obtiendra
\[-P=\frac{P^2-\varphi^2\left(\frac{\omega}{5}\right)\varphi^2\left(\frac{2\omega}{5}\right)}{1-e^4.\varphi^2\left(\frac{\omega}{5}\right)\varphi^2\left(\frac{2\omega}{5}\right)\cdot P^2},\]
où l'on a fait pour abréger
\[P=\frac{f\left(\frac{2\omega}{5}\right)f\left(\frac{\omega}{5}\right)}{F\left(\frac{2\omega}{5}\right)F\left(\frac{\omega}{5}\right)}.\]
Cela posé les équations (290, 291) donneront
\[1=e^3P^2,\quad \varphi^2\left(\frac{\omega}{5}\right)\varphi^2\left(\frac{2\omega}{5}\right)=\frac{\sqrt{5}}{e^2},\]
donc, en substituant,
\[-\frac{1}{e\sqrt{e}}=\frac{\frac{1}{e^3}-\frac{\sqrt{5}}{e^2}}{1-\frac{\sqrt{5}}{e}}=\frac{1}{e^2}\frac{1-e\sqrt{5}}{e-\sqrt{5}},\] \NFolio{I}{382}d'où
\[\begin{gathered}-\sqrt{e}=\frac{1-e\sqrt{5}}{e-\sqrt{5}},\\e^3-1-(5+2\sqrt{5})e(e-1)=0.\end{gathered}\]
Les racines de cette équation sont
\[e=1,\quad e=2+\sqrt{5}-2\sqrt{2+\sqrt{5}},\quad e=2+\sqrt{5}+2\sqrt{2+\sqrt{5}}.\]
La dernière de ces racines,
\[e=2+\sqrt{5}+2\sqrt{2+\sqrt{5}}=\left[\frac{\sqrt{5}+1}{2}+\sqrt{\frac{\sqrt{5}+1}{2}}\right]^2,\]
répond à la question, car l'équation
\[1=e^3\varphi^2\left(\frac{\omega}{10}\right)\varphi^2\left(\frac{3\omega}{10}\right)\]
fait voir que \(e\) doit être plus grand que l'unité. Connaissant \(e\), on trouve la valeur des quantités \(\varphi\left(\frac{\omega}{5}\right)\) et \(\varphi\left(\frac{2\omega}{5}\right)\) comme il suit.

Nous avons
\[1=e^3P^2=e^3\frac{f^2\left(\frac{\omega}{5}\right)f^2\left(\frac{2\omega}{5}\right)}{F^2\left(\frac{\omega}{5}\right)F^2\left(\frac{2\omega}{5}\right)};\]
or en faisant \(\varphi\left(\frac{\omega}{5}\right)=\alpha\) et \(\varphi\left(\frac{2\omega}{5}\right)=\beta\), on aura
\[\begin{aligned}&f^2\left(\frac{\omega}{5}\right)=1-\alpha^2,\quad f^2\left(\frac{2\omega}{5}\right)=1-\beta^2,\\&F^2\left(\frac{\omega}{5}\right)=1+e^2\alpha^2,\quad F^2\left(\frac{2\omega}{5}\right)=1+e^2\beta^2,\end{aligned}\]
donc
\[\begin{gathered}(1+e^2\alpha^2)(1+e^2\beta^2)=e^3(1-\alpha^2)(1-\beta^2),\\1+e^2(\alpha^2+\beta^2)+e^4\alpha^2\beta^2=e^3-e^3(\alpha^2+\beta^2)+e^3\alpha^2\beta^2,\\e^3-1-e^3(e-1)\alpha^2\beta^2=e^2(e+1)(\alpha^2+\beta^2);\end{gathered}\]
or nous avons trouvé plus haut, \(\alpha^2\beta^2=\frac{\sqrt{5}}{e^2}\), donc
\[e^3-1-e(e-1)\sqrt{5}=e^2(e+1)(\alpha^2+\beta^2).\] \NFolio{I}{383}Donc on connaît \(\alpha^2\beta^2\) et \(\alpha^2+\beta^2\), et par suite \(\alpha^2\) et \(\beta^2\) par la résolution d'une équation du second degré. On a donc aussi la valeur de \(y\), qui satisfait à l'équation
\[\begin{aligned}&\frac{dy}{\sqrt{(1-y^2)[1+(2+\sqrt{5}+2\sqrt{2+\sqrt{5}})^2y^2]}}\\&\quad=\sqrt{-5}\frac{dx}{\sqrt{(1-x^2)[1+(2+\sqrt{5}+2\sqrt{2+\sqrt{5}})^2x^2]}}.\end{aligned}\tag{292}\]
Si l'on pose \(\frac{x}{\sqrt{e}}\) au lieu de \(x\), et \(\frac{y\sqrt{-1}}{\sqrt{e}}\) au lieu de \(y\), on obtiendra l'équation
\[\frac{dy}{\sqrt{1-4\sqrt{2+\sqrt{5}}.y^2-y^4}}=\sqrt{5}\frac{dx}{\sqrt{1+4\sqrt{2+\sqrt{5}}.x^2-x^4}},\tag{293}\]
où
\[y=x\cdot\frac{\sqrt{5}-\sqrt{10+10\sqrt{5}}.x^2+x^4}{1+\sqrt{10+10\sqrt{5}}.x^2+\sqrt{5}.x^4}.\]

\Head{52.}
Dans les deux cas que nous venons de considérer, il n'était pas difficile de trouver la valeur de la quantité \(e\), mais la valeur de \(n\) étant plus grande, on parviendra à des équations algébriques, qui peut-être ne seront pas résolubles algébriquement.

Néanmoins on peut dans tous les cas exprimer la valeur de \(e\) par des séries, et comme leur forme est très remarquable, je vais les rapporter ici.

En faisant dans la formule (206) \(\alpha=1\), on aura, en remarquant que \(c=1\), \(\varphi\left(\frac{\omega}{2}\right)=\frac{1}{c}\),
\[e\omega=4\pi\left(\frac{\varrho}{\varrho^2+1}+\frac{\varrho^3}{\varrho^6+1}+\frac{\varrho^5}{\varrho^{10}+1}+\cdots\right),\tag{294}\]
où
\[\varrho=h^{\frac{\varpi}{\omega}\frac{\pi}{2}}.\]

En faisant de même dans la formule (204) \(\alpha=\frac{\varpi}{2}i\), on aura \(\varphi\left(\frac{\varpi}{2}i\right)=\frac{i}{e}\); \(\varepsilon=h^{\frac{\pi}{2}i}=\cos\frac{\pi}{2}+i\sin\frac{\pi}{2}=i\), donc \NFolio{I}{384}\[\frac{i}{e}=\frac{2}{e}\frac{\pi}{\varpi}\left(\frac{i-i^{-1}}{r+r^{-1}}-\frac{i^3-i^{-3}}{r^3+r^{-3}}+\cdots\right),\]
c'est-à-dire
\[\varpi=4\pi\left(\frac{r}{r^2+1}+\frac{r^3}{r^6+1}+\frac{r^5}{r^{10}+1}+\cdots\right),\]
où
\[r=h^{\frac{\omega}{\varpi}\frac{\pi}{2}}.\]
Maintenant dans le cas que nous considérons, on a
\[\frac{\omega}{\varpi}=\sqrt{2n+1},\]
et par conséquent
\[\omega=4\pi\sqrt{2n+1}\left\{\frac{h^{\frac{\pi}{2}\sqrt{2n+1}}}{h^{\pi\sqrt{2n+1}}+1}+\frac{h^{\frac{3\pi}{2}\sqrt{2n+1}}}{h^{3\pi\sqrt{2n+1}}+1}+\cdots\right\}.\tag{295}\]
Cette formule donne la valeur de
\[\omega=2\int_0^1\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}.\]
Ensuite on aura la valeur de \(e\) par la formule (294) qui donne, en substituant pour \(\varrho\) sa valeur \(h^{\frac{\varpi}{\omega}\frac{\pi}{2}}=h^{\frac{1}{\sqrt{2n+1}}\frac{\pi}{2}}\),
\[e=\frac{4\pi}{\omega}\left\{\frac{h^{\frac{\pi}{2}\frac{1}{\sqrt{2n+1}}}}{h^{\frac{\pi}{\sqrt{2n+1}}}+1}+\frac{h^{\frac{3\pi}{2}\frac{1}{\sqrt{2n+1}}}}{h^{\frac{3\pi}{\sqrt{2n+1}}}+1}+\cdots\right\},\tag{296}\]
\(h\) est le nombre \(2,7182818\ldots\).

\ShortRule
\Head{\SecMark{I-16-s344}{Addition au mémoire précédent.}\emph{Addition au mémoire précédent.}}
Ayant terminé le mémoire précédent sur les fonctions elliptiques, une note sur les mêmes fonctions par M. \emph{C. G. J. Jacobi}, inserée\Sic{M0206} dans le n\textsuperscript{o} 123, année 1827, du recueil de M. \emph{Schumacher} qui a pour titre ”\emph{Astronomische Nachrichten}”, m'est venue sous les yeux. M. \emph{Jacobi} donne le théorème suivant:

\NFolio{I}{385}Soit \(p\) un nombre impair et \(\theta'\) un angle tel qu'on ait, en désignant l'intégrale \(\int\frac{d\theta}{\sqrt{1-k^2\sin^2\theta}}\), prise de \(0\) jusqu'à \(\theta\), par \(F(k,\theta)\),
\[F(k,\theta')=\frac{1}{p}F(k,90^\circ),\]
et en général \(\theta^{(m)}\) un angle tel qu'on ait
\[F(k,\theta^{(m)})=\frac{m}{p}F(k,90^\circ);\]
soit déterminé encore l'angle \(\psi\) par l'équation
\[\operatorname{tang}(45^\circ-\frac{1}{2}\psi)=\frac{\operatorname{tang}\frac{1}{2}(\theta'-\theta)}{\operatorname{tang}\frac{1}{2}(\theta'+\theta)}\cdot\frac{\operatorname{tang}\frac{1}{2}(\theta'''+\theta)}{\operatorname{tang}\frac{1}{2}(\theta'''-\theta)}\cdots\frac{\operatorname{tang}\frac{1}{2}(\theta^{(p-2)}\pm\theta)}{\operatorname{tang}\frac{1}{2}(\theta^{(p-2)}\mp\theta)}\operatorname{tang}(45^\circ\mp\frac{1}{2}\theta):\]
on aura
\[F(k,\theta)=\mu.F(\lambda,\psi).\]

Il faut admettre le signe supérieur si \(p\) est de la forme \(4n+1\), et le signe inférieur, si \(p\) est de la forme \(4n-1\). \(\psi\) doit être pris entre \(\frac{m}{2}\pi\) et \(\frac{m+1}{2}\pi\), si \(\theta\) tombe entre \(\theta^{(m)}\) et \(\theta^{(m+1)}\). Les constantes \(\mu\) et \(\lambda\) se déterminent de différentes manières. On a par exemple
\[\begin{aligned}\mu&=\frac{1}{2(\operatorname{cosec}\theta'-\operatorname{cosec}\theta'''+\cdots\mp\operatorname{cosec}\theta^{(p-2)}\pm\frac{1}{2})},\\\lambda&=2k\mu(\sin\theta'-\sin\theta'''+\cdots\mp\sin\theta^{(p-2)}\pm\frac{1}{2}).\end{aligned}\]

Ce théorème élégant que M. \emph{Jacobi} donne sans démonstration est contenu comme cas particulier dans la formule (227) du mémoire précédent, et au fond il est le même que celui de la formule (270). Nous allons le démontrer.

En faisant dans l'intégrale
\[\alpha=\int_0^x\frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}},\]
\(x=\sin\theta\), on aura
\[\alpha=\int_0^\theta\frac{d\theta}{\sqrt{1-k^2\sin^2\theta}};\]
mais
\[x=\varphi\alpha,\] \NFolio{I}{386}donc
\[\alpha=F(k,\theta)\quad\text{donne}\quad\sin\theta=\varphi\alpha.\]

Si \(\theta=90^\circ\), on a \(x=1\), donc
\[\frac{\omega}{2}=F(k,90^\circ).\]
Donc en faisant \(\theta=\theta^{(m)}\), on aura
\[F(k,\theta^{(m)})=\frac{m}{p}\frac{\omega}{2}\quad\text{et}\quad\sin\theta^{(m)}=\varphi\left(\frac{m}{p}\frac{\omega}{2}\right).\]
Cela posé, faisons dans les formules (269') et (270),
\[\begin{gathered}e_1^2=-\lambda^2,\quad e^2=-k^2,\quad \mu=\frac{(-1)^n}{a},\\x=(-1)^n\sin\theta,\quad y=\sin\psi,\quad 2n+1=p,\end{gathered}\]
il viendra
\[\int\frac{d\theta}{\sqrt{1-k^2\sin^2\theta}}=\pm\mu\int\frac{d\psi}{\sqrt{1-\lambda^2\sin^2\psi}}+C,\tag{1}\]
où les quantités \(\mu\), \(\lambda\), \(\psi\) sont déterminées par les équations
\[\begin{aligned}\lambda&=k^{2n+1}(\sin\theta'.\sin\theta'''\ldots\sin\theta^{(2n-1)})^4,\\\mu&=\left(\frac{\sin\theta'.\sin\theta'''\ldots\sin\theta^{(2n-1)}}{\sin\theta''.\sin\theta''''\ldots\sin\theta^{(2n)}}\right)^2,\end{aligned}\]
\[\begin{aligned}&\sin\psi\\&=\frac{k^{n+\frac{1}{2}}}{\sqrt{\lambda}}\sin\theta\frac{(\sin^2\theta''-\sin^2\theta)(\sin^2\theta''''-\sin^2\theta)\ldots(\sin^2\theta^{(2n)}-\sin^2\theta)}{(1-k^2\sin^2\theta''\sin^2\theta)(1-k^2\sin^2\theta''''\sin^2\theta)\ldots(1-k^2\sin^2\theta^{(2n)}\sin^2\theta)}.\end{aligned}\tag{2}\]
Nous supposons \(k\) moindre que l'unité, car dans le cas contraire \(\omega\) serait une quantité imaginaire.

Cela posé, considérons les équations (249). En remarquant que \(c_1=c=1\), on en tire
\[\sqrt{\frac{1-y}{1+y}}=\frac{t}{t_1}\sqrt{\frac{1-x}{1+x}},\]
où
\[\frac{t}{t_1}=\frac{\varphi\left(\frac{\omega}{2}+\alpha\right)-x}{\varphi\left(\frac{\omega}{2}+\alpha\right)+x}\cdot\frac{\varphi\left(\frac{\omega}{2}+2\alpha\right)-x}{\varphi\left(\frac{\omega}{2}+2\alpha\right)+x}\cdots\frac{\varphi\left(\frac{\omega}{2}+n\alpha\right)-x}{\varphi\left(\frac{\omega}{2}+n\alpha\right)+x},\] \NFolio{I}{387}ou, en faisant \(\alpha=\frac{2m\omega}{2n+1}\) et \(m=-1\),
\[\frac{t}{t_1}=\frac{\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)+x}{\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)-x}\cdot\frac{\varphi\left(\frac{2n-3}{2n+1}\frac{\omega}{2}\right)-x}{\varphi\left(\frac{2n-3}{2n+1}\frac{\omega}{2}\right)+x}\cdots\frac{(-1)^n\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)-x}{(-1)^n\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)+x}.\]
Maintenant on a
\[x=(-1)^n\sin\theta,\quad\text{et}\quad\varphi\left(\frac{m}{2n+1}\frac{\omega}{2}\right)=\sin\theta^{(m)},\]
donc en substituant:
\[\sqrt{\frac{1-\sin\psi}{1+\sin\psi}}=\sqrt{\frac{1-(-1)^n\sin\theta}{1+(-1)^n\sin\theta}}\cdot\frac{\sin\theta'-\sin\theta}{\sin\theta'+\sin\theta}\cdot\frac{\sin\theta'''+\sin\theta}{\sin\theta'''-\sin\theta}\cdots\frac{\sin\theta^{(2n-1)}+(-1)^n\sin\theta}{\sin\theta^{(2n-1)}-(-1)^n\sin\theta},\]
et de là
\[\begin{aligned}&\operatorname{tang}(45^\circ-\frac{1}{2}\psi)\\&\quad=\frac{\operatorname{tang}\frac{1}{2}(\theta'-\theta)}{\operatorname{tang}\frac{1}{2}(\theta'+\theta)}\cdot\frac{\operatorname{tang}\frac{1}{2}(\theta'''+\theta)}{\operatorname{tang}\frac{1}{2}(\theta'''-\theta)}\cdots\frac{\operatorname{tang}\frac{1}{2}[\theta^{(2n-1)}+(-1)^n\theta]}{\operatorname{tang}\frac{1}{2}[\theta^{(2n-1)}-(-1)^n\theta]}\operatorname{tang}[45^\circ-(-1)^n\frac{1}{2}\theta].\end{aligned}\]
C'est précisément la formule de M. \emph{Jacobi}.

Dans la formule (1), on peut toujours supposer le second membre positif. En effet, en différentiant, on aura
\[\pm\mu d\psi=\frac{\sqrt{1-\lambda^2\sin^2\psi}}{\sqrt{1-k^2\sin^2\theta}}\cdot d\theta.\]
En supposant \(\theta\) toujours croissant, le second membre sera toujours positif. Donc en déterminant la valeur \(\psi\) de sorte qu'elle soit croissante et décroissante en même temps que \(\theta\), on doit prendre le signe supérieur. On a donc
\[\int_0\frac{d\theta}{\sqrt{1-k^2\sin^2\theta}}=\mu\int_0\frac{d\psi}{\sqrt{1-\lambda^2\sin^2\psi}},\]
ou bien
\[F(k,\theta)=\mu F(\lambda,\psi).\]
En remarquant que \(\psi\) doit être croissant et décroissant en même temps que \(\theta\), et en ayant égard à la formule (2), on tirera aisément la conséquence que \(\psi\) doit tomber entre \(\frac{m}{2}\pi\) et \(\frac{m+1}{2}\pi\), si \(\theta\) tombe entre \(\theta^{(m)}\) et \(\theta^{(m+1)}\).

\NFolio{I}{388}Quant aux quantités \(\lambda\) et \(\mu\), il est évident qu'elles ont nécessairement les mêmes valeurs que celles de M. \emph{Jacobi}. Mais les expressions que j'ai données seront plus commodes pour l'application, et font voir clairement que \(\lambda\) est extrêmement petit, si \(n\) est un peu grand. Au reste on peut sans difficulté démontrer leur identité à l'aide de la formule (257).

\PaperStart{I-17}{2}{I, XVII. L'équation φx+φy=ψ(xfy+yfx)}{1}
\NFolio{I}{389}\PaperNo{XVII.}
\PaperTitle{SUR LES FONCTIONS QUI SATISFONT A L'ÉQUATION \(\varphi x+\varphi y=\psi(xfy+yfx)\).}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle,} Bd. 2, Berlin 1827.}
\ShortRule
L'équation
\[\varphi x+\varphi y=\psi(xfy+yfx),\]
est satisfaite lorsque
\[fy=\frac{1}{2}y\quad\text{et}\quad\varphi x=\psi x=\log x;\]
car cela donne
\[\log x+\log y=\log xy;\]
de même lorsque
\[fy=\sqrt{1-y^2}\quad\text{et}\quad\varphi x=\psi x=\operatorname{arc\,sin}x,\]
ce qui donne
\[\operatorname{arc\,sin}x+\operatorname{arc\,sin}y=\operatorname{arc\,sin}(x\sqrt{1-y^2}+y\sqrt{1-x^2}).\]

Il serait possible qu'on pût encore satisfaire à la même équation d'autres manières. C'est ce que nous allons examiner. Soit pour abréger
\[xfy+yfx=r,\]
l'équation de condition devient
\[\varphi x+\varphi y=\psi r.\tag{1}\]
En différentiant cette équation par rapport à \(x\) et à \(y\), on aura, en faisant usage de la notation de Lagrange, \NFolio{I}{390}\[\varphi'x=\psi'r\frac{dr}{dx}\quad\text{et}\quad\varphi'y=\psi'r\frac{dr}{dy}.\]
De ces équations on tire, en éliminant la fonction \(\psi'r\),
\[\varphi'x\frac{dr}{dy}=\varphi'y\frac{dr}{dx}.\]
Or l'expression de \(r\) donne
\[\frac{dr}{dx}=fy+yf'x\quad\text{et}\quad\frac{dr}{dy}=fx+xf'y\tag{2}\]
donc en substituant,
\[\varphi'y(fy+yf'x)=\varphi'x(fx+xf'y).\tag{3}\]
En donnant maintenant à la quantité variable \(y\) la valeur particulière zéro, ce qui est permis parce que \(x\) et \(y\) sont des quantités indépendantes entre elles, et en faisant pour abréger
\[\varphi'(0)=a,\quad f(0)=\alpha,\quad f'(0)=\alpha',\]
l'équation (3) prendra la forme
\[a\alpha-\varphi'x(fx+\alpha'x)=0,\]
d'où l'on tire, en écrivant \(y\) au lieu de \(x\),
\[a\alpha-\varphi'y(fy+\alpha'y)=0.\]
Ces deux équations donnent
\[\varphi'x=\frac{a\alpha}{fx+\alpha'x}\quad\text{et}\quad\varphi'y=\frac{a\alpha}{fy+\alpha'y};\tag{4}\]
donc en intégrant,
\[\varphi x=a\alpha\int\frac{dx}{fx+\alpha'x}.\tag{5}\]

De cette manière la fonction \(\varphi x\) est déterminée par \(fx\). Il s'agit donc de trouver la fonction \(fx\). En substituant dans l'équation (3) les expressions (4) des fonctions \(\varphi'x\) et \(\varphi'y\), et réduisant, on trouvera
\[(fx+\alpha'x)(fy+yf'x)=(fy+\alpha'y)(fx+xf'y)\tag{6}\]
d'où l'on tire, en développant,
\[\begin{aligned}&fx.fy+\alpha'xfy+yfx.f'x+\alpha'xyf'x\\&\quad-fx.fy-\alpha'yfx-xfy.f'y-\alpha'xyf'y=0,\end{aligned}\tag{7}\] \NFolio{I}{391}ou bien
\[x(\alpha'fy-fy.f'y-\alpha'yf'y)-y(\alpha'fx-fx.f'x-\alpha'xf'x)=0,\tag{8}\]
ou en divisant par \(xy\)
\[\frac{1}{y}(\alpha'fy-fy.f'y-\alpha'yf'y)-\frac{1}{x}(\alpha'fx-fx.f'x-\alpha'xf'x)=0.\tag{9}\]
Les quantités \(x\) et \(y\) étant indépendantes entre elles, cette équation ne peut avoir lieu à moins qu'on n'ait
\[\frac{1}{y}(\alpha'fy-fy.f'y-\alpha'yf'y)=\frac{1}{x}(\alpha'fx-fx.f'x-\alpha'xf'x)=\text{Const.}\]
Soit donc
\[\frac{1}{x}(\alpha'fx-fx.f'x-\alpha'xf'x)=m;\tag{10}\]
on aura
\[f'x(fx+\alpha'x)+(mx-\alpha'fx)=0.\tag{11}\]
Par cette équation la fonction \(fx\) est déterminée. On peut l'intégrer en faisant
\[fx=xz;\]
car alors on a
\[f'x.dx=zdx+xdz,\]
d'où l'on tire en substituant,
\[(zdx+xdz)(xz+\alpha'x)+(mx-\alpha'xz)dx=0,\]
ce qui donne, en divisant par \(x\),
\[(zdx+xdz)(z+\alpha')+(m-\alpha'z)dx=0,\]
ou
\[[z(z+\alpha')+m-\alpha'z]dx+xdz(z+\alpha')=0,\]
ou bien
\[(z^2+m)dx+xdz(z+\alpha')=0,\]
ou en divisant par \(x(z^2+m)\),
\[\frac{dx}{x}=-\frac{dz(z+\alpha')}{z^2+m},\]
donc en intégrant,
\[\int\frac{dx}{x}=-\int\frac{zdz}{z^2+m}-\alpha'\int\frac{dz}{z^2+m}.\] \NFolio{I}{392}Soit \(m=-n^2\), on aura
\[\int\frac{dx}{x}=\log x,\quad\int\frac{zdz}{z^2-n^2}=\frac{1}{2}\log(z^2-n^2),\quad\int\frac{dz}{z^2-n^2}=\frac{1}{2n}\log\frac{z-n}{z+n},\]
donc en substituant et en ajoutant une constante \(c\),
\[\log c-\log x=\frac{1}{2}\log(z^2-n^2)+\frac{\alpha'}{2n}\log\frac{z-n}{z+n},\]
ou
\[\log\frac{c}{x}=\log\left\{(z^2-n^2)^{\frac{1}{2}}\left(\frac{z-n}{z+n}\right)^{\frac{\alpha'}{2n}}\right\}\]
d'où
\[\frac{c}{x}=(z^2-n^2)^{\frac{1}{2}}\left(\frac{z-n}{z+n}\right)^{\frac{\alpha'}{2n}}.\]
Mais on avait \(fx=xz\); donc \(z=\frac{fx}{x}\), et par suite en substituant,
\[\frac{c}{x}=\frac{[(fx)^2-n^2x^2]^{\frac{1}{2}}}{x}\left(\frac{fx-nx}{fx+nx}\right)^{\frac{\alpha'}{2n}},\]
ou bien
\[c=(fx-nx)^{\frac{1}{2}+\frac{\alpha'}{2n}}(fx+nx)^{\frac{1}{2}-\frac{\alpha'}{2n}},\]
ou en élevant à la \(2n\)\textsuperscript{ième} puissance,
\[c^{2n}=(fx-nx)^{n+\alpha'}(fx+nx)^{n-\alpha'};\tag{12}\]
\(x=0\) donne \(c=\alpha\), à cause de \(f(0)=\alpha\).

Voilà l'équation de laquelle dépend la fonction \(fx\). Elle n'est pas en général résoluble, parce que \(n\) et \(\alpha'\) sont deux quantités indéterminées, qui peuvent même être imaginaires. L'équation (12) contient la forme la plus générale de la fonction \(fx\), et on peut démontrer qu'elle satisfait à l'équation de condition donnée dans toute sa généralité. En effet la fonction \(fx\) satisfait à l'équation (11), et on voit par la forme de l'équation (9) qu'elle satisfait aussi à cette équation. Or l'équation (6) est l'équation (9) sous une forme différente. Donc la fonction \(fx\) satisfait aussi à l'équation (6). De l'équation (6) on tire l'équation (3) en faisant \(\varphi'x=\frac{a\alpha}{fx+\alpha'x}\), et l'équation (3) donne, en faisant \(xfy+yfx=r\),
\[\varphi'x\frac{dr}{dy}-\varphi'y\frac{dr}{dx}=0.\] \NFolio{I}{393}En intégrant cette équation différentielle partielle par les règles connues, on trouvera
\[r=F(\varphi x+\varphi y),\]
d'où
\[\varphi x+\varphi y=\psi r,\]
ou bien
\[\varphi x+\varphi y=\psi(xfy+yfx),\]
ce qui est l'équation de condition donnée.

Il reste encore à trouver la fonction \(\psi\). A cet effet soit \(y=0\), on aura, en remarquant que \(f(0)=\alpha\),
\[\varphi x=\psi(\alpha x)-\varphi(0),\]
ou, en mettant \(\frac{x}{\alpha}\) au lieu de \(x\),
\[\psi x=\varphi\left(\frac{x}{\alpha}\right)+\varphi(0).\]

On trouve donc, en résumant, que les formes les plus générales des fonctions satisfaisant à l'équation de condition
\[\varphi x+\varphi y=\psi(xfy+yfx)\]
sont les suivantes:
\[\varphi x=a\alpha\int\frac{dx}{fx+\alpha'x}\]
et
\[\psi x=\varphi(0)+\varphi\left(\frac{x}{\alpha}\right)=a\alpha\int\frac{dx}{\alpha f\left(\frac{x}{\alpha}\right)+\alpha'x}+\varphi(0),\]
où \(fx\) dépend de l'équation
\[\alpha^{2n}=(fx-nx)^{n+\alpha'}(fx+nx)^{n-\alpha'}.\]

Soit par exemple
\[n=\alpha'=\frac{1}{2},\]
on aura
\[\alpha=fx-\frac{1}{2}x;\]
donc
\[fx=\alpha+\frac{1}{2}x,\]
et par suite
\[\begin{gathered}\varphi x=a\alpha\int\frac{dx}{\alpha+x}=a\alpha\log(\alpha+x)+k,\\\psi x=\varphi(0)+\varphi\left(\frac{x}{\alpha}\right)=2k+a\alpha\log\alpha+a\alpha\log\left(\alpha+\frac{x}{\alpha}\right),\end{gathered}\] \NFolio{I}{394}ou
\[\psi x=2k+a\alpha\log(\alpha^2+x).\]

L'équation de condition devient donc
\[\begin{aligned}&k+a\alpha\log(\alpha+x)+k+a\alpha\log(\alpha+y)\\&\quad=2k+a\alpha\log[\alpha^2+x(\alpha+\frac{1}{2}y)+y(\alpha+\frac{1}{2}x)];\end{aligned}\]
ce qui a effectivement lieu, car les deux membres de cette équation se réduisent à
\[2k+a\alpha\log(\alpha^2+\alpha x+\alpha y+xy).\]

La fonction \(\varphi x\) est trouvée ci-dessus sous forme d'intégrale. On peut aussi trouver une forme finie pour cette fonction par des logarithmes, en supposant la fonction \(fx\) connue. Soit
\[fx+nx=v\quad\text{et}\quad fx-nx=t,\]
l'équation (12) donne
\[\alpha^{2n}=v^{n-\alpha'}t^{n+\alpha'},\]
donc
\[t^{n+\alpha'}=\alpha^{2n}v^{\alpha'-n},\]
d'où
\[t=\alpha^{\frac{2n}{n+\alpha'}}v^{\frac{\alpha'-n}{\alpha'+n}}.\]
Or \(fx=\frac{1}{2}(v+t)\) et \(nx=\frac{1}{2}(v-t)\), donc
\[fx=\frac{1}{2}\left(v+\alpha^{\frac{2n}{n+\alpha'}}v^{\frac{\alpha'-n}{\alpha'+n}}\right),\]
et
\[x=\frac{1}{2n}v-\frac{1}{2n}\alpha^{\frac{2n}{n+\alpha'}}v^{\frac{\alpha'-n}{\alpha'+n}},\]
d'où l'on tire en différentiant
\[dx=\left\{\frac{1}{2n}-\frac{\alpha'-n}{2n(\alpha'+n)}\alpha^{\frac{2n}{n+\alpha'}}v^{\frac{-2n}{\alpha'+n}}\right\}dv.\]
On trouve de même
\[fx+\alpha'x=\left(\frac{1}{2}+\frac{\alpha'}{2n}\right)v+\left(\frac{1}{2}-\frac{\alpha'}{2n}\right)\alpha^{\frac{2n}{n+\alpha'}}v^{\frac{\alpha'-n}{\alpha'+n}},\]
ou bien
\[fx+\alpha'x=(n+\alpha')\left\{\frac{1}{2n}-\frac{\alpha'-n}{2n(\alpha'+n)}\alpha^{\frac{2n}{n+\alpha'}}v^{-\frac{2n}{\alpha'+n}}\right\}v;\]
donc \NFolio{I}{395}\[\frac{dx}{fx+\alpha'x}=\frac{dv}{(n+\alpha')v},\]
ce qui donne en intégrant,
\[\int\frac{dx}{fx+\alpha'x}=\frac{1}{n+\alpha'}\log cv=\frac{\varphi x}{a\alpha};\]
où \(c\) est une constante arbitraire. En mettant donc pour \(v\) sa valeur \(fx+nx\), on aura
\[\varphi x=\frac{a\alpha}{n+\alpha'}\log(cnx+cfx).\tag{13}\]

Dans les deux cas \(\alpha'=\infty\), et \(n=0\), la fonction \(fx\) prend une valeur particulière. Pour la trouver, il faut recourir à l'équation différentielle (11).

Soit d'abord \(n=0\), l'équation (11) donne, à cause de \(m=-n^2\),
\[f'x(fx+\alpha'x)-\alpha'fx=0.\]
Soit
\[fx=zx,\]
on trouvera
\[\frac{dx}{x}=-\frac{dz(z+\alpha')}{z^2}=-\frac{dz}{z}-\frac{\alpha'dz}{z^2},\]
et en intégrant
\[\log c'+\log x=-\log z+\frac{\alpha'}{z},\quad\text{ou}\quad\log(c'xz)=\frac{\alpha'}{z},\]
ou, puisque \(z=\frac{fx}{x}\),
\[\log(c'fx)=\frac{\alpha'x}{fx},\quad\text{ou}\quad\alpha'x=fx.\log(c'fx).\]

Pour \(x=0\), on a \(0=\alpha\log c'\alpha\), donc \(c'\alpha=1\) et \(c'=\frac{1}{\alpha}\), donc
\[\alpha'x=fx.\log\left(\frac{fx}{\alpha}\right),\tag{14}\]
où\Sic{M0207}
\[e^{\alpha'x}=\left(\frac{fx}{\alpha}\right)^{fx}.\]

Cette équation détermine donc la fonction \(fx\) dans le cas où \(n=0\). L'équation (13) donne dans ce cas
\[\varphi x=\frac{a\alpha}{\alpha'}\log(cfx)=\frac{a\alpha}{\alpha'}\log(c\alpha)+\frac{a\alpha}{\alpha'}\log\left(\frac{fx}{\alpha}\right);\] \NFolio{I}{396}en vertu de (14) on a
\[\log\left(\frac{fx}{\alpha}\right)=\frac{\alpha'x}{fx},\]
donc
\[\varphi x=\frac{a\alpha}{\alpha'}\log c\alpha+\frac{a\alpha x}{fx}.\tag{15}\]
De plus
\[\psi x=\varphi(0)+\varphi\left(\frac{x}{\alpha}\right)=\frac{2a\alpha}{\alpha'}\log c\alpha+\frac{ax}{f\left(\frac{x}{\alpha}\right)}.\tag{16}\]
L'équation de condition devient donc
\[\frac{a\alpha}{\alpha'}\log c\alpha+\frac{a\alpha x}{fx}+\frac{a\alpha}{\alpha'}\log c\alpha+\frac{a\alpha y}{fy}=\frac{2a\alpha}{\alpha'}\log c\alpha+\frac{a(xfy+yfx)}{f\left(\frac{xfy+yfx}{\alpha}\right)},\]
c'est-à-dire qu'on aura
\[\alpha f\left(\frac{xfy+yfx}{\alpha}\right)=fx.fy.\tag{17}\]

Pour examiner cette équation, nous mettrons au lieu de \(x\) et de \(y\) leurs valeurs \(\frac{fx}{\alpha'}\log\frac{fx}{\alpha}\) et \(\frac{fy}{\alpha'}\log\frac{fy}{\alpha}\) tirées de l'équation (14), ce qui donne
\[\alpha f\left\{\frac{fx.fy\log\frac{fx.fy}{\alpha^2}}{\alpha\alpha'}\right\}=fy.fx=\alpha fr,\tag{18}\]
en faisant pour abréger
\[\frac{fx.fy.\log\frac{fx.fy}{\alpha^2}}{\alpha\alpha'}=r.\tag{19}\]
Il s'ensuit
\[2\log\alpha+\log\frac{fr}{\alpha}=\log(fx.fy).\]
Or en vertu de l'équation (14) on a \(\log\frac{fr}{\alpha}=\frac{\alpha'r}{fr}\), donc en substituant,
\[2\log\alpha+\frac{\alpha'r}{fr}=\log(fx.fy).\tag{20}\]
Mais puisque \(fr=\frac{fx.fy}{\alpha}\) (18), on a en vertu de (19) \(\frac{fr.\log\left(\frac{fx.fy}{\alpha^2}\right)}{\alpha'}=r\), donc \(\frac{\alpha'r}{fr}=\log\left(\frac{fx.fy}{\alpha^2}\right)\), et par conséquent: \(2\log\alpha+\log\left(\frac{fx.fy}{\alpha^2}\right)=\log(fx.fy)\), ce qui a effectivement lieu comme on le voit aisément.

\NFolio{I}{397}Soit ensuite \(\alpha'=\infty\). En mettant dans ce cas l'équation (11) sous la forme
\[\frac{fx.f'x}{\alpha'}+xf'x+\frac{mx}{\alpha'}-fx=0,\]
il est clair qu'on doit avoir \(xf'x-fx=0\), lorsque \(m\) est fini. Il faut donc que
\[\frac{f'x.dx}{fx}=\frac{dx}{x},\quad\text{ou}\quad fx=cx.\]

Si
\[m=-p\alpha'\]
on a
\[xf'x-px-fx=0.\]
Soit
\[fx=xz,\]
on aura
\[x(xdz+zdx)-(px+xz)dx=0,\]
ou
\[xdz=pdx;\]
donc
\[z=p\log cx=\frac{fx}{x},\]
et par suite
\[fx=px\log cx.\]

Pour trouver \(\varphi x\), on substituera la valeur de la fonction \(fx\) dans l'équation (3); on aura, à cause de \(f'x=p\log cx+p\),
\[\varphi'y(py\log cy+yp\log cx+py)-\varphi'x(px\log cx+xp\log cy+px)=0;\]
donc, en divisant par \(p(\log c^2xy+1)\),
\[y\varphi'y-x\varphi'x=0,\]
donc
\[x\varphi'x=k\quad\text{et}\quad d\varphi x=\frac{kdx}{x},\]
d'où
\[\varphi x=k\log mx.\]

L'équation de condition donnée deviendra donc
\[k\log mx+k\log my=\psi(xpy\log cy+ypx\log cx),\]
ou
\[k\log m^2xy=\psi(pxy\log c^2xy),\]
ou, en faisant \(pxy\log c^2xy=r\) et \(xy=v\), \NFolio{I}{398}\[\psi r=k\log m^2v.\]

Par le même procédé, qui a donné ci-dessus les fonctions qui satisfont à l'équation
\[\varphi x+\varphi y=\psi(xfy+yfx),\]
on peut trouver les fonctions inconnues dans toute autre équation à deux quantités variables. En effet, on peut, par des différentiations successives par rapport aux deux quantités variables, trouver autant d'équations qu'il est nécessaire pour éliminer des fonctions quelconques, de sorte qu'on parviendra à une équation qui ne contient qu'une seule de ces fonctions, et qui sera en général une équation différentielle d'un certain ordre. On peut donc en général trouver chacune de ces fonctions par une seule équation. Il s'ensuit qu'une telle équation n'est que très rarement possible. Car, comme la forme d'une fonction quelconque contenue dans l'équation de condition donnée, en vertu de l'équation même, doit être indépendante des formes des autres fonctions, il est évident qu'en général on ne peut considérer aucune de ces fonctions comme donnée. Ainsi par exemple l'équation ci-dessus ne pourrait plus être satisfaite, si la fonction \(fx\) avait eu une forme différente de celle qu'on vient de trouver.

\PaperStart{I-18}{2}{I, XVIII. Note sur un mémoire de M. Olivier}{1}
\NFolio{I}{399}\PaperNo{XVIII.}
\PaperTitle{NOTE SUR UN MÉMOIRE DE M. \emph{L. OLIVIER}, AYANT POUR TITRE ”REMARQUES SUR LES SÉRIES INFINIES ET LEUR CONVERGENCE.”}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle,} Bd. 3, Berlin 1828.}
\ShortRule
On trouve p. 34 de ce mémoire le théorème suivant pour reconnaître si une série est convergente ou divergente:

”Si l'on trouve que dans une série infinie le produit du \(n\)\textsuperscript{ième} terme, ou du \(n\)\textsuperscript{ième} des groupes de termes qui conservent le même signe, par \(n\), est zéro pour \(n=\infty\), on peut regarder cette seule circonstance comme une marque, que la série est convergente; et réciproquement, la série ne peut pas être convergente si le produit \(n.a_n\) n'est pas nul pour \(n=\infty\).”

La dernière partie de ce théorème est très juste, mais la première ne semble pas l'être. Par exemple la série
\[\frac{1}{2\log 2}+\frac{1}{3\log 3}+\frac{1}{4\log 4}+\cdots+\frac{1}{n\log n}+\cdots\]
est divergente, quoique \(na_n=\frac{1}{\log n}\) soit zéro pour \(n=\infty\). En effet les logarithmes hyperboliques, dont il est question, sont toujours moindres que leurs nombres moins 1, c'est-à-dire, qu'on a toujours \(\log(1+x)<x\). Si \(x>1\) cela est évident. Si \(x<1\) on a
\[\log(1+x)=x-x^2(\frac{1}{2}-\frac{1}{3}x)-x^4(\frac{1}{4}-\frac{1}{5}x)-\cdots,\]
donc aussi dans ce dernier cas \(\log(1+x)<x\), puisque \(\frac{1}{2}-\frac{1}{3}x\), \(\frac{1}{4}-\frac{1}{5}x\) \(\ldots\) sont tous positifs. En faisant \(x=\frac{1}{n}\), cela donne \NFolio{I}{400}\[\log\left(1+\frac{1}{n}\right)<\frac{1}{n}\quad\text{ou bien}\quad\log\frac{1+n}{n}<\frac{1}{n},\]
ou
\[\log(1+n)<\frac{1}{n}+\log n=\left(1+\frac{1}{n\log n}\right)\log n;\]
donc
\[\log\log(1+n)<\log\log n+\log\left(1+\frac{1}{n\log n}\right).\]
Mais puisque \(\log(1+x)<x\), on a \(\log\left(1+\frac{1}{n\log n}\right)<\frac{1}{n\log n}\), donc, en vertu de l'expression précédente,
\[\log\log(1+n)<\log\log n+\frac{1}{n\log n}.\]
En faisant successivement \(n=2,\penalty300 3,\penalty300 4,\penalty300 \ldots\), on trouve
\[\begin{gathered}\log\log 3<\log\log 2+\frac{1}{2\log 2},\\\log\log 4<\log\log 3+\frac{1}{3\log 3},\\\log\log 5<\log\log 4+\frac{1}{4\log 4},\\\Dots\\\log\log(1+n)<\log\log n+\frac{1}{n\log n},\end{gathered}\]
donc, en prenant la somme,
\[\log\log(1+n)<\log\log 2+\frac{1}{2\log 2}+\frac{1}{3\log 3}+\frac{1}{4\log 4}+\cdots+\frac{1}{n\log n}.\]
Mais \(\log\log(1+n)=\infty\) pour \(n=\infty\), donc la somme de la série proposée \(\frac{1}{2\log 2}+\frac{1}{3\log 3}+\frac{1}{4\log 4}+\cdots+\frac{1}{n\log n}+\cdots\) est infiniment grande, et par conséquent cette série est divergente. Le théorème énoncé dans l'endroit cité est donc en défaut dans ce cas.

En général on peut démontrer qu'il est impossible de trouver une fonction \(\varphi n\) telle qu'une série quelconque \(a_0+a_1+a_2+a_3+\cdots+a_n+\cdots\), dont nous supposons tous les termes positifs, soit convergente si \(\varphi n.a_n\) est zéro pour \(n=\infty\), et divergente dans le cas contraire. C'est ce qu'on peut faire voir à l'aide du théorème suivant:

Si la série \(a_0+a_1+a_2+\cdots+a_n+\cdots\) est divergente, la suivante \NFolio{I}{401}\[\frac{a_1}{a_0}+\frac{a_2}{a_0+a_1}+\frac{a_3}{a_0+a_1+a_2}+\cdots+\frac{a_n}{a_0+a_1+\cdots+a_{n-1}}+\cdots\]
le sera aussi.

En effet, en remarquant que les quantités \(a_0\), \(a_1\), \(a_2\), \(\ldots\) sont positives, on a en vertu du théorème \(\log(1+x)<x\), démontré ci-dessus,
\[\log(a_0+a_1+a_2+\cdots+a_n)-\log(a_0+a_1+a_2+\cdots+a_{n-1})\Sic{L11},\]
c'est-à-dire
\[\log\left(1+\frac{a_n}{a_0+a_1+a_2+\cdots+a_{n-1}}\right)<\frac{a_n}{a_0+a_1+a_2+\cdots+a_{n-1}},\]
donc, en faisant successivement \(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\),
\[\begin{aligned}&\log(a_0+a_1)-\log a_0<\frac{a_1}{a_0},\\&\log(a_0+a_1+a_2)-\log(a_0+a_1)<\frac{a_2}{a_0+a_1},\\&\log(a_0+a_1+a_2+a_3)-\log(a_0+a_1+a_2)<\frac{a_3}{a_0+a_1+a_2},\\&\Dots\\&\log(a_0+a_1+\cdots+a_n)-\log(a_0+a_1+\cdots+a_{n-1})<\frac{a_n}{a_0+a_1+\cdots+a_{n-1}},\end{aligned}\]
et en prenant la somme,
\[\log(a_0+a_1+\cdots+a_n)-\log a_0<\frac{a_1}{a_0}+\frac{a_2}{a_0+a_1}+\cdots+\frac{a_n}{a_0+a_1+\cdots+a_{n-1}}.\]
Mais si la série \(a_0+a_1+a_2+\cdots+a_n+\cdots\) est divergente, sa somme est infinie, et le logarithme de cette somme l'est également; donc la somme de la série \(\frac{a_1}{a_0}+\frac{a_2}{a_0+a_1}+\cdots+\frac{a_n}{a_0+a_1+\cdots+a_{n-1}}+\cdots\) est aussi infiniment grande, et cette série est par conséquent divergente, si la série \(a_0+a_1+a_2+\cdots+a_n+\cdots\) l'est. Cela posé, supposons que \(\varphi n\) soit une fonction de \(n\), telle que la série \(a_0+a_1+a_2+\cdots+a_n+\cdots\) soit convergente ou divergente selon que \(\varphi n.a_n\) est zéro ou non pour \(n=\infty\). Alors la série
\[\frac{1}{\varphi(1)}+\frac{1}{\varphi(2)}+\frac{1}{\varphi(3)}+\frac{1}{\varphi(4)}+\cdots+\frac{1}{\varphi n}+\cdots\]
sera divergente, et la série \NFolio{I}{402}\[\begin{aligned}&\frac{1}{\varphi(2).\frac{1}{\varphi(1)}}+\frac{1}{\varphi(3)\left(\frac{1}{\varphi(1)}+\frac{1}{\varphi(2)}\right)}+\frac{1}{\varphi(4)\left(\frac{1}{\varphi(1)}+\frac{1}{\varphi(2)}+\frac{1}{\varphi(3)}\right)}+\cdots\\&\quad+\frac{1}{\varphi n\left(\frac{1}{\varphi(1)}+\frac{1}{\varphi(2)}+\frac{1}{\varphi(3)}+\cdots+\frac{1}{\varphi(n-1)}\right)}+\cdots\end{aligned}\]
convergente; car dans la première on a \(a_n\varphi n=1\) et dans la seconde \(a_n\varphi n=0\) pour \(n=\infty\). Or, selon le théorème établi plus haut, la seconde série est nécessairement divergente en même temps que la première; donc une fonction \(\varphi n\) telle qu'on l'a supposée n'existe pas. En faisant \(\varphi n=n\), les deux séries en question deviendront
\[1+\frac{1}{2}+\frac{1}{3}+\frac{1}{4}+\cdots+\frac{1}{n}+\cdots\]
et
\[\frac{1}{2.1}+\frac{1}{3(1+\frac{1}{2})}+\frac{1}{4(1+\frac{1}{2}+\frac{1}{3})}+\cdots+\frac{1}{n\left(1+\frac{1}{2}+\frac{1}{3}+\cdots+\frac{1}{n-1}\right)}+\cdots,\]
qui par conséquent sont divergentes toutes deux.

\PaperStart{I-19}{2}{I, XIX. La transformation des fonctions elliptiques}{1}
\NFolio{I}{403}\PaperNo{XIX.}
\PaperTitle{SOLUTION D'UN PROBLÈME GÉNÉRAL CONCERNANT LA TRANSFORMATION DES FONCTIONS ELLIPTIQUES.}
\ShortRule
\Center{Astronomische Nachrichten, herausgegeben von \emph{Schumacher,} Bd. 6, Nr. 138. Altona 1828.}
\ShortRule
Dans le n\textsuperscript{o} 127 de ce journal M. \emph{Jacobi} démontre un théorème très élégant relatif à la transformation des fonctions elliptiques. Ce théorème est un cas particulier d'un autre plus général, auquel je suis parvenu depuis longtemps sans connaître le mémoire de M. \emph{Jacobi}. On en trouve la démonstration dans un mémoire inséré dans le journal de M. \emph{Crelle}, et qui a pour titre ”Recherches sur les fonctions elliptiques.” Mais on peut envisager cette théorie sous un point de vue beaucoup plus général, en se proposant comme un problème d'analyse indéterminée de trouver toutes les transformations possibles d'une fonction elliptique qui peuvent s'effectuer d'une certaine manière. Je suis parvenu à résoudre complètement un grand nombre de problèmes de cette espèce. Parmi eux est le suivant, qui est d'une grande importance dans la théorie des fonctions elliptiques:

”Trouver tous les cas possibles dans lesquels on pourra satisfaire à l'équation différentielle:
\[\frac{dy}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}}=\pm a\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}},\tag{1}\]
en mettant pour \(y\) une fonction algébrique de \(x\), rationnelle ou irrationnelle.”

Ce problème, vu la généralité de la fonction \(y\), paraît au premier \NFolio{I}{404}coup d'oeil bien difficile, mais on peut le ramener au cas où l'on suppose \(y\) rationnelle. En effet on peut démontrer que si l'équation (1) a lieu pour une valeur irrationnelle de \(y\), on en pourra toujours déduire une autre de la même forme, dans laquelle \(y\) est rationnelle, en changeant convenablement le coefficient \(a\), les quantités \(c_1\), \(e_1\), \(c\), \(e\) restant les mêmes. La méthode qui s'offre d'abord pour résoudre le problème dans le cas où \(y\) est rationnelle est celle des coefficiens indéterminés; or on serait bientôt fatigué à cause de l'extrème complication des équations à satisfaire. Je crois donc que le procédé suivant, qui conduit de la manière la plus simple à une solution complète, doit peut-être mériter l'attention des géomètres.

En faisant
\[\theta=\int_0\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}},\tag{2}\]
la quantité \(x\) sera une certaine fonction de \(\theta\); nous la désignerons par \(\lambda\theta\). De même nous désignerons par \(\frac{\omega}{2}\) et \(\frac{\omega'}{2}\) les valeurs de \(\theta\) qui répondent respectivement à \(x=\frac{1}{c}\) et à \(x=\frac{1}{e}\), et par \(\Delta\theta\) la fonction \(\sqrt{(1-c^2x^2)(1-e^2x^2)}\). Cela posé, on pourra démontrer les théorèmes suivans:

\emph{Théorème} I. En désignant par \(\theta\) et \(\theta'\) deux quantités quelconques, on aura toujours
\[\lambda(\theta\pm\theta')=\frac{\lambda\theta.\Delta\theta'\pm\lambda\theta'.\Delta\theta}{1-c^2e^2\lambda^2\theta.\lambda^2\theta'}\tag{3}\]
(Voy. Exercices de calcul int., t. I, \Go{fr-f-I-23}{p. 23}).

\emph{Théorème} II. On satisfait de la manière la plus générale à l'équation
\[\lambda\theta'=\lambda\theta\]
en prenant
\[\theta'=(-1)^{m+m'}\theta+m\omega+m'\omega',\]
où \(m\) et \(m'\) sont des nombres entiers quelconques positifs ou négatifs. On aura donc
\[\lambda[(-1)^{m+m'}\theta+m\omega+m'\omega']=\lambda\theta.\tag{4}\]

Ce théorème a lieu généralement, quelles que soient les quantités \(e\) et \(c\), réelles ou imaginaires. Je l'ai démontré pour le cas où \(e^2\) est négatif et \(c^2\) positif dans le mémoire cité plus haut (\emph{Crelle's} Journal für die reine und \NFolio{I}{405}angewandte Mathematik, Bd. 2, p. 114). Les quantités \(\omega\), \(\omega'\) sont toujours dans un rapport imaginaire. Elles jouent d'ailleurs dans la théorie des fonctions elliptiques le même rôle que le nombre \(\pi\) dans celle des fonctions circulaires.

Nous allons voir comment à l'aide de ces deux théorèmes on pourra déterminer facilement l'expression générale de \(y\), et les valeurs qui en résulteront pour \(c_1\) et \(e_1\).

Soit
\[y=\psi(x)\tag{5}\]
la fonction rationnelle cherchée. Si l'on considère \(x\) comme fonction de \(y\), sa valeur sera déterminée par l'équation (5), qui aura un certain nombre de racines. Or il existe entre ces racines des relations qui nous conduiront à l'expression de \(\psi(x)\).

Si l'équation (5) passe le premier degré par rapport à \(x\), désignons par \(x_1\) une autre racine, et par \(\theta_1\) la valeur correspondante de \(\theta\), de sorte que \(x_1=\lambda\theta_1\), \(y=\psi(x)=\psi(x_1)\).

En vertu de la formule (2), l'équation (1) deviendra, en désignant le radical du premier membre par \(\sqrt{R}\),
\[\frac{dy}{\sqrt{R}}=\pm ad\theta.\]
En changeant \(x\) en \(x_1\), ou, ce qui revient au même, \(\theta\) en \(\theta_1\), la valeur de \(y\) reste la même, et par conséquent \(\frac{dy}{\sqrt{R}}\) reste le même, ou se change en \(-\frac{dy}{\sqrt{R}}\). On aura donc
\[\pm\frac{dy}{\sqrt{R}}=\pm ad\theta_1,\]
et par suite \(d\theta_1=\pm d\theta\), d'où l'on tire en intégrant \(\theta_1=\alpha\pm\theta\), \(\alpha\) étant une quantité indépendante de \(\theta\). On aura par conséquent \(x_1=\lambda(\alpha\pm\theta)\). Il suffit de prendre \(\theta\) avec le signe \(+\); car on a, d'après la formule (4), en y faisant \(m=1\), \(m'=0\), \(\lambda\theta=\lambda(\omega-\theta)\) et par conséquent \(\lambda(\alpha-\theta)=\lambda(\omega-\alpha+\theta)\), où \(\omega-\alpha\) est une nouvelle constante. On pourra donc faire \(x_1=\lambda(\theta+\alpha)\). On a ainsi établi ce théorème.

\emph{Théorème} III. „Si une racine de l'équation \(y=\psi(x)\) est représentée par \(\lambda\theta\), une autre racine quelconque sera de la forme \(\lambda(\theta+\alpha)\), où \(\alpha\) est une quantité constante.“

\NFolio{I}{406}Si l'on pouvait parvenir à trouver toutes les valeurs de \(\alpha\), rien ne serait plus facile que de déterminer ensuite celle de \(y\). Or c'est ce que nous allons faire à l'aide du Théorème II. Les quantités \(\lambda\theta\) et \(\lambda(\theta+\alpha)\) étant des racines, on aura à la fois:
\[y=\psi(\lambda\theta)=\psi[\lambda(\theta+\alpha)],\]
équation qui doit avoir lieu pour une valeur quelconque de \(\theta\). On en tire, en mettant au lieu de \(\theta\) successivement \(\theta+\alpha\), \(\theta+2\alpha\), \(\ldots\) \(\theta+k\alpha\),
\[\psi(\lambda\theta)=\psi[\lambda(\theta+\alpha)]=\psi[\lambda(\theta+2\alpha)]=\cdots=\psi[\lambda(\theta+k\alpha)],\]
donc on aura
\[y=\psi[\lambda(\theta+k\alpha)],\]
\(k\) désignant un nombre entier quelconque. On voit par là que, non seulement \(\lambda(\theta+\alpha)\), mais toute quantité de la forme \(\lambda(\theta+k\alpha)\) sera une racine de l'équation \(y=\psi(x)\). Or, \(k\) pouvant avoir une infinité de valeurs différentes, il faut nécessairement que plusieurs des quantités \(\lambda(\theta+k\alpha)\) soient égales pour des valeurs différentes de \(k\), car l'équation \(y=\psi(x)\) n'a qu'un nombre limité de racines.

Soit donc \(\lambda(\theta+k\alpha)=\lambda(\theta+k'\alpha)\), où nous supposons \(k\) plus grand que \(k'\). En mettant \(\theta-k'\alpha\) au lieu de \(\theta\), il viendra: \(\lambda[\theta+(k-k')\alpha]=\lambda\theta\), ou bien, en faisant \(k-k'=n\),
\[\lambda(\theta+n\alpha)=\lambda\theta.\tag{6}\]
Cette équation détermine la valeur de \(\alpha\), car en vertu du théorème II on en tire
\[\theta+n\alpha=(-1)^{m+m'}\theta+m\omega+m'\omega',\]
ce qui donne, en remarquant que \(\theta\) est variable, \((-1)^{m+m'}=1\) et \(n\alpha=m\omega+m'\omega'\); \(m+m'\) doit donc être un nombre pair, et alors on aura
\[\alpha=\frac{m}{n}\omega+\frac{m'}{n}\omega',\tag{7}\]
\(\frac{m}{n}\) et \(\frac{m'}{n}\) pouvant désigner des quantités rationnelles quelconques; on voit donc que, pour que la quantité \(\lambda(\theta+\alpha)\) puisse être racine de l'équation \(y=\psi(x)\) en même temps que \(\lambda\theta\), il faut que la constante \(\alpha\) ait la forme
\[\alpha=\mu\omega+\mu'\omega',\tag{8}\]
où \(\mu\) et \(\mu'\) sont des quantités rationnelles positives ou négatives. La quantité \NFolio{I}{407}\(\alpha\) ayant une telle valeur, l'expression \(\lambda(\theta+k\alpha)\) n'aura qu'un nombre limité de valeurs différentes, car ayant \(\lambda(\theta+n\alpha)=\lambda\theta\), on aura de même \(\lambda[\theta+(n+1)\alpha]=\lambda(\theta+\alpha)\); \(\lambda[\theta+(n+2)\alpha]=\lambda(\theta+2\alpha)\) etc.

Cela posé, si le degré de l'équation \(y=\psi(x)\) surpasse le nombre des valeurs inégales de \(\lambda(\theta+k\alpha)\), soit \(\lambda(\theta+\alpha_1)\) une nouvelle racine, différente des racines \(\lambda(\theta+k\alpha)\); on doit avoir de la même manière: \(\alpha_1=\mu_1\omega+\mu_1'\omega'\) et \(\psi(\lambda\theta)=\psi[\lambda(\theta+k_1\alpha_1)]\). En mettant \(\theta+k\alpha\) au lieu de \(\theta\), il viendra, en remarquant que \(\psi[\lambda(\theta+k\alpha)]=\psi(\lambda\theta)=y\),
\[y=\psi[\lambda(\theta+k\alpha+k_1\alpha_1)],\]
donc \(\lambda(\theta+k\alpha+k_1\alpha_1)\) sera une racine quels que soient les nombres entiers \(k\) et \(k_1\). Si maintenant le degré de l'équation \(y=\psi(x)\) surpasse le nombre des valeurs inégales de l'expression \(\lambda(\theta+k\alpha+k_1\alpha_1)\), soit \(\lambda(\theta+\alpha_2)\) une nouvelle racine; on doit avoir \(\alpha_2=\mu_2\omega+\mu_2'\omega'\) et \(\psi(\lambda\theta)=\psi[\lambda(\theta+k_2\alpha_2)]\), d'où l'on tire, en mettant \(\theta+k\alpha+k_1\alpha_1\) au lieu de \(\theta\),
\[y=\psi[\lambda(\theta+k\alpha+k_1\alpha_1+k_2\alpha_2)],\]
et par conséquent toutes les quantités contenues dans l'expression \(\lambda(\theta+k\alpha+k_1\alpha_1+k_2\alpha_2)\) seront des racines, quels que soient les nombres entiers \(k\), \(k_1\), \(k_2\). En continuant ce raisonnement jusqu'à ce qu'on ait épuisé toutes les racines de l'équation \(y=\psi(x)\), on aura le théorème suivant:

\emph{Théorème} IV. Toutes les racines de l'équation \(y=\psi(x)\) pourront être représentées par les valeurs inégales de l'expression:
\[\lambda(\theta+k_1\alpha_1+k_2\alpha_2+k_3\alpha_3+\cdots+k_\nu\alpha_\nu),\]
en donnant à \(k_1\), \(k_2\), \(\ldots\) \(k_\nu\) toutes les valeurs entières, et les quantités \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_\nu\) étant de la forme
\[\mu\omega+\mu'\omega',\]
où \(\mu\) et \(\mu'\) sont des quantités rationnelles.

Cela posé, désignons ces valeurs de l'expression \(\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu)\) par \(\lambda(\theta)\), \(\lambda(\theta+\alpha_1)\), \(\lambda(\theta+\alpha_2)\), \(\ldots\) \(\lambda(\theta+\alpha_{m-1})\), et faisons \(\psi(x)=\frac{p}{q}\), \(p\) et \(q\) étant des fonctions entières de \(x\) sans diviseur commun, on aura
\[p-qy=A(x-\lambda\theta)[x-\lambda(\theta+\alpha_1)][x-\lambda(\theta+\alpha_2)]\ldots[x-\lambda(\theta+\alpha_{m-1})],\]
équation qui a lieu pour une valeur quelconque de \(x\). \(A\) est le coefficient \NFolio{I}{408}de \(x^m\) dans \(p-qy\), il est donc de la forme \(f-gy\), où \(f\) et \(g\) sont des constantes. On aura par conséquent
\[p-qy=(f-gy)[x-\lambda\theta][x-\lambda(\theta+\alpha_1)]\ldots[x-\lambda(\theta+\alpha_{m-1})].\tag{9}\]

De là on déduira une expression de \(y\) en \(\theta\), en attribuant à \(x\) une valeur particulière, ou bien en comparant les coefficiens d'une même puissance de \(x\) dans les deux membres. Une telle expression de \(y\) contiendra trois quantités constantes inconnues, et le problème se réduit maintenant à trouver tous les cas dans lesquels ces trois quantités pourront être déterminées de telle sorte que l'équation proposée soit satisfaite. Or nous allons voir tout-à-l'heure que cela sera toujours possible, quelles que soient les quantités \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_\nu\), en déterminant convenablement deux des quantités \(a\), \(e_1\), \(c_1\). Mais avant de considérer le cas général nous allons commencer par celui où \(p\) et \(q\) sont du premier degré, car un théorème qui en résulte nous sera utile pour parvenir à la solution du problème général.

Soit donc
\[y=\frac{f'+fx}{g'+gx},\]
on en tire
\[\begin{gathered}1\pm c_1y=\frac{g'\pm c_1f'+(g\pm c_1f)x}{g'+gx},\quad 1\pm e_1y=\frac{g'\pm e_1f'+(g\pm e_1f)x}{g'+gx},\\dy=\frac{fg'-f'g}{(g'+gx)^2}dx.\end{gathered}\]

Par là l'équation (1) deviendra, en substituant,
\[\begin{gathered}\frac{fg'-f'g}{\sqrt{(g'^2-c_1^2f'^2)(g'^2-e_1^2f'^2)}}\cdot\frac{dx}{\sqrt{\left(1+\frac{g+c_1f}{g'+c_1f'}x\right)\left(1+\frac{g-c_1f}{g'-c_1f'}x\right)\left(1+\frac{g+e_1f}{g'+e_1f'}x\right)\left(1+\frac{g-e_1f}{g'-e_1f'}x\right)}}\\=\pm a\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}}.\end{gathered}\]
On trouve aisement\Sic{M0209} que cette formule ne peut être satisfaite que de l'une des manières suivantes:
\[y=ax,\quad c_1^2=\frac{c^2}{a^2},\quad e_1^2=\frac{e^2}{a^2},\tag{10}\]
\[y=\frac{a}{ec}\cdot\frac{1}{x},\quad c_1^2=\frac{c^2}{a^2},\quad e_1^2=\frac{e^2}{a^2},\tag{11}\] \NFolio{I}{409}\[\left\{\begin{aligned}&y=m\frac{1-x\sqrt{ec}}{1+x\sqrt{ec}},\quad c_1=\frac{1}{m}\frac{\sqrt{c}-\sqrt{e}}{\sqrt{c}+\sqrt{e}},\\&e_1=\frac{1}{m}\frac{\sqrt{c}+\sqrt{e}}{\sqrt{c}-\sqrt{e}},\quad a=\frac{m\sqrt{-1}}{2}(c-e).\end{aligned}\right.\tag{12}\]
On peut prendre les quantités \(c\), \(e\), \(\sqrt{c}\), \(\sqrt{e}\) avec le signe qu'on voudra.

Cela posé, reprenons l'équation (9). En désignant par \(f'\) et \(g'\) les coefficiens de \(x^{m-1}\) dans \(p\) et \(q\), on aura
\[f'-g'y=-(f-gy)[\lambda\theta+\lambda(\theta+\alpha_1)+\lambda(\theta+\alpha_2)+\cdots+\lambda(\theta+\alpha_{m-1})],\]
d'où l'on tire, en faisant pour abréger
\[\varphi\theta=\lambda\theta+\lambda(\theta+\alpha_1)+\lambda(\theta+\alpha_2)+\cdots+\lambda(\theta+\alpha_{m-1}),\tag{13}\]
\[y=\frac{f'+f.\varphi\theta}{g'+g.\varphi\theta},\tag{14}\]
équation qui pourra servir à déterminer la fonction \(y\), excepté dans le cas où \(\varphi\theta\) se réduit à une quantité constante.

Selon l'hypothèse, \(y\) doit être une fonction rationnelle de \(x\), donc la fonction \(\varphi\theta\) doit l'être de même. Il faut donc examiner d'abord dans quels cas cela pourra avoir lieu.

Soit \(\lambda(\theta+\alpha)\) une quelconque des quantités \(\lambda(\theta+\alpha_1)\), \(\lambda(\theta+\alpha_2)\), \(\ldots\), il suit de ce qui précède que \(\lambda(\theta+k\alpha)\) sera de même égale à l'une d'entre elles. Or soit \(\lambda(\theta+n\alpha)=\lambda\theta\), ce qui a toujours lieu en déterminant convenablement le nombre entier \(n\), on aura, en mettant \(\theta-\alpha\) au lieu de \(\theta\), \(\lambda[\theta+(n-1)\alpha]=\lambda(\theta-\alpha)\); donc \(\lambda(\theta-\alpha)\) sera encore contenue parmi les quantités dont il s'agit. Il suit de là que si \(\lambda(\theta-\alpha_1)\) est différente de \(\lambda(\theta+\alpha_1)\), la quantité \(\lambda(\theta-\alpha_1)\) sera égale à l'une des quantités \(\lambda(\theta+\alpha_2)\), \(\lambda(\theta+\alpha_3)\), \(\ldots\). Cherchons donc d'abord les valeurs de \(\alpha\) qui donneront \(\lambda(\theta-\alpha)=\lambda(\theta+\alpha)\); c'est-à-dire \(\lambda(\theta+2\alpha)=\lambda\theta\). D'après l'équation (7) on aura
\[\alpha=\frac{m}{2}\omega+\frac{m'}{2}\omega',\]
où \(m+m'\) est un nombre pair. En donnant à \(m\) et \(m'\) à partir de zéro toutes les valeurs entières telles que \(m+m'\) soit pair, \(\lambda(\theta+\alpha)\) prendra les valeurs suivantes: \NFolio{I}{410}\[\begin{gathered}\lambda\theta,\quad\lambda(\theta+\omega),\quad\lambda(\theta+\omega'),\quad\lambda\left(\theta+\frac{\omega}{2}+\frac{\omega'}{2}\right),\quad\lambda\left(\theta+\frac{3\omega}{2}+\frac{\omega'}{2}\right),\\\lambda(\theta+\omega+\omega'),\quad\text{etc.},\end{gathered}\]
mais, d'après le théorème II, il est clair que les seules de ces valeurs qui soient différentes entre elles sont celles-ci
\[\lambda\theta,\quad\lambda(\theta+\omega),\quad\lambda\left(\theta+\frac{\omega}{2}+\frac{\omega'}{2}\right),\quad\lambda\left(\theta+\frac{3\omega}{2}+\frac{\omega'}{2}\right),\]
donc, puisque \(\lambda(\theta+\alpha)\) doit être différent de \(\lambda\theta\), \(\lambda(\theta+\alpha)\) ne pourra avoir que l'une de ces trois valeurs
\[\lambda(\theta+\omega),\quad\lambda\left(\theta+\frac{\omega}{2}+\frac{\omega'}{2}\right),\quad\lambda\left(\theta+\frac{3\omega}{2}+\frac{\omega'}{2}\right).\]
En exceptant ces quantités, il répond donc toujours à \(\lambda(\theta+\alpha)\) un autre terme \(\lambda(\theta-\alpha)\). De là il suit qu'on pourra écrire l'expression de \(\varphi\theta\) comme il suit:
\[\begin{aligned}&\varphi\theta=\lambda\theta+k.\lambda(\theta+\omega)+k'.\lambda\left(\theta+\frac{\omega}{2}+\frac{\omega'}{2}\right)+k''.\lambda\left(\theta+\frac{3\omega}{2}+\frac{\omega'}{2}\right)\\&+\lambda(\theta+\alpha_1)+\lambda(\theta-\alpha_1)+\lambda(\theta+\alpha_2)+\lambda(\theta-\alpha_2)+\cdots+\lambda(\theta+\alpha_n)+\lambda(\theta-\alpha_n),\end{aligned}\tag{15}\]
où \(k\), \(k'\), \(k''\) sont égaux à zéro ou à l'unité.

Pour avoir maintenant l'expression de \(\varphi\theta\) en \(x\), il faut recourir à la formule (3). En y faisant d'abord \(\theta'=\frac{\omega}{2}\), on aura \(\lambda\theta'=\frac{1}{c}\), donc \(\Delta(\theta')=0\), et par conséquent
\[\lambda\left(\theta\pm\frac{\omega}{2}\right)=\pm\frac{1}{c}\cdot\frac{\Delta\theta}{1-e^2\lambda^2\theta};\]
or \(\Delta\theta=\sqrt{(1-e^2x^2)(1-c^2x^2)}\), donc
\[\lambda\left(\theta\pm\frac{\omega}{2}\right)=\pm\frac{1}{c}\sqrt{\frac{1-c^2x^2}{1-e^2x^2}}.\]
On aura de la même manière, en faisant \(\theta'=\frac{\omega'}{2}\),
\[\lambda\left(\theta+\frac{\omega'}{2}\right)=\frac{1}{e}\sqrt{\frac{1-e^2x^2}{1-c^2x^2}}.\]
La première formule donne
\[\lambda\left(\theta-\frac{\omega}{2}\right)=-\lambda\left(\theta+\frac{\omega}{2}\right),\tag{16}\] \NFolio{I}{411}donc, en mettant \(\theta+\frac{\omega}{2}\) au lieu de \(\theta\),
\[\lambda(\theta+\omega)=-\lambda\theta=-x.\tag{17}\]
En multipliant \(\lambda\left(\theta-\frac{\omega}{2}\right)\) par \(\lambda\left(\theta+\frac{\omega'}{2}\right)\), on aura
\[\lambda\left(\theta-\frac{\omega}{2}\right).\lambda\left(\theta+\frac{\omega'}{2}\right)=-\frac{1}{ec},\tag{18}\]
d'où l'on tire, en mettant \(\theta+\frac{\omega}{2}\) et \(\theta+\frac{3\omega}{2}\) au lieu de \(\theta\),
\[\left\{\begin{aligned}&\lambda\left(\theta+\frac{\omega}{2}+\frac{\omega'}{2}\right)=-\frac{1}{ec}\cdot\frac{1}{\lambda\theta}=-\frac{1}{ec}\cdot\frac{1}{x},\\&\lambda\left(\theta+\frac{3\omega}{2}+\frac{\omega'}{2}\right)=-\frac{1}{ec}\cdot\frac{1}{\lambda(\theta+\omega)}=\frac{1}{ec}\cdot\frac{1}{x}.\end{aligned}\right.\tag{19}\]
La formule (3) donne encore, en faisant \(\theta'=\alpha\),
\[\lambda(\theta+\alpha)+\lambda(\theta-\alpha)=\frac{2x.\Delta\alpha}{1-e^2c^2\lambda^2\alpha.x^2}.\tag{20}\]

On voit par là que l'expression de \(\varphi\theta\) sera toujours une fonction rationnelle de \(x\), savoir
\[\varphi\theta=(1-k)x+\frac{k''-k'}{ec}\cdot\frac{1}{x}+\sum\frac{2x.\Delta\alpha}{1-e^2c^2\lambda^2\alpha.x^2},\tag{21}\]
en employant pour abréger le signe de sommation \(\sum\).

Cela posé, il faut considérer plusieurs cas, selon les valeurs différentes de \(k\), \(k'\), \(k''\).

\Head{\emph{Premier cas. Si \(k=k'=k''=0\).}}
Si les trois quantités \(k\), \(k'\), \(k''\), sont égales à zéro, l'expression de \(\varphi\theta\) deviendra
\[\begin{aligned}&\varphi\theta=\lambda\theta+\lambda(\theta+\alpha_1)+\lambda(\theta-\alpha_1)+\lambda(\theta+\alpha_2)+\lambda(\theta-\alpha_2)+\cdots\\&\quad+\lambda(\theta+\alpha_n)+\lambda(\theta-\alpha_n)\end{aligned}\tag{22}\]
et
\[\varphi\theta=x+2x\sum\frac{\Delta\alpha}{1-e^2c^2\lambda^2\alpha.x^2}.\tag{23}\]
Donc la première condition, que \(y\) soit rationnelle en \(x\), est remplie. Il faut \NFolio{I}{412}maintenant substituer son expression dans l'équation proposée et voir si elle pourra être satisfaite.

On tire d'abord de l'équation (14)
\[\begin{gathered}1\pm c_1y=\frac{g'\pm c_1f'+(g\pm c_1f)\varphi\theta}{g'+g\varphi\theta},\\1\pm e_1y=\frac{g'\pm e_1f'+(g\pm e_1f)\varphi\theta}{g'+g\varphi\theta}.\end{gathered}\]

Cela posé, désignons par \(\delta\), \(\delta'\), \(\varepsilon\), \(\varepsilon'\) des valeurs de \(\theta\) qui répondent respectivement à \(y=+\frac{1}{c_1}\), \(y=-\frac{1}{c_1}\), \(y=+\frac{1}{e_1}\), \(y=-\frac{1}{e_1}\), on doit avoir
\[\left\{\begin{aligned}&g'-c_1f'+(g-c_1f)\varphi\delta=0,\quad g'+c_1f'+(g+c_1f)\varphi\delta'=0,\\&g'-e_1f'+(g-e_1f)\varphi\varepsilon=0,\quad g'+e_1f'+(g+e_1f)\varphi\varepsilon'=0.\end{aligned}\right.\tag{24}\]
En vertu de ces équations les valeurs de \(1-c_1y\), \(1+c_1y\), \(1-e_1y\), \(1+e_1y\) deviendront, en faisant pour abréger
\[g'+g\varphi\theta=r:\tag{25}\]
\[\left\{\begin{aligned}&1-c_1y=\frac{g'-c_1f'}{r}\left(1-\frac{\varphi\theta}{\varphi\delta}\right),\\&1+c_1y=\frac{g'+c_1f'}{r}\left(1-\frac{\varphi\theta}{\varphi\delta'}\right),\\&1-e_1y=\frac{g'-e_1f'}{r}\left(1-\frac{\varphi\theta}{\varphi\varepsilon}\right),\\&1+e_1y=\frac{g'+e_1f'}{r}\left(1-\frac{\varphi\theta}{\varphi\varepsilon'}\right).\end{aligned}\right.\tag{26}\]
En substituant dans \(1-\frac{\varphi\theta}{\varphi\delta}\) l'expression de \(\varphi\theta\) en \(x\), on obtiendra un résultat de la forme
\[1-\frac{\varphi\theta}{\varphi\delta}=\frac{1+A_1x+A_2x^2+\cdots+A_{2n+1}x^{2n+1}}{(1-e^2c^2\lambda^2\alpha_1x^2)(1-e^2c^2\lambda^2\alpha_2x^2)\cdots(1-e^2c^2\lambda^2\alpha_nx^2)}.\]

En faisant \(\theta=\delta\) le second membre s'évanouira, mais il est clair par ce qui précède que \(\varphi(\theta)\) ne change pas de valeur si l'on met au lieu de \(\theta\) l'une quelconque des quantités \(\theta\pm\alpha_1\), \(\theta\pm\alpha_2\) \(\ldots\) \(\theta\pm\alpha_n\). Donc le numérateur du second membre doit s'évanouir toutes les fois que \(x\) a l'une des valeurs \(\lambda\delta\), \(\lambda(\delta\pm\alpha_1)\), \(\lambda(\delta\pm\alpha_2)\), \(\ldots\) \(\lambda(\delta\pm\alpha_n)\). Donc, puisque le nombre de \NFolio{I}{413}ces valeurs, en général toutes différentes entre elles, est \(2n+1\), il s'ensuit que
\[\begin{aligned}&1+A_1x+\cdots+A_{2n+1}x^{2n+1}=\left(1-\frac{x}{\lambda\delta}\right)\left(1-\frac{x}{\lambda(\delta+\alpha_1)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_1)}\right)\\&\quad\cdots\left(1-\frac{x}{\lambda(\delta+\alpha_n)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_n)}\right);\end{aligned}\]
donc en substituant et faisant pour abréger,
\[\varrho=(1-e^2c^2\lambda^2\alpha_1x^2)(1-e^2c^2\lambda^2\alpha_2x^2)\ldots(1-e^2c^2\lambda^2\alpha_nx^2),\tag{27}\]
il viendra
\[\begin{aligned}&1-\frac{\varphi\theta}{\varphi\delta}=\frac{1}{\varrho}\cdot\left(1-\frac{x}{\lambda\delta}\right)\left(1-\frac{x}{\lambda(\delta+\alpha_1)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_1)}\right)\\&\quad\cdots\left(1-\frac{x}{\lambda(\delta+\alpha_n)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_n)}\right),\end{aligned}\tag{28}\]
formule qui a lieu pour des valeurs quelconques de \(\delta\) et \(\theta\).

A l'aide de cette formule il sera facile de trouver les cas dans lesquels on pourra satisfaire à l'équation proposée. On peut écrire cette équation comme il suit:
\[\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}=\frac{1}{a}\frac{dy}{dx}\sqrt{(1-c^2x^2)(1-e^2x^2)},\tag{29}\]
ce qui nous fait voir que l'une des quatre fonctions \(1\pm c_1y\), \(1\pm e_1y\) doit s'évanouir en attribuant à \(x\) une des quatre valeurs \(\pm\frac{1}{c}\), \(\pm\frac{1}{e}\), c'est-à-dire à \(\theta\) une des valeurs \(\pm\frac{\omega}{2}\), \(\pm\frac{\omega'}{2}\).

Supposons d'abord \(1-c_1y=0\) pour \(\theta=\frac{\omega}{2}\), \(1+c_1y=0\) pour \(\theta=-\frac{\omega}{2}\), \(1-e_1y=0\) pour \(\theta=\frac{\omega'}{2}\), \(1+e_1y=0\) pour \(\theta=-\frac{\omega'}{2}\), on pourra prendre \(\delta=\frac{\omega}{2}\), \(\delta'=-\frac{\omega}{2}\), \(\varepsilon=\frac{\omega'}{2}\), \(\varepsilon'=-\frac{\omega'}{2}\). En substituant ces valeurs dans les équations (24) et remarquant que \(\varphi\left(-\frac{\omega}{2}\right)=-\varphi\left(\frac{\omega}{2}\right)\), \(\varphi\left(-\frac{\omega'}{2}\right)=-\varphi\left(\frac{\omega'}{2}\right)\), on en tire
\[g'=c_1f.\varphi\left(\frac{\omega}{2}\right)=e_1f.\varphi\left(\frac{\omega'}{2}\right);\quad f'=\frac{g}{c_1}\varphi\left(\frac{\omega}{2}\right)=\frac{g}{e_1}\varphi\left(\frac{\omega'}{2}\right).\]
On satisfait à ces équations en prenant \NFolio{I}{414}\[g=f'=0,\quad\frac{f}{g'}=\frac{1}{k},\quad c_1=\frac{k}{\varphi\left(\frac{\omega}{2}\right)},\quad e_1=\frac{k}{\varphi\left(\frac{\omega'}{2}\right)},\tag{30}\]
où \(k\) est arbitraire.

La valeur de \(y\) deviendra
\[y=\frac{1}{k}\varphi\theta\tag{31}\]
et l'on aura ensuite
\[1\pm c_1y=1\pm\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)},\quad 1\pm e_1y=1\pm\frac{\varphi\theta}{\varphi\left(\frac{\omega'}{2}\right)}.\]
Cela posé, faisons dans la formule (28) \(\delta=\pm\frac{\omega}{2}\), \(\pm\frac{\omega'}{2}\), on obtiendra
\[\begin{aligned}&1-\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}=\frac{1}{\varrho}\left\{1-\frac{x}{\lambda\frac{\omega}{2}}\right\}\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}+\alpha_1\right)}\right\}\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}-\alpha_1\right)}\right\}\cdots\\&\quad\cdots\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}+\alpha_n\right)}\right\}\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}-\alpha_n\right)}\right\};\end{aligned}\tag{32}\]
or \(\lambda\left(\frac{\omega}{2}\right)=\frac{1}{c}\), et d'après la formule (16) on aura \(\lambda\left(\frac{\omega}{2}+\alpha\right)=\lambda\left(\frac{\omega}{2}-\alpha\right)\), donc
\[\begin{aligned}&1-\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}=\frac{1}{\varrho}(1-cx)\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}-\alpha_1\right)}\right\}^2\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}-\alpha_2\right)}\right\}^2\cdots\\&\quad\cdots\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}-\alpha_n\right)}\right\}^2.\end{aligned}\tag{33}\]
On aura des expressions analogues pour \(1+\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\), \(1\pm\frac{\varphi\theta}{\varphi\left(\frac{\omega'}{2}\right)}\) en faisant \(\delta=-\frac{\omega}{2}\), \(\delta=\pm\frac{\omega'}{2}\).

En faisant donc pour abréger
\[\left\{\begin{aligned}&t=\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_1\right)}\right\}\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_2\right)}\right\}\cdots\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_n\right)}\right\},\\&t'=\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega'}{2}-\alpha_1\right)}\right\}\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega'}{2}-\alpha_2\right)}\right\}\cdots\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega'}{2}-\alpha_n\right)}\right\},\end{aligned}\right.\tag{34}\] \NFolio{I}{415}on trouvera
\[1-c_1^2y^2=(1-c^2x^2)\frac{t^2}{\varrho^2},\quad 1-e_1^2y^2=(1-e^2x^2)\frac{t'^2}{\varrho^2},\tag{35}\]
et de là
\[\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}=\pm\frac{tt'}{\varrho^2}\sqrt{(1-c^2x^2)(1-e^2x^2)}.\tag{36}\]
Maintenant les deux équations (35) nous montrent que \(\varrho^2\frac{dy}{dx}\) est une fonction entière de \(x\), qui est divisible par les deux fonctions entières \(t\) et \(t'\); donc, puisque ces fonctions n'ont point de diviseur commun, il en résulte que \(\varrho^2\frac{dy}{dx}\) sera divisible par leur produit; mais le degré de la fonction \(\varrho^2\frac{dy}{dx}\) est précisément le même que celui de la fonction \(tt'\), savoir \(4n\). Donc l'expression \(\frac{\varrho^2\frac{dy}{dx}}{tt'}\) se réduit à une constante. En la désignant par \(a\), on aura donc
\[dy=a\frac{tt'}{\varrho^2}dx,\tag{37}\]
et par suite l'équation (36) donnera
\[\frac{dy}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}}=\pm a\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}},\tag{38}\]
c'est-à-dire l'équation proposée.

Pour déterminer le coefficient \(a\) faisons dans (37) \(x\) infini, on obtiendra, d'après les valeurs des fonctions \(\varrho\), \(t\), \(t'\),
\[\frac{dy}{dx}=\frac{a}{(-e^2c^2)^{2n}.\lambda^4\alpha_1\ldots\lambda^4\alpha_n.\lambda^2\left(\frac{\omega}{2}-\alpha_1\right)\ldots\lambda^2\left(\frac{\omega}{2}-\alpha_n\right).\lambda^2\left(\frac{\omega'}{2}-\alpha_1\right)\ldots\lambda^2\left(\frac{\omega'}{2}-\alpha_n\right)};\]
mais d'après la formule (18) on a \(\lambda^2\left(\frac{\omega}{2}-\alpha\right).\lambda^2\left(\frac{\omega'}{2}-\alpha\right)=\frac{1}{c^2e^2}\), donc
\[\frac{dy}{dx}=\frac{a}{\lambda^4\alpha_1.\lambda^4\alpha_2\ldots\lambda^4\alpha_n}\cdot\frac{1}{(e^2c^2)^n};\tag{39}\]
or, en différentiant l'équation
\[y=\frac{1}{k}\varphi\theta=\frac{1}{k}\left(x+2x\sum\frac{\Delta(\alpha)}{1-e^2c^2\lambda^2\alpha.x^2}\right)\tag{40}\] \NFolio{I}{416}et en faisant ensuite \(x=\frac{1}{0}\), on aura \(\frac{dy}{dx}=\frac{1}{k}\). En égalant cette valeur à la précédente on en tire
\[a=(e^2c^2)^n\frac{1}{k}\lambda^4\alpha_1.\lambda^4\alpha_2\ldots\lambda^4\alpha_n.\tag{41}\]

On pourra donner à l'expression de \(y\) une autre forme plus simple à quelques égards. En multipliant les deux membres de l'équation (28) par \(\varphi\delta\) et faisant ensuite \(\delta=0\), il viendra
\[\varphi\theta=\frac{Ax}{\varrho}\left(1-\frac{x^2}{\lambda^2\alpha_1}\right)\left(1-\frac{x^2}{\lambda^2\alpha_2}\right)\cdots\left(1-\frac{x^2}{\lambda^2\alpha_n}\right),\]
où \(A\) est une quantité constante. En attribuant à \(x\) la valeur \(\frac{1}{0}\), après avoir divisé par \(x\), on trouvera
\[A=(e^2c^2)^n.\lambda^4\alpha_1.\lambda^4\alpha_2\ldots\lambda^4\alpha_n=ak.\tag{42}\]
L'expression de \(y\) deviendra donc
\[y=a\frac{x\left(1-\frac{x^2}{\lambda^2\alpha_1}\right)\left(1-\frac{x^2}{\lambda^2\alpha_2}\right)\cdots\left(1-\frac{x^2}{\lambda^2\alpha_n}\right)}{(1-e^2c^2\lambda^2\alpha_1x^2)(1-e^2c^2\lambda^2\alpha_2x^2)\ldots(1-e^2c^2\lambda^2\alpha_nx^2)}.\tag{43}\]

Il y a encore une autre manière d'exprimer \(y\) qui est très simple. En faisant dans (28) \(x=\frac{1}{0}\), après avoir divisé les deux membres par \(x\), on trouvera
\[\begin{aligned}&\varphi\delta=\\&(e^2c^2)^n\lambda^2\alpha_1.\lambda^2\alpha_2\ldots\lambda^2\alpha_n.\lambda\delta.\lambda(\alpha_1+\delta)\lambda(\alpha_1-\delta)\ldots\lambda(\alpha_n+\delta)\lambda(\alpha_n-\delta)\\&\quad=\lambda\delta+\lambda(\delta+\alpha_1)+\lambda(\delta-\alpha_1)+\cdots+\lambda(\delta+\alpha_n)+\lambda(\delta-\alpha_n),\end{aligned}\tag{44}\]
formule qui a lieu pour une valeur quelconque de \(\delta\).

En mettant donc \(\theta\) au lieu de \(\delta\) et multipliant par \(\frac{1}{k}\), on aura \(y\) \emph{ex}\Sic{M0213}primé comme il suit:
\[y=\frac{1}{k}(ec)^{2n}b.\lambda\theta.\lambda(\alpha_1+\theta).\lambda(\alpha_1-\theta)\ldots\lambda(\alpha_n+\theta).\lambda(\alpha_n-\theta),\tag{45}\]
où l'on a fait pour abréger
\[b=\lambda^2\alpha_1.\lambda^2\alpha_2.\lambda^2\alpha_3\ldots\lambda^2\alpha_n.\tag{46}\]

\NFolio{I}{417}En faisant \(\theta=+\frac{\omega}{2}\), \(\theta=+\frac{\omega'}{2}\), les valeurs correspondantes de \(y\) seront \(\frac{1}{c_1}\) et \(\frac{1}{e_1}\), donc:
\[\left\{\begin{aligned} &\frac{1}{c_1}=(-1)^n\frac{b}{k}e^{2n}.c^{2n-1}.\left[\lambda\left(\frac{\omega}{2}-\alpha_1\right).\lambda\left(\frac{\omega}{2}-\alpha_2\right)\ldots\lambda\left(\frac{\omega}{2}-\alpha_n\right)\right]^2\\ &\frac{1}{e_1}=(-1)^n\frac{b}{k}e^{2n-1}.c^{2n}.\left[\lambda\left(\frac{\omega'}{2}-\alpha_1\right).\lambda\left(\frac{\omega'}{2}-\alpha_2\right)\ldots\lambda\left(\frac{\omega'}{2}-\alpha_n\right)\right]^2. \end{aligned}\right.\tag{47}\]

Si donc les quantités \(c_1\), \(e_1\), \(a\), \(y\) ont les valeurs exprimées par les équations (41), (43), (45), (47), l'équation (1) sera satisfaite en déterminant convenablement le signe du second membre. Il faut remarquer que ce signe n'est pas le même pour toutes les valeurs de \(x\); mais il sera toujours le même pour des valeurs de \(x\) comprises entre certaines limites. On doit prendre le signe \(+\) si \(x\) est très petit; et alors on doit conserver le même signe jusqu'à une certaine limite. Dans tous les cas le signe qu'il faut prendre se détermine par l'équation (36).

Le théorème de M. \emph{Jacobi} est contenu comme cas particulier dans ce qui précède. En effet on l'obtiendra en faisant \(\alpha_1=\frac{2\omega}{2n+1}\), \(c=1\), \(c_1=1\). Alors on trouvera \(\alpha_2=\frac{4\omega}{2n+1}\), \(\alpha_3=\frac{6\omega}{2n+1},\cdots\alpha_n=\frac{2n\omega}{2n+1}\),
\[\left\{\begin{aligned} &k=b.e^{2n}\left[\lambda\left(\frac{1}{2n+1}\frac{\omega}{2}\right).\lambda\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\lambda\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^2,\\ &e_1=e^{2n+1}.\left[\lambda\left(\frac{1}{2n+1}\frac{\omega}{2}\right).\lambda\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\lambda\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^4,\\ &a=\left\{\frac{\lambda\left(\frac{\omega}{2n+1}\right).\lambda\left(\frac{2\omega}{2n+1}\right).\lambda\left(\frac{3\omega}{2n+1}\right)\cdots\lambda\left(\frac{n\omega}{2n+1}\right)}{\lambda\left(\frac{1}{2n+1}\frac{\omega}{2}\right).\lambda\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\lambda\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)}\right\}^2,\\ &y=\frac{\lambda\theta.\lambda\left(\frac{2\omega}{2n+1}+\theta\right).\lambda\left(\frac{2\omega}{2n+1}-\theta\right)\cdots\lambda\left(\frac{2n\omega}{2n+1}+\theta\right).\lambda\left(\frac{2n\omega}{2n+1}-\theta\right)}{\left[\lambda\left(\frac{1}{2n+1}\frac{\omega}{2}\right).\lambda\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\lambda\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^2},\\ &\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}=\pm a\frac{dx}{\sqrt{(1-x^2)(1-e^2x^2)}}=\pm ad\theta. \end{aligned}\right.\tag{48}\]
Il faut prendre le signe supérieur si \(x\) est compris entre les limites \NFolio{I}{418}\(+\lambda\left(\frac{4m+1}{2n+1}\frac{\omega}{2}\right)\) et \(+\lambda\left(\frac{4m+3}{2n+1}\frac{\omega}{2}\right)\) et le signe inférieur si \(x\) est compris entre les limites \(\lambda\left(\frac{4m+3}{2n+1}\frac{\omega}{2}\right)\) et \(\lambda\left(\frac{4m+5}{2n+1}\frac{\omega}{2}\right)\).

En faisant dans notre formule générale \(\alpha_1=\frac{m\omega+m'\omega'}{2n+1}\), où \(m+m'\) est un nombre pair et où les trois nombres \(m\), \(m'\), \(2n+1\) ne sont pas divisibles par un même facteur, on aura une formule plus générale que celle de M. \emph{Jacobi}, savoir celle que j'ai demontrée\Sic{M0214} dans les „Recherches sur les fonctions elliptiques.“ On aura dans ce cas, en faisant \(\alpha=\frac{m\omega+m'\omega'}{2n+1}\), \(\alpha_1=\alpha\), \(\alpha_2=2\alpha\), \(\alpha_3=3\alpha,\ldots\alpha_n=n\alpha\), ce qui suffit pour déterminer les quantités \(c_1\), \(e_1\), \(a\) et \(y\).

Dans ce qui précède nous avons démontré qu'on aura une valeur convenable de la fonction \(y\), en prenant, dans l'expression générale de cette fonction \(y=\frac{f'+f.\varphi\theta}{g'+g.\varphi\theta}\), \(f'=g=0\). On peut aisément trouver toutes les autres solutions possibles à l'aide des formules (10), (11), (12). Soit
\[y_1=\frac{f'+f.\varphi\theta}{g'+g.\varphi\theta},\tag{49}\]
et désignons par \(c_2\), \(e_2\), les valeurs correspondantes de \(c_1\) et \(e_1\), on doit avoir
\[\frac{dy_1}{\sqrt{(1-c_2^2y_1^2)(1-e_2^2y_1^2)}}=\pm a_1\frac{dx}{\sqrt{(1-e^2x^2)(1-c^2x^2)}},\tag{50}\]
mais en faisant \(y=\frac{1}{k}\varphi\theta\), le second membre sera, d'après ce qui précède, égal à \(\pm\frac{a_1}{a}\frac{dy}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}}\), donc on doit avoir
\[\frac{dy_1}{\sqrt{(1-c_2^2y_1^2)(1-e_2^2y_1^2)}}=\pm\frac{a_1}{a}\frac{dy}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}},\tag{51}\]
où
\[y_1=\frac{f'+fy}{g'+gy}.\]
D'après les équations (10), (11), (12) on satisfait de la manière la plus générale à ces équations en prenant \NFolio{I}{419}\[\left\{\begin{aligned} &\text{a.}\quad y_1=\pm\frac{a_1}{a}y,\quad c_2^2=\frac{c_1^2a^2}{a_1^2},\quad e_2^2=\frac{e_1^2a^2}{a_1^2},\\ &\text{b.}\quad y_1=\pm\frac{a_1}{ae_1c_1}\frac{1}{y},\quad c_2^2=\frac{c_1^2a^2}{a_1^2},\quad e_2^2=\frac{e_1^2a^2}{a_1^2},\\ &\text{c.}\quad y_1=m\frac{1-y\sqrt{\pm e_1c_1}}{1+y\sqrt{\pm e_1c_1}},\quad c_2=\frac{1}{m}\left(\frac{\sqrt{c_1}-\sqrt{\pm e_1}}{\sqrt{c_1}+\sqrt{\pm e_1}}\right)^2\Sic{E419},\\ &\frac{a_1}{a}=\frac{m\sqrt{-1}}{2}(c_1\mp e_1),\quad e_2=\frac{1}{m}\left(\frac{\sqrt{c_1}+\sqrt{\pm e_1}}{\sqrt{c_1}-\sqrt{\pm e_1}}\right)^2, \end{aligned}\right.\tag{52}\]

Ces trois formules, en y faisant \(y=\frac{1}{k}\varphi\theta\), contiendront donc toutes les manières possibles de satisfaire à l'équation (50).

On peut sans nuire à la généralité faire \(k=1\). La première de ces formules est la même que celle qui résulte de \(y=\frac{1}{k}\varphi\theta\). La seconde en résulte en mettant \(\frac{1}{e_1c_1}\frac{1}{y}\) au lieu de \(y\). Les modules restent par cette substitution les mêmes. La troisième est en général différente des deux premières.

\Head{\emph{Deuxième cas. Si \(k\) est égal à zéro, et l'une des quantités \(k'\), \(k''\) égale à l'unité.}}
Si, \(k\) étant égal à zéro, l'une des quantités \(k'\), \(k''\) est égale à l'unité, il faut nécessairement que l'autre soit égale à zéro. En effet si l'on avait \(k'=k''=1\), les racines \(\lambda\left(\theta+\frac{\omega+\omega'}{2}\right)\), \(\lambda\left(\theta+\frac{3\omega+\omega'}{2}\right)\) donneraient celle-ci \(\lambda\left(\theta+\frac{3\omega+\omega'}{2}-\frac{\omega+\omega'}{2}\right)=\lambda(\theta+\omega)\), donc \(k\) ne serait pas égal à zéro comme nous l'avons supposé. Désignons donc par \(\beta\) l'une des quantités \(\frac{\omega+\omega'}{2}\), \(\frac{3\omega+\omega'}{2}\), l'expression de \(\varphi\theta\) deviendra
\[\begin{aligned} \varphi\theta=\lambda\theta+\lambda(\theta+\beta)+\lambda(\theta+\alpha_1)+\lambda(\theta-\alpha_1)+\cdots&\\ +\lambda(\theta+\alpha_n)+\lambda(\theta-\alpha_n),& \end{aligned}\tag{53}\]
ou, en l'exprimant en fonction de \(x\),
\[\varphi\theta=x\pm\frac{1}{ec}\frac{1}{x}+2x\sum\frac{\Delta(\alpha)}{1-e^2c^2\lambda^2\alpha.x^2}.\tag{54}\]
Soit comme dans le premier cas \(1-c_1y=0\) pour \(x=\frac{1}{c}\), on aura \NFolio{I}{420}\[1\pm c_1y=\frac{g'\pm c_1f'}{r}\left(1\pm\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\right),\]
\[1-c_1^2y^2=\frac{g'^2-c_1^2f'^2}{r^2}\left[1-\left(\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\right)^2\right].\tag{55}\]
Maintenant, de la même manière qu'on a démontré précédemment la formule (28), on établira la suivante:
\[\begin{aligned} 1-\frac{\varphi\theta}{\varphi\delta}=-\frac{1}{\varphi\delta.\varrho}.\left(1-\frac{x}{\lambda\delta}\right)\left(1-\frac{x}{\lambda(\delta+\beta)}\right)\left(1-\frac{x}{\lambda(\delta+\alpha_1)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_1)}\right)\cdots&\\ \cdots\left(1-\frac{x}{\lambda(\delta+\alpha_n)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_n)}\right),& \end{aligned}\tag{56}\]
où l'on a fait pour abréger:
\[\varrho=\pm ecx(1-e^2c^2\lambda^2\alpha_1.x^2)(1-e^2c^2\lambda^2\alpha_2.x^2)\ldots(1-e^2c^2\lambda^2\alpha_n.x^2).\tag{57}\]
En faisant \(\delta=\pm\frac{\omega}{2}\), on aura les valeurs de \(1+\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\) et \(1-\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\), qui multipliées entre elles donneront celle de \(1-\left(\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\right)^2\). Cette valeur substituée dans l'expression de \(1-c_1^2y^2\) (55) donnera
\[\begin{aligned} 1-c_1^2y^2=\frac{c_1^2f'^2-g'^2}{\varphi^2\left(\frac{\omega}{2}\right).r^2\varrho^2}(1-c^2x^2)(1-e^2x^2)\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_1\right)}\right)^2\cdots&\\ \cdots\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_n\right)}\right)^2,& \end{aligned}\]
et par conséquent, si l'on fait
\[t=\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_1\right)}\right)\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_2\right)}\right)\cdots\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_n\right)}\right),\tag{58}\]
on aura
\[\sqrt{1-c_1^2y^2}=\frac{\sqrt{c_1^2f'^2-g'^2}}{\varphi\left(\frac{\omega}{2}\right).r\varrho}t\sqrt{(1-c^2x^2)(1-e^2x^2)}.\tag{59}\]
Cette valeur, mise dans l'équation (29), donne
\[\sqrt{1-e_1^2y^2}=\frac{\varphi\left(\frac{\omega}{2}\right)}{a\sqrt{c_1^2f'^2-g'^2}}\frac{r\varrho}{t}\frac{dy}{dx}.\tag{60}\]

On voit donc que \(\sqrt{1-e_1^2y^2}\) doit être une fonction rationnelle de \(x\). \NFolio{I}{421}Il n'est pas difficile de démontrer qu'on satisfera à cette condition, en supposant que \(1-e_1^2y^2\) s'évanouit pour \(x=\pm\lambda\left(\frac{\omega-\beta}{2}\right)\); on aura alors
\[\begin{aligned} \sqrt{1-e_1^2y^2}=\frac{\sqrt{e_1^2f'^2-g'^2}}{\varphi\left(\frac{\omega-\beta}{2}\right).r\varrho}\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega-\beta}{2}\right)}\right)\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega-\beta}{2}-\alpha_1\right)}\right)\cdots&\\ \cdots\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega-\beta}{2}-\alpha_n\right)}\right).& \end{aligned}\tag{61}\]
Les équations (24) donneront dans ce cas
\[\begin{aligned} &g'=c_1f\varphi\left(\frac{\omega}{2}\right)=e_1f\varphi\left(\frac{\omega-\beta}{2}\right),\\ &f'=\frac{g}{c_1}\varphi\left(\frac{\omega}{2}\right)=\frac{g}{e_1}\varphi\left(\frac{\omega-\beta}{2}\right), \end{aligned}\]
auxquelles on satisfera en prenant
\[\begin{gathered} f=g'=0,\\ \frac{f'}{g}=\frac{\varphi\left(\frac{\omega}{2}\right)}{c_1}=\frac{\varphi\left(\frac{\omega-\beta}{2}\right)}{e_1}. \end{gathered}\]
De là il résulte:
\[\begin{gathered} c_1=k.\varphi\left(\frac{\omega}{2}\right);\quad e_1=k.\varphi\left(\frac{\omega-\beta}{2}\right)\\ y=\frac{1}{k\varphi\theta},\quad a=\pm\frac{ec}{k}. \end{gathered}\tag{62}\]
Connaissant ainsi une solution de l'équation proposée, on aura toutes les autres à l'aide des formules (10), (11), (12). Le cas le plus simple est celui où \(n=0\). Alors on aura, en faisant \(c_1=c=1\), \(\beta=\frac{3\omega}{2}+\frac{\omega'}{2}\),
\[\varphi\theta=\lambda\theta+\lambda(\theta+\beta)=x+\frac{1}{ex},\]
\[\left\{\begin{aligned} &y=(1+e)\frac{x}{1+ex^2},\quad e_1=\frac{2\sqrt{e}}{1+e},\\ &\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}=(1+e)\frac{dx}{\sqrt{(1-x^2)(1-e^2x^2)}}. \end{aligned}\right.\tag{63}\]

\NFolio{I}{422}\Head{\emph{Troisième cas. Si \(k=1\).}}
Dans ce cas l'expression (15) de \(\varphi\theta\) deviendra,
\[\varphi\theta=\lambda\theta+\lambda(\theta+\omega)+\lambda(\theta+\alpha_1)+\lambda(\theta-\alpha_1)+\cdots+\lambda(\theta+\alpha_n)+\lambda(\theta-\alpha_n).\]
Or cette quantité se réduit à zéro pour une valeur quelconque de \(\theta\), ce dont on pourra se convaincre aisément, en remarquant que \(\varphi\theta\) doit rester le même en changeant \(\theta\) en \(\theta+\omega\).

La fonction \(\varphi\theta\) étant égale à zéro, si l'on désigne par \(\frac{1}{2}(f'-g'y)\) le coefficient de \(x^{m-2}\) dans le premier membre de l'équation (9), on aura, en faisant pour abréger
\[\begin{gathered} F\theta=\lambda^2\theta+\lambda^2(\theta+\alpha)\Sic{L12}+\cdots+\lambda^2(\theta+\alpha_{m-1}):\\ f'-g'y=-(f-gy)F\theta, \end{gathered}\]
d'où l'on tire,
\[y=\frac{f'+f.F\theta}{g'+g.F\theta}.\tag{64}\]

Maintenant il n'est pas difficile de trouver toutes les solutions relatives à ce troisième cas en se servant de l'expression (64). Je ne m'arrêterai pas ici à développer les formules mêmes; je vais seulement faire connaître un théorème plus général que celui exprimé par les formules (48).

\emph{Théorème.} On aura
\[\left\{\begin{aligned} &\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}=\pm\frac{adx}{\sqrt{(1-x^2)(1-e^2x^2)}}=\pm ad\theta,\\ &\text{où}\\ &a=k.\lambda\frac{\omega}{n}.\lambda\frac{2\omega}{n}\cdots\lambda\frac{(n-1)\omega}{n},\quad e_1=e^n\left(\lambda\frac{\omega}{2n}.\lambda\frac{3\omega}{2n}\cdots\lambda(n-\frac{1}{2})\frac{\omega}{n}\right)^2,\\ &1=k.\lambda\frac{\omega}{2n}.\lambda\frac{3\omega}{2n}\cdots\lambda(n-\frac{1}{2})\frac{\omega}{n},\\ &y=k.\lambda\theta.\lambda\left(\theta+\frac{\omega}{n}\right)\lambda\left(\theta+\frac{2\omega}{n}\right)\cdots\lambda\left(\theta+\frac{(n-1)\omega}{n}\right),\\ &n\text{ étant un nombre entier quelconque,}\quad\frac{\omega}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-e^2x^2)}}. \end{aligned}\right.\tag{65}\]
En supposant \(n\) impair, la formule (65) est la même que celle que nous avons trouvée (48).

Si l'on fait \(x=\sin\varphi\), \(y=\sin\psi\), on obtiendra \NFolio{I}{423}\[\frac{d\psi}{\sqrt{1-e_1^2\sin^2\psi}}=a\frac{d\varphi}{\sqrt{1-e^2\sin^2\varphi}},\tag{66}\]
où l'on pourra exprimer la quantité \(\psi\) comme il suit:
\[\begin{aligned} \psi=\varphi&+\operatorname{arc\,tang}\left\{\operatorname{tang}\varphi.\sqrt{1-e^2\lambda^2\left(\frac{\omega}{n}\right)}\right\}\\ &+\operatorname{arc\,tang}\left\{\operatorname{tang}\varphi.\sqrt{1-e^2\lambda^2\left(\frac{2\omega}{n}\right)}\right\}\\ &+\Dots\\ &+\operatorname{arc\,tang}\left\{\operatorname{tang}\varphi.\sqrt{1-e^2\lambda^2\left(\frac{n-1}{n}\omega\right)}\right\}. \end{aligned}\tag{67}\]
En supposant \(n=2\) on aura
\[\psi=\varphi+\operatorname{arc\,tang}(\operatorname{tang}\varphi.\sqrt{1-e^2}),\]
ou bien
\[\operatorname{tang}(\psi-\varphi)=\operatorname{tang}\varphi.\sqrt{1-e^2}.\]
(Voyez \emph{Legendre} Exercices t. I, \Go{fr-f-I-84}{p. 84}).

Si l'on suppose \(n\) très grand, on aura à peu près \(e_1=0\), donc
\[\psi=a\int_0^\varphi\frac{d\varphi}{\sqrt{1-e^2\sin^2\varphi}}=\Sum{m}{0}{n-1}\operatorname{arc\,tang}\left\{\operatorname{tang}\varphi.\sqrt{1-e^2\lambda^2\left(\frac{m\omega}{n}\right)}\right\}.\]
Soit \(\varphi=\frac{\pi}{2}\), on aura \(\psi=n\frac{\pi}{2}\), donc \(n\frac{\pi}{2}=a\frac{\omega}{2}\), donc \(\frac{1}{a}=\frac{1}{\pi}\frac{\omega}{n}\). De là il résulte, en faisant \(n\) infini,
\[\int_0^\varphi\frac{d\varphi}{\sqrt{1-e^2\sin^2\varphi}}=\frac{1}{\pi}\int_0^\omega\operatorname{arc\,tang}(\operatorname{tang}\varphi.\sqrt{1-e^2\lambda^2x})dx.\]

Nous avons vu précédemment que le nombre des valeurs inégales de l'expression \(\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu)\) est toujours fini. On peut dans tous les cas trouver ces valeurs comme il suit.

Soient
\[\left\{\begin{aligned} &\lambda(\theta+n_1\alpha_1)=\lambda\theta,\\ &\lambda(\theta+n_2\alpha_2)=\lambda(\theta+m_1\alpha_1),\\ &\lambda(\theta+n_3\alpha_3)=\lambda(\theta+m_1\alpha_1+m_2\alpha_2),\\ &\Dots\\ &\lambda(\theta+n_\nu\alpha_\nu)=\lambda(\theta+m_1\alpha_1+m_2\alpha_2+\cdots+m_{\nu-1}\alpha_{\nu-1}), \end{aligned}\right.\tag{68}\] \NFolio{I}{424}où \(n_1\), \(n_2\), \(n_3,\ldots n_\nu\) sont les nombres entiers les plus petits possibles qui puissent satisfaire à des équations de cette forme, \(m_1\), \(m_2,\ldots m_{\nu-1}\) étant des nombres entiers, qui pourront être différens dans les différentes équations. Cela posé, je dis qu'on aura toutes les valeurs inégales de l'expression \(\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu)\) en attribuant à \(k_1\), \(k_2,\ldots k_\nu\) toutes les valeurs entières et positives respectivement moindres que \(n_1\), \(n_2,\ldots n_\nu\). En effet, si l'on avait
\[\lambda(\theta+k_1'\alpha_1+k_2'\alpha_2+\cdots+k_\nu'\alpha_\nu)=\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu),\]
sans avoir à la fois
\[k_1'=k_1,\quad k_2'=k_2,\ldots k_\nu'=k_\nu,\]
en mettant \(\theta-k_1\alpha_1-k_2\alpha_2-\cdots-k_{m-1}\alpha_{m-1}-k_m'\alpha_m-k_{m+1}\alpha_{m+1}-\cdots-k_\nu\alpha_\nu\) au lieu de \(\theta\), on en tirera
\[\lambda[\theta+(k_m-k_m')\alpha_m]=\lambda[\theta+(k_1'-k_1)\alpha_1+\cdots+(k_{m-1}'-k_{m-1})\alpha_{m-1}],\]
où l'on a supposé que \(k_m-k_m'\) est la première des quantités \(k_\nu-k_\nu'\), \(k_{\nu-1}-k_{\nu-1}',\ldots\) qui soit différente de zéro. Or en supposant, ce qui est permis, que \(k_m-k_m'\) soit positif, ce nombre sera en même temps moindre que \(n_m\), ce qui est contre l'hypothèse. Le nombre total des valeurs inégales de l'expression \(\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu)\) sera donc égal à
\[n_1n_2n_3\ldots n_\nu,\]
car il est clair qu'on n'aura pas de valeurs nouvelles, en attribuant à \(k_1\), \(k_2,\ldots k_\nu\) des valeurs respectivement plus grandes que \(n_1\), \(n_2,\ldots n_\nu\).

Le degré de l'équation \(p-qy=0\) est donc
\[m=n_1n_2n_3\ldots n_\nu.\]
Si donc ce degré doit être un nombre premier, on doit avoir \(\nu=1\) et \(m=n_1\). Les racines de l'équation \(p-qy=0\) deviendront donc dans ce cas
\[\begin{gathered} \lambda\theta,\quad\lambda(\theta+\alpha),\quad\lambda(\theta+2\alpha),\ldots\lambda[\theta+(n-1)\alpha],\\ \lambda(\theta+n\alpha)=\lambda\theta,\quad\text{et}\quad\alpha=\frac{m\omega+m'\omega'}{n}, \end{gathered}\]
\(m\) et \(m'\) étant deux nombres entiers dont la somme est un nombre pair et qui n'ont pas un même diviseur commun avec \(n\).

On doit remarquer qu'à la même valeur de \(m\) répondent toujours plusieurs solutions différentes du problème général. Le nombre total de ces solutions est en général égal à \(3m\).

\NFolio{I}{425}On peut de ce qui précède déduire un grand nombre de théorèmes remarquables sur les fonctions elliptiques. Parmi ceux-ci on doit distinguer les suivans.

a. Si l'èquation\Sic{M0215} (1) peut être satisfaite en supposant \(y=\psi(x)=\frac{p}{q}\) où le degré des fonctions entières \(p\) et \(q\) est égal à un nombre composé \(mn\), on pourra toujours trouver des fonctions rationnelles \(\varphi\) et \(f\) telles qu'en faisant
\[\left\{\begin{aligned} &x_1=\varphi x=\frac{p'}{q'},\quad\text{on ait}\quad y=f(x_1)=\frac{p_1}{q_1},\\ &\frac{dx_1}{\sqrt{(1-c_2^2x_1^2)(1-e_2^2x_1^2)}}=a_1\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}},\\ &\frac{dy_1\Sic{M0216}}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}}=a_2\frac{dx_1}{\sqrt{(1-c_2^2x_1^2)(1-e_2^2x_1^2)}}, \end{aligned}\right.\tag{69}\]
le degré des fonctions entières \(p'\) et \(q'\) étant égal à l'un des facteurs \(m\), \(n\), et le degré de \(p_1\) et \(q_1\) étant égal à l'autre.

b. Quel que soit le degré de l'équation \(p-qy=0\), on en pourra toujours tirer la valeur de \(x\) en \(y\) à l'aide d'opérations algébriques. Voilà donc une classe d'équations qui sont résolubles algébriquement. Les racines auront la forme suivante:
\[x=\text{fonct. ration.}\left(y,r_1^{\frac{1}{n_1}},r_2^{\frac{1}{n_2}},r_3^{\frac{1}{n_3}}\ldots r_\nu^{\frac{1}{n_\nu}}\right),\tag{70}\]
\(n_1\), \(n_2,\ldots n_\nu\) étant des nombres premiers entre eux dont le produit est égal au degré de l'équation en question, et les \(r_1\), \(r_2,\ldots r_\nu\) étant de la forme
\[\zeta+t\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)},\tag{71}\]
où \(\zeta\) et \(t\) sont des fonctions entières de \(y\).

c. Il y a un cas remarquable du problème général; c'est celui où l'on demande toutes les solutions possibles de l'équation
\[\frac{dy}{\sqrt{(1-c^2y^2)(1-e^2y^2)}}=a\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}}.\]
On aura à cet égard le théorème suivant:

\NFolio{I}{426}Si l'équation précédente admet une solution \emph{algébrique} en \(x\) et \(y\), \(y\) étant rationnel en \(x\) ou non, la quantité constante \(a\) doit nécessairement avoir la forme
\[\mu'+\sqrt{-\mu},\]
où \(\mu'\) et \(\mu\) désignent deux nombres rationnels, le dernier étant essentiellement \emph{positif.} Si l'on attribue à \(a\) une telle valeur on pourra trouver une infinité de valeurs différentes pour \(e\) et \(c\), qui rendent le problème possible. Toutes ces valeurs sont exprimables par des \emph{radicaux.}

Si donc on suppose que \(a\) soit une quantité réelle il faut qu'elle soit en même temps rationnelle. Dans ce cas on sait d'ailleurs qu'on pourra satisfaire à l'équation différentielle dont il s'agit, quelles que soient les valeurs des quantités \(c\) et \(e\).

d. Du théorème précédent, on peut par un simple changement de variables déduire celui-ci:

Si l'équation
\[\frac{dy}{\sqrt{(1-y^2)(1-b^2y^2)}}=a\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\]
où \(b^2=1-c^2\), admet une solution algébrique entre \(x\) et \(y\), le coefficient \(a\) doit avoir la forme suivante:
\[\sqrt{\mu}+\mu'\sqrt{-1}\]
\(\mu'\) et \(\mu\) ayant la même signification que précédemment. Si donc on veut que \(a\) soit réel il faut qu'il soit égal à la racine carrée d'une quantité rationnelle. Cette condition remplie, le problème a une infinité de solutions. Comme cas particulier on en déduit ce théorème:

Si en supposant \(\varphi\) et \(\psi\) réels et le module \(c\) moindre que l'unite\Sic{M0218}, l'équation
\[\frac{d\psi}{\sqrt{1-b^2\sin^2\psi}}=a\frac{d\varphi}{\sqrt{1-c^2\sin^2\varphi}},\tag{72}\]
a une intégrale algébrique en \(\sin\varphi\) et \(\sin\psi\), il faut nécessairement que \(a\) soit égal à la racine carrée d'une quantité rationnelle et positive.

Ainsi par exemple, si dans la formule (65) on suppose \(e_1^2=1-e^2\), on aura \(a=\sqrt{n}\) comme nous allons voir. En faisant \(\theta=\frac{\omega}{2n}\) dans l'expression \NFolio{I}{427}de \(y\), on trouvera, en vertu de la valeur de \(k\), \(y=1\), donc
\[\int_0^1\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}=a\int_0^{\lambda\left(\frac{\omega}{2n}\right)}\frac{dx}{\sqrt{(1-x^2)(1-e^2x^2)}}=\frac{a\omega}{2n},\tag{73}\]
en remarquant qu'on doit, dans le second membre de l'équation (65), prendre le signe supérieur depuis \(x=0\) jusqu'à \(x=\lambda\left(\frac{\omega}{2n}\right)\). Cela posé, en remarquant que \(\lambda\left(\theta+\frac{m\omega}{n}\right)=\lambda\left(\frac{(n-m)\omega}{n}-\theta\right)\), il est clair qu'on aura
\[y=k.\lambda\theta.\lambda\left(\frac{\omega}{n}-\theta\right).\lambda\left(\frac{2\omega}{n}-\theta\right)\ldots\lambda\left(\frac{(n-1)\omega}{n}-\theta\right);\]
en multipliant cette valeur par celle que donne la formule (65), on aura, en faisant usage de la formule
\[\lambda(\alpha+\theta).\lambda(\alpha-\theta)=\frac{\lambda^2\alpha-\lambda^2\theta}{1-e^2\lambda^2\alpha.\lambda^2\theta}=\frac{\lambda^2\alpha-x^2}{1-e^2\lambda^2\alpha.x^2},\]
qu'on obtiendra à l'aide du théorème 1:
\[y^2=k^2x^2\frac{\lambda^2\frac{\omega}{n}-x^2}{1-e^2\lambda^2\frac{\omega}{n}.x^2}\cdots\frac{\lambda^2\frac{(n-1)\omega}{n}-x^2}{1-e^2\lambda^2\frac{(n-1)\omega}{n}.x^2}.\]
En faisant maintenant \(x=p\sqrt{-1}\), \(y=z\sqrt{-1}\), on aura, en supposant \(p\) réel, pour toutes les valeurs de cette quantité,
\[\int_0^z\frac{dz}{\sqrt{(1+z^2)(1+e_1^2z^2)}}=a\int_0^p\frac{dp}{\sqrt{(1+p^2)(1+e^2p^2)}},\]
mais si l'on fait \(p=\frac{1}{0}\), on aura de même \(z=\frac{1}{0}\), donc
\[\int_0^{\frac{1}{0}}\frac{dz}{\sqrt{(1+z^2)(1+e_1^2z^2)}}=a\int_0^{\frac{1}{0}}\frac{dp}{\sqrt{(1+p^2)(1+e^2p^2)}}.\]
Le premier membre de cette équation est la même chose que \(\frac{\omega}{2}\), et le second la même chose que \(a\int_0^1\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}\), ce qui est facile à prouver, donc \NFolio{I}{428}\[\frac{\omega}{2}=a\int_0^1\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}.\]
Cette équation combinée avec (73) donne
\[\frac{\omega}{2}=a\frac{a\omega}{2n},\]
c'est-à-dire
\[a=\sqrt{n}.\]

\Right{Christiania le 27 mai 1828.}
\PaperStart{I-20}{2}{I, XX. Addition au mémoire précédent}{0}
\NFolio{I}{429}\PaperNo{XX.}
\PaperTitle{ADDITION AU MÉMOIRE PRÉCÉDENT.}
\ShortRule
\Center{Astronomische Nachrichten, herausgegeben von \emph{Schumacher,} Bd. 7, n\textsuperscript{o} 147. Altona 1829.}
\ShortRule
Dans le numéro 138 de ce journal j'ai fait voir comment on pourra trouver toutes les transformations possibles, réelles ou imaginaires, d'une fonction elliptique proposée. Les modules \(c\), \(e\), \(c_1\), \(e_1\) pourront être des quantités quelconques. Le cas le plus remarquable est celui où l'on suppose les modules réels. Dans ce cas le problème général pourra se résoudre par une méthode particulière, entièrement différente de celle que nous avons donnée dans le mémoire cité. Puisque cette nouvelle méthode est remarquable par sa grande simplicité je vais l'indiquer ici en peu de mots.

Le problème général que nous allons complètement résoudre est le suivant:

„Trouver tous les cas possibles où l'on pourra satisfaire à l'équation différentielle:
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=a\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\tag{1}\]
par une \emph{équation algébrique} entre les variables \(x\) et \(y\), en supposant les modules \(c\) et \(c_1\) moindres que l'unité et le coefficient \(a\) réel ou imaginaire.”

En désignant par \(\lambda\theta\) la fonction inverse de celle-ci:
\[\theta=\int_0\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\] \NFolio{I}{430}de sorte que \(x=\lambda\theta\), on aura, en vertu de la formule (4) du numéro 138,
\[\lambda[(-1)^{m+m'}\theta+m\omega+m'\omega']=\lambda\theta,\]
où les quantités constantes \(\omega\), \(\omega'\) sont déterminées par les formules
\[\begin{aligned} &\frac{\omega}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\\ &\frac{\omega'}{2}=\int_0^{\frac{1}{c}}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}. \end{aligned}\tag{2}\]
Dans le cas que nous considérons, la quantité \(\omega\) est réelle, mais \(\omega'\) est imaginaire. On aura en effet
\[\frac{\omega'}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}+\int_1^{\frac{1}{c}}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\]
c'est-à-dire:
\[\frac{\omega'}{2}=\frac{\omega}{2}+\sqrt{-1}.\int_1^{\frac{1}{c}}\frac{dx}{\sqrt{(x^2-1)(1-c^2x^2)}},\]
où il est clair que le coefficient de \(\sqrt{-1}\) est une quantité réelle. En faisant \(x=\frac{1}{\sqrt{1-b^2y^2}}\), où \(b=\sqrt{1-c^2}\), on trouve
\[\frac{\omega'}{2}=\frac{\omega}{2}+\sqrt{-1}.\frac{\varpi}{2},\]
où
\[\frac{\varpi}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-b^2x^2)}}.\tag{3}\]
Le théorème II du numéro 138 donnera donc celui-ci:

„On satisfera de la manière la plus générale à l'équation
\[\lambda\theta'=\lambda\theta\]
en prenant
\[\theta'=(-1)^m\theta+m\omega+m'\varpi\sqrt{-1},\tag{4}\]
où \(m\) et \(m'\) sont des nombres entiers quelconques, et \(\omega\) et \(\varpi\) deux quantités réelles données par les formules (2) et (3).“

Cela posé, soit
\[f(y,x)=0\tag{5}\]
l'équation algébrique entre \(y\) et \(x\) qui doit satisfaire à l'équation différentielle \NFolio{I}{431}(1). Si l'on fait \(x=\lambda\theta\) et \(y=\lambda_1\theta'\), où \(\theta\) et \(\theta'\) sont deux nouvelles variables, et \(\lambda_1\) la fonction elliptique qui répond au module \(c_1\), de sorte que
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=d\theta'\quad\text{pour}\quad y=\lambda_1\theta',\tag{6}\]
l'équation (1) deviendra
\[d\theta'=\pm ad\theta,\]
d'où l'on tire en intégrant: \(\theta'=\varepsilon\pm a\theta\), où \(\varepsilon\) est une constante. On a donc
\[y=\lambda_1(\varepsilon\pm a\theta),\]
ou bien, en mettant \(+a\) pour \(\pm a\),
\[y=\lambda_1(\varepsilon+a\theta).\tag{7}\]
L'équation (5) entre \(x\) et \(y\) donnera donc celle-ci
\[f[\lambda_1(\varepsilon+a\theta),\lambda\theta]=0\tag{8}\]
qui ne contient que la seule variable \(\theta\), et qui aura lieu quelle que soit la valeur de cette quantité.

Il ne serait pas difficile à l'aide de la formule (8) de trouver la fonction \(f(y,x)\); mais pour notre objet il suffit de connaître le coefficient \(a\) et une certaine relation entre les fonctions complètes. Voici comment on y parviendra. En mettant \(\theta+2m\omega\) au lieu de \(\theta\), et en remarquant qu'en vertu de l'équation (4)
\[\lambda(\theta+2m\omega)=\lambda\theta,\]
on obtiendra cette autre équation
\[f[\lambda_1(\varepsilon+2ma\omega+a\theta),\lambda\theta]=0.\tag{9}\]
On aura de même, en mettant \(\theta+m\varpi i\) pour \(\theta\), où \(i=\sqrt{-1}\),
\[f[\lambda_1(\varepsilon+ma\varpi i+a\theta),\lambda\theta]=0.\tag{10}\]

Dans ces deux équations \(m\) pourra être un nombre entier quelconque. En faisant \(x=\lambda\theta\) on voit donc que l'équation algébrique
\[f(y,x)=0\]
est satisfaite en mettant pour \(y\) une quantité quelconque de l'une des deux formes:
\[\lambda_1(\varepsilon+2ma\omega+a\theta),\quad\lambda_1(\varepsilon+ma\varpi i+a\theta);\]
mais \(m\) peut avoir une infinité de valeurs, tandis que l'équation dont il \NFolio{I}{432}s'agit n'a qu'un nombre limité de racines; il faut donc qu'on puisse trouver deux nombres entiers \(k\) et \(k'\) tels que
\[\lambda_1(\varepsilon+2k'a\omega+a\theta)=\lambda_1(\varepsilon+2ka\omega+a\theta),\tag{11}\]
et deux autres \(\nu\) et \(\nu'\) tels que
\[\lambda_1(\varepsilon+\nu'a\varpi i+a\theta)=\lambda_1(\varepsilon+\nu a\varpi i+a\theta).\tag{12}\]
En vertu de la formule (4) ces deux équations donneront respectivement
\[\left\{\begin{aligned} &2k'a\omega=2ka\omega+2m\omega_1+m'\varpi_1\sqrt{-1},\\ &\nu'a\varpi i=\nu a\varpi i+2\mu\omega_1+\mu'\varpi_1\sqrt{-1}, \end{aligned}\right.\tag{13}\]
où \(\omega_1\) et \(\varpi_1\) désignent les valeurs de \(\omega\) et \(\varpi\) qui répondent au module \(c_1\), c'est-à-dire qu'on a
\[\left\{\begin{aligned} &\frac{\omega_1}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-c_1^2x^2)}}\\ &\frac{\varpi_1}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-b_1^2x^2)}},\quad\text{où}\quad b_1=\sqrt{1-c_1^2}. \end{aligned}\right.\tag{14}\]
Cela posé, les équations (13) donneront, en y mettant \(\nu\) pour \(k'-k\) et \(\nu'\) pour \(\nu'-\nu\),
\[\left\{\begin{aligned} &a=\frac{m}{\nu}\frac{\omega_1}{\omega}+\frac{m'}{2\nu}\frac{\varpi_1}{\omega}\sqrt{-1},\\ &a=\frac{\mu'}{\nu'}\frac{\varpi_1}{\varpi}-\frac{2\mu}{\nu'}\frac{\omega_1}{\varpi}\sqrt{-1}, \end{aligned}\right.\tag{15}\]
d'où, en comparant les parties réelles et imaginaires,
\[\frac{m}{\nu}\frac{\omega_1}{\omega}=\frac{\mu'}{\nu'}\frac{\varpi_1}{\varpi};\quad\frac{m'}{2\nu}\frac{\varpi_1}{\omega}=-\frac{2\mu}{\nu'}\frac{\omega_1}{\varpi}.\tag{16}\]
Ces deux équations donneront celles-ci:
\[\frac{\omega^2}{\varpi^2}=-\frac{1}{4}\frac{mm'}{\mu\mu'}\frac{\nu'^2}{\nu^2},\quad\frac{\omega_1^2}{\varpi_1^2}=-\frac{1}{4}\frac{m'\mu'}{m\mu}.\tag{17}\]
Maintenant \(\frac{\omega^2}{\varpi^2}\) est une fonction continue de \(c\), donc les équations (17) ne sauraient avoir lieu que pour des valeurs particulières des modules \(c\) et \(c_1\). Si donc on suppose \(c\) indéterminé il faut que l'une des équations
\[m'=\mu=0,\tag{18}\] \NFolio{I}{433}\[m=\mu'=0\tag{19}\]
ait lieu. Les équations (15) et (16) se réduiront dans le premier cas à
\[\left\{\begin{aligned} &a=\frac{m}{\nu}\frac{\omega_1}{\omega}=\frac{\mu'}{\nu'}\frac{\varpi_1}{\varpi},\\ &\frac{\omega_1}{\varpi_1}=\frac{\nu\mu'}{\nu'm}\frac{\omega}{\varpi}, \end{aligned}\right.\tag{20}\]
et dans le second cas à
\[\left\{\begin{aligned} &a=\frac{m'}{2\nu}\frac{\varpi_1}{\omega}\sqrt{-1}=-\frac{2\mu}{\nu'}\frac{\omega_1}{\varpi}\sqrt{-1}\\ &\frac{\omega_1}{\varpi_1}=-\frac{1}{4}\frac{m'\nu'}{\mu\nu}\frac{\varpi}{\omega}. \end{aligned}\right.\tag{21}\]
Mais si la valeur du module \(c\) est telle que la première des équations (17) ait lieu, on doit avoir en même temps
\[\frac{\omega}{\varpi}=\frac{1}{2}\frac{\nu'}{\nu}\sqrt{-\frac{mm'}{\mu\mu'}},\quad\frac{\omega_1}{\varpi_1}=\frac{1}{2}\sqrt{-\frac{m'\mu'}{m\mu}},\tag{22}\]
et alors \(a\) est donné par l'une des équations (15).

Quant aux nombres \(m\), \(m'\), \(\mu\), \(\mu'\), \(\nu\), \(\nu'\) il faut les prendre tels que \(\omega\), \(\omega_1\), \(\varpi\), \(\varpi_1\) soient, selon leur nature, des quantités positives. Si donc on suppose, ce qui est permis, \(\nu\) et \(\nu'\) positifs, il faut que \(m\) et \(\mu'\) soient de même signe et \(m'\) et \(\mu\) de signe contraire. On pourra d'ailleurs sans diminuer la généralité supposer \(m'\), \(m\) et \(\mu'\) positifs et \(\mu\) négatif.

De ce qu'on vient de voir on déduit immédiatement ce théorème:

\emph{Théorème} I. Pour que l'équation (1) ait une intégrale algébrique en \(x\) et \(y\), il faut nécessairement que les modules \(c_1\) et \(c\) soient liés entre eux de telle sorte que l'une des deux quantités \(\frac{\omega_1}{\varpi_1}\) et \(\frac{\varpi_1}{\omega_1}\) soit dans un rapport \emph{rationnel} avec \(\frac{\omega}{\varpi}\); c'est-à-dire qu'on doit avoir l'une des équations
\[\frac{\omega_1}{\varpi_1}=k\frac{\omega}{\varpi};\quad\frac{\varpi_1}{\omega_1}=k'\frac{\omega}{\varpi}\tag{23}\]
où \(k\) et \(k'\) sont des nombres rationnels. Si la première de ces équations a lieu, mais non la seconde, on aura en même temps
\[a=\delta\frac{\omega_1}{\omega},\tag{24}\] \NFolio{I}{434}où \(\delta\) est un nombre rationnel. Si la seconde équation a lieu mais non la première, on aura en même temps
\[a=\delta\frac{\varpi_1}{\omega}\sqrt{-1}.\tag{25}\]
Enfin si les deux équations (23) ont lieu en même temps, les modules \(c\) et \(c_1\) seront tous deux déterminés, savoir respectivement par les équations
\[\frac{\varpi}{\omega}=\sqrt{kk'},\quad\frac{\varpi_1}{\omega_1}=\sqrt{\frac{k'}{k}},\tag{26}\]
et alors le coefficient \(a\) doit avoir la forme
\[a=\delta\frac{\omega_1}{\omega}+\delta'\frac{\varpi_1}{\omega}\sqrt{-1},\tag{27}\]
où \(\delta\) et \(\delta'\) sont des nombres rationnels.

Les conditions indiquées dans ce théorème doivent donc nécessairement être remplies pour que l'équation (1) ait une intégrale algébrique. Il reste encore le point le plus important, savoir de déterminer si ces conditions sont suffisantes. Or c'est ce que nous allons faire voir à l'aide de la formule (65) du numéro 138. Cette formule peut facilement être démontrée en faisant effectivement la substitution de \(y\); mais il existe une autre démonstration, tirée de considérations entièrement différentes et que nous allons donner ici, en nous servant d'une formule démontrée dans les „\emph{Recherches sur les fonctions elliptiques.}“ Il s'agit de la formule (185) de ce mémoire (\emph{Crelle's} Journal für die reine und angewandte Mathematik, Bd. 2, p. 176), savoir
\[f\alpha=\Prod{m}{0}{\infty}\frac{1-\left(\frac{\varrho-\varrho^{-1}}{r^{m+\frac{1}{2}}-r^{-m-\frac{1}{2}}}\right)^2}{1+\left(\frac{\varrho-\varrho^{-1}}{r^{m+\frac{1}{2}}+r^{-m-\frac{1}{2}}}\right)^2},\tag{28}\]
où
\[\varrho=e^{\frac{\alpha\pi}{\varpi'}},\quad r=e^{\frac{\omega'\pi}{\varpi'}},\tag{29}\]
les quantités \(\omega'\) et \(\varpi'\) étant données par les équations
\[\begin{aligned} &\frac{\omega'}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}},\\ &\frac{\varpi'}{2}=\int_0^{\frac{1}{e}}\frac{dx}{\sqrt{(1-e^2x^2)(1+x^2)}}. \end{aligned}\tag{30}\]
On a de plus \NFolio{I}{435}\[f\alpha=\sqrt{1-x^2}\tag{31}\]
où \(x\) est lié à \(\alpha\) par l'équation
\[\alpha=\int_0\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}.\tag{32}\]
Si l'on fait \(e=\frac{c}{\sqrt{1-c^2}}=\frac{c}{b}\), \(x=\sqrt{1-y^2}\), on trouvera
\[\begin{gathered} \frac{\omega'}{2}=b\frac{\omega}{2};\quad\frac{\varpi'}{2}=b\frac{\varpi}{2};\quad\frac{\omega'}{\varpi'}=\frac{\omega}{\varpi},\\ d\alpha=-b\frac{dy}{\sqrt{(1-y^2)(1-c^2y^2)}}, \end{gathered}\]
d'où
\[y=\lambda\left(\frac{\omega}{2}-\frac{\alpha}{b}\right);\]
maintenant l'équation \(x=\sqrt{1-y^2}\) donne \(y=\sqrt{1-x^2}=f\alpha\), donc
\[f\alpha=\lambda\left(\frac{\omega}{2}-\frac{\alpha}{b}\right),\]
d'où, en mettant \(b\frac{\omega}{2}-b\alpha\) à la place de \(\alpha\),
\[\lambda\alpha=f\left(b\frac{\omega}{2}-b\alpha\right).\tag{33}\]

Cela posé, si l'on pose dans la formule (28) \(b\frac{\omega}{2}-b\alpha\) au lieu de \(\alpha\), on trouvera, après quelques réductions faciles,
\[\lambda\alpha=A\frac{(1-t^2)(1-t^2r^2)(1-t^{-2}r^2)(1-t^2r^4)(1-t^{-2}r^4)\ldots}{(1+t^2)(1+t^2r^2)(1+t^{-2}r^2)(1+t^2r^4)(1+t^{-2}r^4)\ldots},\tag{34}\]
où
\[t=e^{-\frac{\alpha\pi}{\varpi}},\quad r=e^{-\frac{\omega}{\varpi}\pi}\tag{35}\]
et \(A\) une quantité indépendante de \(\alpha\). Si l'on fait pour abréger
\[\frac{1-e^{-2x}}{1+e^{-2x}}=\psi(x),\tag{35'}\]
on aura donc
\[\lambda\alpha=A.\psi\left(\alpha\frac{\pi}{\varpi}\right).\psi(\omega+\alpha)\frac{\pi}{\varpi}.\psi(\omega-\alpha)\frac{\pi}{\varpi}.\psi(2\omega+\alpha)\frac{\pi}{\varpi}.\psi(2\omega-\alpha)\frac{\pi}{\varpi}\cdots\tag{36}\]

Si l'on fait maintenant successivement \NFolio{I}{436}\[\alpha=\theta,\quad\theta+\frac{\omega}{n},\quad\theta+\frac{2\omega}{n},\cdots\theta+\frac{n-1}{n}\omega,\]
on aura les valeurs de \(\lambda\theta\), \(\lambda\left(\theta+\frac{\omega}{n}\right)\cdots\lambda\left(\theta+\frac{n-1}{n}\omega\right)\), qui multipliées ensemble donneront sur le champ
\[\begin{aligned} &\lambda\theta.\lambda\left(\theta+\frac{\omega}{n}\right).\lambda\left(\theta+\frac{2\omega}{n}\right)\cdots\lambda\left(\theta+\frac{n-1}{n}\omega\right)\\ &\quad=A^n.\psi\delta\frac{\pi}{\varpi_1}.\psi(\omega_1+\delta)\frac{\pi}{\varpi_1}.\psi(\omega_1-\delta)\frac{\pi}{\varpi_1}.\psi(2\omega_1+\delta)\frac{\pi}{\varpi_1}\cdots, \end{aligned}\tag{37}\]
où l'on a fait pour abréger
\[\delta=\frac{\varpi_1}{\varpi}\theta,\quad\frac{\omega_1}{\varpi_1}=\frac{1}{n}\frac{\omega}{\varpi};\tag{38}\]
or si l'on pose dans la formule (36) le module \(c_1\) au lieu de \(c\), et si l'on désigne les valeurs correspondantes de
\[\lambda\theta,\quad\omega,\quad\varpi,\quad A\]
respectivement par
\[\lambda_1\theta,\quad\omega_1,\quad\varpi_1,\quad A_1\]
il viendra
\[\lambda_1\alpha=A_1.\psi\alpha\frac{\pi}{\varpi_1}.\psi(\omega_1+\alpha)\frac{\pi}{\varpi_1}.\psi(\omega_1-\alpha)\frac{\pi}{\varpi_1}\cdots.\]
Le second membre de la formule (37) est donc la même chose que \(\frac{A^n}{A_1}\lambda_1\delta=\frac{A^n}{A_1}\lambda_1\left(\frac{\varpi_1}{\varpi}\theta\right)\), et par conséquent on aura la formule suivante:
\[\lambda_1\left(\frac{\varpi_1}{\varpi}\theta\right)=\frac{A_1}{A^n}.\lambda\theta.\lambda\left(\theta+\frac{\omega}{n}\right).\lambda\left(\theta+\frac{2\omega}{n}\right)\ldots\lambda\left(\theta+\frac{n-1}{n}\omega\right),\tag{39}\]
cette équation a donc toujours lieu si le module \(c_1\) est tel que
\[\frac{\omega_1}{\varpi_1}=\frac{1}{n}\frac{\omega}{\varpi},\tag{40}\]
quel que soit d'ailleurs le nombre entier \(n\).

Si l'on fait \(\lambda\theta=x\), \(\lambda_1\left(\frac{\varpi_1}{\varpi}\theta\right)=y\), on aura l'équation
\[\frac{\varpi dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{\varpi_1dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\varpi_1d\theta,\tag{41}\]
qui par conséquent est satisfaite par l'expression algébrique \NFolio{I}{437}\[y=\frac{A_1}{A^n}.\lambda\theta.\lambda\left(\theta+\frac{\omega}{n}\right)\ldots\lambda\left(\theta+\frac{n-1}{n}\omega\right).\tag{42}\]
La valeur de \(y\) est toujours une fonction algébrique de \(x\). En effet, si \(n\) est un nombre impair, on a
\[y=\frac{A_1}{A^n}.x.\frac{\lambda^2\left(\frac{\omega}{n}\right)-x^2}{1-c^2.\lambda^2\left(\frac{\omega}{n}\right).x^2}\cdots\frac{\lambda^2\left(\frac{n-1}{2}\frac{\omega}{n}\right)-x^2}{1-c^2\lambda^2\left(\frac{n-1}{2}\frac{\omega}{n}\right).x^2},\tag{43}\]
et si \(n\) est un nombre pair
\[y=\frac{A_1}{A^n}.x.\frac{\lambda^2\left(\frac{\omega}{n}\right)-x^2}{1-c^2\lambda^2\left(\frac{\omega}{n}\right)x^2}\cdots\frac{\lambda^2\left(\frac{n-2}{2}\frac{\omega}{n}\right)-x^2}{1-c^2\lambda^2\left(\frac{n-2}{2}\frac{\omega}{n}\right)x^2}.\frac{\sqrt{1-x^2}}{\sqrt{1-c^2x^2}}.\tag{44}\]
Considérons maintenant les trois cas de notre problème général.

\Head{\emph{Premier cas. Si \(a\) est réel.}}
Dans ce cas on doit avoir, comme nous l'avons vu, \(a=\delta\frac{\varpi_1}{\varpi}=\frac{\mu}{\nu}\frac{\varpi_1}{\varpi}\), où \(\mu\) et \(\nu\) sont des nombres entiers; l'équation proposée deviendra
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{\mu}{\nu}\frac{\varpi_1}{\varpi}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\tag{45}\]
On doit avoir de plus \(\frac{\omega_1}{\varpi_1}=k\frac{\omega}{\varpi}=\frac{m}{n}\frac{\omega}{\varpi}\), \(m\) et \(n\) étant entiers. Si l'on fait \(x=\lambda(\nu\varpi\theta)\) et \(y=\lambda_1(\mu\varpi_1\theta)\), \(\theta\) étant une nouvelle variable, l'équation (45) sera satisfaite, car les deux membres se réduiront à \(\mu\varpi_1d\theta\). Pour avoir une intégrale en \(x\) et \(y\) il faut donc éliminer \(\theta\) des deux équations
\[x=\lambda(\nu\varpi\theta);\quad y=\lambda_1(\mu\varpi_1\theta).\tag{46}\]
Nous allons voir que le résultat de l'élimination sera une équation algébrique en \(x\) et \(y\).

Soit \(c'\) un nouveau module et désignons par
\[\lambda'\theta,\quad\omega',\quad\varpi',\quad A'\]
les valeurs correspondantes de
\[\lambda\theta,\quad\omega,\quad\varpi,\quad A.\]

Cela posé, si l'on suppose le module \(c'\) tel que \(\frac{\omega'}{\varpi'}=\frac{1}{n}\frac{\omega}{\varpi}\), on aura en vertu de la formule (39), en mettant \(\mu\nu\theta\varpi\) au lieu de \(\theta\) \NFolio{I}{438}\[\lambda'(\mu\nu\varpi'\theta)=\frac{A'}{A^n}\lambda(\mu\nu\varpi\theta).\lambda\left(\mu\nu\varpi\theta+\frac{\omega}{n}\right)\ldots\lambda\left(\mu\nu\varpi\theta+\frac{n-1}{n}\omega\right);\tag{47}\]
maintenant, ayant \(\frac{\omega'}{\varpi'}=\frac{1}{n}\frac{\omega}{\varpi}\) et \(\frac{\omega_1}{\varpi_1}=\frac{m}{n}\frac{\omega}{\varpi}\), on en tire \(\frac{\omega'}{\varpi'}=\frac{1}{m}\frac{\omega_1}{\varpi_1}\); donc la même formule donnera
\[\lambda'(\mu\nu\varpi'\theta)=\frac{A'}{A_1^m}\lambda_1(\mu\nu\varpi_1\theta).\lambda_1\left(\mu\nu\varpi_1\theta+\frac{\omega_1}{m}\right)\ldots\lambda_1\left(\mu\nu\varpi_1\theta+\frac{m-1}{m}\omega_1\right).\tag{48}\]
En égalant entre elles ces deux expressions de \(\lambda'(\mu\nu\varpi'\theta)\) et faisant pour abréger
\[\nu\varpi\theta=\delta,\quad\mu\varpi_1\theta=\delta_1,\tag{49}\]
il viendra
\[\left\{\begin{aligned} &\frac{1}{A^n}\lambda(\mu\delta).\lambda\left(\mu\delta+\frac{\omega}{n}\right)\ldots\lambda\left(\mu\delta+\frac{n-1}{n}\omega\right)\\ =&\frac{1}{A_1^m}\lambda_1(\nu\delta_1).\lambda_1\left(\nu\delta_1+\frac{\omega_1}{m}\right)\ldots\lambda_1\left(\nu\delta_1+\frac{m-1}{m}\omega_1\right). \end{aligned}\right.\tag{50}\]

Le premier membre de cette équation est une fonction algébrique de \(\lambda(\mu\delta)\) et le second une fonction algébrique de \(\lambda_1(\nu\delta_1)\); mais \(\lambda(\mu\delta)\) est à son tour une fonction algébrique de \(\lambda\delta=x\), et \(\lambda_1(\nu\delta_1)\) une fonction algébrique de \(\lambda_1\delta_1=y\). Donc enfin les deux membres de l'équation (50) sont respectivement des fonctions algébriques de \(x\) et de \(y\). Donc cette équation exprime l'intégrale cherchée en \(x\) et \(y\) de l'équation différentielle (45). Pour en avoir l'intégrale complète il suffit d'ajouter à \(\delta\) ou à \(\delta_1\) une quantité constante arbitraire. Quant aux quantités \(A\) et \(A_1\) on doit remarquer qu'on a
\[A=\frac{1}{\sqrt{c}},\quad A_1=\frac{1}{\sqrt{c_1}}.\tag{51}\]
Pour donner un exemple, supposons qu'on démande\Sic{M0220} une intégrale algébrique de l'équation,
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{\varpi_1}{\varpi}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\]
dans le cas où \(\frac{\omega_1}{\varpi_1}=\frac{2}{3}\frac{\omega}{\varpi}\). On aura alors \(\mu=\nu=1\), \(m=2\), \(n=3\). L'équation (50) deviendra donc
\[c\sqrt{c}.\lambda\delta.\lambda\left(\delta+\frac{\omega}{3}\right).\lambda\left(\delta+\frac{2\omega}{3}\right)=c_1.\lambda_1\delta_1.\lambda_1\left(\delta_1+\frac{\omega_1}{2}\right),\] \NFolio{I}{439}c'est-à-dire:
\[y\frac{\sqrt{1-y^2}}{\sqrt{1-c_1^2y^2}}=\frac{c\sqrt{c}}{c_1}x\frac{\lambda^2\frac{\omega}{3}-x^2}{1-c^2\lambda^2\frac{\omega}{3}.x^2}.\]

\Head{\emph{Second cas. Si \(a\sqrt{-1}\) est réel.}}
Dans ce cas on doit avoir, d'après l'équation (25), \(a=\frac{\mu}{\nu}\frac{\varpi_1}{\omega}\sqrt{-1}\), \(\mu\) et \(\nu\) étant entiers. On doit avoir de même \(\frac{\omega_1}{\varpi_1}=\frac{m}{n}\frac{\varpi}{\omega}\). L'équation proposée (1) deviendra
\[\frac{\nu}{\mu}\frac{\omega}{\varpi_1}\sqrt{-1}.\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\tag{52}\]

Pour réduire ce cas au précédent, il suffit de faire \(x=\frac{z\sqrt{-1}}{\sqrt{1-z^2}}\), \(z\) étant une nouvelle variable; on aura alors \(\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\sqrt{-1}.\frac{dz}{\sqrt{(1-z^2)(1-b^2z^2)}}\), \(b\) étant égal à \(\sqrt{1-c^2}\), et par suite l'équation (52) deviendra
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{\mu}{\nu}\frac{\varpi_1}{\omega}\frac{dz}{\sqrt{(1-z^2)(1-b^2z^2)}},\]
dont l'intégrale algébrique est exprimé\Sic{M0222} par la formule (50) en y faisant \(z=\lambda\delta=\frac{x}{\sqrt{x^2-1}}\) et mettant \(\varpi\) au lieu de \(\omega\).

Supposons par exemple qu'il s'agisse de trouver une intégrale algébrique de l'équation
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{\varpi_1}{\omega}\sqrt{-1}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\]
dans le cas où \(\frac{\omega_1}{\varpi_1}=2.\frac{\varpi}{\omega}\). Ayant \(\mu=\nu=1\) et \(m=2\), \(n=1\), l'équation (50) deviendra
\[\sqrt{b}.\lambda\delta=c_1.\lambda_1(\delta_1).\lambda_1\left(\delta_1+\frac{\omega_1}{2}\right),\]
ou, en remettant les valeurs de \(\lambda\delta\) et \(\lambda_1\delta_1\),
\[y\frac{\sqrt{1-y^2}}{\sqrt{1-c_1^2y^2}}=\frac{\sqrt{b}}{c_1}\frac{x}{\sqrt{x^2-1}}.\]

\NFolio{I}{440}\Head{\emph{Troisième cas. Si \(\frac{\varpi}{\omega}=\sqrt{kk'}\), \(\frac{\omega_1}{\varpi_1}=\sqrt{\frac{k}{k'}}\).}}
Dans ce cas on doit avoir, en vertu du théorème I, \(a=\frac{\mu}{\nu}\frac{\varpi_1}{\varpi}+\frac{\mu'}{\nu'}\frac{\varpi_1}{\omega}\sqrt{-1}\), \(\mu\), \(\nu\), \(\mu'\), \(\nu'\) étant des nombres entiers. L'équation proposée deviendra donc
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\left(\frac{\mu}{\nu}\frac{\varpi_1}{\varpi}+\frac{\mu'}{\nu'}\frac{\varpi_1}{\omega}\sqrt{-1}\right)\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\tag{53}\]
et cette équation sera toujours intégrable algébriquement. En effet comme on a
\[\frac{\omega_1}{\varpi_1}=k\frac{\omega}{\varpi}\quad\text{et}\quad\frac{\omega_1}{\varpi_1}=\frac{1}{k'}\frac{\varpi}{\omega},\]
\(k'\) et \(k\) étant des nombres rationnels, on pourra, en vertu de ce que nous venons de voir dans les deux premiers cas, satisfaire algébriquement aux équations
\[\begin{gathered} \frac{dz}{\sqrt{(1-z^2)(1-c_1^2z^2)}}=\frac{\mu}{\nu}\frac{\varpi_1}{\varpi}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\\ \frac{dv}{\sqrt{(1-v^2)(1-c_1^2v^2)}}=\frac{\mu'}{\nu'}\frac{\varpi_1}{\omega}\sqrt{-1}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}. \end{gathered}\]
Par là l'équation (53) deviendra
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{dz}{\sqrt{(1-z^2)(1-c_1^2z^2)}}+\frac{dv}{\sqrt{(1-v^2)(1-c_1^2v^2)}};\]
on y satisfera, comme on sait, en prenant
\[y=\frac{z\sqrt{(1-v^2)(1-c_1^2v^2)}+v\sqrt{(1-z^2)(1-c_1^2z^2)}}{1-c_1^2z^2v^2}.\tag{54}\]
En substituant les valeurs de \(v\) et \(z\) en \(x\), on aura une intégrale de l'équation, algébrique en \(x\) et \(y\).

Nous avons ainsi démontré que les conditions nécessaires exposées dans le théorème I sont en même temps suffisantes.

D'après ce qui a été exposé dans le premier cas, on a immédiatement ce théorème:

Pour que deux fonctions elliptiques réelles \(F(c',\theta')\), \(F(c,\theta)\) puissent être réduites l'une à l'autre, il est nécessaire et il suffit qu'on ait entre les fonctions complètes \(F^1(c)\), \(F^1(b)\), \(F^1(c')\), \(F^1(b')\) cette relation: \NFolio{I}{441}\[n.F^1(c').F^1(b)=m.F^1(b').F^1(c),\tag{55}\]
où \(m\) et \(n\) sont des nombres entiers. Si cette condition est remplie, on pourra établir une relation algébrique entre \(\sin\theta'\) et \(\sin\theta\) telle que
\[F(c',\theta')=k\frac{F^1(b')}{F^1(b)}F(c,\theta),\tag{56}\]
où \(k\) est un nombre rationnel. On pourra ajouter que dans le cas où \(k=1\), \(\theta'\) est lié à \(\theta\) par l'équation:
\[\left\{\begin{aligned} &\theta'+\operatorname{arc\,tang}(a_1'\operatorname{tang}\theta')+\cdots+\operatorname{arc\,tang}(a_{m-1}'\operatorname{tang}\theta')\\ =&\theta+\operatorname{arc\,tang}(a_1\operatorname{tang}\theta)+\cdots+\operatorname{arc\,tang}(a_{n-1}\operatorname{tang}\theta), \end{aligned}\right.\tag{57}\]
où \(a_1\), \(a_2\ldots a_1'\), \(a_2'\ldots\) sont des quantités constantes données par les formules
\[\left\{\begin{aligned} &a_\mu=\sqrt{1-c^2\sin^2\theta_\mu},\\ &a_\mu'=\sqrt{1-c'^2\sin^2\theta_\mu'}, \end{aligned}\right.\tag{58}\]
après avoir déterminé \(\theta_\mu\) et \(\theta_\mu'\) de telle sorte que
\[\left\{\begin{aligned} &F(c,\theta_\mu)=\frac{2\mu}{n}F^1(c)=\frac{\mu}{n}\int_0^\pi\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\\ &F(c',\theta_\mu')=\frac{2\mu}{m}F^1(c')=\frac{\mu}{m}\int_0^\pi\frac{d\theta}{\sqrt{1-c'^2\sin^2\theta}}. \end{aligned}\right.\tag{59}\]
En prenant \(n=1\)\Sic{L13} on aura la formule (67) du numéro 138.

Il y a un cas du problème général qui mérite d'être remarqué; c'est celui où l'on suppose les deux modules égaux entre eux, en d'autres termes, où l'on demande tous les cas dans lesquels il sera possible d'intégrer algébriquement l'équation différentielle
\[\frac{dy}{\sqrt{(1-y^2)(1-c^2y^2)}}=a\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\tag{60}\]
On a dans ce cas \(\omega'=\omega\), \(\varpi'=\varpi\)\Sic{L14}, et par conséquent les équations (15) deviendront
\[a=\frac{m}{\nu}+\frac{m'}{2\nu}\frac{\varpi}{\omega}\sqrt{-1}=\frac{\mu'}{\nu'}-\frac{2\mu}{\nu'}\frac{\omega}{\varpi}\sqrt{-1},\]
et de là
\[\frac{m}{\nu}=\frac{\mu'}{\nu'},\quad\frac{m'}{2\nu}.\frac{\varpi}{\omega}=-\frac{2\mu}{\nu'}.\frac{\omega}{\varpi}.\] \NFolio{I}{442}Si l'on veut que \(a\) soit réel, on a \(a=\frac{m}{\nu}\), \(m'=\mu=0\); dans ce cas on n'aura aucune condition pour la valeur de \(c\), qui peut être quelconque, mais on voit que \(a\) doit être un nombre rationnel. Si au contraire on admet des valeurs imaginaires de \(a\), le module \(c\) doit être tel que \(\frac{m'}{2\nu}.\frac{\varpi}{\omega}=-\frac{2\mu}{\nu'}.\frac{\omega}{\varpi}\); on tire de là
\[\frac{\omega}{\varpi}=\frac{1}{2}\sqrt{-\frac{m'\nu'}{\mu\nu}}.\]

En vertu de cette expression la valeur de \(a\) deviendra
\[a=\frac{\mu'}{\nu'}-\frac{\mu}{\nu'}\sqrt{-\frac{m'\nu'}{\mu\nu}}.\sqrt{-1}.\]
Soit \(\frac{\omega}{\varpi}=\sqrt{k}\), on aura
\[a=\delta+\delta'\sqrt{k}.\sqrt{-1},\]
\(k\), \(\delta\), \(\delta'\) pouvant désigner des nombres rationnels quelconques. On voit que pour que l'équation (60) soit intégrable algébriquement en supposant \(a\) imaginaire, il est nécessaire et il suffit que l'on ait
\[\frac{\omega}{\varpi}=\sqrt{k},\quad a=\delta+\delta'\sqrt{k}.\sqrt{-1};\]
\(k\) est essentiellement positif.

On pourra exprimer le module \(c\) en produits infinis comme il suit:
\[\sqrt[4]{c}=\frac{1-e^{-\pi\sqrt{k}}}{1+e^{-\pi\sqrt{k}}}.\frac{1-e^{-3\pi\sqrt{k}}}{1+e^{-3\pi\sqrt{k}}}.\frac{1-e^{-5\pi\sqrt{k}}}{1+e^{-5\pi\sqrt{k}}}\cdots\]
On tire cette expression de la formule (34), en y faisant \(\alpha=\frac{\omega}{2}\) et remarquant que \(\frac{\omega}{\varpi}=\sqrt{k}\), et \(A=\frac{1}{\sqrt{c}}\). On aura en même temps le module \(b\) par cette formule
\[\sqrt[4]{b}=\frac{1-e^{-\frac{\pi}{\sqrt{k}}}}{1+e^{-\frac{\pi}{\sqrt{k}}}}.\frac{1-e^{-\frac{3\pi}{\sqrt{k}}}}{1+e^{-\frac{3\pi}{\sqrt{k}}}}.\frac{1-e^{-\frac{5\pi}{\sqrt{k}}}}{1+e^{-\frac{5\pi}{\sqrt{k}}}}\cdots\]
Il suit encore de ce qui précède que si le module \(c\) a la valeur ci-dessus, l'équation
\[\frac{dy}{\sqrt{(1-y^2)(1-b^2y^2)}}=k'\sqrt{k}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\] \NFolio{I}{443}sera toujours intégrable algébriquement, quels que soient les nombres rationnels \(k\) et \(k'\), pourvu que \(k\) soit positif.

Il y a encore beaucoup de choses à dire sur la transformation des fonctions elliptiques. On trouvera des développemens ultérieurs sur cette matière, ainsi que sur la théorie des fonctions elliptiques en général, dans un mémoire qui va paraître dans le Journal de M. \emph{Crelle.}

\Right{Christiania le 25 septembre 1828.}
\PaperStart{I-21}{2}{I, XXI. Propriétés générales de fonctions transcendantes}{1}
\NFolio{I}{444}\PaperNo{XXI.}
\PaperTitle{REMARQUES SUR QUELQUES PROPRIÉTÉS GÉNÉRALES D'UNE CERTAINE SORTE DE FONCTIONS TRANSCENDANTES.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 3, Berlin 1828.}
\ShortRule
\Head{1.}
Si \(\psi x\) désigne la fonction elliptique la plus générale, c'est-à-dire si
\[\psi x=\int\frac{r dx}{\sqrt{R}},\]
où \(r\) est une fonction rationnelle quelconque de \(x\), et \(R\) une fonction entière de la même variable, qui ne passe pas le quatrième degré, cette fonction a, comme on sait, la propriété très remarquable, que la somme d'un nombre quelconque de ces fonctions peut être exprimée par une seule fonction de la même forme, en y ajoutant une certaine expression algébrique et logarithmique.

Il semble que dans la théorie des fonctions trancendantes\Sic{M0224} les géomètres se sont bornés aux fonctions de cette forme. Cependant il existe encore pour une classe très étendue d'autres fonctions une propriété analogue à celle des fonctions elliptiques.

Je veux parler des fonctions qui peuvent être regardées comme \emph{intégrales de différentielles algébriques quelconques.} Si l'on ne peut pas exprimer la somme d'un nombre quelconque de fonctions données par une seule fonction de la même espèce, comme dans le cas des fonctions elliptiques, au moins on pourra exprimer dans tous les cas une pareille somme par la somme d'un nombre déterminé d'autres fonctions de la même nature que \NFolio{I}{445}les premières, en y ajoutant une certaine expression algébrique et logarithmique\Fn{J'ai présenté un mémoire sur ces fonctions à l'académie royale des sciences de Paris vers la fin de l'année 1826.}. Nous démontrerons cette propriété dans l'un des cahiers suivans de ce journal. Pour le moment je vais considérer un cas particulier, qui embrasse les fonctions elliptiques, savoir celui des fonctions contenues dans la formule
\[\psi x=\int\frac{r dx}{\sqrt{R}},\tag{1}\]
\(R\) étant une fonction rationnelle et entière quelconque, et \(r\) une fonction rationnelle.

\Head{2.}
Nous allons d'abord établir le théorème suivant:

\emph{Théorème} I. \emph{Soit \(\varphi x\) une fonction entière de \(x\), décomposée d'une manière quelconque en deux facteurs entiers \(\varphi_1x\) et \(\varphi_2x\), de sorte que \(\varphi x=\varphi_1x.\varphi_2x\). Soit \(fx\) une autre fonction entière quelconque, et}
\[\psi x=\int\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}},\tag{2}\]
\emph{où \(\alpha\) est une quantité constante quelconque. Désignons par \(a_0,\penalty300 a_1,\penalty300 a_2 \ldots c_0,\penalty300 c_1,\penalty300 c_2,\penalty300 \ldots\) des quantités quelconques, dont l'une au moins soit variable. Cela posé, si l'on fait}
\[\left\{\begin{aligned}&(a_0+a_1x+\cdots+a_nx^n)^2\varphi_1x-(c_0+c_1x+\cdots+c_mx^m)^2\varphi_2x\\&\quad=A(x-x_1)(x-x_2)(x-x_3)\ldots(x-x_\mu),\end{aligned}\right.\tag{3}\]
\emph{où \(A\) ne dépend pas de \(x\), je dis qu'on aura}
\[\begin{aligned}&\varepsilon_1\psi x_1+\varepsilon_2\psi x_2+\varepsilon_3\psi x_3+\cdots+\varepsilon_\mu\psi x_\mu\\&=-\frac{f\alpha}{\sqrt{\varphi\alpha}}\log\frac{(a_0+a_1\alpha+\cdots+a_n\alpha^n)\sqrt{\varphi_1\alpha}+(c_0+c_1\alpha+\cdots+c_m\alpha^m)\sqrt{\varphi_2\alpha}}{(a_0+a_1\alpha+\cdots+a_n\alpha^n)\sqrt{\varphi_1\alpha}-(c_0+c_1\alpha+\cdots+c_m\alpha^m)\sqrt{\varphi_2\alpha}}+r+C,\end{aligned}\tag{4}\]
\emph{où \(C\) est une quantité constante, et \(r\) le coefficient de \(\frac{1}{x}\) dans le développement de la fonction}
\[\frac{fx}{(x-\alpha)\sqrt{\varphi x}}\cdot\log\frac{(a_0+a_1x+\cdots+a_nx^n)\sqrt{\varphi_1x}+(c_0+c_1x+\cdots+c_mx^m)\sqrt{\varphi_2x}}{(a_0+a_1x+\cdots+a_nx^n)\sqrt{\varphi_1x}-(c_0+c_1x+\cdots+c_mx^m)\sqrt{\varphi_2x}}\]
\emph{suivant les puissances descendantes de \(x\). Les quantités \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_\mu\) sont} \NFolio{I}{446}\emph{égales à \(+1\) ou à \(-1\), et leurs valeurs dépendent de celles des quantités \(x_1, x_2, \ldots x_\mu\).}

Désignons le premier membre de l'équation (3) par \(Fx\), et faisons pour abréger
\[\left\{\begin{aligned}\theta x&=a_0+a_1x+a_2x^2+\cdots+a_nx^n,\\\theta_1x&=c_0+c_1x+c_2x^2+\cdots+c_mx^m,\end{aligned}\right.\tag{5}\]
nous aurons
\[Fx=(\theta x)^2\varphi_1x-(\theta_1x)^2\varphi_2x.\tag{6}\]
Cela posé, soit \(x\) l'une quelconque des quantités \(x_1, x_2, \ldots x_\mu\), on aura l'équation
\[Fx=0.\tag{7}\]
De là, en différentiant, on tire
\[F'x.dx+\delta Fx=0,\tag{8}\]
en désignant par \(F'x\) la dérivée de \(Fx\) par rapport à \(x\), et par \(\delta Fx\) la différentielle de la même fonction par rapport aux quantités \(a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 c_2,\penalty300 \ldots\) Or, en remarquant que \(\varphi_1x\) et \(\varphi_2x\) sont indépendans de ces dernières variables, l'équation (6) donnera
\[\delta Fx=2\theta x.\varphi_1x.\delta\theta x-2\theta_1x.\varphi_2x.\delta\theta_1x,\tag{9}\]
donc en vertu de (8)
\[F'x.dx=2\theta_1x.\varphi_2x.\delta\theta_1x-2\theta x.\varphi_1x.\delta\theta x.\tag{10}\]
Maintenant, ayant \(Fx=0=(\theta x)^2\varphi_1x-(\theta_1x)^2\varphi_2x\), on en tire
\[\theta x\sqrt{\varphi_1x}=\varepsilon\theta_1x\sqrt{\varphi_2x},\tag{11}\]
où \(\varepsilon=\pm1\). De là il vient
\[\begin{aligned}\theta x.\varphi_1x&=\varepsilon\theta_1x\sqrt{\varphi_1x.\varphi_2x}=\varepsilon\theta_1x\sqrt{\varphi x},\\\theta_1x.\varphi_2x&=\varepsilon\theta x\sqrt{\varphi_2x.\varphi_1x}=\varepsilon\theta x\sqrt{\varphi x},\end{aligned}\]
donc l'expression de \(F'x.dx\) pourra être mise sous la forme
\[F'x.dx=2\varepsilon(\theta x.\delta\theta_1x-\theta_1x.\delta\theta x)\sqrt{\varphi x}.\tag{12}\]
Cela donne, en multipliant par \(\varepsilon\frac{fx}{\sqrt{\varphi x}}\frac{1}{F'x}\frac{1}{x-\alpha}\),
\[\varepsilon\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}=\frac{2fx(\theta x.\delta\theta_1x-\theta_1x.\delta\theta x)}{(x-\alpha)F'x}.\tag{13}\] \NFolio{I}{447}En faisant pour abréger
\[\lambda(x)=2fx(\theta x.\delta\theta_1x-\theta_1x.\delta\theta x),\tag{14'}\]
il viendra
\[\varepsilon\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}=\frac{\lambda x}{(x-\alpha)F'x},\tag{14}\]
\(\lambda x\) étant une fonction \emph{entière} par rapport à \(x\).

Désignons par \(\sum\Gamma x\) la quantité
\[\Gamma x_1+\Gamma x_2+\Gamma x_3+\cdots+\Gamma x_\mu,\]
et remarquons que l'équation (14) subsiste encore, en mettant l'une quelconque des quantités \(x_1, x_2, \ldots x_\mu\) au lieu de \(x\); cette équation donnera
\[\sum\varepsilon\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}=\sum\frac{\lambda x}{(x-\alpha)F'x}=\delta v.\tag{15}\]
Cela posé, on pourra chasser sans difficulté les quantités \(x_1, x_2, \ldots x_\mu\) du second membre.

En effet, quelle que soit la fonction entière \(\lambda x\), on peut supposer
\[\lambda x=(x-\alpha)\lambda_1x+\lambda\alpha,\tag{16}\]
\(\lambda_1x\) étant une fonction entière de \(x\), savoir \(\frac{\lambda x-\lambda\alpha}{x-\alpha}\). En substituant cette valeur dans (15), il viendra
\[\delta v=\sum\frac{\lambda_1x}{F'x}+\lambda\alpha\sum\frac{1}{(x-\alpha)F'x}.\tag{16'}\]
Maintenant on aura, d'après une formule connue,
\[\sum\frac{1}{(x-\alpha)F'x}=-\frac{1}{F\alpha},\tag{17}\]
en remarquant que l'on a
\[F\alpha=A(\alpha-x_1)(\alpha-x_2)\ldots(\alpha-x_\mu);\]
donc
\[\delta v=-\frac{\lambda\alpha}{F\alpha}+\sum\frac{\lambda_1x}{F'x}.\tag{18}\]
Il reste à trouver \(\sum\frac{\lambda_1x}{F'x}\). Or cela peut se faire à l'aide de la formule (17). En effet, en développant \(\frac{1}{\alpha-x}\) selon les puissances descendantes de \(\alpha\), il viendra \NFolio{I}{448}\[\frac{1}{F\alpha}=\frac{1}{\alpha}\sum\frac{1}{F'x}+\frac{1}{\alpha^2}\sum\frac{x}{F'x}+\cdots+\frac{1}{\alpha^{k+1}}\sum\frac{x^k}{F'x}+\cdots,\tag{19}\]
d'où l'on voit que \(\sum\frac{x^k}{F'x}\) est égal au coefficient de \(\frac{1}{\alpha^{k+1}}\) dans le développement de \(\frac{1}{F\alpha}\), ou bien à celui de \(\frac{1}{\alpha}\) dans le développement de \(\frac{\alpha^k}{F\alpha}\). De là on voit aisément que \(\sum\frac{\lambda_1x}{F'x}\), où \(\lambda_1x\) est une fonction quelconque entière de \(x\), sera égal au coefficient de \(\frac{1}{x}\) dans le développement de la fonction \(\frac{\lambda_1x}{Fx}\) selon les puissances ascendantes de \(\frac{1}{x}\). Si pour abréger on désigne ce coefficient relatif à une fonction quelconque \(r\), développable de cette manière, par \(\Pi r\), on aura
\[\sum\frac{\lambda_1x}{F'x}=\Pi\frac{\lambda_1x}{Fx}.\tag{20}\]
Or la formule (16), en divisant par \((x-\alpha)Fx\), donne
\[\Pi\frac{\lambda x}{(x-\alpha)Fx}=\Pi\frac{\lambda_1x}{Fx},\tag{21}\]
en remarquant que \(\Pi\frac{\lambda\alpha}{(x-\alpha)Fx}\) est toujours égal à zéro. Donc l'expression (16') de \(\delta v\) deviendra
\[\delta v=-\frac{\lambda\alpha}{F\alpha}+\Pi\frac{\lambda x}{(x-\alpha)Fx}.\tag{22}\]
Maintenant on a (14')
\[\lambda x=2fx.(\theta x.\delta\theta_1x-\theta_1x.\delta\theta x),\]
donc, en mettant \(\alpha\) au lieu de \(x\),
\[\lambda\alpha=2f\alpha.(\theta\alpha.\delta\theta_1\alpha-\theta_1\alpha.\delta\theta\alpha).\]
En substituant ces expressions dans la valeur de \(\delta v\), et mettant pour \(F\alpha\) sa valeur \((\theta\alpha)^2\varphi_1\alpha-(\theta_1\alpha)^2\varphi_2\alpha\), on obtiendra
\[\delta v=-\frac{2f\alpha.(\theta\alpha.\delta\theta_1\alpha-\theta_1\alpha.\delta\theta\alpha)}{(\theta\alpha)^2.\varphi_1\alpha-(\theta_1\alpha)^2.\varphi_2\alpha}+\Pi\frac{2fx}{x-\alpha}\cdot\frac{\theta x.\delta\theta_1x-\theta_1x.\delta\theta x}{(\theta x)^2.\varphi_1x-(\theta_1x)^2.\varphi_2x}.\]
On trouvera aisément l'intégrale de cette expression; car, en remarquant que \(f\alpha\), \(\varphi_1\alpha\), \(\varphi_2\alpha\), \(fx\), \(x-\alpha\), \(\varphi_1x\), \(\varphi_2x\) sont des quantités constantes, on aura, en vertu de la formule \NFolio{I}{449}\[\int\frac{pdq-qdp}{p^2m-q^2n}=\frac{1}{2\sqrt{mn}}\log\frac{p\sqrt{m}+q\sqrt{n}}{p\sqrt{m}-q\sqrt{n}}:\]
\[\begin{aligned}v=C&-\frac{f\alpha}{\sqrt{\varphi\alpha}}\log\frac{\theta\alpha\sqrt{\varphi_1\alpha}+\theta_1\alpha\sqrt{\varphi_2\alpha}}{\theta\alpha\sqrt{\varphi_1\alpha}-\theta_1\alpha\sqrt{\varphi_2\alpha}}\\&+\Pi\frac{fx}{(x-\alpha)\sqrt{\varphi x}}\log\frac{\theta x\sqrt{\varphi_1x}+\theta_1x\sqrt{\varphi_2x}}{\theta x\sqrt{\varphi_1x}-\theta_1x\sqrt{\varphi_2x}}.\end{aligned}\tag{23}\]
Or l'équation (15) donne
\[\sum\varepsilon\int\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}=v,\]
donc en faisant
\[\psi(x)=\int\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}\tag{24}\]
et désignant par \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_\mu\) des quantités de la forme \(\pm1\), on aura la formule
\[\left\{\begin{aligned}&\varepsilon_1\psi x_1+\varepsilon_2\psi x_2+\varepsilon_3\psi x_3+\cdots+\varepsilon_\mu\psi x_\mu\\&\quad=C-\frac{f\alpha}{\sqrt{\varphi\alpha}}\log\frac{\theta\alpha\sqrt{\varphi_1\alpha}+\theta_1\alpha\sqrt{\varphi_2\alpha}}{\theta\alpha\sqrt{\varphi_1\alpha}-\theta_1\alpha\sqrt{\varphi_2\alpha}}\\&\quad+\Pi\frac{fx}{(x-\alpha)\sqrt{\varphi x}}\log\frac{\theta x\sqrt{\varphi_1x}+\theta_1x\sqrt{\varphi_2x}}{\theta x\sqrt{\varphi_1x}-\theta_1x\sqrt{\varphi_2x}},\end{aligned}\right.\tag{25}\]
qui s'accorde parfaitement avec la formule (4).

Les valeurs de \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_\mu\) ne sont pas arbitraires; elles dépendent de la grandeur de \(x_1, x_2, \ldots x_\mu\), et celle-ci est déterminée par l'équation
\[\theta x\sqrt{\varphi_1x}=\varepsilon\theta_1x\sqrt{\varphi_2x},\]
équivalente aux équations
\[\begin{aligned}&\theta x_1\sqrt{\varphi_1x_1}=\varepsilon_1\theta_1x_1\sqrt{\varphi_2x_1};\quad\theta x_2\sqrt{\varphi_1x_2}=\varepsilon_2\theta_1x_2\sqrt{\varphi_2x_2};\ldots\\&\quad\theta x_\mu\sqrt{\varphi_1x_\mu}=\varepsilon_\mu\theta_1x_\mu\sqrt{\varphi_2x_\mu}.\end{aligned}\tag{26}\]
D'ailleurs les quantités \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_\mu\) conserveront les mêmes valeurs pour toutes les valeurs de \(x_1, x_2, \ldots x_\mu\), comprises entre certaines limites. Il en sera de même de la constante \(C\).

\Head{3.}
La démonstration précédente suppose toutes les quantités \(x_1, x_2, \ldots x_\mu\) différentes entre elles, car dans le cas contraire \(F'x\) serait égal à zéro pour \NFolio{I}{450}un certain nombre de valeurs de \(x\), et alors le second membre de la formule (14) se présenterait sous la forme \(\frac{0}{0}\). Néanmoins il est évident que la formule (25) subsistera encore dans le cas où plusieurs des quantités \(x_1, x_2, \ldots x_\mu\) sont égales entre elles.

En faisant \(x_2=x_1\), on aura (26)
\[\theta x_1\sqrt{\varphi_1x_1}=\varepsilon_1\theta_1x_1\sqrt{\varphi_2x_1}=\varepsilon_2\theta_1x_1\sqrt{\varphi_2x_1},\]
et cela donne, en supposant que \(\theta_1x.\varphi_2x\) et \(\theta x.\varphi_1x\) n'aient pas de diviseur commun,
\[\varepsilon_2=\varepsilon_1.\]
En vertu de cette remarque on aura le théorème suivant:

\emph{Théorème} II. \emph{Si l'on fait}
\[(\theta x)^2\varphi_1x-(\theta_1x)^2\varphi_2x=A(x-x_1)^{m_1}(x-x_2)^{m_2}\ldots(x-x_\mu)^{m_\mu},\tag{27}\]
\emph{les fonctions entières \(\theta x.\varphi_1x\) et \(\theta_1x.\varphi_2x\) n'ayant pas de diviseur commun, on aura}
\[\left\{\begin{aligned}&\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\varepsilon_3m_3\psi x_3+\cdots+\varepsilon_\mu m_\mu\psi x_\mu\\&\quad=C-\frac{f\alpha}{\sqrt{\varphi\alpha}}\log\frac{\theta\alpha\sqrt{\varphi_1\alpha}+\theta_1\alpha\sqrt{\varphi_2\alpha}}{\theta\alpha\sqrt{\varphi_1\alpha}-\theta_1\alpha\sqrt{\varphi_2\alpha}}\\&\quad+\Pi\frac{fx}{(x-\alpha)\sqrt{\varphi x}}\log\frac{\theta x\sqrt{\varphi_1x}+\theta_1x\sqrt{\varphi_2x}}{\theta x\sqrt{\varphi_1x}-\theta_1x\sqrt{\varphi_2x}}.\end{aligned}\right.\tag{28}\]

\Head{4.}
Si l'on suppose \(fx\) divisible par \(x-\alpha\), on aura \(f\alpha=0\), donc en mettant \((x-\alpha)fx\) au lieu de \(fx\), il viendra:

\emph{Théorème} III. \emph{Les choses étant supposées les mêmes que dans le Théorème} II, \emph{si l'on fait}
\[\psi x=\int\frac{fx.dx}{\sqrt{\varphi x}},\]
\emph{\(fx\) étant une fonction entière quelconque, on aura}
\[\begin{aligned}&\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\cdots+\varepsilon_\mu m_\mu\psi x_\mu\\&\quad=C+\Pi\frac{fx}{\sqrt{\varphi x}}\log\frac{\theta x\sqrt{\varphi_1x}+\theta_1x\sqrt{\varphi_2x}}{\theta x\sqrt{\varphi_1x}-\theta_1x\sqrt{\varphi_2x}}.\end{aligned}\tag{29}\]

\NFolio{I}{451}\Head{5.}
Si dans la formule (28) on suppose le degré de la fonction entière \(f(x)\) moindre que la moitié de celui de \(\varphi x\), il est clair que la partie du second membre affectée du signe \(\Pi\), s'évanouira. Donc on aura ce théorème:

\emph{Théorème} IV. \emph{Si le degré de la fonction entière \((fx)^2\) est moindre que celui de \(\varphi x\), et si l'on fait}
\[\psi x=\int\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}:\]
\emph{on aura}
\[\begin{aligned}&\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\cdots+\varepsilon_\mu m_\mu\psi x_\mu\\&\quad=C-\frac{f\alpha}{\sqrt{\varphi\alpha}}\cdot\log\frac{\theta\alpha\sqrt{\varphi_1\alpha}+\theta_1\alpha\sqrt{\varphi_2\alpha}}{\theta\alpha\sqrt{\varphi_1\alpha}-\theta_1\alpha\sqrt{\varphi_2\alpha}}.\end{aligned}\tag{30}\]

\Head{6.}
En faisant \(f\alpha=1\) dans le théorème précédent et différentiant \(k-1\) fois de suite, on aura le théorème suivant:

\emph{Théorème} V. \emph{Si l'on fait}
\[\psi x=\int\frac{dx}{(x-\alpha)^k\sqrt{\varphi x}},\]
\emph{on aura}
\[\begin{aligned}&\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\cdots+\varepsilon_\mu m_\mu\psi x_\mu\\&\quad=C-\frac{1}{1.2\ldots(k-1)}\cdot\frac{d^{k-1}}{d\alpha^{k-1}}\left(\frac{1}{\sqrt{\varphi\alpha}}\cdot\log\frac{\theta\alpha\sqrt{\varphi_1\alpha}+\theta_1\alpha\sqrt{\varphi_2\alpha}}{\theta\alpha\sqrt{\varphi_1\alpha}-\theta_1\alpha\sqrt{\varphi_2\alpha}}\right).\end{aligned}\]

\Head{7.}
Si dans le théorème III on suppose le degré de \((fx)^2\) moindre que celui de \(\varphi x\) diminué de deux unités, le second membre se réduit à une constante. Cela donne aisément le théorème qui suit:

\emph{Théorème} VI. \emph{Si l'on désigne par \(\psi x\) la fonction}
\[\int\frac{(\delta_0+\delta_1x+\delta_2x^2+\cdots+\delta_{\nu'}x^{\nu'})dx}{\sqrt{\beta_0+\beta_1x+\beta_2x^2+\cdots+\beta_\nu x^\nu}},\]
\emph{où \(\nu'=\frac{\nu-1}{2}-1\) si \(\nu\) est impair, et \(\nu'=\frac{\nu}{2}-2\) si \(\nu\) est pair, on aura toujours} \NFolio{I}{452}\[\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\cdots+\varepsilon_\mu m_\mu\psi x_\mu=\text{\emph{constante}}.\tag{31}\]
On voit que \(\nu'\) a la même valeur pour \(\nu=2m-1\) et pour \(\nu=2m\), savoir \(\nu'=m-2\).

\Head{8.}
Soit maintenant
\[\psi x=\int\frac{rdx}{\sqrt{\varphi x}},\]
\(r\) étant une fonction rationnelle quelconque de \(x\). Quelle que soit la forme de \(r\), on pourra toujours faire
\[r=fx+\frac{f_1x}{(x-\alpha_1)^{k_1}}+\frac{f_2x}{(x-\alpha_2)^{k_2}}+\cdots+\frac{f_\omega x}{(x-\alpha_\omega)^{k_\omega}},\tag{32}\]
\(fx,\penalty300 f_1x,\penalty300 f_2x,\penalty300 \ldots f_\omega x\) étant des fonctions entières. Cela posé, il est clair qu'en vertu des théorèmes III et V, on aura le suivant:

\emph{Théorème} VII. \emph{Quelle que soit la fonction rationnelle \(r\) exprimée par la formule} (32), \emph{en faisant}
\[\psi x=\int\frac{rdx}{\sqrt{\varphi x}}\quad\text{et}\quad\frac{\theta x\sqrt{\varphi_1x}+\theta_1x\sqrt{\varphi_2x}}{\theta x\sqrt{\varphi_1x}-\theta_1x\sqrt{\varphi_2x}}=\chi x,\tag{33}\]
\emph{on aura toujours}
\[\left\{\begin{aligned}&\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\cdots+\varepsilon_\mu m_\mu\psi x_\mu=C+\Pi\frac{r}{\sqrt{\varphi x}}\log\chi x\\&\quad-\frac{1}{\Gamma k_1}\frac{d^{k_1-1}}{d\alpha_1^{k_1-1}}\left(\frac{f_1\alpha_1}{\sqrt{\varphi\alpha_1}}\log\chi\alpha_1\right)-\frac{1}{\Gamma k_2}\frac{d^{k_2-1}}{d\alpha_2^{k_2-1}}\left(\frac{f_2\alpha_2}{\sqrt{\varphi\alpha_2}}\log\chi\alpha_2\right)-\cdots\\&\quad-\frac{1}{\Gamma k_\omega}\frac{d^{k_\omega-1}}{d\alpha_\omega^{k_\omega-1}}\left(\frac{f_\omega\alpha_\omega}{\sqrt{\varphi\alpha_\omega}}\log\chi\alpha_\omega\right),\end{aligned}\right.\tag{34}\]
\emph{en représentant par \(\Gamma k\) le produit \(1.2.3\ldots(k-1)\).}

\Head{9.}
Nous avons considéré précédemment les quantités \(x_1, x_2, \ldots x_\mu\) comme des fonctions de \(a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 c_2,\penalty300 \ldots\) Supposons maintenant qu'un certain nombre des quantités \(x_1, x_2, \ldots x_\mu\) soient données et regardées comme des variables indépendantes; et soient \(x_1, x_2, \ldots x_{\mu'}\) ces quantités. Alors il faut déterminer \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\) de manière que le premier membre de l'équation (3) soit divisible par \NFolio{I}{453}\[(x-x_1)(x-x_2)\ldots(x-x_{\mu'}).\]
Cela ce\Sic{M0236} fera à l'aide des équations (26). Les \(\mu'\) premières équations,
\[\left\{\begin{aligned}\theta x_1\sqrt{\varphi_1x_1}&=\varepsilon_1.\theta_1x_1\sqrt{\varphi_2x_1},\\\theta x_2\sqrt{\varphi_1x_2}&=\varepsilon_2.\theta_1x_2\sqrt{\varphi_2x_2},\\\Dots\\\theta x_{\mu'}\sqrt{\varphi_1x_{\mu'}}&=\varepsilon_{\mu'}.\theta_1x_{\mu'}\sqrt{\varphi_2x_{\mu'}}\end{aligned}\right.\tag{35}\]
donneront \(\mu'\) des quantités \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\) exprimées en fonction rationnelle des autres et de \(x_1,\penalty300 x_2,\penalty300 \ldots x_{\mu'},\penalty300 \sqrt{\varphi x_1},\penalty300 \sqrt{\varphi x_2},\penalty300 \ldots \sqrt{\varphi x_{\mu'}}\).

Le nombre des indéterminées \(a_0,\penalty300 a_1,\penalty300 \ldots a_n,\penalty300 c_0,\penalty300 c_1,\penalty300 \ldots c_m\) est égal à \(m+n+2\); donc, comme il est aisé de le voir par la forme des équations (35), on pourra faire \(\mu'=m+n+1\). Cela posé, en substituant les valeurs de \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\) dans les fonctions \(\theta x, \theta_1x, \ldots\), la fonction entière \((\theta x)^2\varphi_1x-(\theta_1x)^2\varphi_2x\) deviendra divisible par
\[(x-x_1)(x-x_2)\ldots(x-x_{\mu'}).\]
En désignant le quotient par \(R\), on aura
\[R=A(x-x_{\mu'+1})(x-x_{\mu'+2})\ldots(x-x_\mu).\tag{36}\]
Donc les \(\mu-\mu'\) quantités \(x_{\mu'+1}, x_{\mu'+2}, \ldots x_\mu\), seront les racines d'une équation, \(R=0\), du degré \(\mu-\mu'\), dont tous les coefficiens sont exprimés rationnellement par les quantités \(x_1,\penalty300 x_2,\penalty300 x_3,\penalty300 \ldots x_{\mu'},\penalty300 \sqrt{\varphi x_1},\penalty300 \sqrt{\varphi x_2},\penalty300 \ldots \sqrt{\varphi x_{\mu'}}\).

Faisons
\[\begin{gathered}\varepsilon_1=\varepsilon_2=\varepsilon_3=\cdots=\varepsilon_{\mu_1}=1,\\\varepsilon_{\mu_1+1}=\varepsilon_{\mu_1+2}=\cdots=\varepsilon_{\mu'}=-1,\\x_{\mu_1+1}=x_1',\quad x_{\mu_1+2}=x_2',\ldots x_{\mu'}=x'_{\mu_2},\\x_{\mu'+1}=y_1,\quad x_{\mu'+2}=y_2,\ldots x_\mu=y_{\nu'},\end{gathered}\]
on aura, en désignant par \(\psi(x)\) la fonction \(\int\frac{rdx}{\sqrt{\varphi x}}\),
\[\left\{\begin{aligned}&\psi x_1+\psi x_2+\cdots+\psi x_{\mu_1}-\psi x_1'-\psi x_2'-\cdots-\psi x_{\mu_2}'\\&\quad=v-\varepsilon_{\mu'+1}\psi y_1-\varepsilon_{\mu'+2}\psi y_2-\varepsilon_{\mu'+3}\psi y_3-\cdots-\varepsilon_\mu\psi y_{\nu'},\end{aligned}\right.\tag{37}\]
où \(v\) est une expression algébrique et logarithmique. Les quantités \(x_1, x_2,\) \NFolio{I}{454}\(\ldots x_{\mu_1}; x_1', x_2', \ldots x_{\mu_2}'\) sont des quantités variables quelconques, et \(y_1, y_2, \ldots y_{\nu'}\) seront déterminables à l'aide d'une équation du degré \(\nu'\).

Maintenant nous verrons qu'on pourra toujours rendre \(\nu'\) indépendant du nombre \(\mu_1+\mu_2\) des fonctions données. En effet, cherchons la plus petite valeur de \(\nu'\). En supposant indéterminées toutes les quantités \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\), il est clair que \(\mu\) sera égal à l'un des deux nombres \(2n+\nu_1\) et \(2m+\nu_2\), \(\nu_1\) et \(\nu_2\) représentant les degrés des fonctions \(\varphi_1x\), \(\varphi_2x\). Soit par exemple
\[\mu=2n+\nu_1,\]
on doit avoir en même temps
\[\mu=\quad\text{ou}\quad>2m+\nu_2,\]
d'où, en ajoutant, on tire
\[\mu=\quad\text{ou}\quad>m+n+\frac{\nu_1+\nu_2}{2};\]
or
\[\nu'=\mu-\mu'=\mu-m-n-1,\]
donc
\[\nu'=\quad\text{ou}\quad>\frac{\nu_1+\nu_2}{2}-1,\]
ou bien, en désignant le degré de \(\varphi x\) par \(\nu\),
\[\nu'=\quad\text{ou}\quad>\frac{\nu}{2}-1.\tag{38}\]
On voit par là que la plus petite valeur de \(\nu'\) est \(\frac{\nu-1}{2}\) ou \(\frac{\nu}{2}-1\), selon que \(\nu\) est impair ou pair. Donc cette valeur est indépendante du nombre \(\mu_1+\mu_2\) des fonctions données; elle est précisément la même que le nombre total des coefficiens \(\delta_0,\penalty300 \delta_1,\penalty300 \delta_2,\penalty300 \ldots\) dans le sixième théorème. On aura maintenant ce théorème:

\emph{Théorème} VIII. \emph{Soit \(\psi x=\int\frac{rdx}{\sqrt{\varphi x}}\), où \(r\) est une fonction rationnelle quelconque de \(x\), et \(\varphi x\) une fonction entière du degré \(2\nu-1\) ou \(2\nu\), et soient \(x_1,\penalty300 x_2,\penalty300 \ldots x_{\mu_1},\penalty300 x_1',\penalty300 x_2',\penalty300 \ldots x_{\mu_2}'\) des variables données. Cela posé, quel que soit le nombre \(\mu_1+\mu_2\) des variables, on pourra toujours trouver, au moyen d'une équation algébrique, \(\nu-1\) quantités \(y_1, y_2, \ldots y_{\nu-1}\) telles que}
\[\left\{\begin{aligned}&\psi x_1+\psi x_2+\cdots+\psi x_{\mu_1}-\psi x_1'-\psi x_2'-\cdots-\psi x_{\mu_2}'\\&\quad=v+\varepsilon_1\psi y_1+\varepsilon_2\psi y_2+\cdots+\varepsilon_{\nu-1}\psi y_{\nu-1},\end{aligned}\right.\tag{39}\] \NFolio{I}{455}\emph{\(v\) étant algébrique et logarithmique, et \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_{\nu-1}\) égaux à \(+1\) ou à \(-1\).}

On peut ajouter que les fonctions \(y_1, y_2, \ldots y_{\nu-1}\) restent les mêmes, quelle que soit la forme de la fonction rationnelle \(r\), et que la fonction \(v\) ne change pas de valeur en ajoutant à \(r\) une fonction entière quelconque du degré \(\nu-2\).

\Head{10.}
Les équations (35) qui déterminent les quantités \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\) deviendront
\[\left\{\begin{aligned}\theta x_1\sqrt{\varphi_1x_1}&=\theta_1x_1\sqrt{\varphi_2x_1},&\theta x_1'\sqrt{\varphi_1x_1'}&=-\theta_1x_1'\sqrt{\varphi_2x_1'},\\\theta x_2\sqrt{\varphi_1x_2}&=\theta_1x_2\sqrt{\varphi_2x_2},&\theta x_2'\sqrt{\varphi_1x_2'}&=-\theta_1x_2'\sqrt{\varphi_2x_2'},\\\Dots\\\theta x_{\mu_1}\sqrt{\varphi_1x_{\mu_1}}&=\theta_1x_{\mu_1}\sqrt{\varphi_2x_{\mu_1}},&\theta x_{\mu_2}'\sqrt{\varphi_1x_{\mu_2}'}&=-\theta_1x_{\mu_2}'\sqrt{\varphi_2x_{\mu_2}'}.\end{aligned}\right.\tag{40}\]
Pour déterminer \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_{\nu-1}\), on aura les équations:
\[\left\{\begin{aligned}\theta y_1\sqrt{\varphi_1y_1}&=-\varepsilon_1\theta_1y_1\sqrt{\varphi_2y_1},\\\theta y_2\sqrt{\varphi_1y_2}&=-\varepsilon_2\theta_1y_2\sqrt{\varphi_2y_2},\\\Dots\\\theta y_{\nu-1}\sqrt{\varphi_1y_{\nu-1}}&=-\varepsilon_{\nu-1}\theta_1y_{\nu-1}\sqrt{\varphi_2y_{\nu-1}}.\end{aligned}\right.\tag{41}\]

Les fonctions \(y_1, y_2, \ldots y_{\nu-1}\) sont les racines de l'équation
\[\frac{(\theta y)^2.\varphi_1y-(\theta_1y)^2.\varphi_2y}{(y-x_1)(y-x_2)\ldots(y-x_{\mu_1})(y-x_1')(y-x_2')\ldots(y-x_{\mu_2}')}=0.\tag{42}\]
Le degré de la fonction \(\theta y\) est \(n=\frac{\mu_1+\mu_2+\nu-1-\nu_1}{2}\), et celui de \(\theta_1y\) est \(m=n+\nu_1-\nu\).

\Head{11.}
La formule (39) a lieu si plusieurs des quantités \(x_1,\penalty300 x_2,\penalty300 \ldots x_1',\penalty300 x_2',\penalty300 \ldots\) sont égales entre elles, mais dans ce cas les équations (40) ne suffisent plus pour déterminer les quantités \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\); car si par exemple \(x_1=x_2=\cdots=x_k\), les \(k\) premières des équations (40) deviendront identiques. Pour avoir les équations nécessaires dans ce cas, posons pour abréger \NFolio{I}{456}\[\theta x.\sqrt{\varphi_1x}-\theta_1x.\sqrt{\varphi_2x}=\lambda x.\]
L'expression \(\frac{\lambda x}{(x-x_1)^k}\) doit avoir une valeur finie en faisant \(x=x_1\). On en déduit, d'après les principes du calcul différentiel, les \(k\) équations
\[\lambda x_1=0,\quad\lambda'x_1=0,\quad\lambda''x_1=0,\ldots\lambda^{(k-1)}x_1=0,\tag{43}\]
et ce sont elles qu'il faut substituer à la place des équations
\[\lambda x_1=0,\quad\lambda x_2=0,\ldots\lambda x_k=0,\]
dans le cas où \(x_1=x_2=\cdots=x_k\).

\ShortRule
\PaperStart{I-22}{2}{I, XXII. Le nombre des transformations différentes}{1}
\NFolio{I}{457}\PaperNo{XXII.}
\PaperTitle{SUR LE NOMBRE DES TRANSFORMATIONS DIFFÉRENTES QU'ON PEUT FAIRE SUBIR A UNE FONCTION ELLIPTIQUE PAR LA SUBSTITUTION D'UNE FONCTION RATIONNELLE DONT LE DEGRÉ EST UN NOMBRE PREMIER DONNÉ.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 3, Berlin 1828.}
\ShortRule
Soit pour abréger
\[\Delta^2=(1-x^2)(1-c^2x^2),\quad\Delta'^2=(1-y^2)(1-c'^2y^2)\tag{1}\]
et supposons qu'on satisfasse à l'équation différentielle
\[\frac{dy}{\Delta'}=a\frac{dx}{\Delta},\tag{2}\]
en y substituant pour \(y\) une fonction rationnelle de \(x\) de la forme
\[y=\frac{A_0+A_1x+\cdots+A_{2n+1}x^{2n+1}}{B_0+B_1x+\cdots+B_{2n+1}x^{2n+1}},\tag{3}\]
où \(2n+1\) est un nombre premier, et où l'un au moins des coefficiens \(A_{2n+1}\) et \(B_{2n+1}\) est différent de zéro. En supposant, ce qui est permis, la fraction précédente réduite à sa plus simple expression, nous dirons que \(\frac{dy}{\Delta'}\) se transforme en \(a\frac{dx}{\Delta}\) par la substitution d'une fonction du degré \(2n+1\).

Il s'agit maintenant de trouver toutes les valeurs différentes de \(y\) qui répondent à la même valeur de \(2n+1\). Si l'on fait
\[\frac{\omega}{2}=\int_0^1\frac{dx}{\Delta}\quad\text{et}\quad\frac{\omega'}{2}=\int_0^{\frac{1}{c}}\frac{dx}{\Delta}\tag{4}\] \NFolio{I}{458}et qu'on désigne par \(\lambda\theta\) une fonction de \(\theta\), telle que
\[d\theta=\frac{dx}{\Delta}\quad\text{pour}\quad x=\lambda\theta,\]
et en outre
\[\lambda(0)=0,\]
il suit immédiatement de ce que j'ai dit sur le problème général de la transformation des fonctions elliptiques dans le n\textsuperscript{o} 138 du journal d'astronomie de M. \emph{Schumacher}\Fn{Mémoire XIX de cette édition.}, qu'on satisfera de la manière la plus générale à l'équation \(\frac{dy}{\Delta'}=a\frac{dx}{\Delta}\) dans le cas où \(B_{2n+1}=0\), en prenant
\[\left\{\begin{aligned}y&=a\frac{x\left(1-\frac{x^2}{\lambda^2\alpha}\right)\left(1-\frac{x^2}{\lambda^22\alpha}\right)\cdots\left(1-\frac{x^2}{\lambda^2n\alpha}\right)}{(1-c^2\lambda^2\alpha.x^2)[1-c^2\lambda^2(2\alpha).x^2]\ldots[1-c^2\lambda^2(n\alpha).x^2]},\\c'&=c^{2n+1}\left[\lambda\left(\frac{\omega}{2}+\alpha\right).\lambda\left(\frac{\omega}{2}+2\alpha\right)\ldots\lambda\left(\frac{\omega}{2}+n\alpha\right)\right]^4,\\a&=\frac{c^{n+\frac{1}{2}}}{\sqrt{c'}}[\lambda\alpha.\lambda(2\alpha)\ldots\lambda(n\alpha)]^2,\end{aligned}\right.\tag{5}\]
où \(\alpha\) est une quantité de la forme
\[\alpha=\frac{m\omega+m'\omega'}{2n+1},\tag{6}\]
\(m\) et \(m'\) étant deux entiers. Maintenant, ayant trouvé cette solution, il suit encore de la formule (51) du mémoire cité que toutes les autres valeurs de \(y\) seront de la forme \(\frac{f'+fy}{g'+gy}\), \(y\) étant donné par (5), \(f'\), \(f\), \(g\), \(g'\) étant des quantités constantes qui doivent satisfaire à l'équation
\[\begin{aligned}&\left(1+\frac{g+f}{g'+f'}x\right)\left(1+\frac{g-f}{g'-f'}x\right)\left(1+\frac{g+c'f}{g'+c'f'}x\right)\left(1+\frac{g-c'f}{g'-c'f'}x\right)\Sic{E458}\\&\quad=(1-x^2)(1-c'^2x^2).\end{aligned}\tag{7}\]
Cette équation donne vingt-quatre systèmes de valeurs différentes. On trouve ainsi qu'à chaque valeur de \(\alpha\) répondent 24 valeurs de \(y\) et douze valeurs du module \(c'\). Mais comme les valeurs de \(y\) sont deux à deux égales, mais de signes contraires, nous n'en compterons que douze. Par la même raison nous réduirons le nombre des valeurs de \(c'\) à six. Cela posé, si l'on fait pour abréger: \NFolio{I}{459}\[\left\{\begin{aligned}&p=x\left(1-\frac{x^2}{\lambda^2\alpha}\right)\cdots\left(1-\frac{x^2}{\lambda^2(n\alpha)}\right);\quad v=(1-c^2\lambda^2\alpha.x^2)\ldots[1-c^2\lambda^2(n\alpha)x^2];\\&\varepsilon=c^{n+\frac{1}{2}}\left[\lambda\left(\frac{\omega}{2}+\alpha\right)\ldots\lambda\left(\frac{\omega}{2}+n\alpha\right)\right]^2;\quad\delta=c^{n+\frac{1}{2}}[\lambda\alpha.\lambda(2\alpha)\ldots\lambda(n\alpha)]^2,\end{aligned}\right.\tag{8}\]
on trouvera aisément ces valeurs correspondantes des trois quantités \(c'\), \(a\), \(y\):
\[\begin{array}{rcccccc}&\text{I.}&\text{II.}&\text{III.}&\text{IV.}&\text{V.}&\text{VI.}\\c'=&\varepsilon^2,&\frac{1}{\varepsilon^2},&\left(\frac{1-\varepsilon}{1+\varepsilon}\right)^2,&\left(\frac{1+\varepsilon}{1-\varepsilon}\right)^2,&\left(\frac{1-\varepsilon i}{1+\varepsilon i}\right)^2,&\left(\frac{1+\varepsilon i}{1-\varepsilon i}\right)^2,\\a=&\pm\frac{\delta}{\varepsilon},&\mp\delta\varepsilon,&\pm\frac{\delta}{2\varepsilon}(1+\varepsilon)^2i,&\mp\frac{\delta}{2\varepsilon}(1-\varepsilon)^2i,&\pm\frac{\delta}{2\varepsilon}(1+\varepsilon i)^2i,&\mp\frac{\delta}{2\varepsilon}(1-\varepsilon i)^2i,\\y=&\left\{\begin{aligned}&\frac{\delta}{\varepsilon}\frac{p}{v},\\&\frac{1}{\delta\varepsilon}\frac{v}{p},\end{aligned}\right.&\begin{aligned}&\frac{\varepsilon}{\delta}\frac{v}{p}\\&\delta\varepsilon\frac{p}{v}\end{aligned},&\frac{1+\varepsilon}{1-\varepsilon}\cdot\frac{v\pm\delta p}{v\mp\delta p},&\frac{1-\varepsilon}{1+\varepsilon}\cdot\frac{v\pm\delta p}{v\mp\delta p},&\frac{1+\varepsilon i}{1-\varepsilon i}\cdot\frac{v\pm\delta pi}{v\mp\delta pi},&\frac{1-\varepsilon i}{1+\varepsilon i}\cdot\frac{v\pm\delta pi}{v\mp\delta pi},\end{array}\tag{9}\]
\[(\text{où}\quad i=\sqrt{-1}).\]

On voit qu'à chaque valeur de \(c'\) correspondent deux valeurs différentes de la fonction \(y\). Maintenant si l'on attribue aux nombres \(m\) et \(m'\) des valeurs entières quelconques, on aura toutes les solutions possibles de notre problème. Or parmi ces solutions il n'y aura qu'un nombre fini qui soient différentes entre elles. Cherchons d'abord les solutions différentes qui répondent au premier cas, savoir \(c'=\varepsilon^2\) et \(y=\frac{\delta}{\varepsilon}\cdot\frac{p}{v}\). Pour les trouver, soit \(\alpha'\) une valeur de \(\alpha\) et désignons les valeurs correspondantes de \(y\), \(p\), \(v\), \(\delta\), \(\varepsilon\) par \(y'\), \(p'\), \(v'\), \(\delta'\), \(\varepsilon'\). Cela posé, il est évident que si \(y'\) doit être égal à \(\pm y\), on doit avoir
\[p'=p,\quad v'=v,\quad\frac{\delta'}{\varepsilon'}=\pm\frac{\delta}{\varepsilon}.\]
Or en vertu de l'équation (8) on ne pourra avoir \(p'=p\), à moins que les quantités \(\lambda^2\alpha, \lambda^2(2\alpha), \ldots \lambda^2(n\alpha)\) ne soient, quoique dans un ordre différent, égales à celles-ci:
\[\lambda^2\alpha',\quad\lambda^2(2\alpha'),\ldots\lambda^2(n\alpha').\]
Soit donc
\[\lambda^2\alpha'=\lambda^2(\mu\alpha),\]
où \(\mu\) est moindre que \(n\)\Sic{L15}. On en tire \(\lambda\alpha'=\pm\lambda(\mu\alpha)\), d'où, en vertu du théorème II du n\textsuperscript{o} 138 du journal d'astronomie, \NFolio{I}{460}\[\alpha'=k\omega+k'\omega'\pm\mu\alpha,\]
où \(k\) et \(k'\) désignent des nombres entiers quelconques. Cela donne
\[\lambda^2(\mu'\alpha')=\lambda^2(\mu'\mu\alpha),\]
et puisque \(\lambda[\theta+(2n+1)\alpha]=\lambda\theta\)\Sic{L16}, et que \(2n+1\) est un nombre premier, il s'ensuit que
\[p'=p,\quad v'=v,\quad\delta'=\delta,\quad\varepsilon'=\varepsilon.\]

Donc les solutions qui répondent à \(\alpha\) et \(\alpha'\) sont précisément égales entre elles.

Soit d'abord \(m'=0\) en sorte que \(\alpha=\frac{m\omega}{2n+1}\). Si l'on fait \(k'=0\), et qu'on détermine les nombres \(k\) et \(\mu\) de manière à satisfaire à l'équation
\[k\pm\frac{\mu m}{2n+1}=\frac{1}{2n+1},\]
on aura
\[\alpha'=\frac{\omega}{2n+1}.\]
On voit par là que la solution qui répond à \(\alpha=\frac{m\omega}{2n+1}\) est la même que celle qui répond à \(\alpha=\frac{\omega}{2n+1}\), quel que soit \(m\).

Supposons maintenant \(m'\) différent de zéro, on aura
\[\alpha'=k\omega+k'\omega'\pm\frac{m\mu\omega+m'\mu\omega'}{2n+1}.\]
Si l'on détermine les deux nombres entiers \(\mu\) et \(k'\) par l'équation
\[k'\pm\frac{m'\mu}{2n+1}=\frac{1}{2n+1},\]
et \(k\) par celle-ci:
\[k\pm\frac{\mu m}{2n+1}=\frac{\nu}{2n+1},\]
où \(\nu\) est positif et moindre que \(2n+1\), on aura
\[\alpha'=\frac{\omega'+\nu\omega}{2n+1}.\]
On voit par là, que pour obtenir toutes les valeurs différentes de \(v\) et \(p\), il suffit de donner à \(\alpha\) les valeurs:
\[\frac{\omega}{2n+1},\quad\frac{\omega'}{2n+1},\quad\frac{\omega'+\omega}{2n+1},\quad\frac{\omega'+2\omega}{2n+1},\ldots\frac{\omega'+2n\omega}{2n+1}.\tag{10}\] \NFolio{I}{461}Or toutes les solutions ainsi obtenues seront effectivement différentes entre elles; car si l'on attribue à \(\alpha\) et à \(\alpha'\) deux valeurs différentes de la série (10), il est clair qu'on ne pourra satisfaire à l'équation
\[\alpha'=k\omega+k'\omega'\pm\mu\alpha,\]
qui exprime une condition nécessaire de l'identité des deux solutions qui répondent à \(\alpha\) et à \(\alpha'\).

Donc le nombre des solutions différentes qui répondent à \(y=\frac{\delta}{\varepsilon}\cdot\frac{p}{v}\) est \(2n+2\). Maintenant si l'on attribue à \(\alpha\) toutes les valeurs (10), les formules (9) donneront \(12(2n+2)\) solutions, et il est évident que toutes les \(12(2n+2)\) valeurs correspondantes de \(y\) seront nécessairement différentes entre elles. Cependant il ne répond à ces \(24(n+1)\) solutions que \(12(n+1)\) valeurs du module. Il faut observer que la conclusion précédente n'a pas lieu pour le cas particulier où \(n=0\). En effet, dans ce cas \(y\) n'aura que douze valeurs différentes, car les deux valeurs \(\alpha=\omega\), \(\alpha=\omega'\), auxquelles dans ce cas se réduisent les quantités (10), donneront pour \(y\) une même valeur, savoir \(y=x\). Il faut remarquer également que le module \(c\) ne doit pas avoir les valeurs zéro ou un. Dans ces cas la fonction \(\int\frac{dx}{\Delta}\) n'est plus une fonction elliptique, mais circulaire ou logarithmique.

On pourra mettre les huit dernières valeurs de \(y\) (9) sous une autre forme qui est à quelques égards plus élégante. En effet on pourra démontrer qu'on a
\[\left\{\begin{aligned}&v-\delta p=(1-x.\sqrt{c})(1-2k_1x\sqrt{c}+c.x^2)(1-2k_2x\sqrt{c}+cx^2)\ldots\\&\quad\ldots(1-2k_nx\sqrt{c}+cx^2),\\&v-\delta p\sqrt{-1}=(1-x\sqrt{-c})(1-2k_1'x\sqrt{-c}-cx^2)(1-2k_2'x\sqrt{-c}-cx^2)\ldots\\&\quad\ldots(1-2k_n'x\sqrt{-c}-cx^2).\end{aligned}\right.\tag{11}\]
En changeant le signe de \(x\), on aura des expressions semblables pour \(v+\delta p\) et \(v+\delta p\sqrt{-1}\). Les quantités \(k_1,\penalty300 k_2,\penalty300 k_3,\penalty300 \ldots k_n\) sont données par la formule
\[k_\mu=\frac{\Delta(\mu\alpha)}{1-c.\lambda^2(\mu\alpha)}.\]
On a pareillement
\[k_\mu'=\frac{\Delta(\mu\alpha)}{1+c.\lambda^2(\mu\alpha)},\]
\(\Delta(\theta)\) désignant la quantité \NFolio{I}{462}\[\frac{d\lambda\theta}{d\theta}=\pm\sqrt{(1-\lambda^2\theta)(1-c^2\lambda^2\theta)}.\]

Donc le numérateur et le dénominateur de la fraction (3), qui exprime la valeur de \(y\), se trouvent décomposés en facteurs dans tous les cas.

Dans le cas où le module \(c\) est moindre que l'unité, les équations (9), nous font voir que généralement les modules des transformées sont imaginaires, excepté ceux qui répondent à
\[\alpha=\frac{\omega}{2n+1}\quad\text{et à}\quad\alpha=\frac{\omega'-\omega}{2n+1},\]
et en même temps à l'une des solutions I, II, III, IV. Il n'y a donc que huit modules réels. Si l'on ne désire que ceux qui sont moindres que l'unité, on n'en aura que quatre. Cependant il pourra arriver, \(c\) ayant des valeurs particulières, qu'un plus grand nombre des modules transformés soient réels. Je ferai voir dans une autre occasion, comment on pourra trouver toutes ces valeurs particulières. Pour le moment je ferai connaître une manière d'exprimer toutes les valeurs du module \(c'\) à l'aide de produits infinis.

Si \(c\) est moindre que l'unité, \(\omega\) sera une quantité réelle, \(\omega'\) au contraire sera imaginaire; car on a
\[\omega'=2.\int_0^{\frac{1}{c}}\frac{dx}{\Delta}=\omega+2\sqrt{-1}.\int_1^{\frac{1}{c}}\frac{dx}{\sqrt{(x^2-1)(1-c^2x^2)}},\]
c'est-à-dire que, si l'on fait
\[\frac{\varpi}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-b^2x^2)}},\]
où
\[b=\sqrt{1-c^2},\]
on aura
\[\omega'=\omega+\varpi\sqrt{-1},\]
\(\varpi\) étant une quantité réelle comme \(\omega\). Cela posé, les \(2n+2\) valeurs de \(\alpha\) deviendront:
\[\frac{\omega}{2n+1},\quad\frac{\varpi i+\omega}{2n+1},\ldots\frac{\varpi i+(2n+1)\omega}{2n+1}.\]
A la place de ces valeurs on pourra aussi mettre celles-ci:
\[\frac{\omega}{2n+1},\quad\frac{\varpi i}{2n+1},\quad\frac{\varpi i+2\omega}{2n+1},\quad\frac{\varpi i+4\omega}{2n+1},\ldots\frac{\varpi i+4n\omega}{2n+1},\]
où \(i=\sqrt{-1}\).

\NFolio{I}{463}En faisant \(c=1\), \(e=\frac{c}{b}\) (formule 189 t. II, \Go{fr-f-II-177}{p. 177}\Fn{Voyez p. 347 de cette édition.}), et mettant ensuite \(b\omega\) et \(b\varpi\) au lieu de \(\omega\) et \(\varpi\), et enfin \(\alpha=b\left(\frac{\omega}{2}-\theta\right)\), on trouvera \(\lambda\theta=f\alpha\), et la formule donnera après quelques réductions faciles,
\[\lambda\theta=\frac{2}{\sqrt{c}}\sqrt[4]{q}.\sin\left(\frac{\pi}{\omega}\theta\right)\cdot\frac{\left[1-2q^2\cos\left(\frac{2\pi}{\omega}\theta\right)+q^4\right]\left[1-2q^4\cos\left(\frac{2\pi}{\omega}\theta\right)+q^8\right]\cdots}{\left[1-2q.\cos\left(\frac{2\pi}{\omega}\theta\right)+q^2\right]\left[1-2q^3\cos\left(\frac{2\pi}{\omega}\theta\right)+q^6\right]\cdots},\tag{12}\]
où \(q=e^{-\frac{\varpi}{\omega}\pi}\).

Pour calculer la valeur de \(\varepsilon\) d'après l'équation (8), il suffit de chercher les valeurs de \(\lambda\left(\frac{\omega}{2}+\alpha\right), \lambda\left(\frac{\omega}{2}+2\alpha\right), \ldots \lambda\left(\frac{\omega}{2}+n\alpha\right)\) au moyen de la formule précédente, et de les multiplier ensuite entre elles. Si l'on fait d'abord \(\alpha=\frac{\omega}{2n+1}\) on trouvera aisément
\[\varepsilon=2.\sqrt[4]{q^{2n+1}}.\left(\frac{1+q^{2(2n+1)}}{1+q^{2n+1}}\cdot\frac{1+q^{4(2n+1)}}{1+q^{3(2n+1)}}\cdots\right)^2.\tag{13}\]
De même si l'on fait
\[\alpha=\frac{\varpi i+2\mu\omega}{2n+1},\]
et si l'on pose pour abréger
\[\delta_1=\cos\frac{2\pi}{2n+1}+\sqrt{-1}.\sin\frac{2\pi}{2n+1},\]
on parviendra à cette formule:
\[\varepsilon=2.\sqrt[4]{\delta_1^\mu.q^{\frac{1}{2n+1}}}.\left\{\frac{1+\left(\delta_1^\mu.q^{\frac{1}{2n+1}}\right)^2}{1+\delta_1^\mu.q^{\frac{1}{2n+1}}}\cdot\frac{1+\left(\delta_1^\mu.q^{\frac{1}{2n+1}}\right)^4}{1+\left(\delta_1^\mu.q^{\frac{1}{2n+1}}\right)^3}\cdots\right\}^2.\tag{14}\]
Donc on voit que pour avoir toutes les valeurs de \(\varepsilon\), il suffit de substituer dans l'expression
\[2.\sqrt[4]{q}.\left(\frac{1+q^2}{1+q}\cdot\frac{1+q^4}{1+q^3}\cdots\frac{1+q^{2m}}{1+q^{2m-1}}\cdots\right)^2,\tag{15}\]
au lieu de \(q\), les \(2n+2\) valeurs \(q^{2n+1},\penalty300 q^{\frac{1}{2n+1}},\penalty300 \delta_1q^{\frac{1}{2n+1}},\penalty300 \delta_1^2q^{\frac{1}{2n+1}},\penalty300 \ldots \delta_1^{2n}q^{\frac{1}{2n+1}}\), \(1,\penalty300 \delta_1,\penalty300 \delta_1^2,\penalty300 \ldots\) étant les racines de l'équation \(\delta^{2n+1}=1\). Deux seulement \NFolio{I}{464}des valeurs de \(\varepsilon\) sont réelles, savoir celles qui répondent à la substitution de \(q^{2n+1}\) et \(q^{\frac{1}{2n+1}}\), c'est-à-dire à
\[\alpha=\frac{\omega}{2n+1}\quad\text{et}\quad\alpha=\frac{\varpi i}{2n+1}.\]

Il suit encore des formules précédentes que toutes les \(2n+2\) valeurs de \(\varepsilon\) sont nécessairement différentes entre elles, excepté peut-être pour certaines valeurs particulières du module \(c\). Ayant trouvé les valeurs de \(\varepsilon\), on aura celles du module \(c'\) à l'aide des équations (9). Il est à remarquer que l'expression (15) est précisément la valeur de \(\sqrt{c}\), comme on peut le voir en faisant \(\theta=\frac{\omega}{2}\). Dans le cas où l'on suppose \(y\) de la forme \(\frac{\delta}{\varepsilon}\cdot\frac{p}{v}\), le module \(c'\) sera égal à \(\varepsilon^2\) d'après les formules (9), donc \(\sqrt{c'}=\varepsilon\). Par conséquent dans ce cas le module \(c\) se changera successivement dans toutes les valeurs du module \(c'\), si l'on remplace dans la formule
\[\sqrt{c}=2.\sqrt[4]{q}.\left(\frac{1+q^2}{1+q}\cdot\frac{1+q^4}{1+q^3}\cdots\right)^2,\tag{16}\]
\(q\) par \(q^{2n+1},\penalty300 \sqrt[2n+1]{q},\penalty300 \delta_1\sqrt[2n+1]{q},\penalty300 \delta_1^2\sqrt[2n+1]{q},\penalty300 \ldots \delta_1^{2n}\sqrt[2n+1]{q}\).

Ce théorème s'accorde parfaitement avec le théorème énoncé par M. \emph{Jacobi} dans le tome III. p. 193 de ce journal. Seulement à l'endroit cité la fonction de \(q\), qui exprime la valeur de \(\sqrt{c}\), est présentée sous une autre forme. Donc on trouverait immédiatement le théorème de ce géomètre, si l'on pouvait parvenir à démontrer l'identité des deux fonctions
\[\sqrt[4]{q}.\left(\frac{1+q^2}{1+q}\cdot\frac{1+q^4}{1+q^3}\cdots\right)^2=\frac{q^{\frac{1}{4}}+q^{\frac{9}{4}}+q^{\frac{25}{4}}+\cdots}{1+2q+2q^4+2q^9+\cdots}.\tag{17}\]

On pourra encore démontrer qu'on aura les \(2n+2\) valeurs de \(c'\), en mettant dans la formule
\[\sqrt[4]{c}=\frac{1-r}{1+r}\cdot\frac{1-r^3}{1+r^3}\cdot\frac{1-r^5}{1+r^5}\cdots\tag{18}\]
les quantités \(r^{2n+1},\penalty300 \sqrt[2n+1]{r},\penalty300 \delta_1\sqrt[2n+1]{r},\penalty300 \delta_1^2\sqrt[2n+1]{r},\penalty300 \ldots \delta_1^{2n}\sqrt[2n+1]{r}\), au lieu de \(r\), la lettre \(r\) désignant la quantité \(e^{-\frac{\omega}{\varpi}\pi}\). Cette quantité est liée à \(q\) par l'équation
\[\log\left(\frac{1}{r}\right).\log\left(\frac{1}{q}\right)=\pi^2.\]

\NFolio{I}{465}Pour avoir la valeur du coefficient \(a\) il faut connaitre\Sic{M0240} celle de \(\delta\) (8). Or on pourra la déduire aisément de la formule (12), en y faisant \(\theta=\alpha, 2\alpha, \ldots n\alpha\). On trouve de cette manière que les valeurs de \(\delta\) qui répondent respectivement à
\[\alpha=\frac{\omega}{2n+1},\quad\frac{\varpi i}{2n+1},\quad\frac{\varpi i+2\omega}{2n+1},\ldots\frac{\varpi i+4n\omega}{2n+1},\]
sont égales à celles que prend l'expression
\[\delta=2\frac{\pi}{\omega}\sqrt[4]{q}\left(\frac{1-q^2}{1-q}\cdot\frac{1-q^4}{1-q^3}\cdots\right)^2,\tag{19}\]
en y substituant au lieu de \(q\) les valeurs \(q^{2n+1},\penalty300 \sqrt[2n+1]{q},\penalty300 \delta_1\sqrt[2n+1]{q},\penalty300 \delta_1^2\sqrt[2n+1]{q},\penalty300 \ldots \delta_1^{2n}\sqrt[2n+1]{q}\).

\PaperStart{I-23}{2}{I, XXIII. Théorème général sur la transformation}{1}
\NFolio{I}{466}\PaperNo{XXIII.}
\PaperTitle{THÉORÈME GÉNÉRAL SUR LA TRANSFORMATION DES FONCTIONS ELLIPTIQUES DE LA SECONDE ET DE LA TROISIÈME ESPÈCE.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 3, Berlin 1828.}
\ShortRule
Si une intégrale algébrique \(f(y,x)=0\) satisfait à l'équation
\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=a.\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\]
on aura toujours
\[\int\frac{A+Bx^2}{1-\frac{x^2}{n^2}}\cdot\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\int\frac{A'+B'y^2}{1-\frac{y^2}{m^2}}\cdot\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}+k\log p,\]
où \(A\), \(B\), \(n\) sont des quantités données, \(A'\), \(B'\), \(m\), \(k\) des quantités constantes, fonctions des premières, et \(p\) une certaine fonction algébrique de \(y\) et \(x\). Il est très remarquable que les paramètres \(m\) et \(n\) sont liés entre eux par la même équation que \(y\) et \(x\), savoir \(f(m,n)=0\). Dans le cas où \(n\) est infini, le premier membre deviendra seulement une fonction de la seconde espèce, et dans ce cas on pourra démontrer que
\[\int(A+Bx^2)\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\int(A'+B'y^2)\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}+v,\tag{\(a\)}\]
où \(v\) est une fonction algébrique des variables \(x\) et \(y\).

Au reste il est aisé de démontrer la formule (\(a\)). Il n'y a qu'à différentier l'équation
\[a\int\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\int\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}\]
par rapport au module \(c\). Je me réserve de donner dans un autre mémoire des développemens plus étendus sur le théorème ci-dessus.

\PaperStart{I-24}{2}{I, XXIV. Note sur quelques formules elliptiques}{1}
\NFolio{I}{467}\PaperNo{XXIV.}
\PaperTitle{NOTE SUR QUELQUES FORMULES ELLIPTIQUES.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 4, Berlin 1829.}
\ShortRule
Dans le second tome de ce journal j'ai donné plusieurs formules pour le développement des fonctions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), dans le cas où les modules \(e\) et \(c\) sont réels. Il sera facile d'en déduire des formules analogues pour le cas où \(e^2\) est une quantité négative, comme nous allons voir.

Soit pour plus de simplicité \(c=1\). Cela posé, si l'on fait
\[\lambda\alpha=f\left(\frac{\omega}{2}-b\alpha\right),\quad\text{où}\quad b=\frac{1}{\sqrt{1+e^2}},\tag{1}\]
on trouvera aisément, par la définition de la fonction \(f\), qu'on a
\[\alpha=\int_0\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\tag{2}\]
en faisant
\[x=\lambda\alpha\quad\text{et}\quad c=\frac{e}{\sqrt{1+e^2}}.\]
Donc le module \(c\) est plus petit que l'unité, et comme on a \(b=\sqrt{1-c^2}\), \(b\) sera son complément.

On trouvera aussi
\[\left\{\begin{aligned}\frac{\omega}{2}&=b\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=b\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\\\frac{\varpi}{2}&=b\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-b^2x^2)}}=b\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-b^2\sin^2\theta}}.\end{aligned}\right.\tag{3}\] \NFolio{I}{468}Si l'on fait
\[\lambda'\alpha=\sqrt{1-\lambda^2\alpha},\quad\lambda''\alpha=\sqrt{1-c^2\lambda^2\alpha},\tag{4}\]
on aura encore
\[\lambda'\alpha=\varphi\left(\frac{\omega}{2}-b\alpha\right),\quad\lambda''\alpha=bF\left(\frac{\omega}{2}-b\alpha\right),\tag{5}\]
et en faisant
\[\frac{\omega'}{2}=\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\quad\frac{\varpi'}{2}=\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-b^2\sin^2\theta}},\tag{6}\]
on a, en vertu de (3)
\[\frac{\omega'}{\varpi'}=\frac{\omega}{\varpi},\quad\omega=b\omega',\quad\varpi=b\varpi'.\tag{7}\]

Considérons maintenant d'abord la formule (185) p. 176\Fn{P. 346 de cette édition.}, qui donne la valeur de \(f\alpha\). Pour en déduire celle de la fonction \(\lambda\alpha\), il suffit de mettre \(\frac{\omega}{2}-b\alpha\) à la place de \(\alpha\). Faisons donc \(\alpha=\frac{\omega}{2}-b\theta\), et posons pour abréger,
\[\varrho=e^{-\frac{\theta\pi}{\varpi'}},\quad r=e^{-\frac{\omega'}{\varpi'}\pi}:\tag{8}\]
alors la formule (185) donne sur le champ
\[\lambda\theta=A.\Prod{m}{0}{\infty}\frac{(1-r^{2m+1})^2-(\varrho r^m-\varrho^{-1}r^{m+1})^2}{(1+r^{2m+1})^2+(\varrho r^m-\varrho^{-1}r^{m+1})^2},\]
où
\[A^{\frac{1}{2}}=\frac{(1+r)(1+r^3)\ldots}{(1-r)(1-r^3)\ldots}.\tag{8'}\]
Or on a
\[(1-r^{2m+1})^2-(\varrho r^m-\varrho^{-1}r^{m+1})^2=(1-\varrho^2r^{2m})(1-\varrho^{-2}r^{2m+2})\]
et
\[(1+r^{2m+1})^2+(\varrho r^m-\varrho^{-1}r^{m+1})^2=(1+\varrho^2r^{2m})(1+\varrho^{-2}r^{2m+2}),\]
par conséquent l'expression de \(\lambda\theta\) deviendra, en développant,
\[\lambda\theta=A.\frac{1-\varrho^2}{1+\varrho^2}\cdot\frac{1-\varrho^2r^2}{1+\varrho^2r^2}\cdot\frac{1-\varrho^{-2}r^2}{1+\varrho^{-2}r^2}\cdot\frac{1-\varrho^2r^4}{1+\varrho^2r^4}\cdot\frac{1-\varrho^{-2}r^4}{1+\varrho^{-2}r^4}\cdots\tag{9}\]
Avec la même facilité on tirera des deux formules (184) et (186), en y faisant \(\alpha=\frac{\omega}{2}-b\theta\), \NFolio{I}{469}\[\lambda'\theta=A'.\frac{2\varrho}{1+\varrho^2}\cdot\frac{(1-\varrho^2r)(1-\varrho^{-2}r)(1-\varrho^2r^3)(1-\varrho^{-2}r^3)\ldots}{(1+\varrho^2r^2)(1+\varrho^{-2}r^2)(1+\varrho^2r^4)(1+\varrho^{-2}r^4)\ldots},\tag{10}\]
\[\lambda''\theta=A''.\frac{2\varrho}{1+\varrho^2}\cdot\frac{(1+\varrho^2r)(1+\varrho^{-2}r)(1+\varrho^2r^3)(1+\varrho^{-2}r^3)\ldots}{(1+\varrho^2r^2)(1+\varrho^{-2}r^2)(1+\varrho^2r^4)(1+\varrho^{-2}r^4)\ldots},\tag{11}\]
où \(A'\), \(A''\) sont donnés par les formules
\[\sqrt{A'}=\frac{(1+r^2)(1+r^4)(1+r^6)\ldots}{(1-r)(1-r^3)(1-r^5)\ldots},\tag{12}\]
\[\sqrt{A''}=\frac{(1+r^2)(1+r^4)(1+r^6)\ldots}{(1+r)(1+r^3)(1+r^5)\ldots}.\tag{13}\]
On pourra trouver pour \(A\), \(A'\), \(A''\) d'autres expressions beaucoup plus simples et qui donneront des formules très remarquables.

Si l'on fait, dans la formule (9), \(\theta=\frac{\omega'}{2}+\frac{\varpi'}{2}i\), on aura
\[\lambda\theta=f\left(\frac{\varpi}{2}i\right)=\frac{\sqrt{1+e^2}}{e}=\frac{1}{c},\quad\text{et}\quad\varrho^2=e^{-\pi i-\frac{\omega'}{\varpi'}\pi}=-r,\]
donc en substituant,
\[\frac{1}{c}=A\left(\frac{1+r}{1-r}\cdot\frac{1+r^3}{1-r^3}\cdot\frac{1+r^5}{1-r^5}\cdots\right)^2,\]
c'est-à-dire, en vertu de la formule (8'),
\[\frac{1}{c}=A^2,\]
d'où
\[A=\frac{1}{\sqrt{c}}.\]

En faisant, dans l'expression de \(\lambda'\theta\), \(\theta=\frac{\omega'}{2}+\frac{\varpi'}{2}i\), on a
\[\lambda'\theta=-\varphi\left(\frac{\varpi i}{2}\right)=-\frac{i}{e}=-i\frac{\sqrt{1-c^2}}{c},\quad\text{et}\quad\varrho^2=-r,\]
donc
\[i.\frac{b}{c}=4A'i\sqrt{r}\left(\frac{1+r^2}{1-r}\cdot\frac{1+r^4}{1-r^3}\cdots\right)^2,\]
d'où l'on tire, en vertu de l'équation (12),
\[A'=\frac{1}{2\sqrt[4]{r}}\cdot\sqrt{\frac{b}{c}}.\] \NFolio{I}{470}Enfin si l'on fait dans la formule (11) \(\theta=\frac{\omega'}{2}\), on trouvera
\[\lambda''\theta=\sqrt{1-c^2}=b,\quad\varrho^2=r,\]
donc
\[b=4A''\sqrt{r}\left(\frac{1+r^2}{1+r}\cdot\frac{1+r^4}{1+r^3}\cdots\right)^2=4A''\sqrt{r}.A'',\]
et par suite
\[A''=\frac{\sqrt{b}}{2\sqrt[4]{r}}:\]
En comparant ces valeurs de \(A\), \(A'\), \(A''\) à celles données plus haut, on en déduira ces formules:
\[\sqrt[4]{c}=\frac{1-r}{1+r}\cdot\frac{1-r^3}{1+r^3}\cdot\frac{1-r^5}{1+r^5}\cdots,\tag{14}\]
\[\sqrt[4]{\frac{b}{c}}=\sqrt{2}.\sqrt[8]{r}.\frac{1+r^2}{1-r}\cdot\frac{1+r^4}{1-r^3}\cdot\frac{1+r^6}{1-r^5}\cdots,\tag{15}\]
\[\sqrt[4]{b}=\sqrt{2}.\sqrt[8]{r}.\frac{1+r^2}{1+r}\cdot\frac{1+r^4}{1+r^3}\cdot\frac{1+r^6}{1+r^5}\cdots,\tag{16}\]
dont l'une est une suite des deux autres.

Si dans l'expression de \(\lambda\theta\) on fait \(\theta=0\), après avoir divisé les deux membres par
\[1-\varrho^2=2\frac{\theta\pi}{\varpi'}+\cdots,\]
et qu'on remarque que \(\frac{\lambda\theta}{\theta}=1\), pour \(\theta=0\), on obtiendra
\[\sqrt[4]{c}.\sqrt{\frac{\varpi'}{\pi}}=\frac{(1-r^2)(1-r^4)(1-r^6)\ldots}{(1+r^2)(1+r^4)(1+r^6)\ldots}.\tag{17}\]
De là on tire, en substituant la valeur de \(\sqrt[4]{c}\):
\[\begin{aligned}\sqrt{\frac{\varpi'}{\pi}}&=\frac{(1+r)(1-r^2)(1+r^3)(1-r^4)\ldots}{(1-r)(1+r^2)(1-r^3)(1+r^4)\ldots}\\&=(1+r)^2(1+r^3)^2(1+r^5)^2\ldots\times(1-r^2)(1-r^4)(1-r^6)\ldots\\&=[(1+r)(1+r^3)(1+r^5)\ldots]^2.(1+r)(1+r^2)(1+r^3)\ldots\\&\quad\times(1-r)(1-r^2)(1-r^3)\ldots\end{aligned}\tag{18}\]
A l'aide des formules (16, 14, 18) il est facile de trouver l'expression des produits infinis \NFolio{I}{471}\[(1+r)(1+r^2)(1+r^3)\ldots,\quad(1-r)(1-r^2)(1-r^3)\ldots.\]

En effet, si l'on fait pour abréger
\[\left\{\begin{aligned}P&=(1+r)(1+r^3)(1+r^5)\ldots,\\P'&=(1+r^2)(1+r^4)(1+r^6)\ldots,\end{aligned}\right.\tag{19}\]
et qu'on ait égard à la formule
\[\frac{1}{(1-r)(1-r^3)(1-r^5)\ldots}=(1+r)(1+r^2)(1+r^3)\ldots=P.P',\]
les formules (14, 16) donneront sur le champ
\[\sqrt[4]{c}=\frac{1}{P^2.P'},\quad\sqrt[4]{b}=\sqrt{2}.\sqrt[8]{r}.\frac{P'}{P},\]
d'où l'on tire
\[P=\sqrt[6]{2}.\sqrt[24]{\frac{r}{b^2c^2}},\quad P'=\frac{\sqrt[6]{b}.\sqrt[24]{r}}{\sqrt[3]{2}.\sqrt[12]{c}}\cdot\frac{1}{\sqrt[8]{r}}.\tag{20}\]
On connait\Sic{M0242} donc les produits \(P\) et \(P'\). En les multipliant entre eux, il viendra
\[(1+r)(1+r^2)(1+r^3)(1+r^4)\cdots=\frac{\sqrt[12]{b}}{\sqrt[6]{2c}.\sqrt[24]{r}}.\tag{21}\]
De même la formule (18) donne, en substituant les valeurs de \(P\), \(P'\),
\[\sqrt{\frac{\varpi'}{\pi}}=P^3.P'.(1-r)(1-r^2)(1-r^3)\ldots,\]
et de là:
\[(1-r)(1-r^2)(1-r^3)\ldots=\frac{\sqrt[12]{b}.\sqrt[3]{c}}{\sqrt[6]{2}.\sqrt[24]{r}}\cdot\sqrt{\frac{\varpi'}{\pi}},\tag{22}\]
formule due à M. \emph{Jacobi} (Tome III. p. 193, où ce géomètre en présente plusieurs autres très remarquables et très élégantes).

Des formules démontrées précédemment on peut aisément en tirer un grand nombre d'autres. En voici quelques unes des plus remarquables.

Si l'on fait pour abréger
\[q=e^{-\frac{\varpi'}{\omega'}\pi},\tag{23}\]
on aura \NFolio{I}{472}\[\lambda\left(\frac{\omega'}{\pi}x\right)=\frac{2}{\sqrt{c}}\cdot\sqrt[4]{q}.\sin x.\frac{1-2q^2\cos2x+q^4}{1-2q\cos2x+q^2}\cdot\frac{1-2q^4\cos2x+q^8}{1-2q^3\cos2x+q^6}\cdots\tag{24}\]
\[\lambda'\left(\frac{\omega'}{\pi}x\right)=2\sqrt{\frac{b}{c}}\cdot\sqrt[4]{q}.\cos x.\frac{1+2q^2\cos2x+q^4}{1-2q\cos2x+q^2}\cdot\frac{1+2q^4\cos2x+q^8}{1-2q^3\cos2x+q^6}\cdots\tag{25}\]
\[\lambda''\left(\frac{\omega'}{\pi}x\right)=\sqrt{b}.\frac{1+2q\cos2x+q^2}{1-2q\cos2x+q^2}\cdot\frac{1+2q^3\cos2x+q^6}{1-2q^3\cos2x+q^6}\cdots\tag{26}\]
Ces formules ont été déduites respectivement des formules (11, 10, 9), en changeant \(c\) en \(b\), et en faisant ensuite
\[\theta=\frac{\varpi'}{2}+\frac{\omega'}{2}\sqrt{-1}+\frac{\omega'}{\pi}x\sqrt{-1}.\]

En comparant ces valeurs à celles que M. \emph{Jacobi} a données pour les mêmes fonctions à l'endroit cité, on parviendra à des résultats remarquables. Ainsi, en faisant dans la formule (3) de M. \emph{Jacobi}, \(k=c\), on aura
\[\left\{\begin{aligned}&\frac{1+2q\cos2x+2q^4\cos4x+2q^9\cos6x+\cdots}{1-2q\cos2x+2q^4\cos4x-2q^9\cos6x+\cdots}\\&=\frac{(1+2q\cos2x+q^2)(1+2q^3\cos2x+q^6)(1+2q^5\cos2x+q^{10})\ldots}{(1-2q\cos2x+q^2)(1-2q^3\cos2x+q^6)(1-2q^5\cos2x+q^{10})\ldots}\end{aligned}\right.\tag{27}\]
formule qui doit avoir lieu pour des valeurs quelconques réelles de \(x\) et \(q\), en supposant \(q\) moindre que l'unité.

En prenant les logarithmes des valeurs de \(\lambda\left(\frac{\omega'}{\pi}x\right)\) etc., on trouvera après quelques réductions faciles:
\[\begin{aligned}\log\lambda\left(\frac{\omega'}{\pi}x\right)&=\log2-\frac{1}{2}\log c-\frac{1}{4}\frac{\varpi'}{\omega'}\pi+\log\sin x\\&\quad+2\left(\cos2x.\frac{q}{1+q}+\frac{1}{2}\cos4x.\frac{q^2}{1+q^2}+\frac{1}{3}\cos6x.\frac{q^3}{1+q^3}+\cdots\right),\end{aligned}\tag{28}\]
\[\begin{aligned}\log\lambda'\left(\frac{\omega'}{\pi}x\right)&=\log2+\frac{1}{2}\log b-\frac{1}{2}\log c-\frac{1}{4}\frac{\varpi'}{\omega'}\pi+\log\cos x\\&\quad+2\left(\cos2x.\frac{q}{1-q}+\frac{1}{2}\cos4x.\frac{q^2}{1+q^2}+\frac{1}{3}\cos6x.\frac{q^3}{1-q^3}+\cdots\right),\end{aligned}\tag{29}\]
\[\log\lambda''\left(\frac{\omega'}{\pi}x\right)=\frac{1}{2}\log b+4\left(\cos2x.\frac{q}{1-q^2}+\frac{1}{3}\cos6x.\frac{q^3}{1-q^6}+\cdots\right).\tag{30}\]
En faisant \(x=0\), on trouvera:
\[\log\left(\frac{1}{b}\right)=8.\left(\frac{q}{1-q^2}+\frac{1}{3}\cdot\frac{q^3}{1-q^6}+\frac{1}{5}\cdot\frac{q^5}{1-q^{10}}+\cdots\right),\tag{31}\] \NFolio{I}{473}\[\begin{aligned}\log\left(\frac{1}{c}\right)&=\frac{1}{2}\cdot\frac{\varpi'}{\omega'}\pi-2\log2+4\left(\frac{q}{1+q}-\frac{1}{2}\cdot\frac{q^2}{1+q^2}+\frac{1}{3}\cdot\frac{q^3}{1+q^3}-\cdots\right)\\&=8.\left(\frac{r}{1-r^2}+\frac{1}{3}\cdot\frac{r^3}{1-r^6}+\frac{1}{5}\cdot\frac{r^5}{1-r^{10}}+\cdots\right).\end{aligned}\tag{32}\]
En posant dans les formules (206) et (207) t. II, \Go{fr-f-II-180}{p. 180}\Fn{P. 350 de cette édition.}: \(\alpha=1-\frac{2x}{\pi}\), on trouvera les expressions suivantes:
\[\lambda\left(\frac{\omega'}{\pi}x\right)=\frac{4\pi}{c\omega'}\cdot\sqrt{q}.\left(\sin x.\frac{1}{1-q}+\sin3x.\frac{q}{1-q^3}+\sin5x.\frac{q^2}{1-q^5}+\cdots\right),\tag{33}\]
\[\lambda'\left(\frac{\omega'}{\pi}x\right)=\frac{4\pi}{c\omega'}\cdot\sqrt{q}.\left(\cos x.\frac{1}{1+q}+\cos3x.\frac{q}{1+q^3}+\cos5x.\frac{q^2}{1+q^5}+\cdots\right).\tag{34}\]
Ces formules sont peut-être les plus simples qu'on puisse trouver pour exprimer les fonctions elliptiques en quantités connues.

Voici encore deux autres formules qu'on déduira des équations (204) et (205) t. II, \Go{fr-f-II-179}{p. 179}\Fn{P. 350 de cette édition.}, en y faisant \(\alpha=\frac{\omega}{2}-\omega x\):
\[\lambda'(\omega'x)=\frac{2\pi}{c\varpi'}\cdot\left(\frac{r^x-r^{1-x}}{1+r}-\frac{r^{3x}-r^{3-3x}}{1+r^3}+\frac{r^{5x}-r^{5-5x}}{1+r^5}-\cdots\right),\tag{35}\]
\[\lambda''(\omega'x)=\frac{2\pi}{\varpi'}\cdot\left(\frac{r^x+r^{1-x}}{1-r}-\frac{r^{3x}+r^{3-3x}}{1-r^3}+\frac{r^{5x}+r^{5-5x}}{1-r^5}-\cdots\right),\tag{36}\]
\(r\) désignant la même chose que précédemment.

Il est à remarquer que les quantités \(r\) et \(q\) sont liées entre elles par l'équation:
\[\log r.\log q=\pi^2.\tag{37}\]

A l'aide des expressions des modules \(c\) et \(b\) données plus haut, on pourra trouver une relation générale entre les modules de deux fonctions elliptiques qui sont réductibles l'une à l'autre. En effet on pourra démontrer, comme je l'ai fait dans un des derniers numéros des „Astronomische Nachrichten“\Fn{Mémoire XX de cette édition.}, que si deux fonctions elliptiques \emph{réelles}
\[F(c,\theta)=\int_0\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\quad F(c',\theta')=\int_0\frac{d\theta'}{\sqrt{1-c'^2\sin^2\theta'}},\tag{38}\] \NFolio{I}{474}dont les modules \(c\) et \(c'\) sont moindres que l'unité, sont réductibles l'une à l'autre à l'aide d'une relation algébrique entre \(\sin\theta\) et \(\sin\theta'\), on peut trouver deux nombres entiers \(m\) et \(n\), tels que l'équation
\[\begin{aligned}&n.\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}}\cdot\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-b'^2\sin^2\theta}}\\&\quad=m.\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-b^2\sin^2\theta}}\cdot\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-c'^2\sin^2\theta}}\end{aligned}\tag{39}\]
soit satisfaite; \(b'\) est le complément de \(c'\), savoir \(b'=\sqrt{1-c'^2}\).

Si cette condition est remplie, on pourra toujours déterminer \(\sin\theta'\) \emph{algébriquement} en \(\sin\theta\) de sorte que
\[F(c',\theta')=a.F(c,\theta),\tag{40}\]
où \(a\) est un coefficient constant.

Cela posé, désignons par \(\omega''\), \(\varpi''\), \(r'\), \(q'\) les valeurs de \(\omega'\), \(\varpi'\), \(r\), \(q\) qui répondent au module \(c'\), on aura en vertu de la formule (14)
\[\sqrt[4]{c'}=\frac{(1-r')(1-r'^3)(1-r'^5)\ldots}{(1+r')(1+r'^3)(1+r'^5)\ldots},\]
\(r'\) étant égal à \(e^{-\frac{\omega''}{\varpi''}\pi}\). Mais l'équation (39) donne
\[\frac{\omega''}{\varpi''}=\frac{n}{m}\cdot\frac{\omega'}{\varpi'},\]
donc
\[r'=e^{-\frac{n}{m}\cdot\frac{\omega'}{\varpi'}\pi},\]
c'est-à-dire que
\[r'=r^{\frac{n}{m}}.\]
Donc on a ce théorème:

Une fonction elliptique réelle étant proposée, si son module \(c\) est donné par la formule:
\[\sqrt[4]{c}=\frac{(1-r)(1-r^3)(1-r^5)\ldots}{(1+r)(1+r^3)(1+r^5)\ldots}\tag{41}\]
on aura le module de toute autre fonction elliptique réelle, réductible à la première, en mettant au lieu de \(r\) la puissance \(r^{\frac{n}{m}}\), où \(n\) et \(m\) sont deux nombres entiers et positifs quelconques; autrement dit, on aura, en désignant par \(c'\) le module de la nouvelle fonction, \NFolio{I}{475}\[\sqrt[4]{c'}=\frac{\left(1-r^{\frac{n}{m}}\right)\left(1-r^{3\frac{n}{m}}\right)\left(1-r^{5\frac{n}{m}}\right)\ldots}{\left(1+r^{\frac{n}{m}}\right)\left(1+r^{3\frac{n}{m}}\right)\left(1+r^{5\frac{n}{m}}\right)\ldots}.\tag{42}\]
En faisant
\[\sqrt[4]{c}=\sqrt{2}.\sqrt[8]{q}.\frac{1+q^2}{1+q}\cdot\frac{1+q^4}{1+q^3}\cdot\frac{1+q^6}{1+q^5}\cdots,\tag{43}\]
on aura encore la formule suivante:
\[\sqrt[4]{c'}=\sqrt{2}.\left(\sqrt[8]{q}\right)^{\frac{m}{n}}.\frac{1+q^{2\frac{m}{n}}}{1+q^{\frac{m}{n}}}\cdot\frac{1+q^{4\frac{m}{n}}}{1+q^{3\frac{m}{n}}}\cdot\frac{1+q^{6\frac{m}{n}}}{1+q^{5\frac{m}{n}}}\cdots.\tag{44}\]

Dans le cas particulier où le module \(c\) est \(\sqrt{\frac{1}{2}}\), on a \(\varpi'=\omega'\), donc
\[r=e^{-\pi}=q.\]
De là il suit que le module \(c\) de toute fonction elliptique réelle, qui est réductible à la fonction \(\int_0\frac{d\theta}{\sqrt{1-\frac{1}{2}.\sin^2\theta}}\), est donné par la formule:
\[\begin{aligned}\sqrt[4]{c}&=\frac{1-e^{-\mu\pi}}{1+e^{-\mu\pi}}\cdot\frac{1-e^{-3\mu\pi}}{1+e^{-3\mu\pi}}\cdot\frac{1-e^{-5\mu\pi}}{1+e^{-5\mu\pi}}\cdots\\&=\sqrt{2}.e^{-\frac{\pi}{8\mu}}\frac{1+e^{-\frac{2\pi}{\mu}}}{1+e^{-\frac{\pi}{\mu}}}\cdot\frac{1+e^{-\frac{4\pi}{\mu}}}{1+e^{-\frac{3\pi}{\mu}}}\cdot\frac{1+e^{-\frac{6\pi}{\mu}}}{1+e^{-\frac{5\pi}{\mu}}}\cdots,\end{aligned}\tag{45}\]
où \(\mu\) est un nombre rationnel quelconque.

D'ailleurs, dans ce cas \(c\) pourra toujours être exprimé en termes finis à l'aide de radicaux.

Si l'on suppose \(b'=c\), on a \(c'=b\), \(\omega''=\varpi'\), \(\varpi''=\omega'\); mais
\[\frac{\omega''}{\varpi''}=\frac{n}{m}\cdot\frac{\omega'}{\varpi'}=\frac{\varpi'}{\omega'},\]
donc
\[\frac{\omega'}{\varpi'}=\sqrt{\frac{m}{n}}=\sqrt{\mu}.\]

De là nous concluons:

Si deux fonctions elliptiques réelles dont les modules sont complémens l'un de l'autre, sont reductibles\Sic{M0245} entre elles, le module sera donné par la formule:
\[\sqrt[4]{c}=\frac{1-e^{-\pi\sqrt{\mu}}}{1+e^{-\pi\sqrt{\mu}}}\cdot\frac{1-e^{-3\pi\sqrt{\mu}}}{1+e^{-3\pi\sqrt{\mu}}}\cdot\frac{1-e^{-5\pi\sqrt{\mu}}}{1+e^{-5\pi\sqrt{\mu}}}\cdots,\tag{46}\] \NFolio{I}{476}et son complément \(b\) par celle-ci:
\[\sqrt[4]{b}=\frac{1-e^{-\frac{\pi}{\sqrt{\mu}}}}{1+e^{-\frac{\pi}{\sqrt{\mu}}}}\cdot\frac{1-e^{-\frac{3\pi}{\sqrt{\mu}}}}{1+e^{-\frac{3\pi}{\sqrt{\mu}}}}\cdot\frac{1-e^{-\frac{5\pi}{\sqrt{\mu}}}}{1+e^{-\frac{5\pi}{\sqrt{\mu}}}}\cdots,\tag{47}\]
où \(\mu\) est un nombre rationnel quelconque.

Nous ajouterons qu'on a en même temps
\[F(b,\theta')=k\sqrt{\mu}.F(c,\theta),\tag{48}\]
où \(k\) est un autre nombre rationnel. Cela donne immédiatement le théorème suivant:

Si l'équation différentielle
\[\frac{dy}{\sqrt{A-By^2+Cy^4}}=a.\frac{dx}{\sqrt{A+Bx^2+Cx^4}}\tag{49}\]
est intégrable algébriquement, il faut nécessairement que le coefficient \(a\) soit égal \emph{à la racine carrée d'un nombre rationnel et positif}, en supposant que les quantités \(A\), \(B\), \(C\), \(a\) soient réelles; et si \(a\) est de cette forme, on pourra trouver une infinité de valeurs convenables pour \(A\), \(B\), \(C\).

Nous terminerons ces remarques par la démonstration d'une formule curieuse, qu'on tire de la première des équations (20), savoir de la formule
\[(1+r)(1+r^3)(1+r^5)\cdots=\sqrt[6]{2}.\frac{\sqrt[24]{r}}{\sqrt[12]{bc}}.\]
En y changeant \(c\) en \(b\), \(b\) se changera en \(c\), et \(r\) en \(q\), donc:
\[(1+q)(1+q^3)(1+q^5)\cdots=\sqrt[6]{2}.\frac{\sqrt[24]{q}}{\sqrt[12]{bc}}.\]
En comparant ces formules, on voit que l'équation
\[\frac{1}{\sqrt[24]{r}}\cdot(1+r)(1+r^3)(1+r^5)\cdots=\frac{1}{\sqrt[24]{q}}(1+q)(1+q^3)(1+q^5)\ldots,\tag{50}\]
a lieu toutes les fois que les quantités \(r\) et \(q\) sont moindres que l'unité et liées entre elles par l'équation
\[\log r.\log q=\pi^2.\]

\NFolio{I}{477}Il existe un grand nombre de relations semblables entre \(q\) et \(r\), par exemple la suivante:
\[\sqrt[4]{\log\frac{1}{r}}\cdot(\frac{1}{2}+r+r^4+r^9+\ldots)=\sqrt[4]{\log\frac{1}{q}}\cdot(\frac{1}{2}+q+q^4+q^9+\ldots),\]
qui est due à M. \emph{Cauchy} (Exercices de mathématiques). On pourra la déduire de la formule
\[\sqrt{\frac{\omega'}{\pi}}=1+2q+2q^4+2q^9+\cdots,\]
donnée par M. \emph{Jacobi}, en y changeant \(c\) en \(b\).

\PaperStart{I-25}{2}{I, XXV. Une classe d'équations résolubles algébriquement}{1}
\NFolio{I}{478}\PaperNo{XXV.}
\PaperTitle{MÉMOIRE SUR UNE CLASSE PARTICULIÈRE D'ÉQUATIONS RÉSOLUBLES ALGÉBRIQUEMENT.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 4, Berlin 1829.}
\ShortRule
Quoique la résolution algébrique des équations ne soit pas possible en général, il y a néanmoins des équations particulières de tous les degrés qui admettent une telle résolution. Telles sont par exemple les équations de la forme \(x^n-1=0\). La résolution de ces équations est fondée sur certaines relations qui existent entre les racines. J'ai cherché à généraliser cette méthode en supposant que deux racines d'une équation donnée soient tellement liées entre elles, qu'on puisse exprimer rationnellement l'une par l'autre, et je suis parvenu à ce resultat\Sic{M0247}, qu'une telle équation peut toujours être résolue à l'aide d'un certain nombre d'équations \emph{moins élevées}. Il y a même des cas où l'on peut résoudre \emph{algébriquement} l'équation donnée elle-même. Cela arrive par exemple toutes les fois que, l'équation donnée étant irréductible, son degré est un nombre premier. La même chose a encore lieu si toutes les racines d'une équation peuvent être exprimées par
\[x, \theta x, \theta^2x, \theta^3x, \ldots \theta^{n-1}x, \quad\text{où}\quad \theta^nx=x,\]
\(\theta x\) étant une fonction rationnelle de \(x\), et \(\theta^2x\), \(\theta^3x, \ldots\) des fonctions de la même forme que \(\theta x\), prise deux fois, trois fois, etc.

L'équation \(\frac{x^n-1}{x-1}=0\), où \(n\) est un nombre premier, est dans ce cas; car en désignant par \(\alpha\) une racine primitive pour le module \(n\), on peut, comme on sait, exprimer les \(n-1\) racines par \NFolio{I}{479}\[x, x^\alpha, x^{\alpha^2}, x^{\alpha^3}, \ldots x^{\alpha^{n-2}}, \quad\text{où}\quad x^{\alpha^{n-1}}=x,\]
c'est-à-dire, en faisant \(x^\alpha=\theta x\), par
\[x, \theta x, \theta^2x, \theta^3x, \ldots \theta^{n-2}x, \quad\text{où}\quad \theta^{n-1}x=x.\]

La même propriété appartient à une certaine classe d'équations à laquelle je suis parvenu par la théorie des fonctions elliptiques.

En général j'ai démontré le théorème suivant:

„Si les racines d'une équation d'un degré quelconque sont liées entre elles de telle sorte, que \emph{toutes} ces racines puissent être exprimées rationnellement au moyen de l'une d'elles, que nous désignerons par \(x\); si de plus, en désignant par \(\theta x\), \(\theta_1x\) deux autres racines quelconques, on a
\[\theta\theta_1x=\theta_1\theta x,\]
l'équation dont il s'agit sera toujours résoluble algébriquement. De même, si l'on suppose l'équation irréductible, et son degré exprimé par
\[\alpha_1^{\nu_1}.\alpha_2^{\nu_2}\ldots\alpha_\omega^{\nu_\omega},\]
où \(\alpha_1, \alpha_2, \ldots \alpha_\omega\) sont des nombres premiers différens, on pourra ramener la résolution de cette équation à celle de \(\nu_1\) équations du degré \(\alpha_1\), de \(\nu_2\) équations du degré \(\alpha_2\), de \(\nu_3\) équations du degré \(\alpha_3\) etc.“

Après avoir exposé cette théorie en général, je l'appliquerai aux fonctions circulaires et elliptiques.

\Head{\SecMark{I-25-s11}{§ 1.}§ 1.}
Nous allons d'abord considérer le cas où l'on suppose que deux racines d'une équation irréductible\Fn{Une équation \(\varphi x=0\), dont les coefficiens sont des fonctions rationnelles d'un certain nombre de quantités connues \(a,\penalty300 b,\penalty300 c,\penalty300 \ldots\) s'appelle \emph{irréductible}, lorsqu'il est impossible d'exprimer aucune de ses racines par une équation moins élevée, dont les coefficiens soient également des fonctions rationnelles de \(a, b, c\ldots\).} soient liées tellement entre elles, que l'une puisse être exprimée rationnellement par l'autre.

Soit
\[\varphi x=0\tag{1}\]
une équation du degré \(\mu\), et \(x'\) et \(x_1\) les deux racines qui sont liées entre-elles\Sic{U0250} par l'équation \NFolio{I}{480}\[x'=\theta x_1,\tag{2}\]
où \(\theta x\) désigne une fonction rationnelle de \(x\) et de quantités connues. La quantité \(x'\) étant racine de l'équation, on aura \(\varphi(x')=0\), et en vertu de l'équation (2)
\[\varphi(\theta x_1)=0.\tag{3}\]

Je dis maintenant que cette équation aura encore lieu, si au lieu de \(x_1\) on met une autre racine quelconque de l'équation proposée. On a effectivement le théorème suivant\Fn{Ce théorème se démontre aisément comme il suit: Quelle que soit la fonction rationnelle \(fx\), on peut toujours faire \(fx=\frac{M}{N}\), où \(M\) et \(N\) sont des fonctions entières de \(x\), qui n'ont pas de facteur commun; mais une fonction entière de \(x\) peut toujours être mise sous la forme \(P+Q.\varphi x\), où \(P\) et \(Q\) sont des fonctions entières, telles que le degré de \(P\) soit moindre que celui de la fonction \(\varphi x\). En faisant donc \(M=P+Q.\varphi x\), on aura \(fx=\frac{P+Q.\varphi x}{N}\). Cela posé, soit \(x_1\) la racine de \(\varphi x=0\) qui satisfait en même temps à \(fx=0\); \(x_1\) sera également une racine de l'équation \(P=0\). Or si \(P\) n'est pas zéro pour une valeur quelconque de \(x\), cette équation donnera \(x_1\) comme racine d'une équation d'un degré moindre que celui de \(\varphi x=0\), ce qui est contre l'hypothèse; donc \(P=0\) et par suite \(fx=\varphi x\frac{Q}{N}\), d'où l'on voit que \(fx\) sera égal à zéro en même temps que \(\varphi x\) c. q. f. d.}.

\emph{Théorème} I. „Si une des racines d'une équation irréductible \(\varphi x=0\) satisfait à une autre équation \(fx=0\), où \(fx\) désigne une fonction rationnelle de \(x\) et des quantités connues qu'on suppose contenues dans \(\varphi x\); cette dernière équation sera encore satisfaite en mettant au lieu de \(x\) une racine quelconque de l'équation \(\varphi x=0\).“

Or le premier membre de l'équation (3) est une fonction rationnelle de \(x\), donc on aura
\[\varphi(\theta x)=0, \quad\text{si}\quad \varphi x=0,\tag{4}\]
c'est-à-dire que si \(x\) est une racine de l'équation \(\varphi x=0\), la quantité \(\theta x\) le sera également.

Maintenant, d'après ce qui précède, \(\theta x_1\) est racine de l'équation \(\varphi x=0\), donc \(\theta\theta x_1\) le sera aussi; \(\theta\theta\theta x_1\), etc. le seront également, en répétant l'opération désignée par \(\theta\) un nombre quelconque de fois.

\NFolio{I}{481}Soit pour abréger
\[\theta\theta x_1=\theta^2x_1; \quad \theta\theta^2x_1=\theta^3x_1; \quad \theta\theta^3x_1=\theta^4x_1 \text{ etc.},\]
on aura une série de quantités,
\[x_1, \theta x_1, \theta^2x_1, \theta^3x_1, \theta^4x_1, \ldots,\tag{5}\]
qui toutes seront des racines de l'équation \(\varphi x=0\). La série (5) aura une infinité de termes; mais l'équation \(\varphi x=0\) n'ayant qu'un nombre fini de racines différentes, il faut que plusieurs quantités de la série (5) soient égales entre elles.

Supposons donc
\[\theta^mx_1=\theta^{m+n}x_1,\]
ou bien
\[\theta^n(\theta^mx_1)-\theta^mx_1=0,\tag{6}\]
en remarquant que \(\theta^{m+n}x_1=\theta^n\theta^mx_1\).

Le premier membre de l'équation (6) est une fonction rationnelle de \(\theta^mx_1\); or cette quantité est une racine de l'équation \(\varphi x=0\), donc en vertu du théorème énoncé plus haut, on pourra mettre \(x_1\) au lieu de \(\theta^mx_1\). Cela donne
\[\theta^nx_1=x_1,\tag{7}\]
où l'on peut supposer que \(n\) ait la plus petite valeur possible, de sorte que toutes les quantités
\[x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1\tag{8}\]
soient différentes entre elles.

L'équation (7) donnera
\[\theta^k\theta^nx_1=\theta^kx_1, \quad\text{ou}\quad \theta^{n+k}x_1=\theta^kx_1.\]

Cette formule fait voir qu'à partir du terme \(\theta^{n-1}x_1\), les termes de la suite (8) se reproduiront dans le même ordre. Les \(n\) quantités (8) seront donc les seules de la série (5) qui soient différentes entre elles.

Cela posé, si \(\mu>n\), soit \(x_2\) une autre racine de l'équation proposée, qui n'est pas contenue dans la suite (8), il suit du théorème I que toutes les quantités
\[x_2, \theta x_2, \theta^2x_2, \ldots \theta^{n-1}x_2, \ldots\tag{9}\]
seront également des racines de l'équation proposée. Or je dis que cette \NFolio{I}{482}suite ne contiendra que \(n\) quantités différentes entre elles et des quantités (8). En effet, ayant \(\theta^nx_1-x_1=0\), on aura en vertu du théorème I, \(\theta^nx_2=x_2\), et par suite
\[\theta^{n+k}x_2=\theta^kx_2.\]
Donc les seules quantités de la série (9) qui \emph{puissent} être différentes entre elles, seront les \(n\) premières
\[x_2, \theta x_2, \theta^2x_2, \ldots \theta^{n-1}x_2.\tag{10}\]
Or celles-ci seront nécessairement différentes entre elles et des quantités (8). En effet, si l'on avait
\[\theta^mx_2=\theta^\nu x_2,\]
où \(m\) et \(\nu\) sont moindres que \(n\), il en résulterait \(\theta^mx_1=\theta^\nu x_1\), ce qui est impossible, car toutes les quantités (8) sont différentes entre elles. Si au contraire on avait
\[\theta^mx_2=\theta^\nu x_1,\]
il en résulterait
\[\theta^{n-m}\theta^\nu x_1=\theta^{n-m}\theta^mx_2=\theta^{n-m+m}x_2=\theta^nx_2=x_2,\]
donc
\[x_2=\theta^{n-m+\nu}x_1,\]
c'est-à-dire que la racine \(x_2\) serait contenue dans la série (8), ce qui est contre l'hypothèse.

Le nombre des racines contenues dans (8) et (10) est \(2n\), donc \(\mu\) sera ou égal à \(2n\), ou plus grand que ce nombre.

Soit dans le dernier cas \(x_3\) une racine différente des racines (8) et (10), on aura une nouvelle série de racines
\[x_3, \theta x_3, \theta^2x_3, \ldots \theta^{n-1}x_3, \ldots,\]
et l'on démontrera, précisément de la même manière, que les \(n\) premières de ces racines sont différentes entre elles et des racines (8) et (10).

En continuant ce procédé jusqu'à ce que toutes les racines de l'équation \(\varphi x=0\) soient épuisées, on verra que les \(\mu\) racines de cette équation seront partagées en plusieurs groupes, composés de \(n\) termes; donc \(\mu\) sera divisible par \(n\), et en nommant \(m\) le nombre des groupes, on aura
\[\mu=m.n.\tag{11}\]

Les racines elles-mêmes seront \NFolio{I}{483}\[\left\{\begin{aligned} &x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1, \\ &x_2, \theta x_2, \theta^2x_2, \ldots \theta^{n-1}x_2, \\ &x_3, \theta x_3, \theta^2x_3, \ldots \theta^{n-1}x_3, \\ &\Dots \\ &x_m, \theta x_m, \theta^2x_m, \ldots \theta^{n-1}x_m. \end{aligned}\right.\tag{12}\]
Si \(m=1\), on aura \(n=\mu\), et les \(\mu\) racines de l'équation \(\varphi x=0\) seront exprimées par
\[x_1, \theta x_1, \theta^2x_1, \ldots \theta^{\mu-1}x_1.\tag{13}\]
Dans ce cas l'équation \(\varphi x=0\) est résoluble algébriquement, comme on le verra dans la suite. Mais la même chose n'aura pas toujours lieu lorsque \(m\) est plus grand que l'unité. On pourra seulement réduire la résolution de l'équation \(\varphi x=0\) à celle d'une équation du \(n\)\textsuperscript{ième} degré, dont les coefficiens dépendront d'une équation du \(m\)\textsuperscript{ième} degré; c'est ce que nous allons démontrer dans le paragraphe suivant.

\Head{\SecMark{I-25-s28}{§ 2.}§ 2.}
Considérons un quelconque des groupes (12), par exemple le premier, et faisons
\[\left\{\begin{aligned} &(x-x_1)(x-\theta x_1)(x-\theta^2x_1)\ldots(x-\theta^{n-1}x_1) \\ &\quad =x^n+A_1'x^{n-1}+A_1''x^{n-2}+\cdots+A_1^{(n-1)}x+A_1^{(n)}=0; \end{aligned}\right.\tag{14}\]
les racines de cette équation seront
\[x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1,\]
et les coefficiens \(A_1', A_1'', \ldots A_1^{(n)}\) seront des fonctions rationnelles et symétriques de ces quantités. Nous allons voir qu'on peut faire dépendre la détermination de ces coefficiens de la résolution d'une seule équation du degré \(m\).

Pour le montrer, considérons en général une fonction quelconque rationnelle et symétrique de \(x_1,\penalty300 \theta x_1,\penalty300 \theta^2x_1,\penalty300 \ldots \theta^{n-1}x_1\), et soit
\[y_1=f(x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1)\tag{15}\]
cette fonction.

En mettant au lieu de \(x_1\) successivement \(x_2, x_3, \ldots x_m\), la fonction \(y_1\) \NFolio{I}{484}prendra \(m\) valeurs différentes, que nous désignerons par \(y_1,\penalty300 y_2,\penalty300 y_3,\penalty300 \ldots y_m\). Cela posé, si l'on forme une équation du degré \(m\):
\[y^m+p_1y^{m-1}+p_2y^{m-2}+\cdots+p_{m-1}y+p_m=0,\tag{16}\]
dont les racines soient \(y_1,\penalty300 y_2,\penalty300 y_3,\penalty300 \ldots y_m\), je dis que les coefficiens de cette équation pourront être exprimés rationnellement par les quantités connues, qu'on suppose contenues dans l'équation proposée.

Les quantités \(\theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1\) étant des fonctions rationnelles de \(x_1\), la fonction \(y_1\) le sera également. Soit
\[\left\{\begin{gathered} y_1=Fx_1, \\ \text{nous aurons aussi} \\ y_2=Fx_2, \quad y_3=Fx_3, \ldots y_m=Fx_m. \end{gathered}\right.\tag{17}\]

En mettant dans l'équation (15) successivement \(\theta x_1,\penalty300 \theta^2x_1,\penalty300 \theta^3x_1,\penalty300 \ldots \theta^{n-1}x_1\) au lieu de \(x_1\), et en remarquant que \(\theta^nx_1=x_1\), \(\theta^{n+1}x_1=\theta x_1\), \(\theta^{n+2}x_1=\theta^2x_1\) etc., il est clair que la fonction \(y_1\) ne change pas de valeur; on aura donc
\[y_1=Fx_1=F(\theta x_1)=F(\theta^2x_1)=\cdots=F(\theta^{n-1}x_1).\]
De même
\[\begin{aligned} &y_2=Fx_2=F(\theta x_2)=F(\theta^2x_2)=\cdots=F(\theta^{n-1}x_2), \\ &\Dots \\ &y_m=Fx_m=F(\theta x_m)=F(\theta^2x_m)=\cdots=F(\theta^{n-1}x_m). \end{aligned}\]

En élevant chaque membre de ces équations à la \(\nu\)\textsuperscript{ième} puissance, on en tire
\[\left\{\begin{aligned} &y_1^\nu=\frac{1}{n}\cdot[(Fx_1)^\nu+(F\theta x_1)^\nu+\cdots+(F\theta^{n-1}x_1)^\nu], \\ &y_2^\nu=\frac{1}{n}\cdot[(Fx_2)^\nu+(F\theta x_2)^\nu+\cdots+(F\theta^{n-1}x_2)^\nu], \\ &\Dots \\ &y_m^\nu=\frac{1}{n}\cdot[(Fx_m)^\nu+(F\theta x_m)^\nu+\cdots+(F\theta^{n-1}x_m)^\nu]. \end{aligned}\right.\tag{18}\]

En ajoutant ces dernières équations, on aura la valeur de
\[y_1^\nu+y_2^\nu+y_3^\nu+\cdots+y_m^\nu\] \NFolio{I}{485}exprimée en fonction \emph{rationnelle} et \emph{symétrique} de toutes les racines de l'équation \(\varphi x=0\), savoir:
\[y_1^\nu+y_2^\nu+y_3^\nu+\cdots+y_m^\nu=\frac{1}{n}\sum(Fx)^\nu.\tag{19}\]

Le second membre de cette équation peut être exprimé rationnellement par les coefficiens de \(\varphi x\) et \(\theta x\), c'est-à-dire par des quantités connues. Donc en faisant
\[r_\nu=y_1^\nu+y_2^\nu+y_3^\nu+\cdots+y_m^\nu,\tag{20}\]
on aura la valeur de \(r_\nu\), pour une valeur quelconque entière de \(\nu\). Or, connaissant \(r_1, r_2, \ldots r_m\), on en pourra tirer rationnellement la valeur de toute fonction symétrique des quantités \(y_1, y_2, \ldots y_m\). On pourra donc trouver de cette manière tous les coefficiens de l'équation (16), et par conséquent déterminer toute fonction rationnelle et symétrique de \(x_1,\penalty300 \theta x_1,\penalty300 \theta^2x_1,\penalty300 \ldots \theta^{n-1}x_1\) à l'aide d'une équation du \(m\)\textsuperscript{ième} degré. Donc on aura de cette manière les coefficiens de l'équation (14), dont la résolution donnera ensuite la valeur de \(x_1\) etc.

On voit par là qu'on peut ramener la résolution de l'équation \(\varphi x=0\), qui est du degré \(\mu=m.n\), à celle d'un certain nombre d'équations du degré \(m\) et \(n\). Il suffit même, comme nous allons voir, de résoudre une seule équation du degré \(m\), et \(m\) équations du degré \(n\).

Soit \(\psi x_1\) l'un quelconque des coefficiens \(A_1', A_1'', \ldots A_1^{(n)}\); faisons
\[t_\nu=y_1^\nu.\psi x_1+y_2^\nu.\psi x_2+y_3^\nu.\psi x_3+\cdots+y_m^\nu.\psi x_m.\tag{21}\]
Puisque \(y_1^\nu\psi x_1\) est une fonction symétrique des quantités \(x_1, \theta x_1, \ldots \theta^{n-1}x_1\), on aura, en remarquant que \(\theta^nx_1=x_1\), \(\theta^{n+1}x_1=\theta x_1\) etc.
\[y_1^\nu\psi x_1=(Fx_1)^\nu.\psi x_1=(F\theta x_1)^\nu.\psi\theta x_1=\cdots=(F\theta^{n-1}x_1)^\nu.\psi\theta^{n-1}x_1,\]
donc:
\[y_1^\nu\psi x_1=\frac{1}{n}\cdot[(Fx_1)^\nu\psi x_1+(F\theta x_1)^\nu\psi\theta x_1+\cdots+(F\theta^{n-1}x_1)^\nu\psi\theta^{n-1}x_1].\]
On aura de semblables expressions pour \(y_2^\nu\psi x_2, y_3^\nu\psi x_3, \ldots y_m^\nu\psi x_m\), en mettant \(x_2, x_3, \ldots x_m\) à la place de \(x_1\). En substituant ces valeurs, on voit que \(t_\nu\) deviendra une fonction \emph{rationnelle} et \emph{symétrique} de toutes les racines de l'équation \(\varphi x=0\). En effet, on aura
\[t_\nu=\frac{1}{n}\sum(Fx)^\nu\psi x.\tag{22}\] \NFolio{I}{486}Donc on peut exprimer \(t_\nu\) rationnellement par des quantités connues.

Cela posé, en faisant \(\nu=0,\penalty300 1,\penalty300 2,\penalty300 3,\penalty300 \ldots m-1\), la formule (21) donnera
\[\begin{aligned} &\psi x_1+\psi x_2+\cdots+\psi x_m=t_0, \\ &y_1\psi x_1+y_2\psi x_2+\cdots+y_m\psi x_m=t_1, \\ &y_1^2\psi x_1+y_2^2\psi x_2+\cdots+y_m^2\psi x_m=t_2, \\ &\Dots \\ &y_1^{m-1}\psi x_1+y_2^{m-1}\psi x_2+\cdots+y_m^{m-1}\psi x_m=t_{m-1}. \end{aligned}\]
On tirera aisément de ces équations, linéaires par rapport à \(\psi x_1, \psi x_2, \ldots \psi x_m\), les valeurs de ces quantités en fonction rationnelle de \(y_1,\penalty300 y_2,\penalty300 y_3,\penalty300 \ldots y_m\). En effet, en faisant
\[\begin{aligned} &(y-y_2)(y-y_3)\ldots(y-y_m) \\ &\quad =y^{m-1}+R_{m-2}y^{m-2}+R_{m-3}y^{m-3}+\cdots+R_1y+R_0, \end{aligned}\tag{23}\]
on aura
\[\psi x_1=\frac{t_0R_0+t_1R_1+t_2R_2+\cdots+t_{m-2}R_{m-2}+t_{m-1}}{R_0+R_1y_1+R_2y_1^2+\cdots+R_{m-2}y_1^{m-2}+y_1^{m-1}}.\tag{24}\]

Les quantités \(R_0, R_1, \ldots R_{m-2}\) sont des fonctions rationnelles de \(y_2,\penalty300 y_3,\penalty300 y_4,\penalty300 \ldots y_m\), mais on peut les exprimer par \(y_1\) seul. En effet, en multipliant l'équation (23) par \(y-y_1\), on aura
\[\begin{aligned} (y-y_1)(y-y_2)\ldots(y-y_m)&=y^m+p_1y^{m-1}+p_2y^{m-2}+\cdots+p_{m-1}y+p_m \\ &=y^m+(R_{m-2}-y_1)y^{m-1}+(R_{m-3}-y_1R_{m-2})y^{m-2}+\cdots, \end{aligned}\]
d'où l'on tirera, en comparant les puissances égales de \(y\):
\[\left\{\begin{aligned} &R_{m-2}=y_1+p_1, \\ &R_{m-3}=y_1R_{m-2}+p_2=y_1^2+p_1y_1+p_2, \\ &R_{m-4}=y_1R_{m-3}+p_3=y_1^3+p_1y_1^2+p_2y_1+p_3, \\ &\Dots \\ &R_0=y_1^{m-1}+p_1y_1^{m-2}+p_2y_1^{m-3}+\cdots+p_{m-1}. \end{aligned}\right.\tag{25}\]
En substituant ces valeurs, l'expression de \(\psi x_1\) deviendra une fonction rationnelle de \(y_1\) et de quantités connues, et l'on voit qu'il est toujours possible de trouver \(\psi x_1\) de cette manière, à condition que le dénominateur
\[R_0+R_1y_1+R_2y_1^2+\cdots+R_{m-2}y_1^{m-2}+y_1^{m-1}\] \NFolio{I}{487}ne sera pas zéro. Or on peut donner à la fonction \(y_1\) une infinité de formes qui rendront impossible cette équation. Par exemple en faisant
\[y_1=(\alpha-x_1)(\alpha-\theta x_1)(\alpha-\theta^2x_1)\cdots(\alpha-\theta^{n-1}x_1),\tag{26}\]
où \(\alpha\) est une indéterminée, le dénominateur dont il s'agit ne peut pas s'évanouir. En effet ce dénominateur étant la même chose que
\[(y_1-y_2)(y_1-y_3)\ldots(y_1-y_m),\]
on aurait, dans le cas où il etait\Sic{M0252} nul,
\[y_1=y_k,\]
c'est-à-dire
\[(\alpha-x_1)(\alpha-\theta x_1)\ldots(\alpha-\theta^{n-1}x_1)=(\alpha-x_k)(\alpha-\theta x_k)\ldots(\alpha-\theta^{n-1}x_k),\]
ce qui est impossible, car toutes les racines \(x_1,\penalty300 \theta x_1,\penalty300 \theta^2x_1,\penalty300 \ldots \theta^{n-1}x_1\) sont différentes de celles-ci: \(x_k,\penalty300 \theta x_k,\penalty300 \theta^2x_k,\penalty300 \ldots \theta^{n-1}x_k\).

Les coefficiens \(A_1', A_1'', \ldots A_1^{(n)}\) peuvent donc s'exprimer rationnellement par une même fonction \(y_1\), dont la détermination dépend d'une équation du degré \(m\).

Les racines de l'équation (14) sont
\[x_1, \theta x_1, \theta^2x_1\ldots \theta^{n-1}x_1.\]

En remplaçant dans les coefficiens \(A_1', A_1''\) etc. \(y_1\) par \(y_2, y_3, \ldots y_m\), on obtiendra \(m-1\) autres équations, dont les racines seront respectivement:
\[\begin{aligned} &x_2, \theta x_2, \ldots \theta^{n-1}x_2, \\ &x_3, \theta x_3, \ldots \theta^{n-1}x_3, \\ &\Dots \\ &x_m, \theta x_m, \ldots \theta^{n-1}x_m. \end{aligned}\]

\emph{Théorème} II. L'équation proposée \(\varphi x=0\) peut donc être décomposée en \(m\) équations du degré \(n\), dont les coefficiens sont respectivement des fonctions rationnelles d'une même racine d'une seule équation du degré \(m\).

Cette dernière équation n'est pas généralement résoluble algébriquement quand elle passe le quatrième degré, mais l'équation (14) et les autres semblables le sont toujours, en supposant connus les coefficiens \(A_1', A_1''\) etc., comme nous le verrons dans le paragraphe suivant.

\NFolio{I}{488}\Head{\SecMark{I-25-s46}{§ 3.}§ 3.}
Dans le paragraphe précédent nous avons considéré le cas où \(m\) est plus grand que l'unité. Maintenant nous allons nous occuper du cas où \(m=1\). Dans ce cas on aura \(\mu=n\), et les racines de l'équation \(\varphi x=0\) seront
\[x_1, \theta x_1, \theta^2x_1, \ldots \theta^{\mu-1}x_1.\tag{27}\]
Je dis que toute équation dont les racines peuvent être exprimées de cette manière est résoluble algébriquement.

Soit \(\alpha\) une racine quelconque de l'équation \(\alpha^\mu-1=0\), et faisons
\[\psi x=(x+\alpha\theta x+\alpha^2\theta^2x+\alpha^3\theta^3x+\cdots+\alpha^{\mu-1}\theta^{\mu-1}x)^\mu,\tag{28}\]
\(\psi x\) sera une fonction rationnelle de \(x\). Or cette fonction peut s'exprimer rationnellement par les coefficiens de \(\varphi x\) et \(\theta x\). En mettant \(\theta^mx\) au lieu de \(x\), on aura
\[\psi\theta^mx=(\theta^mx+\alpha\theta^{m+1}x+\cdots+\alpha^{\mu-m}\theta^\mu x+\alpha^{\mu-m+1}\theta^{\mu+1}x+\cdots+\alpha^{\mu-1}\theta^{\mu+m-1}x)^\mu;\]
maintenant on a
\[\theta^\mu x=x, \quad \theta^{\mu+1}x=\theta x, \ldots \theta^{\mu+m-1}x=\theta^{m-1}x,\]
donc
\[\begin{aligned} &\psi\theta^mx= \\ &\quad (\alpha^{\mu-m}x+\alpha^{\mu-m+1}\theta x+\cdots+\alpha^{\mu-1}\theta^{m-1}x+\theta^mx+\alpha\theta^{m+1}x+\cdots+\alpha^{\mu-m-1}\theta^{\mu-1}x)^\mu. \end{aligned}\]
Or \(\alpha^\mu=1\), donc
\[\begin{aligned} \psi\theta^mx&=[\alpha^{\mu-m}(x+\alpha\theta x+\alpha^2\theta^2x+\cdots+\alpha^{\mu-1}\theta^{\mu-1}x)]^\mu \\ &=\alpha^{\mu(\mu-m)}(x+\alpha\theta x+\cdots+\alpha^{\mu-1}\theta^{\mu-1}x)^\mu, \end{aligned}\]
donc, puisque \(\alpha^{\mu(\mu-m)}=1\), on voit que
\[\psi\theta^mx=\psi x.\]
En faisant \(m=0,\penalty300 1,\penalty300 2,\penalty300 3,\penalty300 \ldots \mu-1\), et en ajoutant ensuite, on trouvera
\[\psi x=\frac{1}{\mu}(\psi x+\psi\theta x+\psi\theta^2x+\cdots+\psi\theta^{\mu-1}x).\tag{29}\]
\(\psi x\) sera donc une fonction rationnelle et symétrique de toutes les racines de l'équation \(\varphi x=0\), et par conséquent on pourra l'exprimer rationnellement par des quantités connues.

\NFolio{I}{489}Soit \(\psi x=v\), on tire de l'équation (28)
\[\sqrt[\mu]{v}=x+\alpha\theta x+\alpha^2\theta^2x+\cdots+\alpha^{\mu-1}\theta^{\mu-1}x.\tag{30}\]
Cela posé, désignons les \(\mu\) racines de l'équation
\[\alpha^\mu-1=0\]
par
\[1, \alpha_1, \alpha_2, \alpha_3, \ldots \alpha_{\mu-1},\tag{31}\]
et les valeurs correspondantes de \(v\) par
\[v_0, v_1, v_2, v_3, \ldots v_{\mu-1},\tag{32}\]
l'équation (30) donnera, en mettant à la place de \(\alpha\) successivement \(1,\penalty300 \alpha_1,\penalty300 \alpha_2,\penalty300 \alpha_3,\penalty300 \ldots \alpha_{\mu-1}\):
\[\left\{\begin{aligned} \sqrt[\mu]{v_0}&=x+\theta x+\theta^2x+\cdots+\theta^{\mu-1}x, \\ \sqrt[\mu]{v_1}&=x+\alpha_1\theta x+\alpha_1^2\theta^2x+\cdots+\alpha_1^{\mu-1}\theta^{\mu-1}x, \\ \sqrt[\mu]{v_2}&=x+\alpha_2\theta x+\alpha_2^2\theta^2x+\cdots+\alpha_2^{\mu-1}\theta^{\mu-1}x, \\ &\Dots \\ \sqrt[\mu]{v_{\mu-1}}&=x+\alpha_{\mu-1}\theta x+\alpha_{\mu-1}^2\theta^2x+\cdots+\alpha_{\mu-1}^{\mu-1}\theta^{\mu-1}x. \end{aligned}\right.\tag{33}\]
En ajoutant ces équations on aura
\[x=\frac{1}{\mu}\left[-A+\sqrt[\mu]{v_1}+\sqrt[\mu]{v_2}+\sqrt[\mu]{v_3}+\cdots+\sqrt[\mu]{v_{\mu-1}}\right],\tag{34}\]
où l'on a remplacé \(\sqrt[\mu]{v_0}\), qui est une quantité constante, par \(-A\).

On connaît par là la racine \(x\). Généralement on trouve la racine \(\theta^mx\) en multipliant la première des équations (33) par \(1\), la seconde par \(\alpha_1^{-m}\), la troisième par \(\alpha_2^{-m}\) etc., et en ajoutant; il viendra alors
\[\theta^mx=\frac{1}{\mu}\left[-A+\alpha_1^{-m}.\sqrt[\mu]{v_1}+\alpha_2^{-m}.\sqrt[\mu]{v_2}+\cdots+\alpha_{\mu-1}^{-m}.\sqrt[\mu]{v_{\mu-1}}\right].\tag{35}\]
En donnant à \(m\) les valeurs \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots \mu-1\), on aura la valeur de toutes les racines de l'équation.

L'expression précédente des racines contient généralement \(\mu-1\) radicaux différens de la forme \(\sqrt[\mu]{v}\). Elle aura donc \(\mu^{\mu-1}\) valeurs, tandis que la \NFolio{I}{490}racine de l'équation \(\varphi x=0\) n'en a que \(\mu\). Mais on peut donner à l'expression des racines une autre forme, qui n'est pas sujette à cette difficulté. En effet, lorsque la valeur de \(\sqrt[\mu]{v_1}\) est fixée, celle des autres radicaux le sera également, comme nous allons le voir.

Quel que soit le nombre \(\mu\), premier ou non, on peut toujours trouver une racine \(\alpha\) de l'équation \(\alpha^\mu-1=0\), telle que les racines
\[\alpha_1, \alpha_2, \alpha_3, \ldots \alpha_{\mu-1}\]
puissent être représentées par
\[\alpha, \alpha^2, \alpha^3, \ldots \alpha^{\mu-1}.\tag{36}\]
Cela posé, on aura
\[\left\{\begin{aligned} \sqrt[\mu]{v_k}&=x+\alpha^k.\theta x+\alpha^{2k}\theta^2x+\cdots+\alpha^{(\mu-1)k}.\theta^{\mu-1}x, \\ \sqrt[\mu]{v_1}&=x+\alpha.\theta x+\alpha^2\theta^2x+\cdots+\alpha^{\mu-1}.\theta^{\mu-1}x, \end{aligned}\right.\tag{37}\]
d'où l'on tire
\[\left\{\begin{aligned} \sqrt[\mu]{v_k}.(\sqrt[\mu]{v_1})^{\mu-k}&=(x+\alpha^k\theta x+\alpha^{2k}\theta^2x+\cdots+\alpha^{(\mu-1)k}\theta^{\mu-1}x) \\ &\times(x+\alpha\theta x+\alpha^2\theta^2x+\cdots+\alpha^{\mu-1}\theta^{\mu-1}x)^{\mu-k}. \end{aligned}\right.\tag{38}\]
Le second membre de cette équation est une fonction rationnelle de \(x\), qui ne changera pas de valeur en mettant au lieu de \(x\) une autre racine quelconque \(\theta^mx\), comme on le verra aisément, en faisant cette substitution et en ayant égard à l'équation \(\theta^{\mu+\nu}x=\theta^\nu x\). En désignant donc la fonction dont il s'agit par \(\psi x\), on aura
\[\sqrt[\mu]{v_k}.(\sqrt[\mu]{v_1})^{\mu-k}=\psi x=\psi\theta x=\psi\theta^2x=\cdots=\psi\theta^{\mu-1}x,\]
d'où
\[\sqrt[\mu]{v_k}.(\sqrt[\mu]{v_1})^{\mu-k}=\frac{1}{\mu}(\psi x+\psi\theta x+\psi\theta^2x+\cdots+\psi\theta^{\mu-1}x).\tag{39}\]
Le second membre de cette équation est une fonction rationnelle et symétrique des racines, donc on peut l'exprimer en quantités connues. En le désignant par \(a_k\), on aura
\[\sqrt[\mu]{v_k}(\sqrt[\mu]{v_1})^{\mu-k}=a_k,\tag{40}\]
d'où \NFolio{I}{491}\[\sqrt[\mu]{v_k}=\frac{a_k}{v_1}(\sqrt[\mu]{v_1})^k.\tag{41}\]
A l'aide de cette formule l'expression de la racine \(x\) deviendra
\[x=\frac{1}{\mu}\left(-A+\sqrt[\mu]{v_1}+\frac{a_2}{v_1}(\sqrt[\mu]{v_1})^2+\frac{a_3}{v_1}(\sqrt[\mu]{v_1})^3+\cdots+\frac{a_{\mu-1}}{v_1}(\sqrt[\mu]{v_1})^{\mu-1}\right).\tag{42}\]
Cette expression de \(x\) n'a que \(\mu\) valeurs différentes, qu'on obtiendra en mettant au lieu de \(\sqrt[\mu]{v_1}\) les \(\mu\) valeurs:
\[\sqrt[\mu]{v_1}, \alpha\sqrt[\mu]{v_1}, \alpha^2\sqrt[\mu]{v_1}, \ldots \alpha^{\mu-1}\sqrt[\mu]{v_1}.\]

La méthode que nous avons suivie précédemment pour résoudre l'équation \(\varphi x=0\) est au fond la même que celle dont s'est servi M. \emph{Gauss} dans ses „Disquisitiones arithmeticae“ art. 359 et suiv. pour résoudre une certaine classe d'équations, auxquelles il était parvenu dans ses recherches sur l'équation \(x^n-1=0\). Ces équations ont la même propriété que notre équation \(\varphi x=0\); savoir que toutes ses racines peuvent être représentées par
\[x, \theta x, \theta^2x, \ldots \theta^{\mu-1}x,\]
\(\theta x\) étant une fonction rationnelle.

En vertu de ce qui précède nous pourrons énoncer le théorème suivant:

\emph{Théorème} III. Si les racines d'une équation algébrique peuvent être représentées par
\[x, \theta x, \theta^2x, \ldots \theta^{\mu-1}x,\]
où \(\theta^\mu x=x\), et où \(\theta x\) désigne une fonction rationnelle de \(x\) et de quantités connues, cette équation sera toujours résoluble algébriquement.

On en tire le suivant, comme corollaire:

\emph{Théorème} IV. Si deux racines d'une équation \emph{irréductible}, dont le degré est un nombre \emph{premier}, sont tellement liées entre elles, qu'on puisse exprimer l'une \emph{rationnellement} par l'autre, cette équation sera résoluble algébriquement.

En effet cela suit immédiatement de l'équation (11)
\[\mu=m.n;\]
car on doit avoir \(m=1\), si \(\mu\) est un nombre premier; et par conséquent les racines s'expriment par \(x,\penalty300 \theta x,\penalty300 \theta^2x,\penalty300 \ldots \theta^{\mu-1}x\).

\NFolio{I}{492}Dans le cas où toutes les quantités connues de \(\varphi x\) et \(\theta x\) sont \emph{réelles}, les racines de l'équation \(\varphi x=0\) jouiront d'une propriété remarquable, que nous allons démontrer.

Par ce qui précède on voit que \(a_{\mu-1}\) peut être exprimée rationnellement par les coefficiens de \(\varphi x\) et \(\theta x\), et par \(\alpha\). Donc si ces coefficiens sont réels, \(a_{\mu-1}\) doit avoir la forme
\[a_{\mu-1}=a+b\sqrt{-1},\]
où \(\sqrt{-1}\) n'entre qu'à cause de la quantité \(\alpha\), qui en général est imaginaire, et qui généralement peut avoir la valeur
\[\alpha=\cos\frac{2\pi}{\mu}+\sqrt{-1}.\sin\frac{2\pi}{\mu}.\]

En changeant donc dans \(\alpha\) le signe de \(\sqrt{-1}\) et désignant par \(a'_{\mu-1}\) la valeur correspondante de \(a_{\mu-1}\), on aura
\[a'_{\mu-1}=a-b\sqrt{-1}.\]
Or d'après la formule (40), il est évident que \(a'_{\mu-1}=a_{\mu-1}\); donc \(b=0\) et
\[a_{\mu-1}=a.\tag{43}\]

Donc \(a_{\mu-1}\) a toujours une valeur réelle. On démontrera de la même manière que
\[v_1=c+d\sqrt{-1} \quad\text{et}\quad v_{\mu-1}=c-d\sqrt{-1},\]
où \(c\) et \(d\) sont réels.

Donc
\[\begin{aligned} v_1+v_{\mu-1}&=2c, \\ v_1v_{\mu-1}&=a^\mu. \end{aligned}\]
De là on tire
\[v_1=c+\sqrt{-1}.\sqrt{a^\mu-c^2},\tag{44}\]
et par suite \(\sqrt{a^\mu-c^2}=d\); d'où l'on voit que \(\sqrt{a^\mu-c^2}\) a toujours une valeur réelle.

Cela posé, on peut faire
\[c=(\sqrt{\varrho})^\mu\cos\delta, \quad \sqrt{a^\mu-c^2}=(\sqrt{\varrho})^\mu\sin\delta,\tag{45}\]
où \(\varrho\) est une quantité positive.

On en tire
\[c^2+(\sqrt{a^\mu-c^2})^2=(\sqrt{\varrho})^{2\mu},\] \NFolio{I}{493}c'est-à-dire:
\[a^\mu=\varrho^\mu;\tag{46}\]
par conséquent \(\varrho\) sera égal à la valeur numérique de \(a\). On voit en outre que \(a\) est toujours positif, si \(\mu\) est un nombre impair.

Connaissant \(\varrho\) et \(\delta\), on aura
\[v_1=(\sqrt{\varrho})^\mu.(\cos\delta+\sqrt{-1}.\sin\delta)\]
et par suite
\[\sqrt[\mu]{v_1}=\sqrt{\varrho}.\left[\cos\left(\frac{\delta+2m\pi}{\mu}\right)+\sqrt{-1}.\sin\left(\frac{\delta+2m\pi}{\mu}\right)\right].\]

En substituant cette valeur de \(\sqrt[\mu]{v_1}\) dans l'expression de \(x\) (42), elle prendra la forme:
\[\begin{aligned} x=\frac{1}{\mu}&\left[-A+\sqrt{\varrho}.\left(\cos\frac{\delta+2m\pi}{\mu}+\sqrt{-1}.\sin\frac{\delta+2m\pi}{\mu}\right)\right. \\ &+(f+g\sqrt{-1})\left(\cos\frac{2(\delta+2m\pi)}{\mu}+\sqrt{-1}.\sin\frac{2(\delta+2m\pi)}{\mu}\right) \\ &+(F+G\sqrt{-1})\sqrt{\varrho}.\left(\cos\frac{3(\delta+2m\pi)}{\mu}+\sqrt{-1}.\sin\frac{3(\delta+2m\pi)}{\mu}\right) \\ &+(f_1+g_1\sqrt{-1})\left(\cos\frac{4(\delta+2m\pi)}{\mu}+\sqrt{-1}.\sin\frac{4(\delta+2m\pi)}{\mu}\right) \\ &\left.+\Dots\vphantom{\frac{1}{\mu}}\right], \end{aligned}\tag{47}\]
où \(\varrho,\penalty300 A,\penalty300 f,\penalty300 g,\penalty300 F,\penalty300 G\) etc., sont des fonctions rationnelles de \(\cos\frac{2\pi}{\mu}\), \(\sin\frac{2\pi}{\mu}\) et des coefficiens de \(\varphi x\) et \(\theta x\). On aura toutes les racines, en donnant à \(m\) les valeurs \(0,\penalty300 1,\penalty300 2,\penalty300 3,\penalty300 \ldots \mu-1\).

L'expression précédente de \(x\) fournit ce résultat:

\emph{Théorème} V. Pour résoudre l'équation \(\varphi x=0\), il suffit:

1) de diviser la circonférence entière du cercle en \(\mu\) parties égales,

2) de diviser un angle \(\delta\), qu'on peut construire ensuite, en \(\mu\) parties égales,

3) d'extraire la racine carrée d'une seule quantité \(\varrho\).

Ce théorème n'est que l'extension d'un théorème semblable, que M. \emph{Gauss} donne sans démonstration dans l'ouvrage cité plus haut, art. 360.

Il est encore à remarquer que les racines de l'équation \(\varphi x=0\) sont \NFolio{I}{494}ou toutes réelles ou toutes imaginaires. En effet si une racine \(x\) est réelle, les autres le sont également, comme le font voir les expressions
\[\theta x, \theta^2x, \ldots \theta^{\mu-1}x,\]
qui ne contiennent que des quantités réelles. Si au contraire \(x\) est imaginaire, les autres racines le sont aussi, car si par exemple \(\theta^mx\) était réelle, \(\theta^{\mu-m}(\theta^mx)=\theta^\mu x=x\), le serait également, contre l'hypothèse. Dans le premier cas \(a\) sera positif et dans le second négatif. Si \(\mu\) est un nombre impair, toutes les racines seront réelles.

La méthode que nous avons donnée dans ce paragraphe, pour résoudre l'équation \(\varphi x=0\), est applicable dans tous les cas, le nombre \(\mu\) étant premier ou non; mais si \(\mu\) est un nombre composé, il existe encore une autre méthode qui donne lieu à quelques simplifications et que nous allons exposer en peu de mots.

Soit \(\mu=m.n\), les racines
\[x, \theta x, \theta^2x, \ldots \theta^{\mu-1}x\]
pourront être groupées de la manière suivante:
\[\begin{array}{rrrl} x, & \theta^mx, & \theta^{2m}x, & \ldots \theta^{(n-1)m}x, \\ \theta x, & \theta^{m+1}x, & \theta^{2m+1}x, & \ldots \theta^{(n-1)m+1}x, \\ \theta^2x, & \theta^{m+2}x, & \theta^{2m+2}x, & \ldots \theta^{(n-1)m+2}x, \\ \multicolumn{4}{c}{\Dots} \\ \theta^{m-1}x, & \theta^{2m-1}x, & \theta^{3m-1}x, & \ldots \theta^{mn-1}x. \end{array}\]

En faisant pour abréger:
\[\theta^mx=\theta_1x,\tag{48}\]
\[x=x_1, \quad \theta x=x_2, \quad \theta^2x=x_3, \ldots \theta^{m-1}x=x_m,\tag{49}\]
on peut écrire les racines comme il suit:
\[\left\{\begin{aligned} &1') \quad x_1, \theta_1x_1, \theta_1^2x_1, \ldots \theta_1^{n-1}x_1, \\ &2') \quad x_2, \theta_1x_2, \theta_1^2x_2, \ldots \theta_1^{n-1}x_2, \\ &\Dots \\ &m') \quad x_m, \theta_1x_m, \theta_1^2x_m, \ldots \theta_1^{n-1}x_m, \end{aligned}\right.\tag{50}\]

Donc en vertu de ce qu'on a vu (§ 2) on peut décomposer l'équation \(\varphi x=0\), qui est du degré \(m.n\), en \(m\) équations du degré \(n\), dont les coefficiens \NFolio{I}{495}dépendront d'une équation du degré \(m\). Les racines de ces \(m\) équations seront respectivement les racines \(1', 2', \ldots m'\).

Si \(n\) est un nombre composé \(m_1n_1\), on peut décomposer de la même manière chacune des équations du degré \(n\) en \(m_1\) équations du degré \(n_1\), dont les coefficiens dépendront d'une équation du degré \(m_1\). Si \(n_1\) est encore un nombre composé, on peut continuer la décomposition de la même manière.

\emph{Théorème} VI. En général, si l'on suppose
\[\mu=m_1.m_2.m_3\ldots m_n,\tag{51}\]
la résolution de l'équation proposée \(\varphi x=0\) sera ramenée à celle de \(n\) équations des degrés
\[m_1, m_2, m_3, \ldots m_n.\]

Il suffit même de connaître une seule racine de chacune de ces équations, car si l'on connaît une racine de l'équation proposée, on aura toutes les autres racines, exprimées en fonctions rationnelles de celle-ci.

La méthode précédente est au fond la même que celle donnée par M. \emph{Gauss} pour la réduction de l'équation à deux termes, \(x^\mu-1=0\).

Pour faire voir plus clairement la décomposition précédente de l'équation \(\varphi x=0\) en d'autres de degrés moins élevés, supposons par exemple \(\mu=30=5.3.2\).

Dans ce cas les racines seront
\[x, \theta x, \theta^2x, \ldots \theta^{29}x.\]

Nous formerons d'abord une équation du 6\textsuperscript{ième} degré, dont les racines seront
\[x, \theta^5x, \theta^{10}x, \theta^{15}x, \theta^{20}x, \theta^{25}x.\]
Soit \(R=0\) cette équation, on peut déterminer ses coefficiens, rationnellement, par une même quantité \(y\), qui sera racine d'une équation du cinquième degré: \(P=0\).

Le degré de l'équation \(R=0\) étant lui-même un nombre composé, nous formerons une équation du 3\textsuperscript{ième} degré: \(R_1=0\), dont les racines seront
\[x, \theta^{10}x, \theta^{20}x,\]
et dont les coefficiens sont des fonctions rationnelles de \(y\), et d'une même quantité \(z\), qui est racine d'une équation du second degré \(P_1=0\), dans laquelle les coefficiens sont exprimés rationnellement par \(y\).

\NFolio{I}{496}Voici le tableau des opérations:
\[\begin{aligned} &x^3+f(y,z).x^2+f_1(y,z).x+f_2(y,z)=0, \\ &z^2+fy.z+f_1y=0, \\ &y^5+A_1.y^4+A_2.y^3+A_3.y^2+A_4.y+A_5=0. \end{aligned}\]

On peut aussi commencer par une équation du 2\textsuperscript{ième} degré en \(x\), ou bien par une équation du 5\textsuperscript{ième} degré.

Reprenons l'équation générale \(\varphi x=0\). En supposant \(\mu=m.n\), on peut faire
\[x^n+fy.x^{n-1}+f_1y.x^{n-2}+\cdots=0,\tag{52}\]
où \(y\) est déterminé par une équation du \(m\)\textsuperscript{ième} degré:
\[y^m+A.y^{m-1}+\cdots=0,\tag{53}\]
dont tous les coefficiens sont exprimés rationnellement en quantités connues.

Cela posé, soient
\[\left\{\begin{aligned} &\quad \mu=m_1.m_2.m_3\ldots m_\omega \\ &\text{et} \\ &\quad \mu=m_1n_1, \quad \mu=m_2n_2; \ldots \mu=m_\omega n_\omega, \end{aligned}\right.\tag{54}\]
plusieurs manières de décomposer le nombre \(\mu\) en deux facteurs, on pourra décomposer l'équation proposée \(\varphi x=0\) en deux autres des \(\omega\) manières suivantes:
\[\left\{\begin{aligned} &F_1(x,y_1)=0, \text{ dont les racines seront } x, \theta^{m_1}x, \theta^{2m_1}x, \ldots \theta^{(n_1-1)m_1}x \\ &\text{et les coefficiens des fonctions rationnelles d'une quantité } y_1, \text{ racine} \\ &\text{d'une équation } f_1y_1=0, \text{ du degré } m_1. \end{aligned}\right.\tag{1}\]
\[\left\{\begin{aligned} &F_2(x,y_2)=0, \text{ dont les racines seront } x, \theta^{m_2}x, \theta^{2m_2}x, \ldots \theta^{(n_2-1)m_2}x \\ &\text{et les coefficiens des fonctions rationnelles d'une même quantité} \\ &y_2, \text{ racine d'une équation } f_2y_2=0, \text{ du degré } m_2. \end{aligned}\right.\tag{2}\]
\[\Dots\]
\[\left\{\begin{aligned} &F_\omega(x,y_\omega)=0, \text{ dont les racines seront } x, \theta^{m_\omega}x, \theta^{2m_\omega}x, \ldots \theta^{(n_\omega-1)m_\omega}x \\ &\text{et les coefficiens des fonctions rationnelles d'une même quantité} \\ &y_\omega, \text{ racine d'une équation } f_\omega y_\omega=0, \text{ du degré } m_\omega. \end{aligned}\right.\tag{\(\omega\)}\]

Supposons maintenant que \(m_1, m_2, \ldots m_\omega\) pris deux à deux, soient premiers entre eux, je dis qu'on pourra exprimer la valeur de \(x\) rationnellement \NFolio{I}{497}par les quantités \(y_1,\penalty300 y_2,\penalty300 y_3,\penalty300 \ldots y_\omega\). En effet, si \(m_1, m_2, \ldots m_\omega\) sont premiers entre eux, il est clair qu'il n'y a qu'une seule racine qui satisfasse à la fois à toutes les équations
\[F_1(x,y_1)=0, \quad F_2(x,y_2)=0, \ldots F_\omega(x,y_\omega)=0;\tag{55}\]
savoir la racine \(x\). Donc, suivant un théorème connu, on peut exprimer \(x\) rationnellement par les coefficiens de ces équations et conséquemment par les quantités \(y_1, y_2, \ldots y_\omega\).

La résolution de l'équation proposée est donc ramenée à celle de \(\omega\) équations: \(f_1y_1=0\); \(f_2y_2=0; \ldots f_\omega y_\omega=0\), qui sont respectivement des degrés: \(m_1, m_2, \ldots m_\omega\), et dont les coefficiens sont des fonctions rationnelles des coefficiens de \(\varphi x\) et \(\theta x\).

Si l'on veut que les équations
\[f_1y_1=0, \quad f_2y_2=0, \ldots f_\omega y_\omega=0\tag{56}\]
soient les moins élevées possibles, il faut choisir \(m_1, m_2, \ldots m_\omega\) tels, que ces nombres soient des puissances de nombres premiers. Par exemple si l'équation proposée \(\varphi x=0\) est du degré
\[\mu=\varepsilon_1^{\nu_1}.\varepsilon_2^{\nu_2}\ldots\varepsilon_\omega^{\nu_\omega},\tag{57}\]
où \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_\omega\) sont des nombres premiers différens, on aura
\[m_1=\varepsilon_1^{\nu_1}, \quad m_2=\varepsilon_2^{\nu_2}, \ldots m_\omega=\varepsilon_\omega^{\nu_\omega}.\tag{58}\]

L'équation proposée étant résoluble algébriquement, les équations (56) le seront aussi; car les racines de ces équations sont des fonctions rationnelles de \(x\). On peut aisément les résoudre de la manière suivante.

La quantité \(y\) est une fonction rationnelle et symétrique des racines de l'équation (52), c'est-à-dire de
\[x, \theta^mx, \theta^{2m}x, \ldots \theta^{(n-1)m}x.\tag{59}\]
Soit
\[y=Fx=f(x, \theta^mx, \theta^{2m}x, \ldots \theta^{(n-1)m}x),\tag{60}\]
les racines de l'équation (53) seront
\[Fx; \quad F(\theta x); \quad F(\theta^2x); \ldots F(\theta^{m-1}x);\tag{61}\]
or je dis que l'on peut exprimer ces racines de la manière suivante:
\[y, \lambda y, \lambda^2y, \ldots \lambda^{m-1}y,\tag{62}\] \NFolio{I}{498}où \(\lambda y\) est une fonction rationnelle de \(y\) et de quantités connues.

On aura
\[F(\theta x)=f[\theta x, \theta(\theta^mx), \theta(\theta^{2m}x), \ldots \theta(\theta^{(n-1)m}x)],\tag{63}\]
donc \(F(\theta x)\) sera, ainsi que \(Fx\), une fonction rationnelle et symétrique des racines \(x, \theta^mx, \ldots \theta^{(n-1)m}x\), donc on peut, par le procédé trouvé (24) exprimer \(F(\theta x)\) rationnellement par \(Fx\). Soit donc
\[F\theta x=\lambda Fx=\lambda y,\]
on aura, en remplaçant (en vertu du théorème I) \(x\) par \(\theta x, \theta^2x, \ldots \theta^{m-1}x\),
\[\begin{aligned} &F\theta^2x=\lambda F\theta x=\lambda^2y, \\ &F\theta^3x=\lambda F\theta^2x=\lambda^3y, \\ &\Dots \\ &F\theta^{m-1}x=\lambda F\theta^{m-2}x=\lambda^{m-1}y, \end{aligned}\]
c. q. f. d.

Maintenant les racines de l'équation (53) pouvant être représentées par
\[y, \lambda y, \lambda^2y, \ldots \lambda^{m-1}y,\]
on peut résoudre algébriquement cette équation de la même manière que l'équation \(\varphi x=0\). (Voyez le théorème III).

Si \(m\) est une puissance d'un nombre premier, \(m=\varepsilon^\nu\), on peut encore déterminer \(y\) à l'aide de \(\nu\) équations du degré \(\varepsilon\). (Voyez le théorème VI).

Si dans le théorème VI on suppose que \(\mu\) soit une puissance de \(2\), on aura, comme corollaire, le théorème suivant:

\emph{Théorème} VII. Si les racines d'une équation du degré \(2^\omega\) peuvent être représentées par
\[x, \theta x, \theta^2x, \ldots \theta^{2^\omega-1}x, \quad\text{où}\quad \theta^{2^\omega}x=x,\]
cette équation pourra être résolue à l'aide de l'extraction de \(\omega\) racines carrées.

Ce théorème, appliqué à l'équation \(\frac{x^{1+2^\omega}-1}{x-1}=0\), où \(1+2^\omega\) est un nombre premier, donne le théorème de M. \emph{Gauss} pour le cercle.

\NFolio{I}{499}\Head{\SecMark{I-25-s102}{§ 4. Des équations dont toutes les racines peuvent être exprimées rationnellement par l'une d'entre elles.}§ 4.}
\Head{\emph{Des équations dont toutes les racines peuvent être exprimées rationnellement par l'une d'entre elles.}}
Nous avons vu précédemment (théorème III) qu'une équation d'un degré quelconque, dont les racines peuvent être exprimées par
\[x, \theta x, \theta^2x, \ldots \theta^{\mu-1}x\]
est toujours résoluble algébriquement. Dans ce cas toutes les racines sont exprimées rationnellement par l'une d'entre elles; mais une équation dont les racines ont cette propriété, n'est pas toujours résoluble algébriquement; néanmoins, hors le cas considéré précédemment, il y a encore un autre, dans lequel cela a lieu. On aura le théorème suivant:

\emph{Théorème} VIII. Soit \(\chi x=0\) une équation algébrique quelconque dont toutes les racines peuvent être exprimées rationnellement par l'une d'entre elles, que nous désignerons par \(x\). Soient \(\theta x\) et \(\theta_1x\) deux autres racines quelconques, l'équation proposée séra\Sic{U0259} résoluble algébriquement, si l'on a \(\theta\theta_1x=\theta_1\theta x\).

La démonstration de ce théorème peut être réduite sur le champ à la théorie exposée § 2, comme nous allons le voir.

Si l'on connaît la racine \(x\), on en aura en même temps toutes les autres; il suffit donc de chercher la valeur de \(x\).

Si l'équation
\[\chi x=0\tag{64}\]
n'est pas irréductible, soit
\[\varphi x=0\tag{65}\]
l'équation la moins élevée à laquelle puisse satisfaire la racine \(x\), les coefficiens de cette équation ne contenant que des quantités connues. Alors les racines de l'équation \(\varphi x=0\) se trouveront parmi celles de l'équation \(\chi x=0\) (voyez le premier théorème), et par conséquent elles pourront s'exprimer rationnellement par l'une d'entre elles.

Cela posé, soit \(\theta x\) une racine différente de \(x\); en vertu de ce qu'on a vu dans le premier paragraphe, les racines de l'équation \(\varphi x=0\) pourront être exprimées comme il suit: \NFolio{I}{500}\[\begin{aligned} &x, \theta x, \theta^2x, \ldots \theta^{n-1}x, \\ &x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1, \\ &\Dots \\ &x_{m-1}, \theta x_{m-1}, \theta^2x_{m-1}, \ldots \theta^{n-1}x_{m-1}, \end{aligned}\]
et en formant l'équation
\[x^n+A'x^{n-1}+A''x^{n-2}+A'''x^{n-3}+\cdots+A^{(n-1)}x+A^{(n)}=0,\tag{66}\]
dont les racines sont \(x,\penalty300 \theta x,\penalty300 \theta^2x,\penalty300 \ldots \theta^{n-1}x\), les coefficiens \(A', A'', \ldots A^{(n)}\) pourront être exprimés rationnellement par une même quantité \(y\), qui sera racine d'une équation irréductible\Fn{On démontrera aisément que cette équation ne pourra être réductible. Soit \(R=0\) l'équation irréductible en \(y\), et \(\nu\) son degré. En éliminant \(y\), on aura une équation en \(x\) du degré \(n\nu\); donc \(n\nu\geqq\mu\). Mais on a \[\mu=m.n,\] donc \[\nu\geqq m,\] ce qui est impossible, car \(\nu\) est moindre que \(m\).}:
\[y^m+p_1y^{m-1}+p_2y^{m-2}+\cdots+p_{m-1}y+p_m=0,\tag{67}\]
dont les coefficiens sont des quantités connues (voyez § 2).

La détermination de \(x\) peut s'effectuer à l'aide des deux équations (66) et (67). La première de ces équations est résoluble algébriquement, en supposant connus les coefficiens, c'est-à-dire la quantité \(y\) (voyez le théorème III). Quant à l'équation en \(y\), nous allons démontrer que ses racines ont la même propriété que celles de l'équation proposée \(\varphi x=0\), savoir d'être exprimables rationnellement par l'une d'entre elles.

La quantité \(y\) est (voy. 15) une certaine fonction rationnelle et symétrique des racines \(x,\penalty300 \theta x,\penalty300 \theta^2x,\penalty300 \ldots \theta^{n-1}x\). En faisant
\[\left\{\begin{gathered} y=f(x, \theta x, \theta^2x, \ldots \theta^{n-1}x), \\ \text{les autres racines de l'équation (67) seront} \\ y_1=f(x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1), \\ \Dots \\ y_{m-1}=f(x_{m-1}, \theta x_{m-1}, \theta^2x_{m-1}, \ldots \theta^{n-1}x_{m-1}). \end{gathered}\right.\tag{68}\] \NFolio{I}{501}Maintenant, dans le cas que nous considérons, \(x_1, \ldots x_{m-1}\) sont des fonctions rationnelles de la racine \(x\). Faisons par conséquent
\[x_1=\theta_1x, \quad x_2=\theta_2x, \ldots x_{m-1}=\theta_{m-1}x,\]
les racines de l'équation (67) auront la forme:
\[y_1=f(\theta_1x, \theta\theta_1x, \theta^2\theta_1x, \ldots \theta^{n-1}\theta_1x).\]
D'après l'hypothèse les fonctions \(\theta\) et \(\theta_1\) ont la propriété que
\[\theta\theta_1x=\theta_1\theta x,\]
équation qui, en vertu du théorème I, aura lieu en substituant à la place de \(x\) une autre racine quelconque de l'équation \(\varphi x=0\). On en tire successivement
\[\begin{aligned} &\theta^2\theta_1x=\theta\theta_1\theta x=\theta_1\theta^2x, \\ &\theta^3\theta_1x=\theta\theta_1\theta^2x=\theta_1\theta^3x, \\ &\Dots \\ &\theta^{n-1}\theta_1x=\theta\theta_1\theta^{n-2}x=\theta_1\theta^{n-1}x. \end{aligned}\]
L'expression de \(y_1\) deviendra par là
\[y_1=f(\theta_1x, \theta_1\theta x, \theta_1\theta^2x, \ldots \theta_1\theta^{n-1}x),\]
et l'on voit que \(y_1\), comme \(y\), est une fonction \emph{rationnelle} et \emph{symétrique} des racines
\[x, \theta x, \theta^2x, \ldots \theta^{n-1}x.\]
Donc (§ 2) on peut exprimer \(y_1\) rationnellement par \(y\) et des quantités connues. Le même raisonnement s'applique à toute autre racine de l'équation (67).

Soient maintenant \(\lambda y\), \(\lambda_1y\) deux racines quelconques, je dis qu'on aura
\[\lambda\lambda_1y=\lambda_1\lambda y.\]
En effet, ayant par exemple
\[\lambda y=f(\theta_1x, \theta\theta_1x, \ldots \theta^{n-1}\theta_1x),\]
si
\[y=f(x, \theta x, \ldots \theta^{n-1}x),\]
on aura, en mettant \(\theta_2x\) au lieu de \(x\),
\[\lambda y_2=f(\theta_1\theta_2x, \theta\theta_1\theta_2x, \ldots \theta^{n-1}\theta_1\theta_2x),\]
où \NFolio{I}{502}\[y_2=f(\theta_2x, \theta\theta_2x, \ldots \theta^{n-1}\theta_2x)=\lambda_1y;\]
donc
\[\lambda\lambda_1y=f(\theta_1\theta_2x, \theta\theta_1\theta_2x, \ldots \theta^{n-1}\theta_1\theta_2x)\]
et également
\[\lambda_1\lambda y=f(\theta_2\theta_1x, \theta\theta_2\theta_1x, \ldots \theta^{n-1}\theta_2\theta_1x),\]
donc, puisque \(\theta_1\theta_2x=\theta_2\theta_1x\),
\[\lambda\lambda_1y=\lambda_1\lambda y.\]

Les racines de l'équation (67) auront donc précisément la même propriété que celles de l'équation \(\varphi x=0\).

Cela posé, on peut appliquer à l'équation (67) le même procédé qu'à l'équation \(\varphi x=0\); c'est-à-dire que la détermination de \(y\) peut s'effectuer à l'aide de deux équations, dont l'une sera résoluble algébriquement et l'autre aura la propriété de l'équation \(\varphi x=0\). Donc le même procédé peut encore être appliqué à cette dernière équation. En continuant, il est clair que la détermination de \(x\) pourra s'effectuer à l'aide d'un certain nombre d'équations, qui seront toutes résolubles algébriquement. Donc enfin l'équation \(\varphi x=0\) sera résoluble à l'aide d'opérations algébriques, en supposant connues les quantités qui avec \(x\) composent les fonctions
\[\varphi x, \theta x, \theta_1x, \theta_2x, \ldots \theta_{m-1}x.\]

Il est clair que le degré de chacune des équations auxquelles se réduit la détermination de \(x\), sera un facteur du nombre \(\mu\) qui marque le degré de l'équation \(\varphi x=0\); et:

\emph{Théorème} IX. Si l'on désigne les degrés de ces équations respectivement par
\[n, n_1, n_2, \ldots n_\omega,\]
on aura
\[\mu=n.n_1.n_2, \Sic{M0264}\ldots n_\omega.\]

En rapprochant ce qui précède de ce qui a été exposé (§ 3), on aura le théorème suivant:

\emph{Théorème} X. En supposant le degré \(\mu\) de l'équation \(\varphi x=0\) décomposé comme il suit:
\[\mu=\varepsilon_1^{\nu_1}.\varepsilon_2^{\nu_2}.\varepsilon_3^{\nu_3}\ldots\varepsilon_\alpha^{\nu_\alpha},\tag{69}\]
où \(\varepsilon_1,\penalty300 \varepsilon_2,\penalty300 \varepsilon_3,\penalty300 \ldots \varepsilon_\alpha\) sont des nombres premiers, la détermination de \(x\) pourra s'effectuer à l'aide de la résolution de \(\nu_1\) équations du degré \(\varepsilon_1\), de \(\nu_2\) équations \NFolio{I}{503}du degré \(\varepsilon_2\), etc., et toutes ces équations seront résolubles algébriquement.

Dans le cas où \(\mu=2^\nu\), on peut trouver la valeur de \(x\) à l'aide de l'extraction de \(\nu\) racines carrées.

\Head{\SecMark{I-25-s120}{§ 5. Application aux fonctions circulaires.}§ 5.}
\Head{\emph{Application aux fonctions circulaires.}}
En désignant par \(a\) la quantité \(\frac{2\pi}{\mu}\), on sait qu'on peut trouver une équation algébrique du degré \(\mu\) dont les racines seront les \(\mu\) quantités
\[\cos a, \cos 2a, \cos 3a, \ldots \cos\mu a,\]
et dont les coefficiens seront des nombres rationnels. Cette équation sera
\[x^\mu-\frac{1}{4}\mu x^{\mu-2}+\frac{1}{16}\frac{\mu(\mu-3)}{1.2}\cdot x^{\mu-4}-\cdots=0.\tag{70}\]

Nous allons voir que cette équation a la même propriété que l'équation \(\chi x=0\), considérée dans le paragraphe précédent.

Soit \(\cos a=x\), on aura d'après une formule connue, quel que soit \(a\),
\[\cos ma=\theta(\cos a),\tag{71}\]
où \(\theta\) désigne une fonction entière. Donc \(\cos ma\), qui exprime une racine quelconque de l'équation (70), sera une fonction rationnelle de la racine \(x\). Soit \(\theta_1x\) une autre racine, je dis qu'on aura
\[\theta\theta_1x=\theta_1\theta x.\]
En effet, soit \(\theta_1x=\cos m'a\), la formule (71) donnera, en mettant \(m'a\) au lieu de \(a\),
\[\cos(mm'a)=\theta(\cos m'a)=\theta\theta_1x.\]
De la même manière on aura
\[\cos(m'ma)=\theta_1(\cos ma)=\theta_1\theta x,\]
donc
\[\theta\theta_1x=\theta_1\theta x.\]

Donc, suivant ce qu'on a vu dans le paragraphe précédent,
\[x \quad\text{ou}\quad \cos a=\cos\frac{2\pi}{\mu}\]
pourra être déterminé algébriquement. Cela est connu.

\NFolio{I}{504}Supposons maintenant que \(\mu\) soit un nombre premier \(2n+1\), les racines de l'équation (70) seront
\[\cos\frac{2\pi}{2n+1}, \quad \cos\frac{4\pi}{2n+1}, \cdots \cos\frac{4n\pi}{2n+1}, \quad \cos 2\pi.\]
La dernière racine \(\cos 2\pi\) est égale à l'unité; donc l'équation (70) est divisible par \(x-1\). Les autres racines seront toujous\Sic{M0266} égales entre elles par couples, car on a \(\cos\frac{2m\pi}{2n+1}=\cos\frac{(2n+1-m)2\pi}{2n+1}\), donc on peut trouver une équation dont les racines seront,
\[\cos\frac{2\pi}{2n+1}, \quad \cos\frac{4\pi}{2n+1}, \cdots \cos\frac{2n\pi}{2n+1}.\tag{72}\]
Cette équation sera
\[\begin{aligned} &x^n+\frac{1}{2}x^{n-1}-\frac{1}{4}(n-1)x^{n-2}-\frac{1}{8}(n-2)x^{n-3} \\ &\quad +\frac{1}{16}\frac{(n-2)(n-3)}{1.2}x^{n-4}+\frac{1}{32}\frac{(n-3)(n-4)}{1.2}x^{n-5}-\cdots=0. \end{aligned}\tag{73}\]
Cela posé, soit
\[\cos\frac{2\pi}{2n+1}=x=\cos a,\]
on aura d'après ce qui précède
\[\cos\frac{2m\pi}{2n+1}=\theta x=\cos ma.\]
L'équation (73) sera donc satisfaite par les racines
\[x, \theta x, \theta^2x, \theta^3x, \ldots\tag{74}\]
On a, quelle que soit la valeur de \(a\),
\[\theta(\cos a)=\cos ma.\]
De là on tire successivement:
\[\begin{aligned} &\theta^2(\cos a)=\theta(\cos ma)=\cos m^2a, \\ &\theta^3(\cos a)=\theta(\cos m^2a)=\cos m^3a, \\ &\Dots \\ &\theta^\mu(\cos a)=\theta(\cos m^{\mu-1}a)=\cos m^\mu a. \end{aligned}\]

Les racines (74) deviendront donc
\[\cos a, \cos ma, \cos m^2a, \cos m^3a, \ldots \cos m^\mu a, \ldots\tag{75}\]

\NFolio{I}{505}Cela posé, si \(m\) est une racine primitive pour le module \(2n+1\) (voyez \emph{Gauss} Disquis. arithm. art. 57), je dis que toutes les racines
\[\cos a, \cos ma, \cos m^2a, \ldots \cos m^{n-1}a\tag{76}\]
seront différentes entre elles. En effet si l'on avait
\[\cos m^\mu a=\cos m^\nu a,\]
où \(\mu\) et \(\nu\) sont moindres que \(n\), on en tirerait
\[m^\mu a=\pm m^\nu a+2k\pi,\]
où \(k\) est entier. Cela donne, en remettant pour \(a\) sa valeur \(\frac{2\pi}{2n+1}\),
\[m^\mu=\pm m^\nu+k(2n+1),\]
donc
\[m^\mu\mp m^\nu=m^\nu(m^{\mu-\nu}\mp1)=k(2n+1)\]
et par conséquent \(m^{2(\mu-\nu)}-1\) serait divisible par \(2n+1\), ce qui est impossible, car \(2(\mu-\nu)\) est moindre que \(2n\), et nous avons supposé que \(m\) est une racine primitive.

On aura encore
\[\cos m^na=\cos a,\]
car \(m^{2n}-1\) ou \((m^n-1)(m^n+1)\) est divisible par \(2n+1\), donc
\[m^n=-1+k(2n+1),\]
et par suite
\[\cos m^na=\cos(-a+k.2\pi)=\cos a.\]

Par là on voit que les \(n\) racines de l'équation (73) pourront s'exprimer par (76); c'est-à-dire par:
\[x, \theta x, \theta^2x, \theta^3x, \ldots \theta^{n-1}x, \quad\text{où}\quad \theta^nx=x.\]
Donc, en vertu du théorème III, cette équation sera résoluble algébriquement.

En faisant \(n=m_1.m_2\ldots m_\omega\), on peut diviser la circonférence entière du cercle en \(2n+1\) parties égales, à l'aide de \(\omega\) équations des degrés \(m_1,\penalty300 m_2,\penalty300 m_3,\penalty300 \ldots m_\omega\). Si les nombres \(m_1, m_2, \ldots m_\omega\) sont premiers entre eux, les coefficiens de ces équations seront des nombres rationnels.

En supposant \(n=2^\omega\), on aura le théorème connu sur les polygones réguliers qui peuvent être construits géométriquement.

En vertu du théorème V on voit que pour diviser la circonférence entière du cercle en \(2n+1\) parties égales, il suffit

\NFolio{I}{506}1) de diviser la circonférence entière du cercle en \(2n\) parties égales,

2) de diviser un arc, qu'on peut construire ensuite, en \(2n\) parties égales,

3) et d'extraire la racine carrée d'une seule quantité \(\varrho\).

M. \emph{Gauss} a énoncé ce théorème dans ses Disquis., et il ajoute que la quantité dont il faut extraire la racine, sera égale à \(2n+1\). C'est ce qu'on peut démontrer aisément comme il suit.

On a vu (40, 38, 46) que \(\varrho\) est la valeur numérique de la quantité
\[(x+\alpha\theta x+\alpha^2\theta^2x+\cdots+\alpha^{n-1}\theta^{n-1}x)(x+\alpha^{n-1}\theta x+\alpha^{n-2}\theta^2x+\cdots+\alpha\theta^{n-1}x),\]
où \(\alpha=\cos\frac{2\pi}{n}+\sqrt{-1}.\sin\frac{2\pi}{n}\). En substituant pour \(x, \theta x, \ldots\) leurs valeurs \(\cos a,\penalty300 \cos ma,\penalty300 \cos m^2a,\penalty300 \ldots\) on aura
\[\begin{aligned} \pm\varrho&=(\cos a+\alpha\cos ma+\alpha^2\cos m^2a+\cdots+\alpha^{n-1}\cos m^{n-1}a) \\ &\times(\cos a+\alpha^{n-1}\cos ma+\alpha^{n-2}\cos m^2a+\cdots+\alpha\cos m^{n-1}a). \end{aligned}\]
En développant et en mettant \(\pm\varrho\) sous la forme
\[\pm\varrho=t_0+t_1\alpha+t_2\alpha^2+\cdots+t_{n-1}\alpha^{n-1},\]
on trouvera facilement
\[\begin{aligned} t_\mu&=\cos a.\cos m^\mu a+\cos ma.\cos m^{\mu+1}a+\cdots+\cos m^{n-1-\mu}a.\cos m^{n-1}a \\ &+\cos m^{n-\mu}a.\cos a+\cos m^{n-\mu+1}a.\cos ma+\cdots+\cos m^{n-1}a.\cos m^{\mu-1}a. \end{aligned}\]
Maintenant on a
\[\cos m^\nu a.\cos m^{\mu+\nu}a=\frac{1}{2}\cos(m^{\mu+\nu}a+m^\nu a)+\frac{1}{2}\cos(m^{\mu+\nu}a-m^\nu a),\]
donc
\[\begin{aligned} t_\mu&=\frac{1}{2}[\cos(m^\mu+1)a+\cos(m^\mu+1)ma+\cdots+\cos(m^\mu+1)m^{n-1}a] \\ &+\frac{1}{2}[\cos(m^\mu-1)a+\cos(m^\mu-1)ma+\cdots+\cos(m^\mu-1)m^{n-1}a]. \end{aligned}\]

Si l'on fait \((m^\mu+1)a=a'\), \((m^\mu-1)a=a''\), on aura
\[\begin{aligned} t_\mu&=\frac{1}{2}[\cos a'+\theta(\cos a')+\theta^2(\cos a')+\cdots+\theta^{n-1}(\cos a')] \\ &+\frac{1}{2}[\cos a''+\theta(\cos a'')+\theta^2(\cos a'')+\cdots+\theta^{n-1}(\cos a'')]. \end{aligned}\]

Cela posé, il y a deux cas, savoir: \(\mu\) est différent de zéro ou non.

Dans le premier cas il est clair que \(\cos a'\) et \(\cos a''\) sont des racines de l'équation (73), donc \(\cos a'=\theta^\delta x\), \(\cos a''=\theta^\varepsilon x\). En substituant, il viendra, en remarquant que \(\theta^nx=x\): \NFolio{I}{507}\[\begin{aligned} t_\mu&=\frac{1}{2}(\theta^\delta x+\theta^{\delta+1}x+\cdots+\theta^{n-1}x+x+\theta x+\cdots+\theta^{\delta-1}x) \\ &+\frac{1}{2}(\theta^\varepsilon x+\theta^{\varepsilon+1}x+\cdots+\theta^{n-1}x+x+\theta x+\cdots+\theta^{\varepsilon-1}x), \end{aligned}\]
donc
\[t_\mu=x+\theta x+\theta^2x+\cdots+\theta^{n-1}x,\]
c'est-à-dire que \(t_\mu\) est égal à la somme des racines; par suite, en vertu de l'équation (73),
\[t_\mu=-\frac{1}{2}.\]

Dans le cas où \(\mu=0\), la valeur de \(t_\mu\) deviendra:
\[t_0=\frac{1}{2}(\cos 2a+\cos 2ma+\cdots+\cos 2m^{n-1}a)+\frac{1}{2}n;\]
or \(\cos 2a\) est une racine de l'équation (73), donc en faisant
\[\cos 2a=\theta^\delta x,\]
on aura
\[\begin{aligned} &\cos 2a+\cos 2ma+\cdots+\cos 2m^{n-1}a \\ &\quad =\theta^\delta x+\theta^{\delta+1}x+\cdots+\theta^{n-1}x+x+\theta x+\cdots+\theta^{\delta-1}x=-\frac{1}{2}, \end{aligned}\]
par conséquent
\[t_0=\frac{1}{2}n-\frac{1}{4}.\]
En vertu de ces valeurs de \(t_0\) et \(t_\mu\), la valeur de \(\pm\varrho\) deviendra:
\[\pm\varrho=\frac{1}{2}n-\frac{1}{4}-\frac{1}{2}(\alpha+\alpha^2+\alpha^3+\cdots+\alpha^{n-1}),\]
mais \(\alpha+\alpha^2+\alpha^3+\cdots+\alpha^{n-1}=-1\), donc
\[\pm\varrho=\frac{1}{2}n+\frac{1}{4},\]
et puisque \(\varrho\) est essentiellement positif,
\[\varrho=\frac{2n+1}{4}.\]
Cette valeur de \(\varrho\) donne
\[\sqrt{\varrho}=\frac{1}{2}.\sqrt{2n+1},\]
donc la racine carrée qu'il faut extraire est celle du nombre \(2n+1\), comme le dit M. \emph{Gauss}\Fn{Dans le cas où \(n\) est un nombre impair, on peut même se dispenser de l'extraction de cette racine carrée.}.

Christiania, le 29 mars 1828.

\ShortRule
\PaperStart{I-26}{2}{I, XXVI. Théorèmes sur les fonctions elliptiques}{1}
\NFolio{I}{508}\PaperNo{XXVI.}
\PaperTitle{THÉORÈMES SUR LES FONCTIONS ELLIPTIQUES.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle,} Bd. 4, Berlin 1829.}
\ShortRule
La formule donnée par M. \emph{Jacobi} dans le tome III p. 86 de ce journal peut être établie facilement à l'aide d'un théorème que nous allons démontrer dans ce qui suit.

En faisant \(\varphi\theta=x\), on aura, en vertu de ce qu'on a vu dans le § III du mémoire n\textsuperscript{o} 12 tome II de ce journal\Fn{Mémoire XVI de cette édition.}
\[\varphi(2n+1)\theta=R,\tag{1}\]
où \(R\) est une fonction rationnelle de \(x\), le numérateur étant du degré \((2n+1)^2\) et le dénominateur du degré \((2n+1)^2-1\). L'équation (1) est donc du degré \((2n+1)^2\) et ses racines peuvent être exprimées par la formule:
\[x=\varphi\left(\theta+\frac{2m\omega+2\mu\varpi i}{2n+1}\right),\tag{2}\]
en donnant à \(m\) et \(\mu\) toutes les valeurs entières depuis zéro jusqu'à \(2n\).

Soit pour abréger
\[\frac{2\omega}{2n+1}=\alpha,\quad\frac{2\varpi i}{2n+1}=\beta,\tag{3}\]
l'expression des racines sera
\[x=\varphi(\theta+m\alpha+\mu\beta).\tag{4}\] \NFolio{I}{509}Cela posé, nous allons démontrer le théorème suivant:

\emph{Théorème} I. Soit \(\psi\theta\) une fonction \emph{entière} quelconque des quantités \(\varphi(\theta+m\alpha+\mu\beta)\) qui reste la même en changeant \(\theta\) en \(\theta+\alpha\) et en \(\theta+\beta\). Soit \(\nu\) le plus grand exposant de la quantité \(\varphi\theta\) dans la fonction \(\psi\theta\), on aura toujours
\[\psi\theta=p+q.f(2n+1)\theta.F(2n+1)\theta,\tag{5}\]
\(p\) et \(q\) étant deux fonctions \emph{entières} de \(\varphi(2n+1)\theta\), la première du degré \(\nu\) et la seconde du degré \(\nu-2\).

\emph{Démonstration.} En vertu de la formule (10) tome II p. 105\Fn{P. 268 de cette édition.} on a
\[\varphi(\theta+m\alpha+\mu\beta)=\frac{\varphi\theta.f(m\alpha+\mu\beta).F(m\alpha+\mu\beta)+\varphi(m\alpha+\mu\beta).f\theta.F\theta}{1+e^2c^2.\varphi^2(m\alpha+\mu\beta).\varphi^2\theta},\]
d'où il suit qu'on pourra exprimer \(\psi\theta\) rationnellement en \(\varphi\theta\) et \(f\theta.F\theta\). Or le carré de \(f\theta.F\theta\) est rationnel en \(\varphi\theta\), car
\[(f\theta.F\theta)^2=(1-c^2\varphi^2\theta)(1+e^2\varphi^2\theta),\]
donc on pourra faire en sorte que l'expression de \(\psi\theta\) ne contienne la quantité \(f\theta.F\theta\) qu'à la première puissance. On pourra donc faire
\[\psi\theta=\psi_1(\varphi\theta)+\psi_2(\varphi\theta).f\theta.F\theta,\tag{7}\]
où \(\psi_1(\varphi\theta)\) et \(\psi_2(\varphi\theta)\) sont des fonctions rationnelles de \(\varphi\theta\).

Si l'on met \(\omega-\theta\) à la place de \(\theta\), on aura, en remarquant que \(\varphi(\omega-\theta)=\varphi\theta\), \(f(\omega-\theta)=-f\theta\), \(F(\omega-\theta)=F\theta\):
\[\psi(\omega-\theta)=\psi_1(\varphi\theta)-\psi_2(\varphi\theta).f\theta.F\theta.\tag{8}\]
Des équations (7) et (8) on tire
\[\psi_1(\varphi\theta)=\frac{1}{2}.[\psi\theta+\psi(\omega-\theta)],\tag{9}\]
\[\psi_2(\varphi\theta).f\theta.F\theta=\frac{1}{2}.[\psi\theta-\psi(\omega-\theta)].\tag{10}\]

Considérons d'abord la fonction \(\psi_1(\varphi\theta)\). En y mettant \(\theta+\alpha\) au lieu de \(\theta\), il viendra
\[\psi_1[\varphi(\theta+\alpha)]=\frac{1}{2}.[\psi(\theta+\alpha)+\psi(\omega-\alpha-\theta)];\]
or on a \(\psi(\theta+\alpha)=\psi\theta\), et par conséquent aussi, en mettant \(\omega-\alpha-\theta\) au lieu de \(\theta\), \NFolio{I}{510}\[\psi(\omega-\theta)=\psi(\omega-\alpha-\theta);\]
donc
\[\psi_1[\varphi(\theta+\alpha)]=\frac{1}{2}[\psi\theta+\psi(\omega-\theta)],\]
c'est-à-dire
\[\psi_1[\varphi(\theta+\alpha)]=\psi_1(\varphi\theta).\]
On aura de la même manière
\[\psi_1[\varphi(\theta+\beta)]=\psi_1(\varphi\theta).\]
La première de ces équations donne, en mettant successivement \(\theta+\alpha\), \(\theta+2\alpha\), \(\ldots\) au lieu de \(\theta\),
\[\psi_1[\varphi(\theta+m\alpha)]=\psi_1(\varphi\theta),\tag{11}\]
où \(m\) est un nombre entier quelconque. De même la seconde équation donne
\[\psi_1[\varphi(\theta+\mu\beta)]=\psi_1(\varphi\theta),\]
d'où, en mettant \(\theta+m\alpha\) au lieu de \(\theta\), et en ayant égard à l'équation (11) on tire
\[\psi_1[\varphi(\theta+m\alpha+\mu\beta)]=\psi_1(\varphi\theta).\tag{12}\]
Donc la fonction \(\psi_1(\varphi\theta)\) reste la même, en y substituant au lieu de \(\varphi\theta\) une autre racine quelconque de l'équation (1). En attribuant à \(m\) et \(\mu\) toutes les valeurs entières depuis zéro jusqu'à \(2n\) et en ajoutant, la formule (12) donne
\[\psi_1(\varphi\theta)=\frac{1}{(2n+1)^2}\cdot\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\psi_1[\varphi(\theta+m\alpha+\mu\beta)].\tag{13}\]
Le second membre de cette équation est une fonction \emph{rationnelle} et \emph{symétrique} des racines de l'équation (1), donc on pourra l'exprimer rationnellement par les coefficiens de cette équation, c'est-à-dire par \(\varphi(2n+1)\theta\). Soit donc
\[\psi_1(\varphi\theta)=p,\]
la quantité \(p\) sera une fonction rationnelle de \(\varphi(2n+1)\theta\). Or je dis que \(p\) sera toujours entier. En effet soit \(\varphi(2n+1)\theta=y\) et \(p=\frac{p'}{q'}\), où \(p'\) et \(q'\) sont des fonctions entières de \(y\) sans diviseur commun. Soit \(y=\varphi(2n+1)\delta\) une racine de l'équation \(q'=0\): la quantité \(p=\frac{1}{2}[\psi\theta+\psi(\omega-\theta)]\) sera infinie en faisant \(\theta=\delta\), donc on aura \(\psi\delta+\psi(\omega-\delta)=\frac{1}{0}\); maintenant il est évident par la forme de la fonction \(\psi\theta\), que cette équation ne peut subsister à moins qu'une quantité de la forme
\[\varphi(\delta+m\alpha+\mu\beta)\quad\text{ou}\quad\varphi(\omega-\delta+m\alpha+\mu\beta)\] \NFolio{I}{511}n'ait une valeur infinie. Soit donc \(\varphi(\delta+m\alpha+\mu\beta)=\frac{1}{0}\), on aura en vertu de l'équation (30) tome II p. 113\Fn{Les formules citées se trouvent p. 275--281 de cette édition.}
\[\delta=(m'+\frac{1}{2})\omega+(n'+\frac{1}{2})\varpi i-m\alpha-\mu\beta,\]
où \(m'\) et \(n'\) sont des nombres entiers; or cette valeur de \(\delta\) donne
\[\varphi(2n+1)\delta=\varphi\left[[(2n+1)m'+n-2m]\omega+[(2n+1)n'+n-2\mu]\varpi i+\frac{\omega}{2}+\frac{\varpi}{2}i\right],\]
c'est-à-dire (26 p. 111*):
\[\varphi(2n+1)\delta=\frac{1}{0}.\]
Mais cela est impossible, car une racine quelconque de l'équation \(q'=0\) doit être finie. On trouvera également que \(\varphi(\omega-\delta+m\alpha+\mu\beta)=\frac{1}{0}\) donne \(\varphi(2n+1)\delta=\frac{1}{0}\). La quantité \(p\) est donc une fonction entière de \(\varphi(2n+1)\theta\).

Considérons maintenant l'équation (10). En divisant les deux membres par \(f(2n+1)\theta.F(2n+1)\theta\), on aura
\[\frac{\psi_2(\varphi\theta).f\theta.F\theta}{f(2n+1)\theta.F(2n+1)\theta}=\frac{1}{2}\cdot\frac{\psi\theta-\psi(\omega-\theta)}{f(2n+1)\theta.F(2n+1)\theta}\cdot\]
En vertu de ce qu'on a vu (45) tome II p. 117*), on aura \(f(2n+1)\theta=f\theta.u\), \(F(2n+1)\theta=F\theta.v\), \(u\) et \(v\) étant des fonctions rationnelles de \(\varphi\theta\); donc le second membre de l'équation précédente sera une fonction rationnelle de \(\varphi\theta\). En la désignant par \(\chi(\varphi\theta)\), on aura
\[\chi(\varphi\theta)=\frac{1}{2}\cdot\frac{\psi\theta-\psi(\omega-\theta)}{f(2n+1)\theta.F(2n+1)\theta}\cdot\]

En mettant \(\theta+\alpha\) au lieu de \(\theta\), il viendra
\[\begin{gathered}\psi(\theta+\alpha)=\psi\theta,\quad\psi[\omega-(\theta+\alpha)]=\psi(\omega-\theta),\\f(2n+1)(\theta+\alpha)=f[(2n+1)\theta+2m\omega+2\mu\varpi i]=f(2n+1)\theta,\\F(2n+1)(\theta+\alpha)=F[(2n+1)\theta+2m\omega+2\mu\varpi i]=F(2n+1)\theta,\end{gathered}\]
donc on aura
\[\chi[\varphi(\theta+\alpha)]=\chi(\varphi\theta).\]
De la même manière on trouvera
\[\chi[\varphi(\theta+\beta)]=\chi(\varphi\theta).\]
On en déduit, comme plus haut pour la fonction \(\psi_1(\varphi\theta)\), que \(\chi(\varphi\theta)\) peut être exprimé par une fonction entière de \(\varphi(2n+1)\theta\). Soit donc \NFolio{I}{512}\[\chi(\varphi\theta)=q,\]
on aura
\[\psi_2(\varphi\theta).f\theta.F\theta=q.f(2n+1)\theta.F(2n+1)\theta,\]
et enfin
\[\psi\theta=p+q.f(2n+1)\theta.F(2n+1)\theta,\tag{14}\]
où \(p\) et \(q\) sont des fonctions entières de \(\varphi(2n+1)\theta\).

Pour trouver les degrés de ces fonctions, soit \((\varphi\theta)^{\nu}.\chi\theta\) le terme de \(\psi\theta\), dans lequel \(\varphi\theta\) est élevé à la plus haute puissance, on aura, en supposant \(\varphi\theta\) infini,
\[\psi\theta=A.(\varphi\theta)^{\nu},\]
\(A\) étant une constante. De même on aura
\[\psi(\omega-\theta)=A'.(\varphi\theta)^{\nu},\]
et par suite:
\[p=\frac{1}{2}(A+A').(\varphi\theta)^{\nu};\]
mais pour \(\varphi\theta\) infini, on a \(\varphi(2n+1)\theta=B.\varphi\theta\), \(B\) étant une constante. Il suit de là que \(p\) sera du degré \(\nu\) par rapport à \(\varphi(2n+1)\theta\). On démontrera de la même manière que la fonction \(q\) sera du degré \(\nu-2\), tout au plus.

Notre théorème est donc démontré.

Dans le cas où la quantité \(\varphi\theta\) ne monte qu'à la première puissance dans \(\psi\theta\), on a \(\nu=1\); par conséquent \(q\) sera du degré \(-1\), c'est-à-dire \(q=0\). Donc on a dans ce cas
\[\psi\theta=A+B.\varphi(2n+1)\theta,\tag{15}\]
où \(A\) et \(B\) sont des quantités constantes, qu'on déterminera facilement en faisant \(\theta=0\) et \(\varphi\theta=\frac{1}{0}\).

Soit par exemple \(\pi\theta\) le produit d'un nombre quelconque des racines de l'équation (1), et faisons
\[\psi\theta=\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\pi(\theta+m\alpha+\mu\beta),\]
il est clair qu'on aura \(\psi(\theta)=\psi(\theta+\alpha)=\psi(\theta+\beta)\), en remarquant que
\[\pi[\theta+(2n+1)\alpha+\mu\beta]=\pi(\theta+\mu\beta)\]
et
\[\pi[\theta+(2n+1)\beta+m\alpha]=\pi(\theta+m\alpha).\]
Donc \NFolio{I}{513}\[\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\pi(\theta+m\alpha+\mu\beta)=A+B.\varphi(2n+1)\theta.\tag{16}\]
Il faut remarquer que l'une des quantités \(A\) et \(B\) est toujours égale à zéro. On a \(A=0\) si le nombre des facteurs de \(\pi\theta\) est un nombre impair, et \(B=0\) si ce nombre est pair. Dans ce dernier cas la quantité \(\psi\theta\) est indépendante de la valeur de \(\theta\); par conséquent, en faisant \(\theta=0\), on a
\[\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\pi(\theta+m\alpha+\mu\beta)=\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\pi(m\alpha+\mu\beta).\tag{17}\]
Si l'on fait par exemple
\[\pi\theta=\varphi\theta.\varphi(\theta+k\alpha+k'\beta),\]
on a
\[\left\{\begin{aligned}&\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\varphi(\theta+m\alpha+\mu\beta).\varphi[\theta+(m+k)\alpha+(\mu+k')\beta]\\={}&\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\varphi(m\alpha+\mu\beta).\varphi[(m+k)\alpha+(\mu+k')\beta],\end{aligned}\right.\tag{18}\]
où \(k\) et \(k'\) sont des nombres entiers quelconques, moindres que \(2n+1\). Cependant on ne peut pas supposer à la fois \(k=0\), \(k'=0\). Car alors \(\pi\theta=(\varphi\theta)^2\) et par suite \(\nu=2\), tandis qu'on doit avoir
\[\nu=1.\]

De la même manière que nous avons démontré le théorème précédent on pourra encore établir les deux suivans:

\emph{Théorème} II. Soit \(\psi\theta\) une fonction quelconque entière des quantités de la forme \(f(\theta+m\alpha+\mu\beta)\), telle que
\[\psi\theta=\psi(\theta+\alpha)=\psi(\theta+\beta),\]
on aura
\[\psi\theta=p+q.\varphi(2n+1)\theta.F(2n+1)\theta,\]
où \(p\) et \(q\) sont des fonctions entières de \(f(2n+1)\theta\), la première du degré \(\nu\) et la seconde du degré \(\nu-2\), tout au plus, en désignant par \(\nu\) le plus grand exposant de \(f\theta\) dans \(\psi\theta\).

\emph{Théorème} III. Soit \(\psi\theta\) une fonction quelconque entière des quantités de la forme \(F(\theta+m\alpha+\mu\beta)\), telle que
\[\psi(\theta)=\psi(\theta+\alpha)=\psi(\theta+\beta),\]
on aura
\[\psi\theta=p+q.\varphi(2n+1)\theta.f(2n+1)\theta,\] \NFolio{I}{514}où \(p\) et \(q\) sont des fonctions entières de \(F(2n+1)\theta\), la première du degré \(\nu\) et la seconde du degré \(\nu-2\), tout au plus, en désignant par \(\nu\) le plus grand exposant de \(F\theta\) dans \(\psi\theta\).

En vertu du premier théorème on voit sans difficulté que la valeur de \(\varphi\left(\frac{\theta}{2n+1}\right)\), exprimée en fonction de \(\varphi\theta\), sera
\[\varphi\left(\frac{\theta}{2n+1}\right)=\frac{1}{2n+1}\cdot\Sum{m}{0}{4n^2+4n}\sqrt[2n+1]{p_m+q_m.f\theta.F\theta},\]
où \(p_m\) et \(q_m\) sont deux fonctions entières de \(\varphi\theta\), la première impaire et du degré \(2n+1\), la seconde paire et du degré \(2n-2\). D'ailleurs ces fonctions sont déterminées par l'équation
\[p_m^2-q_m^2(f\theta)^2.(F\theta)^2=(\varphi^2\theta-a_m^2)^{2n+1},\]
où \(a_m\) est une constante.

\Center{Christiania le 27 août 1828.}
\PaperStart{I-27}{2}{I, XXVII. Une propriété générale de fonctions transcendantes}{1}
\NFolio{I}{515}\PaperNo{XXVII.}
\PaperTitle{DÉMONSTRATION D'UNE PROPRIÉTÉ GÉNÉRALE D'UNE CERTAINE CLASSE DE FONCTIONS TRANSCENDANTES.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle,} Bd. 4, Berlin 1829.}
\ShortRule
\emph{Théorème.} Soit \(y\) une fonction de \(x\) qui satisfait à une équation quelconque irréductible de la forme
\[0=p_0+p_1y+p_2y^2+\cdots+p_{n-1}y^{n-1}+y^n,\tag{1}\]
où \(p_0\), \(p_1\), \(p_2\), \(\ldots\) \(p_{n-1}\) sont des fonctions entières de la variable \(x\). Soit de même
\[0=q_0+q_1y+q_2y^2+\cdots+q_{n-1}y^{n-1},\tag{2}\]
une équation semblable, \(q_0\), \(q_1\), \(q_2\), \(\ldots\) \(q_{n-1}\) étant également des fonctions entières de \(x\), et supposons variables les coefficiens des diverses puissances de \(x\) dans ces fonctions. Nous désignerons ces coefficiens par \(a\), \(a'\), \(a''\) \(\ldots\) En vertu des deux équations (1) et (2) \(x\) sera une fonction de \(a\), \(a'\), \(a''\), \(\ldots\) et on en déterminera les valeurs en éliminant la quantité \(y\). Désignons par
\[\varrho=0\tag{3}\]
le résultat de l'élimination, de sorte que \(\varrho\) ne contiendra que les variables \(x\), \(a\), \(a'\), \(a''\), \(\ldots\) Soit \(\mu\) le degré de cette équation par rapport à \(x\), et désignons par
\[x_1, x_2, x_3, \ldots x_{\mu}\tag{4}\] \NFolio{I}{516}ses \(\mu\) racines, qui seront autant de fonctions de \(a\), \(a'\), \(a''\), \(\ldots\) Cela posé, si l'on fait
\[\psi x=\int f(x,y)dx,\tag{5}\]
où \(f(x,y)\) désigne une fonction \emph{rationnelle} quelconque de \(x\) et de \(y\), je dis que la fonction transcendante \(\psi x\) jouira de la propriété générale exprimée par l'équation suivante:
\[\psi x_1+\psi x_2+\cdots+\psi x_{\mu}=u+k_1\log v_1+k_2\log v_2+\cdots+k_n\log v_n,\tag{6}\]
\(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_n\) étant des fonctions rationnelles de \(a\), \(a'\), \(a''\), \(\ldots\), et \(k_1\), \(k_2\), \(\ldots\) \(k_n\) des constantes.

\emph{Démonstration.} Pour établir ce théorème il suffit d'exprimer la différentielle du premier membre de l'équation (6) en fonction de \(a\), \(a'\), \(a''\), \(\ldots\); car il se réduira par là à une différentielle rationnelle, comme on va voir. D'abord les deux équations (1) et (2) donneront \(y\) en fonction rationnelle de \(x\), \(a\), \(a'\), \(a''\), \(\ldots\) De même l'équation (3) \(\varrho=0\) donnera pour \(dx\) une expression de la forme
\[dx=\alpha.da+\alpha'.da'+\alpha''.da''+\cdots,\]
où \(\alpha\), \(\alpha'\), \(\alpha''\), \(\ldots\) sont des fonctions rationnelles de \(x\), \(a\), \(a'\), \(a''\), \(\ldots\) De là il suit qu'on pourra mettre la différentielle \(f(x,y)dx\) sous la forme
\[f(x,y)dx=\varphi x.da+\varphi_1x.da'+\varphi_2x.da''+\cdots,\]
où \(\varphi x\), \(\varphi_1x\), \(\ldots\) sont des fonctions rationnelles de \(x\), \(a\), \(a'\), \(a''\), \(\ldots\) En intégrant, il viendra
\[\psi x=\int(\varphi x.da+\varphi_1x.da'+\cdots)\]
et de là on tire, en remarquant que cette équation aura lieu en mettant pour \(x\) les \(\mu\) valeurs de cette quantité,
\[\begin{aligned}&\psi x_1+\psi x_2+\cdots+\psi x_{\mu}\\={}&\int[(\varphi x_1+\varphi x_2+\cdots+\varphi x_{\mu})da+(\varphi_1x_1+\varphi_1x_2+\cdots+\varphi_1x_{\mu})da'+\cdots].\end{aligned}\tag{7}\]
Dans cette équation les coefficiens des différentielles \(da\), \(da'\), \(\ldots\) sont des fonctions rationnelles de \(a\), \(a'\), \(\alpha''\Sic{M0268}\), \(\ldots\) et de \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\), mais en outre ils sont symétriques par rapport à \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\); donc, en vertu d'un théorème connu, on pourra exprimer ces fonctions rationnellement par \(a\), \(a'\), \(a''\), \(\ldots\) et par les coefficiens de l'équation \(\varrho=0\); mais ceux-ci sont eux-mêmes \NFolio{I}{517}des fonctions rationnelles des variables \(a\), \(a'\), \(a''\), \(\ldots\), donc enfin les coefficiens de \(da\), \(da'\), \(da''\), \(\ldots\) de l'équation (7) le seront également. Donc, en intégrant, on aura une équation de la forme (6).

Je me réserve de développer dans une autre occasion les nombreuses applications de ce théorème, qui jetteront du jour sur la nature des fonctions transcendantes dont il s'agit.

\Center{Christiania le 6 janvier 1829.}
\PaperStart{I-28}{2}{I, XXVIII. Précis d'une théorie des fonctions elliptiques}{1}
\NFolio{I}{518}\PaperNo{XXVIII.}
\PaperTitle{PRECIS D'UNE THÉORIE DES FONCTIONS ELLIPTIQUES.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 4, Berlin 1829.}
\ShortRule
\Head{\SecMark{I-28-s5}{Introduction.}Introduction.}
La théorie des fonctions elliptiques, créée par M. \emph{Legendre}, forme une partie des plus intéressantes de l'analyse. Ayant cherché de mon côté à donner de nouveaux développemens à cette théorie, je suis, si je ne me trompe, parvenu à plusieurs résultats qui me paraissent mériter quelque attention. J'ai cherché surtout à donner de la généralité à mes recherches, en me proposant des problèmes d'une vaste étendue. Si je n'ai pas été assez heureux pour les résoudre complètement, au moins j'ai donné des moyens pour y parvenir. L'ensemble de mes recherches sur ce sujet formera un ouvrage de quelque étendue, mais que les circonstances ne m'ont pas encore permis de publier. C'est pourquoi je vais donner ici un précis de la méthode que j'ai suivie, avec les résultats généraux auxquelles\Sic{M0271} elle m'a conduit. Ce mémoire sera divisé en deux parties.

Dans \emph{la première} je considère les fonctions elliptiques comme intégrales indéfinies, sans rien y ajouter sur la nature des quantités réelles ou imaginaires qui les composent. Je me servirai des notations suivantes:
\[\begin{aligned}\Delta(x,c)&=\pm\sqrt{(1-x^2)(1-c^2x^2)},\\\varpi(x,c)&=\int\frac{dx}{\Delta(x,c)},\\\varpi_0(x,c)&=\int\frac{x^2dx}{\Delta(x,c)},\end{aligned}\] \NFolio{I}{519}\[\Pi(x,c,a)=\int\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta(x,c)},\]
de sorte que
\[\varpi(x,c),\quad\varpi_0(x,c),\quad\Pi(x,c,a)\]
remplacent respectivement les fonctions de première, de seconde et de troisième espèce.

Cela posé, je me suis proposé ce problème général: „Trouver tous les cas possibles dans lesquels on peut satisfaire à une équation de la forme:
\[\left\{\begin{aligned}&\alpha_1\varpi(x_1,c_1)+\alpha_2\varpi(x_2,c_2)+\cdots+\alpha_n\varpi(x_n,c_n)\\&+\alpha_1'\varpi_0(x_1',c_1')+\alpha_2'\varpi_0(x_2',c_2')+\cdots+\alpha_m'\varpi_0(x_m',c_m')\\&+\alpha_1''\Pi(x_1'',c_1'',a_1)+\alpha_2''\Pi(x_2'',c_2'',a_2)+\cdots+\alpha_{\mu}''\Pi(x_{\mu}'',c_{\mu}'',a_{\mu})\\&\quad=u+A_1\log v_1+A_2\log v_2+\cdots+A_{\nu}\log v_{\nu},\end{aligned}\right.\tag{a}\]
où
\[\begin{gathered}\alpha_1,\alpha_2,\ldots\alpha_n;\quad\alpha_1',\alpha_2',\ldots\alpha_m';\\\alpha_1'',\alpha_2'',\ldots\alpha_{\mu}'';\quad A_1,A_2,\ldots A_{\nu}\end{gathered}\]
sont des quantités constantes, \(x_1\), \(x_2\), \(\ldots\) \(x_n\); \(x_1'\), \(x_2'\), \(\ldots\) \(x_m'\); \(x_1''\), \(x_2''\), \(\ldots\) \(x_{\mu}''\) des \emph{variables} liées entre elles par des équations \emph{algébriques}, et \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_{\nu}\) des fonctions \emph{algébriques} de ces variables.“

J'établis d'abord les propriétés fondamentales des fonctions elliptiques, ou ce qui concerne leur sommation, en employant une méthode particulière, qui est applicable avec la même facilité à une infinité d'autres transcendantes plus compliquées. En m'appuyant sur ces propriétés fondamentales, je considère ensuite l'équation dans toute sa généralité, et je fais le premier pas en démontrant un théorème général sur la forme qu'on pourra donner à l'intégrale d'une fonction algébrique quelconque, en supposant cette intégrale exprimable par des fonctions \emph{algébriques}, \emph{logarithmiques} et \emph{elliptiques}, théorème qui est d'un grand usage dans tout le calcul intégral, à cause de sa grande généralité.

J'en déduis, comme corollaire, le théorème suivant:

„Si \(\int\frac{rdx}{\Delta(x,c)}\), où \(r\) est une fonction rationnelle quelconque de \(x\), est exprimable par des fonctions algébriques et logarithmiques et par des fonctions elliptiques \(\psi\), \(\psi_1\), \(\psi_2\), \(\ldots\), on pourra toujours supposer
\[\begin{aligned}\int\frac{rdx}{\Delta(x,c)}&=p\Delta(x,c)+\alpha\psi(y)+\alpha'\psi_1(y_1)+\alpha''\psi_2(y_2)+\cdots\\&\quad\cdots+A_1\log\frac{q_1+q_1'\Delta(x,c)}{q_1-q_1'\Delta(x,c)}+A_2\log\frac{q_2+q_2'\Delta(x,c)}{q_2-q_2'\Delta(x,c)}+\cdots\end{aligned}\tag{b}\] \NFolio{I}{520}où toutes les quantités \(p\), \(q_1\), \(q_2\), \(\ldots\) \(q_1'\), \(q_2'\), \(\ldots\) \(y\), \(y_1\), \(y_2\), \(\ldots\) sont des \emph{fonctions rationnelles} de \(x\)“\Fn{Ce théorème a également lieu, si \(\Delta(x,c)\) est la racine carrée d'une fonction entière d'un degré \emph{quelconque}.}.

De ce théorème je tire ensuite celui-ci:

„Si une équation quelconque de la forme (\emph{a}) a lieu, et qu'on désigne par \(c\) l'un quelconque des modules qui y entrent, parmi les autres modules il y en aura au moins un, \(c'\), tel qu'on puisse satisfaire à l'équation différentielle:
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)},\]
en mettant pour \(y\) une fonction \emph{rationnelle} de \(x\), et vice versa.“

Ces théorèmes sont très importans dans la théorie des fonctions elliptiques. Ils ramènent la solution du problème général à la détermination de la solution la plus générale de l'équation
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)},\]
ou à la transformation des fonctions de première espèce. Je donne la solution complète de ce problème, et j'en déduis ensuite la transformation générale des fonctions de première espèce. Je fais voir que les modules doivent nécessairement être liés entre eux par une équation algébrique. On peut se contenter de considérer le cas où le dégré\Sic{M0273} de la fonction \(y\) est un nombre premier, y compris l'unité. Si ce degré est désigné par \(\mu\), \(c'\) pourra avoir \(6(\mu+1)\) valeurs différentes, excepté pour \(\mu=1\), où ce nombre se réduit à 6.

\emph{La seconde partie} traite des fonctions à modules réels et moindres que l'unité. Au lieu des fonctions \(\varpi(x,c)\), \(\varpi_0(x,c)\), \(\Pi(x,c,a)\) j'en introduis trois autres, savoir d'abord la fonction \(\lambda(\theta)\), déterminée par l'équation
\[\theta=\int_0^{\lambda\theta}\frac{dx}{\Delta(x,c)},\]
C'est la fonction inverse de la première espèce. En mettant \(x=\lambda\theta\) dans les expressions de \(\varpi_0(x,c)\), \(\Pi(x,c,a)\), elles deviendront de la forme:
\[\begin{aligned}\varpi_0(x,c)&=\int\lambda^2\theta.d\theta;\\\Pi(x,c,a)&=\int\frac{d\theta}{1-\frac{\lambda^2\theta}{a^2}}\cdot\end{aligned}\] \NFolio{I}{521}Sous cette forme, les fonctions elliptiques offrent des propriétés très remarquables, et sont beaucoup plus faciles à traiter. C'est surtout la fonction \(\lambda\theta\) qui mérite une attention particulière. Cette fonction a été l'objet d'un mémoire qui est inséré dans les tomes II et III de ce journal\Fn{Mémoire XVI de cette édition.}, où j'en ai démontré le premier quelques-unes des propriétés fondamentales. On en trouvera davantage dans ce mémoire. Je vais indiquer rapidement quelques-uns des résultats auxquels je suis parvenu:

1. La fonction \(\lambda\theta\) jouit de la propriété remarquable d'être périodique de deux manières différentes, savoir non seulement pour des valeurs réelles de la variable, mais encore pour des valeurs imaginaires. En effet si l'on fait pour abréger
\[\frac{\varpi}{2}=\int_0^1\frac{dx}{\Delta(x,c)},\quad\frac{\omega}{2}=\int_0^1\frac{dx}{\Delta(x,b)},\]
où \(b=\sqrt{1-c^2}\) et \(\sqrt{-1}=i\), on aura
\[\lambda(\theta+2\varpi)=\lambda\theta;\quad\lambda(\theta+\omega i)=\lambda\theta.\]

2. La fonction \(\lambda\theta\) devient égale à zéro et à l'infini, pour une infinité de valeurs réelles et imaginaires de \(\theta\)
\[\lambda(m\varpi+n\omega i)=0,\quad\lambda[m\varpi+(n+\frac{1}{2})\omega i]=\frac{1}{0},\tag{c}\]
où \(m\) et \(n\) sont des nombres entiers quelconques, positifs ou négatifs. De même on a
\[\lambda\theta'=\lambda\theta,\]
si
\[\theta'=(-1)^m\theta+m\varpi+n\omega i;\]
cette relation est nécessaire.

3. La propriété fondamentale de \(\lambda\theta\) est exprimée par l'équation
\[\lambda(\theta'+\theta).\lambda(\theta'-\theta)=\frac{\lambda^2\theta'-\lambda^2\theta}{1-c^2\lambda^2\theta.\lambda^2\theta'},\]
où \(\theta'\) et \(\theta\) sont des variables quelconques, réelles ou imaginaires.

4. La fonction \(\lambda\theta\) pourra se développer en facteurs et en fractions de beaucoup de manières; par exemple si l'on fait pour abréger
\[q=e^{-\frac{\omega}{\varpi}\pi},\quad p=e^{-\frac{\varpi}{\omega}\pi},\] \NFolio{I}{522}on a
\[\begin{aligned}\lambda(\theta\varpi)&=\frac{2}{\sqrt{c}}\sqrt[4]{q}.\sin(\pi\theta)\frac{[1-2q^2\cos(2\theta\pi)+q^4][1-2q^4\cos(2\theta\pi)+q^8]\ldots}{[1-2q\cos(2\theta\pi)+q^2][1-2q^3\cos(2\theta\pi)+q^6]\ldots}\\&=\frac{4\sqrt{q}}{c}\cdot\frac{\pi}{\varpi}\cdot\left(\frac{1}{1-q}\sin(\theta\pi)+\frac{q}{1-q^3}\sin(3\theta\pi)+\frac{q^2}{1-q^5}\sin(5\theta\pi)+\cdots\right),\\\lambda\left(\frac{\varpi}{2}-\theta\omega\right)&=\frac{1}{\sqrt{c}}\cdot\frac{(1-pe^{-2\pi\theta})(1-pe^{2\pi\theta})(1-p^3e^{-2\pi\theta})(1-p^3e^{2\pi\theta})\ldots}{(1+pe^{-2\pi\theta})(1+pe^{2\pi\theta})(1+p^3e^{-2\pi\theta})(1+p^3e^{2\pi\theta})\ldots}\cdot\end{aligned}\]
On pourra exprimer d'une manière analogue les fonctions de seconde et de troisième espèce. Les deux formules précédentes sont au fond les mêmes que les formules (\emph{c}).

5. Une des propriétés les plus fécondes de la fonction \(\lambda\theta\) est la suivante: [On a fait pour abréger: \(\Delta\theta=\pm\sqrt{(1-\lambda^2\theta)(1-c^2\lambda^2\theta)}\)].

„Si l'équation
\[(\lambda\theta)^{2n}+a_{n-1}(\lambda\theta)^{2n-2}+\cdots+a_1(\lambda\theta)^2+a_0=[b_0\lambda\theta+b_1(\lambda\theta)^3+\cdots+b_{n-2}(\lambda\theta)^{2n-3}]\Delta\theta\]
est satisfaite, en mettant pour \(\theta\) \(2n\) quantités \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{2n}\), telles que \(\lambda^2\theta_1\), \(\lambda^2\theta_2\), \(\ldots\) \(\lambda^2\theta_{2n}\) soient différentes entre elles, on aura toujours
\[\begin{gathered}\lambda(\theta_1+\theta_2+\cdots+\theta_{2n})=0,\\-\lambda(\theta_{2n})=+\lambda(\theta_1+\theta_2+\cdots+\theta_{2n-1})=\frac{-a_0}{\lambda\theta_1.\lambda\theta_2\ldots\lambda\theta_{2n-1}};\end{gathered}\]
les coefficiens \(a_0\), \(a_1\), \(\ldots\), \(b_0\), \(b_1\), \(\ldots\) pourront être quelconques, et il est facile de voir qu'on pourra les déterminer de sorte que \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{2n-1}\) soient donnés.“

Voici une autre propriété plus générale:

„Si l'on fait
\[p^2-q^2(1-x^2)(1-c^2x^2)=A(x-\lambda\theta_1)(x-\lambda\theta_2)\ldots(x-\lambda\theta_{\mu}),\]
où \(p\) et \(q\) sont des fonctions entières quelconques de \emph{l'indéterminée} \(x\), on pourra toujours prendre les quantités \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{\mu}\) telles que l'expression
\[\lambda(\theta_1+\theta_2+\theta_3+\cdots+\theta_{\mu})\]
soit égale à zéro ou à l'infini.“

Ainsi par exemple, si
\[p^2-q^2(1-x^2)(1-c^2x^2)=A(x^2-\lambda^2\theta)^{\mu},\tag{d}\] \NFolio{I}{523}l'une des fonctions \(p\) et \(q\) étant paire et l'autre impaire, on aura

1) si \(p\) est pair:
\[\begin{aligned}&\lambda(\mu\theta)=0,\quad\text{si }\mu\text{ est pair et}\\&\lambda(\mu\theta)=\frac{1}{0},\quad\text{si }\mu\text{ est impair;}\end{aligned}\]

2) si \(p\) est impair:
\[\begin{aligned}&\lambda(\mu\theta)=0,\quad\text{si }\mu\text{ est impair et}\\&\lambda(\mu\theta)=\frac{1}{0},\quad\text{si }\mu\text{ est pair.}\end{aligned}\]

De là il suit encore que, si l'équation (\emph{d}) a lieu, on aura toujours
\[\lambda\theta=\lambda\left(\frac{m\varpi+\frac{1}{2}n\omega i}{\mu}\right),\]
où \(m\) et \(n\) sont entiers et moindres que \(\mu\).

6. Il existe entre les quantités \(\lambda\left(\frac{m\varpi+n\omega i}{2\mu+1}\right)\) et les racines \((2\mu+1)\)\textsuperscript{\emph{ièmes}} de l'unité des relations bien remarquables, savoir si l'on fait pour abréger
\[\delta=\cos\frac{2\pi}{2\mu+1}+\sqrt{-1}.\sin\frac{2\pi}{2\mu+1},\]
on aura, quels que soient les nombres entiers \(m\) et \(\mu\):
\[\begin{aligned}0&=\lambda\left(\frac{2m\varpi}{2\mu+1}\right)+\delta^k.\lambda\left(\frac{2m\varpi+\omega i}{2\mu+1}\right)+\delta^{2k}.\lambda\left(\frac{2m\varpi+2\omega i}{2\mu+1}\right)+\delta^{3k}.\lambda\left(\frac{2m\varpi+3\omega i}{2\mu+1}\right)\\&\quad+\cdots+\delta^{2\mu k}.\lambda\left(\frac{2m\varpi+2\mu\omega i}{2\mu+1}\right),\\0&=\lambda\left(\frac{m\omega i}{2\mu+1}\right)+\delta^{k'}.\lambda\left(\frac{2\varpi+m\omega i}{2\mu+1}\right)+\delta^{2k'}.\lambda\left(\frac{4\varpi+m\omega i}{2\mu+1}\right)+\delta^{3k'}.\lambda\left(\frac{6\varpi+m\omega i}{2\mu+1}\right)\\&\quad+\cdots+\delta^{2\mu k'}.\lambda\left(\frac{4\mu\varpi+m\omega i}{2\mu+1}\right).\end{aligned}\]
D'ailleurs toutes les quantités \(\lambda\left(\frac{m\varpi+n\omega i}{2\mu+1}\right)\) sont les racines d'une même équation du degré \((2\mu+1)^2\), dont les coefficiens sont des fonctions rationnelles de \(c^2\).

7. Si la fonction
\[\int\frac{dx}{\Delta(x,c)},\]
dont le module \(c\) est réel et moindre que l'unité, peut être transformée dans une autre
\[\varepsilon\int\frac{dy}{\Delta(y,c')},\] \NFolio{I}{524}dont le module \(c'\) est réel ou imaginaire, en mettant pour \(y\) une fonction algébrique quelconque de \(x\), il faut nécessairement que le module \(c'\) soit déterminé par l'une des deux équations
\[\begin{aligned}\sqrt[4]{c'}&=\sqrt{2}.\sqrt[8]{q_1}\cdot\frac{(1+q_1^2)(1+q_1^4)(1+q_1^6)\ldots}{(1+q_1)(1+q_1^3)(1+q_1^5)\ldots},\\\sqrt[4]{c'}&=\frac{1-q_1}{1+q_1}\cdot\frac{1-q_1^3}{1+q_1^3}\cdot\frac{1-q_1^5}{1+q_1^5}\cdots,\end{aligned}\]
où \(q_1=q^{\mu}\), \(\mu\) étant rationnel; ou, ce qui revient au même,
\[q_1=e^{\left(-\mu\frac{\omega}{\varpi}+\mu'i\right)\pi},\]
\(\mu\) et \(\mu'\) étant des nombres rationnels quelconques.

8. La théorie de la transformation devient très facile à l'aide des propriétés les plus simples de la fonction \(\lambda\theta\). Pour en donner un exemple, soit proposé le problème: satisfaire de la manière la plus générale à l'équation
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)},\]
en supposant \(c\) et \(c'\) moindres que l'unité et \(y\) fonction rationnelle, réelle ou imaginaire, de \(x\).

Soit \(x=\lambda\theta\), \(y=\lambda'\theta'\), en désignant par \(\lambda'\) la fonction qui répond au module \(c'\). L'équation différentielle se changera dans ce cas en \(d\theta'=\varepsilon d\theta\), d'où
\[\theta'=\varepsilon\theta+a,\]
\(a\) étant une constante. Cela posé, soit
\[y=\frac{\varphi x}{fx},\]
on aura
\[\lambda'(\varepsilon\theta+a)=\frac{\varphi(\lambda\theta)}{f(\lambda\theta)}\cdot\]
En mettant \(\theta+2\varpi\), \(\theta+\omega i\) au lieu de \(\theta\), \(\lambda\theta\) ne change pas de valeur et par conséquent on doit avoir
\[\begin{aligned}\lambda'(\varepsilon\theta+2\varepsilon\varpi+a)&=\lambda'(\varepsilon\theta+a),\\\lambda'(\varepsilon\theta+\varepsilon\omega i+a)&=\lambda'(\varepsilon\theta+a).\end{aligned}\]
Donc, si l'on désigne par \(\varpi'\) et \(\omega'\) les valeurs de \(\varpi\) et \(\omega\) qui répondent au module \(c'\), on aura en vertu de l'équation (2): \NFolio{I}{525}\[\begin{aligned}2\varepsilon\varpi&=2m\varpi'+n\omega'i,\\\varepsilon\omega i&=2m'\varpi'+n'\omega'i,\end{aligned}\]
ce qui donne
\[\varepsilon=m.\frac{\varpi'}{\varpi}+\frac{n}{2}\cdot\frac{\omega'}{\varpi}i=n'\frac{\omega'}{\omega}-2m'\frac{\varpi'}{\omega}i;\]
donc
\[m\frac{\varpi'}{\varpi}=n'\frac{\omega'}{\omega},\quad\frac{n}{2}\cdot\frac{\omega'}{\varpi}=-2m'\frac{\varpi'}{\omega},\]
ou bien
\[\frac{\varpi'}{\omega'}=\frac{n'}{m}\cdot\frac{\varpi}{\omega}=-\frac{n}{4m'}\cdot\frac{\omega}{\varpi}\cdot\]
Maintenant, si \(c\) est indéterminé, cette équation ne pourra subsister à moins qu'on n'ait ou \(n=0\), \(m'=0\), ou \(n'=0\), \(m=0\). Dans le premier cas \(\varepsilon\) est réel et égal à
\[m\frac{\varpi'}{\varpi}=n'\frac{\omega'}{\omega},\]
et dans le second cas \(\varepsilon\) est imaginaire et égal à
\[\frac{n}{2}\cdot\frac{\omega'}{\varpi}i=-2m'\frac{\varpi'}{\omega}i.\]
Supposons \(\varepsilon\) réel. Alors on aura ce théorème:

„Si deux fonctions réelles peuvent être transformées l'une dans l'autre, il faut qu'on ait entre les fonctions complètes \(\varpi\), \(\omega\), \(\varpi'\), \(\omega'\) cette relation:
\[\frac{\varpi'}{\omega'}=\frac{n'}{m}\cdot\frac{\varpi}{\omega},\]
où \(n'\) et \(m\) sont des nombres entiers.“

On pourra démontrer que si cette condition est remplie, on pourra effectivement satisfaire à l'équation
\[\int\frac{dy}{\Delta(y,c')}=m\frac{\varpi'}{\varpi}\int\frac{dx}{\Delta(x,c)}\cdot\]
Rien n'est plus simple que de trouver l'expression de \(y\). Il suffit pour cela de chercher les racines des deux équations \(\varphi x=0\), \(fx=0\).

Désignons par \(\lambda\delta\) et \(\lambda\delta'\) deux racines quelconques appartenant respectivement à ces deux équations, on aura, pour déterminer \(\delta\) et \(\delta'\), ces deux équations:
\[\lambda'(\varepsilon\delta+a)=0,\quad\lambda'(\varepsilon\delta'+a)=\frac{1}{0},\]
ce qui donne \NFolio{I}{526}\[\delta=-\frac{a}{\varepsilon}+\frac{k}{\varepsilon}\varpi'+\frac{k'}{\varepsilon}\omega'i;\quad\delta'=-\frac{a}{\varepsilon}+\frac{k}{\varepsilon}\varpi'+(k'+\frac{1}{2})\frac{\omega'}{\varepsilon}i,\]
c'est-à-dire:
\[\delta=-\frac{a}{\varepsilon}+\frac{k}{m}\varpi+\frac{k'}{n'}\omega i;\quad\delta'=-\frac{a}{\varepsilon}+\frac{k}{m}\varpi+(k'+\frac{1}{2})\frac{\omega}{n'}i,\]
\(k\) et \(k'\) étant des nombres entiers. Pour déterminer \(a\), il suffit de remarquer que \(\lambda\theta\) ne change pas de valeur en mettant \(\varpi-\theta\) au lieu de \(\theta\). On aura donc
\[\lambda'(\varepsilon\varpi-\varepsilon\theta+a)=\lambda'(\varepsilon\theta+a),\]
ce qui donne
\[a=\frac{1}{2}[(2\mu+1-m)\varpi'+\mu'\omega'i)\Sic{M0276}.\]
Dans le cas où \(m\) est impair, on pourra toujours faire \(a=0\).

Connaissant les valeurs de \(\delta\) et \(\delta'\), on aura immédiatement les racines des deux équations \(\varphi x=0\), \(fx=0\), et par suite l'expression des fonctions \(\varphi x\) et \(fx\) en produits de facteurs. Les formules les plus simples répondent aux cas de \(m=1\) ou \(n'=1\), et elles sont les seules nécessaires, comme il est aisé de le voir par l'équation \(\frac{\varpi'}{\omega'}=\frac{n'}{m}\cdot\frac{\varpi}{\omega}\cdot\) On pourra aussi se servir des expressions de la fonction \(\lambda\theta\) en produits infinis rapportées plus haut. Je l'ai fait voir dans un mémoire qui a été envoyé à M. \emph{Schumacher} pour être inséré dans son journal\Fn{Mémoire XX de cette édition.}.

9. Le cas où un module \(c\) peut être transformé en son complément \(\sqrt{1-c^2}=b\), mérite une attention particulière. En vertu de l'équation \(\frac{\varpi'}{\omega'}=\frac{n}{m}\cdot\frac{\varpi}{\omega}\), on aura alors
\[\frac{\varpi}{\omega}=\sqrt{\frac{m}{n}}\quad\text{et}\quad\frac{dy}{\Delta(y,b)}=\sqrt{mn}\frac{dx}{\Delta(x,c)}\cdot\]
Le module \(c\) sera déterminé par une équation algébrique, qui paraît être résoluble par des radicaux; au moins cela aura lieu si \(\frac{m}{n}\) est un carré parfait. Dans tous les cas il est facile d'exprimer \(c\) par des produits infinis. En effet, si \(\frac{\varpi}{\omega}=\sqrt{\frac{m}{n}}\), on a \NFolio{I}{527}\[\begin{aligned}\sqrt[4]{c}=\sqrt{2}.e^{-\frac{1}{8}\pi\sqrt{\frac{m}{n}}}\Sic{L17}.&\frac{\left(1+e^{-2\pi\sqrt{\frac{m}{n}}}\right)\left(1+e^{-4\pi\sqrt{\frac{m}{n}}}\right)\ldots}{\left(1+e^{-\pi\sqrt{\frac{m}{n}}}\right)\left(1+e^{-3\pi\sqrt{\frac{m}{n}}}\right)\ldots}\\=&\frac{\left(1-e^{-\pi\sqrt{\frac{n}{m}}}\right)\left(1-e^{-3\pi\sqrt{\frac{n}{m}}}\right)\ldots}{\left(1+e^{-\pi\sqrt{\frac{n}{m}}}\right)\left(1+e^{-3\pi\sqrt{\frac{n}{m}}}\right)\ldots}.\end{aligned}\]
Si deux modules \(c'\) et \(c\) peuvent être transformés l'un dans l'autre, ils auront entre eux une relation algébrique. Il ne paraît pas possible en général d'en tirer la valeur de \(c'\) en \(c\) à l'aide de radicaux\Fn{Dans le cas par exemple où \(y\) est de la forme: \[y=\sqrt{\frac{c^5}{c'}}\cdot\frac{x(a^2-x^2)(a_1^2-x^2)}{(1-c^2a^2x^2)(1-c^2a_1^2x^2)},\] l'équation entre \(c'\) et \(c\) est du sixième degré. Or je suis parvenu à démontrer rigoureusement, que si une équation du sixième degré est résoluble à l'aide de \emph{radicaux,} il doit arriver l'un de deux, ou cette équation sera décomposable en deux autres du troisième degré, dont les coefficiens dépendent d'une équation du second degré, ou elle sera décomposable en trois équations du second degré, dont les coefficiens sont déterminés par une équation du troisième degré. L'équation entre \(c'\) et \(c\) ne paraît guère être décomposable de cette manière.}, mais il est remarquable, que cela est toujours possible si \(c\) peut être transformé en son complément, par exemple si \(c^2=\frac{1}{2}\).

Les équations modulaires jouissent d'ailleurs de la propriété remarquable, que toutes leurs racines peuvent être exprimées \emph{rationnellement} par deux d'entre elles. De même on pourra exprimer toutes les racines par l'une d'elles à l'aide de radicaux.

10. On pourra développer la fonction \(\lambda\theta\) de la manière suivante:
\[\lambda\theta=\frac{\theta+a\theta^3+a'\theta^5+\cdots}{1+b'\theta^4+b''\theta^6+\cdots},\]
où le numérateur et le dénominateur sont des séries toujours convergentes. En faisant
\[\begin{aligned}\varphi\theta&=\theta+a\theta^3+a'\theta^5+\cdots\\f\theta&=1+b'\theta^4+b''\theta^6+\cdots\end{aligned}\]
ces deux fonctions auront la propriété exprimée par les deux équations \NFolio{I}{528}\[\begin{aligned}\varphi(\theta'+\theta).\varphi(\theta'-\theta)&=(\varphi\theta.f\theta')^2-(\varphi\theta'.f\theta)^2\Sic{L18},\\f(\theta'+\theta).f(\theta'-\theta)&=(f\theta.f\theta')^2-c^2(\varphi\theta.\varphi\theta')^2,\end{aligned}\]
où \(\theta'\) et \(\theta\) sont deux variables indépendantes. Ainsi par exemple si l'on fait \(\theta'=\theta\), on a
\[f(2\theta)=(f\theta)^4-c^2(\varphi\theta)^4.\]
Ces fonctions jouissent de beaucoup de propriétés remarquables.

11. Les formules présentées dans ce qui précède ont lieu avec quelques restrictions, si le module \(c\) est quelconque, réel ou imaginaire.

\ShortRule
\Head{\SecMark{I-28-s41}{PREMIÈRE PARTIE. DES FONCTIONS ELLIPTIQUES EN GÉNÉRAL.}PREMIÈRE PARTIE.}
\Head{DES FONCTIONS ELLIPTIQUES EN GÉNÉRAL.}
\ShortRule
\Head{\SecMark{I-28-s44}{CHAPITRE I. Propriétés générales des fonctions elliptiques.}CHAPITRE I.}
\Head{\emph{Propriétés générales des fonctions elliptiques.}}
Les fonctions elliptiques jouissent comme on sait de cette propriété remarquable, que la somme d'un nombre quelconque de fonctions peut être exprimée par une seule fonction de la même espèce, en y ajoutant une certaine expression \emph{algébrique} et \emph{logarithmique.} La découverte de cette propriété est due, si je ne me trompe, à M. \emph{Legendre.} La démonstration que cet illustre géomètre en a donnée, est fondée sur l'intégration algébrique de l'équation différentielle
\[\frac{dy}{\sqrt{\alpha+\beta y+\gamma y^2+\delta y^3+\varepsilon y^4}}=\frac{dx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}}\cdot\]
L'objet de ce chapitre sera de démontrer cette propriété des fonctions elliptiques, mais en nous appuyant sur des considérations différentes de celles de M. \emph{Legendre.}

\Head{\SecMark{I-28-s47}{§ 1. Démonstration d'un théorème fondamental.}§ 1.}
\Head{\emph{Démonstration d'un théorème fondamental.}}
Nous allons commencer par établir un théorème général qui servira de \NFolio{I}{529}fondement de tout ce qui va être exposé dans ce mémoire, et qui en même temps exprime une propriété très remarquable des fonctions elliptiques.

\emph{Théorème} I. Soient \(fx\) et \(\varphi x\) deux fonctions quelconques \emph{entières} de \(x\), l'une paire, l'autre impaire, et dont les coefficiens soient supposés variables. Cela posé, si l'on décompose la fonction entière paire
\[(fx)^2-(\varphi x)^2(\Delta x)^2\]
en facteurs de la forme \(x^2-x_1^2\), de sorte qu'on ait
\[(fx)^2-(\varphi x)^2(\Delta x)^2=A(x^2-x_1^2)(x^2-x_2^2)(x^2-x_3^2)\ldots(x^2-x_{\mu}^2),\tag{1}\]
où \(A\) est indépendant de l'indéterminée \(x\), je dis qu'on aura
\[\Pi x_1+\Pi x_2+\Pi x_3+\cdots+\Pi x_{\mu}=C-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a},\tag{2}\]
\(a\) désignant le paramètre de la fonction \(\Pi x\), de sorte que
\[\Pi x=\int\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta x}\cdot\tag{3}\]
La quantité \(C\) est la constante d'intégration.

\emph{Démonstration.} Supposons d'abord que tous les coefficiens des diverses puissances de \(x\) dans les fonctions \(fx\) et \(\varphi x\) soient les variables indépendantes. Alors toutes les quantités \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\) seront évidemment inégales et fonctions de ces variables. En désignant par \(x\) l'une quelconque d'entre elles, l'équation (1) donnera
\[(fx)^2-(\varphi x)^2(\Delta x)^2=0,\tag{4}\]
d'où
\[fx+\varphi x.\Delta x=0.\tag{5}\]
Cela posé, faisons pour abréger
\[\psi x=(fx)^2-(\varphi x)^2(\Delta x)^2,\]
et désignons par \(\psi'x\) la dérivée de cette fonction par rapport à \(x\) seul. De même désignons par la caractéristique \(\delta\) la différentiation qui se rapporte aux seules variables indépendantes. Alors on tire de l'équation (4) en différentiant
\[\psi'x.dx+2fx.\delta fx-2\varphi x.\delta\varphi x.(\Delta x)^2=0;\]
mais en vertu de l'équation (5) on a \NFolio{I}{530}\[\begin{aligned}fx&=-\varphi x.\Delta x,\\\varphi x(\Delta x)^2&=-fx.\Delta x,\end{aligned}\]
donc, en substituant,
\[\psi'x.dx-2\Delta x(\varphi x.\delta fx-fx.\delta\varphi x)=0.\]
De là on tire, en divisant par \(\left(1-\frac{x^2}{a^2}\right)\Delta x\),
\[\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta x}=\frac{2(\varphi x.\delta fx-fx.\delta\varphi x)}{\left(1-\frac{x^2}{a^2}\right)\psi'x},\]
et en intégrant
\[\Pi x=\int\frac{2(\varphi x.\delta fx-fx.\delta\varphi x)}{\left(1-\frac{x^2}{a^2}\right)\psi'x}\cdot\]
En faisant maintenant \(x=x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\), en ajoutant les résultats et en faisant pour abréger
\[2(\varphi x.\delta fx-fx.\delta\varphi x)=\theta x,\]
on obtiendra
\[\begin{aligned}&\Pi x_1+\Pi x_2+\cdots+\Pi x_{\mu}\\&\quad=\int\left(\frac{\theta x_1}{\left(1-\frac{x_1^2}{a^2}\right)\psi'x_1}+\frac{\theta x_2}{\left(1-\frac{x_2^2}{a^2}\right)\psi'x_2}+\cdots+\frac{\theta x_{\mu}}{\left(1-\frac{x_{\mu}^2}{a^2}\right)\psi'x_{\mu}}\right)\cdot\end{aligned}\tag{6}\]
Maintenant \(\theta x\) étant une fonction entière de \(x\) dont le degré est évidemment inférieur à celui de la fonction \(\psi x\), le second membre, d'après un théorème connu sur la décomposition des fonctions fractionnaires, se réduit à
\[\int\frac{a\theta a}{2\psi a},\]
ou, en substituant la valeur de \(\theta a\) et celle de \(\psi a\), à
\[a\int\frac{\varphi a.\delta fa-fa.\delta\varphi a}{(fa)^2-(\varphi a)^2(\Delta a)^2}\cdot\]
Cette intégrale se trouvera facilement; en effet, \(\Delta a\) étant constant, on aura en intégrant d'après les règles connues,
\[C-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a},\]
\(C\) étant la constante d'intégration. Cette fonction mise à la place du second membre de l'équation (6), donne précisément la formule (2) qu'il s'agissait de démontrer.

\NFolio{I}{531}La propriété de la fonction \(\Pi(x)\), exprimée par la formule (2), est d'autant plus remarquable, qu'elle aura lieu en supposant la fonction \(\Delta x\) racine carrée d'une fonction quelconque entière et paire de \(x\). En effet la démonstration précédente est fondée sur cette seule propriété de la fonction \(\Delta x\). On a ainsi une propriété générale d'une classe très étendue de fonctions transcendantes\Fn{Voyez sur ce sujet un mémoire inséré dans le tome III, p. 313, de ce journal. On trouve un théorème beaucoup plus général t. IV, p. 200.}.

La formule (2) étant démontrée pour le cas où les quantités \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\) sont inégales, il est évident qu'elle aura encore lieu en établissant entre les variables indépendantes des relations quelconques qui pourront rendre égales plusieurs des quantités \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\).

Il faut observer que les signes des radicaux \(\Delta x_1\), \(\Delta x_2\), \(\ldots\) \(\Delta x_{\mu}\) ne sont pas arbitraires. Ils doivent être pris tels qu'ils satisfassent aux équations
\[fx_1+\varphi x_1.\Delta x_1=0,\quad fx_2+\varphi x_2.\Delta x_2=0,\ldots fx_{\mu}+\varphi x_{\mu}.\Delta x_{\mu}=0,\tag{7}\]
qu'on tire de l'équation (5), en mettant pour \(x\) les valeurs \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\).

La formule (2) exprime une propriété de la fonction de la troisième espèce \(\Pi(x)\). Or rien n'est plus facile que d'en déduire des propriétés semblables des fonctions:
\[\varpi x=\int\frac{dx}{\Delta x}\quad\text{et}\quad\varpi_0x=\int\frac{x^2dx}{\Delta x}\cdot\tag{8}\]
D'abord si l'on fait \(a\) infini, on a \(\Pi x=\varpi x\); mais il est clair que la partie logarithmique de la formule (2) s'évanouira dans ce cas; le second membre se réduira donc à une constante, et par conséquent on aura
\[\varpi x_1+\varpi x_2+\cdots+\varpi x_{\mu}=C.\tag{9}\]
De même si l'on développe les deux membres de l'équation (2) suivant les puissances ascendantes de \(\frac{1}{a}\), on aura, en comparant les coefficiens de \(\frac{1}{a^2}\) dans les deux membres,
\[\varpi_0x_1+\varpi_0x_2+\cdots+\varpi_0x_{\mu}=C-p,\tag{10}\]
où \(p\) est une fonction \emph{algébrique} des variables, savoir le coefficient de \(\frac{1}{a^2}\) dans le développement de la fonction \NFolio{I}{532}\[\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}\]
suivant les puissances ascendantes de \(\frac{1}{a}\cdot\)

En vertu des formules (2, 9, 10) il est clair, qu'en désignant par \(\psi x\) une fonction quelconque de la forme:
\[\left\{\begin{aligned}&\quad\psi x=\int\left\{A+Bx^2+\frac{\alpha}{1-\frac{x^2}{a^2}}+\frac{\alpha_1}{1-\frac{x^2}{a_1^2}}+\cdots+\frac{\alpha_{\nu}}{1-\frac{x^2}{a_{\nu}^2}}\right\}\frac{dx}{\Delta x},\\&\text{on aura}\\&\quad\psi x_1+\psi x_2+\cdots+\psi x_{\mu}=C-B.p-\frac{\alpha a}{2\Delta a}\log\frac{fa+\varphi a\Delta a}{fa-\varphi a\Delta a}\\&\quad\quad-\frac{\alpha_1a_1}{2\Delta a_1}\log\frac{fa_1+\varphi a_1\Delta a_1}{fa_1-\varphi a_1\Delta a_1}-\cdots-\frac{\alpha_{\nu}a_{\nu}}{2\Delta a_{\nu}}\log\frac{fa_{\nu}+\varphi a_{\nu}\Delta a_{\nu}}{fa_{\nu}-\varphi a_{\nu}\Delta a_{\nu}}\cdot\end{aligned}\right.\tag{11}\]
On voit que cette équation a lieu quelle que soit la constante \(A\).

\Head{\SecMark{I-28-s57}{§ 2. Propriété fondamentale des fonctions elliptiques, tirée des formules précédentes.}§ 2.}
\Head{\emph{Propriété fondamentale des fonctions elliptiques, tirée des formules précédentes.}}
Dans ce qui précède les quantités \(x_1\), \(x_2\), \(x_3\), \(\ldots\) \(x_{\mu}\) sont regardées comme fonctions des coefficiens variables dans \(fx\) et \(\varphi x\). Supposons maintenant qu'on détermine ces coefficiens de manière qu'un certain nombre des quantités \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\) prennent des valeurs données mais variables. Soient
\[x_1,x_2,\ldots x_m\]
des variables indépendantes. Alors les coefficiens dans \(fx\), \(\varphi x\) deviendront des fonctions de ces quantités. En les substituant dans l'équation
\[(fx)^2-(\varphi x)^2(\Delta x)^2=0,\]
le premier membre sera divisible par le produit
\[(x^2-x_1^2)(x^2-x_2^2)\cdots(x^2-x_m^2),\]
et le quotient, égalé à zéro, donnera une équation du degré \(\mu-m\) par rapport à \(x^2\), dont les racines seront les \(\mu-m\) quantités
\[x_{m+1}^2,x_{m+2}^2,\ldots x_{\mu}^2,\]
qui par suite sont des fonctions algébriques de \(x_1\), \(x_2\), \(\ldots\) \(x_m\).

\NFolio{I}{533}Le cas le plus simple et le plus important est celui où le nombre \(\mu-m\) a la moindre valeur possible. Pour avoir ce minimum, il faut donner aux fonctions \(fx\) et \(\varphi x\) la forme la plus générale pour laquelle le degré de l'équation \((fx)^2-(\varphi x)^2(\Delta x)^2=0\) est égal à \(2\mu\).

Il est facile de voir que le plus grand nombre de coefficiens qu'il soit possible à introduire dans \(fx\) et \(\varphi x\), est \(\mu\). Mais, puisqu'en vertu de la forme des équations (7) on peut supposer un de ces coefficiens égal à l'unité, sans diminuer la généralité, on n'aura réellement que \(\mu-1\) indéterminées. On pourra donc faire \(m=\mu-1\), en sorte que toutes les quantités \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\), excepté une seule, seront des variables indépendantes. Par là on aura immédiatement la propriété fondamentale des fonctions elliptiques dont il a été question au commencement du chapitre.

Il y a deux cas différens à considérer, savoir \(\mu\) pair ou impair.

\emph{Premier cas, si \(\mu\) est pair et égal à} \(2n\).

\emph{A.} Si la fonction \(fx\) est paire et \(\varphi x\) impaire, il est clair que \(fx\) doit être du degré \(2n\), et \(\varphi x\) du degré \(2n-3\). Faisons donc
\[\left\{\begin{aligned}fx&=a_0+a_1x^2+a_2x^4+\cdots+a_{n-1}x^{2n-2}+x^{2n},\\\varphi x&=(b_0+b_1x^2+b_2x^4+\cdots+b_{n-2}x^{2n-4})x\end{aligned}\right.\tag{12}\]
et
\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=(x^2-x_1^2)(x^2-x_2^2)\ldots(x^2-x_{2n-1}^2)(x^2-y^2),\tag{13}\]
où nous avons mis \(y\) au lieu de \(x_{2n}\), qui sera une fonction des variables \(x_1\), \(x_2\), \(\ldots\) \(x_{2n-1}\). Les coefficiens \(a_0\), \(a_1\), \(a_2\), \(\ldots\) \(a_{n-1}\), \(b_0\), \(b_1\), \(\ldots\) \(b_{n-2}\) sont déterminés en fonction de \(x_1\), \(x_2\), \(\ldots\) à l'aide des \(\mu-1\) équations (7), savoir:
\[fx_1+\varphi x_1.\Delta x_1=0,\quad fx_2+\varphi x_2.\Delta x_2=0,\ldots fx_{2n-1}+\varphi x_{2n-1}.\Delta x_{2n-1}=0.\tag{13'}\]
Ces équations, étant linéaires par rapport aux inconnues, donneront celles-ci en fonction \emph{rationnelle} des quantités
\[x_1,x_2,\ldots x_{2n-1},\quad\Delta x_1,\Delta x_2,\ldots\Delta x_{2n-1}.\]
Il est clair qu'on pourra donner aux radicaux \(\Delta x_1\), \(\Delta x_2\), \(\ldots\) \(\Delta x_{2n-1}\) des signes arbitraires.

Pour avoir la valeur de \(y\), faisons dans l'équation (13) \(x=0\). Cela donne
\[a_0^2=x_1^2x_2^2\ldots x_{2n-1}^2.y^2,\]
d'où l'on tire \NFolio{I}{534}\[y=-\frac{a_0}{x_1.x_2\ldots x_{2n-1}}\cdot\tag{14}\]
La quantité \(y\) est donc une fonction rationnelle des variables \(x_1\), \(x_2\), \(\ldots\) et des radicaux correspondans. Si maintenant \(y\) a cette valeur et si l'on fait de plus
\[\Delta x_{2n}=-\Delta y,\]
les formules (2, 9, 10) donneront
\[\left\{\begin{aligned}\varpi x_1+\varpi x_2+\cdots+\varpi x_{2n-1}&=\varpi y+C,\\\varpi_0x_1+\varpi_0x_2+\cdots+\varpi_0x_{2n-1}&=\varpi_0y-b_{n-2}+C,\\\Pi x_1+\Pi x_2+\cdots+\Pi x_{2n-1}&=\Pi y-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}+C.\end{aligned}\right.\tag{15}\]
Quant aux fonctions \(\varpi y\), \(\varpi_0y\), \(\Pi y\), il faut bien observer que le signe du radical \(\Delta y\) n'est pas toujours le même. Il est dans tous les cas déterminé par la dernière des équations (7) qui, en mettant pour \(x_{2n}\) et \(\Delta x_{2n}\) leurs valeurs \(y\) et \(-\Delta y\), deviendra
\[fy-\varphi y.\Delta y=0.\]
On en tire
\[\Delta y=\frac{fy}{\varphi y},\tag{16}\]
ce qui fait voir que le radical \(\Delta y\), comme \(y\), est une fonction \emph{rationnelle} des quantités \(x_1\), \(x_2\), \(\ldots\) \(\Delta x_1\), \(\Delta x_2\) \(\ldots\)

La fonction \(y\) a la propriété d'être zéro en même temps que les variables \(x_1\), \(x_2\), \(\ldots\) \(x_{2n-1}\). En effet si l'on fait
\[x_1=x_2=\cdots=x_{2n-1}=0,\]
l'équation (13) ne pourra subsister à moins que tous les coefficiens \(a_0\), \(a_1\), \(\ldots\) \(a_{n-1}\), \(b_0\), \(b_1\), \(\ldots\) \(b_{n-2}\) ne soient égaux à zéro, donc cette équation se réduit à
\[x^{4n}=x^{4n-2}(x^2-y^2),\]
donc on aura \(y=0\).

On pourrait donner le signe contraire au second membre de l'équation (14). Celui que nous avons choisi est tel que le radical \(\Delta y\) se réduit à \(+1\), en supposant \(x_1=x_2=x_3=\cdots=x_{2n-1}=0\), et en même temps \(\Delta x_1=\Delta x_2=\cdots=\Delta x_{2n-1}=+1\). Pour démontrer cela, supposons \(x_1\), \(x_2\), \(\ldots\) \(x_{2n-1}\) infiniment petits; on aura alors \NFolio{I}{535}\[\Delta x_1=\Delta x_2=\cdots=\Delta x_{2n-1}=1,\]
et par conséquent les équations (13') font voir que \(x_1\), \(x_2\), \(\ldots\) \(x_{2n-1}\) satisfont à l'équation
\[x^{2n}+a_{n-1}x^{2n-2}+b_{n-2}x^{2n-3}+\cdots+b_0x+a_0=0.\tag{17}\]
Cette équation étant du degré \(2n\), doit avoir encore une racine. En la désignant par \(z\), on aura
\[a_0=z.x_1.x_2\ldots x_{2n-1},\]
donc en vertu de l'équation (14),
\[z=-y.\]
L'équation est donc satisfaite en faisant \(x=-y\). Or cela donne
\[y^{2n}+a_{n-1}y^{2n-2}+\cdots+a_1y^2+a_0=(b_0+b_1y^2+\cdots+b_{n-2}y^{2n-4})y,\]
donc en vertu de l'équation (16):
\[\Delta y=+1.\tag{18}\]
On pourra encore remarquer que \(y\) se réduit pour des valeurs infiniment petites de \(x_1\), \(x_2\), \(\ldots\) \(x_{2n-1}\) à \(x_1+x_2+\cdots+x_{2n-1}\). On le voit par l'équation (17), qui, n'ayant pas de second terme, donnera la somme des racines égale à zéro, c'est-à-dire
\[x_1+x_2+\cdots+x_{2n-1}-y=0,\]
donc
\[y=x_1+x_2+\cdots+x_{2n-1}.\tag{19}\]

\emph{B.} Si \(fx\) est impair et \(\varphi x\) pair, \(fx\) doit être du degré \(2n-1\) et \(\varphi x\) du degré \(2n-2\). Donc on aura dans ce cas \(2n-1\) coefficiens indéterminés, et on parviendra à des formules semblables aux formules (15); mais la fonction \(y\) aura une valeur différente. Il sera facile de démontrer qu'elle sera égale à \(\frac{1}{cy}\), la valeur de \(y\) étant déterminée par l'équation (14).

\emph{Second cas, si \(\mu\) est un nombre impair et égal à} \(2n+1\).

\emph{A.} Si \(fx\) est impair et \(\varphi x\) pair, on aura
\[\left\{\begin{aligned}fx&=(a_0+a_1x^2+a_2x^4+\cdots+a_{n-1}x^{2n-2}+x^{2n})x,\\\varphi x&=b_0+b_1x^2+b_2x^4+\cdots+b_{n-1}x^{2n-2},\end{aligned}\right.\tag{20}\]
\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=(x^2-x_1^2)(x^2-x_2^2)\ldots(x^2-x_{2n}^2)(x^2-y^2).\tag{21}\] \NFolio{I}{536}Les coefficiens \(a_0\), \(a_1\), \(\ldots\) \(a_{n-1}\), \(b_0\), \(b_1\), \(\ldots\) \(b_{n-1}\) sont déterminés par les \(2n\) équations linéaires
\[fx_1+\varphi x_1.\Delta x_1=0,\quad fx_2+\varphi x_2.\Delta x_2=0,\ldots fx_{2n}+\varphi x_{2n}.\Delta x_{2n}=0.\tag{22}\]
La fonction \(y\) le sera par l'équation
\[y=\frac{b_0}{x_1.x_2\ldots x_{2n}},\tag{23}\]
qu'on obtiendra, en faisant dans (21) \(x=0\). Enfin le radical \(\Delta y\) est déterminé par
\[\Delta y=\frac{fy}{\varphi y}\cdot\tag{24}\]

Cela posé on aura
\[\left\{\begin{aligned}\varpi x_1+\varpi x_2+\cdots+\varpi x_{2n}&=\varpi y+C,\\\varpi_0x_1+\varpi_0x_2+\cdots+\varpi_0x_{2n}&=\varpi_0y-b_{n-1}+C,\\\Pi x_1+\Pi x_2+\cdots+\Pi x_{2n}&=\Pi y-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}+C.\end{aligned}\right.\tag{25}\]
Les fonctions \(y\) et \(\Delta y\) sont, comme dans le cas précédent, des fonctions rationnelles des variables \(x_1\), \(x_2\), \(\ldots\) \(x_{2n}\) et des radicaux \(\Delta x_1\), \(\Delta x_2\), \(\ldots\) \(\Delta x_{2n}\), et on démontrera de la même manière, qu'on aura pour des valeurs infiniment petites de \(x_1\), \(x_2\), \(\ldots\) \(x_{2n}\),
\[y=x_1+x_2+\cdots+x_{2n},\quad\Delta y=+1,\tag{26}\]
si l'on suppose en même temps que les radicaux \(\Delta x_1\), \(\Delta x_2\), \(\ldots\) \(\Delta x_{2n}\) se réduisent à \(+1\); donc \(y\) s'évanouira simultanément avec les variables.

Les formules (25) pourront d'ailleurs être déduites sur le champ de celles du premier cas, en y faisant \(x_{2n-1}=0\), et changeant ensuite \(n\) en \(n+1\).

\emph{B.} Si \(fx\) est pair et \(\varphi x\) impair, on parviendra à des formules semblables. La valeur qui en résultera pour la fonction \(y\), sera égale à \(\frac{1}{cy}\), où \(y\) est déterminé par la formule (23).

On voit par les formules (15, 25), qu'on pourra toujours exprimer la somme d'un nombre donné de fonctions par une seule fonction de la même espèce, en y ajoutant, pour les fonctions de la première espèce, une \emph{constante}, pour celles de la seconde espèce une certaine fonction \emph{algébrique}, et pour celles de la troisième espèce une fonction \emph{logarithmique.}

\NFolio{I}{537}En remarquant qu'une intégrale quelconque de la forme
\[\int\frac{\theta x.dx}{\Delta x},\]
peut être réduite aux fonctions \(\varpi x\) et \(\varpi_0x\) et à un certain nombre de fonctions de la troisième espèce, en y ajoutant une expression algébrique et logarithmique, il est clair qu'en faisant
\[\psi x=\int\frac{\theta x.dx}{\Delta x},\]
on aura la relation
\[\psi x_1+\psi x_2+\psi x_3+\cdots=\psi y+v+C,\tag{27}\]
où \(v\) est exprimable par des fonctions algébriques et logarithmiques.

En vertu des formules (15, 25) il est clair que la fonction \(v\) ne change pas de valeur, si l'on ajoute à la fonction rationnelle \(\theta x\) une quantité constante quelconque, de sorte qu'on peut supposer également
\[\psi x=\int(A+\theta x)\frac{dx}{\Delta x}\cdot\]
Je dis maintenant que la fonction \(\psi\) est la seule qui puisse satisfaire à l'équation (27). En effet si l'on différentie cette équation par rapport à l'une des variables indépendantes \(x_1\), \(x_2\), \(\ldots\), par exemple à \(x_1\), on aura
\[\psi'x_1.dx_1=\psi'y\frac{dy}{dx_1}dx_1+\frac{dv}{dx_1}dx_1.\]
Cela posé, si l'on suppose toutes les quantités \(x_3\), \(x_4\), \(\ldots\) \(y\) égales à des constantes déterminées, on aura, en mettant \(x\) pour \(x_1\), et en faisant
\[\begin{gathered}\psi'y=A,\quad\frac{dv}{dx_1}=p,\quad\frac{dy}{dx_1}=q:\\\psi'x.dx=Aqdx+pdx,\end{gathered}\]
d'où l'on tire
\[\psi x=\int(Aq+p)dx.\]
La fonction \(\psi x\) ne pourra donc contenir qu'une seule constante indéterminée \(A\), et par conséquent
\[\psi x=\int(A+\theta x)\frac{dx}{\Delta x}\]
est son expression générale.

Les propriétés exprimées par les formules de ce paragraphe appartiennent \NFolio{I}{538}donc aux seules fonctions elliptiques. C'est pourquoi je les ai nommées \emph{fondamentales.}

Dans les formules que nous avons données, \(y\) a une valeur unique, mais on pourra satisfaire aux mêmes formules, en mettant pour \(y\) une expression algébrique contenant une constante arbitraire. En effet, pour avoir une telle expression, il suffit de supposer une des variables \(x_1\), \(x_2\), \(x_3\), \(\ldots\) égale à une constante arbitraire, et la valeur de \(y\) qu'on obtiendra ainsi, sera la plus générale possible, comme on sait par la théorie de l'intégration des équations différentielles du premier ordre, dont l'intégrale complète ne contient qu'une seule constante arbitraire.

A l'aide des formules (15, 25) on pourra exprimer la somme d'un nombre quelconque de fonctions par une seule fonction. Il est facile d'en tirer les formules suivantes:
\[\left\{\begin{aligned}\frac{\mu_1}{\mu}\varpi x_1+\frac{\mu_2}{\mu}\varpi x_2+\cdots+\frac{\mu_n}{\mu}\varpi x_n&=C+\varpi y,\\\frac{\mu_1}{\mu}\varpi_0x_1+\frac{\mu_2}{\mu}\varpi_0x_2+\cdots+\frac{\mu_n}{\mu}\varpi_0x_n&=\varpi_0y-p+C,\\\frac{\mu_1}{\mu}\Pi x_1+\frac{\mu_2}{\mu}\Pi x_2+\cdots+\frac{\mu_n}{\mu}\Pi x_n&=\Pi y-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}+C,\end{aligned}\right.\tag{28}\]
où \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_n\), \(\mu\) désignent des nombres entiers quelconques, et où \(y\) est une fonction \emph{algébrique} des variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\), de même que les coefficiens de \(fa\) et \(\varphi a\). Pour avoir ces formules, il suffit de supposer dans (13) et (21) un certain nombre des quantités \(x_1\), \(x_2\), \(\ldots\) \(y\) égales entre elles.

Pour déterminer \(y\), \(fx\), \(\varphi x\), on aura cette équation
\[\begin{aligned}&(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)\\&\quad=(x^2-x_1^2)^{\mu_1}(x^2-x_2^2)^{\mu_2}\ldots(x^2-x_n^2)^{\mu_n}(x^2-y^2)^{\mu},\end{aligned}\tag{29}\]
qui doit avoir lieu pour une valeur quelconque de \(x\).

\Head{\SecMark{I-28-s81}{§ 3. Application au cas où deux fonctions sont données.}§ 3.}
\Head{\emph{Application au cas où deux fonctions sont données.}}
Pour réduire deux fonctions à une seule, il suffit de supposer, dans les formules (25), \(n=1\). On aura alors
\[fx=a_0x+x^3,\quad\varphi x=b_0,\] \NFolio{I}{539}et pour déterminer les deux constantes \(a_0\) et \(b_0\), on aura les deux équations
\[a_0x_1+x_1^3+b_0\Delta x_1=0,\quad a_0x_2+x_2^3+b_0\Delta x_2=0,\]
qui donnent
\[a_0=\frac{x_2^3\Delta x_1-x_1^3\Delta x_2}{x_1\Delta x_2-x_2\Delta x_1},\quad b_0=\frac{x_2x_1^3-x_1x_2^3}{x_1\Delta x_2-x_2\Delta x_1}\cdot\]
Connaissant \(b_0\), on aura la valeur de \(y\) par la formule (23), savoir pour \(n=1\)
\[y=\frac{b_0}{x_1x_2};\]
donc
\[y=\frac{x_1^2-x_2^2}{x_1\Delta x_2-x_2\Delta x_1},\tag{30}\]
ou bien, en multipliant haut et bas par \(x_1\Delta x_2+x_2\Delta x_1\),
\[y=\frac{x_1\Delta x_2+x_2\Delta x_1}{1-c^2x_1^2x_2^2}\cdot\tag{31}\]
Si l'on exprime \(a_0\) et \(b_0\) en \(x_1\), \(x_2\), \(y\), on aura ces expressions très simples:
\[b_0=x_1x_2y,\quad a_0=\frac{1}{2}(c^2x_1^2x_2^2y^2-x_1^2-x_2^2-y^2).\tag{32}\]
L'expression de \(a_0\) se tire de l'équation
\[(a_0x+x^3)^2-b_0^2(1-x^2)(1-c^2x^2)=(x^2-x_1^2)(x^2-x_2^2)(x^2-y^2),\]
en égalant entre eux les coefficiens de \(x^4\) dans les deux membres.

Les fonctions \(a_0\) et \(y\) étant déterminées comme on vient de le voir, les formules (25) donneront, en faisant \(n=1\),
\[\left\{\begin{aligned}\varpi x_1+\varpi x_2&=\varpi y+C,\\\varpi_0x_1+\varpi_0x_2&=\varpi_0y-x_1x_2y+C,\\\Pi x_1+\Pi x_2&=\Pi y-\frac{a}{2\Delta a}\log\frac{a_0a+a^3+x_1x_2y\Delta a}{a_0a+a^3-x_1x_2y\Delta a}+C.\end{aligned}\right.\tag{33}\]
Quant à la valeur du radical \(\Delta y\), elle est donnée par l'équation (24)
\[\Delta y=\frac{fy}{\varphi y}=\frac{a_0y+y^3}{b_0},\]
c'est-à-dire
\[\Delta y=\frac{a_0+y^2}{x_1x_2}\cdot\tag{34}\]
Pour réduire la différence de deux fonctions à une seule, il suffit de changer \NFolio{I}{540}le signe de \(x_2\) dans les formules précédentes. La valeur de \(y\) deviendra alors
\[y=\frac{x_1\Delta x_2-x_2\Delta x_1}{1-c^2x_1^2x_2^2}=\frac{x_1^2-x_2^2}{x_1\Delta x_2+x_2\Delta x_1}\cdot\tag{35}\]
Si dans les formules (33) on fait \(x_2\) égal à une constante arbitraire, on aura la relation qui doit avoir lieu entre les variables de deux fonctions pour qu'elles soient réductibles l'une à l'autre. En faisant \(x_2=e\), \(x_1=x\), on aura
\[y=\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2}\quad\text{et}\quad\varpi x=\varpi y+C.\tag{36}\]
En différentiant, il viendra
\[\frac{dy}{\Delta y}=\frac{dx}{\Delta x}\cdot\tag{37}\]
L'intégrale complète de cette équation est donc exprimée par l'équation algébrique (36), \(e\) étant la constante arbitraire. Parmi les intégrales particulières on doit remarquer les suivantes:

1) \(y=x\), qui répond à \(e=0\), \(\Delta y=\Delta x\),

2) \(y=\pm\frac{1}{cx}\), qui répond à \(e=\frac{1}{0}\), \(\Delta y=\mp\frac{\Delta x}{cx^2}\),

3) \(y=\sqrt{\frac{1-x^2}{1-c^2x^2}}\), qui répond à \(e=1\), \(\Delta y=\frac{(c^2-1)x}{1-c^2x^2}\),

4) \(y=\frac{1}{c}\sqrt{\frac{1-c^2x^2}{1-x^2}}\), qui répond à \(e=\frac{1}{c}\), \(\Delta y=\frac{(1-c^2)x}{(1-x^2)c}\cdot\)

\Head{\SecMark{I-28-s89}{§ 4. Application au cas où toutes les fonctions données sont égales.}§ 4.}
\Head{\emph{Application au cas où toutes les fonctions données sont égales.}}
Si l'on fait dans les formules (15, 25).\Sic{M0278}
\[x_1=x_2=x_3=\cdots=x,\quad\Delta x_1=\Delta x_2=\Delta x_3=\cdots=\Delta x,\]
on aura celles-ci:
\[\left\{\begin{aligned}\mu\varpi x&=\varpi y+C,\\\mu\varpi_0x&=\varpi_0y-p+C,\\\mu\Pi x&=\Pi y-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}+C,\end{aligned}\right.\tag{38}\] \NFolio{I}{541}où
\[(fz)^2-(\varphi z)^2(1-z^2)(1-c^2z^2)=(z^2-x^2)^{\mu}(z^2-y^2),\tag{39}\]
\(z\) étant indéterminé.

La fonction \(y\) est déterminée par les équations (14, 23):
\[y=-\frac{a_0}{x^{\mu}},\quad y=\frac{b_0}{x^{\mu}}\cdot\tag{40}\]
La première a lieu si \(\mu=2n-1\), la seconde si \(\mu=2n\). Les équations (13', 22), qui doivent déterminer les coefficiens \(a_0\), \(a_1\), \(a_2\), \(\ldots\), \(b_0\), \(b_1\), \(b_2\), \(\ldots\), se réduiront dans le cas que nous considérons à une seule, savoir
\[fx+\varphi x.\Delta x=0,\]
mais d'après les principes du calcul différentiel, cette équation doit encore avoir lieu, en la différentiant par rapport à \(x\) seul un nombre quelconque de fois moindre que \(\mu\). On aura donc en tout \(\mu\) équations linéaires entre les \(\mu\) inconnues; on en tire leurs valeurs en fonction rationnelle de la variable \(x\) et du radical \(\Delta x\). Connaissant \(a_0\), \(a_1\), \(a_2\), \(\ldots\), \(b_0\), \(b_1\), \(b_2\), \(\ldots\), on aura ensuite la valeur de \(\Delta y\) par l'équation
\[\Delta y=\frac{fy}{\varphi y}\cdot\]
On pourrait ainsi déterminer toutes les quantités nécessaires, mais pour mieux approfondir les propriétés de la fonction \(y\), nous allons traiter le problème d'une autre manière, qui conduira successivement aux valeurs de \(y\) qui répondent aux valeurs 1, 2, 3, etc. de \(\mu\).

Désignons par \(x_{\mu}\) la valeur de \(y\) qui répond à \(\mu\). On aura
\[\varpi x_{\mu}=C+\mu\varpi x,\]
donc
\[\varpi(x_{\mu+m})=C+\varpi x_{\mu}+\varpi x_m,\]
mais si l'on fait
\[y=\frac{x_m\Delta x_{\mu}+x_{\mu}\Delta x_m}{1-c^2x_m^2x_{\mu}^2},\]
on aura, en vertu des équations (31, 33)
\[\varpi x_m+\varpi x_{\mu}=\varpi y,\]
donc
\[\varpi x_{\mu+m}=C+\varpi y.\tag{41}\]
La valeur la plus générale de \(x_{\mu+m}\), qui satisfera à cette équation est \NFolio{I}{542}\[x_{\mu+m}=\frac{y\Delta e+e\Delta y}{1-c^2e^2y^2},\tag{41'}\]
où \(e\) est une constante. Pour la déterminer, soit \(x\) infiniment petit; on aura alors
\[x_m=mx,\quad x_{\mu}=\mu x,\quad x_{\mu+m}=(m+\mu)x,\quad\Delta x_m=\Delta x_{\mu}=1;\]
donc
\[y=(m+\mu)x,\quad\Delta y=1.\]
L'équation (41') donnera donc
\[(m+\mu)x=(m+\mu)x\Delta e+e,\]
donc \(e=0\), \(\Delta e=1\) et par suite \(x_{m+\mu}=y\), c'est-à-dire que
\[x_{\mu+m}=\frac{x_{\mu}\Delta x_m+x_m\Delta x_{\mu}}{1-c^2x_m^2x_{\mu}^2}\cdot\tag{42}\]
On aura de la même manière
\[x_{\mu-m}=\frac{x_{\mu}\Delta x_m-x_m\Delta x_{\mu}}{1-c^2x_m^2x_{\mu}^2}\cdot\tag{43}\]
La première de ces formules servira à trouver \(x_{\mu+m}\), lorsqu'on connaît \(x_m\) et \(x_{\mu}\); on pourra donc former successivement les fonctions
\[x_2,x_3,x_4,x_5,\ldots,\]
en remarquant que \(x_1=x\), \(\Delta x_1=\Delta x\).

Si l'on fait \(m=1\), on trouvera
\[x_{\mu+1}=-x_{\mu-1}+\frac{2x_{\mu}\Delta x}{1-c^2x^2x_{\mu}^2}\cdot\tag{44}\]
En remarquant que
\[x_0=0,\quad x_1=x,\]
cette formule fait voir que \(x_{\mu}\) est une fonction rationnelle de \(x\), si \(\mu\) est un nombre impair, et que \(x_{\mu}\) est de la forme \(p\Delta x\), où \(p\) est rationnel, si \(\mu\) est un nombre pair. Dans le premier cas \(\frac{\Delta x_{\mu}}{\Delta x}\) est rationnel, et dans le second \(\Delta x_{\mu}\) le sera. On voit également que \(x_{\mu}\) s'évanouira en même temps que \(\Delta x\), si \(\mu\) est un nombre pair. Les quantités
\[x_{2\mu+1},\quad\frac{\Delta x_{2\mu+1}}{\Delta x},\quad\frac{x_{2\mu}}{\Delta x},\quad\Delta x_{2\mu}\]
sont donc des fonctions rationnelles de \(x\).

Si l'on multiplie entre elles les deux formules (42, 43), il viendra \NFolio{I}{543}\[x_{\mu+m}.x_{\mu-m}=\frac{x_{\mu}^2-x_m^2}{1-c^2x_{\mu}^2x_m^2},\tag{44'}\]
équation qui paraît être la relation la plus simple qu'on puisse établir entre les fonctions \(x_{\mu}\). En y faisant \(m=\mu-1\), on aura
\[x_{2\mu-1}=\frac{1}{x}\frac{x_{\mu}^2-x_{\mu-1}^2}{1-c^2x_{\mu}^2x_{\mu-1}^2}\cdot\tag{45}\]
De même si dans la formule (42) on fait \(m=\mu\), on aura
\[x_{2\mu}=\frac{2x_{\mu}\Delta x_{\mu}}{1-c^2x_{\mu}^4}\cdot\tag{46}\]
Ces deux formules paraissent être les plus commodes pour calculer successivement les fonctions \(x_2\), \(x_3\), \(x_4\), \(\ldots\)

Pour trouver les expressions les plus simples de \(x_{\mu}\), supposons
\[x_{\mu}=\frac{p_{\mu}}{q_{\mu}},\quad\Delta x_{\mu}=\frac{r_{\mu}}{q_{\mu}^2},\tag{47}\]
où \(p_{\mu}^2\), \(q_{\mu}\) sont des fonctions entières de \(x\) sans diviseur commun. En mettant ces valeurs dans l'équation (46), on aura
\[\frac{p_{2\mu}}{q_{2\mu}}=\frac{2p_{\mu}q_{\mu}r_{\mu}}{q_{\mu}^4-c^2p_{\mu}^4}\cdot\]
Or il est évident que la fraction du second membre est réduite à sa plus simple expression; donc on aura séparément
\[p_{2\mu}=2p_{\mu}q_{\mu}r_{\mu},\quad q_{2\mu}=q_{\mu}^4-c^2p_{\mu}^4.\tag{48}\]
En faisant les mêmes substitutions dans l'équation (45), on obtiendra
\[\frac{x.p_{2\mu-1}}{q_{2\mu-1}}=\frac{p_{\mu}^2q_{\mu-1}^2-q_{\mu}^2p_{\mu-1}^2}{q_{\mu}^2q_{\mu-1}^2-c^2p_{\mu}^2p_{\mu-1}^2}\cdot\tag{49}\]
Or je dis que la fraction du second membre est nécessairement réduite à sa plus simple expression. En effet si l'on avait pour une même valeur de \(x\)
\[p_{\mu}^2q_{\mu-1}^2-q_{\mu}^2p_{\mu-1}^2=0,\quad q_{\mu}^2q_{\mu-1}^2-c^2p_{\mu}^2p_{\mu-1}^2=0,\]
on aurait encore
\[x_{\mu}^2=x_{\mu-1}^2,\quad1-c^2x_{\mu}^2x_{\mu-1}^2=0.\]
Mais on a en général
\[x_{2\mu-1}=\frac{x_{\mu}\Delta x_{\mu-1}+x_{\mu-1}\Delta x_{\mu}}{1-c^2x_{\mu}^2x_{\mu-1}^2}=\frac{x_{\mu}^2-x_{\mu-1}^2}{x_{\mu}\Delta x_{\mu-1}-x_{\mu-1}\Delta x_{\mu}},\]
donc aussi
\[x_{\mu}\Delta x_{\mu-1}=x_{\mu-1}\Delta x_{\mu}=0,\] \NFolio{I}{544}ou bien
\[x_{\mu}^2(1-x_{\mu-1}^2)(1-c^2x_{\mu-1}^2)=0=x_{\mu-1}^2(1-x_{\mu}^2)(1-c^2x_{\mu}^2),\]
ce qui est impossible, car il fallait
\[x_{\mu}^2=\pm\frac{1}{c}\cdot\]
Cela posé, l'équation (49) donnera
\[p_{2\mu-1}=\frac{1}{x}(p_{\mu}^2q_{\mu-1}^2-q_{\mu}^2p_{\mu-1}^2),\quad q_{2\mu-1}=q_{\mu}^2q_{\mu-1}^2-c^2p_{\mu}^2p_{\mu-1}^2.\tag{50}\]
Si donc on détermine successivement les fonctions
\[p_2,q_2,p_3,q_3,p_4,q_4,\ldots\]
par les équations (48, 50), \(\frac{p_{\mu}}{q_{\mu}}\) sera toujours réduit à sa plus simple expression.

On pourra faire \(p_1=x\), \(q_1=1\). D'après la forme des expressions (48, 50) il est clair que

1) \(p_{2\mu-1}\) est une fonction entière et impaire de \(x\) du degré \((2\mu-1)^2\),

2) \(p_{2\mu}=p'\Delta x\), où \(p'\) est une fonction entière et impaire du degré \((2\mu)^2-3\),

3) \(q_{\mu}\) est une fonction entière et paire du degré \(\mu^2-1\) ou \(\mu^2\), selon que \(\mu\) est impair ou pair. Les fonctions \(x_{2\mu-1}\) et \(x_{2\mu}\) auront donc la forme suivante:
\[x_{2\mu-1}=\frac{x(A_0+A_2x^2+A_4x^4+\cdots+A_{(2\mu-1)^2-1}x^{(2\mu-1)^2-1})}{1+A_2^1x^2+A_4^1x^4+\cdots+A_{(2\mu-1)^2-1}^1x^{(2\mu-1)^2-1}},\tag{51}\]
\[x_{2\mu}=\frac{x\Delta x(B_0+B_2x^2+B_4x^4+\cdots+B_{4\mu^2-4}x^{(2\mu)^2-4})}{1+B_2^1x^2+B_4^1x^4+\cdots+B_{4\mu^2}^1x^{(2\mu)^2}}\cdot\tag{52}\]
On aura par exemple
\[x_2=\frac{2x\Delta x}{1-c^2x^4},\quad x_3=x\frac{3-4(1+c^2)x^2+6c^2x^4-c^4x^8}{1-6c^2x^4+4c^2(1+c^2)x^6-3c^4x^8}\cdot\tag{53}\]

Il est facile de voir que les coefficiens \(A_0\), \(A_2\), \(\ldots\) \(A_2^1\), \(A_4^1\), \(\ldots\) \(B_0\), \(B_2\), \(\ldots\) \(B_2^1\), \(B_4^1\), \(\ldots\) seront des fonctions entières de \(c^2\). On a toujours
\[A_0=2\mu-1,\quad B_0=2\mu\quad\text{et}\quad A_2^1=B_2^1=0.\]

La fonction \(x_{2\mu}\) est, comme on le voit, irrationnelle; or on peut facilement trouver une fonction rationnelle \(y\) qui satisfasse à l'équation
\[\frac{dy}{\Delta y}=2\mu\frac{dx}{\Delta x}\cdot\] \NFolio{I}{545}Une telle fonction est la suivante
\[y=\sqrt{\frac{1-x_{2\mu}^2}{1-c^2x_{2\mu}^2}}=\frac{\Delta x_{2\mu}}{1-c^2x_{2\mu}^2},\tag{54}\]
car on a, en vertu de la relation (37),
\[\frac{dy}{\Delta y}=\frac{dx_{2\mu}}{\Delta x_{2\mu}},\]
et \(y\) est rationnel, puisque les fonctions \(\Delta x_{2\mu}\) et \(x_{2\mu}^2\) le sont. On se convaincra aisément que cette fonction \(y\) aura la forme
\[y=\frac{1+\alpha x^2+\cdots+\beta x^{(2\mu)^2}}{1+\alpha'x^2+\cdots+\beta'x^{(2\mu)^2}}.\tag{55}\]
Pour \(\mu=1\), on aura
\[y=\frac{1-2x^2+c^2x^4}{1-2c^2x^2+c^2x^4}.\tag{56}\]
Nous verrons dans la suite comment on pourra décomposer les fonctions \(x_\mu\) et \(y\) en facteurs et en fractions partielles.

Nous montrerons de même que les équations précédentes sont toujours résolubles \emph{algébriquement} par rapport à \(x\), de sorte qu'on peut exprimer \(x\) en \(x_\mu\) à l'aide de \emph{radicaux.}

\Head{\SecMark{I-28-s104}{CHAPITRE II. Sur la relation la plus générale possible entre un nombre quelconque de fonctions elliptiques.}CHAPITRE II.}
\Head{\emph{Sur la relation la plus générale possible entre un nombre quelconque de fonctions elliptiques.}}
Après avoir établi dans le chapitre précédent les propriétés fondamentales des fonctions elliptiques, nous allons maintenant en faire l'application au problème général que nous nous sommes proposé. Nous ferons voir qu'on pourra en ramener la solution à celle de quelques autres problèmes plus simples.

\Head{\SecMark{I-28-s107}{§ 1. Sur la forme qu'on pourra donner à l'intégrale d'une différentielle quelconque algébrique, en supposant cette intégrale exprimable par des fonctions algébriques, logarithmiques et elliptiques.}§ 1.}
\Head{\emph{Sur la forme qu'on pourra donner à l'intégrale d'une différentielle quelconque algébrique, en supposant cette intégrale exprimable par des fonctions algébriques, logarithmiques et elliptiques.}}
Soient \(x_1\), \(x_2\), \(x_3\), \(\ldots\) \(x_\mu\) des variables en nombre quelconque, liées entre elles par des équations algébriques dont le nombre est moindre que \NFolio{I}{546}celui des variables. Soient \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\) des fonctions algébriques quelconques de ces variables et supposons que la différentielle
\[y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu\]
soit complète et que son intégrale soit exprimable à l'aide de fonctions algébriques, logarithmiques et elliptiques, de sorte que l'on ait
\[\begin{aligned}\int(y_1dx_1&+y_2dx_2+\cdots+y_\mu dx_\mu)\\&=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu\\&\quad+\alpha_1.\psi_1t_1+\alpha_2.\psi_2t_2+\cdots+\alpha_n.\psi_nt_n,\end{aligned}\tag{57}\]
\(A_1\), \(A_2\), \(\ldots\) \(A_\nu\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) étant des quantités constantes, \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_\nu\), \(t_1\), \(t_2\), \(\ldots\) \(t_n\) des fonctions \emph{algébriques} des variables \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), et \(\psi_1\), \(\psi_2\), \(\psi_3\), \(\ldots\) \(\psi_n\) des fonctions elliptiques quelconques des trois espèces avec des \emph{modules et des paramètres quelconques.} Désignons respectivement par \(c_1\), \(c_2\), \(\ldots\) \(c_n\) les modules de ces fonctions, et faisons pour abréger
\[\pm\sqrt{(1-x^2)(1-c_m^2x^2)}=\Delta_mx,\tag{58}\]
de sorte qu'on ait en général
\[\psi_mx=\int\frac{\theta'dx}{\Delta_mx},\tag{59}\]
\(\theta'\) étant une fonction rationnelle de \(x^2\) de l'une des trois formes
\[1,\quad x^2,\quad\frac{1}{1-\frac{x^2}{a^2}},\]
selon que \(\psi_mx\) est une fonction de la première, de la seconde ou de la troisième espèce. Nous pourrons même supposer que \(\theta'\) soit une fonction rationnelle quelconque de \(x\).

On pourra regarder un certain nombre des quantités \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\) comme des variables indépendantes. Soient celles-ci les \(m\) premières:
\[x_1, x_2, x_3, \ldots x_m;\tag{60}\]
alors toutes les quantités
\[x_{m+1}, x_{m+2}, \ldots x_\mu; t_1, t_2, \ldots t_n; u; v_1, v_2, \ldots v_\nu; y_1, y_2, \ldots y_\mu\tag{61}\]
seront des fonctions algébriques de \(x_1\), \(x_2\), \(\ldots\) \(x_m\).

Cela posé, imaginons une fonction algébrique \(\theta\) telle qu'on puisse exprimer toutes les fonctions
\[u, v_1, v_2, \ldots v_\nu; t_1, t_2, \ldots t_n, \Delta_1(t_1), \Delta_2(t_2), \ldots \Delta_n(t_n)\tag{62}\] \NFolio{I}{547}rationnellement en
\[\theta, x_1, x_2, x_3, \ldots x_\mu, y_1, y_2, y_3, \ldots y_\mu.\tag{63}\]
Il existe une infinité de fonctions \(\theta\) qui jouissent de cette propriété. Une telle fonction sera par exemple la somme de toutes les fonctions (62), multipliées chacune par un coefficient indéterminé et constant. C'est ce qui est facile à démontrer par la théorie des équations algébriques. La quantité \(\theta\), étant une fonction algébrique des variables \(x_1\), \(x_2\), \(\ldots\), pourra donc satisfaire à une équation algébrique, dans laquelle tous les coefficiens sont des fonctions \emph{rationnelles} de \(x_1\), \(x_2\), \(\ldots\). Or au lieu de supposer ces coefficiens rationnels en \(x_1\), \(x_2\), \(\ldots\), nous les supposerons rationnels en
\[x_1, x_2, x_3, \ldots x_\mu, y_1, y_2, y_3, \ldots y_\mu;\tag{64}\]
car cette supposition permise simplifiera beaucoup le raisonnement. Soit donc
\[V=0\tag{65}\]
l'équation en \(\theta\); désignons son degré par \(\delta\) et supposons, ce qui est permis, qu'il soit impossible que la fonction \(\theta\) puisse être racine d'une autre équation de la même forme, mais dont le degré soit moindre que \(\delta\).

Imaginons maintenant qu'on différentie l'équation (57) par rapport aux variables indépendantes \(x_1\), \(x_2\), \(\ldots\) \(x_m\). Il est facile de voir que la différentielle qu'on trouve sera de la forme
\[p_1dx_1+p_2dx_2+\cdots+p_mdx_m=0,\tag{66}\]
où \(p_1\), \(p_2\), \(\ldots\) \(p_m\) seront des fonctions \emph{rationnelles} des quantités
\[\begin{gathered}x_1, x_2, \ldots x_m, x_{m+1}, \ldots x_\mu, y_1, y_2, \ldots y_\mu, u, v_1, v_2, v_3, \ldots v_\nu,\\t_1, t_2, \ldots t_n, \Delta_1(t_1), \Delta_2(t_2), \ldots \Delta_n(t_n).\end{gathered}\]
Donc en introduisant la fonction \(\theta\), \(p_1\), \(p_2\), \(\ldots\) \(p_m\) deviendront des fonctions rationnelles de
\[\theta, x_1, x_2, \ldots x_\mu, y_1, y_2, \ldots y_\mu.\tag{67}\]
Cela posé, l'équation (66) donnera séparément
\[p_1=0, p_2=0, p_3=0, \ldots p_m=0,\tag{68}\]
et il est clair que si ces équations sont satisfaites, l'équation proposée (57) le sera également. Maintenant les équations (68) sont autant d'équations en \(\theta\) de la même forme que \(V=0\), ou pourront aisément être réduites à cette \NFolio{I}{548}forme; mais, d'après l'hypothèse, \(V=0\) est une équation irréductible en \(\theta\), donc il suit d'un théorème connu, que toutes les équations (68) seront encore satisfaites, en mettant pour \(\theta\) une quelconque des racines de l'équation \(V=0\). Donc l'équation (57) aura lieu quelle que soit la valeur de \(\theta\), pourvu qu'elle satisfasse à l'équation \(V=0\).

Désignons par
\[\theta_1, \theta_2, \ldots \theta_\delta\tag{69}\]
les racines de l'équation \(V=0\), et par
\[u', u'', \ldots u^{(\delta)}; v_m', v_m'', \ldots v_m^{(\delta)}; t_m', t_m'', \ldots t_m^{(\delta)}\tag{70}\]
les valeurs correspondantes des fonctions \(u\), \(v_m\), \(t_m\). Alors l'équation (57) donnera, en substituant dans le second membre d'abord les expressions des quantités \(u\), \(v_1\), \(v_2\), \(\ldots\) \(t_1\), \(t_2\), \(\ldots\), \(\Delta_1(t_1)\), \(\Delta_2(t_2)\), \(\ldots\) en fonction rationnelle de \(\theta\), \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\), et ensuite au lieu de \(\theta\) successivement les \(\delta\) valeurs \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_\delta\), l'équation (57) donnera, dis-je, \(\delta\) équations semblables qui, ajoutées ensemble, conduiront à celle-ci:
\[\left\{\begin{aligned}&\delta\int(y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu)=u'+u''+\cdots+u^{(\delta)}\\&+A_1(\log v_1'+\log v_1''+\cdots+\log v_1^{(\delta)})+\cdots+A_\nu(\log v_\nu'+\log v_\nu''+\cdots+\log v_\nu^{(\delta)})\\&+\alpha_1(\psi_1t_1'+\psi_1t_1''+\cdots+\psi_1t_1^{(\delta)})+\cdots+\alpha_n(\psi_nt_n'+\psi_nt_n''+\cdots+\psi_nt_n^{(\delta)}).\end{aligned}\right.\tag{71}\]
Le second membre de cette équation pourra être réduit à une forme beaucoup plus simple. Considérons d'abord la partie algébrique
\[u'+u''+\cdots+u^{(\delta)}=U.\tag{72}\]
Cette fonction est exprimée \emph{rationnellement} en
\[x_1, x_2, \ldots x_\mu, y_1, y_2, \ldots y_\mu, \theta_1, \theta_2, \ldots \theta_\delta,\]
mais elle est en même temps symétrique par rapport à \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_\delta\), donc en vertu d'un théorème connu sur les fonctions symétriques et rationnelles, on pourra exprimer la fonction \(U\) \emph{rationnellement} en fonction de
\[x_1, x_2, \ldots x_\mu, y_1, y_2, \ldots y_\mu\tag{73}\]
et des coefficiens de l'équation \(V=0\); mais ceux-ci sont eux-mêmes des fonctions rationnelles des quantités (73), donc la fonction \(U\) le sera également.

Soit maintenant
\[\log V_m=\log v_m'+\log v_m''+\cdots+\log v_m^{(\delta)},\tag{74}\] \NFolio{I}{549}on aura
\[V_m=v_m'v_m''\ldots v_m^{(\delta)},\]
donc la fonction \(V_m\) est aussi une fonction rationnelle des quantités (73, 69) et symétrique par rapport à \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_\delta\); donc on démontrera de la même manière que \(V_m\) pourra s'exprimer rationnellement par les quantités (73) seules.

Il reste à considérer la partie elliptique de l'équation (71): or d'après les formules du chapitre précédent, on pourra toujours faire
\[\left\{\begin{aligned}&\psi_mt_m'+\psi_mt_m''+\cdots+\psi_mt_m^{(\delta)}\\&=\psi_mT_m+p+B_1\log q_1+B_2\log q_2+\cdots+B_\nu\log q_\nu\end{aligned}\right.\tag{75}\]
où toutes les quantités
\[T_m, \Delta_m(T_m), p, q_1, q_2, \ldots q_\nu\tag{76}\]
sont des fonctions rationnelles des fonctions
\[t_m', t_m'', \ldots t_m^{(\delta)}, \Delta_m(t_m'), \Delta_m(t_m''), \ldots \Delta_m(t_m^{(\delta)});\]
or celles-ci sont des fonctions rationnelles des quantités (69, 73), et il est clair qu'elles seront symétriques par rapport à \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_\delta\), donc enfin on pourra exprimer les fonctions (76) rationnellement par les quantités \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\); \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\).

En vertu de ce que nous venons de voir, on pourra donc mettre le second membre de l'équation (71) sous la forme:
\[\begin{aligned}&r+A'\log\varrho'+A''\log\varrho''+\cdots+A^{(k)}\log\varrho^{(k)}\\&+\alpha_1.\psi_1T_1+\alpha_2.\psi_2T_2+\cdots+\alpha_n.\psi_nT_n.\end{aligned}\]
Nous sommes ainsi parvenus à ce théorème général:

\emph{Théorème} II. Si une intégrale quelconque de la forme
\[\int(y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu),\]
où \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\) sont des fonctions \emph{algébriques} de \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), ces derniers étant liés entre eux par un nombre quelconque d'équations \emph{algébriques}, peut être exprimée par des fonctions algébriques, logarithmiques et elliptiques de sorte qu'on ait
\[\begin{aligned}\int(y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu)&=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu\\&\quad+\alpha_1.\psi_1t_1+\alpha_2.\psi_2t_2+\cdots+\alpha_n.\psi_nt_n,\end{aligned}\] \NFolio{I}{550}où \(A_1\), \(A_2\), \(\ldots\) \(\alpha_1\), \(\alpha_2\), \(\ldots\) sont des constantes, \(u\), \(v_1\), \(v_2\), \(\ldots\) \(t_1\), \(t_2\), \(\ldots\) des fonctions \emph{algébriques} de \(x_1\), \(x_2\), \(\ldots\), et \(\psi_1\), \(\psi_2\), \(\ldots\) des fonctions elliptiques quelconques, alors je dis qu'on pourra toujours exprimer la même intégrale de la manière suivante:
\[\begin{aligned}\delta\int(y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu)&=r+A'\log\varrho'+A''\log\varrho''+\cdots\\+A^{(k)}\log\varrho^{(k)}&+\alpha_1.\psi_1\theta_1+\alpha_2.\psi_2\theta_2+\cdots+\alpha_n.\psi_n\theta_n,\end{aligned}\]
\(\delta\) étant un nombre entier; \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) les mêmes que dans l'équation donnée; \(A'\), \(A''\), \(\ldots\) des constantes, et
\[\theta_1, \Delta_1(\theta_1), \theta_2, \Delta_2(\theta_2), \ldots \theta_n, \Delta_n(\theta_n), r, \varrho', \varrho'', \ldots \varrho^{(k)}\]
des fonctions \emph{rationnelles} des quantités
\[x_1, x_2, \ldots x_\mu; y_1, y_2, \ldots y_\mu.\]

Ce théorème est non seulement d'une grande importance pour la solution de notre problème général, mais il est encore le fondement de tout ce qui concerne l'application des fonctions algébriques, logarithmiques et elliptiques à la théorie de l'intégration des formules différentielles \emph{algébriques.} J'en ai déduit un grand nombre de résultats nouveaux et généraux que je soumettrai au jugement des géomètres dans une autre occasion.

Comme corollaire de ce théorème on doit remarquer le suivant:

\emph{Théorème} III. Si une intégrale de la forme
\[\int(y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu)\]
peut être exprimée par une fonction algébrique et logarithmique de la forme
\[u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu,\]
on pourra toujours supposer que \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_\nu\) soient des fonctions \emph{rationnelles} de \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\). Si donc on a l'intégrale \(\int ydx\), où \(y\) est liée à \(x\) par une équation algébrique quelconque, on pourra supposer que \(u\), \(v_1\), \(v_2\) etc. soient des fonctions rationnelles de \(y\) et \(x\)\Fn{J'ai fondé sur ce théorème une nouvelle théorie de l'intégration des formules différentielles algébriques, mais que les circonstances ne m'ont pas permis de publier jusqu'à présent. Cette théorie dépasse de beaucoup les résultats connus, elle a pour but d'opérer \emph{toutes les réductions possibles} des intégrales des formules algébriques, à l'aide des fonctions algébriques et logarithmiques. On parviendra ainsi à réduire au plus petit nombre possible les intégrales nécessaires pour représenter sous forme finie toutes les intégrales qui appartiennent à une même classe.}.

\NFolio{I}{551}\Head{\SecMark{I-28-s121}{§ 2. Application du théorème du paragraphe précédent à la relation générale entre des fonctions algébriques, logarithmiques et elliptiques.}§ 2.}
\Head{\emph{Application du théorème du paragraphe précédent à la relation générale entre des fonctions algébriques, logarithmiques et elliptiques.}}
Du théorème général démontré dans le paragraphe précédent on peut déduire immédiatement plusieurs propositions importantes, relatives à la théorie des fonctions elliptiques.

Soit
\[\alpha_1\psi_1x_1+\alpha_2\psi_2x_2+\cdots+\alpha_\mu\psi_\mu x_\mu=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu,\tag{77}\]
une relation quelconque entre les fonctions elliptiques
\[\psi_1x_1, \psi_2x_2, \ldots \psi_\mu x_\mu,\]
dont les modules sont respectivement \(c_1\), \(c_2\), \(\ldots\) \(c_\mu\). Si pour abréger on fait \(\pm\sqrt{(1-x^2)(1-c_m^2x^2)}=\Delta_mx\), le premier membre sera la même chose que
\[\int\left(\frac{\alpha_1r_1}{\Delta_1x_1}dx_1+\frac{\alpha_2r_2}{\Delta_2x_2}dx_2+\cdots+\frac{\alpha_\mu r_\mu}{\Delta_\mu x_\mu}dx_\mu\right),\]
où \(r_1\), \(r_2\), \(\ldots\) \(r_\mu\) seront respectivement des fonctions rationnelles de \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\). Donc en vertu du théorème III on pourra énoncer le suivant:

\emph{Théorème} IV. Si l'équation (77) a lieu en supposant que \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_\nu\) soient des fonctions \emph{algébriques} des quantités \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), on pourra toujours, sans diminuer la généralité, supposer que \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_\nu\) soient exprimées rationnellement en \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), \(\Delta_1x_1\), \(\Delta_2x_2\), \(\ldots\) \(\Delta_\mu x_\mu\).

En écrivant l'équation générale (77) de cette manière:
\[\begin{aligned}&\int\left(\frac{\alpha_1r_1dx_1}{\Delta_1x_1}+\frac{\alpha_2r_2dx_2}{\Delta_2x_2}+\cdots+\frac{\alpha_mr_mdx_m}{\Delta_mx_m}\right)\\&=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu-\alpha_{m+1}\psi_{m+1}x_{m+1}-\cdots-\alpha_\mu\psi_\mu x_\mu,\end{aligned}\tag{78}\]
on aura, en vertu du théorème II, le suivant:

\emph{Théorème} V. Si l'équation (77) a lieu, on en pourra toujours tirer une autre de la forme:
\[\begin{aligned}\delta\alpha_1\psi_1x_1+\delta\alpha_2\psi_2x_2+\cdots&+\delta\alpha_m\psi_mx_m+\alpha_{m+1}\psi_{m+1}\theta_1+\cdots+\alpha_\mu\psi_\mu\theta_{\mu-m}\\&=r+A'\log\varrho'+A''\log\varrho''+\cdots+A^{(k)}\log\varrho^{(k)},\end{aligned}\tag{79}\]
\(\delta\) étant un nombre entier et les quantités \NFolio{I}{552}\[\theta_1, \Delta_{m+1}\theta_1, \theta_2, \Delta_{m+2}\theta_2, \ldots \theta_{\mu-m}, \Delta_\mu\theta_{\mu-m}, r, \varrho', \varrho'', \ldots \varrho^{(k)}\]
des fonctions \emph{rationnelles} de
\[x_1, x_2, \ldots x_m, \Delta_1x_1, \Delta_2x_2, \ldots \Delta_mx_m.\]

On aura encore comme corollaire:

\emph{Théorème} VI. Si une relation quelconque entre les fonctions elliptiques \(\psi_1x_1\), \(\psi_2x_2\), \(\ldots\) \(\psi_\mu x_\mu\) des trois espèces a la forme exprimée par l'équation (77), on en tirera une autre de la forme:
\[\begin{aligned}\delta\alpha_m.\psi_mx=&-\alpha_1.\psi_1\theta_1-\alpha_2.\psi_2\theta_2-\cdots-\alpha_{m-1}.\psi_{m-1}\theta_{m-1}\\&-\alpha_{m+1}.\psi_{m+1}\theta_{m+1}-\cdots-\alpha_\mu.\psi_\mu\theta_\mu\\&+r+A'\log\varrho'+A''\log\varrho''+\cdots+A^{(k)}\log\varrho^{(k)},\end{aligned}\tag{80}\]
\(\delta\) étant un nombre entier et toutes les quantités
\[\theta_1, \Delta_1\theta_1, \theta_2, \Delta_2\theta_2, \ldots r, \varrho', \varrho'', \ldots\]
des fonctions rationnelles de la variable \(x\) et du radical correspondant \(\Delta_mx\). Toutes ces fonctions pourront donc se mettre sous la forme:
\[p+q.\Delta_mx,\]
où \(p\) et \(q\) sont des fonctions \emph{rationnelles} de \(x\) seul.

Voilà le théorème qui nous conduira, comme nous le verrons plus bas, à la solution de notre problème.

Si l'on suppose que toutes les variables \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\) soient égales entre elles et à \(x\), et en outre que les fonctions \(\psi_1\), \(\psi_2\), \(\ldots\) \(\psi_\mu\) aient le même module, que nous désignerons par \(c\), alors le premier membre de l'équation (77) sera la même chose que \(\int\frac{rdx}{\Delta x}\), où \(r\) est une fonction rationnelle de \(x\); donc en vertu du théorème III on pourra énoncer le suivant:

\emph{Théorème} VII. Si entre les fonctions \(\varpi x\), \(\varpi_0x\), \(\Pi_1x\), \(\Pi_2x\), \(\ldots\) \(\Pi_\mu x\), où \(\Pi_1\), \(\Pi_2\), \(\ldots\) \(\Pi_\mu\) désignent des fonctions de la troisième espèce, avec des paramètres quelconques, mais avec le même module \(c\) que les deux fonctions de la première et de la seconde espèce \(\varpi x\) et \(\varpi_0x\), on a une relation quelconque de la forme:
\[\left\{\begin{aligned}\alpha\varpi x+\alpha_0\varpi_0x&+\alpha_1\Pi_1x+\alpha_2\Pi_2x+\cdots+\alpha_\mu\Pi_\mu x\\&=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu,\end{aligned}\right.\tag{81}\]
on pourra toujours supposer que les quantités \NFolio{I}{553}\[u, v_1, v_2, \ldots v_\nu\]
soient de la forme \(p+q\Delta x\), où \(p\) et \(q\) sont des fonctions rationnelles de \(x\) seul.

Ce théorème est aussi d'une grande importance dans la théorie des fonctions elliptiques. Nous en développerons dans le chapitre IV les conséquences les plus importantes pour notre objet.

\Head{\SecMark{I-28-s134}{§ 3. Réduction du problème général.}§ 3.}
\Head{\emph{Réduction du problème général.}}
Reprenons la formule du théorème VI. En la différentiant, le résultat sera de la forme
\[P+Q\Delta_mx=0,\]
où \(P\) et \(Q\) sont des fonctions rationnelles de \(x\); donc on doit avoir séparément \(P=0\), \(Q=0\), et par suite \(P-Q.\Delta_mx=0\), donc la formule (80) aura encore lieu en changeant le signe du radical \(\Delta_mx\). Or en faisant ce changement et en désignant par \(\theta_1'\), \(\theta_2'\), \(\theta_3'\) etc. les valeurs correspondantes de \(\theta_1\), \(\theta_2\), \(\ldots\), on aura
\[-\delta\alpha_m\psi_mx=-\sum\alpha\psi\theta'+v',\]
où pour abréger nous avons mis le signe de sommation \(\sum\), \(v'\) étant la partie algébrique et logarithmique. En retranchant cette équation de l'équation (80), on obtiendra
\[2\delta\alpha_m\psi_mx=\sum\alpha(\psi\theta'-\psi\theta)+v-v'.\tag{82}\]
Cela posé, désignons par \(c\) le module de la fonction \(\psi\) et par \(\Delta x\) la fonction \(\pm\sqrt{(1-x^2)(1-c^2x^2)}\); alors on aura, d'après ce qu'on a vu dans le chapitre I (35)
\[\psi\theta'-\psi\theta=\psi y-v'',\]
en faisant
\[y=\frac{\theta'\Delta\theta-\theta\Delta\theta'}{1-c^2\theta^2\theta'^2},\]
\(v''\) étant une expression algébrique et logarithmique.

Soient maintenant
\[\theta=p+q\Delta_mx,\quad\Delta\theta=r+\varrho\Delta_mx,\]
où \(p\), \(q\), \(r\), \(\varrho\) sont des fonctions rationnelles de \(x\). En changeant le signe du radical \(\Delta_mx\), on aura les valeurs de \(\theta'\) et \(\Delta\theta'\), savoir \NFolio{I}{554}\[\theta'=p-q\Delta_mx,\quad\Delta\theta'=r-\varrho\Delta_mx.\]
En substituant ces valeurs dans l'expression de \(y\), il est clair que cette fonction prendra la forme
\[y=t\Delta_mx,\tag{83}\]
où \(t\) est rationnel en \(x\). En vertu de la formule (34) on voit de même que \(\Delta y\) sera rationnel en \(x\).

Si l'on fait maintenant
\[z=\frac{y\Delta e+e\Delta y}{1-c^2e^2y^2},\]
où \(e\) est constant, on aura encore
\[\psi y=\psi z+v''',\]
donc
\[\psi\theta'-\psi\theta=\psi z+v_1.\]
Or je dis qu'on pourra faire en sorte que \(z\) soit une fonction rationnelle de \(x\). En effet il suffit pour cela d'attribuer à la constante \(e\) une valeur qui annule \(\Delta e\).

Soit par exemple \(e=1\), on aura
\[z=\frac{\Delta y}{1-c^2y^2}\quad\text{d'où}\quad\Delta z=\frac{c^2-1}{1-c^2y^2}y,\tag{84}\]
mais, comme nous venons de le voir, \(y^2\) et \(\Delta y\) sont des fonctions rationnelles de \(x\), donc \(z\) le sera de même.

La formule (82) prendra donc la forme suivante:
\[2\delta\alpha_m\psi_mx=\sum\alpha.\psi z+V,\tag{85}\]
où \(V\) est une fonction algébrique et logarithmique, qui en vertu du théorème II pourra se mettre sous la forme
\[u+A_1\log v_1+A_2\log v_2+\cdots,\]
toutes les quantités \(u\), \(v_1\), \(v_2\), \(\ldots\) étant de la forme \(p+q\Delta_mx\).

En développant le second membre de l'équation (85), on aura aussi la formule
\[\left\{\begin{aligned}2\delta\alpha_m.\psi_mx=\alpha_1.\psi_1z_1&+\alpha_2.\psi_2z_2+\cdots+\alpha_{m-1}.\psi_{m-1}z_{m-1}\\&+\alpha_{m+1}.\psi_{m+1}z_{m+1}+\cdots+\alpha_\mu.\psi_\mu z_\mu+V,\end{aligned}\right.\tag{86}\]
où en vertu des deux équations (84, 83) toutes les quantités
\[z_1, \frac{\Delta_1z_1}{\Delta_mx}, z_2, \frac{\Delta_2z_2}{\Delta_mx}, z_3, \frac{\Delta_3z_3}{\Delta_mx}, \ldots z_\mu, \frac{\Delta_\mu z_\mu}{\Delta_mx}\] \NFolio{I}{555}sont des fonctions rationnelles de la variable \(x\). Cette formule est donc une suite nécessaire de la formule générale (77). Il faut faire attention que \(\delta\) est un nombre entier et que les coefficiens \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_\mu\) sont précisément les mêmes dans les deux formules. C'est une remarque essentielle.

A l'aide de la formule (86) on pourra maintenant réduire la formule générale (77) à une autre plus simple. En effet, en éliminant la fonction \(\psi_mx\) entre ces deux équations, on trouvera une équation de la même forme que la proposée, mais qui contiendra un nombre moindre de fonctions elliptiques. Faisons \(m=\mu\) et mettons \(x_\mu\) pour \(x\) dans la formule (86). On aura
\[2\delta\alpha_\mu.\psi_\mu x_\mu=\alpha_1.\psi_1z_1+\alpha_2.\psi_2z_2+\cdots+\alpha_{\mu-1}.\psi_{\mu-1}z_{\mu-1}+V.\]
En éliminant la fonction \(\psi_\mu x_\mu\) entre les deux équations il viendra
\[\alpha_1(2\delta\psi_1x_1-\psi_1z_1)+\cdots+\alpha_{\mu-1}(2\delta\psi_{\mu-1}x_{\mu-1}-\psi_{\mu-1}z_{\mu-1})=V'.\tag{87}\]
Mais \(2\delta\) étant un nombre entier, on pourra, en vertu de ce que nous avons vu dans le chapitre précédent, trouver des fonctions algébriques \(x_1'\), \(x_2'\), \(\ldots\) \(x_{\mu-1}'\) telles que
\[\begin{gathered}2\delta\psi_1x_1-\psi_1z_1=\psi_1x_1'+V_1,\\2\delta\psi_2x_2-\psi_2z_2=\psi_2x_2'+V_2\\\text{etc.}\end{gathered}\]
donc la formule (87) donnera celle-ci
\[\left\{\begin{aligned}\alpha_1.\psi_1x_1'&+\alpha_2.\psi_2x_2'+\cdots+\alpha_{\mu-1}.\psi_{\mu-1}x_{\mu-1}'\\&=u'+A_1'\log v_1'+A_2'\log v_2'+\cdots+A_{\nu'}'\log v_{\nu'}'.\end{aligned}\right.\tag{88}\]
Cette équation est précisément de la même forme que l'équation proposée; seulement elle ne contient plus la fonction \(\psi_\mu\). On pourra la traiter de la même manière et en chasser une autre fonction, par exemple \(\psi_{\mu-1}\). En continuant ainsi, on parviendra enfin à une équation qui ne contiendra que des fonctions algébriques et logarithmiques, et qui ne \Sic{M0280}n'aura pas de difficulté.

On voit donc que le problème général pourra être réduit à celui-ci:

\emph{Satisfaire de la manière la plus générale à l'équation}
\[\left\{\begin{aligned}\psi x=\beta_1.\psi_1y_1&+\beta_2.\psi_2y_2+\cdots+\beta_n.\psi_ny_n\\&+u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu,\end{aligned}\right.\tag{89}\]
\emph{où \(\psi\), \(\psi_1\), \(\psi_2\), \(\ldots\) \(\psi_n\) désignent des fonctions elliptiques des trois espèces, en supposant que} \NFolio{I}{556}\[y_1, y_2, \ldots y_n\]
\emph{soient des fonctions rationnelles de \(x\); et que \(\Delta_1y_1\), \(\Delta_2y_2\), \(\ldots\) \(\Delta_ny_n\) soient de la forme \(p\Delta x\), où \(p\) est rationnel en \(x\), et où \(\Delta x\) désigne le radical qui figure dans la fonction \(\psi x\).}

Soient
\[\Delta_1y_1=p_1\Delta x,\quad\Delta_2y_2=p_2\Delta x, \ldots \Delta_ny_n=p_n\Delta x.\]
Supposons que ces équations soient satisfaites, et soit
\[\psi x=\int\frac{\theta x.dx}{\Delta x},\quad\psi_1x=\int\frac{\theta_1x.dx}{\Delta_1x}, \ldots \psi_nx=\int\frac{\theta_nx.dx}{\Delta_nx},\]
\(\theta x\), \(\theta_1x\), \(\ldots\) \(\theta_nx\) étant toujours des fonctions rationnelles suivant la nature des fonctions \(\psi\), \(\psi_1\), \(\ldots\) \(\psi_n\), on aura
\[\psi_my_m=\int\frac{\theta_my_m}{p_m}.\frac{dy_m}{dx}.\frac{dx}{\Delta x};\]
or \(\frac{\theta_my_m}{p_m}.\frac{dy_m}{dx}\) est une fonction rationnelle de \(x\), donc l'intégrale du second membre pourra être réduite à la forme
\[\psi_my_m=r+A\varpi x+A_0\varpi_0x+A'\Pi(x,a')+A''\Pi(x,a'')+\cdots,\]
où \(r\) est une expression algébrique et logarithmique. En transformant toutes les fonctions \(\psi x\), \(\psi_1y_1\), \(\psi_2y_2\), \(\ldots\) de cette manière, l'équation (89) prendra cette forme
\[\left\{\begin{aligned}\alpha\varpi x+\alpha_0\varpi_0x&+\alpha_1\Pi(x,a_1)+\alpha_2\Pi(x,a_2)+\cdots+\alpha_\mu\Pi(x,a_\mu)\\&=u+A_1\log v_1+A_2\log v_2+\cdots\end{aligned}\right.\tag{90}\]
En vertu de ce que nous venons de voir il est clair que la solution du problème (89) pourra être réduite à celle des problèmes suivans:

\emph{Problème A.} Trouver tous les cas possibles où l'on peut satisfaire à l'équation
\[(1-y^2)(1-c'^2y^2)=p^2(1-x^2)(1-c^2x^2),\tag{91}\]
en supposant \(y\) et \(p\) fonctions rationnelles de l'indéterminée \(x\), \(c\) et \(c'\) étant des constantes.

\emph{Problème B.} L'équation (91) étant satisfaite, réduire les trois fonctions
\[\varpi(y,c'),\quad\varpi_0(y,c'),\quad\Pi(y,c',a)\]
à la forme
\[r+A\varpi x+A_0\varpi_0x+A'\Pi(x,a')+A''\Pi(x,a'')+\cdots\] \NFolio{I}{557}où \(r\) est une expression algébrique et logarithmique.

\emph{Problème C.} Trouver la relation la plus générale entre les fonctions qui ont le même module et la même variable, c'est-à-dire: trouver les conditions nécessaires et suffisantes pour qu'on puisse exprimer une fonction de la forme
\[\alpha\varpi x+\alpha_0\varpi_0x+\alpha_1\Pi(x,a_1)+\alpha_2\Pi(x,a_2)+\cdots,\]
par des fonctions algébriques et des logarithmes.

La solution complète de ces trois problèmes sera l'objet principal de nos recherches ultérieures. Nous allons commencer par le dernier qui est le plus simple.

\Head{\SecMark{I-28-s150}{CHAPITRE III. Détermination de la relation la plus générale possible entre un nombre quelconque de fonctions elliptiques de la même variable et du même module; ou solution du problème C.}CHAPITRE III.}
\Head{\emph{Détermination de la relation la plus générale possible entre un nombre quelconque de fonctions elliptiques de la même variable et du même module; ou solution du problème C.}}
Soit comme précédemment
\[\Delta x=\pm\sqrt{(1-x^2)(1-c^2x^2)},\]
\(\varpi x\), \(\varpi_0x\) les fonctions des deux premières espèces et \(\Pi\alpha_1\), \(\Pi\alpha_2\), \(\ldots\) \(\Pi\alpha_\mu\) des fonctions de la troisième espèce, ayant pour paramètres \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_\mu\), de sorte que
\[\varpi x=\int\frac{dx}{\Delta x},\quad\varpi_0x=\int\frac{x^2dx}{\Delta x},\quad\Pi\alpha_m=\int\frac{dx}{\left(1-\frac{x^2}{\alpha_m^2}\right)\Delta x}.\]
Cela posé, il s'agit de satisfaire de la manière la plus générale à l'équation
\[\left\{\begin{aligned}\beta\varpi x+\beta_0\varpi_0x&+\beta_1\Pi\alpha_1+\beta_2\Pi\alpha_2+\cdots+\beta_n\Pi\alpha_n\\&=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu.\end{aligned}\right.\tag{92}\]
En vertu du théorème VI on peut supposer que \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_\nu\) soient de la forme \(p+q\Delta x\), où \(p\) et \(q\) sont rationnels en \(x\).

Nous supposons, ce qui est permis, qu'il soit impossible de trouver une relation semblable, qui ne contienne pas toutes les fonctions \(\Pi\alpha_1\), \(\Pi\alpha_2\), \(\ldots\) \(\Pi\alpha_n\). Nous supposons encore qu'aucun des paramètres \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) ne soit égal à \(\pm1\) ou à \(\pm\frac{1}{c}\); car dans ce cas on pourrait, comme on sait, réduire la fonction correspondante de la troisième espèce aux fonctions \(\varpi x\) et \(\varpi_0x\).

\NFolio{I}{558}Cela posé, désignons le premier membre de l'équation (92) par \(\psi x\) et le second par \(u+\sum A\log v\). On aura
\[\psi x=u+\sum A\log v.\tag{93}\]

Il est clair que cette équation aura encore lieu si le radical \(\Delta x\) change de signe. Donc en désignant par \(u'\) et \(v'\) les valeurs correspondantes de \(u\) et \(v\), on aura
\[-\psi x=u'+\sum A\log v'.\]
Cela donne
\[2\psi x=u-u'+\sum A\log\frac{v}{v'}.\]
Mettons ici \(-x\) au lieu de \(+x\), on pourra supposer que \(\Delta x\) reste invariable; la fonction \(\psi x\) changera de signe, et par conséquent on aura, en désignant par \(u''\), \(u'''\), \(v''\), \(v'''\) les valeurs correspondantes de \(u\), \(u'\), \(v\), \(v'\):
\[-2\psi x=u''-u'''+\sum A\log\frac{v''}{v'''}.\]
De là on tire
\[\psi x=\frac{1}{4}(u-u'-u''+u''')+\frac{1}{4}\sum A\log\frac{vv'''}{v'v''}.\]
Soit
\[v=p+qx+(p'+q'x)\Delta x,\]
\(p\), \(q\), \(p'\), \(q'\) étant des fonctions paires, on aura
\[\begin{aligned}v'&=p+qx-(p'+q'x)\Delta x,\\v''&=p-qx+(p'-q'x)\Delta x,\\v'''&=p-qx-(p'-q'x)\Delta x,\end{aligned}\]
donc
\[\begin{aligned}vv'''&=p^2-q^2x^2-(p'^2-q'^2x^2)(\Delta x)^2+2x(pq'-qp')\Delta x,\\v'v''&=p^2-q^2x^2-(p'^2-q'^2x^2)(\Delta x)^2-2x(pq'-qp')\Delta x,\end{aligned}\]
par conséquent on aura
\[\frac{vv'''}{v'v''}=\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x},\]
\(fx\) et \(\varphi x\) étant des fonctions entières, dont l'une est \emph{paire} et l'autre \emph{impaire.} Nous les supposerons, ce qui est permis, sans diviseur commun.

La partie algébrique \(\frac{1}{4}(u-u'+u'''-u'')\) est évidemment de la forme \(r\Delta x\), où \(r\) est une fonction impaire de \(x\). En écrivant \(A\) au lieu de \(\frac{1}{4}A\), l'expression de \(\psi x\) prendra la forme suivante: \NFolio{I}{559}\[\psi x=r\Delta x+\sum A\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x}.\tag{94}\]
Quant aux coefficiens \(A_1\), \(A_2\), \(\ldots\) \(A_\nu\), nous pourrons supposer qu'il soit impossible d'avoir entre eux une relation de cette forme
\[m_1A_1+m_2A_2+\cdots+m_\nu A_\nu=0,\tag{95}\]
où \(m_1\), \(m_2\), \(\ldots\) \(m_\nu\) sont des nombres entiers. En effet, si cette équation avait lieu, on aurait
\[\sum A\log v=\frac{1}{m_\nu}\left\{A_1\log\frac{v_1^{m_\nu}}{v_\nu^{m_1}}+A_2\log\frac{v_2^{m_\nu}}{v_\nu^{m_2}}+\cdots+A_{\nu-1}\log\frac{v_{\nu-1}^{m_\nu}}{v_\nu^{m_{\nu-1}}}\right\},\]
c'est-à-dire:
\[\sum A\log v=A_1'\log v_1'+A_2'\log v_2'+\cdots+A_{\nu-1}'\log v_{\nu-1}',\]
équation dont le second membre contient un nombre moindre de logarithmes que le premier. On pourra répéter cette réduction jusqu'à ce qu'une équation telle que (95) soit impossible. Cela posé, il faut prendre la différentielle des deux membres et comparer entre elles les fonctions algébriques qui en résultent.

Considérons d'abord la partie logarithmique du second membre de la formule (94). Soit pour abréger
\[\varrho=\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x},\tag{96}\]
on aura, en différentiant, un résultat de la forme
\[d\varrho=\frac{v.dx}{[(fx)^2-(\varphi x)^2(\Delta x)^2]\Delta x},\tag{97}\]
où \(v\) est une fonction paire et entière de \(x\), savoir
\[v=2(fx.\varphi'x-\varphi x.f'x)(\Delta x)^2-2fx.\varphi x.[(1+c^2)x-2c^2x^3].\tag{98}\]
En faisant
\[\theta x=(fx)^2-(\varphi x)^2(\Delta x)^2,\tag{99}\]
on pourra aussi mettre \(v\) sous cette forme:
\[v\varphi x=2f'x.\theta x-fx.\theta'x,\tag{100}\]
équation facile à vérifier.

Cela posé, décomposons la fonction entière \(\theta x\) en facteurs de la forme \((x^2-a^2)^m\), et faisons en conséquence:
\[(fx)^2-(\varphi x)^2(\Delta x)^2=(x^2-a_1^2)^{m_1}(x^2-a_2^2)^{m_2}\ldots(x^2-a_\mu^2)^{m_\mu}=\theta x.\tag{101}\] \NFolio{I}{560}Maintenant l'équation (100) fait voir que si \(\theta x\) a le facteur \((x^2-a^2)^m\), \(v\) aura nécessairement le facteur \((x^2-a^2)^{m-1}\); donc la fonction fractionnaire \(\frac{v}{\theta x}\) pourra être décomposée de la manière suivante:
\[\frac{v}{\theta x}=t+\frac{\beta_1'}{a_1^2-x^2}+\frac{\beta_2'}{a_2^2-x^2}+\cdots+\frac{\beta_\mu'}{a_\mu^2-x^2},\tag{102}\]
où \(t\) est la partie entière, \(\beta_1'\), \(\beta_2'\), \(\ldots\) \(\beta_\mu'\) des constantes. D'abord je dis que \(t\) est une constante. En effet l'expression (98) de \(v\) fait voir que le degré de cette fonction ne pourra jamais surpasser celui de \(\theta x\). Pour trouver les coefficiens \(\beta_1'\), \(\beta_2'\), \(\ldots\), appelons \(\beta'\) l'un quelconque d'entre eux, correspondant au facteur \((x^2-a^2)^m\) de \(\theta x\). On aura
\[\beta'=\frac{v(a^2-x^2)}{\theta x}\quad\text{pour}\quad x=a,\]
mais si l'on fait
\[\theta x=R(a^2-x^2)^m,\]
on aura en vertu de l'équation (100)
\[\frac{v(a^2-x^2)}{\theta x}=\frac{2f'x}{\varphi x}(a^2-x^2)-\frac{fx}{\varphi x}\frac{dR}{R.dx}(a^2-x^2)+2mx\frac{fx}{\varphi x},\]
donc en faisant \(x=a\)
\[\beta'=2ma\frac{fa}{\varphi a}.\]
Or on a \((fa)^2-(\varphi a)^2(\Delta a)^2=0\), donc
\[fa+\varphi a.\Delta a=0,\]
et par suite
\[\beta'=-2ma\Delta a,\]
On a donc
\[\frac{v}{\theta x}=k-\frac{2m_1a_1\Delta a_1}{a_1^2-x^2}-\frac{2m_2a_2\Delta a_2}{a_2^2-x^2}-\cdots-\frac{2m_\mu a_\mu\Delta a_\mu}{a_\mu^2-x^2}.\tag{103}\]
En multipliant par \(\frac{dx}{\Delta x}\) on aura la valeur de \(d\varrho\). La formule (94) donnera donc, en différentiant,
\[\begin{aligned}\beta+\beta_0x^2+\frac{\alpha_1^2\beta_1}{\alpha_1^2-x^2}+\frac{\alpha_2^2\beta_2}{\alpha_2^2-x^2}+\cdots+\frac{\alpha_n^2\beta_n}{\alpha_n^2-x^2}&=\frac{dr}{dx}(\Delta x)^2-r[(1+c^2)x-2c^2x^3]\\&+A_1\left(k_1-\frac{2m_1a_1\Delta a_1}{a_1^2-x^2}-\frac{2m_2a_2\Delta a_2}{a_2^2-x^2}-\cdots\right)\\&+A_2\left(k_2-\frac{2m_1'a_1'\Delta a_1'}{a_1'^2-x^2}-\frac{2m_2'a_2'\Delta a_2'}{a_2'^2-x^2}-\cdots\right)\\&+\text{etc.}\end{aligned}\] \NFolio{I}{561}En substituant pour \(r\) une fonction rationnelle quelconque de \(x\), on voit sans peine qu'il sera impossible de satisfaire à cette équation, à moins que \(r\) ne soit égal à zéro. En se rappelant que nous avons supposé qu'il soit impossible de trouver une relation entre un nombre moindre des fonctions \(\Pi\alpha_1\), \(\Pi\alpha_2\), \(\ldots\) \(\Pi\alpha_n\), et en ayant égard à l'impossibilité d'une équation de la forme (95), on se convaincra aisément que tous les coefficiens \(A_1\), \(A_2\), \(\ldots\) \(A_\nu\) doivent être nuls excepté un seul. Soit donc
\[A_2=A_3=\cdots=A_\nu=0\quad\text{et}\quad A_1=1,\]
on aura
\[\begin{aligned}\beta+\beta_0x^2&+\frac{\alpha_1^2\beta_1}{\alpha_1^2-x^2}+\frac{\alpha_2^2\beta_2}{\alpha_2^2-x^2}+\cdots+\frac{\alpha_n^2\beta_n}{\alpha_n^2-x^2}\\&=k_1-\frac{2m_1a_1\Delta a_1}{a_1^2-x^2}-\frac{2m_2a_2\Delta a_2}{a_2^2-x^2}-\cdots-\frac{2m_\mu a_\mu\Delta a_\mu}{a_\mu^2-x^2},\end{aligned}\]
donc
\[\begin{gathered}\beta=k_1,\quad\beta_0=0,\quad\alpha_1=a_1,\quad\alpha_2=a_2, \ldots\\\beta_1=-\frac{2m_1\Delta a_1}{a_1},\quad\beta_2=-\frac{2m_2\Delta a_2}{a_2}, \ldots\end{gathered}\]
Cela posé, la formule générale (94) prendra la forme
\[\beta.\varpi x-\frac{2m_1\Delta\alpha_1}{\alpha_1}\Pi\alpha_1-\cdots-\frac{2m_n\Delta\alpha_n}{\alpha_n}\Pi\alpha_n=\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x}+C,\tag{104}\]
où les paramètres \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) doivent satisfaire à l'équation
\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=(x^2-\alpha_1^2)^{m_1}(x^2-\alpha_2^2)^{m_2}\ldots(x^2-\alpha_n^2)^{m_n},\tag{105}\]
l'une des fonctions \(fx\), \(\varphi x\) étant paire et l'autre impaire.

Telle est donc la relation la plus générale entre des fonctions rapportées au même module et à la même variable. Il est remarquable que la fonction de la seconde espèce n'entre point dans cette relation. Quant à la quantité constante \(\beta\) qui multiplie la fonction de la première espèce \(\varpi x\), elle pourra dans certaines circonstances se réduire à zéro.

L'équation (105) qui donne les relations nécessaires entre les paramètres \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) est précisément de la même forme que celle que nous avons considéré dans le chapitre I. En regardant \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) comme des variables, elle donnera en vertu du théorème I,
\[\left\{\begin{aligned}&m_1\Pi'\alpha_1+m_2\Pi'\alpha_2+\cdots+m_n\Pi'\alpha_n=C-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a},\\&m_1\varpi\alpha_1+m_2\varpi\alpha_2+\cdots+m_n\varpi\alpha_n=C,\end{aligned}\right.\tag{106}\] \NFolio{I}{562}\[\text{où}\quad\Pi'\alpha=\int\frac{d\alpha}{\left(1-\frac{\alpha^2}{a^2}\right)\Delta\alpha}.\]
Les paramètres \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) satisfont donc à l'équation différentielle
\[\frac{m_1d\alpha_1}{\Delta\alpha_1}+\frac{m_2d\alpha_2}{\Delta\alpha_2}+\cdots+\frac{m_nd\alpha_n}{\Delta\alpha_n}=0.\tag{107}\]

Pour avoir toutes les fonctions de la troisième espèce qui soient réductibles indéfiniment à la première espèce, il faut faire \(n=1\). En posant \(\alpha_1=\alpha\), \(m_1=m\), on a
\[\Pi\alpha=\frac{\beta\alpha}{2m\Delta\alpha}\varpi x-\frac{\alpha}{2m\Delta\alpha}\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x}.\tag{108}\]
Pour déterminer le paramètre \(\alpha\), on aura dans ce cas l'équation
\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=(x^2-\alpha^2)^m,\tag{109}\]
ce qui fait dépendre \(\alpha\) d'une équation qui est généralement du degré \(m^2\). Le cas le plus simple est celui où \(m=2\). On aura dans ce cas
\[\varphi x=\frac{1}{c}\sqrt{-1},\quad fx=ax,\]
donc
\[(x^2-\alpha^2)^2=x^4-\left(\frac{1+c^2}{c^2}-a^2\right)x^2+\frac{1}{c^2}=\left(x^2\pm\frac{1}{c}\right)^2;\]
donc \(\alpha\) pourra avoir les deux valeurs \(\frac{1}{\sqrt{c}}\), \(\frac{1}{\sqrt{-c}}\). Les valeurs correspondantes de \(a\) sont \(1-\frac{1}{c}\), \(1+\frac{1}{c}\). On aura ainsi
\[\Pi\left(\frac{1}{\sqrt{c}}\right)=\int\frac{dx}{(1-cx^2)\Delta x}=k\varpi x+\frac{1}{4}\frac{\sqrt{-1}}{c-1}\log\frac{(c-1)x+\sqrt{-1}.\Delta x}{(c-1)x-\sqrt{-1}.\Delta x},\]
où l'on pourra changer le signe de \(c\).

Si \(m=3\), on aura dans le cas où \(fx\) est impair,
\[fx=x^3+ax,\quad\varphi x=b,\]
donc
\[(x^3+ax)^2-b^2(1-x^2)(1-c^2x^2)=(x^2-\alpha^2)^3.\]
De là on tire
\[\alpha^3=b,\quad\alpha^3+a\alpha+b\Delta\alpha=0,\quad2a-c^2b^2=-3\alpha^2,\quad a^2+(1+c^2)b^2=3\alpha^4,\]
donc en éliminant \(a\) et \(b\) on trouvera
\[a=\frac{1}{2}(c^2\alpha^6-3\alpha^2),\] \NFolio{I}{563}\[\Delta\alpha=\frac{1}{2}(1-c^2\alpha^4).\]
Si donc \(\alpha\) est une racine de cette équation, on aura
\[\Pi\alpha=\int\frac{dx}{\left(1-\frac{x^2}{\alpha^2}\right)\Delta x}=k\varpi x-\frac{1}{3}\frac{\alpha}{1-c^2\alpha^4}\log\frac{x^3+\frac{1}{2}(c^2\alpha^6-3\alpha^2)x+\alpha^3.\Delta x}{x^3+\frac{1}{2}(c^2\alpha^6-3\alpha^2)x-\alpha^3.\Delta x}.\]

Généralement la quantité \(\alpha\) sera, pour un \(m\) quelconque, racine de l'une des deux équations
\[x_m=0,\quad x_m=\frac{1}{0},\tag{110}\]
où \(x_m\) est la fonction de \(x\) que nous avons considéré dans le paragraphe 4 du chapitre I, et qui est telle qu'on ait
\[\frac{dx_m}{\Delta x_m}=m\frac{dx}{\Delta x},\]
et en même temps
\[x_m=0\quad\text{pour}\quad x=0.\]
On pourra encore remarquer que si l'on désigne par \(\alpha\) une racine de \(x_m=0\), \(\frac{1}{c\alpha}\) sera racine de l'équation \(x_m=\frac{1}{0}\). Pour prouver que \(\alpha\) satisfait à l'une des équations (110), il suffit de remarquer qu'on a (39):
\[p^2-q^2(\Delta x)^2=(x^2-\alpha^2)^m(x^2-\alpha_m^2),\tag{111}\]
où \(\alpha_m\) désigne la même fonction de \(\alpha\), que \(x_m\) de \(x\). En multipliant les deux équations (109, 111) membre à membre, il viendra
\[[pfx\pm q\varphi x(\Delta x)^2]^2-(p\varphi x\pm qfx)^2(\Delta x)^2=(x^2-\alpha^2)^{2m}(x^2-\alpha_m^2).\tag{111'}\]
Or on tire des mêmes équations
\[p^2(fx)^2-q^2(\varphi x)^2(\Delta x)^4=(x^2-\alpha^2)^m.R,\]
\(R\) étant une fonction entière. De là il suit que l'une des deux fonctions
\[pfx+q\varphi x(\Delta x)^2,\quad pfx-q\varphi x(\Delta x)^2\]
sera divisible par \((x^2-\alpha^2)^m\); donc en divisant l'équation (111') par \((x^2-\alpha^2)^{2m}\), on aura un résultat de la forme
\[r^2-\varrho^2(\Delta x)^2=x^2-\alpha_m^2,\]
où l'une des fonctions \(r\) et \(\varrho\) sera paire et l'autre impaire. On doit donc avoir d'abord \(\varrho=0\), et ensuite \(r^2=x^2-\alpha_m^2\), d'où \(\alpha_m=0\), ou \(\alpha_m=\frac{1}{0}\). Réciproquement, si l'une de ces équations a lieu, il est clair par la forme de \NFolio{I}{564}l'équation (111) qu'on pourra satisfaire à l'équation (109). Il est à remarquer que dans le cas que nous considérons, \(\beta\) ne pourra jamais être zéro. Donc il n'existe pas de fonction de la troisième espèce, exprimable par des fonctions algébriques et logarithmiques.

Le cas particulier le plus remarquable de la formule générale (104) est celui où \(n=3\) et \(m_1=m_2=m_3=1\). Dans ce cas, en faisant \(\alpha_3=\alpha\), \(\Delta\alpha_3=-\Delta\alpha\), on aura
\[\frac{\Delta\alpha_1}{\alpha_1}\Pi\alpha_1+\frac{\Delta\alpha_2}{\alpha_2}\Pi\alpha_2=\frac{\Delta\alpha}{\alpha}\Pi\alpha+\beta.\varpi x-\frac{1}{2}\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x},\tag{112}\]
où
\[\left\{\begin{aligned}&\qquad fx=x^3+ax,\quad\varphi x=b,\\&\text{de sorte que}\\&\qquad(x^3+ax)^2-b^2(1-x^2)(1-c^2x^2)=(x^2-\alpha^2)(x^2-\alpha_1^2)(x^2-\alpha_2^2),\end{aligned}\right.\tag{113}\]
d'où l'on tire, comme dans le paragraphe 3 du chapitre I,
\[\left\{\begin{aligned}\alpha&=\frac{\alpha_1\Delta\alpha_2+\alpha_2\Delta\alpha_1}{1-c^2\alpha_1^2\alpha_2^2},\\b&=\alpha\alpha_1\alpha_2;\quad a=\frac{1}{2}(c^2\alpha^2\alpha_1^2\alpha_2^2-\alpha^2-\alpha_1^2-\alpha_2^2),\\\frac{\Delta\alpha}{\alpha}&=\frac{\alpha^2+a}{\alpha\alpha_1\alpha_2};\quad\beta=-c^2\alpha\alpha_1\alpha_2.\end{aligned}\right.\tag{114}\]
Les deux paramètres \(\alpha_1\), \(\alpha_2\) sont donc arbitraires.

Comme cas particulier on doit remarquer celui où \(\alpha_2\) est infini. On aura dans ce cas
\[\alpha=\pm\frac{1}{c\alpha_1}.\]
On pourra donc réduire l'une à l'autre deux fonctions, dont les paramètres sont respectivement \(\alpha\), \(\frac{1}{c\alpha}\). La formule correspondante pour effectuer cette réduction est:
\[\Pi\alpha+\Pi\left(\frac{1}{c\alpha}\right)=\varpi x+\frac{1}{2}\frac{\alpha}{\Delta\alpha}\log\frac{x\Delta\alpha+\alpha\Delta x}{x\Delta\alpha-\alpha\Delta x}.\tag{115}\]
Pour trouver toutes les fonctions réductibles l'une à l'autre, il suffit de faire dans la formule (104), \(n=2\). Cela donne
\[m_1\frac{\Delta\alpha_1}{\alpha_1}\Pi\alpha_1+m_2\frac{\Delta\alpha_2}{\alpha_2}\Pi\alpha_2=\beta.\varpi x-\frac{1}{2}\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x},\tag{116}\]
où les paramètres \(\alpha_1\) et \(\alpha_2\) sont liés entre eux par l'équation \NFolio{I}{565}\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=(x^2-\alpha_1^2)^{m_1}(x^2-\alpha_2^2)^{m_2}\tag{117}\]
ce qui donnera une seule équation entre \(\alpha_1\) et \(\alpha_2\).

\Head{\SecMark{I-28-s166}{CHAPITRE IV. De l'équation (1-y²)(1-c'²y²)=r²(1-x²)(1-c²x²).}CHAPITRE IV.}
\Head{\emph{De l'équation} \((1-y^2)(1-c'^2y^2)=r^2(1-x^2)(1-c^2x^2)\).}
Considérons maintenant le problème (\(A\)), savoir de satisfaire de la manière la plus générale à l'équation
\[(1-y^2)(1-c'^2y^2)=r^2(1-x^2)(1-c^2x^2),\tag{118}\]
\(y\) et \(r\) étant des fonctions rationnelles de \(x\). La méthode qui s'offre d'abord pour résoudre ce problème est celle des coefficiens indéterminés, mais cette méthode ne paraît guère applicable si le degré de la fonction \(y\) est un peu élevé; du moins son application serait très pénible. Je vais en indiquer une autre qui conduit assez simplement à la solution de ce problème, qui est, ce me semble, le plus important dans la théorie des fonctions elliptiques.

\Head{\SecMark{I-28-s169}{§ 1. Réduction du problème à celui de satisfaire à l'équation: dy/(y,c')=/(x,c).}§ 1.}
\Head{\emph{Réduction du problème à celui de satisfaire à l'équation:} \(\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}\).}
Nous allons voir d'abord que si l'équation (118) a lieu, on doit avoir nécessairement
\[r=\frac{1}{\varepsilon}\frac{dy}{dx},\]
où \(\varepsilon\) est constant.

Il est facile de voir que les deux facteurs \(1-y^2\), \(1-c'^2y^2\) ne peuvent s'évanouir en même temps, car cela donnerait \(c'^2=1\), mais ce cas est exclu. On doit donc avoir séparément
\[1-y^2=r_1^2\varrho,\quad1-c'^2y^2=r_2^2\varrho',\tag{119}\]
\(r_1\) et \(r_2\) étant des fonctions rationnelles dont le produit est égal à \(r\). On aura également
\[\varrho\varrho'=(1-x^2)(1-c^2x^2).\]
Or, en différentiant les deux équations (119), on en tirera
\[\left\{\begin{aligned}-2ydy&=r_1(r_1d\varrho+2\varrho dr_1),\\-2c'^2ydy&=r_2(r_2d\varrho'+2\varrho'dr_2),\end{aligned}\right.\tag{120}\] \NFolio{I}{566}Mais il est clair que \(y\) ne pourra avoir aucun facteur commun, ni avec \(r_1\) ni avec \(r_2\), donc il faut que le numérateur de la fraction rationnelle \(\frac{dy}{dx}\) soit divisible par \(r_1\) et par \(r_2\); mais ces deux fonctions ne pourront s'évanouir en même temps, donc on doit avoir
\[\frac{dy}{dx}=r_1r_2v=rv,\tag{121}\]
\(v\) étant une fonction rationnelle de \(x\), qui ne devient pas infinie en attribuant à \(x\) une valeur qui donne \(r=0\). Soit \(y=\frac{p}{q}\), où \(p\) et \(q\) sont deux fonctions entières de \(x\) sans diviseur commun, on aura évidemment
\[\left\{\begin{aligned}&\qquad r=\frac{\theta}{q^2},\\&\text{donc}\\&\qquad q^2\frac{dy}{dx}=\theta v=\frac{qdp-pdq}{dx}.\end{aligned}\right.\tag{122}\]
Cela fait voir que \(v\) est une fonction entière. Or je dis que \(v\) se réduira à une constante. Désignons par \(m\) et \(n\) les degrés des fonctions \(p\) et \(q\), et par \(\mu\) et \(\nu\) ceux de \(\theta\) et \(v\). Cela posé, il y a trois cas à considérer:

1) \emph{Si \(m>n\).} Dans ce cas l'équation
\[(q^2-p^2)(q^2-c'^2p^2)=\theta^2(1-x^2)(1-c^2x^2)\tag{123}\]
fait voir qu'on doit avoir
\[4m=2\mu+4;\]
mais comme on a
\[\theta v=\frac{qdp-pdq}{dx},\]
il s'ensuit que
\[\mu+\nu=m+n-1,\]
donc
\[\nu<2m-\mu-1,\]
ou, puisque \(2m-\mu=2\),
\[\nu<1,\]
donc
\[\nu=0,\]
et par conséquent \(v\) constant.

2) \emph{Si \(n>m\).} On aura de la même manière \NFolio{I}{567}\[\begin{gathered}4n=2\mu+4,\quad2n-\mu=2,\\\nu<2n-\mu-1,\quad\nu<1,\quad\nu=0,\end{gathered}\]
donc aussi dans ce cas \(v\) sera égal à une constante.

3) \emph{Si \(n=m\).} Dans ce cas il peut arriver que le degré de l'une des fonctions
\[q-p,\quad q+p,\quad q-c'p,\quad q+c'p\]
soit moindre que \(n=m\). Soit donc par exemple
\[q-p=\varphi,\]
où le degré de \(\varphi\), que nous désignerons par \(m-k\), ne pourra surpasser \(m\). On aura en vertu de l'équation (123)
\[4m-k=2\mu+4,\]
d'où
\[2m-\mu=2+\frac{1}{2}k;\]
maintenant si l'on substitue la valeur de \(q=p+\varphi\), on aura
\[\theta v=\frac{pdq-qdp}{dx}=\frac{pd\varphi-\varphi dp}{dx}\Sic{L19},\]
donc
\[\mu+\nu=m+m-k-1=2m-k-1,\]
si \(k>0\), et
\[\mu+\nu=m+m-k-2=2m-k-2,\]
si \(k=0\). Dans le premier cas on a
\[\nu=2m-\mu-k-1=1-\frac{1}{2}k=0,\]
et dans le second
\[\nu=2m-\mu-2=0.\]
Le degré de la fonction entière \(v\) est donc dans tous les cas égal à zéro, et par conséquent \(v\) se réduit à une constante. En la désignant par \(\varepsilon\), on aura
\[\varepsilon r=\frac{dy}{dx}.\tag{124}\]

Cela posé, l'équation
\[(1-y^2)(1-c'^2y^2)=\left(\frac{dy}{dx}\right)^2\varepsilon^{-2}(1-x^2)(1-c^2x^2)\]
donnera celle-ci: \NFolio{I}{568}\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\frac{\varepsilon.dx}{\sqrt{(1-x^2)(1-c^2x^2)}};\tag{125}\]
le problème est ainsi ramené à celui de satisfaire de la manière la plus générale à cette équation en supposant \(y\) rationnel en \(x\). En intégrant, on aura
\[\varpi(y,c')=\varepsilon.\varpi(x,c)+C.\tag{126}\]
En comparant ce résultat à ce que nous avons démontré dans le chapitre II, on aura ce théorème:

\emph{Théorème} VIII. „Si l'on a une relation quelconque entre un nombre quelconque de fonctions elliptiques, et qu'on désigne par \(c\) le module de l'une d'elles prise à volonté, parmi les autres fonctions on en trouvera au moins une, de module \(c'\), et telle qu'on ait entre \emph{les fonctions de la première espèce}, correspondantes respectivement aux modules \(c'\) et \(c\), cette relation très simple
\[\varpi(y,c')=\varepsilon.\varpi(x,c)+C,\]
où \(y\) est une fonction rationnelle de \(x\) et \(\varepsilon\) une quantité constante.“

Ce théorème est de la plus grande importance dans la théorie des fonctions elliptiques.

Il s'agit maintenant de trouver toutes les valeurs de \(y\) et des modules \(c'\) et \(c\) propres à satisfaire à l'équation (125). Si la fonction \(y\) contient des puissances de \(x\) supérieures à la première, elle jouira d'une certaine propriété, qui conduira à son expression générale, en supposant connue la solution complète dans le cas où \(y\) ne contient \(x\) qu'à la première puissance. C'est pourquoi nous donnerons d'abord la solution pour ce cas.

\Head{\SecMark{I-28-s180}{§ 2. Solution du problème dans le cas où y=α+βx/α'+β'x.}§ 2.}
\Head{\emph{Solution du problème dans le cas où \(y=\frac{\alpha+\beta x}{\alpha'+\beta'x}\).}}
En substituant cette valeur de \(y\) dans l'équation
\[\varepsilon^2(1-y^2)(1-c'^2y^2)=(1-x^2)(1-c^2x^2)\left(\frac{dy}{dx}\right)^2,\]
rien n'est plus facile, que de trouver toutes les solutions possibles. Je vais seulement les transcrire:
\[\text{I.}\quad c'=\pm c,\quad y=\pm x,\quad y=\pm\frac{1}{cx},\quad\varepsilon=\pm1,\] \NFolio{I}{569}\[\begin{aligned}&\text{II.}\quad c'=\pm\frac{1}{c},\quad y=\pm cx,\quad y=\pm\frac{1}{x},\quad\varepsilon=\pm c,\\&\text{III.}\quad c'=\pm\left(\frac{1-\sqrt{c}}{1+\sqrt{c}}\right)^2,\quad y=\pm\frac{1+\sqrt{c}}{1-\sqrt{c}}.\frac{1\pm x\sqrt{c}}{1\mp x\sqrt{c}},\quad\varepsilon=\pm\frac{1}{2}\sqrt{-1}(1+\sqrt{c})^2,\\&\text{IV.}\quad c'=\pm\left(\frac{1+\sqrt{c}}{1-\sqrt{c}}\right)^2,\quad y=\pm\frac{1-\sqrt{c}}{1+\sqrt{c}}.\frac{1\pm x\sqrt{c}}{1\mp x\sqrt{c}},\quad\varepsilon=\pm\frac{1}{2}\sqrt{-1}(1-\sqrt{c})^2,\\&\text{V.}\quad c'=\pm\left(\frac{1-\sqrt{-c}}{1+\sqrt{-c}}\right)^2,\quad y=\pm\frac{1+\sqrt{-c}}{1-\sqrt{-c}}.\frac{1\pm x\sqrt{-c}}{1\mp x\sqrt{-c}},\quad\varepsilon=\pm\frac{1}{2}\sqrt{-1}(1+\sqrt{-c})^2,\\&\text{VI.}\quad c'=\pm\left(\frac{1+\sqrt{-c}}{1-\sqrt{-c}}\right)^2,\quad y=\pm\frac{1-\sqrt{-c}}{1+\sqrt{-c}}.\frac{1\pm x\sqrt{-c}}{1\mp x\sqrt{-c}},\quad\varepsilon=\pm\frac{1}{2}\sqrt{-1}(1-\sqrt{-c})^2,\end{aligned}\]
On voit que le module \(c'\) a six valeurs différentes. La fonction \(y\) en aura douze, car à chaque valeur de \(c'\) répondent deux valeurs différentes de \(y\). Ces formules nous seront utiles pour la solution du problème général.

\Head{\SecMark{I-28-s183}{§ 3. Propriété générale de la fonction rationnelle y, qui satisfait à une équation de la forme: dy/'y=/x.}§ 3.}
\Head{\emph{Propriété générale de la fonction rationnelle \(y\), qui satisfait à une équation de la forme:} \(\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\).}
Soit pour abréger
\[\sqrt{(1-y^2)(1-c'^2y^2)}=\Delta'y\quad\text{et}\quad\sqrt{(1-x^2)(1-c^2x^2)}=\Delta x,\]
l'équation (125), à laquelle il s'agit de satisfaire, prendra la forme
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\tag{127}\]
où \(y\) est supposé fonction \emph{rationnelle} de \(x\). Soit
\[y=\psi x\tag{128}\]
la fonction cherchée. Si, en réduisant \(\psi x\) à sa plus simple expression, la variable \(x\) y entre élevée jusqu'à la \(\mu\)\textsuperscript{\emph{me}} puissance inclusivement, nous dirons pour abréger que \(\psi x\) est une fonction rationnelle de \(x\) du degré \(\mu\). Sa forme générale sera donc
\[\psi x=\frac{A_0+A_1x+A_2x^2+\cdots+A_\mu x^\mu}{B_0+B_1x+B_2x^2+\cdots+B_\mu x^\mu},\tag{129}\]
le numérateur n'ayant pas de diviseur commun avec le dénominateur, et les deux coefficiens \(A_\mu\) et \(B_\mu\) n'étant pas nuls à la fois.

\NFolio{I}{570}Cela posé, si l'on considère \(x\) comme fonction de \(y\), l'équation \(y=\psi x\) donnera pour \(x\), \(\mu\) valeurs, qui seront nécessairement inégales, en supposant \(y\) arbitraire. Il est évident que toutes ces valeurs de \(x\) satisferont également à l'équation différentielle
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}.\]
En désignant donc par \(x\) et \(x'\) deux d'entre elles, on aura en même temps
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx'}{\Delta x'}.\]
Donc, en égalant ces deux valeurs de \(\frac{dy}{\Delta'y}\), on aura
\[\frac{dx'}{\Delta x'}=\frac{dx}{\Delta x}.\]
Une telle relation aura donc toujours lieu entre deux racines quelconques de l'équation
\[y=\psi x.\]
Il est facile d'en tirer une équation algébrique entre \(x'\) et \(x\). En effet l'intégrale complète de cette équation est en vertu de l'équation (36)
\[x'=\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2},\tag{130}\]
\(e\) étant une constante. Maintenant \(x\) et \(x'\) étant tous deux racines de l'équation \(y=\psi x\), on aura
\[y=\psi x,\quad y=\psi x',\]
donc
\[\psi x'=\psi x,\tag{131}\]
et puisque \(y\) est variable, cette équation doit nécessairement avoir lieu pour une valeur quelconque de \(x\). On aura donc immédiatement ce théorème:

\emph{Théorème} IX. „Pour qu'une fonction rationnelle \(y\) de \(x\), du degré \(\mu\), puisse satisfaire à une équation différentielle de la forme
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\]
il faut que cette fonction \(y\) reste invariable, en mettant pour \(x\), \(\mu\) valeurs différentes de la forme
\[\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2},\]
\(e\) étant constant.“

\NFolio{I}{571}Ce théorème nous conduira, comme on va voir, de la manière la plus simple à l'expression générale de \(y\). Il s'agit seulement de déterminer les valeurs convenables de la constante \(e\); car celles-ci étant trouvées, rien n'est plus facile que de déterminer ensuite toutes les autres conditions nécessaires. Occupons-nous d'abord de la recherche de cette constante.

\Head{\SecMark{I-28-s189}{§ 4. Détermination de toutes les racines de l'équation y=ψx.}§ 4.}
\Head{\emph{Détermination de toutes les racines de l'équation \(y=\psi x\).}}
Faisons pour abréger
\[\theta x=\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2},\tag{132}\]
nous aurons d'après ce que nous venons de voir (131),
\[\psi(\theta x)=\psi x,\tag{133}\]
où le signe du radical \(\Delta x\) est évidemment arbitraire. Je remarque maintenant que cette équation, ayant lieu pour une valeur quelconque de \(x\), subsistera encore en mettant \(\theta x\) pour \(x\). On aura donc
\[\psi[\theta(\theta x)]=\psi(\theta x)=\psi x.\]
En mettant de nouveau \(\theta x\) au lieu de \(x\) et ainsi de suite, on aura
\[y=\psi x=\psi(\theta x)=\psi(\theta^2x)=\psi(\theta^3x)=\cdots=\psi(\theta^nx)=\text{etc.},\]
où l'on a fait pour abréger
\[\theta^2x=\theta\theta x,\quad\theta^3x=\theta\theta^2x, \ldots\quad\text{etc.}\quad\theta^nx=\theta\theta^{n-1}x.\]

De là il suit que toutes les quantités de la série
\[x, \theta x, \theta^2x, \ldots \theta^nx, \ldots\tag{134}\]
seront des racines de l'équation \(y=\psi x\). Maintenant cette équation n'ayant qu'un nombre limité de racines, savoir \(\mu\), il faut nécessairement que plusieurs des quantités de la série (134) soient égales entre elles. Il s'agit de savoir si cela serait possible. Pour cela il faut d'abord avoir l'expression générale de \(\theta^nx\) en fonction de \(x\) et \(e\). Regardons pour le moment \(e\) comme variable indépendante. Alors on aura en vertu de l'équation (132),
\[\begin{gathered}\theta^nx=\frac{\theta^{n-1}x.\Delta e+e\Delta(\theta^{n-1}x)}{1-c^2e^2(\theta^{n-1}x)^2},\\\frac{d(\theta^nx)}{\Delta(\theta^nx)}=\frac{d(\theta^{n-1}x)}{\Delta(\theta^{n-1}x)}+\frac{de}{\Delta e}.\end{gathered}\] \NFolio{I}{572}En mettant dans cette équation successivement \(n-1\), \(n-2\), \(\ldots\) 2, 1 au lieu de \(n\), et en supposant, ce qui est permis, que les radicaux \(\Delta(\theta^nx)\), \(\Delta(\theta^{n-1}x)\) \(\ldots\) \(\Delta(\theta x)\), \(\Delta x\) ont les mêmes signes dans deux équations consécutives, on aura sur le champ
\[\frac{d(\theta^nx)}{\Delta(\theta^nx)}=\frac{dx}{\Delta x}+n\frac{de}{\Delta e}.\]
Cela posé, déterminons d'après les règles du paragraphe 4 du chapitre I une fonction rationnelle \(e_n\) de \(e\), telle que
\[\frac{de_n}{\Delta e_n}=n\frac{de}{\Delta e},\]
on aura
\[\frac{d(\theta^nx)}{\Delta(\theta^nx)}=\frac{dx}{\Delta x}+\frac{de_n}{\Delta e_n}.\]
Mais si l'on fait
\[x'=\frac{x\Delta e_n+e_n\Delta x}{1-c^2e_n^2x^2},\]
on a
\[\frac{dx'}{\Delta x'}=\frac{dx}{\Delta x}+\frac{de_n}{\Delta e_n},\]
donc
\[\frac{d(\theta^nx)}{\Delta(\theta^nx)}=\frac{dx'}{\Delta x'}.\]
Cette dernière équation donne la suivante:
\[\theta^nx=\frac{x'\Delta e'+e'\Delta x'}{1-c^2e'^2x'^2},\]
où \(e'\) est une constante.

Pour déterminer cette constante, faisons \(e=0\); on aura alors \(e_n=0\) et \(\Delta e_n=1\). Donc la valeur de \(x'\) deviendra: \(x'=x\), et par suite celle de \(\theta^nx\) sera
\[\theta^nx=\frac{x\Delta e'+e'\Delta x}{1-c^2e'^2x^2}.\]
Mais ayant \(\theta x=x\), on aura encore \(\theta^nx=x\), donc
\[x=\frac{x\Delta e'+e'\Delta x}{1-c^2e'^2x^2}.\]
Cette équation devant avoir lieu pour une valeur quelconque de \(x\), ne pourra subsister à moins qu'on n'ait séparément \(e'=0\), \(\Delta e'=1\); donc on aura
\[\theta^nx=x',\] \NFolio{I}{573}c'est-à-dire
\[\theta^nx=\frac{x\Delta e_n+e_n\Delta x}{1-c^2e_n^2x^2}.\tag{135}\]
Telle sera l'expression de \(\theta^nx\) pour une valeur quelconque du nombre entier \(n\). Comme on le voit, elle a la forme que doit avoir une racine quelconque de l'équation \(y=\psi x\).

Cela posé, soient \(\theta^mx\) et \(\theta^{m+n}x\) deux quantités de la série (134), égales entre elles; il en existera toujours d'après la remarque faite plus haut. On aura donc
\[\theta^{m+n}x=\theta^mx,\]
mais \(\theta^{m+n}x\) est évidemment la même chose que \(\theta^n(\theta^mx)\), donc en mettant \(x\) pour \(\theta^mx\), il viendra
\[\theta^nx=x.\tag{136}\]
Une telle équation doit donc toujours avoir lieu, quel que soit \(x\). Si elle a lieu effectivement, il est clair que la série (134) ne contiendra que \(n\) termes différens, car, passé \(\theta^{n-1}x\), les termes se reproduiront dans le même ordre, puisqu'on a \(\theta^{n+1}x=\theta x\), \(\theta^{n+2}x=\theta^2x\) etc. Si l'on suppose, ce qui est permis, que \(n\), dans l'équation \(\theta^nx=x\), a la plus petite valeur possible pour la valeur donnée de \(e\), il est clair également que les \(n\) quantités
\[x, \theta x, \theta^2x, \ldots \theta^{n-1}x\tag{137}\]
seront nécessairement différentes entre elles. Car si l'on avait par exemple
\[\theta^mx=\theta^{m+\mu}x,\]
il en résulterait \(\theta^\mu x=x\), ce qui est contre l'hypothèse, attendu que \(\mu\) est moindre que \(n\).

Il s'agit donc de satisfaire à l'équation
\[\theta^nx=x.\]
En y substituant l'expression de \(\theta^nx\), donnée par la formule (135), il viendra
\[x=\frac{x\Delta e_n+e_n\Delta x}{1-c^2e_n^2x^2}.\]
Or il est impossible de satisfaire à cette équation pour une valeur quelconque de \(x\), à moins qu'on n'ait séparément les deux équations:
\[e_n=0,\quad\Delta e_n=1;\tag{138}\]
et réciproquement, si ces équations sont satisfaites, l'équation \(\theta^nx=x\) le sera également. Or je dis qu'il sera toujours possible de satisfaire à ces deux équations à la fois.

\NFolio{I}{574}D'abord si \(n\) est impair, les deux quantités \(e_n\) et \(\frac{\Delta e_n}{\Delta e}\) seront des fonctions rationnelles de \(e\), comme nous l'avons vu chapitre I § 4. Si donc on désigne par \(e\) une racine quelconque de l'équation
\[e_n=0,\tag{139}\]
il suffit, pour satisfaire à l'équation \(\Delta e_n=1\), de déterminer le radical \(\Delta e\) de telle sorte que
\[\Delta e=\frac{\Delta e}{\Delta e_n},\tag{140}\]
après avoir mis le second membre de cette expression sous la forme d'une fonction rationnelle en \(e\). C'est ce qu'on voit en remarquant que si \(e_n=0\), la quantité \(\Delta e_n=\pm\sqrt{(1-e_n^2)(1-c^2e_n^2)}\) ne pourra avoir que l'une des deux valeurs \(+1\), \(-1\).

Si au contraire \(n\) est un nombre pair, on a vu que \(\Delta e_n\) sera une fonction \emph{rationnelle} de \(e\), de même que \(\frac{\Delta e_n}{1-c^2e_n^2}\). En désignant cette dernière par \(\varepsilon_n\), on doit avoir, en vertu des équations (138),
\[\varepsilon_n=1.\tag{141}\]
Or je dis que si \(e\) est une racine quelconque de cette équation, on aura à la fois \(e_n=0\), \(\Delta e_n=1\). En effet ayant
\[\varepsilon_n=\frac{\Delta e_n}{1-c^2e_n^2}=\frac{\sqrt{1-e_n^2}}{\sqrt{1-c^2e_n^2}}=1.\]
on en tire en carrant,
\[1-e_n^2=1-c^2e_n^2,\]
et cela donne
\[e_n=0,\]
car \(c^2\) est différent de l'unité. Or ayant \(e_n=0\) et \(\varepsilon_n=1\), on aura évidemment \(\Delta e_n=1\); donc etc.

On pourra donc satisfaire à la fois aux deux équations
\[e_n=0,\quad\Delta e_n=1,\]
et l'on aura toujours \(n^2\) valeurs différentes et convenables de \(e\), car en vertu des formules (51, 55) les équations \(e_n=0\), \(\varepsilon_n=1\) seront du degré \(n^2\) en \(e\).

Il s'agit maintenant de choisir les valeurs de \(e\) qui rendent toutes les \(n\) quantités \(x\), \(\theta x\), \(\ldots\) \(\theta^{n-1}x\) différentes entre elles, car cela est une seconde condition à laquelle doit satisfaire \(e\).

\NFolio{I}{575}Or pour cela il suffit de rejeter toutes les valeurs de \(e\) qui pourraient donner \(\theta^\mu x=x\), où \(\mu\) est moindre que \(n\). On pourra toujours supposer \(\mu\) facteur de \(n\). En effet soit \(k\) le plus grand commun diviseur de \(\mu\) et \(n\), on pourra trouver deux nombres entiers \(\mu'\) et \(n'\) tels que
\[\mu'\mu=n'n+k.\]
Or l'équation \(\theta^\mu x=x\) donne
\[\theta^{\mu'\mu}x=x,\]
donc
\[\theta^{n'n+k}x=x=\theta^k\theta^{n'n}x;\]
mais en vertu de \(\theta^nx=x\), on a encore
\[\theta^{n'n}x=x,\]
donc enfin
\[\theta^kx=x;\]
donc, si \(\theta^\mu x=x\), on aura encore \(\theta^kx=x\), où \(k\) est diviseur de \(n\). Donc il suffit de rejeter toutes les valeurs de \(e\) qui pourraient satisfaire en même temps à ces deux équations
\[e_\mu=0,\quad\Delta e_\mu=1,\]
où \(\mu\) est un facteur de \(n\); et il faut nécessairement les rejeter toutes, car si l'on a \(\theta^\mu x=x\), on a nécessairement \(\theta^nx=x\).

Ainsi on déterminera aisément une équation en \(e\), dont toutes les racines donneront des valeurs convenables de cette constante. Si \(n\) est un nombre premier impair, on a \(\mu=1\); donc la seule racine qu'il faut rejeter de celles de l'équation \(e_n=0\), est celle-ci
\[e=0.\]
On aura donc \(n^2-1\) valeurs convenables de \(e\). Car l'équation \(e_n=0\) est du degré \(n^2\).

Il y a une remarque essentielle à faire sur les quantités
\[x, \theta x, \theta^2x, \ldots \theta^{n-1}x,\]
c'est qu'on aura toujours en même temps
\[\theta^mx=\frac{x\Delta e_m+e_m\Delta x}{1-c^2x^2e_m^2},\quad\theta^{n-m}x=\frac{x\Delta e_m-e_m\Delta x}{1-c^2x^2e_m^2}.\tag{142}\]
En effet, on a (43)
\[e_{n-m}=\frac{e_n\Delta e_m-e_m\Delta e_n}{1-c^2e_n^2e_m^2};\]
mais \(e_n=0\), \(\Delta e_n=1\), donc \NFolio{I}{576}\[e_{n-m}=-e_m.\]
On aura également (42)
\[e_n=\frac{e_m\Delta e_{n-m}+e_{n-m}\Delta e_m}{1-c^2e_m^2e_{n-m}^2}=0,\]
donc à cause de \(e_{n-m}=-e_m\), on aura
\[\Delta e_{n-m}=\Delta e_m.\]
En substituant ces valeurs de \(e_{n-m}\), \(\Delta e_{n-m}\) dans l'équation
\[\theta^{n-m}x=\frac{x\Delta e_{n-m}+e_{n-m}\Delta x}{1-c^2e_{n-m}^2x^2},\]
on aura précisément la seconde des équations (142).

Si l'on multiplie entre elles les valeurs de \(\theta^mx\) et \(\theta^{n-m}x\), le produit sera rationnel, et l'on trouvera
\[\theta^mx.\theta^{n-m}x=\frac{x^2-e_m^2}{1-c^2e_m^2x^2}.\tag{143}\]
On aura de même
\[\theta^mx+\theta^{n-m}x=\frac{2x\Delta e_m}{1-c^2e_m^2x^2}.\tag{144}\]
Ces formules nous seront utiles dans la suite.

D'après ce qui précède, les \(n\) quantités
\[x, \theta x, \theta^2x, \ldots \theta^{n-1}x\]
sont différentes entre elles, et racines de l'équation \(y=\psi x\). Le degré \(\mu\) de cette équation est donc égal à \(n\), s'il ne surpasse pas ce nombre. Nous verrons plus bas qu'il suffira de considérer le cas où \(\mu=n\). On pourra même supposer \(n\) premier.

\Head{\SecMark{I-28-s205}{§ 5. Détermination de toutes les valeurs de y qui pourront répondre aux mêmes valeurs des racines, lorsqu'on en connaît une seule.}§ 5.}
\Head{\emph{Détermination de toutes les valeurs de \(y\) qui pourront répondre aux mêmes valeurs des racines, lorsqu'on en connaît une seule.}}
Pour simplifier la solution du problème général, voyons d'abord si plusieurs valeurs différentes de la fonction \(y\) et du module \(c'\) pourront répondre aux mêmes racines de l'équation \(y=\psi x\). Rien n'est plus facile que de déterminer toutes les valeurs de \(y\) et \(c'\). En effet, soit \(\psi z=\frac{p}{q}\), où \(p\) et \(q\) sont des fonctions entières de \(z\) sans diviseur commun. En désignant par \NFolio{I}{577}\[x, x', x'' \ldots x^{(\mu-1)}\]
toutes les racines de l'équation
\[y=\psi x,\]
on aura
\[p-qy=(a-by)(z-x)(z-x')(z-x'')\ldots(z-x^{(\mu-1)}),\]
où \(a\) et \(b\) sont des constantes. Soit maintenant \(y'\) une autre valeur de \(y\) qui répond aux mêmes valeurs de \(x\), \(x'\), \(x''\) \(\ldots\), on aura, en désignant par \(p'\) et \(q'\) les valeurs correspondantes des fonctions \(p\) et \(q\),
\[p'-q'y'=(a'-b'y')(z-x)(z-x')(z-x'')\ldots(z-x^{(\mu-1)}),\]
donc
\[\frac{p-qy}{p'-q'y'}=\frac{a-by}{a'-b'y'}.\]
En attribuant à \(z\) une valeur constante, il est clair que cette équation donnera pour \(y'\) une expression de la forme
\[y'=\frac{\alpha+\beta y}{\alpha'+\beta'y},\tag{145}\]
où \(\alpha\), \(\beta\), \(\alpha'\), \(\beta'\) sont des constantes. En désignant maintenant par \(c''\) le module qui répond à \(y'\), on aura en même temps
\[\frac{dy'}{\sqrt{(1-y'^2)(1-c''^2y'^2)}}=\varepsilon'\frac{dx}{\Delta x},\quad\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\]
donc
\[\frac{dy'}{\sqrt{(1-y'^2)(1-c''^2y'^2)}}=\frac{\varepsilon'}{\varepsilon}.\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}.\tag{146}\]
En substituant l'expression de \(y'\) en \(y\), on aura les équations nécessaires pour déterminer \(y'\), \(c''\), \(\varepsilon'\). Ce problème est précisément le même que celui du paragraphe 2. On voit donc qu'une seule solution de l'équation
\[\frac{dy}{\Delta \Sic{M0285}y}=\varepsilon\frac{dx}{\Delta x}\]
en donnera sur le champ cinq autres, qui seront en général différentes entre elles. La fonction \(y\) aura toujours deux valeurs correspondantes au même module \(c'\), savoir \(y\) et \(\frac{1}{c'y}\).

\NFolio{I}{578}\Head{\SecMark{I-28-s208}{§ 6. Solution complète du problème dans le cas où μ=n.}§ 6.}
\Head{\emph{Solution complète du problème dans le cas où \(\mu=n\).}}
Supposons maintenant que l'équation \(y=\psi x\) n'ait d'autres racines que celles-ci:
\[x, \theta x, \theta^2x, \ldots \theta^{n-1}x,\]
ce qui arrive toujours lorsque \(\mu\) est un nombre premier, comme nous le verrons plus bas. On aura alors, si \(p\) et \(q\) signifient la même chose qu'au paragraphe précédent,
\[p-qy=(a-by)(z-x)(z-\theta x)(z-\theta^2x)\ldots(z-\theta^{n-1}x).\tag{147}\]
En attribuant à \(z\) une valeur particulière, on aura une expression de \(y\) dans laquelle tout est déterminé, excepté trois quantités constantes. Nous allons voir qu'on pourra toujours les déterminer de sorte que l'équation différentielle proposée soit satisfaite. Pour cela considérons deux cas selon que \(n\) est un nombre impair ou non.

\emph{Cas} I. \emph{Si \(n\) est un nombre impair.} Faisons dans ce cas \(n=2\mu+1\). Alors l'équation (147) donne, en attribuant à \(z\) la valeur particulière zéro,
\[a'-b'y=-(a-by)x.\theta x.\theta^2x\ldots\theta^{2\mu}x,\]
d'où
\[y=\frac{a'+a.x.\theta x.\theta^2x\ldots\theta^{2\mu}x}{b'+b.x.\theta x.\theta^2x\ldots\theta^{2\mu}x}.\tag{148}\]
En remarquant maintenant qu'en vertu de l'équation (143)
\[\theta^mx.\theta^{2\mu+1-m}x=\frac{x^2-e_m^2}{1-c^2e_m^2x^2},\]
il est clair que l'expression précédente de \(y\) sera une fonction rationnelle de \(x\) du degré \(2\mu+1\); donc, puisque cette fonction reste invariable, en mettant pour \(x\) les \(2\mu+1\) valeurs
\[x, \theta x, \theta^2x \ldots \theta^{2\mu}x,\]
ce qui est évident à cause de \(\theta^{2\mu+1}x=x\), on conclura que l'équation (147) a lieu en mettant pour \(y\) cette fonction et pour \(p\) et \(q\) les valeurs correspondantes en \(z\). Cette équation pourra s'écrire comme il suit:
\[\begin{aligned}p-qy=(a-by)(z-x)(z-\theta x)&(z-\theta^{2\mu}x)(z-\theta^2x)(z-\theta^{2\mu-1}x)\ldots\\&\ldots(z-\theta^\mu x)(z-\theta^{\mu+1}x).\end{aligned}\tag{149}\] \NFolio{I}{579}Cela posé, faisons
\[x=1,\quad-1,\quad\frac{1}{c}\Sic{M0286}\quad-\frac{1}{c},\]
et désignons les valeurs correspondantes de \(y\) par
\[\alpha, \beta, \gamma, \delta.\]
Comme on a pour ces valeurs de \(x\), \(\Delta x=0\), il s'ensuit en vertu des deux équations (142) du paragraphe 4, que
\[\theta^mx=\theta^{2\mu+1-m}x=\frac{x\Delta e_m}{1-c^2x^2e_m^2},\]
d'où l'on voit que les facteurs du second membre de l'équation (149) seront égaux deux à deux, en faisant abstraction du premier facteur \(z-x\). On a donc
\[\left\{\begin{aligned}p-q\alpha&=(a-b\alpha)(1-z).\varrho^2,\\p-q\beta&=(a-b\beta)(1+z).\varrho'^2,\\p-q\gamma&=(a-b\gamma)(1-cz).\varrho''^2,\\p-q\delta&=(a-b\delta)(1+cz).\varrho'''^2,\end{aligned}\right.\tag{150}\]
où \(\varrho\), \(\varrho'\), \(\varrho''\), \(\varrho'''\) seront des fonctions entières de \(z\) du degré \(\mu\). Mais puisqu'on doit avoir
\[(q^2-p^2)(q^2-c'^2p^2)=r^2(1-z^2)(1-c^2z^2),\tag{151}\]
les équations précédentes font voir que les quatre constantes \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) doivent être les mêmes que celles-ci:
\[+1,\quad-1,\quad+\frac{1}{c'},\quad-\frac{1}{c'},\]
et si cette condition a lieu, les quatre équations (150) en donneront évidemment une de la forme (151), et par suite on aura
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\tag{152}\]
en vertu de ce qu'on a vu dans le paragraphe 1 de ce chapitre.

Comme il suffit de connaître une seule valeur de \(y\), nous pourrons faire par exemple
\[\alpha=1,\quad\beta=-1,\quad\gamma=\frac{1}{c'},\quad\delta=-\frac{1}{c'}.\tag{153}\]

Cela posé, il nous reste à satisfaire à ces équations. Or si l'on fait pour un moment \NFolio{I}{580}\[\varphi x=x.\theta x.\theta^2x\ldots\theta^{2\mu}x=\frac{x(x^2-e^2)(x^2-e_2^2)\ldots(x^2-e_\mu^2)}{(1-c^2e^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_\mu^2x^2)},\tag{154}\]
l'expression de \(y\) deviendra
\[y=\frac{a'+a.\varphi x}{b'+b.\varphi x},\tag{155}\]
d'où l'on déduira, en remarquant que \(\varphi(-x)=-\varphi x\), et faisant \(x=1\), \(-1\), \(\frac{1}{c}\), \(-\frac{1}{c}\),
\[\alpha=\frac{a'+a\varphi(1)}{b'+b\varphi(1)},\quad\beta=\frac{a'-a\varphi(1)}{b'-b\varphi(1)},\quad\gamma=\frac{a'+a\varphi\left(\frac{1}{c}\right)}{b'+b\varphi\left(\frac{1}{c}\right)},\quad\delta=\frac{a'-a\varphi\left(\frac{1}{c}\right)}{b'-b\varphi\left(\frac{1}{c}\right)},\]
donc en vertu des équations (153), on aura
\[\begin{gathered}a'-b'+(a-b)\varphi(1)=0,\quad a'+b'-(a+b)\varphi(1)=0,\\a'-\frac{b'}{c'}+\left(a-\frac{b}{c'}\right)\varphi\left(\frac{1}{c}\right)=0,\quad a'+\frac{b'}{c'}-\left(a+\frac{b}{c'}\right)\varphi\left(\frac{1}{c}\right)=0.\end{gathered}\]

Il est impossible de satisfaire à ces équations à moins que l'une des quantités \(a'\), \(b'\) ne soit zéro. Faisons donc \(a'=0\), on aura en même temps \(b=0\). Donc deux des équations précédentes donneront
\[\frac{b'}{a}=\varphi(1)=c'.\varphi\left(\frac{1}{c}\right),\]
d'où l'on tire la valeur de \(c'\), savoir
\[c'=\frac{\varphi(1)}{\varphi\left(\frac{1}{c}\right)}.\]
La valeur de \(y\) deviendra
\[y=\frac{a}{b'}\varphi x=\frac{\varphi x}{\varphi(1)}.\]
Quant aux valeurs de \(\varphi(1)\) et de \(\varphi\left(\frac{1}{c}\right)\), on aura en vertu de l'expression de \(\varphi x\),
\[\begin{aligned}\varphi(1)&=\frac{1-e^2}{1-c^2e^2}\frac{1-e_2^2}{1-c^2e_2^2}\cdots\frac{1-e_\mu^2}{1-c^2e_\mu^2},\\\varphi\left(\frac{1}{c}\right)&=\frac{1}{c^{2\mu+1}}\frac{1-c^2e^2}{1-e^2}\frac{1-c^2e_2^2}{1-e_2^2}\cdots\frac{1-c^2e_\mu^2}{1-e_\mu^2},\end{aligned}\]
donc
\[\varphi\left(\frac{1}{c}\right)=\frac{1}{c^{2\mu+1}\varphi(1)},\]
et
\[c'=c^{2\mu+1}[\varphi(1)]^2,\quad\varphi(1)=\frac{\sqrt{c'}}{c^{\mu+\frac{1}{2}}}.\] \NFolio{I}{581}Pour avoir enfin la valeur du coefficient \(\varepsilon\), il suffit de faire \(x=0\), après avoir différentié l'expression de \(y\). On aura
\[\frac{dy}{dx}=\pm e^2e_2^2e_3^2\ldots e_\mu^2\frac{1}{\varphi(1)},\]
mais comme on a
\[\frac{dy}{dx}=\varepsilon\frac{\Delta'y}{\Delta x},\]
il en résulte, en faisant \(x=0\),
\[\frac{dy}{dx}=\pm\varepsilon,\]
donc on pourra faire
\[\varepsilon=e^2e_2^2e_3^2\ldots e_\mu^2\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}.\]
D'après ce qui précède on pourra maintenant énoncer le théorème suivant:

\emph{Théorème} X. „Soit \(e\) une racine quelconque de l'équation \(e_{2\mu+1}=0\), mais qui ne puisse être racine d'une autre équation de la même forme \(e_{2m+1}=0\), où \(2m+1\) est diviseur de \(2\mu+1\). Cela posé, si l'on détermine la fonction \(y\), le module \(c'\), et le coefficient \(\varepsilon\), d'après les formules
\[\left\{\begin{aligned}&y=\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}\frac{x(e^2-x^2)(e_2^2-x^2)(e_3^2-x^2)\ldots(e_\mu^2-x^2)}{(1-c^2e^2x^2)(1-c^2e_2^2x^2)(1-c^2e_3^2x^2)\ldots(1-c^2e_\mu^2x^2)},\\&c'=c^{2\mu+1}\left(\frac{(1-e^2)(1-e_2^2)(1-e_3^2)\ldots(1-e_\mu^2)}{(1-c^2e^2)(1-c^2e_2^2)(1-c^2e_3^2)\ldots(1-c^2e_\mu^2)}\right)^2,\\&\varepsilon=\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}e^2e_2^2e_3^2\ldots e_\mu^2,\\&\text{on aura toujours}\\&\qquad\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\pm\varepsilon\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\end{aligned}\right.\tag{156}\]
en déterminant convenablement le signe du second membre.“

Connaissant ainsi un système de valeurs de \(y\), \(c'\), \(\varepsilon\), on en aura cinq autres, d'après ce qu'on a vu dans le paragraphe précédent, à l'aide des formules du paragraphe 2. A chaque valeur de \(e\) répondent donc six systèmes de valeurs de \(y\), \(c'\), \(\varepsilon\). On aura même douze valeurs de \(y\), car à chaque valeur de \(c'\) répondent deux valeurs différentes de cette fonction. Nous reviendrons plus bas à la question du nombre total des solutions qui répondent à la même valeur de \(\mu\).

Pour donner un exemple des formules ci-dessus, soit \(\mu=1\). Puisque \NFolio{I}{582}dans ce cas \(2\mu+1=3\) est un nombre premier, on pourra, en vertu de ce qu'on a vu plus haut, prendre pour \(e\) une racine quelconque de l'équation \(e_3=0\), excepté la racine zéro. Cette équation est, en vertu de la formule (53), qui donne l'expression de \(x_3\), du huitième degré, savoir:
\[0=3-4(1+c^2)e^2+6c^2e^4-c^4e^8.\]
La quantité \(e\) étant une racine quelconque de cette équation, on aura
\[\begin{gathered} \frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\pm\varepsilon\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}, \\ c'=c^3\left(\frac{1-e^2}{1-c^2e^2}\right)^2, \quad \varepsilon=c\sqrt{\frac{c}{c'}}e^2, \quad y=\frac{c\sqrt{c}}{\sqrt{c'}}\frac{x(e^2-x^2)}{1-c^2e^2x^2}. \end{gathered}\]
Puisque \(e^2\) est déterminé en \(c\) par une équation du quatrième degré, le module \(c'\) pourra l'être également. Cette équation est
\[(c'-c)^2=4\sqrt{cc'}(1-\sqrt{cc'})^2.\]
L'expression générale de \(y\), donnée plus haut (156), est sous forme de produit. Rien n'est plus facile que de décomposer cette fraction en fractions partielles. En effet, puisque les racines de l'équation
\[0=\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}z(z^2-e^2)(z^2-e_2^2)\ldots(z^2-e_\mu^2)+\Sic{E582a}y(1-c^2e^2z^2)\ldots(1-c^2e_\mu^2z^2)\]
sont les \(2\mu+1\) quantités suivantes
\[x, \theta x, \theta^2x\ldots\theta^{2\mu}x,\]
la somme de ces quantités sera égale au coefficient de \(z^{2\mu}\), divisé par celui de \(z^{2\mu+1}\) et pris avec le signe \(-\), donc
\[x+\theta x+\theta^2x+\cdots+\theta^{2\mu}x=\frac{(-1)^{\mu+1}\Sic{E582b}c^{2\mu}e^2e_2^2\ldots e_\mu^2}{c^{\mu+\frac{1}{2}}.c'^{-\frac{1}{2}}}y;\]
donc, en vertu de l'équation
\[\theta^mx+\theta^{2\mu+1-m}x=\frac{2\Delta e_m.x}{1-c^2e_m^2x^2},\]
on aura l'expression suivante de \(y\):
\[y=\left(x+\frac{2\Delta e.x}{1-c^2e^2x^2}+\frac{2\Delta e_2.x}{1-c^2e_2^2x^2}+\cdots+\frac{2\Delta e_\mu.x}{1-c^2e_\mu^2x^2}\right)\frac{\sqrt{c}}{c^\mu\sqrt{c'}}\frac{(-1)^{\mu+1}\Sic{E582c}}{e^2e_2^2\cdots e_\mu^2}.\tag{157}\]

\emph{Cas} II. \emph{Si \(n\) est un nombre pair.} Faisons \(n=2\mu\). Puisqu'on a
\[\theta^mx=\frac{x\Delta e_m+e_m\Delta x}{1-c^2e_m^2x^2}, \quad \theta^{2\mu-m}x=\frac{x\Delta e_m-e_m\Delta x}{1-c^2e_m^2x^2},\] \NFolio{I}{583}on aura, en faisant \(m=\mu\),
\[\theta^\mu x=\frac{x\Delta e_\mu+e_\mu\Delta x}{1-c^2e_\mu^2x^2}=\frac{x\Delta e_\mu-e_\mu\Delta x}{1-c^2e_\mu^2x^2}.\]
Cette égalité ne peut subsister, à moins que \(e_\mu\) n'ait une des deux valeurs zéro où\Sic{M0288} l'infini. Cela donne lieu à considérer séparément ces deux cas:

\emph{A.} Si \(e_\mu=\frac{1}{0}\), on aura
\[\theta^\mu x=\pm\frac{1}{cx}.\]
En substituant \(\theta^mx\) au lieu de \(x\), on aura
\[\theta^{\mu+m}x=\pm\frac{1}{c\theta^mx}.\]
Les racines de l'équation \(y=\psi x\) deviendront donc
\[x, \pm\frac{1}{cx}, \theta x, \theta^2x, \ldots\theta^{\mu-1}x, \theta^{\mu+1}x, \theta^{\mu+2}x, \ldots\theta^{2\mu-1}x,\]
par conséquent on aura
\[\begin{aligned} p-qy=(a-by)(z-x)\left(z\mp\frac{1}{cx}\right)(z-\theta x)(z-\theta^{2\mu-1}x)\ldots& \\ \ldots(z-\theta^{\mu-1}x)(z-\theta^{\mu+1}x).& \end{aligned}\tag{158}\]

En désignant par \(a'\) et \(b'\) les coefficiens de \(z^{2\mu-1}\) dans les deux fonctions entières \(p\) et \(q\), on aura
\[\begin{aligned} a'-b'y&=-(a-by)\left(x\pm\frac{1}{cx}+\theta x+\theta^{2\mu-1}x+\cdots+\theta^{\mu-1}x+\theta^{\mu+1}x\right) \\ &=(by-a)\left(x\pm\frac{1}{cx}+\frac{2\Delta e.x}{1-c^2e^2x^2}+\frac{2\Delta e_2x}{1-c^2e_2^2x^2}+\cdots+\frac{2\Delta e_{\mu-1}x}{1-c^2e_{\mu-1}^2x^2}\right). \end{aligned}\]
L'expression qu'on en tire pour \(y\) sera évidemment une fonction rationnelle de \(x\) du degré \(2\mu\), et puisqu'elle reste invariable en mettant pour \(x\) les \(2\mu\) quantités\Fn{On a \[y=\frac{a'+a(x+\theta x+\theta^2x+\cdots+\theta^{2\mu-1}x)}{b'+b(x+\theta x+\theta^2x+\cdots+\theta^{2\mu-1}x)} \quad\text{et}\quad \theta^{2\mu}x=x.\]}
\[x, \theta x, \theta^2x, \ldots\theta^{2\mu-1}x,\]
l'équation (158) aura lieu en mettant pour \(y\) cette valeur et pour \(p\) et \(q\) les valeurs correspondantes en \(z\).

Nous allons voir qu'on aura une valeur convenable de \(y\) en faisant
\[a=b'=0.\] \NFolio{I}{584}Cela donne
\[y=\frac{a'}{b}\frac{1}{x\pm\frac{1}{cx}+\frac{2\Delta e.x}{1-c^2e^2x^2}+\cdots+\frac{2\Delta e_{\mu-1}x}{1-c^2e_{\mu-1}^2x^2}},\]
expression qui est évidemment de la forme
\[y=A\frac{x(1-c^2e^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_{\mu-1}^2x^2)}{1+a_1x^2+a_2x^4+\cdots+a_\mu x^{2\mu}}=A.\varphi x.\tag{159}\]

Pour déterminer la valeur de \(A\), remarquons que si l'on fait \(x=1\), \(y\) doit avoir une des valeurs: \(\pm1\), \(\pm\frac{1}{c'}\). Soit par exemple \(y=1\), pour \(x=1\), on aura
\[A=\frac{1}{\varphi(1)}.\tag{160}\]
Cela posé, faisons dans l'équation (158) \(x=1\). En remarquant que \(a=0\); on aura
\[q-p=(1-z)(1\mp cz)\varrho^2,\]
\(\varrho\) étant une fonction entière de \(z\), car pour \(x=1\) on aura
\[\theta^mx=\theta^{2\mu-m}x=\frac{\Delta e_m}{1-c^2e_m^2}.\]
En changeant le signe de \(z\) dans l'équation précédente, on aura, en remarquant que \(q\) est une fonction paire et \(p\) une fonction impaire,
\[q+p=(1+z)(1\pm cz)\varrho'^2.\]
Cela donne
\[q^2-p^2=(1-z^2)(1-c^2z^2)(\varrho\varrho')^2.\]
Maintenant, puisqu'on doit avoir
\[(q^2-p^2)(q^2-c'^2p^2)=(1-z^2)(1-c^2z^2)r^2,\tag{161}\]
cela fait voir que la fonction \(q^2-c'^2p^2\) doit être un carré parfait. Or on pourra toujours déterminer \(c'\) de manière que cette condition soit remplie. Faisons dans l'équation (158)
\[x=\frac{1}{\sqrt{\pm c}},\]
on aura
\[\theta^{\mu+m}x=\theta^m(\theta^\mu x)=\theta^m\left(\pm\frac{1}{cx}\right)=\theta^m\left(\frac{1}{\sqrt{\pm c}}\right),\]
donc
\[\theta^{\mu+m}x=\theta^mx.\]

\NFolio{I}{585}Si donc on désigne par \(\alpha\) la valeur de \(y\) qui répond à \(x=\frac{1}{\sqrt{\pm c}}\), les racines de l'équation \(\alpha=\psi x\), c'est-à-dire de
\[p-\alpha q=0,\]
seront égales entre elles deux à deux; donc \(p-\alpha q\) sera un carré parfait. En changeant le signe de \(z\), on aura \(p+\alpha q\), qui par conséquent sera également un carré; donc en multipliant, on aura
\[p^2-\alpha^2q^2=t^2,\]
où \(t\) est une fonction entière de \(z\). En faisant donc
\[c'=\frac{1}{\alpha},\]
l'équation (161) aura lieu, et par suite on aura
\[\frac{dv}{\Delta'v}=\varepsilon\frac{dz}{\Delta z}, \quad\text{où}\quad \frac{p}{q}=v,\]
c'est-à-dire, en changeant \(z\) en \(x\)
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}.\]

Pour déterminer le coefficient \(\varepsilon\) on aura d'abord, en vertu de la dernière équation,
\[\varepsilon=\frac{dy}{dx}, \quad\text{pour}\quad x=0.\]
Mais l'expression de \(y\) donnera
\[\frac{dy}{dx}=A=\frac{1}{\varphi(1)},\]
donc
\[\varepsilon=\frac{1}{\varphi(1)}.\]

Le numérateur de la fraction qui exprime la valeur de \(y\) est décomposé en facteurs; savoir si l'on fait \(y=\frac{p'}{q'}\), on a
\[p'=\frac{1}{\varphi(1)}x(1-c^2e^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_{\mu-1}^2x^2).\]
On pourra facilement décomposer de la même manière le dénominateur \(q'\), comme on va le voir.

En divisant les membres de la formule (147) par \(y\), il viendra à cause de \(a=0\): \NFolio{I}{586}\[\frac{p}{y}-q=-b(z-x)(z-\theta x)(z-\theta^2x)\ldots(z-\theta^{2\mu-1}x).\]
Cela posé, soit \(\delta\) une valeur de \(x\), qui rende \(y\) infini, c'est-à-dire une des racines de l'équation \(q'=0\). On aura
\[q=b(z-\delta)(z-\theta\delta)(z-\theta^2\delta)\ldots(z-\theta^{2\mu-1}\delta).\]
Il suffit donc de connaître une valeur de \(\delta\). Or une telle valeur est \(\frac{1}{\sqrt{\mp c}}\). En effet, puisqu'on doit avoir \(y=\frac{1}{0}\), et remarquant que
\[y=\frac{a'}{b}\frac{1}{x+\theta x+\theta^2x+\cdots+\theta^{2\mu-1}x},\]
on aura
\[r=x+\theta x+\theta^2x+\cdots+\theta^{2\mu-1}x=0.\]
Soit pour une valeur quelconque de \(x\)
\[p_m=\theta^mx+\theta^{2\mu-m}x+\theta^{\mu+m}x+\theta^{3\mu-m}x,\]
on aura évidemment, en remarquant que \(\theta^{2\mu}x=x\),
\[p_0+p_1+p_2+\cdots+p_{2\mu-1}=4r.\]
Or je dis que si l'on fait
\[x=\frac{1}{\sqrt{\mp c}},\]
on aura
\[p_m=0,\]
pour une valeur quelconque de \(m\). En effet on a d'abord
\[\theta^mx+\theta^{2\mu-m}x=\frac{2x.\Delta e_m}{1-c^2e_m^2x^2},\]
donc en mettant \(\theta^\mu x\) au lieu de \(x\), et remarquant que \(\theta^\mu x=\pm\frac{1}{cx}\),
\[\theta^{m+\mu}x+\theta^{3\mu-m}x=\frac{\pm2\Delta e_m}{cx(1-e_m^2x^{-2})}.\]
En faisant maintenant
\[x=\frac{1}{\sqrt{\pm \Sic{M0290}c}},\]
on aura
\[\theta^mx+\theta^{2\mu-m}x=\frac{2\Delta e_m}{\sqrt{(\mp c)(1\pm ce_m^2)}}\Sic{M0291}=-(\theta^{m+\mu}x+\theta^{3\mu-m}x),\]
et par suite
\[p_m=0.\] \NFolio{I}{587}On pourra donc faire
\[\delta=\frac{1}{\sqrt{\mp c}}.\]
En remarquant que \(q'=1\) pour \(x=0\), on aura, en mettant dans l'expression de \(q\), \(x\) au lieu de \(z\),
\[q'=\left(1-\frac{x}{\delta}\right)\left(1-\frac{x}{\theta\delta}\right)\left(1-\frac{x}{\theta^2\delta}\right)\ldots\left(1-\frac{x}{\theta^{2\mu-1}\delta}\right).\]

D'après ce qui précède on pourra énoncer ce théorème:

\emph{Théorème} XI. „Soit \(e\) une racine quelconque de l'équation \(e_\mu=\frac{1}{0}\), mais qui ne satisfait pas en même temps à deux équations de la forme \(e_m=0\), \(\Delta e_m=1\), où \(m\) est facteur de \(2\mu\). Cela posé, si l'on détermine les trois quantités \(y\), \(c'\), \(\varepsilon\) par les formules
\[\left\{\begin{aligned} &\pm\frac{\varepsilon}{c}\cdot\frac{1}{y}=x\pm\frac{1}{cx}+\frac{2\Delta e.x}{1-c^2e^2x^2}+\frac{2\Delta e_2.x}{1-c^2e_2^2x^2}+\cdots+\frac{2\Delta e_{\mu-1}.x}{1-c^2e_{\mu-1}^2x^2}, \\ &\pm\varepsilon=c\left(1\pm\frac{1}{c}+\frac{2\Delta e}{1-c^2e^2}+\frac{2\Delta e_2}{1-c^2e_2^2}+\cdots+\frac{2\Delta e_{\mu-1}}{1-c^2e_{\mu-1}^2}\right), \\ &\text{on aura toujours} \\ &\quad\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\frac{\varepsilon.dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\text{“} \end{aligned}\right.\tag{162}\]

Le cas le plus simple de cette formule est celui où \(\mu=1\). On aura alors
\[\left\{\begin{aligned} &\varepsilon=\pm c\left(1\pm\frac{1}{c}\right)=1\pm c, \\ &y=(1\pm c)\frac{x}{1\pm cx^2}, \quad c'=\frac{2\sqrt{\pm c}}{1\pm c}, \\ &\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=(1\pm c)\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}. \end{aligned}\right.\tag{163}\]

Après avoir déterminé par le théorème précédent un système de valeurs pour \(y\), \(c'\), \(\varepsilon\), on aura cinq autres solutions à l'aide des formules du deuxième paragraphe de ce chapitre.

\emph{B.} Si \(e_\mu=0\), le radical \(\Delta e_\mu\) ne pourra avoir que l'une des deux valeurs \(+1\) ou \(-1\); mais il faut ici prendre \(\Delta e_\mu=-1\), car si l'on avait en même temps \(e_\mu=0\), \(\Delta e_\mu=1\), il en résulterait \(\theta^\mu x=x\), ce qui n'est pas. Mais comme on a \NFolio{I}{588}\[\theta^\mu x=\frac{x\Delta e_\mu+e_\mu\Delta x}{1-c^2e_\mu^2x^2},\]
cela donne
\[\theta^\mu x=-x,\]
et en mettant \(\theta^mx\) au lieu de \(x\),
\[\theta^{\mu+m}x=-\theta^mx.\]
Les racines de l'équation \(y=\psi x\) seront dans ce cas égales deux à deux, mais de signe contraire, et par conséquent \(\psi x\) sera une fonction paire de \(x\). En faisant
\[\psi z=\frac{p}{q},\]
on aura
\[p-qy=(a-by)(z^2-x^2)[z^2-(\theta x)^2][z^2-(\theta^2x)^2]\ldots[z^2-(\theta^{\mu-1}x)^2].\tag{164}\]

Si l'on fait \(z=0\), et qu'on désigne les valeurs correspondantes de \(p\) et \(q\) par \(a'\) et \(b'\), on aura
\[a'-b'y=\pm(a-by)(x.\theta x.\theta^2x\ldots\theta^{\mu-1}x)^2,\]
ce qui donne pour \(y\) une expression rationnelle du degré \(2\mu\). Comme dans les deux premiers cas, on démontrera aisément qu'il sera toujours possible de déterminer les constantes \(a\), \(b\), \(a'\), \(b'\) de telle sorte que l'équation
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\]
soit satisfaite, en attribuant au module \(c'\) et au coefficient \(\varepsilon\) des valeurs convenables. Je vais considérer seulement le cas le plus simple, où \(\mu=1\). On aura alors
\[a'-b'y=(-a+by)x^2,\]
et par suite
\[y=\frac{a'+ax^2}{b'+bx^2}.\]
En mettant cette valeur dans l'équation
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\]
on trouvera facilement une solution, savoir
\[y=\frac{1+cx^2}{1-cx^2}, \quad c'=\frac{1-c}{1+c}, \quad \varepsilon=(1+c)\sqrt{-1}.\tag{165}\]
Connaissant ainsi une solution, on en déduira les cinq autres par les formules du deuxième paragraphe, de sorte que l'équation \NFolio{I}{589}\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\]
pourra être satisfaite des six manières suivantes:
\[c'=\frac{1\pm c}{1\mp c}, \quad \frac{1\pm\sqrt{1-c^2}}{1\mp\sqrt{1-c^2}}\Sic{E589}, \quad \frac{c\pm\sqrt{c^2-1}}{c\mp\sqrt{c^2-1}}.\tag{166}\]

\Head{\SecMark{I-28-s233}{§ 7. Réduction du problème général au cas où le degré de la fonction rationnelle y est un nombre premier.}§ 7.}
\Head{\emph{Réduction du problème général au cas où le degré de la fonction rationnelle \(y\) est un nombre premier.}}
Soit maintenant \(y=\psi x\) une fonction rationnelle quelconque qui satisfait à l'équation différentielle
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}.\]
Comme on l'a vu dans le paragraphe 3\Sic{L20}, l'équation
\[y=\psi x\]
aura toujours \(n\) racines de la forme
\[x, \theta x, \theta^2x, \ldots\theta^{n-1}x, \quad\text{où}\quad \theta^nx=x.\tag{167}\]
Cela posé, désignons par \(x'\) une nouvelle racine, différente de celles-ci, de sorte que
\[\psi x'=\psi x=y.\]
On a
\[\psi(\theta^mx)=\psi x,\]
donc aussi
\[\psi(\theta^mx')=\psi x'=y.\]
Il suit de là que les \(n\) quantités
\[x', \theta x', \theta^2x', \ldots\theta^{n-1}x',\tag{168}\]
qui sont différentes entre elles, seront racines de l'équation dont il s'agit. Or toutes ces \(n\) racines sont différentes des racines (167). En effet, si l'on avait \(\theta^mx'=\theta^\mu x\), il en résulterait
\[\theta^{n-m}\theta^mx'=\theta^{n-m+\mu}x,\]
c'est-à-dire
\[x'=\theta^{n-m+\mu}x,\]
ce qui est contre l'hypothèse. Le degré \(\mu\) de l'équation \(y=\psi x\) est donc \NFolio{I}{590}égal à \(2n\), ou plus grand que ce nombre. Dans le dernier cas, si l'on désigne par \(x''\) une racine différente des \(2n\) racines précédentes, on aura en même temps celles-ci:
\[x'', \theta x'', \theta^2x''\ldots\theta^{n-1}x'',\]
qui seront différentes entre elles et des racines (167, 168). Donc \(\mu\) sera égal à \(3n\) ou plus grand que ce nombre. En continuant jusqu'à ce qu'on ait épuisé toutes les racines, on voit que \(\mu\) doit être un multiple de \(n\), et si l'on fait en conséquence
\[\mu=m.n,\]
les \(\mu\) racines se distribueront en \(m\) groupes de \(n\) termes chacun, savoir
\[\left\{\begin{aligned} &x, \theta x, \theta^2x\ldots\theta^{n-1}x, \\ &x', \theta x', \theta^2x'\ldots\theta^{n-1}x', \\ &\Dots \\ &x^{(m-1)}, \theta x^{(m-1)}, \theta^2x^{(m-1)}\ldots\theta^{n-1}x^{(m-1)}. \end{aligned}\right.\tag{169}\]
Cela posé, soit
\[\psi z=\frac{p}{q},\]
\(p\) et \(q\) étant des fonctions entières de \(z\), sans diviseur commun. On aura
\[\begin{aligned} p-qy=(a-by)&(z-x)(z-\theta x)(z-\theta^2x)\ldots(z-\theta^{n-1}x) \\ \times&(z-x')(z-\theta x')(z-\theta^2x')\ldots(z-\theta^{n-1}x') \\ &\Dots \\ \times&(z-x^{(m-1)})(z-\theta x^{(m-1)})(z-\theta^2x^{(m-1)})\cdots(z-\theta^{n-1}x^{(m-1)}), \end{aligned}\tag{170}\]
et d'après ce qui a été exposé dans le paragraphe précédent, on pourra trouver une fonction rationnelle, \(y_1=\psi_1x\), telle que les racines de l'équation
\[y_1=\psi_1x\]
soient les \(n\) quantités
\[x, \theta x, \theta^2x, \ldots\theta^{n-1}x,\]
et que \(y_1\) satisfasse à une équation différentielle de la forme
\[\frac{dy_1}{\sqrt{(1-y_1^2)(1-c_1^2y_1^2)}}=\varepsilon_1\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\tag{171}\]
Faisons
\[\psi_1z=\frac{p'}{q'},\] \NFolio{I}{591}\(p'\) et \(q'\) étant des fonctions entières du degré \(n\); on aura
\[p'-q'y_1=(a'-b'y_1)(z-x)(z-\theta x)\ldots(z-\theta^{n-1}x),\tag{172}\]
\(a'\) et \(b'\) étant des constantes.

En mettant au lieu de \(x\) successivement les \(m\) valeurs
\[x, x', x'', \ldots x^{(m-1)}\]
et puis multipliant entre elles les équations qui en résultent, on obtiendra, en ayant égard à l'équation (170),
\[\frac{p-qy}{a-by}=\frac{p'-q'y_1}{a'-b'y_1}\cdot\frac{p'-q'y_2}{a'-b'y_2}\cdots\frac{p'-q'y_m}{a'-b'y_m},\tag{173}\]
où
\[y_2, y_3, \cdots y_m\]
sont les valeurs de la fonction \(y_1\), qui répondent aux valeurs
\[x', x'', \ldots x^{(m-1)}\]
de \(x\).

Cela posé, attribuons à \(x\) deux valeurs particulières \(\alpha\), \(\beta\), telles que
\[\psi\alpha=0, \quad \psi\beta=\frac{1}{0};\]
en désignant par
\[\alpha_1, \alpha_2, \ldots\alpha_m, \beta_1, \beta_2, \ldots\beta_m\]
les valeurs de \(y_1\), \(y_2\), \(\ldots y_m\), respectivement correspondantes aux valeurs \(\alpha\) et \(\beta\) de \(x\), l'équation (173) donnera
\[\left\{\begin{aligned} p&=A'(p'-\alpha_1q')(p'-\alpha_2q')\ldots(p'-\alpha_mq'), \\ q&=A''(p'-\beta_1q')(p'-\beta_2q')\ldots(p'-\beta_mq'), \end{aligned}\right.\tag{174}\]
où \(A'\) et \(A''\) sont deux constantes. En divisant \(p\) par \(q\), on voit que \(\frac{p}{q}=\psi z\) sera fonction rationnelle de \(\frac{p'}{q'}=\psi_1z\). En mettant \(x\) au lieu de \(z\), on aura
\[\frac{p}{q}=y, \quad \frac{p'}{q'}=y_1,\]
donc
\[y=A\frac{(y_1-\alpha_1)(y_1-\alpha_2)(y_1-\alpha_3)\ldots(y_1-\alpha_m)}{(y_1-\beta_1)(y_1-\beta_2)(y_1-\beta_3)\cdots(y_1-\beta_m)},\tag{175}\]
\(A=\frac{A'}{A''}\) étant constant.

On voit donc que \(y\) pourra être exprimé par une fonction rationnelle de \(y_1\) du degré \(m\).

\NFolio{I}{592}En combinant maintenant l'équation (171) avec celle-ci:
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\]
qui doit avoir lieu, on aura
\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\frac{\varepsilon}{\varepsilon_1}\frac{dy_1}{\sqrt{(1-y_1^2)(1-c_1^2y_1^2)}};\tag{176}\]
donc la fonction \(y\), rationnelle en \(y_1\) et du degré \(m\), doit satisfaire à cette équation. Réciproquement, si cette équation a lieu, l'équation
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\]
subsistera également, car la fonction \(y_1\) est déterminée en \(x\) de manière à satisfaire à la formule (171). Ainsi le problème général est réduit à satisfaire de la manière la plus générale à l'équation (176). Or ce problème est précisément le même que celui que nous traitons; seulement le degré de la fonction \(y\) en \(y_1\) sera \(m\), tandis que \(y\), comme fonction de \(x\), est du degré \(m.n\), qui est plus grand que \(m\). On pourra donc appliquer à l'équation (176) le même procédé qu'à l'équation \(\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\), et il est évident qu'on parviendra ainsi à l'expression générale de \(y\), car les degrés des fonctions successives vont toujours en décroissant.

Supposons maintenant que le degré \(\mu\) de la fonction \(y\) en \(x\) soit un nombre premier. Puisque \(\mu=m.n\), on a nécessairement \(m=1\), \(\mu=n\). Par suite
\[y=A\frac{y_1-\alpha_1}{y_1-\beta_1}.\]
On connaît l'expression de \(y_1\) en \(x\) par les formules du paragraphe précédent. En substituant l'expression de \(y\) en \(y_1\) dans l'équation (176), on déterminera à l'aide des formules du paragraphe 2 toutes les solutions possibles.

En vertu de ce qui précède on pourra donc énoncer le théorème suivant:

\emph{Théorème} XII. Soit \(y\) une fonction rationnelle de \(x\) d'un degré quelconque \(\mu\), qui satisfait à l'équation différentielle
\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\varepsilon\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\]
on pourra toujours décomposer \(\mu\) en deux facteurs \(n\) et \(m\), dont l'un \(n\) est un nombre premier, tels qu'on ait \NFolio{I}{593}\[\frac{dy_1}{\sqrt{(1-y_1^2)(1-c_1^2y_1^2)}}=\varepsilon_1\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\]
et
\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\frac{\varepsilon}{\varepsilon_1}\frac{dy_1}{\sqrt{(1-y_1^2)(1-c_1^2y_1^2)}},\]
\(y\) étant une fonction rationnelle de \(y_1\) du degré \(m\), et \(y_1\) une fonction rationnelle de \(x\) du degré \(n\).

Si donc on désigne par \(n\), \(n_1\), \(n_2\), \(\ldots n_\nu\) des nombres premiers dont le produit est \(\mu\), et qu'on fasse pour abréger
\[\Delta(x,c)=\sqrt{(1-x^2)(1-c^2x^2)},\]
on pourra faire
\[\frac{dy}{\Delta(y,c')}=\varepsilon_\nu\frac{dy_\nu}{\Delta(y_\nu,c_\nu)}=\varepsilon_{\nu-1}\frac{dy_{\nu-1}}{\Delta(y_{\nu-1},c_{\nu-1})}=\cdots=\varepsilon_1\frac{dy_1}{\Delta(y_1,c_1)}=\varepsilon\frac{dx}{\Delta x},\]
\[\begin{array}{lccccclccl} y_1&\text{étant}&\text{une}&\text{fonction}&\text{rationnelle}&\text{de}&x&\text{du}&\text{degré}&n, \\ y_2&\text{-}&\text{-}&\text{-}\quad\text{-}&\text{-}\quad\text{-}&\text{-}&y_1&\text{-}&\text{-}&n_1, \\ y_3&\text{-}&\text{-}&\text{-}\quad\text{-}&\text{-}\quad\text{-}&\text{-}&y_2&\text{-}&\text{-}&n_2. \\ \multicolumn{10}{c}{\Dots} \\ y_\nu&\text{-}&\text{-}&\text{-}\quad\text{-}&\text{-}\quad\text{-}&\text{-}&y_{\nu-1}&\text{-}&\text{-}&n_{\nu-1}, \\ y&\text{-}&\text{-}&\text{-}\quad\text{-}&\text{-}\quad\text{-}&\text{-}&y_\nu&\text{-}&\text{-}&n_\nu. \end{array}\]

En vertu de ce théorème la solution du problème général est ramenée au cas où le degré de la fonction \(y\) est un nombre premier. On aura toutes les solutions qui répondent à ce cas par les formules du paragraphe précédent, et ainsi le problème que nous nous sommes proposé au commencement de ce chapitre pourra être regardé comme résolu.

\Head{\SecMark{I-28-s245}{§ 8. Sur la forme de la fonction y.}§ 8.}
\Head{\emph{Sur la forme de la fonction \(y\).}}
Désignons par \(x\), \(x'\)\Sic{M0296} \(x''\ldots x^{(\mu-1)}\) les racines de l'équation
\[y=\psi x.\]
Si l'on fait \(\psi z=\frac{p}{q}\), \(p\) et \(q\) étant des fonctions entières de \(z\), on aura
\[p-qy=(a-by)(z-x)(z-x')(z-x'')\ldots(z-x^{(\mu-1)}),\tag{177}\] \NFolio{I}{594}\(a\) et \(b\) étant des constantes. Cela posé, soit \(\alpha\) une racine de l'équation \(y=0\), on aura en faisant \(x=\alpha\),
\[p=a(z-\alpha)(z-\alpha')(z-\alpha'')\ldots(z-\alpha^{(\mu-1)}).\tag{178}\]
Soit de même \(\beta\) une racine de l'équation \(y=\frac{1}{0}\). Cela donnera, en faisant \(x=\beta\) après avoir divisé les deux membres de l'équation (177) par \(y\),
\[q=b(z-\beta)(z-\beta')(z-\beta'')\ldots(z-\beta^{(\mu-1)}).\tag{179}\]
Ces valeurs de \(p\) et \(q\) donneront, en mettant \(x\) au lieu de \(z\),
\[y=A\frac{(x-\alpha)(x-\alpha')\ldots(x-\alpha^{(\mu-1)})}{(x-\beta)(x-\beta')\ldots(x-\beta^{(\mu-1)})},\tag{180}\]
où \(A\) est un coefficient constant, qu'on détermine en remarquant que si l'on fait \(x=1\), \(y\) doit avoir une des valeurs \(\pm1\), \(\pm\frac{1}{c'}\).

Mais il y a deux cas à considérer séparément: savoir, il pourra arriver que l'une des deux quantités \(a\) et \(b\) soit égale à zéro, et dans ce cas l'une des racines des équations \(y=0\), \(y=\frac{1}{0}\) sera nulle ou infinie.

\emph{Cas premier}, \emph{si} \(b=0\). On aura
\[p-qy=a(z-x)(z-x')\ldots(z-x^{(\mu-1)}),\tag{181}\]
et \(p\) sera du degré \(\mu\), et \(q\) seulement du degré \(\mu-1\). En égalant le coefficient de \(z^{\mu-1}\) dans les deux membres, on aura
\[a'-b'y=-a(x+x'+x''+\cdots+x^{(\mu-1)}),\tag{182}\]
\(a'\) et \(b'\) étant des constantes. Maintenant si
\[x'=\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2}\]
est une racine de \(y=\psi x\), la quantité
\[\frac{x\Delta e-e\Delta x}{1-c^2e^2x^2}\]
le sera également; donc si ces deux quantités sont différentes entre elles pour toutes les valeurs de \(e\), \(\mu\) sera un nombre impair, et en faisant \(\mu=2n+1\), on aura
\[a'-b'y=-a\left(x+\frac{2x\Delta e_1}{1-c^2e_1^2x^2}+\frac{2x\Delta e_2}{1-c^2e_2^2x^2}+\cdots+\frac{2x\Delta e_n}{1-c^2e_n^2x^2}\right).\tag{183}\]
Maintenant si l'on fait \(x=\pm1\), \(\pm\frac{1}{c}\), on doit avoir \(y=\pm1\), \(y=\pm\frac{1}{c'}\), \NFolio{I}{595}d'où il est facile de conclure que \(a'\) sera égal à zéro. Donc \(y\) sera une fonction impaire de \(x\), et de la forme
\[y=Ax\left(1+\frac{2\Delta e_1}{1-c^2e_1^2x^2}+\cdots+\frac{2\Delta e_n}{1-c^2e_n^2x^2}\right).\tag{184}\]
Cela fait voir que
\[q=(1-c^2e_1^2z^2)\ldots(1-c^2e_n^2z^2).\]
Pour avoir \(p\), il suffit de faire dans l'équation (181) \(x=0\), ce qui donne
\[p=az(z^2-e_1^2)\ldots(z^2-e_n^2),\]
donc on aura
\[y=a\frac{x(e_1^2-x^2)(e_2^2-x^2)\ldots(e_n^2-x^2)}{(1-c^2e_1^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_n^2x^2)}.\tag{185}\]
Telle est donc la forme de la fonction \(y\) dans le cas où le degré de son numérateur est impair et plus grand que celui du dénominateur.

Si pour quelque valeur de \(e\) les deux quantités
\[\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2}, \quad \frac{x\Delta e-e\Delta x}{1-c^2e^2x^2}\]
étaient égales, on aurait
\[e=0, \quad\text{ou}\quad e=\frac{1}{0}.\]
Soit d'abord \(e=\frac{1}{0}\), on aura \(x'=\pm\frac{1}{cx}\), et par suite le second membre de l'équation (182) serait une fonction impaire de \(x\), dont le degré serait un nombre pair. On trouve que cela donne \(a'=0\); donc en faisant \(\mu=2n\),
\[y=A\left(x\pm\frac{1}{cx}+\frac{2x\Delta e_1}{1-c^2e_1^2x^2}+\cdots+\frac{2x\Delta e_{n-1}}{1-c^2e_{n-1}^2x^2}\right),\tag{186}\]
et par suite \(y\) sera exprimé en produit de facteurs comme il suit:
\[y=\frac{a(1-\delta_1^2x^2)(1-\delta_2^2x^2)\ldots(1-\delta_n^2x^2)}{x(1-c^2e_1^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_{n-1}^2x^2)},\tag{187}\]

Si au contraire \(e=0\), on aura en même temps
\[x'=-x.\]
Donc dans ce cas \(y\) sera une fonction paire de \(x\). Mais alors le degré du numérateur doit être le même que celui du dénominateur, comme il est facile de s'en convaincre; par conséquent l'expression (187) appartient à \(y\) toutes les fois que le degré du numérateur est un nombre pair et en même temps plus grand que celui du dénominateur.

\NFolio{I}{596}\emph{Cas second}, \emph{si} \(a=0\). On aura alors
\[p-qy=\Sic{M0299}by(z-x)(z-x')\ldots(z-x^{(\mu-1)}).\]

En raisonnant comme ci-dessus on trouvera aisément que dans le cas où \(\mu\) est un nombre impair, \(y\) sera une fonction impaire de \(x\) de la forme
\[y=a\frac{(1-c^2e_1^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_n^2x^2)}{x(e_1^2-x^2)(e_2^2-x^2)\ldots(e_n^2-x^2)}.\tag{188}\]
Si \(\mu\) est pair, \(y\) sera une fonction impaire de \(x\) de la forme
\[y=a\frac{x(1-c^2e_1^2x^2)\ldots(1-c^2e_{n-1}^2x^2)}{(1-\delta_1^2x^2)\ldots(1-\delta_n^2x^2)}.\tag{189}\]

\Head{\SecMark{I-28-s254}{§ 9. De la fonction x2μ+1.}§ 9.}
\Head{\emph{De la fonction \(x_{2\mu+1}\).}}
Nous avons vu (chapitre I paragraphe 4) que l'équation différentielle
\[\frac{dy}{\Delta y}=(2\mu+1)\frac{dx}{\Delta x}\]
peut être satisfaite, en mettant pour \(y\) une fonction impaire de \(x\) du degré \((2\mu+1)^2\) qui s'évanouit avec \(x\). En la désignant comme nous l'avons fait à l'endroit cité par \(x_{2\mu+1}\), et faisant pour abréger \((2\mu+1)^2-1=2n\), cette fonction, en vertu de ce que nous venons de voir dans le paragraphe précédent, doit avoir la forme suivante:
\[x_{2\mu+1}=a\frac{x(e_1^2-x^2)(e_2^2-x^2)\ldots(e_n^2-x^2)}{(1-c^2e_1^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_n^2x^2)},\tag{190}\]
et on aura en même temps
\[x_{2\mu+1}=A\left(x+\frac{2\Delta e_1.x}{1-c^2e_1^2x^2}+\frac{2\Delta e_2.x}{1-c^2e_2^2x^2}+\cdots+\frac{2\Delta e_n.x}{1-c^2e_n^2x^2}\right).\tag{191}\]
Pour déterminer les coefficiens \(a\) et \(A\), faisons \(x=\frac{1}{0}\). On trouvera alors
\[Ac^{2n}e_1^2e_2^2\ldots e_n^2=a.\]
Si l'on fait \(x\) infiniment petit, la première formule donne
\[x_{2\mu+1}=ae_1^2e_2^2\ldots e_n^2x,\]
mais l'équation différentielle donne dans ce cas
\[x_{2\mu+1}=(2\mu+1)x,\]
par suite \NFolio{I}{597}\[ae_1^2e_2^2\ldots e_n^2=2\mu+1.\]
De même si l'on fait \(x\) infiniment grand, la seconde expression de \(x_{2\mu+1}\) donne \(x_{2\mu+1}=Ax\), mais dans le même cas l'équation différentielle donne
\[\frac{dx_{2\mu+1}}{cx_{2\mu+1}^2}=\frac{dx}{cAx^2}=(2\mu+1)\frac{dx}{cx^2};\]
donc
\[A=\frac{1}{2\mu+1}.\tag{192}\]
Connaissant \(A\), on aura ensuite
\[e_1^2e_2^2\ldots e_n^2=\frac{2\mu+1}{c^n}, \quad a=c^n=c^{2\mu^2+2\mu}.\tag{193}\]

Les quantités \(e_1\), \(e_2\), \(\ldots e_n\) ont entre elles des relations remarquables que nous allons développer. Considérons l'équation
\[x_{2\mu+1}=y.\]
Les racines de cette équation sont les \((2\mu+1)^2\) quantités
\[x, \quad \frac{x\Delta e_1\pm e_1\Delta x}{1-c^2e_1^2x^2}, \quad \frac{x\Delta e_2\pm e_2\Delta x}{1-c^2e_2^2x^2}, \cdots \frac{x\Delta e_n\pm e_n\Delta x}{1-c^2e_n^2x^2}.\]
Soit \(\theta x=\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2}\) l'une quelconque de ces racines, les \(2\mu+1\) quantités
\[x, \theta x, \theta^2x\ldots\theta^{2\mu}x\]
seront encore des racines et différentes entre elles, si l'on prend pour \(e\) une quantité qui n'est pas racine d'une équation
\[x_{2m+1}=0,\]
où \(2m+1\) est facteur de \(2\mu+1\). Soit de même
\[\theta_1x=\frac{x\Delta e'+e'\Delta x}{1-c^2e'^2x^2}\]
une autre racine, on aura encore les racines suivantes:
\[\theta_1x, \theta_1^2x, \ldots\theta_1^{2\mu}x,\]
qui seront différentes entre elles.

Cela posé, faisons
\[x_{2\mu+1}=\psi x;\]
on aura en général
\[\psi(\theta^mx)=\psi(\theta_1^kx),\] \NFolio{I}{598}quels que soient les nombres entiers \(m\) et \(k\). En mettant \(\theta^mx\) pour \(x\), on aura
\[\psi(\theta_1^k\theta^mx)=\psi(\theta^{2m}x)=x_{2\mu+1};\]
donc toute quantité de la forme
\[\theta_1^k\theta^mx\]
sera racine de l'équation \(y=\psi x\). Je dis maintenant que si l'on attribue à \(k\) et \(m\) toutes les valeurs entières moindres que \(2\mu+1\), les valeurs qui en résultent pour la fonction \(\theta_1^k\theta^mx\), seront toutes différentes entre elles. En effet, si l'on avait
\[\theta_1^k\theta^mx=\theta_1^{k'}\theta^{m'}x,\]
il en résulterait, en mettant \(\theta^{2\mu+1-m'}x\) pour \(x\) et remarquant que \(\theta^{2\mu+1}x=x\),
\[\theta_1^k\theta^{n'}x=\theta_1^{k'}x,\]
en posant \(n'=m+2\mu+1-m'\).

Cela donne
\[\theta_1^{2\mu+1-k}\theta_1^k\theta^{n'}x=\theta_1^{k''}x,\]
en posant \(k''=2\mu+1-k+k'\), c'est-à-dire
\[\theta^{n'}x=\theta_1^{k''}x,\]
et par suite
\[\theta^{n'\mu'}x=\theta_1^{k''\mu'}x.\]
Maintenant, puisque \(2\mu+1\) est un nombre premier, on pourra faire
\[k''\mu'=(2\mu+1)\beta+1,\]
donc
\[\theta_1^{(2\mu+1)\beta}\theta_1x=\theta_1x=\theta^{n'\mu'}x,\]
c'est-à-dire que \(\theta_1x\) serait une des quantités
\[x, \theta x, \ldots\theta^{2\mu}x,\]
ce qui est contre l'hypothèse.

L'expression \(\theta_1^k\theta^mx\) a donc \((2\mu+1)^2\) valeurs différentes et par conséquent ces valeurs seront les racines de l'équation
\[x_{2\mu+1}=y.\]
Soit maintenant
\[x'=\theta_1^kx, \quad x''=\theta_1^k\theta^mx, \quad x'''=\theta^mx.\]
On aura, en regardant \(e\) et \(e'\) comme variables,
\[\frac{dx'}{\Delta x'}=\frac{dx}{\Delta x}+k\frac{de'}{\Delta e'},\] \NFolio{I}{599}\[\frac{dx'''}{\Delta x'''}=\frac{dx}{\Delta x}+m\frac{de}{\Delta e}.\]
En mettant dans la première formule \(x'''\) au lieu de \(x\), \(x'\) se changera en \(x''\), donc
\[\frac{dx''}{\Delta x''}=\frac{dx'''}{\Delta x'''}+k\frac{de'}{\Delta e'},\]
donc
\[\frac{dx''}{\Delta x''}=\frac{dx}{\Delta x}+k\frac{de'}{\Delta e'}+m\frac{de}{\Delta e},\]
et si l'on fait
\[\begin{gathered} k\frac{de'}{\Delta e'}=\frac{de_k'}{\Delta e_k'}, \quad m\frac{de}{\Delta e}=\frac{de_m}{\Delta e_m}: \\ \frac{dx''}{\Delta x''}=\frac{dx}{\Delta x}+\frac{de_k'}{\Delta e_k'}+\frac{de_m}{\Delta e_m}. \end{gathered}\]
Si donc on fait
\[e_{m,k}=\frac{e_m\Delta e_k'+e_k'\Delta e_m}{1-c^2e_m^2e_k'^2},\tag{194}\]
on aura
\[\frac{dx''}{\Delta x''}=\frac{dx}{\Delta x}+\frac{de_{m,k}}{\Delta e_{m,k}},\]
d'où, en supposant que \(e_m\) et \(e_k'\) s'évanouissent avec \(e\) et \(e'\),
\[x''=\frac{x\Delta e_{m,k}+e_{m,k}\Delta x}{1-c^2e_{m,k}^2x^2}=\theta_1^k\theta^mx.\tag{195}\]
Toutes les racines de l'équation \(y=x_{2\mu+1}\) pourront donc être représentées par cette même formule.

Donc pour connaître toutes les racines, il suffit d'avoir la valeur des deux quantités \(e\) et \(e'\), qui sont deux racines de l'équation
\[x_{2\mu+1}=0.\]
Toutes les racines de cette équation
\[x_{2\mu+1}=0,\]
lesquelles, par ce qui précède, sont les \((2\mu+1)^2\) quantités
\[0, \pm e_1, \pm e_2, \ldots\pm e_n,\]
sont donc exprimées par la formule
\[e_{m,k},\]
en donnant à \(m\) et \(k\) toutes les valeurs moindres que \(2\mu+1\). Il est facile de voir qu'on pourra exprimer \(e_{m,k}\) en fonction rationnelle des deux quantités \NFolio{I}{600}\(e\), \(e'\); donc on voit que toutes les racines de l'équation \(x_{2\mu+1}=0\), pourront s'exprimer rationnellement par deux d'entre elles et par le module \(c\).

Si l'on veut exprimer \(x_{2\mu+1}\) à l'aide des fonctions \(\theta_1x\) et \(\theta x\), on pourra le faire d'une manière fort simple. En effet, en remarquant que le dernier terme d'une équation est le produit de toutes ses racines, on aura sur le champ
\[\begin{aligned} x_{2\mu+1}=c^{2\mu^2+2\mu}.&x.\theta x.\theta^2x\ldots\theta^{2\mu}x \\ \times&\theta_1x.\theta_1\theta x.\theta_1\theta^2x\ldots\theta_1\theta^{2\mu}x \\ \times&\theta_1^2x.\theta_1^2\theta x.\theta_1^2\theta^2x\ldots\theta_1^2\theta^{2\mu}x \\ &\Dots \\ \times&\theta_1^{2\mu}x.\theta_1^{2\mu}\theta x.\theta_1^{2\mu}\theta^2x\ldots\theta_1^{2\mu}\theta^{2\mu}x. \end{aligned}\tag{196}\]
On a aussi
\[x_{2\mu+1}=\frac{1}{2\mu+1}\Sum{m}{0}{2\mu}\Sum{n}{0}{2\mu}(\theta_1^m\theta^nx).\tag{197}\]

\Head{\SecMark{I-28-s263}{§ 10. De l'équation x2μ+1=0.}§ 10.}
\Head{\emph{De l'équation \(x_{2\mu+1}=0\).}}
D'après ce qui précède les racines de l'équation \(x_{2\mu+1}=0\) sont exprimées par \(e_{m,k}\) en donnant à \(m\) et \(k\) toutes les valeurs moindres que \(2\mu+1\). Une de ces valeurs est zéro, savoir \(e_{0,0}\).

En divisant le numérateur de la fraction \(x_{2\mu+1}\) par \(x\), on aura, en égalant le quotient à zéro, une équation
\[P=0,\tag{198}\]
du degré \(4\mu^2+4\mu\). Je dis que cette équation peut être résolue à l'aide d'équations du degré \(2\mu+2\) et du degré \(2\mu\).

Soit \(p\) une fonction quelconque symétrique et rationnelle des quantités \(e_1\), \(e_2\), \(\ldots e_{2\mu}\). En mettant pour \(e_2\), \(e_3\), \(\ldots e_{2\mu}\) leurs expressions en fonction rationnelle de \(e_1\), \(p\) deviendra de même une fonction rationnelle de cette racine. Faisons
\[p=\varphi e_1,\tag{199}\]
on aura évidemment
\[\varphi e_1=\varphi e_2=\varphi e_3=\cdots=\varphi e_{2\mu},\tag{200}\]
équations qui auront lieu quelle que soit la racine \(e\). Cela posé, mettons \(e_{m,1}\) au lieu de \(e\), il est clair que \NFolio{I}{601}\[e_2, e_3, \ldots e_{2\mu}\]
se changeront respectivement en
\[e_{2m,2}, e_{3m,3}, \ldots e_{2\mu m,2\mu}.\]
Donc on aura
\[\varphi e_{m,1}=\varphi e_{2m,2}=\cdots=\varphi e_{2\mu m,2\mu}.\tag{201}\]

Formons l'équation
\[\left\{\begin{aligned} &(p-\varphi e_1)(p-\varphi e_{0,1})(p-\varphi e_{1,1})(p-\varphi e_{2,1})\ldots(p-\varphi e_{2\mu,1}) \\ &=p^{2\mu+2}-q_{2\mu+1}.p^{2\mu+1}+q_{2\mu}.p^{2\mu}-\cdots-q_1.p+q_0=0, \end{aligned}\right.\tag{202}\]
\(q_0\), \(q_1\), \(\ldots q_{2\mu+1}\) seront des fonctions symétriques et rationnelles de \(\varphi e_1\), \(\varphi e_{0,1}\), \(\ldots\varphi e_{2\mu,1}\). Or on pourra les exprimer rationnellement en \(c\). En effet, il suffit d'avoir la valeur de
\[(\varphi e_1)^k+(\varphi e_{0,1})^k+\cdots+(\varphi e_{2\mu,1})^k=\varrho_k.\tag{203}\]
En vertu des équations (200, 201) cette quantité pourra s'écrire comme il suit:
\[\begin{aligned} 2\mu\varrho_k=&(\varphi e_1)^k+(\varphi e_2)^k+(\varphi e_3)^k+\cdots+(\varphi e_{2\mu})^k \\ +&(\varphi e_{0,1})^k+(\varphi e_{0,2})^k+(\varphi e_{0,3})^k+\cdots+(\varphi e_{0,2\mu})^k \\ +&(\varphi e_{1,1})^k+(\varphi e_{2,2})^k+(\varphi e_{3,3})^k+\cdots+(\varphi e_{2\mu,2\mu})^k \\ &\Dots \\ +&(\varphi e_{2\mu,1})^k+(\varphi e_{4\mu,2})^k+(\varphi e_{6\mu,3})^k+\cdots+(\varphi e_{4\mu\mu,2\mu})^k. \end{aligned}\]
Or le second membre de cette équation est une fonction rationnelle et symétrique des racines de l'équation \(P=0\); donc on pourra exprimer \(\varrho_k\) rationnellement par les coefficiens de cette équation, c'est-à-dire par \(c\).

On voit donc que les coefficiens de l'équation (202), \(q_0\), \(q_1\), \(q_2\), \(\ldots\) seront des fonctions rationnelles de \(c\). Donc une fonction symétrique quelconque des racines
\[e_1, e_2, e_3, \ldots e_{2\mu}\]
pourra se déterminer par le module \(c\), à l'aide d'une équation du degré \(2\mu+2\). Cela posé, faisons
\[\begin{aligned} (e-e_1)(e-e_2)\ldots(e-e_{2\mu})=& \\ e^{2\mu}+p_{\mu-1}.e^{2\mu-2}+p_{\mu-2}.e^{2\mu-4}+\cdots+p_1.e^2+p_0=0.& \end{aligned}\tag{204}\]
Les coefficiens \(p_0\), \(p_1\), \(p_2\), \(\ldots p_{\mu-1}\) seront des fonctions rationnelles et symétriques de \(e_1\), \(e_2\), \(\ldots e_{2\mu}\); donc, comme nous venons de le voir, on pourra \NFolio{I}{602}les déterminer à l'aide d'équations du degré \(2\mu+2\). Ainsi, pour avoir les racines de l'équation \(P=0\), il suffira de résoudre des équations du degré \(2\mu\) et \(2\mu+2\).

Ce qui précède est susceptible d'une application importante. Le module \(c'\), exprimé par la formule (156), est, comme on le voit, une fonction rationnelle et symétrique de \(e\), \(e_2\), \(e_3\), \(\ldots e_{2\mu}\). Donc, en vertu de la propriété démontrée précédemment, on pourra déterminer le module \(c'\) en \(c\) à l'aide d'une équation du degré \(2\mu+2\). Cette équation ne paraît guère résoluble algébriquement, excepté lorsque \(2\mu+1=3\). Dans ce cas elle sera du quatrième degré.

En appliquant le théorème XII à l'équation
\[\frac{dx_{2\mu+1}}{\Delta x_{2\mu+1}}=(2\mu+1)\frac{dx}{\Delta x},\]
on aura, en remarquant que le degré de la fonction \(x_{2\mu+1}\) est \((2\mu+1)^2\), et \(2\mu+1\) un nombre premier,
\[\frac{dx_{2\mu+1}}{\Delta x_{2\mu+1}}=\frac{2\mu+1}{\varepsilon}\frac{dy}{\Delta'y}=(2\mu+1)\frac{dx}{\Delta x},\]
\(y\) étant une fonction de \(x\) du degré \(2\mu+1\), et \(x_{2\mu+1}\) une fonction de \(y\) du même degré. On aura
\[y=\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}\cdot\frac{x(e^2-x^2)(e_2^2-x^2)\ldots(e_\mu^2-x^2)}{(1-c^2e^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_\mu^2x^2)}\]
et
\[\begin{gathered} x_{2\mu+1}=\frac{c'^{\mu+\frac{1}{2}}}{\sqrt{c}}\cdot\frac{y(e'^2-y^2)(e_2'^2-y^2)\ldots(e_\mu'^2-y^2)}{(1-c'^2e'^2y^2)(1-c'^2e_2'^2y^2)\ldots(1-c'^2e_\mu'^2y^2)}, \\ c'=c^{2\mu+1}\left(\frac{1-e^2}{1-c^2e^2}\cdot\frac{1-e_2^2}{1-c^2e_2^2}\cdots\frac{1-e_\mu^2}{1-c^2e_\mu^2}\right)^2, \\ c=c'^{2\mu+1}\left(\frac{1-e'^2}{1-c'^2e'^2}\cdot\frac{1-e_2'^2}{1-c'^2e_2'^2}\cdots\frac{1-e_\mu'^2}{1-c'^2e_\mu'^2}\right)^2, \\ \varepsilon=\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}e^2e_2^2\ldots e_\mu^2. \end{gathered}\]
\(e'\) est déterminé de la même manière en \(c'\) que \(e\) l'est en \(c\). Donc si l'on change \(c\) en \(c'\), \(e\) se changera en \(e'\). De là il suit que l'équation entre les modules \(c'\) et \(c\) doit rester la même si l'on change simultanément \(c\) en \(c'\) et \(c'\) en \(c\).

Puisque \(c'\) dépend d'une équation du degré \(2\mu+2\), on pourra donner à la fonction \(y\), \(2\mu+2\) valeurs différentes.

\NFolio{I}{603}\Head{\SecMark{I-28-s273}{§ 11. Des transformations différentes qui répondent à un même degré de la fonction y.}§ 11.}
\Head{\emph{Des transformations différentes qui répondent à un même degré de la fonction \(y\).}}
Soit
\[y=\frac{A_0+A_1x+A_2x^2+\cdots+A_\mu x^\mu}{B_0+B_1x+B_2x^2+\cdots+B_\mu x^\mu}\]
et
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}.\tag{205}\]

Supposons \(\mu\) premier et d'abord \(\mu=1\). Dans ce cas le module \(c'\), en vertu des formules du paragraphe 2, aura six valeurs différentes, et la fonction \(y\) en aura douze.

Si \(\mu=2\), on aura toutes les solutions possibles en combinant les deux formules (163, 165) avec les six formules du paragraphe 2, ce qui donne 18 valeurs différentes du module \(c'\).

Si l'on fait
\[c_1=\frac{1-c}{1+c}, \quad c_2=\frac{2\sqrt{c}}{1+c}, \quad c_3=\frac{2\sqrt{-c}}{1-c},\]
ces 18 valeurs s'obtiendront en mettant dans les six fonctions
\[\pm c, \quad \pm\frac{1}{c}, \quad \pm\left(\frac{1-\sqrt{c}}{1+\sqrt{c}}\right)^2, \quad \pm\left(\frac{1+\sqrt{c}}{1-\sqrt{c}}\right)^2, \quad \pm\left(\frac{1-\sqrt{-c}}{1+\sqrt{-c}}\right)^2, \quad \pm\left(\frac{1+\sqrt{-c}}{1-\sqrt{-c}}\right)^2,\]
les trois quantités \(c_1\), \(c_2\), \(c_3\) au lieu de \(c\).

Si \(\mu\) est un nombre premier impair \(2n+1\), on aura d'abord \(2n+2\) valeurs du module \(c'\) qui répondent à la forme suivante de \(y\):
\[y=\frac{c^{n+\frac{1}{2}}}{\sqrt{c'}}\frac{x(e^2-x^2)(e_2^2-x^2)\ldots(e_n^2-x^2)}{(1-c^2e^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_n^2x^2)}.\]
Or de chaque valeur de \(y\) de cette forme on déduit, en vertu des six formules du paragraphe 2, cinq autres valeurs de la forme:
\[\begin{gathered} c'y, \quad \frac{1+\sqrt{c'}}{1-\sqrt{c'}}\cdot\frac{1\pm y\sqrt{c'}}{1\mp y\sqrt{c'}}, \quad \frac{1-\sqrt{c'}}{1+\sqrt{c'}}\cdot\frac{1\pm y\sqrt{c'}}{1\mp y\sqrt{c'}}, \quad \frac{1-\sqrt{-c'}}{1+\sqrt{-c'}}\cdot\frac{1\pm y\sqrt{-c'}}{1\mp y\sqrt{-c'}}, \\ \frac{1+\sqrt{-c'}}{1-\sqrt{-c'}}\cdot\frac{1\pm y\sqrt{-c'}}{1\mp y\sqrt{-c'}}, \end{gathered}\]
auxquelles répondent respectivement les modules: \NFolio{I}{604}\[\frac{1}{c'}, \quad \left(\frac{1-\sqrt{c'}}{1+\sqrt{c'}}\right)^2, \quad \left(\frac{1+\sqrt{c'}}{1-\sqrt{c'}}\right)^2, \quad \left(\frac{1+\sqrt{-c'}}{1-\sqrt{-c'}}\right)^2, \quad \left(\frac{1-\sqrt{-c'}}{1+\sqrt{-c'}}\right)^2.\]

On aura donc en tout \(6(2n+2)=6(\mu+1)\) valeurs différentes pour le module \(c'\). On en aura un nombre double pour la fonction \(y\).

\Head{\SecMark{I-28-s281}{§ 12. Résolution de l'équation y=ψx.}§ 12.}
\Head{\emph{Résolution de l'équation \(y=\psi x\).}}
L'équation algébrique \(y=\psi x\), où \(\psi x\) est une fonction \emph{rationnelle} quelconque de \(x\), satisfaisant à une équation différentielle de la forme (205), jouira de la propriété remarquable d'être résoluble par rapport à \(x\) à l'aide de radicaux. C'est ce qu'il est facile de démontrer à l'aide de la forme des racines de cette équation. D'abord si le degré \(\mu\) est un nombre composé \(=n.n_1.n_2\ldots n_\nu\), on pourra faire comme nous venons de le voir dans le § 7:
\[y=\psi_\nu y_\nu, \quad y_\nu=\psi_{\nu-1}y_{\nu-1}, \ldots y_2=\psi_1y_1, \quad y_1=\psi x,\]
\(\psi_\nu\), \(\psi_{\nu-1}\), \(\ldots\psi_1\), \(\psi\) désignant des fonctions rationnelles respectivement des degrés \(n_\nu\), \(n_{\nu-1}\), \(\ldots n_1\), \(n\), ces derniers nombres étant premiers. On aura donc la valeur de \(x\) en \(y\) à l'aide de la résolution de \(\nu+1\) équations des degrés \(n\), \(n_1\), \(\ldots n_\nu\) respectivement. Il suffit donc de résoudre l'équation \(y=\psi x\) dans le cas où le degré \(\mu\) est un nombre premier. Si \(\mu=2\), on aura l'expression de \(x\) par les règles connues. Soit donc \(\mu\) impair \(=2\mu+1\). Alors les racines de l'équation \(y=\psi x\) seront les \(2\mu+1\) quantités
\[x, \theta x, \theta^2x\ldots\theta^{2\mu}x.\]

Cela posé, soit \(\delta\) une racine imaginaire de l'équation
\[\delta^{2\mu+1}=1,\]
et faisons
\[\begin{aligned} v&=x+\delta.\theta x+\delta^2.\theta^2x+\cdots+\delta^{2\mu}.\theta^{2\mu}x, \\ v'&=x+\delta.\theta^{2\mu}x+\delta^2.\theta^{2\mu-1}x+\cdots+\delta^{2\mu}.\theta x. \end{aligned}\]
En substituant pour les quantités \(\theta^mx\) leurs valeurs
\[\theta^mx=\frac{x\Delta e_m+e_m\Delta x}{1-c^2e_m^2x^2},\]
et remarquant que
\[\theta^{2\mu+1-m}x=\frac{x\Delta e_m-e_m\Delta x}{1-c^2e_m^2x^2},\] \NFolio{I}{605}il est clair qu'on aura
\[v=p+q\Delta x, \quad v'=p-q\Delta x,\]
\(p\) et \(q\) étant des fonctions rationnelles de \(x\). Cela fait voir que \(vv'\) et \(v^{2\mu+1}+v'^{2\mu+1}\) sont des fonctions rationnelles de \(x\); or je dis qu'on pourra exprimer ces quantités en fonction rationnelle de \(y\). En effet, en vertu de la forme de \(v\) et \(v'\), il est clair que si l'on fait
\[vv'=\varphi x, \quad v^{2\mu+1}+v'^{2\mu+1}=fx,\]
les deux fonctions \(\varphi x\) et \(fx\) ne changeront pas de valeur si l'on met pour \(x\) les \(2\mu+1\) quantités
\[x, \theta x, \ldots\theta^{2\mu}x.\]
Donc on aura
\[\begin{aligned} \varphi x&=\frac{1}{2\mu+1}(\varphi x+\varphi\theta x+\cdots+\varphi\theta^{2\mu}x)=vv', \\ fx&=\frac{1}{2\mu+1}(fx+f\theta x+\cdots+f\theta^{2\mu}x)=v^{2\mu+1}+v'^{2\mu+1}. \end{aligned}\]
Ces expressions des quantités \(vv'\), \(v^{2\mu+1}+v'^{2\mu+1}\) sont des fonctions \emph{rationnelles et symétriques} des racines de l'équation \(y=\psi x\); donc on pourra les exprimer rationnellement par les coefficiens de cette équation, c'est-à-dire en \(y\).

Faisons donc
\[\begin{gathered} vv'=s \\ v^{2\mu+1}+v'^{2\mu+1}=t, \end{gathered}\]
\(s\) et \(t\) seront des fonctions rationnelles de \(y\). On en tire
\[v=\sqrt[2\mu+1]{\frac{t}{2}+\sqrt{\frac{t^2}{4}-s^{2\mu+1}}}.\]
On connaît donc la fonction \(v\). Cela posé, si l'on désigne par \(v_0\), \(v_1\), \(v_2\), \(\ldots v_{2\mu}\) les valeurs de \(v\) qui répondent respectivement aux racines \(1\), \(\delta\), \(\delta^2\), \(\delta^3\), \(\ldots\delta^{2\mu}\) de l'équation \(\delta^{2\mu+1}=1\), on aura sur le champ
\[\begin{aligned} x&=\frac{1}{2\mu+1}(v_0+v_1+v_2+\cdots+v_{2\mu}), \\ \theta^mx&=\frac{1}{2\mu+1}(v_0+\delta^{-m}v_1+\delta^{-2m}v_2+\cdots+\delta^{-2m\mu}v_{2\mu}), \end{aligned}\]
ce qui est l'expression générale des racines.

\NFolio{I}{606}On aura ainsi une classe très étendue d'équations algébriques de tous les degrés qui seront résolubles algébriquement. Nous n'entrerons pas ici dans des détails sur ce sujet, mais nous renvoyons nos lecteurs à la seconde partie de ce mémoire, où nous en donnerons des développemens étendus à cause des belles propriétés des fonctions elliptiques qu'on en peut déduire.

Comme cas particulier on pourra remarquer l'équation
\[x_\mu=y,\]
où \(x_\mu\) désigne la fonction rationnelle de \(x\) du degré \(\mu^2\), qui satisfera à l'équation
\[\frac{dx_\mu}{\Delta x_\mu}=\mu\frac{dx}{\Delta x}.\]

On en pourra donc toujours tirer la valeur de \(x\) en \(y\) à l'aide de radicaux. Si \(\mu\) est un nombre impair, on pourra donner aux racines cette forme très simple:
\[x=\frac{1}{\mu}[ay+(p_1+q_1\Delta y)^{\frac{1}{\mu}}+(p_2+q_2\Delta y)^{\frac{1}{\mu}}+\cdots+(p_{\mu^2-1}+q_{\mu^2-1}\Delta y)^{\frac{1}{\mu}}],\]
où \(p_1\), \(p_2\), \(p_3\ldots\) sont des fonctions \emph{entières impaires} de \(y\) du degré \(\mu\), et \(q_1\), \(q_2\), \(q_3\ldots\) des fonctions paires de \(y\) du degré \(\mu-3\). \(p_m\) et \(q_m\) seront déterminés par l'équation
\[p_m^2-q_m^2(1-y^2)(1-c^2y^2)=(y^2-e_m^2)^\mu,\]
où \(e_m\) est une constante, savoir une racine de l'équation \(x_\mu=0\).

\Head{\SecMark{I-28-s289}{CHAPITRE V. Théorie générale de la transformation des fonctions elliptiques par rapport au module.}CHAPITRE V.}
\Head{\emph{Théorie générale de la transformation des fonctions elliptiques par rapport au module.}}
A l'aide des théorèmes que nous avons établis dans les chapitres précédens, nous pourrons maintenant donner la solution de ce problème:

\emph{„Étant proposée une fonction elliptique d'un module quelconque, exprimer cette fonction de la manière la plus générale en d'autres fonctions.“}

\NFolio{I}{607}\Head{\SecMark{I-28-s293}{§ 1. Condition générale pour la transformation.}§ 1.}
\Head{\emph{Condition générale pour la transformation.}}
Soit proposée une intégrale de la forme
\[\int\frac{rdx}{\Delta x},\]
on demande s'il est possible d'exprimer cette intégrale par des fonctions algébriques, logarithmiques et des fonctions elliptiques, dont les modules sont \(c_1\), \(c_2\), \(\ldots c_m\), en sorte qu'on ait:
\[\int\frac{rdx}{\Delta x}=A_1.\psi_1x_1+A_2.\psi_2x_2+\cdots+A_m.\psi_mx_m+V,\]
où \(A_1\), \(A_2\), \(\ldots A_m\) sont des constantes, \(x_1\), \(x_2\), \(\ldots x_m\) des fonctions algébriques de \(x\), et \(V\) une fonction algébrique et logarithmique; \(\psi_1\), \(\psi_2\), \(\ldots\psi_m\) désignent des fonctions elliptiques ayant respectivement \(c_1\), \(c_2\), \(\ldots c_m\) pour modules.

Cela posé, cette équation donnera en vertu de la formule (86):
\[\int\frac{rdx}{\Delta x}=k_1.\psi_1y_1+k_2.\psi_2y_2+\cdots+k_m.\psi_my_m+V',\]
les quantités
\[y_1, y_2, y_3, \ldots y_m\]
de même que
\[\frac{\Delta_1y_1}{\Delta x}, \quad \frac{\Delta_2y_2}{\Delta x}, \quad \frac{\Delta_3y_3}{\Delta x}, \cdots \frac{\Delta_my_m}{\Delta x}\]
étant des fonctions rationnelles de \(x\).

Si l'on suppose, ce qui est permis, qu'il soit impossible d'exprimer
\[\int\frac{rdx}{\Delta x}\]
par un nombre moindre des fonctions \(\psi_1\), \(\psi_2\), \(\ldots\psi_m\), il est clair qu'aucune des quantités \(y_1\), \(y_2\), \(\ldots y_m\) ne pourra être constante.

On doit donc avoir séparément, en vertu du théorème démontré dans le premier paragraphe du chapitre précédent,
\[\frac{dy_1}{\Delta_1y_1}=\varepsilon_1\frac{dx}{\Delta x}, \quad \frac{dy_2}{\Delta_2y_2}=\varepsilon_2\frac{dx}{\Delta x}, \cdots \frac{dy_m}{\Delta_my_m}=\varepsilon_m\frac{dx}{\Delta x},\]
où \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\varepsilon_m\) sont des constantes. Cela donne en intégrant,
\[\varpi(y_1,c_1)=\varepsilon_1\varpi x, \quad \varpi(y_2,c_2)=\varepsilon_2\varpi x, \ldots \varpi(y_m,c_m)=\varepsilon_m\varpi x\] \NFolio{I}{608}sauf une constante qu'il faut ajouter à chacune de ces équations. On pourra donc énoncer ce théorème:

\emph{Théorème} XIII. Une relation quelconque entre des fonctions elliptiques, ayant \(c\), \(c_1\), \(c_2\), \(\ldots c_m\) pour modules, ne pourra subsister à moins qu'on n'ait entre les fonctions correspondantes de la première espèce, cette relation
\[\varpi(x,c)=\frac{1}{\varepsilon_1}\varpi(y_1,c_1)=\frac{1}{\varepsilon_2}\varpi(y_2,c_2)=\cdots=\frac{1}{\varepsilon_m}\varpi(y_m,c_m),\tag{206}\]
où \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\varepsilon_m\) sont des constantes et \(y_1\), \(y_2\), \(\ldots y_m\) des fonctions rationnelles de la variable \(x\).

On pourra donc encore satisfaire aux équations suivantes:
\[\left\{\begin{aligned} &\varpi(x_1,c)=\varepsilon'\varpi(x,c_1), \\ &\varpi(x_2,c)=\varepsilon''\varpi(x,c_2), \\ &\Dots \\ &\varpi(x_m,c)=\varepsilon^{(m)}\varpi(x,c_m), \end{aligned}\right.\tag{207}\]
\(x_1\), \(x_2\), \(\ldots x_m\) étant des fonctions rationnelles de \(x\); ou bien, si l'on désigne par \(c\) et \(c'\) les modules de deux quelconques des fonctions entre lesquelles on a une relation, on pourra toujours satisfaire à l'équation
\[\varpi(x',c')=\varepsilon\varpi(x,c),\tag{208}\]
en supposant \(x'\) fonction rationnelle de \(x\), ou \(x\) fonction rationnelle de \(x'\). Cette équation donne
\[\frac{dx'}{\Delta(x',c')}=\varepsilon\frac{dx}{\Delta(x,c)}.\tag{209}\]
Soit maintenant \(x'\) fonction rationnelle de \(x\); si \(r'\) désigne une fonction rationnelle quelconque de \(x'\), on pourra transformer \(r'\) en une fonction pareille de \(x\). En la désignant par \(r\), on aura donc \(r'=r\). Donc en multipliant l'équation différentielle ci-dessus par \(r'\), on aura, en intégrant
\[\int\frac{r'dx'}{\Delta(x',c')}=\varepsilon\int\frac{rdx}{\Delta(x,c)}.\tag{210}\]
Quelle que soit la fonction rationnelle \(r\), on pourra toujours, comme on sait, exprimer
\[\int\frac{rdx}{\Delta(x,c)}\]
par des fonctions elliptiques des trois espèces avec le module \(c\). On aura donc ce théorème:

\NFolio{I}{609}\emph{Théorème} XIV. Si une fonction elliptique quelconque \(\varphi x\), ayant \(c'\) pour module, peut être exprimée par d'autres fonctions dont les modules sont \(c_1\), \(c_2\), \(\ldots c_m\), on pourra toujours exprimer la même fonction \(\varphi x\) par des fonctions elliptiques d'un même module \(c\), \(c\) étant l'un quelconque des modules \(c_1\), \(c_2\), \(\ldots c_m\), et cela de la manière suivante:
\[\varphi y=\int\frac{rdx}{\Delta(x,c)},\tag{211}\]
où \(y\) et \(r\) sont des fonctions rationnelles de \(x\).

\ShortRule
\Center{La continuation d'après un manuscrit inédit.}
\ShortRule
En vertu de ce théorème tout ce qui concerne la transformation des fonctions elliptiques par rapport au module se réduit à exprimer l'intégrale \(\int\frac{rdx}{\Delta(x,c)}\) par des fonctions elliptiques.

\Head{\SecMark{I-28-s306}{§ 2. Transformation des fonctions de la première et de la seconde espèce.}§ 2.}
\Head{\emph{Transformation des fonctions de la première et de la seconde espèce.}}
Supposons d'abord que \(\varphi x\) soit une fonction de la première espèce, de sorte qu'on ait
\[\varphi x=\int\frac{dx}{\Delta(x,c')}.\]
Dans ce cas la fonction \(r\) se réduit à une constante, et on aura par suite
\[\varpi(y,c')=\varepsilon.\varpi(x,c),\tag{212}\]
où \(y\) est rationnel en \(x\). Cette équation est la même que celle-ci:
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}.\]
Nous en avons donné la solution dans le chapitre précédent. Passons aux fonctions de la seconde espèce: \NFolio{I}{610}\[\varphi x=\int\frac{x^2dx}{\Delta(x,c')}=\varpi_0(x,c').\]
On aura alors
\[\varpi_0(y,c')=\varepsilon\int\frac{y^2dx}{\Delta(x,c)}.\tag{213}\]
Comme \(y\) est une fonction rationnelle de \(x\), l'intégrale du second membre paraît contenir des fonctions de la troisième espèce, mais nous verrons qu'on peut toujours la réduire à une expression de la forme:
\[A.\varpi(x,c)+B.\varpi_0(x,c)+v,\]
où \(v\) est une fonction algébrique de \(x\). Il y a un moyen bien simple de prouver cela, savoir en différentiant l'équation
\[\varpi(y,c')=\varepsilon.\varpi(x,c)\]
par rapport au module \(c\). Cette équation revient à celle-ci:
\[\int dy(1-y^2)^{-\frac{1}{2}}(1-c'^2y^2)^{-\frac{1}{2}}=\varepsilon\int dx(1-x^2)^{-\frac{1}{2}}(1-c^2x^2)^{-\frac{1}{2}}.\]
En la différentiant par rapport à \(c\) et remarquant que les trois quantités \(y\), \(c'\), \(\varepsilon\) contiennent cette quantité, on aura
\[c'\frac{dc'}{dc}\int\frac{y^2dy}{(1-c'^2y^2)\Delta(y,c')}+\frac{dy}{dc}\cdot\frac{1}{\Delta(y,c')}=\frac{d\varepsilon}{dc}\int\frac{dx}{\Delta(x,c)}+c\varepsilon\int\frac{x^2dx}{(1-c^2x^2)\Delta(x,c)};\]
mais on a
\[\begin{gathered} \int\frac{x^2dx}{(1-c^2x^2)\Delta(x,c)}=\frac{1}{c^2-1}\cdot\frac{x(1-x^2)}{\Delta(x,c)}+\frac{1}{1-c^2}\int\frac{(1-x^2)dx}{\Delta(x,c)}, \\ \int\frac{y^2dy}{(1-c'^2y^2)\Delta(y,c')}=\frac{1}{c'^2-1}\cdot\frac{y(1-y^2)}{\Delta(y,c')}+\frac{1}{1-c'^2}\int\frac{(1-y^2)dy}{\Delta(y,c')}. \end{gathered}\]
En substituant on aura
\[\begin{aligned} \frac{c'}{1-c'^2}\cdot\frac{dc'}{dc}\left\{\varpi(y,c')-\varpi_0(y,c')-\frac{y(1-y^2)}{\Delta(y,c')}\right\}+\frac{dy}{dc}\cdot\frac{1}{\Delta(y,c')}& \\ =\frac{d\varepsilon}{dc}\varpi(x,c)+\frac{c\varepsilon}{1-c^2}\left\{\varpi(x,c)-\varpi_0(x,c)-\frac{x(1-x^2)}{\Delta(x,c)}\right\},& \end{aligned}\]
et de là en mettant pour \(\varpi(y,c')\) sa valeur \(\varepsilon\varpi(x,c)\),
\[\varpi_0(y,c')=A\varpi(x,c)+B\varpi_0(x,c)+p,\tag{214}\]
où l'on a fait pour abréger \NFolio{I}{611}\[\left\{\begin{aligned} &A=\varepsilon\left\{1-\frac{cdc(1-c'^2)}{c'dc'(1-c^2)}\right\}-\frac{d\varepsilon(1-c'^2)}{c'dc'}, \\ &B=\frac{\varepsilon c(1-c'^2)dc}{c'(1-c^2)dc'}, \\ &p=\frac{(1-c'^2)dc}{c'dc'}\cdot\frac{dy}{dc}\cdot\frac{1}{\Delta(y,c')}+B\frac{x(1-x^2)}{\Delta(x,c)}-\frac{y(1-y^2)}{\Delta(y,c')}. \end{aligned}\right.\tag{215}\]

Or on pourra parvenir plus directement à l'expression de \(\varpi_0(y,c')\), savoir en décomposant la fonction rationnelle \(y^2\) en fractions partielles.

Soit \(x-a\) un facteur du dénominateur de \(y\), on aura
\[y^2=\frac{A}{(x-a)^2}+\frac{B}{x-a}+S,\tag{216}\]
où \(A\) et \(B\) sont des constantes. En faisant \(y=\frac{1}{\varphi x}\), on trouve d'après les règles connues
\[A=\frac{1}{(\varphi'a)^2}; \quad B=-\frac{\varphi''a}{(\varphi'a)^3}.\tag{217}\]
Or si l'on met dans l'équation
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}\]
\(\frac{1}{\varphi x}\) au lieu de \(y\), il viendra
\[\begin{aligned} (1-x^2)(1-c^2x^2)(\varphi'x)^2=\varepsilon^2[(\varphi x)^2-1][(\varphi x)^2-c'^2]& \\ =\varepsilon^2(\varphi x)^4-\varepsilon^2(1+c'^2)(\varphi x)^2+\varepsilon^2c'^2.& \end{aligned}\tag{218}\]
En y faisant \(x=a\) on a \(\varphi x=0\), donc
\[(1-a^2)(1-c^2a^2)(\varphi'a)^2=\varepsilon^2c'^2.\]
De même si l'on différentie l'équation (218) par rapport à \(x\) et qu'on fasse ensuite \(x=a\), on aura
\[2(1-a^2)(1-c^2a^2)\varphi'a.\varphi''a-[2(1+c^2)a-4c^2a^3](\varphi'a)^2=0;\]
on a donc
\[\left\{\begin{aligned} \frac{1}{(\varphi'a)^2}&=\frac{(1-a^2)(1-c^2a^2)}{\varepsilon^2c'^2}=A, \\ -\frac{\varphi''a}{(\varphi'a)^3}&=\frac{-(1+c^2)a+2c^2a^3}{\varepsilon^2c'^2}=B. \end{aligned}\right.\tag{219}\]
En vertu de ces valeurs de \(A\) et de \(B\) il est facile d'avoir l'expression de \(\int y^2\frac{dy}{\Delta(y,c')}\). En effet, en multipliant l'expression de \(y^2\) par \(\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}\), \NFolio{I}{612}il viendra
\[\begin{aligned} \int\frac{y^2dy}{\Delta(y,c')}=\frac{1}{\varepsilon c'^2}\int\left\{\frac{(1-a^2)(1-c^2a^2)}{(x-a)^2}+\frac{2c^2a^3-(1+c^2)a}{x-a}\right\}\frac{dx}{\Delta(x,c)}& \\ +\varepsilon\int\frac{Sdx}{\Delta(x,c)}.& \end{aligned}\tag{220}\]
Or si l'on différentie la fonction
\[\frac{\Delta(x,c)}{x-a}=r,\]
on trouvera
\[dr=-\left\{\frac{(1-a^2)(1-c^2a^2)}{(x-a)^2}+\frac{2c^2a^3-(1+c^2)a}{x-a}+c^2a^2-c^2x^2\right\}\frac{dx}{\Delta(x,c)},\]
donc la première des intégrales du second membre de l'équation (220) est la même chose que
\[\int(c^2x^2-c^2a^2)\frac{dx}{\Delta(x,c)}-\frac{\Delta(x,c)}{x-a}=\frac{\Delta(x,c)}{a-x}-c^2a^2\varpi(x,c)+c^2\varpi_0(x,c).\]
Donc l'expression de \(\int\frac{y^2dy}{\Delta(y,c')}\) deviendra
\[\int\frac{y^2dy}{\Delta(y,c')}=\frac{1}{\varepsilon c'^2}\left\{\frac{\Delta(x,c)}{a-x}-c^2a^2\varpi(x,c)+c^2\varpi_0(x,c)\right\}+\varepsilon\int\frac{Sdx}{\Delta(x,c)}.\]
En désignant donc par \(a_1\), \(a_2\), \(\ldots a_\mu\) toutes les racines de l'équation \(\frac{1}{y}=0\), on aura
\[\begin{aligned} \varepsilon c'^2\varpi_0(y,c'^2\Sic{M0301})=\mu c^2\varpi_0(x,c)-[c^2(a_1^2+a_2^2+\cdots+a_\mu^2)-\varepsilon^2c'^2k^2]\varpi(x,c)& \\ +\Delta(x,c)\left\{\frac{1}{a_1-x}+\frac{1}{a_2-x}+\cdots+\frac{1}{a_\mu-x}\right\},& \end{aligned}\tag{221}\]
où \(k\) est une quantité constante, savoir la valeur de \(y\) pour \(x=\frac{1}{0}\).

Cette formule répond à une fonction rationnelle \(y\) du degré \(\mu\), savoir
\[y=k\frac{(x-\alpha_1)(x-\alpha_2)(x-\alpha_3)\ldots(x-\alpha_\mu)}{(x-a_1)(x-a_2)(x-a_3)\ldots(x-a_\mu)};\]
mais il y a deux cas qu'il faut considérer séparément: il pourra arriver que l'une des quantités \(a_\mu\) et \(\alpha_\mu\) sera infinie. Soit d'abord \(\alpha_\mu=\frac{1}{0}\). Alors on aura \(k=0\). Dans ce cas la fonction \(y\) sera une fonction impaire de \(x\), dont le numérateur sera d'un degré moindre que celui du dénominateur. Si \(\mu\) est pair, on aura en mettant \(2\mu\) pour \(\mu\),
\[y=\varepsilon\frac{x(1-\beta_1^2x^2)(1-\beta_2^2x^2)\ldots(1-\beta_{\mu-1}^2x^2)}{(1-\delta_1^2x^2)(1-\delta_2^2x^2)\ldots(1-\delta_\mu^2x^2)},\] \NFolio{I}{613}et la formule (221) deviendra
\[\begin{aligned} \varepsilon c'^2\varpi_0(y,c')=2\mu c^2\varpi_0(x,c)-2c^2\left\{\frac{1}{\delta_1^2}+\frac{1}{\delta_2^2}+\cdots+\frac{1}{\delta_\mu^2}\right\}\varpi(x,c)& \\ +2x.\Delta(x,c)\left\{\frac{\delta_1^2}{1-\delta_1^2x^2}+\frac{\delta_2^2}{1-\delta_2^2x^2}+\cdots+\frac{\delta_\mu^2}{1-\delta_\mu^2x^2}\right\}.& \end{aligned}\tag{222}\]
Si \(\mu\) est un nombre impair, on aura en mettant \(2\mu+1\) pour \(\mu\),
\[y=\frac{(1-c^2a_1^2x^2)(1-c^2a_2^2x^2)\ldots(1-c^2a_\mu^2x^2)}{x(a_1^2-x^2)(a_2^2-x^2)\ldots(a_\mu^2-x^2)}\cdot\frac{a_1^2.a_2^2\ldots a_\mu^2}{\varepsilon c'},\tag{223}\]
et la formule (221) deviendra
\[\begin{aligned} \varepsilon c'^2\varpi_0(y,c')=(2\mu+1)c^2\varpi_0(x,c)-2c^2(a_1^2+a_2^2+\cdots+a_\mu^2)\varpi(x,c)& \\ +2x\Delta(x,c)\left\{-\frac{1}{2x^2}+\frac{1}{a_1^2-x^2}+\cdots+\frac{1}{a_\mu^2-x^2}\right\}.& \end{aligned}\tag{224}\]
Supposons maintenant \(a_\mu=0\)\Sic{M0302}. On aura alors \(k=\frac{1}{0}\). La fonction \(y\) sera impaire, mais le dénominateur sera d'un degré plus petit que celui du numérateur. Pour avoir les formules qui répondent à ce cas, il suffit de mettre dans les deux équations (222, 224), \(\frac{1}{cz}\) au lieu de \(x\). Cela donne
\[\begin{gathered} \Delta(x,c)=\sqrt{\left(1-\frac{1}{c^2z^2}\right)\left(1-\frac{1}{z^2}\right)}=-\frac{\Delta(z,c)}{cz^2}, \\ \varpi(x,c)=+\int\frac{dz}{\Delta(z,c)}=+\varpi(z,c), \\ c^2\varpi_0(x,c)=+\int\frac{dz}{z^2\Delta(z,c)}=+c^2\varpi_0(z,c)-\frac{\Delta(z,c)}{z}. \end{gathered}\]
Donc en substituant dans la formule (224) et mettant \(z=x\),
\[\begin{aligned} \varepsilon c'^2\varpi_0(y,c')=(2\mu+1)c^2\varpi_0(x,c)-2c^2(a_1^2+a_2^2+\cdots+a_\mu^2)\varpi(x,c)& \\ +2x\Delta(x,c)\left\{\frac{c^2a_1^2}{1-c^2a_1^2x^2}+\frac{c^2a_2^2}{1-c^2a_2^2x^2}+\cdots+\frac{c^2a_\mu^2}{1-c^2a_\mu^2x^2}\right\}.& \end{aligned}\tag{225}\]
L'expression de \(y\) sera, en vertu de la formule (223),
\[y=\frac{\varepsilon}{a_1^2.a_2^2\ldots a_\mu^2}\cdot\frac{x(a_1^2-x^2)(a_2^2-x^2)\ldots(a_\mu^2-x^2)}{(1-c^2a_1^2x^2)(1-c^2a_2^2x^2)\ldots(1-c^2a_\mu^2x^2)}.\]
Pour donner un exemple soit
\[c'=\frac{2\sqrt{c}}{1+c}, \quad y=(1+c)\frac{x}{1+cx^2}, \quad \varepsilon=1+c;\] \NFolio{I}{614}alors on a \(\mu=2\), et la formule (222) donnera, pour \(\mu=1\),
\[\varpi_0(y,c')=\frac{c(1+c)}{2}\varpi_0(x,c)+\frac{1+c}{2}\varpi(x,c)-\frac{1+c}{2}\cdot\frac{x\Delta(x,c)}{1+cx^2}.\]

\Head{\SecMark{I-28-s312}{§ 3. Transformation des fonctions de la troisième espèce.}§ 3.}
\Head{\emph{Transformation des fonctions de la troisième espèce.}}
Soit maintenant
\[\varphi y=\int\frac{dy}{\left(1-\frac{y^2}{a'^2}\right)\Delta(y,c')}=\Pi(y,c',a').\]
En mettant pour \(\frac{dy}{\Delta(y,c')}\) sa valeur \(\varepsilon\frac{dx}{\Delta(x,c)}\), on aura
\[\Pi(y,c',a')=\varepsilon\int\frac{dx}{\left(1-\frac{y^2}{a'^2}\right)\Delta(x,c)}.\tag{226}\]

Pour réduire le second membre aux fonctions elliptiques il faut décomposer la fraction rationnelle \(\frac{1}{1-\frac{y^2}{a'^2}}\) en fractions partielles. Soit donc d'abord
\[\frac{1}{a'-y}=k'+\frac{A_1}{a_1-x}+\frac{A_2}{a_2-x}+\cdots+\frac{A_\mu}{a_\mu-x}=k'+\sum\frac{A}{a-x},\]
où il est clair que \(k'\) est une constante. Pour déterminer \(A_1\), \(A_2\), \(\ldots\) on aura d'abord
\[A=\frac{(a-x)}{a'-y} \quad\text{pour}\quad x=a,\]
donc
\[A=\frac{dx}{dy};\]
or on a
\[\varepsilon\Delta(y,c')=\frac{dy}{dx}\Delta(x,c),\]
donc en faisant \(x=a\) et remarquant que la valeur de \(y\) deviendra alors \(a'\), on aura
\[\varepsilon\Delta(a',c')=\frac{dy}{dx}\Delta(a,c),\]
et par conséquent
\[A=\frac{\Delta(a,c)}{\varepsilon\Delta(a',c')}.\] \NFolio{I}{615}En substituant on aura par conséquent
\[\frac{1}{a'-y}=k'+\frac{1}{\varepsilon\Delta(a',c')}\left\{\frac{\Delta(a_1,c)}{a_1-x}+\frac{\Delta(a_2,c)}{a_2-x}+\cdots+\frac{\Delta(a_\mu,c)}{a_\mu-x}\right\}.\tag{227}\]
En désignant de même les racines de l'équation \(a'+y=0\) par \(b_1\), \(b_2\), \(\ldots b_\mu\), on aura
\[\frac{1}{a'+y}=k''+\frac{1}{\varepsilon\Delta(a',c')}\left\{\frac{\Delta(b_1,c)}{b_1-x}+\frac{\Delta(b_2,c)}{b_2-x}+\cdots+\frac{\Delta(b_\mu,c)}{b_\mu-x}\right\}.\]
En ajoutant ces valeurs de \(\frac{1}{a'-y}\) et \(\frac{1}{a'+y}\) on aura celle de \(\frac{2a'}{a'^2-y^2}\). Mais il suffit de considérer la formule (227). En la multipliant par \(\frac{dy}{\Delta(y,c')}\) et intégrant, il viendra
\[\Delta(a',c')\int\frac{dy}{(a'-y)\Delta(y,c\Sic{M0303})}=k_1\varpi(x,c)+\sum\Delta(a,c)\int\frac{dx}{(a-x)\Delta(x,c)}.\tag{228}\]
Cela posé, ayant \(\frac{1}{a-x}=\frac{a+x}{a^2-x^2}\), on en tire
\[\int\frac{dx}{(a-x)\Delta(x,c)}=\frac{1}{a}\Pi(x,c,a)+\int\frac{xdx}{(a^2-x^2)\Delta(x,c)}.\]
De même on aura
\[\int\frac{dy}{(a'-y)\Delta(y,c')}=\frac{1}{a'}\Pi(y,c',a')+\int\frac{ydy}{(a'^2-y^2)\Delta(y,c')}.\]
Donc la formule (228) donnera en substituant
\[\left\{\begin{aligned} &\frac{\Delta(a',c')}{a'}\Pi(y,a',c'\Sic{M0304})+\Delta(a',c')\int\frac{ydy}{(a'^2-y^2)\Delta(y,c')} \\ &\quad=k_1\varpi(x,c)+\sum\frac{\Delta(a,c)}{a}\Pi(x,a,c)+\sum\Delta(a,c)\int\frac{xdx}{(a^2-x^2)\Delta(x,c)}. \end{aligned}\right.\tag{229}\]
Les intégrales qui entrent encore dans cette formule seront, comme on le voit, exprimables par des logarithmes.

On aura par conséquent
\[\frac{\Delta(a',c')}{a'}\Pi(y,c',a')=k_1\varpi(x,c)+\sum\frac{\Delta(a,c)}{a}\Pi(x,c,a)+v'.\tag{230}\]
Il est à remarquer que cette formule ne contient pas de fonctions de la seconde espèce.

La fonction de la troisième espèce \(\Pi(y,c',a')\) est donc ainsi réduite à la fonction de la première espèce \(\varpi(x,c)\) et à \(\mu\) fonctions de la troisième espèce. \NFolio{I}{616}Or je dis qu'on pourra toujours exprimer les \(\mu\) fonctions du second membre par une seule. C'est ce qui est facile à prouver à l'aide des formules établies dans les chapitres précédens. D'abord si l'on détermine une quantité \(\alpha\) de sorte que l'équation
\[(fx)^2-(\varphi x)^2[\Delta(x,c)]^2=(x^2-a_1^2)(x^2-a_2^2)\ldots(x^2-a_\mu^2)(x^2-\alpha^2)\]
soit satisfaite, \(fx\) et \(\varphi x\) étant des fonctions entières de \(x\), dont l'une est paire et l'autre impaire, on aura sur le champ, en vertu de la formule (104),
\[\sum\frac{\Delta(a,c)}{a}\Pi(x,c,a)=k_2\varpi(x,c)+\frac{\Delta(\alpha,c)}{\alpha}\Pi(x,c,\alpha)-\frac{1}{2}\log\left\{\frac{fx+\varphi x\Delta(x,c)}{fx-\varphi x\Delta(x,c)}\right\}.\]
Donc en substituant:
\[\begin{aligned} \frac{\Delta(a'\Sic{M0307}c')}{a'}\Pi(y,c',a')=(k_1+k_2)\varpi(x,c)+\frac{\Delta(\alpha,c)}{\alpha}\Pi(x,c,\alpha)& \\ +v'-\frac{1}{2}\log\left\{\frac{fx+\varphi x\Delta(x,c)}{fx-\varphi x\Delta(x,c)}\right\}.& \end{aligned}\tag{231}\]
Quant aux coefficiens des puissances de \(x\) dans les deux fonctions \(fx\) et \(\varphi x\), ils sont déterminés par les \(\mu\) équations suivantes:
\[\begin{aligned} &fa_1+\varphi a_1.\Delta(a_1,c)=0, \\ &fa_2+\varphi a_2.\Delta(a_2,c)=0, \\ &\Dots \\ &fa_\mu+\varphi a_\mu.\Delta(a_\mu,c)=0, \end{aligned}\]
auxquelles il faut ajouter celle-ci:
\[f\alpha+\Sic{L21}\varphi\alpha.\Delta(\alpha,c)=0,\]
pour déterminer le signe du radical \(\Delta(\alpha,c)\).

On peut encore réduire les fonctions du second membre de l'équation (230) d'une autre manière: on pourra les exprimer par l'une quelconque d'entre elles, comme nous allons le voir.

Soit \(a\) l'une quelconque des quantités \(a_1\), \(a_2\), \(\ldots a_\mu\). Alors comme elles seront les racines de l'équation
\[a'=y=\psi(x),\]
elles auront, en vertu de ce qui a été démontré dans le troisième paragraphe du chapitre précédent, toutes la forme
\[\frac{a\Delta(e,c)+e\Delta(a,c)}{1-c^2e^2a^2},\] \NFolio{I}{617}où \(e\) est une constante indépendante de \(a\). Soit donc
\[a_m=\frac{a\Delta(e_m,c)+e_m\Delta(a,c)}{1-c^2e_m^2a^2},\tag{232}\]
on aura en vertu de la formule (112)
\[\begin{aligned} \frac{\Delta(a_m,c)}{a_m}.\Pi(x,c,a_m)=&\frac{\Delta(a,c)}{a}\Pi(x,c,a) \\ &+\beta_m\varpi(x,c)+\frac{\Delta(e_m,c)}{e_m}\Pi(x,c,e_m)+\log S_m. \end{aligned}\]

La formule (230) deviendra donc en substituant
\[\begin{aligned} \frac{\Delta(a',c')}{a'}\Pi(y,c',a')=&(k_1+\beta_1+\beta_2+\cdots+\beta_{\mu-1})\varpi(x,c) \\ &+\mu\frac{\Delta(a,c)}{a}\Pi(x,c,a)+\sum\frac{\Delta(e_m,c)}{e_m}\Pi(x,c,e_m) \\ &+v'+\log S_1+\log S_2+\cdots+\log S_{\mu-1}. \end{aligned}\tag{233}\]
Je dis maintenant que \(\sum\frac{\Delta(e_m,c)}{e_m}\Pi(x,c,e_m)\) se réduit à zéro. En effet, si l'expression de \(a_m\) est racine de l'équation \(a'-y=0\), elle le sera encore en mettant \(-e_m\) pour \(e_m\). Si donc \(\mu\) est un nombre impair, les termes qui composent l'expression \(\sum\frac{\Delta(e_m,c)}{e_m}\Pi(x,c,e_m)\) sont deux-à-deux égales\Sic{M0309} et de signes contraires. Si \(\mu\) est un nombre pair, l'expression dont il s'agit se réduira à un seul terme \(\frac{\Delta(e,c)}{e}\Pi(x,c,e)\), où \(e\) est zéro ou l'infini. Si \(e\) est nul, ce terme le sera de même. Si \(e=\frac{1}{0}\), la valeur correspondante de \(a_m\) est \(\pm\frac{1}{ca}\), donc en vertu de la formule (115) \(\ldots\)

\PaperStart{I-29}{2}{I, XXIX. Théorèmes et problèmes}{1}
\NFolio{I}{618}\PaperNo{XXIX.}
\PaperTitle{THÉORÈMES ET PROBLÈMES.}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 2, Berlin 1827.}
\ShortRule
\emph{Théorème.} Si la somme de la série infinie
\[a_0+a_1x+a_2x^2+a_3x^3+\cdots+a_mx^m+\cdots\]
est égale à zéro pour toutes les valeurs de \(x\) entre deux limites réelles \(\alpha\) et \(\beta\), on aura nécessairement
\[a_0=0, \quad a_1=0, \quad a_2=0, \ldots a_m=0\ldots,\]
de sorte que la somme de la série s'évanouira pour une valeur quelconque de \(x\).

\emph{Problème.} En supposant la série
\[fx=a_0+a_1x+a_2x^2+\cdots\]
convergente pour toute valeur positive \emph{moindre} que la quantité positive \(\alpha\), on propose de trouver la limite vers laquelle converge la valeur de la fonction \(fx\), en faisant converger \(x\) vers la limite \(\alpha\).

\emph{Théorème.} Si l'équation différentielle séparée
\[\frac{adx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}}=\frac{dy}{\sqrt{\alpha+\beta y+\gamma y^2+\delta y^3+\varepsilon y^4}},\]
où \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(a\) sont des quantités \emph{réelles}, est algébriquement intégrable, il faut nécessairement que la quantité \(a\) soit un nombre \emph{rationnel}.

\NFolio{I}{619}\emph{Problème.} Trouver une intégrale \emph{algébrique} des deux équations séparées:
\[\begin{gathered} \frac{dx\sqrt{3}}{\sqrt{3+3x^2+x^4}}=\frac{dy}{\sqrt{3-3y^2+y^4}}, \\ \frac{dx\sqrt{3}}{\sqrt{1+x^2+x^4}}=\frac{dy}{\sqrt{1-x^2+x^4\Sic{M0310}}}. \end{gathered}\]

\ShortRule
\Center{Journal für die reine und angewandte Mathematik, herausgegeben von \emph{Crelle}, Bd. 3, Berlin 1828.}
\ShortRule
\emph{Problème.} Le nombre \(\alpha^{\mu-1}-1\) peut il être divisible par \(\mu^2\), \(\mu\) étant un nombre premier, et \(\alpha\) un entier moindre que \(\mu\) et plus grand que l'unité?

\PaperStart{I-errata}{2}{I. Errata du tome I}{0}
\begingroup\sloppy
\NFolio{I}{620}\PaperTitle{ERRATA.}
\ShortRule
Page 50. Dans la première et l'avant-dernière formule les signes des seconds membres doivent être changés.

Page 154, dernière ligne, \emph{au lieu de} \(\frac{1}{a-x}\), \emph{lisez} \(\frac{1}{\alpha-x}\).

Page 163, dernière ligne, \emph{au lieu de} \(hy^{(m)}\), \emph{lisez} \(hy^{(\mu')}\).

Page 185, ligne 3, en descendant, \emph{au lieu de} \(3[f(11)+11.\frac{4}{5}]\), \emph{lisez} \(3[f(11)+11.\frac{4}{3}]\).

Page 192, ligne 13, en descendant, \emph{au lieu de} \(\varepsilon\frac{\pi\mu_m-a_m}{n}\), \emph{lisez} \(\varepsilon\frac{\pi\mu_m-\alpha_m}{n}\).

Page 237, ligne 12, en descendant, \emph{au lieu de} \(\delta'=-\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin2\varphi+\frac{1}{3}\alpha^3\sin3\varphi-\cdots\) \emph{lisez} \(\delta'=-(\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin2\varphi+\frac{1}{3}\alpha^3\sin3\varphi-\cdots)\)

Page 239, ligne 6 et 7, en remontant, \emph{au lieu de} lorsque \(k\) est égal à zéro ou compris entre \(0\) et \(+\infty\), et lorsque \(k\) est compris entre \(0\) et \(-1\), \emph{lisez:} lorsque \(k\) est compris entre \(0\) et \(+\infty\), et lorsque \(k\) est égal à zéro ou compris entre \(0\) et \(-1\).

Page 265, ligne 13, en remontant, \emph{au lieu de} \(Fa\), \emph{lisez} \(F\alpha\).

Page 277, ligne 3, en descendant, \emph{au lieu de} \(\varphi x=\frac{i}{ec}\frac{1}{\varphi\left(x-\frac{\omega}{2}-\frac{\varpi}{2}i\right)}\), \emph{lisez} \(\varphi x=-\frac{i}{ec}\frac{1}{\varphi\left(x-\frac{\omega}{2}-\frac{\varpi}{2}i\right)}\).

Page 313, lignes 3 et 4, en remontant, \emph{au lieu de} \(v_1\) en \(\theta^{-m}v_1\), \emph{lisez} \(\sqrt[n]{v_1}\) en \(\theta^{-m}\sqrt[n]{v_1}\).

Page 343, ligne 10, en descendant, le numérateur du dernier facteur doit être \(1-\frac{\alpha^2}{[m\omega-(\mu-\frac{1}{2})\varpi i]^2}\).

Page 357, ligne 8, en descendant, \emph{au lieu de} \(\frac{\alpha^2+\beta^2-1}{2}\), \emph{lisez} \(\alpha^2+\beta^2-1\).

Page 419, ligne 3 et 4, en descendant. Effacez les exposans 2.

Page 458, ligne 9, en remontant, \emph{au lieu de} \(c'\), \emph{lisez partout} \(c''\).

Page 582, ligne 12, en remontant, \emph{au lieu de} \(y(1-c^2e^2z^2)\ldots(1-c^2e_\mu^2z^2)\), \emph{lisez} \((-1)^{\mu+1}y(1-c^2e^2z^2)\ldots(1-c^2e_\mu^2z^2)\).

\NFolio{I}{621}Page 582, ligne 7, en remontant, \emph{au lieu de} \(\frac{(-1)^{\mu+1}c^{2\mu}e^2e_2^2\ldots e_\mu^2}{c^{\mu+\frac{1}{2}}.c'^{-\frac{1}{2}}}y\), \emph{lisez} \(\frac{c^{2\mu}e^2e_2^2\ldots e_\mu^2}{c^{\mu+\frac{1}{2}}c'^{-\frac{1}{2}}}y\).

Page 582, ligne 3, en remontant, \emph{au lieu de} \(\frac{(-1)^{\mu+1}}{e^2e_2^2\ldots e_\mu^2}\), \emph{lisez} \(\frac{1}{e\Sic{M0312}e_2^2\ldots e_\mu^2}\).

Page 586, ligne 5, en remontant, \emph{au lieu de} \(\frac{1}{\sqrt{\pm c}}\), \emph{lisez} \(\frac{1}{\sqrt{\mp c}}\).

Page 586, ligne 3, en remontant, \emph{au lieu de} \(\frac{2\Delta e_m}{\sqrt{(\mp c)(1\pm ce_m^2)}}\), \emph{lisez} \(\frac{2\Delta e_m}{\sqrt{\mp c}(1\pm ce_m^2)}\).

Page 589, ligne 3, en descendant, \emph{au lieu de} \(\frac{1\pm\sqrt{1-c^2}}{1\mp\sqrt{1-c^2}}\), \(\frac{c\pm\sqrt{c^2-1}}{c\mp\sqrt{c^2-1}}\), \emph{lisez} \(\left(\frac{1\pm\sqrt{1-c^2}}{1\mp\sqrt{1-c^2}}\right)^2\), \(\left(\frac{c\pm\sqrt{c^2-1}}{c\mp\sqrt{c^2-1}}\right)^2\).

Page 613, ligne 9, en descendant, \emph{au lieu de} \(a_\mu=0\), \emph{lisez} \(a_\mu=\frac{1}{0}\).

\par\endgroup
\clearpage\VolumeStart{II}{Tome II}
\VolumeTitle{ŒUVRES}{COMPLÈTES}{DE NIELS HENRIK ABEL}{NOUVELLE ÉDITION}{PUBLIÉE AUX FRAIS DE L'ÉTAT NORVÉGIEN}{PAR MM. L. SYLOW ET S. LIE}{TOME SECOND}{CONTENANT LES MÉMOIRES POSTHUMES D'ABEL}{CHRISTIANIA\\IMPRIMERIE DE GRØNDAHL \& SØN\\[4pt]M DCCC LXXXI}

\clearpage\TocStart{II}{Table des matières}
\TocHead{TABLE DES MATIÈRES DU TOME SECOND.}{PAGES}
\TocEntry{II-1}{II-1}{I.\enspace Les fonctions transcendantes $\sum\frac{1}{a^2}$, $\sum\frac{1}{a^3}$, $\sum\frac{1}{a^4}$, $\ldots\sum\frac{1}{a^n}$ exprimées par des intégrales définies}{1.}
\TocEntry{II-2}{II-7}{II.\enspace Sur l'intégrale définie $\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx$}{7.}
\TocEntry{II-3}{II-14}{III.\enspace Sommation de la série $y=\varphi(0)+\varphi(1)x+\varphi(2)x^2+\varphi(3)x^3+\cdots+\varphi(n)x^n$, $n$ étant un nombre entier positif fini ou infini, et $\varphi(n)$ une fonction algébrique rationnelle de $n$}{14.}
\TocEntry{II-4}{II-19}{IV.\enspace Sur l'équation différentielle $dy+(p+qy+ry^2)dx=0$, où $p$, $q$ et $r$ sont des fonctions de $x$ seul}{19.}
\TocEntry{II-5}{II-26}{V.\enspace Sur l'équation différentielle $(y+s)dy+(p+qy+ry^2)dx=0$}{26.}
\TocEntry{II-6}{II-36}{VI.\enspace Détermination d'une fonction au moyen d'une équation qui ne contient qu'une seule variable}{36.}
\TocEntry{II-7}{II-40}{VII.\enspace Propriétés remarquables de la fonction $y=\varphi x$ déterminée par l'équation $fy\,dy-dx\sqrt{(a-y)(a_1-y)(a_2-y)\ldots(a_m-y)}=0$, $fy$ étant une fonction quelconque de $y$ qui ne devient pas nulle ou infinie lorsque $y=a$, $a_1$, $a_2,\ldots a_m$}{40.}
\TocEntry{II-8}{II-43}{VIII.\enspace Sur une propriété remarquable d'une classe très étendue de fonctions transcendantes}{43.}
\TocEntry{II-9}{II-47}{IX.\enspace Extension de la théorie précédente}{47.}
\TocEntry{II-10}{II-55}{X.\enspace Sur la comparaison des fonctions transcendantes}{55.}
\TocEntry{II-11}{II-67}{XI.\enspace Sur les fonctions génératrices et leurs déterminantes}{67.}
\TocEntry{II-12}{II-82}{XII.\enspace Sur quelques intégrales définies}{82.}
\TocEntry{II-13}{II-87}{XIII.\enspace Théorie des transcendantes elliptiques}{87.}
\TocEntry{II-14}{II-189}{XIV.\enspace Note sur la fonction $\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots+\frac{x^n}{n^2}+\cdots$}{189.}
\TocEntry{II-15}{II-194}{XV.\enspace Démonstration de quelques formules elliptiques}{194.}
\TocEntry{II-16}{II-197}{XVI.\enspace Sur les séries}{197.}
\TocEntry{II-17}{II-206}{XVII.\enspace Mémoire sur les fonctions transcendantes de la forme $\int y dx$, où $y$ est une fonction algébrique de $x$}{206.}
\TocEntry{II-18}{II-217}{XVIII.\enspace Sur la résolution algébrique des équations}{217.}
\TocEntry{II-19}{II-244}{XIX.\enspace Fragmens sur les fonctions elliptiques}{244.}
\TocEntry{II-20}{II-254}{Extraits de quelques lettres à Holmboe}{254.}
\TocEntry{II-21}{II-263}{Extrait d'une lettre à Hansteen}{263.}
\TocEntry{II-22}{II-266}{Extraits de quelques lettres à Crelle}{266.}
\TocEntry{II-23}{II-271}{Lettre à Legendre}{271.}
\TocEntry{II-mss}{II-283}{Aperçu des manuscrits d'Abel conservés jusqu'à présent}{283.}
\TocEntry{II-notes1}{II-290}{Notes aux mémoires du tome I}{290.}
\TocEntry{II-notes2}{II-324}{Notes aux mémoires du tome II}{324.}
\TocEntry{II-table}{II-339}{Table pour faciliter la recherche des citations}{339.}

\PaperStart{II-1}{2}{II, I. Les fonctions ∑1/aⁿ exprimées par des intégrales}{1}
\NFolio{II}{1}\PaperNo{I.}
\PaperTitle{LES FONCTIONS TRANSCENDANTES \(\sum\frac{1}{a^2}\), \(\sum\frac{1}{a^3}\), \(\sum\frac{1}{a^4}\), \(\ldots\sum\frac{1}{a^n}\) EXPRIMÉES PAR DES INTÉGRALES DÉFINIES.}
\ShortRule
Si l'on différentie plusieurs fois de suite la fonction \(\sum\frac{1}{a}\), on aura
\[\begin{aligned} \frac{d\sum\frac{1}{a}}{da}&=\frac{\sum d\frac{1}{a}}{da}=-\sum\frac{1}{a^2},\\ \frac{d^2\sum\frac{1}{a}}{da^2}&=\frac{\sum d^2\left(\frac{1}{a}\right)}{da^2}=+2\sum\frac{1}{a^3},\\ \frac{d^3\sum\frac{1}{a}}{da^3}&=\frac{\sum d^3\left(\frac{1}{a}\right)}{da^3}=-2.3\sum\frac{1}{a^4},\\ \Dots\\ \frac{d^n\sum\frac{1}{a}}{da^n}&=\frac{\sum d^n\left(\frac{1}{a}\right)}{da^n}=\pm 2.3.4\ldots n.\sum\frac{1}{a^{n+1}}, \end{aligned}\]
où le signe \(+\) a lieu, lorsque \(n\) est pair, et le signe \(-\), lorsque \(n\) est impair.

On en conclut réciproquement
\[\sum\frac{1}{a^2}=-\frac{d\sum\frac{1}{a}}{da},\quad \sum\frac{1}{a^3}=+\frac{d^2\sum\frac{1}{a}}{2.da^2},\quad \sum\frac{1}{a^4}=-\frac{d^3\sum\frac{1}{a}}{2.3.da^3}+\text{etc.},\] \NFolio{II}{2}\[\sum\frac{1}{a^n}=\pm\frac{d^{n-1}\sum\frac{1}{a}}{1.2.3\ldots(n-1)da^{n-1}}=\pm\frac{d^{n-1}L(a)}{2.3\ldots(n-1)da^{n-1}}.\]
Or on a \(\sum\frac{1}{a}=L(a)=\int_0^1\frac{x^{a-1}-1}{x-1}dx\). On en tire, en différentiant par rapport à \(a\),
\[\begin{aligned} \frac{d\sum\frac{1}{a}}{da}&=\int_0^1\frac{x^{a-1}(lx)}{x-1}dx,\\ \frac{d^2\sum\frac{1}{a}}{da^2}&=\int_0^1\frac{x^{a-1}(lx)^2}{x-1}dx,\\ \frac{d^3\sum\frac{1}{a}}{da^3}&=\int_0^1\frac{x^{a-1}(lx)^3}{x-1}dx,\\ \Dots\\ \frac{d^{n-1}\sum\frac{1}{a}}{da^{n-1}}&=\int_0^1\frac{x^{a-1}(lx)^{n-1}}{x-1}dx. \end{aligned}\]
En substituant ces valeurs, on aura
\[\begin{aligned} \sum\frac{1}{a^2}&=-\int_0^1\frac{x^{a-1}lx}{x-1}dx,\\ \sum\frac{1}{a^3}&=\frac{1}{2}\int_0^1\frac{x^{a-1}(lx)^2}{x-1}dx,\\ \sum\frac{1}{a^4}&=-\frac{1}{2.3}\int_0^1\frac{x^{a-1}(lx)^3}{x-1}dx,\\ \Dots\\ \sum\frac{1}{a^{2n}}&=-\frac{1}{2.3.4\ldots(2n-1)}\int_0^1\frac{x^{a-1}(lx)^{2n-1}}{x-1}dx,\\ \sum\frac{1}{a^{2n+1}}&=+\frac{1}{2.3\ \Sic{M0314}4\ldots 2n}\int_0^1\frac{x^{a-1}(lx)^{2n}}{x-1}dx. \end{aligned}\]
En général, quel que soit \(\alpha\), on aura
\[\sum\frac{1}{a^\alpha}=\frac{1}{\Gamma(\alpha)}\int_0^1\frac{x^{a-1}\left(l\frac{1}{x}\right)^{\alpha-1}}{x-1}dx.\]

Désignons \(\sum\frac{1}{a^\alpha}\) par \(L(a,\alpha)\), nous aurons \NFolio{II}{3}\[L(a,\alpha)=\frac{1}{\Gamma(\alpha)}\int_0^1\frac{x^{a-1}\left(l\frac{1}{x}\right)^{\alpha-1}}{x-1}dx+C.\tag{1}\]
En développant \(\frac{x^{a-1}}{x-1}\) en série infinie, il viendra
\[\begin{aligned} L(a,\alpha)=\frac{1}{\Gamma(\alpha)}\left[\int_0^1 x^{a-2}\left(l\frac{1}{x}\right)^{\alpha-1}dx+\int_0^1 x^{a-3}\left(l\frac{1}{x}\right)^{\alpha-1}dx\right.&\\ \left.+\int_0^1 x^{a-4}\left(l\frac{1}{x}\right)^{\alpha-1}dx+\cdots\right];& \end{aligned}\]
or \(\int_0^1 x^{a-k-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx=\frac{\Gamma(\alpha)}{(a-k)^\alpha}\), par conséquent
\[L(a,\alpha)=\frac{1}{(a-1)^\alpha}+\frac{1}{(a-2)^\alpha}+\frac{1}{(a-3)^\alpha}+\cdots+C,\]
où \(C\) est une constante indépendante de \(a\). Pour la trouver, faisons dans (1) \(a=1\), ce qui donne \(L(1,\alpha)=0\) et \(x^{a-1}=x^0=1\); par conséquent
\[C=-\frac{1}{\Gamma(\alpha)}\int_0^1\frac{\left(l\frac{1}{x}\right)^{\alpha-1}}{x-1}dx.\]
On tire de là
\[L(a,\alpha)=\frac{1}{\Gamma(\alpha)}\int_0^1\frac{x^{a-1}-1}{x-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx,\]
où \(\alpha\) peut être positif, négatif où\Sic{M0317} zéro. On a
\[x^{a-1}=\left(\frac{1}{x}\right)^{-a+1}=1-(a-1)\left(l\frac{1}{x}\right)+\frac{(a-1)^2}{2}\cdot\left(l\frac{1}{x}\right)^2-\frac{(a-1)^3}{2.3}\left(l\frac{1}{x}\right)^3+\text{etc.}\]

Substituant cette valeur, on aura
\[\begin{aligned} &L(a,\alpha)=\\ &\frac{1}{\Gamma(\alpha)}\left\{(a-1)\int_0^1\frac{\left(l\frac{1}{x}\right)^{\alpha}}{1-x}dx-\frac{(a-1)^2}{2}\int_0^1\frac{\left(l\frac{1}{x}\right)^{\alpha+1}}{1-x}dx+\frac{(a-1)^3}{2.3}\int_0^1\frac{\left(l\frac{1}{x}\right)^{\alpha+2}}{1-x}dx-\cdots\right\}. \end{aligned}\]
Considérons l'expression \(\int_0^1\frac{\left(l\frac{1}{x}\right)^k}{1-x}dx\). En développant \(\frac{1}{1-x}\), on aura
\[\int\frac{\left(l\frac{1}{x}\right)^k}{1-x}dx=\int\left(l\frac{1}{x}\right)^k dx+\int x\left(l\frac{1}{x}\right)^k dx+\int x^2\left(l\frac{1}{x}\right)^k dx+\cdots;\]
or \(\int_0^1 x^n\left(l\frac{1}{x}\right)^k dx=\frac{\Gamma(k+1)}{(n+1)^{k+1}}\), donc \NFolio{II}{4}\[\int_0^1\frac{\left(l\frac{1}{x}\right)^k}{1-x}dx=\Gamma(k+1)\left(1+\frac{1}{2^{k+1}}+\frac{1}{3^{k+1}}+\frac{1}{4^{k+1}}+\cdots\right),\]
donc enfin
\[\begin{aligned} L(a,\alpha)=&\frac{(a-1).\Gamma(\alpha+1)}{\Gamma(\alpha)}\left(1+\frac{1}{2^{\alpha+1}}+\frac{1}{3^{\alpha+1}}+\frac{1}{4^{\alpha+1}}+\cdots\right)\\ -&\frac{(a-1)^2.\Gamma(\alpha+2)}{2.\Gamma(\alpha)}\left(1+\frac{1}{2^{\alpha+2}}+\frac{1}{3^{\alpha+2}}+\frac{1}{4^{\alpha+2}}+\cdots\right)\\ +&\frac{(a-1)^3.\Gamma(\alpha+3)}{2.3.\Gamma(\alpha)}\left(1+\frac{1}{2^{\alpha+3}}+\frac{1}{3^{\alpha+3}}+\frac{1}{4^{\alpha+3}}+\cdots\right)\\ \Dots \end{aligned}\]
or on a \(\Gamma(\alpha+1)=\alpha\Gamma(\alpha)\), \(\Gamma(\alpha+2)=\alpha(\alpha+1)\Gamma(\alpha)\) et en général \(\Gamma(\alpha+k)=\alpha(\alpha+1)(\alpha+2)\ldots(\alpha+k-1)\Gamma(\alpha)\). Substituant ces valeurs, on obtient
\[\begin{aligned} L(a,\alpha)=&\frac{a-1}{1}\alpha\left(1+\frac{1}{2^{\alpha+1}}+\frac{1}{3^{\alpha+1}}+\frac{1}{4^{\alpha+1}}+\cdots\right)\\ -&\frac{(a-1)^2}{1.2}\alpha(\alpha+1)\left(1+\frac{1}{2^{\alpha+2}}+\frac{1}{3^{\alpha+2}}+\frac{1}{4^{\alpha+2}}+\cdots\right)\\ +&\frac{(a-1)^3}{1.2.3}\alpha(\alpha+1)(\alpha+2)\left(1+\frac{1}{2^{\alpha+3}}+\frac{1}{3^{\alpha+3}}+\frac{1}{4^{\alpha+3}}+\cdots\right)\\ \Dots \end{aligned}\]

Si l'on pose \(a\) infini, on aura
\[L(\infty,\alpha)=1+\frac{1}{2^\alpha}+\frac{1}{3^\alpha}+\frac{1}{4^\alpha}+\cdots,\]
donc en désignant \(L(\infty,\alpha)\) par \(L'(\alpha)\)
\[\begin{aligned} &L(a,\alpha)=\\ &\alpha.(a-1)L'(\alpha+1)-\frac{\alpha(\alpha+1)}{2}(a-1)^2L'(\alpha+2)+\frac{\alpha(\alpha+1)(\alpha+2)}{2.3}(a-1)^3L'(\alpha+3)-\cdots \end{aligned}\]

Si dans la formule (1) on met \(\frac{m}{a}\) au lieu de \(a\), on aura
\[L\left(\frac{m}{a},\alpha\right)=\frac{1}{\Gamma(\alpha)}\int_0^1\frac{\left(x^{\frac{m}{a}-1}-1\right)\left(l\frac{1}{x}\right)^{\alpha-1}}{x-1}dx.\]
Faisant \(x^{\frac{1}{a}}=y\), \(x\) devient \(=y^a\), \(dx=ay^{a-1}\Sic{M0319}\), \(\left(l\frac{1}{x}\right)^{\alpha-1}=a^{\alpha-1}\left(l\frac{1}{y}\right)^{\alpha-1}\) et par suite
\[L\left(\frac{m}{a},\alpha\right)=\frac{a^\alpha}{\Gamma(\alpha)}\int_0^1\frac{(y^{m-a}-1)\left(l\frac{1}{y}\right)^{\alpha-1}y^{a-1}}{y^a-1}dy=\frac{a^\alpha}{\Gamma(\alpha)}\int_0^1\frac{y^{m-1}-y^{a-1}}{y^a-1}\left(l\frac{1}{y}\right)^{\alpha-1}dy.\] \NFolio{II}{5}On tire de là
\[L\left(\frac{m}{a},\alpha\right)=-\frac{1}{\Gamma(\alpha)}\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{y-1}dy+\frac{a^\alpha}{\Gamma(\alpha)}\int_0^1\frac{y^{m-1}\left(l\frac{1}{y}\right)^{\alpha-1}}{y^a-1}dy.\]

Si maintenant \(m-1<a\), ce qu'on peut supposer, la fraction \(\frac{y^{m-1}}{y^a-1}\) est résoluble en fractions partielles de la forme \(\frac{A}{1-cy}\). On aura donc
\[L\left(\frac{m}{a},\alpha\right)=\left\{A\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1-cy}dy+A'\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1-c'y}dy+\cdots\right\}\frac{a^\alpha}{\Gamma(\alpha)}.\]

Si l'on développe \(\frac{1}{1-cy}\) en série, on voit que
\[\int\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1-cy}dy=\int\left(l\frac{1}{y}\right)^{\alpha-1}dy+c\int y\left(l\frac{1}{y}\right)^{\alpha-1}dy+c^2\int y^2\left(l\frac{1}{y}\right)^{\alpha-1}dy+\cdots\]
or \(\int_0^1\left(l\frac{1}{y}\right)^{\alpha-1}y^k dy=\frac{\Gamma(\alpha)}{(k+1)^\alpha}\), donc
\[\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1-cy}dy=\Gamma(\alpha)\left(1+\frac{c}{2^\alpha}+\frac{c^2}{3^\alpha}+\frac{c^3}{4^\alpha}+\cdots\right);\]
donc en désignant \(1+\frac{c}{2^\alpha}+\frac{c^2}{3^\alpha}+\frac{c^3}{4^\alpha}+\cdots\) par \(L'(\alpha,c)\), on aura
\[\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1-cy}.dy=\Gamma(\alpha).L'(\alpha,c);\]
on obtiendra donc enfin:
\[L\left(\frac{m}{a},\alpha\right)=a^\alpha[A.L'(\alpha,c)+A'.L'(\alpha,c')+A''.L'(\alpha,c'')+\text{etc.}].\]

La fonction \(L\left(\frac{m}{a},\alpha\right)\) peut donc, lorsque \(m\) et \(a\) sont des nombres entiers, être exprimée sous forme finie à l'aide des fonctions \(\Gamma(\alpha)\) et \(L'(\alpha,c)\). Soit par exemple \(m=1\), \(a=2\), on aura
\[L(\frac{1}{2},\alpha)=\frac{2^\alpha}{\Gamma(\alpha)}\int_0^1\frac{1-y}{y^2-1}\left(l\frac{1}{y}\right)^{\alpha-1}dy=-\frac{2^\alpha}{\Gamma(\alpha)}\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1+y}dy.\]
On a par conséquent \(A=-1\) et \(c=-1\), donc
\[L(\frac{1}{2},\alpha)=-2^\alpha.L'(\alpha,-1)=-2^\alpha\left(1-\frac{1}{2^\alpha}+\frac{1}{3^\alpha}-\frac{1}{4^\alpha}+\cdots\right).\]

\NFolio{II}{6}Lorsque \(\alpha\) est un nombre entier, on sait que la somme de cette série peut s'exprimer par le nombre \(\pi\) ou par le logarithme de 2. Soit \(\alpha=1\), on a \(1-\frac{1}{2}+\frac{1}{3}-\frac{1}{4}+\cdots=\log 2\), donc \(L(\frac{1}{2},1)=L(\frac{1}{2})=-2\log 2\).

En posant \(\alpha=2\), on a \(1-\frac{1}{2^2}+\frac{1}{3^2}-\frac{1}{4^2}+\cdots=\frac{\pi^2}{12}\), donc
\[L(\frac{1}{2},2)=-\frac{\pi^2}{3}.\]

On peut en général exprimer \(L(\frac{1}{2},2n)\) par \(-M\pi^{2n}\), où \(M\) est un nombre rationnel.

\PaperStart{II-2}{2}{II, II. Sur une intégrale définie}{1}
\NFolio{II}{7}\PaperNo{II.}
\PaperTitle{SUR L'INTÉGRALE DÉFINIE \(\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx\).}
\ShortRule
Dans les Exercices de calcul intégral de M. \emph{Legendre} on trouve l'expression suivante
\[\int_0^1 x^{a-1}(1-x)^{c-1}dx=\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}\tag{1}\]
donc
\[\log\int_0^1 x^{a-1}(1-x)^{c-1}dx=\log\Gamma a+\log\Gamma c-\log\Gamma(a+c).\]

En différentiant par rapport à \(a\) et à \(c\), et remarquant que
\[\frac{dl\Gamma(a)}{da}=La-C\]
on aura
\[\begin{gathered} \frac{\int_0^1 x^{a-1}(1-x)^{c-1}lx.dx}{\int_0^1 x^{a-1}(1-x)^{c-1}dx}=La-L(a+c),\\ \frac{\int_0^1 x^{a-1}(1-x)^{c-1}l(1-x).dx}{\int_0^1 x^{a-1}(1-x)^{c-1}dx}=Lc-L(a+c). \end{gathered}\]
Ces deux équations combinées avec l'équation (1), donnent
\[\int_0^1 x^{a-1}(1-x)^{c-1}lx.dx=[La-L(a+c)]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}\] \NFolio{II}{8}\[\int_0^1 x^{a-1}(1-x)^{c-1}l(1-x)dx=[Lc-L(a+c)]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}.\]
La dernière équation peut aussi se déduire de l'avant-dernière en échangeant \(a\) et \(c\) entre eux, et mettant \(1-x\) à la place de \(x\).

Lorsque \(c=1\), on a, à cause de \(L(1+a)=\frac{1}{a}+L(a)\), et \(\Gamma(a+1)=a\Gamma(a)\),
\[\int_0^1 x^{a-1}lx.dx=-\frac{1}{a^2},\]
résultat connu, et
\[\int_0^1 x^{a-1}l(1-x)dx=-\frac{L(1+a)}{a},\]
donc
\[L(1+a)=-a\int_0^1 x^{a-1}l(1-x)dx.\]

En développant \((1-x)^{c-1}\) en série, on trouvera
\[\begin{aligned} \int_0^1 x^{a-1}(1-x)^{c-1}l\left(\frac{1}{x}\right)dx=\int_0^1 x^{a-1}l\left(\frac{1}{x}\right)dx-(c-1)\int_0^1 x^a l\left(\frac{1}{x}\right)dx&\\ +\frac{(c-1)(c-2)}{2}\int_0^1 x^{a+1}l\left(\frac{1}{x}\right)dx-\cdots;& \end{aligned}\]
or \(\int_0^1 x^k l\left(\frac{1}{x}\right)dx=\frac{1}{(k+1)^2}\), donc
\[\begin{gathered} \int_0^1 x^{a-1}(1-x)^{c-1}l\left(\frac{1}{x}\right)dx\\ =\frac{1}{a^2}-(c-1)\frac{1}{(a+1)^2}+\frac{(c-1)(c-2)}{2}\cdot\frac{1}{(a+2)^2}-\frac{(c-1)(c-2)(c-3)}{2.3}\cdot\frac{1}{(a+3)^2}+\cdots; \end{gathered}\]
mais \(\int_0^1 x^{a-1}(1-x)^{c-1}l\left(\frac{1}{x}\right)dx=[L(a+c)-La]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}\), donc
\[\begin{aligned} &[L(a+c)-La]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}\\ &=\frac{1}{a^2}-(c-1)\frac{1}{(a+1)^2}+\frac{(c-1)(c-2)}{2}\cdot\frac{1}{(a+2)^2}-\frac{(c-1)(c-2)(c-3)}{2.3}\cdot\frac{1}{(a+3)^2}+\cdots \end{aligned}\tag{2}\]

Soit par exemple \(c=1-a\), on a
\[\begin{gathered} L(a+c)-La=-La,\quad \Gamma(a+c)=1,\\ \Gamma a.\Gamma c=\Gamma a.\Gamma(1-a)=\frac{\pi}{\sin a\pi}; \end{gathered}\]
donc \NFolio{II}{9}\[-La\cdot\frac{\pi}{\sin a\pi}=\frac{1}{a^2}+\frac{a}{(a+1)^2}+\frac{a(a+1)}{2(a+2)^2}+\frac{a(a+1)(a+2)}{2.3.(a+3)^2}+\cdots\]
Soit \(a=\frac{1}{2}\), on a \(-La=2\log 2\), \(\sin\frac{\pi}{2}=1\), donc
\[2\pi\log 2=2^2+\frac{2}{3^2}+\frac{3}{2.5^2}+\frac{3.5}{2^2.3.7^2}+\frac{3.5.7}{2^3.3.4.9^2}+\cdots\]
Soit \(a=1-x\), \(c=2x-1\), on aura en remarquant que \(L(1-x)-Lx=\pi\cot\pi x\),
\[\begin{aligned} &-\pi.\cot\pi x\cdot\frac{\Gamma(1-x).\Gamma(2x-1)}{\Gamma x}\\ &=\frac{1}{(1-x)^2}-\frac{2x-2}{(2-x)^2}+\frac{(2x-2)(2x-3)}{2(3-x)^2}-\frac{(2x-2)(2x-3)(2x-4)}{2.3.(4-x)^2}+\cdots \end{aligned}\]

En échangeant \(a\) et \(c\) entre eux dans l'équation (2), on obtient
\[[L(a+c)-Lc]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}=\frac{1}{c^2}-(a-1)\frac{1}{(c+1)^2}+\frac{(a-1)(a-2)}{2(c+2)^2}-\cdots\]
En divisant l'équation (2) par celle-ci membre à membre, on aura
\[\frac{L(a+c)-L(a)}{L(a+c)-L(c)}=\frac{\frac{1}{a^2}-\frac{c-1}{(a+1)^2}+\frac{(c-1)(c-2)}{2(a+2)^2}-\cdots}{\frac{1}{c^2}-\frac{a-1}{(c+1)^2}+\frac{(a-1)(a-2)}{2(c+2)^2}-\cdots}.\]

De cette équation on tirera, en y faisant \(c=1\),
\[L(1+a)=a-\frac{a(a-1)}{2^2}+\frac{a(a-1)(a-2)}{2.3^2}-\cdots,\]
donc en écrivant \(-a\) pour \(a\),
\[L(1-a)=-\left(a+\frac{a(a+1)}{2^2}+\frac{a(a+1)(a+2)}{2.3^2}+\cdots\right),\]
et en mettant \(a-1\) au lieu de \(a\),
\[La=(a-1)-\frac{(a-1)(a-2)}{2^2}+\frac{(a-1)(a-2)(a-3)}{2.3^2}-\cdots;\]
on tire de là
\[\begin{aligned} &L(1-a)-La=\pi.\cot\pi a\\ &=-\left(2a-1+\frac{a(a+1)-(a-1)(a-2)}{2^2}+\frac{a(a+1)(a+2)+(a-1)(a-2)(a-3)}{2.3^2}+\cdots\right). \end{aligned}\]

Si dans l'équation (2) on pose \(a=1\), on aura
\[[L(c+1)-L(1)]\frac{\Gamma(1)\quad\Gamma c}{\Gamma(c+1)}=\frac{L(1+c)}{c}=1-\frac{(c-1)}{2^2}+\frac{(c-1)(c-2)}{2.3^2}-\cdots\] \NFolio{II}{10}comme auparavant. En faisant \(c=0\), il vient
\[\frac{L(1)}{0}=\frac{0}{0}=1+\frac{1}{2^2}+\frac{1}{3^2}+\frac{1}{4^2}+\cdots=\frac{\pi^2}{6}.\]

Nous avons vu que
\[\int_0^1 x^{a-1}(1-x)^{c-1}l\left(\frac{1}{x}\right)dx=[L(a+c)-La]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}.\]
En différentiant cette équation logarithmiquement, il viendra
\[\frac{\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^2dx}{\int_0^1 x^{a-1}(1-x)^{c-1}l\left(\frac{1}{x}\right)dx}=-\frac{\frac{dL(a+c)}{da}-\frac{dL(a)}{da}}{L(a+c)-La}+L(a+c)-L(a).\]
Or on a \(\frac{dLa}{da}=-\sum\frac{1}{a^2}\); soit \(\sum\frac{1}{a^2}=L'(a)\), on aura
\[\begin{aligned} &\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^2.dx\\ &=[(L'(a+c)-L'a)+(L(a+c)-La)^2]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}. \end{aligned}\]

Si l'on désigne \(\sum\frac{1}{a^3}\) par \(L''a\), \(L\Sic{M0327}\frac{1}{a^4}\) par \(L'''a\) etc., on obtiendra par des différentiations répétées
\[\begin{gathered} \int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^3dx=[2(L''(a+c)-L''a)+\\ 3(L'(a+c)-L'a)(L(a+c)-La)+(L(a+c)-La)^3]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}.\\ \int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^4dx=\text{etc.} \end{gathered}\]

En différentiant l'équation (2) par rapport à \(a\), on aura
\[\begin{aligned} &\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^2dx\\ &=2\left(\frac{1}{a^3}-\frac{c-1}{1}\cdot\frac{1}{(a+1)^3}+\frac{(c-1)(c-2)}{1.2}\cdot\frac{1}{(a+2)^3}-\frac{(c-1)(c-2)(c-3)}{1.2.3}\cdot\frac{1}{(a+3)^3}+\cdots\right),\\ &\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^3dx\\ &=2.3\left(\frac{1}{a^4}-\frac{c-1}{1}\cdot\frac{1}{(a+1)^4}+\frac{(c-1)(c-2)}{1.2}\cdot\frac{1}{(a+2)^4}-\frac{(c-1)(c-2)(c-3)}{1.2.3}\cdot\frac{1}{(a+3)^4}+\cdots\right), \end{aligned}\]
et en général \NFolio{II}{11}\[\begin{aligned} &\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx\\ &=\Gamma\alpha\left(\frac{1}{a^\alpha}-\frac{c-1}{1}\cdot\frac{1}{(a+1)^\alpha}+\frac{(c-1)(c-2)}{1.2}\cdot\frac{1}{(a+2)^\alpha}-\frac{(c-1)(c-2)(c-3)}{1.2.3}\cdot\frac{1}{(a+3)^\alpha}+\cdots\right). \end{aligned}\]
Or la fonction \(\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx\) est exprimable par les fonctions \(\Gamma\), \(L\), \(L'\), \(L''\), \(\ldots L^{(\alpha-1)}\), donc la somme de la série infinie
\[\frac{1}{a^\alpha}-\frac{c-1}{1}\cdot\frac{1}{(a+1)^\alpha}+\frac{(c-1)(c-2)}{1.2}\cdot\frac{1}{(a+2)^\alpha}-\cdots\]
est exprimable par ces mêmes fonctions.

Il y a encore d'autres intégrales qui peuvent s'exprimer par les mêmes fonctions. En effet, soit
\[\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx=\varphi(a,c),\]
on obtiendra par des différentiations successives par rapport à \(c\),
\[\begin{aligned} \int_0^1 x^{a-1}(1-x)^{c-1}l(1-x)\left(l\frac{1}{x}\right)^{\alpha-1}dx&=\varphi'c,\\ \int_0^1 x^{a-1}(1-x)^{c-1}[l(1-x)]^2\left(l\frac{1}{x}\right)^{\alpha-1}dx&=\varphi''c,\\ \int_0^1 x^{a-1}(1-x)^{c-1}[l(1-x)]^3\left(l\frac{1}{x}\right)^{\alpha-1}dx&=\varphi'''c, \end{aligned}\]
et en général
\[\int_0^1 x^{a-1}(1-x)^{c-1}[l(1-x)]^{\beta-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx=\varphi^{(\beta-1)}c.\]
Or on a \(\varphi(a,c)=(-1)^{\alpha-1}\frac{d^{\alpha-1}\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}}{da^{\alpha-1}}\), donc en substituant cette valeur, on obtiendra l'expression générale suivante,
\[\int_0^1 x^{a-1}(1-x)^{c-1}[l(1-x)]^n(lx)^m dx=\frac{d^{m+n}\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}}{da^m.dc^n},\]
et cette fonction est, comme nous venons de le voir, exprimable par les fonctions \(\Gamma\), \(L\), \(L'\), \(L''\), \(\ldots L^{(n-1)}\ldots L^{(m-1)}\).

\ShortRule
\NFolio{II}{12}On sait que
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}dx=\Gamma\alpha.\tag{A}\]
En différentiant par rapport à \(\alpha\) on aura
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}ll\left(\frac{1}{x}\right)dx=\frac{d\Gamma\alpha}{d\alpha}=\frac{\frac{d\Gamma\alpha}{\Gamma\alpha}\Gamma\alpha}{d\alpha}=\Gamma\alpha.\frac{dl\Gamma\alpha}{d\alpha},\]
or \(\frac{dl\Gamma\alpha}{d\alpha}=L\alpha-C\), donc
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}ll\left(\frac{1}{x}\right)dx=\Gamma\alpha.(L\alpha-C);\]
en différentiant encore, on aura
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}\left(ll\frac{1}{x}\right)^2dx=\Gamma\alpha[(L\alpha-C)^2-L'\alpha)\Sic{M0330}].\]

Une expression générale pour la fonction
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}\left(ll\frac{1}{x}\right)^n dx\]
peut se trouver aisément comme il suit. En différentiant l'équation (A) \(n\) fois de suite, on aura:
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}\left(ll\frac{1}{x}\right)^n dx=\frac{d^n\Gamma\alpha}{d\alpha^n}.\]
or \(\frac{dl\Gamma\alpha}{d\alpha}=L\alpha-C\), donc
\[l\Gamma\alpha=\int(L\alpha-C)d\alpha\quad\text{et}\quad\Gamma\alpha=e^{\int[L\alpha-C]d\alpha},\]
donc
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}\left(ll\frac{1}{x}\right)^n dx=\frac{d^n e^{\int(L\alpha-C)d\alpha}}{d\alpha^n},\]
fonction qui est exprimable par les fonctions \(\Gamma\), \(L\), \(L'\), \(L''\ldots L^{n-1}\)\Sic{M0332}.

Si l'on met \(e^y\) à la place de \(x\), on a \(l\frac{1}{x}=-y\), \(ll\frac{1}{x}=l(-y)\), \(dx=e^y dy\); donc
\[\int_{-\infty}^0(-y)^{\alpha-1}[l(-y)]^n e^y dy=\frac{d^n e^{\int(L\alpha-C)d\alpha}}{d\alpha^n},\]
ou en changeant \(y\) en \(-y\)
\[\int_\infty^0 y^{\alpha-1}(ly)^n e^{-y}dy=-\frac{d^n e^{\int(L\alpha-C)d\alpha}}{d\alpha^n},\] \NFolio{II}{13}Faisant \(y=z^{\frac{1}{\alpha}}\), on a \(y^{\alpha-1}dy=\frac{1}{\alpha}d(y)^\alpha=\frac{1}{\alpha}dz\), \(ly=\frac{1}{\alpha}lz\), \(e^{-y}=e^{-\left(z^{\frac{1}{\alpha}}\right)}\), et par suite
\[\int_0^\infty(lz)^n e^{-\left(z^{\frac{1}{\alpha}}\right)}dz=\alpha^{n+1}\frac{d^n e^{\int(L\alpha-C)d\alpha}}{d\alpha^n}.\]

Si l'on met \(\alpha\) au lieu de \(\frac{1}{\alpha}\), on aura en posant \(n=0\),
\[\int_0^\infty e^{-x^\alpha}.dx=\frac{1}{\alpha}\Gamma\left(\frac{1}{\alpha}\right);\]
en posant \(n=1\),
\[\int_0^\infty l\left(\frac{1}{x}\right)e^{-x^\alpha}dx=-\frac{1}{\alpha^2}\Gamma\left(\frac{1}{\alpha}\right)\left[L\left(\frac{1}{\alpha}\right)-C\right].\]
Si par exemple \(\alpha=2\), on aura
\[\int_0^\infty e^{-x^2}dx=\frac{1}{2}\Gamma(\frac{1}{2})=\frac{1}{2}\sqrt{\pi}\quad\text{et}\quad\int_0^\infty l\left(\frac{1}{x}\right)e^{-x^2}dx=\frac{1}{4}\sqrt{\pi}(C+2\log 2),\]
en remarquant que \(L(\frac{1}{2})=-2\log 2\). Il faut se rappeler que la constante \(C\) est égale à \(0,57721566\ldots\)

Si dans l'équation (A) on pose \(x=y^n\), on trouvera
\[\begin{aligned} \int_0^1 y^{n-1}\left(l\frac{1}{y}\right)^{\alpha-1}dy&=\frac{\Gamma\alpha}{n^\alpha},\quad\text{lorsque \(n\) est positif,}\\ \int_\infty^1 y^{n-1}\left(l\frac{1}{y}\right)^{\alpha-1}dy&=\frac{\Gamma\alpha}{n^\alpha},\quad\text{lorsque \(n\) est négatif.} \end{aligned}\]
En différentiant cette équation par rapport à \(\alpha\), on aura, lorsque \(n\) est positif,
\[\int_0^1 y^{n-1}\left(l\frac{1}{y}\right)^{\alpha-1}ll\left(\frac{1}{y}\right)dy=\frac{\Gamma\alpha}{n^\alpha}(L\alpha-C-\log n).\]
Soit \(y=e^{-x}\), on trouvera
\[\int_0^\infty e^{-nx}x^{\alpha-1}lx.dx=\frac{\Gamma\alpha}{n^\alpha}(L\alpha-C-\log n),\]
résultat qu'on peut aussi déduire aisément de l'équation
\[\int_0^\infty e^{-x^\alpha}l\left(\frac{1}{x}\right)dx=-\frac{1}{\alpha^2}\Gamma\left(\frac{1}{\alpha}\right)\left[L\left(\frac{1}{\alpha}\right)-C\right].\]

\PaperStart{II-3}{2}{II, III. Sommation d'une série}{1}
\NFolio{II}{14}\PaperNo{III.}
\PaperTitle{SOMMATION DE LA SÉRIE \(y=\varphi(0)+\varphi(1)x+\varphi(2)x^2+\varphi(3)x^3+\cdots+\varphi(n)x^n\), \(n\) ÉTANT UN NOMBRE ENTIER POSITIF FINI OU INFINI, ET \(\varphi(n)\) UNE FONCTION ALGÉBRIQUE RATIONELLE\Sic{M0333} DE \(n\).}
\ShortRule
La fonction \(\varphi(n)\) étant algébrique et rationnelle, elle est résoluble en termes de la forme \(An^\alpha\) et \(\frac{B}{(a+n)^\beta}\); \(y\) est donc résoluble en plusieurs séries de la forme
\[\begin{aligned} p&=A.0^\alpha+Ax+A.2^\alpha x^2+A.3^\alpha x^3+\cdots+An^\alpha x^n\quad\text{et}\\ q&=\frac{B}{a^\beta}+\frac{Bx}{(a+1)^\beta}+\frac{Bx^2}{(a+2)^\beta}+\frac{Bx^3}{(a+3)^\beta}+\cdots+\frac{Bx^n}{(a+n)^\beta}. \end{aligned}\]
La sommation de la série proposée est donc réduite à la sommation de ces deux séries.

Considérons d'abord la quantité \(p\). \(A.0^\alpha\) étant une quantité constante et \(A\) facteur de chaque terme de la série, nous poserons
\[\frac{p-A.0^\alpha}{A}=f(\alpha,x).\]
On a donc
\[f(\alpha,x)=x+2^\alpha x^2+3^\alpha x^3+4^\alpha x^4+\cdots+n^\alpha x^n;\]
divisant par \(x\), on a
\[\frac{f(\alpha,x)}{x}=1+2^\alpha x+3^\alpha x^2+\ldots+n^\alpha x^{n-1};\] \NFolio{II}{15}en multipliant par \(dx\) et intégrant, il vient
\[\int\frac{f(\alpha,x)}{x}dx=x+2^{\alpha-1}x^2+3^{\alpha-1}x^3+\cdots+n^{\alpha-1}x^n;\]
en comparant cette série à la précédente, on voit que
\[\int\frac{f(\alpha,x)}{x}dx=f(\alpha-1,x);\]
différentiant et multipliant par \(x\), on tire de là
\[f(\alpha,x)=\frac{x.df(\alpha-1,x)}{dx},\]
ou en écrivant \(f\alpha\) au lieu de \(f(\alpha,x)\),
\[f\alpha=\frac{x.df(\alpha-1)}{dx}.\]
Connaissant la valeur de \(f(\alpha-1)\), on peut en déduire celle de \(f(\alpha)\).

Mettant \(\alpha-1\) au lieu de \(\alpha\), on aura
\[f(\alpha-1)=\frac{x.df(\alpha-2)}{dx};\]
en substituant cette valeur dans l'équation précédente, il vient
\[f\alpha=\frac{x.d[x.df(\alpha-2)]}{dx^2};\]
mettant de plus \(\alpha-2\), \(\alpha-3\) etc. au lieu de \(\alpha\), on obtient
\[\begin{aligned} f(\alpha-2)&=\frac{x.df(\alpha-3)}{dx},\\ f(\alpha-3)&=\frac{x.df(\alpha-4)}{dx},\\ f(\alpha-4)&=\frac{x.df(\alpha-5)}{dx},\\ \Dots\\ f(2)&=\frac{x.df(1)}{dx},\\ f(1)&=\frac{x.df(0)}{dx}. \end{aligned}\]
Substituant ces valeurs on trouve
\[f\alpha=\frac{x.d(x.d(x\ldots d(x.df(0)\ldots)))}{dx^\alpha}.\]
On a ainsi la fonction \(f\alpha\) déterminée par la fonction \(f(0)\). Or on a
\[f(0)=x+x^2+x^3+x^4+\cdots+x^n=\frac{x(1-x^n)}{1-x},\] \NFolio{II}{16}donc
\[f(\alpha)=x+2^\alpha x^2+3^\alpha x^3+\cdots+n^\alpha x^n=\frac{x.d\left(x.d\left(x\ldots d\frac{x(1-x^n)}{1-x}\cdots\right)\right)}{dx^\alpha}\]
On connaît ainsi la fonction \(f(\alpha)\), et par suite on connaît de même la fonction \(p\). Si la suite va à l'infini, on a \(f(0)=\frac{x}{1-x}\), et par conséquent
\[x+2^\alpha x^2+3^\alpha x^3+4^\alpha x^4+\cdots=\frac{x.d\left(x.d\left(x\ldots d\frac{x}{1-x}\cdots\right)\right)}{dx^\alpha}.\]
En faisant successivement \(\alpha=0,1,2,3\) etc., on aura
\[\begin{gathered} x+x^2+x^3+x^4+\cdots=\frac{x}{1-x}\\ x+2x^2+3x^3+4x^4+\cdots=\frac{x.d\frac{x}{1-x}}{dx}=\frac{x}{(1-x)^2}\\ x+2^2x^2+3^2x^3+4^2x^4+\cdots=\frac{x.d\left(x.d\frac{x}{1-x}\right)}{dx^2}=\frac{x(1+x)}{(1-x)^3}.\\ \Dots \end{gathered}\]

Considérons ensuite l'autre série, savoir
\[F\alpha=\frac{1}{a^\alpha}+\frac{x}{(a+1)^\alpha}+\frac{x^2}{(a+2)^\alpha}+\frac{x^3}{(a+3)^\alpha}+\cdots+\frac{x^n}{(a+n)^\alpha};\]
en multipliant par \(x^a\) et différentiant, on aura
\[\frac{d(F\alpha.x^a)}{dx}=\frac{x^{a-1}}{a^{\alpha-1}}+\frac{x^a}{(a+1)^{\alpha-1}}+\frac{x^{a+1}}{(a+2)^{\alpha-1}}+\cdots+\frac{x^{n+a-1}}{(a+n)^{\alpha-1}};\]
ou bien
\[\frac{d(F\alpha.x^a)}{dx}=x^{a-1}\left(\frac{1}{a^{\alpha-1}}+\frac{x}{(a+1)^{\alpha-1}}+\frac{x^2}{(a+2)^{\alpha-1}}+\cdots+\frac{x^n}{(a+n)^{\alpha-1}}\right).\]
On voit par là que
\[\frac{d(F\alpha.x^a)}{dx}=x^{a-1}F(\alpha-1);\]
en multipliant par \(dx\) et intégrant, on obtient
\[F\alpha=\frac{\int dx.x^{a-1}F(\alpha-1)}{x^a}.\]
On peut donc déterminer \(F\alpha\) par \(F(\alpha-1)\).

En mettant maintenant \(\alpha-1\), \(\alpha-2\), etc. au lieu de \(\alpha\), on aura
\[F(\alpha-1)=\frac{\int dx.x^{a-1}F(\alpha-2)}{x^a},\] \NFolio{II}{17}\[\begin{aligned} F(\alpha-2)&=\frac{\int dx.x^{a-1}F(\alpha-3)}{x^a},\\ \Dots\\ F(2)&=\frac{\int dx.x^{a-1}F(1)}{x^a},\\ F(1)&=\frac{\int dx.x^{a-1}F(0)}{x^a}. \end{aligned}\]
On peut donc déterminer \(F(\alpha)\) par \(F(0)\), car on aura par substitution:
\[F(\alpha)=\frac{1}{x^a}\int\frac{dx}{x}\int\frac{dx}{x}\int\frac{dx}{x}\cdots\int\frac{dx}{x}\int\frac{dx}{x}\int dx.x^{a-1}F(0),\]
or \(F(0)=1+x+x^2+\cdots+x^n=\frac{1-x^{n+1}}{1-x}\), donc
\[F\alpha=\frac{1}{x^a}\int\frac{dx}{x}\int\frac{dx}{x}\cdots\int\frac{dx}{x}\int\frac{dx.(x^{a-1}-x^{n+a})}{1-x}.\]
Si la série va à l'infini, on a \(F(0)=\frac{1}{1-x}\), et par suite
\[F\alpha=\frac{1}{x^a}\int\frac{dx}{x}\int\frac{dx}{x}\cdots\int\frac{dx}{x}\int dx\frac{x^{a-1}}{1-x}.\]
Les quantités constantes dues aux intégrations successives doivent être des valeurs particulières des fonctions \(F(0)\), \(F(1)\), \(F(2)\ldots F(\alpha)\).

Ayant ainsi déterminé les fonctions \(f\alpha\) et \(F\alpha\), on en tirera aisément la somme de la série proposée
\[\varphi(0)+\varphi(1)x+\varphi(2)x^2+\varphi(3)x^3+\cdots+\varphi(n)x^n.\]

Le procédé dont on a fait usage pour trouver la somme de cette série à l'aide de la série \(1+x+x^2+\cdots+x^n\), peut aussi servir à la détermination de la somme de la série
\[z=f(0)\varphi(0)+f(1)\varphi(1)x+f(2)\varphi(2)x^2+\cdots+f(n)\varphi(n)x^n\]
à l'aide de la série
\[f(0)+f(1)x+f(2)x^2+\cdots+f(n)x^n,\]
où \(fn\) désigne une fonction quelconque, et \(\varphi n\) une fonction rationnelle. En effet la série \(z\) est résoluble en plusieurs séries de la forme
\[\begin{gathered} A(f(1)x+2^\alpha f(2)x^2+3^\alpha f(3)x^3+\cdots+n^\alpha f(n)x^n),\quad\text{et}\\ A'\left(\frac{f(0)}{a^\alpha}+\frac{f(1)x}{(a+1)^\alpha}+\frac{f(2)x^2}{(a+2)^\alpha}+\cdots+\frac{f(n)x^n}{(a+n)^\alpha}\right). \end{gathered}\]

\NFolio{II}{18}Si l'on pose \(f(0)+f(1)x+f(2)x^2+\cdots+f(n)x^n=s\), on trouvera précisément de la même manière que ci-dessus:
\[\begin{aligned} &f(1)x+2^\alpha f(2)x^2+3^\alpha f(3)x^3+\cdots+n^\alpha f(n)x^n=\frac{x.d(x.d(x\ldots d(x.ds)))}{dx^\alpha}\\ &\frac{f(0)}{a^\alpha}+\frac{f(1)}{(a+1)^\alpha}\cdot x+\frac{f(2)}{(a+2)^\alpha}\cdot x^2+\cdots+\frac{f(n)}{(a+n)^\alpha}\cdot x^n\\ &=\frac{1}{x^a}\int\frac{dx}{x}\int\frac{dx}{x}\cdots\int\frac{dx}{x}\int dx.x^{a-1}.s. \end{aligned}\]

Soit par exemple \(s=e^x=1+x+\frac{x^2}{2}+\frac{x^3}{2.3}+\frac{x^4}{2.3.4}+\cdots\), on aura
\[\begin{gathered} \frac{1}{a}+\frac{x}{a+1}+\frac{1}{2}\frac{x^2}{a+2}+\frac{1}{2.3}\frac{x^3}{a+3}+\cdots=\frac{1}{x^a}\int dx.x^{a-1}e^x\\ =\frac{e^x}{x}\left(1-\frac{(a-1)}{x}+\frac{(a-1)(a-2)}{x^2}-\frac{(a-1)(a-2)(a-3)}{x^3}+\cdots\right)+\frac{c}{x^a}. \end{gathered}\]

\PaperStart{II-4}{2}{II, IV. L'équation dy+(p+qy+ry²)dx=0}{1}
\NFolio{II}{19}\PaperNo{IV.}
\PaperTitle{SUR L'EQUATION DIFFÉRENTIELLE \(dy+(p+qy+ry^2)dx=0\), OÙ \(p,q\) ET \(r\) SONT DES FONCTIONS DE \(x\) SEUL.}
\ShortRule
On peut toujours réduire l'équation \(dy+(p+qy+ry^2)dx=0\), à une autre de la forme
\[dy+(P+Qy^2)dx=0.\]

\emph{Première méthode.} Soit \(y=z+r'\), on aura
\[dz+dr'+(p+qr'+r'^2r)dx+z(q+2rr')dx+rz^2dx=0.\]
Pour que le terme multiplié par \(z\) disparaisse, il faut poser \(q+2rr'=0\), d'où l'on tire \(r'=-\frac{q}{2r}\). Cette valeur étant substituée pour \(r'\), donne
\[dz+\left(p-\frac{q^2}{4r}-\frac{dq}{dx}\frac{1}{2r}+\frac{dr}{dx}\frac{q}{2r^2}+rz^2\right)dx=0;\tag{1}\]
donc
\[\begin{gathered} dz+(P+Qz^2)dx=0,\\ \text{où}\quad P=p-\frac{q^2}{4r}-\frac{dq}{dx}\frac{1}{2r}+\frac{dr}{dx}\frac{q}{2r^2}\quad\text{et}\quad Q=r. \end{gathered}\]

\emph{Seconde méthode.} Soit \(y=zr'\) et par conséquent \(dy=r'dz+zdr'\), on aura
\[r'dz+pdx+z(dr'+r'qdx)+z^2r'^2rdx=0.\]
Pour que \(z\) s'évanouisse, on fera \(dr'+r'qdx=0\), d'où l'on tire
\[r'=e^{-\int qdx}.\] \NFolio{II}{20}En substituant cette valeur pour \(r'\) on aura
\[dz+(pe^{\int qdx}+re^{-\int qdx}z^2)dx=0.\tag{2}\]
Si donc on peut résoudre les équations (1) ou (2), on peut aussi résoudre la proposée, et réciproquement.

L'équation (2) est résoluble dans le cas où l'on a
\[pe^{\int qdx}=are^{-\int qdx};\]
car on a alors
\[\frac{dz}{a+z^2}=-\frac{p}{a}e^{\int qdx}dx;\]
donc
\[\operatorname{arc\,tang}\frac{z}{\sqrt{a}}=-\frac{1}{\sqrt{a}}\int pdxe^{\int qdx};\]
et de là
\[z=-\sqrt{a}\operatorname{tang}\left(\frac{1}{\sqrt{a}}\int pdxe^{\int qdx}\right);\]
mais \(y=zr'=ze^{-\int qdx}\); donc
\[y=-\sqrt{a}.e^{-\int qdx}\operatorname{tang}\left(\frac{1}{\sqrt{a}}\int e^{\int qdx}pdx\right);\]
maintenant \(pe^{\int qdx}=are^{-\int qdx}\); donc
\[\begin{gathered} e^{2\int qdx}=\frac{ar}{p},\quad e^{\int qdx}=\sqrt{\frac{ar}{p}},\\ \int qdx=\frac{1}{2}\log\frac{ar}{p},\quad qdx=\frac{1}{2}\frac{dr}{r}-\frac{1}{2}\frac{dp}{p},\quad q=\frac{1}{2}\left(\frac{1}{r}\frac{dr}{dx}-\frac{1}{p}\frac{dp}{dx}\right). \end{gathered}\]

L'équation \(dy+(p+qy+ry^2)dx=0\), deviendra donc
\[dy+\left[p+\frac{1}{2}\left(\frac{dr}{rdx}-\frac{dp}{pdx}\right)y+ry^2\right]dx=0,\]
et son intégrale sera
\[y=-\sqrt{\frac{p}{r}}\operatorname{tang}\left(\int\sqrt{rp}dx\right),\]
ou bien, en mettant pour la tangente son expression exponentielle,
\[y=\sqrt{-\frac{p}{r}}\cdot\frac{1-e^{2\int dx\sqrt{-pr}}}{1+e^{2\int dx\sqrt{-pr}}}.\]

Soit par exemple \(p=-r=\frac{1}{x}\), on aura \NFolio{II}{21}\[\begin{gathered} dy+\left(\frac{1}{x}-\frac{y^2}{x}\right)dx=0,\\ y=\frac{1-e^{2\int\frac{dx}{x}}}{1+e^{2\int\frac{dx}{x}}}=\frac{1-cx^2}{1+cx^2}. \end{gathered}\]

En supposant \(p=x^m\) et \(r=x^n\), on aura \(\frac{dr}{rdx}=\frac{n}{x}\) et \(\frac{dp}{pdx}=\frac{m}{x}\),
\[\sqrt{\frac{p}{r}}=x^{\frac{m-n}{2}},\quad \int dx\sqrt{pr}=\int x^{\frac{m+n}{2}}dx=c+\frac{2}{m+n+2}x^{\frac{1}{2}(m+n+2)};\]
donc
\[\begin{gathered} dy+\left(x^m+\frac{1}{2}(n-m)\frac{y}{x}+x^ny^2\right)dx=0,\\ y=-x^{\frac{m-n}{2}}\operatorname{tang}\left(c+\frac{2}{m+n+2}x^{\frac{1}{2}(m+n+2)}\right). \end{gathered}\]
Soit \(n=-m-2\), on aura
\[\begin{gathered} dy+\left(x^m-(m+1)\frac{y}{x}+\frac{y^2}{x^{m+2}}\right)dx=0,\\ y=-x^{m+1}\operatorname{tang}(k+\log x)=-x^{m+1}\operatorname{tang}(\log k'x), \end{gathered}\]
d'où l'on tire
\[k'x=e^{-\operatorname{arc\,tang}\left(yx^{-m-1}\right)}.\]

Si dans l'équation (2) on met \(-\frac{1}{z}\) à la place de \(z\), on aura
\[dz+(re^{-\int qdx}+pe^{\int qdx}z^2)dx=0,\]
et puisque \(y=-\frac{1}{z}e^{-\int qdx}\), on a
\[dy+(p+qy+ry^2)dx=0.\]
Lorsque \(p=0\), on a \(dy+(qy+ry^2)dx=0\),
\[\begin{gathered} dz=-r.e^{-\int qdx}dx,\quad z=-\int re^{-\int qdx}dx,\\ y=\frac{1}{e^{\int qdx}\int e^{-\int qdx}rdx}. \end{gathered}\]
Telle est donc l'intégrale de l'équation
\[dy+(qy+ry^2)dx=0.\]

Si dans l'équation proposée on fait \(\frac{p}{c}=\frac{q}{2a}=r\), on obtient \NFolio{II}{22}\[cdy+(c+2ay+y^2)pdx=0,\]
donc
\[\int\frac{cdy}{c+2ay+y^2}=-\int pdx,\]
or \(\frac{dy}{y^2+2ay+c}=\frac{1}{2\sqrt{a^2-c}}\left(\frac{dy}{y+a-\sqrt{a^2-c}}-\frac{dy}{y+a+\sqrt{a^2-c}}\right)\); donc
\[-\int pdx=\frac{c}{2\sqrt{a^2-c}}\left[\log\left(y+a-\sqrt{a^2-c}\right)-\log\left(y+a+\sqrt{a^2-c}\right)\right],\]
ou bien
\[-\int pdx=\log\left(\frac{y+a-\sqrt{a^2-c}}{y+a+\sqrt{a^2-c}}\right)^{\frac{c}{2\sqrt{a^2-c}}},\]
et de là
\[\begin{gathered} \frac{y+a-\sqrt{a^2-c}}{y+a+\sqrt{a^2-c}}=e^{-\frac{2}{c}\sqrt{a^2-c}\int pdx},\\ y=-a+\sqrt{a^2-c}\frac{1+e^{-\frac{2}{c}\sqrt{a^2-c}\int pdx}}{1-e^{-\frac{2}{c}\sqrt{a^2-c}\int pdx}}. \end{gathered}\]
Dans ce cas, l'équation (2) devient
\[cdz+\left(ce^{\frac{2a}{c}\int pdx}+e^{-\frac{2a}{c}\int pdx}z^2\right)pdx=0;\]
mais on a
\[z=\frac{y}{r'}=ye^{\int qdx}=ye^{\frac{2a}{c}\int pdx};\]
donc on aura
\[z=e^{\frac{2a}{c}\int pdx}\left\{-a+\sqrt{a^2-c}\frac{1+e^{-\frac{2}{c}\sqrt{a^2-c}\int pdx}}{1-e^{-\frac{2}{c}\sqrt{a^2-c}\int pdx}}\right\}.\]

Si l'on fait \(p=1\), ce qui ne diminue pas la généralité, on a \(\int pdx=x+k\), et par là
\[\begin{gathered} cdz+\left(ce^{\frac{2a}{c}(x+k)}+e^{-\frac{2a}{c}(x+k)}z^2\right)dx=0;\\ z=e^{\frac{2a}{c}(x+k)}\left\{-a+\sqrt{a^2-c}\frac{1+e^{-\frac{2}{c}(x+k)\sqrt{a^2-c}}}{1-e^{-\frac{2}{c}(x+k)\sqrt{a^2-c}}}\right\}. \end{gathered}\]

Lorsqu'on connaît une valeur de \(y\) qui satisfait à l'équation
\[dy+(p+qy+ry^2)dx=0,\] \NFolio{II}{23}on pourra aisément trouver l'intégrale complète. Soit \(y'\) cette valeur particulière. On fera \(y=y'+z\), et on aura
\[dz+dy'+(p+qy'+ry'^2)dx+[z(q+2ry')+rz^2]dx=0.\]
Or par l'hypothèse on a \(dy'+(p+qy'+ry'^2)dx=0\); donc
\[dz+[(q+2ry')z+rz^2]dx=0,\]
d'où l'on tire en intégrant
\[z=\frac{1}{e^{\int(q+2ry')dx}\int e^{-\int(q+2ry')dx}rdx};\]
mais \(y=z+y'\), donc
\[y=y'+\frac{e^{-\int(q+2ry')dx}}{\int e^{-\int(q+2ry')dx}rdx}.\]
Soit par exemple
\[dy+\left(\frac{1}{x^2}+\frac{ay}{x}+cy^2\right)dx=0.\]
Faisant \(y=\frac{b}{x}\) on trouvera
\[-b+1+ab+cb^2=0,\]
et de là
\[b=-\frac{a-1}{2c}\pm\sqrt{\left(\frac{a-1}{2c}\right)^2-\frac{1}{c}};\]
donc \(y'=\left\{\frac{1-a}{2c}\pm\sqrt{\left(\frac{1-a}{2c}\right)^2-\frac{1}{c}}\right\}\frac{1}{x}\) est une intégrale particulière, et comme on a \(q=\frac{a}{x}\), \(r=c\), l'intégrale complète de l'équation proposée est
\[y=\left\{\frac{1-a}{2c}\pm\sqrt{\left(\frac{1-a}{2c}\right)^2-\frac{1}{c}}\right\}\frac{1}{x}+\frac{e^{-\left\{1\pm\sqrt{(1-a)^24-c\Sic{M0337}}\right\}\int\frac{dx}{x}}}{c\int dxe^{-\left\{1\pm\sqrt{(1-a)^24-c}\right\}\int\frac{dx}{x}}},\]
et en effectuant les intégrations,
\[y=\left\{\frac{1-a}{2c}\pm\sqrt{\left(\frac{1-a}{2c}\right)^2-\frac{1}{c}}\right\}\frac{1}{x}+\frac{kx^{-\left\{1\pm\sqrt{(1-a)^24-c}\right\}}}{C\pm\Sic{XII_023}\frac{ck}{\sqrt{(1-a)^2-4c}}x^{\mp\sqrt{(1-a)^24-c}}},\]
où \(k\) et \(C\) sont les constantes arbitraires dues aux intégrations.

Quoiqu'on puisse, comme on vient de le voir, résoudre plusieurs cas en employant des substitutions convenables, il semble pourtant plus commode pour l'intégration des équations différentielles de chercher le facteur par lequel l'équation \NFolio{II}{24}doit être multipliée pour devenir intégrable. Soit \(z\) ce facteur, de sorte que l'équation
\[zdy+z(p+qy^2)dx=0\]
soit une différentielle complète. On doit avoir, comme on sait,
\[\frac{dz}{dx}=\frac{d[z(p+qy^2)]}{dy},\]
et en effectuant la différentiation,
\[\frac{dz}{dx}=(p+qy^2)\frac{dz}{dy}+2qyz.\]
Soit \(z=e^r\), on aura
\[\frac{dr}{dx}=(p+qy^2)\frac{dr}{dy}+2qy.\]
Quoique cette équation en général ne soit pas moins difficile à résoudre que la proposée, elle peut néanmoins servir à découvrir plusieurs cas particuliers dans lesquels celle-ci est résoluble.

Supposons par exemple que \(r=a\log(\alpha+\beta y)\), où \(a\) est une quantité constante, et \(\alpha\) et \(\beta\) des fonctions de \(x\) seul. En substituant cette valeur de \(r\) on obtiendra
\[\frac{a\alpha'+a\beta'y}{\alpha+\beta y}-\frac{a\beta(p+qy^2)}{\alpha+\beta y}-2qy=0,\]
où \(\alpha'=\frac{d\alpha}{dx}\) et \(\beta'=\frac{d\beta}{dx}\). En multipliant par \(\alpha+\beta y\) on aura
\[a\alpha'-a\beta p+(a\beta'-2\alpha q)y-(a\beta q+2\beta q)y^2=0,\]
d'où
\[a\alpha'-a\beta p=0,\quad a\beta'-2\alpha q=0,\quad a\beta q+2\beta q=0.\]
La dernière équation donne \(a=-2\), et en substituant cette valeur dans les deux autres équations, on obtiendra
\[\alpha'-\beta p=0,\quad \beta'+\alpha q=0.\]
Si de ces deux équations on tirait \(\alpha\) et \(\beta\) en \(p\) et \(q\), on parviendrait à une équation différentielle du second ordre; mais on trouve \(p=\frac{\alpha'}{\beta}\) et \(q=-\frac{\beta'}{\alpha}\); si donc ces deux conditions ont lieu, on a \(r=-2\log(\alpha+\beta y)\), et par suite \(z=e^r=\frac{1}{(\alpha+\beta y)^2}\).

Il suit de là que l'équation différentielle
\[dy+\left(\frac{\alpha'}{\beta}-\frac{\beta'}{\alpha}\cdot y^2\right)dx=0\] \NFolio{II}{25}peut être intégrée, et que le facteur qui la rend intégrable est \(\frac{1}{(\alpha+\beta y)^2}\). L'intégrale sera
\[\int\frac{dy}{(\alpha+\beta y)^2}+fx=0,\]
c'est-à-dire
\[fx-\frac{1}{\beta(\alpha+\beta y)}=0.\]
Pour trouver \(fx\), il faut différentier, ce qui donnera
\[\left(f'x+\frac{\alpha'\beta+\alpha\beta'+2\beta\beta'y}{\beta^2(\alpha+\beta y)^2}\right)dx+\frac{dy}{(\alpha+\beta y)^2}=0;\]
mais \(dy=-\frac{(\alpha\alpha'-\beta\beta'y^2)}{\alpha\beta}dx\), donc
\[f'x+\frac{\alpha'\beta+\alpha\beta'+2\beta\beta'y}{\beta^2(\alpha+\beta y)^2}-\frac{\alpha\alpha'-\beta\beta'y^2}{\alpha\beta(\alpha+\beta y)^2}=0,\]
d'où en réduisant,
\[f'x=-\frac{\beta'}{\alpha\beta^2}\quad\text{et}\quad fx=-\int\frac{\beta'}{\alpha\beta^2}dx.\]
L'intégrale de l'équation
\[dy+\left(\frac{\alpha'}{\beta}-\frac{\beta'}{\alpha}y^2\right)dx=0\]
sera donc
\[\frac{1}{\beta(\alpha+\beta y)}+\int\frac{\beta'}{\alpha\beta^2}dx=0,\]
d'où l'on tire
\[y=-\frac{\alpha}{\beta}+\frac{1}{\beta^2\left(C-\int\frac{\beta'}{\alpha\beta^2}dx\right)}.\]
Supposons \(\beta'=\alpha=\frac{dp}{dx}\), on aura
\[\begin{gathered} dy+\left(\frac{d^2p}{pdx^2}-y^2\right)dx=0,\\ y=-\frac{dp}{pdx}+\frac{1}{p^2\left(C-\int\frac{dx}{p^2}\right)}. \end{gathered}\]
Voy. Memorie della società Italiana t. III, p. 236.

\ShortRule
\PaperStart{II-5}{2}{II, V. L'équation (y+s)dy+(p+qy+ry²)dx=0}{1}
\NFolio{II}{26}\PaperNo{V.}
\PaperTitle{SUR L'ÉQUATION DIFFÉRENTIELLE \((y+s)dy+(p+qy+ry^2)dx=0\).}
\ShortRule
Cette équation peut toujours être réduite à la forme
\[zdz+(P+Qz)dx=0.\]
A cet effet je pose \(y=\alpha+\beta z\); donc \(dy=d\alpha+\beta dz+zd\beta\); donc en substituant:
\[(\alpha+s+\beta z)(d\alpha+zd\beta+\beta dz)+(p+q\alpha+q\beta z+r\alpha^2+2r\alpha\beta z+r\beta^2z^2)dx=0,\]
ou bien
\[\begin{gathered} \left(z+\frac{\alpha+s}{\beta}\right)dz+\frac{(s+\alpha)d\alpha+(p+q\alpha+r\alpha^2)dx}{\beta^2}\\ +z\frac{(\alpha+s)d\beta+\beta[d\alpha+(q+2r\alpha)dx]}{\beta^2}+\left(rdx+\frac{d\beta}{\beta}\right)z^2=0. \end{gathered}\]
Pour que cette équation soit de la forme \(zdz+(P+Qz)dx=0\), on doit avoir les deux équations suivantes:
\[\frac{\alpha+s}{\beta}=0,\quad\text{et}\quad rdx+\frac{d\beta}{\beta}=0,\]
donc
\[\begin{gathered} \alpha=-s,\quad \beta=e^{-\int rdx},\\ P=(p-qs+rs^2)e^{2\int rdx},\quad Q=\left[q-2rs-\frac{ds}{dx}\right]e^{\int rdx}. \end{gathered}\]

Si donc dans l'équation \((y+s)dy+(p+qy+ry^2)dx=0\), au lieu de \(y\) on met \(\alpha+\beta z=-s+ze^{-\int rdx}\), on obtient \NFolio{II}{27}\[zdz+\left[(p-qs+rs^2)e^{2\int rdx}+\left(q-2rs-\frac{ds}{dx}\right)e^{\int rdx}z\right]dx=0.\]
Donc, si cette équation est résoluble, celle-là l'est de même. Cela a lieu si
\[p-qs+rs^2=0,\]
ou bien si
\[q-2rs-\frac{ds}{dx}=0.\]
Dans le premier cas on a
\[dz+\left(q-2rs-\frac{ds}{dx}\right)e^{\int rdx}dx=0,\]
d'où
\[z=\int\left(2rs+\frac{ds}{dx}-q\right)e^{\int rdx}dx;\]
et dans le second cas
\[zdz+(p-qs+rs^2)e^{2\int rdx}dx=0,\]
d'où
\[z=\sqrt{2\int(qs-p-rs^2)e^{2\int rdx}dx}.\]
L'équation différentielle
\[(y+s)dy+(qs-rs^2+qy+ry^2)dx=0\]
a donc pour intégrale
\[y=-s+e^{-\int rdx}\int\left(2rs+\frac{ds}{dx}-q\right)e^{\int rdx}dx;\]
et celle-ci:
\[(y+s)dy+\left[p+\left(2rs+\frac{ds}{dx}\right)y+ry^2\right]dx=0\]
a pour intégrale
\[y=-s+e^{-\int rdx}\sqrt{2\int\left(rs^2-p+\frac{sds}{dx}\right)e^{2\int rdx}dx}.\]

On peut aussi donner une autre forme à l'équation
\[zdz+(P+Qz)dx=0.\]
En mettant \(y+\alpha\) au lieu de \(z\) on a
\[(y+\alpha)(dy+d\alpha)+[P+Q(y+\alpha)]dx=0;\]
c'est-à-dire
\[(y+\alpha)dy+\alpha d\alpha+Pdx+Q\alpha dx+y(Qdx+d\alpha)=0.\] \NFolio{II}{28}En posant maintenant
\[Qdx+d\alpha=0,\quad\text{ou}\quad\alpha=-\int Qdx,\]
on aura
\[(y-\int Qdx)dy+Pdx=0,\]
et en faisant \(-\int Qdx=R\) et par conséquent \(Q=-\frac{dR}{dx}\),
\[(y+R)dy+Pdx=0,\quad\text{d'où}\quad dy+\frac{P}{y+R}dx=0.\]
Si l'on fait \(Pdx=dv\), on a
\[dv+(y+fv)dy=0.\]

Je vais maintenant chercher le facteur qui rend l'équation
\[ydy+(p+qy)dx=0\]
une différentielle complète. Soit \(z\) ce facteur, on aura
\[\frac{d(zy)}{dx}=\frac{d[z(p+qy)]}{dy},\]
ou bien
\[y\frac{dz}{dx}-(p+qy)\frac{dz}{dy}-zq=0.\]
Soit \(z=e^r\), on aura
\[\frac{dz}{dx}=z\frac{dr}{dx}\quad\text{et}\quad\frac{dz}{dy}=z\frac{dr}{dy}.\]
Donc
\[y\frac{dr}{dx}-(p+qy)\frac{dr}{dy}-q=0.\]

Supposons \(r=\alpha+\beta y\), on aura
\[y\left(\frac{d\alpha}{dx}+y\frac{d\beta}{dx}\right)-(p+qy)\beta-q=0,\]
c'est-à-dire
\[y^2\frac{d\beta}{dx}+y\left(\frac{d\alpha}{dx}-q\beta\right)-p\beta-q=0.\]
On en tire
\[\frac{d\beta}{dx}=0,\quad \frac{d\alpha}{dx}-q\beta=0,\quad p\beta+q=0,\]
et par conséquent
\[\beta=-c,\quad \alpha=-c\int qdx,\quad -cp+q=0.\]
Le facteur cherché sera donc
\[e^r=e^{-c\left(y+\int qdx\right)}.\]

\NFolio{II}{29}Soit maintenant \(r=\alpha+\beta y+\gamma y^2\), on aura
\[y\left(\frac{d\alpha}{dx}+y\frac{d\beta}{dx}+y^2\frac{d\gamma}{dx}\right)-(p+qy)(\beta+2\gamma y)-q=0;\]
donc en développant
\[y^3\frac{d\gamma}{dx}+y^2\left(\frac{d\beta}{dx}-2q\gamma\right)+y\left(\frac{d\alpha}{dx}-\beta q-2p\gamma\right)-q-p\beta=0.\]
On en conclut
\[\frac{d\gamma}{dx}=0,\quad \frac{d\beta}{dx}-2q\gamma=0,\quad \frac{d\alpha}{dx}-\beta q-2p\gamma=0,\quad q+p\beta=0,\]
d'où
\[\begin{gathered} \gamma=c,\quad \beta=2c\int qdx,\quad q+2cp\int qdx=0,\\ \alpha=2c\int dx(q\int qdx+p)=2c\int qdx\int qdx-\int\frac{qdx}{\int qdx}. \end{gathered}\]
L'équation deviendra donc
\[ydy-\frac{qdx}{2c\int qdx}+qydx=0,\]
et la\Sic{M0341} facteur sera \(e^r\), où
\[r=2c\int qdx\int qdx-\int\frac{qdx}{\int qdx}+2cy\int qdx+cy^2.\]
Faisant \(q=1\) et écrivant \(-c\) au lieu de \(2c\), on a \(\frac{qdx}{\int qdx}=\frac{dx}{x+a}\) et
\[ydy+\left(\frac{1}{c(x+a)}+y\right)dx=0;\]
et le facteur deviendra
\[\frac{1}{x+\alpha\Sic{M0342}}e^{-\frac{c}{2}(x+y+a)^2}.\]
Lorsque \(a=0\), on a
\[ydy+\left(y+\frac{1}{cx}\right)dx=0,\]
et le facteur sera \(\frac{1}{x}e^{-\frac{c}{2}(x+y)^2}\). L'intégrale sera donc
\[\frac{1}{x}\int ye^{-\frac{c}{2}(y+x)^2}dy+fx=0,\]
ou bien \NFolio{II}{30}\[\int ye^{-\frac{c}{2}(y+x)^2}dy+Fx=0.\]

Supposons en général
\[r=\alpha+\alpha_1y+\alpha_2y^2+\alpha_3y^3+\cdots+\alpha_ny^n;\]
on aura en différentiant successivement par rapport à \(x\) et à \(y\):
\[\begin{aligned} \frac{dr}{dx}&=\frac{d\alpha}{dx}+\frac{d\alpha_1}{dx}y+\frac{d\alpha_2}{dx}y^2+\frac{d\alpha_3}{dx}y^3+\cdots+\frac{d\alpha_n}{dx}y_n\Sic{M0344},\\ \frac{dr}{dy}&=\alpha_1+2\alpha_2y+3\alpha_3y^2+\cdots+n\alpha_ny^{n-1}. \end{aligned}\]
En substituant ces valeurs dans l'équation
\[y\frac{dr}{dx}-(p+qy)\frac{dr}{dy}-q=0,\]
et réduisant, on obtiendra
\[\begin{aligned} &\frac{d\alpha_n}{dx}y^{n+1}+\left(\frac{d\alpha_{n-1}}{dx}-nq\alpha_n\right)y^n+\left(\frac{d\alpha_{n-2}}{dx}-(n-1)q\alpha_{n-1}-np\alpha_n\right)y^{n-1}\\ &+\left(\frac{d\alpha_{n-3}}{dx}-(n-2)q\alpha_{n-2}-(n-1)p\alpha_{n-1}\right)y^{n-2}+\cdots\\ &\cdots+\left(\frac{d\alpha_1}{dx}-2q\alpha_2-3p\alpha_3\right)y^2+\left(\frac{d\alpha}{dx}-q\alpha_1-2p\alpha_2\right)y-q-p\alpha_1=0. \end{aligned}\]
On a donc les équations
\[\begin{gathered} \frac{d\alpha_n}{dx}=0,\quad \frac{d\alpha_{n-1}}{dx}-nq\alpha_n=0,\quad \frac{da\Sic{U0345}_{n-2}}{dx}-(n-1)q\alpha_{n-1}-np\alpha_n=0\quad\text{etc.},\\ \frac{d\alpha_1}{dx}-2q\alpha_2-3p\alpha_3=0,\quad \frac{d\alpha}{dx}-q\alpha_1-2p\alpha_2=0,\quad q+p\alpha_1=0. \end{gathered}\]
Voilà \(n+2\) équations, mais comme le nombre des quantités inconnues n'est que \(n+1\), il restera après l'élimination de celles-ci, entre \(p\) et \(q\) une équation de condition, qui par conséquent doit avoir lieu pour que le facteur puisse avoir la forme supposée. En intégrant on aura
\[\begin{gathered} \alpha_n=c,\quad \alpha_{n-1}=n\int\alpha_nqdx,\quad \alpha_{n-2}=(n-1)\int\alpha_{n-1}qdx+n\int\alpha_npdx,\\ \alpha_{n-3}=(n-2)\int\alpha_{n-2}qdx+(n-1)\int\alpha_{n-1}pdx,\ldots\\ \alpha_{n-m}=(n-m+1)\int\alpha_{n-m+1}qdx+(n-m+2)\int\alpha_{n-m+2}pdx,\ldots\\ \alpha_1=2\int\alpha_2qdx+3\int\alpha_3pdx,\quad \alpha=\int\alpha_1qdx+2\int\alpha_2pdx,\quad q+p\alpha_1=0, \end{gathered}\]
ou bien
\[\alpha_n=c,\quad \alpha_{n-1}=nc\int qdx,\quad \alpha_{n-2}=n(n-1)c\int qdx\int qdx+nc\int pdx,\] \NFolio{II}{31}\[\begin{aligned} \alpha_{n-3}=n(n-1)(n-2)c\int qdx\int qdx\int qdx+n(n-2)c\int qdx\int pdx&\\ +n(n-1)c\int pdx\int qdx\quad\text{etc.}& \end{aligned}\]
Soit par exemple \(n=3\), on aura
\[\begin{gathered} \alpha_3=c,\quad \alpha_2=3c\int qdx,\quad \alpha_1=6c\int qdx\int qdx+3c\int pdx,\\ \alpha=6c\int qdx\int qdx\int qdx+3c\int qdx\int pdx+6c\int pdx\int qdx. \end{gathered}\]
L'équation de condition deviendra donc
\[q+6cp\int qdx\int qdx+3cp\int pdx=0.\]

Soit \(r=\frac{1}{\alpha+\beta y}\), on a \(\frac{dr}{dx}=-\frac{\frac{d\alpha}{dx}+y\frac{d\beta}{dx}}{(\alpha+\beta y)^2}\), \(\frac{dr}{dy}=-\frac{\beta}{(\alpha+\beta y)^2}\); on aura donc
\[\frac{-y\left(\frac{d\alpha}{dx}+\frac{d\beta}{dx}y\right)}{(\alpha+\beta y)^2}+\frac{\beta(p+qy)}{(\alpha+\beta y)^2}-q=0,\]
d'où en réduisant
\[y^2\left(\frac{d\beta}{dx}+\beta^2q\right)+y\left(\frac{d\alpha}{dx}-\beta q+2\alpha\beta q\right)+\alpha^2q-\beta p=0;\]
donc
\[\frac{d\beta}{dx}+\beta^2q=0,\quad \frac{d\alpha}{dx}-\beta q+2\alpha\beta q=0,\quad \alpha^2q-\beta p=0;\]
donc
\[\beta=\frac{1}{\int qdx},\quad \alpha=\sqrt{\frac{p}{q\int qdx}},\quad \frac{d\alpha}{dx}=\frac{1}{2}\sqrt{\frac{q\int qdx}{p}}\cdot\frac{d}{dx}\frac{p}{q\int qdx};\]
et par suite
\[\frac{1}{2}\sqrt{\frac{q\int qdx}{p}}\cdot\frac{d}{dx}\frac{p}{q\int qdx}-\frac{q}{\int qdx}+2\sqrt{\frac{p}{q\int qdx}}\cdot\frac{q}{\int qdx}=0.\]
Si l'on fait \(q=-\frac{d\beta}{\beta^2dx}\), on aura
\[\frac{d\alpha}{dx}+\frac{d\beta}{\beta dx}-2\alpha\frac{d\beta}{\beta dx}=0,\]
d'où l'on tire successivement
\[\alpha=C\beta^2+\frac{1}{2}=\frac{C}{\left(\int qdx\right)^2}+\frac{1}{2},\] \NFolio{II}{32}\[(C\beta^2+\frac{1}{2})^2q-\beta p=0,\quad p=\frac{(C\beta^2+\frac{1}{2})^2q}{\beta};\]
mais \(\beta=\frac{1}{\int qdx}\), donc
\[p=\left(\frac{C}{\left(\int qdx\right)^2}+\frac{1}{2}\right)^2q\int qdx.\]
On rendra donc l'équation
\[ydy+\left[\left(\frac{C}{\left(\int qdx\right)^2}+\frac{1}{2}\right)^2q\int qdx+qy\right]dx=0\]
intégrable en la multipliant par le facteur \(e^{\frac{1}{\alpha+\beta y}}\), où
\[\alpha+\beta y=\frac{C}{\left(\int qdx\right)^2}+\frac{1}{2}+\frac{y}{\int qdx}.\]
Faisant \(q=1\) on aura
\[ydy+\left[\left(\frac{C}{(x+a)^2}+\frac{1}{2}\right)^2(x+a)+y\right]dx=0,\]
et le facteur deviendra \(e^{\frac{C+(x+a)y+\frac{1}{2}(x+a)^2}{(x+a)^2}}\Sic{M0346}\). Si \(a=0\) et \(C=a\), on a
\[ydy+\left(\frac{a^2}{x^3}+\frac{a}{x}+\frac{1}{4}x+y\right)dx=0,\]
et le facteur sera \(e^{\frac{a}{x^2}+\frac{y}{x}+\frac{1}{2}\Sic{M0347}}\).

Supposons maintenant \(r=a\log(\alpha+\beta y)\), on aura
\[\frac{dr}{dx}=\frac{a\frac{d\alpha}{dx}+ay\frac{d\beta}{dx}}{\alpha+\beta y},\quad \frac{dr}{dy}=\frac{a\beta}{\alpha+\beta y};\]
par conséquent
\[y\left\{\frac{a\frac{d\alpha}{dx}+ay\frac{d\beta}{dx}}{\alpha+\beta y}\right\}-(p+qy)\frac{a\beta}{\alpha+\beta y}-q=0,\]
et en réduisant
\[y^2a\frac{d\beta}{dx}+y\left(a\frac{d\alpha}{dx}-a\beta q-\beta q\right)-ap\beta-\alpha q=0;\]
donc
\[\frac{d\beta}{dx}=0,\quad a\frac{d\alpha}{dx}-a\beta q-\beta q=0,\quad ap\beta+\alpha q=0;\]
donc
\[\beta=c,\quad \alpha=\frac{(a+1)c}{a}\int qdx,\quad acp+\frac{(a+1)c}{a}q\int qdx=0,\quad p=-\frac{a+1}{a^2}q\int qdx.\] \NFolio{II}{33}L'équation deviendra donc
\[ydy-\left(\frac{a+1}{a^2}q\int qdx-qy\right)dx=0,\]
et le facteur sera
\[e^r=\left(\frac{(a+1)c}{a}\int qdx+cy\right)^a.\]
Soit \(q=1\), on aura
\[ydy-\left(\frac{a+1}{a^2}(x+b)-y\right)dx=0,\quad\text{et le facteur sera}\quad\left(\frac{(a+1)}{a}(x+b)+y\right)^a;\]
mais l'équation étant homogène, la résolution ne présente aucune difficulté.

Soit ensuite \(r=a\log(y+\alpha)+a'\log(y+\alpha')\); donc
\[\begin{gathered} \frac{dr}{dx}=\frac{a\frac{d\alpha}{dx}}{y+\alpha}+\frac{a'\frac{d\alpha'}{dx}}{y+\alpha'},\quad \frac{dr}{dy}=\frac{a}{y+\alpha}+\frac{a'}{y+\alpha'},\\ y\left\{\frac{a\frac{d\alpha}{dx}}{y+\alpha}+\frac{a'\frac{d\alpha'}{dx}}{y+\alpha'}\right\}-(p+qy)\left(\frac{a}{y+\alpha}+\frac{a'}{y+\alpha'}\right)-q=0; \end{gathered}\]
donc en réduisant
\[\begin{gathered} y^2\left(a\frac{d\alpha}{dx}+a'\frac{d\alpha'}{dx}-(a+a'+1)q\right)\\ +y\left(a\alpha'\frac{d\alpha}{dx}+a'\alpha\frac{d\alpha'}{dx}-(a+a')p-q(a\alpha'+a'\alpha+\alpha+\alpha')\right)\\ -p(a\alpha'+a'\alpha)-q\alpha\alpha'=0. \end{gathered}\]
On aura donc les trois équations suivantes
\[\begin{gathered} a\frac{d\alpha}{dx}+a'\frac{d\alpha'}{dx}-(a+a'+1)q=0,\\ a\alpha'\frac{d\alpha}{dx}+a'\alpha\frac{d\alpha'}{dx}-(a+a')p-q(a\alpha'+a'\alpha+\alpha+\alpha')=0,\\ p(a\alpha'+a'\alpha)+q\alpha\alpha'=0. \end{gathered}\]
La première équation donne
\[a\alpha+a'\alpha'=(a+a'+1)\int qdx;\]
donc
\[\alpha'=\frac{(a+a'+1)\int qdx-a\alpha}{a'}=\left(1+\frac{1+a}{a'}\right)\int qdx-\frac{a}{a'}\alpha.\]
En substituant cette valeur dans la seconde et la troisième équation on obtiendra \NFolio{II}{34}\[\begin{gathered} \left[\left(a+\frac{a}{a'}(1+a)\right)\int qdx-\frac{a^2}{a'}\alpha\right]\frac{d\alpha}{dx}+\alpha\left((a'+a+1)q-a\frac{d\alpha}{dx}\right)-(a+a')p\\ -q\left[(a+1)\left(1+\frac{1+a}{a'}\right)\int qdx-(a+1)\frac{a}{a'}\alpha+(a'+1)\alpha\right]=0, \end{gathered}\]
ou bien
\[\begin{gathered} \frac{d\alpha}{dx}\left[\left(a+\frac{a(a+1)}{a'}\right)\int qdx-\alpha\left(\frac{a^2}{a'}+a\right)\right]\\ +\alpha\left[(a'+a+1)q+q\left((a+1)\frac{a}{a'}-(a'+1)\right)\right]-(a+a')p\\ -q\left(a+1+\frac{(a+1)^2}{a'}\right)\int qdx=0, \end{gathered}\]
et
\[p\left[\left(a+\frac{a}{a'}(1+a)\right)\int qdx-\frac{a^2}{a'}\alpha+a'\alpha\right]+q\alpha\left[\left(1+\frac{1+a}{a'}\right)\int qdx-\frac{a}{a'}\alpha\right]=0.\]

Soit \(a+a'=0\), ou \(a'=-a\), on aura
\[\frac{d\alpha}{dx}\int qdx+\alpha q-\frac{a+1}{a}q\int qdx=0,\]
donc
\[\frac{d\alpha}{dx}+\alpha\frac{q}{\int qdx}-\frac{a+1}{a}q=0,\]
et en intégrant
\[\alpha=\frac{a+1}{a}e^{-\int\frac{qdx}{\int qdx}}\int e^{\int\frac{qdx}{\int qdx}}qdx;\]
or \(\int\frac{qdx}{\int qdx}=\log(\int qdx)\); donc
\[\alpha=\frac{(a+1)\int(\int qdx)qdx}{a\int qdx};\]
c'est-à-dire
\[\alpha=\frac{(a+1)[C+\frac{1}{2}(\int qdx)^2]}{a\int qdx}=\frac{a+1}{2a}\int qdx+\frac{k}{\int qdx},\]
ou bien
\[\alpha=\frac{1}{2}\left(1+\frac{1}{a}\right)\int qdx+\frac{k}{\int qdx},\]
donc
\[\alpha'=\frac{1}{2}\left(1-\frac{1}{a}\right)\int qdx+\frac{k}{\int qdx};\]
maintenant on a
\[p=-\frac{q\alpha\alpha'}{a\alpha'+a'\alpha}=\frac{q}{4\int qdx}\left[\left(\int qdx+\frac{2k}{\int qdx}\right)^2-\frac{1}{a^2}(\int qdx)^2\right].\]

\NFolio{II}{35}Il suit de là que l'équation
\[ydy+\left\}\frac{q}{4\int qdx}\left[\left(\int qdx+\frac{2k}{\int qdx}\right)^2-\frac{1}{a^2}(\int qdx)^2\right]+qy\right\{\Sic{M0348}dx=0\]
devient intégrable quand on la multiplie par le facteur
\[e^r=\left\{\frac{y+\frac{1}{2}\int qdx+\frac{k}{\int qdx}+\frac{1}{2a}\int qdx}{y+\frac{1}{2}\int qdx+\frac{k}{\int qdx}-\frac{1}{2a}\int qdx}\right\}^a.\]
En faisant \(q=1\), l'équation deviendra
\[ydy+\left\}\frac{1}{4x}\left[\left(x+\frac{2k}{x}\right)^2-\frac{x^2}{a^2}\right]+y\right\{dx=0,\]
et le facteur sera
\[\left\{\frac{y+\frac{x}{2}\left(1+\frac{1}{a}\right)+\frac{k}{x}}{y+\frac{x}{2}\left(1-\frac{1}{a}\right)+\frac{k}{x}}\right\}^a.\]

\PaperStart{II-6}{2}{II, VI. Détermination d'une fonction par une équation}{1}
\NFolio{II}{36}\PaperNo{VI.}
\PaperTitle{DETERMINATION D'UNE FONCTION AU MOYEN D'UNE ÉQUATION QUI NE CONTIENT QU'UNE SEULE VARIABLE.}
\ShortRule
\Head{1.}
La fonction \(fx\) étant donnée, trouver la fonction \(\varphi x\) par l'équation
\[\varphi x+1=\varphi(fx).\]
Soit \(x=\psi y\) et \(fx=\psi(y+1)\), on aura
\[1+\varphi\psi y=\varphi\psi(y+1),\]
ou bien
\[\varphi\psi(y+1)-\varphi\psi y=1,\]
c'est-à-dire
\[\Delta\varphi\psi y=1;\]
donc en intégrant
\[\varphi\psi y=y+\chi y,\]
où \(\chi y\) désigne une fonction périodique quelconque de \(y\), de sorte que
\[\chi(y+1)=\chi y.\]
Or \(\psi y=x\), d'où l'on tire \(y={}'\psi x\), et par conséquent
\[\varphi x={}'\psi x+\chi({}'\psi x). \tag{1}\]
Il s'agit maintenant de trouver la fonction \({}'\psi x\). Cela se fait comme il suit. On a \(x=\psi y\) et \(fx=\psi(y+1)\); donc
\[\psi(y+1)=f\psi y. \tag{2}\] \NFolio{II}{37}Voilà une équation aux différences finies, d'où l'on tire \(\psi y\), et cette fonction étant connue, on a
\[x=\psi y\quad\text{d'où}\quad y={}'\psi x.\]
Par ce qui précède on voit que le problème est toujours résoluble, et qu'il a même une infinité de solutions.

Supposons par exemple \(fx=x^n\), l'équation (2) deviendra
\[\psi(y+1)=(\psi y)^n.\]
En mettant ici successivement \(y+1\), \(y+2\), etc. à la place de \(y\), on aura
\[\begin{gathered}\psi(y+2)=[\psi(y+1)]^n=(\psi y)^{n^2},\\ \psi(y+3)=[\psi(y+2)]^n=(\psi y)^{n^3},\end{gathered}\]
et en général
\[\psi(y+x)=(\psi y)^{n^x}.\]
En faisant \(y=0\) et \(\psi(0)=a\), on a \(\psi x=a^{n^x}\), et par suite \(\psi y=a^{n^y}\); or \(\psi y=x\); donc \(a^{n^y}=x\), d'où \(n^y=\frac{\log x}{\log a}\), et
\[y=\frac{\log\log x-\log\log a}{\log n};\]
donc
\[{}'\psi x=\frac{\log\log x-\log\log a}{\log n}.\]
L'équation (1) deviendra donc
\[\varphi x=\frac{\log\log x-\log\log a}{\log n}+\chi\left(\frac{\log\log x-\log\log a}{\log n}\right),\]
ce qui donne la fonction cherchée.

Si l'on met \(x^n\) au lieu de \(x\), on aura
\[\begin{aligned}\varphi(x^n)&=\frac{\log\log x^n-\log\log a}{\log n}+\chi\left(\frac{\log\log x^n-\log\log a}{\log n}\right)\\ &=\frac{\log n+\log\log x-\log\log a}{\log n}+\chi\left(\frac{\log n+\log\log x-\log\log a}{\log n}\right)\\ &=1+\frac{\log\log x-\log\log a}{\log n}+\chi\left(1+\frac{\log\log x-\log\log a}{\log n}\right)=1+\varphi x.\end{aligned}\]
La fonction a donc la propriété demandée. Le cas le plus simple est celui où \(\chi y=0\) et \(a=e\), \(\log e\) étant \(=1\); on aura alors
\[\varphi x=\frac{\log\log x}{\log n},\quad\text{et}\quad\frac{\log\log x}{\log n}+1=\frac{\log\log x^n}{\log n}.\]

\NFolio{II}{38}\Head{2.}
Considérons en général l'équation
\[F[x,\varphi(fx),\varphi(\psi x)]=0,\]
où \(F\), \(f\) et \(\psi\) sont des fonctions données, et où l'on cherche la fonction \(\varphi\).

Soit \(fx=y_t\) et \(\psi x=y_{t+1}\), l'équation devient
\[F(x,\varphi y_t,\varphi y_{t+1})=0.\]
Soit \(\varphi y_t=u_t\), on aura \(\varphi y_{t+1}=u_{t+1}\), et par conséquent
\[F(x,u_t,u_{t+1})=0.\]
De l'équation \(fx=y_t\) on déduit \(x={}'fy_t\); donc en substituant cette valeur dans l'équation \(\psi x=y_{t+1}\), on obtient
\[y_{t+1}=\psi({}'fy_t). \tag{1}\]
De cette équation on tire \(y_t\), et par conséquent aussi \(x={}'fy_t\), en fonction de \(t\). Cette valeur étant substituée dans l'équation \(F(x,u_t,u_{t+1})=0\), donne
\[F({}'fy_t,u_t,u_{t+1})=0. \tag{2}\]
De cette équation on tire \(u_t=\theta t=\varphi(y_t)\). Faisant \(y_t=z\), on trouvera \(t={}'y_z\); donc enfin
\[\varphi z=\theta({}'y_z).\]

Exemple. Trouver la fonction \(\varphi\) déterminée par l'équation
\[(\varphi x)^2=\varphi(2x)+2.\]
Soit \(\varphi x=u_t=\varphi y_t\), et \(\varphi(2x)=u_{t+1}=\varphi(y_{t+1})\), on aura
\[(u_t)^2=u_{t+1}+2.\]
On en tire
\[u_{t+1}=u_t^2-2.\]
Supposons
\[u_1=a+\frac{1}{a},\]
donc
\[\begin{gathered}u_2=a^2+\frac{1}{a^2},\\ u_3=a^4+\frac{1}{a^4},\end{gathered}\]
et en général
\[u_t=a^{2^{t-1}}+\frac{1}{a^{2^{t-1}}}.\] \NFolio{II}{39}Ayant \(x=y_t\) et \(2x=y_{t+1}\), on a \(y_{t+1}=2y_t\), d'où l'on tire
\[y_t=c.2^{t-1}=x;\]
donc
\[2^{t-1}=\frac{x}{c}.\]

Cette valeur étant substituée dans l'équation
\[\varphi x=u_t=a^{2^{t-1}}+a^{-2^{t-1}},\]
donne
\[\varphi x=a^{\frac{x}{c}}+a^{-\frac{x}{c}}=\left(a^{\frac{1}{c}}\right)^x+\left(a^{\frac{1}{c}}\right)^{-x},\]
ou bien
\[\varphi x=b^x+b^{-x}.\]
On a en effet
\[(b^x+b^{-x})^2=b^{2x}+b^{-2x}+2.\]

\PaperStart{II-7}{2}{II, VII. Propriétés remarquables d'une fonction}{1}
\NFolio{II}{40}\PaperNo{VII.}
\PaperTitle{PROPRIÉTÉS REMARQUABLES DE LA FONCTION \(y=\varphi x\) DÉTERMINÉE PAR L'ÉQUATION \(fy\) \(dy-dx\sqrt{(a-y)(a_1-y)(a_2-y)\ldots(a_m-y)}=0\), \(fy\) ÉTANT UNE FONCTION QUELCONQUE DE \(y\) QUI NE DEVIENT PAS NULLE OU INFINIE LORSQUE \(y=a\), \(a_1\), \(a_2,\ldots a_m\).}
\ShortRule
Soit pour abréger \((a-y)(a_1-y)\ldots(a_m-y)=\psi y\), on aura
\[\frac{dy}{dx}=\frac{1}{fy}\sqrt{\psi y}.\]
En différentiant on aura un résultat de la forme
\[\frac{d^2y}{dx^2}=\frac{P}{\sqrt{\psi y}}\cdot\frac{dy}{dx}=\frac{P}{fy},\]
où \(P\) est une fonction qui ne devient pas infinie lorsque \(\psi y=0\). En différentiant de nouveau, on aura
\[\frac{d^3y}{dx^3}=P_1\frac{dy}{dx}=\frac{P_1}{fy}\sqrt{\psi y};\]
de mème\Sic{D0351}
\[\begin{gathered}\frac{d^4y}{dx^4}=\frac{P_2}{\sqrt{\psi y}}\cdot\frac{dy}{dx}=\frac{P_2}{fy},\quad\frac{d^5y}{dx^5}=P_3\frac{dy}{dx}=\frac{P_3}{fy}\sqrt{\psi y},\\ \text{etc.}\end{gathered}\]
où \(P\), \(P_1\), \(P_2\), \(P_3\) etc. sont des fonctions de \(y\) qui ne deviennent pas infinies lorsque \(\psi y=0\).

\NFolio{II}{41}Cela posé, considérons l'équation
\[\begin{aligned}\varphi(x+v)=y&+v^2Q_2+v^4Q_4+v^6Q_6+\cdots\\ &+\sqrt{\psi y}(vQ_1+v^3Q_3+v^5Q_5+\cdots),\end{aligned}\]
où \(Q_1\), \(Q_2\), \(Q_3\), \(Q_4\) etc. sont des fonctions qui ne deviennent pas infinies lorsque \(\psi y=0\). Supposons que \(y\) ait une valeur qui rende \(\psi y\) égale à zéro, par exemple \(y=a\), on aura
\[\varphi(\alpha+v)=a+v^2Q_2+v^4Q_4+v^6Q_6+\cdots;\]
\(Q_2\), \(Q_4\), etc. sont ici des constantes, et \(\alpha\) est la valeur de \(x\) qui répond à \(y=a\), et qui est déterminée par l'expression
\[\alpha=\int^a\frac{fy.dy}{\sqrt{\psi y}}.\]
La fonction \(\varphi(\alpha+v)\) est donc une fonction paire de \(v\). On a par conséquent
\[\varphi(\alpha+v)=\varphi(\alpha-v),\]
d'où l'on déduit, en mettant \(\alpha-v\) au lieu de \(v\),
\[\varphi(2\alpha-v)=\varphi v.\]

Cela posé, on a de même
\[\varphi(2\alpha_1-v)=\varphi v,\]
en désignant par \(\alpha_1\) l'expression \(\int^{a_1}\frac{fydy}{\sqrt{\psi y}}\), donc aussi
\[\varphi(2\alpha-v)=\varphi(2\alpha_1-v),\]
d'où l'on tire, en mettant \(2\alpha_1-v\) au lieu de \(v\),
\[\varphi(2\alpha-2\alpha_1+v)=\varphi v,\]
ce qui nous montre que la fonction \(\varphi\) est périodique. De là on déduit ensuite sans peine
\[\varphi[\pm 2n(\alpha-\alpha_1)+v]=\varphi v,\]
\(n\) étant un nombre entier quelconque.

On a de la même manière
\[\varphi[\pm 2n(\alpha-\alpha_2)+v]=\varphi v,\]
donc
\[\varphi[\pm 2n(\alpha-\alpha_1)+v]=\varphi[\pm 2n_1(\alpha-\alpha_2)+v]\]
d'où
\[\varphi[v\pm 2n(\alpha-\alpha_1)\pm 2n_1(\alpha-\alpha_2)]=\varphi v.\] \NFolio{II}{42}En général on aura
\[\varphi v=\varphi[v+2n(\alpha-\alpha_1)+2n_1(\alpha-\alpha_2)+2n_2(\alpha-\alpha_3)+\cdots+2n_{m-1}(\alpha-\alpha_m)],\]
\(n\), \(n_1\), \(n_2\) etc. étant des nombres quelconques entiers positifs ou négatifs. Ou bien
\[\begin{gathered}\varphi v=\varphi(v+2n\alpha+2n_1\alpha_1+2n_2\alpha_2+\cdots+2n_m\alpha_m),\\ \text{où}\quad n+n_1+n_2+\cdots+n_m=0.\end{gathered}\]

Si l'on suppose que \(\varphi k=0\), on aura, en faisant \(v=k\),
\[\varphi(k+2n\alpha+2n_1\alpha_1+\cdots+2n_m\alpha_m)=0.\]
On peut donc trouver une infinité de solutions de l'équation
\[\varphi x=0,\]
savoir
\[\begin{gathered}x=k+2(n\alpha+n_1\alpha_1+\cdots+n_m\alpha_m),\\ \text{où}\quad n+n_1+n_2+\cdots+n_m=0.\end{gathered}\]

On peut aussi trouver une infinité de valeurs de \(x\) qui rendent \(\varphi x\) infinie. En effet il suffit pour cela de changer \(y\) en \(\frac{1}{z}\) dans l'équation
\[x=\int\frac{fy.dy}{\sqrt{\psi y}},\]
et de chercher ensuite par la méthode précédente les valeurs de \(x\) qui rendent \(z=0\).

Pour éclaircir ce qui précède je donnerai un exemple. Soit \(fy=1\), \(\psi y=1-y^2=(1-y)(1+y)\), on aura
\[x=\int\frac{dy}{\sqrt{1-y^2}}=\operatorname{arc\,sin}y,\]
donc
\[y=\sin x=\varphi x.\]
Dans cet exemple on a \(a=1\), \(a_1=-1\), \(\alpha=\frac{\pi}{2}\), \(\alpha_1=-\frac{\pi}{2}\), on a donc
\[\begin{gathered}\varphi\left(\frac{\pi}{2}-v\right)=\varphi\left(\frac{\pi}{2}+v\right),\\ \varphi\left(-\frac{\pi}{2}-v\right)=\varphi\left(-\frac{\pi}{2}+v\right),\\ \varphi(\pi-v)=\varphi v,\quad\varphi v=\varphi(v\pm 2n\pi),\quad 0=\varphi(\pm n\pi).\end{gathered}\]

\ShortRule
\PaperStart{II-8}{2}{II, VIII. Une propriété remarquable de fonctions transcendantes}{1}
\NFolio{II}{43}\PaperNo{VIII.}
\PaperTitle{SUR UNE PROPRIÉTÉ REMARQUABLE D'UNE CLASSE TRÈS ÉTENDUE DE FONCTIONS TRANSCENDANTES.}
\ShortRule
Soit \(y\) une fonction de \(x\), déterminée par l'équation
\[0=sy+t\frac{dy}{dx},\]
\(s\) et \(t\) étant deux fonctions entières de \(x\). Soit de même
\[\int rydx=tvy,\]
on aura en différentiant
\[ry=\left(v\frac{dt}{dx}+t\frac{dv}{dx}\right)y+vt\frac{dy}{dx};\]
or \(t\frac{dy}{dx}=-sy\), donc
\[r=v\left(\frac{dt}{dx}-s\right)+t\frac{dv}{dx}.\]

Cela posé, soit \(v=\frac{1}{x-a}\), on aura
\[r=\frac{\frac{dt}{dx}-s}{x-a}-\frac{t}{(x-a)^2},\]
ou, en faisant \(t=\varphi x\) et \(s=fx\),
\[r=\frac{\varphi'x-fx}{x-a}-\frac{\varphi x}{(x-a)^2}.\] \NFolio{II}{44}Or on voit sans peine que
\[\begin{gathered}\frac{\varphi'x-fx}{x-a}=\frac{\varphi'a-fa}{x-a}+\varphi''a-f'a+\frac{\varphi'''a-f''a}{2}(x-a)+\frac{\varphi''''a-f'''a}{2.3}(x-a)^2+\cdots,\\ \frac{\varphi x}{(x-a)^2}=\frac{\varphi a}{(x-a)^2}+\frac{\varphi'a}{x-a}+\frac{\varphi''a}{2}+\frac{\varphi'''a}{2.3}(x-a)+\frac{\varphi''''a}{2.3.4}(x-a)^2+\cdots,\end{gathered}\]
donc on aura
\[r=-\frac{\varphi a}{(x-a)^2}-\frac{fa}{x-a}+R,\]
d'où l'on tire, en multipliant par \(ydx\) et intégrant,
\[vty=-\varphi a\int\frac{ydx}{(x-a)^2}-fa\int\frac{ydx}{x-a}+\int Rydx.\]

Cela posé, soit \(z=\int\frac{ydx}{x-a}\), on aura en différentiant
\[\frac{dz}{da}=\int\frac{ydx}{(x-a)^2},\]
donc en substituant
\[vty=-\varphi a\frac{dz}{da}-fa.z+\int Rydx.\]

Soit \(z=qp\), on aura en substituant
\[\int Rydx-vty=\varphi a.p\frac{dq}{da}+\varphi a.q\frac{dp}{da}+pq.fa.\]
Soit
\[\varphi a\frac{dq}{da}+fa.q=0,\]
on aura en faisant \(y=\psi x\),
\[q=\psi a,\quad\int Rydx-\frac{t.\psi x}{x-a}=\varphi a.\psi a\frac{dp}{da},\]
donc
\[p=\iint\frac{R.\psi x}{\varphi a.\psi a}dxda-\int\frac{\psi x.\varphi x}{\psi a.\varphi a}\frac{da}{x-a},\]
donc
\[\frac{1}{\psi a}\int\frac{\psi x.dx}{x-a}-\psi x.\varphi x\int\frac{da}{(a-x)\psi a.\varphi a}=\iint\frac{R.\psi x}{\varphi a.\psi a}dxda, \tag{1}\]
où l'on a
\[R=\frac{1}{2}\varphi''a-f'a+(\frac{1}{3}\varphi'''a-\frac{1}{2}f''a)(x-a)+\left(\frac{1}{2.4}\varphi''''a-\frac{1}{2.3}f'''a\right)(x-a)^2+\cdots\]

Le second membre de l'équation (1) peut toujours, comme on le voit, être développé en plusieurs termes de la forme: \NFolio{II}{45}\[A_{m,n}\int\frac{a^m.da}{\varphi a.\psi a}\int x^n\psi x.dx.\]
En faisant
\[\begin{aligned}\varphi x&=\alpha+\alpha_1x+\alpha_2x^2+\alpha_3x^3+\cdots,\\ fx&=\beta+\beta_1x+\beta_2x^2+\beta_3x^3+\cdots,\end{aligned}\]
il est facile de trouver
\[A_{m,n}=(n+1)\alpha_{m+n+2}-\beta_{m+n+1};\]
on aura donc la formule générale:
\[\begin{aligned}\frac{1}{\psi a}\int\frac{\psi x.dx}{x-a}&-\psi x.\varphi x\int\frac{da}{(a-x)\varphi a.\psi a}\\ &=\sum[(n+1)\alpha_{m+n+2}-\beta_{m+n+1}]\int\frac{a^mda}{\varphi a.\psi a}\int x^n\psi x.dx.\end{aligned} \tag{2}\]
Il faut remarquer que les intégrales par rapport à \(x\) doivent être prises depuis une valeur de \(x\) qui réduit à zéro la fonction \(\psi x.\varphi x\), et celles par rapport à \(a\) depuis une valeur de cette variable qui réduit à zéro la fonction \(\frac{1}{\psi a}\).

La fonction \(y=\psi x\) étant déterminée par l'équation
\[y.fx+\varphi x\frac{dy}{dx}=0,\]
il est clair qu'on a
\[y=e^{-\int\frac{fx}{\varphi x}dx};\]
donc \(y\) est de la forme
\[\psi x=\frac{e^p}{(x-\delta)^m(x-\delta_1)^{m_1}\ldots},\]
\(m\), \(m_1\), etc. étant des nombres positifs moindre\Sic{M0353} que l'unité. \(p\) est une fonction rationnelle, qui s'évanouit lorsque tous les facteurs de \(\varphi x\) sont inégaux, si en même temps le degré de \(fx\) est moindre que celui de \(\varphi x\).

Supposons maintenant qu'on prenne les intégrales entre deux limites de \(x\) qui rendent égale à zéro la fonction \(\varphi x.\psi x\), on aura
\[\int\frac{\psi x.dx}{x-a}=\psi a\sum[(n+1)\alpha_{m+n+2}-\beta_{m+n+1}]\int x^n\psi xdx.\int\frac{a^mda}{\varphi a.\psi a}. \tag{3}\]
Si l'on donne de même à \(a\) une valeur telle que \(\frac{1}{\psi a}\) devienne égal à zéro, on aura
\[0=\sum[(n+1)\alpha_{m+n+2}-\beta_{m+n+1}]\int x^n\psi xdx.\int\frac{a^mda}{\varphi a.\psi a}. \tag{4}\]

\NFolio{II}{46}Il y a un cas remarquable qu'il est important de considérer à part, savoir celui où
\[\frac{1}{\psi x}=\varphi x.\psi x;\]
on a alors
\[\psi x=y=\frac{1}{\sqrt{\varphi x}},\]
donc
\[\frac{dy}{dx}=-\frac{1}{2}\frac{\varphi'x}{(\sqrt{\varphi x})^3}.\]
L'équation \(y.fx+\varphi x\frac{dy}{dx}=0\) devient donc
\[fx-\frac{1}{2}\varphi'x=0,\]
donc
\[\beta_m=\frac{1}{2}(m+1)\alpha_{m+1}.\]
L'équation (2) devient dans ce cas:
\[\sqrt{\varphi a}\int\frac{dx}{(x-a)\sqrt{\varphi x}}-\sqrt{\varphi x}\int\frac{da}{(a-x)\sqrt{\varphi a}}=\sum\frac{1}{2}(n-m)\alpha_{m+n+2}\int\frac{x^ndx}{\sqrt{\varphi x}}\int\frac{a^mda}{\sqrt{\varphi a}}. \tag{5}\]

Pour vérifier cette formule dans un cas particulier, soit \(\varphi x=1-x^2\), on aura \(\alpha=1\), \(\alpha_1=0\), \(\alpha_2=-1\),
\[\sqrt{1-a^2}\int\frac{dx}{(x-a)\sqrt{1-x^2}}-\sqrt{1-x^2}\int\frac{da}{(a-x)\sqrt{1-a^2}}=0,\]
ce qui est vrai, car on a
\[\begin{aligned}\int\frac{dx}{(x-a)\sqrt{1-x^2}}&=\frac{1}{2\sqrt{1-a^2}}\log\frac{\alpha \Sic{D0355}x-1+\sqrt{1-a^2}\sqrt{1-x^2}}{ax-1-\sqrt{1-a^2}\sqrt{1-x^2}}\\ \int\frac{da}{(a-x)\sqrt{1-a^2}}&=\frac{1}{2\sqrt{1-x^2}}\log\frac{ax-1+\sqrt{1-a^2}\sqrt{1-x^2}}{ax-1-\sqrt{1-a^2}\sqrt{1-x^2}}.\end{aligned}\]

Si l'on fait \(\varphi x=(1-x^2)(1-c^2x^2)\), on a \(\alpha=1\), \(\alpha_1=0\), \(\alpha_2=-(1+c^2)\), \(\alpha_3=0\), \(\alpha_4=c^2\), donc
\[\begin{aligned}&\sqrt{(1-a^2)(1-c^2a^2)}\int\frac{dx}{(x-a)\sqrt{(1-x^2)(1-c^2x^2)}}\\ &\quad-\sqrt{(1-x^2)(1-c^2x^2)}\int\frac{da}{(a-x)\sqrt{(1-a^2)(1-c^2a^2)}}\\ &=c^2\int\frac{x^2dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\int\frac{da}{\sqrt{(1-a^2)(1-c^2a^2)}}\\ &\quad-c^2\int\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\int\frac{a^2da}{\sqrt{(1-a^2)(1-c^2a^2)}}.\end{aligned}\]
Cette formule contient implicitement les propriétés remarquables des fonctions elliptiques que M. \emph{Legendre} a données dans ses Ex. de calc. int. t. 1. p. 134 et sq.

\ShortRule
\PaperStart{II-9}{2}{II, IX. Extension de la théorie précédente}{1}
\NFolio{II}{47}\PaperNo{IX.}
\PaperTitle{EXTENSION DE LA THÉORIE PRÉCÉDENTE.}
\ShortRule
Soit \(y\) une fonction qui satisfasse à l'équation
\[0=sy+s_1\frac{dy}{dx}+s_2\frac{d^2y}{dx^2}+\cdots+s_m\frac{d^my}{dx^m}, \tag{1}\]
\(s\), \(s_1\), \(s_2\ldots\) étant des fonctions entières de \(x\).

Soit de même
\[\int rydx=vy+v_1\frac{dy}{dx}+\cdots+v_{m-2}\frac{d^{m-2}y}{dx^{m-2}}+ts_m\frac{d^{m-1}y}{dx^{m-1}},\]
on aura en différentiant:
\[ry=\frac{dv}{dx}y+\left(v+\frac{dv_1}{dx}\right)\frac{dy}{dx}+\left(v_1+\frac{dv_2}{dx}\right)\frac{d^2y}{dx^2}+\cdots+\left(v_{m-2}+\frac{d(ts_m)}{dx}\right)\frac{d^{m-1}y}{dx^{m-1}}+ts_m\frac{d^my}{dx^m};\]
or
\[s_m\frac{d^my}{dx^m}=-sy-s_1\frac{dy}{dx}-s_2\frac{d^2y}{dx^2}-\cdots-s_{m-1}\frac{d^{m-1}y}{dx^{m-1}};\]
donc on aura en substituant et égalant ensuite à zéro les divers coefficiens:
\[\begin{aligned}-r&=st-\frac{dv}{dx},\\ v&=s_1t-\frac{dv_1}{dx},\\ v_1&=s_2t-\frac{dv_2}{dx},\\ &\Dots\\ v_{m-2}&=s_{m-1}t-\frac{d(ts_m)}{dx}.\end{aligned}\] \NFolio{II}{48}De là on tire aisément
\[\left\{\begin{aligned}v_{\mu-1}&=s_\mu t-\frac{d(s_{\mu+1}t)}{dx}+\frac{d^2(s_{\mu+2}t)}{dx^2}-\cdots,\\ -r&=s.t-\frac{d(s_1t)}{dx}+\frac{d^2(s_2t)}{dx^2}-\cdots\pm\frac{d^{m-1}(s_{m-1}t)}{dx^{m-1}}\mp\frac{d^m(s_mt)}{dx^m}.\end{aligned}\right. \tag{2}\]
Cela posé, soit \(t=\frac{1}{x-a}\), et supposons que
\[\left\{\begin{aligned}st&=\frac{s'}{x-a}+R,\\ s_1t&=\frac{s_1'}{x-a}+R_1,\\ s_2t&=\frac{s_2'}{x-a}+R_2,\\ &\Dots\\ s_{m-1}t&=\frac{s_{m-1}'}{x-a}+R_{m-1},\\ s_mt&=\frac{s_m'}{x-a}+R_m,\end{aligned}\right. \tag{3}\]
\(s'\), \(s_1'\), \(s_2'\) etc. étant des constantes et \(R\), \(R_1\), \(R_2\ldots\) des fonctions entières de \(x\); il est clair que \(s_\mu'\) est la même fonction de \(a\) que \(s_\mu\) l'est de \(x\). En différentiant on trouvera
\[\frac{d^\mu(s_\mu t)}{dx^\mu}=(-1)^\mu\Gamma(\mu+1)\frac{s_\mu'}{(x-a)^{\mu+1}}+\frac{d^\mu R_\mu}{dx^\mu},\]
donc la valeur de \(-r\) devient
\[-r=\frac{s'}{x-a}+\frac{s_1'}{(x-a)^2}+\Gamma(3)\frac{s_2'}{(x-a)^3}+\cdots+\Gamma(m+1)\frac{s_m'}{(x-a)^{m+1}}+\varrho, \tag{4}\]
en faisant
\[\varrho=R-\frac{dR_1}{dx}+\frac{d^2R_2}{dx^2}-\cdots\mp\frac{d^mR_m}{dx^m}.\]

Cela posé soit
\[z=\int\frac{ydx}{x-a};\]
on aura en différentiant par rapport à \(a\),
\[\begin{aligned}\frac{dz}{da}&=\int\frac{ydx}{(x-a)^2},\\ \frac{d^2z}{da^2}&=\Gamma(3)\int\frac{ydx}{(x-a)^3},\\ &\Dots\end{aligned}\] \NFolio{II}{49}\[\frac{d^mz}{da^m}=\Gamma(m+1)\int\frac{ydx}{(x-a)^{m+1}};\]
or en multipliant la valeur de \(r\) par \(ydx\) et intégrant, on obtiendra
\[-\chi'=s'\int\frac{ydx}{x-a}+s_1'\int\frac{ydx}{(x-a)^2}+s_2'\Gamma(3)\int\frac{ydx}{(x-a)^3}+\cdots+s_m'\Gamma(m+1)\int\frac{ydx}{(x-a)^{m+1}}+\int\varrho ydx\]
en faisant pour abréger
\[\chi=vy+v_1\frac{dy}{dx}+\cdots+v_{m-2}\frac{d^{m-2}y}{dx^{m-2}}+s_mt\frac{d^{m-1}y}{dx^{m-1}},\quad\text{et}\quad\chi'=\chi-\chi_0.\]
On a donc l'équation suivante en \(z\)
\[-\chi'-\int\varrho ydx=s'z+s_1'\frac{dz}{da}+s_2'\frac{d^2z}{da^2}+\cdots+s_m'\frac{d^mz}{da^m}. \tag{5}\]

Supposons maintenant qu'on connaisse l'intégrale complète de l'équation différentielle qui détermine la fonction \(y\), et soit
\[y=c_1y_1+c_2y_2+c_3y_3+\cdots+c_my_m\]
cette intégrale. On trouvera alors, comme on le voit sans peine,
\[z=y_1'\int p_1da+y_2'\int p_2da+y_3'\int p_3da+\cdots+y_m'\int p_mda,\]
où \(y_\mu'\) est la même fonction de \(a\) que \(y_\mu\) l'est de \(x\), et \(p_1\), \(p_2\ldots\) des fonctions rationnelles de \(y_1'\), \(y_2'\), \(y_3'\ldots\) et de leurs dérivées, et des fonctions entières de \(\chi'+\int\varrho ydx\) de la forme
\[p_\mu=\frac{\theta_\mu(\chi'+\int\varrho ydx)}{s_m'}.\]
On a donc
\[\int\frac{ydx}{x-a}=y_1'\int\frac{da.\theta_1(\chi'+\int\varrho ydx)}{s_m'}+y_2'\int\frac{da.\theta_2(\chi'+\int\varrho ydx)}{s_m'}+\cdots+y_m'\int\frac{da.\theta_m(\chi'+\int\varrho ydx)}{s_m'}. \tag{6}\]

Quant aux quantités \(\theta_1\), \(\theta_2\), etc. on peut remarquer qu'elles sont déterminées par les équations suivantes:
\[\left\{\begin{aligned}0&=y_1'\theta_1+y_2'\theta_2+y_3'\theta_3+\cdots+y_m'\theta_m,\\ 0&=\frac{dy_1'}{da}\theta_1+\frac{dy_2'}{da}\theta_2+\frac{dy_3'}{da}\theta_3+\cdots+\frac{dy_m'}{da}\theta_m,\\ &\Dots\\ 0&=\frac{d^{m-2}y_1'}{da^{m-2}}\theta_1+\frac{d^{m-2}y_2'}{da^{m-2}}\theta_2+\frac{d^{m-2}y_3'}{da^{m-2}}\theta_3+\cdots+\frac{d^{m-2}y_m'}{da^{m-2}}\theta_m,\\ -1&=\frac{d^{m-1}y_1'}{da^{m-1}}\theta_1+\frac{d^{m-1}y_2'}{da^{m-1}}\theta_2+\frac{d^{m-1}y_3'}{da^{m-1}}\theta_3+\cdots+\frac{d^{m-1}y_m'}{da^{m-1}}\theta_m.\end{aligned}\right. \tag{7}\]

\NFolio{II}{50}Les quantités \(\theta_1\), \(\theta_2\), \(\theta_3\ldots\) sont donc des fonctions de \(a\) seul. Pour appliquer ce qui précède, supposons \(m=1\) et \(m=2\).

1. Si \(m=1\), on aura
\[-1=y_1'\theta_1,\quad\text{donc}\quad\theta_1=-\frac{1}{y_1'};\]
de même en supposant \(\chi_0=0\)
\[\chi'=\chi=s_1ty=\frac{s_1y}{x-a},\]
donc l'équation (6) deviendra
\[\int\frac{ydx}{x-a}=-y_1'\int da\frac{1}{s_1'y_1'}\left(\frac{s_1y}{x-a}+\int\varrho ydx\right),\]
c'est-à-dire
\[\int\frac{ydx}{x-a}+s_1y_1'y\int\frac{da}{(x-a)y_1's_1'}=-y_1'\iint\varrho\frac{y}{y_1's_1'}dxda,\]
la même équation que l'équation (1) du mémoire précédent.

2. Si \(m=2\), on aura
\[0=y_1'\theta_1+y_2'\theta_2,\quad-1=\frac{dy_1'}{da}\theta_1+\frac{dy_2'}{da}\theta_2,\]
d'où l'on tire
\[\theta_1=\frac{y_2'}{y_1'\frac{dy_2'}{da}-y_2'\frac{dy_1'}{da}},\quad\theta_2=\frac{y_1'}{y_2'\frac{dy_1'}{da}-y_1'\frac{dy_2'}{da}}.\]
Or des deux équations
\[\begin{gathered}\frac{d^2y_1'}{da^2}+\frac{s_1'}{s_2'}\frac{dy_1'}{da}+\frac{s'}{s_2'}y_1'=0,\\ \frac{d^2y_2'}{da^2}+\frac{s_1'}{s_2'}\frac{dy_2'}{da}+\frac{s'}{s_2'}y_2'=0,\end{gathered}\]
on tirera
\[y_2'\frac{d^2y_1'}{da^2}-y_1'\frac{d^2y_2'}{da^2}+\frac{s_1'}{s_2'}\left(y_2'\frac{dy_1'}{da}-y_1'\frac{dy_2'}{da}\right)=0;\]
donc
\[y_2'\frac{dy_1'}{da}-y_1'\frac{dy_2'}{da}=e^{-\int\frac{s_1'}{s_2'}da};\]
par conséquent
\[\theta_1=-y_2'e^{\int\frac{s_1'}{s_2'}da};\quad\theta_2=y_1'e^{\int\frac{s_1'}{s_2'}da}.\]

On a de même
\[\chi=vy+s_2t\frac{dy}{dx};\]
or \(v=s_1t-\frac{d(s_2t)}{dx}=\frac{s_1'}{x-a}+\frac{s_2'}{(x-a)^2}+R_1-\frac{dR_2}{dx}\), et \(s_2t=\frac{s_2'}{x-a}+R_2\), donc \NFolio{II}{51}\[\chi=\frac{s_1'y+s_2'\frac{dy}{dx}}{x-a}+\frac{s_2'y}{(x-a)^2}+\left(R_1-\frac{dR_2}{dx}\right)y+R_2\frac{dy}{dx}.\]
L'équation (6) deviendra donc dans ce cas
\[\begin{aligned}\int\frac{ydx}{x-a}=&-y_1'y^1\int\frac{da}{x^1-a}\cdot\frac{s_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}y_2'-y_1'\frac{dy^1}{dx^1}\int\frac{da}{x^1-a}e^{\int\frac{s_1'}{s_2'}da}y_2'\\ &+y_1'y^0\int\frac{da}{x^0-a}\cdot\frac{s_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}y_2'+y_1'\frac{dy^0}{dx^0}\int\frac{da}{x^0-a}e^{\int\frac{s_1'}{s_2'}da}y_2'\\ &+y_2'y^1\int\frac{da}{x^1-a}\cdot\frac{s_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}y_1'+y_2'\frac{dy^1}{dx^1}\int\frac{da}{x^1-a}e^{\int\frac{s_1'}{s_2'}da}y_1'\\ &-y_2'y^0\int\frac{da}{x^0-a}\cdot\frac{s_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}y_1'-y_2'\frac{dy^0}{dx^0}\int\frac{da}{x^0-a}e^{\int\frac{s_1'}{s_2'}da}y_1'\\ &-y_1'y^1\int\frac{da}{(x^1-a)^2}e^{\int\frac{s_1'}{s_2'}da}y_2'+y_1'y^0\int\frac{da}{(x^0-a)^2}e^{\int\frac{s_1'}{s_2'}da}y_2'\\ &+y_2'y^1\int\frac{da}{(x^1-a)^2}e^{\int\frac{s_1'}{s_2'}da}y_1'-y_2'y^0\int\frac{da}{(x^0-a)^2}e^{\int\frac{s_1'}{s_2'}da}y_1'\\ &-y_1'\iint\frac{y_2'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}\varrho ydxda+y_2'\iint\frac{y_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}\varrho ydxda\\ &-y_1'y^1\int\frac{da}{s_2'}\left(R_1^1-\frac{dR_2^1}{dx^1}\right)e^{\int\frac{s_1'}{s_2'}da}y_2'+y_1'y^0\int\frac{da}{s_2'}\left(R_1^0-\frac{dR_2^0}{dx^0}\right)e^{\int\frac{s_1'}{s_2'}da}y_2'\\ &+y_2'y^1\int\frac{da}{s_2'}\left(R_1^1-\frac{dR_2^1}{dx^1}\right)e^{\int\frac{s_1'}{s_2'}da}y_1'-y_2'y^0\int\frac{da}{s_2'}\left(R_1^0-\frac{dR_2^0}{dx^0}\right)e^{\int\frac{s_1'}{s_2'}da}y_1'\\ &-y_1'\frac{dy^1}{dx^1}\int\frac{da}{s_2'}R_2^1e^{\int\frac{s_1'}{s_2'}da}y_2'+y_1'\frac{dy^0}{dx^0}\int\frac{da}{s_2'}R_2^0e^{\int\frac{s_1'}{s_2'}da}y_2'\\ &+y_2'\frac{dy^1}{dx^1}\int\frac{da}{s_2'}R_2^1e^{\int\frac{s_1'}{s_2'}da}y_1'-y_2'\frac{dy^0}{dx^0}\int\frac{da}{s_2'}R_2^0e^{\int\frac{s_1'}{s_2'}da}y_1',\end{aligned}\]
ou bien en faisant
\[\chi=\left[\left(s_1-\frac{ds_2}{dx}\right)y+s_2\frac{dy}{dx}\right]\frac{1}{x-a}+\frac{ys_2}{(x-a)^2}=\frac{p}{x-a}+\frac{q}{(x-a)^2},\]
et
\[\chi'=\frac{p^1}{x^1-a}-\frac{p^0}{x^0-a}+\frac{q^1}{(x^1-a)^2}-\frac{q^0}{(x^0-a)^2},\] \NFolio{II}{52}\[\left\{\begin{aligned}\int\frac{ydx}{x-a}=&y_1'\iint\frac{\theta_1}{s_2'}\varrho ydadx+y_2'\iint\frac{\theta_2}{s_2'}\varrho ydadx\\ &+y_1'p^1\int\frac{\theta_1}{s_2'}\cdot\frac{da}{x^1-a}-y_1'p^0\int\frac{\theta_1}{s_2'}\cdot\frac{da}{x^0-a}\\ &+y_2'p^1\int\frac{\theta_2}{s_2'}\cdot\frac{da}{x^1-a}-y_2'p^0\int\frac{\theta_2}{s_2'}\cdot\frac{da}{x^0-a}\\ &+y_1'q^1\int\frac{\theta_1}{s_2'}\cdot\frac{da}{(x^1-a)^2}-y_1'q^0\int\frac{\theta_1}{s_2'}\cdot\frac{da}{(x^0-a)^2}\\ &+y_2'q^1\int\frac{\theta_2}{s_2'}\cdot\frac{da}{(x^1-a)^2}-y_2'q^0\int\frac{\theta_2}{s_2'}\cdot\frac{da}{(x^0-a)^2}.\end{aligned}\right. \tag{8}\]
Si l'on suppose \(s_1=0\), \(s_2=0\) pour \(x=x^1\) et \(x=x^0\), on aura la formule:
\[\int\frac{ydx}{x-a}=c\left(y_1'\iint\frac{y_2'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}\varrho ydadx-y_2'\iint\frac{y_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}\varrho ydadx\right). \tag{9}\]
Dans la formule (8) on peut faire \(y=\sqrt[n]{p+\sqrt{p^2-q^n}}+\frac{q}{\sqrt[n]{p+\sqrt{p^2-q^n}}}\).

\ShortRule
Soit
\[z=\int\left(\frac{\alpha_1}{x-a}+\frac{\alpha_2}{(x-a)^2}+\frac{\Gamma(3)\alpha_3}{(x-a)^3}+\frac{\Gamma(4)\alpha_4}{(x-a)^4}+\cdots+\frac{\Gamma m.\alpha_m}{(x-a)^m}\right)ydx,\]
\(\alpha_1\), \(\alpha_2\ldots\alpha_m\) étant des fonctions de \(a\), cherchons s'il est possible de faire en sorte que \(z\) satisfasse à l'équation
\[\beta z+\gamma\frac{dz}{da}=\int\varrho ydx+vy+v_1\frac{dy}{dx}+\cdots+v_{m-2}\frac{d^{m-2}y}{dx^{m-2}}+\frac{s_m}{x-a}\cdot\frac{d^{m-1}y}{dx^{m-1}}.\]
En différentiant l'expression de \(z\) par rapport à \(a\), on aura
\[\frac{dz}{da}=\int\left\{\frac{\frac{d\alpha_1}{da}}{x-a}+\frac{\alpha_1+\frac{d\alpha_2}{da}}{(x-a)^2}+\frac{\left(\alpha_2+\frac{d\alpha_3}{da}\right)\Gamma(3)}{(x-a)^3}+\frac{\left(\alpha_3+\frac{d\alpha_4}{da}\right)\Gamma(4)}{(x-a)^4}+\cdots\right\}ydx;\]
donc en substituant on obtient une équation de la forme
\[\int rydx=\chi,\] \NFolio{II}{53}où
\[\begin{aligned}-r=\varrho&-\frac{\beta\alpha_1+\gamma\frac{d\alpha_1}{da}}{x-a}-\frac{\beta\alpha_2+\gamma\left(\alpha_1+\frac{d\alpha_2}{da}\right)}{(x-a)^2}-\frac{\left[\beta\alpha_3+\gamma\left(\alpha_2+\frac{d\alpha_3}{da}\right)\right]\Gamma(3)}{(x-a)^3}-\cdots\\ &\cdots-\frac{\left[\beta\alpha_m+\gamma\left(\alpha_{m-1}+\frac{d\alpha_m}{da}\right)\right]\Gamma m}{(x-a)^m}-\frac{\gamma\alpha_m\Gamma(m+1)}{(x-a)^{m+1}}.\end{aligned}\]
Or on a vu que
\[-r=\varrho+\frac{s'}{x-a}+\frac{s_1'}{(x-a)^2}+\frac{s_2'\Gamma(3)}{(x-a)^3}+\cdots+\frac{s_m'\Gamma(m+1)}{(x-a)^{m+1}};\]
on a donc les équations suivantes:
\[\begin{aligned}&s'+\beta\alpha_1+\gamma\frac{d\alpha_1}{da}=0,\\ &s_1'+\beta\alpha_2+\gamma\left(\alpha_1+\frac{d\alpha_2}{da}\right)=0,\\ &s_2'+\beta\alpha_3+\gamma\left(\alpha_2+\frac{d\alpha_3}{da}\right)=0,\\ &s_3'+\beta\alpha_4+\gamma\left(\alpha_3+\frac{d\alpha_4}{da}\right)=0,\\ &\Dots\\ &s_{m-1}'+\beta\alpha_m+\gamma\left(\alpha_{m-1}+\frac{d\alpha_m}{da}\right)=0,\\ &s_m'+\gamma\alpha_m=0.\end{aligned}\]
Donc
\[\alpha_n=-\frac{s_n'}{\gamma}-\frac{\beta}{\gamma}\alpha_{n+1}-\frac{d\alpha_{n+1}}{da},\]
ou bien
\[\alpha_n=\delta_n+\varepsilon\alpha_{n+1}-\frac{d\alpha_{n+1}}{da},\]
en faisant pour abréger \(-\frac{s_n'}{\gamma}=\delta_n\) et \(-\frac{\beta}{\gamma}=\varepsilon\). De là on tire
\[\alpha_{n+1}=\delta_{n+1}+\varepsilon\alpha_{n+2}-\frac{d\alpha_{n+2}}{da};\]
donc
\[\alpha_n=\delta_n+\varepsilon\delta_{n+1}+\left(\varepsilon^2-\frac{d\varepsilon}{da}\right)\alpha_{n+2}-2\varepsilon\frac{d\alpha_{n+2}}{da}-\frac{d\delta_{n+1}}{da}+\frac{d^2\alpha_{n+2}}{da^2}.\]
Comme on a \(m+1\) équations et \(m+2\) indéterminées, on peut faire \(\varepsilon\) constant; alors on a
\[\alpha_n=\delta_n+\varepsilon\delta_{n+1}-\frac{d\delta_{n+1}}{da}+\varepsilon^2\alpha_{n+2}-2\varepsilon\frac{d\alpha_{n+2}}{da}+\frac{d^2\alpha_{n+2}}{da^2}.\] \NFolio{II}{54}Il est clair que \(\alpha_n\) est de la forme
\[\begin{aligned}\alpha_n=\delta_n&+\varepsilon\delta_{n+1}-\frac{d\delta_{n+1}}{da}\\ &+\varepsilon^2\delta_{n+2}-2\varepsilon\frac{d\delta_{n+2}}{da}+\frac{d^2\delta_{n+2}}{da^2}\\ &+\varepsilon^3\delta_{n+3}-3\varepsilon^2\frac{d\delta_{n+3}}{da}+3\varepsilon\frac{d^2\delta_{n+3}}{da^2}-\frac{d^3\delta_{n+3}}{da^3}+\cdots\end{aligned}\]

En faisant \(n=0\), on aura
\[\begin{aligned}0=\delta&+\varepsilon\delta_1-\frac{d\delta_1}{da}\\ &+\varepsilon^2\delta_2-2\varepsilon\frac{d\delta_2}{da}+\frac{d^2\delta_2}{da^2}\\ &+\varepsilon^3\delta_3-3\varepsilon^2\frac{d\delta_3}{da}+3\varepsilon\frac{d^2\delta_3}{da^2}-\frac{d^3\delta_3}{da^3}\\ &+\Dots\\ &+\varepsilon^m\delta_m-m\varepsilon^{m-1}\frac{d\delta^m\Sic{M0358}}{da}+\frac{m(m-1)}{2}\varepsilon^{m-2}\frac{d^2\delta_m}{da^2}-\cdots\pm\frac{d^m\delta_m}{da^m}.\end{aligned}\]
Cette équation détermine la fonction \(\gamma\).

En substituant au lieu de \(\delta_n\) sa valeur \(-\frac{s_n'}{\gamma}=s_n'\omega\), on aura une équation linéaire en \(\omega\).

Ayant ainsi trouvé toutes les inconnues, on a
\[\gamma\left(\frac{dz}{da}-\varepsilon z\right)=\chi+\int\varrho ydx,\]
d'où l'on tirera la valeur de \(z\).

\PaperStart{II-10}{2}{II, X. Sur la comparaison des fonctions transcendantes}{1}
\NFolio{II}{55}\PaperNo{X.}
\PaperTitle{SUR LA COMPARAISON DES FONCTIONS TRANSCENDANTES.}
\ShortRule
Soit \(y\) une fonction algébrique quelconque déterminée par l'équation
\[0=\alpha+\alpha_1y+\alpha_2y^2+\cdots+\alpha_my^m, \tag{1}\]
\(\alpha\), \(\alpha_1\), \(\alpha_2\ldots\) étant des fonctions entières de \(x\). Soit de même
\[0=q+q_1y+q_2y^2+q_3y^3+\cdots+q_{m-1}y^{m-1}, \tag{2}\]
\(q\), \(q_1\), \(q_2\) etc. étant des fonctions entières de \(x\) et d'un nombre quelconque d'autres variables, savoir les coefficiens des diverses puissances de \(x\) dans les fonctions \(q\), \(q_1\), \(q_2\), etc. Soient \(a\), \(a_1\), \(a_2\), \(a_3\ldots\) ces coefficiens. Cela posé, on peut tirer des deux équations (1) et (2) la fonction \(y\) exprimée rationnellement en \(x\) et en \(a\), \(a_1\), \(a_2\) etc. Soit \(r\) cette fonction, on aura
\[y=r. \tag{3}\]

En substituant cette valeur de \(y\) dans l'une des équations (1) et (2), on aura une équation
\[s=0, \tag{4}\]
\(s\) étant une fonction entière de \(x\), \(a\), \(a_1\), \(a_2\ldots\).

Cette équation donne \(x\) en fonction des quantités \(a\), \(a_1\), \(a_2\) etc. En différentiant par rapport à ces quantités on aura
\[\frac{ds}{dx}dx+d's=0,\]
la caractéristique \(d'\) étant uniquement relative aux quantités \(a\), \(a_1\), \(a_2\) etc. \NFolio{II}{56}De là on tire
\[dx=-\frac{d's}{\frac{ds}{dx}},\]
et en multipliant par \(f(y,x)\), où \(f\) désigne une fonction rationnelle de \(y\) et \(x\),
\[f(y,x)dx=-\frac{f(r,x)}{\frac{ds}{dx}}d's, \tag{5}\]
où on a mis \(r\) au lieu de \(y\) dans le second membre. On aura donc, en développant la différentielle \(d's\), une équation de cette forme:
\[f(y,x)dx=\varphi x.da+\varphi_1x.da_1+\varphi_2x.da_2+\cdots, \tag{6}\]
\(\varphi x\), \(\varphi_1x\) etc. étant des fonctions rationnelles de \(x\), \(a\), \(a_1\), \(a_2\) etc.

Cela posé, soient \(x_1\), \(x_2\), \(x_3\ldots x_n\) les racines de l'équation \(s=0\); on aura, en substituant ces valeurs au lieu de \(x\) dans l'équation (6), \(n\) équations semblables qui, ajoutées ensemble, donneront celle-ci:
\[\begin{aligned}f(y_1,x_1)dx_1&+f(y_2,x_2)dx_2+\cdots+f(y_n,x_n)dx_n\\ &=[\varphi x_1+\varphi x_2+\varphi x_3+\cdots+\varphi x_n]da\\ &+[\varphi_1x_1+\varphi_1x_2+\varphi_1x_3+\cdots+\varphi_1x_n]da_1\\ &+[\varphi_2x_1+\varphi_2x_2+\varphi_2x_3+\cdots+\varphi_2x_n]da_2\\ &+\Dots,\end{aligned}\]
c'est-à-dire
\[f(y_1,x_1)dx_1+f(y_2,x_2)dx_2+\cdots+f(y_n,x_n)dx_n=Rda+R_1da_1+R_2da_2+\cdots,\]
où \(R\), \(R_1\), \(R_2\ldots\) sont, comme il est aisé de le voir, des fonctions rationnelles de \(a\), \(a_1\), \(a_2\ldots\).

Maintenant le premier membre de cette équation est une différentielle complète; le second membre est donc aussi immédiatement intégrable. En désignant donc
\[\int(Rda+R_1da_1+R_2da_2+\cdots)\]
par \(\varrho\), il est clair que \(\varrho\) est une fonction algébrique et logarithmique de \(a\), \(a_1\), \(a_2\ldots\).

On aura donc, en intégrant et désignant \(\int f(y,x)dx\) par \(\psi x\),
\[\psi x_1+\psi x_2+\psi x_3+\cdots+\psi x_n=C+\varrho. \tag{7}\]

Cette équation exprime, comme on le voit, une propriété de la fonction \(\psi x\), qui en général est transcendante.

\NFolio{II}{57}Les quantités \(x_1\), \(x_2\), \(x_3\ldots x_n\) étant des fonctions des variables indépendantes \(a\), \(a_1\), \(a_2\ldots\), il est clair qu'en supposant que le nombre de ces variables est \(\mu\), on peut regarder un nombre \(\mu\) des quantités \(x_1\), \(x_2\), \(x_3\ldots x_n\) comme indéterminées, et les \(n-\mu\) autres comme des fonctions de celles-ci. On peut trouver ces fonctions de la manière suivante.

Soient \(x_1\), \(x_2\), \(x_3\ldots x_\mu\) données, et faisons
\[p=(x-x_1)(x-x_2)(x-x_3)\ldots(x-x_\mu),\]
on aura, en divisant l'équation \(s=0\) par \(p\), une équation
\[s'=0,\]
dont les racines sont les quantités \(x_{\mu+1}\), \(x_{\mu+2},\ldots x_n\).

Dans cette équation les coefficiens contiendront les quantités \(a\), \(a_1\), \(a_2\ldots a_{\mu-1}\); il faut donc exprimer ces quantités au moyen des quantités \(x_1\), \(x_2\), \(x_3\ldots x_\mu\). Cela peut se faire de la manière la plus facile en mettant dans l'équation (2) au lieu de \(x\) successivement \(x_1\), \(x_2\), \(x_3\ldots x_\mu\). En effet, on obtiendra alors \(\mu\) équations linéaires en \(a\), \(a_1\), \(a_2\ldots a_{\mu-1}\) qui serviront à les déterminer. En substituant ensuite ces valeurs dans l'équation \(s'=0\), on aura une équation du degré \(n-\mu\), dont tous les coefficiens sont des fonctions des quantités \(x_1\), \(x_2\), \(x_3\ldots x_\mu\); par cette équation on peut donc déterminer les fonctions \(x_{\mu+1}\), \(x_{\mu+2}\ldots x_n\).

Il n'est pas difficile de se convaincre que, quel que soit le nombre \(\mu\), on peut toujours faire en sorte que \(n-\mu\) devienne indépendant de \(\mu\). Au moyen de l'équation (7) on peut donc exprimer la somme d'un nombre quelconque de fonctions de la forme \(\psi x\) par un nombre déterminé de fonctions de la même forme, savoir:
\[\psi x_1+\psi x_2+\cdots+\psi x_\mu=C+\varrho-(\psi z_1+\psi z_2+\psi z_3+\cdots+\psi z_\nu),\]
en faisant
\[x_{\mu+k}=z_k\quad\text{et}\quad n-\mu=\nu.\]

On peut déterminer la constante en donnant à chacune des quantités \(x_1\), \(x_2\ldots x_\mu\), une valeur particulière. Alors la formule devient
\[\begin{aligned}\psi x_1+\psi x_2+\cdots+\psi x_\mu=\varrho&+\psi x_1'+\psi x_2'+\cdots+\psi x_\mu'\\ -\varrho'&-\psi z_1-\psi z_2-\cdots-\psi z_\nu\\ &+\psi z_1'+\psi z_2'+\cdots+\psi z_\nu',\end{aligned} \tag{8}\]
en désignant par \(z_k'\) la valeur de \(z_k\) lorsqu'on donne aux variables \(x_1\), \(x_2,\ldots x_\mu\) les valeurs \(x_1'\), \(x_2'\ldots x_\mu'\).

\NFolio{II}{58}Dans le cas où \(\mu\) est plus grand que \(\nu\) on peut trouver une formule beaucoup plus simple. En effet supposons qu'on ait entre les quantités \(x_1\), \(x_2\ldots x_\mu\) les relations suivantes:
\[c_1=z_1,\quad c_2=z_2,\quad c_3=z_3,\ldots\quad c_\nu=z_\nu, \tag{9}\]
on aura aussi
\[\psi x_1+\psi x_2+\cdots+\psi x_\mu=c+\varrho,\]
ou bien
\[\psi x_1+\psi x_2+\cdots+\psi x_\mu=\varrho-\varrho'+\psi x_1'+\psi x_2'+\cdots+\psi x_\mu'.\]

Parmi les quantités \(x_1\), \(x_2\ldots x_\mu\), \(\mu-\nu\) sont des variables indépendantes, les autres sont des fonctions de celles-ci, déterminées par les équations (9). On peut donc faire
\[\psi x_{\nu+1}'=0,\quad\psi x_{\nu+2}'=0\ldots\psi x_\mu'=0, \tag{10}\]
et alors on aura
\[\psi x_1+\psi x_2+\cdots+\psi x_\mu=\varrho-\varrho'+\psi x_1'+\psi x_2'+\cdots+\psi x_\nu'. \tag{11}\]

Les quantités \(x_1\), \(x_2\), \(x_3\ldots x_\mu\) sont liées entre elles par les équations (9), mais comme ces équations contiennent \(\mu+\nu\) indéterminées, savoir
\[x_1,\quad x_2,\quad x_3\ldots x_\mu,\quad c_1,\quad c_2,\quad c_3\ldots c_\nu,\]
il est clair qu'on peut regarder les \(\mu\) quantités \(x_1\), \(x_2\), \(x_3\ldots x_\mu\) comme variables. Les quantités \(x_1'\), \(x_2'\), \(x_3'\ldots x_\nu'\) se déterminent par les équations (10). Pour cela soit
\[z_k=\varphi_k(x_1,x_2,x_3\ldots x_\mu),\]
on aura les équations
\[\begin{gathered}c_1=\varphi_1(x_1',x_2'\ldots x_\mu'),\quad c_2=\varphi_2(x_1',x_2'\ldots x_\mu'),\ldots c_\nu=\varphi_\nu(x_1',x_2'\ldots x_\mu')\\ c_1=\varphi_1(x_1,x_2\ldots x_\mu),\quad c_2=\varphi_2(x_1,x_2\ldots x_\mu),\ldots c_\nu=\varphi_\nu(x_1,x_2\ldots x_\mu).\end{gathered}\]
Or les équations (10) donnent
\[x_{\nu+1}'=\beta_1,\quad x_{\nu+2}'=\beta_2,\ldots x_\mu'=\beta_{\mu-\nu};\]
en substituant donc ces valeurs, on aura les \(\nu\) équations suivantes:
\[\left\{\begin{aligned}\varphi_1(x_1,x_2\ldots x_\mu)&=\varphi_1(x_1',x_2'\ldots x_\nu',\beta_1,\beta_2\ldots\beta_{\mu-\nu}),\\ \varphi_2(x_1,x_2\ldots x_\mu)&=\varphi_2(x_1',x_2'\ldots x_\nu',\beta_1,\beta_2\ldots\beta_{\mu-\nu}),\\ \varphi_3(x_1,x_2\ldots x_\mu)&=\varphi_3(x_1',x_2'\ldots x_\nu',\beta_1,\beta_2\ldots\beta_{\mu-\nu}),\\ &\Dots\\ \varphi_\nu(x_1,x_2\ldots x_\mu)&=\varphi_\nu(x_1',x_2'\ldots x_\nu',\beta_1,\beta_2\ldots\beta_{\mu-\nu}),\end{aligned}\right. \tag{12}\]
qui donnent les valeurs des quantités \(x_1'\), \(x_2'\), \(x_3'\ldots x_\nu'\).

\NFolio{II}{59}Ces équations sont très compliquées; il est plus simple d'employer la méthode suivante.

En supposant dans l'équation (7) \(n=\mu+\nu\) et \(x_{\mu+1}=c_1\), \(x_{\mu+2}=c_2,\ldots x_n=c_\nu\), cette équation deviendra
\[\psi x_1+\psi x_2+\cdots+\psi x_\mu=C+\varrho,\]
où les quantités \(x_1\), \(x_2\ldots x_\mu\) sont liées entre elles par les équations suivantes:
\[\theta x_1=0,\quad\theta x_2=0,\quad\theta x_3=0,\ldots\theta x_\mu=0, \tag{13}\]
\[\theta c_1=0,\quad\theta c_2=0,\quad\theta c_3=0,\ldots\theta c_\nu=0. \tag{14}\]

Cela posé, si l'on fait \(x_1=x_1'\), \(x_2=x_2',\ldots x_\nu=x_\nu'\), et \(x_{\nu+1}'=\beta_1\), \(x_{\nu+2}'=\beta_2,\ldots x_\mu'=\beta_{\mu-\nu}\), on aura
\[\begin{gathered}C=-\varrho'+\psi x_1'+\psi x_2'+\cdots+\psi x_\nu'\\ \psi x_1+\psi x_2+\cdots+\psi x_\mu=\varrho-\varrho'+\psi x_1'+\psi x_2'+\cdots+\psi x_\nu',\end{gathered}\]
où \(x_1'\), \(x_2'\ldots x_\nu'\) sont déterminés par les équations
\[\theta x_1'=0,\quad\theta x_2'=0,\quad\theta x_3'=0,\ldots\theta x_\nu'=0, \tag{15}\]
\[\theta\beta_1=0,\quad\theta\beta_2=0,\quad\theta\beta_3=0,\ldots\theta\beta_{\mu-\nu}=0, \tag{16}\]
\[\theta c_1=0,\quad\theta c_2=0,\quad\theta c_3=0,\ldots\theta c_\nu=0. \tag{17}\]

Désignons maintenant la fonction \(s\) par \(\theta_1x\), il est clair qu'on aura aussi
\[\theta_1x_k'=0,\quad\theta_1\beta_k=0,\quad\theta_1c_k=0,\]
pourvu que \(a\), \(a_1\), \(a_2\ldots a_{\mu-1}\) soient déterminés par les équations (16) et (17).

On aura donc
\[\begin{aligned}\theta_1x=&(x-x_1')(x-x_2')(x-x_3')\ldots(x-x_\nu')\\ &\times(x-\beta_1)(x-\beta_2)(x-\beta_3)\ldots(x-\beta_{\mu-\nu})\\ &\times(x-c_1)(x-c_2)(x-c_3)\ldots(x-c_\nu).\end{aligned}\]

En divisant l'équation \(\theta_1x=0\) par le produit
\[(x-\beta_1)(x-\beta_2)\ldots(x-\beta_{\mu-\nu})(x-c_1)(x-c_2)\ldots(x-c_\nu),\]
on aura une équation du degré \(\nu\) dont les différentes racines sont les quantités \(x_1'\), \(x_2'\ldots x_\nu'\).

Dans ce qui précède il faut remarquer que si plusieurs des quantités \(\beta_1\), \(\beta_2\) etc. sont égales, par exemple si
\[\beta_1=\beta_2=\ldots=\beta_k,\] \NFolio{II}{60}on aura, au lieu des équations
\[\theta_1\beta_1=0,\quad\theta_1\beta_2=0,\ldots\theta_1\beta_k=0,\]
celles-ci:
\[\theta_1\beta_1=0,\quad\theta_1'\beta_1=0,\quad\theta_1''\beta_1=0,\ldots\theta_1^{(k-1)}\beta_1=0.\]

La même chose a lieu, si quelques-unes des quantités \(x_1\), \(x_2\ldots x_\mu\) sont égales entre elles.

Ayant ainsi déterminé les quantités \(x_1'\), \(x_2'\), \(x_3'\ldots x_\nu'\) en fonction de \(c_1\), \(c_2\), \(c_3\ldots c_\nu\), il est clair qu'on peut regarder ces quantités comme des variables et déterminées par les équations (13) et (14). Les quantités \(x_1\), \(x_2\ldots x_\mu\) deviennent alors indépendantes et \(x_1'\), \(x_2'\ldots x_\mu'\) des fonctions de ces variables.

\Head{\emph{Application de la théorie précédente.}}
Je vais maintenant éclaircir la théorie précédente par plusieurs exemples. Soit
\[0=\alpha+\alpha_1y.\]
Dans ce cas on a \(m=1\), et par conséquent l'équation (2) devient
\[0=q=a+a_1x+a_2x^2+\cdots+a_{n-1}x^{n-1}+x^n=s, \tag{18}\]
d'où l'on tire en différentiant
\[ydx=\frac{da+xda_1+x^2da_2+\cdots+x^{n-1}da_{n-1}}{\frac{ds}{dx}}\cdot\frac{\alpha}{\alpha_1}. \tag{19}\]

En désignant donc \(\int ydx\) par \(\psi x\), l'équation (7) devient
\[\psi x_1+\psi x_2+\psi x_3+\cdots+\psi x_n=\varrho,\]
où
\[\left\{\begin{aligned}-d\varrho=&\left\{\frac{y_1}{\frac{ds_1}{dx_1}}+\frac{y_2}{\frac{ds_2}{dx_2}}+\frac{y_3}{\frac{ds_3}{dx_3}}+\cdots+\frac{y_n}{\frac{ds_n}{dx_n}}\right\}da\\ +&\left\{\frac{x_1y_1}{\frac{ds_1}{dx_1}}+\frac{x_2y_2}{\frac{ds_2}{dx_2}}+\cdots+\frac{x_ny_n}{\frac{ds_n}{dx_n}}\right\}da_1\\ +&\Dots\\ +&\left\{\frac{x_1^{n-1}y_1}{\frac{ds_1}{dx_1}}+\frac{x_2^{n-1}y_2}{\frac{ds_2}{dx_2}}+\cdots+\frac{x_n^{n-1}y_n}{\frac{ds_n}{dx_n}}\right\}da_{n-1}.\end{aligned}\right. \tag{20}\]

\NFolio{II}{61}Comme le nombre des variables \(x_1\), \(x_2\), \(x_3\ldots x_n\) et celui des quantités \(a\), \(a_1\), \(a_2\ldots a_{n-1}\) est le même, toutes les quantités \(x_1\), \(x_2\ldots x_n\) sont des variables indépendantes.

De l'équation que nous venons de trouver, on peut déduire deux formules qui seront d'une grande utilité dans ces recherches. Soit d'abord \(y=x^m\), on aura
\[\int ydx=\frac{x^{m+1}}{m+1}=\psi x.\]

La formule (20) deviendra donc
\[\begin{aligned}\frac{1}{m+1}(x_1^{m+1}&+x_2^{m+1}+\cdots+x_n^{m+1})\\ &=-\int(P_mda+P_{m+1}da_1+P_{m+2}da_2+\cdots+P_{m+n-1}da_{n-1}),\end{aligned} \tag{21}\]
en faisant pour abréger
\[P_m=\frac{x_1^m}{\frac{ds_1}{dx_1}}+\frac{x_2^m}{\frac{ds_2}{dx_2}}+\frac{x_3^m}{\frac{ds_3}{dx_3}}+\cdots+\frac{x_n^m}{\frac{ds_n}{dx_n}}. \tag{22}\]

Maintenant le premier membre de l'équation (21) peut s'exprimer par une fonction rationnelle et entière des quantités \(a\), \(a_1\), \(a_2\ldots a_{n-1}\). En désignant donc cette fonction par \(\frac{1}{m+1}Q_{m+1}\), il est clair qu'on aura
\[P_{m+k}=-\frac{1}{m+1}\frac{dQ_{m+1}}{da_k}.\]
En faisant \(m=0\), on aura
\[P_k=-\frac{dQ_1}{da_k}.\]

Or \(Q_1=x_1+x_2+x_3+\cdots+x_n=-a_{n-1}\). La fonction \(Q_1\) ne contient donc que la variable \(a_{n-1}\). On aura par conséquent
\[P_0=0,\quad P_1=0,\quad P_2=0,\ldots P_{n-2}=0,\quad P_{n-1}=1.\]

Soit maintenant \(y=\frac{1}{(x-\alpha)^m}\), on aura
\[\int ydx=-\frac{1}{m-1}\cdot\frac{1}{(x-\alpha)^{m-1}}=\psi x;\]
donc
\[\begin{aligned}&\frac{1}{m-1}\left(\frac{1}{(x_1-\alpha)^{m-1}}+\frac{1}{(x_2-\alpha)^{m-1}}+\cdots+\frac{1}{(x_n-\alpha)^{m-1}}\right)\\ &=\int(P_m^{(0)}da+P_m^{(1)}da_1+P_m^{(2)}da_2+\cdots+P_m^{(n-1)}da_{n-1}),\end{aligned}\]
en faisant pour abréger \NFolio{II}{62}\[P_m^{(k)}=\frac{x_1^k}{(x_1-\alpha)^m\frac{ds_1}{dx_1}}+\frac{x_2^k}{(x_2-\alpha)^m\frac{ds_2}{dx_2}}+\cdots+\frac{x_n^k}{(x_n-\alpha)^m\frac{ds_n}{dx_n}}.\]
Si l'on fait
\[\frac{1}{(x_1-\alpha)^{m-1}}+\frac{1}{(x_2-\alpha)^{m-1}}+\cdots+\frac{1}{(x_n-\alpha)^{m-1}}=Q_{m-1}',\]
on aura
\[P_m^{(k)}=\frac{1}{m-1}\cdot\frac{dQ_{m-1}'}{da_k}.\]

Si \(m=1\), cette équation devient illusoire; or dans ce cas on a
\[\int ydx=\log(x-\alpha),\]
donc si l'on fait
\[t=(x_1-\alpha)(x_2-\alpha)\ldots(x_n-\alpha)=(-1)^n(a+a_1\alpha+a_2\alpha^2+\cdots+a_{n-1}\alpha^{n-1}+\alpha^n),\]
on aura
\[P_1^{(k)}=-\frac{dt}{da_k}\cdot\frac{1}{t}=-\frac{\alpha^k}{a+a_1\alpha+a_2\alpha^2+\cdots+a_{n-1}\alpha^{n-1}+\alpha^n}.\]

Dans l'équation (20) la fonction \(\varrho\) est en général une fonction logarithmique et algébrique, mais on peut toujours établir entre les quantités \(x_1\), \(x_2\) etc. des relations telles que cette quantité devienne égale à zéro.

En effet soit
\[0=\delta+\delta_1x+\delta_2x^2+\cdots+\alpha_1(a+a_1x+a_2x^2+\cdots+a_{\mu-1}x^{\mu-1}+x^\mu)=s;\]
on aura en différentiant
\[0=\left(\frac{ds}{dx}\right)dx+\alpha_1(da+xda_1+x^2da_2+\cdots+x^{\mu-1}da_{\mu-1}),\]
donc
\[ydx=\frac{\alpha(da+xda_1+x^2da_2+\cdots+x^{\mu-1}da_{\mu-1})}{\frac{ds}{dx}},\]
et
\[\psi x_1+\psi x_2+\cdots+\psi x_n=\varrho,\]
\(\varrho\) étant en général une fonction entière, qui s'évanouit lorsque le degré de \(\alpha\) est moindre que celui de \(\alpha_1\). Dans ce cas on a donc
\[\psi x_1+\psi x_2+\cdots+\psi x_n=C. \tag{23}\]

Les quantités \(x_1\), \(x_2\), \(x_3\ldots x_n\) sont liées entre elles par les équations
\[a+a_1x_1+a_2x_1^2+\cdots+a_{\mu-1}x_1^{\mu-1}+x_1^\mu=\frac{fx_1}{\varphi x_1},\] \NFolio{II}{63}\[\begin{gathered}a+a_1x_2+a_2x_2^2+\cdots+a_{\mu-1}x_2^{\mu-1}+x_2^\mu=\frac{fx_2}{\varphi x_2},\\ \Dots\\ a+a_1x_n+a_2x_n^2+\cdots+a_{\mu-1}x_n^{\mu-1}+x_n^\mu=\frac{fx_n}{\varphi x_n},\end{gathered}\]
où l'on a fait pour abréger
\[\alpha_1=\varphi x,\quad\text{et}\quad-(\delta+\delta_1x+\delta_2x^2+\cdots+\delta_{n-1}x^{n-1})=fx.\]

En faisant dans l'équation (23) \(x_1=x_1'\), \(x_2=x_2'\) etc. on aura
\[\psi x_1+\psi x_2+\cdots+\psi x_n=\psi x_1'+\psi x_2'+\cdots+\psi x_n'.\]

Dans cette équation on peut regarder \(\delta\), \(\delta_1\) etc. comme des variables; par conséquent on peut regarder \(x_1\), \(x_2\), \(x_3\ldots\) comme des variables indépendantes, et faire en sorte que \(\psi x_n'=0\), \(\psi x_{n-1}'=0\ldots\psi x_{\mu+1}'=0\).

On aura donc la formule
\[\psi x_1+\psi x_2+\cdots+\psi x_n=\psi x_1'+\psi x_2'+\cdots+\psi x_\mu'. \tag{24}\]

Soit par exemple \(\alpha=1\), \(\alpha_1=x\), on aura \(\psi x=-\int\frac{dx}{x}=-\log x\),
\[\begin{gathered}0=\delta+ax+a_1x^2+\cdots+a_{\mu-1}x^\mu+x^{\mu+1},\\ \delta=(-1)^{\mu+1}x_1x_2x_3\ldots x_{\mu+1},\\ \delta=(-1)^{\mu+1}x_1'x_2'x_3'\ldots x_{\mu+1}';\end{gathered}\]
donc si l'on fait \(x_2'=x_3'=\cdots=x_{\mu+1}'=1\), on aura
\[x_1'=x_1x_2x_3\ldots x_{\mu+1};\]
par conséquent
\[\log x_1+\log x_2+\cdots+\log x_{\mu+1}=\log(x_1x_2x_3\ldots x_{\mu+1}),\]
comme on sait.

Soit maintenant \(\alpha=1\), \(\alpha_1=1+x^2\), on aura
\[\begin{gathered}\psi x=-\operatorname{arc\,tang}x,\\ 0=\delta+\delta_1x_1+(1+x_1^2)(a+x_1),\\ 0=\delta+\delta_1x_2+(1+x_2^2)(a+x_2),\\ 0=\delta+\delta_1x_3+(1+x_3^2)(a+x_3),\\ \operatorname{arc\,tang}x_1+\operatorname{arc\,tang}x_2+\operatorname{arc\,tang}x_3=C;\\ x_1x_2x_3=-\delta-a;\quad x_1+x_2+x_3=-a;\quad x_1x_2+x_1x_3+x_2x_3=\delta_1+1;\end{gathered}\]
donc \NFolio{II}{64}\[\left\{\begin{aligned}&x_1+x_2+x_3-x_1x_2x_3=\delta\\ &x_1x_2+x_1x_3+x_2x_3-1=\delta_1.\end{aligned}\right. \tag{25}\]

Soit pour déterminer \(C\), \(x_3=x_2'\), \(x_2=-x_2'\), \(x_1=x_1'\), on aura
\[C=\operatorname{arc\,tang}x_1',\quad x_1'+x_1'(x_2')^2=\delta,\quad 1+(x_2')^2=-\delta_1.\]
Des deux dernières équations on tire, en éliminant \(x_2'\),
\[-\frac{\delta}{\delta_1}=x_1';\]
or les équations (25) donnent
\[-\frac{\delta}{\delta_1}=\frac{x_1+x_2+x_3-x_1x_2x_3}{1-x_1x_2-x_1x_3-x_2x_3},\]
donc en substituant on aura
\[\operatorname{arc\,tang}x_1+\operatorname{arc\,tang}x_2+\operatorname{arc\,tang}x_3=\operatorname{arc\,tang}\frac{x_1+x_2+x_3-x_1x_2x_3}{1-x_1x_2-x_1x_3-x_2x_3}.\]

\ShortRule
Pour trouver la valeur de \(d\varrho\), il faut, selon ce qu'on a vu, exprimer en fonction de \(a\), \(a_1\)\Sic{M0360} \(a_2\ldots\) des fonctions symétriques de \(x_1\), \(x_2\ldots x_n\) de la forme
\[\frac{fx_1}{\frac{ds_1}{dx_1}}+\frac{fx_2}{\frac{ds_2}{dx_2}}+\cdots+\frac{fx_n}{\frac{ds_n}{dx_n}};\]
mais comme cela est en général très laborieux par les méthodes ordinaires, je vais développer quelques formules qui sont d'une grande utilité dans ces recherches, et qu'on peut déduire de la théorie précédente.

Soit, dans ce qui précède, \(y\) une fonction rationnelle \(fx\), on aura \(m=1\), et par conséquent
\[0=q=a+a_1x+a_2x^2+\cdots+a_nx^n=s=\varphi x,\]
d'où l'on tirera en différentiant
\[fx.dx=-\frac{da+xda_1+x^2da_2+\cdots+x^nda_n}{\varphi'x}fx\]
donc l'équation (20) deviendra \NFolio{II}{65}\[\begin{gathered}\int fx_1.dx_1+\int fx_2.dx_2+\int fx_3.dx_3+\cdots+\int fx_n.dx_n=\varrho,\quad\text{où}\\ \begin{aligned}-d\varrho=&da\left(\frac{fx_1}{\varphi'x_1}+\frac{fx_2}{\varphi'x_2}+\cdots+\frac{fx_n}{\varphi'x_n}\right)\\ +&da_1\left(\frac{x_1.fx_1}{\varphi'x_1}+\frac{x_2.fx_2}{\varphi'x_2}+\cdots+\frac{x_n.fx_n}{\varphi'x_n}\right)\\ +&\Dots\\ +&da_n\left(\frac{x_1^n.fx_1}{\varphi'x_1}+\frac{x_2^n.fx_2}{\varphi'x_2}+\cdots+\frac{x_n^n.fx_n}{\varphi'x_n}\right).\end{aligned}\end{gathered}\]

Cela posé, soit
\[\int fxdx=\psi x+\sum A\log(x-\delta),\]
on aura
\[\varrho=\psi x_1+\psi x_2+\cdots+\psi x_n+\sum A\log(x_1-\delta)(x_2-\delta)(x_3-\delta)\ldots(x_n-\delta).\]

La quantité \(\psi x_1+\psi x_2+\cdots+\psi x_n\) est une fonction symétrique de \(x_1\), \(x_2\), \(x_3\ldots x_n\); on peut donc exprimer cette fonction par une fonction rationnelle de \(a\), \(a_1\), \(a_2\ldots a_n\). Soit \(p\) cette fonction. La quantité \((x_1-\delta)(x_2-\delta)\ldots(x_n-\delta)\) est la même chose que \((-1)^n\frac{\varphi\delta}{a_n}\); on aura donc
\[\varrho=p+\sum A(\log\varphi\delta-\log a_n),\]
d'où l'on tire
\[\frac{d\varrho}{da_m}=\frac{dp}{da_m}+\sum A\left[\frac{1}{\varphi\delta}\cdot\frac{d\varphi\delta}{da_m}-\frac{1}{a_n}\cdot\frac{da_n}{da_m}\right];\]
on aura aussi
\[\frac{d\varrho}{da_m}=-\left(\frac{x_1^m.fx_1}{\varphi'x_1}+\frac{x_2^m.fx_2}{\varphi'x_2}+\cdots+\frac{x_n^m.fx_n}{\varphi'x_n}\right);\]
donc
\[Q_m=\frac{x_1^mfx_1}{\varphi'x_1}+\frac{x_2^mfx_2}{\varphi'x_2}+\cdots+\frac{x_n^mfx_n}{\varphi'x_n}=-\frac{dp}{da_m}-\sum A\left[\frac{1}{\varphi\delta}\cdot\frac{d\varphi\delta}{da_m}-\frac{1}{a_n}\cdot\frac{da_n}{da_m}\right];\]
or \(\frac{d\varphi\delta}{da_m}=\delta^m\), donc
\[\frac{x_1^mfx_1}{\varphi'x_1}+\frac{x_2^mfx_2}{\varphi'x_2}+\cdots+\frac{x_n^mfx_n}{\varphi'x_n}=-\frac{dp}{da_m}-\sum\frac{A\delta^m}{\varphi\delta}+\sum\frac{A}{a_n}(\frac{1}{2}\pm\frac{1}{2}). \tag{26}\]
Le signe \(+\) a lieu, si \(m=n\), et le signe \(-\), si \(m<n\).

Si l'on fait \(m=0\), on aura
\[\frac{fx_1}{\varphi'x_1}+\frac{fx_2}{\varphi'x_2}+\cdots+\frac{fx_n}{\varphi'x_n}=-\frac{dp}{da}-\sum\frac{A}{\varphi\delta}.\]

De l'équation (26) on tire aisément celle-ci
\[\frac{Fx_1.fx_1}{\varphi'x_1}+\frac{Fx_2.fx_2}{\varphi'x_2}+\frac{Fx_3.fx_3}{\varphi'x_3}+\cdots+\frac{Fx_n.fx_n}{\varphi'x_n} \tag{27}\] \NFolio{II}{66}\[=-\beta\frac{dp}{da}-\beta_1\frac{dp}{da_1}-\beta_2\frac{dp}{da_2}-\cdots-\beta_n\frac{dp}{da_n}-\sum\frac{A.F\delta}{\varphi\delta}+\frac{\beta_n}{a_n}\sum A,\]
où \(F(x)=\beta+\beta_1x+\beta_2x^2+\cdots+\beta_nx^n\).

En faisant \(fx=1\), on aura \(\psi x=x\), donc
\[p=x_1+x_2+x_3+\cdots+x_n=-\frac{a_{n-1}}{a_n},\quad A=0;\]
donc
\[\frac{Fx_1}{\varphi'x_1}+\frac{Fx_2}{\varphi'x_2}+\cdots+\frac{Fx_n}{\varphi'x_n}=\frac{\beta_{n-1}}{a_n}-\frac{\beta_na_{n-1}}{a_n^2}.\]

Il suit de là que
\[\frac{x_1^m}{\varphi'x_1}+\frac{x_2^m}{\varphi'x_2}+\cdots+\frac{x_n^m}{\varphi'x_n}=0, \tag{28}\]
si \(m\) est moindre que \(n-1\); que
\[\frac{x_1^{n-1}}{\varphi'x_1}+\frac{x_2^{n-1}}{\varphi'x_2}+\cdots+\frac{x_n^{n-1}}{\varphi'x_n}=\frac{1}{a_n}, \tag{29}\]
et que
\[\frac{x_1^n}{\varphi'x_1}+\frac{x_2^n}{\varphi'x_2}+\cdots+\frac{x_n^n}{\varphi'x_n}=-\frac{a_{n-1}}{a_n^2}. \tag{30}\]

Si l'on fait \(fx=\frac{1}{x-\delta}\), on aura \(p=0\), \(A=1\), donc
\[\frac{Fx_1}{(x_1-\delta)\varphi'x_1}+\frac{Fx_2}{(x_2-\delta)\varphi'x_2}+\cdots+\frac{Fx_n}{(x_n-\delta)\varphi'x_n}=\frac{\beta_n}{a_n}-\frac{F\delta}{\varphi\delta}. \tag{31}\]

De cette équation on déduira, en différentiant \(m\) fois de suite par rapport à \(\delta\),
\[\frac{Fx_1}{(x_1-\delta)^{m+1}\varphi'x_1}+\frac{Fx_2}{(x_2-\delta)^{m+1}\varphi'x_2}+\cdots+\frac{Fx_n}{(x_n-\delta)^{m+1}\varphi'x_n}=-\frac{1}{\Gamma(m+1)}\cdot\frac{d^m\left(\frac{F\delta}{\varphi\delta}\right)}{(d\delta)^m}, \tag{32}\]
ou bien, en développant le second membre de cette équation,
\[\left\{\begin{gathered}\frac{Fx_1}{(x_1-\delta)^{m+1}\varphi'x_1}+\frac{Fx_2}{(x_2-\delta)^{m+1}\varphi'x_2}+\cdots+\frac{Fx_n}{(x_n-\delta)^{m+1}\varphi'x_n}=\\ -\frac{1}{\Gamma(m+1)}\left\{\frac{d^m\left(\frac{1}{\varphi\delta}\right)}{d\delta^m}F\delta+m\frac{d^{m-1}\left(\frac{1}{\varphi\delta}\right)}{d\delta^{m-1}}\cdot\frac{dF\delta}{d\delta}+\cdots+\frac{m(m-1)\ldots(n+1)}{1.2.3\ldots(m-n)}\cdot\frac{d^nF\delta}{d\delta^n}\cdot\frac{d^{m-n}\left(\frac{1}{\varphi\delta}\right)}{d\delta^{m-n}}\right\}.\end{gathered}\right. \tag{33}\]

Par exemple, si \(m=1\), on aura
\[\frac{Fx_1}{(x_1-\delta)^2.\varphi'x_1}+\frac{Fx_2}{(x_2-\delta)^2.\varphi'x_2}+\cdots+\frac{Fx_n}{(x_n-\delta)^2.\varphi'x_n}=-\frac{F'\delta}{\varphi\delta}+\frac{F\delta.\varphi'\delta}{(\varphi\delta)^2}.\]

\ShortRule
\PaperStart{II-11}{2}{II, XI. Les fonctions génératrices et leurs déterminantes}{1}
\NFolio{II}{67}\PaperNo{XI.}
\PaperTitle{SUR LES FONCTIONS GÉNÉRATRICES ET LEURS DÉTERMINANTES.}
\ShortRule
Soit \(\varphi(x, y, z\ldots)\) une fonction quelconque de plusieurs variables \(x, y, z\ldots\), on peut toujours trouver une fonction \(f(u, v, p\ldots)\) telle que
\[\varphi(x, y, z\ldots)=\int e^{xu+yv+zp+\cdots}f(u, v, p\ldots)du dv dp.\tag{1}\]
Dans cette équation j'appellerai \(\varphi\) la fonction génératrice de \(f\), et \(f\) la déterminante de \(\varphi\), et je ferai usage des notations suivantes:
\[\left\{\begin{aligned}\varphi(x, y, z\ldots)&=\mathrm{fg} f(u, v, p\ldots)\\ f(u, v, p\ldots)&=\mathrm{D}\varphi(x, y, z\ldots).\end{aligned}\right.\tag{2}\]

Cela posé, considérons d'abord les fonctions d'une seule variable, et soit
\[\varphi x=\int e^{vx}fv.dv,\tag{3}\]
on aura
\[\begin{aligned}\varphi x&=\mathrm{fg}.fv,\\ fv&=\mathrm{D}\varphi x.\end{aligned}\tag{4}\]

Soit de même
\[\varphi_1x=\int e^{xv}f_1v.dv,\]
on aura
\[\varphi x+\varphi_1x=\int e^{xv}(fv+f_1v)dv,\]
donc
\[\mathrm{D}(\varphi x+\varphi_1x)=fv+f_1v;\] \NFolio{II}{68}or \(fv=\mathrm{D}\varphi x\), \(f_1v=\mathrm{D}\varphi_1x\), donc
\[\mathrm{D}(\varphi x+\varphi_1x)=\mathrm{D}\varphi x+\mathrm{D}\varphi_1x.\]

On aura en général
\[\mathrm{D}(\varphi x+\varphi_1x+\varphi_2x+\varphi_3x+\cdots)=\mathrm{D}\varphi x+\mathrm{D}\varphi_1x+\mathrm{D}\varphi_2x+\mathrm{D}\varphi_3x+\cdots,\tag{5}\]
donc aussi
\[\mathrm{fg}(fv+f_1v+f_2v+\cdots)=\mathrm{fg}fv+\mathrm{fg}f_1v+\mathrm{fg}f_2v+\cdots,\tag{6}\]
\[\left\{\begin{aligned}\mathrm{D}(a\varphi x)&=a\mathrm{D}\varphi x,\\ \mathrm{fg}(afv)&=a.\mathrm{fg}fv.\end{aligned}\right.\tag{7}\]

En mettant \(x+\alpha\) au lieu de \(x\), on aura
\[\varphi(x+\alpha)=\int e^{xv}e^{\alpha v}fv.dv,\]
donc
\[\left\{\begin{aligned}&\mathrm{D}\varphi(x+\alpha)=e^{\alpha v}\mathrm{D}\varphi x,\\ &\mathrm{fg}(e^{\alpha v}\mathrm{D}\varphi x)=\varphi(x+\alpha)=\mathrm{fg}(e^{\alpha v}fv).\end{aligned}\right.\tag{8}\]

En différentiant l'équation (3) on aura
\[\frac{d\varphi x}{dx}=\int e^{xv}vfv.dv,\]
donc
\[\left\{\begin{aligned}&\mathrm{D}\left(\frac{d\varphi x}{dx}\right)=vfv=v\mathrm{D}\varphi x,\\ &\mathrm{fg}(vfv)=\mathrm{fg}(v\mathrm{D}\varphi x)=\frac{d\varphi x}{dx}.\end{aligned}\right.\tag{9}\]
De la même manière on aura, en différentiant l'équation (3) \(n\) fois de suite,
\[\frac{d^n\varphi x}{dx^n}=\int e^{vx}v^nfv.dv,\]
donc
\[\left\{\begin{aligned}&\mathrm{D}\left(\frac{d^n\varphi x}{dx^n}\right)=v^n.fv=v^n.\mathrm{D}\varphi x,\\ &\mathrm{fg}(v^nfv)=\mathrm{fg}(v^n\mathrm{D}\varphi x)=\frac{d^n\varphi x}{dx^n}\end{aligned}\right.\tag{10}\]
De même:
\[\left\{\begin{aligned}&\mathrm{D}(\int^n\varphi xdx^n)=v^{-n}fv=v^{-n}\mathrm{D}\varphi x,\\ &\mathrm{fg}(v^{-n}fv)=\mathrm{fg}(v^{-n}\mathrm{D}\varphi x)=\int^n\varphi xdx^n.\end{aligned}\right.\tag{11}\]
En prenant la différence finie de l'équation (3) \(n\) fois de suite, on aura
\[\Delta_\alpha^n\varphi x=\int e^{vx}(e^{v\alpha}-1)^nfv.dv,\] \NFolio{II}{69}en désignant par \(\alpha\) la différence de \(x\); donc
\[\left\{\begin{aligned}&\mathrm{D}\Delta_\alpha^n\varphi x=(e^{v\alpha}-1)^nfv,\\ &\mathrm{fg}[(e^{v\alpha}-1)^nfv]=\Delta_\alpha^n\varphi x,\\ &\mathrm{D}\sum_\alpha^n(\varphi x)=(e^{v\alpha}-1)^{-n}fv,\\ &\mathrm{fg}[(e^{v\alpha}-1)^{-n}fv]=\sum_\alpha^n\varphi x,\end{aligned}\right.\tag{12}\]

On trouvera de la même manière
\[\left\{\begin{aligned}&\mathrm{D}[\Delta_\alpha^n\Delta_{\alpha'}^{n'}\Delta_{\alpha''}^{n''}\ldots d^m\varphi(x+\beta)]=e^{v\beta}v^m(e^{v\alpha}-1)^n(e^{v\alpha'}-1)^{n'}(e^{v\alpha''}-1)^{n''}\ldots fv,\\ &\mathrm{fg}[e^{v\beta}v^m(e^{v\alpha}-1)^n(e^{v\alpha'}-1)^{n'}(e^{v\alpha''}-1)^{n''}\ldots fv]=\Delta_\alpha^n\Delta_{\alpha'}^{n'}\Delta_{\alpha''}^{n''}\ldots d^m\varphi(x+\beta).\end{aligned}\right.\tag{13}\]

Soit en général
\[\delta(\varphi x)=A_{n,\alpha}\frac{d^n\varphi(x+\alpha)}{dx^n}+A_{n',\alpha'}\frac{d^{n'}\varphi(x+\alpha')}{dx^{n'}}+\cdots,\tag{14}\]
on aura
\[\delta(\varphi x)=\int e^{vx}fv(A_{n,\alpha}v^ne^{v\alpha}+A_{n',\alpha'}v^{n'}e^{v\alpha'}+\cdots)dv,\]
donc
\[\mathrm{D}(\delta\varphi x)=fv(A_{n,\alpha}v^ne^{v\alpha}+A_{n',\alpha'}v^{n'}e^{v\alpha'}+\cdots).\]
Soit
\[A_{n,\alpha}v^ne^{v\alpha}+A_{n',\alpha'}v^{n'}e^{v\alpha'}+\cdots=\psi v,\tag{15}\]
on aura
\[\mathrm{D}(\delta\varphi x)=\psi v.fv=\psi v.\mathrm{D}\varphi x,\tag{16}\]
Soit de même
\[\left\{\begin{aligned}&\mathrm{D}(\delta_1\varphi x)=\psi_1v.\mathrm{D}\varphi x,\\ &\mathrm{D}(\delta_2\varphi x)=\psi_2v.\mathrm{D}\varphi x,\\ &\Dots\\ &\mathrm{D}(\delta_\mu\varphi x)=\psi_\mu v.\mathrm{D}\varphi x,\end{aligned}\right.\tag{17}\]
on trouvera aisément
\[\begin{aligned}\mathrm{D}(\delta\delta_1\varphi x)&=\psi v.\psi_1v.fv,\\ \mathrm{D}(\delta\delta_1\delta_2\varphi x)&=\psi v.\psi_1v.\psi_2v.fv,\end{aligned}\]
et en général
\[\left\{\begin{aligned}&\mathrm{D}(\delta\delta_1\delta_2\ldots\delta_\mu\varphi x)=\psi v.\psi_1v.\psi_2v\ldots\psi_\mu v.fv,\\ &\mathrm{D}(\delta^n\varphi x)=(\psi v)^n.\mathrm{D}\varphi x,\\ &\mathrm{D}(\delta^n\delta_1^{n_1}\delta_2^{n_2}\ldots\delta_\mu^{n_\mu}\varphi x)=(\psi v)^n(\psi_1v)^{n_1}(\psi_2v)^{n_2}\ldots(\psi_\mu v)^{n_\mu}\mathrm{D}\varphi x,\\ &\mathrm{fg}[(\psi v)^n(\psi_1v)^{n_1}\ldots(\psi_\mu v)^{n_\mu}\mathrm{D}\varphi x]=\delta^n\delta_1^{n_1}\ldots\delta_\mu^{n_\mu}\varphi x.\end{aligned}\right.\tag{18}\]

\NFolio{II}{70}\Head{\emph{Application de la théorie précédente.}}
La théorie précédente des fonctions génératrices est très féconde pour le développement des fonctions en séries.

Supposons par exemple qu'on veuille développer \(\varphi(x+\alpha)\) suivant les coefficiens différentiels de \(\varphi x\). La déterminante de \(\varphi(x+\alpha)\) est \(e^{v\alpha}fv\), et celle de \(\frac{d^n\varphi x}{dx^n}\) sera \(v^nfv\). Il s'agit donc seulement de développer \(e^{v\alpha}\) en termes de la forme \(A_nv^n\); or on a
\[e^{v\alpha}=1+v\alpha+\frac{v^2}{1.2}\alpha^2+\frac{v^3}{1.2.3}\alpha^3+\cdots+\frac{v^n}{1.2.3\ldots n}\alpha^n+\cdots,\]
donc
\[e^{v\alpha}fv=fv+\alpha vfv+\frac{\alpha^2}{1.2}v^2fv+\frac{\alpha^3}{1.2.3}v^3fv+\cdots.\]
En prenant la fonction génératrice de chaque membre de cette équation, on aura, en remarquant que \(\mathrm{fg}(e^{v\alpha}fv)=\varphi(x+\alpha)\), et \(\mathrm{fg}(v^nfv)=\frac{d^n\varphi x}{dx^n}\),
\[\varphi(x+\alpha)=\varphi x+\alpha\frac{d\varphi x}{dx}+\frac{\alpha^2}{1.2}\cdot\frac{d^2\varphi x}{dx^2}+\cdots,\]
comme on sait.

Supposons en général qu'on ait une relation quelconque entre plusieurs fonctions de la forme \(\psi v\), \(\psi_1v,\ldots\) etc., composée de termes de la forme
\[A_{n,n_1,n_2\ldots n_\mu}(\psi v)^n(\psi v_1\Sic{M0362})^{n_1}\ldots(\psi v_\mu)^{n_\mu},\]
et désignons cette relation par
\[\sum A_{n,n_1,n_2\ldots n_\mu}(\psi v)^n(\psi v_1)^{n_1}\ldots(\psi v_\mu)^{n_\mu}=0.\tag{19}\]
En multipliant par \(fv\) et prenant la fonction génératrice, on aura
\[\sum A_{n,n_1,n_2\ldots n_\mu}\mathrm{fg}[fv.(\psi v)^n(\psi v_1)^{n_1}\ldots(\psi v_\mu)^{n_\mu}]=0;\]
c'est-à-dire
\[\sum A_{n,n_1,n_2\ldots n_\mu}\delta^n\delta_1^{n_1}\delta_2^{n_2}\ldots\delta_\mu^{n_\mu}\varphi x=0.\tag{20}\]
Cette équation exprimera une relation générale entre les différentes opérations indiquées par les lettres \(\delta,\penalty300 \delta_1,\penalty300 \delta_2,\ldots\).

\emph{Problème} I. Soit \(\delta\varphi x=\varphi(x+\alpha)+a\varphi x\), et proposons-nous de développer \(\delta^n\varphi x\) en termes de la forme \(A_m\varphi(x+m\alpha)\). La déterminante de \(\varphi(x+\alpha)\) étant \(e^{v\alpha}fv\), et celle de \(\varphi x\), \(fv\), il est clair que \NFolio{II}{71}\[\mathrm{D}\delta\varphi x=(e^{v\alpha}+a)fv,\]
donc
\[\mathrm{D}\delta^n\varphi x=(e^{v\alpha}+a)^nfv;\]
ayant de même \(\mathrm{D}\varphi(x+m\alpha)=e^{vm\alpha}fv\), il faut développer \((e^{v\alpha}+a)^n\) suivant les puissances de \(e^{v\alpha}\); or on a
\[(a+e^{v\alpha})^n=a^n+na^{n-1}e^{v\alpha}+\frac{n(n-1)}{2}a^{n-2}e^{2v\alpha}+\cdots,\]
donc
\[\delta^n\varphi x=a^n\varphi x+na^{n-1}\varphi(x+\alpha)+\frac{n(n-1)}{2}a^{n-2}\varphi(x+2\alpha)+\cdots;\]
on a aussi
\[(a+e^{v\alpha})^n=e^{nv\alpha}+nae^{(n-1)v\alpha}+\frac{n(n-1)}{2}a^2e^{(n-2)v\alpha}+\cdots,\]
donc
\[\delta^n\varphi x=\varphi(x+n\alpha)+na\varphi[x+(n-1)\alpha]+\frac{n(n-1)}{2}a^2\varphi[x+(n-2)\alpha]+\cdots\]
En faisant \(a=-1\), on a \(\delta^n\varphi x=\Delta_\alpha^n\varphi x\), donc
\[\Delta_\alpha^n\varphi x=\varphi(x+n\alpha)-n\varphi[x+(n-1)\alpha]+\frac{n(n-1)}{2}\varphi[x+(n-2)\alpha]-\cdots.\]

\emph{Problème} II. Soit \(\delta\varphi x=\varphi(x+\alpha)+a\varphi x\), \(\delta_1\varphi x=\varphi(x+\alpha_1)+a_1\varphi x\) et proposons-nous d'exprimer l'opération \(\delta_1^n\) par \(\delta^m\). On a
\[\mathrm{D}\delta^m\varphi x=(e^{v\alpha}+a)^mfv,\quad \mathrm{D}\delta_1^n\varphi x=(e^{v\alpha_1}+a_1)^nfv.\]
Il faut donc exprimer \((e^{v\alpha_1}+a_1)^n\) en termes de la forme \(A_m(e^{v\alpha}+a)^m\). Soit \(e^{v\alpha_1}+a_1=y\), \(e^{v\alpha}+a=z\), on aura
\[e^v=(y-a_1)^{\frac{1}{\alpha_1}}=(z-a)^{\frac{1}{\alpha}};\]
donc
\[\begin{aligned}y&=a_1+(z-a)^{\frac{\alpha_1}{\alpha}},\\ y^n&=\left(a_1+(z-a)^{\frac{\alpha_1}{\alpha}}\right)^n,\\ y^n&=\sum A_mz^m,\end{aligned}\]
donc
\[\delta_1^n\varphi x=\sum A_m\delta^m\varphi x.\]

Soit par exemple \(\alpha_1=\alpha\), on a
\[y^n=(a_1-a+z)^n=(a_1-a)^n+n(a_1-a)^{n-1}z+\cdots=z^n+n(a_1-a)z^{n-1}+\cdots,\]
donc
\[\delta_1^n\varphi x=(a_1-a)^n\varphi x+n(a_1-a)^{n-1}\delta\varphi x+\frac{n(n-1)}{2}(a_1-a)^{n-2}\delta^2\varphi x+\cdots,\] \NFolio{II}{72}\[\delta_1^n\varphi x=\delta^n\varphi x+n(a_1-a)\delta^{n-1}\varphi x+\frac{n(n-1)}{2}(a_1-a)^2\delta^{n-2}\varphi x+\cdots.\]
En faisant \(a_1=0\), on aura \(\delta_1^n\varphi x=\varphi(x+n\alpha)\), donc
\[\varphi(x+n\alpha)=\delta^n\varphi x-na\delta^{n-1}\varphi x+\frac{n(n-1)}{2}a^2\delta^{n-2}\varphi x-\cdots;\]
si \(a=-1\), on aura
\[\varphi(x+n\alpha)=\Delta_\alpha^n\varphi x+n\Delta_\alpha^{n-1}\varphi x+\frac{n(n-1)}{2}\Delta_\alpha^{n-2}\varphi x+\cdots.\]

\emph{Problème} III. Soit \(\delta\varphi x=\varphi(x+\alpha)-a\varphi x\) et \(\delta_1\varphi x=c\varphi x+k\frac{d\varphi x}{dx}\) et proposons-nous de déterminer \(\delta_1^m\)\Sic{M0364} par \(\delta\). On a
\[\mathrm{D}\delta_1\varphi x=(c+kv)fv,\]
donc
\[\mathrm{D}\delta_1^n\varphi x=(c+kv)^nfv;\]
or
\[\mathrm{D}\delta\varphi x=(e^{v\alpha}-a)fv;\]
il faut donc développer \((c+kv)^n\) suivant les puissances de \(e^{v\alpha}-a\). Soit \(c+kv=y\), \(e^{v\alpha}-a=z\), on aura
\[\begin{gathered}v=\frac{1}{\alpha}\log(z+a),\quad y=c+\frac{k}{\alpha}\log(z+a).\\ y=c+\frac{k}{\alpha}\log a+\frac{k}{\alpha}\left(\frac{z}{a}-\frac{1}{2}\frac{z^2}{a^2}+\frac{1}{3}\frac{z^3}{a^3}-\cdots\right),\\ y^n=\left[c+\frac{k}{\alpha}\log a+\frac{k}{\alpha}\left(\frac{z}{a}-\frac{1}{2}\frac{z^2}{a^2}+\frac{1}{3}\frac{z^3}{a^3}-\cdots\right)\right]^n=\sum A_mz^m,\end{gathered}\]
donc
\[\delta_1^n\varphi x=\sum A_m\delta^m\varphi x.\]

Soit \(c=0\), \(a=1\), \(k=1\), on aura \(\delta_1^n\varphi x=\frac{d^n\varphi x}{dx^n}\); donc
\[\frac{d^n\varphi x}{dx^n}=\sum A_m.\Delta_\alpha^m\varphi x,\]
où
\[\sum A_mz^m=\frac{1}{\alpha^n}(z-\frac{1}{2}z^2+\frac{1}{3}z^3-\cdots)^n;\]
en faisant \(n=1\), on aura
\[\frac{d\varphi x}{dx}=\frac{1}{\alpha}(\Delta\varphi x-\frac{1}{2}\Delta^2\varphi x+\frac{1}{3}\Delta^3\varphi x-\cdots).\]

\emph{Problème} IV. Développer la fonction \(\varphi(x+\alpha)\) en termes de la forme
\[\frac{d^n\varphi(x+n\beta)}{dx^n}.\] \NFolio{II}{73}On a \(\mathrm{D}\varphi(x+\alpha)=e^{\alpha v}fv\), et \(\mathrm{D}\frac{d^n\varphi(x+n\beta)}{dx^n}=e^{n\beta v}v^nfv\). Il s'agit donc de développer \(e^{\alpha v}\) suivant les puissances de \(ve^{\beta v}\). Or on a (\emph{Legendre} Exerc. de calc. int. t. 2, p. 234)
\[b^v=1+lb.vc^v+lb(lb-2lc)\frac{(v.c^v)^2}{2}+lb(lb-3lc)^2\frac{(v.c^v)^3}{2.3}+\cdots\]
Soit \(b=e^\alpha\), \(c=e^\beta\), on aura \(lb=\alpha\), \(lc=\beta\), donc
\[e^{\alpha v}=1+\alpha ve^{\beta v}+\alpha(\alpha-2\beta)\frac{v^2e^{2\beta v}}{2}+\alpha(\alpha-3\beta)^2\frac{v^3.e^{3\beta v}}{2.3}+\cdots,\]
donc
\[\begin{aligned}\varphi(x+\alpha)=\varphi x+\alpha\frac{d\varphi(x+\beta)}{dx}&+\frac{\alpha(\alpha-2\beta)}{2}\cdot\frac{d^2\varphi(x+2\beta)}{dx^2}+\frac{\alpha(\alpha-3\beta)^2}{2.3}\cdot\frac{d^3\varphi(x+3\beta)}{dx^3}+\cdots\\ &+\frac{\alpha(\alpha-n\beta)^{n-1}}{1.2.3\ldots n}\cdot\frac{d^n\varphi(x+n\beta)}{dx^n}+\cdots.\end{aligned}\]
En posant \(x=0\), et écrivant ensuite \(x\) au lieu de \(\alpha\), on aura
\[\varphi x=\varphi(0)+x\varphi'(\beta)+\frac{x(x-2\beta)}{2}\varphi''(2\beta)+\frac{x(x-3\beta)^2}{2.3}\varphi'''(3\beta)+\cdots.\]

Soit \(\varphi x=x^m\), on a \(\varphi(x+n\beta)=(x+n\beta)^m\), donc
\[\varphi^{(n)}(x+n\beta)=m(m-1)(m-2)\ldots(m-n+1)(x+n\beta)^{m-n},\]
et par suite
\[\begin{aligned}(x+\alpha)^m=x^m&+\frac{m}{1}\alpha(x+\beta)^{m-1}+\frac{m(m-1)}{2}\alpha(\alpha-2\beta)(x+2\beta)^{m-2}+\cdots\\ \cdots&+\frac{m(m-1)(m-2)\ldots(m-n+1)}{1.2.3\ldots n}\alpha(\alpha-n\beta)^{n-1}(x+n\beta)^{m-n}+\cdots\end{aligned}\]

Soit \(\varphi x=\log x\), on aura \(\varphi(x+n\beta)=\log(x+n\beta)\); donc
\[\varphi^{(n)}(x+n\beta)=\pm\frac{1.2.3\ldots(n-1)}{(x+n\beta)^n};\]
donc
\[\log(x+\alpha)=\log x+\frac{\alpha}{x+\beta}+\frac{1}{2}\cdot\frac{\alpha}{x+2\beta}\cdot\frac{2\beta-\alpha}{x+2\beta}+\frac{1}{3}\cdot\frac{\alpha}{x+3\beta}\cdot\left(\frac{3\beta-\alpha}{x+3\beta}\right)^2+\cdots.\]
Soit \(x=1\), on aura
\[\begin{aligned}\log(1+\alpha)&=\frac{\alpha}{1+\beta}+\frac{1}{2}\cdot\frac{\alpha}{1+2\beta}\cdot\frac{2\beta-\alpha}{1+2\beta}+\frac{1}{3}\cdot\frac{\alpha}{1+3\beta}\cdot\left(\frac{3\beta-\alpha}{1+3\beta}\right)^2+\cdots,\\ \log(1+\alpha)&=\frac{\alpha}{1+\beta}+\frac{1}{2}\cdot\frac{\alpha}{1+2\beta}\left(1-\frac{1+\alpha}{1+2\beta}\right)+\frac{1}{3}\cdot\frac{\alpha}{1+3\beta}\left(1-\frac{1+\alpha}{1+3\beta}\right)^2+\cdots.\end{aligned}\]
Soit \(\alpha=2\beta\), on aura
\[\log(1+2\beta)=\frac{2\beta}{1+\beta}+\frac{2}{3}\cdot\frac{\beta^3}{(1+3\beta)^3}+\frac{1}{4}\frac{2.2^3.\beta^4}{(1+4\beta)^4}+\cdots,\] \NFolio{II}{74}\[\log(3)=1+\frac{2}{3}(\frac{1}{4})^3+\frac{2}{4}\cdot\frac{1}{5}\cdot(\frac{2}{5})^3+\frac{2}{5}\cdot\frac{1}{6}\cdot(\frac{3}{6})^4+\frac{2}{6}\cdot\frac{1}{7}\cdot(\frac{4}{7})^5+\cdots+\frac{2}{n}\frac{1}{n+1}\left(\frac{n-2}{n+1}\right)^{n-1}+\cdots.\]

\emph{Problème} V. Développer \(\Delta_\alpha^n\varphi x\) suivant les puissances de \(n\). On a
\[\mathrm{D}\Delta_\alpha^n\varphi x=(e^{v\alpha}-1)^nfv;\]
donc
\[\mathrm{D}\Delta_\alpha^n\varphi x=fv\left(1+n\log(e^{v\alpha}-1)+\frac{n^2}{2}[\log(e^{v\alpha}-1)]^2+\cdots\right),\]
d'où l'on tire, en prenant la fonction génératrice,
\[\Delta_\alpha^n\varphi x=\varphi x+n\mathrm{fg}[\log(e^{v\alpha}-1)fv]+\frac{n^2}{2}\mathrm{fg}[(\log(e^{v\alpha}-1))^2fv]+\cdots.\]

Soit
\[\mathrm{fg}[\log(e^{v\alpha}-1)fv]=\delta\varphi x,\]
on aura
\[\mathrm{fg}[(\log(e^{v\alpha}-1))^nfv]=\delta^n\varphi x;\]
donc
\[\Delta_\alpha^n\varphi x=\varphi x+n\delta\varphi x+\frac{n^2}{2}\delta^2\varphi x+\frac{n^3}{2.3}\delta^3\varphi x+\cdots.\]
Pour déterminer \(\delta\varphi x\) il faut développer la quantité \(\log(e^{v\alpha}-1)\). On a
\[\log(e^{v\alpha}-1)=\log[e^{v\alpha}(1-e^{-v\alpha})]=v\alpha-e^{-v\alpha}-\frac{1}{2}e^{-2v\alpha}-\frac{1}{3}e^{-3v\alpha}-\cdots,\]
donc
\[\delta\varphi x=\alpha\frac{d\varphi x}{dx}-\varphi(x-\alpha)-\frac{1}{2}\varphi(x-2\alpha)-\frac{1}{3}\varphi(x-3\alpha)-\frac{1}{4}\varphi(x-4\alpha)-\cdots.\]
En différentiant cette expression par rapport à \(\alpha\), on aura
\[d(\delta\varphi x)=d\alpha\left(\frac{d\varphi x}{dx}+\varphi'(x-\alpha)+\varphi'(x-2\alpha)+\varphi'(x-3\alpha)+\cdots\right).\]
Soit
\[\varphi x+\varphi(x-\alpha)+\varphi(x-2\alpha)+\cdots=\delta_1\varphi x,\]
on aura
\[\mathrm{D}\varphi x+\mathrm{D}\varphi(x-\alpha)+\mathrm{D}\varphi(x-2\alpha)+\cdots=\mathrm{D}\delta_1\varphi x;\]
donc
\[(1+e^{-\alpha v}+e^{-2\alpha v}+\cdots)fv=\frac{fv}{1-e^{-\alpha v}}=\mathrm{D}\delta_1\varphi x;\]
donc
\[\mathrm{D}\delta_1\varphi x=\frac{e^{\alpha v}fv}{e^{\alpha v}-1}=[1+(e^{\alpha v}-1)^{-1}]fv;\]
donc
\[\delta_1\varphi x=\varphi x+\Delta_\alpha^{-1}\varphi x;\]
donc
\[\delta_1\varphi'x=\varphi'x+\Delta_\alpha^{-1}\varphi'x;\] \NFolio{II}{75}donc
\[\frac{d(\delta\varphi x)}{d\alpha}=\varphi'x+\sum_\alpha\varphi'x,\]
et
\[\delta\varphi x=\alpha\varphi'x+\int d\alpha\sum_\alpha\varphi'x.\]

Si l'on veut exprimer \(\delta\varphi x\) par \(\frac{d^n\varphi x}{dx^n}\), il faut développer \(\log(e^{v\alpha}-1)\) suivant les puissances de \(v\). On aura
\[e^{v\alpha}-1=v\alpha+\frac{v^2\alpha^2}{2}+\frac{v^3\alpha^3}{2.3}+\cdots,\]
donc en posant
\[\log\left(\alpha v+\frac{\alpha^2}{2}v^2+\cdots\right)=\log v+\log\alpha+\alpha A_1v+\alpha^2A_2v^2+\cdots,\]
on aura
\[\delta\varphi x=\mathrm{fg}(\log v.fv)+\log\alpha.\varphi x+\alpha A_1\varphi'x+\alpha^2A_2\varphi''x+\alpha^3A_3\varphi'''x+\cdots.\]

\emph{Problème} VI. Développer \(\frac{d^n\varphi x}{dx^n}\) suivant les puissances de \(n\). On a
\[\mathrm{D}\left(\frac{d^n\varphi x}{dx^n}\right)=v^nfv=fv\left(1+n\log v+\frac{n^2}{2}(\log v)^2+\cdots\right);\]
donc
\[\frac{d^n\varphi x}{dx^n}=\varphi x+n.\delta\varphi x+\frac{n^2}{2}\delta^2\varphi x+\frac{n^3}{2.3}\delta^3\varphi x+\cdots,\]
où
\[\mathrm{D}(\delta\varphi x)=\log v.fv;\]
or
\[\log v=-\log\left(1+\frac{1}{v}\right)+\log(1+v)=v-\frac{1}{v}-\frac{1}{2}\left(v^2-\frac{1}{v^2}\right)+\frac{1}{3}\left(v^3-\frac{1}{v^3}\right)+\cdots,\]
donc
\[\delta\varphi x=\left\{\begin{aligned}&\varphi'x-\frac{1}{2}\varphi''x+\frac{1}{3}\varphi'''x-\cdots\\ &-\int\varphi x.dx+\frac{1}{2}\int^2\varphi x.dx^2-\frac{1}{3}\int^3\varphi x.dx^3+\cdots\end{aligned}\right.\]

On peut exprimer \(\delta\varphi x\) de plusieurs autres manières. Soit par exemple
\[\log v=\log(1+v-1)=v-1-\frac{1}{2}(v-1)^2+\frac{1}{3}(v-1)^3-\cdots\]
on aura
\[\delta\varphi x=\delta_1\varphi x-\frac{1}{2}\delta_1^2\varphi x+\frac{1}{3}\delta_1^3\varphi x-\cdots,\]
où
\[\delta_1\varphi x=\varphi'x-\varphi x.\]

\emph{Problème} VII. Développer \(\frac{d^n(e^x\varphi x)}{dx^n}\) suivant les puissances de \(n\). On a \NFolio{II}{76}\[\frac{d^n(e^x\varphi x)}{dx^n}=e^x\left(\varphi x+n\varphi'x+\frac{n(n-1)}{2}\varphi''x+\cdots\right)=e^x\psi x;\]
donc
\[\begin{aligned}\mathrm{D}\psi x&=\left(1+nv+\frac{n(n-1)}{2}v^2+\cdots\right)fv=(1+v)^nfv,\\ \mathrm{D}\psi x&=fv\left(1+n\log(1+v)+\frac{n^2}{2}[\log(1+v)]^2+\cdots\right);\end{aligned}\]
donc
\[\psi x=\varphi x+n\delta\varphi x+\frac{n^2}{2}\delta^2\varphi x+\frac{n^3}{2.3}\delta^3\varphi x+\cdots,\]
donc
\[\frac{d^n(e^x\varphi x)}{dx^n}=e^x\left(\varphi x+n\delta\varphi x+\frac{n^2}{2}\delta^2\varphi x+\frac{n^3}{2.3}\delta^3\varphi x+\cdots\right),\]
où
\[\mathrm{D}\delta\varphi x=\log(1+v).fv=fv(v-\frac{1}{2}v^2+\frac{1}{3}v^3-\cdots);\]
donc
\[\delta\varphi x=\varphi'x-\frac{1}{2}\varphi''x+\frac{1}{3}\varphi'''x-\cdots.\]

\ShortRule
On a
\[\mathrm{D}\varphi(x+\alpha)=e^{\alpha v}fv;\]
donc
\[\mathrm{D}\varphi(x+\alpha\sqrt{-1})=e^{\alpha v\sqrt{-1}}fv\quad\text{et}\quad\mathrm{D}\varphi(x-\alpha\sqrt{-1})=e^{-\alpha v\sqrt{-1}}fv,\]
d'où l'on tire
\[\begin{aligned}\mathrm{D}\frac{\varphi(x+\alpha\sqrt{-1})+\varphi(x-\alpha\sqrt{-1})}{2}&=\cos\alpha v.fv,\\ \mathrm{D}\frac{\varphi(x+\alpha\sqrt{-1})-\varphi(x-\alpha\sqrt{-1})}{2\sqrt{-1}}&=\sin\alpha v.fv.\end{aligned}\]
Or on a, comme on sait,
\[\frac{1}{2}=\cos\alpha v-\cos2\alpha v+\cos3\alpha v-\cdots,\]
donc en multipliant par \(fv\) et prenant la fonction génératrice,
\[\begin{aligned}\frac{1}{2}\varphi x=&\frac{\varphi(x+\alpha\sqrt{-1})+\varphi(x-\alpha\sqrt{-1})}{2}-\frac{\varphi(x+2\alpha\sqrt{-1})+\varphi(x-2\alpha\sqrt{-1})}{2}\\ &+\frac{\varphi(x+3\alpha\sqrt{-1})+\varphi(x-3\alpha\sqrt{-1})}{2}-\frac{\varphi(x+4\alpha\sqrt{-1})+\varphi(x-4\alpha\sqrt{-1})}{2}\\ &+\text{etc.},\end{aligned}\] \NFolio{II}{77}ou bien
\[\begin{aligned}\varphi x=&\varphi(x+\alpha)+\varphi(x-\alpha)-\varphi(x+2\alpha)-\varphi(x-2\alpha)\\ &+\varphi(x+3\alpha)+\varphi(x-3\alpha)-\varphi(x+4\alpha)-\varphi(x-4\alpha)\\ &+\text{etc.}\end{aligned}\]

\ShortRule
Supposons qu'on ait
\[\psi v=\int f(v,t)dt,\tag{21}\]
et soit
\[\psi v.fv=\mathrm{D}\delta\varphi x,\]
on aura, d'après la définition de la déterminante,
\[\delta\varphi x=\int e^{vx}\psi v.fv.dv\]
c'est-à-dire
\[\delta\varphi x=\int e^{vx}fv.dv\int f(v,t)dt=\int dt\int e^{vx}fv.f(v,t)dv.\]

Cela posé, soit
\[fv.f(v,t)=\mathrm{D}\delta_1\varphi x,\]
on aura
\[\delta_1\varphi x=\int e^{vx}fv.f(v,t)dv,\]
donc
\[\delta\varphi x=\int dt.\delta_1\varphi x;\tag{22}\]
or on a \(\mathrm{D}\delta\varphi x=\int\mathrm{D}\delta_1\varphi x.dt\), donc
\[\mathrm{D}\int dt.\delta_1\varphi x=\int\mathrm{D}\delta_1\varphi x.dt,\quad\text{et}\quad\int dt.\mathrm{fg}[fv.f(v,t)]=\mathrm{fg}[\int dtfv.f(v,t)].\tag{23}\]
Ces équations peuvent servir à exprimer \(\delta\varphi x\) par une autre opération \(\delta_1\varphi x\) au moyen d'une intégrale définie.

On a par exemple
\[(e^{v\alpha}-1)^{-1}-(v\alpha)^{-1}+\frac{1}{2}=2\int_0^{\frac{1}{0}}\frac{dt.\sin(v\alpha t)}{e^{2\pi t}-1};\]
donc en prenant la fonction génératrice,
\[\sum_\alpha\varphi x-\frac{1}{\alpha}\int\varphi xdx+\frac{1}{2}\varphi x=2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})-\varphi(x-\alpha t\sqrt{-1})}{2\sqrt{-1}}.\] \NFolio{II}{78}On a
\[\int_{a'}^ae^{(1-\alpha v)t}dt=e^ae^{-a\alpha v}\frac{1}{1-\alpha v}-e^{a'}.e^{-a'\alpha v}\frac{1}{1-\alpha v},\]
c'est-à-dire
\[\begin{aligned}\int_{a'}^ae^te^{-\alpha vt}dt=&e^a(e^{-\alpha av}+\alpha ve^{-\alpha av}+\alpha^2v^2e^{-\alpha av}+\cdots)\\ &-e^{a'}(e^{-\alpha a'v}+\alpha ve^{-\alpha a'v}+\alpha^2v^2e^{-\alpha a'v}+\cdots).\end{aligned}\]
En multipliant par \(fv\), et prenant la fonction génératrice, on aura en remarquant que \(\mathrm{fg}(v^ne^{-\alpha av}fv)=\frac{d^n\varphi(x-\alpha a)}{dx^n}\), \(\mathrm{fg}(e^{-\alpha vt}fv)=\varphi(x-\alpha t)\),
\[\begin{aligned}&\int_{a'}^ae^t\varphi(x-\alpha t)dt\\ &=e^a[\varphi(x-\alpha a)+\alpha\varphi'(x-\alpha a)+\alpha^2\varphi''(x-\alpha a)+\alpha^3\varphi'''(x-\alpha a)+\cdots]\\ &-e^{a'}[\varphi(x-\alpha a')+\alpha\varphi'(x-\alpha a')+\alpha^2\varphi''(x-\alpha a')+\alpha^3\varphi'''(x-\alpha a')+\cdots];\end{aligned}\]
donc en faisant \(a=0\) et \(a'=-\frac{1}{0}\),
\[\varphi x+\alpha\varphi'x+\alpha^2\varphi''x+\alpha^3\varphi'''x+\cdots=\int_{-\frac{1}{0}}^0e^t\varphi(x-\alpha t)dt;\]
donc en différentiant par rapport à \(x\) et mettant \(-\alpha\) à la place de \(\alpha\),
\[\varphi'x-\alpha\varphi''x+\alpha^2\varphi'''x-\alpha^3\varphi''''x+\cdots=\int_{-\frac{1}{0}}^0e^t\varphi'(x+\alpha t)dt;\]
en multipliant par \(d\alpha\) et intégrant, on aura
\[\alpha\varphi'x-\frac{1}{2}\alpha^2\varphi''x+\frac{1}{3}\alpha^3\varphi'''x-\frac{1}{4}\alpha^4\varphi''''x+\cdots=C+\int_{-\frac{1}{0}}^0\frac{e^t\varphi(x+\alpha t)dt}{t}.\]
En faisant \(\alpha=0\), on aura \(C=-\int_{-\frac{1}{0}}^0\frac{e^tdt}{t}\varphi x\); donc
\[\alpha\varphi'x-\frac{1}{2}\alpha^2\varphi''x+\frac{1}{3}\alpha^3\varphi'''x-\frac{1}{4}\alpha^4\varphi''''x+\cdots=\int_{-\frac{1}{0}}^0\frac{e^tdt}{t}[\varphi(x+\alpha t)-\varphi x],\]
et lorsque \(\alpha=1\),
\[\varphi'x-\frac{1}{2}\varphi''x+\frac{1}{3}\varphi'''x-\cdots=\int_{-\frac{1}{0}}^0\frac{e^t.dt}{t}[\varphi(x+t)-\varphi x].\]

De là il suit qu'on aura
\[\frac{d^n(e^x\varphi x)}{dx^n}=e^x\left(\varphi x+n\delta\varphi x+\frac{n^2}{2}\delta^2\varphi x+\frac{n^3}{2.3}\delta^3\varphi x+\cdots\right),\]
\[\text{où}\quad\delta\varphi x=\int_{\frac{1}{0}}^0\frac{e^{-t}dt}{t}[\varphi(x-t)-\varphi x].\]

\NFolio{II}{79}On a
\[\frac{e^{\alpha av}}{\alpha v}-\frac{e^{\alpha a'v}}{\alpha v}=\int_{a'}^ae^{\alpha vt}dt,\]
donc en prenant la fonction génératrice,
\[\int\varphi(x+\alpha a)dx-\int\varphi(x+\alpha a')dx=\alpha\int_{a'}^a\varphi(x+\alpha t)dt.\]

On a (\emph{Legendre} Exerc. de calc. int. t. II, \Go{fr-f-II-176}{p. 176})
\[\int_0^{\frac{1}{0}}\frac{dt.\cos(\alpha vt)}{1+t^2}=\frac{\pi}{2}e^{-\alpha v},\]
donc
\[\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})+\varphi(x-\alpha t\sqrt{-1})}{2}=\frac{\pi}{2}\varphi(x\pm\alpha).\]
Soit par exemple \(\varphi x=\frac{1}{x}\), on aura
\[\int_0^{\frac{1}{0}}\frac{dt}{(1+t^2)(\alpha^2t^2+x^2)}=\frac{\pi}{2}\cdot\frac{1}{x(x\pm\alpha)}.\]
En effet,
\[\int_0^{\frac{1}{0}}\frac{dt}{(1+t^2)(\alpha^2t^2+x^2)}=\frac{1}{x^2-\alpha^2}\left(\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}-\int_0^{\frac{1}{0}}\frac{\alpha^2dt}{x^2+\alpha^2t^2}\right)=\frac{\pi}{2}\cdot\frac{1}{x(x+\alpha)}.\]

Soit \(\varphi x=\frac{1}{x^n}\), on aura, en faisant \(\alpha t=z\sin\varphi\), \(x=z\cos\varphi\),
\[\frac{\varphi(x+\alpha t\sqrt{-1})+\varphi(x-\alpha t\sqrt{-1})}{2}=z^{-n}\cos n\varphi,\]
or \(z=\sqrt{x^2+\alpha^2t^2}\), \(\varphi=\operatorname{arc\,tang}\frac{\alpha t}{x}\), donc
\[\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}\cdot\frac{\cos\left(n.\operatorname{arc\,tang}\frac{\alpha t}{x}\right)}{(x^2+\alpha^2t^2)^{\frac{n}{2}}}=\frac{\pi}{2}\cdot\frac{1}{(x+\alpha)^n}.\]
Soit par exemple \(n=\frac{1}{2}\), on aura \(\cos\frac{1}{2}\varphi=\sqrt{\frac{1+\cos\varphi}{2}}=\sqrt{\frac{1}{2}\left(1+\frac{x}{\sqrt{x^2+\alpha^2t^2}}\right)}\); donc
\[\frac{\cos n\varphi}{z^n}=\frac{\cos\frac{1}{2}\varphi}{z^{\frac{1}{2}}}=\frac{\sqrt{\frac{1}{2}(x+\sqrt{x^2+\alpha^2t^2})}}{\sqrt{x^2+\alpha^2t^2}};\]
donc
\[\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}\cdot\frac{\sqrt{x+\sqrt{x^2+\alpha^2t^2}}}{\sqrt{x^2+\alpha^2t^2}}=\frac{\pi}{\sqrt{2}}\cdot\frac{1}{\sqrt{x+\alpha}}.\]

\NFolio{II}{80}On a \(z=\frac{x}{\cos\varphi}=\frac{\alpha t}{\sin\varphi}\), donc \(t=\frac{x}{\alpha}\operatorname{tang}\varphi\); on tire de là
\[\begin{aligned}\frac{dt}{1+t^2}&=\frac{\alpha xd\varphi}{\alpha^2\cos^2\varphi+x^2\sin^2\varphi},\\ z^{-n}\cos n\varphi&=\frac{(\cos\varphi)^n}{x^n}\cos n\varphi;\end{aligned}\]
donc
\[\frac{dt}{1+t^2}z^{-n}\cos n\varphi=\frac{\alpha}{x^{n-1}}\cdot\frac{(\cos\varphi)^n\cos n\varphi.d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi};\]
donc
\[\frac{\pi}{2}\cdot\frac{x^{n-1}}{\alpha(x+\alpha)^n}=\int_0^{\frac{\pi}{2}}\frac{(\cos\varphi)^n\cos n\varphi.d\varphi}{(x\sin\varphi)^2+(\alpha\cos\varphi)^2}.\]
Soit \(\alpha=x\), on aura
\[\frac{\pi}{2^{n+1}}=\int_0^{\frac{\pi}{2}}(\cos\varphi)^n\cos n\varphi.d\varphi.\]

On trouve encore chez M. \emph{Legendre} les deux intégrales suivantes:
\[\begin{aligned}\int_0^{\frac{1}{0}}\frac{dt.\sin at}{t(1+t^2)}&=\frac{\pi}{2}(1-e^{-a}),\\ \int_0^{\frac{1}{0}}\frac{tdt.\sin at}{1+t^2}&=\frac{\pi}{2}e^{-a};\end{aligned}\]
donc on aura, en faisant \(a=\alpha v\) et prenant la fonction génératrice,
\[\begin{aligned}\int_0^{\frac{1}{0}}\frac{dt}{t(1+t^2)}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})-\varphi(x-\alpha t\sqrt{-1})}{2\sqrt{-1}}&=\frac{\pi}{2}[\varphi x-\varphi(x\pm\alpha)]\\ \int_0^{\frac{1}{0}}\frac{tdt}{1+t^2}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})-\varphi(x-\alpha t\sqrt{-1})}{2\sqrt{-1}}&=\frac{\pi}{2}\varphi(x\pm\alpha).\end{aligned}\]
En ajoutant, on aura une troisième formule,
\[\int_0^{\frac{1}{0}}\frac{dt}{t}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})-\varphi(x-\alpha t\sqrt{-1})}{2\sqrt{-1}}=\frac{\pi}{2}\varphi x,\]
ou bien en faisant \(\alpha=1\):
\[\int_0^{\frac{1}{0}}\frac{dt}{t}\cdot\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}=\frac{\pi}{2}\varphi x.\]

Soit par exemple \(\varphi x=\frac{1}{x^n}\), \(t=x.\operatorname{tang}\varphi\), on aura \NFolio{II}{81}\[\begin{gathered}\frac{dt}{t}=\frac{d\varphi}{\cos\varphi.\sin\varphi},\\ \frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}=-\left(\frac{\cos\varphi}{x}\right)^n\sin n\varphi,\\ \int_0^{\frac{\pi}{2}}\frac{d\varphi}{\sin\varphi}(\cos\varphi)^{n-1}\sin n\varphi=\frac{\pi}{2}.\end{gathered}\]

\PaperStart{II-12}{2}{II, XII. Sur quelques intégrales définies}{1}
\NFolio{II}{82}\PaperNo{XII.}
\PaperTitle{SUR QUELQUES INTÉGRALES DÉFINIES.}
\ShortRule
On a vu précédemment que
\[\int_0^{\frac{\pi}{2}}\frac{(\cos\varphi)^n\cos n\varphi.d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi}=\frac{\pi}{2}\cdot\frac{x^{n-1}}{\alpha(x+\alpha)^n};\]
or
\[\begin{gathered}(\cos\varphi)^n=1+n\log\cos\varphi+\frac{n^2}{2}(\log\cos\varphi)^2+\cdots,\\ \cos n\varphi=1-\frac{n^2}{2}\varphi^2+\frac{n^4}{2.3.4}\varphi^4-\cdots,\end{gathered}\]
donc
\[\begin{aligned}(\cos\varphi)^n\cos n\varphi=1&+n\log\cos\varphi+\frac{n^2}{2}[(\log\cos\varphi)^2-\varphi^2]\\ &+\frac{n^3}{2.3}[(\log\cos\varphi)^3-3\varphi^2\log\cos\varphi]+\cdots+\frac{n^m}{\Gamma(m+1)}A_m+\cdots,\end{aligned}\]
où l'on a, en faisant pour abréger \(\log\cos\varphi=t\),
\[\frac{A_m}{\Gamma(m+1)}=\frac{t_m\Sic{M0367}}{\Gamma(m+1)}-\frac{t^{m-2}\varphi^2}{\Gamma(3)\Gamma(m-1)}+\frac{t^{m-4}\varphi^4}{\Gamma(5)\Gamma(m-3)}-\frac{t^{m-6}\varphi^6}{\Gamma(7)\Gamma(m-5)}+\cdots.\]
Or \(\frac{x^n}{(x+\alpha)^n}=1+n\log\frac{x}{x+\alpha}+\frac{n^2}{2}\left(\log\frac{x}{x+\alpha}\right)^2+\cdots\), donc on aura
\[\frac{\pi}{2}\cdot\frac{1}{x\alpha}\left(\log\frac{x}{x+\alpha}\right)^m=\int_0^{\frac{\pi}{2}}\frac{A_md\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi}.\] \NFolio{II}{83}Ainsi l'on aura
\[\begin{aligned}\frac{\pi}{2}\cdot\frac{1}{x\alpha}&=\int_0^{\frac{\pi}{2}}\frac{d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi},\\ \frac{\pi}{2}\cdot\frac{1}{x\alpha}\log\frac{x}{x+\alpha}&=\int_0^{\frac{\pi}{2}}\frac{\log\cos\varphi.d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi},\\ \frac{\pi}{2}\cdot\frac{1}{x\alpha}\left(\log\frac{x}{x+\alpha}\right)^2&=\int_0^{\frac{\pi}{2}}\frac{[(\log\cos\varphi)^2-\varphi^2]d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi}.\end{aligned}\]

En faisant \(x=\alpha\) on aura
\[\frac{\pi}{2}(\log\frac{1}{2})^m=\int_0^{\frac{\pi}{2}}A_md\varphi;\]
par exemple
\[\frac{\pi}{2}\log\frac{1}{2}=\int_0^{\frac{\pi}{2}}d\varphi.\log\cos\varphi.\]

Soit \(\cos\varphi=y\), on aura \(d\varphi=-\frac{dy}{\sqrt{1-y^2}}\), donc
\[\frac{\pi}{2}\log2=\int_1^0\frac{\log y.dy}{\sqrt{1-y^2}}.\]
En effet on a
\[\int_0^1\frac{x^{p-1}dx\log\frac{1}{x}}{\sqrt[n]{(1-x^n)^{n-q}}}=\int_0^1\frac{x^{p-1}dx}{\sqrt[n]{(1-x^n)^{n-q}}}\cdot\int_0^1\frac{(x^{p-1}-x^{p+q-1})dx}{1-x^n},\]
donc
\[\int_0^1\frac{\log\frac{1}{y}dy}{\sqrt{1-y^2}}=\int_0^1\frac{dy}{\sqrt{1-y^2}}\cdot\int_0^1\frac{1-y}{1-y^2}dy;\]
or
\[\int_0^1\frac{dy}{\sqrt{1-y^2}}=\frac{\pi}{2},\quad\text{et}\quad\int_0^1\frac{1-y}{1-y^2}dy=\log2.\]

\NFolio{II}{84}On a
\[\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})+\varphi(x-\alpha t\sqrt{-1})}{2}=\frac{\pi}{2}\varphi(x+\alpha).\]
Soit \(\varphi x=(\log x)^n\), on aura
\[\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}\cdot\frac{[\log(x+\alpha t\sqrt{-1})]^n+[\log(x-\alpha t\sqrt{-1})]^n}{2}=\frac{\pi}{2}[\log(x+\alpha)]^n.\]
Or on a
\[\begin{aligned}\log(x+\alpha t\sqrt{-1})&=\log x+\log\left(1+\frac{\alpha}{x}t\sqrt{-1}\right)\\ &=\log x+\frac{\log\left(1+\frac{\alpha}{x}t\sqrt{-1}\right)-\log\left(1-\frac{\alpha}{x}t\sqrt{-1}\right)}{2}+\frac{1}{2}\log\left(1+\frac{\alpha^2}{x^2}t^2\right)\\ &=\log x+\frac{1}{2}\log\left(1+\frac{\alpha^2}{x^2}t^2\right)+\sqrt{-1}.\operatorname{arc\,tang}\left(\frac{\alpha t}{x}\right)\\ &=\frac{1}{2}\log(x^2+\alpha^2t^2)+\sqrt{-1}.\operatorname{arc\,tang}\left(\frac{\alpha t}{x}\right).\end{aligned}\]

Soit \(\frac{\alpha t}{x}=\operatorname{tang}\varphi\), on aura
\[\begin{gathered}\log(x+\alpha t\sqrt{-1})=\log x-\log\cos\varphi+\varphi\sqrt{-1}\\ \frac{dt}{1+t^2}=\frac{\alpha x.d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi};\end{gathered}\]
donc
\[\int_0^{\frac{\pi}{2}}\frac{d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi}\cdot\frac{\left(\log\frac{x}{\cos\varphi}+\varphi\sqrt{-1}\right)^n+\left(\log\frac{x}{\cos\varphi}-\varphi\sqrt{-1}\right)^n}{2}=\frac{\pi}{2x\alpha}[\log(x+\alpha)]^n.\]
En faisant \(x=\alpha=1\), on aura
\[\int_0^{\frac{\pi}{2}}d\varphi\left[\left(\log\frac{1}{\cos\varphi}-\varphi\sqrt{-1}\right)^n+\left(\log\frac{1}{\cos\varphi}+\varphi\sqrt{-1}\right)^n\right]=\pi(\log2)^n.\]

On a aussi en général, en faisant \(t=\operatorname{tang}u\),
\[\int_0^{\frac{\pi}{2}}du[\varphi(x+\alpha\sqrt{-1}\operatorname{tang}u)+\varphi(x-\alpha\sqrt{-1}\operatorname{tang}u)]=\pi\varphi(x+\alpha);\]
donc en faisant \(x=\alpha=1\), on aura
\[\int_0^{\frac{\pi}{2}}du[\varphi(1+\sqrt{-1}\operatorname{tang}u)+\varphi(1-\sqrt{-1}\operatorname{tang}u)]=\pi\varphi(2).\]

\NFolio{II}{85}Soit \(\varphi x=\frac{x^m}{1+\alpha x^n}\), on aura
\[\begin{aligned}\varphi(1+\sqrt{-1}\operatorname{tang}u)&=\frac{(1+\sqrt{-1}\operatorname{tang}u)^m}{1+\alpha(1+\sqrt{-1}\operatorname{tang}u)^n}=\frac{(\cos mu+\sqrt{-1}\sin mu)(\cos u)^{n-m}}{(\cos u)^n+\alpha\cos nu+\alpha\sqrt{-1}\sin nu}\\ &=\frac{(\cos u)^{n-m}}{[(\cos u)^n+\alpha\cos nu]^2+\alpha^2\sin^2nu}[(\cos u)^n\cos mu+\alpha\cos(m-n)u\\ &\quad+\sqrt{-1}((\cos u)^n\sin mu+\alpha\sin(m-n)u)];\end{aligned}\]
on tire de là
\[\int_0^{\frac{\pi}{2}}\frac{(\cos u)^{n-m}[\cos mu(\cos u)^n+\alpha\cos(n-m)u]}{(\cos u)^{2n}+2\alpha\cos nu(\cos u)^n+\alpha^2}du=\frac{\pi}{2}\cdot\frac{2^m}{1+\alpha2^n}.\]
Soit \(m=0\), on aura
\[\int_0^{\frac{\pi}{2}}\frac{(\cos u)^n[(\cos u)^n+\alpha\cos nu]du}{(\cos u)^{2n}+2\alpha\cos nu(\cos u)^n+\alpha^2}=\frac{\pi}{2}\cdot\frac{1}{1+\alpha2^n}.\]
Soit \(m=n\), on aura
\[\int_0^{\frac{\pi}{2}}\frac{\cos nu(\cos u)^n+\alpha}{(\cos u)^{2n}+2\alpha\cos nu(\cos u)^n+\alpha^2}du=\frac{\pi}{2}\cdot\frac{2^n}{1+\alpha2^n}.\]
Si par exemple \(n=1\), on aura
\[\frac{\pi}{1+2\alpha}=\int_0^{\frac{\pi}{2}}\frac{(\cos u)^2+\alpha}{(\cos u)^2(1+2\alpha)+\alpha^2}du=\int_0^1\frac{y^2+\alpha}{y^2(1+2\alpha)+\alpha^2}\cdot\frac{dy}{\sqrt{1-y^2}}.\]

Reprenons la formule
\[\frac{\pi}{2}\cdot\frac{1}{2^n}=\int_0^{\frac{\pi}{2}}(\cos\varphi)^n\cos n\varphi.d\varphi.\]
Soit \(n=\frac{m}{n}\), on aura
\[\frac{\pi}{2}\frac{1}{2^{\frac{m}{n}}}=\int_0^{\frac{\pi}{2}}(\cos\varphi)^{\frac{m}{n}}\cos\frac{m}{n}\varphi.d\varphi.\]
Soit \(\frac{\varphi}{n}=\theta\), on aura
\[\frac{\pi}{2n}\cdot\frac{1}{2^{\frac{m}{n}}}=\int_0^{\frac{\pi}{2n}}(\cos n\theta)^{\frac{m}{n}}\cos m\theta.d\theta;\]
or
\[\cos n\theta=(\cos\theta)^n-\frac{n(n-1)}{2}(\cos\theta)^{n-2}\sin^2\theta+\frac{n(n-1)(n-2)(n-3)}{2.3.4}(\cos\theta)^{n-4}\sin^4\theta-\cdots,\] \NFolio{II}{86}donc en faisant \(\cos\theta=y\), \(d\theta=-\frac{dy}{\sqrt{1-y^2}}\),
\[\frac{\pi}{2n}\cdot\frac{1}{2^{\frac{m}{n}}}=-\int_1^{\cos\frac{\pi}{2n}}\sqrt[n]{(\psi y)^m}fy\frac{dy}{\sqrt{1-y^2}},\]
où
\[\begin{aligned}\psi y&=y^n-\frac{n(n-1)}{2}y^{n-2}(1-y^2)+\frac{n(n-1)(n-2)(n-3)}{2.3.4}y^{n-4}(1-y^2)^2-\cdots,\\ fy&=y^m-\frac{m(m-1)}{2}y^{m-2}(1-y^2)+\frac{m(m-1)(m-2)(m-3)}{2.3.4}y^{m-4}(1-y^2)^2-\cdots,\end{aligned}\]
Soit par exemple \(m=1\), \(n=4\), on aura
\[\frac{\pi}{8}\cdot\frac{1}{\sqrt[4]{2}}=-\int_1^{\cos\frac{\pi}{8}}\sqrt[4]{1-8y^2+8y^4}\frac{ydy}{\sqrt{1-y^2}}.\]
Si l'on fait \(y^2=1-z^2\), on trouvera
\[\frac{\pi}{8}\cdot\frac{1}{\sqrt[4]{2}}=\int_0^{\sin\frac{\pi}{8}}dz\sqrt[4]{1-8z^2+8z^4}.\]

\PaperStart{II-13}{2}{II, XIII. Théorie des transcendantes elliptiques}{1}
\NFolio{II}{87}\PaperNo{XIII.}
\PaperTitle{THÉORIE DES TRANSCENDANTES ELLIPTIQUES.}
\ShortRule
\Head{\SecMark{II-13-s3}{CHAPITRE I. Réduction de l'intégrale /√(α+βx+γx²+x³+x⁴) par des fonctions algébriques.}CHAPITRE I.}
\Head{\emph{Réduction de l'intégrale \(\int\frac{Pdx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}}\) par des fonctions algébriques.}}
\ShortRule
1. Pour plus de simplicité je désigne le radical par \(\sqrt{R}\), on a donc à considérer l'integrale\Sic{M0370}
\[\int\frac{Pdx}{\sqrt{R}},\]
\(P\) désignant une fonction algébrique rationnelle de \(x\). On peut, comme on sait, décomposer \(P\) en plusieurs termes de la forme
\[Ax^m\quad\text{et}\quad\frac{A}{(x-a)^m},\]
\(m\) étant un nombre entier quelconque. L'intégrale proposée \(\int\frac{Pdx}{\sqrt{R}}\) est donc immédiatement décomposable en plusieurs autres intégrales de la forme
\[\int\frac{x^mdx}{\sqrt{R}}\quad\text{et}\quad\int\frac{dx}{(x-a)^m.\sqrt{R}}.\]

Cherchons les réductions qu'on peut faire avec ces deux intégrales, en les considérant d'abord séparément, et puis ensemble.

\NFolio{II}{88}\Head{\emph{Réduction de l'intégrale \(\int\frac{x^m dx}{\sqrt{R}}\).}}
2. Pour trouver la réduction générale dont cette intégrale est susceptible au moyen de fonctions algébriques, il s'agit de trouver la fonction algébrique la plus générale, dont la différentielle puisse se décomposer en termes de la forme \(\frac{Ax^mdx}{\sqrt{R}}\); car après avoir intégré la différentielle ainsi décomposée, il est clair qu'on obtiendra la relation la plus générale qu'on puisse obtenir entre les intégrales de la forme \(\int\frac{x^mdx}{\sqrt{R}}\).

Or on sait par le calcul différentiel qu'en différentiant une fonction qui contient des radicaux, ces mêmes radicaux se trouvent aussi dans la différentielle; il est donc impossible que la fonction cherchée puisse contenir d'autres radicaux que \(\sqrt{R}\); elle est donc de la forme \(f(x,\sqrt{R})\), \(f\) désignant une fonction algébrique rationnelle de \(x\) et de \(\sqrt{R}\). Une telle fonction est, comme on sait, toujours réductible à la forme \(Q'+Q\sqrt{R}\), \(Q'\) et \(Q\) désignant deux fonctions rationnelles de \(x\). Or il est clair qu'on peut faire abstraction du premier terme \(Q'\), puisque sa différentielle ne contient que des quantités rationnelles; on a donc
\[f(x,\sqrt{R})=Q\sqrt{R}.\]

En différentiant \(Q\sqrt{R}\), on voit au premier coup d'oeil que la différentielle contiendra nécessairement des termes de la forme \(\frac{A.dx}{(x-a)^m\sqrt{R}}\) si \(Q\) est fractionnaire; car supposons que \(Q\) contienne un terme \(\frac{1}{(x-a)^m}\), on aura, en différentiant \(\frac{\sqrt{R}}{(x-a)^m}\),
\[d\left(\frac{\sqrt{R}}{(x-a)^m}\right)=\left\{\frac{\frac{1}{2}.\frac{dR}{dx}}{(x-a)^m}-\frac{mR}{(x-a)^{m+1}}\right\}.\frac{dx}{\sqrt{R}}.\]
Or, quel que soit \(m\), il est impossible que le coefficient de \(\frac{dx}{\sqrt{R}}\) dans l'expression précédente puisse devenir entier, à moins que \(R\) ne contienne deux ou plusieurs facteurs égaux; mais ce cas doit être exclu, puisqu'alors l'intégrale proposée serait de la forme \(\int\frac{Pdx}{\sqrt{\alpha+\beta x+\gamma x^2}}\); donc, comme la différentielle ne \NFolio{II}{89}doit contenir que des termes de la forme \(\frac{Ax^mdx}{\sqrt{R}}\), il faut que \(Q\) soit une fonction algébrique entière de \(x\); on a donc
\[Q=f(0)+f(1)x+f(2)x^2+\cdots+f(n)x^n.\]

3. Différentions maintenant la fonction trouvée \(Q\sqrt{R}\). On obtiendra d'abord
\[d(Q\sqrt{R})=dQ.\sqrt{R}+\frac{1}{2}.\frac{QdR}{\sqrt{R}},\]
donc
\[\begin{gathered}d(Q\sqrt{R})=\frac{RdQ+\frac{1}{2}QdR}{dx}.\frac{dx}{\sqrt{R}}=S\frac{dx}{\sqrt{R}},\\ \text{où}\quad S=R\frac{dQ}{dx}+\frac{1}{2}Q\frac{dR}{dx}.\end{gathered}\]

On a
\[\begin{gathered}R=\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4,\\ Q=f(0)+f(1)x+f(2)x^2+\cdots+f(n)x^n,\end{gathered}\]
donc en différentiant
\[\begin{aligned}\frac{dR}{dx}&=\beta+2\gamma x+3\delta x^2+4\varepsilon x^3,\\ \frac{dQ}{dx}&=f(1)+2f(2)x+3f(3)x^2+\cdots+nf(n)x^{n-1}.\end{aligned}\]
En substituant ces valeurs dans l'expression de \(S\), on obtiendra
\[\begin{aligned}S=&(\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4)[f(1)+2f(2)x+\cdots+nf(n)x^{n-1}]\\ &+\frac{1}{2}(\beta+2\gamma x+3\delta x^2+4\varepsilon x^3)[f(0)+f(1)x+\cdots+f(n)x^n].\end{aligned}\]
Soit
\[S=\varphi(0)+\varphi(1)x+\cdots+\varphi(m-1)x^{m-1}+\varphi(m)x^m.\]
On obtiendra, en développant et comparant les coefficiens, l'équation générale
\[\begin{aligned}&\varphi(p)=(p+1)f(p+1).\alpha+pf(p).\beta+(p-1)f(p-1).\gamma+(p-2)f(p-2).\delta\\ &+(p-3)f(p-3).\varepsilon+\frac{1}{2}f(p).\beta+f(p-1).\gamma+\frac{3}{2}f(p-2).\delta+2f(p-3).\varepsilon,\end{aligned}\]
c'est-à-dire
\[\left\{\begin{aligned}\varphi(p)=&(p+1)f(p+1).\alpha+(p+\frac{1}{2})f(p).\beta+pf(p-1).\gamma\\ &+(p-\frac{1}{2})f(p-2).\delta+(p-1)f(p-3).\varepsilon.\end{aligned}\right.\tag{a}\] \NFolio{II}{90}En faisant successivement \(p=0,1,2,3\ldots m\), on obtiendra toutes les équations qui résultent de l'égalité des deux valeurs de \(S\).

Quant à la valeur de \(n\), on trouvera \(n+3=m\), donc
\[n=m-3.\]

4. De l'équation \(d(Q\sqrt{R})=S\frac{dx}{\sqrt{R}}\), on tire en intégrant
\[Q\sqrt{R}=\int S\frac{dx}{\sqrt{R}};\]
et en substituant les valeurs de \(Q\) et de \(S\),
\[\left\{\begin{aligned}&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\cdots+\varphi(m-1)\int\frac{x^{m-1}.dx}{\sqrt{R}}+\varphi(m)\int\frac{x^mdx}{\sqrt{R}}\\ &=\sqrt{R}[f(0)+f(1).x+f(2).x^2+\cdots+f(m-3).x^{m-3}].\end{aligned}\right.\tag{b}\]

Cette équation contient la relation la plus générale qu'on puisse trouver par des fonctions algébriques entre plusieurs intégrales de la forme \(\int\frac{x^mdx}{\sqrt{R}}\), et c'est de cette équation qu'il faut tirer toutes les réductions dont les intégrales de cette forme sont susceptibles. Le premier membre de cette équation est en même temps l'intégrale la plus générale de la forme \(\int\frac{Pdx}{\sqrt{R}}\), \(P\) désignant une fonction entière de \(x\), qui est intégrable par des fonctions algébriques.

5. Considérons maintenant l'équation (b). Comme la fonction multipliée par \(\sqrt{R}\) du second membre doit être entière, il faut que \(m\) soit égal ou plus grand que 3. Il suit de là qu'il est impossible de trouver une relation entre les intégrales \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\), et que par conséquent ces trois intégrales sont irréductibles entre elles par des fonctions algébriques. Si au contraire \(m\) est égal ou supérieur à 3, on voit qu'il est toujours possible de réduire l'intégrale \(\int\frac{x^mdx}{\sqrt{R}}\) à des intégrales de la même forme dans lesquelles \(m\) est moindre; et il est évident que les seules intégrales irréductibles sont les trois suivantes
\[\int\frac{dx}{\sqrt{R}},\quad\int\frac{xdx}{\sqrt{R}},\quad\int\frac{x^2dx}{\sqrt{R}}.\] \NFolio{II}{91}Ces intégrales sont donc les seules fonctions transcendantes contenues dans l'intégrale \(\int\frac{Pdx}{\sqrt{R}}\), \(P\) étant une fonction entière.

6. Pour réduire l'intégrale \(\int\frac{x^mdx}{\sqrt{R}}\), faisons dans l'équation (b), \(\varphi(m)=-1\), nous aurons
\[\begin{aligned}\int\frac{x^mdx}{\sqrt{R}}=&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\cdots+\varphi(m-1)\int\frac{x^{m-1}dx}{\sqrt{R}}\\ &-\sqrt{R}[f(0)+f(1)x+f(2)x^2+\cdots+f(m-3)x^{m-3}].\end{aligned}\]
D'après ce qui précède on peut faire
\[\varphi(m-1)=\varphi(m-2)=\cdots=\varphi(3)=0,\]
on a donc
\[\left\{\begin{aligned}\int\frac{x^mdx}{\sqrt{R}}=&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ &-\sqrt{R}[f(0)+f(1)x+f(2)x^2+\cdots+f(m-3)x^{m-3}].\end{aligned}\right.\tag{c}\]
Il reste à déterminer les coefficiens
\[\varphi(0),\varphi(1),\varphi(2),f(0),f(1),f(2)\ldots f(m-3).\]
Pour cela faisons dans l'équation (a) \(p=0\), \(p=1,\ldots p=m\), on obtiendra les équations suivantes, au nombre de \(m+1\):
\[\begin{aligned}\varphi(0)&=f(1).\alpha+\frac{1}{2}f(0).\beta,\\ \varphi(1)&=2f(2).\alpha+\frac{3}{2}f(1).\beta+f(0).\gamma,\\ \varphi(2)&=3f(3).\alpha+\frac{5}{2}f(2).\beta+2f(1).\gamma+\frac{3}{2}f(0).\delta,\\ 0&=4f(4).\alpha+\frac{7}{2}f(3).\beta+3f(2).\gamma+\frac{5}{2}f(1).\delta+2f(0).\varepsilon,\\ 0&=5f(5).\alpha+\frac{9}{2}f(4).\beta+4f(3).\gamma+\frac{7}{2}f(2).\delta+3f(1).\varepsilon,\\ &\Dots\\ 0&=(m-3)f(m-3).\alpha+(m-\frac{7}{2})f(m-4).\beta+(m-4)f(m-5).\gamma\\ &\quad+(m-\frac{9}{2})f(m-6).\delta+(m-5)f(m-7).\varepsilon,\\ 0&=(m-\frac{5}{2})f(m-3).\beta+(m-3)f(m-4).\gamma+(m-\frac{7}{2})f(m-5).\delta+(m-4)f(m-6).\varepsilon,\\ 0&=(m-2)f(m-3).\gamma+(m-\frac{5}{2})f(m-4).\delta+(m-3)f(m-5).\varepsilon,\\ 0&=(m-\frac{3}{2})f(m-3).\delta+(m-2)f(m-4).\varepsilon,\\ -1&=(m-1)f(m-3).\varepsilon,\end{aligned}\]
en remarquant que \(\varphi(m)=-1\), \(\varphi(3)=\varphi(4)=\cdots=\varphi(m-1)=0\).

\NFolio{II}{92}Au moyen des \(m-2\) dernières équations on peut déterminer les \(m-2\) quantités \(f(0)\), \(f(1),\ldots f(m-3)\), et les trois premières serviront ensuite à déterminer \(\varphi(0)\), \(\varphi(1)\), \(\varphi(2)\). En éliminant on trouvera
\[\begin{aligned}f(m-3)&=-\frac{1}{m-1}.\frac{1}{\varepsilon},\\ f(m-4)&=\frac{(m-\frac{3}{2})}{(m-1)(m-2)}.\frac{\delta}{\varepsilon^2},\\ f(m-5)&=\frac{(m-2)}{(m-1)(m-3)}.\frac{\gamma}{\varepsilon^2}-\frac{(m-\frac{3}{2})(m-\frac{5}{2})}{(m-1)(m-2)(m-3)}.\frac{\delta^2}{\varepsilon^3},\\ f(m-6)&=\frac{(m-\frac{5}{2})}{(m-1)(m-4)}.\frac{\beta}{\varepsilon^2}-\frac{(m-\frac{3}{2})(m-3)}{(m-1)(m-2)(m-4)}.\frac{\delta\gamma}{\varepsilon^3}-\frac{(m-2)(m-\frac{7}{2})}{(m-1)(m-3)(m-4)}.\frac{\delta\gamma}{\varepsilon^3}\\ &+\frac{(m-\frac{3}{2})(m-\frac{5}{2})(m-\frac{7}{2})}{(m-1)(m-2)(m-3)(m-4)}.\frac{\delta^3}{\varepsilon^4},\\ f(m-7)&=\frac{(m-3)}{(m-1)(m-5)}.\frac{\alpha}{\varepsilon^2}-\frac{(m-\frac{3}{2})(m-\frac{7}{2})}{(m-1)(m-2)(m-5)}.\frac{\beta\delta}{\varepsilon^3}-\frac{(m-\frac{5}{2})(m-\frac{9}{2})}{(m-1)(m-4)(m-5)}.\frac{\beta\delta}{\varepsilon^3}\\ &-\frac{(m-2)(m-4)}{(m-1)(m-3)(m-5)}.\frac{\gamma^2}{\varepsilon^3}+\frac{(m-\frac{3}{2})(m-\frac{5}{2})(m-4)}{(m-1)(m-2)(m-3)(m-5)}.\frac{\gamma\delta^2}{\varepsilon^4}\\ &+\frac{(m-\frac{3}{2})(m-3)(m-\frac{9}{2})}{(m-1)(m-2)(m-4)(m-5)}.\frac{\gamma\delta^2}{\varepsilon^4}+\frac{(m-2)(m-\frac{7}{2})(m-\frac{9}{2})}{(m-1)(m-3)(m-4)(m-5)}.\frac{\gamma\delta^2}{\varepsilon^4}\\ &-\frac{(m-\frac{3}{2})(m-\frac{5}{2})(m-\frac{7}{2})(m-\frac{9}{2})}{(m-1)(m-2)(m-3)(m-4)(m-5)}.\frac{\delta^4}{\varepsilon^5}.\end{aligned}\]

7. Pour exprimer en général le coefficient \(f(m-p)\), faisons \(\varepsilon=\varepsilon^{(0)}\), \(\delta=\varepsilon^{(1)}\), \(\gamma=\varepsilon^{(2)}\), \(\beta=\varepsilon^{(3)}\), \(\alpha=\varepsilon^{(4)}\). Cela posé, on peut aisément se convaincre que \(f(m-p)\) est composé de termes de la forme
\[\begin{gathered}(-1)^{n+1}.\frac{\left(m-\frac{k+1}{2}\right)\left(m-\frac{k'+k}{2}\right)\cdots\left(m-\frac{k^{(n)}+k^{(n-1)}}{2}\right)\left(m-\frac{k^{(n)}+p-2}{2}\right)}{(m-1)(m-k)(m-k')\ldots(m-k^{(n-1)})(m-k^{(n)})(m-p+2)}\\ \times\frac{\varepsilon^{(k-1)}.\varepsilon^{(k'-k)}.\varepsilon^{(k''-k')}\ldots\varepsilon^{(k^{(n)}-k^{(n-1)})}.\varepsilon^{(p-k^{(n)}-2)}}{\varepsilon^{n+3}},\end{gathered}\]
où les quantités \(k\), \(k'\), \(k''\), etc. \(p-2\) suivent l'ordre de leur grandeur, de manière que \(k'>k\), \(k''>k'\), etc. \(p-2>k^{(n)}\).

En donnant avec cette restriction toutes les valeurs entières aux quantités \(k\), \(k'\), \(k''\) etc. \(k^{(n)}\), et à \(n\) toutes les valeurs entières depuis le plus grand nombre entier compris dans \(\frac{p}{4}-2\) jusqu'à \(p-5\), et en remarquant que chaque dénominateur aura \(n+3\) facteurs binomes, on obtiendra tous les termes dont \(f(m-p)\) est composé. On a donc \NFolio{II}{93}\[\left\{\begin{gathered}f(m-p)=\sum\frac{(-1)^{n+1}}{\varepsilon^{n+3}}.\frac{\left(m-\frac{k+1}{2}\right)\left(m-\frac{k'+k}{2}\right)\cdots\left(m-\frac{k^{(n)}+k^{(n-1)}}{2}\right)\left(m-\frac{k^{(n)}+p-2}{2}\right)}{(m-1)(m-k)(m-k')\ldots(m-k^{(n)})(m-p+2)}\\ \times\varepsilon^{(k-1)}.\varepsilon^{(k'-k)}.\varepsilon^{(k''-k')}\ldots\varepsilon^{(p-k^{(n)}-2)}.\end{gathered}\right.\tag{d}\]
Ayant ainsi trouvé les quantités \(f(0)\), \(f(1)\), \(f(2)\ldots f(m-3)\), on a ensuite
\[\left\{\begin{aligned}\varphi(0)&=\alpha.f(1)+\frac{1}{2}\beta.f(0),\\ \varphi(1)&=2\alpha.f(2)+\frac{3}{2}\beta.f(1)+\gamma.f(0),\\ \varphi(2)&=3\alpha.f(3)+\frac{5}{2}\beta.f(2)+2\gamma.f(1)+\frac{3}{2}\delta.f(0).\end{aligned}\right.\tag{e}\]

8. Appliquons ce qui précède à un exemple, et proposons-nous de réduire l'intégrale
\[\int\frac{x^4dx}{\sqrt{R}}.\]
On a \(m=4\), \(n=m-3=1\), donc
\[\begin{gathered}\int\frac{x^4dx}{\sqrt{R}}=\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ -\sqrt{R}[f(0)+f(1).x].\end{gathered}\]
Par les équations précédentes on a, en faisant \(m=4\),
\[f(1)=-\frac{1}{3\varepsilon},\quad f(0)=\frac{5\delta}{12\varepsilon^2},\quad f(2)=f(3)=\text{etc.}=0.\]
En substituant ces valeurs dans les équations (e), on aura
\[\begin{aligned}\varphi(0)&=\frac{5}{24}.\frac{\beta\delta}{\varepsilon^2}-\frac{1}{3}.\frac{\alpha}{\varepsilon},\\ \varphi(1)&=\frac{5}{12}.\frac{\gamma\delta}{\varepsilon^2}-\frac{1}{2}.\frac{\beta}{\varepsilon},\\ \varphi(2)&=\frac{5}{8}.\frac{\delta^2}{\varepsilon^2}-\frac{2}{3}.\frac{\gamma}{\varepsilon}.\end{aligned}\]
En substituant ces valeurs, on aura
\[\begin{aligned}\int\frac{x^4dx}{\sqrt{R}}=&\left(\frac{5}{24}.\frac{\beta\delta}{\varepsilon^2}-\frac{1}{3}.\frac{\alpha}{\varepsilon}\right)\int\frac{dx}{\sqrt{R}}\\ &+\left(\frac{5}{12}.\frac{\gamma\delta}{\varepsilon^2}-\frac{1}{2}.\frac{\beta}{\varepsilon}\right)\int\frac{xdx}{\sqrt{R}}\\ &+\left(\frac{5}{8}.\frac{\delta^2}{\varepsilon^2}-\frac{2}{3}.\frac{\gamma}{\varepsilon}\right)\int\frac{x^2dx}{\sqrt{R}}\\ &-\left(\frac{5}{12}.\frac{\delta}{\varepsilon^2}-\frac{1}{3}.\frac{1}{\varepsilon}x\right)\sqrt{R}.\end{aligned}\]

\NFolio{II}{94}9. Dans le cas où \(\beta=\gamma=\delta=0\), la valeur de \(f(m-p)\) se simplifie beaucoup, et se réduit à un seul terme. En effet, comme \(\varepsilon^{(1)}=\varepsilon^{(2)}=\varepsilon^{(3)}=0\), \(\varepsilon^{(4)}=\alpha\), il est clair que tous les termes s'évanouiront dans l'expression de \(f(m-p)\), excepté ceux dans lesquels on a \(k-1=k'-k=k''-k'=\cdots=p-2-k^{(n)}=4\). On a donc \(k=5\), \(k'=9\), \(k''=13,\ldots k^{(n)}=4n+5\), \(p=4n+11\), d'où \(n=\frac{p-11}{4}\). Chacune de ces quantités \(n\), \(k\), \(k',\ldots k^{(n)}\) n'a donc qu'une seule valeur, d'où il suit que \(f(m-p)\) ne contient qu'un seul terme. De plus comme on a trouvé \(p=4n+11\), il est clair que toutes les quantités \(f(m-p)\) s'évanouiront, excepté celles de la forme \(f(m-4n-11)\), dont la valeur est
\[(-1)^{n+1}\frac{(m-3)(m-7)(m-11)\ldots(m-4n-7)}{(m-1)(m-5)(m-9)\ldots(m-4n-9)}.\frac{\alpha^{n+2}}{\varepsilon^{n+3}},\]
ou bien en mettant \(n-3\) au lieu de \(n\),
\[f(m-4n+1)=(-1)^n\frac{(m-3)(m-7)(m-11)\ldots(m-4n+5)}{(m-1)(m-5)(m-9)\ldots(m-4n+3)}.\frac{\alpha^{n-1}}{\varepsilon^n}.\]
Pour déterminer \(\varphi(0)\), \(\varphi(1)\), \(\varphi(2)\), il faut distinguer quatre cas:
\[\text{1) si}\quad m=4r,\quad\text{2) si}\quad m=4r+1,\quad\text{3) si}\quad m=4r+2,\quad\text{4) si}\quad m=4r+3.\]
Dans le premier cas on a
\[f(4r-4n+1)=(-1)^n\frac{(4r-3)(4r-7)\ldots(4r-4n+5)}{(4r-1)(4r-5)\ldots(4r-4n+3)}.\frac{\alpha^{n-1}}{\varepsilon^n}.\]
En faisant \(n=r\), on a
\[\begin{gathered}f(1)=(-1)^r\frac{5.9.13\ldots(4r-3)}{3.7.11\ldots(4r-1)}.\frac{\alpha^{r-1}}{\varepsilon^r},\\ \varphi(0)=\alpha.f(1),\quad\varphi(1)=\varphi(2)=0.\end{gathered}\]
Dans le second cas on a
\[f(4r-4n+2)=(-1)^n\frac{(4r-2)(4r-6)\ldots(4r-4n+6)}{4r(4r-4)\ldots(4r-4n+4)}.\frac{\alpha^{n-1}}{\varepsilon^n}.\]
En faisant \(n=r\), on a
\[\begin{gathered}f(2)=(-1)^r\frac{6.10.14\ldots(4r-2)}{4.8.12\ldots4r}.\frac{\alpha^{r-1}}{\varepsilon^r},\\ \varphi(1)=2\alpha.f(2),\quad\varphi(0)=\varphi(2)=0.\end{gathered}\]
Dans le troisième cas on a
\[f(4r-4n+3)=(-1)^n.\frac{(4r-1)(4r-5)\ldots(4r-4n+7)}{(4r+1)(4r-3)\ldots(4r-4n+5)}.\frac{\alpha^{n-1}}{\varepsilon^n}.\]
En faisant \(n=r\), on a \NFolio{II}{95}\[\begin{gathered}f(3)=(-1)^r\frac{7.11.15\ldots(4r-1)}{5.9.13\ldots(4r+1)}.\frac{\alpha^{r-1}}{\varepsilon^r},\\ \varphi(2)=3\alpha.f(3),\quad\varphi(0)=\varphi(1)=0.\end{gathered}\]
Dans le quatrième cas on a
\[f(4r-4n+4)=(-1)^n.\frac{4r(4r-4)(4r-8)\ldots(4r-4n+8)}{(4r+2)(4r-2)\ldots(4r-4n+6)}.\frac{\alpha^{n-1}}{\varepsilon^n},\]
donc
\[f(1)=f(2)=f(3)=0,\quad\varphi(0)=\varphi(1)=\varphi(2)=0.\]

10. On a vu que trois fonctions transcendantes sont nécessaires pour intégrer la différentielle \(\int\frac{Pdx}{\sqrt{R}}\), \(P\) étant une fonction entière. Donc si l'on veut réduire ce nombre, il en résultera nécessairement certaines relations éntre\Sic{M0372} les quantités \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\). Si l'on veut par exemple que \(\int\frac{Pdx}{\sqrt{R}}\) soit intégrable algébriquement, on doit faire \(\varphi(0)=\varphi(1)=\varphi(2)=0\), d'où il résultera, entre les cinq quantités \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), trois relations, par lesquelles on en peut déterminer trois en fonction des deux autres. Déterminons par exemple \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) de manière que \(\int\frac{x^4dx}{\sqrt{R}}\) devienne intégrable algébriquement.

On a vu précédemment que dans ce cas
\[\begin{aligned}\varphi(0)&=\frac{5}{24}.\frac{\beta\delta}{\varepsilon^2}-\frac{1}{3}.\frac{\alpha}{\varepsilon},\\ \varphi(1)&=\frac{5}{12}.\frac{\gamma\delta}{\varepsilon^2}-\frac{1}{2}.\frac{\beta}{\varepsilon},\\ \varphi(2)&=\frac{5}{8}.\frac{\delta^2}{\varepsilon^2}-\frac{2}{3}.\frac{\gamma}{\varepsilon}.\end{aligned}\]
Comme ces quantités doivent être égalées à zéro, on trouvera
\[\begin{aligned}\gamma&=\frac{3}{2}.\frac{5}{8}.\frac{\delta^2}{\varepsilon}=\frac{15}{16}.\frac{\delta^2}{\varepsilon},\\ \beta&=2.\frac{5}{12}.\frac{\gamma\delta}{\varepsilon}=\frac{5}{6}.\frac{15}{16}.\frac{\delta^3}{\varepsilon^2}=\frac{25}{32}.\frac{\delta^3}{\varepsilon^2},\\ \alpha&=\frac{5}{8}.\frac{\beta\delta}{\varepsilon}=\frac{125}{256}.\frac{\delta^4}{\varepsilon^3},\end{aligned}\]
donc
\[R=\frac{125}{256}.\frac{\delta^4}{\varepsilon^3}+\frac{25}{32}.\frac{\delta^3}{\varepsilon^2}x+\frac{15}{16}.\frac{\delta^2}{\varepsilon}x^2+\delta x^3+\varepsilon x^4;\] \NFolio{II}{96}donc lorsque \(R\) a cette valeur, on a
\[\int\frac{x^4dx}{\sqrt{R}}=-\left(\frac{5}{12}.\frac{\delta}{\varepsilon^2}-\frac{1}{3}.\frac{1}{\varepsilon}x\right)\sqrt{R}.\]
En faisant \(\delta=4\) et \(\varepsilon=5\), on obtiendra
\[\int\frac{x^4dx}{\sqrt{1+2x+3x^2+4x^3+5x^4}}=\frac{1}{15}(x-1)\sqrt{1+2x+3x^2+4x^3+5x^4}.\]

\Head{\emph{Réduction de l'intégrale \(\int\frac{dx}{(x-a)^m\sqrt{R}}\).}}
11. Pour réduire cette intégrale il faut, d'après ce qu'on a vu précédemment, différentier \(Q\sqrt{R}\) en supposant \(Q\) fractionnaire. Faisons d'abord
\[Q=\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\frac{\psi(3)}{(x-a)^3}+\cdots+\frac{\psi(m-1)}{(x-a)^{m-1}},\]
d'où l'on déduit en différentiant
\[dQ=-\frac{\psi(1)dx}{(x-a)^2}-\frac{2\psi(2)dx}{(x-a)^3}-\frac{3\psi(3)dx}{(x-a)^4}-\cdots-\frac{(m-1)\psi(m-1)dx}{(x-a)^m}.\]

Pour rendre les calculs plus faciles, faisons
\[R=\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4=\alpha'+\beta'(x-a)+\gamma'(x-a)^2+\delta'(x-a)^3+\varepsilon'(x-a)^4.\]
Pour déterminer \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\), \(\varepsilon'\), mettons \(x+a\) au lieu de \(x\), nous aurons
\[\alpha'+\beta'x+\gamma'x^2+\delta'x^3+\varepsilon'x^4=\alpha+\beta(x+a)+\gamma(x+a)^2+\delta(x+a)^3+\varepsilon(x+a)^4.\]
On tire de là
\[\begin{aligned}\alpha'&=\alpha+\beta a+\gamma a^2+\delta a^3+\varepsilon a^4,\\ \beta'&=\beta+2\gamma a+3\delta a^2+4\varepsilon a^3,\\ \gamma'&=\gamma+3\delta a+6\varepsilon a^2,\\ \delta'&=\delta+4\varepsilon a,\\ \varepsilon'&=\varepsilon.\end{aligned}\]
En différentiant \(R\) on aura
\[\frac{dR}{dx}=\beta'+2\gamma'(x-a)+3\delta'(x-a)^2+4\varepsilon'(x-a)^3.\]
Maintenant la différentielle de \(Q\sqrt{R}\) donne
\[d(Q\sqrt{R})=\frac{RdQ+\frac{1}{2}QdR}{\sqrt{R}};\] \NFolio{II}{97}donc en substituant les valeurs de \(R\), \(Q\), \(dR\) et \(dQ\) on obtiendra:
\[\begin{aligned}d(Q\sqrt{R})={}&[\alpha'+\beta'(x-a)+\gamma'(x-a)^2+\delta'(x-a)^3+\varepsilon'(x-a)^4]\\ &\qquad\times\left(-\frac{\psi(1)}{(x-a)^2}-\frac{2\psi(2)}{(x-a)^3}-\cdots-\frac{(m-1)\psi(m-1)}{(x-a)^m}\right)\frac{dx}{\sqrt{R}}\\ &+\frac{1}{2}[\beta'+2\gamma'(x-a)+3\delta'(x-a)^2+4\varepsilon'(x-a)^3]\\ &\qquad\times\left(\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\cdots+\frac{\psi(m-1)}{(x-a)^{m-1}}\right)\frac{dx}{\sqrt{R}}=S\frac{dx}{\sqrt{R}}.\end{aligned}\]
Supposons
\[S=\varphi'(0)+\varphi'(1)(x-a)+\varphi'(2)(x-a)^2+\frac{\chi(1)}{x-a}+\frac{\chi(2)}{(x-a)^2}+\cdots+\frac{\chi(m)}{(x-a)^m}.\]
Cela posé, on obtiendra aisément
\[\begin{aligned}\varphi'(0)&=-\frac{1}{2}\delta'\psi(2)-\varepsilon'\psi(3),\\ \varphi'(1)&=\frac{1}{2}\delta'\psi(1),\\ \varphi'(2)&=\varepsilon'\psi(1),\end{aligned}\]
\[\left\{\begin{aligned}\chi(p)=&-\alpha'(p-1)\psi(p-1)-\beta'(p-\frac{1}{2})\psi(p)-\gamma'p\psi(p+1)\\ &-\delta'(p+\frac{1}{2})\psi(p+2)-\varepsilon'(p+1)\psi(p+3).\end{aligned}\right.\tag{f}\]
Faisons
\[\varphi'(0)+\varphi'(1)(x-a)+\varphi'(2)(x-a)^2=\varphi(0)+\varphi(1)x+\varphi(2)x^2,\]
nous aurons
\[\begin{aligned}\varphi(0)&=\varphi'(0)-a\varphi'(1)+a^2\varphi'(2)=-\varepsilon'\psi(3)-\frac{1}{2}\delta'\psi(2)-(\frac{1}{2}a\delta'-\varepsilon'a^2)\psi(1),\\ \varphi(1)&=\varphi'(1)-2a\varphi'(2)=(\frac{1}{2}\delta'-2a\varepsilon')\psi(1),\\ \varphi(2)&=\varphi'(2)=\varepsilon\psi(1),\end{aligned}\]
ou bien, en substituant les valeurs de \(\delta'\) et \(\varepsilon'\),
\[\left\{\begin{aligned}\varphi(0)&=-(\frac{1}{2}a\delta+\varepsilon a^2)\psi(1)-\frac{1}{2}(\delta+4a\varepsilon)\psi(2)-\varepsilon\psi(3),\\ \varphi(1)&=\frac{1}{2}\delta\psi(1),\\ \varphi(2)&=\varepsilon\psi(1).\end{aligned}\right.\tag{g}\]

12. Si l'on multiplie la valeur de \(S\) par \(\frac{dx}{\sqrt{R}}\), et qu'on prenne ensuite l'intégrale de chaque membre, on obtiendra en substituant la valeur de \(Q\),
\[\left\{\begin{aligned}&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ &+\chi(1)\int\frac{dx}{(x-a)\sqrt{R}}+\chi(2)\int\frac{dx}{(x-a)^2\sqrt{R}}+\cdots+\chi(m)\int\frac{dx}{(x-a)^m\sqrt{R}}\\ &=\sqrt{R}\left(\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\frac{\psi(3)}{(x-a)^3}+\cdots+\frac{\psi(m-1)}{(x-a)^{m-1}}\right).\end{aligned}\right.\tag{h}\] \NFolio{II}{98}Il est clair que par cette équation on peut toujours réduire l'intégrale \(\int\frac{dx}{(x-a)^m\sqrt{R}}\) si \(m\) est différent de 1; car elle suppose évidemment \(m>1\). \(\int\frac{dx}{(x-a)^m\sqrt{R}}\) peut donc être exprimée par les trois intégrales \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\) et par l'integrale\Sic{M0374} \(\int\frac{dx}{(x-a)\sqrt{R}}\); mais celle-ci est en général irréductible. Je dis en général, car on conçoit qu'on pourrait déterminer les quantités \(a\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), de telle sorte qu'elle devînt réductible, ce qui a effectivement lieu, comme on le verra ci-après.

En faisant dans l'équation (h) \(\chi(m)=-1\), \(\chi(2)=\chi(3)=\chi(4)=\cdots=\chi(m-1)=0\), on obtiendra
\[\left\{\begin{aligned}\int\frac{dx}{(x-a)^m\sqrt{R}}=&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}+\chi(1)\int\frac{dx}{(x-a)\sqrt{R}}\\ &-\sqrt{R}\left(\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\frac{\psi(3)}{(x-a)^3}+\cdots+\frac{\psi(m-1)}{(x-a)^{m-1}}\right).\end{aligned}\right.\tag{i}\]

13. Pour déterminer les coefficiens, faisons dans l'équation (f) \(p=1,2,3,\ldots m\), nous aurons les équations suivantes:
\[\begin{aligned}\chi(1)&=-\frac{1}{2}\beta'\psi(1)-\gamma'\psi(2)-\frac{3}{2}\delta'\psi(3)-2\varepsilon'\psi(4),\\ 0&=\alpha'\psi(1)+\frac{3}{2}\beta'\psi(2)+2\gamma'\psi(3)+\frac{5}{2}\delta'\psi(4)+3\varepsilon'\psi(5),\\ 0&=2\alpha'\psi(2)+\frac{5}{2}\beta'\psi(3)+3\gamma'\psi(4)+\frac{7}{2}\delta'\psi(5)+4\varepsilon'\psi(6),\\ 0&=3\alpha'\psi(3)+\frac{7}{2}\beta'\psi(4)+4\gamma'\psi(5)+\frac{9}{2}\delta'\psi(6)+5\varepsilon'\psi(7),\\ &\Dots\\ 0&=(m-3)\alpha'\psi(m-3)+(m-\frac{5}{2})\beta'\psi(m-2)+(m-2)\gamma'\psi(m-1),\\ 0&=(m-2)\alpha'\psi(m-2)+(m-\frac{3}{2})\beta'\psi(m-1),\\ 1&=(m-1)\alpha'\psi(m-1).\end{aligned}\]
En éliminant on trouvera
\[\begin{aligned}\psi(m-1)&=\frac{1}{m-1}.\frac{1}{\alpha'}\\ \psi(m-2)&=-\frac{(m-\frac{3}{2})}{(m-1)(m-2)}.\frac{\beta'}{\alpha'^2}\\ \psi(m-3)&=\frac{(m-\frac{3}{2})(m-\frac{5}{2})}{(m-1)(m-2)(m-3)}.\frac{\beta'^2}{\alpha'^3}-\frac{(m-2)}{(m-1)(m-3)}.\frac{\gamma'}{\alpha'^2}.\end{aligned}\]
Pour exprimer le coefficient général, faisons \(R=fx\). On tire de là \NFolio{II}{99}\[\alpha'=fa,\quad\beta'=\frac{dfa}{da},\quad\gamma'=\frac{d^2fa}{2.da^2},\quad\delta'=\frac{d^3fa}{2.3.da^3},\quad\varepsilon'=\frac{d^4fa}{2.3.4.da^4}.\]
Cela posé, on aura en général
\[\left\{\begin{aligned}&\psi(m-p)=\sum\frac{(-1)^n}{(fa)^{n+3}}\frac{\left(m-\frac{k+1}{2}\right)\left(m-\frac{k'+k}{2}\right)\cdots\left(m-\frac{k^{(n)}+k^{(n-1)}}{2}\right)\left(m-\frac{k^{(n)}+p}{2}\right)}{(m-1)(m-k)(m-k')\ldots(m-k^{(n)})(m-p)}\\ &\times\frac{d^{k-1}fa}{1.2\ldots(k-1)da^{k-1}}.\frac{d^{k'-k}fa}{1.2\ldots(k'-k)da^{k'-k}}\cdots\frac{d^{p-k^{(n)}}fa}{1.2\ldots(p-k^{(n)})da^{p-k^{(n)}}},\end{aligned}\right.\tag{k}\]
le signe \(\sum\) ayant la même signification que dans l'équation (d).

Ayant ainsi trouvé \(\psi(m-p)\), on aura \(\varphi(0)\), \(\varphi(1)\), \(\varphi(2)\) par les équations (g), et \(\chi(1)\) par l'équation
\[\chi(1)=-\frac{1}{2}f'a\psi(1)-\frac{f''a}{1.2}\psi(2)-\frac{3}{2}\frac{f'''a}{1.2.3}\psi(3)-2\frac{f''''a}{1.2.3.4}\psi(4).\tag{l}\]

14. Prenons comme exemple \(\int\frac{dx}{(x-a)^2\sqrt{R}}\). On a \(m=2\), donc
\[\begin{aligned}\int\frac{dx}{(x-a)^2\sqrt{R}}=&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}+\chi(1)\int\frac{dx}{(x-a)\sqrt{R}}\\ &-\sqrt{R}\frac{\psi(1)}{x-a},\end{aligned}\]
\[\begin{aligned}\psi(1)&=\frac{1}{fa}=\frac{1}{\alpha+\beta a+\gamma a^2+\delta a^3+\varepsilon a^4},\\ \chi(1)&=-\frac{1}{2}f'a.\psi(1)=-\frac{1}{2}\frac{f'a}{fa}=-\frac{1}{2}\frac{\beta+2\gamma a+3\delta a^2+4\varepsilon a^3}{\alpha+\beta a+\gamma a^2+\delta a^3+\varepsilon a^4},\\ \varphi(0)&=-(\frac{1}{2}a\delta+\varepsilon a^2)\frac{1}{fa},\\ \varphi(1)&=\frac{1}{2}\delta\frac{1}{fa},\\ \varphi(2)&=\frac{\varepsilon}{fa}.\end{aligned}\]
En substituant ces valeurs, on obtiendra
\[\begin{aligned}\int\frac{dx}{(x-a)^2\sqrt{fx}}=&-\frac{(\varepsilon a^2+\frac{1}{2}\delta a)}{fa}\int\frac{dx}{\sqrt{fx}}+\frac{\delta}{2fa}\int\frac{xdx}{\sqrt{fx}}+\frac{\varepsilon}{fa}\int\frac{x^2dx}{\sqrt{fx}}\\ &-\frac{1}{2}\frac{f'a}{fa}\int\frac{dx}{(x-a)\sqrt{fx}}-\frac{\sqrt{fx}}{(x-a)fa}.\end{aligned}\]
Si \(a=0\) on a
\[\int\frac{dx}{x^2\sqrt{R}}=\frac{\delta}{2\alpha}\int\frac{xdx}{\sqrt{R}}+\frac{\varepsilon}{\alpha}\int\frac{x^2dx}{\sqrt{R}}-\frac{1}{2}\frac{\beta}{\alpha}\int\frac{dx}{x\sqrt{R}}-\frac{\sqrt{R}}{\alpha x}.\]

\NFolio{II}{100}15. Par la forme qu'on a trouvée pour les quantités \(\psi(1)\), \(\psi(2)\) etc., il est évident que l'équation (i) peut toujours être employée si \(\alpha'\gtrless0\); mais dans ce cas elle devient illusoire à cause des coefficiens infinis. Il faut donc considérer ce cas séparément. Or \(\alpha'\) étant égal à zéro, on a \(\chi(m)=0\), donc l'équation (h) prend la forme suivante:
\[\begin{aligned}&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ &+\chi(1)\int\frac{dx}{(x-a)\sqrt{R}}+\chi(2)\int\frac{dx}{(x-a)^2\sqrt{R}}+\cdots+\chi(m)\int\frac{dx}{(x-a)^m\sqrt{R}}\\ &=\sqrt{R}\left(\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\cdots+\frac{\psi(m)}{(x-a)^m}\right),\end{aligned}\]
où l'on a mis \(m+1\) à la place de \(m\). Dans cette équation on peut faire \(m=1\). Donc il est dans ce cas toujours possible d'exprimer l'intégrale \(\int\frac{dx}{(x-a)^m\sqrt{R}}\) par les trois intégrales
\[\int\frac{dx}{\sqrt{R}},\quad\int\frac{xdx}{\sqrt{R}},\quad\int\frac{x^2dx}{\sqrt{R}}.\]

Pour achever la réduction, faisons \(\chi(m)=-1\), \(\chi(1)=\chi(2)=\cdots=0\). Par là on obtiendra
\[\left\{\begin{aligned}\int\frac{dx}{(x-a)^m\sqrt{R}}=&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ &-\sqrt{R}\left(\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\cdots+\frac{\psi(m)}{(x-a)^m}\right).\end{aligned}\right.\tag{l'}\]
En faisant maintenant dans l'équation (f) \(p=1,2,3\ldots m\), on obtiendra les équations suivantes:
\[\begin{aligned}0&=\frac{1}{2}\beta'\psi(1)+\gamma'\psi(2)+\frac{3}{2}\delta'\psi(3)+2\varepsilon'\psi(4),\\ 0&=\frac{3}{2}\beta'\psi(2)+2\gamma'\psi(3)+\frac{5}{2}\delta'\psi(4)+3\varepsilon'\psi(5),\\ 0&=\frac{5}{2}\beta'\psi(3)+3\gamma'\psi(4)+\frac{7}{2}\delta'\psi(5)+4\varepsilon'\psi(6),\\ &\Dots\\ 0&=(m-\frac{7}{2})\beta'\psi(m-3)+(m-3)\gamma'\psi(m-2)+(m-\frac{5}{2})\delta'\psi(m-1)+(m-2)\varepsilon'\psi(m),\\ 0&=(m-\frac{5}{2})\beta'\psi(m-2)+(m-2)\gamma'\psi(m-1)+(m-\frac{3}{2})\delta'\psi(m),\\ 0&=(m-\frac{3}{2})\beta'\psi(m-1)+(m-1)\gamma'\psi(m),\\ 1&=(m-\frac{1}{2})\beta'\psi(m).\end{aligned}\]

De ces équations on tirera en éliminant: \NFolio{II}{101}\[\begin{aligned}\psi(m)&=\frac{1}{(m-\frac{1}{2})\beta'},\\ \psi(m-1)&=-\frac{(m-1)}{(m-\frac{1}{2})(m-\frac{3}{2})}.\frac{\gamma'}{\beta'^2},\\ \psi(m-2)&=\frac{(m-1)(m-2)}{(m-\frac{1}{2})(m-\frac{3}{2})(m-\frac{5}{2})}.\frac{\gamma'^2}{\beta'^3}-\frac{(m-\frac{3}{2})}{(m-\frac{1}{2})(m-\frac{5}{2})}.\frac{\delta'}{\beta'^2},\\ &\text{etc.}\end{aligned}\]
Le coefficient général peut s'exprimer de la manière suivante:
\[\left\{\begin{aligned}&\psi(m-p)=\sum\frac{(-1)^n}{(f'a)^{n+3}}.\frac{\left(m-\frac{k}{2}\right)\left(m-\frac{k'+k-1}{2}\right)\cdots\left(m-\frac{k^{(n)}+k^{(n-1)}-1}{2}\right)\left(m-\frac{k^{(n)}+p}{2}\right)}{(m-\frac{1}{2})(m+\frac{1}{2}-k)(m+\frac{1}{2}-k')\ldots(m+\frac{1}{2}-k^{(n)})(m-p-\frac{1}{2})}\\ &\times\frac{d^kfa}{1.2\ldots k.da^k}.\frac{d^{k'-k+1}fa}{1.2\ldots(k'-k+1)da^{k'-k+1}}\cdots\frac{d^{p-k^{(n)}+1}fa}{1.2\ldots(p-k^{(n)}+1)da^{p-k^{(n)}+1}}.\end{aligned}\right.\tag{m}\]

16. L'équation (l') a lieu si \(\alpha'=0\), c'est-à-dire si \(\alpha+\beta a+\gamma a^2+\delta a^3+\varepsilon a^4=0\). Il suit de là que \(x-a\) est facteur de \(R\). Donc:

“Toutes les fois que \(x-a\) est facteur de \(R\), on peut exprimer l'intégrale \(\int\frac{dx}{(x-a)^m\sqrt{R}}\) par les trois intégrales \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\). Dans tout autre cas cela est impossible, car l'équation (h) suppose \(m>1\).“

Proposons-nous de réduire l'intégrale \(\int\frac{dx}{(x-a)\sqrt{R}}\), \(x-a\) étant facteur de \(R\). Comme \(m=1\), on a
\[\int\frac{dx}{(x-a)\sqrt{R}}=\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}-\sqrt{R}\frac{\psi(1)}{x-a}.\]
L'équation (\emph{m}) donne \(\psi(1)=\frac{1}{\frac{1}{2}f'a}=\frac{2}{f'a}\), et les équations (g) donnent
\[\begin{aligned}\varphi(0)&=-(\varepsilon a^2+\frac{1}{2}\delta a)\psi(1)=-\frac{(2\varepsilon a^2+\delta a)}{f'a},\\ \varphi(1)&=\frac{1}{2}\delta\psi(1)=\frac{\delta}{f'a},\\ \varphi(2)&=\varepsilon\psi(1)=\frac{2\varepsilon}{f'a}.\end{aligned}\]
En substituant ces valeurs on obtiendra
\[\int\frac{dx}{(x-a)\sqrt{R}}=-\frac{(2\varepsilon a^2+a\delta)}{f'a}\int\frac{dx}{\sqrt{R}}+\frac{\delta}{f'a}\int\frac{xdx}{\sqrt{R}}+\frac{2\varepsilon}{f'a}\int\frac{x^2dx}{\sqrt{R}}-\frac{2}{f'a}\frac{\sqrt{R}}{x-a}.\] \NFolio{II}{102}Soit
\[R=(x-a)(x-a')(x-a'')(x-a''')=fx,\]
on aura
\[\begin{gathered}\delta=-(a+a'+a''+a'''),\quad\varepsilon=1,\quad f'x=(x-a')(x-a'')(x-a''')+\cdots\\ f'a=(a-a')(a-a'')(a-a''').\end{gathered}\]
En faisant ces substitutions, on aura
\[\begin{aligned}\int\frac{dx}{(x-a)\sqrt{R}}=&-\frac{a^2-a(a'+a''+a''')}{(a-a')(a-a'')(a-a''')}\int\frac{dx}{\sqrt{R}}-\frac{a+a'+a''+a'''}{(a-a')(a-a'')(a-a''')}\int\frac{xdx}{\sqrt{R}}\\ &+\frac{2}{(a-a')(a-a'')(a-a''')}\int\frac{x^2dx}{\sqrt{R}}-\frac{2}{(a-a')(a-a'')(a-a''')}\frac{\sqrt{R}}{x-a}.\end{aligned}\]

17. Cherchons maintenant à trouver une relation entre des intégrales de la forme \(\int\frac{dx}{(x-b)\sqrt{R}}\). Pour cela faisons
\[\varphi(0)\int\frac{dx}{(x-b)\sqrt{R}}+\varphi(1)\int\frac{dx}{(x-b')\sqrt{R}}+\varphi(2)\int\frac{dx}{(x-b'')\sqrt{R}}+\cdots=Q\sqrt{R}.\]

En différentiant, on voit aisément que la forme la plus générale qu'on puisse donner à \(Q\) est la suivante
\[Q=\frac{A}{x-a}+\frac{A'}{x-a'}+\frac{A''}{x-a''}+\frac{A'''}{x-a'''},\]
\(x-a\), \(x-a'\), \(x-a''\), \(x-a'''\) étant les quatre facteurs de \(R\). On a donc
\[\begin{gathered}\varphi(0)\int\frac{dx}{(x-a)\sqrt{R}}+\varphi(1)\int\frac{dx}{(x-a')\sqrt{R}}+\varphi(2)\int\frac{dx}{(x-a'')\sqrt{R}}+\varphi(3)\int\frac{dx}{(x-a''')\sqrt{R}}\\ =\sqrt{R}\left(\frac{A}{x-a}+\frac{A'}{x-a'}+\frac{A''}{x-a''}+\frac{A'''}{x-a'''}\right),\end{gathered}\]
ou bien, en substituant les valeurs de \(\int\frac{dx}{(x-a)\sqrt{R}}\) etc. trouvées plus haut,
\[\begin{gathered}-\left(\varphi(0)\frac{2\varepsilon a^2+a\delta}{f'a}+\varphi(1)\frac{2\varepsilon a'^2+a'\delta}{f'a'}+\varphi(2)\frac{2\varepsilon a''^2+a''\delta}{f'a''}+\varphi(3)\frac{2\varepsilon a'''^2+a'''\delta}{f'a'''}\right)\int\frac{dx}{\sqrt{R}}\\ +\left(\frac{\delta\varphi(0)}{f'a}+\frac{\delta\varphi(1)}{f'a'}+\frac{\delta\varphi(2)}{f'a''}+\frac{\delta\varphi(3)}{f'a'''}\right)\int\frac{xdx}{\sqrt{R}}\\ +\left(\frac{2\varepsilon\varphi(0)}{f'a}+\frac{2\varepsilon\varphi(1)}{f'a'}+\frac{2\varepsilon\varphi(2)}{f'a''}+\frac{2\varepsilon\varphi(3)}{f'a'''}\right)\int\frac{x^2dx}{\sqrt{R}}\\ =\sqrt{R}\left\{\frac{A+\frac{2\varphi(0)}{f'a}}{x-a}+\frac{A'+\frac{2\varphi(1)}{f'a'}}{x-a'}+\frac{A''+\frac{2\varphi(2)}{f'a''}}{x-a''}+\frac{A'''+\frac{2\varphi(3)}{f'a'''}}{x-a'''}\right\}.\end{gathered}\] \NFolio{II}{103}On a donc
\[\begin{gathered}A=-\frac{2\varphi(0)}{f'a},\quad A'=-\frac{2\varphi(1)}{f'a'},\quad A''=-\frac{2\varphi(2)}{f'a''},\quad A'''=-\frac{2\varphi(3)}{f'a'''},\\ A(2\varepsilon a^2+a\delta)+A'(2\varepsilon a'^2+a'\delta)+A''(2\varepsilon a''^2+a''\delta)+A'''(2\varepsilon a'''^2+a'''\delta)=0,\\ A+A'+A''+A'''=0.\end{gathered}\]
On voit par là qu'on peut faire l'une quelconque des quantités \(A\), \(A'\) etc. égale à zéro. Soit par exemple \(A'''=0\), on aura
\[\begin{gathered}A''=-A-A',\\ A[2\varepsilon(a^2-a''^2)+\delta(a-a'')]+A'[2\varepsilon(a'^2-a''^2)+\delta(a'-a'')]=0;\end{gathered}\]
donc
\[A'=-\frac{2\varepsilon(a^2-a''^2)+\delta(a-a'')}{2\varepsilon(a'^2-a''^2)+\delta(a'-a'')}A=2\varepsilon(a^2-a''^2)+\delta(a-a'')=(a-a'')(a+a''-a'-a'''),\]
en faisant
\[A=2\varepsilon(a''^2-a'^2)+\delta(a''-a')=(a''-a')(a''+a'-a-a'''),\]
et par suite
\[A''=2\varepsilon(a'^2-a^2)+\delta(a'-a)=(a'-a)(a'+a-a''-a''').\]
On en déduit
\[\begin{aligned}\varphi(0)&=\frac{1}{2}(a-a')(a-a'')(a-a''')(a'-a'')(a'+a''-a-a'''),\\ \varphi(1)&=\frac{1}{2}(a'-a)(a'-a'')(a'-a''')(a''-a)(a+a''-a'-a'''),\\ \varphi(2)&=\frac{1}{2}(a''-a)(a''-a')(a''-a''')(a-a')(a+a'-a''-a'''),\end{aligned}\]
\[\varphi(0)\int\frac{dx}{(x-a)\sqrt{R}}+\varphi(1)\int\frac{dx}{(x-a')\sqrt{R}}+\varphi(2)\int\frac{dx}{(x-a'')\sqrt{R}}=\sqrt{R}\left(\frac{A}{x-a}+\frac{A'}{x-a'}+\frac{A''}{x-a''}\right).\tag{n}\]
Cette équation contient, comme on le voit, une relation entre trois quelconques des quatre intégrales
\[\int\frac{dx}{(x-a)\sqrt{R}},\quad\int\frac{dx}{(x-a')\sqrt{R}},\quad\int\frac{dx}{(x-a'')\sqrt{R}},\quad\int\frac{dx}{(x-a''')\sqrt{R}},\]
d'où il suit qu'on peut en déterminer deux par les deux autres.

18. Proposons-nous maintenant de trouver les relations qui doivent exister entre les quantités \(\varphi(0)\), \(\varphi(1)\), \(\varphi(2)\) pour que l'expression
\[\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(1\Sic{M0376})\int\frac{x^2dx}{\sqrt{R}}\]
soit réductible à des intégrales de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\).

\NFolio{II}{104}On voit aisément par ce qui précède que \(x-a\) doit être facteur de \(R\). On peut donc à cause de l'équation (n) faire:
\[\begin{gathered}\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ =A\int\frac{dx}{(x-a)\sqrt{R}}+A'\int\frac{dx}{(x-a')\sqrt{R}}+\Sic{L22}\sqrt{R}\left(\frac{B}{x-a}+\frac{B'}{x-a'}\right).\end{gathered}\]
En substituant les valeurs de \(\int\frac{dx}{(x-a)\sqrt{R}}\) et \(\int\frac{dx}{(x-a')\sqrt{R}}\) données par l'équation du n\textsuperscript{o} 16, on obtiendra:
\[\begin{gathered}\left(\varphi(0)+A\frac{2\varepsilon a^2+a\delta}{f'a}+A'\frac{2\varepsilon a'^2+a'\delta}{f'a'}\right)\int\frac{dx}{\sqrt{R}}+\left(\varphi(1)-A\frac{\delta}{f'a}-A'\frac{\delta}{f'a'}\right)\int\frac{xdx}{\sqrt{R}}\\ +\left(\varphi(2)-A\frac{2\varepsilon}{f'a}-A'\frac{2\varepsilon}{f'a'}\right)\int\frac{x^2dx}{\sqrt{R}}-\sqrt{R}\left\{\frac{B+\frac{2A}{f'a}}{x-a}+\frac{B'+\frac{2A'}{f'a'}}{x-a'}\right\}=0.\end{gathered}\]
On a donc
\[\begin{aligned}&A=-\frac{1}{2}B.f'a,\quad A'=-\frac{1}{2}B'.f'a',\\ &\varphi(0)-\frac{1}{2}B(2\varepsilon a^2+a\delta)-\frac{1}{2}B'(2\varepsilon a'^2+a'\delta)=0,\\ &\varphi(1)+\frac{1}{2}\delta(B+B')=0,\\ &\varphi(2)+\varepsilon(B+B')=0.\end{aligned}\]
En éliminant \(B+B'\) entre les deux dernières équations, on aura
\[2\varepsilon\varphi(1)-\delta\varphi(2)=0,\quad\text{d'où}\quad\varphi(2)=\frac{2\varepsilon}{\delta}\varphi(1).\]
Voilà donc la relation qui doit avoir lieu entre \(\varphi(2)\) et \(\varphi(1)\). En faisant \(\varphi(1)=0\) et \(\varphi(0)=1\), on aura
\[\begin{gathered}\varphi(2)=0,\quad B'=-B,\quad1=\frac{1}{2}B[2\varepsilon(a^2-a'^2)+\delta(a-a')],\\ B=\frac{2}{(a-a')(a+a'-a''-a''')}=-B',\end{gathered}\]
donc en substituant,
\[\begin{gathered}\int\frac{dx}{\sqrt{R}}=\frac{(a-a'')(a-a''')}{(a''+a'''-a-a')}\int\frac{dx}{(x-a)\sqrt{R}}+\frac{(a'-a'')(a'-a''')}{(a''+a'''-a-a')}\int\frac{dx}{(x-a')\sqrt{R}}\\ +\frac{2\sqrt{R}}{(a+a'-a''-a''')(x-a)(x-a')}.\end{gathered}\]

Si l'on fait \(\varphi(0)=0\) et \(\varphi(2)=1\), on aura
\[\varphi(1)=\frac{\delta}{2\varepsilon},\quad B'=-B-\frac{1}{\varepsilon},\] \NFolio{II}{105}\[B[2\varepsilon(a^2-a'^2)+\delta(a-a')]-\left(2a'^2+a'\frac{\delta}{\varepsilon}\right)=0,\]
d'où l'on tire
\[\begin{aligned}B&=\frac{a'(a'-a-a''-a''')}{(a+a'-a''-a''')(a-a')},\\ B'&=\frac{a(a-a'-a''-a''')}{(a+a'-a''-a''')(a'-a)}.\end{aligned}\]
En substituant ces valeurs, on obtiendra
\[\begin{gathered}\int\frac{x^2dx}{\sqrt{R}}+\frac{\delta}{2}\int\frac{xdx}{\sqrt{R}}=\frac{a'(a'-a-a''-a''').f'a}{2(a'-a)(a+a'-a''-a''')}\int\frac{dx}{(x-a)\sqrt{R}}\\ +\frac{a(a-a'-a''-a''').f'a'}{2(a-a')(a+a'-a''-a''')}\int\frac{dx}{(x-a')\sqrt{R}}\\ +\Sic{L23}\frac{\sqrt{R}}{(a-a')(a+a'-a''-a''')}\left(\frac{a'(a'-a-a''-a''')}{x-a}-\frac{a(a-a'-a''-a''')}{x-a'}\right).\end{gathered}\]

19. Par ce qui précède on voit qu'on peut exprimer \(\int\frac{dx}{\sqrt{R}}\) par les intégrales \(\int\frac{dx}{(x-a)\sqrt{R}}\) et \(\int\frac{dx}{(x-a')\sqrt{R}}\); mais cela n'a pas lieu pour les intégrales \(\int\frac{x^2dx}{\sqrt{R}}\) et \(\int\frac{xdx}{\sqrt{R}}\). C'est seulement l'expression \(\int\frac{x^2dx}{\sqrt{R}}+\frac{\delta}{2}\int\frac{xdx}{\sqrt{R}}\) qu'on peut exprimer de cette manière. Dans le cas où \(a+a'=a''+a'''\), les deux équations du numéro précédent deviennent illusoires. Dans ce même cas on peut trouver une relation entre deux des intégrales \(\int\frac{dx}{(x-a)\sqrt{R}}\) etc. En effet, en multipliant une des équations du numéro précédent par \(a+a'-a''-a'''\), on obtiendra
\[(a-a'')(a-a''')\int\frac{dx}{(x-a)\sqrt{R}}+(a'-a'')(a'-a''')\int\frac{dx}{(x-a')\sqrt{R}}=-\frac{2\sqrt{R}}{(x-a)(x-a')};\]
ou bien, puisque \(a-a'''=a''-a'\) et \(a'-a'''=a''-a\),
\[\begin{gathered}\int\frac{dx}{(x-a)\sqrt{R}}+\int\frac{dx}{(x-a')\sqrt{R}}=\frac{2\sqrt{R}}{(a''-a)(a''-a')(x-a)(x-a')},\\ R=(x-a)(x-a')(x-a'')(x-a-a'+a'').\end{gathered}\]

20. Nous avons maintenant épuisé le sujet de ce chapitre, savoir de réduire l'intégrale \(\int\frac{Pdx}{\sqrt{R}}\) autant que possible par des fonctions algébriques, et nous avons donné des équations par lesquelles on peut, avec toute la \NFolio{II}{106}facilité possible, réduire une intégrale proposée quelconque de la forme précédente.

Reprenons les résultats généraux:

1. Lorsque \(P\) est une fonction entière de \(x\), \(\int\frac{Pdx}{\sqrt{R}}\) est toujours réductible aux intégrales \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\).

2. Lorsque \(P\) est une fonction fractionnaire de \(x\), l'intégrale \(\int\frac{Pdx}{\sqrt{R}}\) est réductible aux intégrales \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\) et à des intégrales de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\).

3. Lorsque \(x-a\) est un facteur de \(R\), l'intégrale \(\int\frac{dx}{(x-a)^m\sqrt{R}}\) est réductible aux intégrales \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\), mais dans tout autre cas cela est impossible.

4. Il est impossible de trouver une relation entre plusieurs intégrales de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\), à moins que \(x-a\) ne soit facteur de \(R\), mais alors on peut trouver une relation entre trois intégrales de cette forme; si de plus \(a+a'=a''+a'''\), on peut trouver une relation entre deux d'entre elles.

5. L'intégrale \(\int\frac{dx}{\sqrt{R}}\) peut s'exprimer par deux intégrales de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\), \(x-a\) étant facteur de \(R\), si \(a+a'\) diffère de \(a''+a'''\). Les intégrales \(\int\frac{xdx}{\sqrt{R}}\) et \(\int\frac{x^2dx}{\sqrt{R}}\) au contraire ne peuvent pas être exprimées de cette manière.

\ShortRule
\Head{\SecMark{II-13-s54}{CHAPITRE II. Réduction de l'intégrale /√R par des fonctions logarithmiques.}CHAPITRE II.}
\Head{\emph{Réduction de l'intégrale \(\int\frac{Pdx}{\sqrt{R}}\) par des fonctions logarithmiques.}}
\ShortRule
21. Dans le chapitre précédent nous avons réduit l'intégrale \(\int\frac{Pdx}{\sqrt{R}}\) par des fonctions algébriques, et nous avons trouvé que son intégration exige les \NFolio{II}{107}quatre fonctions suivantes \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\) et \(\int\frac{dx}{(x-a)\sqrt{R}}\), qui en général sont irréductibles par des fonctions algébriques. Dans ce chapitre nous chercherons les relations qu'on peut obtenir entre ces quatre intégrales par des fonctions logarithmiques. Pour cela il faut trouver la fonction logarithmique la plus générale dont la différentielle soit décomposable en termes de la forme
\[\frac{Ax^ndx}{\sqrt{R}},\quad\frac{Adx}{(x-a)^m\sqrt{R}};\]
car en intégrant la différentielle ainsi décomposée et faisant usage des réductions du chapitre précédent, on obtiendra la relation la plus générale qu'on puisse trouver par des fonctions logarithmiques entre les quatre intégrales proposées.

22. On peut se convaincre aisément que la fonction logarithmique cherchée doit avoir la forme suivante:
\[\begin{gathered}T'=A\log(P+Q\sqrt{R})+A'\log(P'+Q'\sqrt{R})\\ +A''\log(P''+Q''\sqrt{R})+\cdots+A^{(n)}\log(P^{(n)}+Q^{(n)}\sqrt{R}),\end{gathered}\]
\(P\), \(Q\), \(P'\), \(Q'\) etc. étant des fonctions entières de \(x\), et \(A\), \(A'\) etc. des coefficiens constants.

Considérons un terme quelconque \(T=A\log(P+Q\sqrt{R})\). En différentiant on aura
\[dT=A\frac{dP+dQ.\sqrt{R}+\frac{1}{2}\frac{QdR}{\sqrt{R}}}{P+Q\sqrt{R}},\]
ou bien, en multipliant en haut et en bas par \(P-Q\sqrt{R}\),
\[dT=A\frac{PdP-Q(RdQ+\frac{1}{2}QdR)}{P^2-Q^2R}+A\frac{\frac{1}{2}PQdR+(PdQ-QdP)R}{(P^2-Q^2R)\sqrt{R}},\]
d'où l'on tire
\[T=\frac{A}{2}\log(P^2-Q^2R)+A\int\frac{\frac{1}{2}PQdR+(PdQ-QdP)R}{(P^2-Q^2R)\sqrt{R}}.\]
Il est aisé de voir qu'on peut faire abstraction du premier terme de \(dT\) qui est rationnel, et qui donne, dans la valeur de \(T\), le terme \(\frac{A}{2}\log(P^2-Q^2R)\); en retranchant donc ce terme de \(T\), il restera
\[A\log(P+Q\sqrt{R})-\frac{A}{2}\log(P^2-Q^2R)=\frac{A}{2}\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\] \NFolio{II}{108}On peut donc faire
\[T'=A\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}+A'\log\frac{P'+Q'\sqrt{R}}{P'-Q'\sqrt{R}}+\cdots.\]

La différentielle de cette expression ne contient aucune partie rationnelle; on aura en différentiant
\[\begin{gathered}dT'=A\frac{PQdR+2(PdQ-QdP)R}{(P^2-Q^2R)\sqrt{R}}+A'\frac{P'Q'dR+2(P'dQ'-Q'dP')R}{(P'^2-Q'^2R)\sqrt{R}}+\cdots\\ =S'\frac{dx}{\sqrt{R}}.\end{gathered}\]
Pour trouver \(S'\), considérons le terme
\[A\frac{PQdR+2(PdQ-QdP)R}{(P^2-Q^2R)\sqrt{R}}=\frac{M}{N}.\frac{dx}{\sqrt{R}}.\]
De là on tire
\[\frac{M}{N}=A\frac{PQ\frac{dR}{dx}+2\left(P\frac{dQ}{dx}-Q\frac{dP}{dx}\right)R}{P^2-Q^2R}.\]
En différentiant \(N=P^2-Q^2R\) on aura
\[dN=2PdP-2QdQ.R-Q^2dR,\]
d'où
\[PdN=2P^2dP-2PQdQ.R-Q^2PdR,\]
et en substituant pour \(P^2\) sa valeur \(N+Q^2R\),
\[PdN=2NdP+2Q^2RdP-2PQRdQ-Q^2PdR;\]
c'est-à-dire
\[\frac{2N\frac{dP}{dx}-P\frac{dN}{dx}}{Q}=\frac{PQdR+2(PdQ-QdP)R}{dx};\]
donc
\[M=A\frac{2N\frac{dP}{dx}-P\frac{dN}{dx}}{Q},\quad N=P^2-Q^2R.\]

23. Par la valeur qu'on vient de trouver pour \(M\), on voit que si \((x-a)^m\) est un diviseur de \(N\), \((x-a)^{m-1}\) doit être diviseur de \(M\); donc \(\frac{M}{N}\) ne peut contenir aucun terme de la forme \(\frac{B}{(x-a)^m}\), \(m\) étant plus grand que l'unité. Les termes fractionnaires contenus dans la fonction \(\frac{M}{N}\) sont donc tous de la forme \(\frac{B}{x-a}\). Si de plus \(x-a\) était facteur de \(R\), il le serait aussi de \(P\), donc dans ce cas \(M\) et \(N\) auraient \(x-a\) pour facteur commun. Donc \NFolio{II}{109}\(\frac{M}{N}\) ne peut contenir aucun terme de la forme \(\frac{B}{x-a}\), \(x-a\) étant facteur de \(R\).

Pour trouver la forme de la partie entière de \(\frac{M}{N}\), supposons que \(P\) soit un polynome du degré \(m\), et \(Q\) du degré \(n\).

Il faut distinguer trois cas:
\[\text{1) si}\quad m>n+2,\quad\text{2) si}\quad m<n+2,\quad\text{3) si}\quad m=n+2.\]

1) Si \(m>n+2\), \(N\) est du degré \(2m\), et \(M\) du degré \(m+n+3\), donc \(\frac{M}{N}\) est tout au plus du degré 0, donc la seule partie entière qui puisse y être contenue, est une quantité constante.

2) Si \(m<n+2\), \(N\) est du degré \(2n+4\), et \(M\) du degré \(n+m+3\), donc \(\frac{M}{N}\) est tout au plus du degré 0, et par conséquent sa partie entière est une constante.

3) Si \(m=n+2\), \(N\) peut être d'un degré quelconque moindre que \(2m\). Soit donc \(N\) du degré \(\mu\), on voit que \(M\) est du degré \(\mu+m-1-n=\mu+1\), si \(\mu\) n'est pas égal à \(2n+4\); car alors \(M\) est du degré \(\mu\) et \(\frac{M}{N}\) du degré 0. Donc dans ce cas \(\frac{M}{N}\) est tout au plus du degré 1, et sa partie entière est de la forme \(Bx+B'\).

De ce qui précède il suit que \(\frac{M}{N}\) est toujours de la forme
\[\frac{M}{N}=Bx+B'+\frac{C}{x-a}+\frac{C'}{x-a'}+\frac{C''}{x-a''}+\cdots,\]
\(x-a\), \(x-a'\), \(x-a'',\ldots\) n'étant point des facteurs de \(R\).

De là il suit que l'intégrale \(\int\frac{x^2dx}{\sqrt{R}}\) est irréductible dans tous les cas; elle constitue donc une fonction transcendante particulière.

D'après la valeur de \(\frac{M}{N}\) il est aisé de conclure que \(\frac{dT'}{dx}\) a la forme
\[\frac{dT'}{dx}=\left(k+k'x+\frac{L}{x-a}+\frac{L'}{x-a'}+\frac{L''}{x-a''}+\cdots+\frac{L^{(\nu)}}{x-a^{(\nu)}}\right)\frac{dx\Sic{M0379}}{\sqrt{R}},\]
d'où
\[T'=k\int\frac{dx}{\sqrt{R}}+k'\int\frac{xdx}{\sqrt{R}}+L\int\frac{dx}{(x-a)\sqrt{R}}+\cdots+L^{(\nu)}\int\frac{dx}{(x-a^{(\nu)})\sqrt{R}}.\]

\NFolio{II}{110}Voilà donc la relation la plus générale qu'on puisse trouver entre les intégrales proposées.

24. Pour appliquer l'équation précédente, je vais résoudre les cinq problèmes suivants:

1. Exprimer les deux intégrales \(\int\frac{dx}{\sqrt{R}}\) et \(\int\frac{(x+c)dx}{\sqrt{R}}\) par le plus petit nombre possible d'intégrales de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\).

2. Réduire l'intégrale \(\int\frac{Pdx}{\sqrt{R}}\) au plus petit nombre possible d'intégrales de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\), \(P\) étant une fonction fractionnaire de \(x\), et l'intégrale décomposable en termes de la forme \(\int\frac{dx}{(x-c)\sqrt{R}}\).

3. Quel est le nombre le plus petit d'intégrales elliptiques entre lesquelles on peut trouver une relation.

4. Trouver toutes les intégrales de la forme \(\int\frac{(k+k'x)dx}{\sqrt{R}}\) qui sont intégrables par des logarithmes.

5. Trouver toutes les intégrales de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\) qui peuvent s'exprimer par les intégrales \(\int\frac{dx}{\sqrt{R}}\) et \(\int\frac{xdx}{\sqrt{R}}\) au moyen des logarithmes.

\ShortRule
\Head{\emph{Problème I.}}
\Head{\emph{Exprimer l'intégrale \(\int\frac{(k+k'x)dx}{\sqrt{R}}\) par le plus petit nombre possible d'intégrales de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\).}}
\ShortRule
25. Soient \(P\), \(Q\), \(P'\), \(Q'\), \(P''\), \(Q'',\ldots P^{(r)}\), \(Q^{(r)}\), respectivement des degrés \(m\), \(n\), \(m'\), \(n'\), \(m''\), \(n'',\ldots m^{(r)}\), \(n^{(r)}\), ces quantités contiennent \(m+n+m'+n'+\cdots+m^{(r)}+n^{(r)}+r+1\) coefficiens indéterminés. De plus les coefficiens \(A\), \(A',\ldots A^{(r)}\) sont au nombre de \(r+1\). On a donc en tout \(m+n+m'+n'+\cdots+m^{(r)}+n^{(r)}+2r+2=\alpha'\) coefficiens indéterminés.

\NFolio{II}{111}Supposons qu'on ait
\[\begin{gathered}m=n+2,\quad m'=n'+2,\ldots m^{(p-1)}=n^{(p-1)}+2,\\ m^{(p)}>n^{(p)}+2,\quad m^{(p+1)}>n^{(p+1)}+2,\ldots m^{(p+p'-1)}>n^{(p+p'-1)}+2,\\ m^{(p+p')}<n^{(p+p')}+2,\ldots m^{(r)}<n^{(r)}+2.\end{gathered}\]

Il suit de là que
\[\begin{aligned}&N\quad\text{est du degré}\quad2m,\\ &N'\ldots2m',\\ &N''\ldots2m'',\\ &\Dots\\ &N^{(p-1)}\ldots2m^{(p-1)},\\ &N^{(p)}\ldots2m^{(p)},\\ &\Dots\\ &N^{(p+p'-1)}\quad\text{est du degré}\quad2m^{(p+p'-1)},\\ &N^{(p+p')}\ldots2n^{(p+p')}+4,\\ &N^{(p+p'+1)}\ldots2n^{(p+p'+1)}+4,\\ &\Dots\\ &N^{(r)}\ldots2n^{(r)}+4.\end{aligned}\]
Par là on voit que
\[\begin{gathered}A\frac{M}{N}+A'\frac{M'}{N'}+A''\frac{M''}{N''}+\cdots+A^{(r)}\frac{M^{(r)}}{N^{(r)}}\\ =k+k'x+\frac{C+C_1x+C_2x^2+\cdots+C_{\nu'}x^{\nu'}}{D+D_1x+D_2x^2+\cdots+D_\nu x^\nu}=S,\end{gathered}\]
où
\[\begin{gathered}\nu=2m+2m'+2m''+\cdots+2m^{(p+p'-1)}+2n^{(p+p')}+2n^{(p+p'+1)}+\cdots+2n^{(r)}\\ +4(r-p-p'+1),\quad\text{et}\quad\nu'<\nu.\end{gathered}\]

Puisqu'on a \(\alpha'\) coefficiens indéterminés, on peut faire en sorte que \(S\) devienne de la forme:
\[S=k+k'x+\frac{C+C_1x+\cdots+C_{\nu-\alpha'+1}.x^{\nu-\alpha'+1}}{D+D_1x+\cdots+D_{\nu-\alpha'+2}.x^{\nu-\alpha'+2}},\]
\(k\) et \(k'\) étant quelconques.

On peut donc exprimer \(\int\frac{(k+k'x)dx}{\sqrt{R}}\) par \(\nu-\alpha'+2\) intégrales de la \NFolio{II}{112}forme \(\int\frac{dx}{(x-a)\sqrt{R}}\). Il faut maintenant déterminer \(m\), \(n\), \(m'\), \(n'\) etc. et \(r\) de manière que la quantité \(\nu-\alpha'+2\) devienne aussi petite que possible.

On a
\[\begin{gathered}\alpha'=2m+2m'+2m''+\cdots+2m^{(p-1)}-2p\\ +m^{(p)}+n^{(p)}+m^{(p+1)}+n^{(p+1)}+\cdots+n^{(r)}+2r+2.\end{gathered}\]
Donc
\[\begin{aligned}\nu-\alpha'+2=&m^{(p)}+m^{(p+1)}+m^{(p+2)}+\cdots+m^{(p+p'-1)}\\ &-n^{(p)}-n^{(p+1)}-n^{(p+2)}-\cdots-n^{(p+p'-1)}\\ &-m^{(p+p')}-m^{(p+p'+1)}-\cdots-m^{(r)}\\ &+n^{(p+p')}+n^{(p+p'+1)}+\cdots+n^{(r)}\\ &+4(r-p-p'+1)-2r+2p.\end{aligned}\]
On voit sans peine que cette expression devient minimum, en faisant \(p'=0\) et \(r=p-1\). On obtiendra donc \(\nu-\alpha'+2=2\), \(r\) restant arbitraire. Il s'ensuit qu'on peut faire
\[\begin{gathered}A\frac{M}{N}+A'\frac{M'}{N'}+\cdots+A^{(r)}\frac{M^{(r)}}{N^{(r)}}=k+k'x+\frac{C+C_1x}{D+D_1x+D_2x^2}\\ =k+k'x+\frac{L}{x-a}+\frac{L'}{x-a'}.\end{gathered}\]
En multipliant par \(\frac{dx}{\sqrt{R}}\) et intégrant, on aura
\[\int\frac{(k+k'x)dx}{\sqrt{R}}=T'-L\int\frac{dx}{(x-a)\sqrt{R}}-L'\int\frac{dx}{(x-a')\sqrt{R}}.\]

26. Comme \(r\) est arbitraire, il est le plus simple de faire \(r=0\), ce qui donne
\[T'=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
De plus, comme \(n\) est arbitraire, soit \(n=0\), d'où \(m=n+2=2\). Faisons donc
\[P=f+f'x+f''x^2,\quad\text{et}\quad Q=1,\]
on aura
\[\begin{gathered}N=P^2-Q^2R=(f+f'x+f''x^2)^2-R,\\ M=A\left(2N\frac{dP}{dx}-P\frac{dN}{dx}\right)=A\left(P\frac{dR}{dx}-2R\frac{dP}{dx}\right).\end{gathered}\]
Soit
\[N=D+D_1x+D_2x^2,\] \NFolio{II}{113}on aura
\[\begin{aligned}D&=f^2-\alpha,\\ D_1&=2ff'-\beta,\\ D_2&=f'^2+2ff''-\gamma,\\ 0&=2f'f''-\delta,\\ 0&=f''^2-\varepsilon.\end{aligned}\]
De ces équations on tire \(f''=\sqrt{\varepsilon}\), \(f'=\frac{\delta}{2\sqrt{\varepsilon}}\). On a de plus
\[\begin{gathered}M=A[2(D+D_1x+D_2x^2)(f'+2f''x)-(D_1+2D_2x)(f+f'x+f''x^2)]\\ =C+C_1x+C_2x^2+C_3x^3.\end{gathered}\]
On tire de là
\[\begin{aligned}C&=2ADf'-AD_1f,\\ C_1&=4ADf''+AD_1f'-2AD_2f,\\ C_2&=3AD_1f''=3AD_1\sqrt{\varepsilon},\\ C_3&=2AD_2f''=2AD_2\sqrt{\varepsilon},\end{aligned}\]
donc
\[\frac{M}{N}=\frac{C+C_1x+C_2x^2+C_3x^3}{D+D_1x+D_2x^2}=\frac{C_3}{D_2}x+\frac{C_2D_2-C_3D_1}{D_2^2}+\frac{C'+C_1'x}{D+D_1x+D_2x^2},\]
où l'on a fait pour abréger
\[\begin{gathered}\frac{C_1D_2-C_3D}{D_2}-\frac{D_1(C_2D_2-C_3D_1)}{D_2^2}=C_1',\\ \text{et}\quad C-\frac{D(C_2D_2-C_3D_1)}{D_2^2}=C'.\end{gathered}\]
Soit
\[\frac{C_3}{D_2}=k',\quad\frac{C_2D_2-C_3D_1}{D_2^2}=k.\]
On aura, en substituant les valeurs de \(C_3\), \(C_2\), \(D_2\) et \(D_1\),
\[\begin{gathered}\frac{2AD_2\sqrt{\varepsilon}}{D_2}=2A\sqrt{\varepsilon}=k',\quad\text{donc}\quad A=\frac{k'}{2\sqrt{\varepsilon}},\\ k=\frac{AD_1\sqrt{\varepsilon}}{D_2}=\frac{k'}{2}\frac{D_1}{D_2}=\frac{k'}{2}.\frac{2ff'-\beta}{f'^2+2ff''-\gamma}.\end{gathered}\]
En substituant les valeurs de \(f'\) et de \(f''\), on en tirera
\[f=\frac{k(\delta^2-4\varepsilon\gamma)+2k'\varepsilon\beta}{2(\delta k'-4\varepsilon k)\sqrt{\varepsilon}}.\] \NFolio{II}{114}Connaissant \(f\), on aura
\[\begin{aligned}D&=f^2-\alpha,\\ D_1&=\frac{\delta}{\sqrt{\varepsilon}}f-\beta,\\ D_2&=\frac{\delta^2}{4\varepsilon}+2f\sqrt{\varepsilon}-\gamma,\\ C_1'&=k\beta-k'\alpha-\frac{k'\delta\beta}{4\varepsilon}-\frac{k\delta-k'\gamma}{\sqrt{\varepsilon}}f-k'f^2,\\ C'&=\alpha k-\frac{\alpha\delta}{2\varepsilon}k'+\frac{k'\beta}{2\sqrt{\varepsilon}}f-kf^2.\end{aligned}\]
Soit maintenant
\[\frac{C'+C_1'x}{D+D_1x+D_2x^2}=\frac{L}{x-a}+\frac{L'}{x-a'},\]
on obtiendra
\[\begin{gathered}\int\frac{(k+k'x)dx}{\sqrt{R}}=-L\int\frac{dx}{(x-a)\sqrt{R}}-L'\int\frac{dx}{(x-a')\sqrt{R}}\\ +\frac{k'}{2\sqrt{\varepsilon}}\log\left\{\frac{f+\frac{\delta}{2\sqrt{\varepsilon}}.x+\sqrt{\varepsilon}.x^2+\sqrt{R}}{f+\frac{\delta}{2\sqrt{\varepsilon}}.x+\sqrt{\varepsilon}.x^2-\sqrt{R}}\right\},\end{gathered}\]
ce qui est la réduction demandée.

27. Appliquons cette équation au cas où \(k=0\) et \(k'=1\). Dans ce cas on aura
\[\begin{aligned}f&=\frac{\beta}{\delta}\sqrt{\varepsilon},\\ D&=\frac{\varepsilon\beta^2-\alpha\delta^2}{\delta^2},\\ D_1&=0,\\ D_2&=\frac{\delta^2}{4\varepsilon}+\frac{2\beta\varepsilon}{\delta}-\gamma,\\ C'&=\frac{\beta^2}{2\delta}-\frac{\alpha\delta}{2\varepsilon},\\ C_1'&=-\alpha-\frac{\beta\delta}{4\varepsilon}-\frac{\beta^2\varepsilon}{\delta^2}+\frac{\beta\gamma}{\delta};\end{aligned}\]
donc
\[\frac{C'+C_1'x}{D+D_1x+D_2x^2}=\frac{\frac{C_1'}{D_2}x+\frac{C'}{D_2}}{x^2+\frac{D}{D_2}}=\frac{L}{x-\sqrt{-\frac{D}{D_2}}}+\frac{L'}{x+\sqrt{-\frac{D}{D_2}}},\] \NFolio{II}{115}où l'on trouvera
\[\begin{aligned}L&=\frac{1}{2}\frac{C_1'}{D_2}+\frac{1}{2}C'\sqrt{-\frac{1}{DD_2}},\\ L'&=\frac{1}{2}\frac{C_1'}{D_2}-\frac{1}{2}C'\sqrt{-\frac{1}{DD_2}}.\end{aligned}\]
En substituant ces valeurs, on obtiendra
\[\begin{gathered}\int\frac{xdx}{\sqrt{R}}=(G+H\sqrt{K})\int\frac{dx}{(x-\sqrt{K})\sqrt{R}}+(G-H\sqrt{K})\int\frac{dx}{(x+\sqrt{K})\sqrt{R}}\\ +\frac{1}{2\sqrt{\varepsilon}}.\log\frac{\frac{\beta}{\delta}\sqrt{\varepsilon}+\frac{\delta}{2\sqrt{\varepsilon}}.x+\sqrt{\varepsilon}.x^2+\sqrt{R}}{\frac{\beta}{\delta}\sqrt{\varepsilon}+\frac{\delta}{2\sqrt{\varepsilon}}.x+\sqrt{\varepsilon}.x^2-\sqrt{R}},\end{gathered}\]
où
\[\begin{aligned}G&=-\frac{4\alpha\delta^2\varepsilon+\beta\delta^3+4\beta^2\varepsilon^2-4\beta\gamma\delta\varepsilon}{2(\delta^4+8\beta\delta\varepsilon^2-4\gamma\delta^2\varepsilon)}\Sic{L24},\\ H&=-\frac{\delta}{4\varepsilon},\\ K&=\frac{4\varepsilon}{\delta}.\frac{\varepsilon\beta^2-\alpha\delta^2}{4\gamma\delta\varepsilon-8\beta\varepsilon^2-\delta^3}.\end{aligned}\]

28. Il faut considérer séparément les cas dans lesquels quelques-uns des coefficiens \(K\), \(G\), \(H\) deviennent infinis. Si \(D_2=0\), on aura
\[\begin{gathered}\frac{M}{N}=\frac{C+C_1x+C_2x^2}{D+D_1x}=\frac{C_2}{D_1}x+\frac{C_1D_1-DC_2}{D_1^2}+\frac{C-D\frac{C_1D_1-C_2D}{D_1^2}}{D+D_1x},\\ C=2ADf'-AD_1f=A\left(\frac{D\delta}{\sqrt{\varepsilon}}-D_1f\right),\\ C_1=4ADf''+AD_1f'=A\left(4D\sqrt{\varepsilon}+\frac{D_1\delta}{2\sqrt{\varepsilon}}\right),\\ \frac{\delta^2}{4\varepsilon}+2f\sqrt{\varepsilon}-\gamma=0,\quad\text{donc}\quad f=\frac{4\varepsilon\gamma-\delta^2}{8\varepsilon\sqrt{\varepsilon}},\\ \frac{C_2}{D_1}=k',\quad\frac{C_1D_1-C_2D}{D_1^2}=k,\quad\text{donc}\quad k'=3A\sqrt{\varepsilon},\quad A=\frac{k'}{3\sqrt{\varepsilon}}.\end{gathered}\]
On trouvera \(k=\frac{k'}{6}\frac{\delta}{\varepsilon}+\frac{k'}{3}\frac{D}{D_1}\). Soit \(\frac{D}{D_1}=\mu\), on aura
\[\begin{gathered}\mu=\frac{6k\varepsilon-k'\delta}{2k'\varepsilon},\\ \frac{M}{N}=k'x+k+\frac{C-Dk}{D+D_1x}=k'x+k+\frac{\frac{C}{D_1}-\frac{D}{D_1}k}{\frac{D}{D_1}+x};\end{gathered}\] \NFolio{II}{116}or \(\frac{C}{D_1}=-Af+\frac{A\delta}{\sqrt{\varepsilon}}\frac{D}{D_1}=-\frac{k'f}{3\sqrt{\varepsilon}}+\frac{k'\delta}{3\varepsilon}.\mu\), donc
\[\frac{M}{N}=k'x+k+\frac{\left(\frac{k'\delta}{3\varepsilon}-k\right)\mu-\frac{k'}{3\sqrt{\varepsilon}}f}{x+\mu};\]
on trouvera de plus
\[\mu=\frac{f^2-\alpha}{f\delta-\beta\sqrt{\varepsilon}}.\sqrt{\varepsilon}.\]
De la valeur de \(\frac{M}{N}\) il suit qu'on a
\[\begin{gathered}\int\frac{(k+k'x)dx}{\sqrt{R}}=\left[\frac{k'}{3\sqrt{\varepsilon}}f-\left(\frac{k'\delta}{3\varepsilon}-k\right)\mu\right]\int\frac{dx}{(x+\mu)\sqrt{R}}\\ +\frac{k'}{3\sqrt{\varepsilon}}\log\left\{\frac{f+\frac{\delta}{2\sqrt{\varepsilon}}x+\sqrt{\varepsilon}x^2+\sqrt{R}}{f+\frac{\delta}{2\sqrt{\varepsilon}}x+\sqrt{\varepsilon}x^2-\sqrt{R}}\right\},\end{gathered}\]
où l'on a
\[\begin{gathered}f=\frac{4\varepsilon\gamma-\delta^2}{8\varepsilon\sqrt{\varepsilon}},\\ \mu=\frac{6k\varepsilon-k'\delta}{2k'\varepsilon}=\frac{(f^2-\alpha)\sqrt{\varepsilon}}{f\delta-\beta\sqrt{\varepsilon}}.\end{gathered}\]
Si l'on fait \(k=0\), \(k'=1\), on aura
\[\begin{gathered}\int\frac{xdx}{\sqrt{R}}=\frac{1}{3\varepsilon}(\mu'-\mu\delta)\int\frac{dx}{(x+\mu)\sqrt{R}}\\ +\frac{1}{3\sqrt{\varepsilon}}\log\left\{\frac{\frac{\mu'}{\sqrt{\varepsilon}}+\frac{\delta}{2\sqrt{\varepsilon}}x+\sqrt{\varepsilon}x^2+\sqrt{R}}{\frac{\mu'}{\sqrt{\varepsilon}}+\frac{\delta}{2\sqrt{\varepsilon}}x+\sqrt{\varepsilon}x^2-\sqrt{R}}\right\},\end{gathered}\]
où
\[\mu'=\frac{4\varepsilon\gamma-\delta^2}{8\varepsilon},\quad\mu=-\frac{\delta}{2\varepsilon}=\frac{\mu'^2-\alpha\varepsilon}{\mu'\delta-\beta\varepsilon}.\]

On a donc la relation suivante entre les coefficiens \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\):
\[(4\varepsilon\gamma-\delta^2)^2+4\delta^2(4\varepsilon\gamma-\delta^2)-32\beta\delta\varepsilon^2-64\alpha\varepsilon^3=0.\]

29. Dans ce qui précède nous avons réduit \(\frac{M}{N}\) à la forme \(\frac{C+C_1x+C_2x^2+C_3x^3}{D+D_1x+D_2x^2}\), en faisant \(P^2-Q^2R=D+D_1x+D_2x^2\). On peut aussi le faire de la manière suivante. Soit
\[\begin{aligned}R&=(p+qx+rx^2)(p'+q'x+x^2)\\ P&=f(p'+q'x+x^2),\quad Q=1,\end{aligned}\] \NFolio{II}{117}on aura
\[N=P^2-Q^2R=f^2(p'+q'x+x^2)^2-(p'+q'x+x^2)(p+qx+rx^2),\]
ou bien
\[N=(p'+q'x+x^2)[f^2(p'+q'x+x^2)-(p+qx+rx^2)].\]
Soit
\[N=(p'+q'x+x^2)(D+D_1x+D_2x^2),\]
on aura
\[\begin{aligned}D&=f^2p'-p,\\ D_1&=f^2q'-q,\\ D_2&=f^2-r.\end{aligned}\]
Or \(M=A\left(P\frac{dR}{dx}-2R\frac{dP}{dx}\right)\); donc
\[M=A(p'+q'x+x^2)\left(f\frac{dR}{dx}-2(p+qx+rx^2)\frac{dP}{dx}\right),\]
c'est-à-dire
\[M=A(p'+q'x+x^2)[f\beta+2f\gamma x+3f\delta x^2+4f\varepsilon x^3-2(p+qx+rx^2)(fq'+2fx)].\]
Soit
\[M=(p'+q'x+x^2)(C+C_1x+C_2x^2+C_3x^3),\]
on en tirera
\[\begin{aligned}C&=A(f\beta-2fpq'),\\ C_1&=A(2f\gamma-4fp-2fqq'),\\ C_2&=A(3f\delta-4fq-2frq'),\\ C_3&=A(4f\varepsilon-4fr)=0,\quad\text{à cause de}\quad r=\varepsilon.\end{aligned}\]

Puisque \(C_3=0\), on voit qu'il est impossible de réduire l'intégrale \(\int\frac{(k+x)dx}{\sqrt{R}}\) de cette manière, mais comme \(f\) par là devient arbitraire, on peut le déterminer de manière que \(\int\frac{dx}{\sqrt{R}}\) soit réductible à une seule intégrale de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\). Pour cela faisons
\[D+D_1x+D_2x^2=D_2(x-a)^2,\]
d'où il suit que
\[D_1^2=4DD_2.\]
En substituant les valeurs de \(D\), \(D_1\), \(D_2\), on obtiendra
\[(f^2q'-q)^2=4(f^2p'-p)(f^2-r),\]
c'est-à-dire \NFolio{II}{118}\[f^4(q'^2-4p')-f^2(2qq'-4p-4p'r)+q^2-4pr=0.\]
Cette équation servira à déterminer \(f\). Connaissant \(f\), on aura aussi \(D\), \(D_1\), \(D_2\) et \(a\).

Comme \(M\) doit être divisible par \(x-a\), soit
\[C+C_1x+C_2x^2=(x-a)(k+k'x);\]
de là on tire
\[C=-ak,\quad C_1=k-ak',\quad C_2=k',\]
et en éliminant les quantités \(k\) et \(k'\),
\[C_1=-\frac{C}{a}-aC_2,\quad\text{ou}\quad C_2a^2+C_1a+C=0,\]
d'où l'on tire la valeur de \(a\), savoir
\[a=-\frac{C_1}{2C_2}\pm\sqrt{\frac{C_1^2}{4C_2^2}-\frac{C}{C_2}}.\]
On a
\[\frac{M}{N}=\frac{C+C_1x+C_2x^2}{D+D_1x+D_2x^2}=\frac{(k+k'x)(x-a)}{D_2(x-a)^2};\]
donc
\[\frac{M}{N}=\frac{k+k'x}{D_2(x-a)}=\frac{k'}{D_2}+\frac{k+ak'}{D_2(x-a)}.\]
Soit \(\frac{k'}{D_2}=1\), on aura \(k'=D_2\), donc \(D_2=C_2\); ou bien, en substituant les valeurs de ces quantités,
\[f^2-r=A(3f\delta-4fq-2frq'),\]
d'où l'on tire
\[A=\frac{f^2-r}{f(3\delta-4q-2rq')};\]
or \(\delta=rq'+q\), donc
\[A=\frac{f^2-r}{f(rq'-q)}.\]
Nous avons trouvé \(k=-\frac{C}{a}\), donc en substituant,
\[k=-\frac{Af}{a}(\beta-2pq'),\]
or \(\beta=pq'+p'q\), donc
\[\begin{gathered}k=\frac{Af}{a}(pq'-qp')=\frac{(f^2-r)(pq'-qp')}{a(rq'-q)},\\ D_2=f^2-r,\end{gathered}\]
donc \NFolio{II}{119}\[\frac{k}{D_2}=\frac{pq'-qp'}{a(rq'-q)},\]
et
\[\left(\frac{k}{D_2}+a\frac{k'}{D_2}\right)=a+\frac{pq'-qp'}{a(rq'-q)}=\frac{pq'-qp'+(rq'-q)a^2}{(rq'-q)a}=L.\]
En substituant cette valeur dans l'expression de \(\frac{M}{N}\), on obtiendra
\[\frac{M}{N}=1+L\frac{1}{x-a},\]
donc
\[\int\frac{dx}{\sqrt{R}}=-L\int\frac{dx}{(x-a)\sqrt{R}}+A.\log\frac{f(p'+q'x+x^2)+\sqrt{R}}{f(p'+q'x+x^2)-\sqrt{R}},\]
où
\[\begin{gathered}R=(p+qx+rx^2)(p'+q'x+x^2),\\ L=\frac{pq'-qp'+(rq'-q)a^2}{(rq'-q)a},\\ A=\frac{f^2-r}{f(rq'-q)},\quad a=\frac{q-q'f^2}{2(f^2-r)},\\ f^4(q'^2-4p')-f^2(2qq'-4p-4p'r)+q^2-4pr=0.\end{gathered}\]

30. Appliquons cette formule au cas où \(r=1\), \(q'=-q\) et \(p'=p\). On aura
\[\begin{gathered}R=(p+qx+x^2)(p-qx+x^2),\\ f^4(q^2-4p)+f^2(2q^2+8p)+q^2-4p=0.\end{gathered}\]
On tire de là
\[f=\frac{q\pm2\sqrt{p}}{\sqrt{4p-q^2}}.\]
On a
\[a=\frac{q-q'f^2}{2(f^2-r)}=-\frac{1+f^2}{1-f^2}.\frac{q}{2}.\]
En substituant ici la valeur de \(f\), et réduisant, on trouvera
\[a=\pm\sqrt{p}.\]
On aura de même
\[A=\frac{f^2-r}{f(rq'-q)}=\frac{1-f^2}{2fq}=-\frac{1}{\sqrt{4p-q^2}}.\]
La valeur de \(L\) donne
\[L=\frac{p}{a}+a=\pm2\sqrt{p}.\]
En substituant les valeurs trouvées, on obtiendra \NFolio{II}{120}\[\begin{gathered}\int\frac{dx}{\sqrt{(p+qx+x^2)(p-qx+x^2)}}=-2\sqrt{p}\int\frac{dx}{(x-\sqrt{p})\sqrt{(p+qx+x^2)(p-qx+x^2)}}\\ -\frac{1}{\sqrt{4p-q^2}}.\log\frac{\frac{q+2\sqrt{p}}{\sqrt{4p-q^2}}\sqrt{p-qx+x^2}+\sqrt{p+qx+x^2}}{\frac{q+2\sqrt{p}}{\sqrt{4p-q^2}}\sqrt{p-qx+x^2}-\sqrt{p+qx+x^2}}.\end{gathered}\]

32\Sic{E120}. On peut par la supposition de \(P=f+f'x+f''x^2\) réduire l'intégrale \(\int\frac{dx}{\sqrt{R}}\) de plusieurs autres manières, savoir en faisant les suppositions suivantes:
\[\begin{aligned}R&=\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4,\\ P&=f+f'x+f''x^2.\end{aligned}\]

1. \(N=P^2-R=k(x-a)^4\).

2. \(N=P^2-R=k(x+p)(x-a)^3\), \(x+p\) étant facteur de \(R\).

3. \(N=P^2-R=k(x^2+px+q)(x-a)^2\), \(x^2+px+q\) étant facteur de \(R\).

Le troisième cas est celui que nous avons traité; considérons encore le premier. On a
\[(f+f'x+f''x^2)^2-(\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4)=k(x-a)^4,\]
donc
\[\begin{aligned}f^2-\alpha&=ka^4,\\ 2ff'-\beta&=-4ka^3,\\ f'^2+2ff''-\gamma&=6ka^2,\\ 2f'f''-\delta&=-4ka,\\ f''^2-\varepsilon&=k.\end{aligned}\]

Par ces équations on peut déterminer les cinq quantités \(k\), \(a\), \(f\), \(f'\), \(f''\); mais on peut les trouver plus facilement de la manière suivante. Soit
\[R=\varepsilon(x-p)(x-p')(x-p'')(x-p''').\]
En substituant dans l'équation
\[f+f'x+f''x^2=\sqrt{k(x-a)^4+R}\]
pour \(x\) les valeurs \(p\), \(p'\), \(p''\), \(p'''\), on obtiendra
\[\begin{aligned}f+pf'+p^2f''&=(p-a)^2\sqrt{k},\\ f+p'f'+p'^2f''&=i(p'-a)^2\sqrt{k},\\ f+p''f'+p''^2f''&=i'(p''-a)^2\sqrt{k},\\ f+p'''f'+p'''^2f''&=i''(p'''-a)^2\sqrt{k},\end{aligned}\] \NFolio{II}{121}\(i\), \(i'\) et \(i''\) désignant le double signe \(\pm\). De là on tire
\[(p-p')f'+(p^2-p'^2)f''=[(p-a)^2-i(p'-a)^2]\sqrt{k}.\]
En divisant par \(p-p'\), on aura
\[f'+(p+p')f''=\frac{(p-a)^2-i(p'-a)^2}{p-p'}\sqrt{k}.\]
De la même manière
\[\begin{gathered}f'+(p+p'')f''=\frac{(p-a)^2-i'(p''-a)^2}{p-p''}\sqrt{k}.\\ f'+(p+p''')f''=\frac{(p-a)^2-i''(p'''-a)^2}{p-p'''}\sqrt{k}.\end{gathered}\]
De ces équations on tire de même
\[(p'-p'')f''=(p-a)^2\left(\frac{1}{p-p'}-\frac{1}{p-p''}\right)\sqrt{k}-\left(\frac{i(p'-a)^2}{p-p'}-\frac{i'(p''-a)^2}{p-p''}\right)\sqrt{k},\]
d'où
\[f''=\left(\frac{(p-a)^2}{(p-p')(p-p'')}-\frac{i(p'-a)^2}{(p-p')(p'-p'')}+\frac{i'(p''-a)^2}{(p-p'')(p'-p'')}\right)\sqrt{k}.\]
De la même manière
\[f''=\left(\frac{(p-a)^2}{(p-p')(p-p''')}-\frac{i(p'-a)^2}{(p-p')(p'-p''')}+\frac{i''(p'''-a)^2}{(p-p''')(p'-p''')}\right)\sqrt{k}.\]
Donc enfin
\[\left.\begin{aligned}&(p-a)^2\left(\frac{1}{(p-p')(p-p'')}-\frac{1}{(p-p')(p-p''')}\right)\\ &-i(p'-a)^2\left(\frac{1}{(p-p')(p'-p'')}-\frac{1}{(p-p')(p'-p''')}\right)\\ &+\frac{i'(p''-a)^2}{(p-p'')(p'-p'')}-\frac{i''(p'''-a)^2}{(p-p''')(p'-p''')}\end{aligned}\right\}=0,\]
ou bien
\[\left.\begin{aligned}&\frac{(p-a)^2}{(p-p')(p-p'')(p-p''')}+\frac{i.(p'-a)^2}{(p'-p)(p'-p'')(p'-p''')}\\ &+\frac{i'.(p''-a)^2}{(p''-p)(p''-p')(p''-p''')}+\frac{i''.(p'''-a)^2}{(p'''-p)(p'''-p')(p'''-p'')}\end{aligned}\right\}=0.\]
Donc
\[C-2C_1a+C_2a^2=0,\]
où
\[\begin{aligned}C&=\frac{p^2}{(p-p')(p-p'')(p-p''')}+\frac{ip'^2}{(p'-p)(p'-p'')(p'-p''')}+\cdots,\\ C_1&=\frac{p}{(p-p')(p-p'')(p-p''')}+\frac{ip'}{(p'-p)(p'-p'')(p'-p''')}+\cdots,\\ C_2&=\frac{1}{(p-p')(p-p'')(p-p''')}+\frac{i}{(p'-p)(p'-p'')(p'-p''')}+\cdots.\end{aligned}\]

\NFolio{II}{122}Quant à la valeur de \(i\), de \(i'\) et de \(i''\), on ne peut faire que \(i=1\), \(i'=-1\), \(i''=-1\), car dans tout autre cas on aura \(f''=\sqrt{k}\), ce qui donne \(\varepsilon=0\). Soit donc \(i=1\), \(i'=-1\) et \(i''=-1\), on trouvera sans peine
\[\begin{aligned} C&=-2\frac{pp'.(p''+p''')-p''p'''.(p+p')}{(p-p'')(p-p''')(p'-p'')(p'-p''')},\\ C_1&=-2\frac{pp'-p''p'''}{(p-p'')(p-p''')(p'-p'')(p'-p''')},\\ C_2&=-2\frac{p+p'-p''-p'''}{(p-p'')(p-p''')(p'-p'')(p'-p''')}, \end{aligned}\]
donc
\[(p+p'-p''-p''')a^2-2(pp'-p''p''')a+pp'(p''+p''')-p''p'''(p+p')=0.\]
Connaissant \(a\), on aura
\[f''=\frac{p+p'+p''+p'''-4a}{p+p'-p''-p'''}\sqrt{k};\]
donc l'équation \(f''^2-\varepsilon=k\) devient, en faisant \(\varepsilon=1\),
\[\left[\left(\frac{p+p'+p''+p'''-4a}{p+p'-p''-p'''}\right)^2-1\right]k=\varepsilon=1,\]
donc
\[\begin{gathered} k=\frac{(p+p'-p''-p''')^2}{[2(p''+p''')-4a][2(p+p')-4a]},\\ f''=\sqrt{1+k}=\frac{p+p'+p''+p'''-4a}{\sqrt{[2(p+p')-4a][2(p''+p''')-4a]}},\\ f=\sqrt{pp'p''p'''+ka^4},\\ f'=-\frac{p+p'+p''+p'''+4ka}{2\sqrt{1+k}}. \end{gathered}\]
Il reste maintenant à déterminer \(A\) et \(L\). On a
\[M=A\left(2N\frac{dP}{dx}-P\frac{dN}{dx}\right),\]
donc
\[M=-Ak(x-a)^3[2af'+4f+(2f'+4af'')x],\]
et par suite
\[\begin{aligned} \frac{M}{N}&=-\frac{A(2af'+4f)+A(2f'+4af'')x}{x-a}\\ &=-A(2f'+4af'')-\frac{A(2af'+4f)+Aa(2f'+4af'')}{x-a}\\ &=1-\frac{L}{x-a}; \end{aligned}\] \NFolio{II}{123}donc
\[\begin{aligned} A&=-\frac{1}{2(f'+2af'')},\\ L&=-\frac{2(f+af'+a^2f'')}{f'+2af''}, \end{aligned}\]
ou bien
\[\begin{aligned} A&=\frac{1}{2\sqrt{(p+p'-2a)(p''+p'''-2a)}},\\ L&=2\sqrt{\frac{(a-p)(a-p')(a-p'')(a-p''')}{[2a-(p+p')][2a-(p''+p''')]}}. \end{aligned}\]
Connaissant ces valeurs, on aura
\[\begin{aligned} \int\frac{dx}{\sqrt{(x-p)(x-p')(x-p'')(x-p''')}}&=L\int\frac{dx}{(x-a)\sqrt{(x-p)(x-p')(x-p'')(x-p''')}}\\ &+A.\log\frac{f+f'x+f''x^2+\sqrt{(x-p)(x-p')(x-p'')(x-p''')}}{f+f'x+f''x^2-\sqrt{(x-p)(x-p')(x-p'')(x-p''')}}. \end{aligned}\]

32. Appliquons cette équation aux cas suivans:
\[\begin{aligned} &1.\quad p'=-p,\quad p'''=-p''.\\ &2.\quad p''=-p,\quad p'''=-p'. \end{aligned}\]
Dans le premier cas on aura
\[\begin{gathered} A=-\frac{1}{4a},\quad L=\frac{\sqrt{(a^2-p^2)(a^2-p''^2)}}{a},\\ f''=-1,\quad f'=0,\quad f=pp'',\quad a=0. \end{gathered}\]
Donc \(A\) et \(L\) sont infinis. Dans le second cas, on aura
\[\begin{gathered} a=\sqrt{pp'},\\ A=\frac{1}{2}\frac{1}{\sqrt{4a^2-(p+p')^2}}=-\frac{1}{2(p-p')\sqrt{-1}},\quad L=-2\sqrt{pp'},\\ f''=\frac{2\sqrt{pp'}}{(p-p')\sqrt{-1}},\quad f'=-\frac{(p+p')^2}{(p-p')\sqrt{-1}},\quad f=\frac{2pp'\sqrt{pp'}}{(p-p')\sqrt{-1}}. \end{gathered}\]
Donc
\[P=\frac{1}{(p-p')\sqrt{-1}}[2pp'\sqrt{pp'}-(p+p')^2x+2\sqrt{pp'}x^2].\]
Donc
\[A.\log\frac{P+\sqrt{R}}{P-\sqrt{R}}=\frac{1}{p-p'}\Sic{L25}.\operatorname{arc\,tang}\frac{\sqrt{R}}{P\sqrt{-1}},\]
et enfin \NFolio{II}{124}\[\begin{aligned} \int\frac{dx}{\sqrt{(x^2-p^2)(x^2-p'^2)}}&=-2\sqrt{pp'}\int\frac{dx}{(x-\sqrt{pp'})\sqrt{(x^2-p^2)(x^2-p'^2)}}\\ &-\frac{1}{p-p'}.\operatorname{arc\,tang}\frac{(p-p')\sqrt{(x^2-p^2)(x^2-p'^2)}}{2pp'\sqrt{pp'}-(p+p')^2x+2\sqrt{pp'}.x^2}. \end{aligned}\]
On a
\[\begin{aligned} (x^2-p^2)(x^2-p'^2)&=(x-p)(x-p')(x+p)(x+p')\\ &=[x^2-(p+p')x+pp'][x^2+(p+p')x+pp']. \end{aligned}\]
Soit \(p+p'=q\), et \(pp'=r\), on aura
\[\begin{gathered} p^2-qp+r=0,\\ p=\frac{1}{2}q+\frac{1}{2}\sqrt{q^2-4r},\quad p'=\frac{1}{2}q-\frac{1}{2}\sqrt{q^2-4r}\\ p-p'=\sqrt{q^2-4r},\quad \sqrt{pp'}=\sqrt{r}. \end{gathered}\]
Donc
\[\begin{aligned} \int\frac{dx}{\sqrt{(x^2+qx+r)(x^2-qx+r)}}&=-2\sqrt{r}\int\frac{dx}{(x-\sqrt{r})\sqrt{(x^2+qx+r)(x^2-qx+r)}}\\ &-\frac{1}{\sqrt{q^2-4r}}.\operatorname{arc\,tang}\frac{\sqrt{q^2-4r}\sqrt{(x^2+qx+r)(x^2-qx+r)}}{2r\sqrt{r}-q^2x+2\sqrt{r}.x^2}, \end{aligned}\]
la même formule qu'on a trouvée plus haut, mais sous une autre forme.

33. Il est à remarquer qu'on peut toujours supposer que \(P\) n'ait aucun facteur commun avec \(R\); car soit \(R=R'r\) et \(P=P'r\), on aura
\[\begin{aligned} &\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}=\log\frac{P'r+Q\sqrt{R'r}}{P'r-Q\sqrt{R'r}}\\ &=\log\frac{P'\sqrt{r}+Q\sqrt{R'}}{P'\sqrt{r}-Q\sqrt{R'}}=\frac{1}{2}\log\frac{(P'\sqrt{r}+Q\sqrt{R'})^2}{(P'\sqrt{r}-Q\sqrt{R'})^2}\\ &=\frac{1}{2}\log\frac{P'^2r+Q^2R'+2P'Q\sqrt{rR'}}{P'^2r+Q^2R'-2P'Q\sqrt{rR'}}=\frac{1}{2}\log\frac{P''+Q'\sqrt{R}}{P''-Q'\sqrt{R}}, \end{aligned}\]
expression dans laquelle \(P''=P'^2r+Q^2R'\) et \(Q'=2P'Q\); et il est évident que \(P''\) n'a point de facteurs communs avec \(R\); donc etc.

Voilà la raison par laquelle nous avons trouvé la même formule de réduction pour l'intégrale \(\int\frac{dx}{\sqrt{R}}\), soit en supposant \(P\) facteur de \(R\), soit non. Néanmoins il est utile de supposer \(P\) facteur de \(R\), car les calculs deviennent par là plus simples.

\ShortRule
\NFolio{II}{125}\Head{\emph{Problème II.}}
\Center{\emph{Trouver les conditions nécessaires pour que}}
\noindent \[\int\frac{x^m+k^{(m-1)}x^{m-1}+\cdots+k'x+k}{x^m+l^{(m-1)}x^{m-1}+\cdots+l'x+l}\cdot\frac{dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]

\ShortRule
34. On peut se convaincre aisément par un raisonnement analogue à celui qu'on a employé dans le problème précédent, qu'on doit faire
\[\begin{aligned} Q&=e+e'x+e''x^2+\cdots+e^{(n-1)}x^{n-1}+x^n,\\ P&=f+f'x+f''x^2+\cdots+f^{(n+1)}x^{n+1}+f^{(n+2)}x^{n+2}, \end{aligned}\]
\(n\) étant un nombre entier quelconque qui satisfait à la condition:
\[2n+4\geqq m.\]
Soit
\[x^m+l^{(m-1)}x^{m-1}+\cdots+l'x+l=(x-a)(x-a')(x-a'')\ldots(x-a^{(m-1)}).\]
Pour que \(\frac{M}{N}\) soit réductible à la forme:
\[\frac{x^m+k^{(m-1)}x^{m-1}+\cdots+k}{x^m+l^{(m-1)}x^{m-1}+\cdots+l}=\frac{M'}{(x-a)(x-a')(x-a'')\ldots(x-a^{(m-1)})},\]
il est clair, selon ce qu'on a vu précédemment, qu'on doit faire
\[\begin{gathered} N=P^2-Q^2R=C(x-a)^{\mu}(x-a')^{\mu'}\ldots(x-a^{(m-1)})^{\mu^{(m-1)}}=CS,\\ \text{où}\quad 2n+4=\mu+\mu'+\mu''+\cdots+\mu^{(m-1)}. \end{gathered}\tag{1}\]
Il s'agit maintenant de satisfaire à cette équation.

35. \emph{Première méthode.} Supposons que
\[(x-a)^{\mu}(x-a')^{\mu'}\ldots(x-a^{(m-1)})^{\mu^{(m-1)}}=g+g'x+g''x^2+\cdots+g^{(2n+3)}x^{2n+3}+x^{2n+4},\]
on aura \NFolio{II}{126}\[\begin{aligned} P^2-Q^2R&=C(g+g'x+g''x^2+\cdots+g^{(2n+3)}x^{2n+3}+x^{2n+4})\\ &=(f+f'x+f''x^2+\cdots+f^{(n+2)}x^{n+2})^2\\ &-(e+e'x+\cdots+e^{(n-1)}x^{n-1}+x^n)^2(\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4). \end{aligned}\]
En développant et comparant les coefficiens, on trouvera l'équation générale:
\[\left\{\begin{aligned} &ff^{(p)}+f'f^{(p-1)}+f''f^{(p-2)}+f'''f^{(p-3)}+\cdots\\ &-\alpha(ee^{(p)}+e'e^{(p-1)}+e''e^{(p-2)}+e'''e^{(p-3)}+\cdots)\\ &-\beta(ee^{(p-1)}+e'e^{(p-2)}+e''e^{(p-3)}+e'''e^{(p-4)}+\cdots)\\ &-\gamma(ee^{(p-2)}+e'e^{(p-3)}+e''e^{(p-4)}+e'''e^{(p-5)}+\cdots)\\ &-\delta(ee^{(p-3)}+e'e^{(p-4)}+e''e^{(p-5)}+e'''e^{(p-6)}+\cdots)\\ &-\varepsilon(ee^{(p-4)}+e'e^{(p-5)}+e''e^{(p-6)}+e'''e^{(p-7)}+\cdots) \end{aligned}\right\}=\frac{1}{2}Cg^{(p)}.\tag{2}\]

En faisant dans cette équation successivement \(p=0,\penalty300 1,\penalty300 2,\penalty300 3,\penalty300 4\ldots 2n+3,\penalty300 2n+4\), on obtiendra \(2n+5\) équations, et ces \(2n+5\) équations contiennent les conditions qui résultent de l'équation (1).

On peut par ces équations déterminer les coefficiens \(e\), \(e'\) etc. \(f\), \(f'\), \(f''\), etc. en fonction de \(C\), \(a\), \(a'\), \(a''\), etc.

Déterminons maintenant la valeur de \(g^{(p)}\). En prenant le logarithme on a
\[\log(g+g'x+g''x^2+\cdots+x^{2n+4})=\mu\log(x-a)+\mu'\log(x-a')+\cdots,\]
donc en différentiant
\[\frac{g'+2g''x+\cdots+(2n+4)x^{2n+3}}{g+g'x+g''x^2+\cdots+x^{2n+4}}=\frac{\mu}{x-a}+\frac{\mu'}{x-a'}+\cdots,\]
donc
\[\begin{aligned} g'+2g''x+\cdots+(2n+4)x^{2n+3}&=\mu\frac{x^{2n+4}+g^{(2n+3)}x^{2n+3}+\cdots+g'x+g}{x-a}\\ &+\mu'\frac{x^{2n+4}+g^{(2n+3)}x^{2n+3}+\cdots+g'x+g}{x-a'}\\ &+\mu''\frac{x^{2n+4}+g^{(2n+3)}x^{2n+3}+\cdots+g'x+g}{x-a''}\\ &+\ldots \end{aligned}\]
Le coefficient de \(x^p\) dans \(\frac{S}{x-a}\) est \(-\left(\frac{g^{(p)}}{a}+\frac{g^{(p-1)}}{a^2}+\cdots+\frac{g}{a^{p+1}}\right)\). Donc il est aisé de voir qu'on aura \NFolio{II}{127}\[\left\{\begin{aligned} &g^{(p)}\left(\frac{\mu}{a}+\frac{\mu'}{a'}+\frac{\mu''}{a''}+\cdots\right)\\ &+g^{(p-1)}\left(\frac{\mu}{a^2}+\frac{\mu'}{a'^2}+\frac{\mu''}{a''^2}+\cdots\right)\\ &+g^{(p-2)}\left(\frac{\mu}{a^3}+\frac{\mu'}{a'^3}+\frac{\mu''}{a''^3}+\cdots\right)\\ &+\ldots\\ &+g'\left(\frac{\mu}{a^p}+\frac{\mu'}{a'^p}+\frac{\mu''}{a''^p}+\cdots\right)\\ &+g\left(\frac{\mu}{a^{p+1}}+\frac{\mu'}{a'^{p+1}}+\frac{\mu''}{a''^{p+1}}+\cdots\right) \end{aligned}\right\}=-(p+1)g^{(p+1)}.\tag{3}\]
En faisant \(p=0,\penalty300 1,\penalty300 2,\penalty300 3\) etc., on déterminera aisément les quantités \(g'\), \(g''\), etc. en fonction de \(g\), et celle-ci est égale à \(a^{\mu}a'^{\mu'}a''^{\mu''}\ldots(a^{(m-1)})^{\mu^{(m-1)}}\).

36. \emph{Seconde méthode.} Soit \(P=Fx\), \(Q=fx\), \(R=\varphi x\), on aura d'abord, en faisant \(x=a, a', a''\) etc., les \(m\) équations suivantes:
\[\begin{aligned} &(Fa)^2-(fa)^2\varphi a=0,\\ &(Fa')^2-(fa')^2\varphi a'=0,\\ &(Fa'')^2-(fa'')^2\varphi a''=0,\\ &\Dots\\ &(Fa^{(m-1)})^2-(fa^{(m-1)})^2\varphi a^{(m-1)}=0. \end{aligned}\]
De ces équations on tire
\[\left\{\begin{aligned} &Fa=\pm fa\sqrt{\varphi a}=ifa\sqrt{\varphi a},\\ &Fa'=\pm fa'\sqrt{\varphi a'}=i'fa'\sqrt{\varphi a'},\\ &Fa''=\pm fa''\sqrt{\varphi a''}=i''fa''\sqrt{\varphi a''},\\ &\Dots\\ &Fa^{(m-1)}=\pm fa^{(m-1)}.\sqrt{\varphi a^{(m-1)}}=i^{(m-1)}.fa^{(m-1)}.\sqrt{\varphi a^{(m-1)}}. \end{aligned}\right.\tag{4}\]

En différentiant la première \(\mu-1\) fois, la seconde \(\mu'-1\) fois etc. par rapport à \(a\), on obtiendra des équations qui deviennent toutes de la forme:
\[d^pFa=\pm\left(d^pfa\sqrt{\varphi a}+pd^{p-1}fa.d\sqrt{\varphi a}+\frac{p(p-1)}{2}d^{p-2}fa.d^2\sqrt{\varphi a}+\cdots+fa.d^p\sqrt{\varphi a}\right).\tag{5}\]

On aura des équations semblables par rapport à \(a'\), \(a''\) etc., et en faisant dans ces équations \NFolio{II}{128}\[\begin{aligned} &p=0, 1, 2, 3, 4\ldots\mu-1,\\ &p=0, 1, 2, 3, 4\ldots\mu'-1,\\ &p=0, 1, 2, 3, 4\ldots\mu''-1,\\ &\text{etc.} \end{aligned}\]
on obtiendra les équations nécessaires pour déterminer \(e\), \(e'\), \(e''\), etc. \(f\), \(f'\), \(f''\), etc.

Ces équations ont l'avantage d'être linéaires par rapport à \(e,\penalty300 e',\penalty300 e'',\ldots f,\penalty300 f',\penalty300 f''\ldots\), ce qui facilite beaucoup la détermination de ces quantités.

37. Il reste maintenant à trouver les coefficiens \(k,\penalty300 k',\penalty300 k'',\ldots\) et \(A\). On a
\[M=A\frac{\left(2N\frac{dP}{dx}-P\frac{dN}{dx}\right)}{Q}\]
et
\[\frac{M}{N}=A\frac{\left(2\frac{dP}{dx}-P\frac{dN}{Ndx}\right)}{Q};\]
or \(\frac{dN}{Ndx}=\frac{\mu}{x-a}+\frac{\mu'}{x-a'}+\frac{\mu''}{x-a''}+\cdots\), donc
\[\frac{dN}{Ndx}=\frac{h+h'x+h''x^2+\cdots+h^{(m-1)}x^{m-1}}{l+l'x+l''x^2+\cdots+l^{(m-1)}x^{m-1}+x^m}=\frac{t}{S'},\]
et
\[\frac{M}{N}=A\frac{\left(2\frac{dP}{Qdx}S'-\frac{Pt}{Q}\right)}{S'}=\frac{k+k'x+k''x^2+\cdots+k^{(m-1)}x^{m-1}+x^m}{S'};\]
donc
\[k+k'x+\cdots+k^{(m-1)}x^{m-1}+x^m=A\frac{2\frac{dP}{dx}S'-Pt}{Q}.\tag{6}\]
En développant le second membre, on aura aisément les valeurs des coefficiens \(k\), \(k'\), \(k''\), etc. et \(A\).

Ces coefficiens peuvent aussi être déterminés comme il suit. Soit \(x=a\), on aura \(S'=0\) et \(t=\mu(a-a')(a-a'')(a-a''')\ldots\), donc
\[k+k'a+k''a^2+\cdots+a^m=-\mu A\frac{Fa}{fa}(a-a')(a-a'')(a-a''')\ldots,\]
or \(\frac{Fa}{fa}=\pm\sqrt{\varphi a}=i\sqrt{\varphi a}\); donc
\[k+k'a+k''a^2+\cdots+a^m=-i\mu A\sqrt{\varphi a}.(a-a')(a-a'')\ldots,\] \NFolio{II}{129}ou bien, en faisant \(t=\psi x\),
\[k+k'a+k''a^2+k'''a^3+\cdots+a^m=-iA\sqrt{\varphi a}.\psi a.\]
En mettant au lieu de \(a\) successivement \(a\), \(a'\), \(a''\) etc., on aura les équations suivantes:
\[\left\{\begin{aligned} &k+k'a+k''a^2+\cdots+k^{(m-1)}a^{m-1}+a^m=-iA\sqrt{\varphi a}.\psi a,\\ &k+k'a'+k''a'^2+\cdots+k^{(m-1)}a'^{(m-1)}+a'^m=-i'A\sqrt{\varphi a'}.\psi a',\\ &k+k'a''+k''a''^2+\cdots+k^{(m-1)}a''^{(m-1)}+a''^m=-i''A\sqrt{\varphi a''}.\psi a'',\\ &\Dots\\ &k+k'a^{(m-1)}+k''a^{(m-1)^2}+\cdots+k^{(m-1)}a^{(m-1)^{(m-1)}}+a^{(m-1)^m}=-i^{(m-1)}A\sqrt{\varphi a^{(m-1)}}.\psi a^{(m-1)}. \end{aligned}\right.\tag{7}\]

Au moyen de ces équations il est aisé de déterminer \(k\), \(k'\), \(k''\), \(k'''\), etc. en fonction de \(A\), \(a\), \(a'\), \(a''\), etc. On trouvera
\[A=\frac{1}{f^{(n+2)}[(2n+4)l^{(m-1)}-h^{(m-2)}]+f^{(n+1)}(2n+2-h^{(m-1)})};\]
or
\[\begin{gathered} h^{(m-1)}=\mu+\mu'+\mu''+\cdots=2n+4,\\ \left.\begin{aligned} h^{(m-2)}=&-\mu(a'+a''+a'''+\cdots)\\ &-\mu'(a+a''+a'''+\cdots)\\ &-\mu''(a+a'+a'''+\cdots)\\ &-\ldots \end{aligned}\right\}=\left\{\begin{aligned} &\mu(l^{(m-1)}+a)\\ &+\mu'(l^{(m-1)}+a')\\ &+\mu''(l^{(m-1)}+a'')\\ &+\ldots \end{aligned}\right. \end{gathered}\]
donc
\[h^{(m-2)}=(2n+4)l^{(m-1)}+\mu a+\mu'a'+\mu''a''+\cdots;\]
on tire de là
\[A=-\frac{1}{(\mu a+\mu'a'+\mu''a''+\cdots)f^{(n+2)}+2f^{(n+1)}}.\tag{8}\]

38. Appliquons ce qui précède au cas où \(\mu=\mu'=\mu''=\cdots=1\). Dans ce cas on a \(m=2n+4\). Les seules équations qui sont nécessaires dans ce cas, sont les équations (4) et (7). Considérons d'abord les équations (4)
\[\begin{aligned} &f+f'a+f''a^2+\cdots+f^{(n+2)}a^{n+2}=ifa\sqrt{\varphi a},\\ &f+f'a'+f''a'^2+\cdots+f^{(n+2)}a'^{n+2}=i'fa'\sqrt{\varphi a'},\\ &f+f'a''+f''a''^2+\cdots+f^{(n+2)}a''^{n+2}=i''fa''\sqrt{\varphi a''},\\ &\Dots\\ &f+f'a^{(m-1)}+f''a^{(m-1)^2}+\cdots+f^{(n+2)}a^{(m-1)^{(n+2)}}=i^{(m-1)}fa^{(m-1)}\sqrt{\varphi a^{(m-1)}}. \end{aligned}\] \NFolio{II}{130}On peut aisément éliminer les quantités \(f\), \(f'\), \(f''\) etc. de la manière suivante:

On a, comme on sait,
\[\frac{a^{m-p-2}}{(a-a')(a-a'')(a-a''')\ldots}+\frac{a'^{m-p-2}}{(a'-a)(a'-a'')\ldots}+\frac{a''^{m-p-2}}{(a''-a)(a''-a')\ldots}+\cdots=0,\]
\(p\) étant un nombre entier positif; ou bien
\[\frac{a^p}{\psi a}+\frac{a'^p}{\psi a'}+\frac{a''^p}{\psi a''}+\cdots+\frac{a^{(m-1)^p}}{\psi a^{(m-1)}}=0,\]
lorsque \(p<m-1\), c'est-à-dire \(p<2n+3\). Donc si l'on multiplie la première des équations précédentes par \(\frac{a^p}{\psi a}\), la seconde par \(\frac{a'^p}{\psi a'}\) etc., et qu'on les ajoute ensuite, il est aisé de voir que la somme des premiers membres devient égale à zéro si \(p<n+1\). On a donc
\[i\frac{a^p\sqrt{\varphi a}}{\psi a}fa+i'\frac{a'^p\sqrt{\varphi a'}}{\psi a'}fa'+\cdots=0.\tag{9}\]
En faisant dans cette équation successivement \(p=0,\penalty300 1,\penalty300 2,\penalty300 3,\ldots n\), on obtiendra \(n+1\) équations par lesquelles on déterminera les \(n\) quantités \(e,\penalty300 e',\penalty300 e'',\ldots e^{(n-1)}\), et on trouvera de plus la relation qui doit avoir lieu entre les quantités \(a\), \(a'\), \(a''\), \(a'''\) etc.

39. Supposons que \(n=0\). Dans ce cas on aura
\[fa=fa'=fa''=\cdots=1;\]
donc l'équation précédente devient
\[\begin{aligned} &\frac{i\sqrt{\varphi a}}{(a-a')(a-a'')(a-a''')}+\frac{i'\sqrt{\varphi a'}}{(a'-a)(a'-a'')(a'-a''')}\\ &+\frac{i''\sqrt{\varphi a''}}{(a''-a)(a''-a')(a''-a''')}+\frac{i'''\sqrt{\varphi a'''}}{(a'''-a)(a'''-a')(a'''-a'')}=0. \end{aligned}\]
C'est la relation qui existe entre les quatre quantités \(a\), \(a'\), \(a''\), \(a'''\).

Les équations (4) deviennent
\[\begin{aligned} &f+f'a+f''a^2=i\sqrt{\varphi a},\\ &f+f'a'+f''a'^2=i'\sqrt{\varphi a'},\\ &f+f'a''+f''a''^2=i''\sqrt{\varphi a''},\\ &f+f'a'''+f''a'''^2=i'''\sqrt{\varphi a'''}. \end{aligned}\] \NFolio{II}{131}En multipliant la première par \(\frac{1}{a(a-a')(a-a'')(a-a''')}\) etc., et en ajoutant ensuite, on aura
\[\begin{aligned} &f.\left(\frac{1}{a(a-a')(a-a'')(a-a''')}+\frac{1}{a'(a'-a)(a'-a'')(a'-a''')}+\cdots\right)\\ &=\frac{i\sqrt{\varphi a}}{a(a-a')(a-a'')(a-a''')}+\frac{i'\sqrt{\varphi a'}}{a'(a'-a)(a'-a'')(a'-a''')}+\cdots, \end{aligned}\]
d'où
\[\begin{aligned} &-f=i\frac{a'a''a'''}{(a-a')(a-a'')(a-a''')}\sqrt{\varphi a}+i'\frac{aa''a'''}{(a'-a)(a'-a'')(a'-a''')}\sqrt{\varphi a'}\\ &+i''\frac{aa'a'''}{(a''-a)(a''-a')(a''-a''')}\sqrt{\varphi a''}+i'''\frac{aa'a''}{(a'''-a)(a'''-a')(a'''-a'')}\sqrt{\varphi a'''}. \end{aligned}\]
De la même manière
\[f''=\frac{i\sqrt{\varphi a}}{(a-a')(a-a'')}+\frac{i'\sqrt{\varphi a'}}{(a'-a)(a'-a'')}+\frac{i''\sqrt{\varphi a''}}{(a''-a)(a''-a')},\]
et ensuite
\[f'=\frac{i\sqrt{\varphi a}}{a-a'}+\frac{i'\sqrt{\varphi a'}}{a'-a}-(a+a')f''.\]
Connaissant \(f\), \(f'\), \(f''\), on aura aisément la valeur de \(A\) par l'équation (8), qui devient dans ce cas
\[A=-\frac{1}{(a+a'+a''+a''')f''+2f'};\]
\(k\), \(k'\), \(k''\) et \(k'''\) se déterminent par les équations (7).

On peut aussi déterminer les coefficiens de la manière suivante. Soit
\[R=(x-p)(x-p')(x-p'')(x-p''');\]
si dans les équations
\[P=\sqrt{R+C.S},\quad S=l+l'x+l''x^2+l'''x^3+x^4=\theta x,\]
on fait \(x=p,\penalty300 p',\penalty300 p'',\penalty300 p'''\), on obtiendra
\[\begin{aligned} &f+pf'+p^2f''=\sqrt{C}.\sqrt{\theta p},\\ &f+p'f'+p'^2f''=\sqrt{C}.\sqrt{\theta p'},\\ &f+p''f'+p''^2f''=\sqrt{C}.\sqrt{\theta p''},\\ &f+p'''f'+p'''^2f''=\sqrt{C}.\sqrt{\theta p'''}. \end{aligned}\]

En éliminant \(f\), \(f'\) et \(f''\), il restera l'équation: \NFolio{II}{132}\[\begin{aligned} 0&=\frac{\sqrt{(p-a)(p-a')(p-a'')(p-a''')}}{(p-p')(p-p'')(p-p''')}+\frac{\sqrt{(p'-a)(p'-a')(p'-a'')(p'-a''')}}{(p'-p)(p'-p'')(p'-p''')}\\ &+\frac{\sqrt{(p''-a)(p''-a')(p''-a'')(p''-a''')}}{(p''-p)(p''-p')(p''-p''')}+\frac{\sqrt{(p'''-a)(p'''-a')(p'''-a'')(p'''-a''')}}{(p'''-p)(p'''-p')(p'''-p'')}, \end{aligned}\]
qui exprime la relation entre \(a\), \(a'\), \(a''\), \(a'''\), et qui est plus simple que celle trouvée plus haut.

40. Supposons maintenant que \(m=2\). Dans ce cas on peut faire les suppositions suivantes:
\[\begin{aligned} 1)&\quad P^2-Q^2R=C(x-a)(x-a')^{2n+3},\\ 2)&\quad P^2-Q^2R=C(x-a)^2(x-a')^{2n+2},\\ 3)&\quad P^2-Q^2R=C(x-a)^3(x-a')^{2n+1},\\ &\Dots\\ n+2)&\quad P^2-Q^2R=C(x-a)^{n+2}.(x-a')^{n+2}. \end{aligned}\]
Dans tous ces cas les équations (7) deviennent
\[\begin{aligned} &k+k'a+a^2=-A\mu(a-a').\sqrt{\varphi a},\\ &k+k'a'+a'^2=-A\mu'(a'-a).\sqrt{\varphi a'}, \end{aligned}\]
d'où l'on tire
\[\begin{aligned} &k'=-(a+a')-A(\mu\sqrt{\varphi a}+\mu'\sqrt{\varphi a'}),\\ &k=aa'+A(a'\mu\sqrt{\varphi a}+a\mu'\sqrt{\varphi a'}). \end{aligned}\]
Les autres coefficiens se déterminent par l'équation (5). Je vais les évaluer dans les cas où \(n=0\) et \(n=1\).

1. Lorsque \(n=0\), on peut faire
\[\begin{aligned} \text{a)}&\quad P^2-R=C(x-a)(x-a')^3,\\ \text{b)}&\quad P^2-R=C(x-a)^2(x-a')^2. \end{aligned}\]

a) Si \(P^2-R=C(x-a)(x-a')^3\). Dans ce cas l'équation (5) donne
\[\begin{aligned} Fa&=\sqrt{\varphi a},\\ Fa'&=\sqrt{\varphi a'},\\ d(Fa')&=\frac{1}{2}\frac{d\varphi a'}{\sqrt{\varphi a'}},\\ d^2(Fa')&=\frac{1}{2}\frac{d^2\varphi a'}{\sqrt{\varphi a'}}-\frac{1}{4}\frac{(d\varphi a')^2}{\sqrt{(\varphi a')^3}}, \end{aligned}\] \NFolio{II}{133}ou bien
\[\begin{aligned} f+f'a+f''a^2&=\sqrt{\varphi a},\\ f+f'a'+f''a'^2&=\sqrt{\varphi a'},\\ f'+2f''a'&=\frac{1}{2}\cdot\frac{\varphi'a'}{\sqrt{\varphi a'}},\\ 2f''&=\frac{1}{2}\cdot\frac{\varphi''a'}{\sqrt{\varphi a'}}-\frac{1}{4}\cdot\frac{(\varphi'a')^2}{\sqrt{(\varphi a')^3}}; \end{aligned}\]
donc
\[\begin{gathered} f''=\frac{1}{8}\cdot\frac{2\varphi a'.\varphi''a'-(\varphi'a')^2}{\varphi a'\sqrt{\varphi a'}},\\ f'=\frac{1}{2}\cdot\frac{\varphi'a'}{\sqrt{\varphi a'}}-\frac{a'}{4}\cdot\frac{2\varphi a'.\varphi''a'-(\varphi'a')^2}{\varphi a'\sqrt{\varphi a'}},\\ f=\sqrt{\varphi a\Sic{M0391}}-\frac{a'}{2}\cdot\frac{\varphi'a'}{\sqrt{\varphi a'}}+\frac{a'^2}{8}\cdot\frac{2\varphi a'.\varphi''a'-(\varphi'a')^2}{\varphi a'\sqrt{\varphi a'}}, \end{gathered}\]
et la relation entre \(a\) et \(a'\) devient
\[\sqrt{\varphi a}-\sqrt{\varphi a'}-\frac{1}{2}(a-a')\frac{\varphi'a'}{\sqrt{\varphi a'}}-\frac{1}{8}(a-a')^2\frac{2\varphi a'.\varphi''a'-(\varphi'a')^2}{\varphi a'\sqrt{\varphi a'}}=0,\]
ou
\[\sqrt{\varphi a}.\sqrt{\varphi a'}=\varphi a'+\frac{1}{2}(a-a')\varphi'a'+\frac{1}{8}(a-a')^2\frac{2\varphi a'.\varphi''a'-(\varphi'a')^2}{\varphi a'}.\]
On aura ensuite \(A\) par l'équation
\[A=-\frac{1}{(a+3a')f''+2f'}.\]

41. On peut aussi trouver ces équations de la manière suivante. On a
\[P=\sqrt{R+C(x-a)(x-a')^3}.\]
Soit
\[R=(x-p)(x-p')(x-p'')(x-p''');\]
si nous faisons \(x=p,\penalty300 p',\penalty300 p'',\penalty300 p'''\), nous aurons
\[\begin{aligned} &f+f'p+f''p^2=\sqrt{C}.\sqrt{(p-a)(p-a')}.(p-a'),\\ &f+f'p'+f''p'^2=\sqrt{C}.\sqrt{(p'-a)(p'-a')}.(p'-a'),\\ &f+f'p''+f''p''^2=\sqrt{C}.\sqrt{(p''-a)(p''-a')}.(p''-a'),\\ &f+f'p'''+f''p'''^2=\sqrt{C}.\sqrt{(p'''-a)(p'''-a')}.(p'''-a'). \end{aligned}\]
En éliminant \(f\), \(f'\) et \(f''\), on aura entre \(a\) et \(a'\) la relation suivante: \NFolio{II}{134}\[\left.\begin{aligned} &\frac{(p-a')\sqrt{(p-a)(p-a')}}{(p-p')(p-p'')(p-p''')}+\frac{(p'-a')\sqrt{(p'-a)(p'-a')}}{(p'-p)(p'-p'')(p'-p''')}\\ &+\frac{(p''-a')\sqrt{(p''-a)(p''-a')}}{(p''-p)(p''-p')(p''-p''')}+\frac{(p'''-a')\sqrt{(p'''-a)(p'''-a')}}{(p'''-p)(p'''-p')(p'''-p'')} \end{aligned}\right\}=0.\]

b) Si \(P^2-R=C(x-a)^2(x-a')^2\). Dans ce cas l'équation (5) donne
\[\begin{aligned} f+f'a+f''a^2&=\sqrt{\varphi a},\\ f+f'a'+f''a'^2&=\sqrt{\varphi a'},\\ f'+2f''a&=\frac{1}{2}.\frac{\varphi'a}{\sqrt{\varphi a}},\\ f'+2f''a'&=\frac{1}{2}.\frac{\varphi'a'}{\sqrt{\varphi a'}}. \end{aligned}\]
Des deux dernières équations on tire
\[\begin{aligned} f''&=\frac{1}{4}\cdot\frac{\varphi'a}{(a-a')\sqrt{\varphi a}}+\frac{1}{4}\cdot\frac{\varphi'a'}{(a'-a)\sqrt{\varphi a'}},\\ f'&=\frac{1}{2}\cdot\frac{a'.\varphi'a}{(a'-a)\sqrt{\varphi a}}+\frac{1}{2}\cdot\frac{a\varphi'.\Sic{M0392}a'}{(a-a')\sqrt{\varphi a'}}. \end{aligned}\]
En substituant ces valeurs dans les deux premières équations, on en tirera
\[f=\frac{1}{4}\cdot\frac{aa'}{a-a'}\cdot\frac{\varphi'a}{\sqrt{\varphi a}}+\frac{1}{4}\cdot\frac{aa'}{a'-a}\cdot\frac{\varphi'a'}{\sqrt{\varphi a'}}-\frac{a'\sqrt{\varphi a}-a\sqrt{\varphi a'}}{a-a'},\]
et
\[\sqrt{\varphi a}-\sqrt{\varphi a'}-\frac{1}{4}(a-a')\left(\frac{\varphi'a}{\sqrt{\varphi a}}+\frac{\varphi'a'}{\sqrt{\varphi a'}}\right)=0.\]
On a ensuite
\[A=-\frac{1}{2(a+a')f''+2f'}=-\frac{2}{\frac{\varphi'a}{\sqrt{\varphi a}}+\frac{\varphi'a'}{\sqrt{\varphi a'}}}.\]
En substituant ces valeurs dans les expressions de \(k\) et \(k'\), on obtiendra:
\[\begin{aligned} k&=aa'-4\frac{a'\sqrt{\varphi a}+a\sqrt{\varphi a'}}{\frac{\varphi'a}{\sqrt{\varphi a}}+\frac{\varphi'a'}{\sqrt{\varphi a'}}}=aa'+2b,\\ k'&=-(a+a')+4\frac{\sqrt{\varphi a}+\sqrt{\varphi a'}}{\frac{\varphi'a}{\sqrt{\varphi a}}+\frac{\varphi'a'}{\sqrt{\varphi a'}}}=-(a+a')+2b'. \end{aligned}\]
Par ces valeurs on a \NFolio{II}{135}\[\begin{aligned} \frac{k+k'x+x^2}{(x-a)(x-a')}&=\frac{aa'-(a+a')x+x^2+2b+2b'x}{(x-a)(x-a')}\\ &=1+\frac{2b+2b'x}{(x-a)(x-a')}. \end{aligned}\]
Donc on aura
\[\int\frac{dx}{\sqrt{\varphi x}}=-\int\frac{(2b+2b'x)}{(x-a)(x-a')}\cdot\frac{dx}{\sqrt{\varphi x}}+A.\log\frac{P+\sqrt{\varphi x}}{P-\sqrt{\varphi x}}.\]
La relation entre \(a\) et \(a'\) peut aussi s'exprimer de la manière suivante:
\[\begin{aligned}&\frac{(p-a)(p-a')}{(p-p')(p-p'')(p-p''')}+\frac{(p'-a)(p'-a')}{(p'-p)(p'-p'')(p'-p''')}\\ &\quad-\frac{(p''-a)(p''-a')}{(p''-p)(p''-p')(p''-p''')}-\frac{(p'''-a)(p'''-a')}{(p'''-p)(p'''-p')(p'''-p'')}=0,\end{aligned}\]
ou
\[(p+p'-p''-p''')aa'-(pp'-p''p''')(a+a')+pp'(p''+p''')-p''p'''(p+p')=0,\]
d'où l'on tire
\[a'=\frac{(pp'-p''p''')a+(p+p')p''p'''-(p''+p''')pp'}{(p+p'-p''-p''')a-pp'+p''p'''}.\]

42. Supposons maintenant que
\[P^2-R=C(x-p)(x-a)(x-a')^2,\]
\(x-p\) étant facteur de \(R\). On a donc
\[P=(x-p)(f+f'x),\]
donc
\[(f+f'x)^2=\frac{(x-p')(x-p'')(x-p''')}{x-p}+C.\frac{(x-a)(x-a')^2}{x-p}.\]
Faisons \(x=p'\ \Sic{M0393}p'', p'''\), on aura
\[\begin{aligned} f+f'p'&=\frac{(p'-a')}{\sqrt{p'-p}}\sqrt{C}.\sqrt{p'-a},\\ f+f'p''&=\frac{p''-a'}{\sqrt{p''-p}}\sqrt{C}.\sqrt{p''-a},\\ f+f'p'''&=\frac{p'''-a'}{\sqrt{p'''-p}}\sqrt{C}.\sqrt{p'''-a}. \end{aligned}\]
En éliminant \(f\) et \(f'\), on aura
\[\frac{(p'-a')\sqrt{p'-a}}{(p'-p'')(p'-p''')\sqrt{p'-p}}+\frac{(p''-a')\sqrt{p''-a}}{(p''-p')(p''-p''')\sqrt{p''-p}}+\frac{(p'''-a')\sqrt{p'''-a}}{(p'''-p')(p'''-p'')\sqrt{p'''-p}}=0,\]
d'où l'on tirera
\[a'=\frac{Bp'\sqrt{p'-a}+B'p''\sqrt{p''-a}+B''p'''\sqrt{p'''-a}}{B\sqrt{p'-a}+B'\sqrt{p''-a}+B''\sqrt{p'''-a}},\] \NFolio{II}{136}en faisant pour abréger
\[\begin{gathered} B=\frac{1}{(p'-p'')(p'-p''').\sqrt{p'-p}},\quad B'=\frac{1}{(p''-p')(p''-p''').\sqrt{p''-p}},\\ B''=\frac{1}{(p'''-p')(p'''-p'')\sqrt{p'''-p}}. \end{gathered}\]

43. Dans les trois numéros précédens nous avons considéré le cas où \(m=2\). Supposons maintenant \(m=1\). Dans ce cas on a
\[\begin{gathered} P^2-Q^2R=C(x-a)^{2n+4},\\ \int\frac{x+k}{x-a}\cdot\frac{dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}. \end{gathered}\]
\(k\) se détermine immédiatement par l'équation (7), qui donne
\[k=-a-\mu A.\sqrt{\varphi a}.\]
Les quantités \(A\), \(a\), \(f\), \(f'\), etc. \(e\), \(e'\)\Sic{M0396} \(e''\), etc. se déterminent par l'équation (5), qui donne les suivantes:
\[\begin{aligned} Fa&=fa.\sqrt{\varphi a},\\ dFa&=dfa.\sqrt{\varphi a}+fa.d\sqrt{\varphi a},\\ d^2Fa&=d^2fa.\sqrt{\varphi a}+2dfa.d\sqrt{\varphi a}+fa.d^2\sqrt{\varphi a},\\ &\Dots\\ d^{2n+3}Fa&=d^{2n+3}fa.\sqrt{\varphi a}+(2n+3)d^{2n+2}fa.d\sqrt{\varphi a}\\ &+\frac{(2n+3)(2n+2)}{2}.d^{2n+1}fa.d^2\sqrt{\varphi a}+\cdots. \end{aligned}\]

Par ces équations, qui sont toutes linéaires par rapport à \(f\), \(f'\), \(f''\), etc. \(e\), \(e'\), \(e''\) etc., on peut déterminer ces quantités et \(a\), mais par des calculs assez longs. Je donnerai dans la suite une méthode sûre et directe de déterminer ces quantités dans tous les cas. Pour le moment je vais résoudre le problème en supposant
\[Q=1,\quad\text{et}\quad P^2-R=C(x-p)(x-a)^3,\]
\(x-p\) étant facteur de \(R\), et \(R=(x-p)(x-p')(x-p'')(x-p''')\). Soit
\[P=(x-p)(f+f'x),\]
d'où
\[(f+f'x)^2=\frac{(x-p')(x-p'')(x-p''')}{x-p}+C\frac{(x-a)^3}{x-p}.\] \NFolio{II}{137}En faisant successivement \(x=p', p'', p'''\), il viendra
\[\begin{aligned} f+f'p'&=\sqrt{C}.(p'-a)\sqrt{\frac{p'-a}{p'-p}},\\ f+f'p''&=\sqrt{C}.(p''-a)\sqrt{\frac{p''-a}{p''-p}},\\ f+f'p'''&=\sqrt{C}.(p'''-a)\sqrt{\frac{p'''-a}{p'''-p}}. \end{aligned}\]
On a de plus, en faisant \(x=0\),
\[f^2=\frac{p'p''p'''}{p}+\frac{C.a^3}{p}.\]
En éliminant \(f\) et \(f'\) entre les trois premières équations il viendra
\[\frac{(p'-a)\sqrt{\frac{p'-a}{p'-p}}}{(p'-p'')(p'-p''')}+\frac{(p''-a)\sqrt{\frac{p''-a}{p''-p}}}{(p''-p')(p''-p''')}+\frac{(p'''-a)\sqrt{\frac{p'''-a}{p'''-p}}}{(p'''-p')(p'''-p'')}=0.\]
De cette équation on peut tirer la valeur de \(a\), et celle-ci étant connue, on aura aisément les valeurs de \(f\), \(f'\) et \(C\), que je me dispenserai d'écrire.

44. De l'équation \(\int\frac{x+k}{x-a}\cdot\frac{dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\) on tire, en substituant la valeur de \(k=-a-\mu A\sqrt{\varphi a}\),
\[\int\frac{dx}{\sqrt{R}}-\mu A\sqrt{\varphi a}\int\frac{dx}{(x-a)\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}};\]
donc
\[\int\frac{dx}{(x-a)\sqrt{R}}=\frac{1}{\mu A\sqrt{\varphi a}}\cdot\int\frac{dx}{\sqrt{R}}-\frac{1}{\mu\sqrt{\varphi a}}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
De cette manière on trouvera donc toutes les intégrales de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\) qui peuvent se réduire à l'intégrale \(\int\frac{dx}{\sqrt{R}}\) à l'aide d'une fonction logarithmique de la forme \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\). Je donnerai dans la suite la résolution de ce problème dans toute sa généralité. Elle dépend, comme nous venons de le voir, de la résolution de l'équation
\[P^2-Q^2R=C(x-a)^{2n+4}.\]
Pour le moment je remarque qu'on peut lui donner la forme
\[P'^2-Q'^2.R'=C.\] \NFolio{II}{138}En effet, soit
\[\begin{aligned} P&=f_1+f_1'(x-a)+f_1''(x-a)^2+\cdots,\\ Q&=e_1+e_1'(x-a)+e_1''(x-a)^2+\cdots,\\ R&=\alpha'+\beta'(x-a)+\gamma'(x-a)^2+\delta'(x-a)^3+\varepsilon'(x-a)^4, \end{aligned}\]
et faisons \(y=\frac{1}{x-a}\), on aura, \(x-a=\frac{1}{y}\); donc
\[\begin{aligned} P&=f_1+f_1'\frac{1}{y}+f_1''\frac{1}{y^2}+\cdots=\frac{P'}{y^{n+2}},\\ Q&=e_1+e_1'\frac{1}{y}+e_1''\frac{1}{y^2}+\cdots=\frac{Q'}{y^n},\\ R&=\alpha'+\frac{\beta'}{y}+\frac{\gamma'}{y^2}+\frac{\delta'}{y^3}+\frac{\varepsilon'}{y^4}=\frac{R'}{y^4}, \end{aligned}\]
et en substituant et multipliant par \(y^{2n+4}\),
\[P'^2-Q'^2R'=C.\]
Donc si l'on peut résoudre cette équation, on peut aussi résoudre la proposée.

La résolution de l'équation précédente sera donnée dans le cours du problème suivant, qui consiste à déterminer \(k\) et \(R\) de la manière que l'intégrale \(\int\frac{(x+k)dx}{\sqrt{R}}\) devienne intégrable par la fonction logarithmique \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\).

45. Nous avons vu, dans ce qui précède, que si l'on a
\[\int\frac{x^m+k^{(m-1)}x^{m-1}+\cdots+k'x+k}{(x-a)(x-a')\ldots(x-a^{(m-1)})}\cdot\frac{dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
il en résulte nécessairement \(m+1\) conditions entre les \(2m\) quantités \(a,\penalty300 a',\penalty300 a'',\ldots a^{(m-1)},\penalty300 k,\penalty300 k'\ldots k^{(m-1)}\); on peut donc prendre \(m-1\), mais non pas un plus grand nombre de ces quantités, à volonté, et puis déterminer les autres. Il suit de là qu'on peut faire
\[\begin{aligned} \frac{x^m+k^{(m-1)}x^{m-1}+\cdots+k'x+k}{(x-a)(x-a')\ldots(x-a^{(m-1)})}&=\frac{x^n+k_1^{(n-1)}x^{n-1}+\cdots+k_1'x+k_1}{(x-a)(x-a')\ldots(x-a^{(n-1)})}\\ &+\frac{L}{x-c}+\frac{L'}{x-c'}+\cdots+\frac{L^{(n-1)}}{x-c^{(n-1)}}+\frac{L^{(n)}}{x-c^{(n)}}, \end{aligned}\]
\(k_1^{(n-1)},\penalty300 k_1^{(n-2)},\ldots k_1',\penalty300 k_1,\penalty300 a,\penalty300 a',\penalty300 a'',\ldots a^{(n-1)}\) étant quelconques, d'où il résulte qu'on peut exprimer l'intégrale
\[\int\frac{x^n+k_1^{(n-1)}x^{n-1}+\cdots+k_1'x+k_1}{(x-a)(x-a')\ldots(x-a^{(n-1)})}\cdot\frac{dx}{\sqrt{R}}\] \NFolio{II}{139}par \(n+1\) intégrales de la forme \(\int\frac{dx}{(x-c)\sqrt{R}}\).

On voit de même qu'on peut exprimer l'intégrale \(\int\frac{dx}{\sqrt{R}}\) par \(n\) intégrales de la forme \(\int\frac{dx}{(x-a)\sqrt{R}}\), dont \(n-1\) sont arbitraires par rapport à \(a\).

\ShortRule
\Head{\emph{Problème III.}}
\Center{\emph{Trouver toutes les intégrales de la forme \(\int\frac{(k+x)dx}{\sqrt{R}}\) qui peuvent être exprimées par la fonction \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\).}}
\ShortRule
46. Puisque \(\int\frac{(x+k)dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\), on aura en différentiant
\[\begin{gathered} x+k=\frac{M}{N},\quad M=A\frac{\left(2N\frac{dP}{dx}-P\frac{dN}{dx}\right)}{Q},\\ N=P^2-Q^2R. \end{gathered}\]
Pour que l'équation \(\frac{M}{N}=x+k\) puisse avoir lieu, il faut que \(N=\text{const.}=c\); on a donc les deux équations:
\[\begin{gathered} c(x+k)=2Ac\frac{dP}{Q.dx},\\ c=P^2-Q^2R; \end{gathered}\]
ou bien en supposant \(c=1\),
\[\begin{gathered} x+k=2A\frac{dP}{Q.dx},\\ 1=P^2-Q^2R. \end{gathered}\]

La première équation n'a aucune difficulté. Elle donne aisément les valeurs de \(A\) et \(k\), quand \(P\) et \(Q\) sont connus. En effet, soit
\[\begin{aligned} P&=f+f'x+\cdots+f^{(n+2)}x^{n+2},\\ Q&=e+e'x+\cdots+e^{(n)}x^n, \end{aligned}\] \NFolio{II}{140}on a en substituant
\[x+k=2A\frac{(n+2)f^{(n+2)}x^{n+1}+(n+1)f^{(n+1)}x^n+\cdots}{e^{(n)}x^n+e^{(n-1)}x^{n-1}+\cdots},\]
d'où l'on tire
\[\begin{aligned} 1&=\frac{2A(n+2)f^{(n+2)}}{e^{(n)}},\\ k&=\frac{2Af'}{e}; \end{aligned}\]
donc
\[\left\{\begin{aligned} A&=\frac{e^{(n)}}{(2n+4)f^{(n+2)}}\\ k&=\frac{f'e^{(n)}}{(n+2)ef^{(n+2)}}. \end{aligned}\right.\tag{1}\]
Considérons maintenant l'équation
\[P^2-Q^2R=1,\]
et cherchons à trouver les valeurs de \(P\) et \(Q\).

\emph{Première méthode.}

47. La méthode la plus simple qui s'offre est celle des coefficiens indéterminés. Substituant les valeurs de \(P\) et \(Q\) on obtiendra
\[\begin{aligned} &(f+f'x+f''x^2+\cdots+f^{(n+2)}x^{n+2})^2\\ &-(e+e'x+\cdots+e^{(n)}x^n)^2(\alpha+\beta x+\cdots+\varepsilon x^4)=1. \end{aligned}\]
En développant et comparant les coefficiens, on aura les équations suivantes au nombre de \(2n+5\):
\[\begin{gathered} f^2-\alpha e^2=1,\\ \left\{\begin{aligned} &ff^{(p)}+f'f^{(p-1)}+f''f^{(p-2)}+f'''f^{(p-3)}+\cdots\\ &-\alpha(ee^{(p)}+e'e^{(p-1)}+e''e^{(p-2)}+\cdots)\\ &-\beta(ee^{(p-1)}+e'e^{(p-2)}+e''e^{(p-3)}+\cdots)\\ &-\gamma(ee^{(p-2)}+e'e^{(p-3)}+e''e^{(p-4)}+\cdots)\\ &-\delta(ee^{(p-3)}+e'e^{(p-4)}+e''e^{(p-5)}+\cdots)\\ &-\varepsilon(ee^{(p-4)}+e'e^{(p-5)}+e''e^{(p-6)}+\cdots) \end{aligned}\right\}=0. \end{gathered}\tag{2}\]

En faisant dans cette équation successivement \(p=1, 2, 3\), etc. jusqu'à \(2n+4\), on aura les équations nécessaires pour satisfaire à l'équation \(P^2-Q^2R=1\). Ayant \(2n+5\) équations mais seulement \(2n+4\) coefficiens \NFolio{II}{141}indéterminés, il est clair qu'on obtiendra une relation entre les cinq quantités \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\).

En faisant dans l'équation (2) \(p=2n+4\), on obtiendra
\[f^{(n+2)2}-\varepsilon e^{(n)2}=0,\]
donc
\[f^{(n+2)}=e^{(n)}\sqrt{\varepsilon}.\]
En substituant cette valeur dans les expressions de \(A\) et de \(k\), elles deviennent
\[\left\{\begin{aligned} A&=\frac{1}{(2n+4)\sqrt{\varepsilon}},\\ k&=\frac{1}{(n+2)\sqrt{\varepsilon}}\frac{f'}{e}. \end{aligned}\right.\tag{3}\]

48. Avant d'aller plus loin je vais appliquer la méthode précédente en supposant \(n=0\). On a dans ce cas \(Q=e\), \(P=f+f'x+f''x^2\). Les équations (2) deviennent donc
\[\begin{aligned} f^2-\alpha e^2&=1,\\ 2ff'-\beta e^2&=0,\\ f'^2+2ff''-\gamma e^2&=0,\\ 2f'f''-\delta e^2&=0,\\ f''^2-\varepsilon e^2&=0. \end{aligned}\]
On tire de ces équations
\[\begin{aligned} f''&=e\sqrt{\varepsilon}=\frac{\delta\sqrt{\varepsilon}}{\sqrt{\beta^2\varepsilon-\alpha\delta^2}},\\ f'&=\frac{\delta e}{2\sqrt{\varepsilon}}=\frac{\delta^2}{2\sqrt{\beta^2\varepsilon^2-\alpha\varepsilon\delta^2}},\\ f&=\frac{\beta e}{\delta}\sqrt{\varepsilon}=\frac{\beta\sqrt{\varepsilon}}{\sqrt{\beta^2\varepsilon-\alpha\delta^2}},\\ e&=\frac{\delta}{\sqrt{\beta^2\varepsilon-\alpha\delta^2}}. \end{aligned}\]
En substituant ces valeurs dans l'équation \(f'^2+2ff''-\gamma e^2=0\), il viendra
\[\frac{\delta^2}{4\varepsilon}+\frac{2\beta\varepsilon}{\delta}-\gamma=0,\quad \gamma=\frac{\delta^2}{4\varepsilon}+\frac{2\beta\varepsilon}{\delta}.\]
Celle-ci est donc la relation qui doit avoir lieu entre les quantités \(\beta\), \(\gamma\), \(\delta\) et \(\varepsilon\). Il est remarquable que \(\alpha\) ne s'y trouve point.

\NFolio{II}{142}Par les équations (3) on a ensuite
\[A=\frac{1}{4\sqrt{\varepsilon}},\quad k=\frac{\delta}{4\varepsilon}.\]
On a donc
\[\int\frac{\left(x+\frac{\delta}{4\varepsilon}\right)dx}{\sqrt{\alpha+\beta x+\left(\frac{\delta^2}{4\varepsilon}+2\frac{\beta\varepsilon}{\delta}\right)x^2+\delta x^3+\varepsilon x^4}}=\frac{1}{4\sqrt{\varepsilon}}\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
Au reste cette intégrale est facile à trouver; car en faisant \(x+\frac{\delta}{4\varepsilon}=y\), on aura
\[\int\frac{ydy}{\sqrt{\alpha^1+\gamma^1\Sic{M0401}y^2+\varepsilon y^4}},\]
intégrale facile à trouver par les méthodes connues.

49. Les équations (2) ont l'inconvénient de ne pas être linéaires. On peut trouver un système d'équations linéaires qui les remplacent de la manière suivante. En mettant \(\frac{1}{y}\) au lieu de \(x\) dans l'équation
\[P^2-Q^2R=1,\]
on obtiendra une équation de la forme
\[(Fy)^2-(fy)^2\varphi y=y^{2n+4},\]
dans laquelle
\[\begin{aligned} Fy&=fy^{n+2}+f'y^{n+1}+\cdots+f^{(n+2)},\\ fy&=ey^n+e'y^{n-1}+\cdots+e^{(n)},\\ \varphi y&=\alpha y^4+\beta y^3+\gamma y^2+\delta y+\varepsilon. \end{aligned}\]
Il est clair que l'équation
\[Fy=fy.\sqrt{\varphi y}\]
aura lieu dans la supposition de \(y=0\), en la différentiant \(2n+3\) fois de suite. On a donc les équations suivantes:
\[\begin{aligned} Fy&=fy.\sqrt{\varphi y},\\ dFy&=dfy.\sqrt{\varphi y}+fy.d\sqrt{\varphi y},\\ d^2Fy&=d^2fy.\sqrt{\varphi y}+2dfy.d\sqrt{\varphi y}+fy.d^2\sqrt{\varphi y},\\ &\Dots\\ d^{2n+3}Fy&=d^{2n+3}fy.\sqrt{\varphi y}+(2n+3)d^{2n+2}fy.d\sqrt{\varphi y}\\ &+\frac{(2n+3)(2n+2)}{2}d^{2n+1}fy.d^2\sqrt{\varphi y}+\cdots. \end{aligned}\]

\NFolio{II}{143}En faisant dans ces équations \(y=0\), on aura
\[\begin{aligned} Fy&=f^{(n+2)},\\ \frac{dFy}{dy}&=f^{(n+1)},\\ \frac{d^2Fy}{dy^2}&=1.2.f^{(n)},\\ &\Dots\\ \frac{d^pFy}{dy^p}&=1.2.3\ldots p.f^{(n+2-p)},\\ &\Dots\\ \frac{d^{n+2}Fy}{dy^{n+2}}&=1.2.3\ldots(n+2).f,\\ \frac{d^{n+2+p}Fy}{dy^{n+p+2}}&=0. \end{aligned}\]
De même
\[\begin{aligned} fy&=e^{(n)},\\ \frac{dfy}{dy}&=e^{(n-1)},\\ \frac{d^2fy}{dy^2}&=1.2.e^{(n-2)},\\ &\Dots\\ \frac{d^nfy}{dy^n}&=1.2.3\ldots n.e,\\ \frac{d^{n+p}fy}{dy^{n+p}}&=0,\\ \sqrt{\varphi y}&=\sqrt{\varepsilon},\\ \frac{d\sqrt{\varphi y}}{dy}&=\frac{d\varphi y}{2dy.\sqrt{\varphi y}}=\frac{\delta}{2\sqrt{\varepsilon}},\\ \frac{d^2\sqrt{\varphi y}}{dy^2}&=\frac{d^2\varphi y}{2dy^2.\sqrt{\varphi y}}-\frac{(d\varphi y)^2}{4dy^2\varphi y\sqrt{\varphi y}}=\frac{\gamma}{\sqrt{\varepsilon}}-\frac{\delta^2}{4\varepsilon\sqrt{\varepsilon}},\\ \frac{d^3\sqrt{\varphi y}}{dy^3}&=\frac{1}{dy^3}\left(\frac{d^3\varphi y}{2\sqrt{\varphi y}}-\frac{3d\varphi y.d^2\varphi y}{4\varphi y\sqrt{\varphi y}}+\frac{3(d\varphi y)^3}{8(\varphi y)^2\sqrt{\varphi y}}\right),\\ \frac{d^3\sqrt{\varphi y}}{dy^3}&=\frac{3\beta}{\sqrt{\varepsilon}}-\frac{3\gamma\delta}{2\varepsilon\sqrt{\varepsilon}}+\frac{3\delta^3}{8\varepsilon^2\sqrt{\varepsilon}}. \end{aligned}\]
De la même manière on trouvera \(\frac{d^4\sqrt{\varphi y}}{dy^4}\) etc. en supposant \(y=0\). Pour plus de simplicité, je désigne par \(c^{(p)}\) la valeur de \(\frac{d^p\sqrt{\varphi y}}{dy^p}\) en y faisant \(y=0\).

\NFolio{II}{144}En substituant les valeurs trouvées, on obtiendra les équations suivantes:
\[\begin{aligned} f^{(n+2)}&=ce^{(n)},\\ f^{(n+1)}&=ce^{(n-1)}+c'e^{(n)},\\ f^{(n)}&=ce^{(n-2)}+c'e^{(n-1)}+\frac{1}{2}c''e^{(n)},\\ f^{(n-1)}&=ce^{(n-3)}+c'e^{(n-2)}+\frac{1}{2}c''e^{(n-1)}+\frac{1}{2.3}c'''e^{(n)},\\ &\Dots\\ f^{(n-p+2)}&=ce^{(n-p)}+c'e^{(n-p+1)}+\frac{c''}{2}e^{(n-p+2)}+\frac{c'''}{2.3}e^{(n-p+3)}+\cdots\\ &\cdots+\frac{c^{(k)}}{.2.3\ldots k}.e^{(n-p+k)}+\cdots+\frac{c^{(p)}}{.2.3\ldots p}e^{(n)}\Sic{M0403},\\ &\Dots\\ f''&=ce+c'e'+\frac{c''}{2}e''+\frac{c'''}{2.3}e'''+\cdots+\frac{c^{(n)}}{2.3\ldots n}e^{(n)},\\ f'&=c'e+\frac{c''}{2}e'+\frac{c'''}{2.3}e''+\cdots+\frac{c^{(n+1)}}{2.3\ldots(n+1)}.e^{(n)},\\ f&=\frac{c''}{2}e+\frac{c'''}{2.3}e'+\frac{c''''}{2.3.4}e''+\cdots+\frac{c^{(n+2)}}{2.3\ldots(n+2)}e^{(n)},\\ 0&=\frac{c'''}{2.3}e+\frac{c''''}{2.3.4}e'+\frac{c'''''}{2.3.4.5}e''+\cdots+\frac{c^{(n+3)}}{2.3\ldots(n+3)}e^{(n)},\\ 0&=\frac{c''''}{2.3.4}e+\frac{c'''''}{2.3.4.5}e'+\cdots+\frac{c^{(n+4)}}{2.3\ldots(n+4)}e^{(n)},\\ &\Dots\\ 0&=\frac{c^{(p)}}{2.3\ldots p}e+\frac{c^{(p+1)}}{2.3\ldots(p+1)}e'+\cdots+\frac{c^{(n+p)}}{2.3\ldots(n+p)}e^{(n)},\\ &\Dots\\ 0&=\frac{c^{(n+3)}}{2.3\ldots(n+3)}e+\frac{c^{(n+4)}}{2.3\ldots(n+4)}e'+\cdots+\frac{c^{(2n+3)}}{2.3\ldots(2n+3)}e^{(n)}. \end{aligned}\]

50. Ces équations sont, comme on le voit, très commodes pour déterminer les coefficiens \(e\), \(e'\), \(e''\) etc. et \(f\), \(f'\), \(f''\) etc. Les \(n+1\) dernières donnent les coefficiens \(e', e'',\ldots e^{(n)}\) en \(e\), et de plus une relation entre les quantités \(c'''\), \(c''''\) etc. Les \(n+2\)\Sic{XII_144} premières donnent ensuite immédiatement les coefficiens \(f\), \(f'\), \(f''\) etc. en \(e\). Celui-ci est arbitraire et disparaît du résultat, comme il est aisé de le voir. Si l'on fait \(k=0\), on aura \(f'=0\), d'où il résultera une seconde relation entre les quantités \(c'\), \(c''\) etc. Au reste cette supposition ne diminue pas la généralité du problème; car en faisant dans le résultat \(x=y+k\), on aura la même intégrale que si l'on n'avait pas supposé \(k=0\). Soit donc \(f'=0\), on voit que \NFolio{II}{145}\[\int\frac{xdx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}}\]
peut s'exprimer par des logarithmes, toutes les fois qu'on a entre les quantités \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) les deux relations qui résultent de l'élimination des quantités \(e\), \(e'\), \(e''\) etc. des \(n+2\) équations
\[\begin{aligned} 0&=c'e+\frac{c''}{2}e'+\cdots+\frac{c^{(n+1)}}{1.2\ldots(n+1)}e^{(n)},\\ 0&=\frac{c'''}{2.3}e+\frac{c''''}{2.3.4}e'+\cdots+\frac{c^{(n+3)}}{1.2\ldots(n+3)}e^{(n)},\\ &\Dots\\ 0&=\frac{c^{(n+3)}}{2.3\ldots(n+3)}e+\cdots+\frac{c^{(2n+3)}}{1.2.3\ldots(2n+3)}e^{(n)}. \end{aligned}\]

51. Appliquons ce qui précède aux cas où \(n=0\) et \(n=1\). Dans le premier cas on aura
\[f''=ce,\quad f'=c'e,\quad f=\frac{c''}{2}e,\quad 0=c'''.\]
La dernière équation donne
\[0=\frac{3\beta}{\sqrt{\varepsilon}}-\frac{3\gamma\delta}{2\varepsilon\sqrt{\varepsilon}}+\frac{3\delta^3}{8\varepsilon^2\sqrt{\varepsilon}},\]
d'où \(\gamma=\frac{2\varepsilon\beta}{\delta}+\frac{\delta^2}{4\varepsilon}\), comme nous avons trouvé plus haut.

Soit maintenant \(n=1\). Dans ce cas on a
\[\begin{aligned} 0&=c'e+\frac{c''}{2}e',\quad\text{d'où}\quad &0&=2c'+c''\frac{e'}{e},\\ 0&=\frac{c'''}{2.3}e+\frac{c''''}{2.3.4}e',&0&=4c'''+c''''\frac{e'}{e},\\ 0&=\frac{c''''}{2.3.4}e+\frac{c'''''}{2.3.4.5}e',&0&=5c''''+c'''''\frac{e'}{e}. \end{aligned}\]
En éliminant \(\frac{e'}{e}\) il viendra:
\[\begin{aligned} c'c''''-2c''c'''&=0,\\ 2c'c'''''-5c''c''''&=0. \end{aligned}\]

De ces deux équations on tirera, en faisant \(\varepsilon=1\) et \(\beta=-\alpha\), ce qui est permis:
\[\delta=2\quad\text{et}\quad\gamma=-3.\]
On a donc
\[R=x^4+2x^3-3x^2-\alpha x+\alpha.\] \NFolio{II}{146}On trouvera de même
\[c=1,\quad c'=1,\quad c''=-4,\quad c'''=-3\alpha+12,\]
donc \(e'=-\frac{2c'}{c''}e=\frac{1}{2}e=1\), en faisant \(e=2\),
\[\begin{gathered} f'''=e'=1,\quad f''=e+e'=3,\quad f'=e-2e'=0,\\ f=\frac{1}{2}c''.e+\frac{1}{2.3}c'''.e'=-\frac{\alpha}{2}-2,\quad k=0,\quad A=\frac{1}{6}; \end{gathered}\]
donc
\[\int\frac{xdx}{\sqrt{x^4+2x^3-3x^2-\alpha x+\alpha}}=\frac{1}{6}\log\frac{x^3+3x^2-2-\frac{\alpha}{2}+(x+2)\sqrt{x^4+2x^3-3x^2-\alpha x+\alpha}}{x^3+3x^2-2-\frac{\alpha}{2}-(x+2)\sqrt{x^4+2x^3-3x^2-\alpha x+\alpha}}.\]

52. De l'équation \(P^2-1=Q^2R\) on tire
\[(P+1)(P-1)=Q^2R=P'^2Q'^2R'R'',\]
en faisant \(\mathrm{Q}=P'Q'\)\Sic{M0406} et \(R=R'R''\). On aura donc
\[\begin{gathered} P+1=P'^2R',\\ P-1=Q'^2R'', \end{gathered}\]
d'où l'on tire
\[P=\frac{1}{2}(P'^2R'+Q'^2R''),\quad 2=P'^2R'-Q'^2R''.\]
Cette équation est plus simple que l'équation \(P^2-Q^2R=1\).

En multipliant par \(R'\) on aura
\[(P'R')^2-Q'^2R=2R'.\]
On peut donc mettre \(P'R'\) et \(Q'\) à la place de \(P\) et \(Q\) dans l'expression \(\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\); mais il faut observer que \(A\) change de valeur.

Pour montrer l'usage de l'équation
\[2=P'^2R'-Q'^2R'',\]
soit
\[R'=x^2+2qx+p,\quad R''=x^2+2q'x+p',\]
et \(P'\) et \(Q'\) deux constantes. On aura
\[\begin{gathered} 2=pP'^2-p'Q'^2+2(qP'^2-q'Q'^2)x+(P'^2-Q'^2)x^2,\\ P'^2=Q'^2,\quad q=q',\quad 2=pP'^2-p'Q'^2,\\ P'=Q'=\frac{\sqrt{2}}{\sqrt{p-p'}}, \end{gathered}\] \NFolio{II}{147}\[\begin{gathered} P=P'^2R'-1=\frac{2}{p-p'}(x^2+2qx+p)-1=\frac{2x^2+4qx+p+p'}{p-p'},\\ Q=P'Q'=P'^2=\frac{2}{p-p'},\quad k=\frac{1}{2}\frac{f'}{e}=\frac{1}{2}\frac{\frac{4q}{p-p'}}{\frac{2}{p-p'}}=q,\quad A=\frac{1}{4}; \end{gathered}\]
donc
\[\int\frac{(x+q)dx}{\sqrt{(x^2+2qx+p)(x^2+2qx+p')}}=\frac{1}{4}\log\frac{2x^2+4qx+p+p'+2\sqrt{R}}{2x^2+4qx+p+p'-2\sqrt{R}},\]
ce qu'on peut aisément vérifier en faisant \(x+q=y\).

Soit maintenant
\[P'=\frac{x+m}{c},\quad Q'=\frac{x+m'}{c}.\]
On aura
\[2c^2=(x^2+2mx+m^2)(x^2+2qx+p)-(x^2+2m'x+m'^2)(x^2+2q'x+p'),\]
d'où l'on tire
\[\begin{aligned} 2c^2&=m^2p-m'^2p',\\ 0&=m^2q-m'^2q'+mp-m'p',\\ 0&=p-p'+4mq-4m'q'+m^2-m'^2,\\ 0&=q-q'+m-m'. \end{aligned}\]
Soit \(q+q'=r\), on aura
\[\begin{aligned} 2q&=r+m'-m,\\ 2q'&=r+m-m',\\ p&=\frac{1}{2}r(3m'-m)+\frac{1}{2}m^2-\frac{1}{2}m'^2-mm',\\ p'&=\frac{1}{2}r(3m-m')+\frac{1}{2}m'^2-\frac{1}{2}m^2-mm',\\ 2c^2&=\frac{1}{2}r(m'-m)^3+\frac{1}{2}(m-m')(m^3-m^2m'-m'^2m+m'^3). \end{aligned}\]
Par là on obtiendra
\[\begin{gathered} P=P'^2R'-1=\frac{(x^2+2mx+m^2)(x^2+2qx+p)-c^2}{c^2},\\ Q=P'Q'=\frac{x^2+(m+m')x+mm'}{c^2}, \end{gathered}\]
donc
\[e=\frac{mm'}{c^2},\quad f'=\frac{2mp+2m^2q}{c^2},\quad n=2,\]
d'où
\[k=\frac{1}{(n+2)\sqrt{\varepsilon}}\cdot\frac{f'}{e}=\frac{1}{4}\cdot\frac{2mp+2m^2q}{mm'};\] \NFolio{II}{148}or
\[\begin{aligned} 2mp&=r(3mm'-m^2)+m^3-m'^2m-2m^2m',\\ 2m^2q&=rm^2+m'm^2-m^3, \end{aligned}\]
donc
\[\begin{gathered} 2mp+2m^2q=3rmm'-m'^2m-m^2m',\\ k=\frac{1}{4}(3r-m'-m). \end{gathered}\]

L'intégrale cherchée a donc la forme
\[\int\frac{(x+k)dx}{\sqrt{R}}.\]
Soit \(k=0\), on aura \(r=\frac{m+m'}{3}\), donc
\[2q=\frac{4}{3}m'-\frac{2}{3}m,\quad 2q'=\frac{4}{3}m-\frac{2}{3}m',\]
d'où
\[\begin{gathered} m=2q'+q,\quad m'=2q+q',\\ 3m'-m=5q+q',\quad 3m-m'=5q'+q,\\ \frac{1}{2}m^2=2q'^2+2qq'+\frac{1}{2}q^2,\quad \frac{1}{2}m'^2=2q^2+2qq'+\frac{1}{2}q'^2,\\ mm'=5qq'+2q^2+2q'^2,\quad r=q+q'; \end{gathered}\]
donc
\[p=\frac{q+q'}{2}(5q+q')-\frac{1}{2}q'^2-\frac{7}{2}q^2-5qq',\]
c'est-à-dire
\[p=-q^2-2qq';\]
de même
\[p'=-q'^2-2qq'.\]
On a donc en substituant
\[\begin{gathered} R=(x^2+2qx-q^2-2qq')(x^2+2q'x-q'^2-2qq'),\\ \int\frac{x.dx}{\sqrt{(x^2+2qx-q^2-2qq')(x^2+2q'x-q'^2-2qq')}}=\frac{1}{4}\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\\ \begin{aligned} \text{où}\quad P&=(x^2+2qx-q^2-2qq')(x+q+2q'),\\ Q&=x+q'+2q; \end{aligned} \end{gathered}\]
ou bien
\[\begin{gathered} \int\frac{xdx}{\sqrt{(x^2+2qx-q^2-2qq')(x^2+2q'x-q'^2-2qq')}}\\ =\frac{1}{4}\log\frac{(x+q+2q')\sqrt{x^2+2qx-q^2-2qq'}+(x+q'+2q)\sqrt{x^2+2q'x-q'^2-2qq'}}{(x+q+2q')\sqrt{x^2+2qx-q^2-2qq'}-(x+q'+2q)\sqrt{x^2+2q'x-q'^2-2qq'}}. \end{gathered}\]

\NFolio{II}{149}53. \emph{Seconde méthode.}

Dans ce qui précède nous avons réduit la résolution de l'équation
\[P^2-Q^2R=1\]
à la résolution d'un système d'équations linéaires; mais comme l'élimination des inconnues entre ces équations est assez laborieuse, et qu'on a de la peine à en déduire un résultat général, je vais donner une autre méthode pour la résolution de cette équation, qui n'ait pas les inconvéniens de la précédente, et qui donne une relation générale qui doit avoir lieu entre les quantités constantes dans \(R\), pour que l'équation proposée soit résoluble.

Soit \(r^2\) le plus grand carré parfait contenu dans \(R\), on peut faire
\[R=r^2+s,\]
où \(r\) est du second degré et \(s\) du premier. En substituant cette valeur de \(R\) dans l'équation proposée, elle deviendra
\[P^2-Q^2r^2-Q^2s=1.\]
Il est clair que le premier coefficient de \(P\) doit être le même que le premier coefficient de \(Qr\); on peut donc faire
\[P=Qr+Q_1,\]
le degré de \(Q_1\) étant moindre qui\Sic{M0407} celui de \(P\). En substituant cette valeur de \(P\) on aura
\[Q_1^2+2QQ_1r-Q^2s=1.\]
Soit \(Q\) du degré \(n\), il est clair que \(Q_1\) est du degré \(n-1\). Soit maintenant \(v\) la plus grande fonction entière contenue dans \(\frac{r}{s}\), il est clair qu'on a
\[r=sv+u,\]
\(v\) étant du premier degré et \(u\) une constante. En mettant cette valeur au lieu de \(r\) dans l'équation ci-dessus, on obtiendra
\[Q_1^2+2QQ_1u+Qs(2vQ_1-Q)=1.\]
On voit sans peine qu'en faisant
\[Q=2vQ_1+Q_2,\]
le degré de \(Q_2\) devient moindre que celui de \(Q\).

En substituant on aura
\[(1+4uv)Q_1^2+2Q_1Q_2(u-sv)-sQ_2^2=1,\]
ou bien \NFolio{II}{150}\[s_1Q_1^2-2r_1Q_1Q_2-sQ_2^2=1,\]
en faisant
\[s_1=1+4uv,\quad r_1=r-2u.\]
Puisque le degré de \(Q_2\) est moindre que \(n\), il est aisé de voir que \(Q_2\) est du degré \(n-2\).

Cela posé, soit
\[r_1=s_1v_1+u_1,\]
\(u_1\) étant une constante, on aura
\[s_1Q_1(Q_1-2v_1Q_2)-2Q_1Q_2u_1-sQ_2^2=1;\]
donc en faisant
\[Q_1=2v_1Q_2+Q_3,\]
\(Q_3\) sera d'un degré moindre que celui de \(Q_1\). En substituant on aura
\[s_1Q_3^2+2r_2Q_2Q_3-s_2Q_2^2=1,\]
en faisant \(s_2=s+4u_1v_1\), \(r_2=r_1-2u_1\), \(Q_3\) étant du degré \(n-3\).

Cette équation est semblable à la précédente, d'où il suit qu'on peut la réduire de la même manière à l'équation
\[s_3Q_3^2-2r_3Q_3Q_4-s_2Q_4^2=1,\]
dans laquelle on a
\[\begin{gathered} r_2=v_2s_2+u_2,\quad u_2\text{ étant constant},\\ Q_2=2v_2Q_3+Q_4,\quad Q_4\text{ étant du degré }n-4,\\ s_3=s_1+4u_2v_2,\\ r_3=r_2-2u_2. \end{gathered}\]

En réduisant cette équation de la même manière, et ainsi de suite, on parviendra enfin à une équation qui, dans le cas où \(n\) est un nombre pair \(2\alpha\), sera de la forme:
\[s_{2\alpha-1}Q_{2\alpha+1}^2+2r_{2\alpha}Q_{2\alpha}Q_{2\alpha+1}-s_{2\alpha}Q_{2\alpha}^2=1;\]
si \(n\) est un nombre impair \(2\alpha'+1\), elle sera de la forme:
\[s_{2\alpha'+1}Q_{2\alpha'+1}^2-2r_{2\alpha'+1}Q_{2\alpha'+1}Q_{2\alpha'+2}-s_{2\alpha'}Q_{2\alpha'+2}^2=1.\]
\(Q_{2\alpha+1}\) est d'un degré moindre que celui de \(Q_{2\alpha}\), et \(Q_{2\alpha'+2}\) est d'un degré moindre que celui de \(Q_{2\alpha'+1}\). Maintenant \(Q_{2\alpha}\) est du degré \(n-2\alpha=0\), donc \(Q_{2\alpha}\) est une quantité constante; donc \(Q_{2\alpha+1}=0\); on a donc
\[-s_{2\alpha}Q_{2\alpha}^2=1.\] \NFolio{II}{151}Si \(n=2\alpha'+1\), on aura de même
\[s_{2\alpha'+1}Q_{2\alpha'+1}^2=1;\]
donc en général
\[s_nQ_n^2=(-1)^{n+1},\]
\(Q_n\) étant une quantité constante. De là il suit aussi que \(s_n\) est une quantité constante. Donc

“Toutes les fois que l'équation
\[P^2-Q^2R=1\]
est résoluble en fonctions entières, il faut que l'une des quantités
\[s, s_1, s_2, s_3, s_4,\quad\text{etc.}\]
soit constante, et réciproquement. De plus, si \(s_n\) est la première des quantités \(s\), \(s_1\), \(s_2\), etc. qui est constante, \(P\) est du degré \(n+2\) et \(Q\) du degré \(n\)“.

Il suit de là que pour trouver toutes les valeurs que \(R\) peut avoir, il faut faire successivement \(s\), \(s_1\), \(s_2\), \(s_3\), etc. égal à une quantité constante.

54. Il s'agit maintenant de déterminer les quantités \(s_1\), \(s_2\), \(s_3\) etc. \(r_1\), \(r_2\), \(r_3\), etc. \(v_1\), \(v_2\), \(v_3\), etc. \(u_1\), \(u_2\), \(u_3\), etc. Les équations desquelles on doit les déduire, ont, comme on le voit par ce qui précède, les formes suivantes:
\[s_m=s_{m-2}+4u_{m-1}v_{m-1},\tag{1}\]
\[r_m=r_{m-1}-2u_{m-1},\tag{2}\]
\[r_m=s_mv_m+u_m.\tag{3}\]
On peut de ces équations en déduire une autre qui est de la plus grande utilité dans cette recherche.

En multipliant la première des équations précédentes par \(s_{m-1}\), on aura
\[s_{m-1}s_m=s_{m-2}s_{m-1}+4u_{m-1}v_{m-1}s_{m-1}.\]
De la seconde équation on tire
\[2u_{m-1}=r_{m-1}-r_m;\]
donc en substituant
\[s_{m-1}s_m=s_{m-2}s_{m-1}+(r_{m-1}-r_m)2v_{m-1}s_{m-1}.\]
De l'équation (3) on tire en mettant \(m-1\) au lieu de \(m\), et en multipliant par 2,
\[2r_{m-1}=2s_{m-1}v_{m-1}+2u_{m-1}.\]
En ajoutant cette équation à l'équation (2), on aura
\[2v_{m-1}s_{m-1}=r_{m-1}+r_m.\] \NFolio{II}{152}On aura donc
\[s_{m-1}s_m=s_{m-1}s_{m-2}+(r_{m-1}+r_m)(r_{m-1}-r_m);\]
c'est-à-dire
\[s_{m-1}s_m+r_m^2=s_{m-1}s_{m-2}+r_{m-1}^2.\]
Il suit de là que la quantité
\[s_{m-1}s_m+r_m^2\]
est indépendante de \(m\); donc on aura
\[s_{m-1}s_m+r_m^2=ss_1+r_1^2;\]
mais \(s_1=1+4uv\), et \(r_1=r-2u\); donc
\[ss_1+r_1^2=s+r^2+4u(vs-r+u);\]
mais \(vs=r-u\), donc
\[ss_1+r_1^2=r^2+s=R.\]
Donc on aura quel que soit \(m\)
\[s_{m-1}s_m+r_m^2=r^2+s=R,\tag{4}\]
ce qui est bien remarquable.

55. Faisons dans l'équation précédente \(m=n\), on aura
\[\mu.s_{n-1}+r_n^2=r^2+s,\]
en supposant \(s_n=\text{const.}=\mu\). De cette équation on tire
\[r_n=r,\quad s_{n-1}=\frac{s}{\mu}.\]
On a de même
\[s_{n-1}.s_{n-2}+r_{n-1}^2=r_1^2+ss_1=r^2+s;\]
donc
\[\frac{s}{\mu}(s_{n-2}-\mu s_1)=r_1^2-r_{n-1}^2;\]
donc
\[s_{n-2}=\mu s_1,\quad\text{si}\quad r_{n-1}=r_1.\]
Cela a effectivement lieu, car on a
\[r_n=s_nv_n+u_n=\mu v_n+u_n,\]
d'où
\[v_n=\frac{r_n}{\mu},\quad\text{et}\quad u_n=0.\]
Maintenant
\[r_{n-1}=s_{n-1}v_{n-1}+u_{n-1}=\frac{s}{\mu}v_{n-1}+u_{n-1},\]
or \(r_{n-1}=r_n+2u_{n-1}=r+2u_{n-1}\), donc \NFolio{II}{153}\[r=\frac{s}{\mu}v_{n-1}-u_{n-1};\]
mais \(r=sv+u\), donc
\[v_{n-1}=\mu v,\quad u_{n-1}=-u,\]
donc
\[r_{n-1}=sv-u=r-2u=r_1,\]
et par conséquent
\[s_{n-2}=\mu s_1.\]

On démontre de la même manière que
\[\begin{aligned} r_{n-k}&=r_k,\\ s_{n-k}&=s_{k-1}\mu^{\pm1},\\ v_{n-k}&=v_{k-1}\mu^{\mp1},\\ u_{n-k}&=-u_{k-1}. \end{aligned}\]
Le signe supérieur a lieu si \(k\) est pair, et l'inférieur si \(k\) est impair.

Soit \(n\) un nombre impair \(2\alpha+1\), on aura, en faisant \(k=\alpha+1\),
\[\begin{aligned} r_\alpha&=r_{\alpha+1},\\ s_\alpha&=s_\alpha\mu^{\pm1},\\ v_\alpha&=v_\alpha\mu^{\mp1},\\ u_\alpha&=-u_\alpha, \end{aligned}\]
donc \(\mu=1\). Donc, si \(n\) est un nombre impair, on a
\[\begin{aligned} s_{n-k}&=s_{k-1},\\ v_{n-k}&=v_{k-1}. \end{aligned}\]
On a aussi \(u_\alpha=0\). Donc:

“Toutes les fois que l'équation \(P^2-Q^2R=1\) est résoluble en supposant \(Q\) une fonction d'un degré impair \(2\alpha+1\), on a \(u_\alpha=0\)“. L'inverse a aussi lieu, ce qu'il est aisé de voir.

Lorsque \(n\) est un nombre pair \(2\alpha\), on a
\[u_{\alpha-1}+u_\alpha=0\]
pour condition de la résolubilité de l'équation \(P^2-Q^2R=1\). On voit aisément que ces conditions sont bien plus simples que la condition mentionnée plus haut que \(s_n\) doit être une quantité constante.

56. Connaissant la valeur de \(Q_n\) par l'équation
\[s_nQ_n^2=(-1)^{n+1},\] \NFolio{II}{154}on aura les valeurs de \(P\) et \(Q\) par les équations suivantes:
\[\begin{aligned} Q_{n-1}&=2v_{n-1}Q_n,\\ Q_{n-2}&=2v_{n-2}Q_{n-1}+Q_n,\\ Q_{n-3}&=2v_{n-3}Q_{n-2}+Q_{n-1},\\ &\Dots\\ Q_1&=2v_1Q_2+Q_3,\\ Q&=2vQ_1+Q_2,\\ P&=rQ+Q_1. \end{aligned}\]
La forme de ces équations conduit à exprimer la quantité \(\frac{P}{Q}\) par une fraction continue.

En effet il est aisé de voir qu'on a
\[\frac{P}{Q}=r+\cfrac{1}{2v+\cfrac{1}{2v_1+\cfrac{1}{2v_2+\cfrac{1}{2v_3+\ddots+\cfrac{1}{2v_{n-2}+\cfrac{1}{2v_{n-1}}}}}}}.\]
On a donc \(P\) et \(Q\) en transformant cette fraction en fraction ordinaire.

De cette expression on peut aussi déduire la valeur de \(\sqrt{R}\) en fraction continue. En effet, en posant \(n\) infini, on a \(\frac{P}{Q}=\sqrt{R}\), donc
\[\sqrt{R}=r+\cfrac{1}{2v+\cfrac{1}{2v_1+\cfrac{1}{2v_2+\cfrac{1}{2v_3+\ddots}}}}\]
Dans le cas où l'équation \(P^2-Q^2R=1\) est résoluble, cette fraction prend une forme remarquable, car elle devient dans ce cas périodique; ce dont il est aisé de se convaincre par ce qu'on a vu précédemment.

On voit aussi que si \(Q\) est du degré \(n\), les quantités \(v\), \(v_1\), \(v_2\), \(v_3\) etc. sont du premier degré, excepté
\[v_n, v_{2n+1}, v_{3n+2},\ldots v_{kn-k+\Sic{M0409}1}\quad\text{etc.},\]
qui sont toutes du second degré. En effet
\[\begin{aligned} v_n=v_{3n+2}=\cdots=v_{(2k+1)n+2k}&=\frac{r}{\mu},\\ v_{2n+1}=v_{4n+3}=\cdots=v_{2kn+2k-1}&=r. \end{aligned}\]

\NFolio{II}{155}57. Je vais maintenant déterminer les quantités \(v_m\), \(u_m\), \(s_m\) et \(r_m\) pour toute valeur de \(m\). Soit pour cela
\[\begin{aligned} r_m&=x^2+ax+b_m,\\ s_m&=c_m+p_mx,\\ v_m&=(g_m+x)\frac{1}{p_m}. \end{aligned}\]
\(a\) est le même pour toute valeur de \(m\), ce qu'il est aisé de voir. En substituant ces valeurs de \(r_m\), \(s_m\), et \(v_m\) dans les équations (1), (2) et (3), on aura
\[\begin{aligned} c_m+p_mx&=c_{m-2}+p_{m-2}x+4u_{m-1}(x+g_{m-1})\frac{1}{p_{m-1}},\\ x^2+ax+b_m&=x^2+ax+b_{m-1}-2u_{m-1},\\ x^2+ax+b_m&=(c_m+p_mx)(g_m+x)\frac{1}{p_m}+u_m. \end{aligned}\]
De ces équations on tire sans peine
\[\begin{aligned} c_m&=c_{m-2}+4\frac{u_{m-1}g_{m-1}}{p_{m-1}},\\ p_m&=p_{m-2}+4\frac{u_{m-1}}{p_{m-1}},\\ b_m&=b_{m-1}-2u_{m-1},\\ g_m&=a-\frac{c_m}{p_m},\\ u_m&=b_m-\frac{c_mg_m}{p_m},\\ b_m&=-b_{m-1}+2\frac{c_{m-1}}{p_{m-1}}\left(a-\frac{c_{m-1}}{p_{m-1}}\right). \end{aligned}\]

Au moyen de ces équations on peut successivement déterminer toutes les quantités
\[c_m, u_m, g_m, p_m\quad\text{et}\quad b_m;\]
mais en les combinant avec l'équation (4) on les déterminera de la plus simple manière. Cette équation donne
\[(c_{m-1}+p_{m-1}x)(c_m+p_mx)+(x^2+ax+b_m)^2=(x^2+ax+b)^2+c+px,\]
d'où l'on tire
\[\begin{aligned} c_{m-1}.c_m&=c+b^2-b_m^2,\\ p_{m-1}.p_m&=2(b-b_m),\\ c_{m-1}.p_m+c_m.p_{m-1}&=p+2a(b-b_m); \end{aligned}\] \NFolio{II}{156}en multipliant la dernière équation par \(c_{m-1}p_{m-1}\), on aura
\[c_{m-1}^2p_mp_{m-1}+p_{m-1}^2c_mc_{m-1}=[p+2a(b-b_m)]c_{m-1}p_{m-1};\]
en substituant dans cette équation la valeur de \(p_mp_{m-1}\) et de \(c_mc_{m-1}\), il vient
\[2c_{m-1}^2(b-b_m)+p_{m-1}^2(c+b^2-b_m^2)=[p+2a(b-b_m)]c_{m-1}p_{m-1},\]
et en divisant par \(p_{m-1}^2\),
\[2\frac{c_{m-1}^2}{p_{m-1}^2}(b-b_m)+c+b^2-b_m^2=[p+2a(b-b_m)]\frac{c_{m-1}}{p_{m-1}},\]
c'est-à-dire
\[2\frac{c_{m-1}}{p_{m-1}}\left(a-\frac{c_{m-1}}{p_{m-1}}\right)(b-b_m)=c+b^2-b_m^2-p\frac{c_{m-1}}{p_{m-1}};\]
mais on a
\[2\frac{c_{m-1}}{p_{m-1}}\left(a-\frac{c_{m-1}}{p_{m-1}}\right)=b_m+b_{m-1};\]
donc
\[(b_m+b_{m-1})(b-b_m)=c+b^2-b_m^2-p\frac{c_{m-1}}{p_{m-1}},\]
ou bien
\[p\frac{c_{m-1}}{p_{m-1}}=c+b^2-bb_{m-1}-bb_m+b_mb_{m-1};\]
d'où
\[p\frac{c_{m-1}}{p_{m-1}}=c+(b-b_{m-1})(b-b_m).\]
En substituant cette valeur dans l'équation
\[p^2(b_m+b_{m-1})=2p\frac{c_{m-1}}{p_{m-1}}\left(ap-p\frac{c_{m-1}}{p_{m-1}}\right),\]
on obtiendra
\[p^2(b_m+b_{m-1})=2[c+(b-b_{m-1})(b-b_m)][ap-c-(b-b_{m-1})(b-b_m)].\]
Cette équation donne une relation entre \(b_m\) et \(b_{m-1}\) et des quantités constantes. On peut donc déterminer \(b_m\) par \(b_{m-1}\), et ainsi trouver la valeur de \(b_m\) par des substitutions successives; mais comme \(b_m\) dans cette équation monte au second degré, il est plus facile de se servir de la methode\Sic{M0411} suivante.

En mettant \(m-1\) au lieu de \(m\), on aura
\[p^2(b_{m-1}+b_{m-2})=2[c+(b-b_{m-2})(b-b_{m-1})][ap-c-(b-b_{m-2})(b-b_{m-1})],\]
ou en développant
\[p^2(b_{m-1}+b_{m-2})=2(ap-2c)(b-b_{m-2})(b-b_{m-1})+2c(ap-c)-2(b-b_{m-2})^2(b-b_{m-1})^2;\]
en retranchant cette équation de celle-ci \NFolio{II}{157}\[p^2(b_m+b_{m-1})=2(ap-2c)(b-b_m)(b-b_{m-1})+2c(ap-c)-2(b-b_m)^2(b-b_{m-1})^2,\]
on obtiendra
\[p^2(b_m-b_{m-2})=2(ap-2c)(b-b_{m-1})(b_{m-2}-b_m)-2(b-b_{m-1})^2(b_m-b_{m-2})(b_m+b_{m-2}-2b),\]
et en divisant par \(b_m-b_{m-2}\),
\[p^2=-2(ap-2c)(b-b_{m-1})-2(b-b_{m-1})^2(b_m+b_{m-2}-2b),\]
d'où l'on tire
\[b_m=2b-b_{m-2}-\frac{(ap-2c)}{b-b_{m-1}}-\frac{\frac{1}{2}p^2}{(b-b_{m-1})^2}.\]
Voilà l'équation qui détermine \(b_m\).

Si l'on fait \(b-b_m=q_m\), on aura
\[q_m=-q_{m-2}+\frac{ap-2c}{q_{m-1}}+\frac{\frac{1}{2}p^2}{q_{m-1}^2},\]
ou bien
\[q_m=\frac{\frac{1}{2}p^2+(ap-2c)q_{m-1}-q_{m-2}q_{m-1}^2}{q_{m-1}^2}.\]

58. Avant de donner l'expression explicite de \(q_m\), je vais montrer comment on peut exprimer les quantités \(u_m\), \(p_m\), \(c_m\), et \(g_m\) par \(q_m\), \(q_{m-1}\) etc.

On a d'abord
\[u_m=\frac{b_m-b_{m+1}}{2}=\frac{1}{2}(q_{m+1}-q_m);\]
on a de même
\[\frac{c_{m-1}}{p_{m-1}}=\frac{c+q_{m-1}q_m}{p},\]
donc
\[\frac{c_m}{p_m}=\frac{c+q_mq_{m+1}}{p};\]
mais \(g_m=a-\frac{c_m}{p_m}\), donc
\[g_m=a-\frac{c+q_mq_{m+1}}{p}.\]
On a de plus \(p_mp_{m-1}=2(b-b_m)=2q_m\), d'où l'on tire
\[p_m=\frac{2q_m}{p_{m-1}}=\frac{2q_m}{2q_{m-1}}p_{m-2},\]
donc
\[\begin{aligned}p_{2\alpha}&=\frac{q_{2\alpha}}{q_{2\alpha-1}}.\frac{q_{2\alpha-2}}{q_{2\alpha-3}}.\frac{q_{2\alpha-4}}{q_{2\alpha-5}}\ldots\frac{q_2}{q_1}.p,\\ p_{2\alpha+1}&=2\frac{q_{2\alpha+1}}{q_{2\alpha}}.\frac{q_{2\alpha-1}}{q_{2\alpha-2}}.\frac{q_{2\alpha-3}}{q_{2\alpha-4}}\ldots\frac{q_3}{q_2}.\frac{q_1}{p}.\end{aligned}\] \NFolio{II}{158}Ayant \(p_m\) on a aussi \(c_m\), car
\[c_m=(c+q_mq_{m-\Sic{M0413}1})\frac{p_m}{p}.\]

Reprenons maintenant l'équation
\[q_m=\frac{\frac{1}{2}p^2+(ap-2c)q_{m-1}-q_{m-2}q_{m-1}^2}{q_{m-1}^2}.\]
On peut par cette équation déterminer \(q_m\), si l'on connaît \(q\) et \(q_1\). Cherchons donc d'abord ces quantités. On a \(q_m=b-b_m\), donc \(q=b-b=0\), et \(q_1=b-b_1\). Maintenant on a
\[b_m=-b_{m-1}+2\frac{c_{m-1}}{p_{m-1}}\left(a-\frac{c_{m-1}}{p_{m-1}}\right),\]
donc en faisant \(m=1\),
\[b_1=-b+2\frac{c}{p}\left(a-\frac{c}{p}\right);\]
donc
\[q_1=2\left[b-a\frac{c}{p}+\left(\frac{c}{p}\right)^2\right]=2\frac{bp^2-acp+c^2}{p^2}.\]

Déterminons maintenant \(q_m\). On voit que \(q_m\) est une fonction rationnelle fractionnaire de \(a\), \(b\), \(c\) et \(p\). Soit donc
\[q_m=\frac{y_m}{z_m},\]
\(y_m\) et \(z_m\) étant deux fonctions entières des quantités \(a\), \(b\), \(c\) et \(p\). En substituant cette valeur on aura
\[\frac{y_m}{z_m}=\frac{\frac{1}{2}p^2z_{m-2}z_{m-1}^2+(ap-2c)y_{m-1}z_{m-2}z_{m-1}-y_{m-2}y_{m-1}^2}{y_{m-1}^2z_{m-2}}.\]
Donc on aura
\[\begin{aligned}z_m&=z_{m-2}y_{m-1}^2\\ y_m&=\frac{1}{2}p^2z_{m-2}z_{m-1}^2+(ap-2c)y_{m-1}z_{m-1}z_{m-2}-y_{m-2}y_{m-1}^2.\end{aligned}\]
Au moyen de ces équations on déterminera sans peine \(z_m\) et \(y_m\) par des substitutions successives. De la première équation on tire
\[z_m^2\Sic{M0414}=y_{m-1}^2y_{m-3}^2y_{m-5}^2\ldots y_{m-2k+1}^2z_{m-2k},\]
donc
\[\begin{aligned}z_{2\alpha}&=y_{2\alpha-1}^2y_{2\alpha-3}^2y_{2\alpha-5}^2\ldots y_3^2.y_1^2,\\ z_{2\alpha+1}&=y_{2\alpha}^2y_{2\alpha-2}^2y_{2\alpha-4}^2\ldots y_2^2.z_1,\end{aligned}\]
deux équations qui donnent \(z_m\) en fonction de \(y_2\), \(y_3\), \(\ldots\) \(y_{m-1}\).

Développons les valeurs de quelques-unes des quantités \(z\), \(z_1\), \(z_2\), etc. \(y\), \(y_1\), \(y_2\) etc. En faisant \(m=2\), \(3\) etc., on aura \NFolio{II}{159}\[\begin{aligned}z_2&=y_1^2,\\ y_2&=\frac{1}{2}p^2z_1^2+(ap-2c)y_1z_1,\\ z_2&=4(bp^2-acp+c^2)^2,\\ y_2&=\frac{1}{2}p^6+2(ap-2c)p^2(bp^2-acp+c^2),\\ z_3&=z_1y_2^2=p^2y_2^2,\\ y_3&=\frac{1}{2}p^2z_1z_2^2+(ap-2c)y_2z_1z_2-y_1y_2^2,\\ &\text{etc.}\end{aligned}\]
Lorsque \(c=0\) ces valeurs se simplifient beaucoup, et on aura alors
\[\begin{aligned}b_1&=-b,\\ q_1&=2b=\frac{y_1}{z_1},\\ z_2&=y_1^2=4b^2,\\ y_2&=\frac{1}{2}p^2+2abp=\frac{1}{2}p(p+4ab),\\ z_3&=y_2^2=\frac{1}{4}p^2(p+4ab)^2,\\ y_3&=\frac{1}{2}p^2z_2^2+apy_2z_2-2by_2^2,\\ y_3&=\frac{1}{2}bp^2[16b^3-p(p+4ab)],\\ z_4&=z_2y_3^2=b^4p^4[16b^3-p(p+4ab)]^2,\\ y_4&=\frac{1}{2}p^2z_2z_3^2+apy_3z_3z_2-y_2y_3^2,\\ y_4&=4b^5p^5(p+4ab)[(p+2ab)(p+4ab)-8b^3],\\ &\text{etc.}\end{aligned}\]
Au lieu de faire \(c=0\), supposons maintenant \(ap-2c=0\), on aura
\[q_m=\frac{\frac{1}{2}p^2-q_{m-2}q_{m-1}^2}{q_{m-1}^2}.\]

Si l'on fait \(m=2\), \(3\), \(4\) etc. on aura
\[\begin{aligned}q_2&=\frac{\frac{1}{2}p^2}{q_1^2},\\ q_3&=\frac{\frac{1}{2}p^2-q_1q_2^2}{q_2^2}=\frac{\frac{1}{2}p^2-\frac{1}{4}\frac{p^4}{q_1^4}q_1}{\frac{\frac{1}{4}p^4}{q_1^4}},\\ q_3&=\frac{2q_1^4-q_1p^2}{p^2}=q_1\frac{2q_1^3-p^2}{p^2},\\ q_4&=\frac{\frac{1}{2}p^2-q_2q_3^2}{q_3^2}=\frac{p^2[p^4-(2q_1^3-p^2)^2]}{2q_1^2(2q_1^3-p^2)^2},\end{aligned}\] \NFolio{II}{160}\[\begin{aligned}q_4&=\frac{2p^2q_1(p^2-q_1^3)}{(2q_1^3-p^2)^2},\\ q_5&=\frac{(2q_1^3-p^2)(4q_1^6-2q_1^3p^2-p^4)}{8q_1^2(p^2-q_1^3)^2}.\end{aligned}\]

59. Appliquons maintenant ce qui précède à l'intégrale
\[\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+c+px}}.\]
Pour rendre les résultats plus simples, je fais \(c=0\), ce qui est permis, comme on le voit aisément. On a
\[\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+px}}=\frac{1}{2n+4}\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
ou bien, puisque \(P^2-Q^2R=1\),
\[\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+px}}=\frac{1}{n+2}\log(P+Q\sqrt{R}).\]
Pour que cette équation soit possible, il faut avant tout que
\[P^2-Q^2R=1,\]
donc on aura pour condition de l'intégrabilité:
\[s_n=\text{const.}\]
Or on a \(s_n=c_n+p_nx_n\Sic{M0416}\). Il faut donc que
\[p_n=0.\]

Si cette condition est remplie, on peut toujours déterminer \(k\) de manière que \(\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+px}}\) devienne égale à \(\frac{1}{n+2}\log(P+Q\sqrt{R})\).

Cherchons cette valeur de \(k\). On a vu qu'en faisant
\[\begin{aligned}P&=f+f'x+\cdots,\\ Q&=e+e'x+\cdots,\end{aligned}\]
\(k\) est égal à \(\frac{1}{n+2}.\frac{f'}{e}\) (\emph{n}\textsuperscript{o}. 47). Il s'agit donc de trouver \(\frac{f'}{e}\). On a
\[\begin{aligned}P&=rQ+Q_1,\\ Q&=\frac{2}{p}(x+g)Q_1+Q_2,\\ Q_1&=\frac{2}{p_1}(x+g_1)Q_2+Q_3,\\ &\Dots\end{aligned}\] \NFolio{II}{161}\[\begin{aligned}Q_2&=\frac{2}{p_2}(x+g_2)Q_3+Q_4,\\ &\Dots\\ Q_{n-1}&=\frac{2}{p_{n-1}}(x+g_{n-1})Q_n,\\ Q_n&=\text{const.},\end{aligned}\]
d'où l'on tire sans peine
\[\begin{aligned}e^{(n)}&=\frac{2}{p}.\frac{2}{p_1}.\frac{2}{p_2}.\frac{2}{p_3}\ldots\frac{2}{p_{n-1}}Q_n,\\ e^{(n-1)}&=\frac{2}{p}.\frac{2}{p_1}.\frac{2}{p_2}.\frac{2}{p_3}\ldots\frac{2}{p_{n-1}}(g+g_1+g_2+\cdots+g_{n-1})Q_n;\end{aligned}\]
donc
\[\frac{e^{(n-1)}}{e^{(n)}}=g+g_1+g_2+g_3+\cdots+g_{n-1}.\]

Maintenant on a
\[x+k=2A\frac{(n+2)f^{(n+2)}x^{n+1}+(n+1)f^{(n+1)}x^n+\cdots}{e^{(n)}x^n+e^{(n-1)}x^{n-1}+\cdots};\]
donc
\[(x+k)(e^{(n)}x^n+\cdots)=2A(n+2)f^{(n+2)}x^{n+1}+2A(n+1)f^{(n+1)}x^n+\cdots,\]
donc
\[e^{(n)}k+e^{(n-1)}=2A(n+1)f^{(n+1)}=\frac{n+1}{n+2}f^{(n+1)};\]
or \(f^{(n+1)}=e^{(n-1)}+ae^{(n)}\) (n\textsuperscript{o} 49), donc
\[e^{(n)}k+e^{(n-1)}=\frac{n+1}{n+2}e^{(n-1)}+\frac{n+1}{n+2}ae^{(n)},\]
donc
\[k=\frac{n+1}{n+2}a-\frac{1}{n+2}.\frac{e^{(n-1)}}{e^{(n)}},\]
et par suite
\[k=\frac{n+1}{n+2}a-\frac{1}{n+2}(g+g_1+g_2+\cdots+g_{n-1}).\]
On peut aussi exprimer \(k\) d'une autre manière. On a \(g_m=a-\frac{c_m}{p_m}\); donc en substituant et remarquant que \(c_{n-1}=c=0\),
\[k=\frac{1}{n+2}a+\frac{1}{n+2}\left(\frac{c_1}{p_1}+\frac{c_2}{p_2}+\frac{c_3}{p_3}+\cdots+\frac{c_{n-2}}{p_{n-2}}\right).\]

60. On a vu que l'équation
\[p_n=0\] \NFolio{II}{162}exprime la condition pour que
\[\int\frac{(x+k)dx}{\sqrt{R}}=2A\log(P+Q\sqrt{R}).\]
Cette condition équivaut à celle-ci:
\[q_n=0,\]
car on a \(p_np_{n-1}=2q_n\) (n\textsuperscript{o} 57). On a aussi dans le même cas
\[q_{n-k}=q_k.\]

En combinant cela avec ce qu'on a vu précédemment, on en déduira la règle suivante pour trouver toutes les intégrales de la forme
\[\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+px+c}}\]
qui puissent s'exprimer par la fonction logarithmique
\[2A\log\left[P+Q\sqrt{(x^2+ax+b)^2+px+c}\right],\]
savoir:

“On calcule toutes les quantités \(q_2\), \(q_3\), \(q_4\), etc. d'après la formule
\[q_m=\frac{\frac{1}{2}p^2+(ap-2c)q_{m-1}-q_{m-2}q_{m-1}^2}{q_{m-1}^2},\]
en supposant \(q=0\) et \(q_1=2\frac{bp^2-acp+c^2}{p^2}\). Puis on fait successivement
\[q_1=0,\quad q_2=0,\quad q_3=0,\ldots q_n=0\quad\text{etc.},\]
où en général
\[q_{n-k}=q_k,\]
en donnant à \(n\) toutes les valeurs possibles. Cela posé, on aura toutes les valeurs que \(R\) peut avoir en éliminant une des quantités \(a\), \(p\), \(b\) et \(c\) par une de ces équations. Ayant trouvé \(R\) on a
\[k=\frac{1}{n+2}a+\frac{1}{n+2}\left(\frac{c}{p}+\frac{c_1}{p_1}+\frac{c_2}{p_2}+\cdots+\frac{c_{n-1}}{p_{n-1}}\right),\]
où l'on a
\[\frac{c_m}{p_m}=\frac{c+q_mq_{m+1}}{p}.\]
Faisant ensuite
\[\begin{aligned}p_{2\alpha}&=\frac{q_{2\alpha}}{q_{2\alpha-1}}.\frac{q_{2\alpha-2}}{q_{2\alpha-3}}\ldots\frac{q_2}{q_1}.p,\\ p_{2\alpha+1}&=2\frac{q_{2\alpha+1}}{q_{2\alpha}}.\frac{q_{2\alpha-1}}{q_{2\alpha-2}}\ldots\frac{q_3}{q_2}.\frac{q_1}{p},\end{aligned}\] \NFolio{II}{163}\[g_m=a-\frac{c+q_mq_{m+1}}{p},\]
on aura les valeurs de \(P\) et de \(Q\) en transformant la fraction continue
\[\frac{P}{Q}=x^2+ax+b+\frac{1}{2\frac{x+g}{p}+\frac{1}{2\frac{x+g_1}{p_1}+\ddots+\frac{1}{2\frac{x+g_{n-2}}{p_{n-2}}+\frac{1}{2\frac{x+g_{n-1}}{p_{n-1}}}}}}\]
en fraction ordinaire, savoir en supposant \(q_{n-k}=q_k\). Ces valeurs trouvées, on a enfin
\[\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+c+px}}=\frac{1}{n+2}\log\left[P+Q\sqrt{(x^2+ax+b)^2+c+px}\right].\text{“}\]

La résolution du problème dépend donc du calcul des quantités \(q_1\), \(q_2\), \(q_3\), \(q_4\), etc. Les valeurs de \(z_1\), \(y_1\), \(z_2\), \(y_2\), \(z_3\), \(y_3\), etc. trouvées dans le numéro 58, donnent immédiatement, dans la supposition de \(c=0\), quelques-unes de ces quantités. Les voici
\[\begin{aligned}q&=0,\\ q_1&=2b,\\ q_2&=\frac{p(p+4ab)}{8b^2},\\ q_3&=\frac{2b(16b^3-p(p+4ab))}{(p+4ab)^2},\\ q_4&=\frac{4bp(p+4ab)(p^2+6abp+8a^2b^2-8b^3)}{(16b^3-p(p+4ab))^2}.\end{aligned}\]

61. Prenons maintenant quelques exemples.

1. Soit \(n=1\). Dans ce cas on a \(q_1=0\); c'est-à-dire \(b=0\); donc
\[k=\frac{1}{3}a,\quad g=a.\]
On a par là
\[\frac{P}{Q}=x^2+ax+\frac{1}{2\frac{x+a}{p}}=\frac{(x+a)^2x+\frac{1}{2}p}{x+a};\]
\[P=(x+a)^2x+\frac{1}{2}p,\quad Q=x+a;\]
donc enfin
\[\int\frac{(x+\frac{1}{3}a)dx}{\sqrt{(x^2+ax)^2+px}}=\frac{1}{3}\log\left[(x+a)^2x+\frac{1}{2}p+(x+a)\sqrt{(x^2+ax)^2+px}\right].\]

\NFolio{II}{164}2. Soit \(n=2\). On a \(q_2=0\); donc \(p=-4ab\), \(k=\frac{1}{4}a\); on aura donc
\[\int\frac{(x+\frac{1}{4}a)dx}{\sqrt{(x^2+ax+b)^2-4abx}}=\frac{1}{4}\log(P+Q\sqrt{R}).\]

3. Soit \(n=3\). On a \(q_3=0\), donc \(p^2+4abp=16b^3\), d'où l'on tire
\[\begin{aligned}p&=-2b(a\pm\sqrt{a^2+4b}),\\ k&=\frac{1}{5}a+\frac{1}{5}.\frac{c_1}{p_1},\\ \frac{c_1}{p_1}&=\frac{q_1q_2}{p}=\frac{q_1^2}{p}=\frac{4b^2}{p}=\frac{1}{2}(a\mp\sqrt{a^2+4b});\end{aligned}\]
donc
\[k=\frac{1}{5}(\frac{3}{2}a\mp\frac{1}{2}\sqrt{a^2+4b}).\]

On aura donc
\[\int\frac{[x+\frac{1}{10}(3a-\sqrt{a^2+4b})]dx}{\sqrt{(x^2+ax+b)^2-2b(a+\sqrt{a^2+4a\Sic{M0418}})x}}=\frac{1}{5}\log(P+Q\sqrt{R}).\]
Nous avons supposé dans ces exemples \(c=0\), mais il est clair qu'on obtiendra les intégrales les plus générales en mettant \(x+\alpha\) au lieu de \(x\), \(\alpha\) étant une quantité indéterminée.

\ShortRule
\Head{\emph{Problème IV.}}
\Head{\emph{Trouver toutes les intégrales de la forme \(\int\frac{x+k}{x+l}.\frac{dx}{\sqrt{R}}\) qui peuvent s'exprimer par la fonction logarithmique \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\).}}
\ShortRule
62. Ce problème est dans le fond un cas particulier du problème II, mais comme sa résolution est très importante dans la théorie des fonctions elliptiques, je veux en donner une autre au moyen du problème précédent. Soit
\[\int\frac{(y+k')dy}{\sqrt{R'}}=A'.\log\frac{P'+Q'\sqrt{R'}}{P'-Q'\sqrt{R'}}\] \NFolio{II}{165}l'intégrale la plus générale de cette forme qu'on puisse exprimer par l'expression
\[A'.\log\frac{P'+Q'\sqrt{R'}}{P'-Q'\sqrt{R'}}.\]
En substituant \(\frac{1}{x+l}\) au lieu de \(y\), on aura
\[y+k'=k'+\frac{1}{x+l}=\frac{k'x+k'l+1}{x+l}=\frac{k'\left(x+l+\frac{1}{k'}\right)}{x+l}=\frac{k'(x+k)}{x+l},\]
en faisant \(k=l+\frac{1}{k'}\). On a de même \(dy=-\frac{dx}{(x+l)^2}\). Soit
\[R'=(y^2+ay+b)^2+c+py,\]
on aura
\[\begin{aligned}R'&=\left(\frac{1}{(x+l)^2}+\frac{a}{x+l}+b\right)^2+c+\frac{p}{x+l},\\ R'&=\frac{[1+a(x+l)+b(x+l)^2]^2+p(x+l)^3+c(x+l)^4}{(x+l)^4};\end{aligned}\]
donc
\[\sqrt{R'}=\frac{\sqrt{[1+a(x+l)+b(x+l)^2]^2+p(x+l)^3+c(x+l)^4}}{(x+l)^2}=\frac{\sqrt{R}}{(x+l)^2}.\]
Désignons par \(\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\) ce que deviendra \(\frac{P'+Q'\sqrt{R'}}{P'-Q'\sqrt{R'}}\) en substituant \(\frac{1}{x+l}\) au lieu de \(y\), on aura
\[-k'\int\frac{(x+k)dx}{(x+l)\sqrt{R}}=A'.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
ou, en faisant \(-\frac{A'}{k'}=A\),
\[\int\frac{x+k}{x+l}.\frac{dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
Cette intégrale est maintenant l'intégrale cherchée la plus générale, ce qu'il est aisé de voir.

Il faut maintenant déterminer \(l\). On a
\[R=[1+(x+l)a+(x+l)^2b]^2+p(x+l)^3+c(x+l)^4,\]
c'est-à-dire
\[R=1+2a(x+l)+(a^2+2b)(x+l)^2+(2ab+p)(x+l)^3+(b^2+c)(x+l)^4,\]
ou
\[R=(b^2+c)(x^4+\delta x^3+\gamma x^2+\beta x+\alpha),\] \NFolio{II}{166}où
\[\begin{aligned}\delta&=[4(b^2+c)l+2ab+p]:(b^2+c),\\ \gamma&=[6(b^2+c)l^2+3(2ab+p)l+a^2+2b]:(b^2+c),\\ \beta&=[4(b^2+c)l^3+3(2ab+p)l^2+2(a^2+2b)l+2a]:(b^2+c),\\ \alpha&=[(b^2+c)l^4+(2ab+p)l^3+(a^2+2b)l^2+2al+1]:(b^2+c).\end{aligned}\]
De ces équations on tire
\[\begin{aligned}2ab+p&=(b^2+c)(\delta-4l),\\ a^2+2b&=(b^2+c)(\gamma-3\delta l+6l^2),\\ 2a&=(b^2+c)(\beta-2\gamma l+3\delta l^2-4l^3),\\ 1&=(b^2+c)(\alpha-\beta l+\gamma l^2-\delta l^3+l^4);\end{aligned}\]
d'où, en faisant
\[\begin{aligned}\alpha'&=\alpha-\beta l+\gamma l^2-\delta l^3+l^4,\\ \beta'&=\beta-2\gamma l+3\delta l^2-4l^3,\\ \gamma'&=\gamma-3\delta l+6l^2,\\ \delta'&=\delta-4l,\end{aligned}\]
on tire
\[\begin{aligned}a&=\frac{1}{2}.\frac{\beta'}{\alpha'},\\ b&=-\frac{1}{8}.\frac{\beta'^2}{\alpha'^2}+\frac{1}{2}.\frac{\gamma'}{\alpha'},\\ c&=\frac{1}{\alpha'}-\frac{1}{4}\left(\frac{\gamma'}{\alpha'}-\frac{1}{4}\frac{\beta'^2}{\alpha'^2}\right)^2,\\ p&=\frac{\delta'}{\alpha'}-\frac{1}{2}.\frac{\beta'}{\alpha'}\left(\frac{\gamma'}{\alpha'}-\frac{1}{4}\frac{\beta'^2}{\alpha'^2}\right).\end{aligned}\]
En substituant maintenant ces valeurs de \(a\), \(b\), \(c\) et \(p\) dans l'équation qui exprime la relation qui a lieu entre ces quantités, on aura une équation entre \(l\), \(\alpha\), \(\beta\), \(\gamma\) et \(\delta\), d'où l'on tirera la valeur de \(l\). On aura donc enfin
\[\int\frac{(x+k)dx}{(x+l)\sqrt{x^4+\delta x^3+\gamma x^2+\beta x+\alpha}}=A\sqrt{b^2+c}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
De cette équation on tire ensuite
\[\int\frac{dx}{\sqrt{R}}+(k-l)\int\frac{dx}{(x+l)\sqrt{R}}=A\sqrt{b^2+c}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
d'où
\[\int\frac{dx}{(x+l)\sqrt{R}}=\frac{1}{l-k}\int\frac{dx}{\sqrt{R}}-\frac{A\sqrt{b^2+c}}{l-k}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\] \NFolio{II}{167}et de cette manière on obtiendra toutes les intégrales de la forme
\[\int\frac{dx}{(x+l)\sqrt{R}}\]
qui peuvent être exprimées par l'intégrale \(\int\frac{dx}{\sqrt{R}}\) et la fonction logarithmique \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\).

En mettant \(-l\) au lieu de \(l\), on aura
\[\int\frac{dx}{(x-l)\sqrt{R}}=-\frac{1}{l+k}.\int\frac{dx}{\sqrt{R}}+\frac{A\sqrt{b^2+c^2\Sic{M0420}}}{l+k}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
ou bien (n\textsuperscript{o} 44),
\[\int\frac{dx}{(x-l)\sqrt{R}}=-\frac{1}{l+k}.\int\frac{dx}{\sqrt{R}}-\frac{1}{(2n+4)\sqrt{\alpha+\beta l+\gamma l^2+\delta l^3+l^4}}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
Si l'on suppose \(k+l=\frac{1}{k'}=\infty\), ou \(k'=0\), on aura
\[\int\frac{dx}{(x-l)\sqrt{R}}=-\frac{1}{(2n+4)\sqrt{\alpha+\beta l+\gamma l^2+\delta l^3+l^4}}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]

Prenons un exemple. On a (n\textsuperscript{o} 51)
\[\int\frac{xdx}{\sqrt{x^4+2x^3-3x^2-\alpha'(x-1)}}=\frac{1}{6}.\log\frac{P'+Q'\sqrt{R'}}{P'-Q'\sqrt{R'}}.\]
Soit \(x=\frac{1}{y-l}\), on aura
\[xdx=-\frac{dy}{(y-l)^3},\]
\[R=\frac{1+2(y-l)-3(y-l)^2-\alpha'(y-l)^3+\alpha'(y-l)^4}{(y-l)^4},\]
donc
\[R=\frac{(y^4+\delta y^3+\gamma y^2+\beta y+\alpha)}{(y-l)^4}.\alpha',\]
d'où l'on tire
\[\begin{aligned}\delta&=-1-4l,\\ \gamma&=(-3+3\alpha'l+6\alpha'l^2):\alpha',\\ \beta&=(2+6l-3\alpha'l^2-4\alpha'l^3):\alpha',\\ \alpha&=(1-2l-3l^2+\alpha'l^3+\alpha'l^4):\alpha';\end{aligned}\]
donc \NFolio{II}{168}\[l=-\frac{1+\delta}{4},\quad\alpha'=\frac{3}{6l^2+3l-\gamma},\quad\text{etc.}\]
En faisant \(l=0\), on aura
\[\int\frac{dx}{x\sqrt{1+2x-3x^2-\alpha'(x^3-x^4)}}=-\frac{1}{6}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
or
\[P'=x^3+3x^2-2-\frac{\alpha\Sic{M0422}}{2},\quad Q'=x+2;\]
donc
\[P=1+3x-\left(2+\frac{\alpha}{2}\right)x^3,\quad Q=1+2x.\]

Dans le troisième problème j'ai donné une méthode pour trouver toutes les intégrales de la forme \(\int\frac{(x+k)dx}{\sqrt{R}}\) qui peuvent être exprimées par la fonction logarithmique \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\). Dans la suite de la théorie des transcendantes elliptiques je montrerai comment on peut trouver une infinité d'autres intégrales de la même forme, intégrables par d'autres fonctions logarithmiques, qui sont toutes composées de termes de la forme \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\), comme nous l'avons vu à la tête de ce chapitre.

\ShortRule
\Head{\SecMark{II-13-s217}{CHAPITRE III. Sur une relation remarquable qui existe entre plusieurs intégrales de la forme /√R, /√R, ²dx/√R, /(x-a)√R.}CHAPITRE III.}
\Head{\emph{Sur une relation remarquable qui existe entre plusieurs intégrales de la forme \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\), \(\int\frac{dx}{(x-a)\sqrt{R}}\).}}
\ShortRule
63. Nous avons vu dans le chapitre précédent qu'il est en général impossible d'exprimer l'intégrale \(\int\frac{dx}{(x-a)\sqrt{R}}\) par les intégrales \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\); néanmoins si l'on prend cette intégrale entre des limites convenables \NFolio{II}{169}il est toujours possible d'exprimer l'intégrale \(\int\frac{dx}{(x-a)\sqrt{R}}\) par les trois intégrales ci-dessus. Ces limites sont, comme on le verra, les valeurs de \(x\) qui rendent \(R=0\). Soit
\[p=\int\frac{dx}{(x-a)\sqrt{R}}.\]
En différentiant \(p\) par rapport à \(a\), on aura
\[\frac{dp}{da}=\int\frac{dx}{(x-a)^2\sqrt{R}}.\]
Maintenant on a vu dans le premier chapitre que \(\int\frac{dx}{(x-a)^2\sqrt{R}}\) est toujours réductible à l'intégrale \(\int\frac{dx}{(x-a)\sqrt{R}}\). En effet on a (n\textsuperscript{o} 14)
\[\begin{aligned}\int\frac{dx}{(x-a)^2\sqrt{R}}=\frac{1}{fa}.\int\frac{dx}{\sqrt{R}}(A+Bx+Cx^2)&-\frac{1}{2}\frac{f'a}{fa}\int\frac{dx}{(x-a)\sqrt{R}}\\ &-\frac{\sqrt{R}}{(x-a)fa}+\text{const.},\end{aligned}\]
où
\[A=-\varepsilon a^2-\frac{1}{2}\delta a,\quad B=\frac{1}{2}\delta,\quad C=\varepsilon,\quad R=fx.\]

Donc en substituant pour \(\int\frac{dx}{(x-a)\sqrt{R}}\) et \(\int\frac{dx}{(x-a)^2\sqrt{R}}\) leurs valeurs, \(p\) et \(\frac{dp}{da}\), et prenant les intégrales de manière qu'elles s'évanouissent lorsque \(x=r\), \(r\) étant une valeur de \(x\) qui rend \(R=fx=0\), on aura
\[\frac{dp}{da}+\frac{1}{2}\frac{f'a}{fa}p=\frac{\sqrt{fx}}{(a-x)fa}+\frac{1}{fa}\int\frac{dx}{\sqrt{fx}}(A+Bx+Cx^2).\]
Cette équation devient intégrable en la multipliant par \(\sqrt{fa}.da\); car on a alors
\[\sqrt{fa}.dp+p.d\sqrt{fa}=\sqrt{fx}\frac{da}{(a-x)\sqrt{fa}}+\frac{da}{\sqrt{fa}}.\int\frac{dx}{\sqrt{fx}}(A+Bx+Cx^2).\]
En intégrant on aura
\[p\sqrt{fa}-\sqrt{fx}\int\frac{da}{(a-x)\sqrt{fa}}=\int\frac{da}{\sqrt{fa}}\int\frac{dx}{\sqrt{fx}}(A+Bx+Cx^2)+\text{const.}\]
Si l'on prend l'intégrale de \(a=r\), on a: \(\text{const.}=0\), en remarquant que
\[A+Bx+Cx^2=\frac{1}{2}\delta x+\varepsilon x^2-(\frac{1}{2}\delta a+\varepsilon a^2).\]

\NFolio{II}{170}Maintenant on a
\[\begin{aligned}&\int\frac{da}{\sqrt{fa}}\int\frac{dx}{\sqrt{fx}}(\frac{1}{2}\delta x+\varepsilon x^2-\frac{1}{2}\delta a-\varepsilon a^2)\\ &=\int\frac{da}{\sqrt{fa}}.\int\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int\frac{dx}{\sqrt{fx}}.\int\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}.\end{aligned}\]
Donc en substituant cette valeur et remettant la valeur de \(p\), on aura l'équation suivante:
\[\left\{\begin{aligned}&\sqrt{fa}\int\frac{dx}{(x-a)\sqrt{fx}}-\sqrt{fx}\int\frac{da}{(a-x)\sqrt{fa}}\\ &=\int\frac{da}{\sqrt{fa}}.\int\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int\frac{dx}{\sqrt{fx}}.\int\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}.\end{aligned}\right.\tag{\(\alpha\)}\]
Cette équation donne la différence entre les deux intégrales \(\sqrt{fa}.\int\frac{dx}{(x-a)\sqrt{fx}}\) et \(\sqrt{fx}.\int\frac{da}{(a-x)\sqrt{fa}}\) exprimée par des intégrales de la forme \(\int\frac{dy}{\sqrt{fy}}\) et \(\int\frac{(\frac{1}{2}\delta y+\varepsilon y^2)dy}{\sqrt{fy}}\), ce qui est très remarquable.

Supposons maintenant qu'on prenne l'intégrale \(\int\frac{dx}{(x-a)\sqrt{fx}}\) de \(x=r\) à \(x=r'\), \(r'\) étant une autre valeur qui rend \(fx=0\). On a dans ce cas
\[\sqrt{fa}\int_r^{r'}\frac{dx}{(x-a)\sqrt{fx}}=\int_r\frac{da}{\sqrt{fa}}.\int_r^{r'}\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int_r^{r'}\frac{dx}{\sqrt{fx}}.\int_r\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}.\tag{\(\beta\)}\]
Cette équation montre qu'on peut exprimer l'intégrale définie \(\int_r^{r'}\frac{dx}{(x-a)\sqrt{fx}}\) par des intégrales de la forme \(\int\frac{dy}{\sqrt{fy}}\) et \(\int\frac{(\frac{1}{2}\delta y+\varepsilon y^2)dy}{\sqrt{fy}}\), ce qui est très important dans la théorie des transcendantes elliptiques.

Soit \(r''\) une troisième valeur qui rend \(fx=0\), et supposons \(a=r''\), on aura \(fa=0\), et
\[\int_r^{r''}\frac{da}{\sqrt{fa}}.\int_r^{r'}\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}=\int_r^{r'}\frac{dx}{\sqrt{fx}}.\int_r^{r''}\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}},\tag{\(\gamma\)}\]
équation qui exprime une relation entre quatre intégrales définies.

Supposons, dans l'équation (\(\alpha\)), que \(x\) ait une valeur telle que l'intégrale \(\int\frac{da}{(a-x)\sqrt{fa}}\) puisse être exprimée par des intégrales de la forme \(\int\frac{da}{\sqrt{fa}}\) et \(\int\frac{ada}{\sqrt{fa}}\), et soit \NFolio{II}{171}\[\int\frac{da}{(a-x)\sqrt{fa}}=\int\frac{(A+Ba)da}{\sqrt{fa}}+w,\]
\(w\) étant une fonction logarithmique.

En substituant cette valeur, on aura
\[\begin{aligned}\sqrt{fa}\int_r^\omega\frac{dx}{(x-a)\sqrt{fx}}&=\sqrt{f\omega}\int_r\frac{(A+Ba).da}{\sqrt{fa}}+\sqrt{f\omega}.w\\ &+\int_r\frac{da}{\sqrt{fa}}.\int_r^\omega\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int_r^\omega\frac{dx}{\sqrt{fx}}.\int_r\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}.\end{aligned}\]
Les intégrales sont prises depuis \(x=r\) jusqu'à \(x=\omega\), \(\omega\) étant une valeur telle que
\[\int\frac{da}{(a-\omega)\sqrt{fa}}=\int\frac{(A+Ba)da}{\sqrt{fa}}+w.\]
Supposons de plus qu'on assigne à \(a\) une valeur \(a=\omega'\) qui donne
\[\int\frac{dx}{(x-\omega')\sqrt{fx}}=\int\frac{(A'+B'x)dx}{\sqrt{fx}}+w',\]
\(w'\) étant une fonction logarithmique, on aura
\[\begin{aligned}w'\sqrt{f\omega'}-w\sqrt{f\omega}&=\sqrt{f\omega}\int_r^{\omega'}\frac{(A+Ba)da}{\sqrt{fa}}-\sqrt{f\omega'}\int_r^\omega\frac{(A'+B'x)dx}{\sqrt{fx}}\\ &+\int_r^{\omega'}\frac{da}{\sqrt{fa}}.\int_r^\omega\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int_r^\omega\frac{dx}{\sqrt{fx}}.\int_r^{\omega'}\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}.\end{aligned}\]

64. On peut trouver une relation encore plus générale entre plusieurs intégrales définies de la manière suivante.

Soit \(s\) une fonction logarithmique quelconque de la forme
\[A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}+A'.\log\frac{P'+Q'\sqrt{R}}{P'-Q'\sqrt{R}}+\cdots.\]
En prenant la différentielle de cette expression on a, suivant ce qu'on a vu précédemment, un résultat de la forme:
\[ds=\frac{dx}{\sqrt{R}}\left(B+Cx+\frac{L}{x-a}+\frac{L'}{x-a'}+\frac{L''}{x-a''}+\cdots\right),\]
donc en intégrant
\[s=\int\frac{B+Cx}{\sqrt{R}}dx+L\int\frac{dx}{(x-a)\sqrt{R}}+L'\int\frac{dx}{(x-a')\sqrt{R}}+\cdots.\] \NFolio{II}{172}Prenant ensuite l'intégrale depuis \(x=r\) jusqu'à \(x=r'\), on a
\[\begin{aligned}s'-s&=\int_r^{r'}\frac{(B+Cx)dx}{\sqrt{fx}}\\ &+\frac{L}{\sqrt{fa}}\left(\int_r\frac{da}{\sqrt{fa}}.\int_r^{r'}\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int_r^{r'}\frac{dx}{\sqrt{fx}}.\int_r\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}\right)\\ &+\frac{L'}{\sqrt{fa'}}\left(\int_r\frac{da'}{\sqrt{fa'}}.\int_r^{r'}\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int_r^{r'}\frac{dx}{\sqrt{fx}}.\int_r\frac{(\frac{1}{2}\delta a'+\varepsilon a'^2)da'}{\sqrt{fa'}}\right)\\ &+\Dots,\end{aligned}\]
ou bien
\[\begin{aligned}s'-s&=\int_r^{r'}\frac{(B+Cx)dx}{\sqrt{fx}}\\ &-\int_r^{r'}\frac{dx}{\sqrt{fx}}\left(\frac{L}{\sqrt{fa}}\int_r\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}+\frac{L'}{\sqrt{fa'}}\int_r\frac{(\frac{1}{2}\delta a'+\varepsilon a'^2)da'}{\sqrt{fa'}}+\cdots\right)\\ &+\int_r^{r'}\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}\left(\frac{L}{\sqrt{fa}}\int_r\frac{da}{\sqrt{fa}}+\frac{L'}{\sqrt{fa'}}\int_r\frac{da'}{\sqrt{fa'}}+\cdots\right).\end{aligned}\]
Toutes les intégrales qui se trouvent dans cette formule, sont, comme on le voit, de la forme
\[\int\frac{dy}{\sqrt{fy}},\quad\int\frac{ydy}{\sqrt{fy}}\quad\text{et}\quad\int\frac{y^2dy}{\sqrt{fy}},\]
et l'équation exprime par conséquent une relation très générale entre un système d'intégrales de cette forme.

\ShortRule
\Head{\emph{Réduction de l'intégrale \(\int\frac{Pdx}{\sqrt{R}}\) à la forme \(\int\frac{f(\sin^2\varphi).d\varphi}{\sqrt{1-c^2\sin^2\varphi}}\).}}
\Center{Voyez \emph{Legendre} Exercices de calc. int.}
\ShortRule
\NFolio{II}{173}\Head{\emph{Réduction de l'intégrale \(\int\frac{f(\sin^2\varphi).d\varphi}{\sqrt{1-c^2\sin^2\varphi}}\) aux intégrales \(\int\frac{d\varphi}{\sqrt{1-c^2\sin^2\varphi}}\), \(\int d\varphi\sqrt{1-c^2\sin^2\varphi}\) et \(\int\frac{d\varphi}{(1+n\sin^2\varphi)\sqrt{1-c^2\sin^2\varphi}}\).}}
\Center{Voyez \emph{Legendre} Exercices de calc. int.}
\ShortRule
\Head{\emph{Comparaison des transcendantes elliptiques.}}
\Center{Voyez \emph{Legendre} Exercices de calc. int.}
\ShortRule
\Head{\emph{Evaluation des transcendantes elliptiques par approximation.}}
\Center{Voyez \emph{Legendre} Exercices de calc. int.}
\ShortRule
\Head{\emph{Réduction des transcendantes elliptiques de troisième espèce par rapport au paramètre.}}
Considérons l'expression
\[\operatorname{arc\,tang}\frac{P\sqrt{R}}{Q}=s;\]
en la différentiant, on aura
\[ds=\frac{d\left(\frac{P\sqrt{R}}{Q}\right)}{1+\frac{P^2R}{Q^2}}=\frac{\frac{1}{2}\frac{P}{Q}.\frac{dR}{\sqrt{R}}+\frac{R(QdP-PdQ)}{Q^2\sqrt{R}}}{1+\frac{P^2R}{Q^2}},\]
ou bien
\[ds=\frac{\frac{1}{2}PQ\frac{dR}{dx}+R\left(Q\frac{dP}{dx}-P\frac{dQ}{dx}\right)}{Q^2+P^2R}.\frac{dx}{\sqrt{R}}=\frac{M}{N}.\frac{dx}{\sqrt{R}}.\]
Soit
\[\begin{gathered}N=Q^2+P^2R=k(1+nx^2)(1+n_1x^2)^2,\\ P=1,\quad\text{et}\quad Q=x(a+bx^2).\end{gathered}\] \NFolio{II}{174}En substituant on aura
\[x^2(a+bx^2)^2+(1-x^2)(1-c^2x^2)=k(1+nx^2)(1+n_1x^2)^2.\]
En faisant \(x=1\) et \(x=\frac{1}{c}\), on aura
\[\begin{gathered}(a+b)^2=k(1+n)(1+n_1)^2,\\ \frac{1}{c^2}\left(a+\frac{b}{c^2}\right)^2=k\left(1+\frac{n}{c^2}\right)\left(1+\frac{n_1}{c^2}\right)^2,\end{gathered}\]
d'où l'on tire
\[\begin{gathered}a+b=(1+n_1)\sqrt{1+n}.\sqrt{k}\\ \frac{1}{c}\left(a+\frac{b}{c^2}\right)=\left(1+\frac{n_1}{c^2}\right)\sqrt{1+\frac{n}{c^2}}.\sqrt{k};\end{gathered}\]
donc
\[\begin{aligned}b\left(1-\frac{1}{c^2}\right)&=\left[(1+n_1)\sqrt{1+n}-c\left(1+\frac{n_1}{c^2}\right)\sqrt{1+\frac{n}{c^2}}\right]\sqrt{k},\\ a\left(1-\frac{1}{c^2}\right)&=\left[c\left(1+\frac{n_1}{c^2}\right)\sqrt{1+\frac{n}{c^2}}-\frac{1}{c^2}(1+n_1)\sqrt{1+n}\right]\sqrt{k}.\end{aligned}\]
On a de même
\[\begin{aligned}b^2&=knn_1^2,\\ b&=n_1\sqrt{n}\sqrt{k}.\end{aligned}\]
En substituant cette valeur, on a
\[-n_1\sqrt{n}\left(\frac{1-c^2}{c^2}\right)=(1+n_1)\sqrt{1+n}-\frac{1}{c^2}(c^2+n_1)\sqrt{c^2+n},\]
ou
\[n_1\left(-(1-c^2)\sqrt{n}-c^2\sqrt{1+n}+\sqrt{c^2+n}\right)=c^2\left(\sqrt{1+n}-\sqrt{c^2+n}\right);\]
donc
\[n_1=\frac{c^2(\sqrt{1+n}-\sqrt{c^2+n})}{-(1-c^2)\sqrt{n}-c^2\sqrt{1+n}+\sqrt{c^2+n}},\]
ou bien, en multipliant en haut et en bas par \(\sqrt{1+n}+\sqrt{c^2+n}\), et en réduisant,
\[n_1=\frac{c^2}{n-\sqrt{n}.\sqrt{n+1}+\sqrt{(1+n)(c^2+n)}-\sqrt{n(c^2+n)}},\]
c'est-à-dire
\[n_1=\frac{c^2}{(\sqrt{n}-\sqrt{1+n})(\sqrt{n}-\sqrt{c^2+n})};\]
et en multipliant en haut et en bas par \((\sqrt{n}+\sqrt{1+n})(\sqrt{n}+\sqrt{c^2+n})\), \NFolio{II}{175}on aura
\[n_1=(\sqrt{1+n}+\sqrt{n})(\sqrt{c^2+n}+\sqrt{n}),\]
ou enfin
\[n_1=n\left(\sqrt{1+\frac{1}{n}}+1\right)\left(\sqrt{1+\frac{c^2}{n}}+1\right).\]
On a
\[k=1,\quad b=n_1\sqrt{n},\quad a=(1+n_1)\sqrt{1+n}-n_1\sqrt{n}.\]
On trouvera de même
\[a=\frac{1}{c^2}\left((c^2+n_1)\sqrt{c^2+n}-n_1\sqrt{n}\right).\]
Cherchons maintenant la valeur de \(M\).

On a
\[Q^2+R=(1+nx^2)(1+n_1x^2)^2;\]
donc en différentiant
\[2QdQ+dR=2(1+n_1x^2)[(1+nx^2)2n_1x+(1+n_1x^2)nx]dx,\]
d'où
\[2Q\frac{dQ}{dx}+\frac{dR}{dx}=2(1+n_1x^2)(2n_1+n+3nn_1x^2)x.\]
En multipliant par \(Q\) et substituant pour \(Q^2\) sa valeur \((1+nx^2)(1+n_1x^2)^2-R\), on obtiendra
\[2(1+nx^2)(1+n_1x^2)^2\frac{dQ}{dx}-2R\frac{dQ}{dx}+Q\frac{dR}{dx}=2Q(1+n_1x^2)(2n_1+n+3nn_1x^2)x.\]
Maintenant on a
\[M=\frac{1}{2}Q\frac{dR}{dx}-R\frac{dQ}{dx};\]
donc
\[M=(1+n_1x^2)\left((2n_1+n+3nn_1x^2)xQ-(1+nx^2)(1+n_1x^2)\frac{dQ}{dx}\right).\]
Or \(Q=ax+bx^3\), donc \(\frac{dQ}{dx}=a+3bx^2\). On tire de là
\[M=(1+n_1x^2)[(2nn_1a-(n_1+2n)b)x^4+(n_1a-3b)x^2-a].\]
Donc
\[\begin{aligned}\frac{M}{N}&=\frac{[2nn_1a-(n_1+2n)b]x^4+(n_1a-3b)x^2-a}{(1+nx^2)(1+n_1x^2)},\\ &=A+\frac{L}{1+nx^2}+\frac{L'}{1+n_1x^2},\end{aligned}\] \NFolio{II}{176}où
\[\begin{aligned}A&=2a-\left(\frac{1}{n}+\frac{2}{n_1}\right)b,\\ L&=\frac{b}{n}-a=\frac{n_1}{\sqrt{n}}-a,\\ L'&=\frac{2b}{n_1}-2a=2\sqrt{n}-2a.\end{aligned}\]

On aura par conséquent
\[\operatorname{arc\,tg.}\frac{\sqrt{R}}{Q}=\left[2a-\left(\frac{1}{n}+\frac{2}{n_1}\right)b\right]F+\left(\frac{n_1}{\sqrt{n}}-a\right)\Pi(n)+(2\sqrt{n}-2a)\Pi(n_1);\]
donc
\[\Pi(n)=\frac{\sqrt{n}}{n_1-a\sqrt{n}}\operatorname{arc\,tg.}\frac{\sqrt{R}}{Q}-\frac{2a-\left(\frac{1}{n}+\frac{2}{n_1}\right)b}{\frac{n_1}{\sqrt{n}}-a}F+\frac{(2a-2\sqrt{n})\sqrt{n}}{n_1-a\sqrt{n}}\Pi(n_1).\]
On trouvera
\[\frac{2a-\left(\frac{2}{n_1}+\frac{1}{n}\right)b}{\frac{n_1}{\sqrt{n}}-a}=\frac{2a\sqrt{n}-(2n+n_1)}{n_1-a\sqrt{n}}=-\frac{(\sqrt{c^2+n}-\sqrt{n})(\sqrt{1+n}-\sqrt{n})}{\sqrt{1+n}.\sqrt{c^2+n}}.\]
Donc on aura
\[\Pi(n)=\frac{\sqrt{n}}{n_1-a\sqrt{n}}\operatorname{arc\,tg.}\frac{\sqrt{R}}{ax+bx^3}+\Sic{M0423}\frac{2a\sqrt{n}-(2n+n_1)}{n_1-a\sqrt{n}}F+\frac{(2a-2\sqrt{n})\sqrt{n}}{n_1-a\sqrt{n}}\Pi(n_1)+C,\]
où
\[\begin{aligned}n_1&=\pm(\sqrt{n+1}\pm\sqrt{n})(\sqrt{n+c^2}\pm\sqrt{n})=f(n),\\ b&=\pm n_1\sqrt{n}=f(n)\sqrt{n}\Sic{L26},\\ a&=(n_1+1)\sqrt{n+1}\mp n_1\sqrt{n}=\chi(n).\end{aligned}\]
Ou bien, en faisant pour abréger
\[\begin{aligned}\frac{\pm\Sic{E176}\sqrt{n}}{n_1\mp a\sqrt{n}}&=\alpha=\varphi(n),\\ -\frac{\pm2a\sqrt{n}-2n-n_1}{n_1\mp a\sqrt{n}}&=\beta=\theta(n),\\ \frac{\pm(2a\mp2\sqrt{n})\sqrt{n}}{n_1\mp a\sqrt{n}}&=\gamma=\psi(n)\quad\text{et}\quad C=-\frac{\alpha\pi}{2}\Sic{L27},\end{aligned}\]
on obtiendra
\[\Pi(n)=\beta F+\gamma\Pi(n_1)+\alpha.\operatorname{arc\,tang}\frac{ax+bx^3}{\sqrt{R}}.\] \NFolio{II}{177}Soit maintenant
\[\begin{array}{lll}n_2=f(n_1),&b_1=\sqrt{n_1}.f(n_1),&a_1=\chi(n_1),\\ \alpha_1=\varphi(n_1),&\beta_1=\theta(n_1),&\gamma_1=\psi(n_1),\end{array}\]
on aura de la même manière
\[\Pi(n_1)=\beta_1F+\gamma_1\Pi(n_2)+\alpha_1\operatorname{arc\,tang}\frac{a_1x+b_1x^3}{\sqrt{R}}.\]
En dérivant les quantités \(n_3\)\Sic{M0424} \(\alpha_2\), \(\beta_2\), \(\gamma_2\), \(a_2\), \(b_2\) de la même manière, on aura
\[\Pi(n_2)=\beta_2F+\gamma_2\Pi(n_3)+\alpha_2\operatorname{arc\,tang}\frac{a_2x+b_2x^3}{\sqrt{R}},\]
et ainsi de suite.

En faisant des substitutions successives, on aura donc
\[\begin{aligned}\Pi(n)&=(\beta+\beta_1\gamma+\beta_2\gamma\gamma_1+\beta_3\gamma\gamma_1\gamma_2+\cdots+\beta_{m-1}\gamma\gamma_1\gamma_2\ldots\gamma_{m-2})F\\ &+\gamma\gamma_1\gamma_2\gamma_3\ldots\gamma_{m-1}.\Pi(n_m)+\alpha.\operatorname{arc\,tang}\frac{(a+bx^2)x}{\sqrt{R}}\\ &+\alpha_1\gamma.\operatorname{arc\,tang}\frac{(a_1+b_1x^2)x}{\sqrt{R}}\\ &+\alpha_2\gamma\gamma_1.\operatorname{arc\,tang}\frac{(a_2+b_2x^2)x}{\sqrt{R}}\\ &\Dots\\ &+\alpha_{m-1}\gamma\gamma_1\gamma_2\gamma_3\ldots\gamma_{m-2}.\operatorname{arc\,tang}\frac{(a_{m-1}+b_{m-1}x^2)x}{\sqrt{R}}.\end{aligned}\]
Considérons maintenant la loi que suivent les quantités \(n\), \(n_1\), \(n_2\) etc.; \(n_1\) a les quatre valeurs suivantes:
\[\begin{array}{lrl}1)&n_1=&(\sqrt{n+1}+\sqrt{n})(\sqrt{n+c^2}+\sqrt{n}),\\ 2)&n_1=&(\sqrt{n+1}-\sqrt{n})(\sqrt{n+c^2}-\sqrt{n}),\\ 3)&n_1=&-(\sqrt{n+1}+\sqrt{n})(\sqrt{n+c^2}-\sqrt{n}),\\ 4)&n_1=&-(\sqrt{n+1}-\sqrt{n})(\sqrt{n+c^2}+\sqrt{n}).\end{array}\]

Soit d'abord
\[n_1=(\sqrt{n+1}+\sqrt{n})(\sqrt{n+c^2}+\sqrt{n});\]
on voit aisément que \(n_1>4n\), car comme \(\sqrt{n+1}>\sqrt{n}\) et \(\sqrt{n+c^2}>\sqrt{n}\), on a
\[n_1>(\sqrt{n}+\sqrt{n})(\sqrt{n}+\sqrt{n}),\] \NFolio{II}{178}c'est-à-dire
\[n_1>4n;\]
de même
\[\begin{gathered}n_2>4n_1>4^2n,\\ n_3>4n_2>4^3n,\\ \Dots\\ n_m>4n_{m-1}>4^mn.\end{gathered}\]
On peut donc faire en sorte que \(n_m\) devienne aussi grand qu'on le voudra. D'où il suit qu'on peut exprimer la fonction \(\Pi(n)\) par la fonction \(\Pi(n_m)\) dans laquelle \(n_m\) est plus grand qu'un nombre donné quelconque.

Considérons maintenant les quantités \(a\), \(b\), \(\alpha\), \(\beta\) etc. On a \(b=n_1\sqrt{n}\); \(b\) est donc positif et très grand, si \(n\) est grand. La valeur de \(a\) est
\[a=(n_1+1)\sqrt{n+1}-n_1\sqrt{n},\]
d'où l'on voit sans difficulté que \(a\) croît en même temps que \(n\), et que par suite les quantités \(a\), \(a_1\), \(a_2\), etc. vont en croissant.

On a de même
\[\alpha_{m-1}=\frac{\Sic{E178}\sqrt{n_{m-1}}}{n_m-a_{m-1}\sqrt{n_{m-1}}}.\]
En substituant les valeurs de \(n_m\) et de \(a_{m-1}\) en \(n_{m-1}\), on verra que \(\alpha_{m-1}\) est une très petite quantité de l'ordre \(\frac{1}{\sqrt{n_{m-1}}}\).

On a
\[\beta_{m-1}=\frac{(\sqrt{c^2+n_{m-1}}-\sqrt{n_{m-1}})(\sqrt{1+n_{m-1}}-\sqrt{n_{m-1}})}{\sqrt{c^2+n_{m-1}}\sqrt{1+n_{m-1}}},\]
d'où l'on voit sans peine que \(\beta\) est toujours contenu entre les limites \(1\) et \(0\), et que la série des valeurs de \(\beta\) tend continuellement vers la dernière limite, lorsque \(n\) est positif.

Enfin on a
\[\gamma=\frac{(2a-2\sqrt{n})\sqrt{n}}{n_1-a\sqrt{n}}=2\sqrt{n}\frac{\sqrt{1+n}+\sqrt{c^2+n}}{\sqrt{1+n}.\sqrt{c^2+n}}.\]
On conclut de là que la suite des valeurs de \(\gamma\) tend continuellement vers la limite 4 en croissant.

Considérons maintenant la seconde formule
\[n_1=(\sqrt{n+1}-\sqrt{n})(\sqrt{n+c^2}-\sqrt{n}).\] \NFolio{II}{179}Supposons d'abord que \(n\) soit très grand; alors on a
\[\sqrt{n+1}=\sqrt{n}+\frac{1}{2\sqrt{n}},\quad\sqrt{n+c^2}=\sqrt{n}+\frac{c^2}{2\sqrt{n}};\]
donc
\[n_1=\frac{c^2}{4n}.\]

Donc à mesure que \(n\) devient plus grand, \(n_1\) devient plus petit, si \(n\) est plus grand que l'unité. La même chose a lieu si \(n\) est moindre que l'unité, ce dont on peut se convaincre aisément, en différentiant la valeur de \(n_1\), car on trouve
\[dn_1=-n_1\left(\frac{1}{\sqrt{n}\sqrt{n+1}}+\frac{1}{\sqrt{n}\sqrt{n+c^2}}\right)\frac{dn}{2};\]
donc, la différentielle étant négative, il est clair que \(n_1\) croît si \(n\) diminue, et réciproquement.

Cherchons maintenant si la série des quantités \(n\), \(n_1\), \(n_2\), \(\ldots\) a une limite. Si elle en a une, cette limite est la valeur que reçoit \(n\) en faisant \(n_1=n\). Soit \(k\) cette valeur, on aura
\[k=(\sqrt{k+1}-\sqrt{k})(\sqrt{k+c^2}-\sqrt{k}).\]
Faisons \(n=k+\alpha\), on aura
\[n_1=k\left[1-\frac{1}{2}\left(\frac{1}{\sqrt{k^2+k}}+\frac{1}{\sqrt{k^2+c^2k}}\right)\alpha\right]+\cdots,\]
donc
\[n_1=k-\frac{1}{2}\left(\frac{\sqrt{k}}{\sqrt{k+1}}+\frac{\sqrt{k}}{\sqrt{k+c^2}}\right)\alpha+\cdots,\]
maintenant \(\frac{1}{2}\left(\frac{\sqrt{k}}{\sqrt{k+1}}+\frac{\sqrt{k}}{\sqrt{k+c^2}}\right)<1\), donc
\[k-n_1<\alpha.\]
Donc \(n_1\) diffère moins de \(k\) que \(n\); donc \(k\) est la limite des quantités \(n\), \(n_1\), \(n_2\), etc.

On peut donc réduire \(\Pi(n)\) à la fonction \(\Pi(n_m)\), où \(n_m\) diffère de \(k\) d'une quantité aussi petite qu'on le voudra. La fonction \(\Pi(k)\) peut s'exprimer par la fonction \(F\) et des logarithmes, car on a
\[(1-\gamma)\Pi(k)=\beta F+\alpha.\operatorname{arc\,tang}\frac{(a+bx^2)x}{\sqrt{R}},\]
\[b=-n_1\sqrt{n}=-k^{\frac{3}{2}},\quad a=(k+1)^{\frac{3}{2}}+k^{\frac{3}{2}},\] \NFolio{II}{180}\[\begin{array}{ll}\beta=\frac{2a+3\sqrt{k}}{a+\sqrt{k}},&\gamma=-2,\\ 1-\gamma=3,&\alpha=-\Sic{E180}\frac{1}{a+\sqrt{k}};\end{array}\]
donc
\[\Pi(k)=\frac{2a+3\sqrt{k}}{3(a+\sqrt{k})}F-\Sic{E180b}\frac{1}{3(a+\sqrt{k})}.\operatorname{arc\,tang}\frac{ax-k^{\frac{3}{2}}x^3}{\sqrt{R}};\]
\(k\) est déterminé par l'équation
\[k=(\sqrt{k+1}-\sqrt{k})(\sqrt{k+c^2}-\sqrt{k}).\]

Considérons maintenant la troisième formule:
\[n_1=-(\sqrt{n+1}+\sqrt{n})(\sqrt{n+c^2}-\sqrt{n});\]
\(n_1\) est donc toujours négatif. En différentiant on aura
\[dn_1=-\frac{1}{2}n_1\left(\frac{1}{\sqrt{n^2+c^2n}}-\frac{1}{\sqrt{n^2+n}}\right)dn;\]
l'accroissement de \(n_1\) est donc positif.

Soit d'abord \(n\) très grand; on a alors
\[n_1=-2\sqrt{n}\left(\frac{1}{2}\frac{c^2}{\sqrt{n}}\right)=-c^2.\]
Donc lorsque \(n\) est très grand, \(n_1\) est très peu différent de \(-c^2\), qui est aussi la plus petite valeur que puisse recevoir \(n_1\). La plus grande est \(-c\), qu'on obtient en faisant \(n=0\). Toutes les valeurs de \(n_1\) sont donc renfermées entre \(-c^2\) et \(-c\).

On peut donc toujours supposer \(n\) négatif et compris entre ces deux limites très étroites.

La dernière formule est
\[n_1=-(\sqrt{n+1}-\sqrt{n})(\sqrt{n+c^2}+\sqrt{n}).\]
Si \(n\) est très grand, on a
\[n_1=-\frac{1}{2}.\frac{1}{\sqrt{n}}.2\sqrt{n}=-1.\]
Donc, lorsque \(n\) est très grand, \(n_1\) est très peu différent de \(-1\). C'est la plus grande valeur que puisse avoir \(n_1\). On obtient sa plus petite valeur en faisant \(n=0\), et on aura alors \(n_1=-c\). Donc \(n_1\) est contenu entre \(-1\) et \(-c\).

\NFolio{II}{181}Dans ce qui précède nous avons supposé \(n\) positif. Considérons maintenant le cas où \(n\) est négatif. Soit \(n=-\alpha\), \(\alpha\) étant positif, et soit d'abord
\[n_1=-\alpha_1=(\sqrt{-\alpha}+\sqrt{-\alpha+1})(\sqrt{-\alpha}+\sqrt{-\alpha+c^2}),\]
donc
\[\alpha_1=\alpha\left(1+\sqrt{1-\frac{1}{\alpha}}\right)\left(1+\sqrt{1-\frac{c^2}{\alpha}}\right).\]
On voit par là que \(\alpha_1>\alpha\), et si \(\alpha\) est extrêmement grand, on a
\[\alpha_1=4\alpha.\]

Lorsque
\[\alpha_1=\alpha\left(1-\sqrt{1-\frac{1}{\alpha}}\right)\left(1-\sqrt{1-\frac{c^2}{\alpha}}\right),\]
on a \(\alpha_1<\alpha\), et si \(\alpha\) est très grand, \(\alpha_1\) est très petit.

Lorsque
\[\alpha_1=\alpha\left(1-\sqrt{1-\frac{1}{\alpha}}\right)\left(1+\sqrt{1-\frac{c^2}{\alpha}}\right),\]
on a, si \(\alpha\) est très grand,
\[\alpha_1=\alpha\frac{1}{2\alpha}.2=1,\]
ou plus approché
\[\alpha_1=\alpha\left(\frac{1}{2\alpha}+\frac{1}{8\alpha^2}\right)\left(2-\frac{c^2}{2\alpha}\right)=1+\frac{1-c^2}{4}.\frac{1}{\alpha};\]
donc la plus petite valeur de \(\alpha_1\) est égale à 1; \(\alpha_1\) reçoit sa plus grande valeur en faisant \(\alpha=1\); alors on a
\[\alpha_1=1+\sqrt{1-c^2}.\]

Lorsque
\[\alpha_1=\alpha\left(1+\sqrt{1-\frac{1}{\alpha}}\right)\left(1-\sqrt{1-\frac{c^2}{\alpha}}\right),\]
toutes les valeurs de \(\alpha_1\) sont renfermées entre les limites
\[1-\sqrt{1-c^2}\quad\text{et}\quad c^2.\]

Cherchons maintenant la valeur de \(n\) en \(n_1\). En faisant le produit des quatre expressions suivantes:
\[\begin{gathered}n_1-(\sqrt{n}+\sqrt{n+1})(\sqrt{n}+\sqrt{n+c^2}),\\ n_1-(\sqrt{n}-\sqrt{n+1})(\sqrt{n}-\sqrt{n+c^2}),\\ n_1-(\sqrt{n}-\sqrt{n+1})(\sqrt{n}+\sqrt{n+c^2}),\\ n_1-(\sqrt{n}+\sqrt{n+1})(\sqrt{n}-\sqrt{n+c^2}),\end{gathered}\] \NFolio{II}{182}on aura
\[n_1^4-4nn_1^3-[2c^2+4(1+c^2)n]n_1^2-4c^2nn_1+c^4=0,\]
d'où l'on tire
\[n=\frac{(n_1^2-c^2)^2}{4n_1(n_1+1)(n_1+c^2)}.\]

Cette valeur est très remarquable parce qu'elle est rationnelle en \(n_1\) et en \(c^2\). Elle est aussi très commode pour le calcul logarithmique, car on a
\[\log n=-\log4+2\log(n_1-c)+2\log(n_1+c)-\log n_1-\log(n_1+1)-\log(n_1+c^2).\]
La formule trouvée dans ce qui précède, peut aussi servir à trouver une infinité de fonctions elliptiques de la troisième espèce qui sont indéfiniment réductibles à la première espèce. Il suffit de faire
\[n=n_m,\]
et on aura une intégrale \(\Pi(n)\) déterminée par des logarithmes et par la fonction \(F\).

Soit par exemple \(n_1=n\), on aura
\[n=\frac{(n^2-c^2)^2}{4n(n+1)(n+c^2)},\]
ou
\[3n^4+4(1+c^2)n^3+6c^2n^2-c^4=0,\]
d'où l'on tire quatre valeurs de \(n\).

Lorsqu'on connaît une valeur de \(n\) telle que \(\Pi(n)\) puisse s'exprimer par la fonction elliptique de la première espèce, on en peut trouver une infinité d'autres qui jouissent de la même propriété; ce qui est bien évident, car connaissant \(\Pi(n)\) on connaît aussi
\[\begin{array}{llll}\Pi(n_1),&\Pi(n_2),&\Pi(n_3),&\text{etc.},\\ \Pi(n_{-1}),&\Pi(n_{-2}),&\Pi(n_{-3}),&\text{etc.},\end{array}\]
en continuant la suite \(n\), \(n_1\), \(n_2\ldots\) vers le côté opposé.

Ainsi l'on a par exemple
\[\Pi(c)=\frac{1}{2}F+\frac{\frac{1}{2}}{1+c}\operatorname{arc\,tang}\frac{(1+c)x}{\sqrt{R}},\]
donc on connaît aussi \(\Pi(n_1)\), où
\[\begin{array}{ll}1)&n_1=(\sqrt{c+1}+\sqrt{c})(\sqrt{c^2+c}+\sqrt{c}),\\ 2)&n_1=(\sqrt{c+1}-\sqrt{c})(\sqrt{c^2+c}-\sqrt{c}),\end{array}\] \NFolio{II}{183}\[\begin{array}{ll}3)&n_1=-(\sqrt{c+1}-\sqrt{c})(\sqrt{c^2+c}+\sqrt{c})\\ 4)&n_1=-(\sqrt{c+1}+\sqrt{c})(\sqrt{c^2+c}-\sqrt{c}).\end{array}\]
De ces valeurs on déduit ensuite de nouvelles.

On connaît aussi
\[\Pi(-1+\sqrt{1-c^2}),\quad\text{donc aussi}\quad\Pi(n_1)\Sic{L28},\quad\text{où}\]
\[n_1=\frac{[(-1+\sqrt{1-c^2})^2-c^2]^2}{4(-1+\sqrt{1-c^2}).\sqrt{1-c^2}.(c^2-1+\sqrt{1-c^2})}=-1;\]
mais cette valeur rend la formule illusoire parce que \(1-x^2\) est facteur de \(R\).

\Head{\emph{Méthode pour trouver une infinité de formules de réduction pour les transcendantes elliptiques de la troisième espèce.}}
Pour trouver une formule de réduction pour les transcendantes elliptiques de la troisième espèce, il s'agit de trouver une relation entre deux de ces fonctions qui ne diffèrent que par rapport au paramètre. Cette relation doit être déduite en différentiant une fonction logarithmique de la forme
\[A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}+A'.\log\frac{P'+Q'\sqrt{R}}{P'-Q'\sqrt{R}}+\cdots,\]
expression qui peut aussi être mise sous cette forme
\[A.\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}+A'.\operatorname{arc\,tang}\frac{Q'\sqrt{R}}{P'}+\cdots.\]
Suivant ce qu'on a vu dans le chapitre second, il est aisé de voir que la relation entre les deux fonctions doit avoir la forme:
\[L\int\frac{dx}{(1+nx^2)\sqrt{R}}+L'\int\frac{dx}{(1+n_1x^2)\sqrt{R}}=C\int\frac{dx}{\sqrt{R}}+\sum A.\operatorname{arc\,tang}\frac{fx\sqrt{R}}{\varphi x}.\]
En mettant \(-x\) au lieu de \(x\), on aura
\[L\int\frac{dx}{(1+nx^2)\sqrt{R}}+L'\int\frac{dx}{(1+n_1x^2)\sqrt{R}}=C\int\frac{dx}{\sqrt{R}}-\sum A.\operatorname{arc\,tang}\frac{f(-x)\sqrt{R}}{\varphi(-x)}.\]
Il faut donc que \(\frac{fx}{\varphi x}\) soit une fonction impaire, ou de la forme \(xF(x^2)\).

Considérons seulement la fonction \(A.\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}=S\).

\NFolio{II}{184}En différentiant on aura
\[dS=\frac{d\frac{Q\sqrt{R}}{P}}{1+\frac{Q^2R}{P^2}}=\frac{\frac{1}{2}PQ\frac{dR}{dx}+R\left(P\frac{dQ}{dx}-Q\frac{dP}{dx}\right)}{P^2+Q^2R}.\frac{dx}{\sqrt{R}}=\frac{M}{N}.\frac{dx}{\sqrt{R}}.\]
Comme \(\frac{M}{N}\) doit avoir la forme \(C+\frac{L}{1+nx^2}+\frac{L'}{1+n_1x^2}\), il faut que
\[P^2+Q^2R=(1+nx^2)^\mu(1+n_1x^2)^{\mu'}=N,\]
\(\mu\) et \(\mu'\) étant des nombres entiers et positifs quelconques.

En différentiant on aura
\[2PdP+2QRdQ+Q^2dR=dN,\]
et en multipliant par \(P\) et remettant la valeur de \(P^2\),
\[2(N-Q^2R)dP+2PQRdQ+PQ^2dR=PdN,\]
c'est-à-dire:
\[M=\frac{\frac{1}{2}P\frac{dN}{dx}-N\frac{dP}{dx}}{Q};\]
en substituant la valeur de \(N\), on aura
\[\begin{aligned}M=\frac{1}{Q}(1+nx^2)^{\mu-1}.(1+n_1x^2)^{\mu'-1}&\left(P[\mu nx(1+n_1x^2)+\right.\\ &\left.\mu'n_1x(1+nx^2)]-(1+nx^2)(1+n_1x^2)\frac{dP}{dx}\right);\end{aligned}\]
donc
\[\frac{M}{N}=\frac{\frac{1}{Q}\left([(\mu n+\mu'n_1)x+(\mu+\mu')nn_1x^3]P-[1+(n+n_1)x^2+nn_1x^4]\frac{dP}{dx}\right)}{(1+nx^2)(1+n_1x^2)}.\]
Le numérateur de cette fraction doit être de la forme:
\[(k+k'x^2+x^4)A.\]
Il y a deux cas à examiner selon que \(Q\) est une fonction paire ou impaire.

Si \(Q\) est une fonction paire, \(P\) est une fonction impaire. Dans ce cas, si \(\mu+\mu'=2\nu\), la fonction \(Q\) est du degré \(2\nu-2\), et \(P\) du degré \(2\nu-1\); si au contraire \(\mu+\mu'=2\nu+1\), la fonction \(Q\) est du dégre\Sic{M0427} \(2\nu-2\), et \(P\) du degré \(2\nu+1\).

Si \(Q\) est une fonction impaire, \(P\) est une fonction paire. Dans ce cas, si \(\mu+\mu'=2\nu\), \(Q\) est du degré \(2\nu-3\), et \(P\) du degré \(2\nu\); si au contraire \(\mu+\mu'=2\nu+1\), \(Q\) est du degré \(2\nu-1\), et \(P\) du degré \(2\nu\).

Déterminons maintenant les quantités \(k\) et \(k'\). \NFolio{II}{185}On a, en faisant \(Q=fx\) et \(P=\varphi x\),
\[\begin{aligned}M=\frac{1}{fx}[\Sic{M0428}(\mu n+\mu'n_1)x+(\mu+\mu')nn_1x^3)\varphi x&-(1+nx^2)(1+n_1x^2)\varphi'x]\\ &=(k+k'x^2+x^4)A.\end{aligned}\]
En faisant \(x^2=-\frac{1}{n}\) et \(x^2=-\frac{1}{n_1}\), on aura
\[\begin{aligned}\left(k-\frac{1}{n}k'+\frac{1}{n^2}\right)A&=-\mu\sqrt{-n}\left(1-\frac{n_1}{n}\right)\frac{\varphi\left(\sqrt{-\frac{1}{n}}\right)}{f\left(\sqrt{-\frac{1}{n}}\right)},\\ \left(k-\frac{1}{n_1}k'+\frac{1}{n_1^2}\right)A&=-\mu'\sqrt{-n_1}\left(1-\frac{n}{n_1}\right)\frac{\varphi\left(\sqrt{-\frac{1}{n_1}}\right)}{f\left(\sqrt{-\frac{1}{n_1}}\right)}.\end{aligned}\]

Mais on a
\[(\varphi x)^2+(fx)^2(1-x^2)(1-c^2x^2)=(1+nx^2)^\mu(1+n_1x^2)^{\mu'};\]
donc en faisant \(x^2=-\frac{1}{n}\) et \(x^2=-\frac{1}{n_1}\),
\[\begin{aligned}\frac{\varphi\left(\sqrt{-\frac{1}{n}}\right)}{f\left(\sqrt{-\frac{1}{n}}\right)}&=\sqrt{\left(1+\frac{1}{n}\right)\left(1+\frac{c^2}{n}\right)}.\sqrt{-1},\\ \frac{\varphi\left(\sqrt{-\frac{1}{n_1}}\right)}{f\left(\sqrt{-\frac{1}{n_1}}\right)}&=\sqrt{\left(1+\frac{1}{n_1}\right)\left(1+\frac{c^2}{n_1}\right)}.\sqrt{-1};\end{aligned}\]
donc en substituant,
\[\begin{aligned}k-\frac{1}{n}k'+\frac{1}{n^2}&=\frac{\mu}{A}.\frac{n-n_1}{\sqrt{n}}\sqrt{\left(1+\frac{1}{n}\right)\left(1+\frac{c^2}{n}\right)},\\ k-\frac{1}{n_1}k'+\frac{1}{n_1^2}&=\frac{\mu'}{A}.\frac{n_1-n}{\sqrt{n_1}}\sqrt{\left(1+\frac{1}{n_1}\right)\left(1+\frac{c^2}{n_1}\right)},\end{aligned}\]
ou bien
\[\begin{aligned}k-\frac{1}{n}k'+\frac{1}{n^2}&=\frac{\mu}{A}.\frac{n-n_1}{n\sqrt{n}}\sqrt{(1+n)(c^2+n)},\\ k-\frac{1}{n_1}k'+\frac{1}{n_1^2}&=\frac{\mu'}{A}.\frac{n_1-n}{n_1\sqrt{n_1}}\sqrt{(1+n_1)(c^2+n_1)}.\end{aligned}\]
On tire de là
\[k=\frac{1}{nn_1}+\frac{1}{A}\left(\frac{\mu\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}+\frac{\mu'\sqrt{\Sic{M0429}1+n_1)(c^2+n_1)}}{\sqrt{n_1}}\right),\] \NFolio{II}{186}\[k'=\frac{1}{n}+\frac{1}{n_1}+\frac{1}{A}\left(\frac{\mu n_1\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}+\frac{\mu'n\sqrt{(1+n_1)(c^2+n_1)}}{\sqrt{n_1}}\right).\]

Soit pour abréger,
\[\begin{aligned}k&=\frac{1}{nn_1}+\frac{l}{A},\\ k'&=\frac{1}{n}+\frac{1}{n_1}+\frac{l'}{A},\end{aligned}\]
on aura en substituant ces valeurs
\[(k+k'x^2+x^4)A=\left[\frac{1}{nn_1}+\left(\frac{1}{n}+\frac{1}{n_1}\right)x^2+x^4\right]A+l+l'x^2,\]
c'est-à-dire
\[(k+k'x^2+x^4)A=\frac{(1+nx^2)(1+n_1x^2)}{nn_1}A+l+l'x^2.\]
Donc
\[\frac{M}{N}=\frac{A}{nn_1}+\frac{l+l'x^2}{(1+nx^2)(1+n_1x^2)}.\]
Soit
\[\frac{l+l'x^2}{(1+nx^2)(1+n_1x^2)}=\frac{L}{1+nx^2}+\frac{L'}{1+n_1x^2},\]
on aura
\[L=\frac{ln-l'}{n-n_1},\quad L'=\frac{ln_1-l'}{n_1-n},\]
et, en substituant les valeurs de \(l\) et de \(l'\),
\[L=\frac{\mu\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}\quad\text{et}\quad L'=\frac{\mu'\sqrt{(1+n_1)(c^2+n_1)}}{\sqrt{n_1}},\]
donc
\[\frac{M}{N}=\frac{A}{nn_1}+\frac{\mu\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}.\frac{1}{1+nx^2}+\frac{\mu'\sqrt{(1+n_1)(c^2+n_1)}}{\sqrt{n_1}}.\frac{1}{1+n_1x^2}.\]
En multipliant par \(\frac{dx}{\sqrt{R}}\) et intégrant, on aura
\[\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}=\frac{A}{nn_1}F+\frac{\mu\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}\Pi(n)+\frac{\mu'\sqrt{(1+n_1)(c^2+n_1)}}{\sqrt{n_1}}\Pi(n_1);\]
ou bien, en désignant \(\frac{\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}\) par \(\psi(n)\),
\[\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}=\frac{A}{nn_1}F+\mu\psi(n)\Pi(n)+\mu'\psi(n_1)\Pi(n_1).\] \NFolio{II}{187}On tire de là
\[\Pi(n)=-\frac{\mu'}{\mu}.\frac{\psi(n_1)}{\psi(n)}\Pi(n_1)-\frac{A}{\mu nn_1\psi(n)}F+\frac{1}{\mu\psi(n)}\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P},\]
ce qui est la formule de réduction demandée; \(n_1\) est une fonction de \(n\); je la désigne par \(\chi(n)\).

En mettant \(n_1\) au lieu de \(n\), il faut mettre \(\chi(n_1)=n_2\) à la place de \(n_1\), on a donc
\[\Pi(n_1)=-\frac{\mu'}{\mu}.\frac{\psi(n_2)}{\psi(n_1)}\Pi(n_2)-\frac{A'}{\mu n_1n_2\psi(n_1)}F+\frac{1}{\mu\psi(n_1)}\operatorname{arc\,tang}\frac{Q'\sqrt{R}}{P'}.\]
En substituant cette valeur, il vient
\[\begin{aligned}\Pi(n)=\left(\frac{\mu'}{\mu}\right)^2\frac{\psi(n_2)}{\psi(n)}\Pi(n_2)&-\frac{1}{\mu\psi(n)}\left\{\frac{A}{nn_1}-\frac{A'\frac{\mu'}{\mu}}{n_1n_2}\right\}F\\ &+\frac{1}{\mu\psi(n)}\left(\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}-\frac{\mu'}{\mu}\operatorname{arc\,tang}\frac{Q'\sqrt{R}}{P'}\right).\end{aligned}\]
En général on aura
\[\begin{aligned}&\Pi(n)=\pm\left(\frac{\mu'}{\mu}\right)^m\frac{\psi(n_m)}{\psi(n)}\Pi(n_m)\\ &-\frac{1}{\mu\psi(n)}\left\{\frac{A}{nn_1}-\frac{A'\left(\frac{\mu'}{\mu}\right)}{n_1n_2}+\frac{A''\left(\frac{\mu'}{\mu}\right)^2}{n_2n_3}-\frac{A'''\left(\frac{\mu'}{\mu}\right)^3}{n_3n_4}\cdots\pm\frac{A^{(m-1)}\left(\frac{\mu'}{\mu}\right)^{m-1}}{n_{m-1}n_m}\right\}F\\ &+\frac{1}{\mu\psi(n)}\left[\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}-\frac{\mu'}{\mu}.\operatorname{arc\,tang}\frac{Q'\sqrt{R}}{P'}+\right.\\ &\left.\left(\frac{\mu'}{\mu}\right)^2\operatorname{arc\,tang}\frac{Q''\sqrt{R}}{P''}-\cdots\pm\left(\frac{\mu'}{\mu}\right)^{m-1}\operatorname{arc\,tang}\frac{Q^{(m-1)}\sqrt{R}}{P^{(m-1)}}\right].\end{aligned}\]

Soit par exemple \(P=1+bx^2\), \(Q=ex\), on aura
\[(1+bx^2)^2+e^2x^2(1-x^2)(1-c^2x^2)=(1+nx^2)(1+n_1x^2)^2,\]
d'où l'on tire
\[\begin{gathered}1+b=(1+n_1)\sqrt{1+n},\\ c^2+b=(c^2+n_1)\sqrt{1+\frac{n}{c^2}},\end{gathered}\]
donc
\[1-c^2=\sqrt{1+n}-c\sqrt{c^2+n}+n_1\left(\sqrt{1+n}-\sqrt{1+\frac{n}{c^2}}\right),\] \NFolio{II}{188}ce qui donne
\[n_1=\frac{1-c^2-\sqrt{1+n}+c\sqrt{c^2+n}}{\sqrt{1+n}-\sqrt{1+\frac{n}{c^2}}},\]
ou en réduisant,
\[n_1=\frac{c(c-\sqrt{c^2+n})(1-\sqrt{1+n})}{n}.\]

\PaperStart{II-14}{2}{II, XIV. Note sur une fonction ψx}{1}
\NFolio{II}{189}\PaperNo{XIV.}
\PaperTitle{NOTE SUR LA FONCTION \(\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots+\frac{x^n}{n^2}+\cdots.\)}
\ShortRule
La fonction \(\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots+\frac{x^n}{n^2}+\cdots\) jouit de plusieurs propriétés remarquables, que je vais établir dans cette note. On trouve quelques-unes de ces propriétés dans \emph{Legendre} Exerc. de calc. int. t. I, \Go{fr-f-I-244}{p. 244} et suiv. Les autres, si je ne me trompe, sont nouvelles. Comme la série \(x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots\) n'est convergente que lorsque \(x\) ne surpasse pas l'unité, il s'ensuit que la fonction \(\psi x\) n'a de valeur que pour les \(x\) compris entre les limites \(-1\) et \(+1\). Pour toute autre valeur de \(x\), la fonction n'existe pas, parce qu'elle est exprimée par une série divergente. Nous supposons donc toujours \(x\) compris entre les limites \(-1\) et \(+1\).

En différentiant on obtient
\[d\psi x=dx\left(1+\frac{x}{2}+\frac{x^2}{3}+\cdots+\frac{x^{n-1}}{n}+\cdots\right),\]
c'est-à-dire
\[d\psi x=-\frac{dx}{x}\log(1-x);\]
donc
\[\psi x=-\int\frac{dx}{x}\log(1-x),\tag{1}\]
l'intégrale étant prise depuis \(x=0\).

De cette expression de \(\psi x\) il est facile de déduire les propriétés de cette fonction. En mettant \(1-x\) au lieu de \(x\), on obtient \NFolio{II}{190}\[\psi(1-x)=\int\frac{dx}{1-x}\log x,\]
et par suite
\[\psi x+\psi(1-x)=-\int\left(\frac{dx}{x}\log(1-x)-\frac{dx}{1-x}\log x\right);\]
donc
\[\psi x+\psi(1-x)=C-\log x.\log(1-x).\]
Si l'on fait ici \(x=0\), \(\log x.\log(1-x)\) disparaît, et l'on a \(\psi(1)=C\); mais
\[\psi(1)=1+\frac{1}{2^2}+\frac{1}{3^2}+\frac{1}{4^2}+\cdots=\frac{\pi^2}{6}.\tag{2}\]
On en conclut
\[\psi x+\psi(1-x)=\frac{\pi^2}{6}-\log x.\log(1-x).\tag{3}\]
Cette formule donne la valeur de la fonction \(\psi x\) pour toutes les valeurs de \(x\) comprises entre \(\frac{1}{2}\) et \(1\), lorsqu'on connaît la valeur de la fonction pour les \(x\) qui sont compris entre \(0\) et \(\frac{1}{2}\). Lorsque \(x=\frac{1}{2}\), cette formule donne
\[\psi(\frac{1}{2})=\frac{\pi^2}{12}-\frac{1}{2}(\log2)^2.\tag{4}\]

Si dans l'expression de \(\psi x\) on met \(-x\) au lieu de \(x\), on obtient
\[\psi(-x)=-x+\frac{x^2}{2^2}-\frac{x^3}{3^2}+\frac{x^4}{4^2}-\cdots,\]
donc
\[\psi(x)+\psi(-x)=\frac{1}{2}\left(x^2+\frac{x^4}{2^2}+\frac{x^6}{3^2}+\cdots\right);\]
c'est-à-dire, puisque \(x^2+\frac{x^4}{2^2}+\frac{x^6}{3^2}+\cdots=\psi(x^2)\),
\[\psi(x)+\psi(-x)=\frac{1}{2}\psi(x^2).\tag{5}\]
Cette formule donne la fonction \(\psi x\) pour les valeurs négatives de \(x\), lorsqu'on connaît la fonction pour les valeurs positives de la variable. Dans le cas particulier où l'on fait \(x=1\), on obtient
\[\psi(-1)=-\frac{1}{2}\psi(1)=-\frac{\pi^2}{12},\tag{6}\]
c'est-à-dire
\[\frac{\pi^2}{12}=1-\frac{1}{2^2}+\frac{1}{3^2}-\frac{1}{4^2}+\cdots\]
ce qui est connu.

\NFolio{II}{191}Si dans l'équation (1) on met \(\frac{x}{x+1}\) au lieu de \(x\), il viendra
\[\psi\left(\frac{x}{x+1}\right)=\int\left(\frac{dx}{x}-\frac{dx}{x+1}\right)\log(1+x)=\int\frac{dx}{x}\log(1+x)-\int\frac{dx}{x+1}\log(x+1).\]
Or on a évidemment
\[\begin{aligned}\int\frac{dx}{x}\log(1+x)&=-\psi(-x),\\ \int\frac{dx}{1+x}\log(1+x)&=\frac{1}{2}[\log(1+x)]^2;\end{aligned}\]
donc, en remarquant que la constante arbitraire due à l'intégration est zéro,
\[\psi\left(\frac{x}{1+x}\right)+\psi(-x)=-\frac{1}{2}[\log(1+x)]^2.\tag{7}\]
En éliminant la quantité \(\psi(-x)\) des équations (5) et (7), on obtiendra la suivante:
\[\psi x=\frac{1}{2}[\log(1+x)]^2+\frac{1}{2}\psi(x^2)+\psi\left(\frac{x}{x+1}\right).\tag{8}\]
Par cette formule on peut exprimer une fonction donnée \(\psi x\) par d'autres fonctions, dans lesquelles la variable est aussi petite qu'on voudra. Car lorsque \(x\) est positif et moindre que l'unité, on a \(x^2<x\) et \(\frac{x}{x+1}<x\). Si l'on fait par exemple \(x=\frac{1}{2}\) et \(x=\frac{1}{3}\), la formule donne
\[\begin{aligned}\psi(\frac{1}{2})&=\frac{1}{2}(\log\frac{3}{2})^2+\frac{1}{2}\psi(\frac{1}{4})+\psi(\frac{1}{3}),\\ \psi(\frac{1}{3})&=\frac{1}{2}(\log\frac{4}{3})^2+\frac{1}{2}\psi(\frac{1}{9})+\psi(\frac{1}{4}).\end{aligned}\]
En combinant ces deux équations avec celle-ci
\[\frac{\pi^2}{12}=\frac{1}{2}(\log2)^2+\psi(\frac{1}{2}),\]
on trouvera
\[\begin{aligned}\psi(\frac{1}{3})&=\frac{\pi^2}{18}-\frac{1}{6}(\log3)^2+\frac{1}{6}\psi(\frac{1}{9}),\\ \psi(\frac{1}{4})&=\frac{\pi^2}{18}+2\log2.\log3-2(\log2)^2-\frac{2}{3}(\log3)^2-\frac{1}{3}\psi(\frac{1}{9}).\end{aligned}\]
De cette manière les fonctions \(\psi(\frac{1}{3})\) et \(\psi(\frac{1}{4})\) sont exprimées par des quantités connues et la fonction \(\psi(\frac{1}{9})\). Si dans l'équation (8) on fait \(x=\frac{1}{9}\), on obtient
\[\begin{aligned}&\psi(\frac{1}{9})=\frac{1}{2}(\log\frac{10}{9})^2+\psi(\frac{1}{10})+\frac{1}{2}\psi(\frac{1}{81}).\\ &\text{etc.}\end{aligned}\]

\NFolio{II}{192}Toutes les formules démontrées ci-dessus se trouvent dans l'ouvrage cité de M. \emph{Legendre}. Elles ne contiennent, comme on le voit, qu'une seule quantité arbitraire. Je vais maintenant en démontrer quelques autres, qui contiennent deux quantités indépendantes entre elles, et desquelles les formules précédentes doivent être considérées comme des cas particuliers.

Si dans l'équation
\[\psi x=-\int\frac{dx}{x}\log(1-x)\]
on met \(\frac{a}{1-a}\cdot\frac{y}{1-y}\) à la place de \(x\), on aura, en considérant \(a\) comme constant,
\[\psi\left(\frac{a}{1-a}\cdot\frac{y}{1-y}\right)=-\int\left(\frac{dy}{y}+\frac{dy}{1-y}\right)\log\frac{1-a-y}{(1-a)(1-y)};\]
c'est-à-dire
\[\begin{aligned}\psi\left(\frac{a}{1-a}\cdot\frac{y}{1-y}\right)=&-\int\frac{dy}{y}\log\left(1-\frac{y}{1-a}\right)+\int\frac{dy}{y}\log(1-y)\\ &-\int\frac{dy}{1-y}\log\left(1-\frac{a}{1-y}\right)+\int\frac{dy}{1-y}\log(1-a).\end{aligned}\]
Toutes les intégrales du second membre de cette équation peuvent s'exprimer par la fonction \(\psi\). En effet, on a
\[\begin{aligned}&\int\frac{dy}{y}\log\left(1-\frac{y}{1-a}\right)=-\psi\left(\frac{y}{1-a}\right),\\ &\int\frac{dy}{y}\log(1-y)=-\psi(y);\end{aligned}\]
donc
\[\psi\left(\frac{a}{1-a}\cdot\frac{y}{1-y}\right)=\psi\left(\frac{y}{1-a}\right)-\psi y-\log(1-a)\log(1-y)-\int\frac{dy}{1-y}\log\left(1-\frac{a}{1-y}\right).\]
Soit \(\frac{a}{1-y}=z\) ou, ce qui revient au même, \(1-y=\frac{a}{z}\), \(dy=\frac{adz}{z^2}\), on aura \(\int\frac{dy}{1-y}\log\left(1-\frac{a}{1-y}\right)=\int\frac{dz}{z}\log(1-z)=-\psi(z)=-\psi\left(\frac{a}{1-y}\right)\); donc l'équation ci-dessus donnera
\[\psi\left(\frac{a}{1-a}\cdot\frac{y}{1-y}\right)=\psi\left(\frac{y}{1-a}\right)+\psi\left(\frac{a}{1-y}\right)-\psi y-\log(1-a)\log(1-y)+C.\]
Pour déterminer la constante arbitraire, soit \(y=0\), on aura \(C=-\psi(a)\). On aura par conséquent, en écrivant \(x\) au lieu de \(a\), \NFolio{II}{193}\[\psi\left(\frac{x}{1-x}\cdot\frac{y}{1-y}\right)=\psi\left(\frac{y}{1-x}\right)+\psi\left(\frac{x}{1-y}\right)-\psi y-\psi x-\log(1-y)\log(1-x).\tag{9}\]
Dans cette formule \(x\) et \(y\) doivent avoir de telles valeurs que les quantités \(\frac{x}{1-x}\cdot\frac{y}{1-y}\), \(\frac{y}{1-x}\), \(\frac{x}{1-y}\), \(y\), \(x\) ne surpassent pas l'unité. C'est ce qui aura lieu lorsque \(x\) et \(y\) sont positifs, si \(x+y<1\). Si \(y\) est négatif et égal à \(-m\) on doit avoir \(x+m<1\); et si \(x\) et \(y\) sont tous deux négatifs, il suffit qu'aucune de ces quantités ne surpasse l'unité.

\PaperStart{II-15}{2}{II, XV. Démonstration de quelques formules elliptiques}{1}
\NFolio{II}{194}\PaperNo{XV.}
\PaperTitle{DÉMONSTRATION DE QUELQUES FORMULES ELLIPTIQUES.}
\ShortRule
\Head{1.}
Soient \(a_0,\penalty300 a_1,\penalty300 a_2\ldots b_0,\penalty300 b_1,\penalty300 b_2\ldots\) des quantités quelconques dont l'une au moins est variable. Soit
\[\begin{aligned}p&=a_0+a_1x+a_2x^2+\cdots,\\ q&=b_0+b_1x+b_2x^2+\cdots,\end{aligned}\]
et supposons
\[p^2-q^2(1-c^2x^2)(1+e^2x^2)=A(x-\varphi\theta_1)(x-\varphi\theta_2)\ldots(x-\varphi\theta_\mu),\tag{1}\]
où \(A\) est une constante. Alors je dis qu'on aura
\[\varphi(\pm\theta_1\pm\theta_2\pm\theta_3\pm\ldots\pm\theta_\mu)=C,\]
en déterminant convenablement le signe des quantités \(\theta_1, \theta_2,\ldots\theta_\mu\).

\emph{Démonstration}. En posant dans l'équation (1) \(x\) égal à l'une des quantités \(\varphi\theta_1, \varphi\theta_2,\ldots\varphi\theta_\mu\), on aura,
\[p^2-q^2(1-c^2x^2)(1+e^2x^2)=0,\tag{2}\]
d'où l'on tire
\[p=\pm q\sqrt{(1-c^2x^2)(1+e^2x^2)};\]
ou bien, en faisant \(x=\varphi\theta\),
\[p=\pm q.f\theta.F\theta.\]
Désignons le premier membre de l'équation (2) par \(R\), on aura, en différentiant par rapport à \(x\) et \(a_0, a_1\ldots b_0, b_1\ldots\),
\[\frac{dR}{dx}dx+\delta R=0,\tag{3}\] \NFolio{II}{195}où le signe \(\delta\) se rapporte seulement aux quantités \(a_0, a_1\ldots b_0, b_1\ldots\); mais
\[\begin{aligned}\delta R&=2p\delta p-2q\delta q(1-c^2x^2)(1+e^2x^2)\\ &=2p\delta p-2q\delta q(f\theta)^2(F\theta)^2.\end{aligned}\]
Donc en mettant pour \(p\) sa valeur \(\pm qf\theta.F\theta\), et pour \(q\) sa valeur \(\pm\frac{p}{f\theta.F\theta}\),
\[\delta R=\pm2f\theta.F\theta(q\delta p-p\delta q).\]
L'équation (3) deviendra donc
\[\frac{dR}{dx}dx\pm2f\theta.F\theta(q\delta p-p\delta q)=0.\]
Or \(x=\varphi\theta\), donc \(dx=d\theta.f\theta.F\theta\); par suite
\[d\theta=\pm\frac{2(q\delta p-p\delta q)}{\frac{dR}{dx}}.\]
Le numérateur \(2(p\delta q-q\delta p)\) est une fonction entière de \(x\); en la désignant par \(\psi x\) et faisant \(\frac{dR}{dx}=\lambda x\), on aura
\[\pm d\theta=\frac{\psi x}{\lambda x}.\]
Soit pour abréger \(\varphi\theta_m=x_m\), l'équation précédente donnera
\[\pm d\theta_1=\frac{\psi x_1}{\lambda x_1},\quad\pm d\theta_2=\frac{\psi x_2}{\lambda x_2},\quad\cdots\pm d\theta_\mu=\frac{\psi x_\mu}{\lambda x_\mu}.\]
Donc
\[\pm d\theta_1\pm d\theta_2\pm\ldots\pm d\theta_\mu=\frac{\psi x_1}{\lambda x_1}+\frac{\psi x_2}{\lambda x_2}+\cdots+\frac{\psi x_\mu}{\lambda x_\mu}.\]

Maintenant le degré de la fonction entière \(\psi x\) est nécessairement moindre que celui de \(\lambda x\); donc, d'après un théorème connu, le second membre de l'équation précédente s'évanouira. On aura par conséquent
\[\pm d\theta_1\pm d\theta_2\pm d\theta_3\pm\ldots\pm d\theta_\mu=0.\]
De là on tire en intégrant,
\[\pm\theta_1\pm\theta_2\pm\theta_3\pm\ldots\pm\theta_\mu=\text{const.},\]
et par suite
\[\varphi(\pm\theta_1\pm\theta_2\pm\theta_3\pm\ldots\pm\theta_\mu)=C,\]
c. q. f. d.

Le signe des quantités \(\theta_1, \theta_2\ldots\) n'est pas arbitraire. Il est le même que celui du second membre de l'équation,
\[p=\pm qf\theta.F\theta.\]

\NFolio{II}{196}\Head{2.}
Je suis parvenu à ces deux formules:
\[\left\{\begin{aligned}\varphi\left(\alpha\frac{\omega}{2}\right)&=\frac{4\pi}{\omega}\left\{\sin\left(\frac{\alpha\pi}{2}\right)\frac{e^{\frac{\pi}{2}}}{e^\pi+1}-\sin\left(3\alpha\frac{\pi}{2}\right)\frac{e^{\frac{3\pi}{2}}}{e^{3\pi}+1}+\cdots\right\},\\ f\left(\alpha\frac{\omega}{2}\right)&=\frac{4\pi}{\omega}\left\{\cos\left(\frac{\alpha\pi}{2}\right)\frac{e^{\frac{\pi}{2}}}{e^\pi-1}-\cos\left(3\alpha\frac{\pi}{2}\right)\frac{e^{\frac{3\pi}{2}}}{e^{3\pi}-1}+\cdots\right\},\end{aligned}\right.\tag{1}\]
où \(\frac{\omega}{2}=\int_0^1\frac{dx}{\sqrt{1-x^4}}\), \(f\left(\alpha\frac{\omega}{2}\right)=\sqrt{1-\varphi^2\left(\alpha\frac{\omega}{2}\right)}\), et la fonction \(\varphi\) déterminée par la formule,
\[\theta=\int_0^x\frac{dx}{\sqrt{1-x^4}},\]
en faisant \(x=\varphi\theta\).

Si l'on développe la fonction \(\varphi\theta\) suivant les puissances de \(\theta\), il est clair qu'on aura un résultat de la forme:
\[\varphi\theta=\theta+\frac{A_1\theta^5}{1.2.3.4.5}+\frac{A_2\theta^9}{1.2.3\ldots9}+\cdots+\frac{A_n\theta^{4n+1}}{1.2.3\ldots(4n+1)}+\cdots,\]
où \(A_1, A_2\ldots A_n\ldots\) sont des nombres rationnels et même entiers. On aura de même, en développant la fonction \(f\theta\),
\[f\theta=1-\frac{1}{2}\theta^2+\frac{B_2\theta^4}{1.2.3.4}-\frac{B_3\theta^6}{1.2\ldots6}+\cdots\pm\frac{B_n\theta^{2n}}{1.2\ldots2n}\mp\cdots.\]

En vertu de ces formules les deux équations (1) donneront, en développant suivant les puissances de \(\alpha\),
\[\begin{aligned}&\frac{e^{\frac{\pi}{2}}}{e^\pi+1}-3^{4n-1}\frac{e^{\frac{3\pi}{2}}}{e^{3\pi}+1}+5^{4n-1}\frac{e^{\frac{5\pi}{2}}}{e^{5\pi}+1}-\cdots=0.\\ &\frac{e^{\frac{\pi}{2}}}{e^\pi+1}-3^{4n+1}\frac{e^{\frac{3\pi}{2}}}{e^{3\pi}+1}+5^{4n+1}\frac{e^{\frac{5\pi}{2}}}{e^{5\pi}+1}-\cdots=\frac{1}{4}A_n\left(\frac{\omega}{\pi}\right)^{4n+2}.\\ &\frac{e^{\frac{\pi}{2}}}{e^\pi-1}-3^{2n}\frac{e^{\frac{3\pi}{2}}}{e^{3\pi}-1}+5^{2n}\frac{e^{\frac{5\pi}{2}}}{e^{5\pi}-1}-\cdots=\frac{1}{4}B_n\left(\frac{\omega}{\pi}\right)^{2n+1}.\end{aligned}\]
La première de ces formules a été trouvée par M. \emph{Cauchy} dans ses Exercices de mathématiques t. II. p. 267.

\ShortRule
\PaperStart{II-16}{2}{II, XVI. Sur les séries}{1}
\NFolio{II}{197}\PaperNo{XVI.}
\PaperTitle{SUR LES SÉRIES.}
\ShortRule
\emph{Définition}. Une série
\[u_0+u_1+u_2+\cdots+u_n+\cdots\]
est dite convergente, si dans
\[s_n=u_0+u_1+\cdots+u_n\]
on peut prendre \(n\) tel que \(s_{n+m}\) est différent d'une quantité déterminée \(s\) d'une quantité aussi petite qu'on voudra. Dans ce cas \(s\) sera appelé la somme de la série, et on écrit
\[s=u_0+u_1+u_2+\cdots.\]

Si \(s_n\), pour toutes les valeurs de \(n\), est contenu entre des limites finies, la série est dite indéterminée, et si \(s_n\) peut surpasser toute limite, la série est appelée divergente.

De là il suit:

\emph{Théorème}. Pour qu'une série soit convergente, il est nécessaire et il suffit que la somme \(u_{n+1}+u_{n+2}+\cdots+u_{n+m}\), pour une valeur quelconque de \(m\) et pour toute valeur de \(n\) plus grande qu'une certaine limite aussi grande qu'on voudra, soit contenue entre des limites aussi resserrées qu'on voudra.

\Head{1. \emph{Sur la convergence des séries dont tous les termes sont positifs.}}
\emph{Théorème}. Si la série
\[u_0+u_1+u_2+\cdots+u_n+\cdots\] \NFolio{II}{198}est divergente, la série suivante:
\[\frac{u_1}{s_0^\alpha}+\frac{u_2}{s_1^\alpha}+\frac{u_3}{s_2^\alpha}+\cdots+\frac{u_n}{s_{n-1}^\alpha}+\cdots\]
le sera de même, si \(\alpha\) ne surpasse pas l'unité.

On a
\[\log\frac{s_n}{s_{n-1}}=\log\left(1+\frac{u_n}{s_{n-1}}\right)<\frac{u_n}{s_{n-1}},\]
donc
\[\begin{gathered}s_n'=\frac{u_1}{s_0}+\frac{u_2}{s_1}+\cdots+\frac{u_n}{s_{n-1}}>\log\frac{s_n}{s_{n-1}}+\log\frac{s_{n-1}}{s_{n-2}}+\cdots+\log\frac{s_1}{s_0},\\ s_n'>\log s_n-\log s_0;\end{gathered}\]
donc en remarquant que \(s_n\) peut surpasser toute limite, \(s'\) est divergente, et à plus forte raison celle-ci
\[\frac{u_1}{s_0^\alpha}+\frac{u_2}{s_1^\alpha}+\cdots+\frac{u_n}{s_{n-1}^\alpha}+\cdots,\]
où \(\alpha<1\).

\emph{Théorème}. Si la série \(\sum u_n\) est divergente, la série \(\sum\frac{u_n}{s_n^{\alpha+1}}\) est convergente, si \(\alpha\) est positif.
\[s_{n-1}^{-\alpha}-s_n^{-\alpha}=(s_n-u_n)^{-\alpha}-s_n^{-\alpha}>s_n^{-\alpha}+\alpha s_n^{-\alpha-1}.u_n-s_n^{-\alpha}=\alpha.\frac{u_n}{s_n^{1+\alpha}},\]
par conséquent la serie\Sic{M0432}
\[\sum\frac{u_n}{s_n^{1+\alpha}}\]
est convergente.

\emph{Application}. Supposons que \(u_n=1\), on a \(s_n=n\). Par conséquent la série
\[1+\frac{1}{2}+\frac{1}{3}+\frac{1}{4}+\cdots+\frac{1}{n}+\cdots\]
est divergente, et celle-ci
\[1+\frac{1}{2^{\alpha+1}}+\frac{1}{3^{\alpha+1}}+\cdots+\frac{1}{n^{\alpha+1}}+\cdots\]
est convergente.

Si une série \(\sum\varphi n\) est divergente, il faut pour qu'une série quelconque \(\sum u_n\) soit convergente, que la plus petite des limites de \(\frac{u_n}{\varphi n}\) soit zéro.

\NFolio{II}{199}En effet, dans le cas contraire
\[u_n=p_n.\varphi n,\]
où \(p_n\) ne sera pas moindre que \(\alpha\). Donc
\[\sum u_n>\sum\alpha.\varphi n=\alpha\sum\varphi n,\]
par conséquent divergente.

On a vu que \(\sum\frac{1}{n}\) est divergente, donc pour qu'une série \(\sum u_n\) soit convergente, il faut que la plus petite des limites de \(nu_n\) soit zéro.

Mais cela ne suffit pas. En général on peut démontrer qu'il n'existe pas de fonction \(\varphi n\) telle que toute autre série \(\sum u_n\) sera convergente, si \(\operatorname{lim.}(\varphi n.u_n)=0\), et divergente dans le cas contraire. En effet, la série
\[\sum\frac{1}{\varphi n}\]
sera alors divergente d'après l'hypothèse, et la suivante
\[\sum\frac{1}{\varphi n.\sum\frac{1}{\varphi(n-1)}}\]
convergente; mais nous avons vu que cette série est divergente en même temps que la précédente. Donc M. \emph{Olivier} s'est trompé sérieusement.

La série
\[\frac{1}{2}+\frac{1}{3\left(1+\frac{1}{2}\right)}+\frac{1}{4\left(1+\frac{1}{2}+\frac{1}{3}\right)}+\cdots+\frac{1}{n\left(1+\frac{1}{2}+\frac{1}{3}+\cdots+\frac{1}{n-1}\right)}+\cdots\]
est divergente. Or
\[\log(1+n)-\log n=\log\left(1+\frac{1}{n}\right)<\frac{1}{n},\]
donc
\[1+\frac{1}{2}+\cdots+\frac{1}{n-1}>\log n.\]
Par conséquent la série
\[\frac{1}{2\log2}+\frac{1}{3\log3}+\frac{1}{4\log4}+\cdots+\frac{1}{n\log n}+\cdots\]
est divergente.

\ShortRule
\NFolio{II}{200}Soit \(\varphi n\) une fonction continue de \(n\) indéfiniment croissante, on a
\[\begin{gathered}\varphi(n+1)=\varphi(n)+\varphi'n+\frac{\varphi''(n+\theta)}{1.2},\\ \varphi(n+1)-\varphi n<\varphi'n,\\ \varphi'(0)+\varphi'(1)+\cdots+\varphi'(n)>\varphi(n+1)-\varphi(0);\end{gathered}\]
la série
\[\varphi'(0)+\varphi'(1)+\cdots+\varphi'(n)+\cdots\]
est donc divergente.

Soit
\[\varphi_mn=\log^m(n+a),\]
on a
\[\begin{gathered}\varphi'_mn=\frac{d}{dn}\log\varphi_{m-1}n=\frac{\varphi'_{m-1}n}{\varphi_{m-1}n},\\ \varphi'_mn=\frac{1}{(n+a).\log(n+a).\log^2(n+a)\ldots\log^{m-1}(n+a)};\end{gathered}\]
donc la série
\[\sum\frac{1}{n.\log n.\log^2n.\log^3n\ldots\log^{m-1}n}\]
est divergente.
\[\begin{aligned}&\varphi n=\int_a^n\frac{d(\log^mn)}{(\log^mn)^\alpha}=\frac{(\log^mn)^{1-\alpha}}{1-\alpha},\\ &\varphi n=C-\frac{1}{\alpha-1}\cdot\frac{1}{(\log^mn)^{\alpha-1}},\\ &\varphi'n=\frac{d(\log^mn)}{dn}\cdot\frac{1}{(\log^mn)^\alpha},\\ &\varphi(n+1)-\varphi n=\varphi'(n+\lambda)>\varphi'(n+1),\quad(\lambda<1),\\ &\varphi'n<\frac{1}{\alpha-1}\left\{\frac{1}{[\log^m(n-1)]^{\alpha-1}}-\frac{1}{(\log^mn)^{\alpha-1}}\right\},\\ &\varphi'(n-1)<\frac{1}{\alpha-1}\left\{\frac{1}{[\log^m(n-2)]^{\alpha-1}}-\frac{1}{[\log^m(n-1)^{\alpha-1}]\Sic{M0434}}\right\},\\ &\Dots\\ &\varphi'(a)+\varphi'(a+1)+\cdots+\varphi'n<\frac{1}{\alpha-1}\cdot\frac{1}{[\log^m(a-1)]^{\alpha-1}},\end{aligned}\]
\(\varphi'(a)+\varphi'(a+1)+\cdots+\varphi'(n)+\cdots\) convergente.

La série
\[\sum\frac{1}{n.\log n.\log^2n.\log^3n\ldots\log^{m-1}n.(\log^mn)^{1+\alpha}}\]
est donc convergente, si \(\alpha>0\).

\NFolio{II}{201}Si
\[\operatorname{lim.}\frac{\log\left(\frac{1}{u_n.n.\log n\ldots\log^{m-1}n}\right)}{\log^{m+1}n}>1,\]
la série est convergente; si \(<1\), elle est divergente.

En effet, dans le premier cas on aura
\[\begin{aligned}&\frac{1}{u_n.n.\log n\ldots\log^{m-1}n}>(\log^mn)^{1+\alpha},\\ &u_n<\frac{1}{n.\log n\ldots\log^{m-1}n.(\log^mn)^{1+\alpha}},\\ &\text{etc.}\end{aligned}\]

Si
\[\begin{aligned}\operatorname{lim.}\frac{\log\left(\frac{1}{u_n}\cdot\frac{d}{dn}\log^mn\right)}{\log^{m+1}n}&>1,\quad\text{convergente;}\\ &<1,\quad\text{divergente;}\\ &=1,\quad\text{tantôt convergente, tantôt divergente.}\end{aligned}\]

\ShortRule
Si la série \(\sum a_nx^n\) est convergente entre \(-\alpha\) et \(+\alpha\), on aura les différentielles en différentiant chaque terme. Ces différentielles seront toutes des fonctions continues entre les limites \(-\alpha\) et \(+\alpha\).

\ShortRule
Si \(\varphi_0(y)+\varphi_1(y).x+\varphi_2(y).x^2+\cdots+\varphi_n(y).x^n+\cdots=f(y)\) est convergente pour toute valeur de \(x\) moindre que \(\alpha\), et toute valeur de \(y\) depuis \(\beta\) inclusivement jusqu'à une autre quantité quelconque, on aura
\[\begin{aligned}\operatorname*{lim.}_{y=\beta-\omega}f(y)&=\operatorname*{lim.}_{y=\beta-\omega}\varphi_0(y)+x.\operatorname*{lim.}_{y=\beta-\omega}\varphi_1(y)+\cdots\\ &=A_0+A_1x+\cdots+A_nx^n+\cdots=R,\end{aligned}\]
toutes les fois que cette dernière série est convergente.
\[\begin{aligned}[][f(\beta-\omega)-R]&=[\varphi_0(\beta-\omega)-A_0]+[\varphi_1(\beta-\omega)-A_1].x+\cdots+[\varphi_n(\beta-\omega)-A_n]x^n+\cdots\\ &=[\varphi_0(\beta-\omega)-A_0]+[x_1\varphi_1(\beta-\omega)-A_1x_1]x_2+\cdots+[\varphi_n(\beta-\omega).x_1^n-A_nx_1^n]x_2^n+\cdots,\end{aligned}\]
où \(x_1<\alpha\), \(x_2<1\).

\NFolio{II}{202}Soit \([\varphi_m(\beta-\omega)x_1^m-A_mx_1^m]\) le plus grand des termes
\[\varphi_0(\beta-\omega)-A_0,\quad\varphi_1(\beta-\omega).x_1-A_1x_1,\ldots,\]
on aura
\[f(\beta-\omega)=R+\frac{k}{1-x_2}\cdot[\varphi_m(\beta-\omega).x_1^m-A_mx_1^m],\]
où \(k\) est compris entre \(+1\) et \(-1\). Le coefficient de \(k\) converge pour des valeurs décroissantes de \(\omega\) vers zéro, donc
\[\operatorname*{lim.}_{y=\beta-\omega}f(y)=R=A_0+A_1x+A_2x^2+\cdots.\]

De là on aura encore ce théorème:

Si \(\varphi_0y, \varphi_1y,\ldots\) sont des fonctions continues de \(y\) entre \(\beta\) et \(\alpha\), si de plus la série
\[f(y)=\varphi_0(y)+\varphi_1(y).x+\varphi_2(y).x^2+\cdots\]
est convergente pour toutes les valeurs de \(x\) moindres que \(\alpha\), \(f(y)\) sera de même une fonction continue de \(y\).

Par exemple, la série
\[f(y)=1^y.x+2^y.x^2+3^y.x^3+4^y.x^4+\cdots+n^y.x^n+\cdots\]
est convergente si \(x<1\), quel que soit \(y\); donc \(f(y)\) est une fonction continue de \(y\) depuis \(-\infty\) jusqu'à \(+\infty\).
\[f(y)=\sin y.x+\frac{1}{2}\sin2y.x^2+\frac{1}{3}\sin3y.x^3+\cdots\]
est fonction continue de \(y\), si \(x<1\). Si \(x=1\), la série est encore convergente, mais dans ce cas \(f(y)\) est discontinue pour certaines valeurs de \(y\).
\[f(y)=\frac{y}{1+y^2}+\frac{y}{4+y^2}x+\frac{y}{9+y^2}x^2+\cdots\]
est convergente si \(x<1\), quel que soit \(y\). Donc \(f(y)\) est fonction continue de \(y\). Si par exemple \(y\) converge vers \(\frac{1}{0}\), \(f(y)\) convergera vers zéro. Si au contraire \(x=1\), la série est encore convergente, mais pour des valeurs croissantes de \(y\), \(f(y)\) convergera alors vers \(\frac{\pi}{2}\), et non vers zéro.

\emph{Remarque} I. Si une série
\[\varphi_0(y)+\varphi_1(y).x+\varphi_2(y).x^2+\cdots+\varphi_n(y).x^n+\cdots\]
est convergente pour \(x<\alpha\) et \(y<\beta\), la série suivante n'est pas toujours convergente:
\[A_0+A_1.x+A_2.x^2+\cdots+A_n.x^n+\cdots;\] \NFolio{II}{203}par exemple
\[\frac{\sin ay}{y}+\frac{\sin a^2y}{y}x+\cdots+\frac{\sin a^{n+1}y}{y}x^n+\cdots\]
est convergente, si \(x<1\), \(y>0\); la série
\[A_0+A_1x+\cdots\quad\text{ou}\quad a+a^2x+\cdots+a^{n+1}x^n+\cdots\]
est divergente, si \(ax>1\).

\emph{Remarque} II. \(\operatorname*{Lim.}_{y=\beta-\omega}[\varphi_0(y)+\varphi_1(y).x+\cdots+\varphi_n(y).x^n+\cdots]\) finie sans que la série \(A_0+A_1x+\cdots+A_nx^n+\cdots\) soit convergente; par exemple
\[\begin{aligned}1+a+\cdots+a^y&-[1+2a+\cdots+(y+1)a^y].x+\left(1+3a+\cdots+\frac{(y+1)(y+2)}{2}a^y\right)x^2-\cdots\\ &=\frac{1}{1+x}+\frac{a}{(1+x)^2}+\cdots+\frac{a^y}{(1+x)^{y+1}},\quad\operatorname*{lim.}_{y=\frac{1}{0}}(fy)=\frac{1}{1+x-a}.\end{aligned}\]

Nous avons vu que
\[\operatorname*{lim.}_{x=\beta\pm\omega}(a_0+a_1x+a_2x^2+\cdots)=a_0+a_1\beta+a_2\beta^2+a_3\beta^3+\cdots,\]
si la dernière série est convergente; je dis que si \(a_nx^n\) finit par être positif,
\[P=\operatorname*{lim.}_{x=\alpha-\omega}(a_0+a_1x+\cdots)=\frac{1}{0},\]
si \(a_0+a_1\alpha+a_2\alpha^2+\cdots\) est divergente.

[Posons]
\[R=\operatorname*{lim.}_{x=\alpha-\omega}(a_mx^m+a_{m+1}x^{m+1}+a_{m+2}x^{m+2}+\cdots+a_{m+n}x^{m+n}),\]
où \(a_m, a_{m+1},\ldots\) sont positifs, [et soit]
\[\begin{gathered}(\alpha-\omega)^n=\alpha^n\delta,\\ \omega=\alpha\left(1-\sqrt[n]{\delta}\right),\end{gathered}\]
[on aura]
\[\begin{aligned}R&=a^m\Sic{M0437}\alpha^m\delta^{\frac{m}{n}}+a_{m+1}\alpha^{m+1}\delta^{\frac{m+1}{n}}+\cdots+a_{m+n}\alpha^{m+n}.\delta^{\frac{m}{n}+1},\\ R&>(a^m\alpha^m+a_{m+1}\alpha^{m+1}+\cdots+a_{m+n}\alpha^{m+n})\delta^{\frac{m}{n}+1},\end{aligned}\]
donc etc.

\ShortRule
\NFolio{II}{204}Soit
\[\begin{aligned}fx=(a_0^{(0)}+a_1^{(0)}x+a_2^{(0)}x^2+\cdots)&+(a_0^{(1)}+a_1^{(1)}x+a_2^{(1)}x^2+\cdots)+\cdots\\ &+(a_0^{(n)}+a_1^{(n)}x+a_2^{(n)}x^2+\cdots)+\cdots\end{aligned}\]
une série convergente, si \(x<1\).

Soit
\[\begin{aligned}A_0&=\operatorname*{lim.}_{n=\frac{1}{0}}(a_0^{(0)}+a_0^{(1)}+a_0^{(2)}+\cdots+a_0^{(n)}),\\ A_1&=\operatorname*{lim.}_{n=\frac{1}{0}}(a_1^{(0)}+a_1^{(1)}+a_1^{(2)}+\cdots+a_1^{(n)})\quad\text{etc.},\end{aligned}\]
on aura
\[fx=A_0+A_1x+A_2x^2+\cdots+A_mx^m+\cdots,\]
si la dernière série est convergente.

[Posons]
\[f_nx=A_0^{(n)}+A_1^{(n)}x+\cdots+A_m^{(n)}x^m+\cdots\]
donc
\[fx=A_0+A_1x+\cdots+A_mx^m+\cdots.\]

\ShortRule
Développement de \(f(x+\omega)\) suivant les puissances de \(\omega\).
\[\begin{aligned}f(x+\omega)&=a_0+a_1(x+\omega)+a_2(x+\omega)^2+\cdots,\quad x+\omega<1;\\ f(x+\omega)&=a_0+(a_1x+a_1\omega)+(a_2x^2+2a_2x\omega+a_2\omega^2)+\cdots,\end{aligned}\]
donc
\[f(x+\omega)=a_0+a_1x+a_2x^2+\cdots+(a_1+2a_2x+\cdots)\omega+\cdots,\]
c'est-à-dire:
\[f(x+\omega)=fx+\frac{f'x}{1}\omega+\frac{f''x}{1.2}\omega^2+\cdots,\]
si cette série est convergente. Or elle le sera toujours: On a
\[\begin{gathered}\frac{f^nx}{1.2\ldots n}=a_n+(n+1)a_{n+1}x+\frac{(n+1)(n+2)}{1.2}a_{n+2}x^2+\cdots,\\ x_1^n\frac{f^nx}{1.2.3\ldots n}=x_1^na_n+(n+1)a_{n+1}x_1^{n+1}x_2+\frac{(n+1)(n+2)}{1.2}a_{n+2}x_1^{n+2}x_2^2+\cdots,\\ x+\omega=x_1,\quad x_1<1,\end{gathered}\] \NFolio{II}{205}\[\begin{gathered}x=x_1x_2,\quad x_2<1,\\ x_1^n\frac{f^nx}{1.2\ldots n}<v_n\frac{1}{(1-x_2)^{n+1}},\\ \omega^n\frac{f^nx}{1.2\ldots n}<v_n\frac{\omega^n}{x_1^n(1-x_2)^{n+1}}=v_n\left(\frac{\omega}{x_1-x_1x_2}\right)^n\frac{1}{1-x_2}=\frac{v_n}{1-x_2}\\ \operatorname*{lim.}_{n=\frac{1}{0}}\left\{\frac{\omega^nf^nx}{1.2\ldots n}\right\}=\text{zéro},\quad\text{donc etc.}\end{gathered}\]

\PaperStart{II-17}{2}{II, XVII. Les fonctions transcendantes ∫y dx}{1}
\NFolio{II}{206}\PaperNo{XVII.}
\PaperTitle{MÉMOIRE SUR LES FONCTIONS TRANSCENDANTES DE LA FORME \(\int y dx\), OÙ \(y\) EST UNE FONCTION ALGÉBRIQUE DE \(x\).}
\ShortRule
\Head{\SecMark{II-17-s3}{§ 1. Sur la forme de la relation la plus générale possible entre un nombre quelconque d'intégrales de la forme ∫y dx.}§ 1.}
\Head{\emph{Sur la forme de la relation la plus générale possible entre un nombre quelconque d'intégrales de la forme \(\int y dx\).}}
Soient \(\int y_1dx\), \(\int y_2dx\), \(\ldots \int y_\mu dx\), un nombre quelconque d'intégrales et supposons qu'on ait entre ces fonctions l'équation suivante:
\[\varphi\left(\int y_1dx, \int y_2dx, \ldots \int y_\mu dx, x\right)=0=R,\]
où \(\varphi\) désigne une fonction entière de \(\int y_1dx\), \(\int y_2dx\), \(\ldots\) et d'un nombre quelconque de fonctions algébriques.

En différentiant il viendra
\[R'=\varphi'(r_1).y_1+\varphi'(r_2)y_2+\cdots+\varphi'(r_\mu)y_\mu+\varphi'(x)=0.\]

Nous pourrons supposer que \(R=0\) est irréductible par rapport à \(r_\mu\); alors on aura
\[\begin{gathered} R=r_\mu^k+Pr_\mu^{k-1}+P_1r_\mu^{k-2}+\cdots=0, \\ R'=r_\mu^{k-1}(ky_\mu+P')+[(k-1)Py_\mu+P_1']r_\mu^{k-2}+\cdots=0, \\ ky_\mu+P'=0, \\ \int y_\mu dx=-\frac{1}{k}.P=r_\mu, \end{gathered}\]
donc
\[k=1, \quad R=r_\mu+P=0.\] \NFolio{II}{207}\[\begin{aligned} P={}&\sum\frac{S_k}{(r_{\mu-1}+t_k)^k}+\sum v_kr_{\mu-1}^k, \\ P'={}&\sum\left(-\frac{kS_k(y_{\mu-1}+t_k')}{(r_{\mu-1}+t_k)^{k+1}}+\frac{S_k'}{(r_{\mu-1}+t_k)^k}\right) \\ &+\sum(v_k'r_{\mu-1}^k+k.v_k.r_{\mu-1}^{k-1}y_{\mu-1})=-y_\mu, \end{aligned}\]
donc
\[\begin{gathered} S_k=0, \\ y_\mu+v_k'r_{\mu-1}^k+(kv_ky_{\mu-1}+v'_{k-1})r_{\mu-1}^{k-1}+\cdots=0 \end{gathered}\]
de là:
\[\begin{gathered} v_k'=0; \quad kv_ky_{\mu-1}+v'_{k-1}=0, \quad \text{si non} \quad k=1. \\ kv_k\int y_{\mu-1}dx+v_{k-1}=C, \\ kv_k.r_{\mu-1}+v_{k-1}=C, \end{gathered}\]
ce qui est impossible, donc
\[k=1, \quad \text{et} \quad P=v_1r_{\mu-1}+P_1.\]

Donc
\[\begin{gathered} R=r_\mu+P=0, \\ P=v_{\mu-1}r_{\mu-1}+P_1, \\ P_1=v_{\mu-2}r_{\mu-2}+P_2, \\ \Dots \end{gathered}\]
En général on aura donc
\[r_\mu+v_{\mu-1}.r_{\mu-1}+v_{\mu-2}.r_{\mu-2}+\cdots+v_1.r_1+v_0=0\]
où \(v_1\), \(v_2\ldots v_{\mu-1}\) sont des constantes. Donc enfin

\emph{Théorème} I.
\[c_1\int y_1dx+c_2\int y_2dx+c_3\int y_3dx+\cdots+c_\mu\int y_\mu dx=P,\]
où \(P\) fonction algébrique de \(x\).

Soit
\[P^k+R_1P^{k-1}+\cdots=0,\]
irréductible, \(R_1\) etc. étant des fonctions rationnelles de
\[x, y_1, y_2, y_3, \ldots y_\mu.\]
On aura
\[\begin{gathered} (kdP+dR_1)P^{k-1}+[(k-1)R_1dP+dR_2]P^{k-2}+\cdots=0; \\ \frac{dP}{dx}=c_1y_1+c_2y_2+c_3y_3+\cdots, \end{gathered}\] \NFolio{II}{208}\[\begin{gathered} kdP+dR_1=0, \\ P=-\frac{R_1}{k}+C; \end{gathered}\]
par suite \(k=1\), \(P=-R\Sic{M0440}\). Donc

\emph{Théorème} II.
\[c_1\int y_1dx+c_2\int y_2dx+\cdots+c_\mu\int y_\mu dx=P,\]
où \(P\) fonction rationnelle de \(x\), \(y_1\), \(y_2\), \(y_3\), \(\ldots y_\mu\).

\Head{\SecMark{II-17-s12}{§ 2. Trouver la relation la plus générale possible entre les intégrales ∫y1dx; ∫y2dx; …∫yμdx; log v1; log v2; …log vm.}§ 2.}
\Head{\emph{Trouver la relation la plus générale possible entre les intégrales \(\int y_1dx\); \(\int y_2dx\); \(\ldots \int y_\mu dx\); \(\log v_1\); \(\log v_2\); \(\ldots \log v_m\).}}
On doit avoir d'abord
\[c_1\int y_1dx+c_2\int y_2dx+\cdots+c_\mu\int y_\mu dx=P+a_1\log v_1+a_2\log v_2+\cdots+a_m\log v_m,\]
où
\[P=\text{fonct. rat.}(x, y_1, y_2, \ldots y_\mu, v_1, v_2, \ldots v_m).\]

Supposons que \(v_m\) soit une fonction algébrique des quantités \(x\), \(y_1\), \(y_2\), \(\ldots y_\mu\), \(v_1\), \(v_2\), \(\ldots v_{m-1}\) de l'ordre \(n\), et soient \(v_m'\), \(v_m''\), \(\ldots v_m^{(n)}\) les \(n\) valeurs, on aura
\[c_1y_1+c_2y_2+\cdots+c_\mu y_\mu=\text{fonct. rat.}(x, y_1, y_2, \ldots y_m\Sic{M0441}, v_1\ldots v_{m-1}, v_m),\]
équation qui aura lieu pour une valeur quelconque de \(v_m\), donc
\[\begin{aligned} c_1\int y_1dx+c_2\int y_2dx+\cdots+c_\mu\int y_\mu dx=\frac{1}{n}(P'+P''+\cdots+P^{(n)}) \\ +a_1\log v_1+\cdots+a_{m-1}\log v_{m-1}+\frac{1}{n}a_m\log(v_m'v_m''\ldots v_m^{(n)}). \end{aligned}\]
En général

\emph{Théorème} III.
\[c_1\int y_1dx+c_2\int y_2dx+\cdots+c_\mu\int y_\mu dx=P+\alpha_1\log t_1+\alpha_2\log t_2+\cdots+\alpha_m\log t_m,\]
où \(P\), \(t_1\), \(\ldots t_m\) sont des fonctions rationnelles de \(x\), \(y_1\), \(y_2\), \(\ldots y_\mu\).

\emph{Théorème} IV.
\[\begin{aligned} \int\psi_1(x,y_1)dx+\int\psi_2(x,y_2)dx+\cdots+\int\psi_\mu(x,y_\mu)dx \\ =P+\alpha_1\log t_1+\alpha_2\log t_2+\cdots+\alpha_m\log t_m. \end{aligned}\]

\NFolio{II}{209}\emph{Théorème} V. S'il est possible d'exprimer \(\int\psi(x,y)dx\) par une fonction algébrique de \(x\), \(y\), \(\log v_1\), \(\log v_2\ldots \log v_m\), on pourra toujours exprimer la même intégrale comme il suit:
\[\int\psi(x,y)dx=P+\alpha_1\log t_1+\alpha_2\log t_2+\cdots+\alpha_m\log t_m.\]

\emph{Théorème} VI. Supposons que
\[\int\psi(x,y)dx+\int\psi_1(x,y_1)dx=R,\]
et qu'il soit impossible d'avoir \(f(y,y_1,x)=0\), je dis que
\[\int\psi(x,y)dx=R_1, \quad \int\psi_1(x,y_1)dx=R_2.\]
En effet
\[\psi(x,y)+\psi_1(x,y_1)=\frac{dR}{dx},\]
équation qui doit avoir lieu en remplaçant \(y_1\) par l'une quelconque des valeurs de cette fonction: \(y_1'\), \(y_1''\), \(\ldots y_1^{(n)}\), donc
\[\begin{aligned} n.\psi(x,y)dx+[\psi_1(x,y_1')+\psi_1(x,y_1'')+\cdots+\psi_1(x,y_1^{(n)})]dx \\ =d(R'+R''+\cdots+R^{(n)}), \end{aligned}\]
donc
\[\int\psi(x,y)dx=\frac{1}{n}(R'+R''+\cdots+R^{(n)})-\int f(x)dx=R_1,\]
et par suite
\[\int\psi_1(x,y_1)dx=R-R_1=R_2.\]

\emph{Théorème} VII. Soit
\[y=p_0+p_1s^{-\frac{1}{n}}+p_2s^{-\frac{2}{n}}+\cdots+p_{n-1}s^{-\frac{n-1}{n}},\]
où \(p_0\), \(p_1\), \(\ldots p_{n-1}\), \(s\) sont des fonctions algébriques quelconques telles qu'il soit impossible d'exprimer \(s^{\frac{1}{n}}\) rationnellement en \(p_0\), \(p_1\), \(\ldots p_{n-1}\), \(s\), je dis que
\[\int ydx=R\]
entraîne les suivantes:
\[\int p_0dx=R_0, \quad \int\frac{p_1dx}{s^{\frac{1}{n}}}=R_1, \quad \int\frac{p_2dx}{s^{\frac{2}{n}}}=R_2, \ldots \int\frac{p_{n-1}dx}{s^{\frac{n-1}{n}}}=R_{n-1}.\]
En effet, ayant
\[ydx=dR=df(s^{\frac{1}{n}})=\psi(s^{\frac{1}{n}})dx,\]
on doit avoir en même temps \NFolio{II}{210}\[\begin{gathered} df(\alpha s^{\frac{1}{n}})=\psi(\alpha s^{\frac{1}{n}})dx, \\ df(\alpha^2s^{\frac{1}{n}})=\psi(\alpha^2s^{\frac{1}{n}})dx, \\ \Dots \\ df(\alpha^{n-1}s^{\frac{1}{n}})=\psi(\alpha^{n-1}s^{\frac{1}{n}})dx; \end{gathered}\]
donc
\[\begin{aligned} &R_0+R_1+R_2+\cdots+R_{n-1}=f(s^{\frac{1}{n}}), \\ &R_0+\alpha^{-1}R_1+\alpha^{-2}R_2+\cdots+\alpha^{-(n-1)}R_{n-1}=f(\alpha s^{\frac{1}{n}}), \\ &\Dots \\ &R_0+\alpha^{-(n-1)}R_1+\alpha^{-2(n-1)}R_2+\cdots+\alpha^{-(n-1)^2}R_{n-1}=f(\alpha^{n-1}s^{\frac{1}{n}}); \end{aligned}\]
donc
\[nR_m=f(s^{\frac{1}{n}})+\alpha^mf(\alpha s^{\frac{1}{n}})+\cdots+\alpha^{m(n-1)}f(\alpha^{n-1}s^{\frac{1}{n}}),\]
et
\[\int\frac{p_mdx}{s^{\frac{m}{n}}}=\frac{1}{n}[f(\sqrt[n]{s})+\alpha^mf(\alpha\sqrt[n]{s})+\cdots+\alpha^{(n-1)m}f(\alpha^{n-1}\sqrt[n]{s})].\]
La forme de la fonction rationnelle et logarithmique \(f\) peut être quelconque.
\[\Dots\]

\Head{\SecMark{II-17-s21}{§ 5. Sur les intégrales de la forme y=∫f(x, √(R1), √(R2), …√(Rn))dx.}§ 5.}
\Head{\emph{Sur les intégrales de la forme \(y=\int f(x, \sqrt[m_1]{R_1}, \sqrt[m_2]{R_2}, \ldots \sqrt[m_n]{R_n})dx\).}}
Nous pourrons d'abord supposer
\[y=\int f[x, (x-a_1)^{\frac{1}{m_1}}, (x-a_2)^{\frac{1}{m_2}}, \ldots (x-a_n)^{\frac{1}{m_n}}]dx,\]
et de là
\[y=\int\sum\frac{pdx}{(x-a_1)^{\frac{k_1}{m_1}}(x-a_2)^{\frac{k_2}{m_2}}\ldots(x-a_n)^{\frac{k_n}{m_n}}},\]
où \(\frac{k_1}{m_1}\), \(\frac{k_2}{m_2}\), \(\frac{k_3}{m_3}\), \(\ldots\) sont moindres que l'unité et reduits\Sic{M0444} à leurs plus simples expressions, et \(p\) une fonction rationnelle. On en tire
\[\int dx.p.(x-a_1)^{-\frac{k_1}{m_1}}(x-a_2)^{-\frac{k_2}{m_2}}\ldots(x-a_n)^{-\frac{k_n}{m_n}}=P.\]

\NFolio{II}{211}1. \(P\) étant une fonction algébrique.

Alors on aura
\[P=v(x-a_1)^{1-\frac{k_1}{m_1}}(x-a_2)^{1-\frac{k_2}{m_2}}\ldots(x-a_n)^{1-\frac{k_n}{m_n}},\]
où \(v\) est rationnel.

On tire de là
\[\begin{aligned} &\frac{dP}{P}=\frac{dv}{v}+\frac{\left(1-\frac{k_1}{m_1}\right)\Sic{L29}}{x-a_1}+\frac{\left(1-\frac{k_2}{m_2}\right)}{x-a_2}+\cdots+\frac{\left(1-\frac{k_n}{m_n}\right)}{x-a_n}, \\ &\frac{dP}{P}=\frac{dv(x-a_1)(x-a_2)\ldots(x-a_n)+v(A_0+A_1x+\cdots+A_{n-1}x^{n-1})}{v(x-a_1)(x-a_2)\ldots(x-a_n)}, \\ &\frac{dP}{P}=\frac{pdx}{v(x-a_1)\ldots(x-a_n)}, \\ &p=v(A_0+A_1x+\cdots+A_{n-1}x^{n-1})+\frac{dv}{dx}(x-a_1)(x-a_2)\ldots(x-a_n). \end{aligned}\]

A) \(v=x^m\).
\[\begin{aligned} p={}&x^m(A_0+A_1x+\cdots+A_{n-1}x^{n-1}) \\ &+mx^{m-1}(B_0+B_1x+\cdots+B_{n-1}x^{n-1}+x^n), \\ p={}&mB_0x^{m-1}+(A_0+mB_1)x^m+(A_1+mB_2)x^{m+1}+\cdots \\ &\cdots+(A_{n-1}+m)x^{n+m-1}. \end{aligned}\]
\[\begin{gathered} \int x^\mu dx.(x-a_1)^{-\frac{k_1}{m_1}}\ldots(x-a_n)^{-\frac{k_n}{m_n}}=R_\mu, \\ \begin{aligned} x^m\left\{(x-a_1)^{1-\frac{k_1}{m_1}}\ldots(x-a_n)^{1-\frac{k_n}{m_n}}\right\}={}&mB_0R_{m-1}+(A_0+mB_1)R_m+\cdots \\ &\cdots+(A_{n-1}+m)R_{n+m-1}; \end{aligned} \end{gathered}\]
\(A_{n-1}=n-\left(\frac{k_1}{m_1}+\frac{k_2}{m_2}+\cdots+\frac{k_n}{m_n}\right)\) positif, donc \(A_{n-1}+m\) jamais égal à zéro. Par conséquent on aura
\[\begin{aligned} R_{m+n-1}={}&\frac{1}{m+A_{n-1}}x^m(x-a_1)^{1-\frac{k_1}{m_1}}\ldots(x-a_n)^{1-\frac{k_n}{m_n}} \\ &-\frac{mB_0}{m+A_{n-1}}.R_{m-1}-\cdots-\frac{A_{n-2}+mB_{n-1}}{A_{n-1}+m}R_{m+n-2}. \end{aligned}\]

On peut donc exprimer
\[R_{m+n-1} \quad \text{en} \quad R_0, R_1, R_2, \ldots R_{n-2}.\]

\NFolio{II}{212}B) \(v=\frac{1}{(x-\alpha)^m}\).
\[\begin{gathered} p=\frac{A_0+A_1x+\cdots+A_{n-1}x^{n-1}}{(x-\alpha)^m}-\frac{m(B_0+B_1x+\cdots+B_{n-1}x^{n-1}+x^n)}{(x-\alpha)^{m+1}}, \\ A_0+A_1x+\cdots+A_{n-1}x^{n-1}=\varphi x, \\ B_0+B_1x+\cdots+x^n=fx, \\ \varphi x=\varphi\alpha+(x-\alpha)\varphi'\alpha+(x-\alpha)^2\frac{\varphi''\alpha}{2}+\cdots+(x-\alpha)^{n-1}\frac{\varphi^{(n-1)}\alpha}{1.2\ldots(n-1)}, \\ fx=f\alpha+(x-\alpha)f'\alpha+(x-\alpha)^2\frac{f''\alpha}{2}+\cdots+(x-\alpha)^n\frac{f^n\alpha}{1.2\ldots n}, \\ \begin{aligned} &p=\frac{\varphi x}{(x-\alpha)^m}-\frac{mfx}{(x-\alpha)^{m+1}}= \\ &-\frac{mf\alpha}{(x-\alpha)^{m+1}}+\frac{\varphi\alpha-mf'\alpha}{(x-\alpha)^m}+\frac{\varphi'\alpha-\frac{mf''\alpha}{2}}{(x-\alpha)^{m-1}}+\cdots+\frac{\frac{\varphi^{(n-1)}\alpha}{1.2\ldots(n-1)}-m\frac{f^{(n)}\alpha}{1.2\ldots n}}{(x-\alpha)^{m-n+1}}. \end{aligned} \end{gathered}\]

Soit
\[\int\frac{dx}{(x-\alpha)^\mu}(x-a_1)^{-\frac{k_1}{m_1}}\ldots(x-a_n)^{-\frac{k_n}{m_n}}=S_\mu;\]
on aura donc
\[\begin{aligned} \frac{(x-a_1)^{1-\frac{k_1}{m_1}}\ldots(x-a_n)^{1-\frac{k_n}{m_n}}}{(x-\alpha)^m}={}&-mf\alpha.S_{m+1}+(\varphi\alpha-mf'\alpha)S_m+\cdots \\ &+\left(\frac{\varphi^{(n-1)}\alpha}{1.2\ldots(n-1)}-\frac{mf^{(n)}\alpha}{1.2\ldots n}\right).S_{m-n+1}. \end{aligned}\]
Donc, si non \(f\alpha=0\), on pourra exprimer \(S_{m+1}\) en \(S_m\), \(S_{m-1}\), \(S_{m-2}\), \(\ldots S_1\); \(R_0\), \(R_1\), \(\ldots R_{n-2}\), donc
\[S_{m+1} \quad \text{en} \quad S_1, R_0, R_1, \ldots R_{n-2}.\]
Si \(f\alpha=0\), on aura par exemple: \(\alpha=a_1\). Donc, si non \(\varphi\alpha-mf'\alpha=0\), on pourra exprimer \(S_m\) en \(S_{m-1}\), \(\ldots S_1\), \(R_0\), \(R_1\), \(\ldots R_{n-2}\), donc
\[S_m \quad \text{en} \quad R_0, R_1\ldots R_{n-2}.\]
Or on a
\[\begin{aligned} &fx=(x-a_1)(x-a_2)\ldots(x-a_n), \\ &\varphi x=\left(1-\frac{m_1}{k_1}\Sic{M0445}\right)(x-a_2)\ldots(x-a_n)+(x-a_1).t, \end{aligned}\]
donc \NFolio{II}{213}\[\begin{gathered} \varphi a_1=\left(1-\frac{m_1}{k_1}\Sic{M0449}\right)(a_1-a_2)\ldots(a_1-a_n), \\ f'(a_1)=(a_1-a_2)\ldots(a_1-a_n). \end{gathered}\]
Donc
\[\varphi a_1-mf'a_1=\left(1-\frac{m_1}{k_1}-m\right)(a_1-a_2)\ldots(a_1-a_n),\]
qui ne saurait jamais devenir égal à zéro. Donc etc.

Supposons maintenant
\[\begin{aligned} c_0R_0+c_1R_1+\cdots+c_{n-2}R_{n-2}+\varepsilon_1t_1+\varepsilon_2t_2+\cdots+\varepsilon_\mu t_\mu \\ =v(x-a_1)^{1-\frac{k_1}{m_1}}\ldots(x-a_n)^{1-\frac{k_n}{m_n}}, \end{aligned}\]
où
\[t_\mu=\int\frac{dx}{(x-\alpha_\mu)}(x-a_1)^{-\frac{k_1}{m_1}}\ldots;\]
on aura
\[\begin{gathered} c_0+c_1x+\cdots+c_{n-2}x^{n-2}+\frac{\varepsilon_1}{x-\alpha_1}+\frac{\varepsilon_2}{x-\alpha_2}+\cdots+\frac{\varepsilon_\mu}{x-\alpha_\mu} \\ =v(A_0+A_1x+\cdots+A_{n-1}x^{n-1})+\frac{dv}{dx}(B_0+B_1x+\cdots+B_{n-1}x^{n-1}+x^n). \\ v=r(x-\beta)^{-\nu}, \\ \frac{dv}{dx}=\frac{dr}{dx}(x-\beta)^{-\nu}-\nu r(x-\beta)^{-\nu-1}, \\ (x-\beta)^{\nu+1}\frac{dv}{dx}=(x-\beta)\frac{dr}{dx}-\nu r, \\ \left(c_0+c_1x+\cdots+\frac{\varepsilon_1}{x-\alpha_1}+\cdots\right)(x-\beta)^{\nu+1}=r(x-\beta)\varphi x+\left(\frac{dr}{dx}(x-\beta)-\nu r\right)fx, \end{gathered}\]
\(x-\beta=0\), \(f(x)=0\), impossible. Donc \(v\) entier, mais cela est de même impossible. Donc nous concluons que les intégrales
\[t_1, t_2, \ldots t_\mu, R_0, R_1, R_2, \ldots R_{n-2},\]
sont irréductibles entre elles.
\[(c_0R_0+c_1R_1+\cdots+c_{n-2}R_{n-2}+\varepsilon_1t_1+\varepsilon_2t_2+\cdots+\varepsilon_\mu t_\mu)\]
est donc toujours une fonction transcendante.

On voit que le nombre des transcendantes contenues dans l'intégrale est indépendant de la valeur des nombres.
\[\Dots\]

\ShortRule
\NFolio{II}{214}\Head{\emph{Réduction des intégrales \(R_0\), \(R_1\), \(\ldots R_{n-2}\), \(S_1\) à l'aide de fonctions logarithmiques et algébriques.}}
Soit
\[\begin{gathered} c_0R_0+c_1R_1+\cdots+c_{n-2}R_{n-2}+\varepsilon_1t_1+\varepsilon_2t_2+\cdots+\varepsilon_\mu t_\mu \\ =P+\alpha_1\log v_1+a_2\Sic{M0452}\log v_2+\cdots+\alpha_m\log v_m \\ =r_0+r_1\lambda_1+r_2\lambda_2+\cdots+r_{\nu-1}\lambda_{\nu-1}+\sum\alpha\log(s_0+s_1\lambda_1+s_2\lambda_2+\cdots+s_{\nu-1}\lambda_{\nu-1}) \\ =\int\frac{fx.dx}{\lambda_1} \\ (x-a_1)^{\frac{k_1}{m_1}}\ldots(x-a_n)^{\frac{k_n}{m_m\Sic{M0453}}}=\lambda \\ \lambda=R^{\frac{1}{\nu}} \\ \lambda_1, \lambda_2, \ldots \lambda_{\nu-1} \\ \omega^\nu-1=0, \end{gathered}\]
où les racines sont
\[\begin{gathered} 1, \omega, \omega^2, \ldots \omega^{\nu-1}. \\ \sum r_k\lambda_k+\sum\alpha\log(\sum s_k\lambda_k)=\int\frac{fx.dx}{\lambda_1}, \\ \sum r_k\lambda_k\omega^k+\sum\alpha\log(\sum s_k\lambda_k\omega^k)=\frac{1}{\omega}\int\frac{fx.dx}{\lambda_1}, \\ \sum r_k\lambda_k\omega^{2k}+\sum\alpha\log(\sum s_k\lambda_k\omega^{2k})=\frac{1}{\omega^2}\int\frac{fx.dx}{\lambda_1}, \\ \Dots \\ \sum r_k\lambda_k\omega^{(\nu-1)k}+\sum\alpha\log(\sum s_k\lambda_k\omega^{(\nu-1)k})=\frac{1}{\omega^{\nu-1}}\int\frac{fx.dx}{\lambda_1}. \\ \sum r_k\lambda_k(1+\omega^{k+1}+\omega^{2k+2}+\cdots+\omega^{(\nu-1)(k+1)})+\sum\alpha\sum\omega^{k'}\log(\sum s_k\lambda_k\omega^{k'k})=\nu\int\frac{fx.dx}{\lambda_1}. \\ \nu r_{\nu-1}\lambda_{\nu-1}+\sum\alpha\sum\omega^{k'}\log[\sum(s_k\lambda_k\omega^{k'k})]=\nu\int\frac{fx.dx}{\lambda_1}. \end{gathered}\] \NFolio{II}{215}\[\begin{gathered} \begin{aligned} \int\frac{fx.dx}{\lambda_1}={}&\log(s_0+s_1\lambda_1+s_2\lambda_2+\cdots+s_{\nu-1}\lambda_{\nu-1}) \\ &+\omega\log(s_0+\omega s_1\lambda_1+\omega^2s_2\lambda_2+\cdots+\omega^{\nu-1}s_{\nu-1}\lambda_{\nu-1}) \\ &+\omega^2\log(s_0+\omega^2s_1\lambda_1+\omega^4s_2\lambda_2+\cdots+\omega^{2\nu-2}s_{\nu-1}\lambda_{\nu-1}) \\ &+\Dots \\ &+\omega^{\nu-1}\log(s_0+\omega^{\nu-1}s_1\lambda_1+\omega^{2(\nu-1)}s_2\lambda_2+\cdots+\omega^{(\nu-1)^2}s_{\nu-1}\lambda_{\nu-1}) \end{aligned} \\ =\theta(x,\lambda_1)=\log\theta(\lambda_1)+\omega\log\theta(\omega\lambda_1)+\omega^2\log\theta(\omega^2\lambda_1)+\cdots+\omega^{\nu-1}\log\theta(\omega^{\nu-1}\lambda_1). \\ \frac{fx}{\lambda_1} \quad \text{tout au plus du degré} \quad -1, \\ fx \quad \text{tout au plus du degré} \quad (\delta\lambda_1-1), \end{gathered}\]
donc:

Degré de \(fx\) tout au plus égal à \(E\left(\frac{k_1}{m_1}+\frac{k_2}{m_2}+\cdots+\frac{k_m\Sic{M0455}}{m_n}\right)-1\).
\[\begin{gathered} \theta(\lambda_1).\theta(\omega\lambda_1).\theta(\omega^2\lambda_1)\ldots\theta(\omega^{\nu-1}\lambda_1)=Fx, \\ Fx=(x-\beta_1)(x-\beta_2)\ldots(x-\beta_\mu), \\ fx=\frac{\varphi x}{Fx}=p+\sum\frac{M}{x-\beta}, \\ \frac{1}{\lambda_1}\left(p+\sum\frac{M}{x-\beta}\right)=\frac{d\theta(\lambda_1)}{\theta\lambda_1}+\omega\frac{d\theta(\omega\lambda_1)}{\theta(\omega\lambda_1)}+\cdots+\omega^{\nu-1}\frac{d\theta(\omega^{\nu-1}\lambda_1)}{\theta(\omega^{\nu-1}\lambda_1)}. \\ \lambda_1=\psi x, \\ \theta(\omega^k\psi\beta)=0. \\ \frac{x-\beta}{\psi x}\left(p+\sum\frac{M}{x-\beta}\right)=(x-\beta)\left\{\frac{d\theta(\psi x)}{\theta(\psi x)}+\omega\frac{d\theta(\omega\psi x)}{\theta(\omega\psi x)}+\cdots+\omega^{\nu-1}\frac{d\theta(\omega^{\nu-1}\psi x)}{\theta(\omega^{\nu-1}\psi x)}\right\}. \end{gathered}\]

Si l'on fait \(x=\beta\), on aura, si non \(\psi\beta=0\),
\[\frac{M}{\psi\beta}=\frac{\omega^k(x-\beta)d\theta(\omega^k\psi x)}{\theta(\omega^k\psi x)}=\frac{\omega^kd\theta(\omega^k\psi x)+\omega^k(x-\beta)d^2\theta(\omega^k\psi x)}{d\theta(\omega^k\psi x)},\]
donc
\[M=\omega^k\psi(\beta).\]
Donc si
\[\theta(\omega^{\varepsilon_1}\psi\beta_1)=0, \quad \theta(\omega^{\varepsilon_2}\psi\beta_2)=0, \ldots \theta(\omega^{\varepsilon_\mu}\psi\beta_\mu)=0,\]
on aura
\[M_1=\omega^{\varepsilon_1}\psi(\beta_1), \quad M_2=\omega^{\varepsilon_2}\psi(\beta_2), \ldots M_\mu=\omega^{\varepsilon_\mu}\psi(\beta_\mu),\] \NFolio{II}{216}et par suite
\[\theta(x,\lambda_1)=\int\frac{pdx}{\lambda_1}+\omega^{\varepsilon_1}\psi(\beta_1).\Pi(\beta_1)+\omega^{\varepsilon_2}\psi(\beta_2).\Pi(\beta_2)+\cdots+\omega^{\varepsilon_\mu}\psi(\beta_\mu).\Pi(\beta_\mu).\]

Il reste à déterminer la fonction entière \(p\). Soit
\[\frac{\varphi x}{Fx}=p-\Sic{M0456}\sum\frac{M}{x-\beta}=c_0+c_1x+c_2x^2+\cdots+c_kx^k+\sum\frac{M}{x-\beta}.\]
\[\Dots\]

\PaperStart{II-18}{2}{II, XVIII. Sur la résolution algébrique des équations}{1}
\NFolio{II}{217}\PaperNo{XVIII.}
\PaperTitle{SUR LA RESOLUTION ALGÉBRIQUE DES ÉQUATIONS.}
\ShortRule
Un des problèmes les plus intéressans de l'algèbre est celui de la résolution algébrique des équations. Aussi on trouve que presque tous les géomètres d'un rang distingué ont traité ce sujet. On parvint sans difficulté à l'expression générale des racines des équations des quatre premiers degrés. On découvrit pour résoudre ces équations une méthode uniforme et qu'on croyait pouvoir appliquer à une équation d'un degré quelconque; mais malgré tous les efforts d'un \emph{Lagrange} et d'autres géomètres distingués on ne put parvenir au but proposé. Cela fit présumer que la résolution des équations générales était impossible algébriquement; mais c'est ce qu'on ne pouvait pas décider, attendu que la méthode adoptée n'aurait pu conduire à des conclusions certaines que dans le cas où les équations étaient résolubles. En effet on se proposait de résoudre les équations, sans savoir si cela était possible. Dans ce cas, on pourrait bien parvenir à la résolution, quoique cela ne fût nullement certain; mais si par malheur la résolution était impossible, on aurait pu la chercher une éternité, sans la trouver. Pour parvenir infailliblement à quelque chose dans cette matière, il faut donc prendre une autre route. On doit donner au problème une forme telle qu'il soit toujours possible de le résoudre, ce qu'on peut toujours faire d'un problème quelconque. Au lieu de demander une relation dont on ne sait pas si elle existe ou non, il faut demander si une telle relation est en effet possible. Par exemple, dans le calcul intégral, au lieu de chercher, à l'aide d'une espèce de tâtonnement et de divination, d'intégrer les formules différentielles, il faut plutôt chercher s'il est possible de les intégrer de telle ou telle manière. \NFolio{II}{218}En présentant un problème de cette manière, l'énoncé même contient le germe de la solution, et montre la route qu'il faut prendre; et je crois qu'il y aura peu de cas où l'on ne parvient à des propositions plus ou moins importantes, dans le cas même où l'on ne saurait répondre complètement à la question à cause de la complication des calculs. Ce qui a fait que cette méthode, qui est sans contredit la seule scientifique, parce qu'elle est la seule dont on sait d'avance qu'elle peut conduire au but proposé, a été peu usitée dans les mathématiques, c'est \emph{l'extrème complication} à laquelle elle paraît être assujettie dans la plupart des problèmes, sourtout\Sic{M0459} lorsqu'ils ont une certaine généralité; mais dans beaucoup de cas cette complication n'est qu'apparente et s'évanouira dès le premier abord. J'ai traité plusieurs branches de l'analyse de cette manière, et quoique je me sois souvent proposé des problèmes qui ont surpassé mes forces, je suis néanmoins parvenu à un grand nombre de résultats généraux qui jettent un grand jour sur la nature des quantités dont la connaissance est l'objet des mathématiques. C'est surtout dans le calcul intégral que cette méthode est facile à appliquer. Je donnerai dans une autre occasion les résultats auxquels je suis parvenu dans ces recherches, et le procédé qui m'y a conduit. Dans ce mémoire je vais traiter le problème de la résolution algébrique des équations, dans toute sa généralité. Le premier, et, si je ne me trompe, le seul qui avant moi ait cherché à démontrer l'impossibilité de la résolution algébrique des équations générales, est le géomètre \emph{Ruffini}; mais son mémoire est tellement compliqué qu'il est très difficile de juger de la justesse de son raisonnement. Il me paraît que son raisonnement n'est pas toujours satisfaisant. Je crois que la démonstration que j'ai donnée dans le premier cahier de ce journal\Fn{T. I., p. 66--87 de cette édition.}, ne laisse rien à désirer du côté de la rigueur; mais elle n'a pas toute la simplicité dont elle est susceptible. Je suis parvenu à une autre démonstration, fondée sur les mêmes principes, mais plus simple, en cherchant à résoudre un problème plus général.

On sait que toute expression algébrique peut satisfaire à une équation d'un degré plus ou moins élevé, selon la nature particulière de cette expression. Il y a de cette manière une infinité d'équations particulières qui sont résolubles algébriquement. De là dérivent naturellement les deux problèmes suivans, dont la solution complète comprend toute la théorie de la résolution algébrique des équations, savoir:

\NFolio{II}{219}1. Trouver toutes les équations d'un degré déterminé quelconque qui soient résolubles algébriquement.

2. Juger si une équation donnée est résoluble algébriquement, ou non.

C'est la considération de ces deux problèmes qui est l'objet de ce mémoire, et quoique nous n'en donnions pas la solution complète, nous indiquerons néanmoins des moyens sûrs pour y parvenir. On voit que ces deux problèmes sont intimement liés entre eux, en sorte que la solution du premier doit conduire à celle du second. Dans le fond, ces deux problèmes sont les mêmes. Dans le cours des recherches on parviendra à plusieurs propositions générales sur les équations par rapport à leur résolubilité et à la forme des racines. C'est en ces propriétés générales que consiste véritablement la théorie des équations quant à leur résolution algébrique, car il importe peu si l'on sait qu'une équation d'une forme particulière est résoluble ou non. Une de ces propriétés générales est par exemple qu'il est impossible de résoudre algébriquement les équations générales passé le quatrième degré.

Pour plus de clarté nous allons d'abord analyser en peu de mots le problème proposé.

D'abord qu'est ce que cela veut dire que de satisfaire algébriquement à une équation algébrique? Avant tout il faut fixer le sens de cette expression. Lorsqu'il s'agit d'une équation générale, dont tous les coefficiens peuvent par conséquent être regardés comme des variables indépendantes, la résolution d'une telle équation doit consister à exprimer les racines par des fonctions algébriques des coefficiens. Ces fonctions pourront, selon la conception vulgaire de ce mot, contenir des quantités constantes quelconques, algébriques ou non. On pourra y ajouter, si l'on veut, comme condition particulière que ces constantes seront de même des quantités algébriques; ce qui modifierait un peu le problème. En général, il y a deux cas différens selon que les coefficiens contiendront des quantités variables, ou non. Dans le premier cas, les coefficiens seront \emph{des fonctions rationnelles} d'un certain nombre de quantités \(x\), \(z\), \(z'\), \(z''\), etc., qui contiendront au moins une variable indépendante \(x\). Nous supposons que les autres sont des fonctions quelconques de celle-là. Dans ce cas, nous dirons qu'on peut satisfaire algébriquement à l'équation proposée, si l'on peut y satisfaire en mettant au lieu de l'inconnue une fonction algébrique de \(x\), \(z\), \(z'\), \(z''\), etc. Nous dirons de même que l'équation est résoluble algébriquement, si l'on peut exprimer toutes les racines de cette manière. L'expression d'une racine pourra, dans ce \NFolio{II}{220}cas de coefficiens variables, contenir des quantités constantes quelconques, algébriques ou non.

Dans le second cas, où l'on regarde les coefficiens comme des quantités constantes, on peut concevoir que ces coefficiens sont formés d'autres quantités constantes à l'aide d'opérations rationnelles. Désignons ces dernières quantités par \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\), nous dirons qu'on peut satisfaire algébriquement à l'équation proposée, s'il est possible d'exprimer une ou plusieurs racines en \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) à l'aide d'opérations algébriques. Si l'on peut exprimer toutes les racines de cette manière, nous dirons que l'équation est résoluble algébriquement; \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) pourront d'ailleurs être quelconques, algébriques ou non. Dans le cas particulier où tous les coefficiens sont rationnels, on peut donc satisfaire algébriquement à l'équation, si une ou plusieurs de ses racines sont des quantités algébriques.

Nous avons distingué deux espèces d'équations, celles qui sont résolubles algébriquement, et celles auxquelles on peut satisfaire algébriquement. En effet, on sait qu'il y a des équations dont une ou plusieurs racines sont algébriques, sans qu'on puisse affirmer la même chose pour toutes les racines.

Cela posé, la marche naturelle pour résoudre notre problème se présente d'elle-même d'après l'énoncé, savoir il faut substituer dans l'équation proposée, à la place de l'inconnue, l'expression algébrique la plus générale, et ensuite chercher s'il est possible d'y satisfaire de cette manière. Pour cela il faut avoir l'expression générale d'une quantité algébrique et d'une fonction algébrique. On aura donc d'abord le problème suivant:

“Trouver la forme la plus générale d'une expression algébrique.“

Après avoir trouvé cette forme, on aura l'expression d'une racine algébrique d'une équation quelconque.

La première condition à laquelle cette expression algébrique doit être assujettie, est qu'elle doit satisfaire à une équation algébrique. Or, comme on sait, elle peut le faire dans toute sa généralité. Cette première condition est donc remplie d'elle-même. Pour savoir maintenant si elle peut être particularisée de sorte qu'elle satisfasse à l'équation proposée, il faut chercher toutes les équations auxquelles elle peut satisfaire, et ensuite comparer ces équations à la proposée. On aura donc ce problème:

“Trouver toutes les équations possibles auxquelles une fonction algébrique peut satisfaire“.

Il est clair qu'une même fonction algébrique peut satisfaire à une infinité d'équations différentes. Donc lorsque l'équation proposée peut être satisfaite \NFolio{II}{221}algébriquement, il y aura deux cas; ou cette équation sera la moins élevée à laquelle elle puisse satisfaire, ou il doit en exister une autre de la même forme à laquelle elle puisse satisfaire, qui est d'un degré moins élevé, et qui est la plus simple. Dans le premier cas, nous dirons que l'équation est irréductible, et dans l'autre, qu'elle est réductible. Le problème proposé se décompose ainsi en ces deux autres:

1. “Juger si une équation proposée est réductible ou non“.

2. “Juger si une équation irréductible peut être satisfaite algébriquement ou non“.

Considérons d'abord le second problème. L'équation proposée étant irréductible, elle sera l'équation la plus simple à laquelle l'expression algébrique cherchée puisse satisfaire. Donc pour s'assurer si elle peut être satisfaite ou non, il faut chercher l'équation la moins élevée à laquelle une expression algébrique puisse satisfaire, et ensuite comparer cette équation à l'équation proposée. De là naît le problème:

“Trouver l'équation la moins élevée à laquelle une fonction algébrique puisse satisfaire“.

La solution de ce problème sera l'objet d'un second paragraphe. On aura ainsi toutes les équations irréductibles qui puissent être satisfaites algébriquement. L'analyse conduit aux théorèmes suivans:

1. “Si une équation irréductible peut être satisfaite algébriquement, elle est en même temps résoluble algébriquement, et toutes les racines pourront être représentées par la même expression, en donnant à des radicaux qui s'y trouvent, toutes leurs valeurs“.

2. “Si une expression algébrique satisfait à une équation quelconque, on pourra toujours lui donner une forme telle qu'elle y satisfasse encore, en attribuant à tous les différens radicaux dont elle se compose, toutes les valeurs dont ils sont susceptibles“.

3. “Le degré d'une équation irréductible, résoluble algébriquement, est nécessairement le produit d'un certain nombre d'exposans de radicaux qui se trouvent dans l'expression des racines“.

Ayant ainsi montré comment on peut parvenir à l'équation la moins élevée à laquelle satisfasse une expression algébrique quelconque, la marche la plus naturelle serait de former cette équation, et de la comparer à l'équation proposée, mais on tombe ici dans des difficultés qui paraissent insurmontables. Car quoiqu'on ait assigné une règle générale pour former dans chaque cas particulier l'equation\Sic{M0460} la plus simple, on est loin d'avoir par là \NFolio{II}{222}l'équation même. Et quand même on parviendrait à trouver cette équation, comment juger si des coefficiens d'une telle complication peuvent en effet être égaux à ceux de l'équation proposée? Mais je suis parvenu au but proposé en suivant une autre route, savoir en généralisant le problème.

D'abord l'équation étant donnée, son degré le sera de même. Il se présente donc tout d'abord ce problème:

“Trouver l'expression algébrique la plus générale qui puisse satisfaire à une équation d'un degré donné“.

On est conduit naturellement à considérer deux cas, selon que le degré de l'équation est un nombre premier ou non.

Quoique nous n'ayons pas donné la solution complète de ce problème, néanmoins la marche naturelle de la solution a conduit à plusieurs propositions générales, très remarquables en elles-mêmes, et qui ont conduit à la solution du problème dont nous nous occupons. Les plus importantes de ces propositions sont les suivantes:

1. “Si une équation irréductible d'un degré premier \(\mu\) est résoluble algébriquement, les racines auront la forme suivante:
\[y=A+\sqrt[\mu]{R_1}+\sqrt[\mu]{R_2}+\cdots+\sqrt[\mu]{R_{\mu-1}},\]
\(A\) étant une quantité rationnelle, et \(R_1\), \(R_2\), \(\ldots R_{\mu-1}\) les racines d'une équation du dégre\Sic{M0462} \(\mu-1\)“.

2. “Si une équation irréductible dont le degré est une \emph{puissance d'un nombre premier} \(\mu^\alpha\), est résoluble algébriquement, il doit arriver de deux choses l'une; ou l'équation est décomposable en \(\mu^{\alpha-\beta}\) équations, chacune du degré \(\mu^\beta\), et dont les coefficiens dépendront d'équations du degré \(\mu^{\alpha-\beta}\); ou bien on pourra exprimer l'une quelconque des racines par la formule
\[y=A+\sqrt[\mu]{R_1}+\sqrt[\mu]{R_2}+\cdots+\sqrt[\mu]{R_\nu},\]
où \(A\) est une quantité rationnelle, et \(R_1\), \(R_2\), \(\ldots R_\nu\) des racines d'une même équation du degré \(\nu\), ce dernier nombre étant tout au plus égal à \(\mu^\alpha-1\)“.

3. “Si une équation irréductible de degré \(\mu\), divisible par des nombres premiers différens entre eux, est résoluble algébriquement, on peut toujours décomposer \(\mu\) en deux facteurs \(\mu_1\) et \(\mu_2\), de sorte que l'équation proposée soit décomposable en \(\mu_1\) équations, chacune du degré \(\mu_2\), et dont les coefficiens dépendent d'équations du degré \(\mu_1\)“.

\NFolio{II}{223}4. “Si une équation irréductible du degré \(\mu^\alpha\), où \(\mu\) est premier, est résoluble algébriquement, on pourra toujours exprimer une quelconque des racines par la formule:
\[y=f\left(\sqrt[\mu]{R_1}, \sqrt[\mu]{R_2}, \ldots \sqrt[\mu]{R_\alpha}\right),\]
où \(f\) désigne une fonction rationnelle et symétrique des radicaux entre les parenthèses, et \(R_1\), \(R_2\), \(\ldots R_\alpha\) des racines d'une même équation dont le degré est tout au plus égal à \(\mu^\alpha-1\)“.

Ces théorèmes sont les plus remarquables auxquels je sois parvenu, mais outre cela on trouvera dans le cours du mémoire une foule d'autres propriétés générales des racines, propriétés qu'il serait trop long de rapporter ici. Je dirai seulement un mot sur la nature des radicaux qui pourront se trouver dans l'expression des racines. D'abord le troisième théorème fait voir que, si le degré d'une équation irréductible est représenté par
\[\mu_1^{\alpha_1}.\mu_2^{\alpha_2}.\mu_3^{\alpha_3}\ldots\mu_\omega^{\alpha_\omega},\]
il ne pourra se trouver dans l'expression des racines d'autres radicaux que ceux qui pourront se trouver dans l'expression des racines d'équations des degrés \(\mu_1^{\alpha_1}\), \(\mu_2^{\alpha_2}\), \(\mu_3^{\alpha_3}\), \(\ldots \mu_\omega^{\alpha_\omega}\).

Des théorèmes généraux auxquels on est ainsi parvenu, on déduit ensuite une règle générale pour reconnaître si une équation proposée est résoluble ou non. En effet, on est conduit à ce résultat remarquable, que si une équation irréductible est résoluble algébriquement, on pourra dans tous les cas trouver les racines à l'aide de la méthode de \emph{Lagrange}, proposée pour la résolution des équations; savoir, en suivant la marche de \emph{Lagrange} on doit parvenir à des équations qui aient au moins une racine qui puisse s'exprimer rationnellement par les coefficiens. Il y a plus, \emph{Lagrange} a fait voir qu'on peut ramener la résolution d'une équation du degré \(\qquad\) à celle de \(\qquad\) équations respectivement des degrés \(\qquad\) à l'aide d'une équation du degré \(\qquad\). Nous démontrerons que c'est cette équation qui doit nécessairement avoir au moins une racine exprimable rationnellement par ses coefficiens pour que l'équation proposée soit résoluble algébriquement.

Donc, si cette condition n'est pas remplie, c'est une preuve incontestable que l'équation n'est pas résoluble; mais il est à remarquer qu'elle peut être remplie sans que l'équation soit en effet résoluble algébriquement. Pour le reconnaître, il faut encore soumettre les équations auxiliaires au même examen. Cependant dans le cas où le degré de la proposée est un nombre premier, la première condition suffira toujours, comme nous le montrerons. De ce qui \NFolio{II}{224}précède, il a été facile ensuite de tirer comme corollaire qu'il est impossible de résoudre les équations générales.

\Head{\SecMark{II-18-s38}{§ 1. Détermination de la forme générale d'une expression algébrique.}§ 1.}
\Head{\emph{Détermination de la forme générale d'une expression algébrique.}}
Comme nous l'avons remarqué plus haut, il faut avant tout connaître la forme générale d'une expression algébrique. Cette forme doit se déduire d'une définition générale; la voici:

“Une quantité \(y\) est dite pouvoir s'exprimer algébriquement par plusieurs autres quantités, lorsqu'on peut la former de ces dernières à l'aide d'un nombre limité des opérations suivantes:

1. Addition. 2. Soustraction. 3. Multiplication. 4. Division. 5. Extraction de racines avec des exposans premiers“.

Nous n'avons pas parmi ces opérations compté l'élévation à des puissances entières et l'extraction de racines avec des exposans composés, parce qu'elles ne sont pas nécessaires, la première étant contenue dans la multiplication, et la seconde dans l'extraction de racines avec des exposans premiers.

Si les trois premières opérations ci-dessus sont seules nécessaires pour former la quantité \(y\), elle est dite rationnelle et entière par rapport aux quantités connues, et si les quatre premières opérations sont seules nécessaires, elle est dite rationnelle. D'après la nature des quantités connues nous ferons les distinctions suivantes:

1. Une quantité qui peut s'exprimer algébriquement par l'unité s'appelle un nombre algébrique; si elle peut s'exprimer rationnellement par l'unité, elle s'appelle un nombre rationnel, et si elle peut être formée de l'unité par addition, soustraction et multiplication, elle s'appelle un nombre entier.

2. Si les quantités connues contiennent une ou plusieurs quantités variables, la quantité \(y\) est dite fonction algébrique, rationnelle ou entière de ces quantités selon la nature des opérations nécessaires pour la former. Dans ce cas on regarde comme quantité connue toute quantité constante.

A l'aide de ces définitions on établira sans peine les propositions suivantes, connues depuis longtemps:

1. Une quantité \(y\) exprimable entièrement par les quantités \(\alpha_1\), \(\alpha_2\), \(\ldots \alpha_n\), peut être formée par l'addition de plusieurs termes de la forme
\[A.\alpha_1^{m_1}.\alpha_2^{m_2}\ldots\alpha_n^{m_n},\]
\(A\) étant un nombre entier et \(m_1\), \(m_2\), \(\ldots m_n\) des nombres entiers en y comprenant zéro.

\NFolio{II}{225}2. Une quantité \(y\) exprimable rationnellement par \(\alpha_1\), \(\alpha_2\ldots \alpha_n\) pourra toujours se mettre sous la forme
\[y=\frac{y_1}{y_2},\]
où \(y_1\) et \(y_2\) sont exprimés entièrement par les mêmes quantités.

3. Un nombre rationnel pourra toujours être réduit à la forme
\[\frac{y_1}{y_2}\]
où \(y_1\) et \(y_2\) sont des nombres entiers positifs, premiers entre eux.

4. Une fonction entière \(y\) de plusieurs quantités variables \(x_1\), \(x_2\), \(\ldots x_n\) pourra toujours être formée par l'addition d'un nombre limité de termes de la forme
\[A.x_1^{m_1}.x_2^{m_2}\ldots x_n^{m_n},\]
où \(A\) est une quantité constante et \(m_1\), \(m_2\), \(\ldots m_n\) des nombres entiers en y comprenant zéro.

5. Une fonction rationnelle \(y\) de plusieurs quantités \(x_1\), \(x_2\ldots x_n\) pourra toujours se réduire à la forme
\[\frac{y_1}{y_2},\]
où \(y_1\) et \(y_2\) sont des fonctions entières qui n'ont point de facteur commun.

Cela posé, il nous reste à determiner\Sic{M0464} la forme des expressions algébriques en général.

Quelle que soit la forme d'une expression algébrique, elle doit d'abord contenir un nombre limité de radicaux. Désignons tous les radicaux différens par
\[\sqrt[\mu_1]{R_1}, \sqrt[\mu_2]{R_2}, \sqrt[\mu_3]{R_3}, \ldots \sqrt[\mu_n]{R_n},\]
il est clair que la quantité proposée pourra s'exprimer rationnellement par ces radicaux et les quantités connues. Désignons cette quantité par
\[y=f\left(\sqrt[\mu_1]{R_1}, \sqrt[\mu_2]{R_2}, \ldots \sqrt[\mu_n]{R_n}\right).\]

Les radicaux qui composent une expression algébrique peuvent être de deux espèces: ou ils sont nécessaires pour former l'expression, ou non. S'ils ne sont pas nécessaires, on peut les chasser, et alors l'expression proposée contiendra un nombre moindre de radicaux. De là il suit qu'on peut toujours \NFolio{II}{226}supposer que les radicaux soient tels qu'il soit impossible d'exprimer l'expression algébrique par une partie des radicaux qui s'y trouvent.

Cela posé, comme le nombre des radicaux est limité, il s'ensuit que parmi les radicaux, il doit se trouver au moins un qui ne soit pas contenu sous un autre radical. Supposons que \(\sqrt[\mu_1]{R_1}\) soit un tel radical, la quantité \(R_1\) pourra toujours s'exprimer rationnellement par les autres radicaux et les quantités connues.

Maintenant \(y\) est une fonction rationnelle des radicaux et des quantités connues; donc on peut faire
\[y=\frac{y_1}{y_2},\]
où \(y_1\) et \(y_2\) sont des expressions entières. Donc on pourra d'abord faire
\[y=\frac{y_1}{y_2}=\frac{P_0+P_1\sqrt[\mu_1]{R_1}+P_2\left(\sqrt[\mu_1]{R_1}\right)^2+\cdots+P_\nu\left(\sqrt[\mu_1]{R_1}\right)^\nu}{Q_0+Q_1\sqrt[\mu_1]{R_1}+Q_2\left(\sqrt[\mu_1]{R_1}\right)^2+\cdots+Q_{\nu'}\left(\sqrt[\mu_1]{R_1}\right)^{\nu'}},\]
où \(P_0\), \(P_1\), \(\ldots Q_0\), \(Q_1\), \(\ldots\) sont des expressions rationnelles des quantités connues et des autres radicaux. Or on peut encore simplifier beaucoup cette expression. D'abord désignons par
\[y_2', y_2'', \ldots y_2^{(\mu_1-1)}\]
les valeurs que prendra \(y_2\) en mettant au lieu de \(\sqrt[\mu_1]{R_1}\) les valeurs \(\omega\sqrt[\mu_1]{R_1}\), \(\omega^2\sqrt[\mu_1]{R_1}\ldots \omega^{\mu_1-1}\sqrt[\mu_1]{R_1}\), \(\omega\) étant une racine imaginaire de l'équation \(\omega^{\mu_1}-1=0\); on sait que le radical \(\sqrt[\mu_1]{R_1}\) et la quantité \(\omega\) disparaîtront de l'expression du produit
\[y_2y_2'y_2''\ldots y_2^{(\mu_1-1)},\]
et que l'expression \(y_1y_2'y_2''\ldots y_2^{(\mu_1-1)}\) sera rationnelle en \(\sqrt[\mu_1]{R_1}\) sans \(\omega\).

On aura donc
\[y=\frac{y_1.y_2'.y_2''\ldots y_2^{(\mu_1-1)}}{y_2.y_2'.y_2''\ldots y_2^{(\mu_1-1)}}=\frac{z}{z_1},\]
où \(z_1\) est une fonction entière des quantités connues et des radicaux \(R_2^{\frac{1}{\mu_2}}\), \NFolio{II}{227}\(R_3^{\frac{1}{\mu_3}}\), \(\ldots\), et \(z\) une fonction entière des quantités connues et des radicaux \(R_1^{\frac{1}{\mu_1}}\), \(R_2^{\frac{1}{\mu_2}}\), \(R_3^{\frac{1}{\mu_3}}\ldots\).

En faisant donc
\[z=P_0+P_1.R_1^{\frac{1}{\mu_1}}+P_2.R_1^{\frac{2}{\mu_1}}+\cdots+P_\nu.R_1^{\frac{\nu}{\mu_1}},\]
on aura
\[y=\frac{P_0}{z_1}+\frac{P_1}{z_1}.R_1^{\frac{1}{\mu_1}}+\cdots+\frac{P_\nu}{z_1}.R_1^{\frac{\nu}{\mu_1}}.\]
Or on a
\[R_1^{\frac{\mu_1}{\mu_1}}=R_1, \quad R_1^{\frac{\mu_1+1}{\mu_1}}=R_1.R_1^{\frac{1}{\mu_1}} \quad \text{etc.},\]
donc on pourra enfin supposer
\[y=P_0+P_1.R_1^{\frac{1}{\mu_1}}+P_2.R_1^{\frac{2}{\mu_1}}+\cdots+P_{\mu_1-1}.R_1^{\frac{\mu_1-1}{\mu_1}},\]
où \(P_0\), \(P_1\), \(\ldots P_{\mu_1-1}\) et \(R_1\) pourront s'exprimer \emph{rationnellement} par les quantités connues et les radicaux \(R_2^{\frac{1}{\mu_2}}\), \(R_3^{\frac{1}{\mu_3}}\), etc.

Maintenant les quantités \(P_0\), \(P_1\), \(\ldots R_1\) étant des expressions algébriques, mais contenant un radical de moins, on pourra les mettre sous une forme semblable à celle de \(y\). Et si l'on désigne par \(R_2^{\frac{1}{\mu_2}}\) un radical qui ne se trouve contenu sous aucun des autres radicaux, les expressions dont il s'agit pourront se mettre sous la forme
\[P_0'+P_1'.R_2^{\frac{1}{\mu_2}}+P_2'.R_2^{\frac{2}{\mu_2}}+\cdots+P'_{\mu_2-1}.R_2^{\frac{\mu_2-1}{\mu_2}},\]
où \(R_2\), \(P_0'\), \(P_1'\), \(\ldots P'_{\mu_2-1}\) pourront s'exprimer rationnellement par les quantités connues et les radicaux \(R_3^{\frac{1}{\mu_3}}\), \(R_4^{\frac{1}{\mu_4}}\), etc.

En continuant ainsi, on doit parvenir enfin à des expressions qui ne contiendront aucun radical, et qui par conséquent seront rationnelles par rapport aux quantités connues.

Dans ce qui suit nous avons besoin de distinguer les expressions algébriques selon le nombre des radicaux qu'elles contiennent. Nous nous servirons de l'expression suivante. Une expression algébrique qui, outre les quantités connues, ne contient qu'un nombre \(n\) de radicaux, sera appelée expression algébrique de l'ordre \(n\). Ainsi par exemple en supposant connues les quantités \(\sqrt{2}\) et \(\sqrt{\pi}\), la quantité \NFolio{II}{228}\[\sqrt{2}+\sqrt{3-\sqrt{2}+\sqrt{\pi}}+\sqrt[3]{5+\sqrt{\pi}+\sqrt{3-\sqrt{2}+\sqrt{\pi}}}\]
sera une expression algébrique du second ordre, car outre les quantités \(\sqrt{2}\), \(\sqrt{\pi}\), elle ne contient que les deux radicaux
\[\sqrt{3-\sqrt{2}+\sqrt{\pi}}, \quad \sqrt[3]{5+\sqrt{\pi}+\sqrt{3-\sqrt{2}+\sqrt{\pi}}}.\]

\Head{\SecMark{II-18-s63}{§ 2. Détermination de l'équation la moins élevée à laquelle puisse satisfaire une expression algébrique donnée.}§ 2.}
\Head{\emph{Détermination de l'équation la moins élevée à laquelle puisse satisfaire une expression algébrique donnée.}}
Pour simplifier les expressions, nous nous servirons des notations suivantes:

1. Nous désignerons par \(A_m\), \(B_m\), \(C_m\), \(\ldots\) des expressions algébriques de l'ordre \(m\).

2. Si dans \(A_m=p_0+p_1\sqrt[\mu]{R}+\cdots+p_{\mu-1}\left(\sqrt[\mu]{R}\right)^{\mu-1}\) on substitue à la place de \(\sqrt[\mu]{R}\) successivement \(\omega\sqrt[\mu]{R}\), \(\omega^2\sqrt[\mu]{R}\), \(\ldots \omega^{\mu-1}\sqrt[\mu]{R}\), où \(\omega\) est une racine imaginaire de l'équation \(\omega^\mu-1=0\), nous désignerons le produit de toutes les quantités ainsi formées par \(\prod A_m\).

3. Si tous les coefficiens d'une équation
\[y^n+A_my^{n-1}+A_m'y^{n-2}+\cdots=0,\]
sont des expressions algébriques de l'ordre \(m\), nous dirons que cette équation est de l'ordre \(m\). Nous désignerons son premier membre par \(\varphi(y,m)\), et le degré de cette équation par \(\delta\varphi(y,m)\).

Cela posé, nous allons successivement établir les théorèmes suivans:

\emph{Théorème} I. Une équation telle que
\[t_0+t_1y_1^{\frac{1}{\mu_1}}+t_2y_1^{\frac{2}{\mu_1}}+\cdots+t_{\mu_1-1}y_1^{\frac{\mu_1-1}{\mu_1}}=0, \tag{\(\alpha\)}\]
où \(t_0\), \(t_1\), \(\ldots t_{\mu_1-1}\) sont exprimés rationnellement par \(\omega\), les quantités connues et les radicaux \(y_2^{\frac{1}{\mu_2}}\), \(y_3^{\frac{1}{\mu_3}}\), \(\ldots\), donnera séparément
\[t_0=0, \quad t_1=0, \quad t_2=0, \ldots t_{\mu_1-1}=0. \tag{\(\beta\)}\]

\NFolio{II}{229}\emph{Démonstration.} Soit \(y_1^{\frac{1}{\mu_1}}=z\), on aura les deux équations
\[z^{\mu_1}-y_1=0, \tag{\(\gamma\)}\]
\[t_0+t_1z+\cdots+t_{\mu_1-1}z^{\mu_1-1}=0. \tag{\(\delta\)}\]

Si donc les coefficiens \(t_0\), \(t_1\), etc. ne sont pas égaux à zéro, \(z\) sera une racine de l'équation \((\delta)\). Supposons que l'équation:
\[0=s_0+s_1z+\cdots+s_{k-1}z^{k-1}+z^k\]
soit une équation irréductible à laquelle puisse satisfaire \(z\), \(s_0\), \(s_1\), etc. étant des quantités de la même nature que \(t_0\), \(t_1\), \(\ldots t_{\mu_1-1}\), et \(k\) un nombre qui est nécessairement moindre que \(\mu_1\). Toutes les racines de cette équation doivent se trouver parmi celles de l'équation
\[z^{\mu_1}-y_1=0.\]

Or si \(z\) est une racine, une autre quelconque pourra être représentée par \(\omega^\nu z\); donc, si \(k\) est plus grand que l'unité, l'équation doit encore être satisfaite en mettant \(\omega^\nu z\) au lieu de \(z\). Cela donne
\[0=s_0+s_1\omega^\nu z+\cdots+s_{k-1}\omega^{(k-1)\nu}z^{k-1}+\omega^{k\nu}z^k,\]
d'où l'on tire, en la combinant avec la précédente,
\[0=s_1(\omega^\nu-1)+\cdots+(\omega^{k\nu}-1)z^{k-1}.\]

Maintenant cette équation, qui n'est que du degré \(k-1\), ne peut subsister, à moins que tous ses coefficiens ne soient séparément égaux à zéro. Il faut donc qu'on ait
\[\omega^{k\nu}-1=0, \quad \text{ou} \quad \omega^{k\nu}=1,\]
ce qui est impossible, en remarquant que \(\mu_1\) est un nombre premier. Il faut donc que \(k=1\), or cela donne
\[s_0+z=0,\]
d'où
\[z=\sqrt[\mu_1]{y_1}=-s_0,\]
ce qui est de même impossible. Les équations \((\beta)\) auront donc lieu.

\emph{Théorème} II. Si une équation,
\[\varphi(y,m)=0,\]
est satisfaite par une expression algébrique: \NFolio{II}{230}\[y=p_0+p_1\sqrt[\mu_1]{y_1}+\cdots,\]
de l'ordre \(n\), où \(n\) est plus grand que \(m\), elle sera encore satisfaite en mettant au lieu de \(\sqrt[\mu_1]{y_1}\) toutes les valeurs \(\omega\sqrt[\mu_1]{y_1}\), \(\omega^2\sqrt[\mu_1]{y_1}\) etc.

\emph{Théorème} III. Si les deux équations:
\[\varphi(y,m)=0 \quad \text{et} \quad \varphi_1(y,n)=0, \tag{\(\varepsilon\)}\]
desquelles la première est irréductible, et où \(n\leqq m\), ont une racine commune, il faut que
\[\varphi_1(y,n)=f(y,m).\varphi(y,m).\]

En effet, quel que soit \(\varphi_1(y,n)\), nous pourrons faire
\[\varphi_1(y,n)=f(y,m).\varphi(y,m)+f_1(y,m),\]
où le degré de \(f_1(y,m)\) est moindre que celui de \(\varphi(y,m)\). Il faut donc, à cause des équations \((\varepsilon)\), qu'on ait en même temps
\[f_1(y,m)=0,\]
ce qui ne peut avoir lieu, à moins que tous les coefficiens de cette équation ne soient séparément égaux à zéro. Donc, quel que soit \(y\), on a \(f_1(y,m)=0\), et par suite
\[\varphi_1(y,n)=f(y,m).\varphi(y,m).\]

\emph{Théorème} IV. Si l'on a
\[\varphi_1(y,n)=f(y,m).\varphi(y,m), \tag{\(\zeta\)}\]
on doit avoir encore
\[\varphi_1(y,n)=f_1(y,m').\prod\varphi(y,m).\]

En effet, en changeant dans l'équation \((\zeta)\) le radical extérieur \(\sqrt[\mu]{y_1}\) successivement en \(\omega\sqrt[\mu]{y_1}\), \(\omega^2\sqrt[\mu]{y_1}\) etc., elle sera encore satisfaite. En désignant les valeurs correspondantes de \(\varphi(y,m)\) par \(\varphi'(y,m)\), \(\varphi''(y,m)\), \(\ldots \varphi^{(\mu-1)}(y,m)\), la fonction \(\varphi_1(y,n)\) sera divisible par toutes ces fonctions; donc aussi par leur produit, si elles n'ont point de facteurs communs. Or si l'on suppose par exemple que les deux équations \(\varphi'(y,m)=0\), \(\varphi''(y,m)=0\) aient lieu en même temps, on en tirera
\[\begin{gathered} y^\nu+A_my^{\nu-1}+B_my^{\nu-2}+\cdots=0, \\ y^\nu+A_m'y^{\nu-1}+B_m'y^{\nu-2}+\cdots=0. \end{gathered}\]

\NFolio{II}{231}Or si elles ont une racine commune, elles doivent être identiques. Donc les fonctions \(\varphi(y,m)\), \(\varphi'(y,m)\) etc. n'ont pas de facteurs communs, par suite la fonction \(\varphi_1(y,n)\) sera divisible par le produit
\[\varphi(y,m).\varphi'(y,m)\ldots\varphi^{(\mu-1)}(y,m),\]
c'est-à-dire par \(\prod\varphi(y,m)\). Donc
\[\varphi_1(y,n)=f_1(y.\Sic{M0467}m').\prod\varphi(y,m).\]

\emph{Théorème} V. Si l'équation
\[\varphi(y,m)=0\]
est irréductible, celle-ci:
\[\prod\varphi(y,m)=0=\varphi_1(y,m'),\]
le sera de même.

En effet, si elle ne l'était pas, supposons que
\[\varphi_2(y,m')=0\]
soit une telle équation. Alors les deux équations \(\varphi_2(y,m')=0\) et \(\varphi(y,m)=0\) auraient une racine commune, et par suite
\[\varphi_2(y,m')=f(y).\prod\varphi(y,m)=f(y).\varphi_1(y,m'),\]
ce qui est impossible, car le degré de \(\varphi_2(y,m')\) est moindre que celui de \(\varphi_1(y,m')\). Donc etc.

Cela posé, rien n'est plus facile que de trouver l'équation la moins élevée à laquelle puisse satisfaire une expression algébrique.

Soit \(a_m\) l'expression dont il s'agit, et
\[a_m=f\left(y_m^{\frac{1}{\mu_m}}, y_{m-1}^{\frac{1}{\mu_{m-1}}}, \ldots\right),\]
et
\[\psi(y)=0,\]
l'équation irréductible à laquelle elle doit satisfaire.

La fonction doit d'abord être divisible par \(y-a_m\). Or, si elle est divisible par \(y-a_m\), elle est encore divisible par
\[\prod(y-a_m)=\varphi(y,m_1).\]
Mais \(\varphi(y,m_1)\) est irréductible, donc \(\psi(y)\) est de même divisible par
\[\prod\varphi(y,m_1)=\varphi_1(y,m_2),\]
ensuite par \NFolio{II}{232}\[\begin{gathered} \prod\varphi_1(y,m_2)=\varphi_2(y,m_3), \\ \text{etc.} \end{gathered}\]

Maintenant les nombres \(m\), \(m_1\), \(m_2\), \(\ldots\) forment une suite décroissante, on doit donc enfin parvenir à une fonction
\[\varphi_\nu(y,m_{\nu+1}),\]
où \(m_{\nu+1}=0\). Alors les coefficiens de cette fonction seront rationnels, et comme elle doit diviser la fonction \(\psi(y)\), l'équation
\[\varphi_\nu(y,0)=0,\]
sera précisément l'équation cherchée.

Le degré de cette équation se trouve aisément. En effet on a successivement
\[\begin{aligned} &\delta\varphi(y,m_1)=\delta\prod(y-a_m)=\mu_m, \\ &\delta\varphi_1(y,m_2)=\delta\prod\varphi(y,m_1)=\mu_m.\mu_{m_1}, \\ &\delta\varphi_2(y,m_3)=\delta\prod\varphi_1(y,m_2)=\mu_m.\mu_{m_1}.\mu_{m_2}, \\ &\Dots \\ &\delta\varphi_\nu(y,m_{\nu+1})=\delta\prod\varphi_{\nu-1}(y,m_\nu)=\mu_m.\mu_{m_1}\ldots\mu_{m_\nu}. \end{aligned}\]
Donc le degré de l'équation
\[\psi(y)=0,\]
est
\[\mu_m.\mu_{m_1}.\mu_{m_2}\ldots\mu_{m_\nu},\]
dans le cas où \(m_{\nu+1}=0\).

De ce qui précède on peut maintenant déduire plusieurs conséquences importantes:

1. Le degré de l'équation irréductible à laquelle satisfait une expression algébrique, est le produit d'un certain nombre d'exposans radicaux qui se trouvent dans l'expression algébrique dont il s'agit. Parmi ces exposans se trouve toujours celui du radical extérieur.

2. L'exposant du radical extérieur est toujours un diviseur du degré de l'équation irréductible à laquelle satisfait une expression algébrique.

3. Si une équation irréductible peut être satisfaite algébriquement, elle est en même temps résoluble algébriquement. En effet, on aura toutes les racines en attribuant dans \(a_m\) aux radicaux \(y_m^{\frac{1}{\mu_m}}\), \(y_{m_1}^{\frac{1}{\mu_{m_1}}}\), \(\ldots y_{m_\nu}^{\frac{1}{\mu_{m_\nu}}}\) toutes les valeurs dont ils sont susceptibles.

\NFolio{II}{233}4. Une expression algébrique qui peut satisfaire à une équation irréductible du degré \(\mu\), est susceptible d'un nombre \(\mu\) de valeurs différentes entre elles, et pas davantage.

\Head{\SecMark{II-18-s93}{§ 3. Sur la forme de l'expression algébrique qui peut satisfaire à une équation irréductible d'un degré donné.}§ 3.}
\Head{\emph{Sur la forme de l'expression algébrique qui peut satisfaire à une équation irréductible d'un degré donné.}}
Supposons maintenant que le degré de l'équation
\[\psi(y)=0,\]
à laquelle satisfait l'expression algébrique \(a_m\), soit exprimé par \(\mu\); on doit avoir, comme nous avons vu,
\[\mu=\mu_m.\mu_{m_1}.\mu_{m_2}\ldots\mu_{m_\nu}.\]

\emph{Premier cas: si \(\mu\) est un nombre premier.}

Si \(\mu\) est un nombre premier, on doit avoir
\[\mu_m=\mu,\]
et par suite
\[a_m=p_0+p_1y_m^{\frac{1}{\mu}}+p_2y_m^{\frac{2}{\mu}}+\cdots+p_{\mu-1}y_m^{\frac{\mu-1}{\mu}}.\]
On trouve les autres racines en mettant au lieu de \(y_m^{\frac{1}{\mu}}\) les valeurs
\[\omega y_m^{\frac{1}{\mu}}, \omega^2y_m^{\frac{1}{\mu}}, \ldots \omega^{\mu-1}y_m^{\frac{1}{\mu}}.\]
On aura ainsi, en désignant par \(z_1\), \(z_2\), \(\ldots z_\mu\) les racines de l'équation, et en faisant pour abréger \(y_m=s\),
\[\begin{aligned} &z_1=p_0+p_1s^{\frac{1}{\mu}}+p_2s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}s^{\frac{\mu-1}{\mu}}, \\ &z_2=p_0+p_1\omega s^{\frac{1}{\mu}}+p_2\omega^2s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}\omega^{\mu-1}s^{\frac{\mu-1}{\mu}}, \\ &\Dots \\ &z_\mu=p_0+p_1\omega^{\mu-1}s^{\frac{1}{\mu}}+p_2\omega^{\mu-2}s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}\omega s^{\frac{\mu-1}{\mu}}. \end{aligned}\]
Maintenant pour que ces quantités soient en effet des racines, il faut qu'on n'ait aucune nouvelle valeur en attribuant à tous les radicaux qui se trouvent dans les quantités \(p_0\), \(p_1\), \(p_2\ldots p_{\mu-1}\) et \(s\), les valeurs dont ces radicaux sont susceptibles.

\NFolio{II}{234}Soient \(p_0'\), \(p_1'\), \(p_2'\), \(\ldots p'_{\mu-1}\), \(s'\) un système de valeurs ainsi formées, on doit avoir
\[p_0'+p_1'\omega's'^{\frac{1}{\mu}}+\cdots+p'_{\mu-1}\omega'^{\mu-1}s'^{\frac{\mu-1}{\mu}}=p_0+p_1\omega s^{\frac{1}{\mu}}+\cdots+p_{\mu-1}\omega^{\mu-1}s^{\frac{\mu-1}{\mu}},\]
et à une valeur différente de \(\omega'\) il répond une valeur différente de \(\omega\). En faisant donc \(\omega'=1\), \(\omega\), \(\omega^2\), \(\ldots \omega^{\mu-1}\), on aura, en désignant les valeurs correspondantes de \(\omega\) par \(\omega_0\), \(\omega_1\), \(\omega_2\), \(\ldots \omega_{\mu-1}\),
\[\begin{aligned} &p_0+p_1\omega_0s^{\frac{1}{\mu}}+p_2\omega_0^2s^{\frac{2}{\mu}}+\cdots=p_0'+p_1's'^{\frac{1}{\mu}}+p_2's'^{\frac{2}{\mu}}+\cdots, \\ &p_0+p_1\omega_1s^{\frac{1}{\mu}}+p_2\omega_1^2s^{\frac{2}{\mu}}+\cdots=p_0'+p_1'\omega s'^{\frac{1}{\mu}}+p_2'\omega^2s'^{\frac{2}{\mu}}+\cdots, \\ &\Dots \\ &p_0+p_1\omega_{\mu-1}s^{\frac{1}{\mu}}+p_2\omega_{\mu-1}^2s^{\frac{2}{\mu}}+\cdots=p_0'+p_1'\omega^{\mu-1}s'^{\frac{1}{\mu}}+p_2'\omega^{\mu-2}s'^{\frac{2}{\mu}}+\cdots. \end{aligned}\]

En ajoutant il viendra
\[\begin{gathered} \mu p_0=\mu p_0' \quad \text{c'est-à-dire} \quad p_0'=p_0, \\ \begin{aligned} \mu p'\Sic{M0469}s'^{\frac{1}{\mu}}={}&p_0(1+\omega^{-1}+\omega^{-2}+\cdots+\omega^{-\mu+1}) \\ &+p_1s^{\frac{1}{\mu}}(\omega_0+\omega_1\omega^{-1}+\omega_2\omega^{-2}+\cdots+\omega_{\mu-1}\omega^{-\mu+1})+\cdots. \end{aligned} \end{gathered}\]
De là on tirera
\[\begin{aligned} s'^{\frac{1}{\mu}}&=f\left(\omega, p, p', p_1, p_1', \ldots s', s^{\frac{1}{\mu}}\right), \\ s'^{\frac{1}{\mu}}&=q_0+q_1s^{\frac{1}{\mu}}+\cdots+q_{\mu-1}s^{\frac{\mu-1}{\mu}}, \\ s'&=\left(q_0+q_1s^{\frac{1}{\mu}}+\cdots+q_{\mu-1}s^{\frac{\mu-1}{\mu}}\right)^\mu, \\ s'&=t_0+t_1s^{\frac{1}{\mu}}+\cdots+t_{\mu-1}s^{\frac{\mu-1}{\mu}}; \end{aligned}\]
or je dis qu'on doit avoir
\[t_1=0, \quad t_2=0, \ldots t_{\mu-1}=0;\]
en effet dans le cas contraire on aurait
\[s^{\frac{1}{\mu}}=f(s, s', p, p', p_1, p_1', \ldots p_{\mu-1}, p'_{\mu-1}), \tag{\(a\)}\]
et par là
\[z_1=f(s, p_0, p_1, \ldots s', p_0', p_1', \ldots).\]

\NFolio{II}{235}Cela posé on ne peut pas exprimer \(s'\), \(p_0'\), \(p_1'\ldots\) rationnellement en fonction de \(s\), \(p_0\), \(p_1\), \(p_2\), \(\ldots\); car cela donnerait \(s^{\frac{1}{\mu}}\) en fonction rationnelle de \(s\), \(p_0\), \(p_1\ldots\), ce qui est impossible. Mais si l'on cherche l'équation irréductible à laquelle pourra satisfaire \(z_1\), on trouve que son degré doit être un nombre composé, ce qui n'est pas. Donc l'équation \((a)\) ne peut avoir lieu, et par suite on doit avoir \(t_1=0\), \(t_2=0\), \(\ldots t_{\mu-1}=0\).

Cela donne
\[\begin{gathered} \left(q_0+q_1\omega s^{\frac{1}{\mu}}+\cdots+q_{\mu-1}\omega^{\mu-1}s^{\frac{\mu-1}{\mu}}\right)^\mu=s', \\ \left(q_0+q_1\omega^2s^{\frac{1}{\mu}}+\cdots+q_{\mu-1}\omega^{\mu-2}s^{\frac{\mu-1}{\mu}}\right)^\mu=s', \\ \Dots \end{gathered}\]
Donc
\[\begin{aligned} q_0+q_1\omega s^{\frac{1}{\mu}}+q_2\omega^2s^{\frac{2}{\mu}}+\cdots+q_{\mu-1}\omega^{\mu-1}s^{\frac{\mu-1}{\mu}}=\omega^\nu s'^{\frac{1}{\mu}} \\ =q_0\omega^\nu+q_1\omega^\nu s^{\frac{1}{\mu}}+q_2\omega^\nu s^{\frac{2}{\mu}}+\cdots+q_{\mu-1}\omega^\nu s^{\frac{\mu-1}{\mu}}, \end{aligned}\]
d'où l'on tire
\[\begin{gathered} \omega^\nu q_0=q_0, \quad \omega^\nu q_1=\omega q_1, \quad \omega^\nu q_2=\omega^2q_2, \ldots \omega^\nu q_\nu=\omega^\nu q_\nu, \ldots \omega^\nu q_{\mu-1}=\omega^{\mu-1}q_{\mu-1}, \\ q_0=0, \quad q_1=0, \quad q_2=0, \ldots q_{\nu-1}=0, \quad q_{\nu+1}=0, \ldots q_{\mu-1}=0. \end{gathered}\]
Donc
\[\begin{gathered} s'^{\frac{1}{\mu}}=q^\nu\Sic{M0471}.s^{\frac{\nu}{\mu}}, \quad s'^{\frac{2}{\mu}}=q_\nu^2.s^{\frac{2\nu}{\mu}}, \quad \text{etc.} \\ p_0'+p_1's'^{\frac{1}{\mu}}+p_2's'^{\frac{2}{\mu}}+\cdots=p_0+\omega p_1s^{\frac{1}{\mu}}+\cdots+\omega^\nu p_\nu s^{\frac{\nu}{\mu}}+\cdots; \end{gathered}\]
par suite
\[p_1's'^{\frac{1}{\mu}}=\omega^\nu p_\nu s^{\frac{\nu}{\mu}};\]
de là
\[p_1'^\mu s'=p_\nu^\mu s^\nu.\]
Maintenant puisque \(\nu\) ne peut avoir que l'une des valeurs \(2\), \(3\), \(\ldots \mu-1\), il s'ensuit que \(p_1^\mu s\) n'aura qu'un nombre \(\mu-1\) de valeurs différentes; \(p_1^\mu s\) doit donc satisfaire à une équation qui est tout au plus du degré \(\mu-1\).

\NFolio{II}{236}On peut faire \(p_1=1\), et alors on aura
\[\begin{aligned} &z_1=p_0+s^{\frac{1}{\mu}}+p_2s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}s^{\frac{\mu-1}{\mu}}, \\ &z_2=p_0+\omega s^{\frac{1}{\mu}}+p_2\omega^2s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}\omega^{\mu-1}s^{\frac{\mu-1}{\mu}}, \\ &\Dots \\ &z_\mu=p_0+\omega^{\mu-1}s^{\frac{1}{\mu}}+p_2\omega^{\mu-2}s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}\omega s^{\frac{\mu-1}{\mu}}. \end{aligned}\]
Je dis maintenant qu'on pourra exprimer les quantités \(p_2\), \(p_3\ldots p_{\mu-1}\) rationnellement en fonction de \(s\) et des quantités connues.

On a
\[\begin{aligned} p_0&=\frac{1}{\mu}(z_1+z_2+\cdots+z_\mu)=\text{une quantité connue}. \\ s^{\frac{1}{\mu}}&=\frac{1}{\mu}(z_1+\omega^{\mu-1}z_2+\cdots+\omega z_\mu), \\ p_2s^{\frac{2}{\mu}}&=\frac{1}{\mu}(z_1+\omega^{\mu-2}z_2+\cdots+\omega^2z_\mu), \\ &\Dots \end{aligned}\]

De là on tire
\[\begin{gathered} p_2s=\left(\frac{1}{\mu}\right)^{\mu-1}(z_1+\omega^{-2}z_2+\cdots+\omega^{-2(\mu-1)}z_\mu)(z_1+\omega^{-1}z_2+\cdots+\omega^{-(\mu-1)}z_\mu)^{\mu-2}, \\ p_3s=\left(\frac{1}{\mu}\right)^{\mu-2}(z_1+\omega^{-3}z_2+\cdots+\omega^{-3(\mu-1)}z_\mu)(z_1+\omega^{-1}z_2+\cdots+\omega^{-(\mu-1)}z_\mu)^{\mu-3}, \\ \Dots \\ q_1+q_2+\cdots+q_\nu=a_0, \\ q_1s_1+q_2s_2+\cdots+q_\nu s_\nu=a_1, \\ q_1s_1^2+q_2s_2^2+\cdots+q_\nu s_\nu^2=a_2, \\ \Dots \\ q_1s_1^{\nu-1}+q_2s_2^{\nu-1}+\cdots+q_\nu s_\nu^{\nu-1}=a_{\nu-1}; \\ \begin{aligned} &q_1(s_1^{\nu-1}+R_{\nu-2}s_1^{\nu-2}+\cdots+R_1s_1+R_0) \\ &=a_0R_0+a_1R_1+a_2R_2+\cdots+a_{\nu-2}R_{\nu-2}+a_{\nu-1}, \end{aligned} \end{gathered}\]
c'est-à-dire
\[q_1=f(s, \ldots),\]
tant qu'on n'a pas \NFolio{II}{237}\[s_1^{\nu-1}+\cdots+R_0=(s_1-s_2)(s_1-s_3)\ldots(s_1-s_\nu)=0.\]

Or soit
\[\begin{gathered} s_1=s_n \\ (z_1+\omega^{-1}z_2+\omega^{-2}z_3+\cdots)^\mu=(z_1+\omega_1z_2+\omega_2z_3+\cdots)^\mu \\ \begin{aligned} \mu s^{\frac{1}{\mu}}={}&p_0+s^{\frac{1}{\mu}}+p_2s^{\frac{2}{\mu}}+\cdots \\ &+\omega_1p_0+\omega_1\omega s^{\frac{1}{\mu}}+p_2\omega_1\omega^2s^{\frac{2}{\mu}}+\cdots \\ &+\omega_2p_0+\omega_2\omega^2s^{\frac{1}{\mu}}+p_2\omega_2\omega^4s^{\frac{2}{\mu}}+\cdots \\ &+\Dots, \end{aligned} \\ 1+\omega_1\omega+\omega_2\omega^2+\cdots+\omega_{\mu-1}\omega^{\mu-1}=\mu, \end{gathered}\]
ce qui est impossible; donc
\[q_1=p_ms \quad \text{rationnel en \(s\) et en quantités connues}.\]
Donc
\[z_1=p_0+s^{\frac{1}{\mu}}+f_2s.s^{\frac{2}{\mu}}+f_3s.s^{\frac{3}{\mu}}+\cdots+f_{\mu-1}s.s^{\frac{\mu-1}{\mu}}.\]

Soit \(P=0\) l'équation la moins élevée en \(s\) du degré \(\nu\), les \(\nu\) racines de cette équation seront de la forme
\[\begin{gathered} s, p_{m'}^\mu s^{m'}, p_{m''}^\mu s^{m''}, \ldots p_{m^{(\nu-1)}}^\mu s^{m^{(\nu-1)}}, \\ m', m'', \ldots m^{(\nu-1)} \quad \text{se trouvant parmi celles-ci} \\ 2, 3, 4, \ldots \mu-1. \\ s_1=p_0^\mu s^m, \\ s_2=p_1^\mu s_1^m, \\ \Dots \\ s=p_{k-1}^\mu s_{k-1}^m=p_{k-1}^\mu p_{k-2}^{\mu m}p_{k-3}^{\mu m^2}\ldots p_0^{\mu m^{k-1}}s^{m^k}, \\ \frac{m^k-1}{\mu}=\text{entier}, \\ k=\text{facteur de} \quad \mu-1, \\ k=\nu, \quad \text{ou} \quad k<\nu. \end{gathered}\]

Soit \(m\) une racine primitive pour le module \(\mu\), on pourra représenter \(z_1\) par \NFolio{II}{238}\[z_1=p_0+s^{\frac{1}{\mu}}+p_1s^{\frac{m}{\mu}}+p_2s^{\frac{m^2}{\mu}}+\cdots+p_{\mu-2}s^{\frac{m^{\mu-2}}{\mu}}.\]
Soient \(s_1\), \(s_2\), \(s_3\), \(\ldots s_{\nu-1}\) les valeurs de \(s\), on doit avoir
\[\begin{gathered} s_1^{\frac{1}{\mu}}=p_\alpha s^{\frac{m^\alpha}{\mu}}, \\ s_2^{\frac{1}{\mu}}=p_\alpha's_1^{\frac{m^\alpha}{\mu}}, \\ \Dots \\ s^{\frac{1}{\mu}}=p_\alpha^{(k-1)}s_{k-1}^{\frac{m^\alpha}{\mu}}; \\ s^{\frac{1}{\mu}}=p_\alpha^{(k-1)}(p_\alpha^{(k-2)})^{m^\alpha}(p_\alpha^{(k-3)})^{m^{2\alpha}}\ldots(p_\alpha^0)^{m^{(k-1)\alpha}}.s^{\frac{m^{\alpha k}}{\mu}}, \\ \frac{m^{\alpha k}-1}{\mu}=\text{entier}, \\ k=\text{facteur de} \quad \mu-1, \\ \alpha k=(\mu-1)n, \\ \frac{\mu-1}{k}=\beta, \\ \alpha=n\beta. \\ s_1^{\frac{1}{\mu}}=ps^{\frac{m^{n\beta}}{\mu}}, \\ s_2^{\frac{1}{\mu}}=p_1s_1^{\frac{m^{n\beta}}{\mu}}=p_1p^{m^{n\beta}}s^{\frac{m^{2n\beta}}{\mu}}, \\ \Dots \end{gathered}\]
Soit \(q^\mu s^{m^{\beta'}}\) une autre racine,
\[s'=q_1\Sic{L30}s^{m^{n\beta+n'\beta'}}\]
en sera encore une.

Il faut donc que
\[\begin{gathered} k''(n\beta+n'\beta')=n''(\mu-1); \\ \beta=\alpha\beta'', \\ \beta'=\alpha'\beta'', \\ \mu-1=e\alpha\alpha'\beta''; \\ k''(n\alpha+n'\alpha')\beta''=n''e\alpha\alpha'\beta'', \\ k''(n\alpha+n'\alpha')=n''e\alpha\alpha'; \end{gathered}\] \NFolio{II}{239}\[\begin{gathered} k''=\alpha\alpha'.k''', \\ k'''(n\alpha+n'\alpha')=n''e; \\ s'^{\frac{1}{\mu}}=q_1s^{\frac{m^{(n\alpha+n'\alpha')\beta''}}{\mu}}, \\ n\alpha+n'\alpha'=1, \\ s'^{\frac{1}{\mu}}=q_1s^{\frac{m^{\beta''}}{\mu}}; \\ \mu-1=k\beta, \\ \mu-1=k'\beta', \\ \mu-1=k''\beta'', \end{gathered}\]
mais \(\beta''<\beta\), \(\beta''<\beta'\); donc \(k''>k\), \(k''>k'\), ce qui est contre l'hypothèse; donc les racines de l'équation
\[P=0\]
pourront être représentées par
\[\begin{aligned} &s, \\ &s_1=(fs)^\mu.s^{m^\alpha}, \\ &s_2=(fs_1)^\mu.s_1^{m^\alpha}, \\ &\Dots \\ &s_{\nu-1}=(fs_{\nu-2})^\mu.s_{\nu-2}^{m^\alpha}; \end{aligned}\]
où
\[\begin{gathered} s=(fs_{\nu-1})^\mu.s_{\nu-1}^{m^\alpha} \\ \alpha=\frac{\mu-1}{\nu}. \end{gathered}\]
Le degré de l'équation \(P=0\) doit donc être un facteur de \(\mu-1\).

Désignons \((fs)^\mu.s^{m^\alpha}\) par \(\theta s\), les racines deviendront
\[s, \theta s, \theta^2s, \theta^3s, \ldots \theta^{\nu-1}s, \quad \text{où} \quad \theta^\nu s=s.\]
On a encore
\[\begin{aligned} &s_1=(fs)^\mu s^{m^\alpha}, \\ &s_2=(fs_1)^\mu.(fs)^{\mu m^\alpha}s^{m^{2\alpha}}, \\ &s_3=(fs_2)^\mu.(fs_1)^{\mu m^\alpha}(fs)^{\mu m^{2\alpha}}s^{m^{3\alpha}}, \\ &\Dots \end{aligned}\] \NFolio{II}{240}\[\begin{aligned} z_1=p_0&+s^{\frac{1}{\mu}}+f_1s.s^{\frac{m^\alpha}{\mu}}+f_2s.s^{\frac{m^{2\alpha}}{\mu}}+\cdots+f_{\nu-1}s.s^{\frac{m^{(\nu-1)\alpha}}{\mu}} \\ &+f_0's.s^{\frac{m}{\mu}}+f_1's.s^{\frac{m^{\alpha+1}}{\mu}}+f_2's.s^{\frac{m^{2\alpha+1}}{\mu}}+\cdots+f'_{\nu-1}s.s^{\frac{m^{(\nu-1)\alpha+1}}{\mu}} \\ &+f_0''s.s^{\frac{m^2}{\mu}}+f_1''s.s^{\frac{m^{\alpha+2}}{\mu}}+f_2''s.s^{\frac{m^{2\alpha+2}}{\mu}}+\cdots+f''_{\nu-1}s.s^{\frac{m^{(\nu-1)\alpha+2}}{\mu}} \\ &+\Dots \\ &+f_0^{(\alpha-1)}s.s^{\frac{m^{\alpha-1}}{\mu}}+f_1^{(\alpha-1)}s.s^{\frac{m^{2\alpha-1}}{\mu}}+f_2^{(\alpha-1)}s.s^{\frac{m^{3\alpha-1}}{\mu}}+\cdots+f_{\nu-1}^{(\alpha-1)}s.s^{\frac{m^{\nu\alpha-1}}{\mu}}. \end{aligned}\]
\[\begin{gathered} s_n^{\frac{1}{\mu}}=f_ns.s^{\frac{m^{n\alpha}}{\mu}}, \\ s_n^{\frac{m^\delta}{\mu}}=(f_ns)^{m^\delta}.s^{\frac{m^{\delta+n\alpha}}{\mu}}, \\ f_n^{(\delta)}s.(f_ns)^{-m^\delta}.s_n^{\frac{m^\delta}{\mu}}=f_n^{(\delta)}s.s^{\frac{m^{n\alpha+\delta}}{\mu}}. \end{gathered}\]
\[\begin{aligned} z_1=p_0&+s^{\frac{1}{\mu}}+s_1^{\frac{1}{\mu}}+s_2^{\frac{1}{\mu}}+\cdots+s_{\nu-1}^{\frac{1}{\mu}} \\ &+\varphi_1s.s^{\frac{m}{\mu}}+\varphi_1s_1.s_1^{\frac{m}{\mu}}+\varphi_1s_2.s_2^{\frac{m}{\mu}}+\cdots+\varphi_1s_{\nu-1}.s_{\nu-1}^{\frac{m}{\mu}} \\ &+\varphi_2s.s^{\frac{m^2}{\mu}}+\varphi_2s_1.s_1^{\frac{m^2}{\mu}}+\varphi_2s_2.s_2^{\frac{m^2}{\mu}}+\cdots+\varphi_2s_{\nu-1}.s_{\nu-1}^{\frac{m^2}{\mu}} \\ &+\Dots \\ &+\varphi_{\alpha-1}s.s^{\frac{m^{\alpha-1}}{\mu}}+\varphi_{\alpha-1}s_1.s_1^{\frac{m^{\alpha-1}}{\mu}}+\varphi_{\alpha-1}s_2.s_2^{\frac{m^{\alpha-1}}{\mu}}+\cdots+\varphi_{\alpha-1}s_{\nu-1}.s_{\nu-1}^{\frac{m^{\alpha-1}}{\mu}}. \end{aligned}\]
\[\begin{aligned} s^{\frac{1}{\mu}}&=A.a^{\frac{1}{\mu}}.a_1^{\frac{m^\alpha}{\mu}}.a_2^{\frac{m^{2\alpha}}{\mu}}\ldots a_{\nu-1}^{\frac{m^{(\nu-1)\alpha}}{\mu}}, \\ s_1^{\frac{1}{\mu}}&=A_1.a^{\frac{m^\alpha}{\mu}}.a_1^{\frac{m^{2\alpha}}{\mu}}.a_2^{\frac{m^{3\alpha}}{\mu}}\ldots a_{\nu-1}^{\frac{1}{\mu}}, \\ s_2^{\frac{1}{\mu}}&=A_2.a^{\frac{m^{2\alpha}}{\mu}}.a_1^{\frac{m^{3\alpha}}{\mu}}.a_2^{\frac{m^{4\alpha}}{\mu}}\ldots a_{\nu-1}^{\frac{m^\alpha}{\mu}}, \\ &\Dots \\ s_{\nu-1}^{\frac{1}{\mu}}&=A_{\nu-1}.a^{\frac{m^{(\nu-1)\alpha}}{\mu}}.a_1^{\frac{1}{\mu}}.a_2^{\frac{m^\alpha}{\mu}}\ldots a_{\nu-1}^{\frac{m^{(\nu-2)\alpha}}{\mu}}. \end{aligned}\] \NFolio{II}{241}\[\begin{gathered} \begin{aligned} &\frac{1}{\mu}\log s=\log A+\frac{1}{\mu}\log a+\frac{m^\alpha}{\mu}\log a_1+\frac{m^{2\alpha}}{\mu}\log a_2+\cdots \\ &\frac{1}{\mu}\log s_1=\log A_1+\frac{m^\alpha}{\mu}\log a+\frac{m^{2\alpha}}{\mu}\log a_1+\frac{m^{3\alpha}}{\mu}\log a_2+\cdots \\ &\Dots \end{aligned} \\ s^{\frac{m^\alpha}{\mu}}:s_1^{\frac{1}{\mu}}=(A^{m^\alpha}:A_1).a_{\nu-1}^{\frac{m^{\nu\alpha}-1}{\mu}}. \end{gathered}\]

\ShortRule
\noindent \[\begin{gathered} \psi(y) \\ y^m+f(s).y^{m-1}+f'(s).y^{m-2}+\cdots=0=\varphi(y,s) \\ y^m+f(s').y^{m-1}+f'(s').y^{m-2}+\cdots=0=\varphi(y,s') \\ \varphi\varrho=0 \\ \varrho, \varrho_1, \varrho_2, \ldots \varrho_{\nu-1} \\ \varphi(s,\varrho)=0 \\ s, s', s'', \ldots s^{(\mu-1)} \\ \varphi(s_1,\varrho_1)=0 \\ s_1, s_1', s_1'', \ldots s_1^{(\mu-1)} \\ \varphi(s_2,\varrho_2)=0 \\ s_2, s_2', s_2'', \ldots s_2^{(\mu-1)} \\ \Dots \\ f(y,s,\varrho)=0 \\ f(y,s_1,\varrho_1)=0 \\ f(y,s_2,\varrho_2)=0 \\ \Dots \\ f(y,s_{\nu-1},\varrho_{\nu-1})=0 \\ F(y, s, s_1, s_2, \ldots s_{\nu-1}, \varrho, \varrho_1, \varrho_2, \ldots \varrho_{\nu-1})=0 \\ s_{\nu-1}, s_{\nu-2}, s_{\nu-3}, \ldots s_\varepsilon \end{gathered}\]
fonctions rationnelles de
\[s, s_1, s_2, \ldots s_{\varepsilon-1}, \varrho, \varrho_1, \varrho_2, \ldots \varrho_{\nu-1}\] \NFolio{II}{242}\(F(y, s, s_1, s_2, \ldots s_{\varepsilon-1}, \varrho, \varrho_1, \varrho_2, \ldots \varrho_{\nu-1})\) sera facteur de \(\psi(y)\) pour toutes les valeurs de \(s\), \(s_1\), \(s_2\), \(\ldots\)

Donc le degré de \(\psi(y)\) est divisible par \(\mu^\varepsilon\).

Il y a deux cas:
\[\begin{aligned} &\text{si} \quad \delta\psi(y)=\mu^\varepsilon, \\ &\text{si} \quad \delta\psi(y)=\mu^\varepsilon.\mu'. \end{aligned}\]
Dans le premier cas:
\[y=f(s, s_1, s_2, \ldots s_{\varepsilon-1}, \varrho, \varrho_1, \varrho_2, \ldots \varrho_{\nu-1}).\]
Dans le second cas:
\[\begin{gathered} \delta F(y, s, s_1, \ldots \varrho, \varrho_1, \ldots)=\mu', \\ \begin{aligned} F(y, s, s_1, \ldots \varrho, \varrho_1, \ldots)=y^{\mu'}&+f(s, s_1, \ldots \varrho, \varrho_1, \ldots)y^{\mu'-1} \\ &+f'(s, s_1, \ldots \varrho, \varrho_1, \ldots)y^{\mu'-2} \\ &+\Dots \end{aligned} \end{gathered}\]
Soit
\[z=F(\alpha, s, s_1, \ldots \varrho, \varrho_1, \ldots)\]
\(z\) n'obtiendra pour les différens radicaux qu'un nombre \(\mu^\varepsilon\) de valeurs différentes; donc \(z\) sera racine d'une équation du degré \(\mu^\varepsilon\). Par suite
\[\psi(y)=0\]
donne
\[y^{\mu'}+f(z).y^{\mu'-1}+f'(z).y^{\mu'-2}+\cdots=0,\]
où \(z\) est déterminé par une équation du degré \(\mu^\varepsilon\). \NFolio{II}{243}\[\begin{gathered} f(y,s) \\ f\left(y, \sqrt[\mu]{R}, p, q, \ldots\right)=0 \\ f\left(y, \sqrt[\mu]{R_1}, p_1, q_1, \ldots\right)=0 \\ f\left(y, \sqrt[\mu]{R_2}, p_2, q_2, \ldots\right)=0 \\ \Dots \\ f\left(y, \sqrt[\mu]{R_{\nu-1}}, p_{\nu-1}, q_{\nu-1}, \ldots\right)=0 \\ \psi(y)=\prod f\left(y, \sqrt[\mu]{R}, p, q, \ldots\right)=\prod f\left(y, \sqrt[\mu]{R_1}, p_1, q_1, \ldots\right)=\cdots \\ \cdots=\prod f\left(y, \sqrt[\mu]{R_{\nu-1}}, p_{\nu-1}, q_{\nu-1}, \ldots\right)=0 \\ f\left(y, \sqrt[\mu]{R}, \sqrt[\mu]{R_1}, \sqrt[\mu]{R_2}, \ldots \sqrt[\mu]{R_{\nu-1}}, p, q, \ldots p_1, q_1, \ldots p_{\nu-1}, q_{\nu-1}\right)=0 \\ f\left(y, \sqrt[\mu]{R}, \sqrt[\mu]{R_1}, \ldots \sqrt[\mu]{R_{\varepsilon-1}}, p, q, \ldots p_1, q_1, \ldots p_{\nu-1}, q_{\nu-1}, R_\varepsilon, R_{\varepsilon+1}\ldots R_{\nu-1}\right)=0 \end{gathered}\]

\PaperStart{II-19}{2}{II, XIX. Fragmens sur les fonctions elliptiques}{1}
\NFolio{II}{244}\PaperNo{XIX.}
\PaperTitle{FRAGMENS SUR LES FONCTIONS ELLIPTIQUES.}
\ShortRule
\Head{I.}
\Head{RECHERCHES SUR LES FONCTIONS ELLIPTIQUES.}
\Head{SECOND MÉMOIRE.}
Dans le mémoire sur les fonctions elliptiques inséré dans les tomes II et III de ce journal\Fn{Voyez t. I, \Go{fr-f-I-263}{p. 263} de cette édition.} j'ai développé plusieurs propriétés de ces fonctions tirées de la considération des fonctions inverses. Je vais continuer ces recherches dans ce second mémoire.

\Head{\SecMark{II-19-s7}{§ 1.}§ 1.}
Soit
\[\alpha=\frac{(m+\mu)\omega+(m-\mu)\varpi i}{2n+1},\tag{1}\]
où \(m\), \(\mu\), \(n\) sont des nombres entiers tels que \(m+\mu\), \(m-\mu\), \(2n+1\) ne soient pas divisibles par le même facteur, il resulte\Sic{M0476} de l'équation (31) du mémoire cité qu'on aura
\[\varphi(\theta+(2n+1)\alpha)=\varphi\theta,\tag{2}\]
et que toutes les quantités \(\varphi\theta\), \(\varphi(\theta+\alpha)\), \(\varphi(\theta+2\alpha)\), \(\ldots\) \(\varphi(\theta+2n\alpha)\) seront \NFolio{II}{245}différentes entre elles, en représentant par \(\theta\) une quantité indéterminée. Cela posé, faisons
\[\varphi_1\theta=\varphi\theta.\varphi(\alpha+\theta).\varphi(\alpha-\theta).\varphi(2\alpha+\theta).\varphi(2\alpha-\theta)\ldots\varphi(n\alpha+\theta).\varphi(n\alpha-\theta)\tag{3}\]
il est clair qu'on aura en vertu de l'équation (2)
\[\varphi_1\theta=\varphi_1(\theta\pm\alpha)=\varphi_1(\theta\pm2\alpha)=\cdots.\tag{4}\]

En vertu de la formule (13) tome II, p. 107:
\[\varphi(\alpha+\beta).\varphi(\alpha-\beta)=\frac{\varphi^2\alpha-\varphi^2\beta}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta},\tag{5}\]
on pourra écrire l'expression de \(\varphi_1\theta\) comme il suit:
\[\varphi_1\theta=\varphi\theta\frac{\varphi^2\alpha-\varphi^2\theta}{1+e^2c^2\varphi^2\alpha.\varphi^2\theta}\cdot\frac{\varphi^22\alpha-\varphi^2\theta}{1+e^2c^2\varphi^22\alpha.\varphi^2\theta}\cdots\frac{\varphi^2n\alpha-\varphi^2\theta}{1+e^2c^2\varphi^2n\alpha.\varphi^2\theta};\tag{6}\]
\(\varphi_1\theta\) sera donc une fonction rationnelle de \(\varphi\theta\). Faisons \(\varphi\theta=x\), on aura l'équation
\[\left\{\begin{aligned}&0=x(\varphi^2\alpha-x^2)(\varphi^22\alpha-x^2)\ldots(\varphi^2n\alpha-x^2)\\&-\varphi_1\theta.(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^22\alpha.x^2)\ldots(1+e^2c^2\varphi^2n\alpha.x^2),\end{aligned}\right.\tag{7}\]
qui est du degré \(2n+1\) par rapport à \(x\). L'une des racines de cette équation est \(x=\varphi\theta\), or d'après la formule (4) \(\varphi_1\theta\) ne change pas de valeur en mettant \(\theta+\nu\alpha\) au lieu de \(\theta\), où \(\nu\) est un nombre entier quelconque; donc \(\varphi(\theta+\nu\alpha)\) sera encore une racine. Donc puisque les \(2n+1\) quantités
\[\varphi\theta,\quad\varphi(\theta+\alpha),\quad\varphi(\theta+2\alpha),\ldots\varphi(\theta+2n\alpha)\]
sont différentes entre elles, ces quantités seront les racines de l'équation (7).

Maintenant nous allons démontrer le théorème suivant:

Toute fonction rationnelle des quantités
\[\varphi\theta,\quad\varphi(\theta+\alpha),\ldots\varphi(\theta+2n\alpha)\]
qui ne change pas de valeur en mettant \(\theta+\alpha\) au lieu de \(\theta\), pourra être exprimée par:
\[p\pm q\sqrt{\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\omega}{2}}\right)^2\right]\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\varpi i}{2}}\right)^2\right]},\]
où \(p\) et \(q\) sont des fonctions rationnelles de \(\varphi_1\theta\).

Soit \(\psi\theta\) la fonction dont il s'agit et qui soit telle que
\[\psi(\theta+\alpha)=\psi\theta.\tag{8}\] \NFolio{II}{246}Comme on a, en vertu de la formule (10) tome II, p. 105,
\[\varphi(\theta+\nu\alpha)=\frac{\varphi\theta.f\nu\alpha.F\nu\alpha+\varphi\nu\alpha.f\theta.F\theta}{1+e^2c^2\varphi^2\theta.\varphi^2\nu\alpha},\tag{9}\]
on voit que \(\psi\theta\) pourra s'exprimer rationnellement en \(\varphi\theta\) et \(f\theta.F\theta\); or on a
\[(f\theta.F\theta)^2=(1-c^2\varphi^2\theta)(1+e^2\varphi^2\theta),\]
donc \(\psi\theta\) pourra être mise sous la forme
\[\psi\theta=\psi_1\theta+\psi_2\theta.f\theta.F\theta,\tag{10}\]
où \(\psi_1\theta\) et \(\psi_2\theta\) sont des fonctions rationnelles de \(\varphi\theta\).

Mettons maintenant, dans la fonction \(\psi\theta\), \(-\alpha\) au lieu de \(\alpha\), et désignons par \({}'\psi\theta\) la valeur correspondante de \(\psi\theta\), il suit de l'équation (9) qu'on aura la valeur de \({}'\psi\theta\) en changeant, dans l'expression de \(\psi\theta\), le signe du radical \(f\theta.F\theta\). Donc
\[{}'\psi\theta=\psi_1\theta-\psi_2\theta.f\theta.F\theta.\tag{11}\]
Il est clair de même que la fonction \({}'\psi\theta\) ne change pas de valeur en mettant \(\theta+\alpha\) au lieu de \(\theta\), de sorte que
\[{}'\psi(\theta+\alpha)={}'\psi\theta.\tag{12}\]
Les équations (10), (11) donneront
\[\left\{\begin{aligned}\psi_1\theta&=\frac{1}{2}(\psi\theta+{}'\psi\theta),\\\psi_2\theta.f\theta.F\theta&=\frac{1}{2}(\psi\theta-{}'\psi\theta),\end{aligned}\right.\tag{13}\]
Considérons d'abord la fonction \(\psi_1\theta\). En vertu des équations (8), (12) on aura \(\psi_1(\theta+\alpha)=\psi_1\theta\); donc en mettant au lieu de \(\theta\) successivement \(\theta+\alpha\), \(\theta+2\alpha\), \(\ldots\),
\[\psi_1\theta=\psi_1(\theta+\alpha)=\psi_1(\theta+2\alpha)=\cdots=\psi_1(\theta+2n\alpha),\]
d'où l'on déduit
\[\psi_1\theta=\frac{1}{2n+1}\left\{\psi_1\theta+\psi_1(\theta+\alpha)+\psi_1(\theta+2\alpha)+\cdots+\psi_1(\theta+2n\alpha)\right\}.\]
Maintenant \(\psi_1\theta\) est une fonction rationnelle de \(\varphi\theta\), donc le second membre de cette équation est une fonction rationnelle et symétrique, donc en vertu d'un théorème connu d'algèbre on pourra exprimer \(\psi_1\theta\) rationnellement par les coefficiens de l'équation (7), c'est-à-dire que \(\psi_1\theta\) sera une fonction rationnelle de \(\varphi_1\theta\).

En prenant le carré de la fonction \(\psi_2\theta.f\theta.F\theta\), on aura une fonction \NFolio{II}{247}rationnelle de \(\varphi\theta\) qui ne change pas de valeur en mettant \(\theta+\alpha\) au lieu de \(\theta\), donc \((\psi_2\theta.f\theta.F\theta)^2\) pourra, de même que \(\psi_1\theta\), s'exprimer rationnellement en \(\varphi_1\theta\). On voit donc qu'on pourra faire
\[\psi\theta=p\pm\sqrt{q'},\]
où \(p\) et \(q'\) sont des fonctions rationnelles de \(\varphi_1\theta\).

Or on peut extraire en partie la racine carrée de la fonction \(q'\). Soit
\[\begin{aligned}\chi\theta=(\varphi\theta)^2\varphi(\theta+\alpha)+[\varphi(\theta+\alpha)]^2\varphi(\theta+2\alpha)+[\varphi(\theta+2\alpha)]^2\varphi(\theta+3\alpha)+\cdots\\\cdots+[\varphi(\theta+(2n-1)\alpha)]^2\varphi(\theta+2n\alpha)+[\varphi(\theta+2n\alpha)]^2\varphi\theta,\end{aligned}\]
et désignons par \({}'\chi\theta\) la valeur de \(\chi\theta\) qui provient du changement de \(\alpha\) en \(-\alpha\); on aura selon ce qui précède
\[\begin{aligned}\chi\theta&=\chi_1\theta+\chi_2\theta.f\theta.F\theta,\\{}'\chi\theta&=\chi_1\theta-\chi_2\theta.f\theta.F\theta,\end{aligned}\]
où \(\chi_1\theta\) et \(\chi_2\theta\) sont des fonctions rationnelles de \(\varphi\theta\).

On en tire:
\[\frac{1}{2}(\chi\theta-{}'\chi\theta)=\chi_2\theta.f\theta.F\theta=\pm\sqrt{r},\tag{14}\]
où \(r\) sera une fonction rationnelle de \(\varphi_1\theta\). Connaissant \(\sqrt{r}\), on pourra trouver \(\sqrt{q'}\) comme il suit.

Les équations (13), (14) donneront
\[\frac{\psi\theta-{}'\psi\theta}{\chi\theta-{}'\chi\theta}=\frac{\psi_2\theta}{\chi_2\theta}=\pi\theta,\]
où \(\pi\theta\) est une fonction rationnelle de \(\varphi\theta\), qui reste la même en changeant \(\theta\) en \(\theta+\alpha\); donc on pourra exprimer \(\pi\theta\) rationnellement en \(\varphi_1\theta\). On aura donc
\[\psi\theta-{}'\psi\theta=q(\chi\theta-{}'\chi\theta),\]
où \(q\) est une fonction rationnelle de \(\varphi_1\theta\). Donc en vertu de l'équation (14)
\[\frac{1}{2}(\psi\theta-{}'\psi\theta)=\pm q\sqrt{r},\]
et par suite
\[\psi\theta=p\pm q\sqrt{r}.\]
La fonction \(r\), qui aura la même valeur quelle que soit la forme de la fonction \(\psi\theta\), peut être trouvée de la manière suivante:

D'abord je dis que \(r\) doit être une fonction entière de \(\varphi_1\theta\). En effet, si l'on avait \(r=\frac{r''}{r'}\), où \(r''\) et \(r'\) sont des fonctions entières de \(\varphi_1\theta\), \(r'\) aurait \NFolio{II}{248}un facteur \(\varphi_1\theta-\varphi_1\delta\), où \(\varphi_1\delta\) n'est pas infini. Or si \(r'\) est divisible par \(\varphi_1\theta-\varphi_1\delta\), la fonction \(r\) sera infinie pour \(\theta=\delta\); c'est-à-dire on aura en vertu de l'équation (14)
\[\chi\delta-{}'\chi\delta=\frac{1}{0};\]
mais l'expression de \(\chi\theta\) nous montre que cette équation ne saura avoir lieu, à moins qu'une quantité de la forme \(\varphi(\delta\pm\nu\alpha)\) ne soit infinie. Or, en vertu de l'équation (3), cela donnerait \(\varphi_1\delta=\frac{1}{0}\), ce qui est impossible. Donc nous concluons que \(r\) doit être une fonction entière de \(\varphi_1\theta\).

Cela posé, soit \(\varphi\theta=x\), et concevons qu'on développe les fonctions \(\varphi_1\theta\) et \(\chi\theta\), \({}'\chi\theta\) suivant les puissances descendantes de \(x\), il est clair par les expressions de ces fonctions qu'on aura
\[\varphi_1\theta=ax+\varepsilon,\quad\chi\theta-{}'\chi\theta=Ax^2+\varepsilon',\]
où \(a\) et \(A\) sont constans, et où \(\varepsilon\) et \(\varepsilon'\) ne contiendront que des puissances respectivement inférieures à \(x\) et \(x^2\). En supposant donc que \(r\) soit du degré \(\nu\) par rapport à \(\varphi_1\theta\), on aura en vertu de l'equation\Sic{M0478} (14)
\[\begin{gathered}r=\frac{1}{4}(\chi\theta-{}'\chi\theta)^2,\\a'.x^\nu+\cdots=\frac{1}{4}A^2.x^4+\cdots;\end{gathered}\]
donc \(\nu=4\), et par conséquent \(r\) sera du quatrième degré. Maintenant l'équation (14) fait voir que la fonction \(r\) s'évanouira en attribuant à \(\theta\) une quelconque des quatres\Sic{M0479} valeurs: \(\frac{\omega}{2}\), \(-\frac{\omega}{2}\), \(\frac{\varpi}{2}i\), \(-\frac{\varpi}{2}i\). En effet on a \(f\left(\pm\frac{\omega}{2}\right)=0\), et \(F\left(\pm\frac{\varpi}{2}i\right)=0\). En remarquant donc que \(\varphi_1\left(-\frac{\omega}{2}\right)=-\varphi_1\left(\frac{\omega}{2}\right)\), \(\varphi_1\left(-\frac{\varpi}{2}i\right)=-\varphi_1\left(\frac{\varpi}{2}i\right)\), on voit que \(r\) sera divisible par la fonction
\[\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\omega}{2}}\right)^2\right]\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\varpi}{2}i}\right)^2\right],\]
car \(\varphi_1\frac{\varpi}{2}i\) est différent de \(\varphi_1\frac{\omega}{2}\). Puisque donc \(r\) est du quatrième degré, on aura
\[r=C\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\omega}{2}}\right)^2\right]\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\varpi}{2}i}\right)^2\right],\]
où \(C\) est une constante. Ainsi notre théorème est démontré.

\NFolio{II}{249}Dans le cas où \(\psi\theta\) est une fonction entière des quantités \(\varphi\theta\), \(\varphi(\theta+\alpha)\), \(\varphi(\theta+2\alpha)\), \(\ldots\) \(\varphi(\theta+2n\alpha)\), \(p\) et \(q\) seront de même des fonctions entières de \(\varphi_1\theta\). En effet c'est ce qu'on pourra démontrer entièrement de la \Sic{M0482}manière que pour la fonction \(r\). De même, si l'on désigne par \(\nu\) l'exposant qui affecte la puissance la plus élevée des quantités \(\varphi\theta\), \(\varphi(\theta+\alpha)\), \(\ldots\) dans la fonction \(\psi\theta\), on verra, en développant suivant les puissances descendantes de \(\varphi\theta\), que les fonctions \(p\) et \(q\) seront respectivement tout au plus du degré \(\nu\) et \(\nu-2\) par rapport à \(\varphi_1\theta\). On aura donc ce théorème:

Une fonction quelconque entière \(P\) des quantités
\[\varphi\theta,\quad\varphi(\theta+\alpha),\ldots\varphi(\theta+2n\alpha),\]
qui ne change pas de valeur en mettant \(\theta+\alpha\) au lieu de \(\theta\), pourra être exprimée par
\[P=p\pm q\sqrt{\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\omega}{2}}\right)^2\right]\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\varpi}{2}i}\right)^2\right]},\]
où \(p\) et \(q\) sont des fonctions entières de \(\varphi_1\theta\), la première du degré \(\nu\) et la seconde du degré \(\nu-2\), en supposant que \(P\) soit du degré \(\nu\) par rapport à une des quantités
\[\varphi\theta,\quad\varphi(\theta+\alpha),\ldots\varphi(\theta+2n\alpha).\]

Si l'on suppose \(\nu=1\), \(q\) sera égal à zéro. Dans ce cas \(P\) sera donc une fonction entière de la forme
\[P=A+B.\varphi_1\theta,\]
où \(A\) et \(B\) sont des constantes. On aura la valeur de \(A\) en faisant \(\theta=0\), et celle de \(B\) en faisant \(\varphi\theta=\frac{1}{0}\) après avoir divisé par \(\varphi\theta\).

Soit par exemple
\[P=\pi(\theta)+\pi(\theta+\alpha)+\pi(\theta+2\alpha)+\cdots+\pi(\theta+2n\alpha),\]
où
\[\pi\theta=\varphi\theta.\varphi(\theta+\nu_1\alpha).\varphi(\theta+\nu_2\alpha)\ldots\varphi(\theta+\nu_\omega\alpha),\]
où \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_\omega\) sont des nombres entiers inégaux et moindres que \(2n+1\). En faisant \(\theta=0\), on aura
\[A=\pi(\alpha)+\pi(2\alpha)+\cdots+\pi(2n\alpha).\]
On trouvera la valeur de \(B\) en différentiant et faisant ensuite \(\theta=0\), savoir
\[B=\frac{dP}{d\theta}\quad\text{pour}\quad\theta=0.\] \NFolio{II}{250}Il est à remarquer que l'une des quantités \(A\) et \(B\) est toujours égale à zéro, savoir on aura \(B=0\), si \(\omega\) est un nombre impair, et \(A=0\), si \(\omega\) est un nombre pair. Ainsi par exemple si \(\omega=0\),
\[\varphi\theta+\varphi(\theta+\alpha)+\varphi(\theta+2\alpha)+\cdots+\varphi(\theta+2n\alpha)=B.\varphi_1\theta,\]
et si \(\omega=1\), \(\nu_1=1\),
\[\begin{aligned}\varphi\theta.\varphi(\theta+\alpha)+\varphi(\theta+\alpha).\varphi(\theta+2\alpha)+\cdots+\varphi(\theta+2n\alpha)\varphi\theta\\=\varphi\alpha.\varphi2\alpha+\varphi2\alpha.\varphi3\alpha+\cdots+\varphi(2n-1)\alpha.\varphi2n\alpha.\end{aligned}\]

\ShortRule
\Head{II.}
On pourra encore trouver d'autres relations entre les quantités de la forme \(\varphi\left(\frac{m\omega+m'\varpi i}{2n+1}\right)\) à l'aide de la formule
\[\psi\theta.\psi_1\theta=A(y^2-f^2).\]
En effet, en y mettant pour \(y\) et \(f\) leurs valeurs \(\varphi_1(a\theta)\) et \(\varphi_1\left(\frac{m\varpi_1i}{2n+1}\right)=\varphi_1\left(\frac{m\varpi i}{2n+1}a\right)\), il viendra:
\[\psi\theta.\psi_1\theta=A\left\{\varphi_1^2(a\theta)-\varphi_1^2\left(a\frac{m\varpi i}{2n+1}\right)\right\},\]
d'où l'on tire, en faisant \(\theta=\frac{m\varpi i}{2n+1}\),
\[\psi\frac{m\varpi i}{2n+1}\cdot\psi_1\frac{m\varpi i}{2n+1}=0,\]
c'est-à-dire:
\[0=\varphi\left(\frac{m\varpi i}{2n+1}\right)+\delta^\mu\varphi\left(\frac{m\varpi i}{2n+1}+\alpha\right)+\delta^{2\mu}\varphi\left(\frac{m\varpi i}{2n+1}+2\alpha\right)+\cdots+\delta^{2n\mu}\varphi\left(\frac{m\varpi i}{2n+1}+2n\alpha\right),\]
en déterminant convenablement le nombre entier \(m\).

En faisant pour abréger \(\frac{m\varpi i}{2n+1}=\theta i\), on pourra écrire la formule précédente comme il suit:
\[\begin{gathered}0=\varphi(\theta i)+\delta^{n\mu}\varphi\left(\frac{\alpha}{2}-\theta i\right)-\delta^{-n\mu}\varphi\left(\frac{\alpha}{2}+\theta i\right)-\delta^{2n\mu}\varphi(\alpha-\theta i)+\delta^{-2n\mu}\varphi(\alpha+\theta i)+\cdots\\\Dots\end{gathered}\]

\NFolio{II}{251}Si l'on fait \(n\mu=t(2n+1)+\nu\), on a
\[\begin{gathered}\delta^{n\mu}=\delta^\nu;\quad\varphi\left(k\frac{\alpha}{2}\pm\frac{2n^2\mu}{2n+1}\varpi i\right)=\varphi\left(k\frac{\alpha}{2}\pm2nt\varpi i\pm\frac{2n\nu}{2n+1}\varpi i\right)\\=\varphi\left(k\frac{\alpha}{2}\pm\frac{2n\nu}{2n+1}\varpi i\right)=\varphi\left(k\frac{\alpha}{2}\pm\nu\varpi i\mp\frac{\nu\varpi i}{2n+1}\right)=(-1)^\nu\varphi\left(k\frac{\alpha}{2}\mp\frac{\nu\varpi i}{2n+1}\right);\end{gathered}\]
donc en substituant,
\[\begin{gathered}0=\Sic{XII_251a}\varphi\left(\frac{\nu\varpi i}{2n+1}\right)+\delta^\nu\varphi\left(\frac{\omega+\nu\varpi i}{2n+1}\right)-\delta^{-\nu}\varphi\left(\frac{\omega-\nu\varpi i}{2n+1}\right)-\delta^{2\nu}\varphi\left(\frac{2\omega+\nu\varpi i}{2n+1}\right)+\delta^{-2\nu}\varphi\left(\frac{2\omega-\nu\varpi i}{2n+1}\right)\\+\cdots+(-1)^{n+1}\left\{\delta^{n\nu}\varphi\left(\frac{n\omega+\nu\varpi i}{2n+1}\right)-\delta^{-n\nu}\varphi\left(\frac{n\omega-\nu\varpi i}{2n+1}\right)\right\},\end{gathered}\]
où \(\nu\) peut être un nombre entier quelconque.

En changeant \(c\) en \(e\), et \(e\) en \(c\), on en déduira cette autre formule:
\[\begin{gathered}0=\Sic{XII_251b}\varphi\left(\frac{\nu\omega}{2n+1}\right)+\delta^\nu\varphi\left(\frac{\nu\omega-\varpi i}{2n+1}\right)+\delta^{-\nu}\varphi\left(\frac{\nu\omega+\varpi i}{2n+1}\right)-\delta^{2\nu}\varphi\left(\frac{\nu\omega-2\varpi i}{2n+1}\right)-\delta^{-2\nu}\varphi\left(\frac{\nu\omega+2\varpi i}{2n+1}\right)\\+\cdots+(-1)^{\nu\Sic{M0484}+1}\left\{\delta^{n\nu}\varphi\left(\frac{\nu\omega-n\varpi i}{2n+1}\right)+\delta^{-n\nu}\varphi\left(\frac{\nu\omega+n\varpi i}{2n+1}\right)\right\}.\end{gathered}\]

Si l'on fait par exemple \(n=1=\nu\), on aura
\[\Dots\]

\ShortRule
\Head{III.}
Nous avons parlé ci-dessus d'une manière particulière de déterminer les fonctions entières \(p\) et \(q\) dans la formule\quad. Nous allons l'exposer dans ce qui va suivre.

Si l'on fait, pour abréger, \(f(2n+1)\theta.F(2n+1)\theta=r\), on aura
\[(\psi\theta)^{2n+1}=p+qr,\]
et de là, en mettant \(\omega-\theta\) au lieu de \(\theta\),
\[[\psi(\omega-\theta)]^{2n+1}=p-qr,\]
par conséquent en multipliant,
\[[\psi\theta.\psi(\omega-\theta)]^{2n+1}=p^2-q^2.r^2.\] \NFolio{II}{252}Maintenant on a \(\psi(\theta+\alpha)=\delta^{-k}.\psi\theta\), donc en mettant \(\omega-\alpha-\theta\) au lieu de \(\theta\), \(\psi(\omega-\theta)=\delta^{-k}.\psi\left(\omega-(\theta+\alpha)\right)\), d'où \(\psi\left(\omega-(\theta+\alpha)\right)=\delta^k\psi(\omega-\theta)\), et par suite
\[\psi(\theta+\alpha).\psi\left(\omega-(\theta+\alpha)\right)=\psi\theta.\psi(\omega-\theta).\]
De la même manière on a
\[\psi(\theta+\beta).\psi\left(\omega-(\theta+\beta)\right)=\psi\theta.\psi(\omega-\theta).\]
La fonction \(\psi\theta.\psi(\omega-\theta)\), qui est, comme il est aisé de voir, une fonction entière des racines de l'équation\quad, a donc la propriété de ne pas changer de valeur par le changement de \(\theta\) en \(\theta+\alpha\) ou en \(\theta+\beta\). Par conséquent on aura, en vertu du théorème 1\textsuperscript{er},
\[\psi\theta.\psi(\omega-\theta)=v+v'.f(2n+1)\theta.F(2n+1)\theta,\]
où \(v\) et \(v'\) sont des fonctions entières de \(\varphi(2n+1)\theta\), la première du degré 2, et la seconde du degré zéro. \(v'\) est donc constante, et \(v\) de la forme \(A+B\varphi(2n+1)\theta+C[\varphi(2n+1)\theta]^2\). En changeant \(\theta\) en \(\omega-\theta\), on a
\[\psi(\omega-\theta).\psi\theta=v-v'.f(2n+1)\theta.F(2n+1)\theta,\]
donc \(v'=0\). On a encore \(\psi(\omega+\theta)=-\psi\theta\), et \(\psi(-\theta)=-\psi(\omega-\theta)\), donc \(v\) doit rester le même en changeant \(\theta\) en \(-\theta\). Par conséquent on aura \(B=0\), et
\[\psi\theta.\psi(\omega-\theta)=C\{[\varphi(2n+1)\theta]^2-f^2\},\]
\(C\) et \(f\) étant deux constantes.

Cela posé, l'équation\quad donne celle-ci:
\[p^2-q^2r\Sic{M0486}=C^{2n+1}\{[\varphi(2n+1)\theta]^2-f^2\}^{2n+1}.\]
Les fonctions entières \(p\) et \(q\) doivent donc être telles, qu'elles satisfassent à cette équation pour une valeur quelconque de \(\varphi(2n+1)\theta\). Or cette condition suffira pour les déterminer, si l'on connaît seulement la valeur de \(C\). Celle-ci se trouve en faisant, dans l'équation\quad, \(\varphi\theta=\frac{1}{0}\) après avoir divisé les deux membres par \((\varphi\theta)^2\). On obtiendra alors, en remarquant que
\[\begin{gathered}\frac{\psi\theta}{\varphi\theta}=1=\frac{\psi(\omega-\theta)}{\varphi\theta},\quad\text{et}\quad\frac{\varphi(2n+1)\theta}{\varphi\theta}=\frac{1}{2n+1},\\C=(2n+1)^2.\end{gathered}\]
Connaissant \(C\), on aura \(f\) en faisant \(\theta=0\), savoir
\[\psi0.\psi\omega=-Cf^2=-(2n+1)^2f^2.\] \NFolio{II}{253}Maintenant il est clair par la formule\quad que
\[\psi0=-\psi\omega=\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\varphi(m\alpha+\mu\beta).\delta^{mk+\mu k'},\]
donc, en substituant et extrayant la racine carrée,
\[f=\frac{1}{2n+1}\cdot\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\varphi(m\alpha+\mu\beta).\delta^{mk+\mu k'}.\]
Cela posé, reprenons l'équation\quad; en y faisant \(\varphi(2n+1)\theta=y\), on aura
\[\begin{aligned}p&=a_0y+a_1y^3+a_2y^5+\cdots+a_ny^{2n+1},\\q&=b_0+b_1y^2+b_2y^4+\cdots+b_{n-1}y^{2n-2},\\r\Sic{XII_253a}&=(1-c^2y^2)(1+e^2y^2),\end{aligned}\]
donc
\[\begin{gathered}(a_0y+a_1y^3+\cdots+a_ny^{2n+1})^2-(b_0+b_1y^2+\cdots+b_{n-1}y^{2n-2})^2(1-c^2y^2)(1+e^2y^2)\\=(2n+1)^2\Sic{XII_253b}(y^2-f^2)^{2n+1}.\end{gathered}\]

\PaperStart{II-20}{2}{II. Lettres à Holmboe}{1}
\NFolio{II}{254}\PaperNo{XX.}
\PaperTitle{EXTRAITS DE QUELQUES LETTRES A HOLMBOE.}
\ShortRule
\Right{Copenhague, l'an \(\sqrt[3]{6064321219}\)\Fn{Le 3 août 1823.}}
\Right{(en comptant la fraction décimale.)}
Le petit mémoire qui, comme tu te le rappelles, traite des fonctions inverses de transcendantes elliptiques, et dans lequel j'avais prouvé une chose impossible, j'ai prié M. \emph{Degen} de le parcourir; mais il ne pouvait trouver de vice de conclusion ni comprendre où était la faute. Du diable si je sais comment m'en tirer.\Nor{1}

J'ai cherché à démontrer l'impossibilité de l'équation
\[a^n=b^n+c^n\]
en nombres entiers, lorsque \(n\) est plus grand que 2, mais je ne suis parvenu qu'aux théorèmes suivans qui sont assez curieux.

\Head{\emph{Théorème} I.}
L'équation \(a^n=b^n+c^n\), où \(n\) est un nombre premier, est impossible, lorsqu'une ou plusieurs des quantités \(a\), \(b\), \(c\), \(a+b\), \(a+c\), \(b-c\), \(\sqrt[m]{a}\), \(\sqrt[m]{b}\), \(\sqrt[m]{c}\) sont des nombres premiers.

\NFolio{II}{255}\Head{\emph{Théorème} II.}
Si l'on a
\[a^n=b^n+c^n,\]
chacune des quantités \(a\), \(b\), \(c\) sera toujours résoluble en deux facteurs, premiers entre eux, de telle sorte qu'en posant \(a=\alpha.a'\), \(b=\beta.b'\), \(c=\gamma.c'\), l'un des 5 cas suivans aura lieu:
\[\begin{array}{llll}\text{1.}&a=\frac{a'^n+b'^n+c'^n}{2},&b=\frac{a'^n+b'^n-c'^n}{2},&c=\frac{a'^n+c'^n-b'^n}{2}.\\\text{2.}&a=\frac{n^{n-1}a'^n+b'^n+c'^n}{2},&b=\frac{n^{n-1}a'^n+b'^n-c'^n}{2},&c=\frac{n^{n-1}a'^n+c'^n-b'^n}{2}.\\\text{3.}&a=\frac{a'^n+n^{n-1}b'^n+c'^n}{2},&b=\frac{a'^n+n^{n-1}b'^n-c'^n}{2},&c=\frac{a'^n+c'^n-n^{n-1}b'^n}{2}.\\\text{4.}&a=\frac{n^{n-1}(a'^n+b'^n)+c'^n}{2},&b=\frac{n^{n-1}(a'^n+b'^n)-c'^n}{2},&c=\frac{n^{n-1}(a'^n-b'^n)+c'^n}{2}.\\\text{5.}&a=\frac{a'^n+n^{n-1}(b'^n+c'^n)}{2},&b=\frac{a'^n+n^{n-1}(b'^n-c'^n)}{2},&c=\frac{a'^n-n^{n-1}(b'^n-c'^n)}{2}.\end{array}\]

\Head{\emph{Théorème} III.}
Pour que l'équation \(a^n=b^n+c^n\) soit possible, il faut que \(a\) ait une des trois formes suivantes:
\[\begin{array}{ll}\text{1.}&a=\frac{x^n+y^n+z^n}{2},\\\text{2.}&a=\frac{x^n+y^n+n^{n-1}z^n}{2},\\\text{3.}&a=\frac{x^n+n^{n-1}(y^n+z^n)}{2},\end{array}\]
\(x\), \(y\) et \(z\) n'ayant pas de facteurs communs.

\Head{\emph{Théorème} IV.}
La quantité \(a\) ne peut être moindre que \(\frac{9^n+5^n+4^n}{2}\), et la plus petite des quantités \(a\), \(b\), \(c\) ne peut être moindre que \(\frac{9^n-5^n+4^n}{2}\).

\NFolio{II}{256}\Right{Le 16 janvier 1826.}
Depuis mon arrivée à Berlin je me suis aussi occupé de la solution du problème général suivant: \emph{Trouver toutes les équations qui sont résolubles algébriquement.} Je ne l'ai pas encore achevée, mais autant que j'en puis juger, j'y réussirai. Tant que le degré de l'équation est un nombre premier, la difficulté n'est pas si grande, mais lorsque ce nombre est composé, le diable s'en mêle.\Nor{2} J'ai fait application aux équations du cinquième degré, et je suis heureusement parvenu à résoudre le problème dans ce cas. J'ai trouvé un grand nombre d'équations résolubles, outre celles qui sont connues jusqu'à présent. Lorsque j'aurai terminé le mémoire ainsi que je l'espère, je me flatte qu'il sera bon. Il sera général, et on y trouvera de la méthode, ce qui me semble le plus essentiel.

Un autre problème qui m'occupe beaucoup, c'est la sommation de la série
\[\cos mx+m\cos(m-2)x+\frac{m(m-1)}{2}\cos(m-4)x+\cdots\]
Lorsque \(m\) est un nombre entier positif, la somme de cette série est, comme tu sais, \((2\cos x)^m\), mais lorsque \(m\) n'est pas un nombre entier, cela n'a plus lieu, à moins que \(x\) ne soit moindre que \(\frac{\pi}{2}\). Il n'y a pas de problème qui ait plus occupé les mathématiciens, dans les derniers temps, que celui-là. \emph{Poisson}, \emph{Poinsot}, \emph{Plana}, \emph{Crelle} et une foule d'autres ont cherché à le résoudre, et \emph{Poinsot} est le premier qui ait trouvé une somme juste, mais son raisonnement est tout faux, et personne n'en est encore venu à bout. J'ai été assez heureux pour la démontrer rigoureusement.

J'ai trouvé
\[\begin{aligned}&\cos mx+m\cos(m-2)x+\cdots=(2+2\cos2x)^{\frac{m}{2}}\cos mk\pi\\&\sin mx+m\sin(m-2)x+\cdots=(2+2\cos2x)^{\frac{m}{2}}\sin mk\pi.\end{aligned}\]
\(m\) est une quantité comprise entre les limites \(-1\) et \(+\infty\), \(k\) est un entier, et \(x\) une quantité comprise entre les limites \((k-\frac{1}{2})\pi\) et \((k+\frac{1}{2})\pi\). Lorsque \(m\) est compris entre \(-1\) et \(-\infty\), les deux séries sont divergentes, et par conséquent elles n'ont pas de somme. Les séries divergentes sont en général quelque chose de bien fatal, et c'est une honte qu'on ose y fonder aucune \NFolio{II}{257}démonstration.\Nor{3} On peut démontrer tout ce qu'on veut en les employant, et ce sont elles qui ont fait tant de malheurs et qui ont enfanté tant de paradoxes. Peut-on imaginer rien de plus horrible que de débiter
\[0=1-2^n+3^n-4^n+\text{etc.},\]
\(n\) étant un nombre entier positif?\Nor{4} Enfin mes yeux se sont dessillés d'une manière frappante, car à l'exception des cas les plus simples, par exemple les séries géométriques, il ne se trouve dans les mathématiques presque aucune série infinie dont la somme soit déterminée d'une manière rigoureuse, c'est-à-dire que la partie la plus essentielle des mathématiques est sans fondement. Pour la plus grande partie les résultats sont justes, il est vrai, mais c'est là une chose bien étrange. Je m'occupe à en chercher la raison, problème très intéressant. Je crois que tu ne pourras me proposer qu'un très petit nombre de théorèmes contenant des séries infinies, à la démonstration desquels je ne puisse faire des objections bien fondées. Fais cela, et je te répondrai. La formule binôme elle-même n'est pas encore rigoureusement démontrée. J'ai trouvé qu'on a
\[(1+x)^m=1+mx+\frac{m(m-1)}{2}x^2+\cdots\]
pour toutes les valeurs de \(m\), lorsque \(x\) est moindre que l'unité. Lorsque \(x\) est égal à \(+1\), la même formule a lieu, mais seulement si \(m\) est plus grand que \(-1\), et lorsque \(x\) est égal à \(-1\), la formule n'a lieu que pour des valeurs positives de \(m\). Pour toutes les autres valeurs de \(x\) et de \(m\), la série \(1+mx+\text{etc.}\) est divergente. Le théorème de \emph{Taylor}, base de tout le calcul infinitésimal, n'est pas mieux fondé. Je n'en ai trouvé qu'une seule démonstration rigoureuse, et celle-ci est de M. \emph{Cauchy} dans son \emph{Résumé des leçons sur le calcul infinitésimal}, où il a démontré qu'on aura
\[\varphi(x+\alpha)=\varphi x+\alpha\varphi'x+\frac{\alpha^2}{2}\varphi''x+\cdots\]
tant que la série est convergente; mais on l'emploie sans façon dans tous les cas. Pour montrer par un exemple général (\emph{sit venia verbo}) comme on raisonne mal, et combien il faut être sur ses gardes, je choisirai le suivant. Soit
\[a_0+a_1+a_2+a_3+\text{etc.}\]
une série infinie quelconque, tu sais qu'une manière très ordinaire pour en trouver la somme c'est de chercher la somme de celle-ci: \NFolio{II}{258}\[a_0+a_1x+a_2x^2+\cdots\]
et faire ensuite \(x=1\) dans le résultat. Cela est bien juste, mais il me semble qu'on ne doit pas l'admettre sans démonstration; car quoiqu'on ait démontré que
\[\varphi x=a_0+a_1x+a_2x^2+\cdots\]
pour toutes les valeurs de \(x\) qui sont inférieures à l'unité, il ne s'ensuit pas que la même chose ait lieu pour \(x\) égal à 1. Il serait bien possible que la série \(a_0+a_1x+a_2x^2+\cdots\) s'approchât d'une quantité toute différente de \(a_0+a_1+a_2+\cdots\), lorsque \(x\) s'approche indéfiniment de l'unité. C'est ce qui est clair dans le cas général où la série est divergente; car alors elle n'a pas de somme. J'ai démontré que ce procédé est juste lorsque la série est convergente. L'exemple suivant montre comme on peut se tromper. On peut démontrer rigoureusement qu'on aura pour toutes les valeurs de \(x\) inférieures à \(\pi\)
\[\frac{x}{2}=\sin x-\frac{1}{2}\sin2x+\frac{1}{3}\sin3x-\text{etc.}\]
Il semble qu'on en pourrait conclure que la même formule aurait lieu pour \(x=\pi\); mais cela donnerait
\[\frac{\pi}{2}=\sin\pi-\frac{1}{2}\sin2\pi+\frac{1}{3}\sin3\pi-\text{etc.}=0,\]
résultat absurde. On peut trouver une infinité d'exemples pareils.

La théorie des séries infinies en général est jusqu'à présent très mal fondée. On applique aux séries infinies toutes les opérations, comme si elles étaient finies; mais cela est-il bien permis? je crois que non. Où est-il démontré qu'on obtient la différentielle d'une série infinie en prenant la différentielle de chaque terme? Rien n'est plus facile que de donner des exemples où cela n'est pas juste; par exemple
\[\frac{x}{2}=\sin x-\frac{1}{2}\sin2x+\frac{1}{3}\sin3x-\text{etc.}\]
En différentiant on obtient
\[\frac{1}{2}=\cos x-\cos2x+\cos3x-\text{etc.},\]
résultat tout faux, car cette série est divergente.

La même chose a lieu par rapport à la multiplication et à la division des séries infinies. J'ai commencé à examiner les règles les plus importantes qui (à présent) sont ordinairement approuvées à cet égard, et à montrer en quels cas elles sont justes ou non. Cela va assez bien et m'intéresse infiniment.

\ShortRule
\NFolio{II}{259}\Right{Paris, le 24 octobre 1826.}
Comme il me tarde d'avoir de tes nouvelles! tu ne saurais t'en faire idée. Ainsi donc ne va pas me tromper dans mon attente, fais-moi parvenir quelques lignes consolatrices dans l'isolement où je me trouve; car, à te dire vrai, cette capitale la plus bruyante du continent me fait pour le moment l'effet d'un désert. Je ne connais presque personne; c'est que pendant la belle saison tout le monde est à la campagne; ainsi ce monde n'est pas visible. Jusqu'à présent je n'ai fait connaissance qu'avec MM. \emph{Legendre}, \emph{Cauchy} et \emph{Hachette}, et quelques mathématiciens moins célèbres quoique fort habiles: M. \emph{Saigey}, rédacteur du Bulletin des Sciences, et M. \emph{Lejeune-Dirichlet}, Prussien qui vint me voir l'autre jour me croyant son compatriote. C'est un mathématicien d'une grande pénétration. Il a prouvé avec M. \emph{Legendre} l'impossibilité de résoudre en nombres entiers l'équation \(x^5+y^5=z^5\), et d'autres fort belles choses. \emph{Legendre} est d'une complaisance extrême, mais malheureusement fort vieux.\Nor{5} \emph{Cauchy} est fou, et avec lui il n'y a pas moyen de s'entendre, bien que pour le moment il soit celui qui sait comment les mathématiques doivent être traitées. Ce qu'il fait est excellent, mais très brouillé. D'abord je n'y compris presque rien; maintenant j'y vois plus clair. Il fait publier une série de mémoires sous titre d'\emph{Exercices de mathématiques}. Je les achète et les lis assidûment. Il en a paru 9 livraisons depuis le commencement de cette année.\Nor{6} \emph{Cauchy} est à présent le seul qui s'occupe des mathématiques pures. \emph{Poisson}, \emph{Fourier}, \emph{Ampère} etc. s'occupent exclusivement du magnétisme et d'autres sujets physiques. M. \emph{Laplace} n'écrit plus rien, je pense. Son dernier ouvrage fut un supplément à sa \emph{Théorie des probabilités}. Je l'ai souvent vu à l'Institut. C'est un petit homme très gaillard. \emph{Poisson} est un petit monsieur; il sait se comporter avec beaucoup de dignité; M. \emph{Fourier} de même. \emph{Lacroix} est bien vieux.\Nor{7} M. \emph{Hachette} va me présenter à plusieurs de ces messieurs.

Les Français sont beaucoup plus réservés avec les étrangers que les Allemands. Il est fort difficile de gagner leur intimité, et je n'ose pousser mes prétensions jusque-là; enfin tout commençant a bien de la peine à se \NFolio{II}{260}faire remarquer ici. Je viens de finir un grand traité sur une certaine classe de fonctions transcendantes pour le présenter à l'Institut, ce qui aura lieu lundi prochain. Je l'ai montré à M. \emph{Cauchy}, mais il daigna à peine y jeter les yeux. Et j'ose dire, sans me vanter, que c'est un bon travail. Je suis curieux d'entendre l'opinion de l'Institut là-dessus. Je ne manquerai pas de t'en faire part. J'ai écrit plusieurs autres mémoires surtout pour le journal de M. \emph{Crelle}, dont 3 livraisons ont paru; de même pour les Annales de M. \emph{Gergonne}. Un extrait de mon mémoire sur l'impossibilité de résoudre les équations algébriques a été inséré dans le bulletin de M. \emph{Férussac}. Je l'ai fait moi-même. J'ai fait et je ferai d'autres articles pour ce bulletin. C'est un travail bien ennuyeux\Nor{8} quand on n'a pas écrit le traité soi-même, mais enfin, c'est pour M. \emph{Crelle}, l'homme le plus honnête du monde. J'entretiens avec lui une correspondance soutenue. Je travaille en ce moment à la théorie des équations, mon thème favori, et me voilà enfin parvenu à trouver le moyen de résoudre le problème général que voici: \emph{Déterminer la forme de toutes les équations algébriques qui peuvent être résolues algébriquement.} J'en ai trouvé un nombre infini du 5\textsuperscript{me}, 6\textsuperscript{me} et 7\textsuperscript{me} degré qu'on n'a pas flairé jusqu'à présent. J'ai en même temps la solution la plus directe des équations des 4 premiers degrés, avec la raison évidente pourquoi celles-ci sont les seules résolubles et non pas les autres. Quant aux équations du 5\textsuperscript{me} degré j'ai trouvé que quand une telle équation est résoluble algébriquement, il faut que la racine ait la forme suivante:
\[x=A+\sqrt[5]{R}+\sqrt[5]{R'}+\sqrt[5]{R''}+\sqrt[5]{R'''},\]
où \(R\), \(R'\), \(R''\), \(R'''\) sont les 4 racines d'une équation du 4\textsuperscript{me} degré qui sont exprimables par des racines carrées seules. Pour les expressions et les signes, ce problème m'a fait bien des difficultés. En outre je m'occupe des quantités imaginaires, où il reste encore beaucoup à faire; puis du calcul intégral, et surtout de la théorie des séries infinies, si mal basée jusqu'ici. Cependant je ne puis m'attendre à en voir un résultat satisfaisant avant d'être installé chez moi, si cela se réalise jamais. Je regrette d'avoir fixé deux ans pour mes voyages, un an et demi aurait suffi. J'ai le mal du pays, et dès à présent mon séjour à l'étranger, ici ou ailleurs, ne m'offre plus tant d'avantages qu'on croirait. Je suis maintenant au fait de tout ce que les mathématiques pures offrent de plus ou moins essentiel, et il me tarde seulement de pouvoir consacrer mon temps exclusivement à rédiger ce que j'ai recueilli. Il me reste tant de choses à faire, mais tant que je serai en pays étranger, \NFolio{II}{261}tout cela va assez mal. Si j'avais mon professorat comme M. \emph{Keilhau} a le sien! Ma position n'est pas assurée, il est vrai, mais je n'en suis pas en peine; si la fortune m'abandonne d'une part elle me sourira peut-être de l'autre.

\ShortRule
\Right{[Paris, décembre 1826.]\Fn{Cette lettre est sans date.}}
Tu m'apprends que tu as lu les deux premiers fascicules du journal de M. \emph{Crelle}. Les mémoires que j'y ai fait insérer, à l'exception de celui des équations, ne valent pas grand'chose, mais cela viendra, tu verras. J'espère que tu seras satisfait d'un long mémoire sur une intégrale qui se trouve au 3\textsuperscript{me} fascicule; mais celui qui me fait le plus de plaisir c'est un mémoire, actuellement sous presse pour le 4\textsuperscript{me} fascicule, sur la simple série \(1+mx+\frac{m(m-1)}{2}x^2+\cdots\). J'ose dire que c'est la première démonstration rigoureuse de la formule binôme dans tous les cas possibles, ainsi que d'un grand nombre d'autres formules, en partie connues, il est vrai, mais bien faiblement démontrées. Dans le fascicule prochain (janvier) des Annales de M. \emph{Gergonne} il paraîtra un petit mémoire de moi sur l'élimination. C'était pour voir s'il le publierait. Un de ces jours je lui en enverrai un meilleur sur le développement de fonctions continues ou discontinues, selon des cosinus ou sinus d'arcs multiples. J'y démontre une formule connue, mais jusq\Sic{M0496}'ici prouvée assez nonchalamment. De même j'enverrai à M. \emph{Gergonne} un grand mémoire sur les fonctions elliptiques où il y a bien des choses curieuses, qui ne manqueront pas, je m'en flatte, de frapper quelques lecteurs par-ci par-là. Entre autres choses il traite de la division de l'arc de la lemniscate. Tu verras comme c'est gentil. J'ai trouvé qu'avec le compas et la règle on peut diviser la lemniscate en \(2^n+1\) parties égales, lorsque ce nombre est premier. La division dépend d'une équation du degré \((2^n+1)^2-1\); mais j'en ai trouvé la solution complète à l'aide des racines carrées. Cela m'a fait pénétrer en même temps le mystère qui a régné sur la théorie de M. \emph{Gauss} sur la division de la circonférence du cercle. Je vois clair comme le jour comment il y est parvenu. Ce que je viens de dire de la lemniscate est un des \NFolio{II}{262}fruits de mes recherches sur la théorie des équations. Tu ne saurais t'imaginer combien j'y ai trouvé de théorèmes délicieux, par exemple celui-ci: Si une équation \(P=0\), dont le degré est \(\mu\nu\), \(\mu\) et \(\nu\) étant des nombres premiers entre eux, est résoluble d'une manière quelconque par des radicaux, ou \(P\) sera décomposable en \(\mu\) facteurs du degré \(\nu\), dont les coefficiens dépendent d'une seule équation du degré \(\mu\), ou bien en \(\nu\) facteurs du degré \(\mu\), dont les coefficiens dépendent d'une seule équation du degré \(\nu\).

\ShortRule
\Right{Berlin, le 4 mars 1827.}
Il y a un mois environ que je t'ai fait parvenir par M. \emph{P.} le 3\textsuperscript{me} fascicule du journal de M. \emph{Crelle} et un peu plus de la moitié du 4\textsuperscript{me}, maintenant fini. Que penses-tu de mon mémoire qui s'y trouve inséré? J'y ai tâché d'être tellement rigoureux qu'il sera impossible d'y faire aucune objection fondée. J'ai déjà préparé un mémoire développé, où il y a bien des choses curieuses (fonctions elliptiques). Ainsi j'ai trouvé qu'avec la règle et le compas on peut diviser la circonférence de la lemniscate dans le même nombre de parties égales que l'a montré M. \emph{Gauss} pour le cercle, p. ex. en 17 parties. Ceci n'est qu'une conséquence très spéciale, et [il y a] une foule d'autres propositions plus générales. Ce sont mes recherches générales sur les équations qui m'y ont porté. Dans la théorie des équations je me suis proposé et j'ai résolu le problème suivant, qui en renferme tous les autres: \emph{Trouver toutes les équations d'un degré déterminé qui sont résolubles algébriquement.} Par là je suis parvenu à une foule de théorèmes magnifiques. Mais le plus beau de tout ce que j'ai fait c'est ma \emph{Théorie des fonctions trancendantes\Sic{M0497} en général et celle des fonctions elliptiques en particulier}; mais il faut attendre mon retour pour t'en faire part. Enfin j'ai fait un grand nombre de découvertes.\Nor{9} Encore si je les eusse arrangées et mises par écrit; car la plupart n'en sont encore qu'à l'état de projet. Il ne faut pas y penser avant que je sois bien installé chez moi. Alors je travaillerai comme un piocheur, mais avec plaisir s'entend.\Nor{10} Il me tarde maintenant d'être chez moi, comme je ne vois pas de grand profit à prolonger mon séjour ici. Chez soi on se fait souvent des illusions sur l'étranger, on se figure tout plus grand que la réalité. En général le monde est un peu bête, mais pas trop malhonnête.\Nor{11} Nulle part il n'est plus facile de faire son chemin qu'en France et en Allemagne. J'apprends que tu es allé à Upsal et à Stockholm; pourquoi pas plutôt à Paris? Il faut que j'y revienne une fois avant de mourir.

\ShortRule
\PaperStart{II-21}{2}{II. Lettre à Hansteen}{0}
\NFolio{II}{263}\PaperNo{XXI.}
\PaperTitle{EXTRAIT D'UNE LETTRE A HANSTEEN.}
\ShortRule
\Right{Dresde, le 29 mars 1826.}
Je serai bien aise de revenir chez moi travailler à mon aise. J'espère que mes travaux iront bien; ce ne sont pas les matériaux qui me manqueront, j'en ai pour plusieurs années, et d'autres me viendront probablement en route, car précisément en ce moment-ci j'ai des idées plein la tête. Il faut que les mathématiques pures, au sens plus propre du mot, deviennent l'étude de ma vie.\Nor{12} Je consacrerai toutes mes forces à répandre de la lumière sur l'immense obscurité qui règne aujourd'hui dans l'analyse. Elle est tellement dépourvue de tout plan et de tout système, qu'on s'étonne seulement qu'il y ait tant de gens qui s'y livrent --- et ce qui pis est, elle manque absolument de rigueur. Dans l'Analyse Supérieure bien peu de propositions sont démontrées avec une rigueur définitive. Partout on trouve la malheureuse manière de conclure du spécial au général, et ce qu'il y a de merveilleux, c'est qu'après un tel procédé on ne trouve que rarement ce qu'on appelle des paradoxes. Il est vraiment très-intéressant de rechercher la raison de ceci. Cette raison, à mon avis il faut la voir dans ce que les fonctions dont s'est jusqu'ici occupée l'analyse, peuvent s'exprimer pour la plupart par des puissances\Sic{M0498} Quand il s'y en mêle d'autres, ce qui, il est vrai, n'arrive pas souvent, on ne réussit plus guère, et pour peu qu'on tire de fausses conclusions, il en naît une infinité de propositions vicieuses qui se tiennent les unes les autres. J'ai examiné plusieurs de celles-ci et j'ai été assez heureux pour en venir à bout. Quand on procède par une méthode générale, ce n'est pas trop difficile; mais j'ai dû être très circonspect, car les propositions une fois acceptées sans preuve rigoureuse \NFolio{II}{264}(i. e. sans preuve aucune) ont pris tellement racine chez moi, que je risque à chaque moment de m'en servir sans examen ultérieur. Ces petits travaux paraîtront dans le journal publié par M. \emph{Crelle}. Dans cet homme j'ai fait une connaissance précieuse, et je ne puis pas assez louer l'heureux destin qui m'a porté à Berlin. Décidément, j'ai de la chance. Il est vrai qu'il y a peu de personnes qui s'intéressent à moi, mais ces quelques personnes me sont infiniment chères, parce qu'elles m'ont témoigné tant de bonté. Puissé-je répondre en quelque manière à leur attente de moi, car il doit être dur à un bienfaiteur de voir sa peine perdue. Il faut que je vous conte une offre que m'a fait\Sic{M0503} M. \emph{Crelle} avant que je partisse de Berlin. Il voulait absolument me persuader à me fixer à Berlin pour toujours, et s'étendait sur les avantages d'un tel arrangement. Il ne tenait qu'à moi de devenir rédacteur en chef du journal, entreprise qui sera avantageuse aussi au point de vue économique. Il semblait vraiment y tenir beaucoup; naturellement j'ai refusé. Pourtant j'y ai donné une forme adoucie, en disant que j'accepterais (ce que je ferai), si je ne trouvais chez moi de quoi vivre. Il finit par dire qu'il répèterait son offre quand je voudrais l'accepter. Je ne nie pas que j'en fus très-flatté; mais vrai, c'était gentil, n'est-ce pas? Il fallut absolument lui promettre de revenir à Berlin avant que de retourner chez moi, et cela ne pourra que m'être très-avantageux. C'est qu'il s'est engagé à trouver un éditeur pour mes mémoires developpés\Sic{M0500} et figurez-vous! on me payera rondement. D'abord nous sommes convenus de publier à nous deux de temps en temps un recueil de travaux développés, à commencer tout de suite. Mais reflexion\Sic{M0501} faite et ayant consulté un libraire auquel nous l'offrîmes, nous trouvâmes mieux d'attendre que le journal fût en bon train. Quand je serai de retour à Berlin, j'espère que notre plan se réalisera. Tout cela n'est-il pas beau? et n'ai-je pas raison de me louer de mon séjour à Berlin? Il est vrai que je n'ai rien appris d'autres personnes pendant ce voyage, mais je n'ai point vu là le but principal de mon voyage. Faire des connaissances, c'est là ce qu'il me faut pour l'avenir. N'êtes vous\Sic{M0502} pas de mon avis? A Freiberg je suis resté un mois. J'ai fait, chez M. \emph{Keilhau}, la connaissance d'un jeune mathématicien très-zélé, frère de M. \emph{Naumann} qui fut autrefois en Norvège. C'est un homme très-aimable; nous nous convenons parfaitement.

Dans votre lettre à M. \emph{Boeck} vous demandez ce que je vais faire à Leipsic et sur les rives du Rhin; mais je voudrais bien savoir ce que vous allez dire quand vous saurez que je vais à Vienne et en Suisse. D'abord j'avais compté aller tout droit de Berlin à Paris, heureux de la promesse de \NFolio{II}{265}M. \emph{Crelle} de m'y accompagner. Mais maintenant M. \emph{Crelle} en est empêché, et il m'aurait fallu voyager seul. Or je suis ainsi fait que je ne puis pas supporter la solitude. Seul, je m'attriste, je me fais du mauvais sang, et j'ai peu de disposition pour le travail. Alors je me dis qu'il vaut mieux aller avec M. \emph{Boeck} à Vienne, et ce voyage me semble justifié par le fait qu'à Vienne il y a des hommes comme \emph{Littrow}, \emph{Burg} et d'autres encore, tous en vérité des mathématiciens excellens; ajoutez à cela que je ne ferai que ce seul voyage dans ma vie. Peut-on trouver rien que de raisonnable à ce que je désire voir aussi un peu de la vie du midi? Pendant mon voyage je pourrai travailler assez assidûment. Une fois à Vienne et partant de là pour Paris, c'est presque tout droit par la Suisse. Pourquoi n'en verrais-je pas un peu aussi? Mon Dieu! J'ai, moi aussi, un peu de goût pour les beautés de la nature, tout comme un autre. Tout ce voyage me fera venir à Paris deux mois plus tard, voilà tout. Je rattraperai vite le temps perdu. Ne croyez-vous pas qu'un tel voyage me ferait du bien?

\PaperStart{II-22}{2}{II. Lettres à Crelle}{0}
\NFolio{II}{266}\PaperNo{XXII.}
\PaperTitle{EXTRAITS DE QUELQUES LETTRES A CRELLE.}
\ShortRule
\Head{1.}
\Right{Freiberg, le 14 mars 1826.}
Si une équation du cinquième degré dont les coefficiens sont \emph{des nombres rationnels}, est résoluble algébriquement, on peut donner aux racines la forme suivante:
\[\begin{aligned}x=c&+A.a^{\frac{1}{5}}.a_1^{\frac{2}{5}}.a_2^{\frac{4}{5}}.a_3^{\frac{3}{5}}+A_1.a_1^{\frac{1}{5}}.a_2^{\frac{2}{5}}.a_3^{\frac{4}{5}}.a^{\frac{3}{5}}\\&+A_2.a_2^{\frac{1}{5}}.a_3^{\frac{2}{5}}.a^{\frac{4}{5}}.a_1^{\frac{3}{5}}+A_3.a_3^{\frac{1}{5}}.a^{\frac{2}{5}}.a_1^{\frac{4}{5}}.a_2^{\frac{3}{5}},\end{aligned}\]
où
\[\begin{aligned}a&=m+n\sqrt{1+e^2}+\sqrt{h(1+e^2+\sqrt{1+e^2})},\\a_1&=m-n\sqrt{1+e^2}+\sqrt{h(1+e^2-\sqrt{1+e^2})},\\a_2&=m+n\sqrt{1+e^2}-\sqrt{h(1+e^2+\sqrt{1+e^2})},\\a_3&=m-n\sqrt{1+e^2}-\sqrt{h(1+e^2-\sqrt{1+e^2})},\end{aligned}\]
\[\begin{aligned}A&=K+K'a+K''a_2+K'''aa_2,\quad&A_1&=K+K'a_1+K''a_3+K'''a_1a_3,\\A_2&=K+K'a_2+K''a+K'''aa_2,\quad&A_3&=K+K'a_3+K''a_1+K'''a_1a_3.\end{aligned}\]
Les quantités \(c\), \(h\), \(e\), \(m\), \(n\), \(K\), \(K'\), \(K''\), \(K'''\) sont des nombres \emph{rationnels}.

Mais de cette manière l'équation \(x^5+ax+b=0\) n'est pas résoluble, tant que \(a\) et \(b\) sont des quantités quelconques. J'ai trouvé de pareils théorèmes pour les équations du 7\textsuperscript{ème}, 11\textsuperscript{ème}, 13\textsuperscript{ème} etc. degré.

\NFolio{II}{267}\Head{2.}
\Right{Paris, le 9 août 1826.}
Une propriété générale des fonctions dont la différentielle est algébrique, consiste en ce que la somme d'un nombre \emph{quelconque} de fonctions peut être exprimée par un nombre déterminé des mêmes fonctions. Savoir:
\[\varphi(x_1)+\varphi(x_2)+\varphi(x_3)+\cdots+\varphi(x_\mu)=v-[\varphi(z_1)+\varphi(z_2)+\varphi(z_3)+\cdots+\varphi(z_n)].\]
\(x_1\), \(x_2\), \(\ldots\) \(x_\mu\) sont des quantités quelconques, \(z_1\), \(z_2\), \(\ldots\) \(z_n\) des fonctions algébriques de ces quantités, et \(v\) une fonction algébrique et logarithmique des mêmes quantités. \(n\) est un nombre déterminé indépendant de \(\mu\). Si par exemple \(\varphi\) est une fonction elliptique, on a, comme on sait, \(n=1\). Si la fonction n'est pas elliptique, on n'en connaît jusqu'à présent aucune propriété. Comme un des cas les plus remarquables je vais rapporter le suivant:

En désignant la fonction
\[\int\frac{(\alpha+\beta x).dx}{\sqrt{a+a_1x+a_2x^2+a_3x^3+a_4x^4+a_5x^5+x^6}}\]
par \(\varphi x\), on a
\[\varphi(x_1)+\varphi(x_2)+\varphi(x_3)=C-[\varphi(y_1)+\varphi(y_2)],\tag{1}\]
\(x_1\), \(x_2\), \(x_3\) étant trois quantités variables indépendantes, \(C\) une constante et \(y_1\), \(y_2\) les deux racines de l'équation
\[y^2-\left(\frac{c_2^2+2c_1-a_4}{2c_2-a_5}-x_1-x_2-x_3\right)y+\frac{\left(\frac{c^2-a}{x_1.x_2.x_3}\right)}{2c_2-a_5}=0.\Sic{XII_267}\]
Les quantités \(c\), \(c_1\), \(c_2\) sont déterminées par les trois équations linéaires:
\[\begin{aligned}c+c_1x_1+c_2x_1^2+x_1^3&=\sqrt{a+a_1x_1+a_2x_1^2+\cdots+x_1^6},\\c+c_1x_2+c_2x_2^2+x_2^3&=\sqrt{a+a_1x_2+a_2x_2^2+\cdots+x_2^6},\\c+c_1x_3+c_2x_3^2+x_3^3&=\sqrt{a+a_1x_3+a_2x_3^2+\cdots+x_3^6}.\end{aligned}\]
Toute la théorie de la fonction \(\varphi\) est comprise dans l'équation (1), car la propriété exprimée par cette équation détermine, comme on peut le démontrer, cette fonction complètement.

\NFolio{II}{268}\Head{3.}
\Right{Paris, le 4 décembre 1826.}
Quand on décrit une courbe \(AMBN\), dont l'équation est
\[x=\sqrt{\cos2\varphi},\]
où
\[x=AM,\quad\varphi=MAB,\]
alors l'arc \(AM\) est donné par l'expression suivante
\[s=\int\frac{dx}{\sqrt{1-x^4}},\]
et dépend par conséquent des fonctions elliptiques.

Or j'ai trouvé qu'on peut toujours diviser la périphérie \(AMBN\) géométriquement (c'est-à-dire par la règle et le compas) en \(n\) parties égales, quand \(n\) est un nombre premier de la forme \(2^m+1\), ou quand
\[n=2^\mu(2^m+1)(2^{m'}+1)\ldots(2^{m^{(k)}}+1),\]
\(2^m+1\), \(2^{m'}+1\) etc. étant des nombres premiers.

Comme vous voyez, ce théorème est exactement le même que celui de \emph{Gauss} pour le cercle. On peut de cette manière diviser la courbe susdite par exemple en 2, 3, 5, 17 etc. parties égales. Ma théorie des équations, combinée avec la théorie des nombres, m'a conduit à ce théorème. J'ai lieu de croire que \emph{Gauss} y a été porté aussi.

\Head{4.}
\Right{Christiania, le 15 novembre 1827.}
J'ai trouvé la somme de la série suivante
\[\sin\varphi.\frac{a}{1+a}+\sin3\varphi.\frac{a^3}{1+a^3}+\sin5\varphi.\frac{a^5}{1+a^5}+\cdots;\]
\(a\) et \(\varphi\) sont des quantités réelles quelconques. Elle peut s'exprimer par des fonctions elliptiques.

\NFolio{II}{269}\Head{5.}
\Right{Christiania, le 18 octobre 1828.}
\Head{\emph{Théorèmes sur les équations.}}
\emph{A.} Soient \(x_1\), \(x_2\), \(\ldots\) \(x_n\) des quantités inconnues quelconques et \(\varphi(x_1,x_2\ldots x_n)\) une fonction entière de ces quantités du degré \(m\), \(n\) étant un nombre premier quelconque; si l'on suppose entre \(x_1\), \(x_2\), \(\ldots\) \(x_n\) les \(n\) équations suivantes:
\[\begin{aligned}&\varphi(x_1,x_2,\ldots x_n)=0,\\&\varphi(x_2,x_3,\ldots x_n,x_1)=0,\\&\varphi(x_3,x_4,\ldots x_n,x_1,x_2)=0,\\&\Dots\\&\varphi(x_n,x_1,x_2,\ldots x_{n-1})=0,\end{aligned}\]
on en pourra généralement éliminer \(n-1\) quantités, et une quelconque \(x\) sera déterminée à l'aide d'une équation du degré \(m^n\). Il est clair que le premier membre de cette équation sera divisible par la fonction \(\varphi(x,x,x,\ldots x)\) qui est du degré \(m\). On aura donc une équation en \(x\) du degré \(m^n-m\).

Cela posé, je dis que cette équation sera décomposable en \(\frac{m^n-m}{n}\) équations, chacune du degré \(n\), et dont les coefficiens sont déterminés à l'aide d'une équation du degré \(\frac{m^n-m}{n}\). En supposant connues les racines de cette équation, les équations du degré \(n\) seront résolubles \emph{algébriquement.}

Par exemple si l'on suppose \(n=2\), \(m=3\), on aura une équation en \(x\) du degré \(3^2-3=6\). Cette équation du sixième degré sera résoluble algébriquement, car en vertu du théorème, on pourra la décomposer en trois équations du second degré. Pareillement si l'on cherche les valeurs inégales de \(x_1\), \(x_2\), \(x_3\) propres à satisfaire aux équations
\[x_2=\frac{a+bx_1+cx_1^2}{\alpha+\beta x_1},\quad x_3=\frac{a+bx_2+cx_2^2}{\alpha+\beta x_2},\quad x_1=\frac{a+bx_3+cx_3^2}{\alpha+\beta x_3},\]
on aura pour déterminer \(x_1\), \(x_2\), \(x_3\) une équation du sixième degré, mais elle sera décomposable en deux équations du troisième degré, les coefficiens de ces équations étant déterminés par une équation du second degré.

\NFolio{II}{270}\emph{B.} Si trois racines d'une équation quelconque irréductible dont le degré est un nombre premier, sont liées entre elles de sorte que l'une de ces racines puisse être exprimée rationnellement par les deux autres, l'équation en question sera toujours résoluble à l'aide de radicaux.

\emph{C.} Si deux racines d'une équation irréductible dont le degré est un nombre premier, ont entre elles un rapport tel qu'on puisse exprimer une des deux racines rationnellement par l'autre, cette équation sera toujours résoluble à l'aide de radicaux.

\PaperStart{II-23}{2}{II. Lettre à Legendre}{0}
\NFolio{II}{271}\PaperNo{XXIII.}
\PaperTitle{LETTRE A LEGENDRE.}
\ShortRule
Monsieur. La lettre que Vous avez bien voulu m'adresser en date du 25 octobre m'a causé la plus vive joie. Je compte parmi les momens les plus heureux de ma vie celui où j'ai vu mes essais mériter l'attention de l'un des plus grands géomètres de notre siècle. Cela a porté au plus haut degré mon zèle pour mes études. Je les continuerai avec ardeur, mais si je suis assez heureux pour faire quelques découvertes, je les attribuerai à Vous plutôt qu'à moi, car certainement je n'aurais rien fait sans avoir été guidé par Vos lumières.

J'accepte avec reconnaissance l'exemplaire de Votre traité des fonctions elliptiques que Vous voulez bien m'offrir.

Je m'empresserai de Vous donner les éclaircissemens que Vous m'avez fait l'honneur de me demander. Lorsque je dis que le nombre de transformations différentes, correspondantes à un nombre premier \(n\), est \(6(n+1)\), j'entends par cela qu'on peut trouver \(6(n+1)\) valeurs différentes pour le module \(c'\), en supposant l'équation différentielle
\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\varepsilon.\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\]
et en mettant pour \(y\) une fonction rationnelle de la forme:
\[y=\frac{A_0+A_1x+A_2x^2+\cdots+A_nx^n}{B_0+B_1x+B_2x^2+\cdots+B_nx^n}.\] \NFolio{II}{272}C'est en effet ce qui a lieu; mais parmi les valeurs de \(c'\) il y en aura \(n+1\) qui répondent à la forme suivante de \(y\):
\[y=\frac{A_1x+A_3x^3+A_5x^5+\cdots+A_nx^n}{1+B_2x^2+B_4x^4+\cdots+B_{n-1}x^{n-1}}.\]
Ce sont ces \(n+1\) modules dont parle M. \emph{Jacobi}. Ils sont en effet racines d'une même équation du degré \(n+1\). Ces \(n+1\) valeurs étant supposées connues, il est facile d'avoir les \(5(n+1)\) autres.

En effet, en désignant par \(c'\) un quelconque des modules, on aura encore ceux-ci:
\[\frac{1}{c'},\quad\left(\frac{1-\sqrt{c'}}{1+\sqrt{c'}}\right)^2,\quad\left(\frac{1+\sqrt{c'}}{1-\sqrt{c'}}\right)^2,\quad\left(\frac{1-\sqrt{-c'}}{1+\sqrt{-c'}}\right)^2,\quad\left(\frac{1+\sqrt{-c'}}{1-\sqrt{-c'}}\right)^2,\]
auxquelles répondent les valeurs suivantes de \(y\):
\[\begin{gathered}c'y',\quad\frac{1+\sqrt{c'}}{1-\sqrt{c'}}\cdot\frac{1\pm y'\sqrt{c'}}{1\mp y'\sqrt{c'}},\quad\frac{1-\sqrt{c'}}{1+\sqrt{c'}}\cdot\frac{1\pm y'\sqrt{c'}}{1\mp y'\sqrt{c'}},\quad\frac{1+\sqrt{-c'}}{1-\sqrt{-c'}}\cdot\frac{1\pm y'\sqrt{-c'}}{1\mp y'\sqrt{-c'}},\\\frac{1-\sqrt{-c'}}{1+\sqrt{-c'}}\cdot\frac{1\pm y'\sqrt{-c'}}{1\mp y'\sqrt{-c'}},\end{gathered}\]
ce qu'il est facile de vérifier, en faisant la substitution dans l'équation différentielle.

Toutes les \(6(n+1)\) valeurs du module \(c'\) sont différentes entre elles, excepté pour quelques valeurs particulières de \(c\). Dans ce qui précède, \(n\) est supposé impair et plus grand que l'unité. Si \(n\) est égal à deux, \(c'\) aura encore \(6(n+1)=18\) valeurs différentes. De ces 18 valeurs il y aura six qui répondent à une valeur de \(y\) de la forme:
\[y=\frac{a+bx^2}{a'+b'x^2};\]
ce sont:
\[c'=\frac{1\pm c}{1\mp c},\quad\frac{1\pm\sqrt{1-c^2}}{1\mp\sqrt{1-c^2}},\quad\frac{c\pm\sqrt{c^2-1}}{c\mp\sqrt{c^2-1}}.\]
Il y en aura quatre qui répondent à une valeur de \(y\) de la forme \(y=\frac{ax}{1+bx^2}\), savoir:
\[c'=\frac{2\sqrt{\pm c}}{1\pm c},\quad\frac{1\pm c}{2\sqrt{\pm c}},\quad y=(1\pm c)\frac{x}{1\pm cx^2}\quad\text{etc.}\]
Enfin pour les huit autres modules, \(y\) aura la forme: \NFolio{II}{273}\[a\frac{A+Bx+Cx^2}{A-Bx+Cx^2}.\]
Ces huit modules seront
\[c'=\left(\frac{\sqrt{1\pm c}\pm\sqrt{\pm2\sqrt{\pm c}}}{\sqrt{1\pm c}\mp\sqrt{\pm2\sqrt{\pm c}}}\right)^2.\]

J'ai donné des développemens plus étendus sur cet objet dans un mémoire imprimé dans le cahier 4 du tome III du journal de M. \emph{Crelle}\Fn{T. I, p. 457 de cette édition.}. Peut-être en aurez-vous déjà connaissance.

Les fonctions elliptiques jouissent d'une certaine propriété bien remarquable et que je crois nouvelle. Si l'on fait pour abréger:
\[\begin{gathered}\Delta x=\pm\sqrt{(1-x^2)(1-c^2x^2)},\\\Pi x=\int\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta x},\quad\varpi x=\int\frac{dx}{\Delta x},\quad\varpi_0x=\int\frac{x^2dx}{\Delta x},\end{gathered}\]
on aura toujours:
\[\begin{gathered}\varpi x_1+\varpi x_2+\cdots+\varpi x_\mu=C,\\\varpi_0x_1+\varpi_0x_2+\cdots+\varpi_0x_\mu=C+p,\end{gathered}\]
où \(p\) est une quantité algébrique, et
\[\Pi x_1+\Pi x_2+\cdots+\Pi x_\mu=C-\frac{a}{2\Delta a}\log\left(\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}\right),\]
si l'on suppose les variables \(x_1\), \(x_2\) \(\ldots\) \(x_\mu\) liées entre elles de manière à satisfaire à une équation de la forme:
\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=A(x^2-x_1^2)(x^2-x_2^2)\ldots(x^2-x_\mu^2);\]
\(fx\) et \(\varphi x\) étant deux fonctions entières quelconques de \emph{l'indéterminée} \(x\), mais dont l'une est \emph{paire}, l'autre \emph{impaire}. Cette propriété me paraît d'autant plus remarquable qu'elle appartiendra à toute fonction transcendante
\[\Pi x=\int\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta x},\]
en supposant \((\Delta x)^2\) fonction entière quelconque de \(x^2\). J'en ai donné la démonstration dans un petit mémoire inséré dans le cahier 4 du tome III du journal de M. \emph{Crelle}\Fn{T. I, p. 444 de cette édition.}. Vous verrez que rien n'est plus simple que d'établir \NFolio{II}{274}cette propriété générale. Elle m'a été fort utile dans mes recherches sur les fonctions elliptiques. En effet j'ai fondé sur elle toute la théorie de ces fonctions. Les circonstances ne me permettent point de publier un ouvrage de quelque étendue que j'ai composé depuis peu, car ici je ne trouverai personne qui le fasse imprimer à ses frais. C'est pourquoi j'en ai fait un extrait, qui paraîtra dans le journal de M. \emph{Crelle}\Fn{T. I, p. 518 de cette édition.}. La première partie, dans laquelle j'ai considéré les fonctions elliptiques en général, doit paraître dans le cahier prochain. Il me serait infiniment intéressant de savoir votre jugement sur ma méthode. Je me suis surtout attaché à donner de la généralité à mes recherches. Je ne sais si j'ai pu y réussir. La seconde partie qui suivra incessament\Sic{M0508} la première, traitera principalement des fonctions avec des modules réels et moindres que l'unité. C'est surtout la fonction inverse de la première espèce qui est l'objet de mes recherches dans cette seconde partie. Cette fonction, dont j'ai démontré quelques-unes des propriétés les plus simples dans mes recherches sur les fonctions elliptiques, est d'un usage infini dans la théorie des fonctions elliptiques en général. Elle facilite à un degré inespéré la théorie de la transformation. Un premier essai sur cet objet est contenu dans le mémoire inséré dans le No. 138 du journal de M. \emph{Schumacher}\Fn{T. I, p. 403 de cette édition.}, mais actuellement je puis rendre cette théorie beaucoup plus simple.

La théorie des fonctions elliptiques m'a conduit à considérer deux nouvelles fonctions qui jouissent de plusieurs propriétés remarquables. Si l'on fait
\[y=\lambda(x),\]
où
\[x=\int_0^y\frac{dy}{\sqrt{(1-y^2)(1-c^2y^2)}},\]
\(\lambda(x)\) sera la fonction inverse de la première espèce. J'ai trouvé qu'on peut développer cette fonction de la manière suivante:
\[\lambda(x)=\frac{x+A_1x^3+A_2x^5+A_3x^7+\cdots}{1+B_2x^4+B_3x^6+B_4x^8+\cdots},\]
où le numérateur et le dénominateur sont des séries \emph{toujours convergentes} quelles que soient les valeurs de la variable \(x\) et du module \(c\), réelles ou imaginaires. Les coefficiens \(A_1\), \(A_2\), \(\ldots\) \(B_2\), \(B_3\), \(\ldots\) sont des fonctions entières de \(c^2\). Si l'on pose \NFolio{II}{275}\[\begin{aligned}\varphi x&=x+A_1x^3+A_2x^5+\cdots,\\fx&=1+B_2x^4+B_3x^6+\cdots,\end{aligned}\]
où \(\varphi x\) et \(fx\) sont les deux fonctions en question, elles auront la propriété exprimée par les deux équations:
\[\begin{aligned}\varphi(x+y).\varphi(x-y)&=(\varphi x.fy)^2-(\varphi y.fx)^2;\\f(x+y).f(x-y)&=(fx.fy)^2-c^2(\varphi x.\varphi y)^2,\end{aligned}\]
\(x\) et \(y\) étant des quantités quelconques. On pourra représenter ces fonctions de beaucoup de manières. Par exemple on a:
\[\begin{aligned}\varphi\left(x\frac{\varpi}{\pi}\right)&=Ae^{ax^2}\sin x(1-2\cos2x.q^2+q^4)(1-2\cos2x.q^4+q^8)(1-2\cos2x.q^6+q^{12})\ldots,\\\varphi\left(x\frac{\omega}{\pi}\right)&=A'e^{a'x^2}(e^x-e^{-x})(1-p^2e^{2x})(1-p^2e^{-2x})(1-p^4e^{2x})(1-p^4e^{-2x})\ldots,\\f\left(x\frac{\varpi}{\pi}\right)&=Be^{ax^2}(1-2\cos2x.q+q^2)(1-2\cos2x.q^3+q^6)\ldots,\\f\left(x\frac{\omega}{\pi}\right)\Sic{XII_275a}&=B'e^{a'x^2}(1-pe^{-2x})(1-pe^{2x})(1-p^3e^{-2x})(1-p^3e^{2x})\ldots,\end{aligned}\]
où \(A\), \(A'\), \(B\), \(B'\), \(a\), \(a'\) sont des quantités indépendantes de \(x\), \(q=e^{-\frac{\varpi}{\omega}\pi}\Sic{XII_275b}\), \(p=e^{-\frac{\omega}{\varpi}\pi}\Sic{XII_275c}\); \(\frac{\omega}{2}\) et \(\frac{\varpi}{2}\) enfin sont les \emph{fonctions complètes} correspondantes aux modules \(b=\sqrt{1-c^2}\) et \(c\).

Outre les fonctions elliptiques, il y a deux autres branches de l'analyse dont je me suis beaucoup occupé, savoir la théorie de l'intégration des formules différentielles algébriques et la théorie des équations. A l'aide d'une méthode particulière j'ai trouvé beaucoup de résultats nouveaux, qui surtout jouissent d'une très grande généralité. Je suis parti du problème suivant de la théorie de l'intégration:

“Etant proposé un nombre quelconque d'intégrales \(\int ydx\), \(\int y_1dx\), \(\int y_2dx\) etc., où \(y\), \(y_1\), \(y_2\), \(\ldots\) sont des fonctions algébriques quelconques de \(x\), trouver toutes les relations possibles entre elles qui soient exprimables par des fonctions algébriques et logarithmiques”.

J'ai trouvé d'abord qu'une relation quelconque doit avoir la forme suivante:
\[A\int ydx+A_1\int y_1dx+A_2\int y_2dx+\cdots=u+B_1\log v_1+B_2\log v_2+\cdots,\] \NFolio{II}{276}où \(A\), \(A_1\), \(A_2\), \(\ldots\) \(B_1\), \(B_2\), \(\ldots\) etc. sont des constantes, et \(u\), \(v_1\), \(v_2\), \(\ldots\) des fonctions \emph{algébriques} de \(x\). Ce théorème facilite extrêmement la solution du problème; mais le plus important est le suivant:

“Si une intégrale \(\int ydx\), où \(y\) est lié à \(x\) par une équation algébrique quelconque, peut être exprimée d'une manière quelconque \emph{explicitement ou implicitement} à l'aide de fonctions algébriques et logarithmiques, on pourra toujours supposer:
\[\int ydx=u+A_1\log v_1+A_2\log v_2+\cdots+A_m\log v_m,\]
où \(A_1\), \(A_2\), \(\ldots\) sont des constantes, et \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_m\) des \emph{fonctions rationnelles} de \(x\) et \(y\)”.

P. ex. si \(y=\frac{r}{\sqrt{R}}\), où \(r\) et \(R\) sont des fonctions rationnelles, on aura dans tous les cas où \(\int\frac{rdx}{\sqrt{R}}\) est intégrable
\[\int\frac{rdx}{\sqrt{R}}=p\sqrt{R}+A_1\log\left(\frac{p_1+q_1\sqrt{R}}{p_1-q_1\sqrt{R}}\right)+A_2\log\left(\frac{p_2+q_2\sqrt{R}}{p_2-q_2\sqrt{R}}\right)+\cdots,\]
où \(p\), \(p_1\), \(p_2\), \(\ldots\) \(q_1\), \(q_2\), \(\ldots\) sont des fonctions rationnelles de \(x\).

J'ai réduit de cette manière au plus petit nombre possible les fonctions transcendantes contenues dans l'expression:
\[\int\frac{rdx}{\sqrt[m]{R}},\]
où \(R\) est une fonction entière, et \(r\) une fonction rationnelle. J'ai découvert de même des propriétés générales de ces fonctions. Savoir:

Soient \(p_0\), \(p_1\), \(p_2\), \(\ldots\) \(p_{m-1}\) des fonctions entières quelconques d'une quantité indéterminée \(x\), et regardons les coefficiens des puissances de \(x\) dans ces fonctions comme des \emph{variables}. Soient de même \(\alpha^0\), \(\alpha^1\), \(\alpha^2\), \(\ldots\) \(\alpha^{m-1}\) les racines de l'équation \(\alpha^m=1\), \(m\) étant premier ou non, et faisons:
\[s_k=p_0+\alpha^kp_1R^{\frac{1}{m}}+\alpha^{2k}p_2R^{\frac{2}{m}}+\cdots+\alpha^{(m-1)k}\Sic{M0512}R^{\frac{m-1}{m}}.\]
Cela posé, en formant le produit:
\[s_0s_1s_2\ldots s_{m-1}=V,\]
\(V\) sera comme vous voyez une fonction entière de \(x\). Maintenant si l'on désigne par \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\) les racines de l'équation \(V=0\), la fonction transcendante \NFolio{II}{277}\[\psi x=\int\frac{dx}{(x-a)R^{\frac{n}{m}}},\]
où \(\frac{n}{m}<1\), et \(a\) une quantité quelconque, aura la propriété suivante:
\[\begin{aligned}&\psi(x_1)+\psi(x_2)+\cdots+\psi(x_\mu)\\&=C+\frac{1}{R'^{\frac{n}{m}}}\left(\log(s_0')+\alpha^n\log(s_1')+\alpha^{2n}\log(s_2')+\cdots+\alpha^{(m-1)n}\log(s_{m-1}')\right),\end{aligned}\]
\(C\) étant une constante, et
\[R',\quad s_0',\quad s_1',\ldots s_{m-1}'\]
les valeurs que prendront respectivement les fonctions
\[R,\quad s_0,\quad s_1,\ldots s_{m-1},\]
en écrivant simplement \(a\) au lieu de \(x\).

Rien n'est plus facile que la démonstration de ce théorème. Je la donnerai dans un de mes mémoires prochains dans le journal de M. \emph{Crelle}. Un corollaire bien remarquable du théorème précédent est le suivant.

Si l'on fait \(\varpi(x)=\int\frac{rdx}{R^{\frac{n}{m}}}\), où \(r\) est une fonction quelconque entière de \(x\), dont le degré est moindre que \(\frac{n}{m}\nu-1\), où \(\nu\) est le degré de \(R\), la fonction \(\varpi(x)\) est telle que
\[\varpi(x_1)+\varpi(x_2)+\cdots+\varpi(x_\mu)=\text{const.}\]

Si par exemple \(m=2\), \(n=1\), \(\nu=4\), on aura \(r=1\), donc
\[\varpi(x)=\int\frac{dx}{\sqrt{R}}\quad\text{et}\quad\varpi(x_1)+\varpi(x_2)+\cdots+\varpi(x_\mu)=C.\]
C'est le cas des fonctions elliptiques de la première espèce.

Les belles applications que vous avez données des fonctions elliptiques à l'intégration des formules différentielles, m'ont engagé à considérer un problème très général à cet égard, savoir:

Trouver s'il est possible d'exprimer une intégrale de la forme \(\int ydx\), où \(y\) est une fonction algébrique quelconque, par des fonctions algébriques, logarithmiques et \emph{elliptiques} de la manière suivante:
\[\int ydx=\text{fonct. algéb. de }(x,\log v_1,\log v_2,\log v_3,\ldots\Pi_1z_1,\Pi_2z_2,\Pi_3z_3,\ldots),\] \NFolio{II}{278}\(v_1\), \(v_2\), \(v_3\), \(\ldots\) \(z_1\), \(z_2\), \(z_3\), \(\ldots\) étant des fonctions algébriques de \(x\) les plus générales possibles, et \(\Pi_1\), \(\Pi_2\), \(\Pi_3\), etc. désignant des fonctions elliptiques quelconques en nombre fini. J'ai fait le premier pas vers la solution de ce problème, en démontrant le théorème suivant:

“S'il est possible d'exprimer \(\int ydx\) comme on vient de le dire, on pourra toujours donner à son expression la forme suivante:
\[\int ydx=t+A_1\log t_1+A_2\log t_2+\cdots+B_1\Pi_1(y_1)+B_2\Pi_2(y_2)+B_3\Pi_3(y_3)+\cdots,\]
où \(t\), \(t_1\), \(t_2\), \(\ldots\) \(y_1\), \(y_2\), \(y_3\), \(\ldots\) sont toutes des fonctions \emph{rationnelles} de \(x\) et \(y\)\Sic{L31}; mais en conservant à la fonction \(y\) toute sa généralité, j'ai été arrêté là par des difficultés qui surpassent mes forces et que je ne vaincrai jamais. Je me suis donc contenté de quelques cas particuliers, surtout de celui où \(y\) est de la forme \(\frac{r}{\sqrt{R}}\), \(r\) et \(R\) étant deux fonctions rationnelles quelconques de \(x\). Cela est déjà très général. J'ai reconnu qu'on pourra mettre l'intégrale \(\int\frac{rdx}{\sqrt{R}}\) sous cette forme:
\[\begin{aligned}\int\frac{rdx}{\sqrt{R}}=p\sqrt{R}+A'\log\left(\frac{p'+\sqrt{R}}{p'-\sqrt{R}}\right)+A''\log\left(\frac{p''+\sqrt{R}}{p''-\sqrt{R}}\right)+\cdots\\\cdots+B_1\Pi_1(y_1)+B_2\Pi_2(y_2)+B_3\Pi_3(y_3)+\cdots,\end{aligned}\]
où toutes les quantités \(y_1\), \(y_2\), \(y_3\), \(\ldots\) \(p\), \(p'\), \(p''\), \(\ldots\) sont des fonctions \emph{rationnelles} de la variable \(x\)”.

J'ai démontré ce théorème dans le mémoire sur les fonctions elliptiques qui va être imprimé dans le journal de M. \emph{Crelle}\Fn{T. I, p. 518 de cette édition.}. Il m'a été extrêmement utile pour donner la généralité la plus grande possible à la théorie de la transformation. Ainsi j'ai non seulement comparé entre elles deux fonctions, mais un nombre quelconque de fonctions. Je suis conduit à ce résultat remarquable:

Si l'on a entre un nombre quelconque de fonctions elliptiques des trois espèces avec les modules \(c\), \(c'\), \(c''\), \(c'''\), \(\ldots\) une relation quelconque de la forme:
\[A\Pi x+A'\Pi_1x_1+A''\Pi_2x_2+A'''\Pi_3x_3+\cdots+A^{(n)}\Pi_nx_n=v,\] \NFolio{II}{279}où \(x_1\), \(x_2\), \(x_3\), \(\ldots\) \(x_n\) sont des variables liées entre elles par un nombre quelconque d'équations algébriques, et \(v\) une expression algébrique et logarithmique: les modules \(c'\), \(c''\), \(c'''\), \(\ldots\) doivent être tels qu'on puisse satisfaire aux équations:
\[\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=a'\frac{dx'}{\sqrt{(1-x'^2)(1-c'^2x'^2)}}=a''\frac{dx''}{\sqrt{(1-x''^2)(1-c''^2x''^2)}}=\text{etc.}\]
en mettant pour \(x'\), \(x''\), \(x'''\), \(\ldots\) des fonctions \emph{rationnelles} de \(x\); \(a'\), \(a''\), \(\ldots\) étant des constantes. Ce théorème réduit la théorie générale des fonctions elliptiques à celle de la transformation d'une fonction en une autre.

Ne soyez pas fâché, Monsieur, que j'aie osé vous présenter encore une fois quelques-unes de mes découvertes. Si vous me permettez de vous écrire, je désirerais bien vous en communiquer un bon nombre d'autres, tant sur les fonctions elliptiques et les fonctions plus générales, que sur la théorie des équations algébriques. J'ai été assez heureux pour trouver une règle sûre à l'aide de laquelle on pourra reconnaître si une équation quelconque proposée est résoluble à l'aide de \emph{radicaux} ou non. Un corollaire de ma théorie fait voir que généralement il est \emph{impossible} de résoudre les équations supérieures au quatrième degré.

Agréez etc.

\Center{Christiania, le 25 novembre 1828.}
Il me tarde beaucoup de connaître l'ouvrage de M. \emph{Jacobi}. Il doit s'y trouver des choses merveilleuses. Certainement M. \emph{Jacobi} va perfectionner à un degré inespéré non seulement la théorie des fonctions elliptiques, mais encore les mathématiques en général. Je l'estime on ne peut plus.

\PaperStart{II-mss}{2}{II. Aperçu des manuscrits d'Abel}{1}
\NFolio{II}{283}\PaperTitle{APERÇU DES MANUSCRITS D'ABEL CONSERVÉS JUSQU'A PRÉSENT.}
\ShortRule
Après la publication des “Oeuvres complètes” \emph{Holmboe} resta propriétaire des manuscrits laissés par Abel. En 1850 sa maison fut ravagée d'un incendie; c'est à cet accident qu'il faut attribuer la perte d'un grand nombre de manuscrits d'où \emph{Holmboe} a tiré la plus grande partie de son second volume. Ce qui nous reste consiste en cinq livres manuscrits et quelques feuilles, que nous allons énumérer en indiquant sommairement le contenu.

A. In-folio de 202 pages, portant la marque d'un magasin de Paris; sur la première page on trouve le titre: “\emph{Mémoires de mathématiques par N. H. Abel}” avec la date: “\emph{Paris le} 9 \emph{août} 1826”.

\emph{Pages} 3--57 contiennent une ébauche du mémoire présenté par Abel à l'Académie des Sciences de Paris; p. 53 et 54 on trouve un morceau intitulé: “§ 11. \emph{Sur l'intégrale \(\int\frac{dx}{x-a}e^{-\int\frac{\varphi x}{fx}dx}=y\)}”, ce qui fait présumer qu'Abel a pensé un moment à donner à son mémoire un onzième paragraphe sur la permutation du paramètre et de l'argument.

\emph{Pages} 63--74 traitent encore de la permutation du paramètre et de l'argument; pour la plupart il n'est question que de cas spéciaux. Il est remarquable qu'Abel suppose p. 63 que la variable de l'intégrale passe par une suite de valeurs imaginaires: en faisant
\[\psi'x.\varphi x+fx.\psi x=0\]
il considère l'intégrale
\[\int_{t_0}^{t_1}\frac{\psi\left(\theta(t)+\sqrt{-1}.\theta_1(t)\right).\left(\theta'(t)+\sqrt{-1}.\theta_1'(t)\right)dt}{\theta(t)+\sqrt{-1}.\theta_1(t)-F(a)-\sqrt{-1}.F_1(a)},\]
\(t_0\) et \(t_1\) étant des quantités réelles.

\NFolio{II}{284}\emph{Pages} 75--79 on trouve une suite de calculs sous le titre “\emph{Sur une espèce particulière de fonctions entières nées du développement de la fonction \(\frac{1}{1-v}e^{-\frac{xv}{1-v}}\) suivant les puissances de \(v\)}”.

En faisant
\[\frac{1}{1-v}e^{-\frac{xv}{1-v}}=\sum\varphi_mx.v^m,\]
Abel trouve
\[\begin{aligned}\varphi_mx=1-mx+\frac{m(m-1)}{2}\frac{x^2}{2}-\frac{m(m-1)(m-2)}{2.3}\frac{x^3}{2.3}+\cdots\\ \pm m\frac{x^{m-1}}{2.3\ldots(m-1)}\mp\frac{x^m}{2.3\ldots m}.\end{aligned}\]
En multipliant l'équation
\[\frac{1}{(1-v)(1-u)}e^{-\frac{xv}{1-v}-\frac{xu}{1-u}}=\sum\sum\varphi_mx.\varphi_nx.v^m.u^n\]
de part et d'autre par \(e^{-x}dx\), et intégrant de \(x=0\) à \(x=\infty\), il trouve
\[\frac{1}{1-vu}=\sum\sum u^m.v^n\int_0^\infty e^{-x}\varphi_mx.\varphi_nx.dx,\]
d'où il conclut que l'intégrale
\[\int_0^\infty e^{-x}\varphi_mx.\varphi_nx.dx\]
est égale à l'unité si \(m=n\), mais nulle si \(m\gtrless n\). En faisant
\[x^\mu=A_0\varphi_0x+A_1\varphi_1x+\cdots+A_\mu\varphi_\mu x\]
il trouve
\[A_m=(-1)^m.\frac{\Gamma(\mu+1)}{\Gamma(m+1)}.\frac{\Gamma(\mu+1)}{\Gamma(\mu-m+1)}.\]

\emph{Pages} 80--100 sont remplies de calculs sur des intégrales dont les variables passent par des valeurs imaginaires; p. 100 Abel écrit l'équation
\[\varphi(x+y\sqrt{-1})=p+q\sqrt{-1},\]
et en déduit les suivantes
\[\frac{d^2p}{dx^2}=-\frac{d^2p}{dy^2};\quad\frac{d^2q}{dx^2}=-\frac{d^2q}{dy^2}.\]
Ces pages ainsi que la page 63, dont nous avons parlé plus haut, indiquent sans doute qu'Abel s'est occupé du “Mémoire sur les intégrales définies prises entre des limites imaginaires”, de \emph{Cauchy.}

\emph{Pages} 102--115 traitent de la résolution des équations par radicaux.

\emph{Pages} 117--118 contiennent une ébauche du mémoire XIII du 1\textsuperscript{er} tome.

\emph{Pages} 119--121 traitent de la transformation des intégrales elliptiques. Voici le commencement:

\NFolio{II}{285}\Head{“SUR LA TRANSFORMATION DE L'INTÉGRALE}
\noindent \[\int\frac{p dx}{\sqrt{\alpha_0+\alpha_1x+\alpha_2x^2+\alpha_3x^3+\alpha_4x^4}}=\int\frac{p dy}{\sqrt{(1-c^2y^2)(1-e^2y^2)}}.\]
\[y=\sqrt{\frac{r}{s}}\]
\[dy=\frac{1}{2}\sqrt{\frac{s}{r}}.\frac{s dr-r ds}{s^2}=\frac{1}{2}.\frac{s dr-r ds}{s\sqrt{rs}}\]
\[1-c^2y^2=\frac{s-c^2r}{s},\quad 1-e^2y^2=\frac{s-e^2r}{s}\]
\[\varphi(y)=(1-c^2y^2)(1-e^2y^2)=\frac{(s-c^2r)(s-e^2r)}{s^2}\]
\[\frac{dy}{\sqrt{\varphi y}}=\frac{1}{2}\frac{s dr-r ds}{\sqrt{rs(s-c^2r)(s-e^2r)}}=\frac{1}{2}\frac{A dx}{\sqrt{(1-m^2x^2)(1-n^2x^2)}}=\frac{1}{2}\frac{A dx}{\sqrt{fx}}\]
\[rs(s-c^2r)(s-e^2r)=v^2(1-m^2x^2)(1-n^2x^2)\]
\[A=\frac{s dr-r ds}{v dx}.\]
\[\begin{aligned}&r=v_0^2(1-m^2x^2),\quad s-c^2r=t_0^2\\ &\quad\quad\quad\quad\quad\quad\quad\quad\quad\quad\quad\quad v=v_0v_1t_0t_1\\ &s=v_1^2(1-n^2x^2),\quad s-e^2r=t_1^2,\end{aligned}\]
\[s dr-r ds=(c^2r+t_0^2)dr-r(c^2dr+2t_0dt_0)=t_0(t_0dr-2r dt_0)\]
\emph{donc}
\[s dr-r ds=t_0t_1v_0v_1B=Bv\quad\text{\emph{où}}\quad B\text{ \emph{fonction entière}}\]

\Center{\emph{\(B\) est constante}”.}
Le reste traite de la transformation des intégrales de la seconde espèce.

\emph{Pages} 124--127 traitent de la convergence des séries, pages 129--133 des équations abéliennes. Page 135 on trouve notés les résultats d'Abel sur la division de la lemniscate.

Presque tout le reste du livre est rempli de calculs par lesquels Abel paraît avoir préparé la rédaction de ses “Recherches sur les fonctions elliptiques”; il s'agit principalement de tout ce qui est nécessaire pour arriver à la résolution des équations traitées dans le mémoire mentionné, surtout de l'équation dont dépend la division de la lemniscate; on n'y trouve rien sur les développemens en séries. D'ailleurs en écrivant ces pages Abel s'occupa aussi d'autres fonctions elliptiques singulières: on y trouve mentionné l'intégrale \(\int\frac{dz}{\sqrt{1-z^3}}\), le module \(c=\left(\frac{1\pm i\sqrt{7}}{2}\right)^2\) et l'équation \(\omega'=m\omega+n\omega\sqrt{\alpha}.i\).

En somme le livre A traite précisément des choses qui d'après les lettres d'Abel l'occupèrent pendant son séjour à Paris. Probablement il fut rempli pendant l'hiver 1826--1827.

\NFolio{II}{286}B. In-folio de 178 pages; en le comparant, dans les archives, à des régistres de la même époque, on a pu constater qu'il est fait par un relieur de Christiania.

\emph{Pages} 3--11 contiennent le commencement d'un mémoire intitulé “\emph{Développement de \((\cos x)^n\) et \((\sin x)^n\) en séries}”, dont le but est indiqué par la phrase suivante:

“\emph{L'objet de ce mémoire est de trouver la somme des séries connues:}
\[\begin{aligned}&\cos mx+m\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x+\cdots,\\ &\sin mx+m\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x+\cdots,\end{aligned}\]
\emph{sans aucune considération de quantités imaginaires; \(m\) et \(x\) sont supposés d'être réelles}”.

La méthode est celle des “Recherches sur la série \(1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots\)”.

\emph{Pages} 13--38. Ébauche du mémoire XXV du premier tome.

\emph{Pages} 47--81 contiennent une suite de notices sur les séries infinies dont nous avons donné un extrait t. II, mém. XVI. Pages 47--50 on trouve à la marge une ébauche du mémoire XVIII du premier tome, qui fait voir qu'Abel eut primitivement le dessein d'y insérer une suite de théorèmes sur la convergence des séries. Nous croyons qu'en y renonçant il se proposait d'y revenir plus tard dans un mémoire plus développé.

\emph{Pages} 85--178 Abel fait l'ébauche d'un traité en allemand des fonctions elliptiques. Les vingt premières pages seulement ont reçu une rédaction un peu complète; le contenu en est à peu près celui du “Précis d'une théorie des fonctions elliptiques” chap. I, II et IV. Le reste n'est pour la plupart que des calculs sans texte. Page 107--120 Abel considère l'intégrale
\[\int_0^r\frac{e^{\alpha i}dr}{\sqrt{(1-e^{2\alpha i}r^2)(1-c^2e^{2\alpha i}r^2)}};\]
ayant séparé la partie reelle\Sic{M0521} de l'imaginaire, il les discute dans plusieurs cas différens; mais nous n'avons pu saisir aucun résultat de quelque importance.

Depuis la page 125 il est question de la fonction \(\lambda\theta\); surtout la théorie des transformations rationnelles est étudiée d'une manière très complète p. 125--163.

Pages 164--178 traitent des cas où le module est transformé en lui même. Abel fait
\[\begin{aligned}a\omega&=\mu\omega+\nu\omega',\\ a\omega'&=\mu'\omega'+\nu'\omega,\end{aligned}\]
\(\omega\) et \(\omega'\) étant les périodes, \(a\) le multiplicateur; il en conclut
\[\begin{aligned}\frac{\omega}{\omega'}&=\frac{1}{2\nu'}[\mu-\mu'+\sqrt{(\mu-\mu')^2+4\nu\nu'}],\\ a&=\frac{1}{2}[\mu+\mu'+\sqrt{(\mu-\mu')^2+4\nu\nu'}],\end{aligned}\]
Plus bas il prend pour exemples les modules \(i(2+\sqrt{3})\), \(\sqrt{2}-1\).

\NFolio{II}{287}C. In-folio de 215 pages, qui porte la marque d'un relieur de Christiania; il est écrit en français.

\emph{Pages} 2--12 traitent de la transformation des intégrales elliptiques de la seconde et de la troisième espèce. C'est une continuation de la dernière partie du livre B.

\emph{Pages} 14--56 traitent presque exclusivement des équations algébriques. Jusqu'à la page 28 il s'agit de la résolution des équations par radicaux en général. Le reste consiste pour la plupart de calculs sur la division en sept parties égales des périodes de la fonction elliptique \(\lambda\theta\) définie par les équations
\[\int\frac{dx}{\sqrt{1+2\sqrt{3}x^2+x^4}}=\theta,\quad x=\lambda\theta.\]
C'est l'une des fonctions mentionnées dans la dernière partie du livre B. Pages 51, 52 on trouve une ébauche de l'introduction et une table des matières du mémoire XXV du premier tome. Il faut croire que ces deux pages furent écrites vers la fin du mois de mars 1828.

\emph{Pages} 64--83 contiennent le morceau intitulé “Mémoire sur les fonctions transcendantes de la forme \(\int y dx\), où \(y\) est une fonction algébrique de \(x\)”, que nous avons imprimé t. II, \Go{fr-f-II-206}{p. 206}--216.

\emph{Pages} 88--107 sont remplies de calculs qui paraissent être faits pendant la rédaction du mémoire XIX du premier tome, “Solution d'un problème général” etc.

\emph{Pages} 128--164 contiennent le “Mémoire sur la résolution algébrique des équations”, imprimé au second tome.

Le reste du livre contient des calculs concernant les fonctions elliptiques, qui semblent faites\Sic{M0525} à l'occasion des derniers travaux d'Abel, surtout du “Précis d'une théorie etc.” Il y a aussi quelques calculs sur les équations différentielles qui sont satisfaites par les périodes des fonctions elliptiques, et de plus l'ébauche de la lettre à \emph{Legendre} qu'on trouve t. II, \Go{fr-f-II-271}{p. 271}--279.

Les livres B et C embrassent le temps depuis le retour d'Abel en Norvège au mois de mai 1827 jusqu'à sa dernière maladie, qui survint en janvier 1829; le premier paraît être terminé et le second entamé à peu près au commencement de l'année 1828.

D. Cahier in-quarto de 136 pages, écrit en français. La première page porte le titre “\emph{Remarques sur divers points de l'analyse par N. H. Abel, 1\textsuperscript{er} cahier}”, et la date “\emph{le 3 sept. 1827}”.

\emph{Pages} 5, 6 on trouve indiqué le théorème suivant: Toute fonction algébrique déterminée par une équation du degré \(m\) satisfait à une équation différentielle linéaire de l'ordre \(m-1\). Page 66 contient un calcul par lequel Abel détermine la forme de la racine d'une équation abélienne dont le degré est un nombre premier donné, et dont les coefficiens sont des nombres rationnels. Le reste du cahier est rempli de calculs sur les \NFolio{II}{288}séries infinies, les équations abéliennes et les intégrales dont les variables passent par des valeurs imaginaires. Il paraît écrit en même temps que le livre B.

E. Cahier in-quarto de 192 pages écrit en norvégien. Il contient ce qui paraît être des extraits de traités de mathématiques lus par Abel étant encore élève du gymnase de Christiania. Ce sont pour la plupart des développemens en séries, mais on y trouve aussi d'autres choses, par exemple la résolution des équations binômes au moyen des fonctions trigonométriques, celle des équations du troisième et du quatrième degré. Le cahier paraît être fini déjà en 1820.

Des feuilles libres la partie la plus intéressante consiste de dix morceaux qui traitent des fonctions elliptiques, en conservant la première notation d'Abel: \(\varphi\alpha\), \(f\alpha\), \(Fa\Sic{U0529}\). Ce sont des feuilles in-octavo d'un papier mince, ou des fragmens de telles feuilles, remplies d'une écriture serrée; elles semblent faites pour être envoyées par la poste. Voici leur contenu

N\textsuperscript{o} 1 contient le commencement d'un mémoire intitulé: \emph{Recherches sur les fonctions elliptiques. Second mémoire.}

N\textsuperscript{os} 2, 3 traitent des relations qui ont lieu entre les quantités \(\varphi\frac{m\omega+\mu\varpi i}{2n+1}\).

N\textsuperscript{os} 4--8 sont des fragmens d'une théorie de la transformation moins générale que celle de la “Solution d'un problème général etc.”; les deux périodes \(\omega\) et \(\varpi i\) sont divisées chacune par un nombre différent.

N\textsuperscript{o} 9 traite de la résolution de l'équation de division des périodes.

N\textsuperscript{o} 10 le théorème d'Abel appliqué à la fonction \(\varphi\alpha\).

Nous avons imprimé les n\textsuperscript{os} 1, 2, 9 sous le titre “Fragmens sur les fonctions elliptiques”; le n\textsuperscript{o} 3 ne contient que les dernières lignes d'un paragraphe et le commencement du suivant; n\textsuperscript{o} 10 a conservé la place qu'il avait dans l'édition de \emph{Holmboe} (Démonstration de quelques formules elliptiques).

Des autres feuilles nous avons publié deux, t. I, \Go{fr-f-I-609}{p. 609}. Une feuille est peut-être un fragment d'un mémoire qu'Abel présenta en 1824 au Sénat Académique de l'Université de Christiania; il y traite de l'intégration des différentielles de la forme \(\frac{P dx}{\sqrt{\varphi x}}\) au moyen des fonctions algébriques, logarithmiques et exponentielles. Le reste offre moins d'interêt\Sic{M0527}; il y en a des feuilles d'ont\Sic{M0528} nous n'avons pu deviner le sens.

\ShortRule
De ces manuscrits le cahier D appartient à M. \emph{Bjerknes}, et le cahier E à M. \emph{Broch.} Les autres appartiennent à la bibliothèque de l'Université de Christiania, qui possède en outre onze lettres d'Abel à \emph{Holmboe} et deux lettres de \emph{Crelle} à Abel. La seconde des \NFolio{II}{289}deux lettres qu'Abel a adressées à \emph{Legendre} est aussi conservée; elle appartient maintenant à M. \emph{Weierstrass.}

Il existe bien quelques autres lettres d'Abel, mais excepté une lettre à \emph{Hansteen}, elles ne contiennent rien d'un intérêt scientifique.

L'Académie Royale des Sciences de Berlin possède les manuscrits qui ont servi à l'impression des cinq mémoires d'Abel qui furent publiés dans le quatrième tome du Journal de \emph{Crelle} (t. I, mém. XXIV--XXVIII de la présente édition), et à celle des extraits des lettres d'Abel qui se trouvent dans le cinquième tome. Ce sont des copies des originaux d'Abel que \emph{Crelle} a fait prendre, et sur lesquelles il a fait un grand nombre de corrections, sans doute sur la demande d'Abel, qui n'était pas sûr de son français. Ces corrections se distinguent aisément de l'écriture du copiste. Dans les notes suivantes, quand nous aurons à parler de ces copies, nous les nommerons simplement les copies de \emph{Crelle.}

\PaperStart{II-notes1}{2}{II. Notes des éditeurs, tome I}{1}
\NFolio{II}{290}\PaperTitle{NOTES AUX MÉMOIRES DU TOME I.}
\ShortRule
\emph{Le mémoire} I fut publié en norvégien dans le Magasin des Sciences naturelles, tome I, fascicule 1, Christiania 1823.

\emph{Le mémoire} II fut publié en norvégien dans le Magasin des Sciences naturelles, tome II, fascicules 1 et 2. Dans l'édition de \emph{Holmboe} les numéros 1 et 4 ont été supprimés, le premier, sans doute, parce que le même problème a été traité depuis par Abel (t. I, mém. IX.)

\Go{fr-f-I-11}{\emph{Page} 11}, ligne 16. Au lieu de \(AM=s\) on lit dans le Magasin \(KM=s\), ce qui est en contradiction avec l'équation:
\[dt=-\frac{ds}{h}.\]
Cette inexactitude est corrigée vers la fin du numéro (p. 18 ligne 8) par la phrase: “\emph{le point le plus bas est fixe}”, que nous avons supprimée, en effectuant la correction.

Comme l'a remarqué M. \emph{Bertrand} (Annali di matematica pura ed applicata, série I, t. 1), les formules du numéro 2 sont inexactes, l'intégrale double qui exprimerait \(\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})\) étant évidemment nulle. Au sujet du numéro 3 M. \emph{Bertrand} fait une observation historique: que l'expression des nombres de \emph{Bernoulli} était déjà trouvée en 1814 (Mémoires des Savants étrangers t\Sic{M0532} 1, p. 736, an. 1827), et que la formule qui exprime \(\sum\varphi x\) appartient à \emph{Plana} (Mémoires de Turin t. 25, 1820).

\Right{\emph{Sylow.}}
\emph{Mémoire} III. En 1821, avant de quitter le gymnase, Abel crut un moment avoir trouvé la résolution par radicaux de l'équation générale de\Sic{XII_290} cinquième degré, et chercha même à faire présenter par l'intermédiaire de \emph{Hansteen} un mémoire sur ce sujet à la Société Royale des Sciences de Copenhague. Mais quand on lui demanda une déduction plus détaillée et l'application à un exemple numérique, il découvrit lui même l'erreur \NFolio{II}{291}qu'il avait commise. Loin de se rebuter il se proposa de trouver cette résolution ou d'en démontrer l'impossibilité. Le mémoire III fut rédigé en français, et Abel le fit imprimer à ses frais.

\Right{\emph{Sylow.}}
\emph{Le mémoire} IV fut publié en norvégien dans le Magasin des Sciences naturelles, tome III, fascicule 2, Christiania 1825.

\Go{fr-f-I-34}{\emph{Page} 34}, ligne 10. La formule (1) n'est\Sic{E291} pas généralement juste. Aussi les formules trouvées dans le mémoire ne valent qu'en des cas particuliers.

\Go{fr-f-I-35}{\emph{Page} 35}, ligne 12. Après cette ligne \emph{Holmboe} avait intercalé dans son édition la phrase suivante:

“\emph{Maintenant on tire de l'équation} (1) \emph{en intégrant}
\[\int\varphi x.dx=\int\int e^{vx}dx fv dv=\int e^{vx}\frac{fv}{v}dv;\]
\emph{donc}
\[\sum\varphi x=\int\varphi x dx-\frac{1}{2}\varphi x+2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\int e^{vx}fv.\sin vt dv.\text{”}\]

\Go{fr-f-I-39}{\emph{Page} 39}, ligne 6. Dans son édition \emph{Holmboe} avait ajouté à la fin du mémoire le morceau suivant que nous reproduisons, parce qu'il est peut-être tiré d'un manuscrit d'Abel.

“\emph{On peut aussi par ce qui précède trouver la valeur de la série}
\[\varphi a-\varphi(a+1)+\varphi(a+2)-\varphi(a+3)+\cdots.\]
\emph{En effet, en mettant \(\varphi(2x)\) au lieu de \(\varphi x\), et \(\frac{1}{2}a\) au lieu de \(a\), on obtiendra}
\[\begin{aligned}&\varphi a+\varphi(a+2)+\varphi(a+4)+\cdots\\ &\quad=\frac{1}{2}\int_a^{\frac{1}{0}}\varphi x dx+\frac{1}{2}\varphi a-2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(a+2t\sqrt{-1})-\varphi(a-2t\sqrt{-1})}{2\sqrt{-1}},\end{aligned}\]
\emph{donc}
\[\begin{aligned}&2\varphi a+2\varphi(a+2)+2\varphi(a+4)+\cdots\\ &\quad=\int_a^{\frac{1}{0}}\varphi x dx+\varphi a-2\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-1}\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}.\end{aligned}\]
\emph{En retranchant l'équation} (6) \emph{de cette équation, on obtiendra, toutes réductions faites:}
\[\begin{aligned}&\varphi a-\varphi(a+1)+\varphi(a+2)-\varphi(a+3)+\cdots\\ &\quad=\frac{1}{2}\varphi a-2\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-e^{-\pi t}}\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}.\end{aligned}\]

\emph{Soit par exemple \(\varphi x=\frac{1}{x}\) on aura}
\[\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}=-\frac{t}{a^2+t^2}\]
\emph{donc}
\[\frac{1}{a}-\frac{1}{a+1}+\frac{1}{a+2}-\frac{1}{a+3}+\cdots=\frac{1}{2a}+2\int_0^{\frac{1}{0}}\frac{t dt}{(a^2+t^2)(e^{\pi t}-e^{-\pi t})}\] \NFolio{II}{292}\emph{et en faisant \(a=1\),}
\[\log 2-\frac{1}{2}=2\int_0^{\frac{1}{0}}\frac{t dt}{(1+t^2)(e^{\pi t}-e^{-\pi t})}.\text{”}\]

Voyez au reste le mémoire II, n\textsuperscript{o} 4 (tome I, p. 25).

\Right{\emph{Lie.}}
\emph{Le mémoire} V, inséré en norvégien dans les Mémoires de la Société Royale Norvégienne des Sciences, tome II, Throndhjem 1824--1827, n'a pas été imprimé dans l'édition de \emph{Holmboe}, comme il dit lui-même, parce que les résultats en sont contenus dans deux mémoires posthumes, t. II, \Go{fr-f-II-43}{p. 43}--54 de notre édition.

\Go{fr-f-I-45}{\emph{Page} 45}, ligne 2. Le numérateur \(\left(\psi\frac{\varphi'}{\varphi}+f'\right)^{(p+p'+1)}\) doit être remplacé par \(\left(\psi\frac{\varphi'}{\varphi}+\psi f'\right)^{(p+p'+1)}\), de sorte que la valeur correcte de \(\varphi(pp')\)\Sic{M0535} devient
\[\varphi(p,p')=\frac{(p+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}+\frac{\left(\psi\frac{\varphi'}{\varphi}+\psi f'\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)}.\]
Nous n'avons pas corrigé cette faute, qui affecte plusieurs des formules suivantes, parce qu'il aurait fallu refaire entièrement les formules de l'article \emph{f}, p. 51--52.

\Right{\emph{Lie.}}
Le mémoire VI, rédigé en français par Abel, fut traduit en allemand par \emph{Crelle} et inséré dans le Journal de \emph{Crelle}, tome I, fascicule 1, qui fut publié à ce qu'il paraît au mois de février ou mars 1826.

Le mémoire VII fut écrit pendant le séjour d'Abel en Allemagne en 1825; il était rédigé en français, mais en l'insérant dans le premier cahier de son Journal, \emph{Crelle} le traduisit en allemand. La publication eut lieu dans les premiers mois de l'an 1826.

\Go{fr-f-I-67}{\emph{Page} 67}, lignes 24--29. Voici le texte du Journal de Crelle:

\emph{Wenn \(f(x',x'',\ldots)\) und \(\varphi(x'x'',\ldots)\)\Sic{M0536} zwei ganze Functionen sind, so ist klar, dass der Quotient}
\[\frac{f(x',x'',\ldots)}{\varphi(x',x'',\ldots)}\]
\emph{ein besonderer Fall der Resultate der drei ersten Operationen ist, welche rationale Functionen geben. Man kann also eine rationale Function als das Resultat der Wiederholung dieser Operation betrachten.}

Ce passage est sans doute le résultat d'une inadvertance du traducteur. Ce qu'a voulu dire Abel nous paraît si évident que nous avons cru devoir corriger le texte.

\Go{fr-f-I-72}{\emph{Page} 72}. La proposition qui termine le § I a été critiquée par \emph{Hamilton} (Transactions of the R. Irish Acad. Vol. XVIII, Part II, p. 248, Dublin 1839) et par M. \emph{Königsberger} (Mathematische Annalen herausgegeben von \emph{Clebsch} und \emph{Neumann}, Bd. I, p\Sic{M0537} 168, Leipzig 1870). En effet, si la fonction algébrique \(v\) est primitivement de l'ordre \(\mu\), elle sera après la transformation généralement de l'ordre \(\mu+1\) et du degré 1. M. \emph{Königsberger} ajoute avec raison que cela n'infirme pas les conclusions suivantes.

\NFolio{II}{293}\Go{fr-f-I-83}{\emph{Page} 83}. Un autre point que \emph{Hamilton} trouve obscur est la démonstration du théorème de la page 83. Il faut avouer qu'elle aurait pu être plus courte et plus claire; mais quant à la rigueur elle est à l'abri de toute objection sérieuse. Le seul point qu'on pourrait revoquer\Sic{M0539} en doute serait les équations \(v_1+v_2=\varphi x_1\), \(v_2+v_3=\varphi x_2\) etc. Pour les justifier, il suffit de faire voir qu'il existe une substitution des cinq quantités qui transforme \(v_1\) en \(v_2\), en remplaçant \(x_1\) par une autre lettre \(x_2\). Or dans le cas contraire il faudrait que chaque substitution qui change \(v_1\) en \(v_2\) laisse \(x_1\) à sa place, mais on se convaincra aisément que dans cette supposition le nombre de valeurs de \(v_1\) serait un nombre pair. La même chose aurait encore lieu, si la fonction \(\varphi x_1\) était symétrique par rapport aux cinq quantités \(x_1,x_2\ldots x_5\).

\Go{fr-f-I-87}{\emph{Page} 87}. L'article du Bulletin de \emph{Férussac} que nous avons placé après le mémoire n'est pas signé, mais Abel s'en est déclaré auteur dans une lettre à \emph{Holmboe} (voyez t. II, \Go{fr-f-II-260}{p. 260}). L'article fut suivi de quelques lignes du redacteur\Sic{M0540}, \emph{Saigey}; les voici:

“\emph{Note du rédacteur.} Dans un \emph{Mémoire sur l'insolubilité des équations algébriques générales d'un degré supérieur au quatrième} (\emph{Société Italienne des Sciences} tome 9) et dans sa \emph{Théorie générale des équations} (\emph{ibid.}), \emph{Ruffini}, géomètre italien, mort il y a quelques années, a démontré la proposition qui fait le sujet de cet article; un second mémoire du même auteur sur \emph{l'insolubilité des équations algébriques générales d'un degré supérieur au quatrième, soit algébriquement, soit d'une manière transcendante}, se trouve dans les Mémoires de l'Instit. nat. italien, t. I, part. 2. Ce dernier mémoire avait été lu le 22 novemb. 1805. Dans les \emph{Mémoires de l'Institut imp. et roy. de Milan}, tome 1, un autre auteur fait voir que l'impossibilité de la résolution de l'équation générale du cinquième degré est contradictoire avec une proposition que nous ne pouvons rapporter ici, ou du moins il demande la solution d'une difficulté qui n'avait pas été prévue. M. \emph{Cauchy} a revu la démonstration de Ruffini, et il en a fait un rapport favorable à \emph{l'Académie des sciences}, il y a quelques années. D'autres géomètres avouent n'avoir pas compris cette démonstration, et il y en a qui ont fait la remarque très-juste que \emph{Ruffini} en prouvant trop, pourrait n'avoir rien prouvé d'une manière satisfaisante; en effet, on ne conçoit pas comment une équation du cinquième degré, par exemple, n'admettrait pas de racines \emph{transcendantes}, qui équivalent à des séries infinies de termes algébriques, puisqu'on démontre que toute équation de degré impair a nécessairement une racine \emph{quelconque.} M. \emph{Abel}, au moyen d'une analyse plus profonde, vient de prouver que de telles racines ne peuvent exister algébriquement; mais il n'a pas résolu négativement la quéstion\Sic{U0541} de l'existence des racines transcendantes. Nous recommandons cette question aux géomètres qui en ont fait une étude spéciale”.

Le point faible du raisonnement de \emph{Ruffini}, c'est qu'il suppose, sans démonstration, que les radicaux qui concourent à la résolution de l'équation s'expriment rationnellement par les racines. Ce défaut de son raisonnement, ou plutôt un défaut analogue, a contribué à produire le résultat faux dont parle \emph{Saigey}; il y a d'ailleurs aussi d'autres objections à faire à cette partie de ses travaux, au reste si pleins de mérite.

\Right{\emph{Sylow.}}
\NFolio{II}{294}\emph{Les mémoires} VIII, IX et X rédigés en français furent publiés en traduction allemande dans le deuxième fascicule du premier tome du Journal de \emph{Crelle.} La publication eut lieu à ce qu'il paraît en juin 1826.

La formule développé\Sic{M0545} dans le mémoire X est un cas spécial d'une formule donnée antérieurement par \emph{Cauchy} dans ses Exercices de Mathématiques, II\textsuperscript{ème} livraison, page 53 équation (36).

\Right{\emph{Lie.}}
\emph{Le mémoire} XI rédigé en français fut publié en traduction allemande dans le Journal de \emph{Crelle} tome I, fascicule 2. La publication eut lieu à ce qu'il paraît en juin 1826.

\Go{fr-f-I-133}{\emph{Page} 133}, lignes 7--9. Voici le texte du Journal de \emph{Crelle:}
\[\mu_{m+n}=a^{\pm1}\mu_{n-1}.\]
\emph{Das Zeichen \(+\) muss genommen werden, wenn \(n\) gerade ist, und das Zeichen \(-\), wenn \(n\) ungerade ist.}

\Go{fr-f-I-141}{\emph{Page} 141}, ligne 6--7 en remontant. Voici le texte du journal de \emph{Crelle:}

\emph{Wenn man Zähler und Nenner des Differentials mit \(x\) multiplicirt.}

\Right{\emph{Lie.}}
\emph{Mémoire} XII. Dans le Recueil des Savants Étrangers le mémoire est suivi d'une note de \emph{Libri} que nous reproduisons:

“L'Académie m'ayant fait l'honneur de me charger de surveiller l'impression de ce Mémoire, je me suis appliqué à corriger, autant que possible, les fautes d'impression. Cependant, n'ayant pas le manuscrit sous les yeux au moment où je livrais les épreuves, je ne saurais me flatter d'avoir toujours réussi. Il m'a semblé que dans certains endroits (notamment dans les conséquences et les développements numériques tirés de l'inégalité 103), il y avait quelques inexactitudes de calcul: mais je ne me suis pas cru autorisé à rien changer dans ce beau travail. J'ai donc obtenu de l'Académie la permission d'insérer ici cette note, que je ne saurais terminer sans exprimer encore une fois mon admiration pour l'illustre géomètre de Christiania, dont la science déplorera toujours la fin prématurée”.

Il nous a paru très désirable de pouvoir collationner le mémoire imprimé avec l'original, et M. \emph{Lie} obtint en 1874 de l'Académie des Sciences de Paris la permission de consulter le manuscrit d'Abel; mais il fut constaté dans les archives de l'Académie, que le manuscrit ne s'y est pas trouvé après l'impression du mémoire. Quant à la remarque de \emph{Libri}, nous renvoyons aux notes suivantes.

\Go{fr-f-I-153}{\emph{Pages} 153}, 154. Les formules (23) doivent être interprétées de la manière suivante: Les lettres \(\beta_1,\beta_2,\ldots\beta_\alpha\) désignent les valeurs de \(x\) qui annulent l'une ou l'autre des fonctions \(F_0x\), \(f_2x\); les exposans \(\mu_1,\mu_2,\ldots\mu_\alpha\), \(m_1,m_2,\ldots m_\alpha\) sont donc nuls ou positifs; ensuite \(k_1,k_2,\ldots k_\alpha\) désignent aussi des nombres nuls ou positifs, mais on suppose que \(k_1\leqq\mu_1+m_1\), \(k_2\leqq\mu_2+m_2\), \(\ldots k_\alpha\leqq\mu_\alpha+m_\alpha\). En posant \NFolio{II}{295}\[\frac{Rx}{f_2x.F_0x}=\frac{R_1x}{\theta_1x}\]
on a donc opéré une réduction quelconque de la première fraction, sans toutefois supposer que la seconde soit irréductible. Ce dernier point résulte de la remarque faite p. 160: “on peut faire la même supposition dans tous les cas”.

\Go{fr-f-I-156}{\emph{Pages} 156}--159. La détermination des coefficiens \(A_1A_2\ldots A_\nu\) souffre d'une incorrection qui influe sur une grande partie des formules suivantes. En effet, on trouve
\[\begin{gathered}A_\nu=\left[\frac{(x-\beta)^\nu R_3x}{\theta_1x}\right]_{(x=\beta)};\quad A_{\nu-1}=\left[\frac{d}{dx}\frac{(x-\beta)^\nu.R_3x}{\theta_1x}\right]_{(x=\beta)};\\ \ldots A_1=\frac{1}{\Gamma\nu}\left[\frac{d^{\nu-1}}{dx^{\nu-1}}\frac{(x-\beta)^\nu R_3x}{\theta_1x}\right]_{(x=\beta)},\end{gathered}\]
tandis qu'Abel écrit
\[A_\nu=\frac{\Gamma(\nu+1)R_3\beta}{\theta_1^\nu\Sic{M0548}\beta}=p;\quad A_{\nu-1}=\frac{dp}{d\beta};\quad A_{\nu-2}=\frac{d^2p}{\Gamma3.d\beta^2};\quad\ldots A_1=\frac{d^{\nu-1}p}{\Gamma\nu.d\beta^{\nu-1}}.\]

Il y a deux manières d'interpréter ces formules. D'abord on peut regarder \(\beta\) comme un symbole qui désigne successivement chacune des quantités \(\beta_1\beta_2\ldots\beta_\alpha\); c'est ce qui est le plus naturel, mais dans ce cas la différentiation par rapport à \(x\) ne peut être remplacée par une différentiation par rapport à \(\beta\), à moins qu'on n'ait le soin de regarder les coefficiens de la fonction \(R_3x\) comme constans lors même qu'ils contiennent les quantités \(\beta_1,\beta_2,\ldots\beta_\alpha\). Si au contraire on regarde \(\beta\) comme une quantité entièrement indéterminée, qu'on n'égale aux constantes \(\beta_1,\beta_2,\ldots\beta_\alpha\) qu'après la différentiation, cet inconvénient est écarté, mais alors il faudra remplacer \(\theta_1^{(\nu)}x\) par \(\Gamma(\nu+1)\frac{\theta_1x}{(x-\beta)^\nu}\), c'est-à-dire qu'on fera
\[\begin{aligned}&\text{pour}\quad\beta=\beta_1,\quad\theta_1^{(\nu)}x=\Gamma(\nu_1+1)(x-\beta_2)^{\nu_2}(x-\beta_3)^{\nu_3}\ldots(x-\beta_\alpha)^{\nu_\alpha},\\ &\text{pour}\quad\beta=\beta_2,\quad\theta_1^\nu\Sic{M0547}(x)=\Gamma(\nu_2+1)(x-\beta_1)^{\nu_1}(x-\beta_3)^{\nu_3}\ldots(x-\beta_\alpha)^{\nu_\alpha}\\ &\text{etc.}\end{aligned}\]

Il est à peine nécessaire d'ajouter qu'avec la première interprétation les formules finales seront correctes, si les fonctions \(f_1(x,y)\) et \(\theta y\) sont indépendantes des quantités \(\beta_1,\beta_2,\ldots\beta_\alpha\).

Il paraît qu'Abel a mêlé les deux manières de voir, car dans la formule (34) il remplace la lettre \(\beta\) par \(x\), et dans la suite du mémoire il emploie tour à tour \(x\) et \(\beta\).

Pour écrire les formules d'une manière correcte, le plus commode serait peut-être de représenter la fonction \(\frac{\theta_1x}{(x-\beta)^\nu}\) par une nouvelle lettre, par exemple en posant
\[\vartheta_ix=(x-\beta_1)^{\nu_1}(x-\beta_2)^{\nu_2}\ldots(x-\beta_{i-1})^{\nu_{i-1}}(x-\beta_{i+1})^{\nu_{i+1}}\ldots(x-\beta_\alpha)^{\nu_\alpha};\]
on aura alors, en regardant \(\beta\) comme une indéterminée, qu'on remplace après la différentiation par \(\beta_1,\beta_2,\ldots\beta_\alpha\), \NFolio{II}{296}\[\sum\frac{R_3x}{\theta_1x.F'x}=\sum{}'\frac{1}{\Gamma\nu}\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{R_3\beta}{\vartheta\beta}\sum\frac{1}{(x-\beta)F\Sic{XII_296}x}\right).\]
Par là on aura, au lieu des formules (33) et (34), les suivantes:
\[dv=-\Pi\frac{R_1x}{\theta_1x.Fx}+\sum{}'\frac{1}{\Gamma\nu}\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{R_1\beta}{\vartheta\beta.F\beta}\right),\]
ou bien
\[\begin{gathered}dv=-\Pi\frac{R_1x}{\theta_1x.Fx}+\sum{}'\frac{1}{\Gamma\nu}\frac{d^{\nu-1}}{dx^{\nu-1}}\left(\frac{R_1x}{\vartheta x.Fx}\right),\\ (x=\beta_1,\beta_2,\ldots\beta_\alpha).\end{gathered}\]
Au lieu des équations (38) et (39) on aura donc
\[\begin{gathered}\sum\frac{f_1(x,y)}{f_2x.\chi'y}\log\theta y=\varphi x,\\ \frac{F_2x}{\vartheta x}\sum\frac{f_1(x,y)}{\chi'y}\log\theta y=\varphi_1x,\\ v=C-\Pi\varphi x+\sum{}'\frac{1}{\Gamma\nu}\frac{d^{\nu-1}\varphi_1x}{dx^{\nu-1}}.\end{gathered}\]

Il nous paraît superflu de répéter ces remarques pour les formules plus spéciales qui se trouvent en grand nombre dans la suite du mémoire.

\Go{fr-f-I-161}{\emph{Page} 161}, lignes 13--16. Le texte du Recueil des Savants Étrangers est:

“\emph{Or, en observant que ces quantités \(a,a',a'',\ldots\) sont toutes arbitraires, il est clair que la fonction \(\sum\frac{f_1(x,y)}{\chi'(y)}\log\theta y\) développée suivant les puissances descendantes de \(x\), on aura la formule suivante:}
\[R\log x=\left\{\begin{aligned}&A_0x^{\mu_0}+A_1x^{\mu_0-1}+\cdots\\ &+A_{\mu_0}+\frac{A_{\mu_0+1}}{x}+\frac{A_{\mu_0+2}}{x^2}+\cdots.\Sic{M0551}\end{aligned}\right.\]

C'est évidemment une faute d'écriture, ou d'Abel ou de \emph{Libri.}

\Go{fr-f-I-162}{\emph{Page} 162}, lignes 1--6 en remontant. On peut justifier cette assertion par le raisonnement suivant, qui coïncide avec celui dont M. \emph{Elliot} a fait usage dans son mémoire sur les intégrales abéliennes (Annales scientifiques de l'École Normale supérieure, année 1876, p. 404--406):

Si les inégalités (52) n'avaient pas lieu, il faudrait que, dans le développement de \(f_1(x,y)\) suivant les puissances descendantes de \(x\), les termes les plus élevés se détruisissent. Soit \(f_1(x,y)=\sum Ax^ry^\varrho\), et considérons les termes \(Ax^ry^\varrho\) et les valeurs de \(y\) pour lesquelles la différence
\[h(Ax^ry^\varrho)-(h\chi'y-1)\]
est maximum. Adoptons les notations employées par Abel aux paragraphes 5 et 7, seulement en désignant par \(y_i\) une quelconque des valeurs
\[y^{(k^{(i-1)}+1)},\quad y^{(k^{(i-1)}+2)},\quad\ldots y^{(k)^{(i)}\Sic{M0552}},\]
et soient \NFolio{II}{297}\[Ax^ry_i^\varrho+A_1x^{r_1}y_i^{\varrho_1}+\cdots+A_\nu x^{r_\nu}y_i^{\varrho_\nu}\tag{a}\]
les termes en question, ordonnés suivant les puissances descendantes de \(y_i\). Cela posé, il faudrait en premier lieu que la valeur de
\[h(x^{r_j}y_i^{\varrho_j})-(h\chi'y_i-1)\]
n'augmentât pas en remplaçant \(y_i\) par \(y_{i-1}\) ou par \(y_{i+1}\). Or, puisque
\[\begin{gathered}h\chi'y_i-h\chi'y_{i+1}=(n-k_i-1)(\sigma_i-\sigma_{i+1}),\\ h\chi'y_{i-1}-h\chi'y_i=(n-k_{i-1}-1)(\sigma_{i-1}-\sigma_i),\end{gathered}\]
cela donne pour \(\varrho_j\) les limites suivantes:
\[\begin{gathered}\varrho_j\geqq n-k_i-1,\\ \varrho_j\leqq n-k_{i-1}-1,\end{gathered}\]
donc on aurait
\[\varrho-\varrho_\nu\leqq k_i-k_{i-1}=n_i\mu_i.\]
En second lieu il faudrait que le polynôme (\emph{a}) s'annulât en faisant \(y_i=a_ix^{\sigma_i}\). On aurait donc d'abord
\[\begin{gathered}r_1=r+p_1m_i,\quad r_2=r+p_2m_i,\quad\ldots r_\nu=r+p_\nu m_i,\\ \varrho_1=\varrho-p_1\mu_i,\quad\varrho_2=\varrho-p_2\mu_i,\quad\ldots\varrho_\nu=\varrho-p_\nu\mu_i,\end{gathered}\]
\(p_1,p_2,\ldots p_\nu\) étant des nombres entiers et positifs, et puis
\[Aa_i^{p_\nu\mu_i}+A_1a_i^{(p_\nu-p_1)\mu_i}+\cdots+A_\nu=0.\]
Cette équation devrait être satisfaite par les \(n_i\mu_i\) valeurs de \(a_i\), qui par hypothèse sont toutes distinctes, de sorte que \(p_\nu\) serait au moins égal à \(n_i\), c'est-à-dire qu'on aurait
\[\varrho-\varrho_\nu\geqq n_i\mu_i.\]
Il faudrait donc que
\[\begin{gathered}\varrho=n-k_{i-1}-1,\\ \varrho_\nu=n-k_i-1.\end{gathered}\]
On en tire
\[h(x^{r_\nu}y_i^{\varrho_\nu})-(h\chi'y_i-1)=h(x^{r_\nu}y_{i+1}^{\varrho_\nu})-(h\chi'y_{i+1}-1).\]

La fonction \(f_1(x,y)\) contiendrait donc aussi les \(n_{i+1}\) termes:
\[A_\nu x^{r_\nu}y^{\varrho_\nu}+B_1x^{r_1'}y^{\varrho_1'}+\cdots+B_{\nu'}x^{r'_{\nu'}}y^{\varrho'_{\nu'}},\]
qui se détruisent en faisant \(y_{i+1}=a_{i+1}x^{\sigma_{i+1}}\), et où \(\varrho'_{\nu'}=n-k_{i+1}-1\). En continuant ce raisonnement on parviendrait à un dernier groupe de termes:
\[Cx^{r''}y^{\varrho''}+\cdots+C_{\nu''}x^{r''_{\nu''}}y^{\varrho''_{\nu''}},\]
qui devraient se détruire dans la supposition de \(y=a_\varepsilon x^{\sigma_\varepsilon}\), et où l'on aurait
\[\varrho''\leqq n-k_{\varepsilon-1}-1=n_\varepsilon\mu_\varepsilon-1.\]
On aurait donc une équation en \(a_\varepsilon\) du degré \(n_\varepsilon\mu_\varepsilon-1\), qui serait satisfaite par les \(n_\varepsilon\mu_\varepsilon\) valeurs différentes de \(a_\varepsilon\), ce qui est absurde.

\NFolio{II}{298}\Go{fr-f-I-166}{\emph{Pages} 166}, 167. En cherchant le nombre \(\beta'\), Abel ne parle pas des cas où \(\frac{\mu'}{m'}+1\) est égal ou supérieur à \(n'\mu'\). Mais si l'on examine ces cas, on verra que la valeur trouvée de \(\beta'\) est correcte toutes les fois que la fonction cherchée \(f_1(x,y)\) existe réellement. Si elle n'existe pas, l'équation \(\chi y=0\) est, ou linéaire en \(x\), ou de la forme
\[y^2+(Ax+B)y+Cx^2+Dx+E=0.\]

\Go{fr-f-I-169}{\emph{Page} 169}, lignes 9, 10 en remontant: “\emph{Alors la formule dont il s'agit cesse d'avoir lieu}”. Abel a voulu dire que si l'équation \(r=0\) a des racines constantes, l'équation (43), dont il est parti, cesse d'avoir lieu, et doit être remplacée par la formule (40); il se propose de démontrer que la formule (59) a toujours lieu, pourvu seulement que la fonction \(\frac{f_1(x,y)}{\chi'y}\) reste finie pour \(x=\beta_1,\beta_2,\ldots\beta_\alpha\).

\Go{fr-f-I-173}{\emph{Page} 173}, ligne 16. En écrivant l'équation
\[h(q_my^m)=hq_m+mhy\]
Abel suppose que la fonction \(q_m\) ne soit pas nulle; le cas où l'on voudrait omettre quelques-unes des puissances de \(y\) n'est donc pas traité.

\Go{fr-f-I-179}{\emph{Page} 179}, lignes 2--4. On lit dans les Mémoires présentés par divers Savants: “\emph{c'est-à-dire entre \(n-1-k^{(m)}\) et \(n-1-k^{(m+1)}\); il est clair que le second membre de cette équation sera toujours positif si \(m\geqq\delta+1\), et toujours négatif si \(m\leqq\delta-1\)}”.

Ce sont évidemment des fautes d'impression ou d'écriture

\Go{fr-f-I-179}{\emph{Page} 179}, inégalités (103). \emph{Libri} a remarqué qu'il y a quelques inexactitudes dans les conséquences tirées des inégalités (103). En effet, il ne suffit pas que le nombre \(\theta_\delta\) y satisfasse; il faut en outre que la quantité
\[(\varrho_\delta-\varrho_{\delta+1})[\theta_\delta\sigma_\delta+(1-\theta_\delta)\sigma_{\delta+1}]\]
soit un nombre entier, condition qu'il n'est pas toujours possible de remplir pour des valeurs données de \(\varrho_\delta\) et \(\varrho_{\delta+1}\). Mais on voit aisément qu'en prenant pour \(\varrho_m\) les valeurs les plus grandes possibles, savoir \(\varrho_m=n-1-k^{(m-1)}\), on peut faire \(\theta_\delta=1\); de même, si l'on prend \(\varrho_m=n-k^{(m)}\), on peut faire \(\theta_\delta=0\).

\Head{\emph{Remarques sur les nombres \(\gamma\) et \(\mu-\alpha\).}}
En déterminant au cinquième paragraphe le nombre \(\gamma\), Abel n'a eu qu'à calculer le nombre des intégrales de la forme \(\int\frac{f_1(x,y)dx}{\chi'y}\), indépendantes les unes des autres, qui conservent des valeurs finies pour une valeur infinie de \(x\). Donc, si la courbe représentée par l'équation \(\chi y=0\) n'a pas de point multiple dans le fini, si les points multiples situés à l'infini sont compatibles avec les équations (50), c'est-à-dire si la courbe a seulement deux points multiples situés à l'infini sur les axes des coordonnées, si de plus les développemens des diverses valeurs de \(y\) suivant les puissances descendantes de \(x\) se distinguent par leurs premiers termes, le nombre \(\gamma\) est celui que \emph{Riemann} a depuis désigné par \(p\) (Journal f. d. reine u. angew. Math. t. 54).

\NFolio{II}{299}Au septième paragraphe au contraire, où il cherche la valeur du nombre \(\mu-\alpha\), Abel a dû avoir égard aux singularités que puisse présenter la courbe pour des valeurs finies de \(x\). Il suppose en effet que le nombre des équations de condition à satisfaire pour que la fonction entière \(r\) soit divisible par le polynôme indépendant des paramètres \(F_0x\), soit égal à \(hF_0x-A\). Dans le calcul de \(\mu-\alpha\) il ne fait plus expressément les mêmes suppositions sur les développemens des valeurs de \(y\); mais ayant trouvé d'abord \(\mu-\alpha=\gamma-A\) (104), il ajoute que dans certains cas spéciaux on peut réduire le degré de la fonction \(r\) de \(A'\) unités, en établissant entre les paramètres un nombre \(A'-B\) d'équations de condition, et que dans ces cas la valeur minimum de \(\mu-\alpha\) sera \(\gamma-A-B\). Cela arrive évidemment quand deux ou plusieurs valeurs de \(y\), développées suivant les puissances descendantes de \(x\), commencent par un même terme. On peut donc dire que dans l'équation (107)
\[\mu-\alpha=\gamma-A-B,\]
la lettre \(A\) désigne la réduction que subit la valeur minimum de \(\mu-\alpha\) par la présence de singularités situées dans le fini, tandis que \(-B\) désigne la correction qu'il faut ajouter à la valeur trouvée de \(\gamma\) (62), dans le cas où deux ou plusieurs valeurs de \(y\) ne se distinguent pas par les premiers termes de leurs développement\Sic{M0556} suivant les puissances descendantes de \(x\).

En somme Abel a complètement déterminé la valeur minimum qu'on peut ordinairement donner au nombre \(\mu-\alpha\) pour une équation fondamentale \(\chi y=0\) d'un degré donné, dont les coefficiens sont des polynômes entiers de \(x\) de degrés donnés; il a indiqué seulement la réduction qu'elle peut subir pour des valeurs spéciales des coefficiens de ces polynômes.

Mais la portée de la formule (62) est beaucoup plus grande: elle suffit pour trouver la valeur du nombre \(A\) dans un cas très étendu. En effet, si l'on suppose qu'il n'y ait pas de points multiples situés à l'infini sur l'axe des \(y\), l'ordre de la courbe sera \(n\) ou \(n+1\). Admettons qu'il soit \(n\) (l'autre cas donnera le même resultat\Sic{M0557} par un raisonnement semblable), et que par suite \(m^{(i)}\leqq\mu^{(i)}\), et faisons, pour avoir la valeur de \(\gamma\) dans le cas où il n'y a aucune singularité, \(\varepsilon=1\), \(m'=\mu'=1\), \(n'=n\), nous aurons
\[\gamma=\frac{(n-1)(n-2)}{2}.\]

On aura évidemment la même valeur, si l'on fait \(m^{(i)}=\mu^{(i)}=1\), et qu'on remplace ensuite \(n^{(i)}\) par \(n^{(i)}\mu^{(i)}\), donc
\[\begin{aligned}\frac{(n-1)(n-2)}{2}=n'\mu'&\left\{\frac{n'\mu'-1}{2}+n''\mu''+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-n'\mu'+1\\ +n''\mu''&\left\{\frac{n''\mu''-1}{2}+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-n''\mu''\\ &+\Dots\\ &+n^{(\varepsilon)}\mu^{(\varepsilon)}\left\{\frac{n^{(\varepsilon)}\mu^{(\varepsilon)}-1}{2}\right\}-n^{(\varepsilon)}\mu^{(\varepsilon)},\end{aligned}\] \NFolio{II}{300}ce qui est d'ailleurs facile à vérifier. Donc si l'on désigne par \(\Delta\) la réduction du nombre \(\mu-\alpha\) causée par un point multiple situé à l'infini sur l'axe des \(x\), on a
\[\begin{aligned}\Delta=n'(\mu'-m')&\left\{\frac{n'\mu'-1}{2}+n''\mu''+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-\frac{n'(\mu'-1)}{2}\\ +n''(\mu''-m'')&\left\{\frac{n''\mu''-1}{2}+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-\frac{n''(\mu''-1)}{2}\\ &+\Dots\\ &+n^{(\varepsilon)}(\mu^{(\varepsilon)}-m^{(\varepsilon)})\frac{n^{(\varepsilon)}\mu^{(\varepsilon)}-1}{2}-\frac{n^{(\varepsilon)}(\mu^\varepsilon\Sic{M0560}-1)}{2},\end{aligned}\]
formule qui a lieu toutes les fois que les divers développemens de \(y\) se distinguent par leurs premiers termes. Si \(m'=\mu'=1\), les \(n'\) valeurs correspondantes de \(y\) n'appartiennent pas au point considéré, mais dans ce cas les termes contenant \(m',\mu',n'\) disparaissent. On peut donc admettre que les nombres \(m^{(i)},\mu^{(i)},n^{(i)}\) n'ont rapport qu'aux valeurs que prend \(y\) dans le voisinage du point singulier. On en déduit par une transformation la formule analogue pour un point singulier à l'origine des coordonnées:
\[\begin{aligned}\Delta=n'm'&\left\{\frac{n'\mu'-1}{2}+n''\mu''+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-\frac{n'(\mu'-1)}{2}\\ +n''m''&\left\{\frac{n''\mu''-1}{2}+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-\frac{n''(\mu''-1)}{2}\\ &+\Dots\\ &+n^{(\varepsilon)}m^{(\varepsilon)}\frac{n^{(\varepsilon)}\mu^{(\varepsilon)}-1}{2}-\frac{n^{(\varepsilon)}(\mu^{(\varepsilon)}-1)}{2}.\end{aligned}\tag{b}\]

Ici \(\frac{m^{(i)}}{\mu^{(i)}}\) désigne l'exposant de \(x\) dans le premier terme du développement d'une valeur de \(y\) suivant les puissances ascendantes de \(x\), et l'on a
\[0<\frac{m'}{\mu'}<\frac{m''}{\mu''}<\frac{m'''}{\mu'''}<\cdots<\frac{m^{(\varepsilon)}}{\mu^{(\varepsilon)}}.\]

\Go{fr-f-I-183}{\emph{Page} 183}--185. Dans la détermination numérique de \(\theta_1,\theta_2,\theta_3\) il s'est glissé quelques fautes de calcul, indiquées dans la note de \emph{Libri.} En redressant ces fautes, qui influent sur presque toutes les valeurs numériques du reste du paragraphe, il est devenu nécessaire de supprimer la phrase suivante: “\emph{La fonction \(q_0\) peut être de trois degrés différents \(\theta,\theta+1,\theta+2\)}” qui se trouvait après les mots “\emph{où \(\theta\) est le degré de la fonction \(q_{12}\)}” au bas de la page 184. D'après le calcul d'Abel toutes les fonctions \(q\) seraient de degrés complètement déterminés, hormis seulement \(q_0\).

\Go{fr-f-I-188}{\emph{Page} 188}, équation (122). Abel dit que les fonctions \(r_1,r_2,\ldots r_\varepsilon\) ne doivent pas avoir de facteurs égaux. Mais puisqu'il dit page 200 que la valeur trouvée (172) de \(\mu-\alpha\) est la plus petite possible, il faut croire qu'il suppose encore la décomposition telle \NFolio{II}{301}qu'il n'y ait pas de facteur commun à deux de ces fonctions. Ce n'est que dans cette supposition que l'équation (172) donne réellement la valeur minimum de \(\mu-\alpha\), comme il est aisé de voir par une discussion de la formule.

\Go{fr-f-I-191}{\emph{Page} 191}, équation (141). Pour utiliser la singularité que présente la fonction \(y\) pour les valeurs de \(x\) qui annulent le polynôme \(r_m\), Abel veut rendre tous les termes de la fonction \(\theta y\) divisibles par une puissance de \(r_m^{\frac{1}{n}}\). En désignant cette puissance par \(r_m^{\theta_m+\frac{\alpha_m}{n}}\), il faut pour cela que \(q_\pi\) soit divisible par \(r_m^{\theta_m-E\frac{\pi\mu_m-\alpha_m}{n}}\). L'exposant \(\theta_m-E\frac{\pi\mu_m-\alpha_m}{n}\) devant être un nombre nul ou positif, il faut que
\[\theta_m\geqq E\frac{(n-1)\mu_m-\alpha_m}{n}.\]
C'est la seule condition à imposer au nombre \(\theta_m\); l'équation (141) n'est pas en vérité nécessaire, quoique Abel en ait fait usage à la page 197 (ligne 12). En effet, si en calculant \(\alpha\) (pages 196, 197), on substitue pour \(\delta_{m,0}+\delta_{m,1}+\cdots+\delta_{m,n-1}\) la valeur équivalente:
\[n\theta_m+\alpha_m-\frac{n-1}{2}\mu_m+\frac{n-k_m}{2},\]
et qu'on élimine les quantités \(\delta_{m,\varrho}\) [équation (168)] par l'équation (142), on trouve la formule (171) sans avoir recours à la relation
\[\theta_m=\frac{n-1}{2}\mu_m-\frac{n_m-1}{2}k_m,\]
issue de (141).

\Go{fr-f-I-193}{\emph{Page} 193} équations (153) et page 197 équation (170). En désignant par \(\frac{\beta_m}{n}\) la plus petite des fractions \(k_{m,\pi}\), l'équation (146) fait voir que \(\theta y\) est divisible par \(r_m^{\theta_m+\frac{\alpha_m+\beta_m}{n}}\). Donc si l'on veut que \(n\theta_m+\alpha_m\) soit l'exposant de la plus grande puissance de \(r_m\) qui divise le polynôme \(r\), ce qui est exigé par les équations (153), il faut que \(\beta_m\) soit nul; en d'autres termes, il faut que \(\alpha_m\) soit divisible par le plus grand facteur commun aux nombres \(\mu_m\) et \(n\).

\Go{fr-f-I-200}{\emph{Page} 200}, lignes 12--15. Abel dit que la valeur de \(\mu-\alpha\), donnée par la formule (172), est la plus petite possible. On peut vérifier l'exactitude de cette assertion au moyen de la formule (\emph{b}) page 300.

On a en effet le cas où le nombre \(B\) est nécessairement nul, et où la formule dont nous parlons est applicable. Pour avoir le nombre \(\Delta\) pour une valeur de \(x\) qui annule le facteur \(r_m\), il faut faire \(\varepsilon=1\), \(m'=\mu_m'\), \(\mu'=n_m\), \(n'=k_m\), d'où il résulte:
\[\Delta=k_m\mu_m'\frac{k_mn_m-1}{2}-\frac{k_m(n_m-1)}{2}=\mu_m\frac{n-1}{2}-\frac{n-k_m}{2},\]
En faisant la somme des nombres \(\Delta\) pour toutes les valeurs de \(x\) qui annulent la fonction \(y\), on obtient \NFolio{II}{302}\[\begin{aligned}\sum\Delta=&\frac{n-1}{2}(\mu_1hr_1+\mu_2hr_2+\cdots+\mu_\varrho hr_\varrho\Sic{M0565})\\ &-\left(\frac{n-k_1}{2}hr_1+\frac{n-k_2}{2}hr_2+\cdots+\frac{n-k_\varepsilon}{2}hr_\varepsilon\right).\end{aligned}\]
D'autre part on a par la formule (139)
\[\gamma=\frac{n-1}{2}(\mu_1hr_1+\mu_2hr_2+\cdots+\mu_\varepsilon hr_\varepsilon)-\frac{n+n'}{2}+1.\]
Donc
\[\gamma-\sum\Delta=\mu-\alpha=\frac{n-k_1}{2}hr_1+\frac{n-k_2}{2}hr_2+\cdots+\frac{n-k_\varepsilon}{2}hr_\varepsilon-\frac{n+n'}{2}+1,\]
ce qui est l'équation (172).

\Go{fr-f-I-201}{\emph{Page} 201}, ligne 11--20. Puisque \(h\frac{fx.\varphi x}{s_m(x)}\) est un nombre entier, il est évident que \(\varphi x\) n'est pas généralement du degré zéro, mais cette circonstance n'infirme pas les conclusions suivantes.

\Go{fr-f-I-203}{\emph{Pages} 203}--208. Nous avons changé les \(\alpha\) désignant dans les Mémoires présentés les coefficiens du polynôme \(v_0x\) en des \(a\), pour les distinguer des \(\alpha\) désignant les coefficiens de \(\varphi x\); en outre nous avons redressé quelques fautes insignifiantes d'écriture ou d'impression.

\Right{\emph{Sylow.}}
\emph{Le mémoire} XIII, qui ne se trouve pas dans l'édition de \emph{Holmboe}, fut publié en janvier 1827 dans les Annales de Mathématiques pures et appliquées de \emph{Gergonne}, tome XVII.

\emph{Le mémoire} XIV fut inséré dans la quatrième livraison du Journal de \emph{Crelle}, laquelle parut au mois de février ou de mars 1827, comme nous l'apprend une lettre d'Abel à \emph{Holmboe} (voyez t. II, \Go{fr-f-II-262}{p. 262}). Il fut rédigé en français pendant l'hiver 1825--1826 et puis traduit en allemand par \emph{Crelle.}

\Go{fr-f-I-223}{\emph{Page} 223}. La démonstration du théorème IV a été trouvée difficile à comprendre (Voyez Journal de mathématiques pures et appliquées publié par \emph{Joseph Liouville}, année 1862, p. 253), mais elle nous semble tout à fait rigoureuse. En effet on peut prendre \(m\) assez grand pour que \(p\) soit numériquement moindre que \(\frac{1}{3}\varepsilon\); cela fait, si l'on détermine \(\beta\) de sorte que la valeur absolue de \(\varphi\alpha-\varphi(\alpha-\beta)\) soit moindre que \(\frac{1}{3}\varepsilon\), celle de \(f\alpha-f(\alpha-\beta)\), ou de
\[\varphi\alpha-\varphi(\alpha-\beta)+\psi(\alpha)-\psi(\alpha-\beta)\]
devient moindre que \(\varepsilon\), \(\varepsilon\) désignant une quantité donnée, aussi petite qu'on voudra.

Il est même possible que la rédaction originale d'Abel (lignes 11--14 en remontant) ait été la suivante:

“\emph{On pourra donc prendre \(m\) assez grand pour qu'on ait, pour toute valeur de \(\alpha\) égale ou inférieure à \(\delta\),}
\[\psi\alpha=\omega\text{”}.\]

\NFolio{II}{303}\Go{fr-f-I-224}{\emph{Page} 224}. La démonstration du théorème V a un point faible. En effet il ne suffit pas que \(\psi x=\omega\), il faut encore qu'on ait \(\psi(x-\beta)=\omega\); or il est possible que la valeur de \(m\) qui satisfait à cette condition soit dépendante de \(\beta\), et qu'elle dépasse tout nombre donné à mesure que \(\beta\) converge vers zéro; si cela a lieu, on ne peut admettre la supposition de
\[\varphi x-\varphi(x-\beta)=\omega,\]
puisque la forme de la fonction \(\varphi\) dépend de \(\beta\).

Toutefois le théorème subsiste pourvu que le terme général \(v_m\delta^m\), pour toutes valeurs de \(x\) depuis \(x-x'\) jusqu'à \(x+x''\), reste moindre qu'une même quantité positive \(M\), indépendante de \(m\). Dans ce cas, en effet, les valeurs absolues de \(\psi x\) et de \(\psi(x-\beta)\) sont moindres que \(M\frac{\left(\frac{\alpha}{\delta}\right)^m}{1-\frac{\alpha}{\delta}}\); on peut donc prendre \(m\) assez grand pour qu'on ait
\[\psi x<\frac{1}{3}\varepsilon,\quad\psi(x-\beta)<\frac{1}{3}\varepsilon.\]
Maintenant \(m\) est un nombre déterminé, on peut donc prendre \(\beta\) assez petit pour que
\[\varphi(x)-\varphi(x-\beta)<\frac{1}{3}\varepsilon,\]
ce qui entraîne
\[f(x)-f(x-\beta)<\varepsilon.\]

Plus tard Abel a senti l'insuffisance de sa démonstration, car il y est revenu dans un de ses livres manuscrits, voyez t\Sic{M0569} II, p. 201. M. \emph{Paul du Bois-Reymond} a généralisé le théorème, et l'a muni d'une démonstration rigoureuse (Mathematische Annalen t. IV, p. 135).

\Go{fr-f-I-225}{\emph{Page} 225}. Le théorème VI est dû à \emph{Cauchy}, mais la forme nouvelle qu'il a reçue page 226 appartient à Abel.

\Go{fr-f-I-231}{\emph{Page} 231}, lignes 2 et 3: “\emph{En effet, d'après le théorème V., \(p\) et \(q\) sont évidemment des fonctions continues}”. Cette conclusion reste légitime malgré la restriction à laquelle il faut soumettre le théorème V. En effet, s'il s'agit de démontrer que \(p\) et \(q\) sont des fonctions continues de \(k\) et \(k'\) pour des valeurs données de ces variables et pour une valeur donnée de \(\alpha\), moindre que l'unité, prenons trois nombres positifs \(\varrho,r,s\), tels qu'on ait, sans égard aux signes,
\[\alpha<\varrho<1,\quad r>k,\quad s>k',\]
et remplaçons \(\alpha,k,k'\) respectivement par \(\varrho,-r,s\). En désignant par \(\delta_\mu',\lambda_\mu'\) les valeurs de \(\delta_\mu,\lambda_\mu\) ainsi obtenues, nous aurons
\[\delta_\mu'>\delta_\mu,\quad\text{et par suite}\quad\lambda_\mu'>\lambda_\mu.\]

Or, la série
\[1+\varrho\lambda_1'+\varrho^2\lambda_2'+\varrho^3\lambda_3'+\cdots\] \NFolio{II}{304}étant convergente, il est possible de choisir un nombre \(M\) plus grand que tout terme de cette série; on a donc à plus forte raison
\[M>\lambda_\mu\varrho^\mu\cos\theta_\mu\]
pour toute valeur de \(\mu\), et pour toutes les valeurs de \(k\) et \(k'\), numériquement moindres que \(r\) et \(s\); cela étant, le théorème est applicable. De la même manière on peut justifier l'emploi du théorème V p. 236, 237.

\Go{fr-f-I-233}{\emph{Page} 233}, ligne 13. Nous avons conservé la formule
\[\psi(k,k'+l')=2m\pi+\psi(k,k')+\psi(0,l')\]
intercalée par \emph{Holmboe.}

\Go{fr-f-I-239}{\emph{Page} 239}, lignes 6--8 en remontant. Le texte du Journal de \emph{Crelle} est le suivant:

“\emph{Zu dem Ende wollen wir drei Fälle unterscheiden: wenn \(k=-1\) ist, oder zwischen \(-1\) und \(-\infty\) liegt; wenn \(k\) zwischen \(0\) und \(+\infty\) liegt, und wenn \(k\) zwischen \(0\) und \(-1\) eingeschlossen ist}”.

Cette rédaction, qui laisse incertain auquel des cas il faut compter la valeur \(k=0\), doit être attribuée à une inadvertance, ou d'Abel, ou peut-être de son traducteur. Nous avons cru devoir corriger le texte, mais par une faute d'impression, qui malheureusement est restée inaperçue pendant la correction des épreuves, les mots intercalés, “égal à zéro ou”, ont été placés à tort. Lisez:

“\emph{A cet effet il faut distinguer trois cas: lorsque \(k\) est égal à \(-1\), ou compris entre \(-1\) et \(-\infty\); lorsque \(k\) est compris entre \(0\) et \(+\infty\), et lorsque \(k\) est égal à zéro ou compris entre \(0\) et \(-1\)}”.

\Go{fr-f-I-240}{\emph{Page} 240} première ligne, les mots “\emph{égal ou}” sont intercalés par nous.

\Go{fr-f-I-242}{\emph{Page} 242}, ligne 6 en remontant. Nous avons intercalé les mots: “\emph{égale à zéro ou}”. De même page 243 ligne 12, où nous avons en outre changé \(\sin\frac{\varphi}{2}\) en \(\cos\frac{\varphi}{2}\).

\Go{fr-f-I-245}{\emph{Page} 245}, ligne 9. Nous avons supprimé la parenthèse \((a=\cos\varphi,b=\sin\varphi)\) qui se trouve dans le Journal de \emph{Crelle} après l'équation \(\sqrt{a^2+b^2}=1\).

\Go{fr-f-I-247}{\emph{Page} 247}, lignes 10--13. C'est par inadvertance, sans doute, qu'Abel cite le théorème II pour prouver la convergence des séries (34). Vraisemblablement il s'est servi du théorème III; en effet, puisqu'on a
\[\cos m\varphi-\cos(m+1)\varphi+\cdots\pm\cos(m+n)\varphi=\frac{\cos(m-\frac{1}{2})\varphi\pm\cos(m+n+\frac{1}{2})\varphi}{2\cos\frac{1}{2}\varphi},\]
expression dont la valeur numérique ne peut surpasser celle de \(\frac{1}{\cos\frac{1}{2}\varphi}\), on conclut d'après le théorème III que la valeur numérique des \(n+1\) termes
\[\frac{1}{m}\cos m\varphi-\frac{1}{m+1}\cos(m+1)\varphi+\cdots\pm\frac{1}{m+n}\cos(m+n)\varphi\]
est moindre que celle de l'expression \(\frac{1}{m\cos\frac{1}{2}\varphi}\). Donc la première série (34) est convergente, si l'on n'a pas \(\varphi=(2\mu+1)\pi\).

\NFolio{II}{305}\Go{fr-f-I-250}{\emph{Page} 250}, lignes 1, 2. Voici le texte du Journal de \emph{Crelle:}

“\emph{Diese Ausdrücke gelten für jeden Werth von \(x\), wenn \(m\) positiv ist. Liegt \(m\) zwischen \(-1\) und \(0\), so muss man} 1) \emph{unter den Werthen von \(x\) in den Formeln} (1), (2), (5), (6), \emph{die Werthe \(x=2\varrho\pi-\frac{\pi}{2}\) und \(x=2\varrho\pi+\frac{\pi}{2}\),} 2) \emph{in den Formeln} (3), (4), (7), (8), \emph{die Werthe \(x=2\varrho\pi\) und \(x=(2\varrho+1)\pi\) ausnehmen.}

“\emph{In jedem anderen Falle sind die in Rede stehenden Reihen convergent}”.

\Right{\emph{Sylow.}}
\emph{Le mémoire} XV fut publié le 5 juillet 1827; vraisemblablement il fut écrit avant le retour d'Abel en Norvège, c'est-à-dire avant le mois de mai de la même année. Il était rédigé en français et fut traduit en allemand par \emph{Crelle.}

\emph{Mémoire} XVI. La première partie contenant les sept premiers paragraphes fut publié\Sic{M0571} le 20 septembre 1827 dans le second cahier du second tome du Journal de \emph{Crelle;} la seconde partie qu'Abel fit parvenir à \emph{Crelle} sous la date du 12 février 1828, fut publié\Sic{M0572} le 26 mai 1828.

Déjà en 1823, Abel avait considéré la fonction inverse des transcendantes elliptiques (voy. tom. II, \Go{fr-f-II-254}{p. 254}). Dans une lettre datée Vienne, le 16 avril 1826, il dit: “\emph{Quand je serai venu à Paris, ce qui aura lieu en juillet ou en août à peu près, je commencerai à travailler furieusement, à lire et à écrire. Alors je rédigerai mes Intégrales, ma Théorie des fonctions elliptiques etc.}” De ses lettres (T. II, p. 261, 262, 268), ainsi que des manuscrits qu'il a laissés (T. II, p. 285), on peut voir que pendant son séjour à Paris et à Berlin à la fin de 1826 et au commencement de 1827, il s'est occupé de la théorie des fonctions elliptiques. Comme on le voit, dans ses manuscrits il est question aussi de la théorie de la transformation. Comme Abel parle à plusieurs reprises, dans ses lettres de cette époque à \emph{Holmboe} et à \emph{Crelle}, de la division de la lemniscate, on peut regarder comme assuré qu'il ne l'a trouvée qu'à Paris. Abel lui-même a dit à \emph{Holmboe} “que déjà lors de son séjour à Paris en 1826, il avait achevé le plus important de ce qu'il a exposé depuis sur ces fonctions etc.” (Magasin des Sciences Naturelles, tome IX, Christiania 1828--1829). Dans la préface de son édition des Oeuvres d'Abel, publiée en 1839, \emph{Holmboe} cite les paroles d'Abel un peu différemment: “Abel me dit que lors de son séjour à Paris en 1826 il avait déjà achevé la partie essentielle des principes qu'il avançait dans la suite sur ces fonctions etc.” Probablement c'est la version la plus ancienne qui est la plus fidèle.

\Go{fr-f-I-265}{\emph{Page} 265}, ligne 3 en remontant. Plus bas (p. 314, ligne 11, 12 en remontant) Abel s'exprime d'une manière moins décisive sur le même sujet. Voyez au reste p. 527, ligne 4.

\Go{fr-f-I-294}{\emph{Page} 294}, ligne 9. Plus bas (voyez les formules 234, 236, 247, 254) Abel démontre que la fonction \(\varphi_1\beta\) est elle-même une fonction elliptique de \(\beta\) et des nouveaux modules \(c_1,e_1\). Le symbole \(\varphi_1\) nous semble même choisi pour indiquer l'analogie qui existe entre les deux fonctions \(\varphi\beta\) et \(\varphi_1\beta\). Nous ne croyons donc pas qu'Abel ait passé par “le medium des transformations” sans le soupçonner (voyez Annales de l'École \NFolio{II}{306}Normale année 1869, p. 154, ou Journal für die reine und angewandte Mathematik, tome 80, p. 247, Correspondance mathématique entre \emph{Legendre} et \emph{Jacobi}).

\Go{fr-f-I-306}{\emph{Page} 306}. Entre les formules (92) et (93), les lettres \(m\) et \(\mu\) sont confondues plusieurs fois dans le journal de \emph{Crelle} et aussi dans l'édition de \emph{Holmboe.}

\Go{fr-f-I-314}{\emph{Page} 314}, ligne 11 en remontant. Comme on le voit, Abel parle déjà dans la première partie de son mémoire de modules singuliers. Dans la seconde partie (§ X, p. 377) il s'occupe d'une classe étendue de tels modules, qu'il trouve par la théorie de la transformation.

\Go{fr-f-I-323}{\emph{Page} 323} et suiv. La méthode dont se sert Abel pour déduire les expressions des fonctions \(\varphi\alpha\), \(f\alpha\) et \(F\alpha\) en séries et en produits infinis ne nous semble pas satisfaisante dans tous ses détails.

\Go{fr-f-I-333}{\emph{Page} 333}, ligne 2. Nous avons intercalé le passage:

\emph{En vertu de l'équation} (131) \emph{le second membre prend la forme suivante}
\[\begin{aligned}&\frac{(-1)^n}{2n+1}f\beta+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega}{2n+1}\right)+f\left(\beta-\frac{m\omega}{2n+1}\right)\right]\\ &\quad+\frac{(-1)^n}{2n+1}\Sum{\mu}{1}{n}\left[f\left(\beta+\frac{\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{\mu\varpi i}{2n+1}\right)\right]\\ &\quad+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{m\omega+\mu\varpi i}{2n+1}\right)\right]\\ &\quad+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega-\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{m\omega-\mu\varpi i}{2n+1}\right)\right].\end{aligned}\]

\Go{fr-f-I-352}{\emph{Page} 352}, ligne 13 en remontant. Abel a en vue le mémoire XXV, où cependant l'application aux fonctions elliptiques ne fut pas faite.

\Go{fr-f-I-356}{\emph{Page} 356}, ligne 8 en remontant. Entre le morceau qui finit par: “\emph{Donc etc.}” et le morceau suivant qui commence par: “\emph{Toutes les racines}”, nous avons supprimé avec \emph{Holmboe} le passage suivant qui se trouve dans le journal de \emph{Crelle:}

“\emph{Cela posé: soit \(\varrho\) plus grand que \(\frac{\alpha^2+\beta^2-1}{4}-1(=\nu-1)\) et faisons}
\[\varrho=\nu+\theta\text{”}.\]

\Go{fr-f-I-366}{\emph{Page} 366}, ligne 8. Nous avons intercalé les mots: “\emph{dans la formule} (235)”.

\Go{fr-f-I-372}{\emph{Page} 372}, lignes 5--7. Ces deux phrases sont incorrectes ou du moins incorrectement formulées. Le degré de l'équation dont il s'agit peut être déduit de l'expression de l'ordre du groupe linéaire de substitutions à deux indices (voyez le Traité des Substitutions par M. \emph{C. Jordan}, p. 95).

\Go{fr-f-I-373}{\emph{Page} 373}, ligne 1. \emph{Holmboe} a intercalé les mots: “\emph{\(a_\mu\) entier}”.

\Go{fr-f-I-379}{\emph{Page} 379}, ligne 7 en remontant. \emph{Holmboe} a intercalé l'équation \NFolio{II}{307}\[a=\frac{\varphi^2\left(\frac{\omega}{3}\right)}{\varphi^2\left(\frac{\omega}{6}\right)}\frac{1}{e},\]
que nous avons gardée.

\Go{fr-f-I-383}{\emph{Page} 383}, lignes 10--13 en remontant. Voyez page 426, ligne 8 et page 526, lignes 4--5 en remontant.

\Right{\emph{Lie.}}
\emph{Le mémoire} XVII, redigé\Sic{M0574} en français, fut publié en traduction allemande le 12 janvier 1828 dans le journal de \emph{Crelle}, tome II, fascicule 4.

\Go{fr-f-I-396}{\emph{Page} 396}, ligne 11. Pour démontrer d'une manière plus satisfaisante que la fonction \(f\) déterminée par l'équation (14) satisfait à l'équation de condition, introduisons dans l'équation identique \(f\eta=f\eta\) la valeur \(\eta=\frac{1}{\alpha'}f\eta.\log\frac{f\eta}{\alpha}\) tirée de (14). Cela donne
\[f\eta=f\left(\frac{f\eta.\log\frac{f\eta}{\alpha}}{\alpha'}\right).\]
Or cette équation doit subsister identiquement pour chaque valeur de la quantité \(f\eta\), donc aussi en faisant
\[f\eta=\frac{fx.fy}{\alpha},\]
ce qui donne
\[\frac{fx.fy}{\alpha}=f\left(\frac{fx.fy.\log\frac{fx.fy}{\alpha^2}}{\alpha\alpha'}\right)\]
c'est-à-dire l'équation de condition cherchée.

\Right{\emph{Lie.}}
\emph{Le mémoire} XVIII fut publié le 25 mars 1828 dans le journal de \emph{Crelle}, tome III, fascicule 1.

\emph{Le mémoire} XIX fut publié au mois de juin 1828.

\Go{fr-f-I-404}{\emph{Page} 404}, lignes 2--5. Pour la réduction des transformations algébriques aux transformations rationnelles voyez Précis d'une théorie des fonctions elliptiques chap. II (t. I, pages 545--557).

\Go{fr-f-I-417}{\emph{Page} 417}. Nous avons ajouté aux seconds membres des formules (47) le facteur \((-1)^n\), parce que \(\frac{1}{c_1}\) et \(\frac{1}{e_1}\) sont définis comme les valeurs de \(y\) pour \(\theta=\frac{\omega}{2}\) et \(\frac{\omega'}{2}\).

\Go{fr-f-I-420}{\emph{Pages} 420}, 421. Dans la formule (56) nous avons rétabli le facteur \(-\frac{1}{\varphi\delta}\), omis par Abel; par conséquent la valeur de \(1-c_1^2y^2\) et les seconds membres des équations (59), (60), (61) diffèrent des expressions correspondantes des Astr. Nachr. par des facteurs constans.

\Go{fr-f-I-421}{\emph{Page} 421}. On ne peut supposer que \(1-e_1^2y^2\) s'annule pour \(x=\lambda\frac{\omega-\beta}{2}\) que dans le cas où le degré de la transformation est un nombre impairement pair. Si par exemple \(\lambda\left(\theta+\frac{\beta}{2}\right)\) ou \(\lambda\left(\theta+\omega+\frac{\beta}{2}\right)\) est une des racines, on aura \(\varphi\frac{\omega-\beta}{2}=\pm\varphi\frac{\omega}{2}\), \NFolio{II}{308}de sorte qu'on aura \(1-c_1^2y^2=0\) pour \(x=\lambda\frac{\omega-\beta}{2}\). Pour avoir des formules générales on supposera que \(\lambda(\theta+\beta)\) fasse partie d'un cycle de racines d'ordre \(2^\nu\), mais qu'il ne soit contenu dans aucun cycle d'ordre \(2^{\nu+1}\). Les racines seront représentées par les expressions
\[\lambda(\theta+p\varepsilon),\quad\lambda(\theta+p\varepsilon+\alpha_q),\quad\lambda(\theta+p\varepsilon-\alpha_q),\]
où
\[\left.\begin{aligned}&p=0,1,2,\ldots2^\nu-1\\ &q=\quad1,2,\ldots m\end{aligned}\right\},\quad\lambda(\theta+2^\nu\varepsilon)=\lambda\theta.\]
Le degré de l'équation \(p-qy=0\) sera par conséquent \(2^\nu(2m+1)\). Cela posé \(1-\frac{\varphi^2\theta}{\varphi^2\left(\frac{\omega-\varepsilon}{2}\right)}\) sera un carré parfait; on peut donc supposer que \(1-e_1^2y^2\) s'annule pour \(\theta=\frac{\omega-\varepsilon}{2}\). Les équations (62) subsisteront avec la seule modification qu'on aura
\[e_1=k.\varphi\frac{\omega-\varepsilon}{2}.\]
On aura de plus \(\varphi\left(\frac{\varepsilon}{2}\right)=0\), ce qui permet de décomposer le numérateur de la fonction \(\varphi\theta\) en facteurs linéaires, en se servant de la formule (56).

\Go{fr-f-I-422}{\emph{Page} 422}, lignes 3--6. Voici le texte des Astr. Nachr.:
\[\varphi\theta=\lambda\theta+\lambda(\theta+\omega)+\lambda(\theta+\alpha_1)+\lambda(\theta-\alpha_1)+\cdots+\lambda(\theta+\alpha_n)+\lambda(\theta-\alpha_n)\]
“\emph{où cette quantité se réduit à zéro pour une valeur quelconque de \(\theta\) d'où l'on pourra se convaincre aisément que \(\varphi\theta\) doit rester le même en changeant \(\theta+\omega\) en \(\theta\) c'est-à-dire \(+\theta\) en \(-\theta\)}”.

La formule (65) fut plus tard démontrée par Abel au moyen du développement de la fonction \(\lambda\) en produit (t. I, \Go{fr-f-I-434}{p. 434}--436).

\Go{fr-f-I-423}{\emph{Page} 423}. Dans le livre manuscrit C Abel démontre la formule (67) en décomposant le second membre de l'équation
\[\frac{d\psi}{d\varphi}=a\frac{\sqrt{1-e_1^2\sin^2\psi}}{\sqrt{1-e^2\sin^2\varphi}},\]
qui est une fonction rationnelle de \(\sin^2\varphi\), en fractions partielles et intégrant par rapport à \(\varphi\).

\Go{fr-f-I-425}{\emph{Page} 425}. a) Pour la décomposition des transformations on peut voir Précis d'une théorie des fonctions elliptiques, chap. IV, § 7 (t. I, \Go{fr-f-I-589}{p. 589}--593).

b) La résolubilité de l'équation \(p-qy=0\) est démontrée dans le Précis d'une théorie des fonctions elliptiques, chap. IV, § 12 (t. I, \Go{fr-f-I-604}{p. 604}--606).

Pour démontrer la proposition indiquée par les formules (70), (71) on peut établir les deux lemmes suivans: 1) Quelle que soit la transformation dont il s'agit, il est toujours possible de choisir les quantités \(\alpha_1,\alpha_2,\ldots\alpha_\nu\) telles que dans les formules (68) les nombres \(m_1,m_2,\ldots m_{\nu-1}\) deviennent égaux à zéro. 2) Toute fonction rationnelle des quantités \(\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu)\) qui ne varie pas, quand on \NFolio{II}{309}remplaçe\Sic{M0577} \(\theta\) par \(\theta+\alpha_1\), par \(\theta+\alpha_2\), \(\ldots\) et par \(\theta+\alpha_\nu\), s'exprime sous la forme \(p+q\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}\), \(p\) et \(q\) étant deux fonctions rationnelles de \(y\) (voyez t. I, \Go{fr-f-I-508}{p. 508}, t. II, \Go{fr-f-II-244}{p. 244}). Cela posé, on achèvera la démonstration par un procédé analogue à celui qui est exposé t. I, \Go{fr-f-I-496}{p. 496}, 497. C'est par inadvertance évidemment qu'Abel dit que les exposans \(n_1,n_2,\ldots n_\nu\) sont des nombres premiers entre eux; l'équation de division de l'intégrale elliptique donne l'exemple du contraire.

\Go{fr-f-I-425}{\emph{Pages} 425}, 426. Le théorème contenu dans l'article c) peut étre\Sic{M0578} démontré par les équations (13) t. I, \Go{fr-f-I-432}{p. 432}, en supposant \(c_1=c\).

Plus tard Abel s'exprima d'une manière moins décisive sur la possibilité d'exprimer les modules en question par radicaux. Voyez t. I, \Go{fr-f-I-526}{p. 526}.

\Right{\emph{Sylow.}}
\emph{Le mémoire} XX fut publié dans les Astronomische Nachrichten au mois de novembre 1828 sous le titre “\emph{Addition au mémoire sur les fonctions elliptiques, inséré dans le Nr.} 138 \emph{de ce journal}”.

\emph{Le mémoire} XXI fut publié le 3 décembre 1828 dans le journal de \emph{Crelle}, tome III, fascicule 4.

\Go{fr-f-I-451}{\emph{Page} 451}, ligne 6 en remontant. Nous avons intercalé les mots “\emph{diminué de deux unités}”.

\Right{\emph{Lie.}}
\emph{Le mémoire} XXII fut publié dans le Journal de \emph{Crelle} le 3 décembre 1828. Le titre y semble altéré par une correction de \emph{Crelle}; le voici:

“\emph{Sur le nombre des transformations différentes qu'on peut faire subir à une fonction elliptique par la substitution d'une fonction donnée du premier degré}”.

Nous avons conservé celui de l'édition de \emph{Holmboe.}

\Go{fr-f-I-461}{\emph{Page} 461}. Les équations (11) se déduisent de la formule (28) du mémoire XIX (t. I, \Go{fr-f-I-413}{p. 413}), en remarquant qu'on a
\[\begin{aligned}&\frac{p}{v}=\frac{(-1)^n}{\delta},\quad\text{pour}\quad x=\lambda\theta=\frac{1}{\sqrt{c}};\\ &\frac{p}{v}=\frac{1}{\delta\sqrt{-1}},\quad\text{pour}\quad x=\lambda\theta=\frac{1}{\sqrt{c}\sqrt{-1}};\end{aligned}\]
seulement on aura dans le premier membre de la première des équations (11) \(v-(-1)^n\delta p\) au lieu de \(v-\delta p\).

\Go{fr-f-I-465}{\emph{Page} 465}. L'équation (19) est en défaut pour la première valeur de \(\delta\), comme l'a remarqué \emph{Holmboe.} En effet on trouve, pour \(\alpha=\frac{\omega}{2n+1}\)
\[\delta=(2n+1)\frac{\pi}{\omega}.2\sqrt[4]{q^{2n+1}}\Prod{m}{1}{\infty}\left(\frac{1-q^{2m(2n+1)}}{1-q^{(2m-1)(2n+1)}}\right)^2,\]
et pour \(\alpha=\frac{\varpi i+2\mu\omega}{2n+1}\) \NFolio{II}{310}\[\delta=(-1)^n\frac{\pi}{\omega}2\sqrt[4]{q^{\frac{1}{2n+1}}.\delta_1^\mu}\Prod{m}{1}{\infty}\left\{\frac{1-\left(q^{\frac{1}{2n+1}}.\delta_1^\mu\right)^{2m}}{1-\left(q^{\frac{1}{2n+1}}.\delta_1^\mu\right)^{2m-1}}\right\}^2.\]

\Right{\emph{Sylow.}}
\emph{Le mémoire} XXIII fut publié le 3 décembre 1828 dans le journal de \emph{Crelle}, tome III, fascicule 4.

\emph{Le mémoire} XXIV fut publié le 25 janvier 1829. Dans plusieurs endroits nous avons rétabli le texte primitif d'après la copie de \emph{Crelle.}

\emph{Le mémoire} XXV, daté le 29 mars 1828, ne parut que le 28 mars 1829. Autant que nous savons, Abel s'occupa pour la première fois de cette théorie à Paris dans les derniers mois de l'an 1826. Dans le livre A, qui date de cette année, on trouve quelques pages de notices qui contiennent tout ce qui est exposé dans la première partie du mémoire jusqu'à l'équation (35).

En 1827 (livre B) il voulait rédiger ce qu'il avait trouvé, mais il ne possédait pas encore toute la théorie. On lit en effet dans une ébauche de l'introduction du mémoire une proposition erronée que voici:

“\emph{Si toutes les racines d'une équation d'un degré quelconque sont liées entre elles de la manière qu'on puisse exprimer toutes les racines rationnellement en l'une d'elles, cette équation est nécessairement résoluble algébriquement}”.

Mais il ne tarda pas à découvrir l'erreur commise, car immédiatement après il recommence, et cette fois il fait une rédaction complète de sa théorie, qui jusqu'au théorème IV ne diffère que peu de la rédaction finale, excepté seulement l'introduction. Le reste est moins achevé, quoique les résultats sont les mêmes.

Dans le livre C on trouve un brouillon de l'introduction du mémoire, et immédiatement après une sorte de table des matières. Il n'y a aucun doute que cette dernière n'ait été écrite après la rédaction finale du mémoire, puisqu'on y trouve les théorèmes et même des formules avec leurs numéros définitifs. Elle embrasse, outre ce qui fut imprimé dans le journal de \emph{Crelle}, encore un sixième et une partie au moins d'un septième paragraphe, qui y sont mentionnés dans les termes suivans:

“§ 6. \emph{Fonctions elliptiques:} \(\omega=\varpi\sqrt{2n+1}=a\varpi\)\Fn{Dans l'original on lit \(a\sqrt{2n+1}\); c'est évidemment une faute d'écriture.}. (107) \emph{Si \(\frac{m^2+2n+1}{2\mu+1}\) est un nombre entier, on trouve \(\varphi^2(m-ai)\frac{\omega}{2\mu+1}\) etc. à l'aide d'une équation du degré \(\mu\),} \((v=0)\) (116).”

“§ 7. \emph{Formules pour la transformation des fonctions ellipt.:}

\Center{(134 \emph{générale})}
\noindent \[F(\psi,e_1)=aF(\theta,e)\tag{142}\] \NFolio{II}{311}\[\left\{\begin{aligned}\text{\emph{où}}\quad e_1&=e^m.(\sin\theta_1.\sin\theta_3\ldots\sin\theta_{2m-1})^2\\ a&=\frac{\sin\theta_2\ldots\sin\theta_{2m-2}}{\sin\theta_1\ldots\sin\theta_{2m-1}}\end{aligned}\right.\tag{144}\]
\[\psi=\theta+\operatorname{arc\,tang}(\operatorname{tang}\theta.A_1)+\cdots+\operatorname{arc\,tang}(\operatorname{tang}\theta.A_{m-1})\tag{145}\]
\[A_\mu=\sqrt{1-e^2\sin^2\theta_{2\mu}}.\quad F(\theta_\mu,e)=\frac{\mu}{m}F\left(\frac{\pi}{2},e\right)\tag{146}\]
\[F(\psi',c_1')=aF(\theta',c);\quad c_1=\sqrt{1-e_1^2};\quad c=\sqrt{1-e^2}\tag{151}\]
\[\operatorname{tang}(45^0-\frac{1}{2}\psi')=\operatorname{tang}(45^0-\frac{1}{2}\theta')\frac{1-A_1\sin\theta'}{1+A_1\sin\theta'}\cdots\frac{1-A_{m-1}\sin\theta'}{1+A_{m-1}\sin\theta'}.\]

Dans le sixième paragraphe Abel voulait donc traiter le problème de la division des périodes des fonctions elliptiques dans le cas où l'on a \(\omega=\varpi\sqrt{2n+1}\). Les formules du dixième paragraphe des Recherches sur les fonctions elliptiques lui en donnait\Sic{M0582} le moyen. Notamment on en déduit sans difficulté l'existence et la résolubilité de l'équation \(v=0\). En effet, supposant que le nombre \(m\) soit pair, ce qui est permis, on trouve pour \(\varphi(m+ai)\theta\) une expression de la forme \(\varphi\theta.\frac{P}{Q}\), \(P\) et \(Q\) étant deux fonctions entières de \(\varphi^2\theta\), dont les coefficiens sont rationnels en \(e\), et qu'on peut supposer sans facteurs communs; pour \(\varphi(2\mu+1)\theta\) on a une expression analogue: \(\varphi(2\mu+1)\theta=\varphi\theta.\frac{P'}{Q'}\). Or si l'on fait \(\varphi^2\theta=x\), et qu'on désigne par \(v\) le plus grand facteur commun des polynômes \(P\) et \(P'\), il est facile de voir que les racines de l'équation \(v=0\) sont les \(\mu\) quantités \(\varphi^2\frac{r(m-ai)\varpi i}{2\mu+1}\), ou bien \(\varphi^2\frac{s(m-ai)\omega}{2\mu+1}\), \(r\) et \(s\) ayant les valeurs \(1,2,3,\ldots\mu\).

Les formules (142), (144), (145), (146) ont passé dans le mémoire “Solution d'un problème général etc.”, qui fut écrit après celui dont nous nous occupons, quoique il fût imprimé le premier (voyez t. I, \Go{fr-f-I-422}{p. 422}, 423). Sans doute Abel comptait faire d'autres applications aux fonctions elliptiques, pour lesquelles les formules de transformation des “Recherches” ne lui auraient pas suffi. On ne peut faire que des conjectures sur l'objet de ces applications ultérieures.

Dans les passages où Abel cite les Disquisitiones Arithmeticæ de \emph{Gauss}, nous avons remplacé les chiffres des pages par ceux des articles pour faciliter l'emploi des Oeuvres de \emph{Gauss.}

\Go{fr-f-I-491}{\emph{Page} 491}. L'équation (42) devient illusoire si \(v_1\) est nul. Mais puisque dans le calcul précédent on peut remplacer \(v_1\) par \(v_i\) pourvu que \(i\) soit premier à \(\mu\), il est évident que, si \(\mu\) est un nombre premier, le procédé indiqué conduit toujours à une expression de \(x\) qui n'a que \(\mu\) valeurs différentes. Si au contraire \(\mu\) est un nombre composé, la quantité \(v_i\) pourrait être nulle pour toutes les valeurs de \(i\) qui sont premières à \(\mu\). Pour avoir dans ce cas une expression qui a la propriété voulue, soient
\[\begin{gathered}x=\frac{1}{\mu}\left(-A+v_a^{\frac{1}{\mu}}+v_b^{\frac{1}{\mu}}+\cdots+v_k^{\frac{1}{\mu}}\right),\\ v_a^{\frac{1}{\mu}}=x+\alpha^a\theta x+\alpha^{2a}\theta^2x+\cdots+\alpha^{(\mu-1)a}\theta^{\mu-1}x,\end{gathered}\] \NFolio{II}{312}\[\begin{gathered} v_b^{\frac{1}{\mu}}=x+\alpha^b\theta x+\alpha^{2b}\theta^2x+\cdots+\alpha^{(\mu-1)b}\theta^{\mu-1}x, \\ \Dots \\ \alpha=\cos\frac{2\pi}{\mu}+\sqrt{-1}\sin\frac{2\pi}{\mu}. \end{gathered}\]
En faisant de plus
\[V^{\frac{1}{\mu}}=v_a^{\frac{m}{\mu}}v_b^{\frac{n}{\mu}}\ldots v_k^{\frac{p}{\mu}},\]
il est facile de voir qu'on pourra choisir les nombres \(m\), \(n\), \(\ldots p\) telles\Sic{M0586} que les radicaux \(v_a^{\frac{1}{\mu}}\), \(v_b^{\frac{1}{\mu}}\), \(\ldots v_k^{\frac{1}{\mu}}\) s'expriment comme il suit:
\[v_a^{\frac{1}{\mu}}=\frac{A}{V}V^{\frac{a_1}{\mu}}, \quad v_b^{\frac{1}{\mu}}=\frac{B}{V}V^{\frac{b_1}{\mu}}, \quad \ldots v_k\Sic{M0587}=\frac{K}{V}V^{\frac{k_1}{\mu}}.\]

\Go{fr-f-I-493}{\emph{Page} 493}. \emph{Théorème} V. Dans le manuscrit dont nous avons parlé plus haut (livre B), Abel fait l'observation suivante:

“\emph{Dans le cas où \(\mu\) est un nombre impair on peut même se dispenser de l'extraction de la racine carrée}”.

On a en effet
\[\begin{gathered} \varrho=a, \\ v_1=c+d\sqrt{-1}=(\sqrt{a})^{\mu}(\cos\delta+\sqrt{-1}\sin\delta), \end{gathered}\]
donc
\[\sqrt{\varrho}=\frac{a^{\frac{\mu+1}{2}}\cos\delta}{c}=\frac{a^{\frac{\mu+1}{2}}\sin\delta}{d}.\]
Dans la copie de \emph{Crelle} cette remarque n'est faite que pour l'équation qui détermine la quantité \(\cos\frac{2\pi}{2n+1}\).

\Go{fr-f-I-506}{\emph{Page} 506} en haut Abel paraît répéter l'énoncé de \emph{Gauss} sans se souvenir qu'il traite un problème un peu différent. Il vient en effet de prouver que pour déterminer les quantités \(\cos\frac{2k\pi}{2n+1}\) il suffit

1) de diviser la circonférence entière du cercle en \(n\) parties égales,

2) de diviser l'arc \(\delta\) en \(n\) parties égales,

3) d'extraire la racine carrée de la quantité \(\varrho\).

Dans les Disquisitiones Arithmeticæ art. 360 l'expression “sectio circuli” signifie la détermination des quantités \(\cos\frac{2k\pi}{2n+1}\) et \(\sin\frac{2k\pi}{2n+1}\). Toutefois, si \(n\) est un nombre impair, les opérations indiquées ci-dessus suffisent aussi pour la détermination des sinus, et de plus le radical \(\sqrt{\varrho}\) peut être éliminé.

\Go{fr-f-I-507}{\emph{Page} 507}. La copie de \emph{Crelle} contient encore quelques lignes du commencement du sixième paragraphe:

\NFolio{II}{313}\Head{\SecMark{II-notes1-s173}{§ 6. Application aux fonctions elliptiques.}§ 6.}
\Head{\emph{Application aux fonctions elliptiques.}}
“\emph{Dans les recherches sur les fonctions elliptiques insérées dans le cahier II, tome II de ce Journal j'ai démontré que les deux quantités}
\[\varphi\left(\frac{\omega}{2n+1}\right), \quad \varphi\left(\frac{\varpi i}{2n+1}\right)\]
\emph{seront racines d'une même équation}
\[R=0 \tag{77}\]
\emph{du degré \((2n+1)^2-1\)}”.

“\emph{La fonction \(\varphi\alpha=x\) est déterminée par la formule}
\[\int\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}=\alpha.\text{”} \tag{78}\]

Cela est rayé par un trait de crayon qui enlève en même temps la note qui se trouve au bas de la page 507, et qui ne fut pas imprimée dans le Journal. La date “\emph{Christiania, le 29 mars 1828}”, paraît être de la main de \emph{Crelle}.

A la fin du mémoire on trouve dans le Journal la note suivante:

“L'auteur de ce mémoire donnera dans une autre occasion des applications aux fonctions elliptiques. (Note du réd.)”

\Right{\emph{Sylow.}}
\emph{Le mémoire} XXVI fut publié le 28 mars 1829 dans le Journal de \emph{Crelle}, tome IV, fascicule 2. La copie nous a servi en plusieurs endroits à rétablir le texte original corrompu par des corrections de \emph{Crelle}. Voyez tome II, page 251--253.

\emph{Le mémoire} XXVII fut publié le 28 mars 1829 dans le Journal de \emph{Crelle}, tome IV, fascicule 2. Dans la copie la date paraît être ajoutée par \emph{Crelle}. Le 6 janvier Abel était à Froland et vraisemblablement déjà malade.

\Right{\emph{Lie.}}
\emph{Mémoire} XXVIII. A la mort d'Abel le “Précis d'une théorie des fonctions elliptiques” était encore inachevé. Les trois premiers chapitres furent publiés le 10 juin 1829, le quatrième et le commencement du cinquième chapitre le 31 juillet 1829. Nous y avons pu ajouter quelques pages d'après un fragment du manuscrit d'Abel retrouvé en 1874. Avec cela il faut croire qu'on possède presque toute la première partie du mémoire. Nous n'avons rien trouvé dans les papiers d'Abel qui nous paraisse appartenir à la seconde partie.

A plusieurs endroits nous avons rétabli le texte primitif d'après la copie de \emph{Crelle}.

\Go{fr-f-I-522}{\emph{Page} 522}, ligne 3 en remontant. C'est par inadvertance, sans doute, qu'Abel dit qu'on peut avoir \(\lambda(\theta_1+\theta_2+\cdots+\theta_\mu)\) égal à l'infini. En effet on a (voyez t. II, \Go{fr-f-II-194}{p. 194})
\[d\theta_1+d\theta_2+\cdots+d\theta_\mu=0;\]
or en faisant \NFolio{II}{314}\[\begin{gathered} p=(1+c^2)x^{\frac{\mu}{2}}-2x^{\frac{\mu}{2}-2}, \\ q=2x^{\frac{\mu}{2}-2}, \end{gathered}\]
les quantités \(\lambda\theta_1\), \(\lambda\theta_2\), \(\ldots\lambda\theta_\mu\) s'annulent toutes, d'où l'on conclut:
\[\begin{gathered} \theta_1+\theta_2+\cdots+\theta_\mu=0, \\ \lambda(\theta_1+\theta_2+\cdots+\theta_\mu)=0. \end{gathered}\]
Cela n'est nullement en désaccord avec ce qui est dit p. 535, article B.

\Go{fr-f-I-523}{\emph{Page} 523}. Dans les formules du n\textsuperscript{o} 6 nous avons corrigé quelques fautes d'écriture. On obtient ces formules comme corollaire quand on traite de la résolution de l'équation de transformation du degré \(2\mu+1\). En faisant
\[\alpha=\frac{2m\varpi+m'\omega i}{2\mu+1},\]
\[y=a\frac{x\left(1-\frac{x^2}{\lambda^2\alpha}\right)\left(1-\frac{x^2}{\lambda^22\alpha}\right)\ldots\left(1-\frac{x^2}{\lambda^2\mu\alpha}\right)}{(1-c^2x^2\lambda^2\alpha)(1-c^2x^2\lambda^22\alpha)\ldots(1-c^2x^2\lambda^2\mu\alpha)}, \tag{\(a\)}\]
on a
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=a\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=ad\theta.\]

Pour résoudre l'équation (\(a\)), on est porté à considérer la fonction
\[\psi_r\theta=\sum\delta^{rp}\lambda(\theta+p\alpha), \quad (p=0, 1, 2, \ldots 2\mu).\]
Or puisqu'on a \(\psi_r(\theta+\alpha)=\delta^{-r}\psi_r\theta\), les fonctions \((\psi_r\theta)^{2\mu+1}\), \((\psi_{-r}\theta)^{2\mu+1}\), \(\psi_r\theta.\psi_{-r}\theta\) s'expriment en fonction entière de \(y\) et du radical \(\sqrt{(1-y^2)(1-c_1^2y^2)}\), (voyez t. II, \Go{fr-f-II-244}{p. 244}--250), et l'on voit aisément qu'on peut faire
\[\begin{gathered} (\psi_r\theta)^{2\mu+1}=\left(\frac{ac_1}{c}\right)^{2\mu+1}[p_r+q_r\Delta(y,c_1)], \\ (\psi_{-r}\theta)^{2\mu+1}=\left(\frac{ac_1}{c}\right)^{2\mu+1}[p_r-q_r\Delta(y,c_1)], \end{gathered}\]
\[\psi_r\theta.\psi_{-r}\theta=\left(\frac{ac_1}{c}\right)^2(y^2-f_r^2), \tag{\(b\)}\]
d'où l'on tire
\[p_r^2-q_r^2[\Delta(y,c_1)]^2=(y^2-f_r^2)^{2\mu+1}.\]

Il est facile de voir que \(p_r\) est une fonction impaire, \(q_r\) une fonction paire de \(y\); on peut donc conclure que la valeur de la constante \(f_r\) est contenue dans l'expression
\[\lambda_1\frac{m_1\varpi_1+m_1'\omega_1i}{2\mu+1},\]
en désignant par \(\lambda_1\), \(2\varpi_1\), \(\omega_1i\) respectivement la fonction elliptique et les périodes relatives au module \(c_1\). En faisant dans l'équation (\(b\)) \(\theta=0\), on trouve pour \(f_r\) cette autre expression: \NFolio{II}{315}\[f_r=\pm\frac{c}{ac_1}\psi_r(0)=\pm\frac{2ic}{ac_1}\left\{\lambda\alpha.\sin\frac{2r\pi}{2\mu+1}+\lambda2\alpha.\sin\frac{4r\pi}{2\mu+1}+\cdots+\lambda\mu\alpha.\sin\frac{2\mu r\pi}{2\mu+1}\right\}. \tag{\(c\)}\]

Si l'on fait \(\alpha=\frac{\omega i}{2\mu+1}\), la constante \(f_r\) devient réelle; on a donc dans ce cas \(f_r=\lambda_1\frac{m_1\varpi_1}{2\mu+1}\). Maintenant l'équation (\(b\)) montre que l'une des fonctions \(\psi_r\theta\), \(\psi_{-r}\theta\), s'annule pour \(y=\lambda_1\frac{m_1\varpi_1}{2\mu+1}\), c'est-à-dire pour \(\theta=\frac{m_1\varpi}{2\mu+1}\). D'ailleurs, à des valeurs différentes de \(r\) répondent évidemment des valeurs différentes de \(m_1\); on a donc, pour une valeur quelconque de \(m_1\) et pour une valeur convenablement choisie de \(r\),
\[\lambda\frac{m_1\varpi}{2\mu+1}+\delta^r\lambda\frac{m_1\varpi+\omega i}{2\mu+1}+\delta^{2r}\lambda\frac{m_1\varpi+2\omega i}{2\mu+1}+\cdots+\delta^{2\mu r}\lambda\frac{m_1\varpi+2\mu\omega i}{2\mu+1}=0.\]
En faisant \(\alpha=\frac{2\varpi}{2\mu+1}\), on trouve la seconde formule. Nous avons généralisé ces résultats dans un mémoire inséré dans les Comptes rendus de la Société des Sciences de Christiania, année 1864, p. 68, dont voici la conclusion:

Si l'on pose
\[\begin{aligned} \varpi'&=m\varpi+n\omega i, \\ \omega'&=m'\varpi+n'\omega i, \end{aligned}\]
\(m\) et \(n\) n'ayant pas un même facteur commun avec \(2\mu+1\), on a pour un module quelconque
\[\begin{gathered} \sum\delta^{4pq(mn'-m'n)}\lambda\frac{2p\varpi'+2q\omega'}{2\mu+1}=0. \\ (p=0, 1, \ldots 2\mu). \end{gathered}\]
Il n'y a pas de doute que c'est de la manière indiquée ci-dessus qu'Abel a trouvé ces relations remarquables; les fragmens qu'on trouve imprimés t. II, \Go{fr-f-II-250}{p. 250}, 251 le démontrent assez clairement. La manière la plus expéditive de les vérifier est pourtant le développement en séries. Voici une vérification que M. \emph{Kronecker} a eu l'obligeance de nous communiquer dans une lettre datée le 25 mai 1876:

“Nach \emph{Jacobi's} Fundam. pag. 101 Formel 19 ist:
\[\begin{gathered} \frac{ikK}{\pi}\sin\operatorname{am}\frac{2Kx}{\pi}=\sum\limits_{\mu}\sum\limits_{\nu}q^{\frac{1}{2}\mu\nu}(e^{\nu xi}-e^{-\nu xi}) \\ (\mu, \nu=1, 3, 5, 7\ldots) \end{gathered}\]
also
\[\begin{gathered} \frac{ikK}{\pi}\sum e^{\frac{4rs\pi i}{n}}\sin\operatorname{am}\left(\frac{4rK+2sK'i}{n}\right)=\sum\limits_{r,\mu,\nu}q^{(\mu n+2s)\frac{\nu}{2n}}e^{\frac{2r\pi i}{n}(2s+\nu)}-\sum\limits_{r,\mu,\nu}q^{(\mu n-2s)\frac{\nu}{2n}}e^{\frac{2r\pi i}{n}(2s-\nu)}. \\ (r=0, 1, \ldots n-1) \end{gathered}\]
Hierbei ist um die Convergenz zu wahren \(s<\frac{n}{2}\) vorauszusetzen wenn \(s\) positiv, oder \(-s<\frac{n}{2}\) wenn \(s\) negativ ist. Bei der Summation über \(r=0, 1, \ldots n-1\) bleiben nur \NFolio{II}{316}diejenigen Glieder übrig, bei denen \(2s+\nu\) und resp. \(2s-\nu\) durch \(n\) theilbar ist, also wo
\[2s+\nu=\lambda n \quad \text{und resp.} \quad \nu-2s=\lambda'\nu\Sic{M0593}\]
wird. Dabei sind \(\lambda\) und \(\lambda'\) \emph{positiv} \(\left(\text{da } s^2<\frac{n^2}{4}\right)\), und jene Summe wird also
\[n\sum\limits_{\mu,\lambda}q^{(\mu n+2s)(\lambda n-2s)\frac{1}{2n}}-n\sum\limits_{\mu,'\Sic{M0594}\lambda'}q^{(\mu'n-2s)(\lambda'n+2s)\frac{1}{2n}},\]
und diese Differenz ist offenbar Null, da \(\mu'=\lambda\) und \(\lambda'=\mu\) gesetzt werden kann, da \(\lambda\), \(\lambda'\) ebenfalls alle positive ungraden Zahlen bedeuten. Also ist
\[\begin{gathered} \sum e^{\frac{4rs\pi i}{n}}\sin\operatorname{am}\left(\frac{4rK+2sK'i}{n}\right)=0 \\ (r=0, 1, \ldots n-1) \end{gathered}\]
und zwar für die Werthe \(s=-\frac{n-1}{2}\cdots+\frac{n-1}{2}\). Durch Vertauschung von \(K\) und \(K'\) etc. folgen die anderen. Aber auch diese könnten direct abgeleitet werden”.

Les formules du n\textsuperscript{o} 6, ainsi que la formule (\(c\)), peuvent encore être déduites d'une formule de \emph{Jacobi} qu'on trouve dans le Journal für die reine und angewandte Mathematik t. 4, p. 190, ou bien de la formule qu'a donné\Sic{XII_316} M. \emph{Hermite} dans le même journal t. 32, p. 287.

\Go{fr-f-I-526}{\emph{Pages} 526}, 527 (n\textsuperscript{o} 9). A cet endroit, le dernier où il parle des modules singuliers qui admettent une multiplication complexe, Abel ne maintient qu'avec une certaine réserve la proposition qu'il avait déjà avancée (t. I, \Go{fr-f-I-426}{p. 426}) sur la possibilité de les exprimer par des radicaux; il ne l'affirme avec certitude que pour le cas où le rapport des périodes est un nombre rationnel. Mais dans ce cas l'intégrale elliptique peut être transformée en une autre dont le module est égal à \(\sqrt{\frac{1}{2}}\), ou bien si l'on veut à \(\sqrt{-1}\); ce n'est donc qu'une conséquence presque immédiate de la théorie de la division de la lemniscate. Cependant les prévisions d'Abel ont été pleinement confirmées par les travaux de M. \emph{Kronecker} (Monatsberichte der Königl. Preuss. Akad. der Wissenschaften, année 1857, p. 455 et année 1862, p. 363).

La résolubilité de l'équation modulaire est une conséquence immédiate de celle de l'équation de division des périodes; la résolution de cette dernière équation, pour le cas des modules singuliers, devait être traitée dans la continuation de ce mémoire (voyez t. II, \Go{fr-f-II-310}{p. 310} en bas et p. 313 en haut). Sans vouloir entrer en détails dans cette matière, nous exposerons aussi brièvement que possible comment cette résolution peut être réduite à des principes posés par Abel. D'abord, puisque tout module peut être transformé en son complément, on peut définir les modules en question comme ceux qui se transforment en eux-mêmes \(\left(\text{par une transformation différente de la suivante, } y=\frac{1}{cx}\right)\). Donc on aura, en vertu des deux premières formules de la page 525 (nous changerons seulement les signes des lettres \(n\) et \(n'\)), \NFolio{II}{317}\[\begin{gathered} \varepsilon.2\varpi=m.2\varpi-n\omega i, \\ \varepsilon.\omega i=m'.2\varpi-n'\omega i, \end{gathered}\]
ce qui donne pour le rapport des périodes et pour la quantité \(\varepsilon\) les équations suivantes:
\[\begin{gathered} \varepsilon^2+(n'-m)\varepsilon+nm'-mn'=0, \\ n(\omega i)^2-(n'+m)(\omega i)(2\varpi)+m'.(2\varpi)^2=0. \end{gathered}\]
On voit qu'on peut se borner aux deux cas suivans
\[\begin{gathered} m=n', \quad \varepsilon=\sqrt{-(m'n-m^2)}=\sqrt{-\alpha}, \\ m=n'+1, \quad \varepsilon=\frac{1+\sqrt{-[4m'n-4m(m-1)-1]}}{2}=\frac{1+\sqrt{-\alpha}}{2}. \end{gathered}\]
Cela posé, on aura la transformation d'après les règles du mémoire “Solution d'un problème général etc.”, en faisant dans les formules (68) (t. I, \Go{fr-f-I-423}{p. 423})
\[\nu=2, \quad \alpha_1=\frac{-n'2\varpi+n\omega i}{\delta}, \quad \alpha_2=\frac{-m'2\varpi+m\omega i}{\delta},\]
\(\delta\) désignant le nombre nécessairement positif \(m'n-mn'\); on aura ainsi un résultat de la forme
\[\lambda(\varepsilon\theta+a)=f(\lambda\theta), \tag{\(d\)}\]
\(f\) dénotant une fonction rationnelle.

En remplaçant dans l'équation (\(d\)) \(\theta\) par \(\varpi-\theta\), on voit que la quantité \(a\) sera de la forme
\[(2r+1)\frac{\varpi}{2}-s\frac{\omega i}{2}-\varepsilon\frac{\varpi}{2}.\]
Cela posé, on tirera de l'équation (\(d\)) la valeur de \(\lambda^2(\varepsilon\theta)\) en fonction rationnelle de \(\lambda^2\theta\) et du radical \(\Delta\theta\).

Soit maintenant \(\mu\) un nombre premier impair, et faisons
\[\theta=\frac{2p\varpi+q\omega i}{\mu}=\frac{\Pi}{\mu};\]
le radical \(\Delta\frac{\Pi}{\mu}\) est exprimable en fonction rationnelle de \(\lambda^2\frac{\Pi}{\mu}\), de sorte qu'on aura \(\lambda^2\frac{\varepsilon\Pi}{\mu}\) en fonction rationnelle de \(\lambda^2\frac{\Pi}{\mu}\):
\[\lambda^2\frac{\varepsilon\Pi}{\mu}=\varphi\left(\lambda^2\frac{\Pi}{\mu}\right), \quad \text{ou bien} \quad \lambda^2\frac{(pm+qm')2\varpi-(pn+qn')\omega i}{\mu}=\varphi\left(\lambda^2\frac{2p\varpi+q\omega i}{\mu}\right).\]
Or nous pouvons supposer les nombres \(p\) et \(q\) tellement choisis que le premier membre de cette équation diffère des \(\frac{\mu-1}{2}\) quantités \(\lambda^2\frac{\nu\Pi}{\mu}\), \(\nu\) étant un nombre entier (le seul cas d'exception, celui où \(\mu\) divise à la fois les trois nombres \(n\), \(n'+m\), \(m'\), nous est sans importance, puisque alors le module admet une transformation plus simple). Cela étant, toutes les racines de l'équation proposée sont contenues dans l'expression \(\lambda^2\frac{(r+s\varepsilon)\Pi}{\mu}\).

\NFolio{II}{318}En désignant par \(F\) et \(\psi\) des fonctions rationnelles, on a
\[\lambda^2\frac{(r+s\varepsilon)\Pi}{\mu}=F\left(\lambda^2\frac{\Pi}{\mu}, \lambda^2\frac{\varepsilon\Pi}{\mu}\right)=F\left[\lambda^2\frac{\Pi}{\mu}, \varphi\left(\lambda^2\frac{\Pi}{\mu}\right)\right]=\psi\left(\lambda^2\frac{\Pi}{\mu}\right).\]
Or en faisant de la même manière
\[\lambda^2\frac{(r_1+s_1\varepsilon)\Pi}{\mu}=\psi_1\left(\lambda^2\frac{\Pi}{\mu}\right).\]
il est facile à voir qu'on a
\[\psi\psi_1\left(\lambda^2\frac{\Pi}{\mu}\right)=\psi_1\psi\left(\lambda^2\frac{\Pi}{\mu}\right)=\lambda^2\frac{(r+s\varepsilon)(r_1+s_1\varepsilon)\Pi}{\mu},\]
égalité qui entraîne la résolubilité de l'équation proposée par les règles du “Mémoire sur une classe particulière d'équations etc.” § 4 (t. I, \Go{fr-f-I-499}{p. 499}).

Dans le cas où \(\mu\) est de la forme \(\frac{\varrho^2+\alpha}{t}\), \(\varrho\) et \(t\) étant des nombres entiers, l'équation de division des périodes est réductible; Abel a effectué cette réduction pour le module \(\sqrt{-1}\) dans les Récherches\Sic{M0603} sur les fonctions elliptiques (t. I, \Go{fr-f-I-353}{p. 353}--355); voyez de plus t. II, \Go{fr-f-II-310}{p. 310}, 311.

Si au contraire \(\mu\) n'est pas de la forme \(\frac{\varrho^2+\alpha}{t}\), toutes les racines peuvent être représentées par l'expression \(\psi^k\left(\lambda^2\frac{\Pi}{\mu}\right)\), en prenant pour \(r+s\varepsilon\) une racine primitive du module \(\mu\). Si nous ne pouvons pas assurer qu'Abel a connu l'existence des racines primitives parmis\Sic{M0604} les nombres de la forme \(r+s\varepsilon\) en général, au moins le livre manuscrit A le montre cherchant, déjà en 1826, la racine primitive \(2+i\) à l'occasion de la division de la lemniscate en 7 parties égales.

Le dernier alinéa du n\textsuperscript{o} 9 est assez étrange; Abel aurait donc cru que toutes les racines de l'équation modulaire étaient des fonctions rationnelles de deux d'entre elles, et ce serait de cette proposition erronée qu'il conclut qu'on peut exprimer toutes\Sic{M0605} les modules transformés par un d'eux à l'aide de radicaux. Mais nous croyons plutôt qu'en écrivant la première des deux phrases, il a momentanément confondu l'équation modulaire avec l'équation de division des périodes, qui a précisément la propriété en question, voyez t. I, \Go{fr-f-I-599}{p. 599} et 600. La seconde proposition fut confirmée par les recherches de \emph{Galois} (Journal de Mathématiques pures et appliquées, année 1846 p. 410--412), dont les résultats ont été retrouvés et démontrés par MM. \emph{Betti}, \emph{Hermite} et \emph{Jordan}.

\Go{fr-f-I-527}{\emph{Page} 527}, n\textsuperscript{o} 10. Les fonctions \(\varphi x\), \(fx\) sont sans doute les mêmes dont parle Abel dans la lettre à \emph{Legendre} (voyez t. II, \Go{fr-f-II-274}{p. 274}, 275), et qui ont été traitées depuis par M. \emph{Weierstrass} (Journal für die reine und angewandte Mathematik t. 52, p. 339--380). Le livre manuscrit C contient vers la fin un calcul qui a pour objet de déduire les équations différentielles auxquelles satisfont les fonctions \(\varphi x\) et \(fx\), en partant des équations
\[\begin{gathered} \varphi(x+y)\varphi(x-y)=(\varphi x)^2(fy)^2-(\varphi y)^2(fx)^2, \\ f(x+y)f(x-y)=(fx)^2(fy)^2-c^2(\varphi x)^2\varphi(\Sic{M0607}y)^2. \end{gathered}\] \NFolio{II}{319}En différentiant la seconde équation deux fois de suite par rapport à \(x\), et faisant \(x=0\), il trouve
\[f''y.fy-(f'y)^2=a(fy)^2-c^2b(\varphi y)^2,\]
où par conséquent
\[a=f(o).f''(o); \quad b=(\varphi'o)^2;\]
de même il trouve
\[-\varphi''y.\varphi y+(\varphi'y)^2=b(fy)^2-a(\varphi y)^2.\]

Puis il écrit les équations
\[\begin{gathered} (f'y)^2-f''(y).fy=c^2(\varphi y)^2, \\ (\varphi'y)^2-\varphi''y.\varphi y=(fy)^2, \end{gathered}\]
soit que les constantes \(a\) et \(b\) fussent connues d'avance, soit qu'il les suppose déterminées pour que ces relations aient lieu.

Il déduit de la même manière l'équation
\[2f^{\mathrm{IV}}y.fy-8f'''y.f'y+6(f''y)^2=-2\Sic{XII_319}c^2(fy)^2+8c^2(1+c^2)(\varphi y)^2,\]
en se servant, pour déterminer les constantes, des développemens
\[\begin{gathered} \varphi x=x-\frac{1+c^2}{6}x^3+\cdots, \\ fx=1-\frac{c^2}{12}x^4+\cdots. \end{gathered}\]
C'est à peu près tout ce que nous avons trouvé sur ce sujet dans les manuscrits d'Abel.

\Go{fr-f-I-528}{\emph{Page} 528}, n\textsuperscript{o} 11. Nous avons cherché en vain dans les manuscrits d'Abel une indication de la méthode dont il comptait se servir pour étendre ses résultats aux modules imaginaires.

\Go{fr-f-I-531}{\emph{Page} 531}. La note au bas de la page contenait primitivement la démonstration du théorème appelé par préférence “Théorème d'Abel”, dans une rédaction presque identique à celle du mémoire XXVII (t. I, \Go{fr-f-I-515}{p. 515}). Il paraît qu'Abel ne s'est décidé à en faire un mémoire à part qu'après avoir expédié son manuscrit à \emph{Crelle}, et que celui-ci, sur sa demande, a substitué à la démonstration une citation du mémoire XXVII.

\Go{fr-f-I-535}{\emph{Page} 535}, lignes 6, 7 en remontant: “\emph{Il sera facile de démontrer qu'elle sera égale à \(\frac{1}{cy}\), la valeur de \(y\) étant déterminée par l'équation} (14)”. Voici comment le démontre M. \emph{Broch} dans son Traité élémentaire des fonctions elliptiques: Si l'on fait
\[\begin{gathered} (fx)^2-(\varphi x)^2(\Delta x)^2=(x^2-x_1^2)(x^2-x_2^2)\ldots(x^2-x_{2n-1}^2)(x^2-y^2), \\ (f_1x)^2-(\varphi_1x)^2(\Delta x)^2=(x^2-x_1^2)(x^2-x_2^2)\ldots(x^2-x_{2n-1}^2)(x^2-z^2), \end{gathered}\]
en supposant les fonctions \(fx\) et \(\varphi_1x\) paires, \(\varphi x\) et \(f_1x\) impaires, les équations
\[fx+\varphi x\Delta x=0, \quad f_1x+\varphi_1x.\Delta x=0\] \NFolio{II}{320}seront satisfaites en substituant pour \(x\) une quelconque des quantités \(x_1\), \(x_2\), \(\ldots x_{2n-1}\). En éliminant \(\Delta x\) on en tire
\[fx.\varphi_1x-f_1x.\varphi x=0.\]
Or puisque le premier membre de cette équation est une fonction paire de \(x\) du degré \(4n-2\), ses racines seront \(\pm x_1\), \(\pm x_2\), \(\ldots\pm x_{2n-1}\), donc on a
\[f(0).\varphi_1(0)=\frac{1}{ic}x_1^2x_2^2\ldots x_{2n-1}^2;\]
mais on a
\[f(0)=-x_1x_2\ldots x_{2n-1}y, \quad \varphi_1(0)=\pm ix_1x_2\ldots x_{2n-1}z,\]
donc
\[z=\pm\frac{1}{cy}.\]

\Go{fr-f-I-537}{\emph{Page} 537}, ligne 11 en remontant. Dans le Journal, ainsi que dans la copie de \emph{Crelle}, on lit:

“\emph{Cela posé, si l'on suppose toutes les quantités \(x_2\), \(x_3\), \(x_4\), \(\ldots y\) égales à des constantes déterminées.}”

Nous croyons rendre la pensée d'Abel en effaçant la lettre \(x_2\). En effet, si l'on fait varier \(x_1\) et \(x_2\) en supposant \(x_3\), \(x_4\), \(\ldots y\) constans, \(x_2\) sera une fonction de \(x_1\) ainsi que les dérivées partielles de \(y\) et de \(v\) par rapport à \(x_1\); \(\psi'y\) au contraire devient une constante.

\Go{fr-f-I-548}{\emph{Page} 548}, lignes 10--15. Dans le Journal ce passage est gâté par une correction de \emph{Crelle}; nous avons rétabli le texte d'Abel d'après la copie.

\Go{fr-f-I-563}{\emph{Page} 563}, lignes 12, 13. En désignant par \(\alpha\) une racine de l'équation \(x_m=0\), \(\frac{1}{c\alpha}\) est racine de l'équation \(x_m=\frac{1}{0}\), si \(m\) est un nombre impair; au contraire, si \(m\) est un nombre pair, \(\frac{1}{c\alpha}\) est racine de l'équation \(x_m=0\).

\Go{fr-f-I-568}{\emph{Page} 568}. Théorème VIII. Ce ne sont que les modules qui resteront après l'emploi du théorème VI qui satisferont nécessairement à l'équation \(\varpi(y, c')=\varepsilon\varpi(x, c)+C\). Il faut en effet remarquer que quand on fait usage du théorème II, ou d'un des théorèmes qui en dérivent, quelques-unes des fonctions \(\psi_1\theta_1\), \(\psi_2\theta_2\), \(\ldots\) pourront bien se réduire à des constantes. Cela arrive notamment si à des valeurs données de \(x_1\), \(x_2\), \(\ldots x_\mu\), \(y_1\), \(y_2\), \(\ldots y_\mu\), et à une même valeur de \(t_m\), répondent deux valeurs de \(\Delta_mt_m\); car dans ce cas les membres de l'expression
\[\frac{dt_m'}{\Delta t_m'}+\frac{dt_m''}{\Delta t_m''}+\cdots+\frac{dt_m^\delta}{\Delta t_m^\delta}\Sic{XII_320}\]
se détruisent deux à deux, d'où l'on conclut que dans la formule (75) p. 549 la quantité \(T_m\) (ou \(\theta_m\) comme elle s'appelle dans l'énoncé du théorème VIII) est une constante.

\Go{fr-f-I-584}{\emph{Pages} 584}--587. Pour qu'on puisse faire \(c'=\frac{1}{\alpha}\) (p. 585), il faut que \(\alpha\) ne soit ni nul, ni infini, ni égal à \(\pm1\). Il est facile de voir que dans le cas qu'on considère, \(\alpha\) \NFolio{II}{321}ne saura être nul ou infini; au contraire \(\alpha\) sera nécessairement égal à \(\pm1\), si \(\mu\) est un nombre pair. Pour avoir des formules générales on déterminera la quantité \(\delta\) par les équations
\[\delta_2=e, \quad \Delta\delta_2=\Delta e;\]
en faisant de plus
\[\vartheta(x)=\frac{x\Delta\delta+\delta\Delta x}{1-c^2\delta^2x^2},\]
on aura
\[\begin{gathered} \vartheta^{2m}x=\theta^mx; \quad \vartheta^mx=\frac{x\Delta\delta_m+\delta_m\Delta x}{1-c^2\delta_m^2x^2}, \quad \vartheta^{4\mu-m}x=\frac{x\Delta\delta_m-\delta_m\Delta x}{1-c^2\delta_m^2x^2}; \\ p-qy=-by(z-x)(z-\vartheta^2x)(z-\vartheta^4x)\ldots(z-\vartheta^{4\mu-2}x). \end{gathered}\]
En faisant dans cette équation \(x=\vartheta(1)\), \(p-qy\) sera un carré parfait; on peut donc supposer que \(y\) devienne égal à \(\frac{1}{c'}\) pour \(x=\vartheta(1)\).

En faisant \(x=\vartheta(0)=\delta\), on a
\[x+\theta x+\cdots+\theta^{2\mu-1}x=\vartheta(0)+\vartheta^3(0)+\cdots+\vartheta^{4\mu-1}(0)=0,\]
d'où l'on voit que \(q'\) s'annule pour \(x=\delta\). Cette quantité \(\delta\) est donc précisément celle qui doit figurer dans l'expression de \(q'\) qu'on trouve au commencement de la page 587. Les formules (162) sont exactes dans tous les cas; la valeur de \(c'\) sera \(\frac{\varphi(1)}{\varphi[\vartheta(1)]}\).

\Go{fr-f-I-588}{\emph{Page} 588}. Valeurs de \(a\), \(a'\), \(b\), \(b'\):

En faisant \(\delta_2=e\), \(\Delta\delta_2=\Delta e\), on peut toujours supposer que \(y\) devienne égal à
\[1, \quad -1, \quad \frac{1}{c'}, \quad -\frac{1}{c'}\]
pour \(x\) égal à
\[0, \quad \infty, \quad \delta, \quad \frac{1}{c\delta},\]
ce qui donne
\[\begin{gathered} a'=b'=1; \quad b=\pm c^\mu, \quad a=\mp c^\mu, \\ y=\frac{1+c^\mu\varphi x}{1-c^\mu\varphi x}, \end{gathered}\]
\(\varphi x\) dénotant la fonction \((x.\theta x.\theta^2x\ldots\theta^{\mu-1}x)^2\). On aura
\[\begin{gathered} c'=\frac{1-c^\mu\varphi\delta}{1+c^\mu\varphi\delta}, \quad \text{ou bien} \quad \frac{1-c'}{1+c'}=c^\mu\delta_1^2.\delta_3^2\ldots\delta_{2\mu-1}^2; \\ \varepsilon=(1+c^\mu\varphi\delta)\frac{e_1.e_2\ldots e_{\mu-1}}{\delta_1.\delta_3\ldots\delta_{2\mu-1}}\sqrt{-1}. \end{gathered}\]

\Go{fr-f-I-597}{\emph{Page} 597}. Le signe de la quantité \(A\) pourrait paraître incertain. Pour le déterminer on fera dans les formules (13) et (13') (t. I, \Go{fr-f-I-533}{p. 533}) toutes les variables \(x_1\), \(\ldots x_{n-1}\) infinies, en supposant \(\Delta x_i=+cx_i^2\); en raisonnant comme le fait Abel p. 535 pour les valeurs infiniment petites, on verra qu'on a \(\Delta y=+cy^2\), c'est-à-dire \(\Delta x_{2\mu+1}=cx_{2\mu+1}^2\). \NFolio{II}{322}Le signe de la constante \(a\) peut être déterminé au moyen des formules (48) et (49) p. 543. On trouve
\[a=(-1)^\mu c^{2\mu^2+2\mu}; \quad e_1^2e_2^2\ldots e_n^2=(-1)^\mu\frac{2\mu+1}{c^{2\mu^2+2\mu}}.\]

\Go{fr-f-I-599}{\emph{Page} 599} \emph{à la fin, et page} 600. On sait que \(e_m\) est une fonction rationnelle de \(e\) pour toutes les valeurs impaires de \(m\); de plus on a \(e_2=-e_{2\mu-1}\), \(e_4=-e_{2\mu-3}\), \(\ldots e_{2\mu}=-e_1\). La formule
\[e_{2m}=\frac{2e_m\Delta e_m}{1-c^2e_m^4}\]
donne
\[\Delta e_m=\frac{1}{2}\frac{e_{2m}}{e_m}(1-c^2e_m^4),\]
par suite \(e_{m,k}\) ou \(\frac{e_m\Delta e_k'+e_k'\Delta e_m}{1-c^2e_m^2e_k'^2}\) s'exprime en fonction rationnelle de \(e\) et de \(e'\).

Le second membre de la formule (196) doit être précédé du facteur \((-1)^\mu\).

\Go{fr-f-I-608}{\emph{Page} 608}. Dans l'énoncé du théorème XIII Abel suppose évidemment qu'il n'existe aucune relation entre les mêmes fonctions elliptiques qui ne contienne pas toutes\Sic{M0614} les modules \(c\), \(c_1\ldots c_m\).

\Go{fr-f-I-609}{\emph{Page} 609}. La partie du mémoire qui fut publiée dans le Journal de \emph{Crelle} termine par la ligne qui suit la formule 211; elle fut accompagnée de la note suivante de l'éditeur:

“C'est jusqu'ici que ce mémoire est parvenu à l'éditeur. Mr. \emph{Abel} est mort sans l'avoir fini”.

Ce que nous avons ajouté est la reproduction de deux feuilles écrites de la main d'Abel, qui furent retrouvées avec d'autres manuscrits en 1874. Le contenu et les numéros des formules font voir que c'est la continuation immédiate de la partie imprimée dans le Journal de \emph{Crelle}\Fn{Nous avons d'ailleurs changé les numéros des formules à partir du n\textsuperscript{o} 167 p. 589 pour remédier à une faute d'écriture et à quelques omissions.}.

La rédaction paraît être parfaitement achevée; l'une des feuilles porte même un avis au compositeur.

\Go{fr-f-I-613}{\emph{Page} 613}. Si le degré de la fonction \(y\) est un nombre pair, le degré du numérateur étant plus grand que celui du dénominateur, la fonction \(y\) a la forme suivante
\[y=\frac{(1-\delta_1^2x^2)(1-\delta_2^2x^2)\ldots(1-\delta_\mu^2x^2)}{\varepsilon c'x(1-\beta_1^2x^2)(1-\beta_2^2x^2)\ldots(1-\beta_{\mu-1}^2x^2)};\]
dans ce cas on ne peut trouver la valeur de \(\varpi_0(y, c')\) par le procédé indiqué par Abel, \NFolio{II}{323}mais on trouve, soit directement, soit en faisant \(y=\frac{1}{c'y'}\), \(y'\) étant la valeur de \(y\) qui repond\Sic{M0615} à la formule (222):
\[\begin{aligned} \varepsilon c'^2\varpi_0(y, c')=2\mu c^2\varpi_0(x, c)&-2c^2\left\{\frac{1}{\delta_1^2}+\frac{1}{\delta_2^2}+\cdots+\frac{1}{\delta_\mu^2}\right\}\varpi(x, c) \\ &+2x.\Delta(x, c)\left\{-\frac{1}{2x^2}+\frac{\beta_1^2}{1-\beta_1^2x^2}+\cdots+\frac{\beta_{\mu-1}^2}{1-\beta_{\mu-1}^2x^2}\right\}. \end{aligned}\]

\Right{\emph{Sylow.}}
\PaperStart{II-notes2}{2}{II. Notes des éditeurs, tome II}{1}
\NFolio{II}{324}\PaperTitle{NOTES AUX MÉMOIRES DU TOME II.}
\ShortRule
D'après le témoignage de \emph{Holmboe} les mémoires I--XIII du second tome furent écrits avant les voyages d'Abel. Ils datent donc d'un temps antérieur au réveil de sa critique dont il parle dans ses lettres à \emph{Hansteen} et à \emph{Holmboe}, voyez t. II, \Go{fr-f-II-257}{p. 257}, 263. Dans ces lettres il désavoue fortement la méthode peu rigoureuse dont il s'est servi dans plusieurs de ces mémoires. Nous ne parlerons, dans les notes suivantes, des erreurs que nous y avons remarquées, que quand nous aurons à rendre compte de corrections ou de suppressions.

Les originaux sont tous perdus; il n'existe donc pas pour ces mémoires d'autre source que l'édition de \emph{Holmboe}.

\emph{Mémoire} II. Entre la troisième et la quatrième ligne p. 13 nous avons supprimé deux formules issues d'une différentiation incorrecte.

\emph{Mémoire} V. Nous avons supprimé la dernière partie du mémoire, une page à peu près, où Abel pose \(r=\alpha+\beta y+a\log(y+\gamma)\), parce que tout ce morceau est gâté dès le commencement par une faute de calcul.

\emph{Les mémoires} VIII \emph{et} IX ont été commentés par \emph{Jacobi} (Journal für die reine und angewandte Mathematik t. 32). En faisant \(\varepsilon=0\), les dernières formules du mémoire IX conduisent immédiatement à l'équation (2) de \emph{Jacobi}. Plus tard les recherches d'Abel et de \emph{Jacobi} ont été poursuivies par M. \emph{Fuchs} (Journal f. d. reine und angew. Math. t. 76), et par M. \emph{Frobenius} (t. 78 du même journal).

\Right{\emph{Sylow.}}
\NFolio{II}{325}\emph{Mémoire} XIII. \Go{fr-f-II-94}{\emph{Page} 94}, lignes 2, 3. Voici le texte de l'édition de \emph{Holmboe}: “\emph{En effet, comme \(\varepsilon^{(1)}=\varepsilon^{(2)}=\varepsilon^{(3)}=0\), et comme \(\varepsilon^{(4)}=\alpha\) est la seule quantité qui a une valeur différente de zéro, il est clair} etc.”

\Go{fr-f-II-105}{\emph{Page} 105}, ligne 11 en remontant, après le mot “\emph{illusoires}” nous avons supprimé la phrase suivante: “\emph{et alors c'est seulement l'équation du numéro} 17 \emph{qui peut avoir lieu}”. Le n\textsuperscript{o} 17 est le n\textsuperscript{o} 16 de notre édition par suite d'une correction des numéros faite plus haut.

\Go{fr-f-II-109}{\emph{Page} 109}, ligne 13 en remontant, après les mots “\emph{on voit que \(M\) est}” nous avons supprimé les mots “\emph{tout au plus}”.

Ligne 4 en remontant, le texte de l'édition de \emph{Holmboe} est le suivant:

“\emph{D'après la valeur de \(\frac{M}{N}\) il est aisé de conclure que \(\frac{dT'}{dx}\) a la même forme. Soit donc}”.

\Go{fr-f-II-125}{\emph{Page} 125}, ligne 9, nous avons mis “\(2n+4\geqq m\)” au lieu de “\(2n+4>m\)”.

\Go{fr-f-II-138}{\emph{Page} 138}, ligne 4 en remontant, nous avons ajouté au second membre le terme \(\frac{L^{(n)}}{x-c^{(n)}}\); par suite nous avons mis, p. 139, ligne 1, \(n+1\) au lieu de \(n\).

\Go{fr-f-II-146}{\emph{Page} 146}, ligne 9 en remontant\Sic{M0616} Dans l'édition de \emph{Holmboe} la phrase “\emph{mais il faut observer que \(A\) change de valeur}” est suivi\Sic{M0617} des mots “\emph{à moins que \(R'\) ne soit constant, comme dans l'exemple précédent}”.

\Go{fr-f-II-176}{\emph{Pages} 176}--180 il a fallu corriger quelques fautes de calcul; par suite de ces corrections il a été nécessaire de mettre, p. 178 lignes 8, 9 en remontant, les mots “\emph{contenu entre les limites} 1 \emph{et} 0” au lieu de “\emph{contenu entre les limites \(-1\) et \(-\frac{3}{5}\)}”. De plus nous avons supprimé la phrase “\emph{En différentiant la valeur de \(\gamma\) par rapport à \(n\), on verra que \(\frac{d\gamma}{dn}\) est toujours positif, lorsque \(n\) est positif}”, laquelle dans l'édition de \emph{Holmboe} se trouve après la valeur de \(\gamma\), p. 178 ligne 5 en remontant.

\Go{fr-f-II-181}{\emph{Page} 181}, ligne 12 et 13 en remontant, nous avons corrigé la valeur approchée de \(\alpha_1\), et changé le texte de l'édition de \emph{Holmboe}, qui est: “\emph{donc la plus grande valeur de \(\alpha_1\) est \(=1\). \(\alpha_1\) reçoit sa moindre valeur en faisant \(\alpha=1\)}”.

\Right{\emph{Sylow.}}
\emph{Le mémoire} XIV fut traduit en français d'après un original écrit en allemand, qui maintenant est perdu. Il fut, croyons nous, écrit à Freiberg au mois de mars 1826. Voici notre raison: Il est, d'après ce qui\Sic{M0618} dit \emph{Holmboe}, le seul mémoire qu'Abel écrivit en allemand. Or nous savons par une lettre d'Abel à \emph{Holmboe}, qu'il avait écrit à Freiberg un mémoire en allemand qui devait être imprimé dans le Journal de \emph{Crelle}; mais puisque \emph{Holmboe} dit dans la préface de son édition que tous les mémoires d'Abel imprimés dans le Journal de \emph{Crelle}, étaient rédigés en français, il faut croire que le mémoire de Freiberg n'y fut pas inséré; cela s'accorde avec un passage d'une lettre de \emph{Crelle} à Abel \NFolio{II}{326}qui fait présumer que les mémoires qu'Abel avait écrits pour le Journal n'y furent pas tous imprimés.

\emph{Mémoire} XV. L'original du premier numéro est conservé, celui du second est perdu. Nous ignorons pourquoi \emph{Holmboe} a réuni ces deux morceaux sous un même titre; le manuscrit conservé n'en porte aucun.

\emph{Le mémoire} XVI est un extrait d'une suite de notices intitulée: \emph{Sur les séries} qui se trouve dans le livre B, et qui paraît écrite dans la seconde moitié de l'an 1827.

\Go{fr-f-II-201}{\emph{Page} 201}, lignes 9--11. Abel donne une série de règles successives pour décider si une série infinie à termes positifs est convergente ou divergente. Ces règles, identiques à celles publiées pour la première fois par M. \emph{Bertrand} (Journal de Mathématiques publié par \emph{Liouville} t. VII, p. 35--54) s'accordent au fond, comme le remarque M. \emph{Bertrand}, avec celles données par \emph{A. de Morgan} dans son Traité de calcul différentiel et intégral imprimé à Londres en 1839.

Le théorème au bas de la page 201 est à peu près le même que le théorème V du mémoire XIV, t. I. Le texte étant écrit après la publication de ce mémoire, comme le montre le passage qui se rapporte à \emph{Olivier}, on peut sans doute conclure qu'Abel a senti lui-même l'insuffisance de sa démonstration antérieure du théorème dont il s'agit. La démonstration que notre texte reproduit peut facilement être complétée, si l'on admet qu'on puisse indiquer une quantité finie \(M\) telle que l'inégalité
\[[\varphi_n(\beta-\omega)-A_n]\alpha_0^n<M\]
subsiste pour toute valeur de l'entier \(n\), pour toute valeur de \(\alpha_0\) moindre que \(\alpha\) et plus grande que \(x_1\), et pour toute valeur suffisamment petite de \(\omega\). En effet, en désignant par \(\varepsilon\) une quantité infinitésimale, on peut choisir un entier \(\mu\) si grand que l'inégalité
\[M\left(\frac{x_1}{\alpha_0}\right)^n<\varepsilon\]
a lieu pour toute valeur de \(n\) égale ou plus grande que \(\mu\). Depuis on peut prendre \(\omega_1\) si petite que l'inégalité
\[[\varphi_n(\beta-\omega)-A_n]x_1^n<\varepsilon\]
subsiste aussi pour toute valeur de \(n\) moindre que \(\mu\), en supposant \(\omega<\omega_1\). Donc l'inégalité
\[f(\beta-\omega)-R<\frac{k}{1-x_2}\varepsilon\]
aura lieu pour toute valeur de \(\omega\) moindre que \(\omega_1\). M. \emph{P. Du Bois-Reymond} a démontré d'une manière décisive (Mathematische Annalen, Tome IV, p. 135) un théorème plus général. Plus bas (p. 204, ligne 14) \emph{Abel} applique le théorème dont nous parlons, en supposant que la quantité \(y\) représente l'ensemble des nombres entiers, et que \(\beta\) soit égal à \(\infty\).

Les mots placés entre accolades\Sic{L32} sur les pages 203 et 204 sont intercalés par nous.

\Right{\emph{Lie.}}
\NFolio{II}{327}\emph{Mémoire} XVII. Ces notices sont tirées du livre manuscrit C; d'après la place qu'elles y occupent il est à croire qu'elles furent écrites au printemps 1828.

\Go{fr-f-II-206}{\emph{Pages} 206}, 207. En lisant la démonstration du théorème I il faut sousentendre qu'il est supposé impossible de trouver une relation algébrique ne contenant qu'une partie des intégrales \(r_1\), \(r_2\), \(\ldots r_\mu\); c'est de cette hypothèse qu'Abel conclut (p. 207) que l'équation \(y_\mu+P'=0\) est identique en \(r_{\mu-1}\).

Après l'équation \(R=r_\mu+P=0\) (p. 206) nous avons supprimé le passage suivant:

“\emph{En differentiant\Sic{M0623} on en tire:}
\[y_\mu+\left(\frac{dP}{dr_{\mu-1}}\right)y_{\mu-1}+\left(\frac{dP}{dr_{\mu-2}}\right)y_{\mu-2}+\cdots+\left(\frac{dP}{dx}\right)=0\]
\emph{donc}
\[\left(\frac{dP}{dr_{\mu-1}}\right)=S\text{”}.\]

\Go{fr-f-II-208}{\emph{Page} 208}. Après l'énoncé du théorème II nous avons supprimé les deux équations
\[\begin{gathered} \int ydx=\text{fonct. rat. }(x, y). \\ \int\psi(y, x)dx=\text{fonct. rat. }(x, y). \end{gathered}\]

\Go{fr-f-II-209}{\emph{Page} 209}. Dans le théorème VI nous avons mis \(\psi_1(x, y_1)\) au lieu de \(\psi(x, y_1)\). La phrase: “\emph{Supposons \(\ldots\) qu'il soit impossible d'avoir \(f(y, y_1, x)=0\)}” veut dire, sans doute, que l'équation algébrique qui définit \(y_1\) en fonction de \(x\) reste irréductible après l'adjonction de la quantité \(y\).

\Go{fr-f-II-210}{\emph{Page} 210}. Après la démonstration du théorème VII le manuscrit contient quelques lignes du troisième paragraphe intitulé: “§ 3. \emph{Réduction des intégrales \(\int\psi(x, y)dx\) à l'aide des fonctions algébriques}”. Mais ce commencement a été abandonné. La page suivante contient des formules elliptiques; vient ensuite le § 5, sans qu'il y ait aucune trace d'un § 4.

Après les dernières lignes de la page 213, Abel a commencé de traiter l'exemple suivant:

\Center{“\emph{Trouver \(S_2\) en \(S_1\), \(R_0\), \(R_1\), \(\ldots\)}”}
\noindent mais le calcul n'a pas été achevé.

Dans le dernier morceau, qui commence p. 214, Abel désigne par \(E(n)\) le plus grand nombre entier positif ou négatif qui est moindre que la quantité \(n\), par \(R(n)\) le reste, qui est par consequent\Sic{M0624} nul ou positif, et par \(\lambda_p\) la fonction
\[(x-a_1)^{R\left(\frac{pk_1}{m_1}\right)}(x-a_2)^{R\left(\frac{pk_2}{m_2}\right)}\ldots(x-a_n)^{R\left(\frac{pk_n}{m_n}\right)};\]
les \(\lambda_p\) sont donc les mêmes que les \(s_m\) du “Mémoire sur une propriété générale etc.” n\textsuperscript{o} 10 (T. I, p. 193). Par le raisonnement de la page 214 il est démontré que, s'il existe entre les intégrales \(R_0\), \(R_1\), \(\ldots R_{n-2}\), \(t_1\), \(t_2\), \(\ldots t_\mu\), une relation:
\[c_0R_0+\cdots+c_{n-2}R_{n-2}+\varepsilon_1t_1+\cdots+\varepsilon_\mu t_\mu=P+\alpha_1\log v_1+\cdots+\alpha_m\log v_m,\] \NFolio{II}{328}il est permis de supposer que le second membre soit de la forme
\[r_{\nu-1}\lambda_{\nu-1}+\sum\alpha\sum\omega^{k'}\log[\sum(s_k\lambda_k\omega^{kk'})],\]
où évidemment on peut supposer les fonctions \(s_0\), \(s_1\), \(\ldots s_{\nu-1}\) entières. C'est la forme analogue à celle
\[r\Delta x+\sum A\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x},\]
qu'Abel a donnée au second membre pour le cas des fonctions elliptiques. Le raisonnement peut être poursuivi en parfaite analogie avec le troisième chapitre du “Précis d'une théorie des fonctions elliptiques”; on démontrera ainsi qu'on a \(r_{\nu-1}=0\), et qu'en supposant tous les coefficiens \(\alpha\) nuls excepté un seul, on a les relations d'où toutes les autres se déduissent\Sic{M0626} par voie d'addition.

Aux pages 215, 216 il paraît qu'Abel regarde les constantes des fonctions \(s_0\), \(s_1\), \(\ldots s_{\nu-1}\) comme des quantités indéterminées\Sic{M0627} Le reste de ces notices est trop inachevé pour être reproduit; il faut nous contenter d'indiquer ici le contenu. Abel a d'abord cherché une expression de la fonction \(p\); s'il n'y avait pas une faute de calcul, le resultat\Sic{M0628} aurait été que \(p\) est égal au terme constant dans le développement de \(\frac{\varphi\alpha}{F\alpha}\cdot\frac{\alpha}{\alpha-x}\) suivant les puissances descendantes de \(\alpha\). Plus bas il a déterminé le nombre \(\theta\) des coefficiens indéterminés qu'il est possible d'introduire dans la formule. Si l'on fait
\[\begin{gathered} \nu=m_1.m_1'=m_2.m_2'=\cdots=m_n.m_n', \\ \frac{k_1}{m_1}+\frac{k_2}{m_2}+\cdots+\frac{k_n}{m_n}=\frac{\nu'}{\nu}=\frac{\nu'''}{\nu''}, \quad \nu=\nu_1\nu'', \end{gathered}\]
\(\nu''\) et \(\nu'''\) étant premiers entre eux, on a
\[\theta=\mu-1+\frac{\nu+\nu_1}{2}-\frac{n\nu-m_1'-m_2'-\cdots-m_n'}{2},\]
de sorte qu'en désignant par \(\theta'\) le nombre des paramètres qui dépendent des autres, on a
\[\theta'=\mu-\theta=\frac{1}{2}[(n-1)\nu-\nu_1-m_1'-m_2'-\cdots-m_n']+1.\]
Le calcul contient quelques fautes et aboutit à une valeur inexacte, mais le résultat correct est annoté à la marge. Cette valeur de \(\theta'\) est précisément celle qu'on déduit de la formule (172) t. I, \Go{fr-f-I-198}{p. 198} pour le nombre \(\mu-\alpha\), en appliquant cette formule à l'intégrale \(\int\frac{fx.dx}{\lambda_1}\).

Enfin il note ce théorème:

“\emph{Si \(\int\frac{pdx}{\lambda_1}\), où \(p\) est une fonction entière, est intégrable par des logarithmes, le degré de \(\lambda_1\) doit être un nombre entier, et le degré \Sic{M0629}\(p\) moindre d'une unité que celui de \(\lambda_1\), et on aura}
\[\int\frac{pdx}{\lambda_1}=A\theta(x, \lambda_1)\text{”},\]
et il se propose de traiter l'exemple suivant:

\NFolio{II}{329}“\emph{Trouver toutes les différentielles de la forme \(pdx=x^{\frac{m}{n}}(1-x)^{\frac{\mu}{\nu}}dx\) qui sont intégrables à l'aide des fonctions algébriques et logarithmiques}” sans toutefois le terminer.

\Right{\emph{Sylow.}}
\emph{Le mémoire} XVIII est la reproduction du dernier morceau des manuscrits d'Abel qui traite de la théorie des équations résolubles par radicaux. Il date de la seconde moitié de l'an 1828, et fut imprimé pour la première fois en 1839 dans l'édition de \emph{Holmboe}.

Le passage qui commence p. 234 par les mots: “\emph{De là on tirera}”, et finit par la formule (\(a\)), est rayé dans le manuscrit et se trouve immédiatement après la troisième ligne de la même page. En intercalant ce passage plus bas, nous avons suivi \emph{Holmboe}, mais en conservant, ici et p. 235, les termes \(q_0\), qu'il avait supprimé\Sic{M0630} à tort. C'est le seul changement du texte d'Abel que nous avons fait, sauf quelques fautes de calcul ou d'écriture.

La première partie de l'introduction, jusqu'à l'énoncé du problème “\emph{Trouver l'équation la moins élevée à laquelle une fonction algébrique puisse satisfaire}” (p. 221), a été remaniée par Abel; la rédaction nouvelle et abrégée se trouve à la marge du manuscrit à côté de la première. Comme \emph{Holmboe} nous avons cru devoir préférer la première, surtout parce qu'Abel s'y prononce sur la méthode qu'il faut suivre dans les recherches mathématiques. Toutefois la seconde rédaction ne laisse pas d'avoir certains avantages sur la première, c'est pourquoi nous la reproduisons ici:

\Head{NOUVELLE THÉORIE DE LA RÉSOLUTION ALGÉBRIQUE DES ÉQUATIONS.}
“La théorie des équations a toujours été regardée comme une des plus intéressantes parties de l'analyse. Des géomètres de premier rang s'en sont occupés, et l'ont beaucoup enrichie. C'est surtout aux travaux excellens de \emph{Lagrange} qu'on doit une connaissance profonde de cette partie des mathématiques. On s'est beaucoup attaché à trouver la résolution algébrique des équations, mais on n'a pu y réussir généralement pour des équations supérieures au quatrième degré. Tant d'efforts inutiles des géomètres les plus distingués ont fait présumer que la résolution algébrique des équations générales était impossible. On a cherché à en donner la démonstration, mais il paraît que l'impossibilité de la résolution n'est pas encore rigoureusement établie. L'auteur de ce mémoire s'est occupé pendant longtemps de cette question intéressante, et il croit être parvenu à y répondre d'une manière satisfaisante. Il a donné un premier essai sur ce sujet dans un mémoire imprimé dans le premier cahier de ce journal, mais quoique le raisonnement qu'il a employé paraisse être rigoureux, il faut cependant avouer que la méthode dont il a fait usage laisse beaucoup à désirer. J'ai repris de nouveau la question dont il s'agit, et en me proposant des problèmes beaucoup plus généraux, je suis, si je ne me trompe, parvenu à montrer clairement à quoi tient véritablement l'impossibilité de la résolution des équations générales”.

“S'il est impossible de résoudre les équations générales, il est du moins très possible d'en trouver une infinité de cas particuliers qui jouiront de cette propriété. Il en \NFolio{II}{330}existe une infinité pour chaque degré. Cela est établi depuis longtemps, mais personne n'a considéré le problème sous un point de vue général. C'est ce que je tacherai\Sic{M0631} de faire dans ce mémoire, en traitant la solution de ce problème:

Une équation d'un degré quelconque étant proposée, reconnaître si elle pourra être satisfaite algébriquement, ou non”.

“La solution complète de ce problème doit nécessairement conduire à tout ce qui concerne la résolution algébrique des équations. Une analyse raisonnée nous conduira comme on va voir, à des théorèmes importans sur les équations, principalement relatifs à la forme des racines. Ce sont les propositions générales plutôt que la solution elle-même qui sont le point le plus important, car il est une question de pure curiosité que de demander si une équation particulière est résoluble ou non. J'ai donné au problème la forme énoncée ci-dessus, parce que la solution ne peut manquer de conduire à des résultats généraux”.

“Je vais d'abord donner l'analyse du problème avec les résultats les plus importans auxquels je suis parvenu”.

“D'abord nous devons fixer précisément ce que nous entendrons par la résolubilité algébrique d'une équation. Lorsque l'équation est générale, cela veut dire, suivant la conception généralement adoptée de cette expression, que toutes les racines de l'équation sont exprimables \emph{par les coefficiens} à l'aide des opérations \emph{algébriques}. Les racines sont alors des fonctions algébriques des coefficiens et leur expression pourra contenir un nombre quelconque de quantités constantes, algébriques ou non. Mais si l'équation n'est pas générale, ce qui est le cas que nous considérons, j'ai cru devoir, pour avoir la plus grande généralité possible, faire les distinctions suivantes:

“Étant données un nombre quelconque de quantités \(\alpha\), \(\beta\), \(\gamma\), \(\delta\ldots\), indéterminées ou non, nous appellerons \emph{expression radicale} de ces quantités toute quantité qu'on en pourra former à l'aide des opérations suivantes: Addition, Soustraction, Multiplication, Division, Extraction de racines avec des exposans qui sont des nombres premiers”.

“Une équation algébrique quelconque est dite pouvoir être \emph{satisfaite} algébriquement en des quantités quelconques, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\), si on la satisfera, en mettant pour l'inconnue une expression radicale de \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\).”

“Une équation algébrique est \emph{résoluble} algébriquement par rapport aux quantités \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\), si toutes les racines peuvent être représentées par des expressions radicales de \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\).”

“Nous avons distingué les équations qui pourront être satisfaites algébriquement de celles qui sont résolubles algébriquement, puisqu'il y a, comme on sait, des équations dont l'une ou plusieurs des racines sont algébriques, sans qu'on puisse affirmer la même chose par rapport à toutes les racines”.

“Cela posé, le problème qui va être l'objet de nos recherches est le suivant:

Étant proposée une équation algébrique quelconque, reconnaître si cette équation pourra être satisfaite par une expression radicale des quantités données \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\).”

“La marche naturelle pour résoudre ce problème se prête d'elle-même. En effet il faut substituer à la place de l'inconnue l'expression radicale la plus générale de \NFolio{II}{331}\(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) et voir ensuite si elle pourra être satisfaite de cette manière. De là naît d'abord ce problème:

Trouver l'expression radicale la plus générale en \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\). La solution de ce problème doit donc être l'objet de nos premières recherches. Nous la donnerons dans un premier chapitre”.

“On peut, comme on sait, donner à la même expression radicale une infinité de formes différentes. De toutes ces formes nous chercherons celle qui contient le nombre le plus petit possible de radicaux, et qui est par là en quelque sorte irréductible”.

“Cela posé, la première propriété de cette expression doit être de satisfaire à une équation algébrique; or cette condition est, comme on sait, remplie d'elle même; car toute expression radicale de \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) peut satisfaire à une équation algébrique dont les coefficiens sont rationnels en \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\). Or une même expression radicale peut satisfaire à une infinité d'équations différentes; il y a donc deux cas à considérer: ou l'équation proposée est la moins élevée à laquelle puisse satisfaire l'expression radicale, ou cette expression peut satisfaire à une autre d'un degré moindre. Donc le problème général se divise en ces deux-ci:

1. Étant proposée une équation quelconque, reconnaître si une de ses racines pourra satisfaire à une équation moins élevée dont les coefficiens sont rationnels en \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\). Si cela est impossible, nous dirons que l'équation est irréductible par rapport aux quantités \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\).

2. Reconnaître si une équation irréductible pourra être satisfaite algébriquement ou non”.

“Nous ne considérons dans ce mémoire que le dernier de ces problèmes comme celui qui est incomparablement d'une plus grande importance”.

“Cela posé, on aura d'abord ce problème:

Trouver l'équation la moins élevée à laquelle une expression radicale puisse satisfaire.”

Quoique en commençant Abel eût évidemment l'intention d'écrire un exposé complet de sa théorie des équations résolubles par radicaux, son travail n'est pour la majeure partie devenue\Sic{M0636} qu'une ébauche. Il faut bien avouer que cette ébauche contient quelques expressions peu exactes, quelques notions un peu vagues, et qu'il y a même quelques lacunes dans les démonstrations; mais ces imperfections ne sont pas essentielles, et les difficultés qui en naissent peuvent facilement être levées, ce qu'il n'est pas aujourd'hui difficile de faire voir.

Observons d'abord que le but du § 2 étant de déterminer l'équation irréductible qui est satisfaite par une expression algébrique donnée, il n'est dans ce paragraphe question d'autres expressions algébriques que celles qui peuvent être formées par les mêmes radicaux qui se trouvent dans l'expression primitive, ou plutôt par les différentes valeurs qu'ils peuvent prendre. Soient
\[\sqrt[\mu_1]{R_1}, \quad \sqrt[\mu_2]{R_2}, \quad \ldots\sqrt[\mu_n]{R_n}\]
ces radicaux, rangés de telle sorte qu'ils peuvent être évalués numériquement dans l'ordre où ils sont écrits; “le radical extérieur” d'une expression algébrique est le dernier des \NFolio{II}{332}radicaux énumérés qu'elle contient; il faut en effet supposer, comme le cas le plus général, que la quantité \(R_m\) contienne les radicaux \(\sqrt[\mu_1]{R_1}\), \(\ldots\sqrt[\mu_{m-1}]{R_{m-1}}\). L'ordre d'une expression n'est pas précisément le nombre de radicaux qu'elle contient, mais plutôt le nombre marquant le rang qu'occupe son radical extérieur. Si l'on voulait prendre la définition d'Abel à la lettre, le théorème III serait en défaut dans beaucoup de cas.

Dans la démonstration du théorème I (p. 229) Abel déclare impossible l'équation
\[z=y_1^{\frac{1}{\mu_1}}=-s_0.\]
En effet, dans le cas contraire \(z\) satisferait à une équation irréductible dont les coefficiens ne contiendrait\Sic{M0638} pas \(\omega\), et dont le degré \(k'\) serait moindre que \(\mu_1\). En désignant le dernier terme de cette équation par \(a\), on aurait
\[\omega^ry_1^{\frac{k'}{\mu_1}}=\pm a;\]
mais en faisant
\[k'k''=1+h\mu\Sic{M0639},\]
on en tirerait
\[\omega^{k''r}y_1^{\frac{1}{\mu_1}}=\pm a\Sic{XII_332}y_1^{-h},\]
ce qui est contre l'hypothèse.

Les démonstrations des théorèmes IV et V supposent non seulement que l'équation \(\varphi(y, m)=0\) soit irréductible, mais encore que la fonction \(\varphi(y, m)\) n'ait aucun facteur dont les coefficiens sont des fonctions rationnelles des radicaux \(y_1^{\frac{1}{\mu_1}}\), \(y_2^{\frac{1}{\mu_2}}\ldots\), des quantités connues et de \(\omega\). Dans le cas contraire il arrive quelquefois que l'équation \(\prod\varphi(y, m)=0\), est une puissance de l'équation irréductible; par exemple pour l'équation
\[\varphi(y, 1)=y^2+a^{\frac{1}{3}}y+a^{\frac{2}{3}}=0.\]
Nous ferons voir plus bas qu'on peut toujours diriger les opérations nécessaires pour chasser les radicaux de manière à éviter les cas d'exception.

Enfin le passage qui commence par les mots: “\emph{En ajoutant il viendra}” p. 234, et finit p. 235 par les mots: “\emph{\(p_1^\mu s\) doit donc satisfaire à une équation qui est tout au plus du degré \(\mu-1\)}”, n'est pas à l'abri d'objections fondées. En effet, de la circonstance que \(s^{\frac{1}{\mu}}\) s'exprime rationnellement par \(s\), \(s'\), \(p_1\), \(p_1'\), \(\ldots p_{\mu-1}\), \(p'_{\mu-1}\), sans que \(s'\), \(p_1'\), \(\ldots p'_{\mu-1}\), soient des fonctions rationnelles de \(s\), \(p\)\Sic{M0640}, \(\ldots p_{\mu-1}\), il ne s'ensuit pas immédiatement que le degré de l'équation sera un nombre composé. Mais en mettant au lieu de \(s^{\frac{1}{\mu}}\) une fonction rationnelle de \(s\), \(s'\), \(p_1\), \(p_1'\ldots p_{\mu-1}\), \(p'_{\mu-1}\), on a effectué une espèce de simplification de l'expression de la racine \(z_1\), et on peut supposer cette simplification opérée partout où elle est possible.

Il n'est pas en effet difficile de faire subir à l'expression algébrique donnée une transformation préalable telle que les raisonnemens d'Abel peuvent être appliqués avec \NFolio{II}{333}quelques modifications légères. Supposons les radicaux contenus dans l'expression algébrique donnée rangés dans l'ordre de l'évaluation numérique, et soit \(r_0^{\frac{1}{\mu_0}}\) le premier d'eux, \(\omega_0\) une racine \(\mu_0\)\textsuperscript{\emph{ième}} imaginaire de l'unité. Puisqu'il faut bien admettre que l'expression donnée pourra contenir toutesles\Sic{M0642} \(\mu_0\) valeurs du radical \(r_0^{\frac{1}{\mu_0}}\), nous comptons comme son premier groupe d'irrationnelles \(\omega_0\), \(r_0^{\frac{1}{\mu_0}}\). Si parmi les autres radicaux il y en a qui s'expriment en fonction rationnelle des quantités connues, \(\omega_0\) et \(r_0^{\frac{1}{\mu_0}}\), ils peuvent être éliminés; soit \(r_1^{\frac{1}{\mu_1}}\) le premier des radicaux restans, et \(\omega_1\) une racine \(\mu_1\)\textsuperscript{\emph{ième}} imaginaire de l'unité. Or la quantité \(r_1\), pouvant conténir\Sic{M0643} \(\omega_0\) et \(r_0^{\frac{1}{\mu_0}}\), est succeptible\Sic{M0644} d'un certain nombre de valeurs différentes, que nous désignerons par \(r_1\), \(r_1'\), \(r_1''\), \(\ldots\), et il faut admettre que l'expression donnée pourra contenir non seulement \(r_1^{\frac{1}{\mu_1}}\), mais aussi \(r_1'^{\frac{1}{\mu_1}}\), \(r_1''^{\frac{1}{\mu_1}}\), \(\ldots\). Supposons maintenant que tous ces radicaux s'expriment rationnellement par un certain nombre d'entre eux: \(r_1^{\frac{1}{\mu_1}}\), \(r_1'^{\frac{1}{\mu_1}}\), \(\ldots(r_1^{(\varepsilon_1-1)})^{\frac{1}{\mu_1}}\), et par \(r_0^{\frac{1}{\mu_0}}\), \(\omega_0\) et les quantités connues, le nombre \(\varepsilon_1\) étant réduit à son minimum. Cela posé, le deuxième groupe d'irrationnelles sera:
\[\omega_1, \quad r_1^{\frac{1}{\mu_1}}, \quad r_1'^{\frac{1}{\mu_1}}, \quad \ldots(r_1^{(\varepsilon_1-1)})^{\frac{1}{\mu_1}}.\]

Si ces deux groupes d'irrationnelles ne suffisent pas, il faut ajouter un troisième groupe, et ainsi de suite. Voici donc le tableau des irrationelles\Sic{M0645} dont se compose l'expression algébrique donnée:
\[\begin{gathered} \omega_0, \quad r_0^{\frac{1}{\mu_0}}; \\ \omega_1, \quad r_1^{\frac{1}{\mu_1}}, \quad r_1'^{\frac{1}{\mu_1}}, \quad \ldots(r_1^{(\varepsilon_1-1)})^{\frac{1}{\mu_1}}; \\ \omega_2, \quad r_2^{\frac{1}{\mu_2}}, \quad r_2'^{\frac{1}{\mu_2}}, \quad \ldots(r_2^{(\varepsilon_2-1)})^{\frac{1}{\mu_2}}; \\ \Dots \end{gathered}\]

On place les racines de l'unité avant les radicaux du groupe, l'ordre de ceux-ci restant arbitraire. Dans des cas spéciaux l'expression donnée ne contient pas toutes ces irrationnelles, mais elle contient toujours au moins un radical de chaque groupe. Une des pages suivantes du manuscrit contient un tableau identique à celui que nous venons d'écrire, avec la seule différence que les \(\omega\) n'y sont pas expressément mentionnés. Or ils peuvent bien être exprimés par radicaux, mais il est aussi simple de les conserver. Quand nous parlons des valeurs dont ils sont susceptibles, il faut par cela entendre les racines de l'équation irréductible qui définit \(\omega\) au moyen des quantités connues et des irrationnelles des groupes précédens. Quelles que soient ces dernières, les valeurs de \(\omega\) sont toujours exprimées par \NFolio{II}{334}\[\omega, \quad \omega^{\delta}, \quad \omega^{\delta^2}, \quad \ldots\omega^{\delta^{\nu-1}},\]
\(1\), \(\delta\), \(\delta^2\), \(\ldots\delta^{\nu-1}\) étant les solutions différentes de la congruence \(\delta^\nu\equiv1\pmod{\mu}\), \(\nu\) étant un diviseur de \(\mu-1\). Pour chasser les \(\omega\) on a évidemment un théorème analogue au théorème IV, qu'on peut énoncer comme il suit:

Si l'équation
\[f(x, \omega_i)=0\]
dont les coefficiens contiennent, outre \(\omega_i\), les irrationnelles des \(i\) premiers groupes, est irréductible,
\[\prod'f(x, \omega_i)=f(x, \omega_i).f(x, \omega_i^{\delta})f(x, \omega_i^{\delta^2})\ldots f(x, \omega_i^{\delta^{\nu'-1}})=0\]
est aussi une équation irréductible dont les coefficiens s'expriment rationnellement par les irrationnelles des \(i\) premiers groupes, \(\nu'\) étant le plus petit nombre pour lequel on ait
\[f(x, \omega_i^{\delta^{\nu'}})=f(x, \omega_i).\]

Évidemment \(\nu'\) est un diviseur de \(\nu\), et égal au produit des exposans de certains radicaux qui servent à exprimer \(\omega_i\) par les irrationnelles des groupes précédens.

L'expression algébrique donnée \(a_m\) étant préparée comme nous avons indiqué, on peut chasser successivement toutes les irrationnelles de l'équation
\[y-a_m=0,\]
en suivant l'ordre inverse de celui du tableau; on trouvera ainsi nécessairement l'équation irréductible dont les coefficiens sont des fonctions rationnelles des quantités connues, car évidemment on ne rencontrera pas le cas où le théorème V est en défaut.

En désignant maintenant par \(\omega\), \(S^{\frac{1}{\mu}}\), \(S_1^{\frac{1}{\mu}}\), \(\ldots S_{\varepsilon-1}^{\frac{1}{\mu}}\) le dernier groupe d'irrationnelles, l'expression algébrique donnée a la forme suivante
\[\sum p_{m,m_1,\ldots m_{\varepsilon-1}}S^{\frac{m}{\mu}}S_1^{\frac{m_1}{\mu}}\Sic{M0646}S_{\varepsilon-1}^{\frac{m_{\varepsilon-1}}{\mu}},\]
\(m\), \(m_1\), \(\ldots m_{\varepsilon-1}\) ayant toutes les combinaisons des valeurs \(0\), \(1\), \(2\), \(\ldots(\mu-1)\). Or, si le degré de l'équation est \(\mu\), il faut qu'en remplaçant \(S_i^{\frac{1}{\mu}}\) par \(\omega S_i^{\frac{1}{\mu}}\), on a la même valeur qu'en substituant \(\omega^rS^{\frac{1}{\mu}}\) au lieu de \(S^{\frac{1}{\mu}}\). On en conclut que l'expression doit être spécialisée de la manière suivante
\[\sum p_mS^{\frac{m}{\mu}}S_1^{\frac{mn_1}{\mu}}\ldots S_{\varepsilon-1}^{\frac{mn_{\varepsilon-1}}{\mu}}, \quad [m=0, 1, 2\ldots(\mu-1)]\]
ou bien, en écrivant \(s\) au lieu de \(SS^{n_1}\ldots S^{n_{\varepsilon-1}}\Sic{M0647}\),
\[\sum p_ms^{\frac{m}{\mu}},\]
où évidemment \(s^{\frac{1}{\mu}}\) ne peut être exprimé rationnellement par les radicaux des groupes \NFolio{II}{335}précédens. Si maintenant on applique le raisonnement des pages 234, 235, il est évident qu'on a \(q_0=0\), \(t_1=t_2=\cdots=t_{\mu-1}=0\), et que par suite
\[p_1'^\mu s'=p_\nu^\mu s^\nu.\]

La dernière partie du mémoire, à partir de la page 236, ne consiste qu'en des notices abrégées; il paraît qu'Abel, n'étant pas satisfait de ce qu'il avait écrit, à\Sic{M0648} cessé d'y voir la rédaction finale du mémoire qu'il voulait publier. Néanmoins les pages 236--240 forment une déduction continue qui n'est pas difficile à suivre. P. 236, 237 il est démontré que les quantités \(p_2\), \(p_3\ldots p_{\mu-1}\) sont des fonctions rationnelles de \(s\) et des quantités connues. Dans la dernière partie de la page 236 la lettre \(\nu\) désigne le nombre \(2.3\ldots(\mu-1)\); \(q_1\), \(q_2\), \(\ldots q_\nu\) sont les valeurs que prend \(q_1\), ou \(p_ms\), quand on permute les racines \(z_1\), \(z_2\), \(\ldots z_\mu\) de toutes les manières; \(s_1\), \(s_2\), \(\ldots s_\nu\) sont les valeurs correspondantes de \(s\). Il est facile de voir que les quantités \(a_0\), \(a_1\), \(\ldots a_{\nu-1}\) s'expriment rationnellement par les quantités connues sans \(\omega\). Les pages 237--239 contiennent l'étude de l'équation irréductible en \(s\); il est démontré qu'elle appartient à la classe d'équations traitée dans le mémoire XXV, § 3 (t. I, \Go{fr-f-I-488}{p. 488}). P. 238 il faut compléter les formules
\[s_1^{\frac{1}{\mu}}=p_1\Sic{L33}s^{\frac{m^{n\beta}}{\mu}}\]
etc. par la remarque, facile à démontrer, qu'on peut faire \(n=1\). Enfin les formules de la page 240 contiennent le résultat des recherches pour le cas où le degré est un nombre premier. Les équations
\[s^{\frac{1}{\mu}}=A.a^{\frac{1}{\mu}}.a_1^{\frac{m^\alpha}{\mu}}.a_2^{\frac{m^{2\alpha}}{\mu}}\ldots a_{\nu-1}^{\frac{m^{(\nu-1)\alpha}}{\mu}}\]
etc. se déduisent facilement de celles de la page 239. En effet, en faisant \(fs=p\), \(fs_1=p_1\) etc., on a
\[s^{\frac{1}{\mu}}=p_{\nu-1}.p_{\nu-2}^{m^\alpha}.p_{\nu-3}^{m^{2\alpha}}\ldots p^{m^{(\nu-1)\alpha}}.s^{\frac{m^{\nu\alpha}}{\mu}};\]
d'où l'on tire, en posant \(m^{\nu\alpha}-1=\mu.r\),
\[s^r=p_{\nu-1}^{-1}.p_{\nu-2}^{-m^\alpha}.p_{\nu-3}^{-m^{2\alpha}}\ldots p^{-m^{(\nu-1)\alpha}}.\]

En supposant maintenant, ce qui est permis, que \(r\) ne soit pas divisible par \(\mu\), on peut faire
\[r.r'=1+h\mu,\]
d'où
\[s^{\frac{1}{\mu}}=s^{-h}.(p_{\nu-1}^{-r'})^{\frac{1}{\mu}}.(p_{\nu-2}^{-r'})^{\frac{m^\alpha}{\mu}}.(p_{\nu-3}^{-r'})^{\frac{m^{2\alpha}}{\mu}}\ldots(p^{-r'})^{\frac{m^{(\nu-1)\alpha}}{\mu}},\]
ce qui donne la formule citée, en remplaçant \(s^{-h}\), \(p_{\nu-1}^{-r'}\), \(p_{\nu-2}^{-r'}\), \(p_{\nu-3}^{-r'}\ldots p^{-r'}\) par \(A\), \(a\), \(a_1\), \(a_2\), \(\ldots a_{\nu-1}\). La quantité \(a\), étant fonction rationnelle de \(s\), est racine d'une équation de la même espèce et du même degré que l'équation en \(s\); de plus on voit facilement que l'équation en \(a\) du degré \(\nu\) est irréductible. Par conséquent la quantité \(A\) ou \(s^{-h}\) est fonction rationnelle de \(a\).

\NFolio{II}{336}L'expression de \(z_1\) ainsi trouvée satisfait dans toute sa généralité à une équation irréductible du degré \(\mu\). Il restait donc à trouver la forme générale des racines des équations abéliennes d'un seul cycle de racines. Abel s'est bien occupé de ce problème, (voyez t. II, \Go{fr-f-II-266}{p. 266}, et p. 287 en bas), mais il était réservé à M. \emph{Kronecker} de le résoudre en toute sa généralité, et de mener ainsi à sa véritable fin les recherches d'Abel sur la forme des racines des équations de degrés premiers et résolubles par radicaux.

Nous interprétons les formules des pages 241, 242 de la manière suivante. Abel désigne par \(\psi y=0\) une équation irréductible résoluble par radicaux. Si par le procédé du § 2 on remonte de l'équation \(y-a_m=0\) jusqu'à l'équation donnée, l'avant-dernière équation est désignée par \(\varphi(y, s)=0\), de sorte qu'on ait \(\prod\varphi(y, s)=\psi(y)\), \(s\) étant le dernier radical qui détermine une élévation du degré, \(\mu\) son exposant, \(s\), \(s'\), \(s''\), \(\ldots s^{(\mu-1)}\) ses \(\mu\) valeurs. La lettre \(\varrho\) désigne une expression algébrique, formée par \(\omega\) et par les irrationnelles des groupes précédens, et tellement choisie qu'il est possible d'exprimer chacune d'elles par une fonction rationnelle de \(\varrho\) et des quantités connues; c'est là un moyen dont Abel s'est servi dans une autre occasion (voyez t. I, \Go{fr-f-I-546}{p. 546}, 547). L'équation irréductible en \(\varrho\), \(\varphi\varrho=0\), est du degré \(\nu\); \(\varrho\), \(\varrho_1\), \(\ldots\varrho_{\nu-1}\) sont ses racines; chacune d'elles s'exprime en fonction rationnelle de \(\varrho\). En suite\Sic{M0653} \(\varphi(s, \varrho)=0\) est l'équation à deux termes qui définit \(s\); en mettant \(\varrho_i\) pour \(\varrho\), cette équation devient \(\varphi(s, \varrho_i)\)\Sic{M0651}, dont les racines sont \(s_i\), \(s_i'\), \(s_i''\), \(\ldots s_i^{(\mu-1)}\).

Dorénavant l'équation qui était d'abord désignée par \(\varphi(y, s)=0\), s'appelle \(f(y, s, \varrho)=0\). Comme dans le cas des équations de degrés premiers il est permis de supposer que cette équation ne contient pas les radicaux \(s_1\), \(s_2\), \(\ldots s_{\nu-1}\); elle est irréductible par les quantités \(s\), \(\varrho\), \(\varrho_1\), \(\ldots\varrho_{\nu-1}\). Or, puisqu'on a
\[\psi(y)=\prod f(y, s, \varrho)=\prod f(y, s_1, \varrho_1)=\cdots=\prod f(y, s_{\nu-1}, \varrho_{\nu-1}),\]
on peut supposer que toutes les équations
\[f(y, s, \varrho)=0, \quad f(y, s_1, \varrho_1)=0, \quad \ldots f(y, s_{\nu-1}, \varrho_{\nu-1})=0\]
ont une racine commune; l'équation qui contient toutes les racines communes à ces équations est designée\Sic{M0649} par
\[F(y, s, s_1, \ldots s_{\nu-1}, \varrho, \varrho_1, \ldots\varrho_{\nu-1})=0.\]

Cela posé, Abel suppose que \(s_\varepsilon\), \(s_{\varepsilon-1}\)\Sic{M0650}, \(\ldots s_{\nu-1}\) s'expriment en fonction rationnelle de \(\varrho\), \(\varrho_1\), \(\ldots\varrho_{\nu-1}\) et de \(s\), \(s_1\), \(\ldots s_{\varepsilon-1}\), mais qu'aucun de ces derniers radicaux ne soit exprimable en fonction des autres et de \(\varrho\), \(\varrho_1\), \(\ldots\varrho_{\nu-1}\). Dans cette condition il affirme que
\[F(y, s, s_1, \ldots s_{\nu-1}, \varrho, \varrho_1, \ldots\varrho_{\nu-1})\]
divise \(\psi y\) pour toutes les valeurs de \(s\), \(s_1\), \(\ldots s_{\varepsilon-1}\), et que par suite le degré de \(\psi(y)\) est divisible par \(\mu^\varepsilon\).

Soit pour le démontrer \(\Phi(y, s, s_1, \ldots s_{\varepsilon-1})\) le plus grand diviseur commun des \(\varepsilon\) fonctions \(f(y, s, \varrho)\), \(f(y, s_1, \varrho_1)\ldots f(y, s_{\varepsilon-1}, \varrho_{\varepsilon-1})\); alors \(\Phi(y, s^{(\alpha)}, s_1^{(\beta)}, \ldots s_{\varepsilon-1}^{(\zeta)})\) sera le plus grand diviseur commun des fonctions \(f(y, s^{(\alpha)}, \varrho)\), \(f(y, s_1^{(\beta)}, \varrho_1)\), \(\ldots f(y, s_{\varepsilon-1}^{(\zeta)}, \varrho_{\varepsilon-1})\), d'où il est facile de conclure qu'on a \NFolio{II}{337}\[\prod^\varepsilon\Phi(y, s, s_1, \ldots s_{\varepsilon-1})=\psi(y)\]
Il s'ensuit que l'équation \(\Phi(y, s, s_1, \ldots s_{\varepsilon-1})\)\Sic{M0655} est irréductible; en effet, puisque l'équation \(f(y, s, \varrho)=0\) est irréductible, \(\prod f(y, s, \varrho)\) ou \(\psi y\) ne peut avoir de racine commune avec une équation d'un degré moins élevé dont les coefficiens sont rationnels en \(\varrho\), ce qui aurait nécessairement lieu, si l'équation \(\Phi(y, s, s_1, \ldots s_{\varepsilon-1})=0\) était réductible. De plus cette équation a toutes ses racines communes avec \(f(y, s_{\varepsilon+n}, \varrho_{\varepsilon+n})=0\), puisque \(s_{\varepsilon+n}\) est une fonction rationnelle de \(s\), \(s_1\), \(\ldots s_{\varepsilon-1}\), \(\varrho\), \(\varrho_1\), \(\ldots\varrho_{\nu-1}\). Donc \(\Phi(y, s\ldots s_{\varepsilon-1})\) est identique à \(F(y, s\ldots s_{\nu-1}, \varrho\ldots\varrho_{\nu-1})\).

Si maintenant on donne aux radicaux qui entrent dans l'expression \(\varrho\) des valeurs nouvelles, et qu'on désigne par \(S_i\) la valeur correspondante de \(s_i\), on a
\[\prod^\varepsilon\Phi(y, S, S_1, \ldots S_{\varepsilon-1})=\psi y,\]
d'où l'on conclut que \(\Phi(y, S, S_1, \ldots S_{\varepsilon-1})\) a un facteur commun avec l'une des fonctions \(\Phi(y, s^{(\alpha)}, s_1^{(\beta)}, \ldots s_{\varepsilon-1}^{(\zeta)})\). Cela étant, ces deux fonctions sont identiques, donc la quantité \(z\) ou \(\Phi(\alpha, s, s_1, \ldots s_{\varepsilon-1})\) a seulement \(\mu^\varepsilon\) valeurs distinctes.

Il faut donc dire que les notices des pages 241, 242 indiquent une démonstration rigoureuse de la proposition 2, p. 222.

Dans cette démonstration on pourra d'ailleurs se débarrasser de la quantité \(\varrho\) dès le commencement. Supposons en effet qu'à deux valeurs différentes de \(\varrho\) il réponde une même valeur de \(s^\mu\), on aura
\[\prod f(y, s, \varrho)=\prod f(y, s, \varrho_1), \quad \text{d'où l'on tire} \quad f(y, s, \varrho_1)=f(y, \omega^is, \varrho).\]
Soit maintenant
\[c=\sum p_ms^m\]
un coefficient de la fonction \(f(y, s, \varrho)\), et
\[c'=\sum p_m's^m\]
le coefficient correspondant de \(f(y, s, \varrho_1)\), on aura
\[p_m'=\omega^{mi}p_m.\]
Or on peut faire, dans l'un de ces coefficiens, l'une des quantités \(p_m\) égale à l'unité. Alors on a \(\omega_i=1\)\Sic{M0656}, donc généralement \(p_m'=p_m\); cela étant, \(p_m\) peut être exprimé en fonction rationnelle de \(s^\mu\). Les coefficiens de \(f(y, s, \varrho)\) sont donc des fonctions rationnelles de \(s\).

Si maintenant le degré de l'équation donnée est \(\mu^\varepsilon\), la fonction \(\Phi(y, s, s_1, \ldots s_{\varepsilon-1})\) est du premier degré, d'où il suit que \(y\) est une fonction entière et même symétrique de \(s\), \(s_1\), \(\ldots s_{\varepsilon-1}\). C'est la proposition 4, p. 223; évidemment cette proposition n'a lieu que lorsque la décomposition mentionnée dans la proposition 2 est impossible. La démonstration de celle-ci s'achève comme pour les équations du degré \(\mu\).

La citation de Lagrange p. 223 doit sans doute être rapportée au Traité de la résolution des équations numériques, Note XIII, dont les numéros 14--22 conviennent aux équations dont les degrés sont des nombres premiers, les numéros 25--27 aux \NFolio{II}{338}équations qui se décomposent en vertu des propositions 2 et 3. Quant aux équations qu'on nomme aujourd'hui primitives, les propositions 2 et 4 conduisent à une équation du degré
\[\frac{2.3\ldots(\mu^\alpha-2)}{(\mu^\alpha-\mu)(\mu^\alpha-\mu^2)\ldots(\mu^\alpha-\mu^{\alpha-1})},\]
qui doit avoir une racine rationnelle en quantités connues.

Les formules de la page 243 ne sont qu'une répétition de celles des pages précédentes.

\Right{\emph{Sylow.}}
XIX. \emph{Fragmens sur les fonctions elliptiques.} Les numéros I et II sont, croyons-nous, des fragmens d'un même mémoire qui paraît dater de la première partie de l'an 1828. Le numéro III se rattache au mémoire intitulé Théorèmes sur les fonctions elliptiques (t. I, \Go{fr-f-I-508}{p. 508}). A l'égard du numéro II voyez d'ailleurs la note relative à la page 523 du premier tome (t. II, \Go{fr-f-II-314}{p. 314}, 315).

XX--XXIII. \emph{Lettres d'Abel.} Pages 254, 255 nous avons imprimé les trois premiers théorèmes exactement comme nous les avons trouvés écrits dans la lettre d'Abel, quoiqu'ils paraissent contenir quelques incorrections. Après le quatrième théorème nous avons supprimé un passage qui dans l'original n'est pas achevé.

Dans la lettre d'Abel à \emph{Legendre} p. 272, 273 nous avons corrigé quelques fautes d'écriture évidentes. Page 275, où la valeur de \(f\left(x\frac{\omega}{\pi}\right)\) est évidemment erronée, et où les valeurs de \(q\) et \(p\) sont échangées entre elles, nous n'avons pas cru devoir toucher au texte d'Abel.

\Right{\emph{Sylow.}}
\PaperStart{II-table}{2}{II. Table des citations}{1}
\NFolio{II}{339}\PaperTitle{TABLE POUR FACILITER LA RECHERCHE DES CITATIONS.}
\ShortRule
(La colonne \(A\) contient les chiffres du tome et des pages qu'occupe chaque mémoire dans l'édition de \emph{Holmboe}. La colonne \(B\) contient les chiffres correspondans dans le Journal de \emph{Crelle} (J. d. C.), les Astronomische Nachrichten de \emph{Schumacher} (A. N.), dans les Annales de \emph{Gergonne} (A. d. G.), ou dans les Mémoires présentés par divers Savants (S. E.). La colonne \(C\) contient les chiffres correspondans de la présente édition.)

\par\noindent{\footnotesize \begin{tabular}{llll} & \emph{A.} & \emph{B.} & \emph{C.} \\ Recherche des fonctions de deux quant. variables\(\ldots\) & I, 1--4. & J. d. C., I, 11--15. & I, 61--65. \\ Démonstr. de l'imposs. de la rés. algéb. des équations\(\ldots\) & I, 5--24. & J. d. C., I, 65--84. & I, 66--87. \\ Remarque sur le mém. N\textsuperscript{o} 4\(\ldots\) du Journ. de \emph{Crelle}. & I, 25--26. & J. d. C., I, 117--118. & I, 95--96. \\ Résolution d'un problème de mécanique & I, 27--30. & J. d. C., I, 153--157. & I, 97--101. \\ Démonstr. d'une express. de laquelle la form. binôme\(\ldots\) & I, 31--32. & J. d. C., I, 159--160. & I, 102--103. \\ Sur l'intégration de la form. différentielle \(\frac{\varrho dx}{\sqrt{R}}\ldots\) & I, 33--65. & J. d. C., I, 185--221. & I, 104--144. \\ Recherches sur la série \(1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots\) & I, 66--92. & J. d. C., I, 311--339. & I, 219--250. \\ Sur quelques intégrales définies & I, 93--102. & J. d. C., II, 22--30. & I, 251--262. \\ Sur les fonctions\(\ldots\) \(\varphi x+\varphi y=\psi(xfy+yfx)\) & I, 103--110. & J. d. C., II, 386--394. & I, 389--398. \\ Note sur un mémoire de M. \emph{L. Olivier}\(\ldots\) & I, 111--113. & J. d. C., III, 79--81. & I, 399--402. \\ Mémoire sur une classe particulière d'équations\(\ldots\) & I, 114--140. & J. d. C., IV, 131--156. & I, 478--507. \\ Recherches sur les fonctions elliptiques & I, 141--252. & J. d. C., II, 101--181. & I, 263--388. \\ & & J. d. C, III, 160--190. & \\ Solution d'un problème\(\ldots\) concernant la transf.\(\ldots\) & I, 253--274. & A. N., VI, 365--388. & I, 403--428. \\ Addition au mémoire précédent & I, 275--287. & A. N., VII, 33--44. & I, 429--443. \\ Remarques sur quelques propriétés générales\(\ldots\) & I, 288--298. & J. d. C., III, 313--323. & I, 444--456. \\ Note sur quelques formules elliptiques & I, 299--308. & J. d. C., IV, 85--93. & I, 467--477. \\ Sur le nombre des transformations différentes\(\ldots\) & I, 309--316. & J. d. C., III, 394--401. & I, 457--465. \\ Théorème général sur la transformation\(\ldots\) & I, 317. & J. d. C., III, 402. & I, 466. \\ Théorèmes sur les fonctions elliptiques & I, 318--323. & J. d. C., IV, 194--199. & I, 508--514. \\ Démonstration d'une propriété générale\(\ldots\) & I, 324--325. & J. d. C., IV, 200--201. & I, 515--517. \\ Précis d'une théorie des fonctions elliptiques & I, 326--408. & J. d. C., IV, 236--277. & I, 518--609. \\ & & 309--348. & \\ Mémoire sur une propriété générale\(\ldots\) & & S. E., VII, 176--264. & I, 145--211. \\ Recherche de la quant. qui satisfait\(\ldots\) à deux équ.\(\ldots\) & & A. d. G., XVII, & I, 212--218. \\ & & 204--213. & \\ Théorèmes et Problèmes & & J. d. C., II, 286; III, 212. & I, 618--619. \end{tabular}}\par
\NFolio{II}{340}\Head{TABLE POUR FACILITER LA RECHERCHE DES CITATIONS.}
\ShortRule
(La colonne \(A\) contient les chiffres du tome et des pages qu'occupe chaque mémoire dans l'édition de \emph{Holmboe}. La colonne \(C\) contient les chiffres correspondans de la présente édition).

\par\noindent{\footnotesize \begin{tabular}{lll} & \emph{A.} & \emph{C.} \\ Sur les maximums et minimums des intégrales aux différences & II, 1--8. & \\ Sur les conditions nécessaires pour que l'intégrale finie\(\ldots\) & II, 9--13. & \\ De la fonction transcendante \(\sum\frac{1}{x}\) & II, 14--29. & \\ Les fonctions transcendantes \(\sum\frac{1}{a^2}\), \(\sum\frac{1}{a^3}\ldots\) & II, 30--34. & II, 1--6. \\ Sur l'intégrale définie \(\int_0^1x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx\) & II, 35--40. & II, 7--13. \\ Sommation de la série \(y=\varphi(0)+\varphi(1)x+\cdots+\varphi(n)x^n\ldots\) & II, 41--44. & II, 14--18. \\ L'intégrale finie \(\sum^n\varphi x\) exprimée par une intégrale définie simple & II, 45--50. & I, 34--39. \\ Propriétés remarquables de la fonction \(y=\varphi x\ldots\) & II, 51--53. & II, 40--42. \\ Sur une propriété remarquable d'une classe très étendue de fonct. & II, 54--57. & II, 43--46. \\ Extension de la théorie précédente & II, 58--65. & II, 47--54. \\ Sur la comparaison des fonctions transcendantes & II, 66--76. & II, 55--66. \\ Sur les fonctions génératrices et leurs déterminantes & II, 77--88. & II, 67--81. \\ Sur quelques intégrales définies & II, 89--92. & II, 82--86. \\ Théorie des transcendantes elliptiques & II, 93--184. & II, 87--188. \\ Sur la résolution algébrique des équations & II, 185--209. & II, 217--243. \\ Démonstration de quelques formules elliptiques & II, 210--212. & II, 194--196. \\ Méthode générale pour trouver des fonctions\(\ldots\) & II, 213--221. & I, 1--10. \\ Solution de quelques problèmes à l'aide d'intégrales définies & II, 222--228. & I, 18--25. \\ Sur l'équation différentielle \(dy+(p+qy+ry^2)dx=0\ldots\) & II, 229--235. & II, 19--25. \\ Sur l'équation différentielle \((y+s)dy+(p+qy+ry^2)dx=0\ldots\) & II, 236--245. & II, 26--35. \\ Détermination d'une fonction & II, 246--248. & II, 36--39. \\ Note sur la fonction \(\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots\) & II, 249--252. & II, 189--193. \end{tabular}}\par
\PaperStart{II-errata}{2}{II. Errata du tome II}{1}
\begingroup\sloppy
\NFolio{II}{341}\PaperTitle{ERRATA.}
\ShortRule
Page 120, ligne 3, en descendant, \emph{au lieu de} 32, \emph{lisez} 31.

Page 167, ligne 6, en descendant, \emph{au lieu de} \(\frac{A\sqrt{b^2+c^2}}{l+k}\), \emph{lisez} \(\frac{A\sqrt{b^2+c}}{l+k}\).

Page 176, ligne 11, en remontant, \emph{au lieu de} \(+\frac{2a\sqrt{n}-(2n+n_1)}{n_1-a\sqrt{n}}F\), \emph{lisez} \(-\frac{2a\sqrt{n}-(2n+n_1)}{n_1-a\sqrt{n}}F\).

Page 176, ligne 5, en remontant, \emph{au lieu de} \(\frac{\pm\sqrt{n}}{n_1\mp a\sqrt{n}}\), \emph{lisez} \(\frac{\mp\sqrt{n}}{n_1\mp a\sqrt{n}}\).

Page 176, ligne 4, en remontant, \emph{au lieu de} \(\frac{\pm2a\sqrt{n}-2n-n_1}{n_1\mp a\sqrt{n}}\), \emph{lisez} \(\frac{\mp2a\sqrt{n}+2n+n_1}{n_1\mp a\sqrt{n}}\).

Page 176, ligne 1, en remontant, \emph{au lieu de} \(-\alpha\operatorname{arc\,tang}\frac{ax+bx^3}{\sqrt{R}}\), \emph{lisez} \(+\alpha\operatorname{arc\,tang}\frac{ax+bx^3}{\sqrt{R}}\).

Page 178, ligne 14, en remontant, \emph{au lieu de} \(\frac{\sqrt{n_{m-1}}}{n_m-a_{m-1}\sqrt{n_{m-1}}}\), \emph{lisez} \(\frac{-\sqrt{n_{m-1}}}{n_m-a_{m-1}\sqrt{n_{m-1}}}\).

Page 180, ligne 2, en descendant, \emph{au lieu de} \(-\frac{1}{a+\sqrt{k}}\), \emph{lisez} \(\frac{1}{a+\sqrt{k}}\).

Page 180, ligne 4, en descendant, \emph{au lieu de} \(-\frac{1}{3(a+\sqrt{k})}\operatorname{arc\,tang}\frac{ax-k^{\frac{3}{2}}x^3}{\sqrt{R}}\), \emph{lisez} \(+\frac{1}{3(a+\sqrt{k})}\operatorname{arc\,tang}\frac{ax-k^{\frac{3}{2}}x^3}{\sqrt{R}}\).

Page 234, ligne 12, en descendant, \emph{au lieu de} \(\mu p's'^{\frac{1}{\mu}}\), \emph{lisez} \(\mu p_1's'^{\frac{1}{\mu}}\).

Page 291, ligne 7, en descendant, \emph{au lieu de} n'est, \emph{lisez} ne paraît.

\par\endgroup

\clearpage\endgroup
\begingroup\EnterLanguage{en}{fr}{English}{French}
\bookmark[dest=Abel-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\VolumeStart{I}{Volume I}
\VolumeTitle{COMPLETE}{WORKS}{OF NIELS HENRIK ABEL}{NEW EDITION}{PUBLISHED AT THE EXPENSE OF THE NORWEGIAN STATE}{BY L. SYLOW AND S. LIE}{VOLUME ONE}{CONTAINING THE MEMOIRS PUBLISHED BY ABEL}{CHRISTIANIA\\PRINTED BY GRØNDAHL \& SØN\\[4pt]1881}

\PaperStart{P}{2}{Preface of the editors}{1}
\NFolio{P}{I}\PaperTitle{Preface}
\ShortRule
Holmboe's edition of Abel's Works, published in 1839, had become very scarce thirty years later. That is why several mathematicians abroad, chiefly German and French, asked their Norwegian colleagues for a new edition. Messrs. Clebsch, Kronecker, and Weierstrass were the first to make this proposal, and the \emph{Mathematical Society of France}, through its president Chasles, emphatically affirmed its usefulness. In these circumstances, at the request of the \emph{Society of Sciences} of Christiania, the Norwegian government thought it should ask the legislature to vote the sum needed for a new, revised, and complete edition of Abel's Works. The \emph{Storthing} promptly granted the sum required, and in accordance with the proposal the edition was entrusted to us. In carrying out this important task we have had the benefit of sound advice and valuable help from many people well qualified to give both. In addition to the mathematicians already named, we must especially thank Mr. \emph{O. J. Broch} of Christiania, Mr. C. Jordan of Paris, and Mr. \emph{E. Schering} of Göttingen. The distinguished Berlin \emph{Academy} most kindly made available to us the manuscripts of several memoirs printed in Crelle's Journal, and the dates of publication of Abel's memoirs in vols. II–IV of that Journal were kindly supplied to us by \emph{Borchardt.}

\NFolio{P}{II}We thought it our duty to include in our edition everything Abel had published; we made only one exception, which we shall discuss in a moment. We also tried to collect all Abel's surviving manuscripts and letters, examining them closely to draw from them everything that might be of scientific interest. Our university library had acquired some of Abel's manuscripts; others, less important to be sure, had come into the possession of some Norwegian mathematicians. At our request Holmboe's widow carefully went through her late husband's papers, with the happy result that a whole series of Abel's manuscripts was found and given to the university library. Nevertheless, many of the documents that were in Holmboe's hands are missing, probably because they were destroyed in a fire not long after his death. It seems likely to us, however, that most of what dates from Abel's last years has survived. It is true that in these manuscripts we found no result new to science; they did, however, show that several important theorems found later by others were already known to Abel and lay hidden in his papers when they were first published. Besides the theorems on equations solvable by radicals already known from Holmboe's edition, we may mention as examples a fundamental theorem on the relations that can hold between integrals of algebraic differentials, which Abel had indeed stated in a letter to Legendre but for which he had given no proof; and a very general proposition on the convergence of series, first published by Mr. Bertrand.

Volume I of our edition contains, in chronological order, all the memoirs published by Abel except for a short work printed in the \emph{Magasin des Sciences Naturelles} in 1824, into which a serious error had inadvertently slipped. Now, since Abel expressly retracted this memoir, we agree with Holmboe that we should exclude it from the Complete Works. Our edition contains four memoirs published by Abel that are missing from Holmboe's, namely Memoirs III, V, XII, and XIII of our first volume. \NFolio{P}{III}Holmboe omitted the first two because their contents can be found in other works by Abel. Memoir XII, presented by Abel to \emph{the Academy of Sciences} in Paris in 1826, could not be included in Holmboe's edition; it was not until 1841 that it was printed in the \emph{Mémoires des Savans étrangers.} Memoir XIII seems to have escaped Holmboe's attention.

The memoirs Abel published in Norwegian journals were written in Norwegian; for the sake of most of our readers, we give them in French. According to what Holmboe tells us in his preface, all Abel's other works were written in French; but Crelle translated into German the memoirs published in the first two volumes of the \emph{Journal für die reine und angewandte Mathematik}, with the exception of the \emph{Recherches sur les fonctions elliptiques.} As for the memoirs printed in the fourth volume of the same journal, copies of Abel's original manuscripts still exist, as we said above. They show that Crelle made several changes to the style, some of them unnecessary; a few even changed the meaning. Since Crelle's German translations cannot be considered completely accurate versions of the original text, we thought, as Holmboe did, that we should render these memoirs in French so as to keep our edition in a single language.

Volume II of our edition contains the posthumous works, extracts from Abel's letters, and the editors' notes. While recognizing Holmboe's great merit as Abel's able teacher and faithful friend, and as the devoted editor of his Works, we cannot help observing that in our opinion he did not always bring all the critical judgment one could wish to the manuscripts Abel left behind. For in the second volume of his edition he printed, alongside several valuable memoirs, a number of early works dating from a time when Abel's critical judgment had not yet fully developed. What is more, when Abel later speaks of the false results to which insufficiently rigorous reasoning leads, it seems obvious to us that he is thinking, among other things, of the errors he himself had been led into in his early works, long since \NFolio{P}{IV}rejected by him; and it is these very works that Holmboe included, after the author's death, in his Complete Works. If we had been preparing the first edition of Abel's Works, we would have forgone publishing several works printed in the second volume of Holmboe's edition. As these works are already known to the public and often cited, however, we have decided to omit only three of the works Holmboe published: they seem to us no longer to have even historical interest. On the other hand, we thought we should bring to light several unpublished parts of Abel's manuscripts, some of which are of great interest.

In vol. II, \Go{en-f-II-283}{pp. 283}–289, we give a survey of all Abel's surviving manuscripts. Here we will only point out that in a notebook filled from August 1826 to the end of that year or the beginning of 1827, we found passages that prove that Abel was working on the \emph{theory of the transformation of elliptic functions} in Paris at the end of 1826. This, moreover, agrees with what he told Holmboe, which we quote in the second volume.

We give fuller extracts from Abel's letters than Holmboe did. We draw readers' attention to Abel's first letter to Holmboe. This letter proves that as early as 1823 Abel had considered the inverse function of the elliptic integral of the first kind, but it also shows that at the time he did not yet know how to handle the apparent paradoxes he had encountered in his investigations.

We have added some notes to the edition. In them we give information, sometimes about the various memoirs and sometimes about places where we thought we should depart from the original text, though not where we have simply corrected errors in calculation or printing. At other times we point out inaccuracies that we did not think we were entitled to correct. Sometimes we give our interpretation of obscure passages, or indicate how we think Abel deduced propositions he put forward without proof. We expressly point out that if we sometimes cite later authors in the notes, it is only to clarify the text, and not at all to show how Abel's successors developed his discoveries.

\NFolio{P}{V}As we finish this edition, Mr. Bjerknes, a professor at the University of Christiania, has just published a detailed biography of Abel based on wide-ranging research, in which he has taken into account the material gathered for this edition. This interesting work brings together nearly all the available information about Abel's life. While expressing the hope that this biography will soon be translated into a more widely known language, we must point out that we do not share all the author's views, although we agree with him that science owes the discovery of elliptic functions proper first and foremost to Abel.

In presenting this new edition of Abel's Works to the mathematical public half a century after his death, we dare to hope that it will do much to encourage the present generation of mathematicians to study in the original these works, which have done so much to guide the course of mathematics in our time. Abel has had great successors; but anyone who wants to continue along the path he opened will always profit from going back to the source itself: the immortal Works of Abel.

Christiania, August 1881.

\Right{The Editors.}
\clearpage\TocStart{I}{Contents of the volume}
\TocHead{CONTENTS OF VOLUME ONE.}{PAGES}
\TocEntry{I-1}{I-1}{I.\enspace General method for finding functions of a single variable quantity when a property of these functions is expressed by an equation between two variables}{1.}
\TocEntry{I-2}{I-11}{II.\enspace Solution of some problems by means of definite integrals}{11.}
\TocEntry{I-3}{I-28}{III.\enspace Memoir on algebraic equations, in which it is proved that the general equation of the fifth degree cannot be solved}{28.}
\TocEntry{I-4}{I-34}{IV.\enspace The finite integral $\sum^n\varphi x$ expressed by a single definite integral}{34.}
\TocEntry{I-5}{I-40}{V.\enspace A small contribution to the theory of some transcendental functions}{40.}
\TocEntry{I-6}{I-61}{VI.\enspace Investigation of the functions $f(x,y)$ of two independent variable quantities $x$ and $y$ which have the property that $f(z,f(x,y))$ is a symmetric function of $z$, $x$ and $y$}{61.}
\TocEntry{I-7}{I-66}{VII.\enspace Proof that the general equations beyond the fourth degree cannot be solved algebraically}{66.}
\TocEntry{I-7}{I-87}{\hspace*{1.6em}Appendix. Analysis of the preceding memoir}{87.}
\TocEntry{I-8}{I-95}{VIII.\enspace Remark on memoir no. 4 in the first number of Mr. Crelle's Journal}{95.}
\TocEntry{I-9}{I-97}{IX.\enspace Solution of a problem of mechanics}{97.}
\TocEntry{I-10}{I-102}{X.\enspace Proof of an expression of which the binomial formula is a particular case}{102.}
\TocEntry{I-11}{I-104}{XI.\enspace On the integration of the differential formula $\frac{\varrho dx}{\sqrt{R}}$, where $R$ and $\varrho$ are integral functions}{104.}
\TocEntry{I-12}{I-145}{XII.\enspace Memoir on a general property of a very extensive class of transcendental functions}{145.}
\TocEntry{I-13}{I-212}{XIII.\enspace Finding the quantity that satisfies two given algebraic equations at the same time}{212.}
\TocEntry{I-14}{I-219}{XIV.\enspace Researches on the series $1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\frac{m(m-1)(m-2)}{1.2.3}x^3+\cdots$}{219.}
\TocEntry{I-15}{I-251}{XV.\enspace On some definite integrals}{251.}
\TocEntry{I-16}{I-263}{XVI.\enspace Researches on elliptic functions}{263.}
\TocEntry{I-17}{I-389}{XVII.\enspace On the functions that satisfy the equation $\varphi x+\varphi y=\psi(xfy+yfx)$}{389.}
\TocEntry{I-18}{I-399}{XVIII.\enspace Note on a memoir by Mr. L. Olivier entitled “Remarks on infinite series and their convergence”}{399.}
\TocEntry{I-19}{I-403}{XIX.\enspace Solution of a general problem concerning the transformation of elliptic functions}{403.}
\TocEntry{I-20}{I-429}{XX.\enspace Addition to the preceding memoir}{429.}
\TocEntry{I-21}{I-444}{XXI.\enspace Remarks on some general properties of a certain sort of transcendental functions}{444.}
\TocEntry{I-22}{I-457}{XXII.\enspace On the number of different transformations that an elliptic function can undergo when a rational function whose degree is a given prime number is substituted}{457.}
\TocEntry{I-23}{I-466}{XXIII.\enspace General theorem on the transformation of elliptic functions of the second and third kind}{466.}
\TocEntry{I-24}{I-467}{XXIV.\enspace Note on some elliptic formulas}{467.}
\TocEntry{I-25}{I-478}{XXV.\enspace Memoir on a particular class of algebraically solvable equations}{478.}
\TocEntry{I-26}{I-508}{XXVI.\enspace Theorems on elliptic functions}{508.}
\TocEntry{I-27}{I-515}{XXVII.\enspace Proof of a general property of a certain class of transcendental functions}{515.}
\TocEntry{I-28}{I-518}{XXVIII.\enspace Outline of a theory of elliptic functions}{518.}
\TocEntry{I-29}{I-618}{XXIX.\enspace Theorems and problems}{618.}

\PaperStart{I-1}{2}{I, I. General method for finding functions}{1}
\NFolio{I}{1}\PaperNo{I.}
\PaperTitle{General method for finding functions of a single variable quantity when a property of these functions is expressed by an equation between two variables}
\ShortRule
\Center{Magazin for Naturvidenskaberne, year I, vol. 1, Christiania 1823.}
\ShortRule
Let \(x\) and \(y\) be two independent variable quantities, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) etc. given functions of \(x\) and \(y\), and \(\varphi\), \(f\), \(F\) etc. the functions we seek, with a relation between them expressed by an equation \(V=0\) that contains, in any manner whatever, the quantities \(x\), \(y\), \(\varphi\alpha\), \(f\beta\), \(F\gamma\) etc. and their differentials. In general, this equation alone will suffice to find all the unknown functions in cases where the problem can be solved.

To find one of the functions, it is clear that we must look for an equation in which that function is the only unknown, and so eliminate all the others. Let us first try to eliminate an unknown function, say \(\varphi\alpha\), together with its differentials. Since \(x\) and \(y\) are independent, we can hold either of them, or a given function of the two, constant. We can therefore differentiate the equation \(V=0\) with respect to one of the variables, \(x\), while holding \(\alpha\) constant, in which case the other variable \(y\) must be treated as a function of \(x\) and \(\alpha\). Now, if we differentiate the equation \(V=0\) several times in succession while holding \(\alpha\) constant, the resulting equations will contain no functions of \(\alpha\) other than those already in the equation \(V=0\), namely \(\varphi\alpha\) and its differentials. So if the function \(V\) contains
\[\varphi\alpha, d\varphi\alpha, d^2\varphi\alpha,\ldots d^n\varphi\alpha,\]
\NFolio{I}{2}differentiating the equation \(V=0\) \(n+1\) times in succession with \(\alpha\) held constant gives the following \(n+2\) equations:
\[V=0, \quad dV=0, \quad d^2V=0,\ldots d^{n+1}V=0.\]
Eliminating from these \(n+2\) equations the \(n+1\) unknown quantities
\[\varphi\alpha, d\varphi\alpha, d^2\varphi\alpha \quad\text{etc.,}\]
gives an equation \(V_1=0\) that contains neither the function \(\varphi\alpha\) nor its differentials, but only the functions \(f\beta\), \(F\gamma\), etc. and their differentials.

We can now treat this equation \(V_1=0\) in the same way for another of the unknown functions, \(f\beta\), and we get an equation \(V_2=0\) that contains neither \(\varphi\alpha\) nor its differentials, neither \(f\beta\) nor its differentials, but only \(F\gamma\) etc. and the differentials of these functions.

We can go on eliminating the unknown functions in this way until we reach an equation that contains only one unknown function and its differentials. If we now hold one of the variable quantities constant, we have a differential equation between the unknown function and the other variable, from which we can find the function by integration.

Notice that we need only go on eliminating until we have an equation that contains just two unknown functions and their differentials. For if, for example, these functions are \(\varphi\alpha\) and \(f\beta\), we can hold \(\beta\) constant, express \(x\) and \(y\) as functions of \(\alpha\) by means of the two equations \(\alpha=\alpha\) and \(\beta=c\), and so arrive at a differential equation between \(\varphi\alpha\) and \(\alpha\), from which we can then find \(\varphi\alpha\). In the same way, we find an equation between \(f\beta\) and \(\beta\) by determining \(x\) and \(y\) from the equations \(\alpha=c\) and \(\beta=\beta\). Once these functions are found, we can easily find the others from the remaining equations.

In this way, then, we can in general find all the unknown functions whenever the problem can be solved. To see whether it can, we must substitute the values we have found into the given equation and see whether it is satisfied.

As we have just seen, the preceding argument depends on differentiating a function of \(x\) and \(y\) with respect to \(x\) while holding a given function of \(x\) and \(y\) constant. Thus \(y\) is a function of \(x\), and the differentials \NFolio{I}{3}contain the expressions \(\frac{dy}{dx}\), \(\frac{d^2y}{dx^2}\), \(\frac{d^3y}{dx^3}\), etc. These expressions are easily found by differentiating the equation \(\alpha=c\) with respect to \(x\), treating \(y\) as a function of \(x\). This gives the following equations:
\[\begin{gathered} \frac{d\alpha}{dx}+\frac{d\alpha}{dy}\frac{dy}{dx}=0, \\ \frac{d^2\alpha}{dx^2}+2\frac{d^2\alpha}{dx dy}\frac{dy}{dx}+\frac{d^2\alpha}{dy^2}\frac{dy^2}{dx^2}+\frac{d\alpha}{dy}\frac{d^2y}{dx^2}=0 \quad\text{etc.,}\end{gathered}\]
from which we find
\[\begin{gathered} \frac{dy}{dx}=-\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}, \\ \frac{d^2y}{dx^2}=-\frac{\frac{d^2\alpha}{dx^2}}{\frac{d\alpha}{dy}}+2\frac{\frac{d^2\alpha}{dx dy}\frac{d\alpha}{dx}}{\left(\frac{d\alpha}{dy}\right)^2}-\frac{\frac{d^2\alpha}{dy^2}\left(\frac{d\alpha}{dx}\right)^2}{\left(\frac{d\alpha}{dy}\right)^3} \quad\text{etc.}\end{gathered}\]

The general method for solving the equation \(V=0\) applies in every case where the elimination can be carried out. But it may happen that this is not possible, and then we must turn to the calculus of differences. To keep from going on too long, I will pass over this case, especially since Mr. Lacroix's traité du calcul différentiel et du calcul intégral, vol. III, p. 208, shows how to proceed.

We will apply the general theory to a few examples.

1. Find the function \(\varphi\) that satisfies the equation
\[\varphi\alpha=f(x, y, \varphi\beta, \varphi\gamma),\]
where \(f\) is any given function.

Differentiating this equation with respect to \(x\) while holding \(\alpha\) constant gives
\[0=f'x+f'y\frac{dy}{dx}+f'(\varphi\beta)\varphi'\beta\left(\frac{d\beta}{dx}+\frac{d\beta}{dy}\frac{dy}{dx}\right)+f'(\varphi\gamma)\varphi'\gamma\left(\frac{d\gamma}{dx}+\frac{d\gamma}{dy}\frac{dy}{dx}\right).\]
Now we have seen that
\[\frac{dy}{dx}=-\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}.\]
Substituting this value into the equation above, we find, after \NFolio{I}{4}multiplying by \(\frac{d\alpha}{dy}\),
\[0=f'x\frac{d\alpha}{dy}-f'y\frac{d\alpha}{dx}+f'(\varphi\beta)\varphi'\beta\left(\frac{d\beta}{dx}\frac{d\alpha}{dy}-\frac{d\alpha}{dx}\frac{d\beta}{dy}\right)+f'(\varphi\gamma)\varphi'\gamma\left(\frac{d\gamma}{dx}\frac{d\alpha}{dy}-\frac{d\alpha}{dx}\frac{d\gamma}{dy}\right).\]
If we now hold \(\gamma\) constant, determine \(x\) and \(y\) in terms of \(\beta\) from the two equations \(\gamma=c\), \(\beta=\beta\), and substitute their values, we get a first-order differential equation between \(\varphi\beta\) and \(\beta\), from which we can find the function \(\varphi\beta\).

Let
\[f(x, y, \varphi\beta, \varphi\gamma)=\varphi\beta+\varphi\gamma.\]
We then have
\[f'x=0, \quad f'y=0, \quad f'(\varphi\beta)=1, \quad f'(\varphi\gamma)=1.\]
The equation therefore becomes
\[0=\varphi'\beta\left(\frac{d\beta}{dx}\frac{d\alpha}{dy}-\frac{d\alpha}{dx}\frac{d\beta}{dy}\right)+\varphi'\gamma\left(\frac{d\gamma}{dx}\frac{d\alpha}{dy}-\frac{d\alpha}{dx}\frac{d\gamma}{dy}\right).\]
Integrating, we find
\[\varphi\beta=\varphi'\gamma\int\frac{\frac{d\alpha}{dx}\frac{d\gamma}{dy}-\frac{d\alpha}{dy}\frac{d\gamma}{dx}}{\frac{d\beta}{dx}\frac{d\alpha}{dy}-\frac{d\alpha}{dx}\frac{d\beta}{dy}}d\beta.\]
It is easy to see that we can set \(\beta=x\) and \(\gamma=y\) without reducing the generality of the problem. We then have
\[\frac{d\beta}{dx}=1, \quad \frac{d\beta}{dy}=0, \quad \frac{d\gamma}{dx}=0, \quad \frac{d\gamma}{dy}=1.\]
So, given
\[\varphi\alpha=\varphi x+\varphi y,\]
we conclude that
\[\varphi x=\varphi'y\int\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}dx,\]
where \(y\) is held constant after differentiation.

Let us apply this to finding the logarithm. We have
\[\log(xy)=\log x+\log y,\]
so
\[\alpha=xy, \quad \frac{d\alpha}{dx}=y, \quad \frac{d\alpha}{dy}=x.\]
\NFolio{I}{5}Substituting these values gives
\[\varphi x=\varphi'y\int\frac{y}{x}dx=c\int\frac{dx}{x},\]
and hence
\[\log x=c\int\frac{dx}{x}.\]

If we want to find \(\operatorname{arc\,tang}x\), we have
\[\operatorname{arc\,tang}\frac{x+y}{1-xy}=\operatorname{arc\,tang}x+\operatorname{arc\,tang}y,\]
so
\[\alpha=\frac{x+y}{1-xy}\]
and hence
\[\begin{aligned} \frac{d\alpha}{dx}&=\frac{1}{1-xy}+\frac{y(x+y)}{(1-xy)^2}=\frac{1+y^2}{(1-xy)^2}, \\ \frac{d\alpha}{dy}&=\frac{1}{1-xy}+\frac{x(y+x)}{(1-xy)^2}=\frac{1+x^2}{(1-xy)^2}. \end{aligned}\]
This gives
\[\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}=\frac{1+y^2}{1+x^2},\]
and consequently
\[\varphi x=\varphi'y\int\frac{1+y^2}{1+x^2}dx,\]
from which we get
\[\operatorname{arc\,tang}x=c\int\frac{dx}{1+x^2}=\int\frac{dx}{1+x^2}, \quad\text{by setting}\quad c=1.\]

Suppose now that
\[f(x, y, \varphi\beta, \varphi\gamma)=\varphi\beta.\varphi\gamma=\varphi x.\varphi y,\]
with \(\beta=x\), \(\gamma=y\). We have
\[\begin{gathered} f'x=f'y=0, \quad f'(\varphi x)=\varphi y, \quad f'(\varphi y)=\varphi x, \\ \frac{d\beta}{dx}=\frac{d\gamma}{dy}=1, \quad \frac{d\beta}{dy}=\frac{d\gamma}{dx}=0. \end{gathered}\]
The equation therefore becomes
\[\varphi y.\varphi'x\frac{d\alpha}{dy}-\varphi x.\varphi'y\frac{d\alpha}{dx}=0,\]
\NFolio{I}{6}so
\[\frac{\varphi'x}{\varphi x}=\frac{\varphi'y}{\varphi y}\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}},\]
and on integrating,
\[\log\varphi x=\frac{\varphi'y}{\varphi y}\int\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}dx.\]
If we set
\[\int\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}dx=T,\]
we have
\[\varphi x=e^{cT}.\]

Let \(\alpha=x+y\), for example. We have \(\frac{d\alpha}{dx}=1=\frac{d\alpha}{dy}\), so
\[T=\int dx=x\]
and
\[\varphi x=e^{cx}.\]
Let \(\alpha=xy\). We then have
\[\frac{d\alpha}{dx}=y, \quad \frac{d\alpha}{dy}=x, \quad T=y\int\frac{dx}{x},\]
so
\[\varphi x=e^{c\log x},\]
that is,
\[\varphi x=x^c.\]

If we look for the resultant \(R\) of two equal forces \(P\) whose directions make an angle equal to \(2x\), we find that \(R=P\varphi x\), where \(\varphi x\) is a function that satisfies the equation
\[\varphi x.\varphi y=\varphi(x+y)+\varphi(x-y).\]
\Fn{See Poisson's traité de mécanique, vol. I, \Go{en-f-I-14}{p. 14}.} To determine this function, we must differentiate the equation with respect to \(x\), supposing that \(y+x=\text{const.}\), and we get
\[\varphi'x.\varphi y+\varphi x.\varphi'y\frac{dy}{dx}=\varphi'(x-y)\left(1-\frac{dy}{dx}\right).\]
\NFolio{I}{7}But the equation \(x+y=c\) gives \(\frac{dy}{dx}=-1\). Substituting this value gives
\[\varphi'x.\varphi y-\varphi x.\varphi'y=2\varphi'(x-y).\]
Now differentiating with respect to \(x\), supposing that \(x-y=\text{const.}\), gives
\[\varphi''x.\varphi y+\varphi'x.\varphi'y\frac{dy}{dx}-\varphi'x.\varphi'y-\varphi x.\varphi''y\frac{dy}{dx}=0.\]
Now the equation \(x-y=c\) gives \(\frac{dy}{dx}=1\), so
\[\varphi''x.\varphi y-\varphi x.\varphi''y=0.\]
Holding \(y\) constant gives
\[\varphi''x+c\varphi x=0,\]
from which we find by integration
\[\varphi x=\alpha\cos(\beta x+\gamma),\]
where \(\alpha\), \(\beta\), and \(\gamma\) are constants. Determining them from the conditions of the problem gives
\[\alpha=2, \quad \beta=1, \quad \gamma=0,\]
so
\[\varphi x=2\cos x, \quad\text{and hence}\quad R=2P\cos x.\]

2. Determine the three functions \(\varphi\), \(f\), and \(\psi\) that satisfy the equation
\[\psi\alpha=F(x, y, \varphi x, \varphi'x,\ldots fy, f'y,\ldots),\]
where \(\alpha\) is a given function of \(x\) and \(y\), and \(F\) a given function of the quantities in parentheses.

Differentiating the equation with respect to \(x\) while holding \(\alpha\) constant, and then writing \(-\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}\) in place of \(\frac{dy}{dx}\), gives the following equation:
\[\frac{\frac{d\alpha}{dx}}{\frac{d\alpha}{dy}}=\frac{F'x+F'(\varphi x)\varphi'x+\ldots}{F'y+F'(fy)f'y+\ldots}.\]
\NFolio{I}{8}If we hold \(y\) constant in this equation, we have a differential equation between \(\varphi x\) and \(x\), from which we can find \(\varphi x\). If we hold \(x\) constant, we have a differential equation from which we can find \(fy\). Once these two functions are found, the function \(\psi\alpha\) can be found without difficulty from the given equation.

\emph{Examples.} Find the three functions that satisfy the equation
\[\psi(x+y)=\varphi x.f'y+fy.\varphi'x.\]
Here we have
\[F(x, y, \varphi x, \varphi'x, fy, f'y)=\varphi x.f'y+fy.\varphi'x,\]
so
\[\begin{gathered} F'x=F'y=0, \quad F'(\varphi x)=f'y, \quad F'(\varphi'x)=fy, \\ F'(fy)=\varphi'x, \quad F'(f'y)=\varphi x. \end{gathered}\]
In addition,
\[\alpha=x+y,\]
so
\[\frac{d\alpha}{dx}=1, \quad \frac{d\alpha}{dy}=1.\]
Substituting these values gives
\[1=\frac{f'y.\varphi'x+fy.\varphi''x}{\varphi'x.f'y+\varphi x.f''y}\]
or
\[\varphi x.f''y-fy.\varphi''x=0.\]
Holding \(y\) constant, we find
\[\varphi x=a\sin(bx+c),\]
and if we hold \(x\) constant,
\[fy=a'\sin(by+c').\]
This gives
\[\begin{aligned} \varphi'x&=ab\cos(bx+c), \\ f'y&=a'b\cos(by+c'). \end{aligned}\]
Substituting these values into the given equation, we find
\[\begin{aligned} \psi(x+y)&=aa'b\left(\sin(bx+c)\cos(by+c')+\sin(by+c')\cos(bx+c)\right) \\ &=aa'b\sin\left(b(x+y)+c+c'\right). \end{aligned}\]
\NFolio{I}{9}The three functions we seek are therefore
\[\begin{aligned} \varphi x&=a\sin(bx+c), \\ fy&=a'\sin(by+c'), \\ \psi\alpha&=aa'b\sin(b\alpha+c+c'). \end{aligned}\]
If we set \(a=a'=b=1\) and \(c=c'=0\), we have
\[\varphi x=\sin x, \quad fy=\sin y, \quad \psi\alpha=\sin\alpha\]
and hence
\[\sin(x+y)=\sin x.\sin'y+\sin y.\sin'x.\]

Find the three functions determined by the equation
\[\psi(x+y)=f(xy)+\varphi(x-y).\]
Differentiating with respect to \(x\) while holding \(x+y\) constant gives
\[0=f'(xy)(y-x)+2\varphi'(x-y).\]
Now, to find \(\varphi\), let \(xy=c\) and \(x-y=\alpha\). We have
\[\varphi'\alpha=k\alpha,\]
so
\[\varphi\alpha=k'+\frac{k}{2}\alpha^2.\]
To find \(f\), let \(xy=\beta\) and \(x-y=c\). We have
\[f'\beta=c',\]
so
\[f\beta=c''+c'\beta.\]
Substituting these values of \(\varphi\alpha\) and \(f\beta\) into the given equation gives
\[\psi(x+y)=c''+c'xy+k'+\frac{k}{2}(x-y)^2.\]
To determine \(\psi\), let \(x+y=\alpha\), which gives \(y=\alpha-x\), so
\[\psi\alpha=c''+c'x(\alpha-x)+k'+\frac{k}{2}(2x-\alpha)^2=c''+\frac{k}{2}\alpha^2+k'+x\alpha(c'-2k)+(2k-c')x^2.\]
For this equation to be possible, \(x\) must disappear. We then have
\[2k-c'=0, \quad\text{and}\quad c'=2k.\]
Substituting this value gives
\[\psi\alpha=k'+c''+\frac{k}{2}\alpha^2, \quad f\beta=c''+2k\beta, \quad \varphi\gamma=k'+\frac{k}{2}\gamma^2,\]
which are the three functions we seek.

\NFolio{I}{10}For my last example I will take the following: Determine the functions \(\varphi\) and \(f\) from the equation
\[\varphi(x+y)=\varphi x.fy+fx.\varphi y.\]
Supposing that \(x+y=c\) and differentiating gives
\[0=\varphi'x.fy-\varphi x.f'y+f'x.\varphi y-fx.\varphi'y.\]
Suppose further that \(f(0)=1\) and \(\varphi(0)=0\). Then, on setting \(y=0\), we have
\[0=\varphi'x-\varphi x.c+fx.c',\]
so
\[fx=k\varphi x+k'\varphi'x.\]
Substituting this value of \(fx\) and holding \(y\) constant gives
\[\varphi''x+a\varphi'x+b\varphi x=0,\]
and integrating gives
\[\varphi x=c'e^{\alpha x}+c''e^{\alpha'x}.\]
Once we know \(\varphi x\), we also know \(fx\), and by substituting the values of these functions we can determine the values of the constants. We can suppose that
\[c'=-c''=\frac{1}{2\sqrt{-1}}, \quad \alpha=-\alpha'=\sqrt{-1},\]
which gives
\[\varphi x=\frac{e^{x\sqrt{-1}}-e^{-x\sqrt{-1}}}{2\sqrt{-1}}=\sin x, \quad fx=\cos x.\]

\PaperStart{I-2}{2}{I, II. Problems solved by definite integrals}{1}
\NFolio{I}{11}\PaperNo{II.}
\PaperTitle{Solution of some problems by means of definite integrals}
\ShortRule
\Center{Magazin for Naturvidenskaberne, year I, vol. 2, Christiania 1823.}
\ShortRule
\Head{1.}
It is well known that definite integrals can be used to solve many problems that otherwise cannot be solved, or at least are very difficult to treat. They have proved useful above all in solving several difficult problems in mechanics, for example, the motion of an elastic surface, problems in the theory of waves, etc. I will show a new application of them by solving the following problem.

\FigCurve KLCBMPA
Let \(CB\) be a horizontal line, \(A\) a given point, \(AB\) perpendicular to \(BC\), and \(AM\) a curve whose rectangular coordinates are \(AP=x\), \(PM=y\). Let \(AB=a\) and \(AM=s\) as well. Now suppose a body moves along the arc \(CA\) with zero initial speed. The time \(T\) it takes to travel along it will depend on the shape of the curve and on \(a\). The problem is to determine the curve \(KCA\) so that the time \(T\) is equal to a given function of \(a\), for example, \(\psi a\).

If we denote the speed of the body at the point \(M\) by \(h\), and the time it takes to traverse the arc \(CM\) by \(t\), we have, as we know,
\[h=\sqrt{BP}=\sqrt{a-x}, \quad dt=-\frac{ds}{h},\]
\NFolio{I}{12}so
\[dt=-\frac{ds}{\sqrt{a-x}},\]
and on integrating,
\[t=-\int\frac{ds}{\sqrt{a-x}}.\]
To find \(T\) we must take the integral from \(x=a\) to \(x=0\), so we have
\[T=\int_{x=0}^{x=a}\frac{ds}{\sqrt{a-x}}.\]
Now since \(T\) is equal to \(\psi a\), the equation becomes
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{\sqrt{a-x}}.\]
Instead of solving this equation, I will show how to find \(s\) from the more general equation
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{(a-x)^n},\]
where \(n\) is supposed to be less than one so that the integral does not become infinite between the given limits; \(\psi a\) is any function that is not infinite when \(a\) is zero.

Let
\[s=\sum\alpha^{(m)}x^m,\]
where \(\sum\alpha^{(m)}x^m\) has the following value:
\[\sum\alpha^{(m)}x^m=\alpha^{(m')}x^{m'}+\alpha^{(m'')}x^{m''}+\alpha^{(m''')}x^{m'''}+\ldots.\]
Differentiating gives
\[ds=\sum m\alpha^{(m)}x^{m-1}dx,\]
so
\[\frac{ds}{(a-x)^n}=\frac{\sum m\alpha^{(m)}x^{m-1}dx}{(a-x)^n}=\sum m\alpha^{(m)}\frac{x^{m-1}dx}{(a-x)^n}.\]
On integrating we have
\[\int_{x=0}^{x=a}\frac{ds}{(a-x)^n}=\int_{x=0}^{x=a}\sum m\alpha^{(m)}\frac{x^{m-1}dx}{(a-x)^n}.\]
Now
\[\int\sum m\alpha^{(m)}\frac{x^{m-1}dx}{(a-x)^n}=\sum m\alpha^{(m)}\int\frac{x^{m-1}dx}{(a-x)^n},\]
\NFolio{I}{13}so, since \(\int_{x=0}^{x=a}\frac{ds}{(a-x)^n}=\psi a\),
\[\psi a=\sum m\alpha^{(m)}\int_0^a\frac{x^{m-1}dx}{(a-x)^n}.\]
The value of the integral
\[\int_0^a\frac{x^{m-1}dx}{(a-x)^n}\]
is easily found as follows. If we set \(x=at\), we have
\[\begin{gathered} x^m=a^mt^m, \quad mx^{m-1}dx=ma^mt^{m-1}dt \\ (a-x)^n=(a-at)^n=a^n(1-t)^n, \end{gathered}\]
so
\[\frac{mx^{m-1}dx}{(a-x)^n}=\frac{ma^{m-n}t^{m-1}dt}{(1-t)^n},\]
and on integrating,
\[m\int_0^a\frac{x^{m-1}dx}{(a-x)^n}=ma^{m-n}\int_0^1\frac{t^{m-1}dt}{(1-t)^n}.\]
Now we have
\[\int_0^1\frac{t^{m-1}dt}{(1-t)^n}=\frac{\Gamma(1-n)\Gamma m}{\Gamma(m-n+1)},\]
where \(\Gamma m\) is a function determined by the equations
\[\Gamma(m+1)=m\Gamma m, \quad \Gamma(1)=1.\]
\Fn{Mr. Legendre developed the properties of this remarkable function at length in his work Exercices de calcul intégral, vols. I and II.} Substituting this value for the integral \(\int_0^1\frac{t^{m-1}dt}{(1-t)^n}\) and noting that \(m\Gamma m=\Gamma(m+1)\) gives
\[m\int_0^a\frac{x^{m-1}dx}{(a-x)^n}=\frac{\Gamma(1-n)\Gamma(m+1)}{\Gamma(m-n+1)}a^{m-n}.\]
Substituting this value into the expression for \(\psi a\) gives
\[\psi a=\Gamma(1-n)\sum\alpha^{(m)}a^{m-n}\frac{\Gamma(m+1)}{\Gamma(m-n+1)}.\]

Let
\[\psi a=\sum\beta^{(k)}a^k.\]
We have
\[\sum\beta^{(k)}a^k=\sum\frac{\Gamma(1-n)\Gamma(m+1)}{\Gamma(m-n+1)}\alpha^{(m)}a^{m-n}.\]
\NFolio{I}{14}For this equation to be satisfied, we must have \(m-n=k\), so \(m=n+k\), and we must have
\[\beta^{(k)}=\frac{\Gamma(1-n)\Gamma(m+1)}{\Gamma(m-n+1)}\alpha^{(m)}=\frac{\Gamma(1-n)\Gamma(n+k+1)}{\Gamma(k+1)}\alpha^{(m)},\]
so
\[\alpha^{(m)}=\frac{\Gamma(k+1)}{\Gamma(1-n)\Gamma(n+k+1)}\beta^{(k)}.\]
Now we have
\[\int_0^1\frac{t^kdt}{(1-t)^{1-n}}=\frac{\Gamma n.\Gamma(k+1)}{\Gamma(n+k+1)},\]
and consequently
\[\alpha^{(m)}=\frac{\beta^{(k)}}{\Gamma n.\Gamma(1-n)}\int_0^1\frac{t^kdt}{(1-t)^{1-n}}.\]
Multiplying by \(x^m=x^{n+k}\) gives
\[\alpha^{(m)}x^m=\frac{x^n}{\Gamma n.\Gamma(1-n)}\int_0^1\frac{\beta^{(k)}(xt)^kdt}{(1-t)^{1-n}},\]
and hence
\[\sum\alpha^{(m)}x^m=\frac{x^n}{\Gamma n.\Gamma(1-n)}\int_0^1\frac{\sum\beta^{(k)}(xt)^kdt}{(1-t)^{1-n}}.\]
But we have \(\sum\alpha^{(m)}x^m=s\), \(\sum\beta^{(k)}(xt)^k=\psi(xt)\), so
\[s=\frac{x^n}{\Gamma n.\Gamma(1-n)}\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}}.\]
Noting next that \(\Gamma n.\Gamma(1-n)=\frac{\pi}{\sin n\pi}\), we find
\[s=\frac{\sin n\pi.x^n}{\pi}\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}}.\]

The following remarkable theorem follows from what precedes:

If we have
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{(a-x)^n},\]
then we also have
\[s=\frac{\sin n\pi}{\pi}x^n\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}}.\]

Let us now apply this to the equation
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{\sqrt{a-x}}.\]
\NFolio{I}{15}In this case we have \(n=\frac{1}{2}\), so \(1-n=\frac{1}{2}\), and consequently
\[s=\frac{\sqrt{x}}{\pi}\int_0^1\frac{\psi(xt)dt}{\sqrt{1-t}}.\]

Here, then, is the equation that determines the arc \(s\) of the curve we seek from the corresponding abscissa \(x\). We can easily get an equation between the rectangular coordinates from it by noting that \(ds^2=dx^2+dy^2\).

Let us now apply the preceding solution to a few special cases.

1) Find the curve with the property that the time a body takes to traverse any arc is proportional to the \(n\)th power of the height through which the body has traveled.

In this case we have \(\psi a=ca^n\), where \(c\) is a constant, so \(\psi(xt)=cx^nt^n\), and hence
\[s=\frac{\sqrt{x}}{\pi}\int_0^1\frac{cx^nt^ndt}{\sqrt{1-t}}=x^{n+\frac{1}{2}}\frac{c}{\pi}\int_0^1\frac{t^ndt}{\sqrt{1-t}}.\]
So, if we set
\[\frac{c}{\pi}\int_0^1\frac{t^ndt}{\sqrt{1-t}}=C,\]
we have
\[s=Cx^{n+\frac{1}{2}},\]
which gives
\[ds=(n+\frac{1}{2})Cx^{n-\frac{1}{2}}dx\]
and
\[ds^2=(n+\frac{1}{2})^2C^2x^{2n-1}dx^2=dy^2+dx^2.\]
Thus, setting \((n+\frac{1}{2})^2C^2=k\), we find
\[dy=dx\sqrt{kx^{2n-1}-1},\]
and the equation of the curve we seek becomes
\[y=\int dx\sqrt{kx^{2n-1}-1}.\]

If we set \(n=\frac{1}{2}\), we have \(x^{2n-1}=1\), so
\[y=\int dx\sqrt{k-1}=k'+x\sqrt{k-1}.\]
The curve we seek is therefore a straight line.

\NFolio{I}{16}2) Find the equation of the isochrone.

Since the time must be independent of the distance traveled, we have \(\psi a=c\), and consequently
\[s=\frac{\sqrt{x}}{\pi}c\int_0^1\frac{dt}{\sqrt{1-t}},\]
so
\[s=k\sqrt{x},\]
where
\[k=\frac{c}{\pi}\int_0^1\frac{dt}{\sqrt{1-t}}.\]
This is the known equation of the cycloid.

We have seen that if we have
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{(a-x)^n},\]
then we also have
\[s=\frac{\sin n\pi}{\pi}x^n\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}}.\]
We can also express \(s\) in another way, which I will give because it is unusual, namely
\[s=\frac{1}{\Gamma(1-n)}\int^n\psi x.dx^n=\frac{1}{\Gamma(1-n)}\frac{d^{-n}\psi x}{dx^{-n}}.\]
That is, if we have
\[\psi a=\int_{x=0}^{x=a}ds(a-x)^n,\]
then we also have
\[s=\frac{1}{\Gamma(1+n)}\frac{d^n\psi x}{dx^n}.\]
In other words, we have
\[\psi a=\frac{1}{\Gamma(1+n)}\int_{x=0}^{x=a}\frac{d^{n+1}\psi x}{dx^{n+1}}(a-x)^ndx.\]

This proposition is easily proved as follows. If we set
\[\psi x=\sum\alpha^{(m)}x^m,\]
differentiating gives
\[\frac{d^k\psi x}{dx^k}=\sum\alpha^{(m)}m(m-1)(m-2)\ldots(m-k+1)x^{m-k}.\]
But
\[m(m-1)(m-2)\ldots(m-k+1)=\frac{\Gamma(m+1)}{\Gamma(m-k+1)},\]
\NFolio{I}{17}so
\[\frac{d^k\psi x}{dx^k}=\sum\alpha^{(m)}\frac{\Gamma(m+1)}{\Gamma(m-k+1)}x^{m-k}.\]
Now we have
\[\frac{\Gamma(m+1)}{\Gamma(m-k+1)}=\frac{1}{\Gamma(-k)}\int_0^1\frac{t^mdt}{(1-t)^{1+k}},\]
and consequently
\[\frac{d^k\psi x}{dx^k}=\frac{1}{x^k\Gamma(-k)}\int_0^1\frac{\sum\alpha^{(m)}(xt)^mdt}{(1-t)^{1+k}}.\]
But \(\sum\alpha^{(m)}(xt)^m=\psi(xt)\), so
\[\frac{d^k\psi x}{dx^k}=\frac{1}{x^k\Gamma(-k)}\int_0^1\frac{\psi(xt)dt}{(1-t)^{1+k}}.\]
Setting \(k=-n\) gives
\[\frac{d^{-n}\psi x}{dx^{-n}}=\frac{x^n}{\Gamma n}\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}}.\]
Now we have seen that
\[s=\frac{x^n}{\Gamma n.\Gamma(1-n)}\int_0^1\frac{\psi(xt)dt}{(1-t)^{1-n}},\]
so we have
\[s=\frac{1}{\Gamma(1-n)}\frac{d^{-n}\psi x}{dx^{-n}}\]
if
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{(a-x)^n}.\]

\Center{q.e.d.}
Differentiating the value of \(s\) \(n\) times in succession gives
\[\frac{d^ns}{dx^n}=\frac{1}{\Gamma(1-n)}\psi x,\]
and consequently, setting \(s=\varphi x\),
\[\frac{d^n\varphi a}{da^n}=\frac{1}{\Gamma(1-n)}\int_0^a\frac{\varphi'x.dx}{(a-x)^n}.\]
Notice that throughout the preceding argument \(n\) must always be less than one.

If we set \(n=\frac{1}{2}\), we have
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{\sqrt{a-x}}\]
\NFolio{I}{18}and
\[s=\frac{1}{\sqrt{\pi}}\frac{d^{-\frac{1}{2}}\psi x}{dx^{-\frac{1}{2}}}=\frac{1}{\sqrt{\pi}}\int^{\frac{1}{2}}\psi x.dx^{\frac{1}{2}}.\]
This is the equation of the curve we seek when the time is equal to \(\psi a\).

From this equation we get
\[\psi x=\sqrt{\pi}\frac{d^{\frac{1}{2}}s}{dx^{\frac{1}{2}}},\]
so:

If the equation of a curve is \(s=\varphi x\), the time a body takes to traverse an arc of height \(a\) on this curve is equal to \(\sqrt{\pi}\frac{d^{\frac{1}{2}}\varphi a}{da^{\frac{1}{2}}}\).

Finally, I will point out that, just as I found \(s\) starting from the equation
\[\psi a=\int_{x=0}^{x=a}\frac{ds}{(a-x)^n},\]
so I found the function \(\varphi\) starting from the equation
\[\psi a=\int\varphi(xa)fx.dx,\]
where \(\psi\) and \(f\) are given functions and the integral is taken between any limits. But the solution to this problem is too long to give here.

\Head{2.}
\Head{\emph{Value of the expression \(\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})\).}}
When \(\varphi\) is an algebraic, logarithmic, exponential, or circular function, we can, as we know, always express the real value of \(\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})\) in real and finite form. If, on the other hand, \(\varphi\) is left in its full generality, no one, so far as I know, has yet managed to express it in real and finite form. This can be done by means of definite integrals as follows.

If we expand \(\varphi(x+y\sqrt{-1})\) and \(\varphi(x-y\sqrt{-1})\) by Taylor's theorem, we get
\[\begin{aligned} \varphi(x+y\sqrt{-1})&=\varphi x+\varphi'x.y\sqrt{-1}-\frac{\varphi''x}{1.2}y^2-\frac{\varphi'''x}{1.2.3}y^3\sqrt{-1}+\frac{\varphi''''x}{1.2.3.4}y^4+\ldots \\ \varphi(x-y\sqrt{-1})&=\varphi x-\varphi'x.y\sqrt{-1}-\frac{\varphi''x}{1.2}y^2+\frac{\varphi'''x}{1.2.3}y^3\sqrt{-1}+\frac{\varphi''''x}{1.2.3.4}y^4-\ldots,\end{aligned}\]
\NFolio{I}{19}so
\[\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})=2\left(\varphi x-\frac{\varphi''x}{1.2}y^2+\frac{\varphi''''x}{1.2.3.4}y^4-\ldots\right).\]
To find the sum of this series, consider the series
\[\varphi(x+t)=\varphi x+t\varphi'x+\frac{t^2}{1.2}\varphi''x+\frac{t^3}{1.2.3}\varphi'''x+\ldots.\]
Multiplying both sides of this equation by \(e^{-v^2t^2}dt\) and then taking the integral from \(t=-\infty\) to \(t=+\infty\) gives
\[\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt=\varphi x\int_{-\infty}^{+\infty}e^{-v^2t^2}dt+\varphi'x\int_{-\infty}^{+\infty}e^{-v^2t^2}tdt+\frac{1}{2}\varphi''x\int_{-\infty}^{+\infty}e^{-v^2t^2}t^2dt+\ldots.\]
Now \(\int_{-\infty}^{+\infty}e^{-v^2t^2}t^{2n+1}dt=0\), so
\[\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt=\varphi x\int_{-\infty}^{+\infty}e^{-v^2t^2}dt+\frac{\varphi''x}{1.2}\int_{-\infty}^{+\infty}e^{-v^2t^2}t^2dt+\frac{\varphi''''x}{1.2.3.4}\int_{-\infty}^{+\infty}e^{-v^2t^2}t^4dt+\ldots.\]
Consider the integral
\[\int_{-\infty}^{+\infty}e^{-v^2t^2}t^{2n}dt.\]
Let \(t=\frac{\alpha}{v}\). We have \(e^{-v^2t^2}=e^{-\alpha^2}\), \(t^{2n}=\frac{\alpha^{2n}}{v^{2n}}\), \(dt=\frac{d\alpha}{v}\), so
\[\int_{-\infty}^{+\infty}e^{-v^2t^2}t^{2n}dt=\frac{1}{v^{2n+1}}\int_{-\infty}^{+\infty}e^{-\alpha^2}\alpha^{2n}d\alpha=\frac{\Gamma\left(\frac{2n+1}{2}\right)}{v^{2n+1}},\]
that is,
\[\int_{-\infty}^{+\infty}e^{-v^2t^2}t^{2n}dt=\frac{1.3.5\ldots(2n-1)\sqrt{\pi}}{2^nv^{2n+1}}=\frac{\sqrt{\pi}}{v^{2n+1}}A_n.\]

Substituting this value above gives
\[\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt=\frac{\sqrt{\pi}}{v}\left(\varphi x+\frac{A_1}{2}\frac{\varphi''x}{v^2}+\frac{A_2}{2.3.4}\frac{\varphi''''x}{v^4}+\ldots\right).\]
Multiplying by \(e^{-v^2y^2}vdv\) and taking the integral from \(v=-\infty\) to \(v=+\infty\) gives
\[\frac{1}{\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-v^2y^2}vdv\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt=\varphi x\int_{-\infty}^{+\infty}e^{-v^2y^2}dv+\frac{A_1\varphi''x}{2}\int_{-\infty}^{+\infty}e^{-v^2y^2}\frac{dv}{v^2}+\ldots.\]
\NFolio{I}{20}Let \(vy=\beta\). We have
\[\int_{-\infty}^{+\infty}e^{-v^2y^2}v^{-2n}dv=y^{2n-1}\int_{-\infty}^{+\infty}e^{-\beta^2}\beta^{-2n}d\beta.\]
Now \(\int_{-\infty}^{+\infty}e^{-\beta^2}\beta^{-2n}d\beta=\Gamma\left(\frac{1-2n}{2}\right)=\frac{(-1)^n2^n\sqrt{\pi}}{1.3.5\ldots(2n-1)}=\frac{(-1)^n\sqrt{\pi}}{A_n}\), so
\[\int_{-\infty}^{+\infty}e^{-v^2y^2}v^{-2n}dv=\frac{(-1)^n\sqrt{\pi}y^{2n-1}}{A_n},\]
and hence
\[A_n\int_{-\infty}^{+\infty}e^{-v^2y^2}v^{-2n}dv=(-1)^ny^{2n-1}\sqrt{\pi}.\]
Substituting this value and dividing by \(\frac{\sqrt{\pi}}{2y}\) gives
\[\frac{2y}{\pi}\int_{-\infty}^{+\infty}e^{-v^2y^2}vdv\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt=2\left(\varphi x-\frac{\varphi''x}{2}y^2+\frac{\varphi''''x}{2.3.4}y^4-\ldots\right).\]
The right-hand side of this equation is equal to
\[\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1}),\]
so
\[\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})=\frac{2y}{\pi}\int_{-\infty}^{+\infty}e^{-v^2y^2}vdv\int_{-\infty}^{+\infty}\varphi(x+t)e^{-v^2t^2}dt.\]

Setting \(x=0\), we have
\[\varphi(y\sqrt{-1})+\varphi(-y\sqrt{-1})=\frac{2y}{\pi}\int_{-\infty}^{+\infty}e^{-v^2y^2}vdv\int_{-\infty}^{+\infty}\varphi t.e^{-v^2t^2}dt.\]
Let \(\varphi t=e^t\), for example. We then have
\[\varphi(y\sqrt{-1})+\varphi(-y\sqrt{-1})=e^{y\sqrt{-1}}+e^{-y\sqrt{-1}}=2\cos y,\]
so
\[\cos y=\frac{y}{\pi}\int_{-\infty}^{+\infty}e^{-v^2y^2}vdv\int_{-\infty}^{+\infty}e^{t-v^2t^2}dt.\]
Now \(\int_{-\infty}^{+\infty}e^{t-v^2t^2}dt=\frac{\sqrt{\pi}}{v}e^{\frac{1}{4v^2}}\), so
\[\cos y=\frac{y}{\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-v^2y^2+\frac{1}{4v^2}}dv.\]
If we set \(v=\frac{t}{y}\), we have \NFolio{I}{21}\[\cos y=\frac{1}{\sqrt{\pi}}\int_{-\infty}^{+\infty}e^{-t^2+\frac{1}{4}\frac{y^2}{t^2}}dt.\]
By giving \(\varphi t\) other values, we can deduce the values of other definite integrals. But since my only aim was to determine the value of \(\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})\), I will not go into them.

\Head{3.}
\Head{\emph{Bernoulli numbers expressed by definite integrals, from which the expression for the finite integral \(\sum\varphi x\) is then deduced.}}
If we expand the function \(1-\frac{u}{2}\cot\frac{u}{2}\) in integer powers of \(u\), setting
\[1-\frac{u}{2}\cot\frac{u}{2}=A_1\frac{u^2}{2}+A_2\frac{u^4}{2.3.4}+\ldots+A_n\frac{u^{2n}}{2.3.4\ldots2n}+\ldots,\]
the coefficients \(A_1\), \(A_2\), \(A_3\) etc. are, as we know, the Bernoulli numbers.\Fn{See \emph{Euleri} Institutiones calc. diff. p. 426.}

We have\Fn{See \emph{Euleri} Institutiones calc. diff. p. 423.}
\[1-\frac{u}{2}\cot\frac{u}{2}=2u^2\left(\frac{1}{4\pi^2-u^2}+\frac{1}{4.4\pi^2-u^2}+\frac{1}{9.4\pi^2-u^2}+\ldots\right),\]
and expanding the right-hand side in a series gives
\[\begin{aligned} 1-\frac{u}{2}\cot\frac{u}{2}=&\frac{u^2}{2\pi^2}\left(1+\frac{1}{2^2}+\frac{1}{3^2}+\ldots\right) \\ +&\frac{u^4}{2^3\pi^4}\left(1+\frac{1}{2^4}+\frac{1}{3^4}+\ldots\right) \\ +&\frac{u^6}{2^5\pi^6}\left(1+\frac{1}{2^6}+\frac{1}{3^6}+\ldots\right) \\ &\Dots \\ +&\frac{u^{2n}}{2^{2n-1}\pi^{2n}}\left(1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots\right) \\ +&\Dots.\end{aligned}\]
Comparing this expansion with the preceding one, we find
\[\frac{A_n}{1.2.3\ldots2n}=\frac{1}{2^{2n-1}\pi^{2n}}\left(1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots\right).\]

\NFolio{I}{22}Now consider the integral \(\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^t-1}\). We have
\[\frac{1}{e^t-1}=e^{-t}+e^{-2t}+e^{-3t}+\ldots,\]
so
\[\int\frac{t^{2n-1}dt}{e^t-1}=\int e^{-t}t^{2n-1}dt+\int e^{-2t}t^{2n-1}dt+\ldots+\int e^{-kt}t^{2n-1}dt+\ldots.\]
Now \(\int_0^{\frac{1}{0}}e^{-kt}t^{2n-1}dt=\frac{\Gamma(2n)}{k^{2n}}\)\Fn{This expression is deduced from the fundamental equation \(\Gamma a=\int_0^1dx\left(\log\frac{1}{x}\right)^{a-1}\) by setting \(a=2n\) and \(x=e^{-kt}\). Legendre, Exercices de calc. int. vol. I, \Go{en-f-I-277}{p. 277}.}, so
\[\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^t-1}=\Gamma(2n)\left(1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots\right).\]
But from what precedes we have
\[1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots=\frac{2^{2n-1}\pi^{2n}}{1.2.3\ldots2n}A_n=\frac{2^{2n-1}\pi^{2n}}{\Gamma(2n+1)}A_n,\]
so
\[\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^t-1}=\frac{\Gamma(2n)}{\Gamma(2n+1)}2^{2n-1}\pi^{2n}A_n=\frac{2^{2n-1}\pi^{2n}}{2n}A_n,\]
and consequently
\[A_n=\frac{2n}{2^{2n-1}\pi^{2n}}\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^t-1}.\]
Putting \(t\pi\) in place of \(t\) gives, finally,
\[A_n=\frac{2n}{2^{2n-1}}\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^{\pi t}-1}.\]
Thus the Bernoulli numbers can be expressed very simply by definite integrals.

On the other hand, we also see that when \(n\) is an integer, the expression \(\int_0^{\frac{1}{0}}\frac{t^{2n-1}dt}{e^{\pi t}-1}\) is always rational and equal to \(\frac{2^{2n-1}}{2n}A_n\), which is quite remarkable. Thus, for example, setting \(n=1\), \(2\), \(3\) etc. gives
\[\begin{aligned} \int_0^{\frac{1}{0}}\frac{tdt}{e^{\pi t}-1}&=\frac{1}{6}, \\ \int_0^{\frac{1}{0}}\frac{t^3dt}{e^{\pi t}-1}&=\frac{1}{30}.\frac{2^3}{4}=\frac{1}{15}, \end{aligned}\]
\NFolio{I}{23}\[\int_0^{\frac{1}{0}}\frac{t^5dt}{e^{\pi t}-1}=\frac{1}{42}.\frac{2^5}{6}=\frac{8}{63} \quad\text{etc.}\]

Now, using what precedes, we can very easily express the function \(\sum\varphi x\) by a definite integral. We have
\[\sum\varphi x=\int\varphi x.dx-\frac{1}{2}\varphi x+A_1\frac{\varphi'x}{1.2}-A_2\frac{\varphi'''x}{1.2.3.4}+\ldots.\]
Substituting the values of \(A_1\), \(A_2\), \(A_3\) etc. gives
\[\sum\varphi x=\int\varphi x.dx-\frac{1}{2}\varphi x+\frac{\varphi'x}{1.2}\int_0^{\frac{1}{0}}\frac{tdt}{e^{\pi t}-1}-\frac{\varphi'''x}{1.2.3.2^3}\int_0^{\frac{1}{0}}\frac{t^3dt}{e^{\pi t}-1}+\ldots,\]
that is,
\[\sum\varphi x=\int\varphi x.dx-\frac{1}{2}\varphi x+\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-1}\left(\varphi'x\frac{t}{2}-\frac{\varphi'''x}{1.2.3}\frac{t^3}{2^3}+\ldots\right).\]
Now
\[\begin{aligned} \varphi\left(x+\frac{t}{2}\sqrt{-1}\right)=&\varphi x-\frac{\varphi''x}{1.2}\frac{t^2}{2^2}+\frac{\varphi''''x}{1.2.3.4}\frac{t^4}{2^4}-\ldots \\ &+\sqrt{-1}\left(\varphi'x\frac{t}{2}-\frac{\varphi'''x}{1.2.3}\frac{t^3}{2^3}+\ldots\right), \\ \varphi\left(x-\frac{t}{2}\sqrt{-1}\right)=&\varphi x-\frac{\varphi''x}{1.2}\frac{t^2}{2^2}+\frac{\varphi''''x}{1.2.3.4}\frac{t^4}{2^4}-\ldots \\ &-\sqrt{-1}\left(\varphi'x\frac{t}{2}-\frac{\varphi'''x}{1.2.3}\frac{t^3}{2^3}+\ldots\right). \end{aligned}\]
From this we find
\[\varphi'x.\frac{t}{2}-\frac{\varphi'''x}{1.2.3}\frac{t^3}{2^3}+\ldots=\frac{1}{2\sqrt{-1}}\left[\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)-\varphi\left(x-\frac{t}{2}\sqrt{-1}\right)\right].\]
Substituting this value into the expression for \(\sum\varphi x\) gives
\[\sum\varphi x=\int\varphi x.dx-\frac{1}{2}\varphi x+\int_0^{\frac{1}{0}}\frac{\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)-\varphi\left(x-\frac{t}{2}\sqrt{-1}\right)}{2\sqrt{-1}}\frac{dt}{e^{\pi t}-1}.\]
This expression for the finite integral of any function whatever seems to me very remarkable, and I do not believe it has been found before.

From the preceding equation we get
\[\int_0^{\frac{1}{0}}\frac{\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)-\varphi\left(x-\frac{t}{2}\sqrt{-1}\right)}{2\sqrt{-1}}\frac{dt}{e^{\pi t}-1}=\sum\varphi x-\int\varphi x.dx+\frac{1}{2}\varphi x.\]
\NFolio{I}{24}We thus have an expression for a very general definite integral. I will show how it applies in a few particular cases.

1. Let \(\varphi x=e^x\). In this case we have
\[\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)=e^xe^{\frac{t}{2}\sqrt{-1}}=e^x\left(\cos\frac{t}{2}+\sqrt{-1}\sin\frac{t}{2}\right),\]
so
\[\frac{\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)-\varphi\left(x-\frac{t}{2}\sqrt{-1}\right)}{2\sqrt{-1}}=e^x\sin\frac{t}{2},\]
and consequently
\[\int_0^{\frac{1}{0}}\frac{\sin\frac{t}{2}dt}{e^{\pi t}-1}=e^{-x}\sum e^x-e^{-x}\int e^xdx+\frac{1}{2}.\]
But \(\sum e^x=\frac{e^x}{e-1}\), and \(\int e^xdx=e^x\), so
\[\int_0^{\frac{1}{0}}\frac{\sin\frac{t}{2}dt}{e^{\pi t}-1}=\frac{1}{e-1}-\frac{1}{2}.\]
If we set \(\varphi x=e^{mx}\), we get in the same way
\[\int_0^{\frac{1}{0}}\frac{\sin\frac{mt}{2}dt}{e^{\pi t}-1}=\frac{1}{e^m-1}-\frac{1}{m}+\frac{1}{2}.\]
Putting \(2t\) in place of \(t\) gives
\[\int_0^{\frac{1}{0}}\frac{\sin mt.dt}{e^{2\pi t}-1}=\frac{1}{4}\frac{e^m+1}{e^m-1}-\frac{1}{2m},\]
a formula Mr. Legendre found in another way. (Exerc. de calc. int. vol. II, \Go{en-f-II-189}{p. 189}.)

2. Let \(\varphi x=\frac{1}{x}\). We find
\[\frac{\varphi\left(x+\frac{t}{2}\sqrt{-1}\right)-\varphi\left(x-\frac{t}{2}\sqrt{-1}\right)}{2\sqrt{-1}}=-\frac{t}{2(x^2+\frac{1}{4}t^2)}\]
and
\[\int\varphi x.dx=\int\frac{dx}{x}=\log x+C,\]
\NFolio{I}{25}so
\[\int_0^{\frac{1}{0}}\frac{tdt}{(x^2+\frac{1}{4}t^2)(e^{\pi t}-1)}=2\log x-\frac{1}{x}-2\sum\frac{1}{x}+C.\]
We determine \(C\) by setting \(x=1\), which gives
\[C=3+\int_0^{\frac{1}{0}}\frac{tdt}{(1+\frac{1}{4}t^2)(e^{\pi t}-1)}.\]

3. Let \(\varphi x=\sin ax\). We have
\[\begin{gathered} \sin\left(ax+\frac{at}{2}\sqrt{-1}\right)-\sin\left(ax-\frac{at}{2}\sqrt{-1}\right)=2\cos ax.\sin\frac{at}{2}\sqrt{-1}=\cos ax\frac{e^{-\frac{at}{2}}-e^{\frac{at}{2}}}{\sqrt{-1}}, \\ \sum\sin ax=-\frac{\cos(ax-\frac{1}{2}a)}{2\sin\frac{1}{2}a}, \quad \int\sin ax.dx=-\frac{1}{a}\cos ax, \end{gathered}\]
so
\[\frac{\cos ax}{2}\int_0^{\frac{1}{0}}\frac{e^{\frac{at}{2}}-e^{-\frac{at}{2}}}{e^{\pi t}-1}dt=-\frac{\cos(ax-\frac{1}{2}a)}{2\sin\frac{1}{2}a}+\frac{1}{a}\cos ax+\frac{1}{2}\sin ax,\]
and writing \(2a\) in place of \(a\) and reducing gives
\[\int_0^{\frac{1}{0}}\frac{e^{at}-e^{-at}}{e^{\pi t}-1}dt=\frac{1}{a}-\operatorname{cotg}a.\]
Taking other forms for the function \(\varphi x\), we can find the values of other definite integrals in the same way.

\Head{4.}
\Head{\emph{Summation of the infinite series \(S=\varphi(x+1)-\varphi(x+2)+\varphi(x+3)-\varphi(x+4)+\ldots\) by means of definite integrals.}}
It is easy to see that \(S\) can be expressed as follows:
\[S=\frac{1}{2}\varphi x+A_1\varphi'x+A_2\varphi''x+A_3\varphi'''x+\ldots.\]
If we suppose that \(\varphi x=e^{ax}\), we get
\[S=\frac{1}{2}e^{ax}+e^{ax}(A_1a+A_2a^2+A_3a^3+\ldots).\]
But we also have
\[S=e^{ax+a}-e^{ax+2a}+e^{ax+3a}-\ldots=\frac{e^{ax}e^a}{1+e^a},\]
\NFolio{I}{26}so
\[\frac{e^a}{1+e^a}-\frac{1}{2}=A_1a+A_2a^2+A_3a^3+\ldots.\]
Setting \(a=c\sqrt{-1}\), we find
\[\frac{e^{c\sqrt{-1}}}{1+e^{c\sqrt{-1}}}-\frac{1}{2}=\sqrt{-1}(A_1c-A_3c^3+A_5c^5-\ldots)+P,\]
where \(P\) denotes the sum of all the real terms. But
\[\frac{e^{c\sqrt{-1}}}{1+e^{c\sqrt{-1}}}-\frac{1}{2}=\frac{1}{2}\frac{e^{\frac{c}{2}\sqrt{-1}}-e^{-\frac{c}{2}\sqrt{-1}}}{e^{\frac{c}{2}\sqrt{-1}}+e^{-\frac{c}{2}\sqrt{-1}}}=\frac{1}{2}\sqrt{-1}\operatorname{tang}\frac{1}{2}c,\]
so
\[\frac{1}{2}\operatorname{tang}\frac{1}{2}c=A_1c-A_3c^3+A_5c^5-\ldots.\]
Now we have (Legendre, Exerc. de calc. int. vol. II, \Go{en-f-II-186}{p. 186})
\[\frac{1}{2}\operatorname{tang}\frac{1}{2}c=\int_0^{\frac{1}{0}}\frac{e^{ct}-e^{-ct}}{e^{\pi t}-e^{-\pi t}}dt.\]
So, since
\[e^{ct}-e^{-ct}=2\left\{ct+\frac{c^3}{2.3}t^3+\frac{c^5}{2.3.4.5}t^5+\ldots\right\},\]
we get
\[\begin{gathered} \frac{1}{2}\operatorname{tang}\frac{1}{2}c=A_1c-A_3c^3+A_5c^5-\ldots \\ =2c\int_0^{\frac{1}{0}}\frac{tdt}{e^{\pi t}-e^{-\pi t}}+2\frac{c^3}{2.3}\int_0^{\frac{1}{0}}\frac{t^3dt}{e^{\pi t}-e^{-\pi t}}+2\frac{c^5}{2.3.4.5}\int_0^{\frac{1}{0}}\frac{t^5dt}{e^{\pi t}-e^{-\pi t}}+\ldots.\end{gathered}\]
We conclude that
\[\begin{gathered} A_1=2\int_0^{\frac{1}{0}}\frac{tdt}{e^{\pi t}-e^{-\pi t}}, \\ A_3=-\frac{2}{2.3}\int_0^{\frac{1}{0}}\frac{t^3dt}{e^{\pi t}-e^{-\pi t}}, \\ A_5=\frac{2}{2.3.4.5}\int_0^{\frac{1}{0}}\frac{t^5dt}{e^{\pi t}-e^{-\pi t}}, \\ \text{etc.}\end{gathered}\]

Substituting these values into the expression for \(S\), we find
\[S=\frac{1}{2}\varphi x+2\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-e^{-\pi t}}\left\{t\varphi'x-\frac{t^3}{2.3}\varphi'''x+\frac{t^5}{2.3.4.5}\varphi^{(V)}x-\ldots\right\}.\]
But we have \NFolio{I}{27}\[t\varphi'x-\frac{t^3}{2.3}\varphi'''x+\frac{t^5}{2.3.4.5}\varphi^{(V)}x-\ldots=\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}},\]
so
\[\begin{aligned} &\varphi(x+1)-\varphi(x+2)+\varphi(x+3)-\varphi(x+4)+\ldots \\ &=\frac{1}{2}\varphi x+2\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-e^{-\pi t}}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}. \end{aligned}\]

If we set \(x=0\), we get
\[\begin{aligned} &\varphi(1)-\varphi(2)+\varphi(3)-\varphi(4)+\ldots\text{in inf.} \\ &=\frac{1}{2}\varphi(0)+2\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-e^{-\pi t}}\frac{\varphi(t\sqrt{-1})-\varphi(-t\sqrt{-1})}{2\sqrt{-1}}. \end{aligned}\]
Suppose, for example, that \(\varphi x=\frac{1}{x+1}\). We have
\[\frac{\varphi(t\sqrt{-1})-\varphi(-t\sqrt{-1})}{2\sqrt{-1}}=-\frac{t}{1+t^2},\]
so
\[\frac{1}{2}-\frac{1}{3}+\frac{1}{4}-\frac{1}{5}+\ldots=\frac{1}{2}-2\int_0^{\frac{1}{0}}\frac{tdt}{(1+t^2)(e^{\pi t}-e^{-\pi t})}.\]
Now we have
\[\frac{1}{2}-\frac{1}{3}+\frac{1}{4}-\frac{1}{5}+\ldots=1-\log2,\]
and consequently
\[\int_0^{\frac{1}{0}}\frac{tdt}{(1+t^2)(e^{\pi t}-e^{-\pi t})}=\frac{1}{2}\log2-\frac{1}{4}.\]

\PaperStart{I-3}{2}{I, III. The general equation of the fifth degree (1824)}{1}
\NFolio{I}{28}\PaperNo{III.}
\PaperTitle{Memoir on algebraic equations, in which it is proved that the general equation of the fifth degree cannot be solved}
\ShortRule
\Center{Pamphlet printed by Grøndahl, Christiania 1824.}
\ShortRule
Mathematicians have given much attention to solving algebraic equations in general, and several of them have tried to prove that it is impossible. But if I am not mistaken, no one has succeeded so far. I therefore venture to hope that mathematicians will receive this memoir kindly, for its aim is to fill this gap in the theory of algebraic equations.

Let
\[y^5-ay^4+by^3-cy^2+dy-e=0\]
be the general equation of the fifth degree, and suppose it is algebraically solvable, that is, that we can express \(y\) as a function of the quantities \(a\), \(b\), \(c\), \(d\), and \(e\) formed by radicals. It is clear that in this case we can write \(y\) in the form
\[y=p+p_1R^{\frac{1}{m}}+p_2R^{\frac{2}{m}}+\ldots+p_{m-1}R^{\frac{m-1}{m}},\]
where \(m\) is a prime number and \(R\), \(p\), \(p_1\), \(p_2\) etc. are functions of the same form as \(y\), and so on until we come to rational functions of the quantities \(a\), \(b\), \(c\), \(d\), and \(e\). We can also suppose that it is impossible to express \(R^{\frac{1}{m}}\) as a rational function of the quantities \(a\), \(b\) etc. \(p\), \(p_1\), \(p_2\) etc., and by putting \(\frac{R}{p_1^m}\) in place of \(R\), we can clearly set \(p_1=1\). So we have \NFolio{I}{29}\[y=p+R^{\frac{1}{m}}+p_2R^{\frac{2}{m}}+\ldots+p_{m-1}R^{\frac{m-1}{m}}.\]

Substituting this value of \(y\) into the given equation and reducing gives a result of the form
\[P=q+q_1R^{\frac{1}{m}}+q_2R^{\frac{2}{m}}+\ldots+q_{m-1}R^{\frac{m-1}{m}}=0,\]
where \(q\), \(q_1\), \(q_2\) etc. are rational integral functions of the quantities \(a\), \(b\), \(c\), \(d\), \(e\), \(p\), \(p_2\) etc. and \(R\). For this equation to hold, we must have \(q=0\), \(q_1=0\), \(q_2=0\) etc. \(q_{m-1}=0\). For if we denote \(R^{\frac{1}{m}}\) by \(z\), we have the two equations
\[z^m-R=0\quad\text{and}\quad q+q_1z+\ldots+q_{m-1}z^{m-1}=0.\]
Now if the quantities \(q\), \(q_1\) etc. are not all equal to zero, these equations necessarily have one or more roots in common. Let \(k\) be the number of these roots. We know that we can find an equation of degree \(k\) whose roots are the \(k\) roots just mentioned and whose coefficients are all rational functions of \(R\), \(q\), \(q_1\) etc. \(q_{m-1}\). Let
\[r+r_1z+r_2z^2+\ldots+r_kz^k=0\]
be this equation. It has these roots in common with the equation \(z^m-R=0\). Now all the roots of this equation are of the form \(\alpha_\mu z\), where \(\alpha_\mu\) denotes one of the roots of the equation \(\alpha_\mu^m-1=0\). Substituting, then, gives the following equations:
\[\begin{gathered} r+r_1z+r_2z^2+\ldots+r_kz^k=0,\\ r+\alpha r_1z+\alpha^2r_2z^2+\ldots+\alpha^kr_kz^k=0,\\ \Dots\\ r+\alpha_{k-2}r_1z+\alpha_{k-2}^2r_2z^2+\ldots+\alpha_{k-2}^kr_kz^k=0. \end{gathered}\]
From these \(k\) equations we can always find the value of \(z\) expressed as a rational function of the quantities \(r\), \(r_1\), \(r_2\) etc. \(r_k\), and since these quantities are themselves rational functions of \(a\), \(b\), \(c\), \(d\), \(e\), \(R\ldots p\), \(p_2\) etc., it follows that \(z\) too is a rational function of these last quantities. But this is contrary to the hypothesis. We must therefore have
\[q=0,\quad q_1=0\quad\text{etc.}\quad q_{m-1}=0.\]

Now if these equations hold, it is clear that the given equation is satisfied by all the values we get for \(y\) by giving \(R^{\frac{1}{m}}\) all the values
\[R^{\frac{1}{m}},\quad\alpha R^{\frac{1}{m}},\quad\alpha^2R^{\frac{1}{m}},\quad\alpha^3R^{\frac{1}{m}},\quad\text{etc.}\quad\alpha^{m-1}R^{\frac{1}{m}}\]
\NFolio{I}{30}where \(\alpha\) is a root of the equation
\[\alpha^{m-1}+\alpha^{m-2}+\ldots+\alpha+1=0.\]
We also see that all these values of \(y\) are different. Otherwise we would have an equation of the same form as the equation \(P=0\), and such an equation, as we have just seen, leads to a result that cannot hold. The number \(m\) therefore cannot exceed 5. So if we denote the roots of the given equation by \(y_1\), \(y_2\), \(y_3\), \(y_4\), and \(y_5\), we have
\[\begin{gathered} y_1=p+R^{\frac{1}{m}}+p_2R^{\frac{2}{m}}+\ldots+p_{m-1}R^{\frac{m-1}{m}},\\ y_2=p+\alpha R^{\frac{1}{m}}+\alpha^2p_2R^{\frac{2}{m}}+\ldots+\alpha^{m-1}p_{m-1}R^{\frac{m-1}{m}},\\ \Dots\\ y_m=p+\alpha^{m-1}R^{\frac{1}{m}}+\alpha^{m-2}p_2R^{\frac{2}{m}}+\ldots+\alpha p_{m-1}R^{\frac{m-1}{m}}. \end{gathered}\]
From these equations we easily find
\[\begin{aligned} p&=\frac{1}{m}(y_1+y_2+\ldots+y_m),\\ R^{\frac{1}{m}}&=\frac{1}{m}(y_1+\alpha^{m-1}y_2+\ldots+\alpha y_m),\\ p_2R^{\frac{2}{m}}&=\frac{1}{m}(y_1+\alpha^{m-2}y_2+\ldots+\alpha^2y_m),\\ &\Dots\\ p_{m-1}R^{\frac{m-1}{m}}&=\frac{1}{m}(y_1+\alpha y_2+\ldots+\alpha^{m-1}y_m). \end{aligned}\]
This shows that \(p\), \(p_2\) etc. \(p_{m-1}\), \(R\), and \(R^{\frac{1}{m}}\) are rational functions of the roots of the given equation.

Consider now any one of these quantities, say \(R\). Let
\[R=S+v^{\frac{1}{n}}+S_2v^{\frac{2}{n}}+\ldots+S_{n-1}v^{\frac{n-1}{n}}.\]
If we treat this quantity in the same way as \(y\), we find a similar result, namely that the quantities \(v^{\frac{1}{n}}\), \(v\), \(S\), \(S_2\) etc. are rational functions of the different values of the function \(R\). And since these values are rational functions of \(y_1\), \(y_2\) etc., the functions \(v^{\frac{1}{n}}\), \(v\), \(S\), \(S_2\) etc. are as well. Continuing this reasoning, we conclude that all \NFolio{I}{31}the irrational functions contained in the expression for \(y\) are rational functions of the roots of the given equation.

With this settled, it is not difficult to finish the proof. Consider first the irrational functions of the form \(R^{\frac{1}{m}}\), where \(R\) is a rational function of \(a\), \(b\), \(c\), \(d\), and \(e\). Let \(R^{\frac{1}{m}}=r\). Then \(r\) is a rational function of \(y_1\), \(y_2\), \(y_3\), \(y_4\), and \(y_5\), and \(R\) is a symmetric function of these quantities. Now, since we are dealing with the solution of the general equation of the fifth degree, it is clear that we can treat \(y_1\), \(y_2\), \(y_3\), \(y_4\), and \(y_5\) as independent variables, so the equation \(R^{\frac{1}{m}}=r\) must hold under this supposition. Consequently, we can interchange the quantities \(y_1\), \(y_2\), \(y_3\), \(y_4\), and \(y_5\) in the equation \(R^{\frac{1}{m}}=r\). Now under this interchange \(R^{\frac{1}{m}}\) necessarily takes \(m\) different values, since \(R\) is a symmetric function. The function \(r\) must therefore have the property of taking \(m\) different values when the five variables it contains are permuted in all possible ways. Now for this to happen we must have \(m=5\) or \(m=2\), since \(m\) is a prime number. (See a memoir by Mr. Cauchy in the Journal de l'école polytechnique, issue XVII.) Let \(m=5\) first. The function \(r\) then has five different values, and can consequently be put into the form
\[R^{\frac{1}{5}}=r=p+p_1y_1+p_2y_1^2+p_3y_1^3+p_4y_1^4,\]
where \(p\), \(p_1\), \(p_2\ldots\) are symmetric functions of \(y_1\), \(y_2\) etc. Changing \(y_1\) to \(y_2\) in this equation gives
\[p+p_1y_1+p_2y_1^2+p_3y_1^3+p_4y_1^4=\alpha p+\alpha p_1y_2+\alpha p_2y_2^2+\alpha p_3y_2^3+\alpha p_4y_2^4,\]
where
\[\alpha^4+\alpha^3+\alpha^2+\alpha+1=0.\]
But this equation cannot hold, so the number \(m\) must be equal to two. Let, then,
\[R^{\frac{1}{2}}=r.\]
The function \(r\) must take two different values with opposite signs. We therefore have (see Mr. Cauchy's memoir)
\[R^{\frac{1}{2}}=r=v(y_1-y_2)(y_1-y_3)\ldots(y_2-y_3)\ldots(y_4-y_5)=vS^{\frac{1}{2}},\]
where \(v\) is a symmetric function.

\NFolio{I}{32}Consider now the irrational functions of the form
\[\left(p+p_1R^{\frac{1}{\nu}}+p_2R_1^{\frac{1}{\mu}}+\ldots\right)^{\frac{1}{m}},\]
where \(p\), \(p_1\), \(p_2\) etc., \(R\), \(R_1\) etc. are rational functions of \(a\), \(b\), \(c\), \(d\), and \(e\) and consequently symmetric functions of \(y_1\), \(y_2\), \(y_3\), \(y_4\), and \(y_5\). As we have seen, we must have \(\nu=\mu=\) etc. \(=2\), \(R=v^2S\), \(R_1=v_1^2S\) etc. The preceding function can therefore be put into the form
\[\left(p+p_1S^{\frac{1}{2}}\right)^{\frac{1}{m}}.\]

Let
\[\begin{aligned} r&=\left(p+p_1S^{\frac{1}{2}}\right)^{\frac{1}{m}},\\ r_1&=\left(p-p_1S^{\frac{1}{2}}\right)^{\frac{1}{m}}. \end{aligned}\]
Multiplying gives
\[rr_1=\left(p^2-p_1^2S\right)^{\frac{1}{m}}.\]
Now if \(rr_1\) is not a symmetric function, the number \(m\) must be equal to two. But in that case \(r\) takes four different values, which is impossible. So \(rr_1\) must be a symmetric function. Let \(v\) be this function. We have
\[r+r_1=\left(p+p_1S^{\frac{1}{2}}\right)^{\frac{1}{m}}+v\left(p+p_1S^{\frac{1}{2}}\right)^{-\frac{1}{m}}=z.\]
This function takes \(m\) different values, so we must have \(m=5\), since \(m\) is a prime number. Consequently we have
\[z=q+q_1y+q_2y^2+q_3y^3+q_4y^4=\left(p+p_1S^{\frac{1}{2}}\right)^{\frac{1}{5}}+v\left(p+p_1S^{\frac{1}{2}}\right)^{-\frac{1}{5}},\]
where \(q\), \(q_1\), \(q_2\) etc. are symmetric functions of \(y_1\), \(y_2\), \(y_3\) etc. and consequently rational functions of \(a\), \(b\), \(c\), \(d\), and \(e\). Combining this equation with the given equation, we can find the value of \(y\) expressed as a rational function of \(z\), \(a\), \(b\), \(c\), \(d\), and \(e\). Now such a function can always be reduced to the form
\[y=P+R^{\frac{1}{5}}+P_2R^{\frac{2}{5}}+P_3R^{\frac{3}{5}}+P_4R^{\frac{4}{5}},\]
where \(P\), \(R\), \(P_2\), \(P_3\), and \(P_4\) are functions of the form \(p+p_1S^{\frac{1}{2}}\), with \(p\), \(p_1\), and \(S\) rational functions of \(a\), \(b\), \(c\), \(d\), and \(e\). From this value of \(y\) we get \NFolio{I}{33}\[R^{\frac{1}{5}}=\frac{1}{5}(y_1+\alpha^4y_2+\alpha^3y_3+\alpha^2y_4+\alpha y_5)=\left(p+p_1S^{\frac{1}{2}}\right)^{\frac{1}{5}},\]
where
\[\alpha^4+\alpha^3+\alpha^2+\alpha+1=0.\]
Now the left-hand side takes 120 different values and the right-hand side only 10. Consequently \(y\) cannot have the form we have just found. But we have proved that \(y\) must have this form if the given equation is solvable. We therefore conclude

\emph{that it is impossible to solve the general equation of the fifth degree by radicals.}

It follows immediately from this theorem that it is likewise impossible to solve the general equations of degrees higher than the fifth by radicals.

\PaperStart{I-4}{2}{I, IV. The finite integral ∑ⁿφx}{1}
\NFolio{I}{34}\PaperNo{IV.}
\PaperTitle{The finite integral $\sum^n\varphi x$ expressed by a single definite integral}
\ShortRule
\Center{Magazin for Naturvidenskaberne, year III, vol. 2, Christiania 1825.}
\ShortRule
As we know, Parseval's theorem lets us express the finite integral \(\sum^n\varphi x\) by a double definite integral. But if I am not mistaken, no one has expressed the same integral by a single definite integral. That is the aim of this memoir.

If we denote by \(\varphi x\) any function of \(x\), it is easy to see that we can always suppose
\[\varphi x=\int e^{vx}fv.dv,\tag{1}\]
with the integral taken between any two limits of \(v\) independent of \(x\). The function \(fv\) denotes a function of \(v\) whose form depends on that of \(\varphi x\). If we suppose that \(\Delta x=1\), taking the finite integral of both sides of equation (1) gives
\[\sum\varphi x=\int e^{vx}\frac{fv}{e^v-1}dv,\tag{2}\]
to which an arbitrary constant must be added. Taking the finite integral a second time gives
\[\sum^2\varphi x=\int e^{vx}\frac{fv}{(e^v-1)^2}dv.\]
In general we find
\[\sum^n\varphi x=\int e^{vx}\frac{fv}{(e^v-1)^n}dv.\tag{3}\]
\NFolio{I}{35}To complete this integral we must add to the right-hand side a function of the form
\[C+C_1x+C_2x^2+\ldots+C_{n-1}x^{n-1},\]
where \(C\), \(C_1\), \(C_2\) etc. are arbitrary constants.

We now have to find the value of the definite integral \(\int e^{vx}\frac{fv}{(e^v-1)^n}dv\). For this I use a theorem due to Mr. Legendre (Exerc. de calc. int. vol. II, \Go{en-f-II-189}{p. 189}), namely that
\[\frac{1}{4}\frac{e^v+1}{e^v-1}-\frac{1}{2v}=\int_0^{\frac{1}{0}}\frac{dt.\sin vt}{e^{2\pi t}-1}.\]
From this equation we get
\[\frac{1}{e^v-1}=\frac{1}{v}-\frac{1}{2}+2\int_0^{\frac{1}{0}}\frac{dt.\sin vt}{e^{2\pi t}-1}.\tag{4}\]
Substituting this value of \(\frac{1}{e^v-1}\) into equation (2) gives
\[\sum\varphi x=\int e^{vx}\frac{fv}{v}dv-\frac{1}{2}\int e^{vx}fv.dv+2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\int e^{vx}fv.\sin vt.dv.\]
The integral \(\int e^{vx}fv.\sin vt.dv\) is found as follows. Replacing \(x\) in equation (1) first by \(x+t\sqrt{-1}\) and then by \(x-t\sqrt{-1}\) gives
\[\begin{aligned} \varphi(x+t\sqrt{-1})&=\int e^{vx}e^{vt\sqrt{-1}}fv.dv,\\ \varphi(x-t\sqrt{-1})&=\int e^{vx}e^{-vt\sqrt{-1}}fv.dv. \end{aligned}\]
Subtracting and dividing by \(2\sqrt{-1}\) gives
\[\int e^{vx}\sin vt.fv.dv=\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}.\]
Thus the expression for \(\sum\varphi x\) becomes
\[\sum\varphi x=\int\varphi x.dx-\frac{1}{2}\varphi x+2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}.\]

Now to find the value of the general integral
\[\sum^n\varphi x=\int e^{vx}fv\frac{dv}{(e^v-1)^n},\]
let
\[\frac{1}{(e^v-1)^n}=(-1)^{n-1}\left(A_{0,n}p+A_{1,n}\frac{dp}{dv}+A_{2,n}\frac{d^2p}{dv^2}+\ldots+A_{n-1,n}\frac{d^{n-1}p}{dv^{n-1}},\right)\]
\NFolio{I}{36}where \(p\) is equal to \(\frac{1}{e^v-1}\), and \(A_{0,n}\), \(A_{1,n}\ldots\) are numerical coefficients to be determined. Differentiating the preceding equation gives
\[\frac{ne^v}{(e^v-1)^{n+1}}=(-1)^n\left(A_{0,n}\frac{dp}{dv}+A_{1,n}\frac{d^2p}{dv^2}+\ldots+A_{n-1,n}\frac{d^np}{dv^n}\right).\]
Now
\[\frac{ne^v}{(e^v-1)^{n+1}}=\frac{n}{(e^v-1)^n}+\frac{n}{(e^v-1)^{n+1}},\]
so
\[\begin{aligned} \frac{ne^v}{(e^v-1)^{n+1}}&=n(-1)^{n-1}\left(A_{0,n}p+A_{1,n}\frac{dp}{dv}+\ldots+A_{n-1,n}\frac{d^{n-1}p}{dv^{n-1}}\right)\\ &+n(-1)^n\left(A_{0,n+1}p+A_{1,n+1}\frac{dp}{dv}+\ldots+A_{n,n+1}\frac{d^np}{dv^n}\right). \end{aligned}\]
Comparing these two expressions for \(\frac{ne^v}{(e^v-1)^{n+1}}\), we deduce the following equations:
\[\begin{array}{lll} A_{0,n+1}-A_{0,n}=0&\text{ɔ:}&\Delta A_{0,n}=0,\\ A_{1,n+1}-A_{1,n}=\frac{1}{n}A_{0,n}&\text{ɔ:}&\Delta A_{1,n}=\frac{1}{n}A_{0,n},\\ A_{2,n+1}-A_{2,n}=\frac{1}{n}A_{1,n}&\text{ɔ:}&\Delta A_{2,n}=\frac{1}{n}A_{1,n},\\ \Dots&&\Dots\\ A_{n-1,n+1}-A_{n-1,n}=\frac{1}{n}A_{n-2,n}&\text{ɔ:}&\Delta A_{n-1,n}=\frac{1}{n}A_{n-2,n},\\ \quad\quad A_{n,n+1}=\frac{1}{n}A_{n-1,n},&&,\end{array}\]
from which we get
\[\begin{gathered} A_{0,n}=1,\quad A_{1,n}=\sum\frac{1}{n},\quad A_{2,n}=\sum\left(\frac{1}{n}\sum\frac{1}{n}\right),\quad A_{3,n}=\sum\left[\frac{1}{n}\sum\left(\frac{1}{n}\sum\frac{1}{n}\right)\right]\quad\text{etc.}\\ A_{n,n+1}=\frac{1}{n}\frac{1}{n-1}\frac{1}{n-2}\ldots\frac{1}{2}.\frac{1}{1}.A_{0,1}=\frac{1}{\Gamma(n+1)}. \end{gathered}\]
This last equation will serve to determine the constants in the expressions for \(A_{1,n}\), \(A_{2,n}\), \(A_{3,n}\) etc.

Having thus determined the coefficients \(A_{0,n}\), \(A_{1,n}\), \(A_{2,n}\) etc., we substitute the value of \(\frac{1}{(e^v-1)^n}\) in its place in equation (3) and get
\[\sum^n\varphi x=(-1)^{n-1}\int e^{vx}fv.dv\left(A_{0,n}p+A_{1,n}\frac{dp}{dv}+\ldots+A_{n-1,n}\frac{d^{n-1}p}{dv^{n-1}}\right).\]
Now we have \NFolio{I}{37}\[p=\frac{1}{v}-\frac{1}{2}+2\int_0^{\frac{1}{0}}\frac{dt.\sin vt}{e^{2\pi t}-1},\]
from which, by differentiating, we get
\[\begin{aligned} \frac{dp}{dv}&=-\frac{1}{v^2}+2\int_0^{\frac{1}{0}}\frac{tdt.\cos vt}{e^{2\pi t}-1},\\ \frac{d^2p}{dv^2}&=\frac{2}{v^3}-2\int_0^{\frac{1}{0}}\frac{t^2dt.\sin vt}{e^{2\pi t}-1},\\ \frac{d^3p}{dv^3}&=-\frac{2.3}{v^4}-2\int_0^{\frac{1}{0}}\frac{t^3dt.\cos vt}{e^{2\pi t}-1}\quad\text{etc.} \end{aligned}\]
Substituting these values gives
\[\begin{aligned} \sum^n\varphi x&=\int\left(A_{n-1,n}\frac{\Gamma n}{v^n}-A_{n-2,n}\frac{\Gamma(n-1)}{v^{n-1}}+\ldots+(-1)^{n-1}A_{0,n}\frac{1}{v}+(-1)^n.\frac{1}{2}\right)e^{vx}fv.dv\\ &+2(-1)^{n-1}\iint_0^{\frac{1}{0}}\frac{P\sin vt.dt}{e^{2\pi t}-1}e^{vx}fv.dv+2(-1)^{n-1}\iint_0^{\frac{1}{0}}\frac{Q\cos vt.dt}{e^{2\pi t}-1}e^{vx}fv.dv. \end{aligned}\]
From the equation \(\varphi x=\int e^{vx}fv.dv\) we get by integration
\[\begin{aligned} \int\varphi x.dx&=\int e^{vx}fv\frac{dv}{v},\\ \int^2\varphi x.dx^2&=\int e^{vx}fv\frac{dv}{v^2},\\ \int^3\varphi x.dx^3&=\int e^{vx}fv\frac{dv}{v^3}\quad\text{etc.} \end{aligned}\]
In addition we have
\[\begin{aligned} \int\sin vt.e^{vx}fv.dv&=\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}},\\ \int\cos vt.e^{vx}fv.dv&=\frac{\varphi(x+t\sqrt{-1})+\varphi(x-t\sqrt{-1})}{2}, \end{aligned}\]
so substituting gives
\[\begin{aligned} \sum^n\varphi x&=A_{n-1,n}\Gamma n\int^n\varphi x.dx^n-A_{n-2,n}\Gamma(n-1)\int^{n-1}\varphi x.dx^{n-1}+\ldots+(-1)^{n-1}\int\varphi x.dx\\ &+(-1)^n.\frac{1}{2}\varphi x+2(-1)^{n-1}\int_0^{\frac{1}{0}}\frac{Pdt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}\\ &+2(-1)^{n-1}\int_0^{\frac{1}{0}}\frac{Qdt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})+\varphi(x-t\sqrt{-1})}{2},\end{aligned}\]
where
\[\begin{aligned} P&=A_{0,n}-A_{2,n}t^2+A_{4,n}t^4-\ldots,\\ Q&=A_{1,n}t-A_{3,n}t^3+A_{5,n}t^5-\ldots. \end{aligned}\]

\NFolio{I}{38}Setting \(n=2\), for example, gives
\[\begin{aligned} \sum^2\varphi x=\iint\varphi x.dx^2-\int\varphi x.dx+\frac{1}{2}\varphi x&-2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}\\ &-2\int_0^{\frac{1}{0}}\frac{tdt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})+\varphi(x-t\sqrt{-1})}{2}. \end{aligned}\]
Let \(\varphi x=e^{ax}\), for example. We have
\[\varphi(x\pm t\sqrt{-1})=e^{ax}e^{\pm at\sqrt{-1}},\quad\int e^{ax}dx=\frac{1}{a}e^{ax},\quad\iint e^{ax}dx^2=\frac{1}{a^2}e^{ax},\]
so, substituting and dividing by \(e^{ax}\), we get
\[\frac{1}{(e^a-1)^2}=\frac{1}{2}-\frac{1}{a}+\frac{1}{a^2}-2\int_0^{\frac{1}{0}}\frac{dt.\sin at}{e^{2\pi t}-1}-2\int_0^{\frac{1}{0}}\frac{tdt.\cos at}{e^{2\pi t}-1}.\]

The most remarkable case is when \(n=1\). We then have, as we saw earlier,
\[\sum\varphi x=C+\int\varphi x.dx-\frac{1}{2}\varphi x+2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}.\]
If we suppose that the two integrals \(\sum\varphi x\) and \(\int\varphi xdx\) vanish at \(x=a\), it is clear that
\[C=\frac{1}{2}\varphi a-2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}},\]
so
\[\begin{aligned} \sum\varphi x=\int\varphi x.dx-\frac{1}{2}(\varphi x-\varphi a)&+2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}\\ &-2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}. \end{aligned}\]

If we set \(x=\infty\), supposing that \(\varphi x\) and \(\int\varphi x.dx\) vanish for this value of \(x\), we have
\[\begin{aligned} &\varphi a+\varphi(a+1)+\varphi(a+2)+\varphi(a+3)+\ldots\text{in inf.}\\ &=\int_a^{\frac{1}{0}}\varphi x.dx+\frac{1}{2}\varphi a-2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}. \end{aligned}\]

\NFolio{I}{39}Let \(\varphi x=\frac{1}{x^2}\), for example. We have
\[\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}=\frac{-2at}{(a^2+t^2)^2},\]
so
\[\frac{1}{a^2}+\frac{1}{(a+1)^2}+\frac{1}{(a+2)^2}+\ldots=\frac{1}{2a^2}+\frac{1}{a}+4a\int_0^{\frac{1}{0}}\frac{tdt}{(e^{2\pi t}-1)(a^2+t^2)^2},\]
and on setting \(a=1\),
\[1+\frac{1}{4}+\frac{1}{9}+\frac{1}{16}+\frac{1}{25}+\ldots=\frac{\pi^2}{6}=\frac{3}{2}+4\int_0^{\frac{1}{0}}\frac{tdt}{(e^{2\pi t}-1)(1+t^2)^2}.\]

\PaperStart{I-5}{2}{I, V. Some transcendental functions}{1}
\NFolio{I}{40}\PaperNo{V.}
\PaperTitle{A small contribution to the theory of some transcendental functions}
\ShortRule
\Center{Presented to the Royal Society of Sciences in Trondheim on March 22, 1826. Printed in Det kongelige norske Videnskabers Selskabs Skrifter, vol. 2, Trondheim 1824--1827.}
\ShortRule
\Head{1.}
Consider the integral
\[p=\int\frac{qdx}{x-a},\]
where \(q\) is a function of \(x\) that does not contain \(a\). Differentiating \(p\) with respect to \(a\) gives
\[\frac{dp}{da}=\int\frac{qdx}{(x-a)^2}.\]
Now if \(q\) is chosen so that \(\int\frac{qdx}{(x-a)^2}\) can be expressed by the integral \(\int\frac{qdx}{x-a}\), we find a linear differential equation between \(p\) and \(a\), from which we can find \(p\) as a function of \(a\). In this way we get a relation between several integrals, some taken with respect to \(x\), others with respect to \(a\). Since this procedure leads to several interesting theorems, I will develop them for a very broad case in which the reduction of the integral \(\int\frac{qdx}{(x-a)^2}\) just mentioned is possible, namely the case where \(q=\varphi x.e^{fx}\), with \(fx\) a rational algebraic function of \(x\) and \(\varphi x\) determined by the equation
\[\varphi x=k(x+\alpha)^\beta(x+\alpha')^{\beta'}(x+\alpha'')^{\beta''}\ldots(x+\alpha^{(n)})^{\beta^{(n)}},\]
\NFolio{I}{41}where \(\alpha\), \(\alpha'\), \(\alpha''\ldots\) are constants and \(\beta\), \(\beta'\), \(\beta''\ldots\) are any rational numbers. In this case we have
\[\begin{aligned} p&=\int\frac{e^{fx}\varphi x.dx}{x-a},\\ \frac{dp}{da}&=\int\frac{e^{fx}\varphi x.dx}{(x-a)^2}. \end{aligned}\]

\Head{2.}
The last of these integrals can be reduced in two ways. a) Differentiating the quantity \(\frac{e^{fx}\varphi x}{x-a}\) gives
\[-\frac{e^{fx}\varphi x.dx}{(x-a)^2}+\frac{(e^{fx}\varphi'x+e^{fx}f'x.\varphi x)dx}{x-a}=d\left(\frac{e^{fx}\varphi x}{x-a}\right).\]
Integrating this equation so that the integrals vanish at \(x=c\) gives
\[\int\frac{e^{fx}\varphi x.dx}{(x-a)^2}=\frac{e^{fx}\varphi x}{a-x}-\frac{e^{fc}\varphi c}{a-c}+\int\frac{e^{fx}(\varphi'x+\varphi x.f'x)dx}{x-a}.\]

Differentiating the expression for \(\varphi x\) gives
\[\varphi'x=\left(\frac{\beta}{x+\alpha}+\frac{\beta'}{x+\alpha'}+\frac{\beta''}{x+\alpha''}+\ldots+\frac{\beta^{(n)}}{x+\alpha^{(n)}}\right)\varphi x=\sum\frac{\beta^{(p)}}{x+\alpha^{(p)}}\varphi x,\]
where the sum is to be taken over the values \(p=0,1,2,3\ldots n\). From this we get
\[\frac{\varphi'x}{x-a}=\sum\frac{\beta^{(p)}}{(x+\alpha^{(p)})(x-a)}\varphi x.\]
Now we have
\[\frac{\beta^{(p)}}{(x+\alpha^{(p)})(x-a)}=-\frac{\beta^{(p)}}{(x+\alpha^{(p)})(a+\alpha^{(p)})}+\frac{\beta^{(p)}}{(x-a)(a+\alpha^{(p)})},\]
so
\[\frac{\varphi'x}{x-a}=-\varphi x\sum\frac{\beta^{(p)}}{(x+\alpha^{(p)})(a+\alpha^{(p)})}+\frac{\varphi x}{x-a}\sum\frac{\beta^{(p)}}{a+\alpha^{(p)}}.\]

Consider now the quantity \(\frac{f'x}{x-a}\). Since \(fx\) is a rational function of \(x\), we can set
\[fx=\sum\gamma^{(p)}x^p+\sum\frac{\delta^{(p)}}{(x+\varepsilon^{(p)})^{\mu^{(p)}}},\]
\NFolio{I}{42}with the sum extending over all integer values of \(p\), and with \(\mu^{(p)}\) denoting an integer. Differentiating gives
\[f'x=\sum p\gamma^{(p)}x^{p-1}-\sum\frac{\delta^{(p)}\mu^{(p)}}{(x+\varepsilon^{(p)})^{\mu^{(p)}+1}},\]
so
\[\frac{f'x}{x-a}=\sum p\gamma^{(p)}\frac{x^{p-1}}{x-a}-\sum\frac{\delta^{(p)}\mu^{(p)}}{(x-a)(x+\varepsilon^{(p)})^{\mu^{(p)}+1}}.\]
Now we have
\[\frac{x^{p-1}}{x-a}=x^{p-2}+ax^{p-3}+\ldots+a^{p'}x^{p-p'-2}+\ldots+a^{p-2}+\frac{a^{p-1}}{x-a},\]
so
\[\sum p\gamma^{(p)}\frac{x^{p-1}}{x-a}=\sum\sum p\gamma^{(p)}a^{p'}x^{p-p'-2}+\frac{1}{x-a}\sum p\gamma^{(p)}a^{p-1}.\]

To reduce the expression \(\sum\frac{\delta^{(p)}\mu^{(p)}}{(x-a)(x+\varepsilon^{(p)})^{\mu^{(p)}+1}}\), let
\[\frac{1}{(x-a)(x+c)^m}=\frac{A}{x-a}+\frac{A_1}{x+c}+\frac{A_2}{(x+c)^2}+\ldots+\frac{A_m}{(x+c)^m}.\]
If we multiply both sides by \(x-a\) and then set \(x=a\), we get
\[A=\frac{1}{(a+c)^m}.\]
To find \(A_{p'}\), we multiply both sides of the equation by \((x+c)^m\), so that
\[\begin{aligned} \frac{1}{x-a}&=\left(\frac{A}{x-a}+\frac{A_1}{x+c}+\ldots+\frac{A_{p'-1}}{(x+c)^{p'-1}}\right)(x+c)^m\\ &+A_{p'}(x+c)^{m-p'}+A_{p'+1}(x+c)^{m-p'-1}+\ldots, \end{aligned}\]
and then differentiate \(m-p'\) times in succession, which gives
\[(-1)^{m-p'}\frac{1.2.3\ldots(m-p')}{(x-a)^{m-p'+1}}=(x+c)R+1.2.3\ldots(m-p')A_{p'}.\]
Setting \(x=-c\), we find
\[A_{p'}=-\frac{1}{(a+c)^{m-p'+1}},\]
so
\[\frac{1}{(x-a)(x+c)^m}=\frac{1}{(a+c)^m(x-a)}-\sum\frac{1}{(a+c)^{m-p'+1}(x+c)^{p'}}.\]
\NFolio{I}{43}Now writing \(\varepsilon^{(p)}\) in place of \(c\) and \(\mu^{(p)}+1\) in place of \(m\), and multiplying by \(\mu^{(p)}\delta^{(p)}\), gives
\[\frac{\mu^{(p)}\delta^{(p)}}{(x-a)(x+\varepsilon^{(p)})^{\mu^{(p)}+1}}=\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}+1}(x-a)}-\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}(x+\varepsilon^{(p)})^{p'}},\]
so
\[\sum\frac{\mu^{(p)}\delta^{(p)}}{(x-a)(x+\varepsilon^{(p)})^{\mu^{(p)}+1}}=\frac{1}{x-a}\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}+1}}-\sum\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}(x+\varepsilon^{(p)})^{p'}}.\]
Substituting this value and the value found above for \(\sum p\gamma^{(p)}\frac{x^{p-1}}{x-a}\) into the expression for \(\frac{f'x}{x-a}\) gives
\[\begin{aligned} \frac{f'x}{x-a}&=\frac{1}{x-a}\left(\sum p\gamma^{(p)}a^{p-1}-\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}+1}}\right)\\ &+\sum\sum p\gamma^{(p)}a^{p'}x^{p-p'-2}+\sum\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}(x+\varepsilon^{(p)})^{p'}}. \end{aligned}\]
If we multiply both sides of this equation by \(\varphi x\) and note that the coefficient of \(\frac{1}{x-a}\) is equal to \(f'a\), we have
\[\frac{\varphi x.f'x}{x-a}=\frac{\varphi x.f'a}{x-a}+\varphi x\sum\sum p\gamma^{(p)}a^{p'}x^{p-p'-2}+\varphi x\sum\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}(x+\varepsilon^{(p)})^{p'}}.\]
Adding the value found for \(\frac{\varphi'x}{x-a}\), then multiplying by \(e^{fx}dx\) and integrating, gives
\[\begin{aligned} \int\frac{e^{fx}(\varphi'x+\varphi x.f'x)dx}{x-a}&=\left(f'a+\frac{\varphi'a}{\varphi a}\right)\int\frac{e^{fx}\varphi x.dx}{x-a}+\sum\sum p\gamma^{(p)}a^{p'}\int e^{fx}\varphi x.x^{p-p'-2}dx\\ &-\sum\frac{\beta^{(p)}}{a+\alpha^{(p)}}\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}}+\sum\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}}\int\frac{e^{fx}\varphi x.dx}{(x+\varepsilon^{(p)})^{p'}}. \end{aligned}\]
If we substitute this value into the expression for \(\int\frac{e^{fx}\varphi x.dx}{(x-a)^2}\) or \(\frac{dp}{da}\), and write \(p\) in place of \(\int\frac{e^{fx}\varphi x.dx}{x-a}\), we find
\[\begin{aligned} \frac{dp}{da}-\left(f'a+\frac{\varphi'a}{\varphi a}\right)p&=-\frac{e^{fx}\varphi x}{x-a}+\frac{e^{fc}\varphi c}{c-a}+\sum\sum p\gamma^{(p)}a^{p'}\int e^{fx}\varphi x.x^{p-p'-2}dx\\ &-\sum\frac{\beta^{(p)}}{a+\alpha^{(p)}}\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}}+\sum\sum\frac{\mu^{(p)}\delta^{(p)}}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}}\int\frac{e^{fx}\varphi x.dx}{(x+\varepsilon^{(p)})^{p'}}. \end{aligned}\tag{1}\]

\NFolio{I}{44}b) I will now show the second method of reduction. But as it is rather long and complicated when \(fx\) is an arbitrary rational function of \(x\), I will confine myself to the case where \(fx\) is an integral function. We therefore have
\[fx=\sum\gamma^{(p)}x^p.\]
Differentiating the expression \(\frac{e^{fx}\varphi x.\psi x}{x-a}\), where
\[\psi x=(x+\alpha)(x+\alpha')\ldots(x+\alpha^{(n)}),\]
gives
\[-\frac{e^{fx}\varphi x.\psi x}{(x-a)^2}dx+\frac{e^{fx}\varphi x\left[\psi'x+\psi x\left(\frac{\varphi'x}{\varphi x}+f'x\right)\right]dx}{x-a}=d\left(\frac{e^{fx}\varphi x.\psi x}{x-a}\right).\]
To reduce this expression, consider the equation
\[\frac{Fx}{x-a}=\frac{F+F'.x+\frac{F''}{2}x^2+\frac{F'''}{2.3}x^3+\ldots+\frac{F^{(m)}}{2.3\ldots m}x^m}{x-a},\]
where \(F\), \(F'\), \(F''\ldots\) denote the values taken by \(Fx\), \(F'x\), \(F''x\ldots\) when we set \(x=0\). We thus have
\[\frac{Fx}{x-a}=\sum\frac{F^{(p)}}{2.3\ldots p}\frac{x^p}{x-a}=\frac{\sum\frac{F^{(p)}}{2.3\ldots p}a^p}{x-a}+\sum\sum\frac{F^{(p)}}{2.3\ldots p}a^{p'}x^{p-p'-1}\]
or, noting that \(\sum\frac{F^{(p)}}{2.3\ldots p}a^p=Fa\),
\[\frac{Fx}{x-a}=\frac{Fa}{x-a}+\sum\sum\frac{F^{(p+p'+1)}}{2.3\ldots(p+p'+1)}a^{p'}x^p,\]
where we have put \(p+p'+1\) in place of \(p\). Differentiating this formula with respect to \(a\) gives
\[\frac{Fx}{(x-a)^2}=\frac{Fa}{(x-a)^2}+\frac{F'a}{x-a}+\sum\sum\frac{p'F^{(p+p'+1)}}{2.3\ldots(p+p'+1)}a^{p'-1}x^p.\]
If we set \(Fx=\psi x\) in this formula, we have
\[\frac{\psi x}{(x-a)^2}=\frac{\psi a}{(x-a)^2}+\frac{\psi'a}{x-a}+\sum\sum\frac{(p'+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}a^{p'}x^p.\]
Putting the integral function \(\psi'x+\psi x\left(\frac{\varphi'x}{\varphi x}+f'x\right)\) in place of \(Fx\) in the first formula gives \NFolio{I}{45}\[\begin{aligned} \frac{\psi'x+\psi x\left(\frac{\varphi'x}{\varphi x}+f'x\right)}{x-a}&=\frac{\psi'a+\psi a\left(\frac{\varphi'a}{\varphi a}+f'a\right)}{x-a}+\sum\sum\frac{\psi^{(p+p'+2)}}{2.3\ldots(p+p'+1)}a^{p'}x^p\\ &+\sum\sum\frac{\left(\psi\frac{\varphi'}{\varphi}+\psi f'\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)}a^{p'}x^p. \end{aligned}\]
Substituting these values into the expression for \(d\left(\frac{e^{fx}\varphi x.\psi x}{x-a}\right)\) gives
\[\begin{aligned} d\left(\frac{e^{fx}\varphi x.\psi x}{x-a}\right)&=-\psi a\frac{e^{fx}\varphi x.dx}{(x-a)^2}+\psi a\left(\frac{\varphi'a}{\varphi a}+f'a\right)\frac{e^{fx}\varphi x.dx}{x-a}\\ &+\sum\sum\frac{(p+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}a^{p'}e^{fx}\varphi x.x^pdx\\ &+\sum\sum\frac{\left(\psi\frac{\varphi'}{\varphi}+\psi f'\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)}a^{p'}e^{fx}\varphi x.x^pdx. \end{aligned}\]
Integrating this equation, dividing both sides by \(\psi a\), and writing \(p\) in place of \(\int\frac{e^{fx}\varphi x.dx}{x-a}\) and \(\frac{dp}{da}\) in place of \(\int\frac{e^{fx}\varphi x.dx}{(x-a)^2}\), we find
\[\begin{aligned} \frac{dp}{da}-\left(\frac{\varphi'a}{\varphi a}+f'a\right)p&=\frac{e^{fx}\varphi x.\psi x}{\psi a(a-x)}-\frac{e^{fc}\varphi c.\psi c}{\psi a(a-c)}\\ &+\sum\sum\frac{(p+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}\frac{a^{p'}}{\psi a}\int e^{fx}\varphi x.x^pdx\\ &+\sum\sum\frac{\left(\psi\frac{\varphi'}{\varphi}+\psi f'\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)}\frac{a^{p'}}{\psi a}\int e^{fx}\varphi x.x^pdx, \end{aligned}\]
or
\[\begin{gathered} \frac{dp}{da}-\left(\frac{\varphi'a}{\varphi a}+f'a\right)p=\frac{e^{fx}\varphi x.\psi x}{\psi a(a-x)}-\frac{e^{fc}\varphi c.\psi c}{\psi a(a-c)}+\sum\sum\varphi(p,p')\frac{a^{p'}}{\psi a}\int e^{fx}\varphi x.x^pdx\\ \text{where}\quad\varphi(p,p')=\frac{(p+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}+\frac{\left(\psi\frac{\varphi'}{\varphi}+\psi f'\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)}. \end{gathered}\tag{2}\]

\Head{3.}
Equations (1) and (2) can be integrated at once if we multiply them by \(\frac{e^{-fa}}{\varphi a}\). In this way, noting that
\[\int\left(dp-\left(\frac{\varphi'a}{\varphi a}+f'a\right)pda\right)\frac{e^{-fa}}{\varphi a}=\frac{pe^{-fa}}{\varphi a},\]
we get \NFolio{I}{46}the following two formulas:
\[\begin{aligned} \frac{pe^{-fa}}{\varphi a}&=e^{fx}\varphi x\int\frac{e^{-fa}da}{(a-x)\varphi a}-e^{fc}\varphi c\int\frac{e^{-fa}da}{(a-c)\varphi a}\\ &+\sum\sum p\gamma^{(p)}\int\frac{e^{-fa}a^{p'}da}{\varphi a}.\int e^{fx}\varphi x.x^{p-p'-2}dx-\sum\beta^{(p)}\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}}\\ &+\sum\sum\mu^{(p)}\delta^{(p)}\int\frac{e^{-fa}da}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}\varphi a}.\int\frac{e^{fx}\varphi x.dx}{(x+\varepsilon^{(p)})^{p'}}+C(x),\\ \frac{pe^{-fa}}{\varphi a}&=e^{fx}\varphi x.\psi x\int\frac{e^{-fa}da}{(a-x)\varphi a.\psi a}-e^{fc}\varphi c.\psi c\int\frac{e^{-fa}da}{(a-c)\varphi a.\psi a}\\ &+\sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{\varphi a.\psi a}.\int e^{fx}\varphi x.x^pdx+C(x). \end{aligned}\]
Since \(c\) is arbitrary, we will set \(e^{fc}\varphi c=0\) in the first formula and \(e^{fc}\varphi c.\psi c=0\) in the second. If we suppose further that the integrals taken with respect to \(a\) vanish when \(\frac{e^{-fa}}{\varphi a}=0\), it is easy to see that \(C(x)=0\). Thus, putting the value \(\int\frac{e^{fx}\varphi x.dx}{x-a}\) back in place of \(p\), we get the following two formulas:
\[\begin{aligned} \frac{e^{-fa}}{\varphi a}\int\frac{e^{fx}\varphi x.dx}{x-a}-e^{fx}\varphi x\int\frac{e^{-fa}da}{(a-x)\varphi a}&=\sum\sum p\gamma^{(p)}\int\frac{e^{-fa}a^{p'}da}{\varphi a}.\int e^{fx}\varphi x.x^{p-p'-2}dx\\ &-\sum\beta^{(p)}\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}}\\ &+\sum\sum\mu^{(p)}\delta^{(p)}\int\frac{e^{-fa}da}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}\varphi a}.\int\frac{e^{fx}\varphi x.dx}{(x+\varepsilon^{(p)})^{p'}}; \end{aligned}\tag{3}\]
\[\begin{aligned} &\frac{e^{-fa}}{\varphi a}\int\frac{e^{fx}\varphi x.dx}{x-a}-e^{fx}\varphi x.\psi x\int\frac{e^{-fa}da}{(a-x)\varphi a.\psi a}\\ &\quad\quad=\sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{\varphi a.\psi a}.\int e^{fx}\varphi x.x^pdx. \end{aligned}\tag{4}\]

If \(fx\) is an integral function in the first of these formulas, we have \(\delta^{(p)}=0\), so
\[\begin{aligned} &\frac{e^{-fa}}{\varphi a}\int\frac{e^{fx}\varphi x.dx}{x-a}-e^{fx}\varphi x.\int\frac{e^{-fa}da}{(a-x)\varphi a}\\ &\quad\quad=\sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int\frac{e^{-fa}a^{p'}da}{\varphi a}.\int e^{fx}\varphi x.x^pdx\\ &\quad\quad-\sum\beta^{(p)}\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^{fx}\varphi xdx}{x+\alpha^{(p)}}. \end{aligned}\tag{5}\]

\NFolio{I}{47}\Head{4.}
I will now apply the general formulas to a few special cases.

a) If we set \(\varphi a=1\), formula (3) gives
\[\begin{aligned} e^{-fa}\int\frac{e^{fx}dx}{x-a}-e^{fx}\int\frac{e^{-fa}da}{a-x}&=\sum\sum p\gamma^{(p)}\int e^{-fa}a^{p'}da.\int e^{fx}x^{p-p'-2}dx\\ &+\sum\sum\mu^{(p)}\delta^{(p)}\int\frac{e^{-fa}da}{(a+\varepsilon^{(p)})^{\mu^{(p)}-p'+2}}.\int\frac{e^{fx}dx}{(x+\varepsilon^{(p)})^{p'}}. \end{aligned}\]
If in addition \(fx\) is an integral function, we have \(\delta^{(p)}=0\). In that case the formula becomes
\[e^{-fa}\int\frac{e^{fx}dx}{x-a}-e^{fx}\int\frac{e^{-fa}da}{a-x}=\sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int e^{-fa}a^{p'}da.\int e^{fx}x^pdx.\tag{6}\]

Expanding the right-hand side gives
\[\begin{aligned} e^{-fa}\int\frac{e^{fx}dx}{x-a}-e^{fx}\int\frac{e^{-fa}da}{a-x}&=2\gamma^{(2)}\int e^{-fa}da.\int e^{fx}dx\\ &+3\gamma^{(3)}\left(\int e^{-fa}ada.\int e^{fx}dx+\int e^{-fa}da.\int e^{fx}xdx\right)\\ &+4\gamma^{(4)}\left(\int e^{-fa}a^2da\int e^{fx}dx+\int e^{-fa}ada.\int e^{fx}xdx\right.\\ &\quad\quad\left.+\int e^{-fa}da.\int e^{fx}x^2dx\right)\\ &+\Dots\\ &+n\gamma^{(n)}\left(\int e^{-fa}a^{n-2}da.\int e^{fx}dx+\int e^{-fa}a^{n-3}da.\int e^{fx}xdx+\ldots\right.\\ &\quad\quad\left.+\int e^{-fa}da.\int e^{fx}x^{n-2}dx\right). \end{aligned}\]

If, for example, \(fx=x^n\), we have \(\gamma^{(2)}=\gamma^{(3)}=\ldots=\gamma^{(n-1)}=0\), \(\gamma^{(n)}=1\). The formula above becomes
\[\begin{aligned} e^{-a^n}\int\frac{e^{x^n}dx}{x-a}-e^{x^n}\int\frac{e^{-a^n}da}{a-x}&=n\left(\int e^{-a^n}a^{n-2}da.\int e^{x^n}dx\right.\\ &\left.+\int e^{-a^n}a^{n-3}da.\int e^{x^n}xdx+\ldots+\int e^{-a^n}da.\int e^{x^n}x^{n-2}dx\right). \end{aligned}\]
For example, for \(n=2\) and \(n=3\), we have, respectively,
\[\begin{aligned} e^{-a^2}\int\frac{e^{x^2}dx}{x-a}-e^{x^2}\int\frac{e^{-a^2}da}{a-x}&=2\int e^{-a^2}da.\int e^{x^2}dx,\\ e^{-a^3}\int\frac{e^{x^3}dx}{x-a}-e^{x^3}\int\frac{e^{-a^3}da}{a-x}&=3\left(\int e^{-a^3}ada.\int e^{x^3}dx+\int e^{-a^3}da.\int e^{x^3}xdx\right). \end{aligned}\]

\NFolio{I}{48}b) Now let \(fx=0\) in formula (3). We have
\[\varphi x\int\frac{da}{(a-x)\varphi a}-\frac{1}{\varphi a}\int\frac{\varphi x.dx}{x-a}=\sum\beta^{(p)}\int\frac{da}{(a+\alpha^{(p)})\varphi a}.\int\frac{\varphi x.dx}{x+\alpha^{(p)}},\tag{7}\]
or, expanding the right-hand side,
\[\begin{aligned} &\varphi x\int\frac{da}{(a-x)\varphi a}-\frac{1}{\varphi a}\int\frac{\varphi x.dx}{x-a}=\beta\int\frac{da}{(a+\alpha)\varphi a}.\int\frac{\varphi x.dx}{x+\alpha}\\ &\quad+\beta'\int\frac{da}{(a+\alpha')\varphi a}.\int\frac{\varphi x.dx}{x+\alpha'}+\ldots+\beta^{(n)}\int\frac{da}{(a+\alpha^{(n)})\varphi a}.\int\frac{\varphi x.dx}{x+\alpha^{(n)}},\end{aligned}\]
where we must remember that
\[\begin{aligned} \varphi x&=(x+\alpha)^\beta(x+\alpha')^{\beta'}\ldots(x+\alpha^{(n)})^{\beta^{(n)}}\\ \varphi a&=(a+\alpha)^\beta(a+\alpha')^{\beta'}\ldots(a+\alpha^{(n)})^{\beta^{(n)}}. \end{aligned}\]

c) Setting \(fx=0\) in formula (4) gives
\[\begin{gathered} \frac{1}{\varphi a}\int\frac{\varphi x.dx}{x-a}-\varphi x.\psi x\int\frac{da}{(a-x)\varphi a.\psi a}=\sum\sum\varphi(p,p')\int\frac{a^{p'}da}{\varphi a.\psi a}.\int\varphi x.x^pdx\\ \text{where}\quad\varphi(p,p')=\frac{(p+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}+\frac{\left(\psi\frac{\varphi'}{\varphi}\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)},\\ \psi x=(x+\alpha)(x+\alpha')\ldots(x+\alpha^{(n)}). \end{gathered}\tag{8}\]

d) Let \(\beta=\beta'=\ldots=\beta^{(n)}=m\) in formula (8). We have
\[\begin{gathered} \varphi x=(\psi x)^m,\quad\varphi x.\psi x=(\psi x)^{m+1},\\ \varphi'x=m(\psi x)^{m-1}\psi'x,\quad\frac{\psi x.\varphi'x}{\varphi x}=m\psi'x,\\ \left(\psi\frac{\varphi'}{\varphi}\right)^{(p+p'+1)}=m\psi^{(p+p'+2)}, \end{gathered}\]
so, setting
\[\psi x=k+k'x+k''x^2+\ldots+k^{(n)}x^n,\]
we have
\[\varphi(p,p')=\frac{(p+1+m(p+p'+2))\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}=\left(p+1+m(p+p'+2)\right)k^{(p+p'+2)}.\]
Substituting these values gives
\[\begin{aligned} &\frac{1}{(\psi a)^m}\int\frac{(\psi x)^mdx}{x-a}-(\psi x)^{m+1}\int\frac{da}{(a-x)(\psi a)^{m+1}}\\ &\quad\quad=\sum\sum k^{(p+p'+2)}\left(p+1+m(p+p'+2)\right)\int\frac{a^{p'}da}{(\psi a)^{m+1}}.\int(\psi x)^mx^pdx. \end{aligned}\tag{9}\]

\NFolio{I}{49}What is remarkable about the case \(m=-\frac{1}{2}\) is that the integrals with respect to \(x\) and \(a\) take the same form. Indeed, we have
\[(\psi a)^{m+1}=(\psi a)^{\frac{1}{2}}=\sqrt{\psi a},\quad\frac{1}{(\psi a)^m}=\sqrt{\psi a},\]
so
\[\sqrt{\psi a}\int\frac{dx}{(x-a)\sqrt{\psi x}}-\sqrt{\psi x}\int\frac{da}{(a-x)\sqrt{\psi a}}=\frac{1}{2}\sum\sum(p-p')k^{(p+p'+2)}\int\frac{a^{p'}da}{\sqrt{\psi a}}.\int\frac{x^pdx}{\sqrt{\psi x}}.\]
If we suppose, for example, that \(\psi x=1+\alpha x^n\), we have \(k^{(n)}=\alpha\). Then \(k^{(p+p'+2)}\) is zero unless \(p+p'+2=n\), that is, unless \(p=n-p'-2\), so
\[\begin{aligned} &\sqrt{1+\alpha a^n}\int\frac{dx}{(x-a)\sqrt{1+\alpha x^n}}-\sqrt{1+\alpha x^n}\int\frac{da}{(a-x)\sqrt{1+\alpha a^n}}\\ &\quad\quad=\frac{\alpha}{2}\sum(n-2p'-2)\int\frac{a^{p'}da}{\sqrt{1+\alpha a^n}}.\int\frac{x^{n-p'-2}dx}{\sqrt{1+\alpha x^n}}. \end{aligned}\]
Expanding the right-hand side gives
\[\begin{aligned} &\sqrt{1+\alpha a^n}\int\frac{dx}{(x-a)\sqrt{1+\alpha x^n}}-\sqrt{1+\alpha x^n}\int\frac{da}{(a-x)\sqrt{1+\alpha a^n}}\\ &\quad\quad=\frac{\alpha}{2}(n-2)\left[\int\frac{da}{\sqrt{1+\alpha a^n}}.\int\frac{x^{n-2}dx}{\sqrt{1+\alpha x^n}}-\int\frac{a^{n-2}da}{\sqrt{1+\alpha a^n}}.\int\frac{dx}{\sqrt{1+\alpha x^n}}\right]\\ &\quad\quad+\frac{\alpha}{2}(n-4)\left[\int\frac{ada}{\sqrt{1+\alpha a^n}}.\int\frac{x^{n-3}dx}{\sqrt{1+\alpha x^n}}-\int\frac{a^{n-3}da}{\sqrt{1+\alpha a^n}}.\int\frac{xdx}{\sqrt{1+\alpha x^n}}\right]\\ &\quad\quad+\frac{\alpha}{2}(n-6)\left[\int\frac{a^2da}{\sqrt{1+\alpha a^n}}.\int\frac{x^{n-4}dx}{\sqrt{1+\alpha x^n}}-\int\frac{a^{n-4}da}{\sqrt{1+\alpha a^n}}.\int\frac{x^2dx}{\sqrt{1+\alpha x^n}}\right]\\ &\quad\quad+\Dots.\end{aligned}\]
For example, if \(n=3\), we have
\[\begin{aligned} &\sqrt{1+\alpha a^3}\int\frac{dx}{(x-a)\sqrt{1+\alpha x^3}}-\sqrt{1+\alpha x^3}\int\frac{da}{(a-x)\sqrt{1+\alpha a^3}}\\ &\quad\quad=\frac{\alpha}{2}\left[\int\frac{da}{\sqrt{1+\alpha a^3}}.\int\frac{xdx}{\sqrt{1+\alpha x^3}}-\int\frac{ada}{\sqrt{1+\alpha a^3}}.\int\frac{dx}{\sqrt{1+\alpha x^3}}\right]. \end{aligned}\]

As a second example I take
\[\psi x=(1-x^2)(1-\alpha x^2).\]
We then have \(k=1\), \(k'=0=k'''\), \(k''=-(1+\alpha)\), \(k''''=\alpha\). If we write \(-a\) in place of \(a\), the formula becomes \NFolio{I}{50}\[\begin{aligned} &\sqrt{(1-a^2)(1-\alpha a^2)}\int\frac{dx}{(x+a)\sqrt{(1-x^2)(1-\alpha x^2)}}\\ &\quad\quad-\sqrt{(1-x^2)(1-\alpha x^2)}\int\frac{da}{(a+x)\sqrt{(1-a^2)(1-\alpha a^2)}}\\ &\quad\quad=-\alpha\int\frac{da}{\sqrt{(1-a^2)(1-\alpha a^2)}}.\int\frac{x^2dx}{\sqrt{(1-x^2)(1-\alpha x^2)}}\\ &\quad\quad+\alpha\int\frac{a^2da}{\sqrt{(1-a^2)(1-\alpha a^2)}}.\int\frac{dx}{\sqrt{(1-x^2)(1-\alpha x^2)}}. \end{aligned}\]
Setting
\[x=\sin\varphi,\quad a=\sin\psi,\]
we have
\[\begin{aligned} \sqrt{(1-x^2)(1-\alpha x^2)}&=\cos\varphi\sqrt{1-\alpha\sin^2\varphi},\\ \sqrt{(1-a^2)(1-\alpha a^2)}&=\cos\psi\sqrt{1-\alpha\sin^2\psi},\\ \frac{dx}{\sqrt{(1-x^2)(1-\alpha x^2)}}&=\frac{d\varphi}{\sqrt{1-\alpha\sin^2\varphi}},\\ \frac{da}{\sqrt{(1-a^2)(1-\alpha a^2)}}&=\frac{d\psi}{\sqrt{1-\alpha\sin^2\psi}},\\ \frac{x^2dx}{\sqrt{(1-x^2)(1-\alpha x^2)}}&=\frac{\sin^2\varphi d\varphi}{\sqrt{1-\alpha\sin^2\varphi}},\\ \frac{a^2da}{\sqrt{(1-a^2)(1-\alpha a^2)}}&=\frac{\sin^2\psi d\psi}{\sqrt{1-\alpha\sin^2\psi}}. \end{aligned}\]
Substituting these values gives
\[\begin{aligned} &\cos\psi\sqrt{1-\alpha\sin^2\psi}\int\frac{d\varphi}{(\sin\varphi+\sin\psi)\sqrt{1-\alpha\sin^2\varphi}}\\ &\quad-\cos\varphi\sqrt{1-\alpha\sin^2\varphi}\int\frac{d\psi}{(\sin\psi+\sin\varphi)\sqrt{1-\alpha\sin^2\psi}}\\ &\quad=-\alpha\int\frac{d\psi}{\sqrt{1-\alpha\sin^2\psi}}.\int\frac{\sin^2\varphi d\varphi}{\sqrt{1-\alpha\sin^2\varphi}}+\alpha\int\frac{\sin^2\psi d\psi}{\sqrt{1-\alpha\sin^2\psi}}.\int\frac{d\varphi}{\sqrt{1-\alpha\sin^2\varphi}}. \end{aligned}\]
This formula corresponds to the one Mr. Legendre gave in his Exercices de calcul intégral, vol. I, \Go{en-f-I-136}{p. 136}, and can be deduced from it.

e) If we set \(fx=x\) in formula (5), we get
\[\frac{e^{-a}}{\varphi a}\int\frac{e^x\varphi xdx}{x-a}-e^x\varphi x\int\frac{e^{-a}da}{(a-x)\varphi a}=-\sum\beta^{(p)}\int\frac{e^{-a}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^x\varphi x.dx}{x+\alpha^{(p)}},\tag{10}\]
\NFolio{I}{51}from which, by expanding the right-hand side, we get
\[\begin{aligned} &e^x\varphi x\int\frac{e^{-a}da}{(a-x)\varphi a}-\frac{e^{-a}}{\varphi a}\int\frac{e^x\varphi x.dx}{x-a}=\beta\int\frac{e^{-a}da}{(a+\alpha)\varphi a}.\int\frac{e^x\varphi x.dx}{x+\alpha}\\ &\quad+\beta'\int\frac{e^{-a}da}{(a+\alpha')\varphi a}.\int\frac{e^x\varphi x.dx}{x+\alpha'}+\cdots+\beta^{(n)}\int\frac{e^{-a}da}{(a+\alpha^{(n)})\varphi a}.\int\frac{e^x\varphi x.dx}{x+\alpha^{(n)}}. \end{aligned}\]
For example, if \(\varphi x=\sqrt{x^2-1}\), we have \(\beta=\beta'=\frac{1}{2}\), \(\alpha=1\), \(\alpha'=-1\), so
\[\begin{aligned} &e^x\sqrt{x^2-1}\int\frac{e^{-a}da}{(a-x)\sqrt{a^2-1}}-\frac{e^{-a}}{\sqrt{a^2-1}}\int\frac{e^xdx\sqrt{x^2-1}}{x-a}\\ &\quad=\frac{1}{2}\int\frac{e^{-a}da}{(a+1)\sqrt{a^2-1}}.\int\frac{e^xdx\sqrt{x^2-1}}{x+1}+\frac{1}{2}\int\frac{e^{-a}da}{(a-1)\sqrt{a^2-1}}.\int\frac{e^xdx\sqrt{x^2-1}}{x-1}. \end{aligned}\]

f) Setting \(\beta=\beta'=\beta''=\ldots=\beta^{(n)}=m\) in formula (4), we have \(\varphi x=(\psi x)^m\), \(\varphi x.\psi x=(\psi x)^{m+1}\), so
\[\begin{aligned} &\frac{e^{-fa}}{(\psi a)^m}\int\frac{e^{fx}(\psi x)^mdx}{x-a}-e^{fx}(\psi x)^{m+1}\int\frac{e^{-fa}da}{(a-x)(\psi a)^{m+1}}\\ &\quad\quad=\sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{(\psi a)^{m+1}}.\int e^{fx}(\psi x)^mx^pdx. \end{aligned}\tag{11}\]
Now we find
\[\varphi(p,p')=\frac{f^{(p+p'+2)}}{2.3\ldots(p+p'+1)}+\left(p+1+m(p+p'+2)\right)\frac{\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)},\]
so, setting
\[\begin{aligned} fx&=\gamma+\gamma'x+\gamma''x^2+\cdots+\gamma^{(n')}x^{n'},\\ \psi x&=k+k'x+k''x^2+\cdots+k^{(n)}x^n, \end{aligned}\]
we have
\[\varphi(p,p')=(p+p'+2)\gamma^{(p+p'+2)}+\left(p+1+m(p+p'+2)\right)k^{(p+p'+2)}.\]
Consequently we have
\[\begin{aligned} &\frac{e^{-fa}}{(\psi a)^m}\int\frac{e^{fx}(\psi x)^mdx}{x-a}-e^{fx}(\psi x)^{m+1}\int\frac{e^{-fa}da}{(a-x)(\psi a)^{m+1}}\\ &\quad\quad=\sum\sum\left[(p+p'+2)\gamma^{(p+p'+2)}\right.\\ &\quad\quad\left.+\left(p+1+m(p+p'+2)\right)k^{(p+p'+2)}\right]\int\frac{e^{-fa}a^{p'}da}{(\psi a)^{m+1}}.\int e^{fx}(\psi x)^mx^pdx. \end{aligned}\tag{12}\]
\NFolio{I}{52}If we set \(m=-\frac{1}{2}\), we find
\[\begin{aligned} &e^{-fa}\sqrt{\psi a}\int\frac{e^{fx}dx}{(x-a)\sqrt{\psi x}}-e^{fx}\sqrt{\psi x}\int\frac{e^{-fa}da}{(a-x)\sqrt{\psi a}}\\ &\quad=\sum\sum\left[(p+p'+2)\gamma^{(p+p'+2)}+\frac{1}{2}(p-p')k^{(p+p'+2)}\right]\int\frac{e^{-fa}a^{p'}da}{\sqrt{\psi a}}\int\frac{e^{fx}x^pdx}{\sqrt{\psi x}}. \end{aligned}\]
For example, let \(fx=x\) and \(\psi x=1-x^2\). We have
\[\gamma^{(p+p'+2)}=0,\quad\frac{1}{2}(p-p')k^{(p+p'+2)}=0,\]
so
\[e^{-a}\sqrt{1-a^2}\int\frac{e^xdx}{(x-a)\sqrt{1-x^2}}=e^x\sqrt{1-x^2}\int\frac{e^{-a}da}{(a-x)\sqrt{1-a^2}}.\]
Writing \(-a\) in place of \(a\), we get
\[e^a\sqrt{1-a^2}\int\frac{e^xdx}{(x+a)\sqrt{1-x^2}}=e^x\sqrt{1-x^2}\int\frac{e^ada}{(a+x)\sqrt{1-a^2}}.\]
Setting \(x=\sin\varphi\) and \(a=\sin\psi\), we find
\[\cos\psi e^{\sin\psi}\int\frac{e^{\sin\varphi}d\varphi}{\sin\varphi+\sin\psi}=\cos\varphi e^{\sin\varphi}\int\frac{e^{\sin\psi}d\psi}{\sin\psi+\sin\varphi},\]
where the integrals are to vanish at \(\varphi=\frac{\pi}{2}\), \(\psi=\frac{\pi}{2}\).

I will now make another application of the general equations. So far we have treated \(x\) and \(a\) as indeterminates, without considering special values of these quantities that would simplify the formulas. We will now look for such values.

a) Consider equation (5) first. The left-hand side of this equation contains two integrals, but since one is multiplied by a quantity depending on \(a\) and the other by a quantity depending on \(x\), it is clear that we can give these quantities values that make either one or both of the integrals disappear, provided only that each of the equations \(\frac{e^{-fa}}{\varphi a}=0\), \(e^{fx}\varphi x=0\) has at least two different roots. For we have already supposed that the integrals vanish for values of \(x\) and \(a\) that satisfy these equations.

Suppose first that \(e^{fx}\varphi x=0\). After multiplying by \(e^{fa}\varphi a\), we have \NFolio{I}{53}\[\begin{gathered} \begin{aligned} \int\frac{e^{fx}\varphi x.dx}{x-a}&=e^{fa}\varphi a\sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int\frac{e^{-fa}a^{p'}da}{\varphi a}.\int e^{fx}\varphi x.x^pdx\\ &-e^{fa}\varphi a\sum\beta^{(p)}\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a}\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}} \end{aligned}\\ (x=x',\quad x=x'',\quad a=a'), \end{gathered}\tag{13}\]
where the equations in parentheses indicate the limits between which the integrals are to be taken. These limits must satisfy the equations
\[e^{fx'}\varphi x'=0,\quad e^{fx''}\varphi x''=0;\quad\frac{e^{-fa'}}{\varphi a'}=0.\]
The following theorem follows from the preceding formula:

“The value of the integral \(\int\frac{e^{fx}\varphi x.dx}{x-a}\) between limits at which the function \(e^{fx}\varphi x\) vanishes can be expressed by integrals of the following forms:
\[\int e^{fx}\varphi x.x^pdx,\quad\int\frac{e^{-fa}a^{p'}da}{\varphi a},\quad\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}},\quad\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a},\]
with the integrals with respect to \(x\) taken between the same limits as the first integral.”

What is remarkable about this theorem is that the same reduction is impossible when the integral \(\int\frac{e^{fx}\varphi x.dx}{x-a}\) is taken between indeterminate limits. Setting \(fx=0\) gives
\[\begin{gathered} \int\frac{\varphi x.dx}{x-a}=-\varphi a\sum\beta^{(p)}\int\frac{da}{(a+\alpha^{(p)})\varphi a}.\int\frac{\varphi x.dx}{x+\alpha^{(p)}}\\ (x=x',\quad x=x'',\quad a=a'). \end{gathered}\tag{14}\]
If we set \(\varphi x=1\), we have
\[\begin{gathered} \int\frac{e^{fx}dx}{x-a}=e^{fa}\sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int e^{-fa}a^{p'}da.\int e^{fx}x^pdx.\\ (x=x',\quad x=x'',\quad a=a'). \end{gathered}\tag{15}\]

Suppose now that at the same time we give \(a\) a value at which the quantity \(\frac{e^{-fa}}{\varphi a}\) vanishes, and let \(a''\) be this value. Formula (13) gives
\[\begin{gathered} \begin{aligned} &\sum\beta^{(p)}\int\frac{e^{-fa}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^{fx}\varphi x.dx}{x+\alpha^{(p)}}\\ &\quad\quad=\sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int\frac{e^{-fa}a^{p'}da}{\varphi a}.\int e^{fx}\varphi x.x^pdx. \end{aligned}\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{16}\]
\NFolio{I}{54}Supposing that \(fx=kx\), we get
\[\begin{gathered} \sum\beta^{(p)}\int\frac{e^{-ka}da}{(a+\alpha^{(p)})\varphi a}.\int\frac{e^{kx}\varphi x.dx}{x+\alpha^{(p)}}=0\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{17}\]
Setting \(k=0\) gives
\[\begin{gathered} \sum\beta^{(p)}\int\frac{da}{(a+\alpha^{(p)})\varphi a}.\int\frac{\varphi x.dx}{x+\alpha^{(p)}}=0\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{18}\]
Let \(\varphi x=\sqrt{x^2-1}=\sqrt{(x-1)(x+1)}\), for example. We have
\[\beta=\beta'=\frac{1}{2};\quad\alpha=-1,\quad\alpha'=1;\quad x'=1,\quad x''=-1;\quad a'=\infty,\quad a''=-\infty,\]
so
\[\begin{gathered} \int\frac{da}{(a-1)\sqrt{a^2-1}}.\int\frac{dx\sqrt{x^2-1}}{x-1}+\int\frac{da}{(a+1)\sqrt{a^2-1}}.\int\frac{dx\sqrt{x^2-1}}{x+1}=0\\ (x'=1,\quad x''=-1;\quad a'=+\infty,\quad a''=-\infty). \end{gathered}\]
This does indeed hold, for we have
\[\begin{aligned} \int\frac{da}{(a-1)\sqrt{a^2-1}}&=-\sqrt{\frac{a+1}{a-1}}=0\quad(a'=+\infty,\quad a''=-\infty),\\ \int\frac{da}{(a+1)\sqrt{a^2-1}}&=\sqrt{\frac{a-1}{a+1}}=0\quad(a'=+\infty,\quad a''=-\infty). \end{aligned}\]

If we set \(\varphi x=1\) in formula (16), we get
\[\begin{gathered} \sum\sum(p+p'+2)\gamma^{(p+p'+2)}\int e^{-fa}a^{p'}da.\int e^{fx}x^pdx=0\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{19}\]

b) Consider now formula (4). Supposing that \(e^{fx}\varphi x.\psi x=0\), we find after multiplying by \(e^{fa}\varphi a\) that
\[\begin{gathered} \int\frac{e^{fx}\varphi x.dx}{x-a}=e^{fa}\varphi a\sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{\varphi a.\psi a}.\int e^{fx}\varphi x.x^pdx\\ (x=x',\quad x=x'';\quad a=a'), \end{gathered}\tag{20}\]
where
\[e^{fx'}\varphi x'.\psi x'=0,\quad e^{fx''}\varphi x''.\psi x''=0,\quad\frac{e^{-fa'}}{\varphi a'}=0.\]
\NFolio{I}{55}This formula can be stated as a theorem as follows:

“The value of the integral \(\int\frac{e^{fx}\varphi x.dx}{x-a}\), taken between limits at which the quantity \(e^{fx}\varphi x.\psi x\) vanishes, can be expressed by integrals of these forms: \(\int\frac{e^{-fa}a^{p'}da}{\varphi a.\psi a}\), \(\int e^{fx}\varphi x.x^pdx\).”

For indeterminate values of \(x\), on the other hand, this reduction of \(\int\frac{e^{fx}\varphi x.dx}{x-a}\) is impossible.

Setting \(\beta=\beta'=\ldots=\beta^{(n)}=m\) gives the following formula:
\[\begin{gathered} \int\frac{e^{fx}(\psi x)^mdx}{x-a}=e^{fa}(\psi a)^m\sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{(\psi a)^{m+1}}.\int e^{fx}(\psi x)^mx^pdx\\ (x=x',\quad x=x'';\quad a=a'), \end{gathered}\tag{21}\]
where
\[\psi x=(x+\alpha)(x+\alpha')\ldots(x+\alpha^{(n)}).\]
If in addition we suppose that \(fx=0\), we get
\[\begin{gathered} \int\frac{(\psi x)^mdx}{x-a}=(\psi a)^m\sum\sum\varphi(p,p')\int\frac{a^{p'}da}{(\psi a)^{m+1}}.\int(\psi x)^mx^pdx\\ (x=x',\quad x=x'';\quad a=a'). \end{gathered}\tag{22}\]

We therefore have the following theorem, which is only a special case of the preceding one:

“The value of the integral \(\int\frac{(\psi x)^mdx}{x-a}\), taken between limits that satisfy the equation \((\psi x)^{m+1}=0\), can be expressed by integrals of the forms \(\int\frac{a^{p'}da}{(\psi a)^{m+1}}\), \(\int(\psi x)^mx^pdx\), where \(\psi x\) is an integral function of \(x\).”

Setting \(m=-\frac{1}{2}\) gives
\[\begin{gathered} \int\frac{dx}{(x-a)\sqrt{\psi x}}=\frac{1}{2\sqrt{\psi a}}\sum\sum(p-p')k^{(p+p'+2)}\int\frac{a^{p'}da}{\sqrt{\psi a}}.\int\frac{x^pdx}{\sqrt{\psi x}}\\ (x=x',\quad x=x'';\quad a=a'), \end{gathered}\tag{23}\]
from which we get the following theorem:

“The value of the integral \(\int\frac{dx}{(x-a)\sqrt{\psi x}}\), taken between limits that make \NFolio{I}{56}the function \(\psi x\) vanish, can be expressed by integrals of the form \(\int\frac{x^pdx}{\sqrt{\psi x}}\).”

Let \(\psi x=(1-x^2)(1-\alpha x^2)\), for example. We have \(x'=1\), \(x'=-1\), \(x'=\sqrt{\frac{1}{\alpha}}\), \(x'=-\sqrt{\frac{1}{\alpha}}\); \(a'=1\), \(-1\), \(\sqrt{\frac{1}{\alpha}}\), \(-\sqrt{\frac{1}{\alpha}}\), so
\[\begin{gathered} \begin{aligned} &\sqrt{(1-a^2)(1-\alpha a^2)}\int\frac{dx}{(x-a)\sqrt{(1-x^2)(1-\alpha x^2)}}\\ &\quad\quad=\alpha\int\frac{da}{\sqrt{(1-a^2)(1-\alpha a^2)}}.\int\frac{x^2dx}{\sqrt{(1-x^2)(1-\alpha x^2)}}\\ &\quad\quad-\alpha\int\frac{a^2da}{\sqrt{(1-a^2)(1-\alpha a^2)}}.\int\frac{dx}{\sqrt{(1-x^2)(1-\alpha x^2)}} \end{aligned}\\ \left(x=1,\quad x=-1;\quad a=\pm1,\quad\pm\sqrt{\frac{1}{\alpha}}\right)\\ \left(x=1,\quad x=\pm\sqrt{\frac{1}{\alpha}};\quad a=\pm1,\quad\pm\sqrt{\frac{1}{\alpha}}\right)\\ \left(x=-1,\quad x=\pm\sqrt{\frac{1}{\alpha}};\quad a=\pm1,\quad\pm\sqrt{\frac{1}{\alpha}}\right)\\ \left(x=\sqrt{\frac{1}{\alpha}},\quad x=-\sqrt{\frac{1}{\alpha}};\quad a=\pm1,\quad\pm\sqrt{\frac{1}{\alpha}}\right). \end{gathered}\]
If we suppose that \(\psi x=1-x^{2n}\) in formula (22), we find
\[\begin{gathered} \int\frac{(1-x^{2n})^mdx}{x-a}=(1-a^{2n})^m\sum\sum\varphi(p,p')\int(1-x^{2n})^mx^pdx.\int\frac{a^{p'}da}{(1-a^{2n})^{m+1}}\\ (x=1,\quad x=-1,\quad a=1), \end{gathered}\]
where \(m+1\) must be less than one, that is, \(m<0\). We have
\[\varphi(p,p')=\left(p+1+m(p+p'+2)\right)k^{(p+p'+2)}.\]
Since \(k^{(p+p'+2)}=0\) unless \(p+p'+2=2n\), and since \(k^{(2n)}=-1\), we find
\[\varphi(p,p')=-(p+1+2mn).\]
The integral \(\int(1-x^{2n})^mx^pdx\) can be expressed by the function \(\Gamma\). Indeed, we have \NFolio{I}{57}\[\int_{+1}^{-1}(1-x^{2n})^mx^pdx=-\int_0^1(1-x^{2n})^mx^pdx+\int_0^{-1}(1-x^{2n})^mx^pdx.\]
But we have
\[\int_0^{-1}(1-x^{2n})^mx^pdx=(-1)^{p+1}\int_0^1(1-x^{2n})^mx^pdx,\]
as we see by putting \(-x\) in place of \(x\). So
\[\int_{+1}^{-1}(1-x^{2n})^mx^pdx=\left((-1)^{p+1}-1\right)\int_0^1(1-x^{2n})^mx^pdx,\]
that is, we have
\[\begin{aligned} &\int_{+1}^{-1}(1-x^{2n})^mx^{2p}dx=-2\int_0^1(1-x^{2n})^mx^{2p}dx,\\ &\int_{+1}^{-1}(1-x^{2n})^mx^{2p+1}dx=0. \end{aligned}\]
Now we can easily deduce the following equation from a known formula (Legendre, Exercices de calcul intégral, vol. I, \Go{en-f-I-279}{p. 279}):
\[\int_0^1(1-x^{2n})^mx^{2p}dx=\frac{\Gamma(m+1)\Gamma\left(\frac{1+2p}{2n}\right)}{2n\Gamma\left(m+1+\frac{1+2p}{2n}\right)}.\]
We therefore have
\[\int_{+1}^{-1}(1-x^{2n})^mx^{2p}dx=-\frac{\Gamma(m+1)\Gamma\left(\frac{1+2p}{2n}\right)}{n\Gamma\left(m+1+\frac{1+2p}{2n}\right)}.\]
Substituting this value and then writing \(-m\) in place of \(m\) gives
\[\begin{gathered} \int\frac{dx}{(x-a)(1-x^{2n})^m}=\frac{\Gamma(-m+1)}{n(1-a^{2n})^m}\sum(2p+1-2mn)\frac{\Gamma\left(\frac{1+2p}{2n}\right)}{\Gamma\left(-m+1+\frac{1+2p}{2n}\right)}\int\frac{a^{2n-2p-2}da}{(1-a^{2n})^{1-m}}\\ (x=1,\quad x=-1;\quad a=1). \end{gathered}\tag{24}\]
If we set \(m=\frac{1}{2}\), we find
\[\begin{gathered} \int\frac{dx}{(x-a)\sqrt{1-x^{2n}}}=\frac{\Gamma(\frac{1}{2})}{n\sqrt{1-a^{2n}}}\sum(2p+1-n)\frac{\Gamma\left(\frac{1+2p}{2n}\right)}{\Gamma\left(\frac{1}{2}+\frac{1+2p}{2n}\right)}\int\frac{a^{2n-2p-2}da}{\sqrt{1-a^{2n}}}\\ (x=1,\quad x=-1;\quad a=1,\quad a=a). \end{gathered}\]
\NFolio{I}{58}For example, if \(n=3\), we find
\[\begin{gathered} \int\frac{dx}{(x-a)\sqrt{1-x^6}}=-\frac{2}{3}\frac{\Gamma(\frac{1}{2})\Gamma(\frac{1}{6})}{\Gamma(\frac{2}{3})\sqrt{1-a^6}}\int\frac{a^4da}{\sqrt{1-a^6}}+\frac{2}{3}\frac{\Gamma(\frac{1}{2})\Gamma(\frac{5}{6})}{\Gamma(\frac{4}{3})\sqrt{1-a^6}}\int\frac{da}{\sqrt{1-a^6}}\\ (x=1,\quad x=-1;\quad a=1). \end{gathered}\]
Now \(\Gamma(\frac{1}{2})=\sqrt{\pi}\). Substituting this value gives
\[\begin{gathered} \int\frac{dx}{(x-a)\sqrt{1-x^6}}=-\frac{2}{3}\frac{\sqrt{\pi}}{\sqrt{1-a^6}}\frac{\Gamma(\frac{1}{6})}{\Gamma(\frac{2}{3})}\int\frac{a^4da}{\sqrt{1-a^6}}+\frac{2}{3}\frac{\sqrt{\pi}}{\sqrt{1-a^6}}\frac{\Gamma(\frac{5}{6})}{\Gamma(\frac{4}{3})}\int\frac{da}{\sqrt{1-a^6}}\\ (x=1,\quad x=-1;\quad a=1). \end{gathered}\]

In what precedes we supposed that \(e^{fx}\varphi x.\psi x=0\). Suppose now that we have \(\frac{e^{-fa}}{\varphi a}=0\) at the same time, and denote by \(a''\) a value of \(a\) that satisfies this condition. Equation (4) then becomes
\[\begin{gathered} \sum\sum\varphi(p,p')\int\frac{e^{-fa}a^{p'}da}{\varphi a.\psi a}.\int e^{fx}\varphi x.x^pdx=0\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{25}\]
If \(fx=0\), we have
\[\begin{gathered} \sum\sum\varphi(p,p')\int\frac{a^{p'}da}{\varphi a.\psi a}.\int\varphi x.x^pdx=0\\ (x=x',\quad x=x'';\quad a=a',\quad a=a''). \end{gathered}\tag{26}\]

Suppose that \(\beta\), \(\beta'\), \(\beta''\ldots\) are negative but that their absolute values are less than one. We have \(\varphi x.\psi x=0\) at \(x=-\alpha^{(p)}\), and \(\frac{1}{\varphi a}=0\) at \(a=-\alpha^{(q)}\). This gives the following formula:
\[\begin{gathered} \sum\sum\varphi(p,p')\int\frac{a^{p'}da}{\psi a}.\int\frac{x^pdx}{\varphi x}=0\\ (x=-\alpha^{(p)},\quad x=-\alpha^{(p')};\quad a=-\alpha^{(q)},\quad a=-\alpha^{(q')}), \end{gathered}\tag{27}\]
where we have set
\[\begin{aligned} \varphi x&=(x+\alpha)^\beta(x+\alpha')^{\beta'}(x+\alpha'')^{\beta''}\ldots\\ \psi a&=(a+\alpha)^{1-\beta}(a+\alpha')^{1-\beta'}(a+\alpha'')^{1-\beta''}\ldots, \end{aligned}\]
with \(\beta\), \(\beta'\), \(\beta''\ldots\) positive and less than one. \NFolio{I}{59}Setting \(\beta=\beta'=\beta''=\cdots=\frac{1}{2}\) gives
\[\begin{gathered} \sum\sum(p-p')k^{(p+p'+2)}\int\frac{a^{p'}da}{\sqrt{\varphi a}}.\int\frac{x^pdx}{\sqrt{\varphi x}}=0\\ (x=-\alpha^{(p)},\quad x=-\alpha^{(p')};\quad a=-\alpha^{(q)},\quad a=-\alpha^{(q')}). \end{gathered}\tag{28}\]
In this formula we have
\[\varphi x=(x+\alpha)(x+\alpha')(x+\alpha'')\cdots=k+k'x+k''x^2+\cdots.\]

For example, if we set \(\varphi x=(1-x)(1+x)(1-cx)(1+cx)\), we have \(\alpha=1\), \(\alpha'=-1\), \(\alpha''=\frac{1}{c}\), \(\alpha'''=-\frac{1}{c}\), so
\[\begin{gathered} \int\frac{da}{\sqrt{(1-a^2)(1-c^2a^2)}}.\int\frac{x^2dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\int\frac{a^2da}{\sqrt{(1-a^2)(1-c^2a^2)}}.\int\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\\ \begin{array}{ll} (x=1,\quad x=-1;\quad a=1,\quad a=-1)&\text{(1)}\\ \left(x=1,\quad x=-1;\quad a=1,\quad a=\frac{1}{c}\right)&\text{(2)}\\ \left(x=1,\quad x=-1;\quad a=1,\quad a=-\frac{1}{c}\right)&\text{(3)}\\ \left(x=1,\quad x=-1;\quad a=\frac{1}{c},\quad a=-\frac{1}{c}\right)&\text{(4)}\\ \left(x=1,\quad x=\frac{1}{c};\quad a=1,\quad a=\frac{1}{c}\right)&\text{(5)}\\ \left(x=1,\quad x=\frac{1}{c};\quad a=1,\quad a=-\frac{1}{c}\right)&\text{(6)}\\ \left(x=1,\quad x=\frac{1}{c};\quad a=\frac{1}{c},\quad a=-\frac{1}{c}\right)&\text{(7)}\\ \left(x=\frac{1}{c},\quad x=-\frac{1}{c};\quad a=\frac{1}{c},\quad a=-\frac{1}{c}\right)&\text{(8)}.\end{array} \end{gathered}\]
Denote by \(Fx\) the value of the integral \(\int\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\) taken from \(x=0\), and by \(Ex\) that of \(\int\frac{x^2dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\) taken from \(x=0\). We have
\[\begin{aligned} \int_\alpha^{\alpha'}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}&=F\alpha'-F\alpha,\\ \int_\alpha^{\alpha'}\frac{x^2dx}{\sqrt{(1-x^2)(1-c^2x^2)}}&=E\alpha'-E\alpha. \end{aligned}\]
\NFolio{I}{60}Substituting these values gives the following formula:
\[F(1)E\left(\frac{1}{c}\right)=E(1)F\left(\frac{1}{c}\right).\]
We get no other relations, whatever set of limits we use, apart from the sets that give identities, namely the 1st, the 5th, and the 8th.

If in general we denote by \(F(p,x)\) the value of the integral \(\int\frac{x^pdx}{\sqrt{\varphi x}}\) taken from an arbitrary lower limit, we have
\[\int_\alpha^{\alpha'}\frac{x^pdx}{\sqrt{\varphi x}}=F(p,\alpha')-F(p,\alpha).\]
Substituting this value into formula (28) gives the following:
\[\begin{aligned} &\sum\sum(p-p')k^{(p+p'+2)}F(p,\alpha)F(p',\alpha')+\sum\sum(p-p')k^{(p+p'+2)}F(p,\alpha'')F(p',\alpha''')\\ &=\sum\sum(p-p')k^{(p+p'+2)}F(p,\alpha)F(p',\alpha''')+\sum\sum(p-p')k^{(p+p'+2)}F(p,\alpha'')F(p',\alpha'). \end{aligned}\tag{29}\]
From this formula we can deduce many others that are more special by supposing that \(\varphi x\) is even or odd, but to keep from going on too long I will pass over them.

We must remember that \(\alpha\), \(\alpha'\), \(\alpha''\), \(\alpha'''\) can denote any roots of the equation \(\varphi x=0\). We can also suppose that \(\alpha=\alpha'\), \(\alpha''=\alpha'''\).

\PaperStart{I-6}{2}{I, VI. Functions of two variable quantities}{1}
\NFolio{I}{61}\PaperNo{VI.}
\PaperTitle{Investigation of the functions $f(x,y)$ of two independent variable quantities $x$ and $y$ which have the property that $f(z,f(x,y))$ is a symmetric function of $z$, $x$ and $y$}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. I, Berlin 1826.}
\ShortRule
If, for example, we denote the functions \(x+y\) and \(xy\) by \(f(x,y)\), we have \(f(z,f(x,y))=z+f(x,y)=z+x+y\) for the first and \(f(z,f(x,y))=zf(x,y)=zxy\) for the second. So in both cases the function \(f(x,y)\) has the remarkable property that \(f(z,f(x,y))\) is a symmetric function of the three independent variables \(z\), \(x\), and \(y\). In this memoir I will look for the general form of the functions with this property.

Here is the fundamental equation:
\[f(z,f(x,y))=\text{a symmetric function of } x, y \text{ and } z.\tag{1}\]

A symmetric function remains the same however we interchange the variable quantities on which it depends. We therefore have the following equations:
\[\begin{aligned} f(z,f(x,y))&=f(z,f(y,x)),\\ f(z,f(x,y))&=f(x,f(z,y)),\\ f(z,f(x,y))&=f(x,f(y,z)),\\ f(z,f(x,y))&=f(y,f(x,z)),\\ f(z,f(x,y))&=f(y,f(z,x)). \end{aligned}\tag{2}\]
\NFolio{I}{62}The first equation cannot hold unless we have
\[f(x,y)=f(y,x),\]
that is, unless \(f(x,y)\) is a symmetric function of \(x\) and \(y\). For this reason equations (2) reduce to the following two:
\[\begin{aligned} f(z,f(x,y))&=f(x,f(y,z)),\\ f(z,f(x,y))&=f(y,f(z,x)). \end{aligned}\tag{3}\]
For brevity, let \(f(x,y)=r\), \(f(y,z)=v\), \(f(z,x)=s\). We have
\[f(z,r)=f(x,v)=f(y,s).\tag{4}\]
Differentiating in succession with respect to \(x\), \(y\), \(z\) gives
\[\begin{aligned} f'r\frac{dr}{dx}&=f's\frac{ds}{dx},\\ f'v\frac{dv}{dy}&=f'r\frac{dr}{dy},\\ f's\frac{ds}{dz}&=f'v\frac{dv}{dz}. \end{aligned}\]
If we multiply these equations side by side and divide the products by \(f'r.f'v.f's\), we get the equation
\[\frac{dr}{dx}\frac{dv}{dy}\frac{ds}{dz}=\frac{dr}{dy}\frac{dv}{dz}\frac{ds}{dx},\tag{5}\]
or
\[\frac{dr}{dx}\frac{\frac{dv}{dy}}{\frac{dv}{dz}}=\frac{dr}{dy}\frac{\frac{ds}{dx}}{\frac{ds}{dz}}.\]
If we hold \(z\) fixed, \(\frac{dv}{dy}:\frac{dv}{dz}\) reduces to a function of \(y\) alone. Let \(\varphi y\) be this function. At the same time we have \(\frac{ds}{dx}:\frac{ds}{dz}=\varphi x\), for \(s\) is the same function of \(z\) and \(x\) as \(v\) is of \(z\) and \(y\). So
\[\frac{dr}{dx}\varphi y=\frac{dr}{dy}\varphi x.\tag{6}\]
From this, by integrating, we find the general value of \(r\),
\[r=\psi(\int\varphi x.dx+\int\varphi y.dy),\]
\NFolio{I}{63}where \(\psi\) is an arbitrary function. Writing for brevity \(\varphi x\) in place of \(\int\varphi xdx\) and \(\varphi y\) in place of \(\int\varphi ydy\), we have
\[r=\psi(\varphi x+\varphi y),\quad\text{or}\quad f(x,y)=\psi(\varphi x+\varphi y).\tag{7}\]
This, then, is the form the function we seek must have. But it cannot satisfy equation (4) in its full generality. Indeed, equation (5), which gives the form of the function \(f(x,y)\), is much more general than equation (4), which it must satisfy. We must therefore find what restrictions the general equation is subject to. We have
\[f(z,r)=\psi(\varphi z+\varphi r).\]
Now \(r=\psi(\varphi x+\varphi y)\), so
\[f(z,r)=\psi(\varphi z+\varphi\psi(\varphi x+\varphi y)).\]
This expression must be symmetric in \(x\), \(y\), and \(z\). So
\[\varphi z+\varphi\psi(\varphi x+\varphi y)=\varphi x+\varphi\psi(\varphi y+\varphi z).\]
Let \(\varphi z=0\) and \(\varphi y=0\). We have
\[\varphi\psi\varphi x=\varphi x+\varphi\psi(0)=\varphi x+c,\]
so, setting \(\varphi x=p\),
\[\varphi\psi p=p+c.\]
If we now denote by \(\varphi_1\) the inverse of the function denoted by \(\varphi\), so that
\[\varphi\varphi_1x=x,\]
we find
\[\psi p=\varphi_1(p+c).\]

The general form of the function \(f(x,y)\) we seek is therefore
\[f(x,y)=\varphi_1(c+\varphi x+\varphi y),\]
and this function does indeed have the required property. From this we get
\[\varphi f(x,y)=c+\varphi x+\varphi y\]
or, putting \(\psi x-c\) in place of \(\varphi x\) and consequently \(\psi y-c\) in place of \(\varphi y\) and \(\psi f(x,y)-c\) in place of \(\varphi f(x,y)\),
\[\psi f(x,y)=\psi x+\psi y.\]
\NFolio{I}{64}This gives the following theorem:

\emph{When a function \(f(x,y)\) of two independent variable quantities \(x\) and \(y\) has the property that \(f(z,f(x,y))\) is a symmetric function of \(x\), \(y\), and \(z\), there will always be a function \(\psi\) for which we have}
\[\psi f(x,y)=\psi x+\psi y.\]

Given the function \(f(x,y)\), we can easily find the function \(\psi x\). Indeed, differentiating the equation above with respect to \(x\) and with respect to \(y\), and setting \(f(x,y)=r\) for brevity, gives
\[\begin{aligned} \psi'r\frac{dr}{dx}&=\psi'x,\\ \psi'r\frac{dr}{dy}&=\psi'y. \end{aligned}\]
So, eliminating \(\psi'r\), we get
\[\frac{dr}{dy}\psi'x=\frac{dr}{dx}\psi'y,\]
and hence
\[\psi'x=\psi'y\frac{\frac{dr}{dx}}{\frac{dr}{dy}}.\]
Multiplying by \(dx\) and integrating, we have
\[\psi x=\psi'y\int\frac{\frac{dr}{dx}}{\frac{dr}{dy}}dx.\]

Let, for example,
\[r=f(x,y)=xy.\]
There is a function \(\psi\) for which
\[\psi(xy)=\psi x+\psi y.\]
Since \(r=xy\), we have \(\frac{dr}{dx}=y\), \(\frac{dr}{dy}=x\), so
\[\psi x=\psi'y\int\frac{y}{x}dx=y\psi'y.\log cx,\]
or, since \(y\) is held constant,
\[\psi x=a\log cx.\]
\NFolio{I}{65}This gives \(\psi y=a\log cy\), \(\psi(xy)=a\log cxy\). So we must have
\[a\log cxy=a\log cx+a\log cy,\]
which does indeed hold for \(c=1\).

By a procedure like the preceding one we can in general find functions of two variable quantities that satisfy given equations in three variables. Indeed, by differentiating successively with respect to the different variable quantities, we find equations from which we can eliminate as many unknown functions as we wish, until we reach an equation that contains only one unknown function. This will be a partial differential equation in two independent variables. The expression it gives will therefore contain a certain number of arbitrary functions of a single variable quantity. When the unknown functions found in this way are substituted into the given equation, we get an equation between several functions of a single variable quantity. To find these functions, we must differentiate again, and so we arrive at ordinary differential equations from which we find the functions, which are no longer arbitrary. In this way we find the form of all the unknown functions, unless it is impossible to satisfy the given equation.

\PaperStart{I-7}{2}{I, VII. The impossibility of the algebraic solution (1826)}{1}
\NFolio{I}{66}\PaperNo{VII.}
\PaperTitle{Proof that the general equations beyond the fourth degree cannot be solved algebraically}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 1, Berlin 1826.}
\ShortRule
The general equations can be solved, as we know, up to the fourth degree, but equations of higher degree only in particular cases, and, if I am not mistaken, nobody has yet given a satisfactory answer to the question: “Is it possible to solve equations beyond the fourth degree in general?” The aim of this memoir is to answer that question.

To solve an equation algebraically means nothing more than to express its roots as algebraic functions of its coefficients. We must therefore first consider the general form of algebraic functions and then see whether we can satisfy the given equation by putting the expression for an algebraic function in place of the unknown.

\Head{\SecMark{I-7-s7}{§ I. On the general form of algebraic functions.}§ I.}
\Head{\emph{On the general form of algebraic functions.}}
Let \(x'\), \(x''\), \(x'''\ldots\) be a finite number of arbitrary quantities. We say that \(v\) is an \emph{algebraic} function of these quantities if it is possible to express \(v\) in terms of \(x'\), \(x''\), \(x'''\ldots\) by the following operations: 1) addition; 2) multiplication of quantities, whether or not they depend on \(x'\), \(x''\), \(x'''\ldots\); 3) division; 4) extraction of roots with prime indices. Among these operations \NFolio{I}{67}we have not counted subtraction, raising to integer powers, or extracting roots of composite degrees, since they are obviously included in the four operations mentioned.

When the function \(v\) can be formed by the first three operations above, it is called \emph{algebraic and rational}, or simply \emph{rational}; and if only the first two operations are needed, it is called \emph{algebraic, rational, and integral}, or simply \emph{integral}.

Let \(f(x',x'',x'''\ldots)\) be any function that can be expressed as the sum of a finite number of terms of the form
\[Ax'^{m_1}x''^{m_2}\ldots,\]
where \(A\) is a quantity independent of \(x'\), \(x''\) etc., and where \(m_1\), \(m_2\) etc. denote positive integers. It is clear that the first two operations above are particular cases of the operation denoted by \(f(x',x'',x'''\ldots)\). So by their definition we can regard integral functions as resulting from a limited number of repetitions of this operation. If \(v'\), \(v''\), \(v'''\) etc. denote several functions of the quantities \(x'\), \(x''\), \(x'''\ldots\) of the same form as \(f(x',x''\ldots)\), the function \(f(v',v''\ldots)\) is obviously of the same form as \(f(x',x''\ldots)\). Now \(f(v',v''\ldots)\) is the general expression for the functions that result when the operation \(f(x',x''\ldots)\) is repeated twice. So we always find the same result, no matter how often we repeat this operation. It follows that every integral function of several quantities \(x'\), \(x''\ldots\) can be expressed as a sum of several terms of the form \(Ax'^{m_1}x''^{m_2}\ldots\).

Let us now consider rational functions. When \(f(x',x''\ldots)\) and \(\varphi(x',x''\ldots)\) are two integral functions, it is obvious that the first three operations are particular cases of the operation denoted by
\[\frac{f(x',x''\ldots)}{\varphi(x',x''\ldots)}.\]
So we can regard a rational function as the result of repeating this operation. If we denote by \(v'\), \(v''\), \(v'''\) etc. several functions of the form \(\frac{f(x',x''\ldots)}{\varphi(x',x''\ldots)}\), we easily see that the function \(\frac{f(v',v''\ldots)}{\varphi(v',v''\ldots)}\) can be reduced to the same form. It follows that every rational function of several quantities \(x'\), \(x''\ldots\) can always be reduced to the form
\[\frac{f(x',x''\ldots)}{\varphi(x',x''\ldots)},\]
where the numerator and denominator are integral functions.

\NFolio{I}{68}Finally, we will look for the general form of algebraic functions. Let \(f(x',x''\ldots)\) denote any rational function. It is clear that every algebraic function can be formed by combining the operation denoted by \(f(x',x''\ldots)\) with the operation \(\sqrt[m]{r}\), where \(m\) is a prime number. So if \(p'\), \(p''\ldots\) are rational functions of \(x'\), \(x''\ldots\), then
\[p_1=f(x',x''\ldots\sqrt[n']{p'},\sqrt[n'']{p''}\ldots)\]
is the general form of algebraic functions of \(x'\), \(x''\ldots\) in which the operation expressed by \(\sqrt[m]{r}\) is applied only to rational functions. Functions of the form \(p_1\) will be called algebraic functions \emph{of the first order}. If \(p_1'\), \(p_1''\ldots\) denote several quantities of the form \(p_1\), the expression
\[p_2=f(x',x''\ldots\sqrt[n']{p'},\sqrt[n'']{p''}\ldots\sqrt[n_1']{p_1'},\sqrt[n_1'']{p_1''}\ldots)\]
is the general form of algebraic functions of \(x'\), \(x''\ldots\) in which the operation \(\sqrt[m]{r}\) is applied only to rational functions and algebraic functions of the first order. Functions of the form \(p_2\) will be called algebraic functions \emph{of the second order}. In the same way, the expression
\[p_3=f(x',x''\ldots\sqrt[n']{p'},\sqrt[n'']{p''}\ldots\sqrt[n_1']{p_1'},\sqrt[n_1'']{p_1''},\ldots\sqrt[n_2']{p_2'},\sqrt[n_2'']{p_2''}\ldots),\]
in which \(p_2'\), \(p_2''\ldots\) are functions of the second order, is the general form of algebraic functions of \(x'\), \(x''\ldots\) in which the operation \(\sqrt[m]{r}\) is applied only to rational functions and algebraic functions of the first and second orders.

Continuing in this way, we get algebraic functions of the third, fourth, \(\ldots\), up to the \(\mu\)th order, and it is clear that the expression for functions of the \(\mu\)th order is the \emph{general} expression for algebraic functions.

So if \(\mu\) denotes the order of any algebraic function and \(v\) the function itself, we have
\[v=f(r',r''\ldots\sqrt[n']{p'},\sqrt[n'']{p''}\ldots),\]
\NFolio{I}{69}where \(p'\), \(p''\ldots\) are functions of order \(\mu-1\); \(r'\), \(r''\ldots\) are functions of order \(\mu-1\) or of lower orders; and \(n'\), \(n''\ldots\) are prime numbers. As before, \(f\) denotes a rational function of the quantities within the parentheses.

We can obviously suppose that none of the quantities \(\sqrt[n']{p'}\), \(\sqrt[n'']{p''}\ldots\) can be expressed as a rational function of the others and of the quantities \(r'\), \(r''\ldots\); for otherwise the function \(v\) would have this simpler form,
\[v=f(r',r''\ldots\sqrt[n']{p'},\sqrt[n'']{p''}\ldots),\]
in which the number of quantities \(\sqrt[n']{p'}\), \(\sqrt[n'']{p''}\ldots\) would be reduced by at least one. Reducing the expression for \(v\) as far as possible in this way, we would arrive either at an irreducible expression or at an expression of the form
\[v=f(r',r'',r'''\ldots);\]
but this function would be only of order \(\mu-1\), whereas \(v\) must be of the \(\mu\)th order, which is a contradiction.

If the number of quantities \(\sqrt[n']{p'}\), \(\sqrt[n'']{p''}\ldots\) in the expression for \(v\) is equal to \(m\), we say that the function \(v\) is of the \(\mu\)th \emph{order} and of the \(m\)th \emph{degree}. So we see that a function of order \(\mu\) and degree \(0\) is the same thing as a function of order \(\mu-1\), and that a function of order \(0\) is the same thing as a rational function.

It follows that we can set
\[v=f(r',r''\ldots\sqrt[n]{p}),\]
where \(p\) is a function of order \(\mu-1\), but \(r'\), \(r''\ldots\) are functions of the \(\mu\)th order and of degree at most \(m-1\), and that we can always suppose it is impossible to express \(\sqrt[n]{p}\) as a rational function of these quantities.

In what precedes we saw that a rational function of several quantities can always be reduced to the form
\[\frac{s}{t},\]
where \(s\) and \(t\) are integral functions of the same variable quantities. We \NFolio{I}{70}conclude from this that \(v\) can always be expressed as follows:
\[v=\frac{\varphi(r',r''\ldots\sqrt[n]{p})}{\tau(r',r''\ldots\sqrt[n]{p})},\]
where \(\varphi\) and \(\tau\) denote integral functions of the quantities \(r'\), \(r''\ldots\) and \(\sqrt[n]{p}\). By what we found above, any integral function of several quantities \(s\), \(r'\), \(r''\ldots\) can be expressed in the form
\[t_0+t_1s+t_2s^2+\cdots+t_ms^m,\]
with \(t_0\), \(t_1\ldots t_m\) integral functions of \(r'\), \(r''\), \(r'''\ldots\) not involving \(s\). So we can set
\[v=\frac{t_0+t_1p^{\frac{1}{n}}+t_2p^{\frac{2}{n}}+\cdots+t_mp^{\frac{m}{n}}}{v_0+v_1p^{\frac{1}{n}}+v_2p^{\frac{2}{n}}+\cdots+v_{m'}p^{\frac{m'}{n}}}=\frac{T}{V},\]
where \(t_0\), \(t_1\ldots t_m\) and \(v_0\), \(v_1\ldots v_{m'}\) are integral functions of \(r'\), \(r''\), \(r'''\) etc.

Let \(V_1\), \(V_2\ldots V_{n-1}\) be the \(n-1\) values of \(V\) found by putting \(\alpha p^{\frac{1}{n}}\), \(\alpha^2p^{\frac{1}{n}}\), \(\alpha^3p^{\frac{1}{n}}\ldots\alpha^{n-1}p^{\frac{1}{n}}\) in succession in place of \(p^{\frac{1}{n}}\), where \(\alpha\) is a root other than unity of the equation \(\alpha^n-1=0\). Multiplying the numerator and denominator of \(\frac{T}{V}\) by \(V_1V_2V_3\ldots V_{n-1}\), we find
\[v=\frac{TV_1V_2\ldots V_{n-1}}{VV_1V_2\ldots V_{n-1}}.\]
The product \(VV_1\ldots V_{n-1}\) can, as we know, be expressed as an integral function of \(p\) and of the quantities \(r'\), \(r''\ldots\), and the product \(TV_1\ldots V_{n-1}\) is, as we can see, an integral function of \(\sqrt[n]{p}\) and of \(r'\), \(r''\ldots\). If we suppose this product equal to
\[s_0+s_1p^{\frac{1}{n}}+s_2p^{\frac{2}{n}}+\cdots+s_kp^{\frac{k}{n}},\]
we find
\[v=\frac{s_0+s_1p^{\frac{1}{n}}+s_2p^{\frac{2}{n}}+\cdots+s_kp^{\frac{k}{n}}}{m},\]
or, writing \(q_0\), \(q_1\), \(q_2\ldots\) in place of \(\frac{s_0}{m}\), \(\frac{s_1}{m}\), \(\frac{s_2}{m}\) etc., \NFolio{I}{71}\[v=q_0+q_1p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_kp^{\frac{k}{n}},\]
where \(q_0\), \(q_1\ldots q_k\) are rational functions of the quantities \(p\), \(r'\), \(r''\ldots\) etc.

Let \(\mu\) be any integer. We can always set
\[\mu=an+\alpha,\]
with \(a\) and \(\alpha\) integers and \(\alpha<n\). It follows that
\[p^{\frac{\mu}{n}}=p^{\frac{an+\alpha}{n}}=p^ap^{\frac{\alpha}{n}}.\]
So if we put this expression in place of \(p^{\frac{\mu}{n}}\) in the expression for \(v\), we get
\[v=q_0+q_1p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}},\]
with \(q_0\), \(q_1\), \(q_2\) still rational functions of \(p\), \(r'\), \(r''\ldots\), and consequently functions of the \(\mu\)th order and of degree at most \(m-1\), such that it is impossible to express \(p^{\frac{1}{n}}\) rationally in terms of these quantities.

In the expression for \(v\) above, we can always make \(q_1=1\). For if \(q_1\) is not zero, setting \(p_1=pq_1^n\) gives
\[p=\frac{p_1}{q_1^n},\quad p^{\frac{1}{n}}=\frac{p_1^{\frac{1}{n}}}{q_1},\]
and so
\[v=q_0+p_1^{\frac{1}{n}}+\frac{q_2}{q_1^2}p_1^{\frac{2}{n}}+\cdots+\frac{q_{n-1}}{q_1^{n-1}}p_1^{\frac{n-1}{n}},\]
an expression of the same form as before, except that \(q_1=1\). If \(q_1=0\), let \(q_\mu\) be one of the quantities \(q_1\), \(q_2\ldots q_{n-1}\) that is not zero, and let \(q_\mu^np^\mu=p_1\). It follows that \(q_\mu^\alpha p^{\frac{\alpha\mu}{n}}=p_1^{\frac{\alpha}{n}}\). So if we take two integers \(\alpha\) and \(\beta\) that satisfy the equation \(\alpha\mu-\beta n=\mu'\), where \(\mu'\) is an integer, we have
\[q_\mu^\alpha p^{\frac{\beta n+\mu'}{n}}=p_1^{\frac{\alpha}{n}}\quad\text{and}\quad p^{\frac{\mu'}{n}}=q_\mu^{-\alpha}p^{-\beta}p_1^{\frac{\alpha}{n}}.\]
From this, and noting that \(q_\mu p^{\frac{\mu}{n}}=p_1^{\frac{1}{n}}\), we see that \(v\) has the form
\[v=q_0+p_1^{\frac{1}{n}}+q_2p_1^{\frac{2}{n}}+\cdots+q_{n-1}p_1^{\frac{n-1}{n}}.\]

\NFolio{I}{72}From all that precedes we conclude: If \(v\) is an algebraic function of order \(\mu\) and degree \(m\), we can always set
\[v=q_0+p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+q_3p^{\frac{3}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}},\]
with \(n\) a prime number, \(q_0\), \(q_2\ldots q_{n-1}\) algebraic functions of order \(\mu\) and of degree at most \(m-1\), and \(p\) an algebraic function of order \(\mu-1\) such that \(p^{\frac{1}{n}}\) cannot be expressed rationally in terms of \(q_0\), \(q_1\ldots q_{n-1}\).

\Head{\SecMark{I-7-s24}{§ II. Properties of algebraic functions that satisfy a given equation.}§ II.}
\Head{\emph{Properties of algebraic functions that satisfy a given equation.}}
Let
\[c_0+c_1y+c_2y^2+\cdots+c_{r-1}y^{r-1}+y^r=0\tag{1}\]
be any equation of degree \(r\), where \(c_0\), \(c_1\ldots\) are rational functions of \(x'\), \(x''\ldots\), and \(x'\), \(x''\ldots\) are arbitrary independent quantities. Suppose that we can satisfy this equation by putting an algebraic function of \(x'\), \(x''\ldots\) in place of \(y\). Let
\[y=q_0+p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}}\tag{2}\]
be that function. Substituting this expression for \(y\) in the given equation, we get, by what precedes, an expression of the form
\[r_0+r_1p^{\frac{1}{n}}+r_2p^{\frac{2}{n}}+\cdots+r_{n-1}p^{\frac{n-1}{n}}=0,\tag{3}\]
where \(r_0\), \(r_1\), \(r_2\ldots r_{n-1}\) are rational functions of the quantities \(p\), \(q_0\), \(q_1\ldots q_{n-1}\).

Now I say that equation (3) cannot hold unless we have, separately,
\[r_0=0,\quad r_1=0\ldots r_{n-1}=0.\]
For otherwise, setting \(p^{\frac{1}{n}}=z\), we would have the two equations
\[z^n-p=0\]
and
\[r_0+r_1z+r_2z^2+\cdots+r_{n-1}z^{n-1}=0,\]
\NFolio{I}{73}which would have one or more \emph{common roots}. Let \(k\) be the number of these roots. As we know, we can find an equation whose roots are the \(k\) roots just mentioned and whose coefficients are rational functions of \(p\), \(r_0\), \(r_1\ldots r_{n-1}\). Let
\[s_0+s_1z+s_2z^2+\cdots+s_{k-1}z^{k-1}+z^k=0\]
be that equation, and let
\[t_0+t_1z+t_2z^2+\cdots+t_{\mu-1}z^{\mu-1}+z^\mu\]
be a factor of its left-hand side, with \(t_0\), \(t_1\) etc. rational functions of \(p\), \(r_0\), \(r_1\ldots r_{n-1}\). We likewise have
\[t_0+t_1z+t_2z^2+\cdots+t_{\mu-1}z^{\mu-1}+z^\mu=0,\]
and it is clear that we can suppose it is impossible to find an equation of the same form of lower degree. This equation has its \(\mu\) roots in common with the equation \(z^n-p=0\). Now all the roots of the equation \(z^n-p=0\) are of the form \(\alpha z\), where \(\alpha\) is any root of unity. So, noting that \(\mu\) cannot be less than \(2\), since it is impossible to express \(z\) as a rational function of the quantities \(p\), \(r_0\), \(r_1\ldots r_{n-1}\), we see that two equations of the form
\[t_0+t_1z+t_2z^2+\cdots+t_{\mu-1}z^{\mu-1}+z^\mu=0\]
and
\[t_0+\alpha t_1z+\alpha^2t_2z^2+\cdots+\alpha^{\mu-1}t_{\mu-1}z^{\mu-1}+\alpha^\mu z^\mu=0\]
must hold. Eliminating \(z^\mu\) from these equations gives
\[t_0(1-\alpha^\mu)+t_1(\alpha-\alpha^\mu)z+\cdots+t_{\mu-1}(\alpha^{\mu-1}-\alpha^\mu)z^{\mu-1}=0.\]
But since this equation is of degree \(\mu-1\) and the equation
\[z^\mu+t_{\mu-1}z^{\mu-1}+\cdots=0\]
is irreducible, so that \(t_0\) cannot be zero, we must have \(\alpha^\mu-1=0\), which does not hold. So we must have
\[r_0=0,\quad r_1=0\ldots r_{n-1}=0.\]

Now since these equations hold, it is clear that the given equation is satisfied by all the values of \(y\) we get by giving \(p^{\frac{1}{n}}\) all the values \(\alpha p^{\frac{1}{n}}\), \(\alpha^2p^{\frac{1}{n}}\ldots\alpha^{n-1}p^{\frac{1}{n}}\). It is easy to see that all \NFolio{I}{74}these values of \(y\) are different from one another; for otherwise we would have an equation of the same form as (3), but such an equation leads, as we have just seen, to contradictions.

So denoting \(n\) different roots of equation (1) by \(y_1\), \(y_2\ldots y_n\), we have
\[\begin{aligned} y_1&=q_0+p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}},\\ y_2&=q_0+\alpha p^{\frac{1}{n}}+\alpha^2q_2p^{\frac{2}{n}}+\cdots+\alpha^{n-1}q_{n-1}p^{\frac{n-1}{n}},\\ &\Dots\\ y_n&=q_0+\alpha^{n-1}p^{\frac{1}{n}}+\alpha^{n-2}q_2p^{\frac{2}{n}}+\cdots+\alpha q_{n-1}p^{\frac{n-1}{n}}. \end{aligned}\]
From these \(n\) equations we get without difficulty
\[\begin{aligned} q_0&=\frac{1}{n}(y_1+y_2+y_3+\cdots+y_n),\\ p^{\frac{1}{n}}&=\frac{1}{n}(y_1+\alpha^{n-1}y_2+\alpha^{n-2}y_3+\cdots+\alpha y_n),\\ q_2p^{\frac{2}{n}}&=\frac{1}{n}(y_1+\alpha^{n-2}y_2+\alpha^{n-4}y_3+\cdots+\alpha^2y_n),\\ &\Dots\\ q_{n-1}p^{\frac{n-1}{n}}&=\frac{1}{n}(y_1+\alpha y_2+\alpha^2y_3+\cdots+\alpha^{n-1}y_n). \end{aligned}\]

This shows that all the quantities \(p^{\frac{1}{n}}\), \(q_0\), \(q_2\ldots q_{n-1}\) are rational functions of the roots of the given equation. For we have
\[q_\mu=n^{\mu-1}\frac{y_1+\alpha^{-\mu}y_2+\alpha^{-2\mu}y_3+\cdots+\alpha^{-(n-1)\mu}y_n}{(y_1+\alpha^{-1}y_2+\alpha^{-2}y_3+\cdots+\alpha^{-(n-1)}y_n)^\mu}.\]

Let us now consider the general equation of degree \(m\),
\[0=a+a_1x+a_2x^2+\cdots+a_{m-1}x^{m-1}+x^m,\]
and suppose it is algebraically solvable. Let
\[x=s_0+v^{\frac{1}{n}}+s_2v^{\frac{2}{n}}+\cdots+s_{n-1}v^{\frac{n-1}{n}};\]
by what precedes, the quantities \(v\), \(s_0\), \(s_2\) etc. can be expressed rationally in terms of \(x_1\), \(x_2\ldots x_m\), where \(x_1\), \(x_2\ldots x_m\) denote the roots of the given equation.

\NFolio{I}{75}Consider any one of the quantities \(v\), \(s_0\), \(s_2\) etc., for example \(v\). If we denote by \(v_1\), \(v_2\ldots v_{n'}\) the different values of \(v\) found by interchanging the roots \(x_1\), \(x_2\ldots x_m\) in every possible way, we can form an equation of degree \(n'\) whose coefficients are rational functions of \(a\), \(a_1\ldots a_{m-1}\) and whose roots are the quantities \(v_1\), \(v_2\ldots v_{n'}\), which are rational functions of the quantities \(x_1\), \(x_2\ldots x_m\).

So if we set
\[v=t_0+u^{\frac{1}{\nu}}+t_2u^{\frac{2}{\nu}}+\cdots+t_{\nu-1}u^{\frac{\nu-1}{\nu}},\]
all the quantities \(u^{\frac{1}{\nu}}\), \(t_0\), \(t_2\ldots t_{\nu-1}\) are rational functions of \(v_1\), \(v_2\ldots v_{n'}\), and consequently of \(x_1\), \(x_2\ldots x_m\). Treating the quantities \(u\), \(t_0\), \(t_2\) etc. in the same way, we conclude that

if an equation is algebraically solvable, we can always give the root a form in which all the algebraic functions of which it is composed can be expressed as rational functions of the roots of the given equation.

\Head{\SecMark{I-7-s35}{§ III. On the number of different values a function of several quantities can take when the quantities it contains are interchanged.}§ III.}
\Head{\emph{On the number of different values a function of several quantities can take when the quantities it contains are interchanged.}}
Let \(v\) be a rational function of several independent quantities \(x_1\), \(x_2\ldots x_n\). The number of different values this function can take when the quantities it depends on are interchanged cannot exceed the product \(1.2.3\ldots n\). Let \(\mu\) be this product.

Now let
\[v\begin{pmatrix}\alpha\beta\gamma\delta\ldots\\ abcd\ldots\end{pmatrix}\]
be the value that any function \(v\) takes when \(x_a\), \(x_b\), \(x_c\), \(x_d\) etc. are substituted for \(x_\alpha\), \(x_\beta\), \(x_\gamma\), \(x_\delta\) etc. It is clear that if we denote by \(A_1\), \(A_2\ldots A_\mu\) the \(\mu\) different permutations we can form with the indices \(1\), \(2\), \(3\ldots n\), the different values of \(v\) can be expressed by
\[v\begin{pmatrix}A_1\\ A_1\end{pmatrix},\quad v\begin{pmatrix}A_1\\ A_2\end{pmatrix},\quad v\begin{pmatrix}A_1\\ A_3\end{pmatrix}\ldots v\begin{pmatrix}A_1\\ A_\mu\end{pmatrix}.\]
\NFolio{I}{76}Suppose the number of different values of \(v\) is less than \(\mu\). Several values of \(v\) must then be equal to one another, so that we have, for example,
\[v\begin{pmatrix}A_1\\ A_1\end{pmatrix}=v\begin{pmatrix}A_1\\ A_2\end{pmatrix}=\cdots=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}.\]
If we apply to these quantities the substitution denoted by \(\begin{pmatrix}A_1\\ A_{m+1}\end{pmatrix}\), we have this new series of equal values,
\[v\begin{pmatrix}A_1\\ A_{m+1}\end{pmatrix}=v\begin{pmatrix}A_1\\ A_{m+2}\end{pmatrix}=\cdots=v\begin{pmatrix}A_1\\ A_{2m}\end{pmatrix},\]
which are different from the first but the same in number. If we again change these quantities by the substitution denoted by \(\begin{pmatrix}A_1\\ A_{2m+1}\end{pmatrix}\), we have a new set of equal quantities, different from the preceding ones. Continuing this process until we have exhausted all possible permutations, we divide the \(\mu\) values of \(v\) into several sets, each containing \(m\) equal values. It follows that if we denote the number of different values of \(v\) by \(\varrho\), which is also the number of sets, we have
\[\varrho m=1.2.3\ldots n,\]
that is:

The number of different values a function of \(n\) quantities can take under all possible substitutions of these quantities for one another is necessarily a divisor of the product \(1.2.3\ldots n\). This is known.

Now let \(\begin{pmatrix}A_1\\ A_m\end{pmatrix}\) be any substitution. Suppose that applying it to the function \(v\) several times in succession gives the sequence of values
\[v, v_1, v_2\ldots v_{p-1}, v_p.\]
It is clear that \(v\) must recur several times. When \(v\) comes back after \(p\) substitutions, we say that \(\begin{pmatrix}A_1\\ A_m\end{pmatrix}\) is a \emph{recurrent substitution of order \(p\)}. So we have this periodic series,
\[v, v_1, v_2\ldots v_{p-1}, v, v_1, v_2\ldots,\]
or, if we denote by \(v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^r\) the value of \(v\) we get after \NFolio{I}{77}repeating the substitution denoted by \(\begin{pmatrix}A_1\\ A_m\end{pmatrix}\) \(r\) times in succession, we have the series
\[v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^0,\quad v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^1,\quad v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^2\ldots v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{p-1},\quad v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^0\ldots.\]
It follows that
\[\begin{aligned} v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{\alpha p+r}&=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^r\\ v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{\alpha p}&=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^0=v. \end{aligned}\]
Now let \(p\) be the greatest prime number not exceeding \(n\). If the number of different values of \(v\) is less than \(p\), then among any \(p\) values two must be equal.

So two of the \(p\) values
\[v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^0,\quad v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^1,\quad v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^2\ldots v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{p-1}\]
must be equal. Suppose, for example, that
\[v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^r=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{r'}.\]
We conclude that
\[v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{r+p-r}=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{r'+p-r}.\]
Writing \(r\) in place of \(r'+p-r\) and noting that \(v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^p=v\), we get
\[v=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^r,\]
where \(r\) is obviously not a multiple of \(p\). The value of \(v\) is therefore not changed by the substitution \(\begin{pmatrix}A_1\\ A_m\end{pmatrix}^r\), nor, consequently, by repeating the same substitution. So we have
\[v=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{r\alpha},\]
with \(\alpha\) an integer. Now if \(p\) is a prime number, we can obviously always find two integers \(\alpha\) and \(\beta\) such that
\[r\alpha=p\beta+1;\]
\NFolio{I}{78}so
\[v=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{p\beta+1},\]
and since
\[v=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}^{p\beta},\]
we have
\[v=v\begin{pmatrix}A_1\\ A_m\end{pmatrix}.\]
The value of \(v\) is therefore not changed by the recurrent substitution \(\begin{pmatrix}A_1\\ A_m\end{pmatrix}\) of order \(p\).

Now it is clear that
\[\begin{pmatrix}\alpha\beta\gamma\delta\ldots\zeta\eta\\ \beta\gamma\delta\varepsilon\ldots\eta\alpha\end{pmatrix}\quad\text{and}\quad\begin{pmatrix}\beta\gamma\delta\varepsilon\ldots\eta\alpha\\ \gamma\alpha\beta\delta\ldots\zeta\eta\end{pmatrix}\]
are recurrent substitutions of order \(p\) when \(p\) is the number of indices \(\alpha\), \(\beta\), \(\gamma\ldots\eta\). The value of \(v\) is therefore not changed by combining these two substitutions either. These two substitutions are obviously equivalent to the single substitution
\[\begin{pmatrix}\alpha\beta\gamma\\ \gamma\alpha\beta\end{pmatrix},\]
and this one to the following two, applied in succession:
\[\begin{pmatrix}\alpha\beta\\ \beta\alpha\end{pmatrix}\quad\text{and}\quad\begin{pmatrix}\beta\gamma\\ \gamma\beta\end{pmatrix}.\]
The value of \(v\) is therefore not changed by combining these two substitutions. So
\[v=v\begin{pmatrix}\alpha\beta\\ \beta\alpha\end{pmatrix}\begin{pmatrix}\beta\gamma\\ \gamma\beta\end{pmatrix};\]
likewise
\[v=v\begin{pmatrix}\beta\gamma\\ \gamma\beta\end{pmatrix}\begin{pmatrix}\gamma\delta\\ \delta\gamma\end{pmatrix},\]
which gives
\[v=v\begin{pmatrix}\alpha\beta\\ \beta\alpha\end{pmatrix}\begin{pmatrix}\gamma\delta\\ \delta\gamma\end{pmatrix}.\]

This shows that the function \(v\) is not changed by two successive substitutions of the form \(\begin{pmatrix}\alpha\beta\\ \beta\alpha\end{pmatrix}\), where \(\alpha\) and \(\beta\) are any two indices. \NFolio{I}{79}If we call such a substitution a \emph{transposition}, we can conclude that no value of \(v\) is changed by an even number of transpositions, and that consequently all the values of \(v\) that result from an odd number of transpositions are equal. Any interchange of the elements of a function can be carried out by a certain number of transpositions, so the function \(v\) cannot have more than two different values. This gives the following theorem:

The number of different values a function of \(n\) quantities can take cannot fall below the greatest prime number not exceeding \(n\), unless it comes down to \(2\) or \(1\).

It is therefore impossible to find a function of \(5\) quantities with \(3\) or \(4\) different values.

The proof of this theorem is taken from a memoir by Mr. Cauchy published in the 17th number of the Journal de l'école polytechnique, p. 1.

Let \(v\) and \(v'\) be two functions each with two different values. It follows from what precedes that, if we denote these two pairs of values by \(v_1\), \(v_2\) and \(v_1'\), \(v_2'\), the two expressions
\[v_1+v_2\quad\text{and}\quad v_1v_1'+v_2v_2'\]
are symmetric functions. Let
\[v_1+v_2=t\quad\text{and}\quad v_1v_1'+v_2v_2'=t_1;\]
this gives
\[v_1=\frac{tv_2'-t_1}{v_2'-v_1'}.\]
Now let the number of quantities \(x_1\), \(x_2\ldots x_m\) be five. The product
\[\varrho=(x_1-x_2)(x_1-x_3)(x_1-x_4)(x_1-x_5)(x_2-x_3)(x_2-x_4)(x_2-x_5)(x_3-x_4)(x_3-x_5)(x_4-x_5)\]
is obviously a function with two different values, the second value being the same function with the opposite sign. So if we set \(v_1'=\varrho\), we have \(v_2'=-\varrho\). The expression for \(v_1\) is therefore
\[v_1=\frac{t_1+\varrho t}{2\varrho},\]
or
\[v_1=\frac{1}{2}t+\frac{t_1}{2\varrho^2}\varrho,\]
where \(\frac{1}{2}t\) is a symmetric function. The quantity \(\varrho\) has two values that differ only in sign, so \(\frac{t_1}{2\varrho^2}\) is also a symmetric function. \NFolio{I}{80}So, setting \(\frac{1}{2}t=p\) and \(\frac{t_1}{2\varrho^2}=q\), it follows that

every function of five quantities with two different values can be put in the form \(p+q\varrho\), where \(p\) and \(q\) are two symmetric functions and \(\varrho=(x_1-x_2)(x_1-x_3)\ldots(x_4-x_5)\).

For our purpose we still need the general form of functions of five quantities with five different values. We can find it as follows:

Let \(v\) be a rational function of the quantities \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\) with the property that it does not change value when four of the five quantities, for example \(x_2\), \(x_3\), \(x_4\), \(x_5\), are interchanged. Under this condition \(v\) is obviously symmetric in \(x_2\), \(x_3\), \(x_4\), \(x_5\). So we can express \(v\) as a rational function of \(x_1\) and of symmetric functions of \(x_2\), \(x_3\), \(x_4\), \(x_5\). But every symmetric function of these quantities can be expressed as a rational function of the coefficients of an equation of the fourth degree whose roots are \(x_2\), \(x_3\), \(x_4\), \(x_5\). So if we set
\[(x-x_2)(x-x_3)(x-x_4)(x-x_5)=x^4-px^3+qx^2-rx+s,\]
the function \(v\) can be expressed rationally in terms of \(x_1\), \(p\), \(q\), \(r\), \(s\). But if we set
\[(x-x_1)(x-x_2)(x-x_3)(x-x_4)(x-x_5)=x^5-ax^4+bx^3-cx^2+dx-e,\]
we have
\[\begin{aligned} &(x-x_1)(x^4-px^3+qx^2-rx+s)=x^5-ax^4+bx^3-cx^2+dx-e\\ &=x^5-(p+x_1)x^4+(q+px_1)x^3-(r+qx_1)x^2+(s+rx_1)x-sx_1, \end{aligned}\]
which gives
\[\begin{aligned} p&=a-x_1,\\ q&=b-ax_1+x_1^2,\\ r&=c-bx_1+ax_1^2-x_1^3,\\ s&=d-cx_1+bx_1^2-ax_1^3+x_1^4; \end{aligned}\]
so the function \(v\) can be expressed rationally in terms of \(x_1\), \(a\), \(b\), \(c\), \(d\).

It follows that the function \(v\) can be put in the form
\[v=\frac{t}{\varphi x_1},\]
where \(t\) and \(\varphi x_1\) are two integral functions of \(x_1\), \(a\), \(b\), \(c\), \(d\). By multiplying \NFolio{I}{81}the numerator and denominator of this function by \(\varphi x_2.\varphi x_3.\varphi x_4.\varphi x_5\), we have
\[v=\frac{t.\varphi x_2.\varphi x_3.\varphi x_4.\varphi x_5}{\varphi x_1.\varphi x_2.\varphi x_3.\varphi x_4.\varphi x_5}.\]
Now \(\varphi x_2.\varphi x_3.\varphi x_4.\varphi x_5\) is, as we can see, an integral function symmetric in \(x_2\), \(x_3\), \(x_4\), \(x_5\). So we can express this product as an integral function of \(p\), \(q\), \(r\), \(s\) and hence as an integral function of \(x_1\), \(a\), \(b\), \(c\), \(d\). The numerator of the fraction above is therefore an integral function of the same quantities. The denominator is a symmetric function of \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\) and can consequently be expressed as a rational function of \(a\), \(b\), \(c\), \(d\), \(e\). So we can set
\[v=r_0+r_1x_1+r_2x_1^2+\cdots+r_mx_1^m.\]
Multiplying the equation
\[x_1^5=ax_1^4-bx_1^3+cx_1^2-dx_1+e\]
successively by \(x_1\), \(x_1^2\ldots x_1^{m-5}\), we clearly get \(m-4\) equations, from which we find for \(x_1^5\), \(x_1^6\ldots x_1^m\) expressions of the form
\[\alpha+\beta x_1+\gamma x_1^2+\delta x_1^3+\varepsilon x_1^4,\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) are rational functions of \(a\), \(b\), \(c\), \(d\), \(e\).

So we can reduce \(v\) to the form
\[v=r_0+r_1x_1+r_2x_1^2+r_3x_1^3+r_4x_1^4,\tag{a}\]
where \(r_0\), \(r_1\), \(r_2\) etc. are rational functions of \(a\), \(b\), \(c\), \(d\), \(e\), that is, symmetric functions of \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\).

This is the general form of functions that are not changed when the quantities \(x_2\), \(x_3\), \(x_4\), \(x_5\) are interchanged. Either they have five different values or they are symmetric.

Now let \(v\) be a rational function of \(x_1\), \(x_2\), \(x_3\), \(x_4\), \(x_5\) with the following five values: \(v_1\), \(v_2\), \(v_3\), \(v_4\), \(v_5\). Consider the function \(x_1^mv\). If we interchange the four quantities \(x_2\), \(x_3\), \(x_4\), \(x_5\) in every possible way in this function, \(x_1^mv\) always has one of the following values:
\[x_1^mv_1,\quad x_1^mv_2,\quad x_1^mv_3,\quad x_1^mv_4,\quad x_1^mv_5.\]

Now I say that the number of distinct values of \(x_1^mv\) resulting from these interchanges is less than five. For if all five values \NFolio{I}{82}occurred, interchanging \(x_1\) successively with \(x_2\), \(x_3\), \(x_4\), \(x_5\) would give 20 new values, necessarily different from one another and from the preceding ones. So the function would have 25 different values in all, which is impossible, since 25 is not a divisor of the product \(1.2.3.4.5\). So if we denote by \(\mu\) the number of values \(v\) can take when the quantities \(x_2\), \(x_3\), \(x_4\), \(x_5\) are interchanged in every possible way, \(\mu\) must have one of the following four values: 1, 2, 3, 4.

1. Let \(\mu=1\). By what precedes, \(v\) is of the form (a).

2. Let \(\mu=4\). The sum \(v_1+v_2+v_3+v_4\) is a function of the form (a). Now we have \(v_5=(v_1+v_2+v_3+v_4+v_5)-(v_1+v_2+v_3+v_4)=\) a symmetric function minus \((v_1+v_2+v_3+v_4)\); so \(v_5\) is of the form (a).

3. Let \(\mu=2\). Then \(v_1+v_2\) is a function of the form (a). So let
\[v_1+v_2=r_0+r_1x_1+r_2x_1^2+r_3x_1^3+r_4x_1^4=\varphi x_1.\]
Interchanging \(x_1\) successively with \(x_2\), \(x_3\), \(x_4\), \(x_5\), we have
\[\begin{aligned} v_1&+v_2=\varphi x_1,\\ v_2&+v_3=\varphi x_2,\\ &\Dots\\ v_{m-1}&+v_m=\varphi x_{m-1},\\ v_m&+v_1=\varphi x_m, \end{aligned}\]
where \(m\) is one of the numbers 2, 3, 4, 5. For \(m=2\), we have \(\varphi x_1=\varphi x_2\), which is impossible, since the number of values of \(\varphi x_1\) must be five. For \(m=3\), we have
\[v_1+v_2=\varphi x_1,\quad v_2+v_3=\varphi x_2,\quad v_3+v_1=\varphi x_3,\]
which gives
\[2v_1=\varphi x_1-\varphi x_2+\varphi x_3.\]
But the right-hand side of this equation has more than 5 values, since it has 30. We can prove in the same way that \(m\) cannot be equal to 4 or 5. It follows that \(\mu\) is not equal to 2.

4. Let \(\mu=3\). In this case \(v_1+v_2+v_3\), and consequently \(v_4+v_5=(v_1+v_2+v_3+v_4+v_5)-(v_1+v_2+v_3)\), has five values. But we have just seen that this supposition cannot hold. So \(\mu\) cannot be equal to 3 either.

\NFolio{I}{83}From all this we deduce the following theorem:

Every rational function of five quantities with five different values must have the form
\[r_0+r_1x+r_2x^2+r_3x^3+r_4x^4,\]
where \(r_0\), \(r_1\), \(r_2\) etc. are symmetric functions, and \(x\) is one or another of the five quantities.

From the equation
\[r_0+r_1x+r_2x^2+r_3x^3+r_4x^4=v,\]
using the given equation, we easily deduce an expression for the value of \(x\) of the following form:
\[x=s_0+s_1v+s_2v^2+s_3v^3+s_4v^4,\]
where \(s_0\), \(s_1\), \(s_2\) etc., like \(r_0\), \(r_1\), \(r_2\) etc., are symmetric functions.

Let \(v\) be a rational function with \(m\) different values \(v_1\), \(v_2\), \(v_3\ldots v_m\). Setting
\[\begin{aligned} (v-v_1)&(v-v_2)(v-v_3)\ldots(v-v_m)\\ &=q_0+q_1v+q_2v^2+\cdots+q_{m-1}v^{m-1}+v^m=0, \end{aligned}\]
we know that \(q_0\), \(q_1\), \(q_2\ldots\) are symmetric functions and that the \(m\) roots of the equation are \(v_1\), \(v_2\), \(v_3\ldots v_m\). Now I say that it is impossible to express the value of \(v\) as a root of an equation of the same form but of lower degree. For let
\[t_0+t_1v+t_2v^2+\cdots+t_{\mu-1}v^{\mu-1}+v^\mu=0\]
be such an equation, with \(t_0\), \(t_1\) etc. symmetric functions, and let \(v_1\) be a value of \(v\) that satisfies this equation. We have
\[v^\mu+t_{\mu-1}v^{\mu-1}+\cdots=(v-v_1)P_1.\]
Interchanging the elements of the function, we find the following series of equations:
\[\begin{aligned} v^\mu+t_{\mu-1}v^{\mu-1}+\cdots&=(v-v_2)P_2,\\ v^\mu+t_{\mu-1}v^{\mu-1}+\cdots&=(v-v_3)P_3,\\ &\Dots\\ v^\mu+t_{\mu-1}v^{\mu-1}+\cdots&=(v-v_m)P_m. \end{aligned}\]
\NFolio{I}{84}We conclude that \(v-v_1\), \(v-v_2\), \(v-v_3\ldots v-v_m\) are factors of \(v^\mu+t_{\mu-1}v^{\mu-1}+\cdots\), and that consequently \(\mu\) must be equal to \(m\). This gives the following theorem:

When a function of several quantities has \(m\) different values, we can always find an equation of degree \(m\) whose coefficients are symmetric functions and whose roots are these values. But it is impossible to find an equation of the same form of lower degree that has one or more of these values as roots.

\Head{\SecMark{I-7-s65}{§ IV. Proof that the equation of the fifth degree cannot be solved in general.}§ IV.}
\Head{\emph{Proof that the equation of the fifth degree cannot be solved in general.}}
By the propositions found above, we can state the following theorem:

“It is impossible to solve equations of the fifth degree in general.”

By § II, all the algebraic functions of which an algebraic expression for the roots is composed can be expressed as rational functions of the roots of the given equation.

Since it is impossible in general to express the root of an equation as a rational function of the coefficients, we must have
\[R^{\frac{1}{m}}=v,\]
where \(m\) is a prime number and \(R\) a rational function of the coefficients of the given equation, that is, a symmetric function of the roots. The quantity \(v\) is a rational function of the roots. We conclude that
\[v^m-R=0.\]
By § II, it is impossible to lower the degree of this equation. So by the last theorem of the preceding section, the function \(v\) must have \(m\) different values. Since the number \(m\) must be a divisor of the product \(1.2.3.4.5\), it can be equal to 2 or 3 or 5. Now (§ III) there is no function of five variables with 3 values, so we must have \(m=5\) or \(m=2\). Let \(m=5\). It follows from the preceding section that we have \NFolio{I}{85}\[\sqrt[5]{R}=r_0+r_1x+r_2x^2+r_3x^3+r_4x^4,\]
which gives
\[x=s_0+s_1R^{\frac{1}{5}}+s_2R^{\frac{2}{5}}+s_3R^{\frac{3}{5}}+s_4R^{\frac{4}{5}}.\]
From this we get (§ II)
\[s_1R^{\frac{1}{5}}=\frac{1}{5}(x_1+\alpha^4x_2+\alpha^3x_3+\alpha^2x_4+\alpha x_5),\]
where \(\alpha^5=1\). This equation is impossible, since the right-hand side has 120 values and yet must be a root of an equation of the fifth degree, \(z^5-s_1^5R=0\). So we must have \(m=2\).

So we have (§ II)
\[\sqrt{R}=p+qs,\]
where \(p\) and \(q\) are symmetric functions, and
\[s=(x_1-x_2)\ldots(x_4-x_5).\]
Interchanging \(x_1\) and \(x_2\) gives
\[-\sqrt{R}=p-qs,\]
from which we deduce \(p=0\) and \(\sqrt{R}=qs\). This shows that every algebraic function of the first order that occurs in the expression for the root must have the form \(\alpha+\beta\sqrt{s^2}=\alpha+\beta s\), where \(\alpha\) and \(\beta\) are symmetric functions. Now it is impossible to express the roots as a function of the form \(\alpha+\beta\sqrt{R}\), so there must be an equation of the form
\[\sqrt[m]{\alpha+\beta\sqrt{s^2}}=v,\]
where \(\alpha\) and \(\beta\) are not zero, \(m\) is a prime number, \(\alpha\) and \(\beta\) are symmetric functions, and \(v\) is a rational function of the roots. This gives
\[\sqrt[m]{\alpha+\beta s}=v_1,\quad\sqrt[m]{\alpha-\beta s}=v_2,\]
where \(v_1\) and \(v_2\) are rational functions. Multiplying \(v_1\) by \(v_2\) gives
\[v_1v_2=\sqrt[m]{\alpha^2-\beta^2s^2}.\]
Now \(\alpha^2-\beta^2s^2\) is a symmetric function. If \(\sqrt[m]{\alpha^2-\beta^2s^2}\) \NFolio{I}{86}is not a symmetric function, the number \(m\), by what precedes, must be equal to two. But in that case \(v\) is equal to \(\sqrt{\alpha+\beta\sqrt{s^2}}\), so \(v\) has four different values, which is impossible.

So \(\sqrt[m]{\alpha^2-\beta^2s^2}\) must be a symmetric function. Let \(\gamma\) be this function. We have
\[v_2v_1=\gamma,\quad\text{and}\quad v_2=\frac{\gamma}{v_1}.\]
Let
\[v_1+v_2=\sqrt[m]{\alpha+\beta\sqrt{s^2}}+\frac{\gamma}{\sqrt[m]{\alpha+\beta\sqrt{s^2}}}=p=\sqrt[m]{R}+\frac{\gamma}{\sqrt[m]{R}}=R^{\frac{1}{m}}+\frac{\gamma}{R}R^{\frac{m-1}{m}}.\]
Denote by \(p_1\), \(p_2\), \(p_3\ldots p_m\) the different values of \(p\) that result from substituting \(\alpha R^{\frac{1}{m}}\), \(\alpha^2R^{\frac{1}{m}}\), \(\alpha^3R^{\frac{1}{m}}\ldots\alpha^{m-1}R^{\frac{1}{m}}\) in succession for \(R^{\frac{1}{m}}\), where \(\alpha\) satisfies the equation
\[\alpha^{m-1}+\alpha^{m-2}+\cdots+\alpha+1=0,\]
and form the product
\[(p-p_1)(p-p_2)\ldots(p-p_m)=p^m-Ap^{m-1}+A_1p^{m-2}-\cdots=0.\]
It is easy to see that \(A\), \(A_1\) etc. are rational functions of the coefficients of the given equation and consequently symmetric functions of the roots. This equation is obviously irreducible. So by the last theorem of the preceding section, \(p\), considered as a function of the roots, must have \(m\) different values. We conclude that \(m=5\). But in this case \(p\) is of the form (a) of the preceding section. So we have
\[\sqrt[5]{R}+\frac{\gamma}{\sqrt[5]{R}}=r_0+r_1x+r_2x^2+r_3x^3+r_4x^4=p,\]
which gives
\[x=s_0+s_1p+s_2p^2+s_3p^3+s_4p^4,\]
that is, on putting \(R^{\frac{1}{5}}+\frac{\gamma}{R}R^{\frac{4}{5}}\) in place of \(p\),
\[x=t_0+t_1R^{\frac{1}{5}}+t_2R^{\frac{2}{5}}+t_3R^{\frac{3}{5}}+t_4R^{\frac{4}{5}},\]
\NFolio{I}{87}where \(t_0\), \(t_1\), \(t_2\) etc. are rational functions of \(R\) and the coefficients of the given equation. From this we get (§ II)
\[t_1R^{\frac{1}{5}}=\frac{1}{5}(x_1+\alpha^4x_2+\alpha^3x_3+\alpha^2x_4+\alpha x_5)=p',\]
where
\[\alpha^4+\alpha^3+\alpha^2+\alpha+1=0.\]
From the equation \(p'=t_1R^{\frac{1}{5}}\) we get \(p'^5=t_1^5R\). Now since \(t_1^5R\) is of the form \(u+u'\sqrt{s^2}\), we have \(p'^5=u+u'\sqrt{s^2}\), which gives
\[(p'^5-u)^2=u'^2s^2.\]
This gives an equation of the tenth degree for \(p'\), all of whose coefficients are symmetric functions. But by the last theorem of the preceding section this is impossible, for since
\[p'=\frac{1}{5}(x_1+\alpha^4x_2+\alpha^3x_3+\alpha^2x_4+\alpha x_5),\]
\(p'\) would have 120 different values, which is a contradiction.

We conclude, then, that it is impossible to solve the general equation of the fifth degree algebraically.

It follows at once from this theorem that it is likewise impossible to solve the general equations of degrees higher than the fifth algebraically. So equations of the first four degrees are the only ones that can be solved algebraically in general.

\ShortRule
\Head{\SecMark{I-7-s76}{APPENDIX. ANALYSIS OF THE PRECEDING MEMOIR.}APPENDIX.}
\Head{ANALYSIS OF THE PRECEDING MEMOIR.}
\ShortRule
\Center{Bulletin des sciences math., astr., phys. et chim., published by Baron de Férussac, vol. 6, p. 347; Paris 1826.}
\ShortRule
The author proves in this memoir that it is impossible to solve the general equation of the fifth degree algebraically, for any \NFolio{I}{88}algebraic function of the coefficients of the given equation, when substituted for the unknown, leads to an absurdity. In the first section, the author looks for the general expression for algebraic functions of several quantities, starting from the definition that an algebraic function results from 1) additions, 2) multiplications, 3) divisions, and 4) extractions of roots whose exponents are \emph{prime} numbers. Subtraction, raising to powers, and extracting roots with \emph{composite} exponents are included in the preceding operations. It follows 1) that every \emph{rational integral} function of the quantities \(x_1\), \(x_2\), \(x_3\) etc., that is, every function that can be formed by means of the first \emph{two} operations mentioned, can be expressed as a sum of a \emph{finite} number of terms of the form \(Ax_1^{m_1}x_2^{m_2}\ldots\), with \(A\) a constant and \(m_1\), \(m_2\), \(\ldots\) integers; 2) that every \emph{rational} function of the same quantities, that is, every function that can be formed by means of the first \emph{three} operations, can be expressed as a quotient of two \emph{integral} functions; 3) that every algebraic function can be formed by repeating the operations indicated by
\[p'=f(x_1,x_2,x_3\ldots p_1^{\frac{1}{n_1}},p_2^{\frac{1}{n_2}},\ldots),\tag{1}\]
where \(f\) denotes a rational function of the quantities within the parentheses, \(p_1\), \(p_2\), \(\ldots\) denote rational functions of \(x_1\), \(x_2\ldots\), and \(n_1\), \(n_2\ldots\) denote prime numbers. For short, we call a function such as \(p'\) an \emph{algebraic function of the first order}. If we now formed a new function in which functions of the first order entered in the same way as \(p_1\), \(p_2\ldots\) enter into \(p'\), we would have an \emph{algebraic function of the second order}; and in general, a function of order \(\mu\) would be one that could contain functions of all orders up to order \(\mu-1\), combined with one another \emph{algebraically}. It is understood that this function of order \(\mu\) cannot be brought down to a lower order by reducing the functions of which it is composed. Furthermore, if this same function of order \(\mu\) contains \(m\) quantities of that order, we say that it is of the \(m\)th \emph{degree}; and denoting it by \(v\), we can set
\[v=q_0+p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}};\tag{2}\]
in other words, we have this first \emph{theorem}: \emph{Every algebraic function \(v\) of order \(\mu\) and degree \(m\) can be represented by formula (2), where \(n\) is a prime number, \(q_0\), \(q_2\), \(\ldots\) \(q_{n-1}\) are algebraic functions of order \(\mu\) and of degree at most \(m-1\), and \(p\) is an algebraic function of order \(\mu-1\),} \NFolio{I}{89}\emph{such that it is impossible to express \(p^{\frac{1}{n}}\) as a rational function of \(p\), \(q_0\), \(q_2\ldots q_{n-1}\).}

Having found the general expression for algebraic functions in this way, the author considers, in a second section, an arbitrary equation whose coefficients are rational functions of the quantities \(x_1\), \(x_2\ldots\) and which is supposed to be algebraically solvable. So if we denote the unknown by \(y\) and the equation itself by
\[\varphi(x_1,x_2,x_3\ldots y)=0,\tag{3}\]
the left-hand side must reduce to zero when we put a certain function of the form (2) in place of \(y\). This substitution changes equation (3) into another of the form
\[r_0+r_1p^{\frac{1}{n}}+r_2p^{\frac{2}{n}}+\cdots+r_{n-1}p^{\frac{n-1}{n}}=0,\tag{4}\]
where \(r_0\), \(r_1\), \(r_2\), \(r_3\ldots\) are rational functions of \(x_1\), \(x_2\), \(x_3\ldots\) and of \(q_0\), \(q_2\), \(q_3\ldots\) This equation entails the following equations:
\[r_0=0,\quad r_1=0,\quad r_2=0,\ldots r_{n-1}=0;\tag{5}\]
for otherwise equation (4) could give the value of \(p^{\frac{1}{n}}\) as a \emph{rational} function of \(p\), \(r_0\), \(r_1\ldots r_{n-1}\), contrary to the statement of the preceding theorem. If equations (5) hold, equation (4), and hence equation (3), are likewise satisfied by all the values of \(y\) we get by putting in place of \(p^{\frac{1}{n}}\) the \(n-1\) values \(\alpha p^{\frac{1}{n}}\), \(\alpha^2p^{\frac{1}{n}}\), \(\ldots\) \(\alpha^{n-1}p^{\frac{1}{n}}\), where \(\alpha\) is an imaginary root of unity. This gives the values of \(n\) roots of equation (3), namely
\[\begin{aligned} y_1&=q_0+p^{\frac{1}{n}}+q_2p^{\frac{2}{n}}+\cdots+q_{n-1}p^{\frac{n-1}{n}},\\ y_2&=q_0+\alpha p^{\frac{1}{n}}+\alpha^2q_2p^{\frac{2}{n}}+\cdots+\alpha^{n-1}q_{n-1}p^{\frac{n-1}{n}},\\ &\Dots\\ y_n&=q_0+\alpha^{n-1}p^{\frac{1}{n}}+\alpha^{n-2}q_2p^{\frac{2}{n}}+\cdots+\alpha q_{n-1}p^{\frac{n-1}{n}}. \end{aligned}\]
These equations give the \(n\) quantities \(p^{\frac{1}{n}}\), \(q_0\), \(q_2\ldots q_{n-1}\) as \emph{rational} functions of the roots \(y_1\), \(y_2\ldots y_n\).

Now if \(fx=0\) is a general algebraic equation, \emph{algebraically} solvable, and \(x_1\), \(x_2\ldots\) are the roots of this equation, we must have \NFolio{I}{90}\[x=s_0+v^{\frac{1}{n}}+s_2v^{\frac{2}{n}}+\cdots+s_{n-1}v^{\frac{n-1}{n}},\]
this formula being analogous to formula (2). From what we have just seen, \(v^{\frac{1}{n}}\), \(s_0\), \(s_2\ldots s_{n-1}\) are rational functions of the roots of the given equation. With this settled, consider any one of the quantities \(v\), \(s_0\), \(s_2\ldots s_{n-1}\), for example \(v\). Denoting by \(n'\) the number of all the \emph{different} values of \(v\) we get by interchanging the roots of the given equation in every possible way, we can form an equation of degree \(n'\) that has all these values as roots and whose coefficients are rational and symmetric functions of the values of \(v\), and hence rational functions of \(x_1\), \(x_2\ldots\) So if we set
\[v=t_0+u^{\frac{1}{\nu}}+t_2u^{\frac{2}{\nu}}+\cdots+t_{\nu-1}u^{\frac{\nu-1}{\nu}},\]
all the quantities \(u\), \(t_0\), \(t_2\ldots t_{\nu-1}\) are rational functions of the values of \(v\), and hence of \(x_1\), \(x_2\ldots\) Continuing this argument, we establish the following theorem:

\emph{Second theorem: If an algebraic equation is algebraically solvable, we can always give the root a form in which all the algebraic expressions of which it is composed can be expressed as rational functions of the roots of the given equation.}

In the third section it is proved, following a memoir by Mr. Cauchy published in the XVIIth number of the \emph{Journal de l'École Polytechnique}, 1) that the number of values of a rational function of \(n\) quantities cannot fall below the greatest prime number not exceeding \(n\) without becoming equal to 2 or 1; 2) that every rational function with two different values has the form
\[p+q(x_1-x_2)(x_1-x_3)\cdots(x_2-x_3)\cdots(x_3-x_4)\cdots,\]
and that if it contains 5 quantities, it takes the form
\[\begin{gathered} p+q(x_1-x_2)(x_1-x_3)(x_1-x_4)(x_1-x_5)(x_2-x_3)(x_2-x_4)\\ (x_2-x_5)(x_3-x_4)(x_3-x_5)(x_4-x_5), \end{gathered}\]
where \(p\) and \(q\) are functions that do not change value.

It is then proved that every rational function of five quantities with five different values can be put in the form \NFolio{I}{91}\[v=r_0+r_1x+r_2x^2+r_3x^3+r_4x^4,\]
where \(r_0\), \(r_1\ldots r_4\) are functions that do not change value, and \(x\) is one of the five quantities in question.

By combining this equation with the equation
\[\begin{aligned} (x-x_1)(x-x_2)&(x-x_3)(x-x_4)(x-x_5)\\ &=x^5-ax^4+bx^3-cx^2+dx-e=0, \end{aligned}\]
we can find the values of \(x\) in the form
\[x=s_0+s_1v+s_2v^2+s_3v^3+s_4v^4,\]
with \(s_0\), \(s_1\ldots\) functions of \(x_1\), \(x_2\ldots\) that do not change value. Finally we arrive at this known theorem: \emph{Third theorem: If a rational function of several quantities \(x_1\), \(x_2\ldots\) has \(m\) different values, we can always find an equation of degree \(m\) whose coefficients are all functions of \(x_1\), \(x_2\ldots\) that do not change value and whose roots are the \(m\) values of the function. But it is impossible to find an equation of the same form of lower degree that has one or more of these values as roots.}

By means of the theorems established in the first three sections, the author then proves, in the fourth, that it is impossible to solve the general equation of the fifth degree algebraically.

For if we suppose that the general equation of the fifth degree is algebraically solvable, then by theorem (1) we can express all the algebraic functions of which a root is composed as rational functions of the roots. So, since it is impossible to express a root of a general equation as a rational function of the coefficients, we must have
\[R^{\frac{1}{m}}=v,\]
where \(R^{\frac{1}{m}}\) is one of the functions of the first order that occur in the expression for the root, \(R\) is a rational function of the coefficients of the given equation, that is, a function of the roots that does not change value, and \(v\) is a rational function of the same roots. This equation gives \(v^m-R=0\), and for \(v\) it gives \(m\) different values resulting from interchanging the roots. Now the number of values of a rational function of five variables must be a divisor of the product \(2.3.4.5\). So \(m\), which is a prime number, must be one of the three numbers 2, 3, 5. But by \NFolio{I}{92}Mr. Cauchy’s theorem cited above, the number 3 is excluded, and consequently only the two values 5 and 2 remain for \(m\).

1. Let \(m=5\) first. By what we have seen, we have
\[v=R^{\frac{1}{5}}=r_0+r_1x+r_2x^2+r_3x^3+r_4x^4,\]
and from this
\[x=s_0+s_1R^{\frac{1}{5}}+s_2R^{\frac{2}{5}}+s_3R^{\frac{3}{5}}+s_4R^{\frac{4}{5}},\]
with \(s_0\), \(s_1\), \(\ldots\), like \(R\), functions of the roots that do not change value. By what was established in the second section, this value gives a rational function of the roots for \(s_1R^{\frac{1}{5}}\), namely
\[s_1R^{\frac{1}{5}}=\frac{1}{5}(x_1+\alpha^4x_2+\alpha^3x_3+\alpha^2x_4+\alpha x_5)=z,\]
where \(\alpha\) is an imaginary root of the equation \(\alpha^5-1=0\). But this is impossible, since the right-hand side has 120 different values, whereas it must be a root of the equation \(z^5-s_1^5R=0\), which is only of the fifth degree. So the number \(m\) cannot equal 5.

2. Let \(m=2\). Then \(v\) has two values which, by what Mr. Cauchy proved, must have the form
\[v=p+qs=\sqrt{R},\]
where
\[s=(x_1-x_2)(x_1-x_3)\cdots(x_4-x_5),\]
and \(p\) and \(q\) are functions that do not change value.

Interchanging the two roots \(x_1\) and \(x_2\), we have \(p-qs=-\sqrt{R}\), and consequently \(p=0\), and hence
\[\sqrt{R}=qs.\]

It follows that all the algebraic functions of the first order that occur in the expression for the root must be of the form \(\alpha+\beta\sqrt{s^2}\), where \(\alpha\) and \(\beta\) are functions that do not change value. Now it is impossible to express a root of the general equation of the fifth degree as a function of this form. So the expression for the root must contain functions of the second order, which must contain a radical of the form \NFolio{I}{93}\[\sqrt[m]{\alpha+\beta\sqrt{s^2}}=v,\]
where \(\beta\) is not equal to zero, \(m\) is a prime number, and \(v\) is a rational function of the roots. On changing \(x_1\) to \(x_2\), we have
\[\sqrt[m]{\alpha-\beta\sqrt{s^2}}=v_1,\]
which gives \(vv_1=\sqrt[m]{\alpha^2-\beta^2s^2}\). Now \(\alpha^2-\beta^2s^2\) is a function that does not change value. So if \(vv_1\) is not likewise a function that does not change value, then \(m\) must be equal to 2. But then we have \(v=\sqrt{\alpha+\beta\sqrt{s^2}}\), which gives four different values for \(v\). Now this is impossible, so \(vv_1\) must be a function that does not change value. Let this function be represented by \(\gamma\). We have \(v_1=\frac{\gamma}{v}\). With this settled, consider the expression
\[v+v_1=\sqrt[m]{\alpha+\beta\sqrt{s^2}}+\frac{\gamma}{\sqrt[m]{\alpha+\beta\sqrt{s^2}}}=p=\sqrt[m]{R}+\frac{\gamma}{\sqrt[m]{R}}.\]
This value of \(p\) can be a root of an equation of the \(m\)th degree, and since this equation is necessarily irreducible, \(p\) has \(m\) different values. So \(m\) is equal to 5.

We then have
\[R^{\frac{1}{5}}+\gamma R^{-\frac{1}{5}}=r_0+r_1x+r_2x^2+r_3x^3+r_4x^4=p,\]
which gives
\[x=s_0+s_1p+\cdots+s_4p^4=t_0+t_1R^{\frac{1}{5}}+t_2R^{\frac{2}{5}}+t_3R^{\frac{3}{5}}+t_4R^{\frac{4}{5}},\]
with \(t_0\), \(t_1\ldots t_4\) functions that do not change value. From this we get, as before,
\[\begin{gathered} t_1R^{\frac{1}{5}}=\frac{1}{5}(x_1+\alpha^4x_2+\alpha^3x_3+\alpha^2x_4+\alpha x_5)=y,\\ y^5=t_1^5R=t_1^5(\alpha+\beta\sqrt{s^2}), \end{gathered}\]
and
\[(y^5-\alpha t_1^5)^2-t_1^{10}\beta^2s^2=0.\]

\NFolio{I}{94}This equation, whose coefficients are functions that do not change value, is of the tenth degree in \(y\). But this is contrary to theorem (3), because \(y\) has 120 different values.

So we conclude, finally, that it is impossible to solve the \emph{general} equation of the fifth degree algebraically. It follows immediately that it is, in general, impossible to solve the general equations of degree higher than the fourth algebraically.

\PaperStart{I-8}{2}{I, VIII. Remark on a memoir}{1}
\NFolio{I}{95}\PaperNo{VIII.}
\PaperTitle{Remark on memoir no. 4 in the first number of Mr. Crelle's Journal}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. I, Berlin 1826.}
\ShortRule
The aim of the memoir is to find the effect of a force on three given points. The author’s results are quite right when the three points do not lie on the same straight line; but when they do, the results are not. The three equations that determine the three unknowns \(Q\), \(Q'\), \(Q''\) are as follows:
\[\left\{\begin{aligned} &P=Q+Q'+Q'',\\ &Q'b\sin\alpha=Q''c\sin\beta,\\ &Qa\sin\alpha=-Q''c\sin(\alpha+\beta). \end{aligned}\right.\tag{1}\]
These hold for any values of \(P\), \(a\), \(b\), \(c\), \(\alpha\), and \(\beta\). In general they give, as the author found,
\[\left\{\begin{aligned} Q&=-\frac{bc\sin(\alpha+\beta)}{r}P,\\ Q'&=\frac{ac\sin\beta}{r}P,\\ Q''&=\frac{ab\sin\alpha}{r}P, \end{aligned}\right.\tag{2}\]
where
\[r=ab\sin\alpha+ac\sin\beta-bc\sin(\alpha+\beta).\]
Now equations (2) cease to be determinate when one or another of the \NFolio{I}{96}quantities \(Q\), \(Q'\), \(Q''\) takes the form \(\frac{0}{0}\), which happens, as we can easily see, for
\[\alpha=\beta=180^0.\]
In this case we must go back to the fundamental equations (1), which then give
\[\begin{aligned} &P=Q+Q'+Q'',\\ &Q'b\sin 180^0=Q''c\sin 180^0,\\ &Qa\sin 180^0=-Q''c\sin 360^0. \end{aligned}\]
Now the last two equations are identities, since
\[\sin 180^0=\sin 360^0=0.\]
So when
\[\alpha=\beta=180^0,\]
there is only one equation, namely
\[P=Q+Q'+Q'',\]
and consequently the values of \(Q\), \(Q'\), \(Q''\) cannot then be found from the equations established by the author.

\PaperStart{I-9}{2}{I, IX. Solution of a problem of mechanics}{1}
\NFolio{I}{97}\PaperNo{IX.}
\PaperTitle{Solution of a problem of mechanics}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. I, Berlin 1826.}
\ShortRule
\FigCurve BCDEMPA
Let \(BDMA\) be any curve. Let \(BC\) be a horizontal straight line and \(CA\) a vertical straight line. Suppose that a point under the action of gravity moves along the curve, with any point \(D\) as its starting point. Let \(\tau\) be the time that has elapsed when the moving point reaches a given point \(A\), and let \(a\) be the height \(EA\). The quantity \(\tau\) is a certain function of \(a\), which depends on the shape of the curve. Conversely, the shape of the curve depends on this function. We will see how, with a definite integral, we can find the equation of the curve for which \(\tau\) is a given continuous function of \(a\).

Let \(AM=s\), \(AP=x\), and let \(t\) be the time the moving point takes to travel along the arc \(DM\). According to the rules of mechanics we have \(-\frac{ds}{dt}=\sqrt{a-x}\), so \(dt=-\frac{ds}{\sqrt{a-x}}\). It follows, on taking the integral from \(x=a\) to \(x=0\), that
\[\tau=-\int_a^0\frac{ds}{\sqrt{a-x}}=\int_0^a\frac{ds}{\sqrt{a-x}},\]
where \(\int_\alpha^\beta\) indicates that the limits of the integral are \(x=\alpha\) and \(x=\beta\). Now let
\[\tau=\varphi a\]
\NFolio{I}{98}be the given function. We have
\[\varphi a=\int_0^a\frac{ds}{\sqrt{a-x}},\]
an equation from which we must find \(s\) as a function of \(x\). Instead of this equation, we will consider the more general one
\[\varphi a=\int_0^a\frac{ds}{(a-x)^n},\]
from which we will try to deduce the expression for \(s\) in terms of \(x\).

Denote by \(\Gamma\alpha\) the function
\[\Gamma\alpha=\int_0^1 dx\left(\log\frac{1}{x}\right)^{\alpha-1}.\]
As we know, we have
\[\int_0^1 y^{\alpha-1}(1-y)^{\beta-1}dy=\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)},\]
where \(\alpha\) and \(\beta\) must be greater than zero. Let \(\beta=1-n\). We find
\[\int_0^1\frac{y^{\alpha-1}dy}{(1-y)^n}=\frac{\Gamma\alpha.\Gamma(1-n)}{\Gamma(\alpha+1-n)},\]
which gives, on setting \(z=ay\),
\[\int_0^a\frac{z^{\alpha-1}dz}{(a-z)^n}=\frac{\Gamma\alpha.\Gamma(1-n)}{\Gamma(\alpha+1-n)}a^{\alpha-n}.\]
Multiplying by \(\frac{da}{(x-a)^{1-n}}\) and taking the integral from \(a=0\) to \(a=x\), we find
\[\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{z^{\alpha-1}dz}{(a-z)^n}=\frac{\Gamma\alpha.\Gamma(1-n)}{\Gamma(\alpha+1-n)}\int_0^x\frac{a^{\alpha-n}da}{(x-a)^{1-n}}.\]
Setting \(a=xy\) gives
\[\int_0^x\frac{a^{\alpha-n}da}{(x-a)^{1-n}}=x^\alpha\int_0^1\frac{y^{\alpha-n}dy}{(1-y)^{1-n}}=x^\alpha\frac{\Gamma(\alpha-n+1)\Gamma n}{\Gamma(\alpha+1)},\]
so
\[\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{z^{\alpha-1}dz}{(a-z)^n}=\Gamma n.\Gamma(1-n)\frac{\Gamma\alpha}{\Gamma(\alpha+1)}x^\alpha.\]
\NFolio{I}{99}Now by a known property of the function \(\Gamma\), we have
\[\Gamma(\alpha+1)=\alpha\Gamma\alpha;\]
so on substituting we have
\[\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{z^{\alpha-1}dz}{(a-z)^n}=\frac{x^\alpha}{\alpha}\Gamma n.\Gamma(1-n).\]
Multiplying by \(\alpha\varphi\alpha.d\alpha\) and integrating with respect to \(\alpha\), we find
\[\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{(\int\varphi\alpha.\alpha z^{\alpha-1}d\alpha)dz}{(a-z)^n}=\Gamma n.\Gamma(1-n)\int\varphi\alpha.x^\alpha d\alpha.\]
Let
\[\int\varphi\alpha.x^\alpha d\alpha=fx.\]
Differentiating gives
\[\int\varphi\alpha.\alpha x^{\alpha-1}d\alpha=f'x,\]
so
\[\int\varphi\alpha.\alpha z^{\alpha-1}d\alpha=f'z;\]
consequently
\[\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{f'z.dz}{(a-z)^n}=\Gamma n.\Gamma(1-n)fx,\]
or, since \(\Gamma n.\Gamma(1-n)=\frac{\pi}{\sin n\pi}\),
\[fx=\frac{\sin n\pi}{\pi}\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{f'z.dz}{(a-z)^n}.\tag{1}\]

With this equation it is easy to find the value of \(s\) from the equation
\[\varphi a=\int_0^a\frac{ds}{(a-x)^n}.\]
Multiply this equation by \(\frac{\sin n\pi}{\pi}\frac{da}{(x-a)^{1-n}}\) and take the integral from \(a=0\) to \(a=x\). We have
\[\frac{\sin n\pi}{\pi}\int_0^x\frac{\varphi a.da}{(x-a)^{1-n}}=\frac{\sin n\pi}{\pi}\int_0^x\frac{da}{(x-a)^{1-n}}\int_0^a\frac{ds}{(a-x)^n},\]
so by equation (1) \NFolio{I}{100}\[s=\frac{\sin n\pi}{\pi}\int_0^x\frac{\varphi a.da}{(x-a)^{1-n}}.\]

Now let \(n=\frac{1}{2}\). We get
\[\varphi a=\int_0^a\frac{ds}{\sqrt{a-x}}\]
and
\[s=\frac{1}{\pi}\int_0^x\frac{\varphi a.da}{\sqrt{x-a}}.\]
This equation gives the arc \(s\) in terms of the abscissa \(x\), and hence the curve is completely determined.

We will apply the expression we have found to a few examples.

I. Let
\[\varphi a=\alpha_0a^{\mu_0}+\alpha_1a^{\mu_1}+\cdots+\alpha_ma^{\mu_m}=\sum\alpha a^\mu.\]
The value of \(s\) is
\[s=\frac{1}{\pi}\int_0^x\frac{da}{\sqrt{x-a}}\sum\alpha a^\mu=\frac{1}{\pi}\sum\left(\alpha\int_0^x\frac{a^\mu da}{\sqrt{x-a}}\right).\]
If we set \(a=xy\), we have
\[\int_0^x\frac{a^\mu da}{\sqrt{x-a}}=x^{\mu+\frac{1}{2}}\int_0^1\frac{y^\mu dy}{\sqrt{1-y}}=x^{\mu+\frac{1}{2}}\frac{\Gamma(\mu+1)\Gamma(\frac{1}{2})}{\Gamma(\mu+\frac{3}{2})},\]
so
\[s=\frac{\Gamma(\frac{1}{2})}{\pi}\sum\frac{\alpha\Gamma(\mu+1)}{\Gamma(\mu+\frac{3}{2})}x^{\mu+\frac{1}{2}},\]
or, since \(\Gamma(\frac{1}{2})=\sqrt{\pi}\),
\[s=\sqrt{\frac{x}{\pi}}\left[\alpha_0\frac{\Gamma(\mu_0+1)}{\Gamma(\mu_0+\frac{3}{2})}x^{\mu_0}+\alpha_1\frac{\Gamma(\mu_1+1)}{\Gamma(\mu_1+\frac{3}{2})}x^{\mu_1}+\cdots+\alpha_m\frac{\Gamma(\mu_m+1)}{\Gamma(\mu_m+\frac{3}{2})}x^{\mu_m}\right].\]

If we suppose, for example, that \(m=0\), \(\mu_0=0\), that is, that the curve we are looking for is an isochrone, we find
\[s=\sqrt{\frac{x}{\pi}}\alpha_0\frac{\Gamma(1)}{\Gamma(\frac{3}{2})}=\frac{\alpha_0}{\frac{1}{2}\Gamma(\frac{1}{2})}\sqrt{\frac{x}{\pi}}=\frac{2\alpha_0}{\pi}\sqrt{x}.\]
Now \(s=\frac{2\alpha_0}{\pi}\sqrt{x}\) is the familiar equation of the cycloid.

\NFolio{I}{101}II. Suppose that
\[\begin{aligned} &\varphi a\quad\text{from}\quad a=0\quad\text{to}\quad a=a_0,\quad\text{is equal to}\quad\varphi_0a\\ &\varphi a\quad\text{from}\quad a=a_0\quad\text{to}\quad a=a_1,\quad\text{is equal to}\quad\varphi_1a\\ &\varphi a\quad\text{from}\quad a=a_1\quad\text{to}\quad a=a_2,\quad\text{is equal to}\quad\varphi_2a\\ &\Dots\\ &\varphi a\quad\text{from}\quad a=a_{m-1}\quad\text{to}\quad a=a_m,\quad\text{is equal to}\quad\varphi_ma. \end{aligned}\]
Then we have
\[\begin{aligned} &\pi s=\int_0^x\frac{\varphi_0a.da}{\sqrt{x-a}},\quad\text{from}\quad x=0\quad\text{to}\quad x=a_0,\\ &\pi s=\int_0^{a_0}\frac{\varphi_0a.da}{\sqrt{x-a}}+\int_{a_0}^x\frac{\varphi_1a.da}{\sqrt{x-a}},\quad\text{from}\quad x=a_0\quad\text{to}\quad x=a_1,\\ &\pi s=\int_0^{a_0}\frac{\varphi_0a.da}{\sqrt{x-a}}+\int_{a_0}^{a_1}\frac{\varphi_1a.da}{\sqrt{x-a}}+\int_{a_1}^x\frac{\varphi_2a.da}{\sqrt{x-a}},\quad\text{from}\quad x=a_1\quad\text{to}\quad x=a_2,\\ &\Dots\\ &\pi s=\int_0^{a_0}\frac{\varphi_0a.da}{\sqrt{x-a}}+\int_{a_0}^{a_1}\frac{\varphi_1a.da}{\sqrt{x-a}}+\cdots+\int_{a_{m-2}}^{a_{m-1}}\frac{\varphi_{m-1}a.da}{\sqrt{x-a}}+\int_{a_{m-1}}^x\frac{\varphi_ma.da}{\sqrt{x-a}},\\ &\qquad\text{from}\quad x=a_{m-1}\quad\text{to}\quad x=a_m, \end{aligned}\]
where we must note that the functions \(\varphi_0a\), \(\varphi_1a\), \(\varphi_2a\ldots\varphi_ma\) must be such that
\[\varphi_0a_0=\varphi_1a_0,\quad\varphi_1a_1=\varphi_2a_1,\quad\varphi_2a_2=\varphi_3a_2,\quad\text{etc.,},\]
for the function \(\varphi a\) must necessarily be continuous.

\PaperStart{I-10}{2}{I, X. A generalization of the binomial formula}{1}
\NFolio{I}{102}\PaperNo{X.}
\PaperTitle{Proof of an expression of which the binomial formula is a particular case}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 1, Berlin 1826.}
\ShortRule
The expression is as follows:
\[\begin{aligned} (x+\alpha)^n=x^n&+\frac{n}{1}\alpha(x+\beta)^{n-1}+\frac{n(n-1)}{1.2}\alpha(\alpha-2\beta)(x+2\beta)^{n-2}+\cdots\\ &+\frac{n(n-1)\ldots(n-\mu+1)}{1.2\ldots\mu}\alpha(\alpha-\mu\beta)^{\mu-1}(x+\mu\beta)^{n-\mu}+\cdots\\ &+\frac{n}{1}\alpha(\alpha-(n-1)\beta)^{n-2}(x+(n-1)\beta)+\alpha(\alpha-n\beta)^{n-1}; \end{aligned}\]
\(x\), \(\alpha\), and \(\beta\) are arbitrary quantities, and \(n\) is a positive integer.

When \(n=0\), the expression gives
\[(x+\alpha)^0=x^0,\]
as required. Now we can prove as follows that if the expression holds for \(n=m\), it must also hold for \(n=m+1\), that is, that it is true in general.

Let
\[\begin{aligned} (x+\alpha)^m=x^m&+\frac{m}{1}\alpha(x+\beta)^{m-1}+\frac{m(m-1)}{1.2}\alpha(\alpha-2\beta)(x+2\beta)^{m-2}+\cdots\\ &+\frac{m}{1}\alpha(\alpha-(m-1)\beta)^{m-2}(x+(m-1)\beta)+\alpha(\alpha-m\beta)^{m-1}. \end{aligned}\]
Multiplying by \((m+1)dx\) and integrating, we find \NFolio{I}{103}\[\begin{aligned} (x+\alpha)^{m+1}=x^{m+1}&+\frac{m+1}{1}\alpha(x+\beta)^m+\frac{(m+1)m}{1.2}\alpha(\alpha-2\beta)(x+2\beta)^{m-1}+\cdots\\ &+\frac{m+1}{1}\alpha(\alpha-m\beta)^{m-1}(x+m\beta)+C, \end{aligned}\]
with \(C\) the arbitrary constant. To find its value, set \(x=-(m+1)\beta\). The last two equations give
\[\begin{gathered} (\alpha-(m+1)\beta)^m=(-1)^m\left[(m+1)^m\beta^m-m^m\alpha\beta^{m-1}\right.\\ \left.+\frac{m}{2}(m-1)^{m-1}\alpha(\alpha-2\beta)\beta^{m-2}-\frac{m(m-1)}{2.3}(m-2)^{m-2}\alpha(\alpha-3\beta)^2\beta^{m-3}+\cdots\right],\\ (\alpha-(m+1)\beta)^{m+1}=(-1)^{m+1}\left[(m+1)^{m+1}\beta^{m+1}-(m+1)m^m\alpha\beta^m\right.\\ \left.+\frac{(m+1)m}{2}(m-1)^{m-1}\alpha(\alpha-2\beta)\beta^{m-1}-\cdots\right]+C. \end{gathered}\]
Multiplying the first of these equations by \((m+1)\beta\) and adding the product to the second, we find
\[C=(\alpha-(m+1)\beta)^{m+1}+(m+1)\beta(\alpha-(m+1)\beta)^m,\]
or
\[C=\alpha(\alpha-(m+1)\beta)^m.\]

It follows that the given equation holds for \(n=m+1\) as well. Now it holds for \(n=0\), so it holds for \(n=0\), \(1\), \(2\), \(3\) etc., that is, for every positive integer value of \(n\).

If we set \(\beta=0\), we get the binomial formula. If we set \(\alpha=-x\), we find
\[\begin{aligned} 0=x^n-\frac{n}{1}x(x+\beta)^{n-1}&+\frac{n(n-1)}{1.2}x(x+2\beta)^{n-1}\\ &-\frac{n(n-1)(n-2)}{1.2.3}x(x+3\beta)^{n-1}+\cdots,\end{aligned}\]
or, dividing by \(x\),
\[\begin{aligned} 0=x^{n-1}-\frac{n}{1}(x+\beta)^{n-1}&+\frac{n(n-1)}{1.2}(x+2\beta)^{n-1}\\ &-\frac{n(n-1)(n-2)}{1.2.3}(x+3\beta)^{n-1}+\cdots,\end{aligned}\]
which is already known, since the right-hand side of this equation is nothing other than
\[(-1)^n\Delta^n(x^{n-1}),\]
with the constant difference set equal to \(\beta\).

\ShortRule
\PaperStart{I-11}{2}{I, XI. The integration of ϱdx/√R}{1}
\NFolio{I}{104}\PaperNo{XI.}
\PaperTitle{On the integration of the differential formula $\frac{\varrho dx}{\sqrt{R}}$, where $R$ and $\varrho$ are integral functions}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 1, Berlin 1826.}
\ShortRule
\Head{1.}
If we differentiate with respect to \(x\) the expression
\[z=\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}},\tag{1}\]
where \(p\), \(q\) and \(R\) are integral functions of a variable quantity \(x\), we get
\[dz=\frac{dp+d(q\sqrt{R})}{p+q\sqrt{R}}-\frac{dp-d(q\sqrt{R})}{p-q\sqrt{R}},\]
or
\[dz=\frac{(p-q\sqrt{R})[dp+d(q\sqrt{R})]-(p+q\sqrt{R})[dp-d(q\sqrt{R})]}{p^2-q^2R},\]
that is,
\[dz=\frac{2pd(q\sqrt{R})-2dp.q\sqrt{R}}{p^2-q^2R}.\]
Now
\[d(q\sqrt{R})=dq\sqrt{R}+\frac{1}{2}q\frac{dR}{\sqrt{R}},\]
so by substitution we have
\[dz=\frac{pqdR+2(pdq-qdp)R}{(p^2-q^2R)\sqrt{R}}.\]
\NFolio{I}{105}Consequently, on setting
\[\begin{gathered} pq\frac{dR}{dx}+2\left(p\frac{dq}{dx}-q\frac{dp}{dx}\right)R=M,\\ p^2-q^2R=N, \end{gathered}\tag{2}\]
we have
\[dz=\frac{Mdx}{N\sqrt{R}},\tag{3}\]
where, as is easy to see, \(M\) and \(N\) are integral functions of \(x\). Now, since \(z\) is equal to \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\), integrating gives
\[\int\frac{Mdx}{N\sqrt{R}}=\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}.\tag{4}\]

It follows that in the differential \(\frac{\varrho dx}{\sqrt{R}}\) we can find infinitely many different forms for the rational function \(\varrho\) that make this differential integrable by logarithms, namely by an expression of the form \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\). As we see from equations (2), the function \(\varrho\) contains, besides \(R\), two more indeterminate functions \(p\) and \(q\); it is these functions that determine it.

We can turn the question around and ask whether it is possible to choose the functions \(p\) and \(q\) so that \(\varrho\) or \(\frac{M}{N}\) takes a given definite form. Solving this problem leads to a host of interesting results, each of which we must regard as a property of the functions of the form \(\int\frac{\varrho dx}{\sqrt{R}}\). In this memoir I will confine myself to the case in which \(\frac{M}{N}\) is an integral function of \(x\), and try to solve this general problem:

“Find all differentials of the form \(\frac{\varrho dx}{\sqrt{R}}\), with \(\varrho\) and \(R\) integral functions of \(x\), whose integrals can be expressed by a function of the form \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\).”

\NFolio{I}{106}\Head{2.}
Differentiating the equation
\[N=p^2-q^2R\]
gives
\[dN=2pdp-2qdq.R-q^2dR;\]
so multiplying by \(p\) gives
\[pdN=2p^2dp-2pqdq.R-pq^2dR,\]
that is, when we replace \(p^2\) by its value \(N+q^2R\),
\[pdN=2Ndp+2q^2dp.R-2pqdq.R-pq^2dR,\]
or
\[pdN=2Ndp-q[2(pdq-qdp)R+pqdR].\]
So, since by (2)
\[2(pdq-qdp)R+pqdR=Mdx,\]
we have
\[pdN=2Ndp-qMdx,\]
or
\[qM=2N\frac{dp}{dx}-p\frac{dN}{dx},\]
and thus
\[\frac{M}{N}=\left(2\frac{dp}{dx}-p\frac{dN}{Ndx}\right):q.\tag{5}\]
Now \(\frac{M}{N}\) has to be an integral function of \(x\); denoting this function by \(\varrho\), we have
\[q\varrho=2\frac{dp}{dx}-p\frac{dN}{Ndx}.\]
It follows that \(p\frac{dN}{Ndx}\) must be an integral function of \(x\). Setting
\[N=(x+a)^m(x+a_1)^{m_1}\cdots(x+a_n)^{m_n},\]
we have
\[\frac{dN}{Ndx}=\frac{m}{x+a}+\frac{m_1}{x+a_1}+\cdots+\frac{m_n}{x+a_n},\]
\NFolio{I}{107}so the expression
\[p\left(\frac{m}{x+a}+\frac{m_1}{x+a_1}+\cdots+\frac{m_n}{x+a_n}\right)\]
must likewise be an integral function, which cannot hold unless the product \((x+a)\cdots(x+a_n)\) is a factor of \(p\). We must therefore have
\[p=(x+a)\cdots(x+a_n)p_1,\]
with \(p_1\) an integral function. Now
\[N=p^2-q^2R,\]
so
\[(x+a)^m\cdots(x+a_n)^{m_n}=p_1^2(x+a)^2(x+a_1)^2\cdots(x+a_n)^2-q^2R.\]
Since \(R\) has no factor of the form \((x+a)^2\), and since we can always suppose that \(p\) and \(q\) have no common factor, it is clear that
\[m=m_1=\cdots=m_n=1,\]
and that
\[R=(x+a)(x+a_1)\cdots(x+a_n)R_1,\]
with \(R_1\) an integral function. So we have
\[N=(x+a)(x+a_1)\cdots(x+a_n),\quad R=NR_1,\]
that is, \(N\) must be a factor of \(R\). Likewise we have \(p=Np_1\). Substituting these values of \(R\) and \(p\) in equations (2), we find the following two equations:
\[\begin{gathered} p_1^2N-q^2R_1=1,\\ \frac{M}{N}=p_1q\frac{dR}{dx}+2\left(p\frac{dq}{dx}-q\frac{dp}{dx}\right)R_1=\varrho. \end{gathered}\tag{6}\]
The first of these equations determines the form of the functions \(p_1\), \(q\), \(N\) and \(R_1\); once these are determined, the second equation gives the function \(\varrho\). We can also find this last function from equation (5).

\Head{3.}
Now everything depends on the equation
\[p_1^2N-q^2R_1=1.\tag{7}\]
This equation can of course be solved by the ordinary method of undetermined \NFolio{I}{108}coefficients, but using this method here would be extremely lengthy and would scarcely lead to a general result. So I will take another route, like the one used to solve indeterminate equations of the second degree in two unknowns. The only difference is that instead of integers we will have to deal with integral functions. Since we will often need to speak of the degree of a function in what follows, I will use the letter \(\delta\) to denote this degree, so that \(\delta P\) denotes the degree of the function \(P\), for example,
\[\begin{gathered} \delta(x^m+ax^{m-1}+\cdots)=m,\\ \delta\left(\frac{x^5+cx}{x^3+e}\right)=2,\\ \delta\left(\frac{x+e}{x^2+k}\right)=-1,\quad\text{etc.}\end{gathered}\]
Moreover, it is clear that the following equations hold:
\[\begin{aligned} \delta(PQ)&=\delta P+\delta Q,\\ \delta\left(\frac{P}{Q}\right)&=\delta P-\delta Q,\\ \delta(P^m)&=m\delta P; \end{aligned}\]
and further
\[\delta(P+P')=\delta P\]
if \(\delta P'\) is less than \(\delta P\). Likewise, for brevity I will denote the integral part of a rational function \(u\) by \(Eu\), so that
\[u=Eu+u',\]
where \(\delta u'\) is negative. It is clear that
\[E(s+s')=Es+Es',\]
so when \(\delta s'\) is negative,
\[E(s+s')=Es.\]
We have the following theorem about this symbol:

“When the three rational functions \(u\), \(v\) and \(z\) have the property that
\[u^2=v^2+z,\]
\NFolio{I}{109}we have, if \(\delta z<\delta v\),
\[Eu=\pm Ev.\text{”}\]

For by definition we have
\[\begin{aligned} u&=Eu+u',\\ v&=Ev+v', \end{aligned}\]
with \(\delta u'\) and \(\delta v'\) negative; so, substituting these values in the equation \(u^2=v^2+z\), we get
\[(Eu)^2+2u'Eu+u'^2=(Ev)^2+2v'Ev+v'^2+z.\]
It follows that
\[(Eu)^2-(Ev)^2=z+v'^2-u'^2+2v'Ev-2u'Eu=t,\]
or
\[(Eu+Ev)(Eu-Ev)=t.\]
It is easy to see that \(\delta t<\delta v\); on the other hand, \(\delta(Eu+Ev)(Eu-Ev)\) is at least equal to \(\delta v\) if \((Eu+Ev)(Eu-Ev)\) is not equal to zero. So \((Eu+Ev)(Eu-Ev)\) must necessarily be zero, which gives
\[Eu=\pm Ev\quad\text{c. q. f. d.}.\]

It is clear that equation (7) cannot hold unless we have
\[\delta(Np_1^2)=\delta(R_1q^2),\]
that is,
\[\delta N+2\delta p_1=\delta R_1+2\delta q,\]
which gives
\[\delta(NR_1)=2(\delta q-\delta p_1+\delta R_1).\]
The highest exponent of the function \(R\) must therefore be an even number. Let \(\delta N=n-m\), \(\delta R_1=n+m\).

\Head{4.}
With this settled, in place of the equation
\[p_1^2N-q^2R_1=1,\]
I will take the following one:
\[p_1^2N-q^2R_1=v,\tag{8}\]
\NFolio{I}{110}where \(v\) is an integral function of degree less than \(\frac{\delta N+\delta R_1}{2}\). This equation, as we see, is more general; it can be solved by the same procedure.

Let \(t\) be the integral part of the rational function \(\frac{R_1}{N}\), and let \(t'\) be the remainder; with this settled, we have
\[R_1=Nt+t',\tag{9}\]
and it is clear that \(t\) must be of degree \(2m\) when \(\delta N=n-m\) and \(\delta R_1=n+m\). Substituting this expression for \(R_1\) in equation (8) gives
\[(p_1^2-q^2t)N-q^2t'=v.\tag{10}\]

Now let
\[t=t_1^2+t_1'.\tag{11}\]
We can always determine \(t_1\) so that the degree of \(t_1'\) is less than \(m\). For this, set
\[\begin{aligned} t&=\alpha_0+\alpha_1x+\cdots+\alpha_{2m}x^{2m},\\ t_1&=\beta_0+\beta_1x+\cdots+\beta_mx^m,\\ t_1'&=\gamma_0+\gamma_1x+\cdots+\gamma_{m-1}x^{m-1}. \end{aligned}\]
With this settled, equation (11) gives
\[\begin{aligned} &\alpha_{2m}x^{2m}+\alpha_{2m-1}x^{2m-1}+\alpha_{2m-2}x^{2m-2}+\cdots+\alpha_{m-1}x^{m-1}+\cdots+\alpha_1x+\alpha_0\\ &\quad=\beta_m^2x^{2m}+2\beta_m\beta_{m-1}x^{2m-1}+(\beta_{m-1}^2+2\beta_m\beta_{m-2})x^{2m-2}+\cdots\\ &\qquad+\gamma_{m-1}x^{m-1}+\gamma_{m-2}x^{m-2}+\cdots+\gamma_1x+\gamma_0. \end{aligned}\]
Comparing coefficients in this equation, we find
\[\begin{aligned} \alpha_{2m}&=\beta_m^2,\\ \alpha_{2m-1}&=2\beta_m\beta_{m-1},\\ \alpha_{2m-2}&=2\beta_m\beta_{m-2}+\beta_{m-1}^2,\\ \alpha_{2m-3}&=2\beta_m\beta_{m-3}+2\beta_{m-1}\beta_{m-2},\\ \alpha_{2m-4}&=2\beta_m\beta_{m-4}+2\beta_{m-1}\beta_{m-3}+\beta_{m-2}^2,\\ &\Dots\\ \alpha_m&=2\beta_m\beta_0+2\beta_{m-1}\beta_1+2\beta_{m-2}\beta_2+\cdots,\\ \gamma_{m-1}&=\alpha_{m-1}-2\beta_{m-1}\beta_0-2\beta_{m-2}\beta_1-\cdots \end{aligned}\]
\NFolio{I}{111}\[\begin{aligned} \gamma_{m-2}&=\alpha_{m-2}-2\beta_{m-2}\beta_0-2\beta_{m-3}\beta_1-\cdots,\\ &\Dots\\ \gamma_2&=\alpha_2-2\beta_2\beta_0-\beta_1^2,\\ \gamma_1&=\alpha_1-2\beta_1\beta_0,\\ \gamma_0&=\alpha_0-\beta_0^2. \end{aligned}\]
The first \(m+1\) equations always give, as is easy to see, the values of the \(m+1\) quantities \(\beta_m\), \(\beta_{m-1}\cdots\beta_0\), and the last \(m\) equations give the values of \(\gamma_0\), \(\gamma_1\), \(\gamma_2\ldots\gamma_{m-1}\). So the equation we assumed in (11) can always be satisfied.

Substituting in equation (10) the value of \(t\) from equation (11), we have
\[(p_1^2-q^2t_1^2)N-q^2(Nt_1'+t')=v,\tag{12}\]
which gives
\[\left(\frac{p_1}{q}\right)^2=t_1^2+t_1'+\frac{t'}{N}+\frac{v}{q^2N}.\]
Noting that
\[\delta\left(t_1'+\frac{t'}{N}+\frac{v}{q^2N}\right)<\delta t_1,\]
we have, by what precedes,
\[E\left(\frac{p_1}{q}\right)=\pm Et_1=\pm t_1,\]
so
\[p_1=\pm t_1q+\beta,\quad\text{where}\quad\delta\beta<\delta q,\]
or, since we can take \(t_1\) with either sign,
\[p_1=t_1q+\beta.\]
Substituting this expression for \(p_1\) in equation (12) changes it to
\[(\beta^2+2\beta t_1q)N-q^2s=v,\tag{13}\]
where for brevity we have set
\[Nt_1'+t'=s.\]
From this equation it is easy to get \NFolio{I}{112}\[\left(\frac{q}{\beta}-\frac{t_1N}{s}\right)^2=\frac{N(t_1^2N+s)}{s^2}-\frac{v}{s\beta^2},\]
or, since \(t_1^2N+s=R_1\) (for \(R_1=tN+t'\), \(s=Nt_1'+t'\), and \(t=t_1^2+t_1'\)),
\[\left(\frac{q}{\beta}-\frac{t_1N}{s}\right)^2=\frac{R_1N}{s^2}-\frac{v}{s\beta^2}.\]

Now let
\[R_1N=r^2+r',\quad\text{where}\quad\delta r'<\delta r.\]
We then have
\[\left(\frac{q}{\beta}-\frac{t_1N}{s}\right)^2=\left(\frac{r}{s}\right)^2+\frac{r'}{s^2}-\frac{v}{s\beta^2}.\]
Now it is easy to see that
\[\delta\left(\frac{r'}{s^2}-\frac{v}{s\beta^2}\right)<\delta\left(\frac{r}{s}\right),\]
so
\[E\left(\frac{q}{\beta}-\frac{t_1N}{s}\right)=E\left(\frac{r}{s}\right),\]
and hence
\[E\left(\frac{q}{\beta}\right)=E\left(\frac{r+t_1N}{s}\right).\]
So, setting
\[E\left(\frac{r+t_1N}{s}\right)=2\mu,\]
we have
\[q=2\mu\beta+\beta_1,\quad\text{where}\quad\delta\beta_1<\delta\beta.\]
Substituting this expression for \(q\) in equation (13), we have
\[\beta^2N+2\beta t_1N(2\mu\beta+\beta_1)-s(4\mu^2\beta^2+4\mu\beta_1\beta+\beta_1^2)=v,\]
that is,
\[\beta^2(N+4\mu t_1N-4s\mu^2)+2(t_1N-2\mu s)\beta\beta_1-s\beta_1^2=v.\]
Setting, for brevity,
\[\begin{gathered} s_1=N+4\mu t_1N-4s\mu^2,\\ t_1N-2\mu s=-r_1, \end{gathered}\tag{14}\]
we get
\[s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=v.\tag{15}\]
Since \(E\left(\frac{r+t_1N}{s}\right)=2\mu\), we have \NFolio{I}{113}\[r+t_1N=2s\mu+\varepsilon,\quad\text{where}\quad\delta\varepsilon<\delta s,\]
so the last of equations (14) gives
\[r_1=r-\varepsilon.\]

Multiplying the expression for \(s_1\) by \(s\), we get
\[ss_1=Ns+4\mu t_1Ns-4s^2\mu^2=Ns+t_1^2N^2-(2s\mu-t_1N)^2.\]
Now \(2s\mu-t_1N=r_1\), so
\[ss_1=Ns+t_1^2N^2-r_1^2,\quad\text{and}\quad r_1^2+ss_1=N(s+t_1^2N).\]
Moreover, we have
\[s+t_1^2N=R_1,\]
so
\[r_1^2+ss_1=NR_1=R.\tag{16}\]
From what precedes we have \(R=r^2+r'\), so
\[r^2-r_1^2=ss_1-r',\quad(r+r_1)(r-r_1)=ss_1-r'.\]
Now, since \(\delta r'<\delta r\), it follows from this equation that
\[\delta(ss_1)=\delta(r+r_1)(r-r_1),\]
that is, since \(r-r_1=\varepsilon\), where \(\delta\varepsilon<\delta r\),
\[\delta s+\delta s_1=\delta r+\delta\varepsilon.\]
Now \(\delta s>\delta\varepsilon\), so
\[\delta s_1<\delta r.\]
We also have \(s=Nt_1'+t'\), with \(\delta t'<\delta N\) and \(\delta t_1'<\delta t_1\), so
\[\delta s<\delta N+\delta t_1.\]
But \(R=N(s+t_1^2N)\), consequently
\[\delta R=2\delta t_1+2\delta N,\]
and since \(\delta R=2\delta r=2\delta r_1\), we have
\[\delta t_1+\delta N=\delta r_1.\]
We conclude that
\[\delta s<\delta r_1.\]

\NFolio{I}{114}So the equation \(p_1^2N-q^2R_1=v\) is transformed into the following one:
\[s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=v,\]
where
\[\delta r_1=\frac{1}{2}\delta R=n,\quad\delta\beta_1<\delta\beta,\quad\delta s<n,\quad\delta s_1<n.\]
We get this equation, as we have just seen, by setting
\[\begin{aligned} p_1&=t_1q+\beta,\\ q&=2\mu\beta+\beta_1, \end{aligned}\tag{17}\]
with \(t_1\) determined by the equation
\[t=t_1^2+t_1',\quad\text{where}\quad\delta t_1'<\delta t_1,\quad t=E\left(\frac{R_1}{N}\right),\]
and \(\mu\) by the equation
\[2\mu=E\left(\frac{r+t_1N}{s}\right),\]
where
\[r^2+r'=R_1N,\quad s=Nt_1'+R_1-Nt.\]
Moreover, we have
\[\left\{\begin{aligned} &r_1=2\mu s-t_1N,\\ &s_1=N+4\mu t_1N-4s\mu^2,\\ &r_1^2+ss_1=R_1N=R. \end{aligned}\right.\tag{18}\]
We now come to equation (15).

\Head{5.}
\Head{\emph{Solving the equation: \(s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=v\), where \(\delta s<\delta r_1\), \(\delta s_1<\delta r_1\), \(\delta v<\delta r_1\), \(\delta\beta_1<\delta\beta\).}}
Dividing the equation
\[s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=v\tag{19}\]
by \(s_1\beta_1^2\), we get
\[\frac{\beta^2}{\beta_1^2}-2\frac{r_1}{s_1}\frac{\beta}{\beta_1}-\frac{s}{s_1}=\frac{v}{s_1\beta_1^2},\]
so
\[\left(\frac{\beta}{\beta_1}-\frac{r_1}{s_1}\right)^2=\left(\frac{r_1}{s_1}\right)^2+\frac{s}{s_1}+\frac{v}{s_1\beta_1^2}.\]
\NFolio{I}{115}From this, noting that \(\delta\left(\frac{s}{s_1}+\frac{v}{s_1\beta_1^2}\right)<\delta\left(\frac{r_1}{s_1}\right)\), we get
\[E\left(\frac{\beta}{\beta_1}-\frac{r_1}{s_1}\right)=\pm E\left(\frac{r_1}{s_1}\right),\]
so
\[E\left(\frac{\beta}{\beta_1}\right)=E\left(\frac{r_1}{s_1}\right)\cdot(1\pm 1),\]
where we must take the sign \(+\), since the other sign would give \(E\left(\frac{\beta}{\beta_1}\right)=0\); hence
\[E\left(\frac{\beta}{\beta_1}\right)=2E\left(\frac{r_1}{s_1}\right).\]
Consequently, on setting
\[E\left(\frac{r_1}{s_1}\right)=\mu_1,\]
we have
\[\beta=2\beta_1\mu_1+\beta_2,\quad\text{where}\quad\delta\beta_2<\delta\beta_1.\]
Substituting this value of \(\beta\) in the given equation, we have
\[s_1(\beta_2^2+4\beta_1\beta_2\mu_1+4\mu_1^2\beta_1^2)-2r_1\beta_1(\beta_2+2\mu_1\beta_1)-s\beta_1^2=v,\]
or
\[s_2\beta_1^2-2r_2\beta_1\beta_2-s_1\beta_2^2=-v,\tag{20}\]
where
\[r_2=2\mu_1s_1-r_1,\quad s_2=s+4r_1\mu_1-4s_1\mu_1^2.\]

The equation \(E\left(\frac{r_1}{s_1}\right)=\mu_1\) gives
\[r_1=\mu_1s_1+\varepsilon_1,\quad\text{where}\quad\delta\varepsilon_1<\delta s_1.\]
From this we get
\[\begin{aligned} r_2&=r_1-2\varepsilon_1,\\ s_2&=s+4\varepsilon_1\mu_1, \end{aligned}\]
so, as is easy to see,
\[\delta r_2=\delta r_1,\quad\delta s_2<\delta r_2.\]
Equation (19) consequently has the same form as equation (20); we can therefore apply the same operation to the latter, that is, setting \NFolio{I}{116}\[\mu_2=E\left(\frac{r_2}{s_2}\right),\quad r_2=s_2\mu_2+\varepsilon_2,\quad\beta_1=2\mu_2\beta_2+\beta_3,\]
we have
\[s_3\beta_2^2-2r_3\beta_2\beta_3-s_2\beta_3^2=v,\]
where
\[\begin{gathered} r_3=2\mu_2s_2-r_2=r_2-2\varepsilon_2,\\ s_3=s_1+4r_2\mu_2-4s_2\mu_2^2=s_1+4\varepsilon_2\mu_2,\\ \delta\beta_3<\delta\beta_2. \end{gathered}\]

Continuing this procedure, we get, after \(n-1\) transformations, the equation
\[\begin{gathered} s_n\beta_{n-1}^2-2r_n\beta_{n-1}\beta_n-s_{n-1}\beta_n^2=(-1)^{n-1}v,\\ \text{where}\quad\delta\beta_n<\delta\beta_{n-1}. \end{gathered}\tag{21}\]
The quantities \(s_n\), \(r_n\), \(\beta_n\) are determined by the following equations:
\[\begin{aligned} \beta_{n-1}&=2\mu_n\beta_n+\beta_{n+1},\\ \mu_n&=E\left(\frac{r_n}{s_n}\right),\\ r_n&=2\mu_{n-1}s_{n-1}-r_{n-1},\\ s_n&=s_{n-2}+4r_{n-1}\mu_{n-1}-4s_{n-1}\mu_{n-1}^2. \end{aligned}\]
To these equations we can add the following:
\[\begin{aligned} r_n&=\mu_ns_n+\varepsilon_n,\\ r_n&=r_{n-1}-2\varepsilon_{n-1},\\ s_n&=s_{n-2}+4\varepsilon_{n-1}\mu_{n-1}. \end{aligned}\]
Now, since the numbers \(\delta\beta\), \(\delta\beta_1\), \(\delta\beta_2\ldots\delta\beta_n\), etc., form a decreasing sequence, after a certain number of transformations we must necessarily find a \(\beta_n\) equal to zero. So let
\[\beta_m=0.\]
Equation (21) gives, on setting \(n=m\),
\[s_m\beta_{m-1}^2=(-1)^{m-1}v.\tag{22}\]

That is the general equation of condition for the solvability of equation (19); \(s_m\) depends on the functions \(s\), \(s_1\), \(r_1\), and \(\beta_{m-1}\) must be chosen so as to satisfy the condition \NFolio{I}{117}\[\delta s_m+2\delta\beta_{m-1}<\delta r.\]
Equation (22) shows that for all \(s\), \(s_1\) and \(r_1\) we can find infinitely many values of \(v\) that satisfy equation (19).

Substituting its value \((-1)^{m-1}s_m\beta_{m-1}^2\) for \(v\) in the given equation, we get
\[s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=(-1)^{m-1}s_m\beta_{m-1}^2,\]
an equation that can always be solved. It is easy to see that \(\beta\) and \(\beta_1\) have the common factor \(\beta_{m-1}\). So, if we suppose that \(\beta\) and \(\beta_1\) have no common factor, \(\beta_{m-1}\) is independent of \(x\). We can therefore set \(\beta_{m-1}=1\), which gives the equation
\[s_1\beta^2-2r_1\beta\beta_1-s\beta_1^2=(-1)^{m-1}s_m.\]

The functions \(\beta\), \(\beta_1\), \(\beta_2\ldots\) are determined from the equation
\[\beta_{n-1}=2\mu_n\beta_n+\beta_{n+1}\]
by setting \(n=1\), \(2\), \(3\ldots m-1\) in turn and noting that \(\beta_m=0\). This gives
\[\begin{aligned} \beta_{m-2}&=2\mu_{m-1}\beta_{m-1},\\ \beta_{m-3}&=2\mu_{m-2}\beta_{m-2}+\beta_{m-1},\\ \beta_{m-4}&=2\mu_{m-3}\beta_{m-3}+\beta_{m-2},\\ &\Dots\\ \beta_3&=2\mu_4\beta_4+\beta_5,\\ \beta_2&=2\mu_3\beta_3+\beta_4,\\ \beta_1&=2\mu_2\beta_2+\beta_3,\\ \beta&=2\mu_1\beta_1+\beta_2. \end{aligned}\]
These equations give
\[\begin{aligned} \frac{\beta}{\beta_1}&=2\mu_1+\frac{1}{\frac{\beta_1}{\beta_2}},\\ \frac{\beta_1}{\beta_2}&=2\mu_2+\frac{1}{\frac{\beta_2}{\beta_3}},\\ &\Dots\end{aligned}\]
\NFolio{I}{118}\[\begin{aligned} \frac{\beta_{m-3}}{\beta_{m-2}}&=2\mu_{m-2}+\frac{1}{\frac{\beta_{m-2}}{\beta_{m-1}}},\\ \frac{\beta_{m-2}}{\beta_{m-1}}&=2\mu_{m-1}. \end{aligned}\]
From these, by successive substitutions, we get
\[\frac{\beta}{\beta_1}=2\mu_1+\cfrac{1}{2\mu_2+\cfrac{1}{2\mu_3+\ddots+\cfrac{1}{2\mu_{m-2}+\cfrac{1}{2\mu_{m-1}}}}}.\]
So we find the values of \(\beta\) and \(\beta_1\) by transforming this continued fraction into an ordinary fraction.

\Head{6.}
Substituting the value \((-1)^{m-1}s_m\) for \(v\) in the equation
\[p_1^2N-q^2R_1=v,\]
we have
\[p_1^2N-q^2R_1=(-1)^{m-1}s_m,\]
where
\[\begin{aligned} q&=2\mu\beta+\beta_1,\\ p_1&=t_1q+\beta, \end{aligned}\]
so
\[\frac{p_1}{q}=t_1+\frac{\beta}{q}=t_1+\frac{1}{\frac{q}{\beta}}.\]
Now
\[\frac{q}{\beta}=2\mu+\frac{\beta_1}{\beta};\]
consequently,
\[\frac{p_1}{q}=t_1+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\cfrac{1}{2\mu_2+\ddots+\cfrac{1}{2\mu_{m-1}}}}}.\]

The equation
\[p_1^2N-q^2R_1=v\]
\NFolio{I}{119}gives
\[\begin{aligned} \left(\frac{p_1}{q}\right)^2&=\frac{R_1}{N}+\frac{v}{q^2N},\\ \frac{p_1}{q}&=\sqrt{\frac{R_1}{N}+\frac{v}{q^2N}}, \end{aligned}\]
so, taking \(m\) to be infinite,
\[\frac{p_1}{q}=\sqrt{\frac{R_1}{N}};\]
hence
\[\sqrt{\frac{R_1}{N}}=t_1+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\cfrac{1}{2\mu_2+\cfrac{1}{2\mu_3+\text{etc.}}}}}.\]
We thus find the values of \(p_1\) and \(q\) by transforming the function \(\sqrt{\frac{R_1}{N}}\) into a continued fraction.\Fn{The equation above does not express an absolute equality. It only indicates in shorthand how to find the quantities \(t_1\), \(\mu\), \(\mu_1\), \(\mu_2\ldots\) If, however, the continued fraction has a value, it is always equal to \(\sqrt{\frac{R_1}{N}}\).}

\Head{7.}
Now let \(v=a\). We have
\[s_m=(-1)^{m-1}a.\]
So if the equation
\[p_1^2N-q^2R_1=a\]
is solvable, at least one of the quantities,
\[s,\quad s_1,\quad s_2\ldots s_m,\quad\text{etc.,}\]
must be independent of \(x\).

On the other hand, when one of these quantities is independent of \(x\), it is always possible to find two integral functions \(p_1\) and \(q\) that satisfy this equation. For when \(s_m=a\), we find the values of \(p_1\) and \(q\) by transforming the continued fraction \NFolio{I}{120}\[\frac{p_1}{q}=t_1+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\cfrac{1}{2\mu_2+\ddots+\cfrac{1}{2\mu_{m-1}}}}}\]
into an ordinary fraction. The functions \(s\), \(s_1\), \(s_2\), etc., are in general, as is easy to see, of degree \(n-1\) when \(NR_1\) is of degree \(2n\). The equation of condition
\[s_m=a\]
therefore gives \(n-1\) equations among the coefficients of the functions \(N\) and \(R_1\); so only \(n+1\) of these coefficients can be chosen arbitrarily, and the others are determined by the equations of condition.

\Head{8.}
It follows from what precedes that we find all the values of \(R_1\) and of \(N\) that make the differential \(\frac{\varrho dx}{\sqrt{R_1N}}\) integrable by an expression of the form
\[\log\frac{p+q\sqrt{R_1N}}{p-q\sqrt{R_1N}},\]
by taking each of the quantities \(s\), \(s_1\), \(s_2\ldots s_m\) in turn to be independent of \(x\).

Since \(p=p_1N\), we likewise have
\[\int\frac{\varrho dx}{\sqrt{R_1N}}=\log\frac{p_1\sqrt{N}+q\sqrt{R_1}}{p_1\sqrt{N}-q\sqrt{R_1}},\]
or
\[\left\{\begin{aligned} &\int\frac{\varrho dx}{\sqrt{R_1N}}=\log\frac{y\sqrt{N}+\sqrt{R_1}}{y\sqrt{N}-\sqrt{R_1}},\\ &\text{where}\\ &y=t_1+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\cfrac{1}{2\mu_2+\ddots+\cfrac{1}{2\mu_{m-1}}}}}, \end{aligned}\right.\tag{23}\]
supposing \(s_m\) to be equal to a constant.

Once the quantities \(R_1\), \(N\), \(p_1\) and \(q\) have been determined in this way, we find \(\varrho\) \NFolio{I}{121}from equation (5). This equation gives, on putting \(p_1N\) in place of \(p\), and \(\varrho\) in place of \(\frac{M}{N}\),
\[\varrho=\left(p_1\frac{dN}{dx}+2N\frac{dp_1}{dx}\right):q.\]
It follows that
\[\delta\varrho=\delta p_1+\delta N-1-\delta q=\delta p-\delta q-1.\]
Now we have seen that \(\delta p-\delta q=n\), so
\[\delta\varrho=n-1.\]
So if the function \(R\) or \(R_1N\) is of degree \(2n\), the function \(\varrho\) is necessarily of degree \(n-1\).

\Head{9.}
We saw above that
\[R=R_1N;\]
but we can always suppose that the function \(N\) is constant. For we have
\[\int\frac{\varrho dx}{\sqrt{R_1N}}=\log\frac{p_1\sqrt{N}+q\sqrt{R_1}}{p_1\sqrt{N}-q\sqrt{R_1}},\]
and consequently
\[\int\frac{\varrho dx}{\sqrt{R_1N}}=\frac{1}{2}\log\left(\frac{p_1\sqrt{N}+q\sqrt{R_1}}{p_1\sqrt{N}-q\sqrt{R_1}}\right)^2=\frac{1}{2}\log\frac{p_1^2N+q^2R_1+2p_1q\sqrt{R_1N}}{p_1^2N+q^2R_1-2p_1q\sqrt{R_1N}};\]
or, setting \(p_1^2N+q^2R_1=p'\) and \(2p_1q=q'\),
\[\int\frac{2\varrho dx}{\sqrt{R}}=\log\frac{p'+q'\sqrt{R}}{p'-q'\sqrt{R}}.\]
It is clear that \(p'\) and \(q'\) have no common factor; so we can always set
\[N=1.\]
In place of the equation \(p_1^2N-q^2R_1=1\), we then have the following one:
\[p'^2-q'^2R=1,\]
\NFolio{I}{122}which we solve by setting \(N=1\) and putting \(R\) in place of \(R_1\).

With \(N=1\), it is easy to see that
\[t=R;\quad t_1=r;\quad R=r^2+s,\]
so
\[\left\{\begin{aligned} &\frac{p'}{q'}=r+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\cfrac{1}{2\mu_2+\ddots+\cfrac{1}{2\mu_{m-1}}}}},\\ &R=r^2+s,\\ &\mu=E\left(\frac{r}{s}\right),\quad r=s\mu+\varepsilon,\\ &r_1=r-2\varepsilon,\quad s_1=1+4\varepsilon\mu,\\ &\mu_1=E\left(\frac{r_1}{s_1}\right),\quad r_1=s_1\mu_1+\varepsilon_1,\\ &r_2=r_1-2\varepsilon_1,\quad s_2=s+4\varepsilon_1\mu_1,\\ &\Dots\\ &\mu_n=E\left(\frac{r_n}{s_n}\right),\quad r_n=\mu_ns_n+\varepsilon_n,\\ &r_{n+1}=r_n-2\varepsilon_n,\quad s_{n+1}=s_{n-1}+4\varepsilon_n\mu_n,\\ &\Dots\\ &\mu_{m-1}=E\left(\frac{r_{m-1}}{s_{m-1}}\right),\quad r_{m-1}=\mu_{m-1}s_{m-1}+\varepsilon_{m-1},\\ &r_m=r_{m-1}-2\varepsilon_{m-1},\quad s_m=s_{m-2}+4\varepsilon_{m-1}\mu_{m-1}=a. \end{aligned}\right.\tag{24}\]
Once we have determined the quantities \(R\), \(r\), \(\mu\), \(\mu_1\ldots\mu_{m-1}\) from these equations, we have
\[\left\{\begin{aligned} &\int\frac{\varrho dx}{\sqrt{R}}=\log\frac{p'+q'\sqrt{R}}{p'-q'\sqrt{R}},\\ &\text{where}\\ &\varrho=\frac{2}{q'}\frac{dp'}{dx}, \end{aligned}\right.\tag{25}\]
which follows from equation (5) on setting \(N=1\) in it.

\NFolio{I}{123}\Head{10.}
We can give the expression \(\log\frac{p_1\sqrt{N}+q\sqrt{R_1}}{p_1\sqrt{N}-q\sqrt{R_1}}\) a simpler form, namely,
\[\begin{aligned} \log\frac{p_1\sqrt{N}+q\sqrt{R_1}}{p_1\sqrt{N}-q\sqrt{R_1}}&=\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}\\ &+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\log\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}, \end{aligned}\]
which we can prove as follows. Let
\[\frac{\alpha_m}{\beta_m}=t_1+\cfrac{1}{2\mu+\cfrac{1}{2\mu_1+\ddots+\cfrac{1}{2\mu_{m-1}}}}.\]
By the theory of continued fractions we have
\[\alpha_m=\alpha_{m-2}+2\mu_{m-1}\alpha_{m-1},\tag{a}\]
\[\beta_m=\beta_{m-2}+2\mu_{m-1}\beta_{m-1}.\tag{b}\]
Eliminating \(\mu_{m-1}\) from these equations gives
\[\alpha_m\beta_{m-1}-\beta_m\alpha_{m-1}=-(\alpha_{m-1}\beta_{m-2}-\beta_{m-1}\alpha_{m-2}),\]
so
\[\alpha_m\beta_{m-1}-\beta_m\alpha_{m-1}=(-1)^{m-1},\]
as we know.

Equations (a) and (b) also give
\[\begin{aligned} \alpha_m^2&=\alpha_{m-2}^2+4\alpha_{m-1}\alpha_{m-2}\mu_{m-1}+4\mu_{m-1}^2\alpha_{m-1}^2,\\ \beta_m^2&=\beta_{m-2}^2+4\beta_{m-1}\beta_{m-2}\mu_{m-1}+4\mu_{m-1}^2\beta_{m-1}^2. \end{aligned}\]
It follows that
\[\begin{gathered} \alpha_m^2N-\beta_m^2R_1=\alpha_{m-2}^2N-\beta_{m-2}^2R_1\\ +4\mu_{m-1}(\alpha_{m-1}\alpha_{m-2}N-\beta_{m-1}\beta_{m-2}R_1)+4\mu_{m-1}^2(\alpha_{m-1}^2N-\beta_{m-1}^2R_1). \end{gathered}\]
Now we have
\[\begin{aligned} \alpha_m^2N-\beta_m^2R_1&=(-1)^{m-1}s_m,\\ \alpha_{m-1}^2N-\beta_{m-1}^2R_1&=(-1)^{m-2}s_{m-1},\\ \alpha_{m-2}^2N-\beta_{m-2}^2R_1&=(-1)^{m-3}s_{m-2}, \end{aligned}\]
\NFolio{I}{124}so, by substitution,
\[s_m=s_{m-2}+4(-1)^{m-1}\mu_{m-1}(\alpha_{m-1}\alpha_{m-2}N-\beta_{m-1}\beta_{m-2}R_1)-4\mu_{m-1}^2s_{m-1}.\]
But from what precedes we have
\[s_m=s_{m-2}+4\mu_{m-1}r_{m-1}-4s_{m-1}\mu_{m-1}^2,\]
so
\[r_{m-1}=(-1)^{m-1}(\alpha_{m-1}\alpha_{m-2}N-\beta_{m-1}\beta_{m-2}R_1).\]

Let
\[z_m=\alpha_m\sqrt{N}+\beta_m\sqrt{R_1},\quad\text{and}\quad z_m'=\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}.\]
Multiplying, we have
\[z_mz_{m-1}'=\alpha_m\alpha_{m-1}N-\beta_m\beta_{m-1}R_1-(\alpha_m\beta_{m-1}-\alpha_{m-1}\beta_m)\sqrt{NR_1};\]
but we have just seen that
\[\alpha_m\beta_{m-1}-\alpha_{m-1}\beta_m=(-1)^{m-1},\quad\alpha_m\alpha_{m-1}N-\beta_m\beta_{m-1}R_1=(-1)^mr_m.\]
From this we get
\[z_mz_{m-1}'=(-1)^m(r_m+\sqrt{R}),\]
and in the same way
\[z_m'z_{m-1}=(-1)^m(r_m-\sqrt{R}).\]
Dividing, we get
\[\frac{z_m}{z_m'}\frac{z_{m-1}'}{z_{m-1}}=\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}},\]
or, multiplying by \(\frac{z_{m-1}}{z_{m-1}'}\),
\[\frac{z_m}{z_m'}=\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}\frac{z_{m-1}}{z_{m-1}'}.\]

Setting \(m=1\), \(2\), \(3\ldots m\) in turn, we have
\[\begin{aligned} \frac{z_1}{z_1'}&=\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}\frac{z_0}{z_0'}\\ \frac{z_2}{z_2'}&=\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}\frac{z_1}{z_1'}\\ &\Dots\end{aligned}\]
\NFolio{I}{125}\[\frac{z_m}{z_m'}=\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}\frac{z_{m-1}}{z_{m-1}'},\]
which gives
\[\frac{z_m}{z_m'}=\frac{z_0}{z_0'}\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}\frac{r_3+\sqrt{R}}{r_3-\sqrt{R}}\cdots\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}.\]
Now we have
\[\begin{aligned} z_0&=\alpha_0\sqrt{N}+\beta_0\sqrt{R_1}=t_1\sqrt{N}+\sqrt{R_1},\\ z_0'&=\alpha_0\sqrt{N}-\beta_0\sqrt{R_1}=t_1\sqrt{N}-\sqrt{R_1}, \end{aligned}\]
and
\[\frac{z_m}{z_m'}=\frac{\alpha_m\sqrt{N}+\beta_m\sqrt{R_1}}{\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}},\]
so
\[\frac{\alpha_m\sqrt{N}+\beta_m\sqrt{R_1}}{\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}}=\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}\cdot\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}\cdot\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}\cdots\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}},\]
and, taking logarithms,
\[\begin{gathered} \log\frac{\alpha_m\sqrt{N}+\beta_m\sqrt{R_1}}{\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}}\\ =\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\log\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}, \end{gathered}\tag{26}\]
which was to be proved.

\Head{11.}
Differentiating the expression \(z=\log\frac{\alpha_m\sqrt{N}+\beta_m\sqrt{R_1}}{\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}}\), we have, after suitable simplifications,
\[dz=\frac{2(\alpha_md\beta_m-\beta_md\alpha_m)NR_1-\alpha_m\beta_m(R_1dN-NdR_1)}{(\alpha_m^2N-\beta_m^2R_1)\sqrt{NR_1}}.\]
Now we have
\[\alpha_m^2N-\beta_m^2R_1=(-1)^{m-1}s_m,\]
so, setting
\[(-1)^{m-1}\varrho_m=2\left(\alpha_m\frac{d\beta_m}{dx}-\beta_m\frac{d\alpha_m}{dx}\right)NR_1-\alpha_m\beta_m\left(\frac{R_1dN-NdR_1}{dx}\right),\tag{27}\]
\NFolio{I}{126}we have
\[dz=\frac{\varrho_m}{s_m}\frac{dx}{\sqrt{NR_1}},\]
and
\[z=\int\frac{\varrho_m}{s_m}\frac{dx}{\sqrt{NR_1}}.\]
Hence
\[\int\frac{\varrho_m}{s_m}\frac{dx}{\sqrt{NR_1}}=\log\frac{\alpha_m\sqrt{N}+\beta_m\sqrt{R_1}}{\alpha_m\sqrt{N}-\beta_m\sqrt{R_1}},\]
or
\[\int\frac{\varrho_m}{s_m}\frac{dx}{\sqrt{R}}=\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}.\tag{28}\]

In this expression \(s_m\) is at most of degree \((n-1)\), and \(\varrho_m\) is necessarily of degree \((n-1+\delta s_m)\), which we can check as follows. Differentiating the equation
\[\alpha_m^2N-\beta_m^2R_1=(-1)^{m-1}s_m,\tag{29}\]
we find the following:
\[2\alpha_md\alpha_mN+\alpha_m^2dN-2\beta_md\beta_m.R_1-\beta_m^2dR_1=(-1)^{m-1}ds_m,\]
or, multiplying by \(\alpha_mN\),
\[\alpha_m^2N(2Nd\alpha_m+\alpha_mdN)-2\alpha_m\beta_md\beta_mNR_1-\beta_m^2\alpha_mNdR_1=(-1)^{m-1}\alpha_mNds_m.\]
Putting the value of \(\alpha_m^2N\) from equation (29) in its place here gives
\[\begin{aligned} (-1)^{m-1}s_m(2Nd\alpha_m+\alpha_mdN)+\beta_m[2NR_1\beta_md\alpha_m&+\alpha_m\beta_mR_1dN-2\alpha_md\beta_mNR_1\\ &-\beta_m\alpha_mNdR_1]=(-1)^{m-1}\alpha_mNds_m, \end{aligned}\]
that is,
\[\begin{aligned} \beta_m[2(\alpha_md\beta_m-\beta_md\alpha_m)&NR_1-\alpha_m\beta_m(R_1dN-NdR_1)]\\ &=(-1)^{m-1}[s_m(2Nd\alpha_m+\alpha_mdN)-\alpha_mNds_m]. \end{aligned}\]
By equation (27), the left-hand side of this equation is equal to \(\beta_m(-1)^{m-1}\varrho_mdx\); so we have
\[\beta_m\varrho_m=s_m\left(\frac{2Nd\alpha_m}{dx}+\frac{\alpha_mdN}{dx}\right)-\alpha_m\frac{Nds_m}{dx}.\tag{30}\]
\NFolio{I}{127}Since \(\delta s_m<n\), the right-hand side of this equation is necessarily of degree \((\delta s_m+\delta N+\delta\alpha_m-1)\), as is easy to see; so
\[\delta\varrho_m=\delta s_m+\delta N+\delta\alpha_m-\delta\beta_m-1.\]
Now it follows from equation (29) that
\[2\delta\alpha_m+\delta N=2\delta\beta_m+\delta R_1,\]
so
\[\delta\varrho_m=\delta s_m+\frac{\delta N+\delta R_1}{2}-1;\]
or, since \(\delta N+\delta R_1=2n\),
\[\delta\varrho_m=\delta s_m+n-1,\]
that is, \(\varrho_m\) is necessarily of degree \((\delta s_m+n-1)\). It follows from this that the function \(\frac{\varrho_m}{s_m}\) is of degree \((n-1)\).

Setting \(N=1\) in formula (28), we have \(t_1=r\), and consequently
\[\int\frac{\varrho_mdx}{s_m\sqrt{R}}=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}},\tag{31}\]
where, by equation (30),
\[\beta_m\varrho_m=2s_m\frac{d\alpha_m}{dx}-\alpha_m\frac{ds_m}{dx}.\]

Equation (28) gives, on setting \(s_m=a\),
\[\begin{gathered} \int\frac{\varrho_mdx}{a\sqrt{R}}=\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}\\ \text{where}\quad\beta_m\varrho_m=a\left(2N\frac{d\alpha_m}{dx}+\alpha_m\frac{dN}{dx}\right), \end{gathered}\tag{32}\]
and when \(N=1\),
\[\begin{gathered} \int\frac{\varrho_mdx}{\sqrt{R}}=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}},\\ \text{where}\quad\varrho_m=\frac{2}{\beta_m}\frac{d\alpha_m}{dx}. \end{gathered}\tag{33}\]

From what precedes, this formula has the same generality as formula \NFolio{I}{128}(32), and gives all the integrals of the form \(\int\frac{\varrho dx}{\sqrt{R}}\), with \(\varrho\) and \(R\) integral functions, that are expressible by a logarithmic function of the form \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\).

\Head{12.}
In equation (28) the function \(\frac{\varrho_m}{s_m}\) is given by equation (30). But we can express this function more conveniently using the quantities \(t_1\), \(r_1\), \(r_2\), etc., \(\mu\), \(\mu_1\), \(\mu_2\), etc. For let
\[z_m=\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}.\]
Differentiating, we have
\[dz_m=\frac{dr_m+\frac{1}{2}\frac{dR}{\sqrt{R}}}{r_m+\sqrt{R}}-\frac{dr_m-\frac{1}{2}\frac{dR}{\sqrt{R}}}{r_m-\sqrt{R}},\]
or, simplifying,
\[dz_m=\frac{r_mdR-2Rdr_m}{r_m^2-R}\frac{1}{\sqrt{R}}.\tag{33'}\]
Now we found above that
\[s_m=s_{m-2}+4\mu_{m-1}r_{m-1}-4s_{m-1}\mu_{m-1}^2,\]
so, multiplying by \(s_{m-1}\),
\[s_ms_{m-1}=s_{m-1}s_{m-2}+4\mu_{m-1}s_{m-1}r_{m-1}-4s_{m-1}^2\mu_{m-1}^2,\]
that is,
\[s_ms_{m-1}=s_{m-1}s_{m-2}+r_{m-1}^2-(2s_{m-1}\mu_{m-1}-r_{m-1})^2.\]
But we have
\[r_m=2s_{m-1}\mu_{m-1}-r_{m-1},\]
so substituting this quantity gives
\[s_ms_{m-1}=s_{m-1}s_{m-2}+r_{m-1}^2-r_m^2,\]
from which, by rearranging terms, we deduce
\[r_m^2+s_ms_{m-1}=r_{m-1}^2+s_{m-1}s_{m-2}.\]

\NFolio{I}{129}It follows from this equation that \(r_m^2+s_ms_{m-1}\) has the same value for all \(m\), and consequently that
\[r_m^2+s_ms_{m-1}=r_1^2+ss_1.\]
Now we saw above that \(r_1^2+ss_1=R\), and hence
\[R=r_m^2+s_ms_{m-1}.\tag{34}\]
Substituting this expression for \(R\) in equation (33'), we have, after suitable simplifications,
\[dz_m=\frac{2dr_m}{\sqrt{R}}-\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}-\frac{ds_{m-1}}{s_{m-1}}\frac{r_m}{\sqrt{R}};\]
but since \(r_m=2s_{m-1}\mu_{m-1}-r_{m-1}\), the term \(-\frac{ds_{m-1}}{s_{m-1}}\frac{r_m}{\sqrt{R}}\) becomes \(-2\mu_{m-1}\frac{ds_{m-1}}{\sqrt{R}}+\frac{ds_{m-1}}{s_{m-1}}\frac{r_{m-1}}{\sqrt{R}}\). We therefore get
\[dz_m=(2dr_m-2\mu_{m-1}ds_{m-1})\frac{1}{\sqrt{R}}-\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}+\frac{ds_{m-1}}{s_{m-1}}\frac{r_{m-1}}{\sqrt{R}},\]
and on integrating
\[\int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}=-z_m+\int(2dr_m-2\mu_{m-1}ds_{m-1})\frac{1}{\sqrt{R}}+\int\frac{ds_{m-1}}{s_{m-1}}\frac{r_{m-1}}{\sqrt{R}}.\tag{35}\]

This expression, as we see, is a reduction formula for integrals of the form \(\int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}\). For it gives the integral \(\int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}\) in terms of another integral of the same form and an integral of the form \(\int\frac{tdx}{\sqrt{R}}\), where \(t\) is an integral function. If in this formula we put \(m\), \(m-1\), \(m-2\ldots3\), \(2\), \(1\) in turn in place of \(m\), we get \(m\) similar equations, whose sum gives the following formula (noting that \(r_0=2s\mu-r_1=t_1N\) by the equation \(r_1+t_1N=2s\mu\)):
\[\begin{gathered} \int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}=-(z_1+z_2+z_3+\cdots+z_m)+\int\frac{ds}{s}\frac{t_1N}{\sqrt{R}}\\ +\int2(dr_1+dr_2+\cdots+dr_m-\mu ds-\mu_1ds_1-\cdots-\mu_{m-1}ds_{m-1})\frac{1}{\sqrt{R}}. \end{gathered}\]

We can further reduce the integral \(\int\frac{ds}{s}\frac{t_1N}{\sqrt{R}}\). Differentiating the expression \NFolio{I}{130}\[z=\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}},\]
we have, after some simplification,
\[dz=\frac{-2dt_1NR_1-t_1(R_1dN-NdR_1)}{(t_1^2N-R_1)\sqrt{R}}.\]
Now we have
\[R_1=t_1^2N+s.\]
Substituting this value of \(R_1\) in the equation above, we find
\[dz=(2Ndt_1+t_1dN)\frac{1}{\sqrt{R}}-\frac{ds}{s}\frac{t_1N}{\sqrt{R}},\]
so, on integrating,
\[\int\frac{ds}{s}\frac{t_1N}{\sqrt{R}}=-z+\int(2Ndt_1+t_1dN)\frac{1}{\sqrt{R}}.\]
The expression for \(\int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}\) thus becomes
\[\begin{gathered} \int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}=-(z+z_1+z_2+\cdots+z_m)\\ +\int\frac{2}{\sqrt{R}}(Ndt_1+\frac{1}{2}t_1dN+dr_1+\cdots+dr_m-\mu ds-\mu_1ds_1-\cdots-\mu_{m-1}ds_{m-1}), \end{gathered}\]
or, putting the values of the quantities \(z\), \(z_1\), \(z_2\ldots\) in their place,
\[\begin{gathered} \int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}\\ =\int\frac{2}{\sqrt{R}}(Ndt_1+\frac{1}{2}t_1dN+dr_1+\cdots+dr_m-\mu ds-\mu_1ds_1-\cdots-\mu_{m-1}ds_{m-1})\\ -\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}-\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}-\log\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}-\cdots-\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}. \end{gathered}\tag{36}\]
This formula is exactly the same as formula (28); it gives
\[\begin{aligned} &\frac{\varrho_m}{s_m}dx=-\frac{r_mds_m}{s_m}\\ &+2(Ndt_1+\frac{1}{2}t_1dN+dr_1+\cdots+dr_m-\mu ds-\cdots-\mu_{m-1}ds_{m-1}). \end{aligned}\tag{37}\]
But the expression above saves us from having to compute the functions \(\alpha_m\) and \(\beta_m\).

\NFolio{I}{131}Now if \(s_m\) is independent of \(x\), the integral \(\int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}\) disappears, and we get the following formula:
\[\begin{gathered} \int\frac{2}{\sqrt{R}}(\frac{1}{2}t_1dN+Ndt_1+dr_1+\cdots+dr_m-\mu ds-\cdots-\mu_{m-1}ds_{m-1})\\ =\log\frac{t_1\sqrt{N}+\sqrt{R_1}}{t_1\sqrt{N}-\sqrt{R_1}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\log\frac{r_2+\sqrt{R}}{r_2-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}. \end{gathered}\tag{38}\]
If we set \(N=1\) in expression (36), we have \(t_1=r\), and hence
\[\begin{aligned} \int\frac{ds_m}{s_m}\frac{r_m}{\sqrt{R}}=\int\frac{2}{\sqrt{R}}&(dr+dr_1+\cdots+dr_m-\mu ds-\cdots-\mu_{m-1}ds_{m-1})\\ &-\log\frac{r+\sqrt{R}}{r-\sqrt{R}}-\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}-\cdots-\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}; \end{aligned}\tag{39}\]
and if we set \(s_m=a\),
\[\begin{aligned} \int\frac{2}{\sqrt{R}}&(dr+dr_1+\cdots+dr_m-\mu ds-\mu_1ds_1-\cdots-\mu_{m-1}ds_{m-1})\\ &=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}. \end{aligned}\tag{40}\]

By what precedes, this formula has the same generality as (38); consequently it gives all integrals of the form \(\int\frac{tdx}{\sqrt{R}}\), with \(t\) an integral function, that can be expressed by a function of the form \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\).

\Head{13.}
We saw above that
\[\sqrt{\frac{R_1}{N}}=t_1+\frac{1}{2\mu+\frac{1}{2\mu_1+\frac{1}{2\mu_2+\frac{1}{2\mu_3+\ddots}}}},\]
so when \(N=1\), \NFolio{I}{132}\[\sqrt{R}=r+\frac{1}{2\mu+\frac{1}{2\mu_1+\frac{1}{2\mu_2+\frac{1}{2\mu_3+\ddots}}}}.\]
In general the quantities \(\mu\), \(\mu_1\), \(\mu_2\), \(\mu_3\ldots\) are different from one another. But when one of the quantities \(s\), \(s_1\), \(s_2\ldots\) is independent of \(x\), the continued fraction becomes \emph{periodic}. We can prove this as follows.

We have
\[r_{m+1}^2+s_ms_{m+1}=R=r^2+s,\]
so when \(s_m=a\),
\[r_{m+1}^2-r^2=s-as_{m+1}=(r_{m+1}+r)(r_{m+1}-r).\]
Now \(\delta r_{m+1}=\delta r\), \(\delta s<\delta r\), \(\delta s_{m+1}<\delta r\), so this equation cannot hold unless we have both
\[r_{m+1}=r,\quad s_{m+1}=\frac{s}{a}.\]
Now, since \(\mu_{m+1}=E\left(\frac{r_{m+1}}{s_{m+1}}\right)\), we likewise have
\[\mu_{m+1}=aE\left(\frac{r}{s}\right);\]
but \(E\left(\frac{r}{s}\right)=\mu\), so
\[\mu_{m+1}=a\mu.\]

We also have
\[s_{m+2}=s_m+4\mu_{m+1}r_{m+1}-4\mu_{m+1}^2s_{m+1},\]
so, with \(s_m=a\), \(r_{m+1}=r\), \(\mu_{m+1}=a\mu\), we conclude that
\[s_{m+2}=a(1+4\mu r-4\mu^2s).\]
Now \(s_1=1+4\mu r-4\mu^2s\), so
\[s_{m+2}=as_1.\]

Likewise we have
\[r_{m+2}=2\mu_{m+1}s_{m+1}-r_{m+1}=2\mu s-r,\]
so, since \(r_1=2\mu s-r\),
\[r_{m+2}=r_1,\]
\NFolio{I}{133}which gives
\[\mu_{m+2}=E\left(\frac{r_{m+2}}{s_{m+2}}\right)=\frac{1}{a}E\left(\frac{r_1}{s_1}\right),\]
so
\[\mu_{m+2}=\frac{\mu_1}{a}.\]

Continuing this procedure, we easily see that in general
\[\left\{\begin{aligned} &r_{m+n}=r_{n-1},\quad s_{m+n}=a^{\pm1}s_{n-1},\\ &\mu_{m+n}=a^{\mp1}\mu_{n-1}. \end{aligned}\right.\tag{41}\]
We must take the upper sign when \(n\) is even and the lower sign otherwise.

Putting \(a\) in place of \(s_m\) in the equation
\[r_m^2+s_{m-1}s_m=r^2+s,\]
we have
\[(r_m-r)(r_m+r)=s-as_{m-1}.\]
It follows that
\[r_m=r,\quad s_{m-1}=\frac{s}{a}.\]
Now we have \(\mu_m=E\left(\frac{r_m}{s_m}\right)\), so
\[\mu_m=\frac{1}{a}Er,\]
that is,
\[\mu_m=\frac{1}{a}r.\]
We also have
\[r_m+r_{m-1}=2s_{m-1}\mu_{m-1},\]
that is, since \(r_m=r\), \(s_{m-1}=\frac{s}{a}\),
\[r+r_{m-1}=\frac{2s}{a}\mu_{m-1}.\]
But \(r+r_1=2s\mu\), so
\[r_{m-1}-r_1=\frac{2s}{a}(\mu_{m-1}-a\mu).\]
\NFolio{I}{134}We have
\[r_{m-1}^2+s_{m-1}s_{m-2}=r_1^2+ss_1,\]
that is, since \(s_{m-1}=\frac{s}{a}\),
\[(r_{m-1}+r_1)(r_{m-1}-r_1)=\frac{s}{a}(as_1-s_{m-2}).\]
Now we saw that
\[r_{m-1}-r_1=\frac{2s}{a}(\mu_{m-1}-a\mu),\]
so by substitution
\[2(r_{m-1}+r_1)(\mu_{m-1}-a\mu)=as_1-s_{m-2}.\]
This equation gives, on noting that \(\delta(r_{m-1}+r_1)>\delta(as_1-s_{m-2})\),
\[\mu_{m-1}=a\mu,\quad s_{m-2}=as_1,\]
and consequently
\[r_{m-1}=r_1.\]

By a similar procedure we easily find
\[r_{m-2}=r_2,\quad s_{m-3}=\frac{1}{a}s_2,\quad \mu_{m-2}=\frac{\mu_1}{a},\]
and in general
\[\left\{\begin{aligned} &r_{m-n}=r_n,\quad s_{m-n}=a^{\pm1}s_{n-1},\\ &\mu_{m-n}=a^{\mp1}\mu_{n-1}. \end{aligned}\right.\tag{42}\]

\Head{14.}
\Center{A. Let \(m\) be an even number, \(2k\).}
In this case it is easy to see, by equations (41) and (42), that the quantities \(r\), \(r_1\), \(r_2\ldots\); \(s\), \(s_1\), \(s_2\ldots\); and \(\mu\), \(\mu_1\), \(\mu_2\ldots\) form the following sequences:
\[\begin{array}{cccccccccccc|ccc} 0&1&\ldots&2k-2&2k-1&2k&2k+1&2k+2&\ldots&4k-1&4k&\multicolumn{1}{c}{4k+1}&4k+2&4k+3&\text{etc.}\\ r&r_1&\ldots&r_2&r_1&r&r&r_1&\ldots&r_2&r_1&r&r&r_1&\text{etc.}\\ s&s_1&\ldots&as_1&\frac{s}{a}&a&\frac{s}{a}&as_1&\ldots&s_1&s&1&s&s_1&\text{etc.}\\ \mu&\mu_1&\ldots&\frac{\mu_1}{a}&a\mu&\frac{r}{a}&a\mu&\frac{\mu_1}{a}&\ldots&\mu_1&\mu&r&\mu&\mu_1&\text{etc.}\end{array}\]

\NFolio{I}{135}\Center{B. Let \(m\) be an odd number, \(2k-1\).}
In this case the equation
\[s_{m-n}=a^{\pm1}s_{n-1}\quad\text{or}\quad s_{2k-n-1}=a^{\pm1}s_{n-1}\]
gives, for \(n=k\),
\[s_{k-1}=a^{\pm1}s_{k-1},\quad\text{so}\quad a=1.\]
The quantities \(r\), \(r_1\), etc.; \(s\), \(s_1\), etc.; and \(\mu\), \(\mu_1\), etc., form the following sequences:
\[\begin{array}{cccccccccc|ccc} 0&1&\ldots&k-2&k-1&k&k+1&\ldots&2k-2&\multicolumn{1}{c}{2k-1}&2k&2k+1&\text{etc.}\\ r&r_1&\ldots&r_{k-2}&r_{k-1}&r_{k-1}&r_{k-2}&\ldots&r_1&r&r&r_1&\text{etc.}\\ s&s_1&\ldots&s_{k-2}&s_{k-1}&s_{k-2}&s_{k-3}&\ldots&s&1&s&s_1&\text{etc.}\\ \mu&\mu_1&\ldots&\mu_{k-2}&\mu_{k-1}&\mu_{k-2}&\mu_{k-3}&\ldots&\mu&r&\mu&\mu_1&\text{etc.}\end{array}\]

We see from this that when one of the quantities \(s\), \(s_1\), \(s_2\ldots\) is independent of \(x\), the continued fraction for \(\sqrt{R}\) is always periodic and has the following form when \(s_m=a\):
\[\sqrt{R}=r+\frac{1}{2\mu+\frac{1}{2\mu_1+\ddots+\frac{1}{\frac{2\mu_1}{a}+\frac{1}{2a\mu+\frac{1}{\frac{2r}{a}+\frac{1}{2a\mu+\frac{1}{\frac{2\mu_1}{a}+\ddots+\frac{1}{2\mu+\frac{1}{2r+\frac{1}{2\mu+\ddots}}}}}}}}}}.\]
When \(m\) is odd, we also have \(a=1\), and hence
\[\sqrt{R}=r+\frac{1}{2\mu+\frac{1}{2\mu_1+\ddots+\frac{1}{2\mu_1+\frac{1}{2\mu+\frac{1}{2r+\frac{1}{2\mu+\frac{1}{2\mu_1+\ddots}}}}}}}.\]

The converse also holds; that is, when the continued fraction for \(\sqrt{R}\) has the form above, \(s_m\) is independent of \(x\). For let \NFolio{I}{136}\[\mu_m=\frac{r}{a}.\]
From the equation \(r_m=s_m\mu_m+\varepsilon_m\) we get
\[r_m=\frac{r}{a}s_m+\varepsilon_m.\]
Now, since \(r_m=r_{m-1}-2\varepsilon_{m-1}\), where \(\delta\varepsilon_{m-1}<\delta r\), it is clear that
\[r_m=r+\gamma_m,\quad\text{where}\quad\delta\gamma_m<\delta r.\]
From this we get
\[r\left(1-\frac{s_m}{a}\right)=\varepsilon_m-\gamma_m,\]
and consequently \(s_m=a\), which was to be proved. Combining this with what precedes, we find the following proposition:

“When it is possible to find an integral function for \(\varrho\) such that
\[\int\frac{\varrho dx}{\sqrt{R}}=\log\frac{y+\sqrt{R}}{y-\sqrt{R}},\]
the continued fraction for \(\sqrt{R}\) is periodic and has the following form:
\[\sqrt{R}=r+\frac{1}{2\mu+\frac{1}{2\mu_1+\ddots+\frac{1}{2\mu_1+\frac{1}{2\mu+\frac{1}{2r+\frac{1}{2\mu+\frac{1}{2\mu_1+\text{etc.}}}}}}}};\]
and conversely, when the continued fraction for \(\sqrt{R}\) has this form, it is always possible to find an integral function for \(\varrho\) that satisfies the equation
\[\int\frac{\varrho dx}{\sqrt{R}}=\log\frac{y+\sqrt{R}}{y-\sqrt{R}}.\]
The function \(y\) is given by the following expression:
\[y=r+\frac{1}{2\mu+\frac{1}{2\mu_1+\frac{1}{2\mu_2+\ddots+\frac{1}{2\mu}}}}.\text{”}\]

\NFolio{I}{137}This proposition contains the complete solution to the problem posed at the beginning of this memoir.

\Head{15.}
We have just seen that when \(s_{2k-1}\) is independent of \(x\), we always have \(s_k=s_{k-2}\), and that when \(s_{2k}\) is independent of \(x\), we have \(s_k=cs_{k-1}\), where \(c\) is constant. The converse also holds, as we can prove as follows.

I. First let \(s_k=s_{k-2}\). We have
\[r_{k-1}^2+s_{k-1}s_{k-2}=r_k^2+s_ks_{k-1}.\]
Now \(s_k=s_{k-2}\), so
\[r_k=r_{k-1}.\]
Moreover,
\[\begin{gathered} r_k=\mu_ks_k+\varepsilon_k,\\ r_{k-2}=\mu_{k-2}s_{k-2}+\varepsilon_{k-2}, \end{gathered}\]
so
\[r_k-r_{k-2}=s_k(\mu_k-\mu_{k-2})+\varepsilon_k-\varepsilon_{k-2}.\]
But
\[r_k=r_{k-1},\quad r_{k-2}=r_{k-1}+2\varepsilon_{k-2},\]
so, by substitution, we find
\[0=s_k(\mu_k-\mu_{k-2})+\varepsilon_k+\varepsilon_{k-2}.\]
Noting that \(\delta\varepsilon_k<\delta s_k\), \(\delta\varepsilon_{k-2}<\delta s_{k-2}\), we get from this equation
\[\mu_k=\mu_{k-2},\quad\varepsilon_k=-\varepsilon_{k-2}.\]
Now \(r_{k+1}=r_k-2\varepsilon_k\), so by the last equation
\[r_{k+1}=r_{k-1}+2\varepsilon_{k-2},\]
and since \(r_{k-1}=r_{k-2}-2\varepsilon_{k-2}\), we conclude that
\[r_{k+1}=r_{k-2}.\]

\NFolio{I}{138}We have
\[r_{k+1}^2+s_ks_{k+1}=r_{k-2}^2+s_{k-2}s_{k-3},\]
so, since \(r_{k+1}=r_{k-2}\), \(s_k=s_{k-2}\), we also have
\[s_{k+1}=s_{k-3}.\]

Combining this equation with the following ones,
\[r_{k+1}=\mu_{k+1}s_{k+1}+\varepsilon_{k+1},\quad r_{k-3}=\mu_{k-3}s_{k-3}+\varepsilon_{k-3},\]
we get
\[r_{k+1}-r_{k-3}=s_{k+1}(\mu_{k+1}-\mu_{k-3})+\varepsilon_{k+1}-\varepsilon_{k-3}.\]
Now we have \(r_{k+1}=r_{k-2}\), and \(r_{k-2}=r_{k-3}-2\varepsilon_{k-3}\); consequently
\[0=s_{k+1}(\mu_{k+1}-\mu_{k-3})+\varepsilon_{k+1}+\varepsilon_{k-3}.\]
It follows that
\[\mu_{k+1}=\mu_{k-3},\quad\varepsilon_{k+1}=-\varepsilon_{k-3}.\]

Continuing in this way, we easily see that in general
\[r_{k+n}=r_{k-n-1},\quad\mu_{k+n}=\mu_{k-n-2},\quad s_{k+n}=s_{k-n-2}.\]
Setting \(n=k-1\) in the last equation, we find
\[s_{2k-1}=s_{-1}.\]
Now it is clear that \(s_{-1}\) is the same as \(1\); for in general we have
\[R=r_m^2+s_ms_{m-1},\]
so, setting \(m=0\),
\[R=r^2+ss_{-1}.\]
But \(R=r^2+s\), so \(s_{-1}=1\), and consequently
\[s_{2k-1}=1.\]

II. Now let \(s_k=cs_{k-1}\). We have
\[\begin{gathered} r_k=\mu_ks_k+\varepsilon_k,\\ r_{k-1}=\mu_{k-1}s_{k-1}+\varepsilon_{k-1}, \end{gathered}\]
\NFolio{I}{139}so
\[r_k-r_{k-1}=s_{k-1}(c\mu_k-\mu_{k-1})+\varepsilon_k-\varepsilon_{k-1}.\]
Now \(r_k-r_{k-1}=-2\varepsilon_{k-1}\), so
\[0=s_{k-1}(c\mu_k-\mu_{k-1})+\varepsilon_k+\varepsilon_{k-1}.\]
This equation gives
\[\mu_k=\frac{1}{c}\mu_{k-1},\quad\varepsilon_k=-\varepsilon_{k-1}.\]
Adding the equations
\[r_k-r_{k-1}=-2\varepsilon_{k-1},\quad r_{k+1}-r_k=-2\varepsilon_k\]
thus gives
\[r_{k+1}=r_{k-1}.\]

We also have
\[r_{k+1}^2+s_ks_{k+1}=r_{k-1}^2+s_{k-1}s_{k-2},\]
and since \(r_{k+1}=r_{k-1}\) and \(s_k=cs_{k-1}\), we conclude that
\[s_{k+1}=\frac{1}{c}s_{k-2}.\]

Continuing in this way, we have
\[s_{2k}=c^{\pm1},\]
that is, \(s_{2k}\) is independent of \(x\).

This property of the quantities \(s\), \(s_1\), \(s_2\), etc., shows that the equation \(s_{2k}=a\) is identical to the equation \(s_k=a^{\pm1}s_{k-1}\) and that the equation \(s_{2k-1}=1\) is identical to the equation \(s_k=s_{k-2}\). It follows that when we look for the form of \(R\) that fits the equation \(s_{2k}=a\), we can set \(s_k=a^{\pm1}s_{k-1}\) in place of that equation, and that when we look for the form of \(R\) that fits the equation \(s_{2k-1}=1\), it is enough to set \(s_k=s_{k-2}\), which makes the calculation much shorter.

\Head{16.}
By equations (41) and (42) we can give expression (40) a simpler form.

\NFolio{I}{140}\Center{a) When \(m\) is even and equal to \(2k\), we have}
\noindent \[\left\{\begin{aligned} &\int\frac{2}{\sqrt{R}}(dr+dr_1+\cdots+dr_{k-1}+\frac{1}{2}dr_k-\mu ds-\mu_1ds_1-\cdots-\mu_{k-1}ds_{k-1})\\ &=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_{k-1}+\sqrt{R}}{r_{k-1}-\sqrt{R}}+\frac{1}{2}\log\frac{r_k+\sqrt{R}}{r_k-\sqrt{R}}. \end{aligned}\right.\tag{43}\]

\Center{b) When \(m\) is odd and equal to \(2k-1\), we have}
\noindent \[\left\{\begin{aligned} &\int\frac{2}{\sqrt{R}}(dr+dr_1+\cdots+dr_{k-1}-\mu ds-\mu_1ds_1-\cdots-\mu_{k-2}ds_{k-2}-\frac{1}{2}\mu_{k-1}ds_{k-1})\\ &\quad=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}+\cdots+\log\frac{r_{k-1}+\sqrt{R}}{r_{k-1}-\sqrt{R}}. \end{aligned}\right.\tag{44}\]

\Head{17.}
To apply what precedes to an example, take the integral
\[\int\frac{\varrho dx}{\sqrt{x^4+\alpha x^3+\beta x^2+\gamma x+\delta}}.\]
Here \(\delta R=4\), so the functions \(s\), \(s_1\), \(s_2\), \(s_3\ldots\) are of the first degree, and hence the equation \(s_m=\text{const.}\) gives only one equation of condition among the quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\).

Setting
\[x^4+\alpha x^3+\beta x^2+\gamma x+\delta=(x^2+ax+b)^2+c+ex,\]
we have
\[r=x^2+ax+b,\quad s=c+ex.\]
To shorten the calculation, we will set \(c=0\). In this case we have \(s=ex\), and consequently
\[\mu=E\left(\frac{r}{s}\right)=E\left(\frac{x^2+ax+b}{ex}\right),\]
that is,
\[\mu=\frac{x}{e}+\frac{a}{e},\quad\varepsilon=b.\]
Moreover,
\[r_1=r-2\varepsilon=x^2+ax+b-2b=x^2+ax-b,\]
\NFolio{I}{141}\[\begin{gathered} s_1=1+4\varepsilon\mu=1+4b\frac{x+a}{e}=\frac{4b}{e}x+\frac{4ab}{e}+1,\\ \mu_1=E\left(\frac{r_1}{s_1}\right)=E\frac{x^2+ax-b}{\frac{4b}{e}x+\frac{4ab}{e}+1}=\frac{e}{4b}x-\frac{e^2}{16b^2},\\ \varepsilon_1=r_1-\mu_1s_1=\frac{ae}{4b}+\frac{e^2}{16b^2}-b,\\ s_2=s+4\varepsilon_1\mu_1=\left(\frac{ae^2}{4b^2}+\frac{e^3}{16b^3}\right)x-\frac{e^2}{4b^2}\left(\frac{ae}{4b}+\frac{e^2}{16b^2}-b\right). \end{gathered}\]

Now suppose first that \(s_1\) is constant. Then the equation
\[s_1=\frac{4b}{e}x+\frac{4ab}{e}+1\]
gives
\[b=0,\]
and consequently
\[\begin{gathered} r=x^2+ax,\\ \int\frac{2}{\sqrt{R}}(dr-\frac{1}{2}\mu ds)=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}, \end{gathered}\]
or, since \(\mu=\frac{x+a}{e}\), \(s=ex\),
\[\int\frac{(3x+a)dx}{\sqrt{(x^2+ax)^2+ex}}=\log\frac{x^2+ax+\sqrt{R}}{x^2+ax-\sqrt{R}}.\]
This integral is also easy to find by dividing the numerator and denominator of the differential by \(\sqrt{x}\).

Next let \(s_2\) be constant. In this case formula (43) gives, with \(k\) equal to one,
\[\int\frac{2}{\sqrt{R}}(dr+\frac{1}{2}dr_1-\mu ds)=\log\frac{r+\sqrt{R}}{r-\sqrt{R}}+\frac{1}{2}\log\frac{r_1+\sqrt{R}}{r_1-\sqrt{R}}.\]
Now the equation \(s_2=\text{const.}\) gives \(s_1=cs\), so
\[\frac{4b}{e}x+\frac{4ab}{e}+1=cex.\]
\NFolio{I}{142}The equation of condition is therefore \(\frac{4ab}{e}+1=0\), that is,
\[e=-4ab,\]
so
\[R=(x^2+ax+b)^2-4abx.\]
Moreover, with \(\mu=\frac{x+a}{e}\), \(r=x^2+ax+b\), \(r_1=x^2+ax-b\), we have the formula
\[\int\frac{(4x+a)dx}{\sqrt{(x^2+ax+b)^2-4abx}}=\log\frac{x^2+ax+b+\sqrt{R}}{x^2+ax+b-\sqrt{R}}+\frac{1}{2}\log\frac{x^2+ax-b+\sqrt{R}}{x^2+ax-b-\sqrt{R}}.\]

Third, let \(s_3\) be constant. This equation gives \(s=s_2\), that is,
\[\frac{ae}{4b}+\frac{e^2}{16b^2}-b=0.\]
This gives
\[e=-2b(a\pm\sqrt{a^2+4b}).\]
Formula (44) consequently gives, since \(k=2\),
\[\begin{aligned} &\int\frac{(5x+\frac{3}{2}a\mp\frac{1}{2}\sqrt{a^2+4b})dx}{\sqrt{(x^2+ax+b)^2-2bx(a\pm\sqrt{a^2+4b})}}\\ &\quad=\log\frac{x^2+ax+b+\sqrt{R}}{x^2+ax+b-\sqrt{R}}+\log\frac{x^2+ax-b+\sqrt{R}}{x^2+ax-b-\sqrt{R}}. \end{aligned}\]
If, for example, \(a=0\), \(b=1\), we have the integral
\[\int\frac{(5x-1)dx}{\sqrt{(x^2+1)^2-4x}}=\log\frac{x^2+1+\sqrt{(x^2+1)^2-4x}}{x^2+1-\sqrt{(x^2+1)^2-4x}}+\log\frac{x^2-1+\sqrt{(x^2+1)^2-4x}}{x^2-1-\sqrt{(x^2+1)^2-4x}}.\]

Fourth, let \(s_4\) be constant. This gives \(s_2=cs_1\), that is,
\[\left(\frac{ae^2}{4b^2}+\frac{e^3}{16b^3}\right)x-\frac{e^2}{4b^2}\left(\frac{ae}{4b}+\frac{e^2}{16b^2}-b\right)=\frac{4cb}{e}x+\left(\frac{4ab}{e}+1\right)c.\]
By comparing coefficients and then eliminating \(c\), we get
\[\frac{e}{16b^3}(e+4ab)^2=-\frac{e}{b}\left(\frac{ae}{4b}+\frac{e^2}{16b^2}-b\right),\]
\NFolio{I}{143}\[\begin{gathered} (e+4ab)^2=16b^3-e(e+4ab),\\ e^2+6abe=8b^3-8a^2b^2,\\ e=-3ab\mp\sqrt{8b^3+a^2b^2}=-b(3a\pm\sqrt{a^2+8b}). \end{gathered}\]
With this expression, formula (43) gives
\[\begin{aligned} &\int\frac{(6x+\frac{3}{2}a\mp\frac{1}{2}\sqrt{a^2+8b})dx}{\sqrt{(x^2+ax+b)^2-b(3a\pm\sqrt{a^2+8b})x}}=\log\frac{x^2+ax+b+\sqrt{R}}{x^2+ax+b-\sqrt{R}}\\ &\quad+\log\frac{x^2+ax-b+\sqrt{R}}{x^2+ax-b-\sqrt{R}}+\frac{1}{2}\log\frac{x^2+ax+\frac{1}{4}a(a\mp\sqrt{a^2+8b})+\sqrt{R}}{x^2+ax+\frac{1}{4}a(a\mp\sqrt{a^2+8b})-\sqrt{R}}. \end{aligned}\]
If we set, for example, \(a=0\), \(b=\frac{1}{2}\), we get
\[\begin{aligned} &\int\frac{(x+\frac{1}{6})dx}{\sqrt{x^4+x^2+x+\frac{1}{4}}}=\frac{1}{6}\log\frac{x^2+\frac{1}{2}+\sqrt{x^4+x^2+x+\frac{1}{4}}}{x^2+\frac{1}{2}-\sqrt{x^4+x^2+x+\frac{1}{4}}}\\ &\quad+\frac{1}{6}\log\frac{x^2-\frac{1}{2}+\sqrt{x^4+x^2+x+\frac{1}{4}}}{x^2-\frac{1}{2}-\sqrt{x^4+x^2+x+\frac{1}{4}}}+\frac{1}{12}\log\frac{x^2+\sqrt{x^4+x^2+x+\frac{1}{4}}}{x^2-\sqrt{x^4+x^2+x+\frac{1}{4}}}. \end{aligned}\]

We can go on in this way and find more integrals. Thus, for example, the integral
\[\int\frac{\left(x+\frac{\sqrt{5}+1}{14}\right)dx}{\sqrt{\left(x^2+\frac{\sqrt{5}-1}{2}\right)^2+(\sqrt{5}-1)^2x}}\]
can be expressed by logarithms.

\ShortRule
Here we have looked for the integrals of the form \(\int\frac{\varrho dx}{\sqrt{R}}\) that can be expressed by a logarithmic function of the form \(\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}}\). We could make the problem still more general and look in general for all integrals of the above form that could be expressed in any way \NFolio{I}{144}whatever by logarithms; but we would not find any new integrals. For we have this remarkable theorem:

“When an integral of the form \(\int\frac{\varrho dx}{\sqrt{R}}\), where \(\varrho\) and \(R\) are integral functions of \(x\), is expressible by logarithms, it can always be expressed in the following way:
\[\int\frac{\varrho dx}{\sqrt{R}}=A\log\frac{p+q\sqrt{R}}{p-q\sqrt{R}},\]
where \(A\) is constant, and \(p\) and \(q\) are integral functions of \(x\).”

I will prove this theorem on another occasion.

\PaperStart{I-12}{2}{I, XII. The memoir presented to the Paris Academy (1826)}{1}
\NFolio{I}{145}\PaperNo{XII.}
\PaperTitle{Memoir on a general property of a very extensive class of transcendental functions}
\ShortRule
\Center{Presented to the Academy of Sciences in Paris on October 30, 1826. Mémoires présentés par divers savants, vol. VII, Paris 1841.}
\ShortRule
The transcendental functions that mathematicians have considered so far are very few. Almost the whole theory of transcendental functions reduces to that of logarithmic, exponential, and circular functions, which at bottom form only one kind. It is only recently that mathematicians have begun to consider a few other functions as well. Among these, the elliptic transcendental functions, of which Mr. Legendre has developed so many remarkable and elegant properties, come first. In the memoir he has the honor to present to the Academy, the author has considered a very extensive class of functions, namely, all those whose derivatives can be expressed by means of algebraic equations all of whose coefficients are rational functions of the same variable, and he has found for these functions properties analogous to those of logarithmic and elliptic functions.

A function whose derivative is rational has, as we know, the property that the sum of any number of such functions can be expressed by an algebraic and logarithmic function, whatever the variables of these functions may be. Likewise, any elliptic function, that is, a function whose derivative contains no irrationalities other than a radical of the second degree under which the variable does not go beyond the fourth degree, again has the property that any \NFolio{I}{146}sum of such functions can be expressed by an algebraic and logarithmic function, provided that a certain algebraic relation is established among the variables of these functions. This analogy between the properties of these functions led the author to ask whether it might be possible to find analogous properties of more general functions, and he arrived at the following theorem:

“If we have several functions whose derivatives can be roots of the \emph{same algebraic equation}, all of whose coefficients are \emph{rational} functions of the same variable, we can always express the sum of any number of such functions by an \emph{algebraic} and \emph{logarithmic} function, provided that we establish a certain number of \emph{algebraic} relations among the variables of the functions in question.”

The number of these relations does not depend at all on the number of functions, but only on the nature of the particular functions we are considering. Thus, for example, for an elliptic function this number is 1; for a function whose derivative contains no irrationalities other than a radical of the second degree under which the variable does not go beyond the fifth or sixth degree, the number of relations needed is 2, and so on.

The same theorem still holds if we suppose the functions multiplied by any rational numbers, positive or negative.

We also deduce the following theorem:

“We can always express the sum of a \emph{given} number of functions, each multiplied by a rational number and with arbitrary variables, by a similar sum of a \emph{definite} number of functions whose variables are \emph{algebraic} functions of the variables of the given functions.”

At the end of the memoir the theory is applied to a particular class of functions, namely, those expressed as integrals of differential expressions that contain no irrationalities other than a radical of any degree.

\Head{1.}
Let
\[0=p_0+p_1y+p_2y^2+\cdots+p_{n-1}y^{n-1}+y^n=\chi y\tag{1}\]
be any algebraic equation all of whose coefficients are \NFolio{I}{147}rational integral functions of the same variable quantity \(x\). This equation, assumed irreducible, gives \(n\) different forms for the function \(y\); we denote them by \(y'\), \(y''\ldots y^{(n)}\), keeping the letter \(y\) for any one of them.

Likewise, let
\[\theta y=q_0+q_1y+q_2y^2+\cdots+q_{n-1}y^{n-1}\tag{2}\]
be a rational integral function of \(y\) and \(x\), so that the coefficients \(q_0\), \(q_1\), \(q_2\ldots q_{n-1}\) are integral functions of \(x\). We suppose a certain number of the coefficients of the various powers of \(x\) in these functions to be undetermined; we denote them by \(a\), \(a'\), \(a''\), etc.

With this settled, if in the function \(\theta y\) we put \(y'\), \(y''\ldots y^{(n)}\) successively in place of \(y\), and denote by \(r\) the product of all the functions thus formed, that is, if we put
\[r=\theta y'.\theta y''\ldots\theta y^{(n)}, \tag{3}\]
the quantity \(r\) is, as we know from the theory of algebraic equations, a rational integral function of \(x\) and of the quantities \(a\), \(a'\), \(a''\), etc.

Suppose that
\[r=F_0x.Fx, \tag{4}\]
where \(F_0x\) and \(Fx\) are two integral functions of \(x\), the first, \(F_0x\), being independent of the quantities \(a\), \(a'\), \(a''\), etc., and let
\[Fx=0. \tag{5}\]
This equation, whose coefficients are rational functions of the quantities \(a\), \(a'\), \(a''\), etc., gives \(x\) as a function of these quantities, and there are as many forms of this function as the equation \(Fx=0\) has roots. Let us denote these roots by \(x_1\), \(x_2\ldots x_\mu\), and any one of them by \(x\).

The equation \(Fx=0\), which we have just formed, necessarily implies the equation \(r=0\), and this in turn leads to another of the form
\[\theta y=0. \tag{6}\]
Putting \(x_1\), \(x_2\ldots x_\mu\) successively in place of \(x\) in this last equation, \NFolio{I}{148}and denoting the corresponding values of \(y\) by \(y_1\), \(y_2\ldots y_\mu\), we get the following \(\mu\) equations:
\[\theta y_1=0,\quad\theta y_2=0\ldots\theta y_\mu=0. \tag{7}\]

\Head{2.}
With this settled, I say that if we denote by \(f(x,y)\) any rational function of \(x\) and \(y\), and put
\[dv=f(x_1,y_1)dx_1+f(x_2,y_2)dx_2+\cdots+f(x_\mu,y_\mu)dx_\mu, \tag{8}\]
the differential \(dv\) is a \emph{rational} function of the quantities \(a\), \(a'\), \(a''\), etc.

For by combining the equations \(\theta y=0\) and \(\chi y=0\) we can find the value of \(y\) expressed as a rational function of \(x\) and of the quantities \(a\), etc. Denoting this function by \(\varrho\), we therefore have
\[y=\varrho\quad\text{and}\quad f(x,y)=f(x,\varrho). \tag{9}\]
But by differentiating the equation \(Fx=0\) we get
\[F'x.dx+\delta Fx=0,\]
where for short we denote by \(F'x\) the derivative of \(Fx\) with respect to \(x\) alone, and by \(\delta Fx\) the differential of the same function with respect to the quantities \(a\), \(a'\), \(a''\), etc. This gives
\[dx=-\frac{\delta Fx}{F'x}, \tag{10}\]
and consequently
\[f(x,y)dx=-\frac{f(x,\varrho)}{F'x}\delta Fx=\varphi_2x, \tag{11}\]
where it is clear that \(\varphi_2x\) is a rational function of \(x\), \(a\), \(a'\), \(a''\), etc. With this expression for the differential \(f(x,y)dx\), the value of \(dv\) becomes
\[dv=\varphi_2x_1+\varphi_2x_2+\cdots+\varphi_2x_\mu.\]

Now the right-hand side of this equation is a rational function of the \NFolio{I}{149}quantities \(a\), \(a'\), \(a''\ldots x_1\), \(x_2\ldots x_\mu\), and is also symmetric with respect to \(x_1\), \(x_2\ldots x_\mu\). So \(dv\) can be expressed by a \emph{rational} function of \(a\), \(a'\), \(a''\ldots\) and of the coefficients of the equation \(Fx=0\); but these coefficients are themselves \emph{rational} functions of \(a\), \(a'\), etc., so \(dv\) is too, as we have just said.

If now \(dv\) is a rational differential function of the quantities \(a\), \(a'\), \(a''\ldots\), its integral, or the quantity \(v\), is an algebraic and logarithmic function of \(a\), \(a'\), \(a''\ldots\). So equation (8), on integrating between certain limits for the quantities \(a\), \(a'\), \(a''\ldots\), gives
\[\int f(x_1,y_1)dx_1+\int f(x_2,y_2)dx_2+\cdots+\int f(x_\mu,y_\mu)dx_\mu=v, \tag{12}\]
or, putting
\[\int f(x_1,y_1)dx_1=\psi_1x_1;\quad\int f(x_2,y_2)dx_2=\psi_2x_2\ldots\int f(x_\mu,y_\mu)dx_\mu=\psi_\mu x_\mu, \tag{13}\]
\[\psi_1x_1+\psi_2x_2+\psi_3x_3+\cdots+\psi_\mu x_\mu=v. \tag{14}\]

This is the general property of the functions \(\psi_1x_1\), \(\psi_2x_2\), etc., that we stated at the beginning of this memoir.

\Head{3.}
By equations (13), the forms of the functions \(\psi_1x_1\), \(\psi_2x_2\), etc., depend on those of the functions \(y_1\), \(y_2\ldots y_\mu\). The latter cannot be chosen arbitrarily from among those that satisfy the equation \(\chi y=0\); they must also satisfy equations (7). But since we have several independent variables, \(a\), \(a'\), \(a''\ldots\), it is clear that we can establish as many relations among the forms of the functions \(y_1\), \(y_2\ldots y_\mu\) as there are of these variables. We can therefore choose the forms of a certain number of the functions \(y_1\), \(y_2\ldots y_\mu\) arbitrarily, but then the forms of the other functions depend, by equations (7), on these and on the magnitudes of the quantities \(a\), \(a',\ldots\). So it may happen that the constant of integration contained in the function \(v\) changes value for different values of the quantities \(a\), \(a'\), \(a''\ldots\); but by the nature of this quantity, it must stay the same for values of \(a\), \(a'\), \(a''\ldots\) between certain limits.

The functions \(x_1\), \(x_2\ldots x_\mu\) are determined by the equation \(Fx=0\); \NFolio{I}{150}this equation depends on the form of the function \(\theta y\). But since we can vary this function in infinitely many ways, it follows that equation (14) can take infinitely many different forms for the same kind of functions. There is something else very remarkable about the functions \(x_1\), \(x_2\ldots x_\mu\): the same values correspond to infinitely many different functions. For the form of the function \(f(x,y)\), of which these quantities are entirely independent, is subject only to the condition that it be a rational function of \(x\) and \(y\).

\Head{4.}
We have shown how the rational differential \(dv\) can always be formed. But since the method we have indicated will generally take a very long time, and for functions of any complexity is almost impracticable, I shall give another that yields the expression for the function \(v\) at once in every possible case.

From equation (3) we have
\[r=\theta y'.\theta y''\ldots\theta y^{(n)},\]
so differentiating with respect to the quantities \(a\), \(a'\), \(a''\), etc., gives
\[\delta r=\frac{r}{\theta y'}\delta\theta y'+\frac{r}{\theta y''}\delta\theta y''+\cdots+\frac{r}{\theta y^{(n)}}\delta\theta y^{(n)}.\]
Now we have \(\theta y=0\), so the right-hand side of the preceding equation reduces to \(\frac{r}{\theta y}\delta\theta y\), and consequently we have
\[\delta r=\frac{r}{\theta y}\delta\theta y.\]
Now
\[r=F_0x.Fx,\]
where \(F_0x\) is independent of \(a\), \(a'\), \(a''\), etc.; so differentiating gives
\[\delta r=F_0x.\delta Fx,\]
\NFolio{I}{151}and consequently, by substituting and dividing by \(F_0x\), we find
\[\delta Fx=\frac{r.\delta\theta y}{F_0x.\theta y}.\]
Thus the value of
\[dx=-\frac{\delta Fx}{F'x}\]
becomes
\[dx=-\frac{1}{F_0x.F'x}\frac{r}{\theta y}\delta\theta y,\]
and on multiplying by \(f(x,y)\),
\[f(x,y)dx=-\frac{1}{F_0x.F'x}f(x,y)\frac{r}{\theta y}\delta\theta y.\]

Now, noting that \(\frac{r}{\theta y^{(k)}}\) vanishes, since otherwise we would have \(y^{(k)}=y\), it is clear that the expression for \(f(x,y)dx\) can be written as follows:
\[\begin{gathered}f(x,y)dx=\\-\frac{1}{F_0x.F'x}\left\{f(x,y')\frac{r}{\theta y'}\delta\theta y'+f(x,y'')\frac{r}{\theta y''}\delta\theta y''+\cdots+f(x,y^{(n)})\frac{r}{\theta y^{(n)}}\delta\theta y^{(n)}\right\}.\end{gathered}\]
For short, from now on we denote by \(\sum F_1y\) any function of the form
\[F_1y'+F_1y''+F_1y'''+\cdots+F_1y^{(n)};\]
with this notation the preceding value of \(f(x,y)dx\) becomes
\[f(x,y)dx=-\frac{1}{F_0x.F'x}\sum f(x,y)\frac{r}{\theta y}\delta\theta y. \tag{15}\]
With this settled, let \(\chi'y\) be the derivative of \(\chi y\) taken with respect to \(y\) alone. The product \(f(x,y)\chi'y\) is a rational function of \(x\) and \(y\). We can therefore put
\[f(x,y)\chi'y=\frac{P_1y}{Py},\]
where \(P\) and \(P_1\) are two integral functions of \(x\) and \(y\). But if we denote by \(T\) the product \(Py'.Py''\ldots Py^{(n)}\), we have \NFolio{I}{152}\[\frac{P_1y}{Py}=\frac{1}{T}P_1y\frac{T}{Py}.\]
Now \(\frac{T}{Py}\) can always be expressed by an integral function of \(x\) and \(y\), and \(T\) by an integral function of \(x\), so we have
\[\frac{P_1y}{Py}=\frac{T_1}{T},\]
where \(T_1\) is an integral function of \(x\) and \(y\). But every integral function of \(x\) and \(y\) can be put in the form
\[t_0+t_1y+t_2y^2+\cdots+t_{n-1}y^{n-1}=f_1(x,y), \tag{16}\]
where \(t_0\), \(t_1\ldots t_{n-1}\) are integral functions of \(x\) alone. So we can suppose
\[f(x,y)\chi'y=\frac{f_1(x,y)}{f_2x},\]
with \(f_2x\) an integral function of \(x\) without \(y\).

This gives
\[f(x,y)=\frac{f_1(x,y)}{f_2x.\chi'y}. \tag{17}\]
Substituting this value of \(f(x,y)\) in the expression for \(f(x,y)dx\) found above gives
\[\frac{f_1(x,y)}{f_2x.\chi'y}dx=-\frac{1}{F_0x.F'x.f_2x}\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y. \tag{18}\]

On the right-hand side of this equation, the quantity \(f_1(x,y)\frac{r}{\theta y}\) is an integral function of \(x\) and \(y\), so we can suppose
\[f_1(x,y)\frac{r}{\theta y}\delta\theta y=R^{(1)}y+Rx.y^{n-1},\]
where \(R^{(1)}y\) is an integral function of \(x\) and \(y\) in which the powers of \(y\) go only as high as the \((n-2)\)th degree, and \(Rx\) is an integral function of \(x\) without \(y\). We therefore have
\[\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y=\sum\frac{R^{(1)}y}{\chi'y}+Rx.\sum\frac{y^{n-1}}{\chi'y}.\]
\NFolio{I}{153}Now we have
\[\begin{aligned}\chi'y'&=(y'-y'')(y'-y''')\cdots(y'-y^{(n)}),\\ \chi'y''&=(y''-y')(y''-y''')\cdots(y''-y^{(n)}),\quad\text{etc.},\end{aligned}\]
so by known formulas,
\[\sum\frac{R^{(1)}y}{\chi'y}=0;\quad\sum\frac{y^{n-1}}{\chi'y}=1.\]
Consequently
\[\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y=Rx. \tag{19}\]
The function \(\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y\) can therefore be expressed by an \emph{integral} function of \(x\) alone, without \(y\). The quantities \(a\), \(a'\), \(a''\) etc. also enter it rationally.

Equation (18) thus gives
\[\frac{f_1(x,y)}{f_2x.\chi'y}dx=-\frac{Rx}{f_2x.F_0x.F'x}. \tag{20}\]
Putting \(x_1\), \(x_2\ldots x_\mu\) successively in place of \(x\) in this equation, we get \(\mu\) equations that, when added, give the following:
\[\begin{aligned}dv=\frac{f_1(x_1,y_1)dx_1}{f_2x_1.\chi'y_1}&+\frac{f_1(x_2,y_2)dx_2}{f_2x_2.\chi'y_2}+\cdots+\frac{f_1(x_\mu,y_\mu)dx_\mu}{f_2x_\mu.\chi'y_\mu}=\\&-\frac{Rx_1}{f_2x_1.F_0x_1.F'x_1}-\frac{Rx_2}{f_2x_2.F_0x_2.F'x_2}-\cdots-\frac{Rx_\mu}{f_2x_\mu.F_0x_\mu.F'x_\mu}.\end{aligned} \tag{21}\]
If then we denote by \(\sum F_1x\) a sum of the form
\[F_1x_1+F_1x_2+F_1x_3+\cdots+F_1x_\mu,\]
the expression for \(dv\) can be written as follows:
\[dv=-\sum\frac{Rx}{f_2x.F_0x.F'x}. \tag{22}\]
With this settled, let
\[\left\{\begin{aligned}F_0x&=(x-\beta_1)^{\mu_1}(x-\beta_2)^{\mu_2}\ldots(x-\beta_\alpha)^{\mu_\alpha},\\ f_2x&=(x-\beta_1)^{m_1}(x-\beta_2)^{m_2}\ldots(x-\beta_\alpha)^{m_\alpha}A,\\ Rx&=(x-\beta_1)^{k_1}(x-\beta_2)^{k_2}\ldots(x-\beta_\alpha)^{k_\alpha}R_1x,\end{aligned}\right. \tag{23}\]
\NFolio{I}{154}where \(\beta_1\), \(\beta_2\ldots\beta_\alpha\) are quantities independent of \(a\), \(a'\), \(a''\) etc.; \(\mu_1\), \(\mu_2\ldots m_1\), \(m_2\ldots k_1\), \(k_2\), etc., are integers, including zero; and \(R_1x\) is an integral function of \(x\).

Substituting these values of \(F_0x\), \(f_2x\), \(Rx\) in the expression for \(dv\) gives
\[dv=-\sum\frac{R_1x}{AF'x.(x-\beta_1)^{\mu_1+m_1-k_1}(x-\beta_2)^{\mu_2+m_2-k_2}\ldots(x-\beta_\alpha)^{\mu_\alpha+m_\alpha-k_\alpha}},\]
or, putting for short
\[\mu_1+m_1-k_1=\nu_1,\quad\mu_2+m_2-k_2=\nu_2,\ldots\mu_\alpha+m_\alpha-k_\alpha=\nu_\alpha \tag{24}\]
and
\[A(x-\beta_1)^{\nu_1}(x-\beta_2)^{\nu_2}\cdots(x-\beta_\alpha)^{\nu_\alpha}=\theta_1x, \tag{25}\]
\[dv=-\sum\frac{R_1x}{\theta_1x.F'x}. \tag{26}\]
Now we can always suppose
\[\frac{R_1x}{\theta_1x}=R_2x+\frac{R_3x}{\theta_1x},\]
where \(R_2x\) and \(R_3x\) are two integral functions of \(x\), the degree of the latter being less than that of the function \(\theta_1x\); so substituting gives
\[dv=-\sum\frac{R_2x}{F'x}-\sum\frac{R_3x}{\theta_1x.F'x}. \tag{27}\]
The function \(-\sum\frac{R_2x}{F'x}\) can be found as follows.

Since \(x_1\), \(x_2\ldots x_\mu\) are the roots of the equation \(Fx=0\), we have, denoting by \(\alpha\) any indeterminate quantity,
\[\frac{1}{F\alpha}=\frac{1}{\alpha-x_1}\frac{1}{F'x_1}+\frac{1}{\alpha-x_2}\frac{1}{F'x_2}+\cdots+\frac{1}{\alpha-x_\mu}\frac{1}{F'x_\mu},\]
that is,
\[\frac{1}{F\alpha}=\sum\frac{1}{\alpha-x}\frac{1}{F'x}. \tag{28}\]
Expanding \(\frac{1}{\alpha-x}\) in descending powers of \(\alpha\) then gives \NFolio{I}{155}\[\frac{1}{F\alpha}=\frac{1}{\alpha}\sum\frac{1}{F'x}+\frac{1}{\alpha^2}\sum\frac{x}{F'x}+\cdots+\frac{1}{\alpha^{m+1}}\sum\frac{x^m}{F'x}+\cdots,\]
from which it follows that \(\sum\frac{x^m}{F'x}\) equals the coefficient of \(\frac{1}{\alpha^{m+1}}\) in the expansion of the function \(\frac{1}{F\alpha}\), or, what comes to the same thing, that of \(\frac{1}{\alpha}\) in the expansion of \(\frac{\alpha^m}{F\alpha}\). So if we denote by \(\Pi F_1x\) the coefficient of \(\frac{1}{x}\) in the expansion of any function \(F_1x\) in descending powers of \(x\), we have
\[\sum\frac{x^m}{F'x}=\Pi\frac{x^m}{Fx}.\]
It follows that
\[\sum\frac{F_1x}{F'x}=\Pi\frac{F_1x}{Fx},\]
where \(F_1x\) denotes any integral function of \(x\). So, taking \(R_2x\) for this function, we have
\[\sum\frac{R_2x}{F'x}=\Pi\frac{R_2x}{Fx}; \tag{29}\]
but since we have
\[\frac{R_1x}{\theta_1x.Fx}=\frac{R_3x}{\theta_1x.Fx}+\frac{R_2x}{Fx},\]
we also have
\[\Pi\frac{R_1x}{\theta_1x.Fx}=\Pi\frac{R_3x}{\theta_1x.Fx}+\Pi\frac{R_2x}{Fx}.\]
Now the degree of \(R_3x\) is less than that of \(\theta_1x\), so clearly
\[\Pi\frac{R_3x}{\theta_1x.Fx}=0,\]
and therefore
\[\sum\frac{R_2x}{F'x}=\Pi\frac{R_1x}{\theta_1x.Fx}.\]

\NFolio{I}{156}The second term on the right-hand side of equation (27), namely the quantity \(\sum\frac{R_3x}{\theta_1x.F'x}\), is found as follows:

Let
\[\begin{aligned}\frac{R_3x}{\theta_1x}=\frac{A_1^{(1)}}{x-\beta_1}&+\frac{A_1^{(2)}}{(x-\beta_1)^2}+\cdots+\frac{A_1^{(\nu_1)}}{(x-\beta_1)^{\nu_1}}\\&+\frac{A_2^{(1)}}{x-\beta_2}+\frac{A_2^{(2)}}{(x-\beta_2)^2}+\cdots+\frac{A_2^{(\nu_2)}}{(x-\beta_2)^{\nu_2}}+\text{etc.},\end{aligned}\]
or, for short,
\[\frac{R_3x}{\theta_1x}=\sum'\left\{\frac{A_1}{x-\beta}+\frac{A_2}{(x-\beta)^2}+\cdots+\frac{A_\nu}{(x-\beta)^\nu}\right\}.\]
We have
\[A_1=\frac{d^{\nu-1}p}{\Gamma\nu.d\beta^{\nu-1}},\quad A_2=\frac{d^{\nu-2}p}{\Gamma(\nu-1)d\beta^{\nu-2}},\cdots A_\nu=p,\]
where
\[p=\frac{(x-\beta)^\nu R_3x}{\theta_1x}\]
at \(x=\beta\); that is,
\[p=\frac{\Gamma(\nu+1)R_3\beta}{\theta_1^{(\nu)}\beta},\]
where \(\theta_1^{(\nu)}x\) denotes the \(\nu\)th derivative of the function \(\theta_1x\) with respect to \(x\), and \(\Gamma(\nu+1)\) denotes the product \(1.2.3\ldots(\nu-1).\nu\).

Substituting these values of the quantities \(A_1\), \(A_2\ldots A_\nu\) gives
\[\frac{R_3x}{\theta_1x}=\sum'\left\{\begin{aligned}&\frac{d^{\nu-1}p}{(x-\beta)d\beta^{\nu-1}}+(\nu-1)\frac{d^{\nu-2}p}{(x-\beta)^2d\beta^{\nu-2}}\\&+(\nu-1)(\nu-2)\frac{d^{\nu-3}p}{(x-\beta)^3d\beta^{\nu-3}}+\text{etc.}\end{aligned}\right\}\frac{1}{\Gamma\nu}.\]
Now, denoting \(\frac{1}{x-\beta}\) by \(q\), we have
\[\frac{1}{(x-\beta)^2}=\frac{dq}{d\beta},\quad\frac{1}{(x-\beta)^3}=\frac{1}{2}\frac{d^2q}{d\beta^2},\cdots\frac{1}{(x-\beta)^\nu}=\frac{1}{\Gamma\nu}\frac{d^{\nu-1}q}{d\beta^{\nu-1}};\]
so the expression for \(\frac{R_3x}{\theta_1x}\) can be written as follows: \NFolio{I}{157}\[\frac{R_3x}{\theta_1x}=\sum'\frac{1}{\Gamma\nu}\left\{\begin{gathered}\frac{d^{\nu-1}p}{d\beta^{\nu-1}}q+\frac{\nu-1}{1}\frac{d^{\nu-2}p}{d\beta^{\nu-2}}\frac{dq}{d\beta}\\+\frac{(\nu-1)(\nu-2)}{1.2}\frac{d^{\nu-3}p}{d\beta^{\nu-3}}\frac{d^2q}{d\beta^2}+\cdots+p\frac{d^{\nu-1}q}{d\beta^{\nu-1}}\end{gathered}\right\}.\]
Now the quantity in braces equals \(\frac{d^{\nu-1}(pq)}{d\beta^{\nu-1}}\), so
\[\frac{R_3x}{\theta_1x}=\sum'\frac{1}{\Gamma\nu}\frac{d^{\nu-1}(pq)}{d\beta^{\nu-1}},\]
from which, substituting the values of \(p\) and \(q\) and noting that \(\Gamma(\nu+1)=\nu\Gamma\nu\), we get
\[\frac{R_3x}{\theta_1x}=\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_3\beta}{\theta_1^{(\nu)}\beta.(x-\beta)}\right\}.\]
Putting this expression in place of \(\frac{R_3x}{\theta_1x}\) in the function \(\sum\frac{R_3x}{\theta_1x.F'x}\) gives
\[\sum\frac{R_3x}{\theta_1x.F'x}=\sum\frac{1}{F'x}\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_3\beta}{\theta_1^{(\nu)}\beta.(x-\beta)}\right\}, \tag{30}\]
or
\[\sum\frac{R_3x}{\theta_1x.F'x}=\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_3\beta}{\theta_1^{(\nu)}\beta}\sum\frac{1}{(x-\beta)F'x}\right\}. \tag{31}\]
Now, as we saw above in (28),
\[\sum\frac{1}{(x-\beta)F'x}=-\frac{1}{F\beta},\]
so
\[\sum\frac{R_3x}{\theta_1x.F'x}=-\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_3\beta}{\theta_1^{(\nu)}\beta.F\beta}\right\}.\]
But the equation
\[\frac{R_1x}{\theta_1x}=R_2x+\frac{R_3x}{\theta_1x}\]
gives, on multiplying both sides by \((x-\beta)^\nu\) and then putting \(x=\beta\), \NFolio{I}{158}\[\frac{R_1\beta}{\theta_1^{(\nu)}\beta}=\frac{R_3\beta}{\theta_1^{(\nu)}\beta},\]
so on substituting we have
\[\sum\frac{R_3x}{\theta_1x.F'x}=-\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_1\beta}{\theta_1^{(\nu)}\beta.F\beta}\right\}. \tag{32}\]
Having thus found the values of \(\sum\frac{R_2x}{F'x}\) and \(\sum\frac{R_3x}{\theta_1x.F'x}\), we get from equation (27) the following expression for the differential \(dv\):
\[dv=-\Pi\frac{R_1x}{\theta_1x.Fx}+\sum'\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{R_1\beta}{\theta_1^{(\nu)}\beta.F\beta}\right\}, \tag{33}\]
or
\[\begin{gathered}dv=-\Pi\frac{R_1x}{\theta_1x.Fx}+\sum'\nu\frac{d^{\nu-1}}{dx^{\nu-1}}\left\{\frac{R_1x}{\theta_1^{(\nu)}x.Fx}\right\}\\(x=\beta_1,\beta_2\ldots\beta_\alpha).\end{gathered} \tag{34}\]
Now by (19) we have
\[Rx=\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y=F_0x.Fx.\sum\frac{f_1(x,y)}{\chi'y}\frac{\delta\theta y}{\theta y},\]
and by (23),
\[R_1x=Rx.(x-\beta_1)^{-k_1}(x-\beta_2)^{-k_2}\ldots(x-\beta_\alpha)^{-k_\alpha};\]
so, putting for short
\[\begin{aligned}F_0x.(x-\beta_1)^{-k_1}&(x-\beta_2)^{-k_2}\ldots(x-\beta_\alpha)^{-k_\alpha}\\&=(x-\beta_1)^{\mu_1-k_1}(x-\beta_2)^{\mu_2-k_2}\ldots(x-\beta_\alpha)^{\mu_\alpha-k_\alpha}=F_2x,\end{aligned} \tag{35}\]
we have
\[R_1x=F_2x.Fx.\sum\frac{f_1(x,y)}{\chi'y}\frac{\delta\theta y}{\theta y},\]
and on substituting this value of \(R_1x\) in the preceding expression for \(dv\), we get
\[dv=-\Pi\frac{F_2x}{\theta_1x}\sum\frac{f_1(x,y)}{\chi'y}\frac{\delta\theta y}{\theta y}+\sum'\nu\frac{d^{\nu-1}}{dx^{\nu-1}}\left\{\frac{F_2x}{\theta_1^{(\nu)}x}\sum\frac{f_1(x,y)}{\chi'y}\frac{\delta\theta y}{\theta y}\right\}. \tag{36}\]

In this form the value of \(dv\) can be integrated at once, for \(F_2x\), \(\theta_1x\), \(f_1(x,y)\), and \(\chi'y\) are all independent of the quantities \(a\), \(a'\), \(a''\ldots\), with respect to which we are differentiating. So on integrating we have the following expression for \(v\): \NFolio{I}{159}\[\begin{gathered}v=C-\Pi\frac{F_2x}{\theta_1x}\sum\frac{f_1(x,y)}{\chi'y}\log\theta y+\sum'\nu\frac{d^{\nu-1}}{dx^{\nu-1}}\left\{\frac{F_2x}{\theta_1^{(\nu)}x}\sum\frac{f_1(x,y)}{\chi'y}\log\theta y\right\}\\(x=\beta_1,\beta_2\ldots\beta_\alpha),\end{gathered} \tag{37}\]
or, putting for short
\[\begin{gathered}\sum\frac{f_1(x,y)}{f_2x.\chi'y}\log\theta y=\varphi x,\\ \frac{F_2x}{\theta_1^{(\nu)}x}\sum\frac{f_1(x,y)}{\chi'y}\log\theta y=\varphi_1x\end{gathered} \tag{38}\]
and noting that by (23), (24), (25), and (35),
\[F_2x=\frac{\theta_1x}{f_2x},\]
we have
\[v=C-\Pi\varphi x+\sum'\nu\frac{d^{\nu-1}\varphi_1x}{dx^{\nu-1}}. \tag{39}\]
This is the expression for the function \(v\) in every possible case. As we see, it generally contains logarithmic functions; but in particular cases it can also become purely algebraic or even constant.

Putting this value in place of \(v\) in formula (14) gives
\[\psi_1x_1+\psi_2x_2+\cdots+\psi_\mu x_\mu=C-\Pi\varphi x+\sum'\nu\frac{d^{\nu-1}\varphi_1x}{dx^{\nu-1}}, \tag{40}\]
or, for short,
\[\sum\psi x=C-\Pi\varphi x+\sum\nu\frac{d^{\nu-1}\varphi_1x}{dx^{\nu-1}},\tag{41}\]
when we put
\[\psi_1x_1+\psi_2x_2+\cdots+\psi_\mu x_\mu=\sum\psi x\quad\text{and}\quad\sum'=\sum. \tag{42}\]

\Head{5.}
We have supposed up to now that the function \(r\) has the function
\[F_0x=(x-\beta_1)^{\mu_1}(x-\beta_2)^{\mu_2}\ldots(x-\beta_\alpha)^{\mu_\alpha}\]
as a factor. Unless all the exponents \(\mu_1\), \(\mu_2\ldots\mu_\alpha\) equal zero, \NFolio{I}{160}certain relations among the coefficients of the functions \(q_0\), \(q_1\), \(q_2\ldots q_{n-1}\) necessarily follow, relations that can always be expressed by linear equations in these coefficients. For if \(r=0\) at \(x=\beta\), we must also have an equation of the form \(\theta y=0\) at the same value of \(x\), and this equation is linear. So in general the function \(r\) has no factor like \(F_0x\), that is, independent of the quantities \(a\), \(a'\), \(a''\ldots\). This case deserves notice:

Since by (19) we have
\[Rx=\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y,\]
we have in general, if \(F_0x=1\), \(k_1=k_2=k_3=\cdots=k_\alpha=0\) (we can make the same supposition in all cases). So by (35) and (25) we have
\[F_2x=1,\quad\theta_1x=F_2x.f_2x=f_2x.\]
The value (38) of \(\varphi_1x\) then becomes, noting that \(\nu_1=m_1\), \(\nu_2=m_2\), etc., and denoting \(\nu\) by \(m\),
\[\varphi_1x=\frac{1}{f_2^{(m)}x}\sum\frac{f_1(x,y)}{\chi'y}\log\theta y,\]
and consequently formula (41) becomes, denoting by \(B\) the value of \(y\) at \(x=\beta\),
\[\sum\int\frac{f_1(x,y)dx}{f_2x.\chi'y}=\left\{\begin{aligned}&C-\Pi\sum\frac{f_1(x,y)}{f_2x.\chi'y}\log\theta y\\&+\sum m\frac{d^{m-1}}{d\beta^{m-1}}\left(\frac{1}{f_2^{(m)}\beta}\sum\frac{f_1(\beta,B)}{\chi'B}\log\theta B\right).\end{aligned}\right. \tag{43}\]

In the particular case where \(f_2x=(x-\beta)^m\), we have \(f_2^{(m)}\beta=1.2\ldots m\), so substituting gives
\[\sum\int\frac{f_1(x,y)dx}{(x-\beta)^m\chi'y}=\left\{\begin{aligned}&C-\Pi\sum\frac{f_1(x,y)}{(x-\beta)^m\chi'y}\log\theta y\\&+\frac{1}{1.2\ldots(m-1)}\frac{d^{m-1}}{d\beta^{m-1}}\left(\sum\frac{f_1(\beta,B)}{\chi'B}\log\theta B\right).\end{aligned}\right. \tag{44}\]

If \(m=1\), this gives
\[\sum\int\frac{f_1(x,y)dx}{(x-\beta)\chi'y}=C-\sum\Pi\frac{f_1(x,y)}{(x-\beta)\chi'y}\log\theta y+\sum\frac{f_1(\beta,B)}{\chi'B}\log\theta B, \tag{45}\]
and if \(m=0\), \NFolio{I}{161}\[\sum\int\frac{f_1(x,y)dx}{\chi'y}=C-\sum\Pi\frac{f_1(x,y)}{\chi'y}\log\theta y. \tag{46}\]

In formula (43) the right-hand side is in general a function of the quantities \(a\), \(a'\), \(a''\), etc. So if we set it equal to a constant, certain relations among these quantities follow in general. But there are also some cases in which the right-hand side reduces to a constant, whatever the values of the quantities \(a\), \(a'\), \(a''\), etc. Let us look for these cases:

First, it is obvious that the function \(f_2x\) must be constant, for otherwise the right-hand side would necessarily contain the quantities \(a\), \(a'\), \(a''\ldots\), since these quantities can take arbitrary values.

Putting \(f_2x=1\) therefore gives
\[\sum\int\frac{f_1(x,y)}{\chi'y}dx=C-\sum\Pi\frac{f_1(x,y)}{\chi'y}\log\theta y.\]
Now, since these quantities \(a\), \(a'\), \(a'',\ldots\) are all arbitrary, it is clear that the function \(\sum\frac{f_1(x,y)}{\chi'y}\log\theta y\), expanded in descending powers of \(x\), has the following form:
\[R\log x+A_0x^{\mu_0}+A_1x^{\mu_0-1}+\cdots+A_{\mu_0}+\frac{A_{\mu_0+1}}{x}+\frac{A_{\mu_0+2}}{x^2}+\cdots,\]
where \(R\) is a function of \(x\) independent of \(a\), \(a'\), \(a''\), etc., \(\mu_0\) is an integer, and \(A_0\), \(A_1,\ldots A_{\mu_0}\), \(A_{\mu_0+1}\), etc., are functions of \(a\), \(a'\), \(a''\), etc. So for the function in question to be constant, \(\mu_0\) must be less than \(-1\), and consequently the greatest value of this number is \(-2\).

With this settled, denoting by the symbol \(hR\) the highest exponent of \(x\) in the expansion of any function \(R\) of this quantity in descending powers, it is clear that \(\mu_0\) is the greatest integer contained in the following numbers:
\[h\frac{f_1(x,y')}{\chi'y'},\quad h\frac{f_1(x,y'')}{\chi'y''},\ldots h\frac{f_1(x,y^{(n)})}{\chi'y^{(n)}}.\]
So all these numbers must be less than negative one.

Now if \(\frac{R}{R_1}\) is a function of \(x\), we have, as is easy to see, \NFolio{I}{162}\[h\frac{R}{R_1}=hR-hR_1,\]
and consequently
\[\begin{aligned}hf_1(x,y')<h\chi'y'-1,\quad hf_1(x,y'')&<h\chi'y''-1,\\&\ldots hf_1(x,y^{(n)})<h\chi'y^{(n)}-1.\end{aligned} \tag{47}\]

From these inequalities we can easily deduce, in each particular case, the most general form of the function \(f_1(x,y)\).

Since we have
\[\begin{aligned}\chi'y'&=(y'-y'')(y'-y''')\cdots(y'-y^{(n)})\\ \chi'y''&=(y''-y')(y''-y''')\cdots(y''-y^{(n)}),\quad\text{etc.},\end{aligned}\]
it follows that
\[\begin{aligned}h\chi'y'&=h(y'-y'')+h(y'-y''')+\cdots+h(y'-y^{(n)})\\ h\chi'y''&=h(y''-y')+h(y''-y''')+\cdots+h(y''-y^{(n)}),\quad\text{etc.}\end{aligned} \tag{48}\]

Suppose, as we may, that
\[hy'\geqq hy'',\quad hy''\geqq hy''',\quad hy'''\geqq hy'''',\ldots hy^{(n-1)}\geqq hy^{(n)}, \tag{49}\]
so that the quantities \(hy'\), \(hy''\), \(hy''',\ldots\) are arranged in order of magnitude, beginning with the greatest. Then in general, except for a few particular cases that I shall leave aside, we have
\[\left\{\begin{aligned}&h(y'-y'')=hy',\quad h(y'-y''')=hy',\quad h(y'-y'''')=hy'\\&\qquad\qquad\qquad\ldots h(y'-y^{(n)})=hy',\\&h(y''-y')=hy',\quad h(y''-y''')=hy'',\quad h(y''-y'''')=hy''\\&\qquad\qquad\qquad\ldots h(y''-y^{(n)})=hy'',\\&h(y'''-y')=hy',\quad h(y'''-y'')=hy'',\quad h(y'''-y'''')=hy'''\\&\qquad\qquad\qquad\ldots h(y'''-y^{(n)})=hy''',\\&\text{etc., etc.}\end{aligned}\right. \tag{50}\]

If these equations hold, it is easy to see, on supposing
\[f_1(x,y)=t_0+t_1y+t_2y^2+\cdots+t_{n-1}y^{n-1}, \tag{51}\]
that inequalities (47) necessarily imply the following:
\[\begin{aligned}h(t_my'^m)<h\chi'y'-1,\quad h(t_my''^m)&<h\chi'y''-1,\\&h(t_my'''^m)<h\chi'y'''-1,\ldots,\end{aligned} \tag{52}\]
where \(m\) is any one of the numbers \(0\), \(1\), \(2,\ldots n-1\).

\NFolio{I}{163}From this, noting that
\[h(t_my^m)=ht_m+hy^m=ht_m+mhy,\]
we get the inequalities
\[\begin{aligned}ht_m<h\chi'y'-mhy'-1,\quad ht_m&<h\chi'y''-mhy''-1,\\&\ldots ht_m<h\chi'y^{(n)}-mhy^{(n)}-1.\end{aligned}\]

Now by means of equations (48) and (50) we have
\[\begin{aligned}h\chi'y'-mhy'-1&=(n-m-1)hy'-1,\\ h\chi'y''-mhy''-1&=(n-m-2)hy''+hy'-1,\\ h\chi'y'''-mhy'''-1&=(n-m-3)hy'''+hy'+hy''-1,\\ \text{etc.},&\\ h\chi'y^{(n-m-1)}-mhy^{(n-m-1)}-1&=hy^{(n-m-1)}+hy'+hy''+\cdots+hy^{(n-m-2)}-1,\\ h\chi'y^{(n-m)}-mhy^{(n-m)}-1&=hy'+hy''+\cdots+hy^{(n-m-1)}-1,\\ h\chi'y^{(n-m+1)}-mhy^{(n-m+1)}-1&=-hy^{(n-m+1)}+hy'+hy''+\cdots+hy^{(n-m)}-1,\\ \text{etc.},&\\ h\chi'y^{(n)}-mhy^{(n)}-1&=-mhy^{(n)}+hy'+hy''+\cdots+hy^{(n-1)}-1.\end{aligned}\]

So, noting that the quantities \(hy'\), \(hy'',\ldots\) are arranged in order of magnitude, it is clear that the least of the numbers
\[h\chi'y'-mhy'-1,\quad h\chi'y''-mhy''-1,\quad\text{etc.},\quad h\chi'y^{(n)}-mhy^{(n)}-1\]
is equal to
\[hy'+hy''+hy'''+\cdots+hy^{(n-m-1)}-1.\]

So the greatest value of \(ht_m\) is the integer immediately below this quantity, and we have
\[ht_m=hy'+hy''+\cdots+hy^{(n-m-1)}-2+\varepsilon_{n-m-1}, \tag{53}\]
where \(\varepsilon_{n-m-1}\) is the positive number less than one that makes this equation possible.

With this settled, let \(hy'=\frac{m'}{\mu'}\), where \(m'\) and \(\mu'\) are integers and the fraction \(\frac{m'}{\mu'}\) is reduced to lowest terms. Then we must have
\[hy'=hy''=hy'''=\cdots=hy^{(\mu')}=\frac{m'}{\mu'}.\]

\NFolio{I}{164}For if an equation of the form \(\chi y=0\) is satisfied by a function of the form
\[y=Ax^{\frac{m'}{\mu'}}+\text{etc.},\]
the same equation is also satisfied by the \(\mu'\) values of \(y\) we get by putting in place of \(x^{\frac{1}{\mu'}}\) the quantities
\[\alpha_1x^{\frac{1}{\mu'}},\quad\alpha_2x^{\frac{1}{\mu'}},\ldots\alpha_{\mu'-1}x^{\frac{1}{\mu'}},\]
where \(1\), \(\alpha_1\), \(\alpha_2,\ldots\alpha_{\mu'-1}\) are the \(\mu'\) roots of the equation \(a^{\mu'}-1=0\).

So among the quantities \(hy'\), \(hy'',\ldots hy^{(n)}\) there are \(\mu'\) that are equal to one another. Likewise, the total number of exponents equal to a fraction in lowest terms must be a multiple of the denominator.

We can therefore suppose
\[\left\{\begin{aligned}&hy'=hy''=\cdots=hy^{(k')}=\frac{m'}{\mu'},\\&hy^{(k'+1)}=hy^{(k'+2)}=\cdots=hy^{(k'')}=\frac{m''}{\mu''},\\&hy^{(k''+1)}=hy^{(k''+2)}=\cdots=hy^{(k''')}=\frac{m'''}{\mu'''},\\&\text{etc.},\\&hy^{(k^{(\varepsilon-1)}+1)}=hy^{(k^{(\varepsilon-1)}+2)}=\cdots=hy^{(n)}=\frac{m^{(\varepsilon)}}{\mu^{(\varepsilon)}},\end{aligned}\right. \tag{54}\]
where
\[\left\{\begin{aligned}&k'=n'\mu';\quad k''=n'\mu'+n''\mu'';\quad k'''=n'\mu'+n''\mu''+n'''\mu''';\quad\text{etc.}\\&n=n'\mu'+n''\mu''+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}.\end{aligned}\right. \tag{55}\]
The fractions \(\frac{m'}{\mu'}\), \(\frac{m''}{\mu''}\), \(\cdots\frac{m^{(\varepsilon)}}{\mu^{(\varepsilon)}}\) are reduced to lowest terms, and \(n'\), \(n''\), \(n''',\ldots n^{(\varepsilon)}\) are integers.

Suppose now, in the expression for \(ht_m\), that \(m=n-k^{(\alpha)}-\beta-1\), with \(\beta\) a number less than \(k^{(\alpha+1)}-k^{(\alpha)}\), that is, less than \(n^{(\alpha+1)}\mu^{(\alpha+1)}\). We then get \NFolio{I}{165}\[ht_{n-k^{(\alpha)}-\beta-1}=\left\{\begin{aligned}&hy'+hy''+\cdots+hy^{(k')}\\&+hy^{(k'+1)}+hy^{(k'+2)}+\cdots+hy^{(k'')}\\&+\text{etc.}\\&+hy^{(k^{(\alpha-1)}+1)}+hy^{(k^{(\alpha-1)}+2)}+\cdots+hy^{(k^{(\alpha)})}\\&+hy^{(k^{(\alpha)}+1)}+hy^{(k^{(\alpha)}+2)}+\cdots+hy^{(k^{(\alpha)}+\beta)}\\&+\varepsilon_{(k^{(\alpha)}+\beta)}-2.\end{aligned}\right.\]
Now equations (54) and (55) give
\[\begin{gathered}hy'+hy''+\cdots+hy^{(k')}=k'\frac{m'}{\mu'}=n'm',\\hy^{(k'+1)}+hy^{(k'+2)}+\cdots+hy^{(k'')}=(k''-k')\frac{m''}{\mu''}=n''m'',\\ \text{etc.},\\hy^{(k^{(\alpha)}+1)}+\cdots+hy^{(k^{(\alpha)}+\beta)}=\beta\frac{m^{(\alpha+1)}}{\mu^{(\alpha+1)}},\end{gathered}\]
so substituting gives
\[ht_{n-k^{(\alpha)}-\beta-1}=\left\{\begin{aligned}&n'm'+n''m''+n'''m'''+\cdots+n^{(\alpha)}m^{(\alpha)}\\&+\beta\frac{m^{(\alpha+1)}}{\mu^{(\alpha+1)}}+\varepsilon_{k^{(\alpha)}+\beta}-2.\end{aligned}\right. \tag{56}\]

As for the value of \(\varepsilon_{k^{(\alpha)}+\beta}\), it is clear that on putting
\[\mu^{(\alpha+1)}.\varepsilon_{k^{(\alpha)}+\beta}=A_\beta^{(\alpha+1)},\]
the quantity \(A_\beta^{(\alpha+1)}\) is the least positive integer that makes the number \(\beta m^{(\alpha+1)}+A_\beta^{(\alpha+1)}\) divisible by \(\mu^{(\alpha+1)}\). So we have
\[ht_{n-k^{(\alpha)}-\beta-1}=\left\{\begin{aligned}&-2+n'm'+n''m''+n'''m'''+\cdots+n^{(\alpha)}m^{(\alpha)}\\&+\frac{\beta m^{(\alpha+1)}+A_\beta^{(\alpha+1)}}{\mu^{(\alpha+1)}}.\end{aligned}\right. \tag{57}\]

Putting \(\alpha=0\) in this equation gives
\[ht_{n-\beta-1}=-2+\frac{\beta m'+A'_\beta}{\mu'};\]
so if \(\frac{\beta m'+A'_\beta}{\mu'}<2\), then \(ht_{n-\beta-1}\) is negative, and consequently we must put \(t_{n-\beta-1}=0\), for with any integral function \(t\), \(ht\) is necessarily positive or zero. Now if we put \(\beta=0\), we always have \(\frac{\beta m'+A'_\beta}{\mu'}<2\); so \NFolio{I}{166}\(t_{n-1}\) is always equal to zero, that is, the function \(f_1(x,y)\) must be of the form
\[f_1(x,y)=t_0+t_1y+t_2y^2+\cdots+t_{n-\beta'-1}y^{n-\beta'-1}, \tag{58}\]
where \(\beta'\), which is greater than zero, is determined by the equation
\[\frac{\beta'm'+A'_{\beta'}}{\mu'}=2.\]
It follows that \(\beta'\) equals the greatest integer contained in the fraction \(\frac{\mu'}{m'}+1\).

A function such as \(f_1(x,y)\) thus always exists unless \(\beta'\) exceeds \(n-1\). For this to happen we must have
\[\frac{\mu'}{m'}+1=n+\varepsilon,\]
where \(\varepsilon\) is a positive quantity, including zero. From this it follows that
\[\frac{m'}{\mu'}=\frac{1}{n-1+\varepsilon}.\]
Now the greatest value of \(\mu'\) is \(n\), so this equation gives
\[\frac{m'}{\mu'}=\frac{1}{n-1}\quad\text{or}\quad\frac{m'}{\mu'}=\frac{1}{n}.\]

Now I say that in these two cases the integral \(\int f(x,y)dx\) can be expressed by means of algebraic and logarithmic functions. For if \(\frac{m'}{\mu'}\), which is the greatest of the exponents \(hy'\), \(hy'',\ldots hy^{(n)}\), has one of the two values \(\frac{1}{n-1}\), \(\frac{1}{n}\), the equation \(\chi y=0\), which gives the function \(y\), must contain the variable \(x\) only linearly. We therefore have
\[\chi y=P+xQ,\]
where \(P\) and \(Q\) are integral functions of \(y\); this gives
\[x=-\frac{P}{Q},\quad dx=\frac{PdQ-QdP}{Q^2}\]
and
\[f(x,y)dx=f\left(-\frac{P}{Q},y\right)\frac{PdQ-QdP}{Q^2}=Rdy,\]
\NFolio{I}{167}where it is clear that \(R\) is a rational function of \(y\). Consequently the integral \(\int Rdy\), and so \(\int f(x,y)dx\), can be expressed by means of logarithmic and algebraic functions.

Except in this case, then, the function \(f_1(x,y)\) always exists. On substituting it in equation (46), that equation becomes
\[\sum\int\frac{(t_0+t_1y+\cdots+t_{n-\beta'-1}y^{n-\beta'-1})dx}{\chi'y}=C. \tag{59}\]
A particular case of this equation is the following:
\[\sum\int\frac{x^ky^mdx}{\chi'y}=C, \tag{60}\]
where \(k\) and \(m\) are two positive integers such that
\[\begin{gathered}m<n-\frac{\mu'}{m'}-1;\\k<-1+n'm'+n''m''+\cdots+n^{(\alpha)}m^{(\alpha)}+\frac{\beta m^{(\alpha+1)}}{\mu^{(\alpha+1)}};\\m=n-k^{(\alpha)}-\beta-1;\quad\beta<\mu^{(\alpha+1)}n^{(\alpha+1)},\end{gathered} \tag{61}\]
and it is clear that this formula can replace formula (59) in all its generality.

Since the degree of the integral function \(t_m\) equals \(ht_m\), this function contains \(ht_m+1\) arbitrary constants. The function \(f_1(x,y)\) thus contains a number of them expressed by
\[ht_0+ht_1+\cdots+ht_{n-\beta'-1}+n-\beta',\]
or, as is easy to see,
\[ht_0+ht_1+\cdots+ht_{n-\beta'-1}+\cdots+ht_{n-2}+n-1.\]

Denoting this number by \(\gamma\), we readily find, by the equation giving the general value of \(ht_m\),
\[\gamma=\left\{\begin{aligned}&\frac{A_0'}{\mu'}+\frac{m'+A_1'}{\mu'}+\frac{2m'+A_2'}{\mu'}+\cdots+\frac{(n'\mu'-1)m'+A'_{n'\mu'-1}}{\mu'}\\&+\frac{A_0''}{\mu''}+\frac{m''+A_1''}{\mu''}+\frac{2m''+A_2''}{\mu''}+\cdots+\frac{(n''\mu''-1)m''+A''_{n''\mu''-1}}{\mu''}\\&\qquad\qquad\qquad\qquad+n'm'n''\mu''\\&+\frac{A_0'''}{\mu'''}+\frac{m'''+A_1'''}{\mu'''}+\frac{2m'''+A_2'''}{\mu'''}+\cdots+\frac{(n'''\mu'''-1)m'''+A'''_{n'''\mu'''-1}}{\mu'''}\\&\qquad\qquad\qquad\qquad+(n'm'+n''m'')n'''\mu'''\\&+\Dots\\&-n+1.\end{aligned}\right.\]
\NFolio{I}{168}Now, since \(m'\) and \(\mu'\) are relatively prime, we know from number theory that the sequence \(A_0'\), \(A_1'\), \(A_2'\), \(A_3'\ldots A'_{n'\mu'-1}\) contains \(n'\) copies of the sequence of natural numbers \(0\), \(1\), \(2\), \(3,\ldots\mu'-1\), so
\[\begin{aligned}A_0'+A_1'+A_2'+\cdots+A'_{n'\mu'-1}&=n'(0+1+2+\cdots+\mu'-1)\\&=n'\frac{\mu'(\mu'-1)}{2};\end{aligned}\]
likewise,
\[\begin{aligned}A_0''+A_1''+A_2''+\cdots+A''_{n''\mu''-1}&=n''(0+1+2+\cdots+\mu''-1)\\&=n''\frac{\mu''(\mu''-1)}{2},\\ \text{etc.}&.\end{aligned}\]

Substituting these values and simplifying gives for the value of \(\gamma\)
\[\gamma=\left\{\begin{aligned}&-n+1+\frac{1}{2}m'n'(n'\mu'-1)+\frac{1}{2}n'(\mu'-1)+\frac{1}{2}m''n''(n''\mu''-1)\\&\qquad\qquad\qquad\qquad+\frac{1}{2}n''(\mu''-1)\\&+\cdots+\frac{1}{2}n^{(\varepsilon)}m^{(\varepsilon)}(n^{(\varepsilon)}\mu^{(\varepsilon)}-1)+\frac{1}{2}n^{(\varepsilon)}(\mu^{(\varepsilon)}-1)+\cdots\\&+n'm'n''\mu''+(n'm'+n''m'')n'''\mu'''+(n'm'+n''m''+n'''m''')n''''\mu''''\\&+\cdots+(n'm'+n''m''+\cdots+n^{(\varepsilon-1)}m^{(\varepsilon-1)})n^{(\varepsilon)}\mu^{(\varepsilon)},\end{aligned}\right.\]
or, noting that
\[\begin{gathered}n=n'\mu'+n''\mu''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)},\\ \gamma=\left\{\begin{aligned}&n'\mu'\left(\frac{m'n'-1}{2}\right)+n''\mu''\left(m'n'+\frac{m''n''-1}{2}\right)+n'''\mu'''\left(m'n'+m''n''+\frac{m'''n'''-1}{2}\right)\\&+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\left(m'n'+m''n''+\cdots+m^{(\varepsilon-1)}n^{(\varepsilon-1)}+\frac{m^{(\varepsilon)}n^{(\varepsilon)}-1}{2}\right)\\&-\frac{n'(m'+1)}{2}-\frac{n''(m''+1)}{2}-\frac{n'''(m'''+1)}{2}-\cdots-\frac{n^{(\varepsilon)}(m^{(\varepsilon)}+1)}{2}+1.\end{aligned}\right.\end{gathered} \tag{62}\]

Two particular cases should be noted:

1. When
\[hy'=hy''=\cdots=hy^{(n)}=\frac{m'}{\mu'}.\]
In this case \(\varepsilon=1\), and consequently
\[\gamma=n'\mu'\frac{n'm'-1}{2}-n'\frac{m'+1}{2}+1. \tag{63}\]

If in addition \(\mu'=n\), we have \(n'=1\), and
\[\gamma=(n-1)\frac{m'-1}{2}. \tag{64}\]

\NFolio{I}{169}2. When all the quantities \(hy'\), \(hy''\), \(\cdots hy^{(n)}\) are integers. Then we have
\[\mu'=\mu''=\mu'''=\cdots=\mu^{(\varepsilon)}=1,\]
and if in addition we put
\[n'=n''=\cdots=n^{(\varepsilon)}=1,\]
we have \(\varepsilon=n\). Consequently, on substituting, we get
\[\begin{aligned}\gamma=(n-1)m'+(n-2)m''&+(n-3)m'''+\cdots\\&+2m^{(n-2)}+m^{(n-1)}-n+1,\end{aligned} \tag{65}\]
that is, noting that \(m'=hy'\), \(m''=hy''\), etc.,
\[\begin{aligned}\gamma=(n-1)hy'+(n-2)hy''&+(n-3)hy'''+\cdots\\&+2hy^{(n-2)}+hy^{(n-1)}-n+1.\end{aligned} \tag{66}\]

In the case where all the numbers \(hy'\), \(hy'',\ldots hy^{(n-1)}\) are equal to one another, the value of \(\gamma\) becomes
\[\gamma=\frac{n(n-1)}{2}hy'-n+1=(n-1)\left(\frac{nhy'}{2}-1\right). \tag{67}\]

Formula (59) generally holds for any values of the quantities \(a\), \(a'\), \(a'',\ldots\) whenever the function \(r\) has no factor of the form \(F_0x\). But it holds even when there is such a factor, unless \(F_0x\) and \(\frac{\chi'y}{f_1(x,y)}\) vanish at the same value of \(x\). Then the formula in question ceases to hold, and in its place we have formula (40), which becomes, on putting \(f_2x=1\),
\[\sum\int\frac{f_1(x,y)dx}{\chi'y}=\left\{\begin{aligned}&C-\Pi\sum\frac{f_1(x,y)}{\chi'y}\log\theta y\\&+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{\theta_1\beta}{\theta_1^{(\nu)}\beta}\sum\frac{f_1(\beta,B)}{\chi'B}\log\theta B\right);\end{aligned}\right. \tag{68}\]
that is, noting that
\[\Pi\sum\frac{f_1(x,y)}{\chi'y}\log\theta y=0,\]
\[\sum\int\frac{f_1(x,y)dx}{\chi'y}=C+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{\theta_1\beta}{\theta_1^{(\nu)}\beta}\sum\frac{f_1(\beta,B)}{\chi'B}\log\theta B\right). \tag{69}\]

Now by (19) we have
\[Rx=\sum\frac{f_1(x,y)}{\chi'y}\frac{r}{\theta y}\delta\theta y,\]
\NFolio{I}{170}from which it follows that if \(\frac{f_1(x,y)}{\chi'y}\) retains a finite value at \(x=\beta_1\), the integral function \(Rx\) has \((x-\beta_1)^{\mu_1}\) as a factor, so
\[k_1=\mu_1\quad\text{and}\quad\nu_1=\mu_1-k_1=0.\]
We see from this that on the right-hand side of the preceding equation a term vanishes whenever its value of \(\beta\) does not make \(\frac{f_1(\beta,B)}{\chi'B}\) infinite. Consequently that side reduces to a constant if \(F_0x\) has no common factor with \(\frac{\chi'y}{f_1(x,y)}\).

\Head{6.}
Let us now return to the general formula (14) and consider the functions \(x_1\), \(x_2\), \(x_3,\ldots x_\mu\). The equation \(Fx=0\) gives these quantities as functions of the independent quantities \(a\), \(a'\), \(a''\), etc.; let
\[x_1=f_1(a,a',a'',\ldots);\quad x_2=f_2(a,a',a'',\ldots);\ldots x_\mu=f_\mu(a,a',a'',\ldots).\]

If now we denote by \(\alpha\) the number of quantities \(a\), \(a'\), \(a'',\ldots\), we can in general solve these equations for \(a\), \(a'\), \(a'',\ldots\) as functions of \(\alpha\) of the quantities \(x_1\), \(x_2\ldots x_\mu\), for example, as functions of \(x_1\), \(x_2,\ldots x_\alpha\). Substituting the values of \(a\), \(a'\), \(a'',\ldots\) thus determined into the expressions for \(x_{\alpha+1}\), \(x_{\alpha+2},\ldots x_\mu\), the latter quantities become functions of \(x_1\), \(x_2,\ldots x_\alpha\), which can then be left indeterminate. So formula (14) becomes
\[v=\left\{\begin{aligned}\psi_1x_1+\psi_2x_2&+\cdots+\psi_\alpha x_\alpha\\&+\psi_{\alpha+1}x_{\alpha+1}+\psi_{\alpha+2}x_{\alpha+2}+\cdots+\psi_\mu x_\mu,\end{aligned}\right. \tag{70}\]
where \(x_1\), \(x_2,\ldots x_\alpha\) are arbitrary quantities, \(x_{\alpha+1}\), \(x_{\alpha+2},\ldots x_\mu\) are algebraic functions of \(x_1\), \(x_2,\ldots x_\alpha\), and \(v\) is an algebraic and logarithmic function of these same quantities.

The quantities \(a\), \(a'\), \(a'',\ldots\) and \(x_{\alpha+1}\), \(x_{\alpha+2},\ldots x_\mu\) are found as follows. Equations (7) give
\[\theta y_1=0,\quad\theta y_2=0,\ldots\theta y_\alpha=0, \tag{71}\]
which are all linear in the quantities \(a\), \(a'\), \(a'',\ldots\). They thus give these quantities as rational functions of \(x_1,y_1\); \(x_2,y_2\); \(x_3,y_3\); \NFolio{I}{171}\(\ldots x_\alpha,y_\alpha\). Now if we substitute these functions for \(a\), \(a'\), \(a'',\ldots\) in the equation \(Fx=0\), the function \(Fx\) becomes divisible by the product \((x-x_1)(x-x_2)\cdots(x-x_\alpha)\); for we have
\[Fx=B(x-x_1)(x-x_2)\cdots(x-x_\alpha)(x-x_{\alpha+1})\cdots(x-x_\mu).\]

Denoting the quotient \(\frac{Fx}{(x-x_1)(x-x_2)\cdots(x-x_\alpha)}\) by \(F^{(1)}x\), the equation
\[F^{(1)}x=0\tag{72}\]
is of degree \(\mu-\alpha\), and its roots are the quantities \(x_{\alpha+1},\ldots x_\mu\). As for the coefficients of this equation, it is easy to see that they are rational functions of the quantities
\[x_1,y_1;\quad x_2,y_2;\ldots x_\alpha,y_\alpha.\]
In this way, then, the \(\mu-\alpha\) quantities \(x_{\alpha+1},\ldots x_\mu\) are determined as functions of \(x_1\), \(x_2,\ldots x_\alpha\) by one and the same equation of the \((\mu-\alpha)\)th degree.

Equations (71) are in general sufficient in number to determine the \(\alpha\) quantities \(a\), \(a'\), \(a'',\ldots\), but there is a case where several of them become identical. This happens when we have at the same time
\[x_1=x_2=\cdots=x_k;\quad y_1=y_2=\cdots=y_k,\]
for then
\[\theta y_1=\theta y_2=\cdots=\theta y_k.\]
Now in this case, by the principles of differential calculus, in place of the \(k\) identical equations
\[\theta y_1=0,\quad\theta y_2=0,\ldots,\quad\theta y_k=0\]
we have the following:
\[\theta y_1=0,\quad\frac{d\theta y_1}{dx_1}=0,\quad\frac{d^2\theta y_1}{dx_1^2}=0,\cdots\frac{d^{k-1}\theta y_1}{dx_1^{k-1}}=0. \tag{73}\]
Together with the equations
\[\theta y_{k+1}=0,\ldots\theta y_\alpha=0,\]
these determine the values of \(a\), \(a',\ldots a^{(\alpha-1)}\).

Formula (70) shows that any sum of the form
\[\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha\]
\NFolio{I}{172}can be expressed by a known function \(v\) and a similar sum of other functions; for it gives
\[\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha=v-(\psi_{\alpha+1}x_{\alpha+1}+\cdots+\psi_\mu x_\mu). \tag{74}\]

\Head{7.}
In this formula the number of functions \(\psi_{\alpha+1}x_{\alpha+1}\), \(\psi_{\alpha+2}x_{\alpha+2},\ldots\psi_\mu x_\mu\) is very remarkable. The smaller it is, the simpler the formula. In what follows we shall look for the least value that this number, which is expressed by \(\mu-\alpha\), can have.

If the function \(F_0x\) reduces to one, all the coefficients in the functions \(q_0\), \(q_1\), \(q_2,\ldots q_{n-1}\) are arbitrary. So in this case we have, noting that by the form of equations (71) one of the coefficients in the functions \(q_0\), \(q_1,\ldots\) can be chosen at will without loss of generality,
\[\alpha=hq_0+hq_1+hq_2+\cdots+hq_{n-1}+n-1.\]

If \(F_0x\) is not equal to one, we need in general \(hF_0x\) distinct conditions for the equation
\[F_0x.Fx=r\]
to be satisfied. But the particular form of the function \(y\) might make the number of conditions needed smaller. So suppose it equals
\[hF_0x-A. \tag{75}\]
The number of indeterminate quantities \(a\), \(a'\), \(a'',\ldots\) then becomes
\[\alpha=hq_0+hq_1+hq_2+\cdots+hq_{n-1}+n-1-hF_0x+A. \tag{76}\]
Now we have
\[hr=hF_0x+hFx=hF_0x+\mu,\]
so
\[\mu=hr-hF_0x, \tag{77}\]
and consequently
\[\mu-\alpha=hr-(hq_0+hq_1+hq_2+\cdots+hq_{n-1})-n+1-A. \tag{78}\]
\NFolio{I}{173}But since by (3) we have
\[r=\theta y'.\theta y''\ldots\theta y^{(n)},\]
it is clear that
\[hr=h\theta y'+h\theta y''+\cdots+h\theta y^{(n)}, \tag{79}\]
so
\[\begin{aligned}\mu-\alpha=h\theta y'&+h\theta y''+\cdots+h\theta y^{(n)}\\&-(hq_0+hq_1+\cdots+hq_{n-1})-n+1-A.\end{aligned} \tag{80}\]
Now since by (2) we have
\[\theta y=q_0+q_1y+q_2y^2+\cdots+q_{n-1}y^{n-1},\]
we necessarily have, for all values of \(m\),
\[h\theta y>h(q_my^m),\]
where the sign \(>\) does not exclude equality.

So, putting
\[y=y',y'',y''',\ldots y^{(n)}\]
and noting that
\[h(q_my^m)=hq_m+mhy,\]
we also have
\[h\theta y'>hq_m+mhy';\quad h\theta y''>hq_m+mhy'',\ldots h\theta y^{(n)}>hq_m+mhy^{(n)}. \tag{81}\]

With this settled, let \(n'\), \(m'\), \(\mu'\), \(k'\); \(n''\), \(m''\), \(\mu''\), \(k''\); etc., denote the same things as above in section (5), and suppose that \(h(q_{\varrho_1}y'^{\varrho_1})\) is the greatest of the \(n'\mu'\) quantities
\[h(q_{n-1}y'^{n-1});\quad h(q_{n-2}y'^{n-2});\ldots h(q_{n-k'}y'^{n-k'}),\]
so that
\[hq_{\varrho_1}+\varrho_1hy'>hq_{n-\beta-1}+(n-\beta-1)hy'. \tag{82}\]

Writing \(fm\) for \(hq_m\) for short, and putting \(\frac{m'}{\mu'}\) in place of \(hy'\), it is clear that this formula gives
\[\begin{gathered}f\varrho_1-f(n-\beta-1)=(n-\beta-1-\varrho_1)\frac{m'}{\mu'}+\varepsilon'_\beta+A'_\beta\\(\text{from}\quad\beta=0,\quad\text{to}\quad\beta=k'-1),\end{gathered} \tag{83}\]
where \(A_\beta'\) is a positive number less than one, and \(\varepsilon'_\beta\) is a positive integer, including zero.

Likewise, let \NFolio{I}{174}\[\left\{\begin{aligned}f\varrho_2-f(n-\beta-1)&=(n-\beta-1-\varrho_2)\frac{m''}{\mu''}+\varepsilon_\beta''+A_\beta''\\&(\text{from}\quad\beta=k',\quad\text{to}\quad\beta=k''-1),\\f\varrho_3-f(n-\beta-1)&=(n-\beta-1-\varrho_3)\frac{m'''}{\mu'''}+\varepsilon_\beta'''+A_\beta'''\\&(\text{from}\quad\beta=k'',\quad\text{to}\quad\beta=k'''-1),\\ \text{etc.},&\\f\varrho_m-f(n-\beta-1)&=(n-\beta-1-\varrho_m)\frac{m^{(m)}}{\mu^{(m)}}+\varepsilon_\beta^{(m)}+A_\beta^{(m)}\\&(\text{from}\quad\beta=k^{(m-1)},\quad\text{to}\quad\beta=k^{(m)}-1),\\ \text{etc.},&\\f\varrho_\varepsilon-f(n-\beta-1)&=(n-\beta-1-\varrho_\varepsilon)\frac{m^{(\varepsilon)}}{\mu^{(\varepsilon)}}+\varepsilon_\beta^{(\varepsilon)}+A_\beta^{(\varepsilon)}\\&(\text{from}\quad\beta=k^{(\varepsilon-1)},\quad\text{to}\quad\beta=n-1),\end{aligned}\right. \tag{84}\]
where \(A_\beta''\), \(A_\beta''',\ldots A_\beta^{(\varepsilon)}\) are positive numbers less than one, and \(\varepsilon_\beta''\), \(\varepsilon_\beta'''\), etc., are positive integers, including zero.

Consider any one of these equations, say the \((m-1)\)th. Giving \(\beta\) the \(k^{(m)}-k^{(m-1)}\) values
\[\beta=k^{(m-1)},\quad k^{(m-1)}+1,\quad k^{(m-1)}+2,\ldots k^{(m)}-1\]
gives \(k^{(m)}-k^{(m-1)}\) similar equations, and adding them gives
\[(k^{(m)}-k^{(m-1)})\left(f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}\right)=\left\{\begin{aligned}&\frac{1}{2}(2n-k^{(m)}-k^{(m-1)}-1)(k^{(m)}-k^{(m-1)})\frac{m^{(m)}}{\mu^{(m)}}\\&+A_0^{(m)}+A_1^{(m)}+\cdots+A_{k^{(m)}-k^{(m-1)}-1}^{(m)}\\&+\varepsilon_0^{(m)}+\varepsilon_1^{(m)}+\cdots+\varepsilon_{k^{(m)}-k^{(m-1)}-1}^{(m)}\\&+f(n-1-k^{(m-1)})+f(n-2-k^{(m-1)})+\cdots\\&\qquad\qquad+f(n-k^{(m)}).\end{aligned}\right.\]
Now
\[k^{(m)}-k^{(m-1)}=n^{(m)}\mu^{(m)},\]
so substituting gives
\[n^{(m)}\mu^{(m)}\left(f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}\right)=\left\{\begin{aligned}\frac{1}{2}(2n&-k^{(m)}-k^{(m-1)}-1)n^{(m)}m^{(m)}\\&+A_0^{(m)}+A_1^{(m)}+\cdots+A_{n^{(m)}\mu^{(m)}-1}^{(m)}\\&+\varepsilon_0^{(m)}+\varepsilon_1^{(m)}+\cdots+\varepsilon_{n^{(m)}\mu^{(m)}-1}^{(m)}\\&+f(n-1-k^{(m-1)})+\cdots+f(n-k^{(m)}).\end{aligned}\right.\]
\NFolio{I}{175}Now, since \(A_\beta^{(m)}\) is the number less than one that, when added to \((n-\beta-1-\varrho_m)\frac{m^{(m)}}{\mu^{(m)}}\), makes this quantity an integer, we readily see that the sequence
\[A_0^{(m)}+A_1^{(m)}+\cdots+A_{n^{(m)}\mu^{(m)}-1}^{(m)},\]
made up of \(n^{(m)}\mu^{(m)}\) terms, contains \(n^{(m)}\) copies of the sequence of numbers
\[\frac{0}{\mu^{(m)}},\quad\frac{1}{\mu^{(m)}},\quad\frac{2}{\mu^{(m)}},\cdots\frac{\mu^{(m)}-1}{\mu^{(m)}};\]
so
\[\begin{aligned}A_0^{(m)}+A_1^{(m)}+\cdots+A_{n^{(m)}\mu^{(m)}-1}^{(m)}&=\frac{n^{(m)}(0+1+\cdots+\mu^{(m)}-1)}{\mu^{(m)}}\\&=\frac{n^{(m)}\mu^{(m)}(\mu^{(m)}-1)}{2\mu^{(m)}}=\frac{1}{2}n^{(m)}(\mu^{(m)}-1).\end{aligned} \tag{85}\]

Substituting this value and putting for short
\[\varepsilon_0^{(m)}+\varepsilon_1^{(m)}+\cdots+\varepsilon_{n^{(m)}\mu^{(m)}-1}^{(m)}=C_m\]
gives
\[n^{(m)}\mu^{(m)}\left(f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}\right)=\left\{\begin{aligned}&\frac{1}{2}(2n-k^{(m)}-k^{(m-1)}-1)n^{(m)}m^{(m)}\\&+\frac{1}{2}n^{(m)}(\mu^{(m)}-1)+C_m\\&+f(n-k^{(m-1)}-1)+\cdots+f(n-k^{(m)}).\end{aligned}\right. \tag{86}\]
Now, denoting \(h\theta y^{(m)}\) by \(\varphi m\), we have
\[\varphi(k^{(m-1)}+1)=\varphi(k^{(m-1)}+2)=\varphi(k^{(m-1)}+3)=\cdots=\varphi(k^{(m)}), \tag{87}\]
since \(hy^{(m)}\) has the same value for all values of \(m\) from \(k^{(m-1)}+1\) to \(k^{(m)}\). So inequalities (81) give
\[\begin{aligned}\varphi(k^{(m-1)}+1)&+\varphi(k^{(m-1)}+2)+\varphi(k^{(m-1)}+3)+\cdots+\varphi(k^{(m)})\\&>\left(f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}\right)(k^{(m)}-k^{(m-1)})>n^{(m)}\mu^{(m)}\left(f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}\right).\end{aligned}\]
Hence by the preceding equation we have
\[\begin{aligned}\varphi(k^{(m-1)}&+1)+\varphi(k^{(m-1)}+2)+\varphi(k^{(m-1)}+3)+\cdots+\varphi(k^{(m)})\\&>\left\{\begin{aligned}&\frac{1}{2}n^{(m)}m^{(m)}(2n-k^{(m)}-k^{(m-1)}-1)+\frac{1}{2}n^{(m)}(\mu^{(m)}-1)+C_m\\&+f(n-k^{(m-1)}-1)+f(n-k^{(m-1)}-2)+\cdots+f(n-k^{(m)}).\end{aligned}\right.\end{aligned}\]
Putting \(m=1,2,3,\ldots\) successively in this formula and then adding the resulting equations gives \NFolio{I}{176}\[\begin{aligned}\varphi(1)&+\varphi(2)+\varphi(3)+\cdots+\varphi(n)\\&>\left\{\begin{aligned}&f(n-1)+f(n-2)+f(n-3)+\cdots+f(1)+f(0)\\&+\frac{1}{2}n'm'(2n-k'-1)+\frac{1}{2}n'(\mu'-1)+C_1\\&+\frac{1}{2}n''m''(2n-k''-k'-1)+\frac{1}{2}n''(\mu''-1)+C_2\\&+\frac{1}{2}n'''m'''(2n-k'''-k''-1)+\frac{1}{2}n'''(\mu'''-1)+C_3\\&+\Dots\\&+\frac{1}{2}n^{(\varepsilon)}m^{(\varepsilon)}(2n-k^{(\varepsilon)}-k^{(\varepsilon-1)}-1)+\frac{1}{2}n^{(\varepsilon)}(\mu^{(\varepsilon)}-1)+C_\varepsilon.\end{aligned}\right.\end{aligned}\]

Substituting the values of the quantities \(k'\), \(k''\), \(k''',\ldots\), namely,
\[k'=n'\mu';\quad k''=n'\mu'+n''\mu'';\quad k'''=n'\mu'+n''\mu''+n'''\mu''',\quad\text{etc.},\]
and using for \(n\) its value (55),
\[n=n'\mu'+n''\mu''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)},\]
we get
\[\begin{aligned}h\theta y'+h\theta y''&+h\theta y'''+\cdots+h\theta y^{(n)}-(hq_0+hq_1+hq_2+\cdots+hq_{n-1})\\&>\gamma'+C_1+C_2+\cdots+C_\varepsilon,\end{aligned}\]
where for short we have put
\[\gamma'=\left\{\begin{aligned}&n'm'\left(\frac{n'\mu'-1}{2}+n''\mu''+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right)+n'\frac{\mu'-1}{2}\\&+n''m''\left(\frac{n''\mu''-1}{2}+n'''\mu'''+n''''\mu''''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right)+n''\frac{\mu''-1}{2}\\&+\Dots\\&+n^{(\varepsilon-1)}m^{(\varepsilon-1)}\left(\frac{n^{(\varepsilon-1)}\mu^{(\varepsilon-1)}-1}{2}+n^{(\varepsilon)}\mu^{(\varepsilon)}\right)+n^{(\varepsilon-1)}\left(\frac{\mu^{(\varepsilon-1)}-1}{2}\right)\\&+n^{(\varepsilon)}m^{(\varepsilon)}\frac{n^{(\varepsilon)}\mu^{(\varepsilon)}-1}{2}+n^{(\varepsilon)}\frac{\mu^{(\varepsilon)}-1}{2}.\end{aligned}\right. \tag{88}\]
Combining this formula with equation (80), we deduce
\[\mu-\alpha>\gamma'-n+1-A+C_1+C_2+\cdots+C_\varepsilon. \tag{89}\]

Now I note that the number \(\gamma'-n+1\) is precisely the one we denoted earlier by \(\gamma\), equation (62), so
\[\mu-\alpha>\gamma-A+C_1+C_2+\cdots+C_\varepsilon. \tag{90}\]

This formula shows us that \(\mu-\alpha\) cannot be less than \(\gamma-A\). Now I say that it can be exactly equal to this number.

For this is what happens when \NFolio{I}{177}\[\left\{\begin{gathered}\varphi k^{(m)}=f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}},\\ \text{and}\quad C_1+C_2+C_3+\cdots+C_\varepsilon=0.\end{gathered}\right. \tag{91}\]
Now we can prove as follows that these equations can hold.

Recalling the value of \(C_m\), it is clear that equation (91) implies
\[\varepsilon_\beta^{(m)}=0\quad(\text{from}\quad\beta=k^{(m-1)},\quad\text{to}\quad\beta=k^{(m)}-1);\]
so by equations (83) and (84),
\[\begin{gathered}f(n-\beta-1)=f\varrho_m-(n-\beta-1-\varrho_m)\frac{m^{(m)}}{\mu^{(m)}}-A_\beta^{(m)},\\(\text{from}\quad\beta=k^{(m-1)},\quad\text{to}\quad\beta=k^{(m)}-1).\end{gathered} \tag{92}\]

We now have to find the value of \(f\varrho_m\).

Now equation (91) gives
\[f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}>f\varrho_\alpha+\varrho_\alpha\frac{m^{(m)}}{\mu^{(m)}}\tag{93}\]
for all values of \(m\) and \(\alpha\).

From this, denoting for short
\[\frac{m^{(\alpha)}}{\mu^{(\alpha)}}\quad\text{by}\quad\sigma_\alpha, \tag{94}\]
we get
\[f\varrho_m-f\varrho_\alpha>(\varrho_\alpha-\varrho_m)\sigma_m. \tag{95}\]

Putting \(m=\alpha-1\), and then changing \(\alpha\) to \(m\), and \(\alpha\) to \(m-1\) as well, gives the two formulas
\[\left\{\begin{aligned}f\varrho_m-f\varrho_{m-1}&<(\varrho_{m-1}-\varrho_m)\sigma_{m-1},\\f\varrho_m-f\varrho_{m-1}&>(\varrho_{m-1}-\varrho_m)\sigma_m.\end{aligned}\right. \tag{96}\]
From this we see that the difference between the greatest and the least value of \(f\varrho_m-f\varrho_{m-1}\) cannot exceed \((\varrho_{m-1}-\varrho_m)(\sigma_{m-1}-\sigma_m)\). Consequently we must have
\[f\varrho_m-f\varrho_{m-1}=(\varrho_{m-1}-\varrho_m)\sigma_m+\theta_{m-1}(\varrho_{m-1}-\varrho_m)(\sigma_{m-1}-\sigma_m),\]
where \(\theta_{m-1}\) is a positive quantity that cannot exceed one.

This equation can be written as follows:
\[f\varrho_m-f\varrho_{m-1}=(\varrho_{m-1}-\varrho_m)[\theta_{m-1}\sigma_{m-1}+(1-\theta_{m-1})\sigma_m]. \tag{97}\]

\NFolio{I}{178}From this we readily get
\[f\varrho_m=\left\{\begin{aligned}&f\varrho_1+(\varrho_1-\varrho_2)[\theta_1\sigma_1+(1-\theta_1)\sigma_2]\\&+(\varrho_2-\varrho_3)[\theta_2\sigma_2+(1-\theta_2)\sigma_3]+\cdots\\&\cdots+(\varrho_{m-1}-\varrho_m)[\theta_{m-1}\sigma_{m-1}+(1-\theta_{m-1})\sigma_m].\end{aligned}\right. \tag{98}\]

If \(f\varrho_m\) has this value, it is not hard to see that the condition
\[f\varrho_m-f\varrho_\alpha>(\varrho_\alpha-\varrho_m)\sigma_m\]
is satisfied for every value of \(\alpha\) and \(m\), whatever the value of \(f\varrho_1\) and those of the quantities \(\theta_1\), \(\theta_2,\cdots\theta_{m-1}\), provided they do not exceed one.

Knowing the value of \(f\varrho_m\) in this way, we get that of \(f(n-\beta-1)\) from equation (92).

Having determined in this way the values of all the quantities \(f(0)\), \(f(1)\), \(f(2),\ldots f(n-1)\), let us now see whether they really satisfy equation (91),
\[\varphi k^{(m)}=f\varrho_m+\varrho_m\frac{m^{(m)}}{\mu^{(m)}}=f\varrho_m+\varrho_m\sigma_m.\]
For this equation to hold, it is necessary and sufficient that equation
\[f\varrho_m+\varrho_m\sigma_m>f\alpha+\alpha\sigma_m\tag{99}\]
be satisfied for all values of \(\alpha\) and \(m\). So we must have
\[P_m^{(\delta)}=f\varrho_m-f\alpha_\delta+(\varrho_m-\alpha_\delta)\sigma_m>0. \tag{100}\]
Let \(\alpha_\delta=n-\beta-1\), where \(\beta\) has any value between \(k^{(\delta-1)}\) and \(k^{(\delta)}-1\), inclusive. Equation (92) gives
\[f\alpha_\delta=f\varrho_\delta-(\alpha_\delta-\varrho_\delta)\sigma_\delta-A_\beta^{(\delta)},\]
and consequently
\[P_m^{(\delta)}=f\varrho_m-f\varrho_\delta+(\varrho_m-\alpha_\delta)\sigma_m+(\alpha_\delta-\varrho_\delta)\sigma_\delta+A_\beta^{(\delta)}. \tag{101}\]
Putting \(m+1\) in place of \(m\) gives
\[P_{m+1}^{(\delta)}-P_m^{(\delta)}=f\varrho_{m+1}-f\varrho_m+\varrho_{m+1}\sigma_{m+1}-\varrho_m\sigma_m+\alpha_\delta(\sigma_m-\sigma_{m+1}).\]

By equation (97) we have
\[f\varrho_{m+1}-f\varrho_m=(\varrho_m-\varrho_{m+1})[\theta_m\sigma_m+(1-\theta_m)\sigma_{m+1}],\]
so substituting and simplifying gives
\[P_{m+1}^{(\delta)}-P_m^{(\delta)}=\left(\alpha_\delta-[\varrho_m(1-\theta_m)+\varrho_{m+1}\theta_m]\right)(\sigma_m-\sigma_{m+1}). \tag{102}\]
\NFolio{I}{179}Now, noting that \(\alpha_\delta\) is between \(n-1-k^{(\delta-1)}\) and \(n-k^{(\delta)}\), and that \(\varrho_m(1-\theta_m)+\varrho_{m+1}\theta_m\) is between \(\varrho_m\) and \(\varrho_{m+1}\), that is, between \(n-k^{(m-1)}-1\) and \(n-k^{(m+1)}\), it is clear that the right-hand side of this equation is always positive if \(m\geqq\delta+1\), and always negative if \(m\leqq\delta-2\).

It follows: 1. that \(P_{m+1+\delta}>0\) if \(P_{\delta+1}>0\); 2. that \(P_{\delta-1-m}>0\) if \(P_{\delta-1}>0\). So for \(P_m^{(\delta)}\) to be positive for all values of \(m\), it is enough that it be positive for \(m=\delta+1\), \(\delta\), \(\delta-1\).

Now, putting \(m=\delta\), \(m=\delta-1\) in equation (102) gives
\[\begin{aligned} P_{\delta+1}^{(\delta)}-P_\delta^{(\delta)}&=\left(\alpha_\delta-[\varrho_\delta(1-\theta_\delta)+\varrho_{\delta+1}\theta_\delta]\right)(\sigma_\delta-\sigma_{\delta+1}),\\ P_\delta^{(\delta)}-P_{\delta-1}^{(\delta)}&=\left(\alpha_\delta-[\varrho_{\delta-1}(1-\theta_{\delta-1})+\varrho_\delta\theta_{\delta-1}]\right)(\sigma_{\delta-1}-\sigma_\delta). \end{aligned}\]
But equation (101) gives, for \(m=\delta\),
\[P_\delta^{(\delta)}=A_\beta^{(\delta)},\]
so \(P_\delta^{(\delta)}\) is always positive. Substituting this value, and putting \(\delta+1\) in place of \(\delta\) in the last of the two preceding equations, gives
\[\begin{aligned} P_{\delta+1}^{(\delta)}&=[\alpha_\delta-\varrho_\delta+\theta_\delta(\varrho_\delta-\varrho_{\delta+1})](\sigma_\delta-\sigma_{\delta+1})+A_\beta^{(\delta)},\\ P_\delta^{(\delta+1)}&=[\varrho_\delta-\alpha_{\delta+1}-\theta_\delta(\varrho_\delta-\varrho_{\delta+1})](\sigma_\delta-\sigma_{\delta+1})+A_\beta^{(\delta+1)}. \end{aligned}\]
From these equations, noting that the values of \(P_{\delta+1}^{(\delta)}\) and \(P_\delta^{(\delta+1)}\) must be positive, we get
\[\left\{\begin{aligned} \theta_\delta&>\frac{\varrho_\delta-\alpha_\delta}{\varrho_\delta-\varrho_{\delta+1}}-\frac{A_\beta^{(\delta)}}{(\varrho_\delta-\varrho_{\delta+1})(\sigma_\delta-\sigma_{\delta+1})}=B_\delta,\\ \theta_\delta&<\frac{\varrho_\delta-\alpha_{\delta+1}}{\varrho_\delta-\varrho_{\delta+1}}+\frac{A_\beta^{(\delta+1)}}{(\varrho_\delta-\varrho_{\delta+1})(\sigma_\delta-\sigma_{\delta+1})}=C_\delta. \end{aligned}\right.\tag{103}\]
Now \(\theta_\delta\) is between \(0\) and \(1\); consequently \(B_\delta\) must not exceed one, and \(C_\delta\) must be positive. Now this always happens. For we find
\[1-B_\delta=\frac{\alpha_\delta-\varrho_{\delta+1}}{\varrho_\delta-\varrho_{\delta+1}}+\frac{A_\beta^{(\delta)}}{(\varrho_\delta-\varrho_{\delta+1})(\sigma_\delta-\sigma_{\delta+1})};\]
so \(1-B_\delta\) is always positive, since \(\alpha_\delta>\varrho_{\delta+1}\). Consequently \(B_\delta\) cannot exceed one. Likewise, \(\varrho_\delta>\alpha_{\delta+1}\), so \(C_\delta\) is always positive.

Thus the condition
\[P_m^{(\delta)}>0\]
\NFolio{I}{180}is satisfied for every value of \(\delta\) and \(m\), which gives the equation
\[\varphi k^{(\delta)}=f\varrho_\delta+\varrho_\delta\frac{m^{(\delta)}}{\mu^{(\delta)}}.\]
As we have just said, we therefore have
\[\mu-\alpha=\gamma-A,\tag{104}\]
which is the least value that \(\mu-\alpha\) can have.

If we suppose that all the coefficients in the functions \(q_0\), \(q_1\), \(\ldots q_{n-1}\) are indeterminate quantities, then \(F_0x=1\), and hence \(A=0\); so in this case
\[\mu-\alpha=\gamma.\tag{105}\]
This is what holds in general, for only for functions of a particular form does the number \(A\) have a value greater than zero.

Up to now we have supposed that all the coefficients in \(q_0\), \(q_1\), \(\ldots q_{n-1}\) were undetermined, except those determined by the condition that \(r\) have the function \(F_0x\) as a divisor. In this case we always have, as we supposed above in (87),
\[\varphi(k^{(m-1)}+1)=\varphi(k^{(m-1)}+2)=\cdots=\varphi(k^{(m)})=f\varrho_m+\varrho_m\sigma_m,\]
and hence
\[hr=\left\{\begin{aligned} &n'\mu'(f\varrho_1+\varrho_1\sigma_1)+n''\mu''(f\varrho_2+\varrho_2\sigma_2)+\cdots\\ &\qquad\qquad+n^{(\varepsilon)}\mu^{(\varepsilon)}(f\varrho_\varepsilon+\varrho_\varepsilon\sigma_\varepsilon). \end{aligned}\right.\tag{106}\]
This is the value of \(hr\) in general. Suppose now that the quantities \(a\), \(a'\), \(a''\), \(\ldots\) are not all indeterminate, but that some of them are determined by the condition that the value of \(hr\) be \(A'\) units less than the preceding value. In general this condition determines \(A'\) of the quantities \(a\), \(a'\), \(a''\), \(\ldots\), and then \(\mu-\alpha\) does not change its value. But it is possible that for functions of a particular form the condition in question implies a smaller number of distinct equations among \(a\), \(a'\), \(a''\), \(\ldots\). Let this number then be \(A'-B\). The value of \(\mu-\alpha\) becomes
\[(\mu-A')-[\alpha-(A'-B)]-A,\]
that is,
\[\mu-\alpha=\gamma-A-B.\tag{107}\]

\NFolio{I}{181}\Head{8.}
To give an example of how the preceding theory applies, suppose \(n=13\), so that \(y\) is determined by the equation
\[0=\left\{\begin{aligned} &p_0+p_1y+p_2y^2+p_3y^3+p_4y^4+p_5y^5+p_6y^6+p_7y^7\\ &\quad+p_8y^8+p_9y^9+p_{10}y^{10}+p_{11}y^{11}+p_{12}y^{12}+y^{13}, \end{aligned}\right.\]
and
\[\theta y=q_0+q_1y+q_2y^2+\cdots+q_{12}y^{12}.\]

Suppose that the degrees of the integral functions
\[p_0, p_1, p_2, p_3, p_4, p_5, p_6, p_7, p_8, p_9, p_{10}, p_{11}, p_{12}\]
are, in order,
\[2, 3, 2, 3, 4, 5, 3, 4, 2, 3, 4, 1, 1.\]
First we have to find the values of \(hy'\), \(hy''\), \(\ldots hy^{(13)}\). Now for this we need only put
\[y=Ax^m\]
in the given equation and then determine \(A\) and \(m\) so that the equation is satisfied at \(x=\infty\).

We get the equation
\[0=\left\{\begin{aligned} &A^{13}x^{13m}+B_{12}A^{12}x^{12m+1}+B_{11}A^{11}x^{11m+1}+B_{10}A^{10}x^{10m+4}\\ &\qquad\qquad+\cdots+B_2A^2x^{2m+2}+B_1Ax^{m+3}+B_0x^2. \end{aligned}\right.\]

To satisfy it, a certain number of the exponents must be equal and at the same time greater than the others, and the sum of the corresponding terms must be zero.

Now we find that on putting

1. \(13m=10m+4\), which gives \(m=\frac{4}{3}\), the two exponents \(13m\), \(10m+4\) are the greatest;

2. \(10m+4=5m+5\), which gives \(m=\frac{1}{5}\), the greatest are \(10m+4\), \(5m+5\);

3. \(5m+5=m+3\), which gives \(m=-\frac{1}{2}\), the greatest are \(5m+5\), \(m+3\);

4. \(m+3=2\), which gives \(m=-1\), the greatest are \(m+3\), \(2\). So we have
\[y=Ax^{\frac{4}{3}},\quad A^{13}+B_{10}A^{10}=0,\]
\NFolio{I}{182}and hence
\[A=-\sqrt[3]{B_{10}}\quad\text{and}\quad hy'=hy''=hy'''=\frac{m'}{\mu'}=\frac{4}{3},\quad n'=1;\]
\[y=Ax^{\frac{1}{5}},\quad B_{10}A^{10}+B_5A^5=0,\]
and hence
\[A=-\sqrt[5]{\frac{B_5}{B_{10}}}\quad\text{and}\quad hy^{(4)}=hy^{(5)}=hy^{(6)}=hy^{(7)}=hy^{(8)}=\frac{m''}{\mu''}=\frac{1}{5},\quad n''=1;\]
\[y=Ax^{-\frac{1}{2}},\quad B_5A^5+B_1A=0,\]
and hence
\[A=\sqrt[4]{-\frac{B_1}{B_5}}\quad\text{and}\quad hy^{(9)}=hy^{(10)}=hy^{(11)}=hy^{(12)}=\frac{m'''}{\mu'''}=\frac{-1}{2},\quad n'''=2;\]
\[y=Ax^{-1},\quad B_1A+B_0=0,\]
and hence
\[A=-\frac{B_0}{B_1}\quad\text{and}\quad hy^{(13)}=\frac{m''''}{\mu''''}=-1,\quad n''''=1.\]

Having thus found the values of the numbers \(m'\), \(\mu'\), \(n'\), \(m''\), \(\mu''\), \(n''\), \(m'''\), \(\mu'''\), \(n'''\), \(m''''\), \(\mu''''\), \(n''''\), we have
\[\begin{gathered} k'=n'\mu'=3,\quad k''=n'\mu'+n''\mu''=8,\quad k'''=n'\mu'+n''\mu''+n'''\mu'''=12,\\ k''''=n'\mu'+n''\mu''+n'''\mu'''+n''''\mu''''=13=n. \end{gathered}\]
Now the number \(\varrho_1\) must lie between \(n-1\) and \(n-k'\), \(\varrho_2\) between \(n-k'-1\) and \(n-k''\), etc.; so we find the following values for these quantities:
\[\varrho_1=12, 11, 10,\quad \varrho_2=9, 8, 7, 6, 5,\quad \varrho_3=4, 3, 2, 1,\quad \varrho_4=0.\]
Knowing \(\varrho_1\), \(\varrho_2\), \(\varrho_3\), \(\varrho_4\), we get \(A_\beta'\), \(A_\beta''\), \(A_\beta'''\), \(A_\beta''''\) from equation (92); then \(\theta_1\), \(\theta_2\), \(\theta_3\) from equations (103); \(f\varrho_2\), \(f\varrho_3\), \(f\varrho_4\) from equation (98); and finally \(f(0)\), \(f(1)\), \(f(2)\), \(\ldots f(12)\) from equation (92).

By equation (88) and the relation \(\gamma=\gamma'-n+1\), the value of \(\gamma\), which is always the same, becomes
\[\gamma=\left\{\begin{aligned} &1.4.\left(\frac{3-1}{2}+5+4+1\right)+1.\frac{3-1}{2}\\ &+1.1.\left(\frac{5-1}{2}+4+1\right)+1.\frac{5-1}{2}\\ &+2.(-1).\left(\frac{4-1}{2}+1\right)+2.\frac{2-1}{2}\\ &+1.(-1).\left(\frac{1-1}{2}\right)+1.\frac{1-1}{2}-13+1, \end{aligned}\right.\]
\NFolio{I}{183}that is, on simplifying,
\[\gamma=38.\]
To determine the values of \(\alpha\) and \(\mu\) numerically, suppose, for example,
\[\varrho_1=11,\quad \varrho_2=6,\quad \varrho_3=4,\quad \varrho_4=0.\]
Then equation (92) gives the following:
\[\begin{aligned} f(12)&=f(11)-\frac{4}{3}-A_0',&\quad\text{so}\quad A_0'&=\frac{2}{3},&\quad f(12)&=f(11)-2\\ f(10)&=f(11)+\frac{4}{3}-A_2',&\quad\text{so}\quad A_2'&=\frac{1}{3},&\quad f(10)&=f(11)+1\\ f(9)&=f(6)-\frac{3}{5}-A_3'',&\quad\text{so}\quad A_3''&=\frac{2}{5},&\quad f(9)&=f(6)-1\\ f(8)&=f(6)-\frac{2}{5}-A_4'',&\quad\text{so}\quad A_4''&=\frac{3}{5},&\quad f(8)&=f(6)-1\\ f(7)&=f(6)-\frac{1}{5}-A_5'',&\quad\text{so}\quad A_5''&=\frac{4}{5},&\quad f(7)&=f(6)-1\\ f(5)&=f(6)+\frac{1}{5}-A_7'',&\quad\text{so}\quad A_7''&=\frac{1}{5},&\quad f(5)&=f(6)\\ f(3)&=f(4)-\frac{1}{2}-A_9''',&\quad\text{so}\quad A_9'''&=\frac{1}{2},&\quad f(3)&=f(4)-1\\ f(2)&=f(4)-1-A_{10}''',&\quad\text{so}\quad A_{10}'''&=0,&\quad f(2)&=f(4)-1\\ f(1)&=f(4)-\frac{3}{2}-A_{11}''',&\quad\text{so}\quad A_{11}'''&=\frac{1}{2},&\quad f(1)&=f(4)-2. \end{aligned}\]

To find \(f(0)\), \(f(4)\), \(f(6)\), \(f(11)\) now, we have to look for the limits of \(\theta_1\), \(\theta_2\), \(\theta_3\).

Now equations (103), which determine these limits, give
\[\begin{aligned} \theta_1&>\frac{11-\alpha_1}{5}-\frac{3A_\beta'}{17},\quad\text{which gives}\quad \theta_1>-\frac{1}{5}-\frac{2}{17},\quad 0,\quad \frac{1}{5}-\frac{1}{17};\\ \theta_1&<\frac{11-\alpha_2}{5}+\frac{3A_\beta''}{17},\quad\text{which gives}\quad \theta_1<\frac{2}{5}+\frac{6}{5.17},\quad \frac{3}{5}+\frac{9}{5.17},\\ &\qquad\qquad\frac{4}{5}+\frac{12}{5.17},\quad 1,\quad \frac{6}{5}+\frac{3}{5.17}. \end{aligned}\]
It follows that
\[\theta_1>\frac{12}{85},\quad \theta_1<\frac{8}{17}.\]
In the same way we find
\[\theta_2>\frac{5}{14},\quad \theta_2<1,\quad \theta_3>\frac{1}{2},\quad \theta_3<1.\]
Now equation (97) gives
\[\begin{aligned} f\varrho_m-f\varrho_{m-1}&>(\varrho_{m-1}-\varrho_m)[\theta''_{m-1}\sigma_{m-1}+(1-\theta''_{m-1})\sigma_m],\\ f\varrho_m-f\varrho_{m-1}&<(\varrho_{m-1}-\varrho_m)[\theta'_{m-1}\sigma_{m-1}+(1-\theta'_{m-1})\sigma_m], \end{aligned}\]
\NFolio{I}{184}where \(\theta''_{m-1}\) is the least and \(\theta'_{m-1}\) the greatest value of \(\theta_{m-1}\); so, putting
\[m=2, 3, 4,\]
we find
\[\begin{aligned} f(6)-f(11)&>5.\left[\frac{12}{85}.\frac{4}{3}+\left(1-\frac{12}{85}\right).\frac{1}{5}\right]\quad\left(=1+\frac{68}{85}\right)\\ f(6)-f(11)&<5.\left[\frac{8}{17}.\frac{4}{3}+\left(1-\frac{8}{17}\right).\frac{1}{5}\right]\quad\left(=3+\frac{2}{3}\right)\\ f(4)-f(6)&>2.\left[\frac{5}{14}.\frac{1}{5}-\left(1-\frac{5}{14}\right).\frac{1}{2}\right]\quad\left(=-\frac{1}{2}\right)\\ f(4)-f(6)&<2.\left[1.\frac{1}{5}-(1-1).\frac{1}{2}\right]\quad\left(=\frac{2}{5}\right)\\ f(0)-f(4)&>4.\left[\frac{1}{2}.\left(-\frac{1}{2}\right)+\left(1-\frac{1}{2}\right).(-1)\right]\quad(=-3)\\ f(0)-f(4)&<4.\left[1.\left(-\frac{1}{2}\right)+(1-1).(-1)\right]\quad(=-2). \end{aligned}\]
Thus we get for \(f(6)-f(11)\), \(f(4)-f(6)\), \(f(0)-f(4)\) the following values:
\[f(6)-f(11)=2, 3,\quad f(4)-f(6)=0,\quad f(0)-f(4)=-3, -2,\]
which gives
\[\begin{aligned} f(6)&=f(11)+2, f(11)+3,\quad f(4)=f(11)+2, f(11)+3;\\ f(0)&=f(11)-1, f(11), f(11)+1;\\ f(12)&=f(11)-2;\quad f(10)=f(11)+1;\quad f(9)=f(11)+1, f(11)+2;\\ f(8)&=f(11)+1, f(11)+2;\quad f(7)=f(11)+1, f(11)+2;\\ f(5)&=f(11)+2, f(11)+3;\quad f(3)=f(11)+1, f(11)+2;\\ f(2)&=f(11)+1, f(11)+2;\quad f(1)=f(11), f(11)+1. \end{aligned}\]
Expressing all these quantities in terms of \(f(12)\), we see that the functions \(q_{12}\), \(q_{11}\), \(q_{10}\), \(\ldots q_0\) are of the following degrees, in order:
\[\begin{gathered} \overset{(12)}{\theta},\quad \overset{(11)}{\theta+2},\quad \overset{(10)}{\theta+3},\quad \overset{(9)}{[\theta+3, \theta+4]},\quad \overset{(8)}{[\theta+3, \theta+4]},\quad \overset{(7)}{[\theta+3, \theta+4]},\\ \overset{(6)}{[\theta+4, \theta+5]},\quad \overset{(5)}{[\theta+4, \theta+5]},\quad \overset{(4)}{[\theta+4, \theta+5]},\quad \overset{(3)}{[\theta+3, \theta+4]},\\ \overset{(2)}{[\theta+3, \theta+4]},\quad \overset{(1)}{[\theta+2, \theta+3]},\quad \overset{(0)}{\left[\begin{array}{l}\theta+1, \theta+2\\ \theta+2, \theta+3\end{array}\right]}, \end{gathered}\]
where \(\theta\) is the degree of the function \(q_{12}\).

It follows that
\[\begin{aligned} \alpha=f(0)+f(1)+\cdots+f(12)+12=13\theta+47, 13\theta+48,&\\ 13\theta+57, 13\theta+58,&,\end{aligned}\]
\NFolio{I}{185}and
\[\begin{aligned} \mu&=n'\mu'\left(f\varrho_1+\varrho_1\frac{m'}{\mu'}\right)+n''\mu''\left(f\varrho_2+\varrho_2\frac{m''}{\mu''}\right)\\ &\qquad+n'''\mu'''\left(f\varrho_3+\varrho_3\frac{m'''}{\mu'''}\right)+n''''\mu''''\left(f\varrho_4+\varrho_4\frac{m''''}{\mu''''}\right)\\ &=3\left(f(11)+11.\frac{4}{3}\right)+5.\left(f(6)+6.\frac{1}{5}\right)+4\left(f(4)-4.\frac{1}{2}\right)+1.(f(0)-0), \end{aligned}\]
that is,
\[\mu=13\theta+85,\quad 13\theta+86,\quad 13\theta+95,\quad 13\theta+96.\]

The value of \(\mu-\alpha\) thus becomes
\[\mu-\alpha=38,\]
as we found above for the value of \(\gamma\).

\Head{9.}
By equations (92) and (98), established above, we get the values of all the quantities \(f(0)\), \(f(1)\), \(f(2)\ldots f(n-1)\) expressed in the following form:
\[fm=f\varrho_1+M_m,\tag{108}\]
where \(M_m\) is independent of \(f\varrho_1\). This last quantity is quite arbitrary. So the number of coefficients in \(q_0\), \(q_1\), \(q_2\ldots q_{n-1}\) equals
\[nf\varrho_1+M_0+M_1+M_2+\cdots+M_{n-1};\tag{109}\]
but \(\alpha\), or the number of indeterminate quantities \(a\), \(a'\), \(a''\ldots\), equals the number of coefficients just mentioned, less a certain number. So we have
\[\alpha=nf\varrho_1+M,\tag{110}\]
where \(M\) is independent of \(f\varrho_1\).

It follows that we can take \(\alpha\) as large as we please, while the number \(\mu-\alpha\) stays the same.

Equation (74) thus enables us to express a sum of any number of given functions of the form \(\psi x\) by a sum of a definite number of functions. We can always take the latter number equal to \(\gamma\), which in general is its least value.

From formula (74) we can deduce another, more general still, of which it is a particular case.

\NFolio{I}{186}For let
\[\begin{aligned} &\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha=v-(\psi_{\alpha+1}x_{\alpha+1}+\psi_{\alpha+2}x_{\alpha+2}+\cdots+\psi_\mu x_\mu),\\ &\psi_1'x_1'+\psi_2'x_2'+\cdots+\psi'_{\alpha'}x'_{\alpha'}=\\ &\qquad\qquad v'-(\psi'_{\alpha'+1}x'_{\alpha'+1}+\psi'_{\alpha'+2}x'_{\alpha'+2}+\cdots+\psi'_{\mu'}x'_{\mu'}), \end{aligned}\tag{111}\]
where \(\psi_1'\), \(\psi_2'\), \(\ldots\) are functions similar to \(\psi_1\), \(\psi_2\), \(\ldots\).

Suppose, as we may, that
\[x'_{\alpha'}=x_\mu,\quad x'_{\alpha'-1}=x_{\mu-1},\quad x'_{\alpha'-2}=x_{\mu-2},\quad \ldots x'_{\alpha'-\mu+\alpha+1}=x_{\alpha+1},\]
and
\[\psi'_{\alpha'}x'_{\alpha'}=\psi_\mu x_\mu,\quad \psi'_{\alpha'-1}x'_{\alpha'-1}=\psi_{\mu-1}x_{\mu-1},\quad \ldots \psi'_{\alpha'-\mu+\alpha+1}x'_{\alpha'-\mu+\alpha+1}=\psi_{\alpha+1}x_{\alpha+1}.\]
The preceding equations give
\[\begin{aligned} &\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha-\psi_1'x_1'-\psi_2'x_2'-\cdots-\psi'_{\alpha'-\mu+\alpha}x'_{\alpha'-\mu+\alpha}\\ &\qquad\qquad=v-v'+\psi'_{\alpha'+1}x'_{\alpha'+1}+\cdots+\psi'_{\mu'}x'_{\mu'}. \end{aligned}\]
So on putting \(V\) in place of \(v-v'\), \(\alpha'\) in place of \(\alpha'-\mu+\alpha\),
\[\begin{gathered} \psi_1'',\quad \psi_2'',\quad \ldots \psi_k''\quad\text{in place of}\quad \psi'_{\alpha'+1},\quad \psi'_{\alpha'+2},\quad \ldots \psi'_{\mu'},\\ x_1'',\quad x_2'',\quad \ldots x_k''\quad\text{in place of}\quad x'_{\alpha'+1},\quad x'_{\alpha'+2},\quad \ldots x'_{\mu'}, \end{gathered}\]
and finally \(k\) in place of \(\mu'-\alpha'\), we get
\[\begin{aligned} &\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha-\psi_1'x_1'-\psi_2'x_2'-\cdots-\psi'_{\alpha'}x'_{\alpha'}\\ &\qquad\qquad=V+\psi_1''x_1''+\psi_2''x_2''+\psi_3''x_3''+\cdots+\psi_k''x_k''. \end{aligned}\tag{112}\]

The number \(k\), which equals \(\mu'-\alpha'\), is independent of \(\alpha\) and \(\alpha'\), which are arbitrary numbers.

If we suppose
\[x_1''=c_1,\quad x_2''=c_2,\quad \ldots x_k''=c_k,\tag{113}\]
where \(c_1\), \(c_2\), \(\ldots c_k\) are constants, then formula (112) becomes
\[\psi_1x_1+\psi_2x_2+\cdots+\psi_\alpha x_\alpha-\psi_1'x_1'-\psi_2'x_2'-\cdots-\psi'_{\alpha'}x'_{\alpha'}=C+V,\tag{114}\]
where \(k\) of the quantities \(x_1\), \(x_2\), \(\ldots x_\alpha\), \(x_1'\), \(x_2'\), \(\ldots x'_{\alpha'}\) are functions of the others by equations (113). It is clear that we can take \(c_1\), \(c_2\), \(\ldots c_k\) so that \(C\) becomes zero.

Suppose now that in the preceding formula we have \NFolio{I}{187}\[\left\{\begin{aligned} &x_1=x_2=x_3=\cdots=x_{\varepsilon_1}=z_1\\ &x_{\varepsilon_1+1}=x_{\varepsilon_1+2}=x_{\varepsilon_1+3}=\cdots=x_{\varepsilon_1+\varepsilon_2}=z_2,\\ &x_{\varepsilon_1+\varepsilon_2+1}=x_{\varepsilon_1+\varepsilon_2+2}=\cdots=x_{\varepsilon_1+\varepsilon_2+\varepsilon_3}=z_3,\\ &\Dots\\ &x_{\alpha-\varepsilon_m+1}=x_{\alpha-\varepsilon_m+2}=\cdots=x_\alpha=z_m,\\ &\psi_1=\psi_2=\cdots=\psi_{\varepsilon_1}=\pi_1,\\ &\psi_{\varepsilon_1+1}=\psi_{\varepsilon_1+2}=\cdots=\psi_{\varepsilon_1+\varepsilon_2}=\pi_2,\\ &\psi_{\varepsilon_1+\varepsilon_2+1}=\psi_{\varepsilon_1+\varepsilon_2+2}=\cdots=\psi_{\varepsilon_1+\varepsilon_2+\varepsilon_3}=\pi_3,\\ &\Dots\\ &\psi_{\alpha-\varepsilon_m+1}=\psi_{\alpha-\varepsilon_m+2}=\cdots=\psi_\alpha=\pi_m, \end{aligned}\right.\tag{115}\]
so that
\[\alpha=\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_m.\]

Suppose the same for the quantities \(x'_1\), \(x'_2\), \(\ldots \psi'_1\), \(\psi'_2\), \(\ldots \alpha'\), putting primes on the letters \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots \varepsilon_m\), \(z_1\), \(z_2\), \(\ldots z_m\), \(\pi_1\), \(\pi_2\), \(\ldots \pi_m\), and \(m\). Then formula (114) becomes
\[V=\left\{\begin{aligned} &\varepsilon_1\pi_1z_1+\varepsilon_2\pi_2z_2+\varepsilon_3\pi_3z_3+\cdots+\varepsilon_m\pi_mz_m-\varepsilon_1'\pi_1'z_1'\\ &\qquad\qquad-\varepsilon_2'\pi_2'z_2'-\cdots-\varepsilon'_{m'}\pi'_{m'}z'_{m'}, \end{aligned}\right.\tag{116}\]
where \(k\) of the functions \(\pi_1z_1\), \(\pi_2z_2\), \(\ldots \pi_1'z_1'\), \(\ldots\) depend on the forms and values of the others.

Dividing both sides of this equation by any number \(A\), denoting the rational numbers
\[\frac{\varepsilon_1}{A},\quad \frac{\varepsilon_2}{A},\quad \ldots\frac{\varepsilon_m}{A},\quad -\frac{\varepsilon_1'}{A},\quad -\frac{\varepsilon_2'}{A},\quad \ldots-\frac{\varepsilon'_{m'}}{A}\]
by \(h_1\), \(h_2\), \(h_3\), \(\ldots h_\alpha\), and putting \(\psi\) in place of \(\pi\), \(x\) in place of \(z\), and \(v\) in place of \(\frac{V}{A}\), we get
\[h_1\psi_1x_1+h_2\psi_2x_2+\cdots+h_\alpha\psi_\alpha x_\alpha=v,\tag{117}\]
where it is clear that \(h_1\), \(h_2\), \(\ldots h_\alpha\) can be any rational numbers, positive or negative.

Since \(k\) of the quantities \(x_1\), \(x_2\), \(\ldots x_\alpha\) are determined as functions of the others, we can write this formula as follows:
\[\begin{aligned} &h_1\psi_1x_1+h_2\psi_2x_2+\cdots+h_m\psi_mx_m\\ &\qquad\qquad=v+k_1\psi_1'x_1'+k_2\psi_2'x_2'+\cdots+k_k\psi_k'x_k', \end{aligned}\tag{118}\]
where
\[h_1,\quad h_2,\quad \ldots h_m,\quad k_1,\quad k_2,\quad \ldots k_k\]
\NFolio{I}{188}are arbitrary \emph{rational} numbers;
\[x_1,\quad x_2,\quad \ldots x_m\]
are an arbitrary number of indeterminate quantities;
\[x_1',\quad x_2',\quad \ldots x_k'\]
are functions of these quantities that can be found algebraically; and \(k\) is a number independent of \(m\).

If we take, for example,
\[k_1=k_2=\cdots=k_k=1,\]
we have the formula
\[\begin{aligned} &h_1\psi_1x_1+h_2\psi_2x_2+\cdots+h_m\psi_mx_m\\ &\qquad\qquad=v+\psi_1'x_1'+\psi_2'x_2'+\cdots+\psi_k'x_k'. \end{aligned}\tag{119}\]

\Head{10.}
Having thus considered the functions in general, I shall now apply the theory to a class of functions that deserve particular attention. These are the functions of the form
\[\int f(x,y)dx,\tag{120}\]
where \(y\) is given by the equation
\[\chi y=y^n+p_0=0,\tag{121}\]
with \(p_0\) an integral function of \(x\).

Whatever the integral function \(p_0\) may be, we can always suppose
\[-p_0=r_1^{\mu_1}r_2^{\mu_2}r_3^{\mu_3}\ldots r_\varepsilon^{\mu_\varepsilon},\tag{122}\]
where \(\mu_1\), \(\mu_2\), \(\ldots \mu_\varepsilon\) are positive integers, and \(r_1\), \(r_2\), \(\ldots r_\varepsilon\) are integral functions with no equal factors.

Substituting this expression for \(-p_0\) in equation (121) gives the value of \(y\), namely,
\[y=r_1^{\frac{\mu_1}{n}}r_2^{\frac{\mu_2}{n}}r_3^{\frac{\mu_3}{n}}\ldots r_\varepsilon^{\frac{\mu_\varepsilon}{n}}.\tag{123}\]

If we denote this value of \(y\) by \(R\), and the \(n\) roots of the equation \(\omega^n-1=0\) by \(1\), \(\omega\), \(\omega^2\), \(\ldots \omega^{n-1}\), the \(n\) values of \(y\) are
\[R,\quad \omega R,\quad \omega^2R,\quad \omega^3R,\quad \ldots \omega^{n-1}R;\tag{124}\]
\NFolio{I}{189}consequently we have
\[\begin{aligned} r=\theta y'.\theta y''\ldots \theta y^{(n)}=(q_0+q_1R+q_2R^2+\cdots+q_{n-1}R^{n-1})&\\ \times(q_0+\omega q_1R+\omega^2q_2R^2+\cdots+\omega^{n-1}q_{n-1}R^{n-1})&\\ \times(q_0+\omega^2q_1R+\omega^4q_2R^2+\cdots+\omega^{2n-2}q_{n-1}R^{n-1})&\\ \times(q_0+\omega^3q_1R+\omega^6q_2R^2+\cdots+\omega^{3n-3}q_{n-1}R^{n-1})&\\ \Dots&\\ \times(q_0+\omega^{n-1}q_1R+\omega^{2n-2}q_2R^2+\cdots+\omega^{(n-1)^2}q_{n-1}R^{n-1});&,\end{aligned}\tag{125}\]
since
\[\left\{\begin{aligned} \theta y'&=q_0+q_1R+q_2R^2+\cdots+q_{n-1}R^{n-1},\\ \theta y''&=q_0+\omega q_1R+\omega^2q_2R^2+\cdots+\omega^{n-1}q_{n-1}R^{n-1},\\ \theta y'''&=q_0+\omega^2q_1R+\omega^4q_2R^2+\cdots+\omega^{2n-2}q_{n-1}R^{n-1},\\ \text{etc.,}&\quad\text{etc.}\end{aligned}\right.\tag{126}\]

With this settled, let
\[f(x,y)=\frac{f_1(x,y)}{f_2x.\chi'y},\tag{127}\]
and suppose
\[f_1(x,y)=nf_3x.y^{n-m-1},\]
where \(f_2x\) and \(f_3x\) are two integral functions of \(x\). Then by the equation \(\chi y=y^n+p_0\), which gives \(\chi'y=ny^{n-1}\), we have
\[f(x,y)=\frac{f_3x}{f_2x.y^m},\tag{128}\]
from which
\[\psi x=\int\frac{f_3x.dx}{y^mf_2x}.\tag{129}\]

Any one of the values of \(y\) is of the form \(\omega^eR\), so
\[\psi x=\omega^{-em}\int\frac{f_3x.dx}{R^mf_2x}.\tag{130}\]

Denoting then by \(\psi x\) the function \(\int\frac{f_3x.dx}{R^mf_2x}\), all the functions \(\psi_1x\), \(\psi_2x\ldots \psi_\mu x\) are of the form \(\omega^{-em}\psi x\). So let
\[\psi_1x=\omega^{-e_1m}\psi x,\quad \psi_2x=\omega^{-e_2m}\psi x,\quad \ldots \psi_\mu x=\omega^{-e_\mu m}\psi x,\tag{131}\]
where
\[\psi x=\int\frac{f_3x.dx}{R^mf_2x}.\]

Now equations (38) give the following expressions for \(\varphi x\) and \(\varphi_1x\): \NFolio{I}{190}\[\varphi x=\sum\frac{f_3x}{f_2x.y^m}\log\theta y,\quad \varphi_1x=\frac{F_2x}{\theta_1^{(\nu)}x}\sum\frac{f_3x}{y^m}\log\theta y,\]
that is,
\[\varphi x=\frac{f_3x}{f_2x}\sum\frac{\log\theta y}{y^m},\quad \varphi_1x=\frac{F_2x.f_3x}{\theta_1^{(\nu)}x}\sum\frac{\log\theta y}{y^m},\]
where it is clear that
\[\sum\frac{\log\theta y}{y^m}=\frac{\log\theta R}{R^m}+\omega^{-m}\frac{\log\theta(\omega R)}{R^m}+\cdots+\omega^{-(n-1)m}\frac{\log\theta(\omega^{n-1}R)}{R^m},\]
or
\[\sum\frac{\log\theta y}{y^m}=\frac{1}{R^m}\left\{\begin{aligned} &\log\theta R+\omega^{-m}\log\theta(\omega R)+\omega^{-2m}\log\theta(\omega^2R)\\ &+\cdots+\omega^{-(n-1)m}\log\theta(\omega^{n-1}R). \end{aligned}\right\}\]

Thus, putting for short
\[\varphi_2x=\frac{f_3x}{R^m}\left\{\begin{aligned} &\log\theta R+\omega^{-m}\log\theta(\omega R)+\omega^{-2m}\log\theta(\omega^2R)\\ &+\cdots+\omega^{-(n-1)m}\log\theta(\omega^{n-1}R),\end{aligned}\right\}\tag{132}\]
we have
\[\varphi x=\frac{\varphi_2x}{f_2x},\quad \varphi_1x=\frac{F_2x}{\theta_1^{(\nu)}x}\varphi_2x.\tag{133}\]

Formula (41) thus becomes
\[\begin{aligned} &\omega^{-e_1m}\psi x_1+\omega^{-e_2m}\psi x_2+\cdots+\omega^{-e_\mu m}\psi x_\mu\\ &\qquad\qquad=C-\Pi\frac{\varphi_2x}{f_2x}+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{F_2\beta.\varphi_2\beta}{\theta_1^{(\nu)}\beta}\right). \end{aligned}\tag{134}\]

The equations
\[\theta y_1=0,\quad \theta y_2=0,\quad \ldots \theta y_\mu=0,\]
which hold among the quantities \(a\), \(a'\), \(a''\), \(\ldots x_1\), \(x_2\), \(\ldots x_\mu\), \(y_1\), \(y_2\), \(\ldots y_\mu\), can in the cases we are considering be written as follows:
\[\begin{aligned} \theta(x_1,\omega^{e_1}R_1)=0,\quad \theta(x_2,\omega^{e_2}R_2)=0,\quad \theta(x_3,\omega^{e_3}R_3)=0,&\\ \ldots \theta(x_\mu,\omega^{e_\mu}R_\mu)=0,&,\end{aligned}\]
where
\[\theta(x,y)=q_0+q_1y+q_2y^2+\cdots+q_{n-1}y^{n-1},\]
and \(R_1\), \(R_2\), \(R_3\), \(\ldots R_\mu\) denote the values of \(R\) at \(x=x_1\), \(x_2\), \(x_3\), \(\ldots x_\mu\).

With this settled, suppose first that all the coefficients in \(q_0\), \(q_1\), \(\ldots q_{n-1}\) are indeterminate quantities, so that the number of quantities \(a\), \(a'\), \(a''\), \(\ldots\) would be
\[\alpha=hq_0+hq_1+hq_2+\cdots+hq_{n-1}+n-1,\tag{135}\]
and let us look for the least value of \(\mu-\alpha\).

\NFolio{I}{191}Since all the functions \(y'\), \(y''\), \(y'''\), \(\ldots y^{(n)}\) are of the same degree, we have
\[hy'=hy''=hy'''=\cdots=hy^{(n)}=\frac{m'}{\mu'},\]
and consequently
\[\varepsilon=1,\quad n=n'\mu'=k'.\]

Equation (92) thus gives
\[fm=f\varrho_1+(\varrho_1-m)\frac{m'}{\mu'}-A_m',\tag{136}\]
where \(m\) is any integer from zero to \(n-1\), and \(A_m'\) is a positive quantity less than one.

Likewise, from (106) we have
\[\mu=hr=n'\mu'\left(f\varrho_1+\varrho_1\frac{m'}{\mu'}\right),\]
hence
\[\mu=nf\varrho_1+n'm'\varrho_1;\tag{137}\]
and from equation (62) we get the value of \(\gamma\), which is also that of \(\mu-\alpha\), namely,
\[\mu-\alpha=\gamma=n'\mu'\frac{n'm'-1}{2}-n'\frac{m'+1}{2}+1,\tag{138}\]
or, noting that \(n=n'\mu'\), \(n'm'=nhR\),
\[\mu-\alpha=\gamma=\frac{n-1}{2}n.hR-\frac{n+n'}{2}+1.\tag{139}\]

This is the least value of \(\mu-\alpha\) when all the quantities \(a\), \(a'\), \(a''\), \(\ldots\) are indeterminate. But in the case before us we can make this number much smaller by suitably determining some of the quantities \(a\), \(a'\), \(a''\), \(\ldots\).

For short, denote by \(EA\) the greatest integer contained in any number \(A\), and by \(\varepsilon A\) the remainder. We have
\[A=EA+\varepsilon A,\tag{140}\]
where it is clear that \(\varepsilon A\) is positive and less than one.

With this settled, let
\[\theta_m=E\frac{\mu_m}{n}+E\frac{2\mu_m}{n}+E\frac{3\mu_m}{n}+\cdots+E\frac{(n-1)\mu_m}{n},\tag{141}\]
and
\[\delta_{m,\pi}=\theta_m-E\left(\frac{\pi\mu_m}{n}-\frac{\alpha_m}{n}\right),\tag{142}\]
\NFolio{I}{192}where \(m\) is any one of the numbers \(1\), \(2\), \(3\), \(\ldots \varepsilon\), \(\pi\) one of the numbers \(0\), \(1\), \(2\), \(\ldots n-1\), and \(\alpha_1\), \(\alpha_2\), \(\ldots \alpha_\varepsilon\) positive integers.

Suppose
\[q_\pi=v_\pi r_1^{\delta_{1,\pi}}r_2^{\delta_{2,\pi}}\ldots r_\varepsilon^{\delta_{\varepsilon,\pi}},\tag{143}\]
where \(v_\pi\) is an integral function of \(x\).

This gives
\[q_\pi R^\pi=v_\pi r_1^{\frac{\pi\mu_1}{n}+\delta_{1,\pi}}r_2^{\frac{\pi\mu_2}{n}+\delta_{2,\pi}}\ldots r_\varepsilon^{\frac{\pi\mu_\varepsilon}{n}+\delta_{\varepsilon,\pi}}.\]
Now
\[\frac{\pi\mu_m}{n}+\delta_{m,\pi}=\frac{\pi\mu_m}{n}+\theta_m-E\left(\frac{\pi\mu_m}{n}-\frac{\alpha_m}{n}\right),\]
but by equation (140),
\[E\left(\frac{\pi\mu_m}{n}-\frac{\alpha_m}{n}\right)=\frac{\pi\mu_m}{n}-\frac{\alpha_m}{n}-\varepsilon\left(\frac{\pi\mu_m-\alpha_m}{n}\right),\]
so substituting gives
\[\frac{\pi\mu_m}{n}+\delta_{m,\pi}=\theta_m+\frac{\alpha_m}{n}+\varepsilon\frac{\pi\mu_m-\alpha_m}{n}.\tag{144}\]
Thus, putting for short
\[\varepsilon\frac{\pi\mu_m-\alpha_m}{n}=k_{m,\pi},\tag{145}\]
we have
\[q_\pi R^\pi=v_\pi r_1^{\theta_1+\frac{\alpha_1}{n}}r_2^{\theta_2+\frac{\alpha_2}{n}}\ldots r_\varepsilon^{\theta_\varepsilon+\frac{\alpha_\varepsilon}{n}}\times r_1^{k_{1,\pi}}r_2^{k_{2,\pi}}\ldots r_\varepsilon^{k_{\varepsilon,\pi}},\tag{146}\]
or, putting
\[r_1^{k_{1,\pi}}r_2^{k_{2,\pi}}r_3^{k_{3,\pi}}\ldots r_\varepsilon^{k_{\varepsilon,\pi}}=R^{(\pi)},\tag{147}\]
\[q_\pi R^\pi=v_\pi r_1^{\theta_1+\frac{\alpha_1}{n}}r_2^{\theta_2+\frac{\alpha_2}{n}}\ldots r_\varepsilon^{\theta_\varepsilon+\frac{\alpha_\varepsilon}{n}}R^{(\pi)}.\tag{148}\]

From this it is obvious that we have
\[\left\{\begin{aligned} &q_0+q_1R+q_2R^2+\cdots+q_\pi R^\pi+\cdots+q_{n-1}R^{n-1}\\ &=(v_0R^{(0)}+v_1R^{(1)}+v_2R^{(2)}+\cdots+v_\pi R^{(\pi)}+\cdots+v_{n-1}R^{(n-1)})\\ &\qquad\qquad\times r_1^{\theta_1+\frac{\alpha_1}{n}}r_2^{\theta_2+\frac{\alpha_2}{n}}\ldots r_\varepsilon^{\theta_\varepsilon+\frac{\alpha_\varepsilon}{n}}, \end{aligned}\right.\tag{149}\]
and in general, by (126), \NFolio{I}{193}\[\left\{\begin{aligned} \theta y^{(e)}&=q_0+\omega^eq_1R+\omega^{2e}q_2R^2+\cdots+\omega^{(n-1)e}q_{n-1}R^{n-1},\\ &=(v_0R^{(0)}+\omega^ev_1R^{(1)}+\omega^{2e}v_2R^{(2)}+\cdots+\omega^{(n-1)e}v_{n-1}R^{(n-1)})\\ &\qquad\qquad\times r_1^{\theta_1+\frac{\alpha_1}{n}}r_2^{\theta_2+\frac{\alpha_2}{n}}\ldots r_\varepsilon^{\theta_\varepsilon+\frac{\alpha_\varepsilon}{n}}. \end{aligned}\right.\tag{150}\]
For short, let
\[v_0R^{(0)}+\omega^ev_1R^{(1)}+\omega^{2e}v_2R^{(2)}+\cdots+\omega^{(n-1)e}v_{n-1}R^{(n-1)}=\theta'(x,e).\tag{151}\]
It is clear that
\[\begin{aligned} &r=\theta y'.\theta y''\ldots \theta y^{(n)}\\ &=\theta'(x,0)\theta'(x,1)\theta'(x,2)\ldots \theta'(x,n-1)r_1^{n\theta_1+\alpha_1}r_2^{n\theta_2+\alpha_2}\ldots r_\varepsilon^{n\theta_\varepsilon+\alpha_\varepsilon}, \end{aligned}\tag{152}\]
so, supposing that all the coefficients in \(v_0\), \(v_1\), \(\ldots v_{n-1}\) are indeterminate quantities, we have
\[\begin{aligned} F_0x&=r_1^{n\theta_1+\alpha_1}r_2^{n\theta_2+\alpha_2}\ldots r_\varepsilon^{n\theta_\varepsilon+\alpha_\varepsilon},\\ Fx&=\theta'(x,0)\theta'(x,1)\theta'(x,2)\ldots \theta'(x,n-1). \end{aligned}\tag{153}\]

Now equation (19), on substituting the values of \(f_1(x,y)=nf_3x.y^{n-m-1}\) and \(\chi'y=ny^{n-1}\), gives
\[Rx=\sum\frac{f_3x}{y^m}\frac{r.\delta\theta y}{\theta y}.\]
Now by equation (150),
\[\frac{\delta\theta y^{(e)}}{\theta y^{(e)}}=\frac{\delta\theta'(x,e)}{\theta'(x,e)},\]
so, substituting and putting in place of \(r\) its value,
\[r=F_0x.Fx,\]
we have
\[Rx=F_0x\sum\frac{f_3x}{y^m}\frac{Fx.\delta\theta'(x,e)}{\theta'(x,e)},\tag{154}\]
where
\[y=y^{(e)}.\]
Now by (123) we have
\[y^m=r_1^{\frac{m\mu_1}{n}}r_2^{\frac{m\mu_2}{n}}\ldots r_\varepsilon^{\frac{m\mu_\varepsilon}{n}},\]
so
\[y^m=r_1^{E\frac{m\mu_1}{n}}r_2^{E\frac{m\mu_2}{n}}\ldots r_\varepsilon^{E\frac{m\mu_\varepsilon}{n}}\times r_1^{\varepsilon\frac{m\mu_1}{n}}r_2^{\varepsilon\frac{m\mu_2}{n}}\ldots r_\varepsilon^{\varepsilon\frac{m\mu_\varepsilon}{n}}.\tag{155}\]
Thus, putting for short
\[s_m=r_1^{\varepsilon\frac{m\mu_1}{n}}r_2^{\varepsilon\frac{m\mu_2}{n}}\ldots r_\varepsilon^{\varepsilon\frac{m\mu_\varepsilon}{n}},\tag{156}\]
\NFolio{I}{194}and then setting
\[f_3x=fx.r_1^{E\frac{m\mu_1}{n}}r_2^{E\frac{m\mu_2}{n}}\ldots r_\varepsilon^{E\frac{m\mu_\varepsilon}{n}},\tag{157}\]
we have
\[\frac{f_3x}{y^m}=\frac{fx}{s_m},\]
so
\[\frac{f_3x}{(y^{(e)})^m}=\omega^{-em}\frac{fx}{s_m},\]
and consequently the value of \(Rx\) becomes
\[\begin{aligned} &Rx=\frac{fx.F_0x}{s_m}\sum\omega^{-em}\frac{Fx}{\theta'(x,e)}\delta\theta'(x,e)\\ &=\frac{F_0x.fx}{s_m}\left\{\begin{aligned} &\frac{Fx}{\theta'(x,0)}\delta\theta'(x,0)+\omega^{-m}\frac{Fx}{\theta'(x,1)}\delta\theta'(x,1)+\omega^{-2m}\frac{Fx}{\theta'(x,2)}\delta\theta'(x,2)\\ &\qquad\qquad+\cdots+\omega^{-(n-1)m}\frac{Fx}{\theta'(x,n-1)}\delta\theta'(x,n-1) \end{aligned}\right\}. \end{aligned}\tag{158}\]

Now it is clear that
\[\frac{Fx}{\theta'(x,0)}\delta\theta'(x,0),\]
which by (153) equals
\[\theta'(x,1)\theta'(x,2)\ldots \theta'(x,n-1)\delta\theta'(x,0)\]
and is consequently an integral function of \(x\) and of \(R^{(0)}\), \(R^{(1)}\), \(\ldots R^{(n-1)}\), can be put in the form
\[M_0+M_1s_1+M_2s_2+\cdots+M_ms_m+\cdots+M_{n-1}s_{n-1},\]
where \(M_0\), \(M_1\), \(\ldots M_{n-1}\) are integral functions of \(x\).

It follows that the function \(Rx\), which must be integral, equals
\[nF_0x.fx.M_m.\]

So the function \(F_0x\) is a factor of \(Rx\), and consequently
\[Rx=F_0x.R_1x.\tag{159}\]

It is clear from this that by equations (23), (25), and (35) we have
\[F_2x=1,\quad \theta_1x=f_2x.\tag{160}\]

With this settled, the value (132) of \(\varphi_2x\) becomes, on putting \(\frac{fx}{s_m}\) in place \NFolio{I}{195}of \(\frac{f_3x}{R^m}\), substituting the values of \(\theta(R)\), \(\theta(\omega R)\), etc., given by equation (150), and noting that
\[1+\omega^{-m}+\omega^{-2m}+\cdots+\omega^{-(n-1)m}=0,\]
\[\varphi_2x=\frac{fx}{s_m}\left\{\begin{aligned} &\log\theta'(x,0)+\omega^{-m}\log\theta'(x,1)+\omega^{-2m}\log\theta'(x,2)\\ &\qquad\qquad+\cdots+\omega^{-(n-1)m}\log\theta'(x,n-1) \end{aligned}\right\};\tag{161}\]
and the values (133) of \(\varphi x\) and \(\varphi_1x\) become
\[\varphi x=\frac{\varphi_2x}{f_2x},\quad \varphi_1x=\frac{\varphi_2x}{f_2^{(\nu)}x}.\]
Hence formula (134) gives
\[\begin{aligned} &\omega^{-e_1m}\psi x_1+\omega^{-e_2m}\psi x_2+\cdots+\omega^{-e_\mu m}\psi x_\mu\\ &\qquad\qquad=C-\Pi\frac{\varphi_2x}{f_2x}+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{\varphi_2\beta}{f_2^{(\nu)}\beta}\right\}. \end{aligned}\tag{162}\]
We have
\[f_2x=(x-\beta_1)^{\nu_1}(x-\beta_2)^{\nu_2}\ldots(x-\beta_k)^{\nu_k}.\]

It remains to find the value of \(\mu\) and the number of indeterminate quantities. Now by equation (153) we have
\[hF_0x=(n\theta_1+\alpha_1)hr_1+(n\theta_2+\alpha_2)hr_2+\cdots+(n\theta_\varepsilon+\alpha_\varepsilon)hr_\varepsilon,\tag{163}\]
but
\[hr=nf\varrho_1+n'm'\varrho_1,\]
so
\[\mu=nf\varrho_1+n'm'\varrho_1-[(n\theta_1+\alpha_1)hr_1+(n\theta_2+\alpha_2)hr_2+\cdots+(n\theta_\varepsilon+\alpha_\varepsilon)hr_\varepsilon].\]
Now
\[\begin{aligned} n'm'=n.hR=n\left(\frac{\mu_1}{n}hr_1+\frac{\mu_2}{n}hr_2+\cdots+\frac{\mu_\varepsilon}{n}hr_\varepsilon\right)&\\ =\mu_1hr_1+\mu_2hr_2+\cdots+\mu_\varepsilon hr_\varepsilon,&,\end{aligned}\]
so substituting gives
\[\mu=\left\{\begin{aligned} &nf\varrho_1+(\mu_1\varrho_1-n\theta_1-\alpha_1)hr_1\\ &+(\mu_2\varrho_1-n\theta_2-\alpha_2)hr_2+\cdots+(\mu_\varepsilon\varrho_1-n\theta_\varepsilon-\alpha_\varepsilon)hr_\varepsilon. \end{aligned}\right.\tag{164}\]

Now equation (143) gives
\[hq_\pi=f\pi=\delta_{1,\pi}.hr_1+\delta_{2,\pi}.hr_2+\cdots+\delta_{\varepsilon,\pi}.hr_\varepsilon+hv_\pi,\tag{165}\]
so, writing \(\varrho\) in place of \(\varrho_1\), we have
\[\mu=nhv_\varrho+(n\delta_{1,\varrho}-n\theta_1+\varrho\mu_1-\alpha_1)hr_1+(n\delta_{2,\varrho}-n\theta_2+\varrho\mu_2-\alpha_2)hr_2+\cdots.\]
\NFolio{I}{196}But by (144) we have
\[n\delta_{m,\varrho}-n\theta_m+\varrho\mu_m-\alpha_m=n.\varepsilon\frac{\varrho\mu_m-\alpha_m}{n},\]
so
\[\mu=nhv_\varrho+n.\varepsilon\frac{\varrho\mu_1-\alpha_1}{n}hr_1+n.\varepsilon\frac{\varrho\mu_2-\alpha_2}{n}hr_2+\cdots+n.\varepsilon\frac{\varrho\mu_\varepsilon-\alpha_\varepsilon}{n}hr_\varepsilon.\tag{166}\]

Let us now find the value of \(\alpha\), or the number of indeterminates.

We have
\[\alpha=hv_0+hv_1+hv_2+\cdots+hv_{n-1}+n-1,\]
so by (165),
\[\alpha=\left\{\begin{aligned} &hq_0+hq_1+hq_2+\cdots+hq_{n-1}+n-1\\ &-(\delta_{1,0}+\delta_{1,1}+\delta_{1,2}+\cdots+\delta_{1,n-1})hr_1\\ &-(\delta_{2,0}+\delta_{2,1}+\delta_{2,2}+\cdots+\delta_{2,n-1})hr_2\\ &\Dots\\ &-(\delta_{\varepsilon,0}+\delta_{\varepsilon,1}+\delta_{\varepsilon,2}+\cdots+\delta_{\varepsilon,n-1})hr_\varepsilon. \end{aligned}\right.\tag{167}\]

By (136) and (85) we have
\[\begin{aligned} &\qquad\qquad hq_0+hq_1+\cdots+hq_{n-1}\\ &=n.hq_\varrho+[\varrho+(\varrho-1)+\cdots+(\varrho-n+1)]\frac{m'}{\mu'}-(A_0'+A_1'+\cdots+A'_{n-1})\\ &=n(hv_\varrho+\delta_{1,\varrho}hr_1+\delta_{2,\varrho}hr_2+\cdots+\delta_{\varepsilon,\varrho}hr_\varepsilon)+\left(n\varrho-\frac{n(n-1)}{2}\right)\frac{m'}{\mu'}-\frac{n'(\mu'-1)}{2}, \end{aligned}\tag{168}\]
and by (142),
\[\begin{aligned} &\delta_{m,0}+\delta_{m,1}+\cdots+\delta_{m,n-1}=n\theta_m\\ &-\left(E\frac{-\alpha_m}{n}+E\frac{\mu_m-\alpha_m}{n}+E\frac{2\mu_m-\alpha_m}{n}+\cdots+E\frac{(n-1)\mu_m-\alpha_m}{n}\right). \end{aligned}\tag{169}\]

Denoting the right-hand side by
\[n\theta_m-P_m,\]
we have
\[P_m=\left\{\begin{aligned} &\frac{-\alpha_m}{n}+\frac{\mu_m-\alpha_m}{n}+\frac{2\mu_m-\alpha_m}{n}+\cdots+\frac{(n-1)\mu_m-\alpha_m}{n}\\ &-\left(\varepsilon\frac{-\alpha_m}{n}+\varepsilon\frac{\mu_m-\alpha_m}{n}+\cdots+\varepsilon\frac{(n-1)\mu_m-\alpha_m}{n}\right). \end{aligned}\right.\]
Now the sequence
\[\varepsilon\frac{-\alpha_m}{n}+\varepsilon\frac{\mu_m-\alpha_m}{n}+\cdots+\varepsilon\frac{(n-1)\mu_m-\alpha_m}{n}\]
\NFolio{I}{197}contains \(k_m\) copies of the following:
\[\frac{0}{n_m}+\frac{1}{n_m}+\frac{2}{n_m}+\cdots+\frac{n_m-1}{n_m},\]
if we suppose
\[\frac{\mu_m}{n}=\frac{\mu_m'}{n_m}\quad\text{and}\quad n=k_mn_m\]
and
\[\alpha_m=\varepsilon_mk_m,\tag{170}\]
where \(\varepsilon_m\) is an integer.

So the sum in question is
\[k_m\frac{n_m-1}{2},\]
and consequently
\[P_m=-\alpha_m+\frac{n-1}{2}\mu_m-\frac{n_m-1}{2}k_m.\]
Putting \(\alpha_m=0\), we have by (141) \(P_m=\theta_m\), so
\[\theta_m=\frac{n-1}{2}\mu_m-\frac{n_m-1}{2}k_m.\]
It follows that
\[\delta_{m,0}+\delta_{m,1}+\cdots+\delta_{m,n-1}=\alpha_m+(n-1)\theta_m.\]
The value of \(\alpha\) thus becomes
\[\alpha=\left\{\begin{aligned} &nhv_\varrho+[n\delta_{1,\varrho}-\alpha_1-(n-1)\theta_1]hr_1\\ &\quad+[n\delta_{2,\varrho}-\alpha_2-(n-1)\theta_2]hr_2+\cdots\\ &\quad+n-1-\frac{n'(\mu'-1)}{2}+\left(n\varrho-\frac{n(n-1)}{2}\right)\frac{m'}{\mu'}. \end{aligned}\right.\]
Now
\[n\delta_{m,\varrho}-\alpha_m-n\theta_m=n.\varepsilon\frac{\varrho\mu_m-\alpha_m}{n}-\varrho\mu_m,\quad n'\mu'=n,\]
and
\[\frac{m'}{\mu'}=hR=\frac{1}{n}(\mu_1hr_1+\mu_2hr_2+\cdots+\mu_\varepsilon hr_\varepsilon),\]
so substituting gives
\[\alpha=\left\{\begin{aligned} &nhv_\varrho+\left(n.\varepsilon\frac{\varrho\mu_1-\alpha_1}{n}+\theta_1-\frac{n-1}{2}\mu_1\right)hr_1\\ &\quad+\left(n.\varepsilon\frac{\varrho\mu_2-\alpha_2}{n}+\theta_2-\frac{n-1}{2}\mu_2\right)hr_2+\cdots\\ &\quad+\left(n.\varepsilon\frac{\varrho\mu_\varepsilon-\alpha_\varepsilon}{n}+\theta_\varepsilon-\frac{n-1}{2}\mu_\varepsilon\right)hr_\varepsilon-1+\frac{n+n'}{2}. \end{aligned}\right.\]
\NFolio{I}{198}But we saw that
\[\theta_m=\frac{n-1}{2}\mu_m-\frac{n_m-1}{2}k_m=\frac{n-1}{2}\mu_m-\frac{n-k_m}{2},\]
so
\[\alpha=\left\{\begin{aligned} &nhv_\varrho+\left(n.\varepsilon\frac{\varrho\mu_1-\alpha_1}{n}-\frac{n-k_1}{2}\right)hr_1\\ &\quad+\left(n.\varepsilon\frac{\varrho\mu_2-\alpha_2}{n}-\frac{n-k_2}{2}\right)hr_2+\cdots\\ &\quad+\left(n.\varepsilon\frac{\varrho\mu_\varepsilon-\alpha_\varepsilon}{n}-\frac{n-k_\varepsilon}{2}\right)hr_\varepsilon-1+\frac{n+n'}{2}. \end{aligned}\right.\tag{171}\]

Having thus found the values of \(\mu\) and \(\alpha\), we have that of \(\mu-\alpha\), namely,
\[\begin{aligned} \mu-\alpha=\frac{n-k_1}{2}hr_1+\frac{n-k_2}{2}hr_2+\frac{n-k_3}{2}hr_3+\cdots&\\ +\frac{n-k_\varepsilon}{2}hr_\varepsilon+1-\frac{n'+n}{2}=\theta;&.\end{aligned}\tag{172}\]
So \(\mu-\alpha\) is, as we see, independent of \(\varrho\) and \(\alpha_1\), \(\alpha_2\), \(\alpha_3\), \(\ldots \alpha_\varepsilon\).

By equations (145) and (147), it is clear that we also have
\[\mu=n.hv_\varrho+n.hR^{(\varrho)}\tag{173}\]
and
\[\alpha=n.hv_\varrho+n.hR^{(\varrho)}-\theta.\tag{174}\]

The quantities \(hv_0\), \(hv_1\), \(\ldots hv_{n-1}\) can be expressed in terms of \(hv_\varrho\) by means of equations (136) and (165).

We have
\[\begin{aligned} fm&=\delta_{1,m}hr_1+\delta_{2,m}hr_2+\cdots+\delta_{\varepsilon,m}hr_\varepsilon+hv_m\\ f\varrho&=\delta_{1,\varrho}hr_1+\delta_{2,\varrho}hr_2+\cdots+\delta_{\varepsilon,\varrho}hr_\varepsilon+hv_\varrho\end{aligned}\]
and
\[fm=f\varrho+(\varrho-m)\frac{m'}{\mu'}-A_m',\]
so eliminating \(fm\) and \(f\varrho\) gives
\[hv_m=\left\{\begin{aligned} &hv_\varrho+(\varrho-m)\frac{m'}{\mu'}+(\delta_{1,\varrho}-\delta_{1,m})hr_1+(\delta_{2,\varrho}-\delta_{2,m})hr_2+\cdots\\ &\qquad\qquad+(\delta_{\varepsilon,\varrho}-\delta_{\varepsilon,m})hr_\varepsilon-A_m'. \end{aligned}\right.\]

Now
\[\frac{m'}{\mu'}=\frac{1}{n}(\mu_1hr_1+\mu_2hr_2+\cdots+\mu_\varepsilon hr_\varepsilon),\]
and by (142), \NFolio{I}{199}\[\begin{aligned} \delta_{k,\varrho}-\delta_{k,m}&=\theta_k-E\left(\frac{\varrho\mu_k}{n}-\frac{\alpha_k}{n}\right)-\left\{\theta_k-E\left(\frac{m\mu_k}{n}-\frac{\alpha_k}{n}\right)\right\}\\ &=(m-\varrho)\frac{\mu_k}{n}+\varepsilon\frac{\varrho\mu_k-\alpha_k}{n}-\varepsilon\frac{m\mu_k-\alpha_k}{n}=(m-\varrho)\frac{\mu_k}{n}+k_{k,\varrho}-k_{k,m}; \end{aligned}\]
so substituting and simplifying gives
\[hv_m=\left\{\begin{aligned} &hv_\varrho+(k_{1,\varrho}-k_{1,m})hr_1+(k_{2,\varrho}-k_{2,m})hr_2+\cdots\\ &\qquad\qquad+(k_{\varepsilon,\varrho}-k_{\varepsilon,m})hr_\varepsilon-A_m', \end{aligned}\right.\]
that is, since \(A_m'\) is positive and less than one,
\[hv_m=hv_\varrho+E\left\{\begin{aligned} &(k_{1,\varrho}-k_{1,m})hr_1+(k_{2,\varrho}-k_{2,m})hr_2+\cdots\\ &\qquad\qquad+(k_{\varepsilon,\varrho}-k_{\varepsilon,m})hr_\varepsilon \end{aligned}\right\}.\tag{175}\]

By equation (147), which gives the value of \(R^{(\pi)}\), we can also write
\[hv_m=hv_\varrho+Eh\frac{R^{(\varrho)}}{R^{(m)}}.\tag{176}\]

With this settled, let
\[\left\{\begin{aligned} &x_{\alpha+1}=z_1,\quad x_{\alpha+2}=z_2,\quad x_{\alpha+3}=z_3,\quad \ldots x_{\mu-1}=z_{\theta-1},\quad x_\mu=z_\theta,\\ &e_{\alpha+1}=\varepsilon_1,\quad e_{\alpha+2}=\varepsilon_2,\quad e_{\alpha+3}=\varepsilon_3,\quad \ldots e_{\mu-1}=\varepsilon_{\theta-1},\quad e_\mu=\varepsilon_\theta, \end{aligned}\right.\tag{177}\]
and for short,
\[\omega^{-e_\mu}=\omega_\mu,\quad \omega^{-\varepsilon_\mu}=\pi_\mu.\tag{178}\]
Formula (134) becomes, on putting \(s_m(x)\) in place of \(s_m\), and \(\frac{fx.\varphi x}{s_m(x)}\) in place of \(\varphi_2x\),
\[\begin{aligned} &\omega_1^m\psi x_1+\omega_2^m\psi x_2+\cdots+\omega_\alpha^m\psi x_\alpha+\pi_1^m\psi z_1+\pi_2^m\psi z_2+\cdots+\pi_\theta^m\psi z_\theta\\ &\qquad=C-\Pi\frac{fx.\varphi x}{s_m(x).f_2x}+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{f\beta.\varphi\beta}{s_m(\beta).f_2^{(\nu)}\beta}\right\}. \end{aligned}\tag{179}\]

In this formula we have
\[\psi x=\int\frac{fx.dx}{f_2x.s_m(x)},\tag{180}\]
where \(fx\) is any integral function, and
\[f_2x=A(x-\beta_1)^{\nu_1}(x-\beta_2)^{\nu_2}\ldots.\]

The quantities \(x_1\), \(x_2\), \(\ldots x_\alpha\) are independent variables; \(\omega_1\), \(\omega_2\), \(\ldots \omega_\alpha\) are arbitrary roots of the equation
\[\omega^n-1=0.\]

\NFolio{I}{200}The functions \(z_1\), \(z_2\), \(\ldots z_\theta\) are the \(\theta\) roots of the equation
\[\frac{\theta'(z,0)\theta'(z,1)\theta'(z,2)\ldots \theta'(z,n-1)}{(z-x_1)(z-x_2)(z-x_3)\ldots(z-x_\alpha)}=0.\tag{181}\]

The quantities \(a\), \(a'\), \(a''\), \(\ldots\) are determined by the \(\alpha\) equations
\[\theta'(x_1,e_1)=0,\quad \theta'(x_2,e_2)=0,\quad \theta'(x_3,e_3)=0,\quad \ldots \theta'(x_\alpha,e_\alpha)=0,\tag{182}\]
and the numbers \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots \varepsilon_\theta\) by the \(\theta\) equations
\[\theta'(z_1,\varepsilon_1)=0,\quad \theta'(z_2,\varepsilon_2)=0,\quad \theta'(z_3,\varepsilon_3)=0,\quad \ldots \theta'(z_\theta,\varepsilon_\theta)=0.\tag{183}\]
The function \(\theta'(x,e)\) is given by the equation
\[\theta'(x,e)=v_0R^{(0)}+\omega^ev_1R^{(1)}+\omega^{2e}v_2R^{(2)}+\cdots+\omega^{(n-1)e}v_{n-1}R^{(n-1)},\tag{184}\]
and the function \(\varphi x\) by
\[\begin{aligned} \varphi(x)=\log\theta'(x,0)+\omega^{-m}\log\theta'(x,1)+\omega^{-2m}\log\theta'(x,2)+\cdots&\\ +\omega^{-(n-1)m}\log\theta'(x,n-1).&.\end{aligned}\tag{185}\]

If the functions \(v_0\), \(v_1\), \(\ldots v_{n-1}\) are determined according to equation (175), the quantities \(\theta\), \(\mu\), and \(\alpha\) take the values given by equations (172), (173), and (174), and in that same case the value of \(\mu-\alpha\), or the number of dependent functions, is as small as possible. But if the functions \(v_0\), \(v_1\), \(\ldots v_{n-1}\) have any forms whatever, we always have
\[\theta=\mu-\alpha,\quad \mu=h[\theta'(x,0).\theta'(x,1).\theta'(x,2)\ldots \theta'(x,n-1)].\tag{186}\]
The number \(\alpha\), or the number of indeterminates \(a\), \(a'\), \(a''\), \(\ldots\), is arbitrary, but its value cannot exceed
\[hv_0+hv_1+hv_2+\cdots+hv_{n-1}+n-1,\]
or the number of coefficients in \(v_0\), \(v_1\), \(\ldots v_{n-1}\) less one.

The following particular cases should be noted:

1. When \(f_2x=(x-\beta)^\nu\).

Then, putting for short
\[\begin{aligned} \omega_1^m\psi x_1+\omega_2^m\psi x_2+\cdots+\omega_\alpha^m\psi x_\alpha&=\sum\omega^m\psi x,\\ \pi_1^m\psi z_1+\pi_2^m\psi z_2+\cdots+\pi_\theta^m\psi z_\theta&=\sum\pi^m\psi z, \end{aligned}\]
formula (179) becomes
\[\sum\omega^m\psi x+\sum\pi^m\psi z=C-\Pi\frac{fx.\varphi x}{s_m(x)(x-\beta)^\nu}+\frac{1}{\Gamma\nu}\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{f\beta.\varphi\beta}{s_m(\beta)}\right\},\tag{187}\]
and
\[\psi x=\int\frac{fx.dx}{(x-\beta)^\nu s_m(x)}.\]

\NFolio{I}{201}2. When \(f_2x=x-\beta\),
\[\sum\omega^m\psi x+\sum\pi^m\psi z=C-\Pi\frac{fx.\varphi x}{s_m(x).(x-\beta)}+\frac{f\beta.\varphi\beta}{s_m(\beta)},\tag{188}\]
where
\[\psi x=\int\frac{fx.dx}{(x-\beta).s_m(x)}.\]

3. When \(f_2x=1\).

Then we have the formula
\[\sum\omega^m\psi x+\sum\pi^m\psi z=C-\Pi\frac{fx.\varphi x}{s_m(x)}.\tag{189}\]

If the degree of the function \(\frac{fx.\varphi x}{s_m(x)}\) is less than \(-1\), then \(\Pi\frac{fx.\varphi x}{s_m(x)}\) vanishes, and we have
\[\sum\omega^m\psi x+\sum\pi^m\psi z=C.\tag{190}\]

From the value of \(\varphi x\) it is clear that the degree of the function \(\frac{fx.\varphi x}{s_m(x)}\), or the number \(h\frac{fx.\varphi x}{s_m(x)}\), is always an integer. Now \(\varphi x\) is in general of degree zero and cannot be of higher degree, so \(h\frac{fx.\varphi x}{s_m(x)}\) cannot exceed the greatest integer contained in \(h\frac{fx}{s_m(x)}\). That is, in the notation we have adopted, we have in general
\[h\frac{fx.\varphi x}{s_m(x)}\leqq Eh\frac{fx}{s_m(x)}\leqq E(hfx)+E[-hs_m(x)]\leqq hfx+E[-hs_m(x)].\]
So if
\[hfx\leqq-E[-hs_m(x)]-2,\tag{191}\]
the number \(h\frac{fx.\varphi x}{s_m(x)}\) is always less than \(-1\), and consequently formula (190) holds.

Finding the function \(\varphi x\), which depends on finding the quantities \(a\), \(a'\), \(a''\), etc., generally takes quite a long time. But there is a case in which we can find this function quite simply, namely when we suppose
\[\theta'(x,0)=v_tR^{(t)}+R^{(t_1)}.\tag{192}\]

For, putting
\[v_t=\theta x,\quad \frac{R^{(t_1)}}{R^{(t)}}=-\theta_1x,\tag{193}\]
\NFolio{I}{202}the equations
\[\theta'(x_1,e_1)=0,\quad \theta'(x_2,e_2)=0,\quad \ldots \theta'(x_\alpha,e_\alpha)=0\]
can be written as follows:
\[\theta x_1=\omega_1^{t-t_1}\theta_1x_1,\quad \theta x_2=\omega_2^{t-t_1}\theta_1x_2,\quad \ldots \theta x_\alpha=\omega_\alpha^{t-t_1}\theta_1x_\alpha.\tag{194}\]

Suppose now that all the coefficients in \(\theta x\) are indeterminate quantities. Then the function \(\theta x\) is of degree \(\alpha-1\). So we have to find an integral function of \(x\) of degree \(\alpha-1\) which, for the \(\alpha\) particular values \(x_1\), \(x_2\), \(\ldots x_\alpha\) of \(x\), has the \(\alpha\) corresponding values
\[\omega_1^{t-t_1}\theta_1x_1,\quad \omega_2^{t-t_1}\theta_1x_2,\quad \ldots \omega_\alpha^{t-t_1}\theta_1x_\alpha.\]
Now, as we know, the function \(\theta x\) then has the following value:
\[\theta x=\left\{\begin{aligned} &\frac{(x-x_2)(x-x_3)\cdots(x-x_\alpha)}{(x_1-x_2)(x_1-x_3)\cdots(x_1-x_\alpha)}\omega_1^{t-t_1}\theta_1x_1\\ +&\frac{(x-x_1)(x-x_3)\cdots(x-x_\alpha)}{(x_2-x_1)(x_2-x_3)\cdots(x_2-x_\alpha)}\omega_2^{t-t_1}\theta_1x_2+\cdots\\ +&\frac{(x-x_1)(x-x_2)\cdots(x-x_{\alpha-1})}{(x_\alpha-x_1)(x_\alpha-x_2)\cdots(x_\alpha-x_{\alpha-1})}\omega_\alpha^{t-t_1}\theta_1x_\alpha. \end{aligned}\right.\tag{195}\]

Denoting this function by \(\theta'x\), the most general function that can satisfy equations (194) is
\[\theta x=\theta'x+(x-x_1)(x-x_2)\cdots(x-x_\alpha)\theta''x,\tag{196}\]
with \(\theta''x\) any integral function.

Having determined \(\theta x\) in this way, we get \(\theta'(x,m)\) from the equation
\[\theta'(x,m)=\omega^{tm}\theta xR^{(t)}+\omega^{mt_1}R^{(t_1)},\tag{197}\]
and the function \(\varphi x\) from equation (185).

We have now set out what holds in general for the functions \(\int\frac{fx.dx}{f_2x.s_m}\), whatever form the function \(s_m\) may have.

Let us now consider a few particular cases:

A) First, let \(n=1\).

In this case the number of functions \(s_0\), \(s_1\), \(s_2\), \(\ldots s_{n-1}\) reduces to one; that is, we have only the function \(s_0\), which by equation (156) reduces to one.

\NFolio{I}{203}So we have
\[s_0=1,\quad \psi x=\int\frac{fx.dx}{f_2x}.\]

Equation (147) gives \(R^{(0)}=1\), and equation (184) gives
\[\theta'(x,0)=v_0R^{(0)}=v_0(x).\]
We then get the function \(\varphi x\) from (185), namely,
\[\varphi x=\log v_0(x).\]

Equations (182), which determine
\[x_1,\quad x_2,\quad \ldots x_\alpha,\]
are
\[v_0(x_1)=0,\quad v_0(x_2)=0,\quad \ldots v_0(x_\alpha)=0,\tag{198}\]
and the one that gives \(z_1\), \(z_2\), \(\ldots z_\theta\) is
\[\frac{v_0(z)}{(z-x_1)(z-x_2)\cdots(z-x_\alpha)}=0.\tag{199}\]

With this settled, the general formula (179) becomes, on noting that \(m=0\),
\[\begin{aligned} &\psi x_1+\psi x_2+\cdots+\psi x_\alpha+\psi z_1+\psi z_2+\cdots+\psi z_\theta\\ &\qquad\qquad=C-\Pi\frac{fx}{f_2x}\log v_0(x)+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{f\beta}{f_2^{(\nu)}\beta}\log v_0(\beta)\right). \end{aligned}\tag{200}\]
Equations (198) and (199) give
\[v_0(x)=a(x-x_1)(x-x_2)(x-x_3)\ldots(x-x_\alpha).(x-z_1)(x-z_2)\ldots(x-z_\theta).\]

By equation (172) it is clear that we can put \(\theta=0\). Then, putting \(\nu=1\) at the same time, we have
\[\sum\psi x=\left\{\begin{aligned} &C-\Pi\frac{fx}{f_2x}[\log a+\log(x-x_1)+\log(x-x_2)+\cdots+\log(x-x_\alpha)]\\ &\quad+\sum\frac{f\beta}{f_2'\beta}[\log a+\log(\beta-x_1)+\log(\beta-x_2)+\cdots+\log(\beta-x_\alpha)]. \end{aligned}\right.\]

Putting \(\alpha=1\) gives
\[\int\frac{fx_1.dx_1}{f_2x_1}=C-\Pi\frac{fx}{f_2x}\log(x-x_1)+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{f\beta}{f_2^{(\nu)}\beta}\log(\beta-x_1)\right),\tag{201}\]
a formula that is easy to verify. As we see, it gives the integral of any rational differential.

\NFolio{I}{204}B) Next, let \(n=2\), \(R=r_1^{\frac{1}{2}}r_2^{\frac{1}{2}}\), \(\alpha_1=1\), \(\alpha_2=0\). In this case we have
\[\begin{gathered} s_0=1,\quad s_1=(r_1r_2)^{\frac{1}{2}},\quad R^{(0)}=r_1^{\frac{1}{2}},\quad R^{(1)}=r_2^{\frac{1}{2}},\\ \theta'(x,0)=v_0r_1^{\frac{1}{2}}+v_1r_2^{\frac{1}{2}},\quad \theta'(x,1)=v_0r_1^{\frac{1}{2}}-v_1r_2^{\frac{1}{2}},\quad \omega=-1. \end{gathered}\]

The function \(\varphi x\), on putting \(m=1\), is
\[\varphi x=\log\theta'(x,0)-\log\theta'(x,1)=\log\frac{\theta'(x,0)}{\theta'(x,1)},\]
so
\[\varphi x=\log\frac{v_0r_1^{\frac{1}{2}}+v_1r_2^{\frac{1}{2}}}{v_0r_1^{\frac{1}{2}}-v_1r_2^{\frac{1}{2}}}.\]

With this settled, putting \(v_0(x)\) and \(v_1(x)\) in place of \(v_0\) and \(v_1\), and setting
\[r_1=\varphi_0x,\quad r_2=\varphi_1x,\]
formula (179) becomes, on putting \(m=1\),
\[\begin{aligned} &\sum\omega\psi x+\sum\pi\psi z=C-\Pi\frac{fx}{f_2x\sqrt{\varphi_0x.\varphi_1x}}\log\left(\frac{v_0(x)\sqrt{\varphi_0x}+v_1(x)\sqrt{\varphi_1x}}{v_0(x)\sqrt{\varphi_0x}-v_1(x)\sqrt{\varphi_1x}}\right)\\ &\qquad\qquad+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\frac{f\beta}{f_2^{(\nu)}\beta.\sqrt{\varphi_0\beta.\varphi_1\beta}}\log\left(\frac{v_0(\beta)\sqrt{\varphi_0\beta}+v_1(\beta)\sqrt{\varphi_1\beta}}{v_0(\beta)\sqrt{\varphi_0\beta}-v_1(\beta)\sqrt{\varphi_1\beta}}\right), \end{aligned}\tag{202}\]
where
\[\psi x=\int\frac{fx.dx}{f_2x\sqrt{\varphi_0x.\varphi_1x}}.\]

The functions \(v_0(x)\) and \(v_1(x)\) are determined by the equations
\[\begin{aligned} &v_0(x_1)\sqrt{\varphi_0x_1}+\omega_1v_1(x_1)\sqrt{\varphi_1x_1}=0,\\ &v_0(x_2)\sqrt{\varphi_0x_2}+\omega_2v_1(x_2)\sqrt{\varphi_1x_2}=0,\quad\text{etc.},\end{aligned}\]
and \(z_1\), \(z_2\), \(\ldots z_\theta\) by equation (181), which becomes
\[\frac{[v_0(z)]^2\varphi_0z-[v_1(z)]^2\varphi_1z}{(z-x_1)(z-x_2)\cdots(z-x_\alpha)}=0.\tag{203}\]

The quantities \(\omega_1\), \(\omega_2\), \(\ldots \omega_\alpha\) are each equal to \(+1\) or \(-1\), and \(\pi_1\), \(\pi_2\), \(\ldots \pi_\theta\), which are of the same form, are determined by
\[\pi_1=-\frac{v_0(z_1)\sqrt{\varphi_0z_1}}{v_1(z_1)\sqrt{\varphi_1z_1}},\quad \pi_2=-\frac{v_0(z_2)\sqrt{\varphi_0z_2}}{v_1(z_2)\sqrt{\varphi_1z_2}},\quad \ldots.\]

\NFolio{I}{205}The least value of \(\theta\) is found from equation (172) by noting that
\[k_1=1,\quad k_2=1.\]
We have
\[\theta=\frac{1}{2}hr_1+\frac{1}{2}hr_2-\frac{n'}{2}=\frac{1}{2}[h(r_1r_2)-n'],\]
where \(n'\) is the greatest common divisor of \(2\) and \(hr_1+hr_2\); so if
\[h(\varphi_0x.\varphi_1x)=2m-1,\]
or
\[h(\varphi_0x.\varphi_1x)=2m,\]
we get the same value for \(\theta\), namely,
\[\theta=m-1.\]
As for the values of \(v_0\) and \(v_1\), we have equation (176), namely, if \(\varrho=1\),
\[hv_0=hv_1+Eh\frac{R^{(1)}}{R^{(0)}}=hv_1+E\frac{1}{2}(h\varphi_1x-h\varphi_0x).\]
So in the case where \(h(\varphi_0x.\varphi_1x)=2m-1\),
\[hv_0=hv_1+\frac{1}{2}(h\varphi_1x-h\varphi_0x)-\frac{1}{2},\]
and in the case where \(h(\varphi_0x.\varphi_1x)=2m\),
\[hv_0=hv_1+\frac{1}{2}(h\varphi_1x-h\varphi_0x).\]

For the values of \(\mu\) and \(\alpha\) we have, by equations (173) and (174),
\[\begin{aligned} \mu&=2hv_1+h\varphi_1x,\\ \alpha&=2hv_1+h\varphi_1x-m+1. \end{aligned}\]

If \(m=1\), we have \(\theta=0\), so then
\[\sum\omega\psi x=v.\]
In this case
\[\psi x=\int\frac{fx.dx}{f_2x.\sqrt{R}},\]
where \(R\) is of the first or second degree.

This integral can thus be expressed by algebraic and logarithmic functions, as we see by putting
\[\begin{gathered} \varphi_0x=\varepsilon_0x+\delta_0,\quad \varphi_1x=\varepsilon_1x+\delta_1,\quad f_2x=(x-\beta)^\nu,\\ v_1(x)=1,\quad v_0(x)=a. \end{gathered}\]
\NFolio{I}{206}We then have
\[a=-\frac{\omega_1\sqrt{\varphi_1x_1}}{\sqrt{\varphi_0x_1}}=v_0(x),\]
so substituting and putting \(\omega_1=1\) gives
\[\begin{aligned} &\qquad\qquad\int\frac{fx_1.dx_1}{(x_1-\beta)^\nu\sqrt{(\varepsilon_0x_1+\delta_0)(\varepsilon_1x_1+\delta_1)}}=C\\ &+\Pi\left(\frac{fx}{(x-\beta)^\nu.\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1x+\delta_1)}}\log\frac{\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1x_1+\delta_1)}+\sqrt{(\varepsilon_0x_1+\delta_0)(\varepsilon_1x+\delta_1)}}{\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1x_1+\delta_1)}-\sqrt{(\varepsilon_0x_1+\delta_0)(\varepsilon_1x+\delta_1)}}\right)\\ &-\frac{1}{\Gamma\nu}\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{f\beta}{\sqrt{(\varepsilon_0\beta+\delta_0)(\varepsilon_1\beta+\delta_1)}}\log\frac{\sqrt{(\varepsilon_0\beta+\delta_0)(\varepsilon_1x_1+\delta_1)}+\sqrt{(\varepsilon_1\beta+\delta_1)(\varepsilon_0x_1+\delta_0)}}{\sqrt{(\varepsilon_0\beta+\delta_0)(\varepsilon_1x_1+\delta_1)}-\sqrt{(\varepsilon_1\beta+\delta_1)(\varepsilon_0x_1+\delta_0)}}\right). \end{aligned}\tag{204}\]
Let, for example, \(\nu=0\), \(fx_1=1\). Then, putting \(z\) in place of \(x_1\), we have
\[\begin{aligned} &\int\frac{dz}{\sqrt{(\varepsilon_0z+\delta_0)(\varepsilon_1z+\delta_1)}}=\\ &\quad C+\Pi\left(\frac{1}{\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1x+\delta_1)}}\log\frac{\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1z+\delta_1)}+\sqrt{(\varepsilon_1x+\delta_1)(\varepsilon_0z+\delta_0)}}{\sqrt{(\varepsilon_0x+\delta_0)(\varepsilon_1z+\delta_1)}-\sqrt{(\varepsilon_1x+\delta_1)(\varepsilon_0z+\delta_0)}}\right)\\ &\quad=C+\Pi\left\{\left(\frac{1}{x}\frac{1}{\sqrt{\varepsilon_0\varepsilon_1}}+\cdots\right)\log\left(\frac{\sqrt{\varepsilon_0}\sqrt{\varepsilon_1z+\delta_1}+\sqrt{\varepsilon_1}\sqrt{\varepsilon_0z+\delta_0}}{\sqrt{\varepsilon_0}\sqrt{\varepsilon_1z+\delta_1}-\sqrt{\varepsilon_1}\sqrt{\varepsilon_0z+\delta_0}}+\cdots\right)\right\}, \end{aligned}\]
so
\[\int\frac{dz}{\sqrt{(\varepsilon_0z+\delta_0)(\varepsilon_1z+\delta_1)}}=C+\frac{1}{\sqrt{\varepsilon_0\varepsilon_1}}\log\frac{\sqrt{\varepsilon_0}\sqrt{\varepsilon_1z+\delta_1}+\sqrt{\varepsilon_1}\sqrt{\varepsilon_0z+\delta_0}}{\sqrt{\varepsilon_0}\sqrt{\varepsilon_1z+\delta_1}-\sqrt{\varepsilon_1}\sqrt{\varepsilon_0z+\delta_0}}.\]

If \(m=2\), we have \(\theta=1\),
\[h(\varphi_0x.\varphi_1x)=3\quad\text{or}\quad 4.\]

In this case we thus have
\[\sum\omega\psi x=v-\pi_1\psi z_1=\omega_1\psi x_1+\omega_2\psi x_2+\cdots+\omega_\alpha\psi x_\alpha,\tag{205}\]
and the function \(\psi x\) is an elliptic function.

We get the value of \(z_1\) at once from equation (203).

For, putting
\[(v_0z)^2\varphi_0z-(v_1z)^2\varphi_1z=A+\cdots+Bz^{\alpha+1},\]
we have
\[x_1x_2\ldots x_\alpha z_1=\frac{A}{B}(-1)^{\alpha+1},\]
so
\[z_1=\frac{A}{B}\frac{(-1)^{\alpha+1}}{x_1x_2\ldots x_\alpha}.\]
\NFolio{I}{207}It is clear that \(\frac{A}{B}\) is a rational function of \(x_1\), \(x_2\), \(\ldots x_\alpha\), \(\sqrt{\varphi_0x_1}\), \(\sqrt{\varphi_0x_2}\), \(\ldots \sqrt{\varphi_0x_\alpha}\), \(\sqrt{\varphi_1x_1}\), \(\sqrt{\varphi_1x_2}\), \(\ldots \sqrt{\varphi_1x_\alpha}\).

Let, for example,
\[\varphi_0x=1,\quad \varphi_1x=\alpha_0+\alpha_1x+\alpha_2x^2+\alpha_3x^3,\quad v_1x=1,\quad v_0x=a_0+a_1x.\]
We find the equations
\[\begin{gathered} v_0(x_1)=-\omega_1\sqrt{\varphi_1x_1},\quad v_0x_2=-\omega_2\sqrt{\varphi_1x_2},\\ v_0(x)=-\omega_1\frac{x-x_2}{x_1-x_2}\sqrt{\varphi_1x_1}-\omega_2\frac{x-x_1}{x_2-x_1}\sqrt{\varphi_1x_2},\\ a_0=\omega_1\frac{x_2}{x_1-x_2}\sqrt{\varphi_1x_1}+\omega_2\frac{x_1}{x_2-x_1}\sqrt{\varphi_1x_2}=\frac{\omega_1x_2\sqrt{\varphi_1x_1}-\omega_2x_1\sqrt{\varphi_1x_2}}{x_1-x_2},\\ a_1=-\omega_1\frac{1}{x_1-x_2}\sqrt{\varphi_1x_1}-\omega_2\frac{1}{x_2-x_1}\sqrt{\varphi_1x_2}=\frac{\omega_2\sqrt{\varphi_1x_2}-\omega_1\sqrt{\varphi_1x_1}}{x_1-x_2}. \end{gathered}\]
Likewise we find
\[A=a_0^2-\alpha_0,\quad B=-\alpha_3,\]
so
\[z_1=\frac{1}{x_1x_2}\frac{(a_0^2-\alpha_0)}{\alpha_3}=\frac{1}{\alpha_3x_1x_2}\left(\frac{x_2^2\varphi_1x_1+x_1^2\varphi_1x_2-2\omega_1\omega_2.x_1x_2\sqrt{\varphi_1x_1.\varphi_1x_2}}{(x_1-x_2)^2}-\alpha_0\right).\]
If we put
\[\omega_1=1,\quad \omega_2=\pm1,\]
equation (205) therefore becomes
\[\begin{aligned} &\psi x_1\pm\psi x_2=\pm\psi z+C\\ &\qquad-\Pi\left(\frac{fx}{f_2x.\sqrt{\varphi x}}\log Fx\right)+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{f\beta}{f_2^{(\nu)}\beta\sqrt{\varphi\beta}}\log F\beta\right), \end{aligned}\tag{206}\]
where
\[\begin{gathered} \psi x=\int\frac{fx.dx}{f_2x.\sqrt{\alpha_0+\alpha_1x+\alpha_2x^2+\alpha_3x^3}},\quad \varphi x=\alpha_0+\alpha_1x+\alpha_2x^2+\alpha_3x^3,\\ z=\frac{(x_2\sqrt{\varphi x_1}\mp x_1\sqrt{\varphi x_2})^2-\alpha_0(x_1-x_2)^2}{\alpha_3x_1x_2(x_1-x_2)^2},\\ Fx=\frac{-\frac{x-x_2}{x_1-x_2}\sqrt{\varphi x_1}\mp\frac{x-x_1}{x_2-x_1}\sqrt{\varphi x_2}+\sqrt{\varphi x}}{-\frac{x-x_2}{x_1-x_2}\sqrt{\varphi x_1}\mp\frac{x-x_1}{x_2-x_1}\sqrt{\varphi x_2}-\sqrt{\varphi x}}, \end{gathered}\]
or
\[Fx=\frac{\frac{\sqrt{\varphi x_1}}{(x_1-x)(x_1-x_2)}\pm\frac{\sqrt{\varphi x_2}}{(x_2-x)(x_2-x_1)}+\frac{\sqrt{\varphi x}}{(x-x_1)(x-x_2)}}{\frac{\sqrt{\varphi x_1}}{(x_1-x)(x_1-x_2)}\pm\frac{\sqrt{\varphi x_2}}{(x_2-x)(x_2-x_1)}-\frac{\sqrt{\varphi x}}{(x-x_1)(x-x_2)}}.\]
\NFolio{I}{208}For \(f_2x=x-\beta\), \(fx=1\), we have
\[\psi x_1\pm\psi x_2=\pm\psi z+C+\frac{1}{\sqrt{\varphi\beta}}\log F\beta,\quad\text{where}\quad \psi x=\int\frac{dx}{(x-\beta)\sqrt{\varphi x}},\]
and for \(f_2x=1\), \(fx=1\),
\[\psi x_1\pm\psi x_2=\pm\psi z+C,\quad\text{where}\quad \psi x=\int\frac{dx}{\sqrt{\varphi x}}.\]

Now let \(m=3\). We have \(\theta=2\), and \(h(\varphi_0x.\varphi_1x)=5\) or \(6\). Thus in this case we have
\[\psi x=\int\frac{fx.dx}{f_2x\sqrt{R}},\]
where \(R\) is a polynomial of the fifth or sixth degree, and
\[\omega_1\psi x_1+\omega_2\psi x_2+\cdots+\omega_\alpha\psi x_\alpha=v-\pi_1\psi z_1-\pi_2\psi z_2.\]

These functions \(z_1\), \(z_2\) are the two roots of an equation of the second degree whose coefficients are rational functions of \(x_1\), \(x_2\), \(x_3\ldots\) and \(\sqrt{R_1}\), \(\sqrt{R_2}\), \(\sqrt{R_3}\ldots\), where \(R_1\), \(R_2\), \(R_3\ldots\) denote the values of \(R\) corresponding to \(x_1\), \(x_2\), \(x_3\ldots\).

As particular cases I shall mention only the following:

1. When \(fx=A_0+A_1x\), \(f_2x=1\). Then we have
\[\psi x=\int\frac{(A_0+A_1x)dx}{\sqrt{\alpha_0+\alpha_1x+\cdots+\alpha_5x^5+\alpha_6x^6}}\]
and
\[\pm\psi x_1\pm\psi x_2\pm\psi x_3\pm\ldots\pm\psi x_\alpha=\pm\psi z_1\pm\psi z_2+C.\]

2. When \(\varphi_0x=1\), \(\varphi_1x=\alpha_0+\alpha_1x+\alpha_2x^2+\alpha_3x^3+\alpha_4x^4+\alpha_5x^5=\varphi x\), \(v_0x=a_0+a_1x+a_2x^2\), \(v_1x=1\).

Then it is easy to find
\[v_0x=\mp\frac{(x-x_2)(x-x_3)}{(x_1-x_2)(x_1-x_3)}\sqrt{\varphi x_1}\mp\frac{(x-x_1)(x-x_3)}{(x_2-x_1)(x_2-x_3)}\sqrt{\varphi x_2}\mp\frac{(x-x_1)(x-x_2)}{(x_3-x_1)(x_3-x_2)}\sqrt{\varphi x_3}\]
and
\[\begin{aligned} &\pm\psi x_1\pm\psi x_2\pm\psi x_3=\pm\psi z_1\pm\psi z_2+C\\ &\qquad\qquad-\Pi\frac{fx}{f_2x\sqrt{\varphi x}}\log\frac{F_0x}{F_1x}+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{f\beta}{f_2^{(\nu)}\beta\sqrt{\varphi\beta}}\log\frac{F_0\beta}{F_1\beta}\right\}, \end{aligned}\]
where
\[\psi x=\int\frac{fx.dx}{f_2x.\sqrt{\varphi x}}\]
\NFolio{I}{209}and
\[\frac{F_0x}{F_1x}=\frac{\frac{\pm\sqrt{\varphi x_1}}{(x_1-x)(x_1-x_2)(x_1-x_3)}+\frac{\pm\sqrt{\varphi x_2}}{(x_2-x)(x_2-x_1)(x_2-x_3)}+\frac{\pm\sqrt{\varphi x_3}}{(x_3-x)(x_3-x_1)(x_3-x_2)}+\frac{\sqrt{\varphi x}}{(x-x_1)(x-x_2)(x-x_3)}}{\frac{\pm\sqrt{\varphi x_1}}{(x_1-x)(x_1-x_2)(x_1-x_3)}+\frac{\pm\sqrt{\varphi x_2}}{(x_2-x)(x_2-x_1)(x_2-x_3)}+\frac{\pm\sqrt{\varphi x_3}}{(x_3-x)(x_3-x_1)(x_3-x_2)}-\frac{\sqrt{\varphi x}}{(x-x_1)(x-x_2)(x-x_3)}}.\]
\(z_1\) and \(z_2\) are the roots of the equation
\[\frac{(v_0z)^2-\varphi z}{(z-x_1)(z-x_2)(z-x_3)}=0.\]

Putting \(v_1=1\) in the general formula (202), we have
\[v_0x=\left\{\begin{aligned} &-\omega_1\frac{(x-x_2)\cdots(x-x_\alpha)}{(x_1-x_2)\cdots(x_1-x_\alpha)}\sqrt{\frac{\varphi_1x_1}{\varphi_0x_1}}-\omega_2\frac{(x-x_1)(x-x_3)\cdots(x-x_\alpha)}{(x_2-x_1)(x_2-x_3)\cdots(x_2-x_\alpha)}\sqrt{\frac{\varphi_1x_2}{\varphi_0x_2}}\\ &\qquad\qquad-\cdots-\omega_\alpha\frac{(x-x_1)\cdots(x-x_{\alpha-1})}{(x_\alpha-x_1)\cdots(x_\alpha-x_{\alpha-1})}\sqrt{\frac{\varphi_1x_\alpha}{\varphi_0x_\alpha}}, \end{aligned}\right.\]
and from this,
\[\sum\omega\psi x+\sum\pi\psi z=\left\{\begin{aligned} &C-\Pi\left(\frac{fx}{f_2x.\sqrt{\varphi_0x.\varphi_1x}}\log\frac{F_0x}{F_1x}\right)\\ &+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{f\beta}{f_2^{(\nu)}\beta.\sqrt{\varphi_0\beta.\varphi_1\beta}}\log\frac{F_0\beta}{F_1\beta}\right), \end{aligned}\right.\]
where
\[F_0x=\left\{\begin{aligned} &\frac{\omega_1\sqrt{\frac{\varphi_1x_1}{\varphi_0x_1}}}{(x_1-x)(x_1-x_2)\cdots(x_1-x_\alpha)}+\frac{\omega_2\sqrt{\frac{\varphi_1x_2}{\varphi_0x_2}}}{(x_2-x)(x_2-x_1)\cdots(x_2-x_\alpha)}+\cdots\\ +&\frac{\omega_\alpha\sqrt{\frac{\varphi_1x_\alpha}{\varphi_0x_\alpha}}}{(x_\alpha-x)(x_\alpha-x_1)\cdots(x_\alpha-x_{\alpha-1})}+\frac{\sqrt{\frac{\varphi_1x}{\varphi_0x}}}{(x-x_1)(x-x_2)\cdots(x-x_\alpha)} \end{aligned}\right.\]
and
\[F_1x=\left\{\begin{aligned} &\frac{\omega_1\sqrt{\frac{\varphi_1x_1}{\varphi_0x_1}}}{(x_1-x)(x_1-x_2)\cdots(x_1-x_\alpha)}+\frac{\omega_2\sqrt{\frac{\varphi_1x_2}{\varphi_0x_2}}}{(x_2-x)(x_2-x_1)\cdots(x_2-x_\alpha)}+\cdots\\ +&\frac{\omega_\alpha\sqrt{\frac{\varphi_1x_\alpha}{\varphi_0x_\alpha}}}{(x_\alpha-x)(x_\alpha-x_1)\cdots(x_\alpha-x_{\alpha-1})}-\frac{\sqrt{\frac{\varphi_1x}{\varphi_0x}}}{(x-x_1)(x-x_2)\cdots(x-x_\alpha)}. \end{aligned}\right.\]
\(z_1\), \(z_2\), \(\ldots z_\theta\) are the roots of the equation
\[\frac{v_0^2.\varphi_0z-\varphi_1z}{(z-x_1)(z-x_2)\cdots(z-x_\alpha)}=0.\]

Putting \(f_2x=1\) in the same general formula, we have
\[\sum\omega\psi x+\sum\pi\psi z=C-\Pi\left(\frac{fx}{\sqrt{\varphi_0x.\varphi_1x}}\log\frac{v_0x\sqrt{\varphi_0x}+v_1x\sqrt{\varphi_1x}}{v_0x\sqrt{\varphi_0x}-v_1x\sqrt{\varphi_1x}}\right),\]
\NFolio{I}{210}where
\[\psi x=\int\frac{fx.dx}{\sqrt{\varphi_0x.\varphi_1x}}.\]
If \(fx\) is of the \((m-2)\)th degree, we have
\[\sum\omega\psi x+\sum\pi\psi z=C.\]
If we put \(f_2x=x-\beta\), \(fx=1\), we have
\[\sum\omega\psi x+\sum\pi\psi z=C+\frac{1}{\sqrt{\varphi_0\beta.\varphi_1\beta}}\log\frac{v_0\beta\sqrt{\varphi_0\beta}+v_1\beta\sqrt{\varphi_1\beta}}{v_0\beta\sqrt{\varphi_0\beta}-v_1\beta\sqrt{\varphi_1\beta}},\]
where
\[\psi x=\int\frac{dx}{(x-\beta)\sqrt{\varphi_0x.\varphi_1x}}.\]

C) Third, let \(n=3\), \(R=r_1^{\frac{1}{3}}r_2^{\frac{2}{3}}\), \(\alpha_1=0\), \(\alpha_2=0\).

Then we have
\[\begin{gathered} s_0=1,\quad s_1=r_1^{\frac{1}{3}}r_2^{\frac{2}{3}},\quad s_2=r_1^{\frac{2}{3}}r_2^{\frac{1}{3}},\quad R^{(0)}=s_0,\quad R^{(1)}=s_1,\quad R^{(2)}=s_2,\\ \theta'(x,0)=v_0+v_1r_1^{\frac{1}{3}}r_2^{\frac{2}{3}}+v_2r_1^{\frac{2}{3}}r_2^{\frac{1}{3}},\\ \theta'(x,1)=v_0+\omega v_1r_1^{\frac{1}{3}}r_2^{\frac{2}{3}}+\omega^2v_2r_1^{\frac{2}{3}}r_2^{\frac{1}{3}},\\ \theta'(x,2)=v_0+\omega^2v_1r_1^{\frac{1}{3}}r_2^{\frac{2}{3}}+\omega v_2r_1^{\frac{2}{3}}r_2^{\frac{1}{3}},\\ \varphi x=\log\theta'(x,0)+\omega^{-m}\log\theta'(x,1)+\omega^{-2m}\log\theta'(x,2),\\ \theta'(x,0)\theta'(x,1)\theta'(x,2)=v_0^3+v_1^3r_1r_2^2+v_2^3r_1^2r_2-3v_0v_1v_2r_1r_2. \end{gathered}\]

So putting \(m=1\), \(r_1=\varphi_0x\), \(r_2=\varphi_1x\), \(v_0=v_0(x)\), \(v_1=v_1(x)\), \(v_2=v_2(x)\), formula (179) becomes
\[\begin{aligned} &\sum\omega\psi x+\sum\pi\psi z\\ &\quad=C-\Pi\frac{fx}{f_2x.(\varphi_0x)^{\frac{1}{3}}(\varphi_1x)^{\frac{2}{3}}}[\log(F_0x)+\omega^2\log(F_1x)+\omega\log(F_2x)]\\ &+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{f\beta}{f_2^{(\nu)}\beta.(\varphi_0\beta)^{\frac{1}{3}}(\varphi_1\beta)^{\frac{2}{3}}}[\log(F_0\beta)+\omega\log(F_1\beta)+\omega^2\log(F_2\beta)]\right\}, \end{aligned}\]
where
\[\psi x=\int\frac{fx.dx}{f_2x.(\varphi_0x)^{\frac{1}{3}}(\varphi_1x)^{\frac{2}{3}}},\]
\NFolio{I}{211}\[\begin{aligned} F_0x&=v_0(x)+v_1(x)(\varphi_0x)^{\frac{1}{3}}(\varphi_1x)^{\frac{2}{3}}+v_2(x)(\varphi_0x)^{\frac{2}{3}}(\varphi_1x)^{\frac{1}{3}},\\ F_1x&=v_0(x)+\omega v_1(x)(\varphi_0x)^{\frac{1}{3}}(\varphi_1x)^{\frac{2}{3}}+\omega^2v_2(x)(\varphi_0x)^{\frac{2}{3}}(\varphi_1x)^{\frac{1}{3}},\\ F_2x&=v_0(x)+\omega^2v_1(x)(\varphi_0x)^{\frac{1}{3}}(\varphi_1x)^{\frac{2}{3}}+\omega v_2(x)(\varphi_0x)^{\frac{2}{3}}(\varphi_1x)^{\frac{1}{3}}. \end{aligned}\]
For the same values of \(x_1\), \(x_2\), \(x_3\), \(\ldots z_1\), \(z_2\), \(\ldots F_0x\), \(F_1x\), \(F_2x\), we also have
\[\begin{aligned} &\quad\sum\omega^2\psi x+\sum\pi^2\psi z=\\ &\qquad C-\Pi\frac{fx}{f_2x.(\varphi_0x)^{\frac{2}{3}}(\varphi_1x)^{\frac{1}{3}}}[\log(F_0x)+\omega\log(F_1x)+\omega^2\log(F_2x)]\\ &+\sum\nu\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left\{\frac{f\beta}{f_2^{(\nu)}\beta.(\varphi_0\beta)^{\frac{2}{3}}(\varphi_1\beta)^{\frac{1}{3}}}[\log(F_0\beta)+\omega^2\log(F_1\beta)+\omega\log(F_2\beta)]\right\}. \end{aligned}\]

The functions \(z_1\), \(z_2\), \(\ldots z_\theta\) are the roots of the equation
\[\frac{[v_0(z)]^3+[v_1(z)]^3\varphi_0z(\varphi_1z)^2+[v_2(z)]^3(\varphi_0z)^2(\varphi_1z)-3v_0(z).v_1(z).v_2(z).\varphi_0z.\varphi_1z}{(z-x_1)(z-x_2)(z-x_3)\cdots(z-x_{\alpha-1})(z-x_\alpha)}=0.\]

By equation (172), the least value is
\[\theta=hr_1+hr_2+1-\frac{3+n'}{2}.\]
Here \(k_1=1\), \(k_2=1\), and \(n'\) is the greatest common divisor of \(3\) and \(hr_1+2hr_2\).

First let \(hr_1+2hr_2=3m\). We have \(n'=3\) and \(\theta=h(\varphi_0x.\varphi_1x)-2\).

If \(hr_1+2hr_2=3m-1\) or \(3m-2\), we have \(n'=1\), and hence \(\theta=h(\varphi_0x.\varphi_1x)-1\).

Thus, for example, we have the following corresponding values:
\[\begin{aligned} h(\varphi_0x.\varphi_1x)&=1, 2, 3, 4, 5, 6\ldots\\ \theta&=0, 1, 2, 3, 4, 5\ldots\quad\text{when}\quad h\varphi_0x+2h\varphi_1x=3m\pm1\\ \text{and}\quad \theta&=\phantom{0, }0, 1, 2, 3, 4\ldots\quad\text{when}\quad h\varphi_0x+2h\varphi_1x=3m. \end{aligned}\]

\PaperStart{I-13}{2}{I, XIII. The common root of two equations}{1}
\NFolio{I}{212}\PaperNo{XIII.}
\PaperTitle{Finding the quantity that satisfies two given algebraic equations at the same time}
\ShortRule
\Center{Annales de Mathématiques pures et appliquées, edited by Mr. J. D. Gergonne, vol. XVII, Paris 1827.}
\ShortRule
When a quantity satisfies two given algebraic equations at the same time, the two equations have a common factor of the first degree. If we suppose that they have no other common factor than this one, we can always, as we know, express the unknown rationally in terms of the coefficients of the two equations. This is usually done by elimination; but in what follows I shall show that in every case we can calculate at once the value of the unknown, or, more generally still, the value of any rational function of this unknown.

Let
\[\varphi y=p_0+p_1y+p_2y^2+\cdots+p_{m-1}y^{m-1}+y^m=0\tag{1}\]
and
\[\psi y=q_0+q_1y+q_2y^2+\cdots+q_{n-1}y^{n-1}+y^n=0\tag{2}\]
be the two given equations, the first of the \(m\)th and the other of the \(n\)th degree.

Denote the \(n\) roots of (2) by \(y\), \(y_1\), \(y_2\), \(\ldots y_{n-1}\). Substituting them in turn in (1) gives the \(n\) functions
\[\varphi y,\quad\varphi y_1,\quad\varphi y_2,\ldots\varphi y_{n-1}.\tag{3}\]

\NFolio{I}{213}Let
\[\left\{\begin{aligned} R&=\varphi y_1.\varphi y_2.\varphi y_3\ldots\varphi y_{n-2}.\varphi y_{n-1},\\ R_1&=\varphi y.\varphi y_2.\varphi y_3\ldots\varphi y_{n-2}.\varphi y_{n-1},\\ R_2&=\varphi y.\varphi y_1.\varphi y_3\ldots\varphi y_{n-2}.\varphi y_{n-1},\\ &\Dots\\ R_{n-2}&=\varphi y.\varphi y_1.\varphi y_2\ldots\varphi y_{n-3}.\varphi y_{n-1},\\ R_{n-1}&=\varphi y.\varphi y_1.\varphi y_2\ldots\varphi y_{n-3}.\varphi y_{n-2}. \end{aligned}\right.\tag{4}\]

With this settled, let \(fy\) be the rational function of \(y\) whose value we want to determine, and denote by \(\theta y\) any other rational function of \(y\). We have the identity
\[fy.\theta y.R=fy.\theta y.R.\tag{5}\]

Now since \(\varphi y=0\), we have
\[R_1=0,\quad R_2=0,\quad R_3=0,\ldots R_{n-1}=0,\]
and hence
\[tR+t_1R_1+t_2R_2+t_3R_3+\cdots+t_{n-2}R_{n-2}+t_{n-1}R_{n-1}=tR,\]
where \(t\), \(t_1\), \(t_2\), \(\ldots t_{n-2}\), \(t_{n-1}\) are arbitrary quantities.

So, putting first
\[t=\theta y,\quad t_1=\theta y_1,\quad t_2=\theta y_2,\ldots t_{n-1}=\theta y_{n-1}\]
and then
\[t=fy.\theta y,\quad t_1=fy_1.\theta y_1,\quad t_2=fy_2.\theta y_2,\ldots t_{n-1}=fy_{n-1}.\theta y_{n-1},\]
we get the two equations
\[\left\{\begin{aligned} \theta y.R&=\theta y.R+\theta y_1.R_1+\theta y_2.R_2+\cdots+\theta y_{n-1}.R_{n-1},\\ fy.\theta y.R&=fy.\theta y.R+fy_1.\theta y_1.R_1+fy_2.\theta y_2.R_2+\cdots\\ &\quad+fy_{n-1}.\theta y_{n-1}.R_{n-1}. \end{aligned}\right.\tag{6}\]
With this, equation (5) becomes
\[\begin{aligned} &fy(\theta y.R+\theta y_1.R_1+\theta y_2.R_2+\cdots+\theta y_{n-1}.R_{n-1})\\ &\quad=\theta y.fy.R+\theta y_1.fy_1.R_1+\theta y_2.fy_2.R_2+\cdots+\theta y_{n-1}.fy_{n-1}.R_{n-1}. \end{aligned}\]
This equation, on putting for short
\[\left\{\begin{aligned} &\theta y.R+\theta y_1.R_1+\theta y_2.R_2+\cdots+\theta y_{n-1}.R_{n-1}=\sum\theta y.R,\\ &fy.\theta y.R+fy_1.\theta y_1.R_1+fy_2.\theta y_2.R_2+\cdots\\ &\quad+fy_{n-1}.\theta y_{n-1}.R_{n-1}=\sum fy.\theta y.R, \end{aligned}\right.\tag{7}\]
\NFolio{I}{214}becomes
\[fy\sum\theta y.R=\sum fy.\theta y.R,\]
which gives
\[fy=\frac{\sum fy.\theta y.R}{\sum\theta y.R}.\tag{8}\]

Now it is clear that the numerator and denominator of this value of \(fy\) are rational and symmetric functions of the roots \(y\), \(y_1\), \(y_2\), \(y_3\), \(\ldots y_{n-1}\). So by the known formulas we can express them rationally in terms of the coefficients of equations (1) and (2). The same is therefore true of the function \(fy\).

Since the rational function \(\theta y\) is arbitrary, we can choose it to simplify the expression for \(fy\). To do so, let
\[fy=\frac{Fy}{\chi y},\]
where \(Fy\) and \(\chi y\) are two integral functions. Substituting gives
\[\frac{Fy}{\chi y}=\frac{\sum\frac{Fy.\theta y.R}{\chi(y)}}{\sum\theta y.R};\]
so if we suppose \(\theta y=\chi y\), we have
\[\frac{Fy}{\chi y}=\frac{\sum Fy.R}{\sum\chi y.R},\tag{9}\]
and then the numerator and denominator of this function are integral functions of the coefficients of the given equations.

If \(\chi y=1\), we have, for any integral function \(Fy\),
\[Fy=\frac{\sum Fy.R}{\sum R},\tag{10}\]
or
\[Fy=\frac{Fy.R+Fy_1.R_1+Fy_2.R_2+\cdots+Fy_{n-1}.R_{n-1}}{R+R_1+R_2+\cdots+R_{n-1}}.\]
But we can simplify the expression for \(Fy\) a great deal further, as follows:

Denote by \(\psi'y\) the derivative of \(\psi y\) with respect to \(y\), and put
\[\theta y=\frac{1}{\psi'y}.\]
Equation (8) gives \NFolio{I}{215}\[Fy=\frac{\sum\frac{FyR}{\psi'y}}{\sum\frac{R}{\psi'y}}.\tag{11}\]
With this settled, we can first express \(R\) by an integral function of \(y\). For if we put
\[(z-y_1)(z-y_2)\cdots(z-y_{n-1})=z^{n-1}+v_{n-2}z^{n-2}+v_{n-3}z^{n-3}+\cdots+v_0=0,\]
we can transform \(R\), which is an integral and symmetric function of \(y_1\), \(y_2\), \(y_3\), \(\ldots y_{n-1}\), into an integral function of the coefficients \(v_0\), \(v_1\), \(v_2\), \(\ldots v_{n-2}\).

Now we have
\[\begin{aligned} &(v_0+v_1z+v_2z^2+\cdots+v_{n-2}z^{n-2}+z^{n-1})(z-y)\\ &\quad=q_0+q_1z+q_2z^2+\cdots+q_{n-1}z^{n-1}+z^n=z^n+(v_{n-2}-y)z^{n-1}\\ &\quad\quad+(v_{n-3}-yv_{n-2})z^{n-2}+(v_{n-4}-yv_{n-3})z^{n-3}+\cdots,\end{aligned}\]
so
\[\begin{aligned} v_{n-2}&=q_{n-1}+y,\\ v_{n-3}&=q_{n-2}+y.v_{n-2},\\ v_{n-4}&=q_{n-3}+y.v_{n-3},\\ &\Dots,\end{aligned}\]
from which it follows that \(v_0\), \(v_1\), \(v_2\), \(\ldots v_{n-2}\) are integral functions of \(y\). So the function \(R\) is too. It is therefore of the form
\[R=\varrho_0+\varrho_1y+\varrho_2y^2+\varrho_3y^3+\cdots+\varrho_\mu y^\mu,\tag{12}\]
where it is obvious that \(\varrho_0\), \(\varrho_1\), \(\varrho_2\), \(\ldots\varrho_\mu\) are \emph{integral} functions of the coefficients of equations (1) and (2).

The function \(R\) is of higher degree than \(n-1\); but it is clear that by equation (2) we can eliminate from it all powers of \(y\) higher than the \((n-1)\)th, and put \(R\) in the form
\[R=\varrho_0+\varrho_1y+\varrho_2y^2+\varrho_3y^3+\cdots+\varrho_{n-1}y^{n-1},\]
where \(\varrho_0\), \(\varrho_1\), \(\varrho_2\), \(\ldots\varrho_{n-1}\) are still integral functions of \(p_0\), \(p_1\), \(p_2\), \(\ldots p_{m-1}\), \(q_0\), \(q_1\), \(q_2\), \(\ldots q_{n-1}\).

Multiplying \(R\) by the integral function \(Fy\) gives the function \(Fy.R\), which is likewise an integral function of \(y\). So we can put it in the same form as \(R\); that is, we can set
\[Fy.R=t_0+t_1y+t_2y^2+t_3y^3+\cdots+t_{n-1}y^{n-1},\tag{13}\]
\NFolio{I}{216}where \(t_0\), \(t_1\), \(t_2\), \(\ldots t_{n-1}\) are again integral functions of \(p_0\), \(p_1\), \(p_2\ldots p_{m-1}\), \(q_0\), \(q_1\), \(q_2\), \(\ldots q_{n-1}\).

Once \(R\) is determined by equation (12), it is clear that we have
\[\begin{aligned} R_1&=\varrho_0+\varrho_1y_1+\varrho_2y_1^2+\varrho_3y_1^3+\cdots+\varrho_{n-1}y_1^{n-1},\\ R_2&=\varrho_0+\varrho_1y_2+\varrho_2y_2^2+\varrho_3y_2^3+\cdots+\varrho_{n-1}y_2^{n-1},\\ &\Dots\\ R_{n-1}&=\varrho_0+\varrho_1y_{n-1}+\varrho_2y_{n-1}^2+\varrho_3y_{n-1}^3+\cdots+\varrho_{n-1}y_{n-1}^{n-1}. \end{aligned}\]
Likewise we have
\[\begin{aligned} Fy_1.R_1&=t_0+t_1y_1+t_2y_1^2+t_3y_1^3+\cdots+t_{n-1}y_1^{n-1},\\ Fy_2.R_2&=t_0+t_1y_2+t_2y_2^2+t_3y_2^3+\cdots+t_{n-1}y_2^{n-1},\\ &\Dots\\ Fy_{n-1}.R_{n-1}&=t_0+t_1y_{n-1}+t_2y_{n-1}^2+t_3y_{n-1}^3+\cdots+t_{n-1}y_{n-1}^{n-1}. \end{aligned}\]
Now I say that we have
\[Fy=\frac{t_{n-1}}{\varrho_{n-1}}.\]
For first we have
\[\sum\frac{R}{\psi'y}=\frac{R}{\psi'y}+\frac{R_1}{\psi'y_1}+\frac{R_2}{\psi'y_2}+\cdots+\frac{R_{n-1}}{\psi'y_{n-1}};\]
so substituting the values of \(R\), \(R_1\), \(R_2\), \(\ldots R_{n-1}\) gives
\[\begin{aligned} \sum\frac{R}{\psi'y}=&\varrho_0\left(\frac{1}{\psi'y}+\frac{1}{\psi'y_1}+\frac{1}{\psi'y_2}+\cdots+\frac{1}{\psi'y_{n-1}}\right)\\ &+\varrho_1\left(\frac{y}{\psi'y}+\frac{y_1}{\psi'y_1}+\frac{y_2}{\psi'y_2}+\cdots+\frac{y_{n-1}}{\psi'y_{n-1}}\right)\\ &+\varrho_2\left(\frac{y^2}{\psi'y}+\frac{y_1^2}{\psi'y_1}+\frac{y_2^2}{\psi'y_2}+\cdots+\frac{y_{n-1}^2}{\psi'y_{n-1}}\right)\\ &+\Dots\\ &+\varrho_{n-1}\left(\frac{y^{n-1}}{\psi'y}+\frac{y_1^{n-1}}{\psi'y_1}+\frac{y_2^{n-1}}{\psi'y_2}+\cdots+\frac{y_{n-1}^{n-1}}{\psi'y_{n-1}}\right). \end{aligned}\]

Now \(y\), \(y_1\), \(y_2\), \(\ldots y_{n-1}\) being the roots of equation (2), we have
\[\begin{aligned} \psi'y&=(y-y_1)(y-y_2)(y-y_3)\cdots(y-y_{n-1}),\\ \psi'y_1&=(y_1-y)(y_1-y_2)(y_1-y_3)\cdots(y_1-y_{n-1}),\\ \psi'y_2&=(y_2-y)(y_2-y_1)(y_2-y_3)\cdots(y_2-y_{n-1}),\\ &\Dots,\end{aligned}\]
\NFolio{I}{217}\[\psi'y_{n-1}=(y_{n-1}-y)(y_{n-1}-y_1)(y_{n-1}-y_2)\cdots(y_{n-1}-y_{n-2}).\]
So by a known formula all the coefficients of \(\varrho_0\), \(\varrho_1\), \(\varrho_2\), \(\ldots\varrho_{n-1}\) in the expression for \(\sum\frac{R}{\psi'y}\) vanish except that of \(\varrho_{n-1}\), which reduces to one. So we have
\[\sum\frac{R}{\psi'y}=\varrho_{n-1}.\]
In exactly the same way we can prove that
\[\sum\frac{R.Fy}{\psi'y}=t_{n-1};\]
so by equation (11),
\[Fy=\frac{t_{n-1}}{\varrho_{n-1}},\]
or, writing \(t\) and \(\varrho\) in place of \(t_{n-1}\) and \(\varrho_{n-1}\),
\[Fy=\frac{t}{\varrho}.\tag{14}\]

Now let \(F'y\) be another integral function of \(y\). Supposing that
\[F'y.R=t'y^{n-1}+t_{n-2}'y^{n-2}+t_{n-3}'y^{n-3}+\cdots+t_1'y+t_0',\tag{15}\]
where \(t'\), \(t_{n-2}'\), \(t_{n-3}'\), \(\ldots t_0'\) are integral functions of the quantities \(p_0\), \(p_1\), \(p_2\), \(\ldots p_{m-1}\), \(q_0\), \(q_1\), \(q_2\), \(\ldots q_{n-1}\), we have
\[F'y=\frac{t'}{\varrho}.\tag{16}\]
Comparing (14) and (16) gives
\[\frac{Fy}{F'y}=\frac{t}{t'}.\tag{17}\]
Thus we get the value of any rational function \(\frac{Fy}{F'y}\) by expanding the two functions
\[Fy.R\quad\text{and}\quad F'y.R.\]

Formula (17) is easily turned into a theorem.

The simplest case is when we look only for the value of \(y\). Then we have
\[y=\frac{t}{\varrho},\]
where
\[R=\varrho y^{n-1}+\varrho'y^{n-2}+\cdots\quad\text{and}\quad Ry=ty^{n-1}+t'y^{n-2}+\cdots.\]

\NFolio{I}{218}We can express \(t\) in terms of \(\varrho\) and \(\varrho'\). For by substituting the value of \(R\) we get
\[Ry=\varrho y^n+\varrho'y^{n-1}+\cdots.\]
Now by equation (2) we have
\[y^n=-q_{n-1}y^{n-1}-q_{n-2}y^{n-2}-\cdots;\]
so on substituting,
\[Ry=(\varrho'-\varrho q_{n-1})y^{n-1}+\cdots.\]
In the expansion of \(Ry\), then, the coefficient of \(y^{n-1}\) is
\[\varrho'-\varrho q_{n-1}=t,\]
so
\[y=\frac{\varrho'-\varrho q_{n-1}}{\varrho},\]
or
\[y=-q_{n-1}+\frac{\varrho'}{\varrho}.\tag{18}\]
In this way we need to know only the coefficients of \(y^{n-1}\) and \(y^{n-2}\) in the expansion of
\[R=\varrho y^{n-1}+\varrho'y^{n-2}+\cdots=\varphi y_1.\varphi y_2.\varphi y_3\ldots\varphi y_{n-1}.\]

\Right{Paris, November 2, 1826}
\PaperStart{I-14}{2}{I, XIV. Researches on the binomial series}{1}
\NFolio{I}{219}\PaperNo{XIV.}
\PaperTitle{Researches on the series $1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\frac{m(m-1)(m-2)}{1.2.3}x^3+\cdots$}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. I, Berlin 1826.}
\ShortRule
\Head{1.}
If we examine more closely the reasoning generally used in dealing with infinite series, we find it on the whole rather unsatisfactory, and consequently very few theorems about infinite series can be considered rigorously established. The operations of analysis are usually applied to infinite series in the same way as if the series were finite, which does not seem to me permissible without a separate proof. If, for example, we have to multiply two infinite series, we put
\[\begin{aligned} &(u_0+u_1+u_2+u_3+\cdots)(v_0+v_1+v_2+v_3+\cdots)=u_0v_0+(u_0v_1+u_1v_0)\\ &+(u_0v_2+u_1v_1+u_2v_0)+\cdots+(u_0v_n+u_1v_{n-1}+u_2v_{n-2}+\cdots+u_nv_0)+\cdots.\end{aligned}\]
This equation is quite correct when the series \(u_0+u_1+\cdots\) and \(v_0+v_1+\cdots\) are finite. But if they are infinite, they must first of all converge, for a divergent series has no sum; the series on the right-hand side must converge as well. Only with this restriction is the expression above correct; but, if I am not mistaken, no one has attended to it so far. This is what we propose to do in this memoir. Several similar operations still need to be justified: for example, \NFolio{I}{220}the usual procedures for dividing a quantity by an infinite series, raising an infinite series to a power, or finding its logarithm, its sine, its cosine, and so on.

Another procedure often found in analysis, and one that quite often leads to contradictions, is to use divergent series to find the numerical values of series. A divergent series can never equal a determinate quantity; it is only an expression with certain properties that relate to the operations performed on the series.

Divergent series can sometimes be used successfully as symbols to express this or that proposition in an abbreviated way; but they can never be put in place of determinate quantities. With such a procedure you can prove anything you like, the impossible as well as the possible.

One of the most remarkable series in algebraic analysis is this:
\[\begin{aligned} 1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\frac{m(m-1)(m-2)}{1.2.3}x^3+\cdots&\\ +\frac{m(m-1)(m-2)\cdots[m-(n-1)]}{1.2.3\ldots n}x^n+\cdots&.\end{aligned}\]
When \(m\) is a positive integer, we know that the sum of this series, which is finite in this case, can be expressed as \((1+x)^m\). When \(m\) is not an integer, the series goes on indefinitely and converges or diverges according to the values given to \(m\) and \(x\). In this case we likewise write the equation
\[(1+x)^m=1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots,\]
but then the equality expresses only that the two expressions
\[(1+x)^m \quad\text{and}\quad 1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots\]
have certain properties in common on which, for certain values of \(m\) and \(x\), the numerical equality of the expressions depends. It is supposed that numerical equality always holds when the series converges; but this has not yet been proved. Nor have all the cases in which the series converges even been examined. Even if \NFolio{I}{221}we suppose that the equation above holds, we still have to find the value of \((1+x)^m\), for this expression in general has infinitely many different values, while the series \(1+mx+\cdots\) has only one.

The aim of this memoir is to try to fill a gap by giving a complete solution to the following problem:

“Find the sum of the series
\[1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\frac{m(m-1)(m-2)}{1.2.3}x^3+\cdots\]
for all real or imaginary values of \(x\) and \(m\) for which the series converges.”

\Head{2.}
We will first establish a few theorems we will need about series. Mr. Cauchy's excellent work “Cours d'analyse de l'école polytechnique,” which should be read by every analyst who loves rigor in mathematical research, will be our guide.

\emph{Definition.} Any series
\[v_0+v_1+v_2+\cdots+v_m+\cdots\]
is called convergent if, as \(m\) increases without bound, the sum \(v_0+v_1+\cdots+v_m\) comes indefinitely close to a certain limit. This limit is called \emph{the sum of the series.} Otherwise the series is called divergent, and it has no sum. By this definition, it is necessary and sufficient for a series to converge that, as \(m\) increases without bound, the sum \(v_m+v_{m+1}+\cdots+v_{m+n}\) comes indefinitely close to zero, whatever the value of \(n\).

So in any convergent series the general term \(v_m\) comes indefinitely close to zero\Fn{For brevity, in this memoir we denote by \(\omega\) a quantity that can be smaller than any given quantity.}.

\emph{Theorem} I. Let \(\varrho_0\), \(\varrho_1\), \(\varrho_2\ldots\) be a sequence of positive quantities. If the quotient \(\frac{\varrho_{m+1}}{\varrho_m}\), as \(m\) increases without bound, comes indefinitely close to a limit \(\alpha\) greater than 1, the series \NFolio{I}{222}\[\varepsilon_0\varrho_0+\varepsilon_1\varrho_1+\varepsilon_2\varrho_2+\cdots+\varepsilon_m\varrho_m+\cdots,\]
where \(\varepsilon_m\) is a quantity that does not come indefinitely close to zero as \(m\) increases without bound, is necessarily divergent.

\emph{Theorem} II. If in a series of positive quantities \(\varrho_0+\varrho_1+\varrho_2+\cdots+\varrho_m+\cdots\) the quotient \(\frac{\varrho_{m+1}}{\varrho_m}\), as \(m\) increases without bound, comes indefinitely close to a limit \(\alpha\) less than 1, the series
\[\varepsilon_0\varrho_0+\varepsilon_1\varrho_1+\varepsilon_2\varrho_2+\cdots+\varepsilon_m\varrho_m+\cdots,\]
where \(\varepsilon_0\), \(\varepsilon_1\), \(\varepsilon_2\) and so on are quantities that do not exceed unity, is necessarily convergent.

For by hypothesis we can always take \(m\) large enough that \(\varrho_{m+1}<\alpha\varrho_m\), \(\varrho_{m+2}<\alpha\varrho_{m+1}\), \(\ldots\varrho_{m+n}<\alpha\varrho_{m+n-1}\). It follows that \(\varrho_{m+k}<\alpha^k\varrho_m\) and hence
\[\varrho_m+\varrho_{m+1}+\cdots+\varrho_{m+n}<\varrho_m(1+\alpha+\alpha^2+\cdots+\alpha^n)<\frac{\varrho_m}{1-\alpha},\]
and therefore, a fortiori,
\[\varepsilon_m\varrho_m+\varepsilon_{m+1}\varrho_{m+1}+\cdots+\varepsilon_{m+n}\varrho_{m+n}<\frac{\varrho_m}{1-\alpha}.\]

Now since \(\varrho_{m+k}<\alpha^k\varrho_m\) and \(\alpha<1\), it is clear that \(\varrho_m\), and consequently the sum
\[\varepsilon_m\varrho_m+\varepsilon_{m+1}\varrho_{m+1}+\cdots+\varepsilon_{m+n}\varrho_{m+n},\]
has zero as its limit. The series above therefore converges.

\emph{Theorem} III. Let \(t_0\), \(t_1\), \(t_2\), \(\ldots t_m\ldots\) be a sequence of arbitrary quantities. If \(p_m=t_0+t_1+t_2+\cdots+t_m\) is always less than a definite quantity \(\delta\), we have
\[r=\varepsilon_0t_0+\varepsilon_1t_1+\varepsilon_2t_2+\cdots+\varepsilon_mt_m<\delta\varepsilon_0,\]
where \(\varepsilon_0\), \(\varepsilon_1\), \(\varepsilon_2\ldots\) are decreasing positive quantities.

For we have
\[t_0=p_0,\quad t_1=p_1-p_0,\quad t_2=p_2-p_1\quad\text{etc.},\]
so
\[r=\varepsilon_0p_0+\varepsilon_1(p_1-p_0)+\varepsilon_2(p_2-p_1)+\cdots+\varepsilon_m(p_m-p_{m-1}),\]
or
\[r=p_0(\varepsilon_0-\varepsilon_1)+p_1(\varepsilon_1-\varepsilon_2)+\cdots+p_{m-1}(\varepsilon_{m-1}-\varepsilon_m)+p_m\varepsilon_m.\]
\NFolio{I}{223}Now since the differences \(\varepsilon_0-\varepsilon_1\), \(\varepsilon_1-\varepsilon_2\), \(\ldots\) are positive, the quantity \(r\) is evidently less than \(\delta\varepsilon_0\).

\emph{Definition.} A function \(fx\) is called a \emph{continuous function} of \(x\) between the limits \(x=a\) and \(x=b\) if, for every value of \(x\) between these limits, the quantity \(f(x-\beta)\) comes indefinitely close to the limit \(fx\) as \(\beta\) becomes ever smaller.

\emph{Theorem} IV. If the series
\[f\alpha=v_0+v_1\alpha+v_2\alpha^2+\cdots+v_m\alpha^m+\cdots\]
converges for a certain value \(\delta\) of \(\alpha\), it also converges for every value less than \(\delta\), and as \(\beta\) becomes ever smaller, the function \(f(\alpha-\beta)\) comes indefinitely close to the limit \(f\alpha\), provided that \(\alpha\) is equal to or less than \(\delta\).

Let
\[\begin{gathered} v_0+v_1\alpha+\cdots+v_{m-1}\alpha^{m-1}=\varphi\alpha,\\ v_m\alpha^m+v_{m+1}\alpha^{m+1}+\cdots=\psi\alpha; \end{gathered}\]
then we have
\[\psi\alpha=\left(\frac{\alpha}{\delta}\right)^mv_m\delta^m+\left(\frac{\alpha}{\delta}\right)^{m+1}v_{m+1}\delta^{m+1}+\cdots.\]
So by Theorem III, \(\psi\alpha<\left(\frac{\alpha}{\delta}\right)^mp\), where \(p\) denotes the greatest of the quantities \(v_m\delta^m\), \(v_m\delta^m+v_{m+1}\delta^{m+1}\), \(v_m\delta^m+v_{m+1}\delta^{m+1}+v_{m+2}\delta^{m+2}\) and so on. So for every value of \(\alpha\) equal to or less than \(\delta\), we can take \(m\) large enough to have
\[\psi\alpha=\omega.\]
Now \(f\alpha=\varphi\alpha+\psi\alpha\), so \(f\alpha-f(\alpha-\beta)=\varphi\alpha-\varphi(\alpha-\beta)+\omega\).

Moreover, since \(\varphi\alpha\) is an integral function of \(\alpha\), we can take \(\beta\) small enough to have
\[\varphi\alpha-\varphi(\alpha-\beta)=\omega;\]
so we likewise have
\[f\alpha-f(\alpha-\beta)=\omega,\]
which was to be proved.

\emph{Theorem} V. Let
\[v_0+v_1\delta+v_2\delta^2+\cdots\]
be a convergent series in which \(v_0\), \(v_1\), \(v_2\ldots\) are continuous functions \NFolio{I}{224}of the same variable quantity \(x\) between the limits \(x=a\) and \(x=b\). The series
\[fx=v_0+v_1\alpha+v_2\alpha^2+\cdots,\]
where \(\alpha<\delta\), converges and is a continuous function of \(x\) between the same limits.

We have already proved that the series \(fx\) converges. We can prove as follows that the function \(fx\) is continuous.

Let
\[\begin{gathered} v_0+v_1\alpha+\cdots+v_{m-1}\alpha^{m-1}=\varphi x,\\ v_m\alpha^m+v_{m+1}\alpha^{m+1}+\cdots=\psi x; \end{gathered}\]
then we have
\[fx=\varphi x+\psi x.\]
Now
\[\psi x=\left(\frac{\alpha}{\delta}\right)^mv_m\delta^m+\left(\frac{\alpha}{\delta}\right)^{m+1}v_{m+1}\delta^{m+1}+\left(\frac{\alpha}{\delta}\right)^{m+2}v_{m+2}\delta^{m+2}+\cdots;\]
so, denoting by \(\theta x\) the greatest of the quantities \(v_m\delta^m\), \(v_m\delta^m+v_{m+1}\delta^{m+1}\), \(v_m\delta^m+v_{m+1}\delta^{m+1}+v_{m+2}\delta^{m+2}\) and so on, we have by Theorem III:
\[\psi x<\left(\frac{\alpha}{\delta}\right)^m\theta x.\]
It follows that we can take \(m\) large enough to have \(\psi x=\omega\), and consequently also
\[fx=\varphi x+\omega,\]
where \(\omega\) is smaller than any assignable quantity.

We likewise have
\[f(x-\beta)=\varphi(x-\beta)+\omega,\]
so
\[fx-f(x-\beta)=\varphi x-\varphi(x-\beta)+\omega.\]
Now from the form of \(\varphi x\) it is clear that we can take \(\beta\) small enough to have
\[\varphi x-\varphi(x-\beta)=\omega,\]
which gives
\[fx-f(x-\beta)=\omega.\]

So the function \(fx\) is continuous\Fn{In Mr. Cauchy's work cited above we find (p. 131) the following theorem: “When the various terms of the series \(u_0+u_1+u_2+\cdots\) are functions of the same variable \(x\), continuous with respect to that variable in the neighborhood of a particular value for which the series converges, the sum \(s\) of the series is also, in the neighborhood of that particular value, a continuous function of \(x\).” But it seems to me that this theorem admits exceptions. For example, the series
\[\sin x-\frac{1}{2}\sin 2x+\frac{1}{3}\sin 3x-\cdots\]
is discontinuous at every value \((2m+1)\pi\) of \(x\), where \(m\) is an integer. There are, as we know, many series of this kind.}.

\NFolio{I}{225}\emph{Theorem} VI. Let \(\varrho_0\), \(\varrho_1\), \(\varrho_2\) and so on, and \(\varrho_0'\), \(\varrho_1'\), \(\varrho_2'\) and so on, denote the numerical values of the respective terms of the two convergent series
\[\begin{gathered} v_0+v_1+v_2+\cdots=p,\\ v_0'+v_1'+v_2'+\cdots=p'. \end{gathered}\]
If the series
\[\begin{gathered} \varrho_0+\varrho_1+\varrho_2+\cdots\\ \varrho_0'+\varrho_1'+\varrho_2'+\cdots\end{gathered}\]
are also convergent, the series \(r_0+r_1+r_2+\cdots\), whose general term is
\[r_m=v_0v_m'+v_1v'_{m-1}+v_2v'_{m-2}+\cdots+v_mv_0',\]
likewise converges and has as its sum
\[(v_0+v_1+v_2+\cdots)(v_0'+v_1'+v_2'+\cdots).\]

\emph{Proof.} Putting
\[\begin{aligned} p_m&=v_0+v_1+\cdots+v_m,\\ p_m'&=v_0'+v_1'+\cdots+v_m', \end{aligned}\]
we readily see that
\[\begin{aligned} r_0+r_1+r_2+\cdots+r_{2m}=p_mp_m'+[p_0v_{2m}'+p_1v'_{2m-1}+\cdots+p_{m-1}v'_{m+1}(=t)&\\ +p_0'v_{2m}+p_1'v_{2m-1}+\cdots+p'_{m-1}v_{m+1}(=t')]&. \end{aligned}\tag{a}\]

Let
\[\begin{gathered} \varrho_0+\varrho_1+\varrho_2+\cdots=u,\\ \varrho_0'+\varrho_1'+\varrho_2'+\cdots=u'. \end{gathered}\]
It is clear that, with signs disregarded, we have
\[\begin{aligned} t&<u(\varrho'_{2m}+\varrho'_{2m-1}+\cdots+\varrho'_{m+1})\\ t'&<u'(\varrho_{2m}+\varrho_{2m-1}+\cdots+\varrho_{m+1}). \end{aligned}\]
\NFolio{I}{226}Now since the series \(\varrho_0+\varrho_1+\varrho_2+\cdots\) and \(\varrho_0'+\varrho_1'+\varrho_2'+\cdots\) converge, the quantities \(t\) and \(t'\), as \(m\) increases without bound, come indefinitely close to the limit zero. So, letting \(m\) go to infinity in equation (a), we have
\[r_0+r_1+r_2+r_3+\cdots=(v_0+v_1+v_2+\cdots)(v_0'+v_1'+v_2'+\cdots).\]

Let \(t_0\), \(t_1\), \(t_2\), \(\ldots\), and \(t_0'\), \(t_1'\), \(t_2'\ldots\) be two sequences of positive or negative quantities whose general terms come indefinitely close to zero. It follows from Theorem II that the series \(t_0+t_1\alpha+t_2\alpha^2+\cdots\) and \(t_0'+t_1'\alpha+t_2'\alpha^2+\cdots\), where \(\alpha\) denotes a quantity less than unity, must converge. The same holds if we give each term its numerical value, so by the preceding theorem:
\[\left\{\begin{aligned} &(t_0+t_1\alpha+t_2\alpha^2+\cdots)(t_0'+t_1'\alpha+t_2'\alpha^2+\cdots)\\ &\quad=t_0t_0'+(t_1t_0'+t_0t_1')\alpha+(t_2t_0'+t_1t_1'+t_0t_2')\alpha^2+\cdots\\ &\quad\quad+(t_mt_0'+t_{m-1}t_1'+t_{m-2}t_2'+\cdots+t_0t_m')\alpha^m+\cdots.\end{aligned}\right.\tag{b}\]
Now suppose the three series
\[\begin{gathered} t_0+t_1+t_2+\cdots\\ t_0'+t_1'+t_2'+\cdots\\ t_0t_0'+(t_1t_0'+t_0t_1')+(t_2t_0'+t_1t_1'+t_0t_2')+\cdots\end{gathered}\]
converge. By Theorem IV, on letting \(\alpha\) approach unity in equation (b), we find
\[\begin{aligned} &(t_0+t_1+t_2+\cdots)(t_0'+t_1'+t_2'+\cdots)\\ &\quad=t_0t_0'+(t_1t_0'+t_0t_1')+(t_2t_0'+t_1t_1'+t_0t_2')+\cdots.\end{aligned}\]

\Head{3.}
Let us now examine the given series:
\[1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots.\]
Denoting it by \(\varphi m\), and setting for brevity \(1=m_0\), \(\frac{m}{1}=m_1\), \(\frac{m(m-1)}{1.2}=m_2\), and in general \(\frac{m(m-1)\ldots(m-\mu+1)}{1.2\ldots\mu}=m_\mu\), we have \NFolio{I}{227}\[\varphi m=m_0+m_1x+m_2x^2+\cdots+m_\mu x^\mu+\cdots.\tag{1}\]

First we must find the values of \(m\) and \(x\) for which the series converges.

Since the quantities \(m\) and \(x\) are in general imaginary, let\Fn{To shorten the formulas, throughout this memoir we write \(i\) in place of \(\sqrt{-1}\). \Right{Editors' note.}}
\[x=a+bi,\quad m=k+k'i,\]
where \(a\), \(b\), \(k\), \(k'\) are real quantities. Substituting these values into equation (1) gives it the form
\[\varphi m=p+qi,\]
where \(p\) and \(q\) are series whose terms have real values. We can find these series as follows. Let
\[(a^2+b^2)^{\frac{1}{2}}=\alpha,\quad \frac{a}{\alpha}=\cos\varphi,\quad \frac{b}{\alpha}=\sin\varphi;\]
then we have
\[x=\alpha(\cos\varphi+i\sin\varphi),\]
where \(\alpha\) and \(\varphi\) are real quantities, and \(\alpha\) is also positive. If we also put
\[\frac{m-\mu+1}{\mu}=\delta_\mu(\cos\gamma_\mu+i\sin\gamma_\mu)=\frac{k+k'i-\mu+1}{\mu},\]
we find
\[\delta_\mu=\left[\left(\frac{k-\mu+1}{\mu}\right)^2+\left(\frac{k'}{\mu}\right)^2\right]^{\frac{1}{2}};\quad \cos\gamma_\mu=\frac{k-\mu+1}{\mu\delta_\mu};\quad \sin\gamma_\mu=\frac{k'}{\mu\delta_\mu}.\]
If in the expression
\[\frac{m-\mu+1}{\mu}=\delta_\mu(\cos\gamma_\mu+i\sin\gamma_\mu)\]
we set \(\mu\) successively equal to 1, 2, 3, \(\ldots\mu\), we get \(\mu\) equations which, multiplied term by term, give
\[\begin{aligned} m_\mu&=\frac{m(m-1)(m-2)\ldots(m-\mu+1)}{1.2.3\ldots\mu}\\ &=\delta_1\delta_2\delta_3\ldots\delta_\mu[\cos(\gamma_1+\gamma_2+\cdots+\gamma_\mu)+i\sin(\gamma_1+\gamma_2+\cdots+\gamma_\mu)]. \end{aligned}\]
From this, on multiplying by \NFolio{I}{228}\[x^\mu=\alpha^\mu(\cos\varphi+i\sin\varphi)^\mu=\alpha^\mu(\cos\mu\varphi+i\sin\mu\varphi),\]
we get
\[\begin{aligned} m_\mu x^\mu=\alpha^\mu\delta_1\delta_2\delta_3\ldots\delta_\mu[\cos(\mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu)&\\ +i\sin(\mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu)]&, \end{aligned}\]
or, if we put for brevity,
\[\begin{gathered} \delta_1\delta_2\delta_3\ldots\delta_\mu=\lambda_\mu,\quad \mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu=\theta_\mu:\\ m_\mu x^\mu=\lambda_\mu\alpha^\mu(\cos\theta_\mu+i\sin\theta_\mu). \end{gathered}\]
Expression (1) thus becomes
\[\begin{aligned} \varphi m=1+\lambda_1\alpha(\cos\theta_1+i\sin\theta_1)+\lambda_2\alpha^2(\cos\theta_2+i\sin\theta_2)&\\ +\cdots+\lambda_\mu\alpha^\mu(\cos\theta_\mu+i\sin\theta_\mu)+\cdots&, \end{aligned}\]
or
\[\begin{aligned} \varphi m=1&+\lambda_1\alpha\cos\theta_1+\lambda_2\alpha^2\cos\theta_2+\cdots+\lambda_\mu\alpha^\mu\cos\theta_\mu+\cdots\\ &+i(\lambda_1\alpha\sin\theta_1+\lambda_2\alpha^2\sin\theta_2+\cdots+\lambda_\mu\alpha^\mu\sin\theta_\mu+\cdots). \end{aligned}\]
So we have
\[\left\{\begin{aligned} p&=1+\lambda_1\alpha\cos\theta_1+\lambda_2\alpha^2\cos\theta_2+\cdots+\lambda_\mu\alpha^\mu\cos\theta_\mu+\cdots\\ q&=\lambda_1\alpha\sin\theta_1+\lambda_2\alpha^2\sin\theta_2+\cdots+\lambda_\mu\alpha^\mu\sin\theta_\mu+\cdots.\end{aligned}\right.\tag{2}\]
Now I say that these series are \emph{divergent} or \emph{convergent} according as \(\alpha\) is \emph{greater} or \emph{less} than unity.

From the expression for \(\lambda_\mu\) we get \(\lambda_{\mu+1}=\delta_{\mu+1}\lambda_\mu\), so
\[\lambda_{\mu+1}\alpha^{\mu+1}=\alpha\delta_{\mu+1}\lambda_\mu\alpha^\mu,\]
and
\[\frac{\lambda_{\mu+1}\alpha^{\mu+1}}{\lambda_\mu\alpha^\mu}=\alpha\delta_{\mu+1}.\]
But we have
\[\delta_{\mu+1}=\left[\left(\frac{k-\mu}{\mu+1}\right)^2+\left(\frac{k'}{\mu+1}\right)^2\right]^{\frac{1}{2}},\]
so as \(\mu\) increases without bound, \(\delta_\mu\) approaches the limit 1, and hence \(\frac{\lambda_{\mu+1}\alpha^{\mu+1}}{\lambda_\mu\alpha^\mu}\) approaches the limit \(\alpha\). Thus by Theorems I and II of the preceding section the series \(p\) and \(q\) diverge or converge according as \(\alpha\) is greater or less than unity. The same therefore holds for the given series \(\varphi m\).

The case where \(\alpha=1\) will be treated below.

Since the series \(\varphi m\) converges for every value of \(\alpha\) less \NFolio{I}{229}than unity, its sum is a certain function of \(m\) and \(x\). We can establish, as follows, a property of this function that will let us find it. We have
\[\begin{aligned} \varphi m&=m_0+m_1x+m_2x^2+\cdots+m_\mu x^\mu+\cdots,\\ \varphi n&=n_0+n_1x+n_2x^2+\cdots+n_\mu x^\mu+\cdots, \end{aligned}\]
where \(n_\mu\) denotes the value of \(m_\mu\) when \(m=n\). By Theorem VI we conclude that
\[\begin{aligned} \varphi m.\varphi n&=t_0t_0'+(t_0t_1'+t_1t_0')+(t_0t_2'+t_1t_1'+t_2t_0')+\cdots\\ &\quad+(t_0t_\mu'+t_1t'_{\mu-1}+t_2t'_{\mu-2}+\cdots+t_\mu t_0')+\cdots, \end{aligned}\]
where \(t_\mu=m_\mu x^\mu\), \(t_\mu'=n_\mu x^\mu\), assuming that the series on the right-hand side converges. Substituting the values of \(t_\mu\) and \(t_\mu'\), we have
\[\begin{aligned} \varphi m.\varphi n&=m_0n_0+(m_0n_1+m_1n_0)x+(m_0n_2+m_1n_1+m_2n_0)x^2+\cdots\\ &\quad+(m_0n_\mu+m_1n_{\mu-1}+m_2n_{\mu-2}+\cdots+m_\mu n_0)x^\mu+\cdots.\end{aligned}\]
Now by a known property of the function \(m_\mu\), we have
\[(m+n)_\mu=m_0n_\mu+m_1n_{\mu-1}+m_2n_{\mu-2}+\cdots+m_\mu n_0,\]
where \((m+n)_\mu\) denotes the value of \(m_\mu\) when we substitute \(m+n\) for \(m\). Substitution then gives
\[\varphi m.\varphi n=(m+n)_0+(m+n)_1x+(m+n)_2x^2+\cdots+(m+n)_\mu x^\mu+\cdots.\]
Now from what precedes, the right-hand side of this equation is a convergent series and is precisely the same as \(\varphi(m+n)\); so
\[\varphi m.\varphi n=\varphi(m+n).\tag{3}\]
This equation expresses a fundamental property of the function \(\varphi m\). From this property we will derive an expression for the function in finite form by means of exponential, logarithmic, and circular functions.

As we saw above, the function \(\varphi m\) is of the form \(p+qi\), where \(p\) and \(q\) are always real and are functions of the quantities \(k\), \(k'\), \(\alpha\), and \(\varphi\), and \(m=k+k'i\), \(x=\alpha(\cos\varphi+i\sin\varphi)\). Let
\[p+qi=r(\cos s+i\sin s);\]
then we find
\[(p^2+q^2)^{\frac{1}{2}}=r,\quad \frac{p}{r}=\cos s,\quad \frac{q}{r}=\sin s,\]
\NFolio{I}{230}where \(r\) is always positive and \(s\) is a real quantity. Let
\[r=f(k,k'),\quad s=\psi(k,k');\]
then we have
\[p+qi=\varphi(k+k'i)=f(k,k')[\cos\psi(k,k')+i\sin\psi(k,k')].\tag{3'}\]
From this, on putting \(l\), \(l'\) and then \(k+l\), \(k'+l'\) in place of \(k\) and \(k'\), we get
\[\begin{aligned} &\quad\quad\varphi(l+l'i)=f(l,l')[\cos\psi(l,l')+i\sin\psi(l,l')],\\ &\varphi[k+l+(k'+l')i]\\ &\quad=f(k+l,k'+l')[\cos\psi(k+l,k'+l')+i\sin\psi(k+l,k'+l')]. \end{aligned}\]
Now by the equation \(\varphi m.\varphi n=\varphi(m+n)\), we have
\[\varphi[k+l+(k'+l')i]=\varphi(k+k'i)\varphi(l+l'i)\]
if we put \(m=k+k'i\), \(n=l+l'i\). Substituting, then, we find
\[\begin{aligned} &f(k+l,k'+l')[\cos\psi(k+l,k'+l')+i\sin\psi(k+l,k'+l')]\\ &\quad=f(k,k')f(l,l')[\cos(\psi(k,k')+\psi(l,l'))+i\sin(\psi(k,k')+\psi(l,l'))]. \end{aligned}\]
Separating the real terms from the imaginary ones, this equation gives
\[\begin{aligned} f(k+l,k'+l')\cos\psi(k+l,k'+l')&=f(k,k')f(l,l')\cos[\psi(k,k')+\psi(l,l')],\\ f(k+l,k'+l')\sin\psi(k+l,k'+l')&=f(k,k')f(l,l')\sin[\psi(k,k')+\psi(l,l')]. \end{aligned}\]
Squaring and adding the equations side by side, we have
\[[f(k+l,k'+l')]^2=[f(k,k')f(l,l')]^2,\]
which gives
\[f(k+l,k'+l')=f(k,k')f(l,l').\tag{4}\]
By this equation the preceding ones become
\[\begin{aligned} \cos\psi(k+l,k'+l')&=\cos[\psi(k,k')+\psi(l,l')],\\ \sin\psi(k+l,k'+l')&=\sin[\psi(k,k')+\psi(l,l')], \end{aligned}\]
which gives
\[\psi(k+l,k'+l')=2m\pi+\psi(k,k')+\psi(l,l'),\tag{5}\]
where \(m\) is a positive or negative integer.

Now we must find the functions \(f(k,k')\) and \(\psi(k,k')\) from the \NFolio{I}{231}equations (4) and (5). First, I say that they are continuous functions of \(k\) and \(k'\) between any limits of these variables. For by Theorem V, \(p\) and \(q\) are obviously continuous functions. Now we have
\[f(k,k')=(p^2+q^2)^{\frac{1}{2}},\quad \cos\psi(k,k')=\frac{p}{f(k,k')},\quad \sin\psi(k,k')=\frac{q}{f(k,k')},\]
so \(f(k,k')\), like \(\cos\psi(k,k')\) and \(\sin\psi(k,k')\), is a continuous function. We may therefore suppose that \(\psi(k,k')\) is also a continuous function. We will first examine equation (5). Since \(\psi(k,k')\) is a continuous function, \(m\) must have the same value for all values of \(k\), \(k'\), \(l\), \(l'\). Setting \(l=0\), \(k=0\) in turn, we get
\[\begin{aligned} \psi(k,k'+l')&=2m\pi+\psi(k,k')+\psi(0,l'),\\ \psi(l,k'+l')&=2m\pi+\psi(0,k')+\psi(l,l'). \end{aligned}\]
Eliminating the two quantities \(\psi(k,k')\) and \(\psi(l,l')\) between these equations and equation (5), we find
\[\psi(k,k'+l')+\psi(l,k'+l')=2m\pi+\psi(0,k')+\psi(0,l')+\psi(k+l,k'+l').\]
Let us put, for brevity,
\[\left\{\begin{aligned} &\psi(k,k'+l')=\theta k,\\ &2m\pi+\psi(0,k')+\psi(0,l')=a; \end{aligned}\right.\tag{6}\]
then we have
\[\theta k+\theta l=a+\theta(k+l).\tag{7}\]
If we set \(l=k\), \(2k\), \(\ldots(\varrho-1)k\) here in turn, we have
\[\begin{aligned} 2\theta k&=a+\theta(2k),\\ \theta k+\theta(2k)&=a+\theta(3k),\\ \theta k+\theta(3k)&=a+\theta(4k),\\ \Dots\\ \theta k+\theta(\varrho-1)k&=a+\theta(\varrho k). \end{aligned}\]
Adding these equations, we find
\[\varrho\theta k=(\varrho-1)a+\theta(\varrho k).\tag{7'}\]
Setting \(k=1\) in this gives
\[\theta\varrho=\varrho[\theta(1)-a]+a,\]
\NFolio{I}{232}or, setting \(\theta(1)-a=c\),
\[\theta\varrho=c\varrho+a.\tag{8}\]

So there is the value of the function \(\theta k\) when \(k\) is an integer. But the function \(\theta k\) has the same form for every value of \(k\), as we can easily prove as follows. If we put \(k=\frac{\mu}{\varrho}\) in equation (7'), where \(\mu\) is an integer, we get \(\varrho.\theta\left(\frac{\mu}{\varrho}\right)=(\varrho-1)a+\theta\mu\). Now by equation (8),
\[\theta\mu=c\mu+a,\]
so by substituting and dividing by \(\varrho\) we find
\[\theta\left(\frac{\mu}{\varrho}\right)=c\left(\frac{\mu}{\varrho}\right)+a.\]
Equation (8) therefore holds for every positive rational value of \(\varrho\).

Let \(l=-k\); equation (7) becomes
\[\theta k+\theta(-k)=a+\theta(0).\]
It follows, on setting \(k=0\), that
\[\theta(0)=a,\]
and consequently
\[\theta(-k)=2a-\theta k.\]
Now when \(k\) is rational and positive, we have \(\theta k=ck+a\), so
\[\theta(-k)=-ck+a.\]
Equation
\[\theta k=ck+a\tag{9}\]
therefore holds for every rational value of \(k\), and consequently, since \(\theta k\) is a continuous function, for every real value of \(k\).

Now \(\theta k=\psi(k,k'+l')\), and \(a=2m\pi+\psi(0,k')+\psi(0,l')\); so if we put \(c=\theta(k',l')\), we get
\[\psi(k,k'+l')=\theta(k',l').k+2m\pi+\psi(0,k')+\psi(0,l').\tag{10}\]
Setting \(k=0\) in this gives
\[\psi(0,k'+l')=2m\pi+\psi(0,k')+\psi(0,l').\]
Since this equation is of the same form as equation (7), it gives in the same way \NFolio{I}{233}\[\psi(0,k')=\beta'k'-2m\pi,\]
where \(\beta'\) is a quantity independent of \(k'\).

Putting \(l'\) in place of \(k'\), we get \(\psi(0,l')=-2m\pi+\beta'l'\). When we substitute these values of \(\psi(0,k')\) and \(\psi(0,l')\) into equation (10), we find
\[\psi(k,k'+l')=\theta(k',l').k+\beta'(k'+l')-2m\pi.\]
This shows that \(\theta(k',l')\) is a function of \(k'+l'\). Denoting it by \(F(k'+l')\), we have
\[\psi(k,k'+l')=F(k'+l').k+\beta'(k'+l')-2m\pi,\]
and consequently, if we set \(l'=0\),
\[\psi(k,k')=Fk'.k+\beta'k'-2m\pi.\]
If we note that
\[\begin{gathered} \psi(k,k'+l')=2m\pi+\psi(k,k')+\psi(0,l'),\\ \psi(0,l')=\beta'l'-2m\pi, \end{gathered}\]
the preceding equation gives
\[F(k'+l').k+\beta'(k'+l')-2m\pi=2m\pi+Fk'.k+\beta'k'-2m\pi+\beta'l'-2m\pi,\]
that is,
\[F(k'+l')=Fk'.\]
So setting \(k'=0\), we get \(Fl'=F(0)=\beta=Fk'\). The value of \(\psi(k,k')\) thus takes the form
\[\psi(k,k')=\beta k+\beta'k'-2m\pi,\tag{11}\]
where \(\beta\) and \(\beta'\) are two constants. This value of \(\psi(k,k')\) satisfies equation (5) in all its generality, as is easy to see.

Now let us examine the equation
\[f(k+l,k'+l')=f(k,k')f(l,l').\]
Since \(f(k,k')\) is always a positive quantity, we can put
\[f(k,k')=e^{F(k,k')},\]
with \(F(k,k')\) denoting a real continuous function of \(k\) and \(k'\). Substituting and taking logarithms of both sides, we find
\[F(k+l,k'+l')=F(k,k')+F(l,l').\]
\NFolio{I}{234}Since this equation coincides with equation (5) when we put \(F\) in place of \(\psi\) and 0 in place of \(m\), by equation (11) it gives
\[F(k,k')=\delta k+\delta'k',\tag{12}\]
where \(\delta\) and \(\delta'\), like \(\beta\) and \(\beta'\), are two quantities independent of \(k\) and \(k'\). The function \(f(k,k')\) thus takes the form
\[f(k,k')=e^{\delta k+\delta'k'}.\]

With the functions \(\psi(k,k')\) and \(f(k,k')\) found in this way, equation (3') gives us
\[\varphi(k+k'i)=e^{\delta k+\delta'k'}[\cos(\beta k+\beta'k')+i\sin(\beta k+\beta'k')],\tag{13}\]
where we still have to find the quantities \(\delta\), \(\delta'\), \(\beta\), \(\beta'\), which can only be functions of \(\alpha\) and \(\varphi\). We have
\[\varphi(k+k'i)=p+qi,\]
where \(p\) and \(q\) are given by equations (2). Separating the real quantities from the imaginary ones, we have
\[\left\{\begin{aligned} e^{\delta k+\delta'k'}\cos(\beta k+\beta'k')&=1+\lambda_1\alpha\cos\theta_1+\lambda_2\alpha^2\cos\theta_2+\cdots\\ &\quad+\lambda_\mu\alpha^\mu\cos\theta_\mu+\cdots\\ e^{\delta k+\delta'k'}\sin(\beta k+\beta'k')&=\lambda_1\alpha\sin\theta_1+\lambda_2\alpha^2\sin\theta_2+\cdots\\ &\quad+\lambda_\mu\alpha^\mu\sin\theta_\mu+\cdots.\end{aligned}\right.\tag{14}\]

We will first consider the case where \(m\) is real, that is, where \(k'=0\). Then expressions (14) take the form
\[\left\{\begin{aligned} e^{\delta k}\cos\beta k&=1+\frac{k}{1}\alpha\cos\varphi+\frac{k(k-1)}{1.2}\alpha^2\cos 2\varphi\\ &\quad+\frac{k(k-1)(k-2)}{1.2.3}\alpha^3\cos 3\varphi+\cdots=f\alpha\\ e^{\delta k}\sin\beta k&=\frac{k}{1}\alpha\sin\varphi+\frac{k(k-1)}{1.2}\alpha^2\sin 2\varphi\\ &\quad+\frac{k(k-1)(k-2)}{1.2.3}\alpha^3\sin 3\varphi+\cdots=\theta\alpha. \end{aligned}\right.\tag{15}\]
To find \(\delta\) and \(\beta\), let us set \(k=1\); we have
\[e^\delta\cos\beta=1+\alpha\cos\varphi;\quad e^\delta\sin\beta=\alpha\sin\varphi.\]
This gives
\[e^\delta=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{1}{2}},\]
\NFolio{I}{235}\[\begin{gathered} \cos\beta=\frac{1+\alpha\cos\varphi}{(1+2\alpha\cos\varphi+\alpha^2)^{\frac{1}{2}}},\quad \sin\beta=\frac{\alpha\sin\varphi}{(1+2\alpha\cos\varphi+\alpha^2)^{\frac{1}{2}}},\\ \operatorname{tang}\beta=\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}. \end{gathered}\]
This last equation gives, if we denote by \(s\) the smallest of all the values of \(\beta\) that satisfy it, which is always between the limits \(-\frac{\pi}{2}\) and \(\frac{\pi}{2}\),
\[\beta=s+\mu\pi,\]
where \(\mu\) is a positive or negative integer. Equations (15) therefore become
\[\begin{aligned} f\alpha&=e^{\delta k}\cos k(s+\mu\pi)=e^{\delta k}\cos ks\cos k\mu\pi-e^{\delta k}\sin ks.\sin k\mu\pi,\\ \theta\alpha&=e^{\delta k}\sin k(s+\mu\pi)=e^{\delta k}\sin ks\cos k\mu\pi+e^{\delta k}\cos ks.\sin k\mu\pi. \end{aligned}\]
From these equations we get
\[\begin{aligned} \cos k\mu\pi&=e^{-\delta k}(f\alpha.\cos ks+\theta\alpha.\sin ks),\\ \sin k\mu\pi&=e^{-\delta k}(\theta\alpha.\cos ks-f\alpha.\sin ks). \end{aligned}\]
Now by Theorem IV, \(\theta\alpha\) and \(f\alpha\) are continuous functions of \(\alpha\); consequently \(\cos k\mu\pi\) and \(\sin k\mu\pi\) must retain the same values for every value of \(\alpha\). So to find them it is enough to give \(\alpha\) any value. Let \(\alpha=0\); then, noting that \(e^\delta=1\), \(f\alpha=1\), \(\theta\alpha=0\), \(s=0\), we have
\[\cos k\mu\pi=1,\quad \sin k\mu\pi=0.\]
Substituting these values into the expressions for \(f\alpha\) and \(\theta\alpha\) and recalling that \(e^\delta=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{1}{2}}\), we get
\[f\alpha=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{k}{2}}\cos ks,\quad \theta\alpha=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{k}{2}}\sin ks.\]
So finally expressions (15) become
\[\left\{\begin{aligned} 1+\frac{k}{1}\alpha\cos\varphi+\frac{k(k-1)}{1.2}\alpha^2\cos 2\varphi+\frac{k(k-1)(k-2)}{1.2.3}\alpha^3\cos 3\varphi+\cdots&\\ =(1+2\alpha\cos\varphi+\alpha^2)^{\frac{k}{2}}\cos ks&,\\ \frac{k}{1}\alpha\sin\varphi+\frac{k(k-1)}{1.2}\alpha^2\sin 2\varphi+\frac{k(k-1)(k-2)}{1.2.3}\alpha^3\sin 3\varphi+\cdots&\\ =(1+2\alpha\cos\varphi+\alpha^2)^{\frac{k}{2}}\sin ks&, \end{aligned}\right.\tag{16}\]
\NFolio{I}{236}where \(s\) lies between the limits \(-\frac{\pi}{2}\) and \(+\frac{\pi}{2}\) and satisfies the equation
\[\operatorname{tang}s=\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}.\]
Expressions (16) were first established by Mr. Cauchy in the work cited above.

Here we have supposed that the quantity \(\alpha\) is less than unity. We will see below that \(\alpha\) can also equal unity if the quantity \(k\) is given a suitable value.

In what precedes we found the quantities \(\delta\) and \(\beta\). Now we will show how to find the other two unknown quantities \(\delta'\) and \(\beta'\). Setting \(k=0\) and \(k'=n\) in equations (14) for this purpose, we get
\[\begin{aligned} e^{\delta'n}\cos\beta'n&=1+\lambda_1\alpha\cos\theta_1+\lambda_2\alpha^2\cos\theta_2+\cdots,\\ e^{\delta'n}\sin\beta'n&=\lambda_1\alpha\sin\theta_1+\lambda_2\alpha^2\sin\theta_2+\cdots, \end{aligned}\]
where \(\lambda_\mu=\delta_1\delta_2\delta_3\ldots\delta_\mu\), \(\theta_\mu=\mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu\), and \(\delta_\mu\) and \(\gamma_\mu\) are determined by the equations
\[\delta_\mu=\left[\left(\frac{\mu-1}{\mu}\right)^2+\left(\frac{n}{\mu}\right)^2\right]^{\frac{1}{2}},\quad \cos\gamma_\mu=-\frac{\mu-1}{\mu\delta_\mu},\quad \sin\gamma_\mu=\frac{n}{\mu\delta_\mu}.\]
From these equations we deduce the following:
\[\begin{aligned} \frac{e^{\delta'n}\cos\beta'n-1}{n}&=\frac{\lambda_1}{n}\alpha\cos\theta_1+\frac{\lambda_2}{n}\alpha^2\cos\theta_2+\cdots,\\ \frac{e^{\delta'n}\sin\beta'n}{n}&=\frac{\lambda_1}{n}\alpha\sin\theta_1+\frac{\lambda_2}{n}\alpha^2\sin\theta_2+\cdots. \end{aligned}\]
Now if we suppose that \(n\) is positive, we have \(\lambda_1=\delta_1=n\), so \(\frac{\lambda_\mu}{n}=\delta_2\delta_3\ldots\delta_\mu\), and hence
\[\begin{aligned} \frac{e^{\delta'n}\cos\beta'n-1}{n}&=\alpha\cos\theta_1+\delta_2\alpha^2\cos\theta_2+\delta_2\delta_3\alpha^3\cos\theta_3+\cdots,\\ \frac{e^{\delta'n}\sin\beta'n}{n}&=\alpha\sin\theta_1+\delta_2\alpha^2\sin\theta_2+\delta_2\delta_3\alpha^3\sin\theta_3+\cdots. \end{aligned}\]
These series converge for every value of \(n\), including zero, as we easily see by Theorem II. So, letting \(n\) approach the limit zero and noting that by Theorem V the series are continuous functions, we get \NFolio{I}{237}\[\begin{aligned} \delta'&=\alpha\cos\theta_1'+\delta_2'\alpha^2\cos\theta_2'+\delta_2'\delta_3'\alpha^3\cos\theta_3'+\cdots,\\ \beta'&=\alpha\sin\theta_1'+\delta_2'\alpha^2\sin\theta_2'+\delta_2'\delta_3'\alpha^3\sin\theta_3'+\cdots, \end{aligned}\]
since \(\delta'\) and \(\beta'\) are the limits of the quantities \(\frac{e^{\delta'n}\cos\beta'n-1}{n}\) and \(\frac{e^{\delta'n}\sin\beta'n}{n}\); \(\theta_\mu'\) is the limit of \(\theta_\mu\) and \(\delta_\mu'\) that of \(\delta_\mu\). Now from the expression for \(\delta_\mu\) we have \(\delta_\mu'=\frac{\mu-1}{\mu}\); so \(\cos\gamma_\mu=-1\); \(\sin\gamma_\mu=0\) (when \(\mu>1\)), and therefore
\[\begin{aligned} \cos\theta_\mu'&=\cos(\mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu)=+\sin\mu\varphi.(-1)^\mu,\\ \sin\theta_\mu'&=\sin(\mu\varphi+\gamma_1+\gamma_2+\cdots+\gamma_\mu)=-\cos\mu\varphi.(-1)^\mu, \end{aligned}\]
where we must remember that by the equation
\[ni=\delta_1(\cos\gamma_1+i\sin\gamma_1)\]
we have \(\cos\gamma_1=0\), \(\sin\gamma_1=1\). So the values of \(\beta'\) and \(\delta'\) are
\[\begin{aligned} \beta'&=\alpha\cos\varphi-\frac{1}{2}\alpha^2\cos 2\varphi+\frac{1}{3}\alpha^3\cos 3\varphi-\cdots,\\ \delta'&=-(\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin 2\varphi+\frac{1}{3}\alpha^3\sin 3\varphi-\cdots). \end{aligned}\]
This is how we find the quantities \(\beta'\) and \(\delta'\) by infinite series. We can also express them in finite form. For from equation (15) we get
\[\begin{aligned} \frac{e^{\delta k}\cos\beta k-1}{k}&=\alpha\cos\varphi+\frac{k-1}{1.2}\alpha^2\cos 2\varphi+\frac{(k-1)(k-2)}{1.2.3}\alpha^3\cos 3\varphi+\cdots,\\ \frac{e^{\delta k}\sin\beta k}{k}&=\alpha\sin\varphi+\frac{k-1}{1.2}\alpha^2\sin 2\varphi+\frac{(k-1)(k-2)}{1.2.3}\alpha^3\sin 3\varphi+\cdots. \end{aligned}\]
Letting \(k\) approach zero, we deduce
\[\left\{\begin{aligned} \delta&=\alpha\cos\varphi-\frac{1}{2}\alpha^2\cos 2\varphi+\frac{1}{3}\alpha^3\cos 3\varphi-\cdots,\\ \beta&=\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin 2\varphi+\frac{1}{3}\alpha^3\sin 3\varphi-\cdots, \end{aligned}\right.\tag{17}\]
so \(\beta'=\delta\), \(\delta'=-\beta\). Thus expressions (14) take the form
\[\left\{\begin{aligned} 1+\lambda_1\alpha\cos\theta_1+\lambda_2\alpha^2\cos\theta_2+\cdots+\lambda_\mu\alpha^\mu\cos\theta_\mu+\cdots&\\ =e^{\delta k-\beta k'}\cos(\beta k+\delta k')=p&,\\ \lambda_1\alpha\sin\theta_1+\lambda_2\alpha^2\sin\theta_2+\cdots+\lambda_\mu\alpha^\mu\sin\theta_\mu+\cdots&\\ =e^{\delta k-\beta k'}\sin(\beta k+\delta k')=q&, \end{aligned}\right.\tag{18}\]
where
\[\delta=\frac{1}{2}\log(1+2\alpha\cos\varphi+\alpha^2),\quad \beta=\operatorname{arc.\,tang}\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}.\]
\NFolio{I}{238}Now since the sum of the given series is equal to \(p+qi\), we have
\[\begin{aligned} 1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots+\frac{m(m-1)\ldots(m-\mu+1)}{1.2\ldots\mu}x^\mu+\cdots&\\ =e^{\delta k-\beta k'}[\cos(\beta k+\delta k')+i\sin(\beta k+\delta k')]&. \end{aligned}\]
We now have
\[m=k+k'i,\quad x=\alpha(\cos\varphi+i\sin\varphi)=a+bi,\]
so
\[\begin{gathered} \alpha=\sqrt{a^2+b^2},\quad \alpha\cos\varphi=a,\quad \alpha\sin\varphi=b,\\ \delta=\frac{1}{2}\log(1+2a+a^2+b^2)=\frac{1}{2}\log[(1+a)^2+b^2],\quad \beta=\operatorname{arc\,tang}\frac{b}{1+a}. \end{gathered}\]
Substituting and writing \(m\) for \(k\) and \(n\) for \(k'\), the expression above takes the form
\[\begin{aligned} &1+\frac{m+ni}{1}(a+bi)+\frac{(m+ni)(m-1+ni)}{1.2}(a+bi)^2\\ &+\frac{(m+ni)(m-1+ni)(m-2+ni)}{1.2.3}(a+bi)^3+\cdots\\ &+\frac{(m+ni)(m-1+ni)(m-2+ni)\ldots(m-\mu+1+ni)}{1.2.3\ldots\mu}(a+bi)^\mu+\cdots\\ &=\left[\cos\left(m\operatorname{arc\,tang}\frac{b}{1+a}+\frac{1}{2}n\log[(1+a)^2+b^2]\right)+i\sin\left(m\operatorname{arc\,tang}\frac{b}{1+a}+\frac{1}{2}n\log[(1+a)^2+b^2]\right)\right]\\ &\quad\quad\times[(1+a)^2+b^2]^{\frac{m}{2}}e^{-n\operatorname{arc\,tang}\frac{b}{1+a}}. \end{aligned}\tag{19}\]
As we have seen, this expression, like expression (18), holds for every value of \(\alpha=\sqrt{a^2+b^2}\) less than unity.

If, for example, we set \(b=0\), \(n=0\), we have the expression
\[1+\frac{m}{1}a+\frac{m(m-1)}{1.2}a^2+\cdots=(1+a)^m,\tag{20}\]
which we will use below.

\NFolio{I}{239}\Head{4.}
In what precedes we found the sum of the given series whenever \(\alpha=\sqrt{a^2+b^2}\) is less than unity. We still have to examine the case where this quantity equals 1.

We saw from Theorem IV that when \(\alpha\) comes indefinitely close to unity, the series
\[v_0+v_1\alpha+v_2\alpha^2+\cdots\]
at the same time approaches the limit \(v_0+v_1+v_2+\cdots\), assuming this last series converges. So if we let \(\alpha\) approach unity in equations (18), we have
\[\left\{\begin{aligned} 1+\lambda_1\cos\theta_1+\lambda_2\cos\theta_2+\cdots+\lambda_\mu\cos\theta_\mu+\cdots&=e^{\delta_1k-\beta_1k'}\cos(\beta_1k+\delta_1k'),\\ \lambda_1\sin\theta_1+\lambda_2\sin\theta_2+\cdots+\lambda_\mu\sin\theta_\mu+\cdots&=e^{\delta_1k-\beta_1k'}\sin(\beta_1k+\delta_1k'), \end{aligned}\right.\tag{21}\]
where \(\delta_1\) and \(\beta_1\) are the limits of the quantities \(\delta\) and \(\beta\), assuming the series in these equations converge. Now it is clear that \(\frac{1}{2}\log(2+2\cos\varphi)\) is the limit of \(\delta\), and that
\[\operatorname{arc\,tang}\frac{\sin\varphi}{1+\cos\varphi}=\operatorname{arc\,tang}\frac{2\cos\frac{1}{2}\varphi\sin\frac{1}{2}\varphi}{2(\cos\frac{1}{2}\varphi)^2}=\operatorname{arc\,tang}(\operatorname{tang}\frac{1}{2}\varphi)\]
is the limit of \(\beta\); so we have
\[\delta_1=\frac{1}{2}\log(2+2\cos\varphi),\quad \beta_1=\operatorname{arc\,tang}(\operatorname{tang}\frac{1}{2}\varphi).\tag{22}\]
We therefore need only examine in which cases the series converge. For this we must distinguish three cases: when \(k\) equals \(-1\) or lies between \(-1\) and \(-\infty\); when \(k\) lies between 0 and \(+\infty\); and when \(k\) equals zero or lies between 0 and \(-1\).

\emph{First case}, when \(k\) equals \(-1\) or lies between \(-1\) and \(-\infty\). We have
\[\delta_\mu=\left[\left(\frac{k-\mu+1}{\mu}\right)^2+\left(\frac{k'}{\mu}\right)^2\right]^{\frac{1}{2}}.\]
So on setting \(k=-1-n\), we have
\[\delta_\mu=\left[\left(\frac{n+\mu}{\mu}\right)^2+\left(\frac{k'}{\mu}\right)^2\right]^{\frac{1}{2}},\]
\NFolio{I}{240}from which we see that \(\delta_\mu\) is always equal to or greater than unity. Now \(\lambda_\mu=\delta_1\delta_2\delta_3\ldots\delta_\mu\), so as \(\mu\) increases without bound, \(\lambda_\mu\) does not tend to zero, so by Theorem I the series (21) diverge.

\emph{Second case}, when \(k\) is positive. Suppose \(c\) is a positive quantity less than \(k\); we have
\[(\mu-k-1+c)^2=(\mu-k-1)^2+2c(\mu-k-1)+c^2,\]
so
\[(\mu-k-1)^2+k'^2=(\mu-k-1+c)^2+k'^2-c^2-2c(\mu-k-1).\]
If we put
\[\mu>k+1-\frac{1}{2}c+\frac{k'^2}{2c},\]
it follows that \(k'^2-c^2-2c(\mu-k-1)\) is negative; consequently
\[(\mu-k-1)^2+k'^2<(\mu-k-1+c)^2,\]
that is,
\[\delta_\mu<\frac{\mu-k-1+c}{\mu},\quad \delta_\mu<1-\frac{1+k-c}{\mu}.\]
If we set \(a=\frac{1}{\mu}\), \(m=-n\) in equation (20), we have
\[\begin{aligned} \left(1+\frac{1}{\mu}\right)^{-n}&=1-\frac{n}{\mu}+\frac{n(1+n)}{1.2}\frac{1}{\mu^2}-\cdots\\ &=1-\frac{n}{\mu}+\frac{n(n+1)}{1.2}\frac{1}{\mu^2}\left(1-\frac{2+n}{3\mu}\right)+\cdots.\end{aligned}\]
So setting \(n=1+k-c\), we see easily that
\[\left(1+\frac{1}{\mu}\right)^{-1-k+c}>1-\frac{1+k-c}{\mu};\]
consequently
\[\delta_\mu<\left(\frac{\mu}{1+\mu}\right)^{1+k-c},\quad\text{where}\quad \mu>k+1-\frac{1}{2}c+\frac{k'^2}{2c}(=\varrho),\]
so
\[\delta_{\varrho+\mu}<\left(\frac{\varrho+\mu}{\varrho+\mu+1}\right)^{1+k-c},\quad\text{where}\quad \mu>0.\]
Setting \(\mu=1\), 2, \(3\ldots\mu\) in turn and multiplying the results, we get \NFolio{I}{241}\[\delta_{\varrho+1}\delta_{\varrho+2}\ldots\delta_{\varrho+\mu}<\left(\frac{\varrho+1}{\varrho+\mu+1}\right)^{1+k-c}.\]
Now \(\lambda_{\mu+\varrho}=\delta_1\delta_2\delta_3\ldots\delta_{\mu+\varrho}\), so
\[\lambda_{\mu+\varrho}<\delta_1\delta_2\ldots\delta_\varrho\left(\frac{\varrho+1}{\varrho+\mu+1}\right)^{1+k-c},\]
and consequently, when we set \(\mu=0\), 1, \(2\ldots\mu\),
\[\begin{aligned} \lambda_\varrho+\lambda_{\varrho+1}+\cdots+\lambda_{\varrho+\mu}<\delta_1\delta_2\ldots\delta_\varrho(\varrho+1)^{1+k-c}\left(\frac{1}{(\varrho+1)^{1+k-c}}+\frac{1}{(\varrho+2)^{1+k-c}}\right.&\\ \left.+\cdots+\frac{1}{(\varrho+\mu+1)^{1+k-c}}\right)&. \end{aligned}\]
Now if we set \(a=-\frac{1}{\varrho+\mu+1}\), \(m=-k+c\) in expression (20), we have
\[\left(1-\frac{1}{\varrho+\mu+1}\right)^{c-k}=1+\frac{k-c}{\varrho+\mu+1}+\frac{(k-c)(k-c+1)}{1.2(\varrho+\mu+1)^2}+\cdots,\]
so, recalling that \(k>c\),
\[\left(\frac{\varrho+\mu}{\varrho+\mu+1}\right)^{c-k}>1+\frac{k-c}{\varrho+\mu+1}.\]
It follows, on dividing by \((k-c)(\varrho+\mu+1)^{k-c}\), that
\[\frac{1}{(\varrho+\mu+1)^{1+k-c}}<\frac{1}{k-c}\left(\frac{1}{(\varrho+\mu)^{k-c}}-\frac{1}{(\varrho+\mu+1)^{k-c}}\right).\]
If we set \(\mu=0\), 1, \(2\ldots\mu\) and add, this gives
\[\begin{aligned} \frac{1}{(\varrho+1)^{1+k-c}}+\frac{1}{(\varrho+2)^{1+k-c}}+\cdots+\frac{1}{(\varrho+\mu+1)^{1+k-c}}&\\ <\frac{1}{k-c}\left(\frac{1}{\varrho^{k-c}}-\frac{1}{(\varrho+\mu+1)^{k-c}}\right)<\frac{1}{k-c}\cdot\frac{1}{\varrho^{k-c}}&. \end{aligned}\]
It follows that
\[\lambda_\varrho+\lambda_{\varrho+1}+\cdots+\lambda_{\varrho+\mu}<\delta_1\delta_2\delta_3\ldots\delta_\varrho\frac{(\varrho+1)^{1+k-c}}{(k-c)\varrho^{k-c}}\]
for every value of \(\mu\). So the series \(1+\lambda_1+\lambda_2+\lambda_3+\cdots\), all of whose terms are positive, converges, and consequently by Theorem II the series
\[\begin{aligned} 1+\lambda_1\cos\theta_1+\lambda_2\cos\theta_2+\cdots+\lambda_\mu\cos\theta_\mu+\cdots&\\ \lambda_1\sin\theta_1+\lambda_2\sin\theta_2+\cdots+\lambda_\mu\sin\theta_\mu+\cdots&\end{aligned}\]
likewise converge.

\NFolio{I}{242}\emph{Third case}, when \(k\) equals zero or lies between zero and \(-1\). In this case the series above converge for every value of \(k\), provided \(\varphi\) does not equal \((2n+1)\pi\). This can be proved as follows. Let
\[\begin{gathered} m=k+k'i,\quad x=\cos\varphi+i\sin\varphi,\\ 1+m_1x+m_2x^2+m_3x^3+\cdots+m_nx^n=p_n. \end{gathered}\]
Multiplying by \(1+x\), we get
\[1+(m_1+1)x+(m_2+m_1)x^2+\cdots+(m_n+m_{n-1})x^n+m_nx^{n+1}=p_n(1+x).\]
Now we know that
\[m_1+1=(m+1)_1,\quad m_2+m_1=(m+1)_2\ldots,\quad m_n+m_{n-1}=(m+1)_n,\]
so by substitution:
\[1+(m+1)_1x+(m+1)_2x^2+\cdots+(m+1)_nx^n=-m_nx^{n+1}+p_n(1+x).\]
Now if we set \(n=\infty\), the left-hand side of this equation is, by the preceding case, a convergent series. Denoting it by \(s\), we have
\[s=p_n(1+x)-m_n[\cos(n+1)\varphi+i\sin(n+1)\varphi],\]
where \(n\) is infinite. Now, as in the second case, we can prove that \(m_n=0\) for \(n=\infty\). So we have
\[s=p(1+x),\quad\text{where}\quad p=1+m_1x+m_2x^2+\cdots.\]
If \(x+1\) is not zero, this equation gives
\[p=\frac{s}{1+x}.\]
The series \(p\) is therefore convergent in this case, and consequently so are the series above.

If \(x+1=0\), we have \(1+\cos\varphi+i\sin\varphi=0\), so \(\sin\varphi=0\), \(1+\cos\varphi=0\), which gives \(\varphi=(2n+1)\pi\), where \(n\) is a positive or negative integer. So the series in question converge for every value of \(k\) equal to zero or lying between 0 and \(-1\), if \(\varphi\) is not equal to \((2n+1)\pi\).

When \(\varphi=(2n+1)\pi\), the series necessarily diverge, for if they converged they would have as their sum the limits of the functions
\[e^{k\delta-k'\beta}[\cos(k\beta+k'\delta)+i\sin(k\beta+k'\delta)]\]
\NFolio{I}{243}as \(\alpha\) approaches unity and \(\varphi\) is set equal to \((2n+1)\pi\). Now
\[\delta=\frac{1}{2}\log(1+2\alpha\cos\varphi+\alpha^2),\quad \beta=\operatorname{arc.\,tang}\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi},\]
so for \(\varphi=(2n+1)\pi\) we have
\[\delta=\log(1-\alpha),\quad \beta=0.\]
The function in question therefore takes the form
\[(1-\alpha)^k[\cos(k'\log(1-\alpha))+i\sin(k'\log(1-\alpha))].\]
Now since \(k\) is zero or negative, it is clear that if we let \(\alpha\) approach unity, we will not get a finite and determinate limit for this function. So the series diverge.

It follows from what precedes that equations (21) hold for every value of \(\varphi\) when \(k\) is positive, and for every value of \(\varphi\) for which \(\cos\frac{\varphi}{2}\) is not zero when \(k\) equals zero or lies between \(-1\) and 0, whatever the value of \(k'\) may be. In every other case the series diverge. In the case we are examining, the general series (19), on setting \(b^2+a^2=1\), or \(b=\sqrt{1-a^2}\), takes the form:
\[\left\{\begin{aligned} &1+\frac{m+ni}{1}(a+\sqrt{a^2-1})+\frac{(m+ni)(m-1+ni)}{1.2}(a+\sqrt{a^2-1})^2\\ &+\frac{(m+ni)(m-1+ni)(m-2+ni)}{1.2.3}(a+\sqrt{a^2-1})^3+\cdots\\ &=(2+2a)^{\frac{m}{2}}e^{-n\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}}\left[\cos\left(m\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}+\frac{1}{2}n\log(2+2a)\right)\right.\\ &\quad\quad\left.+i\sin\left(m\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}+\frac{1}{2}n\log(2+2a)\right)\right]. \end{aligned}\right.\tag{23}\]

Here is a summary of the preceding results:

I. When the series
\[1+\frac{m+ni}{1}(a+bi)+\frac{(m+ni)(m-1+ni)}{1.2}(a+bi)^2+\cdots\]
converges, its sum is
\[\begin{aligned} &[(1+a)^2+b^2]^{\frac{m}{2}}e^{-n\operatorname{arc.\,tang}\frac{b}{1+a}}\left[\cos\left(m\operatorname{arc.\,tang}\frac{b}{1+a}+\frac{n}{2}\log[(1+a)^2+b^2]\right)\right.\\ &\quad\quad\left.+i\sin\left(m\operatorname{arc.\,tang}\frac{b}{1+a}+\frac{n}{2}\log[(1+a)^2+b^2]\right)\right]. \end{aligned}\]

\NFolio{I}{244}II. The series converges for every value of \(m\) and \(n\) when the quantity \(\sqrt{a^2+b^2}\) is less than unity. If \(\sqrt{a^2+b^2}\) equals unity, the series converges for every value of \(m\) between \(-1\) and \(+\infty\), unless at the same time \(a=-1\). If \(a=-1\), \(m\) must be positive. In every other case the given series diverges.

We should consider the following particular cases:

\Head{A. When \(n=0\). We then have}
\noindent \[\left\{\begin{aligned} &1+\frac{m}{1}(a+bi)+\frac{m(m-1)}{1.2}(a+bi)^2+\cdots\\ &=[(1+a)^2+b^2]^{\frac{m}{2}}\left[\cos\left(m\operatorname{arc.\,tang}\frac{b}{1+a}\right)+i\sin\left(m\operatorname{arc.\,tang}\frac{b}{1+a}\right)\right]. \end{aligned}\right.\tag{24}\]
This expression gives, on setting \(a=\alpha\cos\varphi\), \(b=\alpha\sin\varphi\) and separating the real terms from the imaginary ones:
\[\left\{\begin{aligned} &1+\frac{m}{1}\alpha\cos\varphi+\frac{m(m-1)}{1.2}\alpha^2\cos 2\varphi+\cdots\\ &\quad\quad=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{m}{2}}\cos\left(m\operatorname{arc.\,tang}\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}\right),\\ &\quad\frac{m}{1}\alpha\sin\varphi+\frac{m(m-1)}{1.2}\alpha^2\sin 2\varphi+\cdots\\ &\quad\quad=(1+2\alpha\cos\varphi+\alpha^2)^{\frac{m}{2}}\sin\left(m\operatorname{arc.\,tang}\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}\right). \end{aligned}\right.\tag{25}\]

\Head{B. When \(b=0\).}
In this case the general expression takes the following form:
\[\left\{\begin{aligned} &1+\frac{m+ni}{1}a+\frac{(m+ni)(m-1+ni)}{1.2}a^2+\cdots\\ &\quad\quad=(1+a)^m[\cos(n.\log(1+a))+i\sin(n.\log(1+a))]. \end{aligned}\right.\tag{26}\]

\Head{C. When \(n=0\), \(b=0\).}
Then we have
\[1+\frac{m}{1}a+\frac{m(m-1)}{1.2}a^2+\frac{m(m-1)(m-2)}{1.2.3}a^3+\cdots=(1+a)^m.\tag{27}\]
This expression holds for every value of \(m\) when the numerical value of \(a\) is less than unity, and also for every value of \(m\) between \NFolio{I}{245}\(-1\) and \(+\infty\) when \(a=1\), and for every positive value of \(m\) when \(a=-1\). For any other values of \(a\) and \(m\) the left-hand side is a divergent series.

Setting, for example, \(a=1\), \(a=-1\), we have
\[\begin{aligned} &1+\frac{m}{1}+\frac{m(m-1)}{1.2}+\cdots=2^m,\\ &1-\frac{m}{1}+\frac{m(m-1)}{1.2}-\cdots=0. \end{aligned}\]
The first equation holds for every value of \(m\) between \(-1\) and \(+\infty\), and the second for every positive value of \(m\).

\Head{D. When \(\sqrt{a^2+b^2}=1\).}
Then we have
\[\left\{\begin{aligned} &1+\frac{m+ni}{1}(a+\sqrt{a^2-1})+\frac{(m+ni)(m-1+ni)}{1.2}(a+\sqrt{a^2-1})^2+\cdots\\ &=(2+2a)^{\frac{m}{2}}e^{-n\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}}\left[\cos\left(m\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}+\frac{n}{2}\log(2+2a)\right)\right.\\ &\quad\quad\left.+i\sin\left(m\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}+\frac{n}{2}\log(2+2a)\right)\right]. \end{aligned}\right.\tag{28}\]
If we put \(a=\cos\varphi\) here, we get
\[\left\{\begin{aligned} &1+\frac{m+ni}{1}(\cos\varphi+i\sin\varphi)+\frac{(m+ni)(m-1+ni)}{1.2}(\cos 2\varphi+i\sin 2\varphi)+\cdots\\ &=(2+2\cos\varphi)^{\frac{m}{2}}e^{-n(\frac{1}{2}\varphi-\varrho\pi)}\left[\cos\left(m(\frac{1}{2}\varphi-\varrho\pi)+\frac{n}{2}\log(2+2\cos\varphi)\right)\right.\\ &\quad\quad\left.+i\sin\left(m(\frac{1}{2}\varphi-\varrho\pi)+\frac{n}{2}\log(2+2\cos\varphi)\right)\right], \end{aligned}\right.\tag{29}\]
noting that
\[\operatorname{arc.\,tang}\sqrt{\frac{1-a}{1+a}}=\operatorname{arc.\,tang}\sqrt{\frac{1-\cos\varphi}{1+\cos\varphi}}=\operatorname{arc.\,tang}(\operatorname{tang}\frac{1}{2}\varphi)=\frac{1}{2}\varphi-\varrho\pi\]
if we suppose \(\frac{1}{2}\varphi\) to lie between \(\varrho\pi-\frac{\pi}{2}\) and \(\varrho\pi+\frac{\pi}{2}\).

\NFolio{I}{246}\Head{E. When \(\sqrt{a^2+b^2}=1\), \(a=\cos\varphi\), \(b=\sin\varphi\), \(n=0\).}
In this case the preceding expression gives
\[\left\{\begin{aligned} &1+\frac{m}{1}(\cos\varphi+i\sin\varphi)+\frac{m(m-1)}{1.2}(\cos 2\varphi+i\sin 2\varphi)+\cdots\\ &=(2+2\cos\varphi)^{\frac{m}{2}}[\cos m(\frac{1}{2}\varphi-\varrho\pi)+i\sin m(\frac{1}{2}\varphi-\varrho\pi)]\\ &\quad\text{from}\quad \frac{1}{2}\varphi=\varrho\pi-\frac{\pi}{2}\quad\text{to}\quad \frac{1}{2}\varphi=\varrho\pi+\frac{\pi}{2}, \end{aligned}\right.\tag{30}\]
or, separating the real part from the imaginary part,
\[\left\{\begin{aligned} 1+\frac{m}{1}\cos\varphi+\frac{m(m-1)}{1.2}\cos 2\varphi+\cdots&=(2+2\cos\varphi)^{\frac{m}{2}}\cos m(\frac{1}{2}\varphi-\varrho\pi)\\ \frac{m}{1}\sin\varphi+\frac{m(m-1)}{1.2}\sin 2\varphi+\cdots&=(2+2\cos\varphi)^{\frac{m}{2}}\sin m(\frac{1}{2}\varphi-\varrho\pi)\\ \text{from}\quad \frac{1}{2}\varphi=\varrho\pi-\frac{\pi}{2}\quad&\text{to}\quad \frac{1}{2}\varphi=\varrho\pi+\frac{\pi}{2}. \end{aligned}\right.\tag{31}\]

\Head{F. When \(a=0\), \(b=\operatorname{tang}\varphi\).}
In this case, when \(\varphi\) lies between \(+\frac{\pi}{4}\) and \(-\frac{\pi}{4}\), we get
\[\left\{\begin{aligned} &1+\frac{m+ni}{1}i\operatorname{tang}\varphi+\frac{(m+ni)(m-1+ni)}{1.2}(i\operatorname{tang}\varphi)^2+\cdots\\ &\quad=(\cos\varphi)^{-m}e^{-n\varphi}[\cos(m\varphi-n\log\cos\varphi)+i\sin(m\varphi-n\log\cos\varphi)]. \end{aligned}\right.\tag{32}\]

\Head{5.}
By suitable transformations we can derive several other expressions from the preceding ones, some of them quite remarkable. We will work out a few of them. For more detail, see the work by Mr. Cauchy cited above.

\Head{A.}
\Head{\emph{Summation of the series} \(\alpha\cos\varphi-\frac{1}{2}\alpha^2\cos 2\varphi+\frac{1}{3}\alpha^3\cos 3\varphi-\cdots\), \(\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin 2\varphi+\frac{1}{3}\alpha^3\sin 3\varphi-\cdots\).}
When \(\alpha\) is greater than unity, it is easy to see that these series diverge. If \(\alpha\) is less than unity, we saw above that they \NFolio{I}{247}converge; their sums are the quantities \(\beta\) and \(\delta\) of § 3, that is, on putting in place of \(\beta\) and \(\delta\) their values given by equations (18),
\[\left\{\begin{aligned} \frac{1}{2}\log(1+2\alpha\cos\varphi+\alpha^2)&=\alpha\cos\varphi-\frac{1}{2}\alpha^2\cos 2\varphi+\frac{1}{3}\alpha^3\cos 3\varphi-\cdots,\\ \operatorname{arc.\,tang}\frac{\alpha\sin\varphi}{1+\alpha\cos\varphi}&=\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin 2\varphi+\frac{1}{3}\alpha^3\sin 3\varphi-\cdots.\end{aligned}\right.\tag{33}\]
To find the sums of these series when \(\alpha=+1\) or \(-1\), we need only let \(\alpha\) approach that limit. The first expression gives in this way
\[\left\{\begin{aligned} \frac{1}{2}\log(2+2\cos\varphi)&=\cos\varphi-\frac{1}{2}\cos 2\varphi+\frac{1}{3}\cos 3\varphi-\cdots,\\ \frac{1}{2}\log(2-2\cos\varphi)&=-\cos\varphi-\frac{1}{2}\cos 2\varphi-\frac{1}{3}\cos 3\varphi-\cdots, \end{aligned}\right.\tag{34}\]
assuming that the right-hand sides of these equations are convergent series, which is the case, by Theorem II, for every value of \(\varphi\) except \(\varphi=(2\mu+1)\pi\) in the first expression and \(\varphi=2\mu\pi\) in the second, where \(\mu\) is any positive or negative integer.

The second formula gives, if we suppose that \(\varphi\) lies between \(\pi\) and \(-\pi\) and recall that we then have
\[\operatorname{arc.\,tang}\frac{\sin\varphi}{1+\cos\varphi}=\operatorname{arc.\,tang}(\operatorname{tang}\frac{1}{2}\varphi)=\frac{1}{2}\varphi,\]
\[\frac{1}{2}\varphi=\sin\varphi-\frac{1}{2}\sin 2\varphi+\frac{1}{3}\sin 3\varphi-\cdots\quad(\text{from}\quad \varphi=+\pi\quad\text{to}\quad \varphi=-\pi).\tag{35}\]
When \(\varphi=\pi\) or \(=-\pi\), the series reduces to zero, as is easy to see. It follows that the function
\[\sin\varphi-\frac{1}{2}\sin 2\varphi+\frac{1}{3}\sin 3\varphi-\cdots\]
has the remarkable property of being discontinuous at the values \(\varphi=\pi\) and \(\varphi=-\pi\). For when \(\varphi=\pm\pi\), the function reduces to zero; if instead \(\varphi=\pm(\pi-\alpha)\), where \(\alpha\) is positive and less than \(\pi\), the value of the function is
\[\pm\left(\frac{\pi}{2}-\frac{\alpha}{2}\right).\]
Formula (33) contains the following as a particular case:
\[\operatorname{arc.\,tang}\alpha=\alpha-\frac{1}{3}\alpha^3+\frac{1}{5}\alpha^5-\cdots.\tag{36}\]
This is what we find by setting \(\varphi=\frac{\pi}{2}\). This formula applies for every value of \(\alpha\), from \(-1\) to \(+1\), including the limits.

\NFolio{I}{248}\Head{B.}
\Head{\emph{Expansion of \(\cos m\varphi\) and \(\sin m\varphi\) in powers of \(\operatorname{tang}\varphi\).}}
We can derive these expansions from expression (32). For if we set \(n=0\) and separate the real parts from the imaginary parts, we get, after multiplying by \((\cos\varphi)^m\),
\[\left\{\begin{aligned} \cos m\varphi&=(\cos\varphi)^m\left(1-\frac{m(m-1)}{1.2}(\operatorname{tang}\varphi)^2\right.\\ &\quad\quad\left.+\frac{m(m-1)(m-2)(m-3)}{1.2.3.4}(\operatorname{tang}\varphi)^4-\cdots\right),\\ \sin m\varphi&=(\cos\varphi)^m\left(m(\operatorname{tang}\varphi)-\frac{m(m-1)(m-2)}{1.2.3}(\operatorname{tang}\varphi)^3+\cdots\right) \end{aligned}\right.\tag{37}\]
from \(\varphi=\frac{\pi}{4}\) to \(\varphi=-\frac{\pi}{4}\), and these equations hold for every value of \(m\) when \(\operatorname{tang}\varphi\) is less than 1. If \(\operatorname{tang}\varphi=\pm 1\), they hold for every \(m\) between \(-1\) and \(+\infty\). They are then:
\[\left\{\begin{aligned} \cos\left(m\frac{\pi}{4}\right)&=\left(\frac{1}{2}\right)^{\frac{m}{2}}\left(1-\frac{m(m-1)}{1.2}+\frac{m(m-1)(m-2)(m-3)}{1.2.3.4}-\cdots\right)\\ \sin\left(m\frac{\pi}{4}\right)&=\left(\frac{1}{2}\right)^{\frac{m}{2}}\left(m-\frac{m(m-1)(m-2)}{1.2.3}+\cdots\right). \end{aligned}\right.\tag{38}\]

\Head{C.}
\Head{\emph{Expansion of \((\cos x)^n\) and \((\sin x)^n\) in series arranged by the cosines and sines of multiple arcs.}}
For some time several analysts have been working on the expansion of \((\cos x)^n\) and \((\sin x)^n\). But so far, if I am not mistaken, these efforts have not been entirely successful. They have indeed reached expressions that are correct under certain restrictions, but these expressions have not been rigorously established. They can be derived quite simply from the expressions proved above. For if we add the two equations (31), after multiplying the first by \(\cos\alpha\) and the second by \(\sin\alpha\), we get \NFolio{I}{249}\[\begin{aligned} &\cos\alpha+\frac{m}{1}\cos(\alpha-\varphi)+\frac{m(m-1)}{1.2}\cos(\alpha-2\varphi)+\cdots\\ &\quad\quad=(2+2\cos\varphi)^{\frac{m}{2}}\cos\left(\alpha-\frac{m\varphi}{2}+m\varrho\pi\right)\\ &\quad\left(\text{from}\quad \frac{1}{2}\varphi=\varrho\pi-\frac{\pi}{2}\quad\text{to}\quad \frac{1}{2}\varphi=\varrho\pi+\frac{\pi}{2}\right). \end{aligned}\]
Now since \(2+2\cos\varphi=4(\cos\frac{1}{2}\varphi)^2\), we have, on setting \(\varphi=2x\),
\[\begin{gathered} \cos\alpha+\frac{m}{1}\cos(\alpha-2x)+\frac{m(m-1)}{1.2}\cos(\alpha-4x)+\cdots=(2\cos x)^m\cos(\alpha-mx+2m\varrho\pi)\\ \text{from}\quad x=2\varrho\pi-\frac{\pi}{2}\quad\text{to}\quad x=2\varrho\pi+\frac{\pi}{2}\\ \cos\alpha+\frac{m}{1}\cos(\alpha-2x)+\frac{m(m-1)}{1.2}\cos(\alpha-4x)+\cdots=(-2\cos x)^m\cos[\alpha-mx+m(2\varrho+1)\pi]\\ \text{from}\quad x=2\varrho\pi+\frac{\pi}{2}\quad\text{to}\quad x=2\varrho\pi+\frac{3\pi}{2}. \end{gathered}\]
If we now put 1) \(\alpha=mx\); 2) \(\alpha=mx+\frac{\pi}{2}\); 3) \(\alpha=my\), \(x=y-\frac{\pi}{2}\); 4) \(\alpha=my-\frac{\pi}{2}\), \(x=y-\frac{\pi}{2}\), we get
\[\begin{gathered} \text{1)}\quad (2\cos x)^m\cos 2m\varrho\pi=\cos mx+\frac{m}{1}\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x+\cdots,\\ \text{2)}\quad (2\cos x)^m\sin 2m\varrho\pi=\sin mx+\frac{m}{1}\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x+\cdots,\\ \text{from}\quad x=2\varrho\pi-\frac{\pi}{2}\quad\text{to}\quad x=2\varrho\pi+\frac{\pi}{2};\\ \text{3)}\quad (2\sin x)^m\cos m(2\varrho+\frac{1}{2})\pi=\cos mx-\frac{m}{1}\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x-\cdots,\\ \text{4)}\quad (2\sin x)^m\sin m(2\varrho+\frac{1}{2})\pi=\sin mx-\frac{m}{1}\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x-\cdots,\\ \text{from}\quad x=2\varrho\pi\quad\text{to}\quad x=(2\varrho+1)\pi;\\ \text{5)}\quad (-2\cos x)^m\cos m(2\varrho+1)\pi=\cos mx+\frac{m}{1}\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x+\cdots,\\ \text{6)}\quad (-2\cos x)^m\sin m(2\varrho+1)\pi=\sin mx+\frac{m}{1}\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x+\cdots,\\ \text{from}\quad x=(2\varrho+\frac{1}{2})\pi\quad\text{to}\quad x=(2\varrho+\frac{3}{2})\pi;\\ \text{7)}\quad (-2\sin x)^m\cos m(2\varrho+\frac{3}{2})\pi=\cos mx-\frac{m}{1}\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x-\cdots,\\ \text{8)}\quad (-2\sin x)^m\sin m(2\varrho+\frac{3}{2})\pi=\sin mx-\frac{m}{1}\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x-\cdots,\\ \text{from}\quad x=(2\varrho+1)\pi\quad\text{to}\quad x=(2\varrho+2)\pi. \end{gathered}\]

\NFolio{I}{250}These formulas also hold at the limiting values of \(x\) when \(m\) is positive. When \(m\) lies between \(-1\) and 0, these values are excluded.

As particular cases we can consider the following two:
\[\begin{gathered} \begin{aligned} (2\cos x)^m&=\cos mx+\frac{m}{1}\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x+\cdots,\\ 0&=\sin mx+\frac{m}{1}\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x+\cdots, \end{aligned}\\ \left(\text{from}\quad x=-\frac{\pi}{2}\quad\text{to}\quad x=\frac{\pi}{2}\right). \end{gathered}\]

\PaperStart{I-15}{2}{I, XV. On some definite integrals}{1}
\NFolio{I}{251}\PaperNo{XV.}
\PaperTitle{On some definite integrals}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. II, Berlin 1827.}
\ShortRule
When a definite integral contains an indeterminate constant quantity, differentiating it will often yield a differential equation from which we can find the definite integral as a function of the constant quantity. Most often this differential equation is linear; if it is also of the first order, it can, as we know, be integrated. Although this is not generally so when the equation is of the second order or higher, we can still sometimes deduce from these equations several interesting relations between definite integrals. To show this is the object of this memoir.

Let \(\frac{d^2y}{da^2}+p\frac{dy}{da}+qy=0\) be a second-order linear differential equation relating \(y\) and \(a\), where \(p\) and \(q\) are two functions of \(a\). Suppose we know two particular integrals of this equation, namely \(y=y_1\) and \(y=y_2\); we have
\[\frac{d^2y_1}{da^2}+p\frac{dy_1}{da}+qy_1=0;\quad \frac{d^2y_2}{da^2}+p\frac{dy_2}{da}+qy_2=0.\]
Eliminating \(q\) from these equations gives
\[y_2\frac{d^2y_1}{da^2}-y_1\frac{d^2y_2}{da^2}=\frac{d\left(y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}\right)}{da}=-p\left(y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}\right),\]
\NFolio{I}{252}so on integrating,
\[y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}=e^{-\int p da},\tag{0}\]
where \(e\) is the base of Napierian logarithms.

Suppose the two functions \(y_1\) and \(y_2\) are expressed as definite integrals, so that \(y_1=\int v dx\), \(y_2=\int u dx\), with \(v\) and \(u\) functions of \(x\) and \(a\). Then this relation between \(y_1\) and \(y_2\) gives, on substitution,
\[\int u dx\int\frac{dv}{da}dx-\int v dx\int\frac{du}{da}dx=e^{-\int p da}.\tag{1}\]
This equation, as we see, expresses a relation between the four integrals \(\int u dx\), \(\int v dx\), \(\int\frac{du}{da}dx\), \(\int\frac{dv}{da}dx\). We must now find integrals that can satisfy a second-order differential equation. There are several integrals with this property, and we will look at them in turn.

I. Let \(v=\frac{(x+a)^{\gamma+1}}{x^{1-\alpha}(1-x)^{1-\beta}}\) and \(y=\int_0^1\frac{(x+a)^{\gamma+1}dx}{x^{1-\alpha}(1-x)^{1-\beta}}\); then
\[\frac{dy}{da}=(\gamma+1)\int_0^1\frac{(x+a)^{\gamma}dx}{x^{1-\alpha}(1-x)^{1-\beta}},\quad \frac{d^2y}{da^2}=\gamma(\gamma+1)\int_0^1\frac{(x+a)^{\gamma-1}dx}{x^{1-\alpha}(1-x)^{1-\beta}},\]
where the sign \(\int_0^1\) indicates that the integral is taken from \(x=0\) to \(x=1\). Differentiating the quantity \((x+a)^{\gamma}x^{\alpha}(1-x)^{\beta}=r\) with respect to \(x\), we get
\[dr=dx.x^{\alpha-1}(1-x)^{\beta-1}(x+a)^{\gamma-1}[\gamma x(1-x)+\alpha(x+a)(1-x)-\beta(x+a)x].\]
Now
\[\begin{aligned}&\gamma x(1-x)+\alpha(x+a)(1-x)-\beta(x+a)x\\ &=-\gamma(a^2+a)+[a(\beta+\gamma)+(a+1)(\alpha+\gamma)](x+a)-(\alpha+\beta+\gamma)(x+a)^2,\end{aligned}\]
so integrating between the limits \(x=0\), \(x=1\), we get
\[\begin{aligned}&0=-\gamma(a^2+a)\int_0^1\frac{(x+a)^{\gamma-1}dx}{x^{1-\alpha}(1-x)^{1-\beta}}\\ &+[(\beta+\gamma)a+(\alpha+\gamma)(a+1)]\int_0^1\frac{(x+a)^{\gamma}dx}{x^{1-\alpha}(1-x)^{1-\beta}}-(\alpha+\beta+\gamma)\int_0^1\frac{(x+a)^{\gamma+1}dx}{x^{1-\alpha}(1-x)^{1-\beta}}.\end{aligned}\]
\NFolio{I}{253}Dividing this equation by \(\frac{a^2+a}{\gamma+1}\) and substituting for the integrals their values in terms of \(y\), we get
\[\frac{d^2y}{da^2}-\left(\frac{\alpha+\gamma}{a}+\frac{\beta+\gamma}{1+a}\right)\frac{dy}{da}+\frac{(\gamma+1)(\alpha+\beta+\gamma)}{a(a+1)}y=0.\tag{2}\]

If we put \(1-\beta\), \(1-\alpha\), \(\alpha+\beta+\gamma-1\) in place of \(\alpha\), \(\beta\), \(\gamma\) in that order, we get the same equation, so
\[y_1=\int_0^1\frac{(x+a)^{\gamma+1}dx}{x^{1-\alpha}(1-x)^{1-\beta}}\quad\text{and}\quad y_2=\int_0^1\frac{(x+a)^{\alpha+\beta+\gamma}dx}{x^{\beta}(1-x)^{\alpha}}\tag{3}\]
are two particular integrals of this equation.

Now \(p=-\frac{\alpha+\gamma}{a}-\frac{\beta+\gamma}{1+a}\), and consequently \(e^{-\int p da}=Ca^{\alpha+\gamma}(1+a)^{\beta+\gamma}\), so equation (0) gives
\[y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}=Ca^{\alpha+\gamma}(1+a)^{\beta+\gamma}.\tag{4}\]
To find the constant quantity \(C\), let \(a=\infty\); we readily find
\[C=-(\alpha+\beta-1)\int_0^1dx.x^{\alpha-1}(1-x)^{\beta-1}.\int_0^1dx.x^{-\beta}(1-x)^{-\alpha},\]
that is,
\[C=\pi[\cot(\alpha\pi)+\cot(\beta\pi)].\]
Equation (4) then gives
\[\left\{\begin{aligned}&(\alpha+\beta+\gamma)\int_0^1\frac{dx(x+a)^{\gamma+1}}{x^{1-\alpha}(1-x)^{1-\beta}}\cdot\int_0^1\frac{dx(x+a)^{\alpha+\beta+\gamma-1}}{x^{\beta}(1-x)^{\alpha}}\\ &-(\gamma+1)\int_0^1\frac{dx(x+a)^{\gamma}}{x^{1-\alpha}(1-x)^{1-\beta}}\cdot\int_0^1\frac{dx(x+a)^{\alpha+\beta+\gamma}}{x^{\beta}(1-x)^{\alpha}}\\ &=-\pi[\cot(\alpha\pi)+\cot(\beta\pi)]a^{\alpha+\gamma}(1+a)^{\beta+\gamma}.\end{aligned}\right.\tag{5}\]
The case where \(\gamma=-\alpha-\beta\) deserves notice. We then have, as is easy to see,
\[\int_0^1\frac{dx}{x^{1-\alpha}(1-x)^{1-\beta}(x+a)^{\alpha+\beta}}=\frac{1}{a^{\beta}(1+a)^{\alpha}}\int_0^1\frac{dx}{x^{1-\alpha}(1-x)^{1-\beta}}.\]
Now
\[\int_0^1\frac{dx}{x^{1-\alpha}(1-x)^{1-\beta}}=\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)},\]
\NFolio{I}{254}where \(\Gamma m\) is equal to \(\int_0^{\infty}x^{m-1}e^{-x}dx\), so
\[\int_0^1\frac{dx}{x^{1-\alpha}(1-x)^{1-\beta}(x+a)^{\alpha+\beta}}=\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)}\frac{1}{a^{\beta}(1+a)^{\alpha}}.\]

Let \(\beta=1-\alpha\), for example; we have
\[\int_0^1\frac{dx}{(1-x)^{\alpha}x^{1-\alpha}(x+a)}=\frac{\Gamma\alpha.\Gamma(1-\alpha)}{\Gamma(1)}\frac{1}{a^{1-\alpha}(1+a)^{\alpha}}.\]
Now \(\Gamma(1)=1\), \(\Gamma\alpha.\Gamma(1-\alpha)=\frac{\pi}{\sin\alpha\pi}\), so
\[\int_0^1\frac{dx}{(x+a)x^{1-\alpha}(1-x)^{\alpha}}=\frac{\pi}{\sin\alpha\pi}\frac{1}{a^{1-\alpha}(1+a)^{\alpha}}.\]

II. Let \(y=\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma}}\). Differentiating gives
\[\begin{aligned}\frac{dy}{da}&=-\gamma\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+1}},\\ \frac{d^2y}{da^2}&=\gamma(\gamma+1)\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+2}}.\end{aligned}\]
If we differentiate the function \(x^{1-\alpha}(1+x)^{1-\beta}(x+a)^{-\gamma-1}=r\), we get
\[\begin{aligned}dr&=\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+2}}[(1-\alpha)(1+x)(x+a)+(1-\beta)x(x+a)-(\gamma+1)x(1+x)]\\ &=\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+2}}q.\end{aligned}\]
So, since
\[\begin{aligned}q=(\gamma+1)(1-a)a-[(\alpha+\gamma)(1-a)-(\gamma+\beta)a](x+a)&\\ +(1-\alpha-\beta-\gamma)(x+a)^2&,\end{aligned}\]
we have
\[\begin{aligned}&dr=(\gamma+1)a(1-a)\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+2}}\\ &-[(\alpha+\gamma)(1-a)-(\beta+\gamma)a]\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma+1}}+(1-\alpha-\beta-\gamma)\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma}}.\end{aligned}\]
Integrating gives
\[\frac{d^2y}{da^2}+\left(\frac{\alpha+\gamma}{a}-\frac{\beta+\gamma}{1-a}\right)\frac{dy}{da}+\frac{\gamma(1-\alpha-\beta-\gamma)}{a(1-a)}y=0.\tag{6}\]

If we put \(1-\beta\), \(1-\alpha\), \(\gamma+\alpha+\beta-1\) in place of \(\alpha\), \(\beta\), \(\gamma\) in that order, we get the same equation, so \NFolio{I}{255}\[y_1=\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma}}\quad\text{and}\quad y_2=\int_0^{\infty}\frac{x^{\beta-1}dx}{(1+x)^{1-\alpha}(x+a)^{\alpha+\beta+\gamma-1}}\]
are two particular integrals of this equation.

Now since \(p=\frac{\alpha+\gamma}{a}-\frac{\beta+\gamma}{1-a}\) and hence \(e^{-\int p da}=\frac{C}{a^{\alpha+\gamma}(1-a)^{\beta+\gamma}}\), we have by equation (0)
\[y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}=\frac{C}{a^{\alpha+\gamma}(1-a)^{\beta+\gamma}}.\]
Setting \(a=1\), we find \(C=0\), and consequently
\[y_2\frac{dy_1}{da}-y_1\frac{dy_2}{da}=0,\]
that is, \(y_1=Cy_2\), with \(C\) a constant. To find it, we set \(a=1\); we have
\[\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta+\gamma}}=C\int_0^{\infty}\frac{x^{\beta-1}dx}{(1+x)^{\beta+\gamma}}.\]
Now
\[\begin{aligned}\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta+\gamma}}&=\frac{\Gamma(1-\alpha)\Gamma(\alpha+\beta+\gamma-1)}{\Gamma(\beta+\gamma)}\\ \int_0^{\infty}\frac{x^{\beta-1}dx}{(1+x)^{\beta+\gamma}}&=\frac{\Gamma\beta.\Gamma\gamma}{\Gamma(\beta+\gamma)},\end{aligned}\]
so
\[C=\frac{\Gamma(1-\alpha)\Gamma(\alpha+\beta+\gamma-1)}{\Gamma\beta.\Gamma\gamma}.\]
Consequently the equation \(y_1=Cy_2\) gives
\[\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\beta}(x+a)^{\gamma}}=\frac{\Gamma(1-\alpha)\Gamma(\alpha+\beta+\gamma-1)}{\Gamma\beta.\Gamma\gamma}\int_0^{\infty}\frac{x^{\beta-1}dx}{(1+x)^{1-\alpha}(x+a)^{\alpha+\beta+\gamma-1}}.\]

If in equation (6) we put \((1-a)\) in place of \(a\), and \(\beta\) and \(\alpha\) in place of \(\alpha\) and \(\beta\), it does not change form.

It follows that
\[y_3=\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\alpha}(x+1-a)^{\gamma}}\]
is also a particular integral of the same equation. So we have
\[y_3\frac{dy_1}{da}-y_1\frac{dy_3}{da}=\frac{C}{a^{\alpha+\gamma}(1-a)^{\beta+\gamma}}.\]
\NFolio{I}{256}Putting \(xa\) in place of \(x\) in the expression for \(y_1\), we get
\[y_1=a^{-\alpha-\gamma+1}\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma}(1+ax)^{\beta}};\quad \frac{dy_1}{da}=-\gamma a^{-\alpha-\gamma}\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma+1}(1+ax)^{\beta}}.\]
We find in the same way, on putting \((1-a)x\) in place of \(x\),
\[\begin{aligned}y_3&=(1-a)^{-\beta-\gamma+1}\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\gamma}[1+(1-a)x]^{\alpha}},\\ \frac{dy_3}{da}&=\gamma(1-a)^{-\beta-\gamma}\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\gamma+1}[1+(1-a)x]^{\alpha}}.\end{aligned}\]
Substituting these values, multiplying by \(a^{\alpha+\gamma}(1-a)^{\beta+\gamma}\), and writing \(C\) in place of \(-\frac{C}{\gamma}\), we find
\[\left\{\begin{aligned}&C=a\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma}(1+ax)^{\beta}}\cdot\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\gamma+1}[1+(1-a)x]^{\alpha}}\\ &+(1-a)\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\gamma}[1+(1-a)x]^{\alpha}}\cdot\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma+1}(1+ax)^{\beta}}.\end{aligned}\right.\tag{7}\]
To find \(C\), let \(a=0\); we have
\[C=\int_0^{\infty}\frac{x^{-\beta}dx}{(1+x)^{\gamma+\alpha}}\cdot\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma+1}}=\frac{\Gamma(1-\alpha)\Gamma(1-\beta)}{\Gamma(\gamma+1)}\Gamma(\alpha+\beta+\gamma-1).\]

If, for example, we put \(\beta=1-\alpha\), then, noting that
\[\Gamma(1-\alpha)\Gamma\alpha=\frac{\pi}{\sin\alpha\pi},\quad \Gamma(\gamma+1)=\gamma.\Gamma\gamma,\]
we have
\[\begin{aligned}\frac{\pi}{\gamma.\sin\alpha\pi}&=a\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma}(1+ax)^{1-\alpha}}\cdot\int_0^{\infty}\frac{x^{\alpha-1}dx}{(1+x)^{\gamma+1}[1+(1-a)x]^{\alpha}}\\ &+(1-a)\int_0^{\infty}\frac{x^{-\alpha}dx}{(1+x)^{\gamma+1}(1+ax)^{1-\alpha}}\cdot\int_0^{\infty}\frac{x^{\alpha-1}dx}{(1+x)^{\gamma}[1+(1-a)x]^{\alpha}}.\end{aligned}\]
When \(\alpha=\gamma=\frac{1}{2}\), we have
\[\begin{aligned}2\pi&=a\int_0^{\infty}\frac{dx}{\sqrt{x(1+x)(1+ax)}}\cdot\int_0^{\infty}\frac{dx}{\sqrt{x(1+x)^3[1+(1-a)x]}}\\ &+(1-a)\int_0^{\infty}\frac{dx}{\sqrt{x(1+x)[1+(1-a)x]}}\cdot\int_0^{\infty}\frac{dx}{\sqrt{x(1+x)^3(1+ax)}}.\end{aligned}\]

\NFolio{I}{257}All these integrals can be expressed by elliptic functions. For if we let \(x=(\operatorname{tang}\varphi)^2\), then after a few small transformations we have
\[\begin{aligned}\frac{\pi}{2}=a\int_0^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-(1-a)\sin^2\varphi}}\cdot\int_0^{\frac{\pi}{2}}\frac{d\varphi.\cos^2\varphi}{\sqrt{1-a.\sin^2\varphi}}&\\ +(1-a)\int_0^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-a\sin^2\varphi}}\cdot\int_0^{\frac{\pi}{2}}\frac{d\varphi.\cos^2\varphi}{\sqrt{1-(1-a)\sin^2\varphi}}&,\end{aligned}\]
that is, on setting \(a=c^2\), \(b^2=1-c^2\),
\[\frac{\pi}{2}=F^1(c)E^1(b)+F^1(b)E^1(c)-F^1(c)F^1(b),\]
where, in Mr. Legendre's notation,
\[F^1(c)=\int_0^{\frac{\pi}{2}}\frac{d\varphi}{\sqrt{1-c^2\sin^2\varphi}},\quad E^1(c)=\int_0^{\frac{\pi}{2}}d\varphi.\sqrt{1-c^2\sin^2\varphi}.\]

The formula above appears in the \emph{Exercices de Calcul intégral par M. Legendre}, vol. I, \Go{en-f-I-61}{p. 61}.

In the general formula (7) the integrals can be expressed by other integrals whose limits are \(0\) and \(1\). For this purpose let \(x=\frac{y}{1-y}\); we have
\[\left\{\begin{aligned}\frac{\Gamma(1-\alpha)\Gamma(1-\beta)\Gamma(\alpha+\beta+\gamma-1)}{\Gamma(\gamma+1)}=a\int_0^1\frac{dy(1-y)^{\alpha+\beta+\gamma-2}}{y^{\alpha}[1-(1-a)y]^{\beta}}\cdot\int_0^1\frac{dy(1-y)^{\alpha+\beta+\gamma-1}}{y^{\beta}(1-ay)^{\alpha}}&\\ +(1-a)\int_0^1\frac{dy(1-y)^{\alpha+\beta+\gamma-1}}{y^{\alpha}[1-(1-a)y]^{\beta}}\cdot\int_0^1\frac{dy(1-y)^{\alpha+\beta+\gamma-2}}{y^{\beta}(1-ay)^{\alpha}}&.\end{aligned}\right.\tag{8}\]

We saw above that
\[\int_0^1\frac{dx}{x^{1-\alpha}(1-x)^{1-\beta}(x+a)^{\alpha+\beta}}=\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)}\cdot\frac{1}{a^{\beta}(1+a)^{\alpha}}.\]

We can find, as follows, a more general expression of which this is a particular case. If we differentiate the integral
\[y=\int_0^x\frac{dx.x^{\alpha-1}(1-x)^{\beta-1}}{(x+a)^{\alpha+\beta}}\]
with respect to \(a\), we get
\[\frac{dy}{da}=-(\alpha+\beta)\int_0^x\frac{dx.x^{\alpha-1}(1-x)^{\beta-1}}{(x+a)^{\alpha+\beta+1}}.\]

\NFolio{I}{258}It follows that
\[\frac{dy}{da}+\left(\frac{\alpha}{1+a}+\frac{\beta}{a}\right)y=-\frac{x^{\alpha}(1-x)^{\beta}}{a(1+a)(x+a)^{\alpha+\beta}}.\]
Multiplying this equation by \(a^{\beta}(1+a)^{\alpha}\) makes the left-hand side an exact differential, equal to \(d[y.a^{\beta}(1+a)^{\alpha}]\); so on integrating we have
\[y.a^{\beta}(1+a)^{\alpha}=C-x^{\alpha}(1-x)^{\beta}\int_0^a\frac{da.a^{\beta-1}(1+a)^{\alpha-1}}{(a+x)^{\alpha+\beta}}.\]

To find \(C\), which may be a function of \(x\), we set \(a=\infty\). We have
\[y.a^{\beta}(1+a)^{\alpha}=\int_0^xdx.x^{\alpha-1}(1-x)^{\beta-1},\]
and consequently
\[C=\int_0^xdx.x^{\alpha-1}(1-x)^{\beta-1}+x^{\alpha}(1-x)^{\beta}\int_0^{\infty}\frac{da.a^{\beta-1}(1+a)^{\alpha-1}}{(a+x)^{\alpha+\beta}}.\]
If we put \(a=\frac{x-xy}{y-x}\), and hence \(y=\frac{x+ax}{a+x}\), we find
\[\begin{aligned}&\int_0^{\infty}\frac{da.a^{\beta-1}(1+a)^{\alpha-1}}{(a+x)^{\alpha+\beta}}=-x^{-\alpha}(1-x)^{-\beta}\int_1^xdy.y^{\alpha-1}(1-y)^{\beta-1}\\ &=x^{-\alpha}(1-x)^{-\beta}\left(-\int_0^xdx.x^{\alpha-1}(1-x)^{\beta-1}+\int_0^1dx.x^{\alpha-1}(1-x)^{\beta-1}\right).\end{aligned}\]
Substituting this value, we get
\[C=\int_0^1dx.x^{\alpha-1}(1-x)^{\beta-1}=\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)},\]
and consequently
\[\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)}=a^{\beta}(1+a)^{\alpha}\int_0^x\frac{dx.x^{\alpha-1}(1-x)^{\beta-1}}{(x+a)^{\alpha+\beta}}+x^{\alpha}(1-x)^{\beta}\int_0^a\frac{da.a^{\beta-1}(1+a)^{\alpha-1}}{(x+a)^{\alpha+\beta}}.\]

If, for example, \(\alpha+\beta=1\), we have
\[\frac{\pi}{\sin\alpha\pi}=\frac{(1+a)^{\alpha}}{a^{\alpha-1}}\int_0^x\frac{dx.x^{\alpha-1}(1-x)^{-\alpha}}{x+a}+\frac{x^{\alpha}}{(1-x)^{\alpha-1}}\int_0^a\frac{da.a^{-\alpha}(1+a)^{\alpha-1}}{x+a}.\]
If in addition \(\alpha=\frac{1}{2}\), we get
\[\pi=\sqrt{a+a^2}\int_0^x\frac{dx}{(x+a)\sqrt{x-x^2}}+\sqrt{x-x^2}\int_0^a\frac{da}{(a+x)\sqrt{a+a^2}},\]
\NFolio{I}{259}which is correct, for
\[\begin{aligned}\int_0^x\frac{dx}{(x+a)\sqrt{x-x^2}}&=\frac{2}{\sqrt{a+a^2}}\operatorname{arc.\,tang}\sqrt{\frac{x+xa}{a-ax}},\\ \int_0^a\frac{da}{(a+x)\sqrt{a+a^2}}&=\frac{2}{\sqrt{x-x^2}}\operatorname{arc.\,tang}\sqrt{\frac{a-ax}{x+xa}}\end{aligned}\]
and \(\operatorname{arc.\,tang}z+\operatorname{arc.\,tang}\frac{1}{z}=\frac{\pi}{2}\).

III. Let \(y=\int_0^1e^{-ax}x^{\alpha-1}(1-x)^{\beta-1}dx\), where \(\alpha>0\), \(\beta>0\).

Differentiating with respect to \(a\), we get
\[\begin{aligned}\frac{dy}{da}&=-\int_0^1e^{-ax}x^{\alpha}(1-x)^{\beta-1}dx,\\ \frac{d^2y}{da^2}&=\int_0^1e^{-ax}x^{\alpha+1}(1-x)^{\beta-1}dx.\end{aligned}\]

When we differentiate the function \(r=e^{-ax}x^{\alpha}(1-x)^{\beta}\) with respect to \(x\), we get
\[\begin{aligned}dr=\alpha e^{-ax}x^{\alpha-1}(1-x)^{\beta-1}dx-(\alpha+\beta+a)e^{-ax}x^{\alpha}(1-x)^{\beta-1}dx&\\ +ae^{-ax}x^{\alpha+1}(1-x)^{\beta-1}dx&,\end{aligned}\]
so by integrating from \(x=0\) to \(x=1\) and substituting for the integrals their values in terms of \(y\), \(\frac{dy}{da}\), and \(\frac{d^2y}{da^2}\), we have
\[\frac{d^2y}{da^2}+\left(\frac{\alpha+\beta}{a}+1\right)\frac{dy}{da}+\frac{\alpha}{a}y=0.\]

We can also satisfy this equation by setting
\[y=y_1=\int_1^{\infty}e^{-ax}x^{\alpha-1}(x-1)^{\beta-1}dx,\]
with \(a\) positive. Now we have \(p=\frac{\alpha+\beta}{a}+1\), so \(e^{-\int p da}=\frac{C}{e^aa^{\alpha+\beta}}\). Thus equation (0) gives
\[y_1\frac{dy}{da}-y\frac{dy_1}{da}=\frac{C}{e^aa^{\alpha+\beta}}.\]

\NFolio{I}{260}If in the expression for \(y_1\) we put \(x+1\) in place of \(x\), we find
\[\begin{aligned}y_1&=e^{-a}\int_0^{\infty}e^{-ax}x^{\beta-1}(1+x)^{\alpha-1}dx,\\ \frac{dy_1}{da}&=-e^{-a}\int_0^{\infty}e^{-ax}x^{\beta-1}(1+x)^{\alpha}dx,\end{aligned}\]
or, on putting \(\frac{x}{a}\) in place of \(x\),
\[\begin{aligned}y_1&=e^{-a}a^{-\alpha-\beta+1}\int_0^{\infty}e^{-x}x^{\beta-1}(a+x)^{\alpha-1}dx,\\ \frac{dy_1}{da}&=-e^{-a}a^{-\alpha-\beta}\int_0^{\infty}e^{-x}x^{\beta-1}(a+x)^{\alpha}dx.\end{aligned}\]
Substituting these values of \(y_1\), \(\frac{dy_1}{da}\) as well as those of \(y\), \(\frac{dy}{da}\), multiplying by \(e^aa^{\alpha+\beta}\), and setting \(a=0\), we find
\[C=\int_0^{\infty}e^{-x}dx.x^{\beta+\alpha-1}.\int_0^1dx.x^{\alpha-1}(1-x)^{\beta-1},\]
that is,
\[C=\Gamma(\alpha+\beta)\frac{\Gamma\alpha.\Gamma\beta}{\Gamma(\alpha+\beta)}=\Gamma\alpha.\Gamma\beta.\]
So we have
\[\begin{aligned}\Gamma\alpha.\Gamma\beta=\int_0^1e^{-ax}dx.x^{\alpha-1}(1-x)^{\beta-1}.\int_0^{\infty}e^{-x}dx.x^{\beta-1}(a+x)^{\alpha}&\\ -a\int_0^1e^{-ax}dx.x^{\alpha}(1-x)^{\beta-1}.\int_0^{\infty}e^{-x}dx.x^{\beta-1}(a+x)^{\alpha-1}&.\end{aligned}\]
When \(\beta=1-\alpha\), we have
\[\begin{aligned}\frac{\pi}{\sin\alpha\pi}=\int_0^1\frac{dx}{x}e^{-ax}\left(\frac{x}{1-x}\right)^{\alpha}.\int_0^{\infty}e^{-x}dx\left(1+\frac{a}{x}\right)^{\alpha}&\\ -a\int_0^1dx.e^{-ax}\left(\frac{x}{1-x}\right)^{\alpha}.\int_0^{\infty}\frac{dx}{x+a}e^{-x}\left(1+\frac{a}{x}\right)^{\alpha}&.\end{aligned}\]

IV. Let
\[y=\int_0^{\infty}e^{ax-x^2}x^{\alpha-1}dx,\quad\text{where}\quad \alpha>0.\]

Differentiating, we have \NFolio{I}{261}\[\frac{dy}{da}=\int_0^{\infty}e^{ax-x^2}x^{\alpha}dx,\quad \frac{d^2y}{da^2}=\int_0^{\infty}e^{ax-x^2}x^{\alpha+1}dx.\]
Now
\[d(e^{ax-x^2}x^{\alpha})=dx.e^{ax-x^2}x^{\alpha-1}(\alpha+ax-2x^2),\]
so by integrating from \(x=0\) to \(x=\infty\), substituting the values of the integrals in terms of \(y\), \(\frac{dy}{da}\), and \(\frac{d^2y}{da^2}\), and dividing by \(-2\), we have
\[\frac{d^2y}{da^2}-\frac{1}{2}a\frac{dy}{da}-\frac{1}{2}\alpha y=0.\]
This equation keeps the same form when we replace \(a\) by \(-a\), so
\[y=y_1=\int_0^{\infty}e^{-ax-x^2}x^{\alpha-1}dx\]
is likewise a particular integral of this equation. Since \(p\) equals \(-\frac{1}{2}a\), we have \(e^{-\int p da}=Ce^{\frac{a^2}{4}}\), and consequently
\[y_1\frac{dy}{da}-y\frac{dy_1}{da}=Ce^{\frac{a^2}{4}}.\]

If, to find the constant quantity \(C\), we set \(a=0\), we find
\[\begin{aligned}y&=\int_0^{\infty}e^{-x^2}x^{\alpha-1}dx=\frac{1}{2}\Gamma\left(\frac{\alpha}{2}\right),\\ \frac{dy}{da}&=\int_0^{\infty}e^{-x^2}x^{\alpha}dx=\frac{1}{2}\Gamma\left(\frac{\alpha+1}{2}\right),\\ y_1&=\int_0^{\infty}e^{-x^2}x^{\alpha-1}dx=\frac{1}{2}\Gamma\left(\frac{\alpha}{2}\right),\\ \frac{dy_1}{da}&=-\int_0^{\infty}e^{-x^2}x^{\alpha}dx=-\frac{1}{2}\Gamma\left(\frac{\alpha+1}{2}\right),\end{aligned}\]
so by substitution
\[C=\frac{1}{2}\Gamma\left(\frac{\alpha+1}{2}\right)\Gamma\left(\frac{\alpha}{2}\right),\]
and hence
\[\begin{aligned}\frac{1}{2}\Gamma\left(\frac{\alpha+1}{2}\right)\Gamma\left(\frac{\alpha}{2}\right)e^{\frac{a^2}{4}}=\int_0^{\infty}e^{ax-x^2}dx.x^{\alpha-1}.\int_0^{\infty}e^{-ax-x^2}dx.x^{\alpha}&\\ +\int_0^{\infty}e^{ax-x^2}dx.x^{\alpha}.\int_0^{\infty}e^{-ax-x^2}dx.x^{\alpha-1}&.\end{aligned}\]
\NFolio{I}{262}If we put \(a\sqrt{-1}\) in place of \(a\), we get the following formula:
\[\begin{aligned}\frac{1}{4}\Gamma\left(\frac{\alpha+1}{2}\right)\Gamma\left(\frac{\alpha}{2}\right)e^{-\frac{a^2}{4}}&=\int_0^{\infty}dx.e^{-x^2}\cos ax.x^{\alpha-1}.\int_0^{\infty}dx.e^{-x^2}\cos ax.x^{\alpha}\\ &+\int_0^{\infty}dx.e^{-x^2}\sin ax x^{\alpha-1}.\int_0^{\infty}dx.e^{-x^2}\sin ax.x^{\alpha}.\end{aligned}\]

Note. The constant quantities (exponents) in the integrals in this memoir must have values for which the integrals do not become infinite. These values are easy to find.

\ShortRule
\PaperStart{I-16}{2}{I, XVI. Researches on elliptic functions}{1}
\NFolio{I}{263}\PaperNo{XVI.}
\PaperTitle{Researches on elliptic functions}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 2, 3. Berlin 1827, 1828.}
\ShortRule
For a long time the logarithmic functions, and the exponential and circular functions, were the only transcendental functions that drew the attention of mathematicians. Only recently have we begun to consider a few others. Among these we must single out the functions called elliptic, both for their beautiful analytic properties and for their application in the various branches of mathematics. The first idea of these functions came from the immortal Euler, who proved that the separated equation
\[\frac{dx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}}+\frac{dy}{\sqrt{\alpha+\beta y+\gamma y^2+\delta y^3+\varepsilon y^4}}=0\]
is algebraically integrable. After Euler, Lagrange added something by giving his elegant theory of the transformation of the integral \(\int\frac{R.dx}{\sqrt{(1-p^2x^2)(1-q^2x^2)}}\), where \(R\) is a rational function of \(x\). But the first and, if I am not mistaken, the only one to look deeply into the nature of these functions is Mr. Legendre, who, first in a memoir on elliptic functions and then in his excellent Exercices de mathématiques, developed a number of elegant properties of these functions and showed how they could be applied. Since the publication of that work, nothing has been added to \NFolio{I}{264}Mr. Legendre's theory. I believe it will give some pleasure to see these functions investigated further here.

In general, the name elliptic functions covers any function included in the integral
\[\int\frac{Rdx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}},\]
where \(R\) is a rational function and \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) are constant and \emph{real} quantities. Mr. Legendre proved that by suitable substitutions this integral can always be reduced to the form
\[\int\frac{Pdy}{\sqrt{a+by^2+cy^4}},\]
where \(P\) is a rational function of \(y^2\). By suitable reductions, this integral can then be brought to the form
\[\int\frac{A+By^2}{C+Dy^2}\frac{dy}{\sqrt{a+by^2+cy^4}},\]
and this in turn to
\[\int\frac{A+B\sin^2\theta}{C+D\sin^2\theta}\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\]
where \(c\) is real and less than one.

It follows that any elliptic function can be reduced to one of the three forms:
\[\int\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}};\quad \int d\theta\sqrt{1-c^2\sin^2\theta},\quad \int\frac{d\theta}{(1+n\sin^2\theta)\sqrt{1-c^2\sin^2\theta}},\]
which Mr. Legendre calls elliptic functions of the first, second, and third kind. These are the three functions Mr. Legendre studied, especially the first, which has the most remarkable and simplest properties.

In this memoir I propose to consider the inverse function, that is, the function \(\varphi\alpha\) determined by the equations
\[\begin{gathered}\alpha=\int\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\\ \sin\theta=\varphi\alpha=x.\end{gathered}\]
The last equation gives
\[d\theta\sqrt{1-\sin^2\theta}=d(\varphi\alpha)=dx,\]
\NFolio{I}{265}so
\[\alpha=\int_0\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\]
Mr. Legendre supposes \(c^2\) positive, but I have noticed that the formulas become simpler if we suppose \(c^2\) negative, equal to \(-e^2\). For greater symmetry I also write \(1-c^2x^2\) in place of \(1-x^2\), so that the function \(\varphi\alpha=x\) is given by the equation
\[\alpha=\int_0\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}},\]
or equivalently
\[\varphi'\alpha=\sqrt{(1-c^2\varphi^2\alpha)(1+e^2\varphi^2\alpha)}.\]
For brevity I introduce two other functions of \(\alpha\), namely
\[f\alpha=\sqrt{1-c^2\varphi^2\alpha};\quad F\alpha=\sqrt{1+e^2\varphi^2\alpha}.\]

Several properties of these functions follow immediately from the known properties of the elliptic function of the first kind, but others are more hidden. For example, we prove that the equations \(\varphi\alpha=0\), \(f\alpha=0\), \(F\alpha=0\) have infinitely many roots, all of which can be found. One of the most remarkable properties is that we can express \(\varphi(m\alpha)\), \(f(m\alpha)\), \(F(m\alpha)\) (\(m\) being an integer) rationally in terms of \(\varphi\alpha\), \(f\alpha\), \(F\alpha\). So nothing is easier than finding \(\varphi(m\alpha)\), \(f(m\alpha)\), \(F(m\alpha)\) when we know \(\varphi\alpha\), \(f\alpha\), \(F\alpha\); but the inverse problem, namely to determine \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) in terms of \(\varphi(m\alpha)\), \(f(m\alpha)\), \(F(m\alpha)\), is harder, because it depends on an equation of high degree (namely of degree \(m^2\)).

Solving this equation is the main aim of this memoir. First we will show how to find all the roots by means of the functions \(\varphi\), \(f\), \(F\). We will then consider the algebraic solution of the equation in question, and arrive at this remarkable result: \(\varphi\frac{\alpha}{m}\), \(f\frac{\alpha}{m}\), \(F\frac{\alpha}{m}\) can be expressed in terms of \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) by a formula which, as far as \(\alpha\) is concerned, contains no irrationalities other than radicals. This gives a very general class of equations that are algebraically solvable. Notice that the expressions for the roots contain constant quantities which in general cannot be expressed by algebraic quantities. These constant quantities depend on an equation of degree \(m^2-1\). We will show how, by means of algebraic functions, \NFolio{I}{266}we can reduce the problem to solving an equation of degree \(m+1\). We will give several expressions for the functions \(\varphi(2n+1)\alpha\), \(f(2n+1)\alpha\), \(F(2n+1)\alpha\) as functions of \(\varphi\alpha\), \(f\alpha\), \(F\alpha\). From these we will then deduce the values of \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) as functions of \(\alpha\). We will prove that these functions can be decomposed into infinitely many factors, and even into infinitely many partial fractions.

\Head{\SecMark{I-16-s11}{§ I. Fundamental properties of the functions φα, fα, Fα.}§ I.}
\Head{\emph{Fundamental properties of the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\).}}
\Head{1.}
If we suppose that
\[\varphi\alpha=x,\tag{1}\]
then by what precedes we have
\[\alpha=\int_0^x\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}.\tag{2}\]
This shows that \(\alpha\), considered as a function of \(x\), is positive from \(x=0\) to \(x=\frac{1}{c}\). So if we put
\[\frac{\omega}{2}=\int_0^{\frac{1}{c}}\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}},\tag{3}\]
it is obvious that \(\varphi\alpha\) is positive and increases from \(\alpha=0\) to \(\alpha=\frac{\omega}{2}\), and that we have
\[\varphi(0)=0,\quad \varphi\left(\frac{\omega}{2}\right)=\frac{1}{c}.\tag{4}\]
Since \(\alpha\) changes sign when we write \(-x\) in place of \(x\), the function \(\varphi\alpha\) does the same when \(\alpha\) changes sign, so we have the equation
\[\varphi(-\alpha)=-\varphi\alpha.\tag{5}\]
If we put \(xi\) in place of \(x\) in (1) (where \(i\) stands for the imaginary quantity \(\sqrt{-1}\), for brevity) and denote the value of \(\alpha\) by \(\beta i\), we get
\[xi=\varphi(\beta i)\quad\text{and}\quad \beta=\int_0^x\frac{dx}{\sqrt{(1+c^2x^2)(1-e^2x^2)}}.\tag{6}\]
\NFolio{I}{267}\(\beta\) is real and positive from \(x=0\) to \(x=\frac{1}{e}\), so if we put
\[\frac{\varpi}{2}=\int_0^{\frac{1}{e}}\frac{dx}{\sqrt{(1-e^2x^2)(1+c^2x^2)}},\tag{7}\]
\(x\) is positive from \(\beta=0\) to \(\beta=\frac{\varpi}{2}\), that is, the function \(\frac{1}{i}\varphi(\beta i)\) is positive between the same limits. Putting \(\beta=\alpha\) and \(y=\frac{\varphi(\alpha i)}{i}\), we have
\[\alpha=\int_0^y\frac{dy}{\sqrt{(1-e^2y^2)(1+c^2y^2)}},\]
so we see that if we put \(c\) in place of \(e\) and \(e\) in place of \(c\),
\[\frac{\varphi(\alpha i)}{i}\quad\text{becomes}\quad \varphi\alpha.\]
And since
\[\begin{aligned}f\alpha&=\sqrt{1-c^2\varphi^2\alpha},\\ F\alpha&=\sqrt{1+e^2\varphi^2\alpha},\end{aligned}\]
we see that by changing \(c\) into \(e\) and \(e\) into \(c\), we change \(f(\alpha i)\) and \(F(\alpha i)\) into \(F\alpha\) and \(f\alpha\), respectively. Finally, equations (3) and (7) show that by the same transformation \(\omega\) and \(\varpi\) change into \(\varpi\) and \(\omega\), respectively.

By formula (7) we have \(x=\frac{1}{e}\) when \(\beta=\frac{\varpi}{2}\), so by the equation \(xi=\varphi(\beta i)\) we get
\[\varphi\left(\frac{\varpi i}{2}\right)=i\cdot\frac{1}{e}.\tag{8}\]

\Head{2.}
By what precedes, we have the values of \(\varphi\alpha\) for every real value of \(\alpha\) between \(-\frac{\omega}{2}\) and \(+\frac{\omega}{2}\), and for every imaginary value of this quantity of the form \(\beta i\), if \(\beta\) is a quantity between the limits \(-\frac{\varpi}{2}\) and \(+\frac{\varpi}{2}\). We now have to find the value of this function for any value, real or imaginary, of the \NFolio{I}{268}variable. To do this, we first establish the fundamental properties of the functions \(\varphi\), \(f\), and \(F\).

Since we have
\[\begin{aligned}f^2\alpha&=1-c^2\varphi^2\alpha,\\ F^2\alpha&=1+e^2\varphi^2\alpha,\end{aligned}\]
differentiating gives
\[\begin{aligned}f\alpha.f'\alpha&=-c^2\varphi\alpha.\varphi'\alpha,\\ F\alpha.F'\alpha&=e^2\varphi\alpha.\varphi'\alpha.\end{aligned}\]
Now by (2) we have
\[\varphi'\alpha=\sqrt{(1-c^2\varphi^2\alpha)(1+e^2\varphi^2\alpha)}=f\alpha.F\alpha,\]
so substituting this value of \(\varphi'\alpha\) in the two preceding equations, we find that the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) are related by the equations
\[\left\{\begin{aligned}\varphi'\alpha&=f\alpha.F\alpha,\\ f'\alpha&=-c^2\varphi\alpha.F\alpha,\\ F'\alpha&=e^2\varphi\alpha.f\alpha.\end{aligned}\right.\tag{9}\]
With this settled, I say that if we denote two indeterminates by \(\alpha\) and \(\beta\), we have
\[\left\{\begin{aligned}\varphi(\alpha+\beta)&=\frac{\varphi\alpha.f\beta.F\beta+\varphi\beta.f\alpha.F\alpha}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta},\\ f(\alpha+\beta)&=\frac{f\alpha.f\beta-c^2\varphi\alpha.\varphi\beta.F\alpha.F\beta}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta},\\ F(\alpha+\beta)&=\frac{F\alpha.F\beta+e^2\varphi\alpha.\varphi\beta.f\alpha.f\beta}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta}.\end{aligned}\right.\tag{10}\]

These formulas can be deduced at once from the known properties of elliptic functions (Legendre, Exercices de Calcul intégral); but they can also be verified easily as follows.

If we denote the right-hand side of the first of equations (10) by \(r\), differentiating with respect to \(\alpha\) gives
\[\begin{aligned}\frac{dr}{d\alpha}=\frac{\varphi'\alpha.f\beta.F\beta+\varphi\beta.F\alpha.f'\alpha+\varphi\beta.f\alpha.F'\alpha}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta}&\\ -\frac{(\varphi\alpha.f\beta.F\beta+\varphi\beta.f\alpha.F\alpha)2e^2c^2\varphi\alpha.\varphi^2\beta.\varphi'\alpha}{(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)^2}&.\end{aligned}\]
Substituting for \(\varphi'\alpha\), \(f'\alpha\), \(F'\alpha\) their values from equations (9), we get \NFolio{I}{269}\[\begin{aligned}\frac{dr}{d\alpha}&=\frac{f\alpha.F\alpha.f\beta.F\beta}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta}-\frac{2e^2c^2\varphi^2\alpha.\varphi^2\beta.f\alpha.f\beta.F\alpha.F\beta}{(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)^2}\\ &+\frac{\varphi\alpha.\varphi\beta.(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)(-c^2F^2\alpha+e^2f^2\alpha)-2e^2c^2\varphi\alpha.\varphi\beta.\varphi^2\beta.f^2\alpha.F^2\alpha}{(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)^2},\end{aligned}\]
from which, after substituting the values \(1-c^2\varphi^2\alpha\), \(1+e^2\varphi^2\alpha\) for \(f^2\alpha\) and \(F^2\alpha\) and simplifying, we get
\[\frac{dr}{d\alpha}=\frac{(1-e^2c^2\varphi^2\alpha.\varphi^2\beta)[(e^2-c^2)\varphi\alpha.\varphi\beta+f\alpha.f\beta.F\alpha.F\beta]-2e^2c^2\varphi\alpha.\varphi\beta(\varphi^2\alpha+\varphi^2\beta)}{(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)^2}.\]
Now \(\alpha\) and \(\beta\) enter symmetrically into the expression for \(r\); so we get the value of \(\frac{dr}{d\beta}\) by interchanging \(\alpha\) and \(\beta\) in the value of \(\frac{dr}{d\alpha}\). But this does not change the value of the expression for \(\frac{dr}{d\alpha}\), so we have
\[\frac{dr}{d\alpha}=\frac{dr}{d\beta}.\]

This partial differential equation shows that \(r\) is a function of \(\alpha+\beta\); so we have
\[r=\psi(\alpha+\beta).\]
We find the form of the function \(\psi\) by giving \(\beta\) a particular value. If, for example, we suppose \(\beta=0\) and note that \(\varphi(0)=0\), \(f(0)=1\), \(F(0)=1\), the two values of \(r\) become
\[r=\varphi\alpha\quad\text{and}\quad r=\psi\alpha,\]
so
\[\psi\alpha=\varphi\alpha,\]
which gives
\[r=\psi(\alpha+\beta)=\varphi(\alpha+\beta).\]
So the first of formulas (10) does indeed hold.

The other two formulas can be verified in the same way.

\Head{3.}
A host of other formulas can be deduced from (10). I will give some of the most remarkable. For brevity I put
\[1+e^2c^2\varphi^2\alpha.\varphi^2\beta=R.\tag{11}\]
First, by changing the sign of \(\beta\), we get \NFolio{I}{270}\[\left\{\begin{aligned}\varphi(\alpha+\beta)+\varphi(\alpha-\beta)&=\frac{2\varphi\alpha.f\beta.F\beta}{R},\\ \varphi(\alpha+\beta)-\varphi(\alpha-\beta)&=\frac{2\varphi\beta.f\alpha.F\alpha}{R},\\ f(\alpha+\beta)+f(\alpha-\beta)&=\frac{2f\alpha.f\beta}{R},\\ f(\alpha+\beta)-f(\alpha-\beta)&=\frac{-2c^2.\varphi\alpha.\varphi\beta.F\alpha.F\beta}{R},\\ F(\alpha+\beta)+F(\alpha-\beta)&=\frac{2F\alpha.F\beta}{R},\\ F(\alpha+\beta)-F(\alpha-\beta)&=\frac{2e^2.\varphi\alpha.\varphi\beta.f\alpha.f\beta}{R}.\end{aligned}\right.\tag{12}\]

Forming the product of \(\varphi(\alpha+\beta)\) and \(\varphi(\alpha-\beta)\), we find
\[\begin{aligned}\varphi(\alpha+\beta).\varphi(\alpha-\beta)=\frac{\varphi\alpha.f\beta.F\beta+\varphi\beta.f\alpha.F\alpha}{R}\cdot\frac{\varphi\alpha.f\beta.F\beta-\varphi\beta.f\alpha.F\alpha}{R}&\\ =\frac{\varphi^2\alpha.f^2\beta.F^2\beta-\varphi^2\beta.f^2\alpha.F^2\alpha}{R^2}&,\end{aligned}\]
or, on substituting the values of \(f^2\beta\), \(F^2\beta\), \(f^2\alpha\), \(F^2\alpha\) in terms of \(\varphi\beta\) and \(\varphi\alpha\),
\[\begin{aligned}\varphi(\alpha+\beta).\varphi(\alpha-\beta)=\frac{\varphi^2\alpha-\varphi^2\beta-e^2c^2\varphi^2\alpha.\varphi^4\beta+e^2c^2\varphi^2\beta.\varphi^4\alpha}{R^2}&\\ =\frac{(\varphi^2\alpha-\varphi^2\beta)(1+e^2c^2\varphi^2\alpha.\varphi^2\beta)}{R^2}&.\end{aligned}\]
Now \(R=1+e^2c^2\varphi^2\alpha.\varphi^2\beta\), so
\[\varphi(\alpha+\beta).\varphi(\alpha-\beta)=\frac{\varphi^2\alpha-\varphi^2\beta}{R}.\tag{13}\]
In the same way we find
\[\left\{\begin{aligned}&f(\alpha+\beta).f(\alpha-\beta)=\frac{f^2\alpha-c^2\varphi^2\beta.F^2\alpha}{R}=\frac{f^2\beta-c^2\varphi^2\alpha.F^2\beta}{R}\\ &=\frac{1-c^2\varphi^2\alpha-c^2\varphi^2\beta-c^2e^2\varphi^2\alpha.\varphi^2\beta}{R}=\frac{f^2\alpha.f^2\beta-c^2(c^2+e^2)\varphi^2\alpha.\varphi^2\beta}{R},\\ &F(\alpha+\beta).F(\alpha-\beta)=\frac{F^2\alpha+e^2\varphi^2\beta.f^2\alpha}{R}=\frac{F^2\beta+e^2\varphi^2\alpha.f^2\beta}{R}\\ &=\frac{1+e^2\varphi^2\alpha+e^2\varphi^2\beta-e^2c^2\varphi^2\alpha.\varphi^2\beta}{R}=\frac{F^2\alpha.F^2\beta-e^2(c^2+e^2)\varphi^2\alpha.\varphi^2\beta}{R}.\end{aligned}\right.\tag{14}\]

\NFolio{I}{271}\Head{4.}
Setting \(\beta=\pm\frac{\omega}{2}\), \(\beta=\pm\frac{\varpi}{2}i\) in formulas (10), and noting that \(f\left(\pm\frac{\omega}{2}\right)=0\), \(F\left(\pm\frac{\varpi}{2}i\right)=0\), we have
\[\left\{\begin{gathered}\varphi\left(\alpha\pm\frac{\omega}{2}\right)=\pm\varphi\frac{\omega}{2}\cdot\frac{f\alpha}{F\alpha};\quad f\left(\alpha\pm\frac{\omega}{2}\right)=\mp\frac{F\frac{\omega}{2}}{\varphi\frac{\omega}{2}}\cdot\frac{\varphi\alpha}{F\alpha};\\ F\left(\alpha\pm\frac{\omega}{2}\right)=\frac{F\frac{\omega}{2}}{F\alpha};\\ \varphi\left(\alpha\pm\frac{\varpi}{2}i\right)=\pm\varphi\left(\frac{\varpi}{2}i\right)\cdot\frac{F\alpha}{f\alpha};\quad F\left(\alpha\pm\frac{\varpi}{2}i\right)=\mp\frac{f\left(\frac{\varpi}{2}i\right)}{\varphi\left(\frac{\varpi}{2}i\right)}\cdot\frac{\varphi\alpha}{f\alpha};\\ f\left(\alpha\pm\frac{\varpi}{2}i\right)=\frac{f\left(\frac{\varpi}{2}i\right)}{f\alpha},\end{gathered}\right.\tag{15}\]
or equivalently:
\[\left\{\begin{gathered}\varphi\left(\alpha\pm\frac{\omega}{2}\right)=\pm\frac{1}{c}\frac{f\alpha}{F\alpha};\quad f\left(\alpha\pm\frac{\omega}{2}\right)=\mp\sqrt{e^2+c^2}\frac{\varphi\alpha}{F\alpha};\\ F\left(\alpha\pm\frac{\omega}{2}\right)=\frac{\sqrt{e^2+c^2}}{c}\frac{1}{F\alpha};\\ \varphi\left(\alpha\pm\frac{\varpi}{2}i\right)=\pm\frac{i}{e}\frac{F\alpha}{f\alpha};\quad F\left(\alpha\pm\frac{\varpi}{2}i\right)=\pm i\sqrt{e^2+c^2}\frac{\varphi\alpha}{f\alpha};\\ f\left(\alpha\pm\frac{\varpi}{2}i\right)=\frac{\sqrt{e^2+c^2}}{e}\frac{1}{f\alpha}.\end{gathered}\right.\tag{16}\]
From this we get at once:
\[\left\{\begin{gathered}\varphi\left(\frac{\omega}{2}+\alpha\right)=\varphi\left(\frac{\omega}{2}-\alpha\right);\quad f\left(\frac{\omega}{2}+\alpha\right)=-f\left(\frac{\omega}{2}-\alpha\right);\\ F\left(\frac{\omega}{2}+\alpha\right)=F\left(\frac{\omega}{2}-\alpha\right);\\ \varphi\left(\frac{\varpi}{2}i+\alpha\right)=\varphi\left(\frac{\varpi}{2}i-\alpha\right);\quad F\left(\frac{\varpi}{2}i+\alpha\right)=-F\left(\frac{\varpi}{2}i-\alpha\right);\\ f\left(\frac{\varpi}{2}i+\alpha\right)=f\left(\frac{\varpi}{2}i-\alpha\right)\end{gathered}\right.\tag{17}\]
\NFolio{I}{272}\[\left\{\begin{gathered}\varphi\left(\alpha\pm\frac{\omega}{2}\right)\varphi\left(\alpha+\frac{\varpi}{2}i\right)=\pm\frac{i}{ce};\quad F\left(\alpha\pm\frac{\omega}{2}\right)F\alpha=\frac{\sqrt{e^2+c^2}}{c};\\ f\left(\alpha\pm\frac{\varpi}{2}i\right)f\alpha=\frac{\sqrt{e^2+c^2}}{e}.\end{gathered}\right.\tag{18}\]
Setting \(\alpha=\frac{\omega}{2}\) and \(\frac{\varpi}{2}i\), we deduce
\[\varphi\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0},\quad f\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0},\quad F\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}.\]
Next, putting \(\alpha+\frac{\omega}{2}\) in place of \(\alpha\) in the first three equations (17), and \(\alpha+\frac{\varpi}{2}i\) in place of \(\alpha\) in the last three, we get the following:
\[\left\{\begin{aligned}&\varphi(\alpha+\omega)=-\varphi\alpha;\quad f(\alpha+\omega)=-f\alpha;\quad F(\alpha+\omega)=F\alpha;\\ &\varphi(\alpha+\varpi i)=-\varphi\alpha;\quad f(\alpha+\varpi i)=f\alpha;\quad F(\alpha+\varpi i)=-F\alpha.\end{aligned}\right.\tag{19}\]
And putting \(\alpha+\omega\) and \(\alpha+\varpi i\) in place of \(\alpha\) gives:
\[\left\{\begin{aligned}&\varphi(2\omega+\alpha)=\varphi\alpha;\quad \varphi(2\varpi i+\alpha)=\varphi\alpha;\quad \varphi(\omega+\varpi i+\alpha)=\varphi\alpha;\\ &f(2\omega+\alpha)=f\alpha;\quad f(\varpi i+\alpha)=f\alpha;\\ &F(\omega+\alpha)=F\alpha;\quad F(2\varpi i+\alpha)=F\alpha.\end{aligned}\right.\tag{20}\]

These equations show that the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) are \emph{periodic} functions. We can readily deduce the following, where \(m\) and \(n\) are two positive or negative integers:
\[\left\{\begin{aligned}&\varphi[(m+n)\omega+(m-n)\varpi i+\alpha]=\varphi\alpha;\\ &\varphi[(m+n)\omega+(m-n+1)\varpi i+\alpha]=-\varphi\alpha;\\ &f(2m\omega+n\varpi i+\alpha)=f\alpha;\quad f[(2m+1)\omega+n\varpi i+\alpha]=-f\alpha.\\ &F(m\omega+2n\varpi i+\alpha)=F\alpha;\quad F[m\omega+(2n+1)\varpi i+\alpha]=-F\alpha.\end{aligned}\right.\tag{21}\]
These formulas can also be written as follows:
\[\left\{\begin{aligned}\varphi(m\omega+n\varpi i\pm\alpha)&=\pm(-1)^{m+n}\varphi\alpha,\\ f(m\omega+n\varpi i\pm\alpha)&=(-1)^mf\alpha,\\ F(m\omega+n\varpi i\pm\alpha)&=(-1)^nF\alpha.\end{aligned}\right.\tag{22}\]
We may note these particular cases: \NFolio{I}{273}\[\left\{\begin{aligned}&\varphi(m\omega\pm\alpha)=\pm(-1)^m\varphi\alpha;\quad \varphi(n\varpi i\pm\alpha)=\pm(-1)^n\varphi\alpha;\\ &f(m\omega\pm\alpha)=(-1)^mf\alpha;\quad f(n\varpi i\pm\alpha)=f\alpha;\\ &F(m\omega\pm\alpha)=F\alpha;\quad F(n\varpi i\pm\alpha)=(-1)^nF\alpha.\end{aligned}\right.\tag{22'}\]

\Head{5.}
The formulas we have just established show that we can find the values of the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) for all real or imaginary values of the variable if we know them for the real values of this quantity between \(\frac{\omega}{2}\) and \(-\frac{\omega}{2}\) and for the imaginary values of the form \(\beta i\), where \(\beta\) lies between \(\frac{\varpi}{2}\) and \(-\frac{\varpi}{2}\).

Indeed, suppose we are asked for the values of the functions \(\varphi(\alpha+\beta i)\), \(f(\alpha+\beta i)\), \(F(\alpha+\beta i)\), where \(\alpha\) and \(\beta\) are any real quantities. If we put \(\beta i\) in place of \(\beta\) in formulas (10), it is clear that the three functions in question are expressed in terms of the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), \(\varphi(\beta i)\), \(f(\beta i)\), \(F(\beta i)\). So it remains only to determine these last functions. Now whatever the values of \(\alpha\) and \(\beta\), we can always find two integers \(m\) and \(n\) such that \(\alpha=m\omega\pm\alpha'\), \(\beta=n\varpi\pm\beta'\), where \(\alpha'\) is a quantity between \(0\) and \(+\frac{\omega}{2}\), and \(\beta'\) between \(0\) and \(+\frac{\varpi}{2}\). So by equations (22'), substituting the preceding values of \(\alpha\) and \(\beta\), we have
\[\begin{aligned}\varphi\alpha&=\varphi(m\omega\pm\alpha')=\pm(-1)^m\varphi\alpha',\\ f\alpha&=f(m\omega\pm\alpha')=(-1)^mf\alpha',\\ F\alpha&=F(m\omega\pm\alpha')=F\alpha',\\ \varphi(\beta i)&=\varphi(n\varpi i\pm\beta'i)=\pm(-1)^n\varphi(\beta'i),\\ f(\beta i)&=f(n\varpi i\pm\beta'i)=f(\beta'i),\\ F(\beta i)&=F(n\varpi i\pm\beta'i)=(-1)^nF(\beta'i).\end{aligned}\]
Thus the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), \(\varphi(\beta i)\), \(f(\beta i)\), \(F(\beta i)\) are expressed as we have just said, and consequently so are the functions \(\varphi(\alpha+\beta i)\), \(f(\alpha+\beta i)\), \(F(\alpha+\beta i)\).

We saw earlier that \(\varphi\alpha\) is real from \(\alpha=-\frac{\omega}{2}\) to \NFolio{I}{274}\(\alpha=+\frac{\omega}{2}\), and that \(\frac{\varphi(\alpha i)}{i}\) is real from \(\alpha=-\frac{\varpi}{2}\) to \(\alpha=+\frac{\varpi}{2}\). So by equations (22) it is clear

1) that \(\varphi\alpha\) and \(\frac{\varphi(\alpha i)}{i}\) are real for every real value of \(\alpha\); \(\varphi\alpha\) lies between \(-\frac{1}{c}\) and \(+\frac{1}{c}\), and \(\frac{\varphi(\alpha i)}{i}\) between \(-\frac{1}{e}\) and \(+\frac{1}{e}\);

2) that \(\varphi\alpha\) vanishes for \(\alpha=m\omega\), and \(\frac{\varphi(\alpha i)}{i}\) for \(\alpha=m\varpi\), where \(m\) is a positive or negative integer; but \(\varphi\alpha\) is not zero for any other real value of \(\alpha\).

If we note that \(f\alpha=\sqrt{1-c^2\varphi^2\alpha}\), \(F\alpha=\sqrt{1+e^2\varphi^2\alpha}\), it follows from what we have just said

1) that the functions \(f\alpha\), \(F\alpha\), \(f(\alpha i)\), \(F(\alpha i)\) are real for every value of \(\alpha\);

2) that \(f\alpha\) lies between the limits \(-1\) and \(+1\) and \(F\alpha\) between the limits \(+1\) and \(+\sqrt{1+\frac{e^2}{c^2}}\), so that \(F\alpha\) is positive for every real value of \(\alpha\);

3) that \(f(\alpha i)\) is positive and lies between the limits \(+1\) and \(\sqrt{1+\frac{c^2}{e^2}}\) and \(F(\alpha i)\) between the limits \(-1\) and \(+1\) for every real value of \(\alpha\);

4) that \(f\alpha\) vanishes for \(\alpha=(m+\frac{1}{2})\omega\) and \(F(\alpha i)\) for \(\alpha=(m+\frac{1}{2})\varpi\); but these functions do not vanish for any other value of \(\alpha\).

We may note the following corollaries of formulas (22):

1) Let \(\alpha=0\). In this case, noting that \(\varphi(0)=0\), \(f(0)=1\), \(F(0)=1\), we have
\[\left\{\begin{aligned}\varphi(m\omega+n\varpi i)&=0,\\ f(m\omega+n\varpi i)&=(-1)^m,\\ F(m\omega+n\varpi i)&=(-1)^n.\end{aligned}\right.\tag{23}\]

2) Let \(\alpha=\frac{\omega}{2}\). By the equations
\[\varphi\left(\frac{\omega}{2}\right)=\frac{1}{c},\quad f\left(\frac{\omega}{2}\right)=0,\quad F\left(\frac{\omega}{2}\right)=\frac{\sqrt{e^2+c^2}}{c}=\frac{b}{c},\]
we have
\[\left\{\begin{aligned}\varphi[(m+\frac{1}{2})\omega+n\varpi i]&=(-1)^{m+n}\frac{1}{c},\\ f[(m+\frac{1}{2})\omega+n\varpi i]&=0,\\ F[(m+\frac{1}{2})\omega+n\varpi i]&=(-1)^n\frac{b}{c}.\end{aligned}\right.\tag{24}\]

\NFolio{I}{275}3) Let \(\alpha=\frac{\varpi}{2}i\). By the equations
\[\varphi\left(\frac{\varpi}{2}i\right)=\frac{i}{e},\quad f\left(\frac{\varpi}{2}i\right)=\frac{b}{e},\quad F\left(\frac{\varpi}{2}i\right)=0,\]
we have
\[\left\{\begin{aligned}\varphi[m\omega+(n+\frac{1}{2})\varpi i]&=(-1)^{m+n}\frac{i}{e},\\ f[m\omega+(n+\frac{1}{2})\varpi i]&=(-1)^m\frac{b}{e},\\ F[m\omega+(n+\frac{1}{2})\varpi i]&=0.\end{aligned}\right.\tag{25}\]

4) Let \(\alpha=\frac{\omega}{2}+\frac{\varpi}{2}i\). By the equations above we have
\[\left\{\begin{aligned}\varphi[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]&=\frac{1}{0},\\ f[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]&=\frac{1}{0},\\ F[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]&=\frac{1}{0}.\end{aligned}\right.\tag{26}\]

\Head{6.}
Equations (23), (24), (25) show that the function \(\varphi\alpha\) vanishes whenever \(\alpha\) is of the form \(\alpha=m\omega+n\varpi i\); that \(f\alpha\) vanishes whenever \(\alpha\) is of the form \(\alpha=(m+\frac{1}{2})\omega+n\varpi i\), and that \(F\alpha\) vanishes whenever \(\alpha\) is of the form \(\alpha=m\omega+(n+\frac{1}{2})\varpi i\). Now I say that for every other value of \(\alpha\), the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) necessarily have a value different from zero. Indeed, suppose we have
\[\varphi(\alpha+\beta i)=0,\]
where \(\alpha\) and \(\beta\) are real quantities. By the first of formulas (10), this equation can be written as follows:
\[\frac{\varphi\alpha.f(\beta i)F(\beta i)+\varphi(\beta i)f\alpha.F\alpha}{1+e^2c^2\varphi^2\alpha.\varphi^2(\beta i)}=0.\]

Now the quantities \(\varphi\alpha\), \(f(\beta i)\), \(F(\beta i)\) are real and \(\varphi(\beta i)\) is of the form \(iA\), where \(A\) is real; so this equation cannot hold unless we have separately
\[\varphi\alpha.f(\beta i)F(\beta i)=0;\quad \varphi(\beta i)f\alpha.F\alpha=0.\]
\NFolio{I}{276}These equations can be satisfied in only two ways, namely by putting
\[\varphi\alpha=0,\quad \varphi(\beta i)=0,\]
or
\[f(\beta i)F(\beta i)=0,\quad f\alpha.F\alpha=0.\]

The first two equations give \(\alpha=m\omega\); \(\beta=n\varpi\). The last two, when we note that \(F\alpha\) and \(f(\beta i)\) can never vanish, give
\[f\alpha=0,\quad F(\beta i)=0,\]
which gives
\[\alpha=(m+\frac{1}{2})\omega,\quad \beta=(n+\frac{1}{2})\varpi.\]
But for these values of \(\alpha\) and \(\beta\), the value of \(\varphi(\alpha+\beta i)\) becomes infinite; so the only values of \(\alpha\) and \(\beta\) are \(\alpha=m\omega\) and \(\beta=n\varpi\), and consequently all the roots of the equation
\[\varphi x=0\]
can be represented by
\[x=m\omega+n\varpi i.\tag{27}\]
In the same way we find that all the roots of the equation
\[fx=0\]
can be represented by
\[x=(m+\frac{1}{2})\omega+n\varpi i,\tag{28}\]
and those of the equation
\[Fx=0\]
by
\[x=m\omega+(n+\frac{1}{2})\varpi i.\tag{29}\]

\Head{7.}
Formulas (26) show that we satisfy the three equations
\[\varphi x=\frac{1}{0},\quad fx=\frac{1}{0},\quad Fx=\frac{1}{0}\]
by giving \(x\) one of the values of the form
\[x=(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i.\tag{30}\]
\NFolio{I}{277}Now we can prove that the equations in question have no other roots. For since we have
\[\varphi x=-\frac{i}{ec}\frac{1}{\varphi\left(x-\frac{\omega}{2}-\frac{\varpi}{2}i\right)},\quad fx=\frac{b}{e}\frac{1}{f\left(x-\frac{\varpi}{2}i\right)},\quad Fx=\frac{b}{c}\frac{1}{F\left(x-\frac{\omega}{2}\right)},\]
the equations in question imply
\[\varphi\left(x-\frac{\omega}{2}-\frac{\varpi}{2}i\right)=0,\quad f\left(x-\frac{\varpi}{2}i\right)=0,\quad F\left(x-\frac{\omega}{2}\right)=0;\]
but by what we have just seen in the preceding paragraph, these equations give, respectively,
\[\begin{gathered}x-\frac{\omega}{2}-\frac{\varpi}{2}i=m\omega+n\varpi i;\quad x-\frac{\varpi}{2}i=(m+\frac{1}{2})\omega+n\varpi i,\\ x-\frac{\omega}{2}=m\omega+(n+\frac{1}{2})\varpi i.\end{gathered}\]
These three equations are equivalent to the following:
\[x=(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i,\]
q.e.d.

\Head{8.}
Having found all the roots of the equations
\[\begin{aligned}&\varphi x=0,\quad fx=0,\quad Fx=0,\\ &\varphi x=\frac{1}{0},\quad fx=\frac{1}{0},\quad Fx=\frac{1}{0}\end{aligned}\]
as above, I will now look for the roots of the more general equations
\[\varphi x=\varphi a,\quad fx=fa,\quad Fx=Fa,\]
where \(a\) is any real or imaginary quantity. Consider first the equation
\[\varphi x-\varphi a=0.\]
If we put
\[\alpha=\frac{x+a}{2},\quad \beta=\frac{x-a}{2}\]
in the second of formulas (12), we find
\[\varphi x-\varphi a=\frac{2\varphi\left(\frac{x-a}{2}\right)f\left(\frac{x+a}{2}\right)F\left(\frac{x+a}{2}\right)}{1+e^2c^2.\varphi^2\left(\frac{x+a}{2}\right)\varphi^2\left(\frac{x-a}{2}\right)}=0.\]
\NFolio{I}{278}This equation can hold only in one of the following five cases:

1) if \(\varphi\left(\frac{x-a}{2}\right)=0\), which gives \(x=a+2m\omega+2n\varpi i\),

2) if \(f\left(\frac{x+a}{2}\right)=0\), which gives \(x=-a+(2m+1)\omega+2n\varpi i\),

3) if \(F\left(\frac{x+a}{2}\right)=0\), which gives \(x=-a+2m\omega+(2n+1)\varpi i\),

4) if \(\varphi\left(\frac{x-a}{2}\right)=\frac{1}{0}\), which gives \(x=a+(2m+1)\omega+(2n+1)\varpi i\),

5) if \(\varphi\left(\frac{x+a}{2}\right)=\frac{1}{0}\), which gives \(x=-a+(2m+1)\omega+(2n+1)\varpi i\). The solutions of these five equations are contained in formulas (27), (28), (29), (30).

Of the values we have found for \(x\), we must reject those given by the formula
\[x=-a+(2m+1)\omega+(2n+1)\varpi i,\]
since such a value of \(x\) gives, by equation (22),
\[\varphi x=-\varphi a,\]
whereas we must have \(\varphi x=\varphi a\); but the other values of \(x\), expressed by the first four formulas, can be accepted. As we see, they are contained in the single formula:
\[x=(-1)^{m+n}a+m\omega+n\varpi i.\tag{31}\]
This, then, is the general expression for all the roots of the equation
\[\varphi x=\varphi a.\]
In the same way we find that all the roots of the equation
\[fx=fa\]
are represented by the formula
\[x=\pm a+2m\omega+n\varpi i,\tag{32}\]
and all those of the equation
\[Fx=Fa\]
by the formula
\[x=\pm a+m\omega+2n\varpi i.\tag{33}\]

\NFolio{I}{279}\Head{\SecMark{I-16-s59}{§ II. Formulas giving the values of φ(nα), f(nα), F(nα) expressed as rational functions of φα, fα, Fα.}§ II.}
\Head{\emph{Formulas giving the values of \(\varphi(n\alpha)\), \(f(n\alpha)\), \(F(n\alpha)\) expressed as rational functions of \(\varphi\alpha\), \(f\alpha\), \(F\alpha\).}}
\Head{9.}
Let us return to formulas (12). Putting \(\alpha=n\beta\) in the 1st, 3rd, and 5th, we get
\[\left\{\begin{aligned}\varphi(n+1)\beta&=-\varphi(n-1)\beta+\frac{2\varphi(n\beta)f\beta.F\beta}{R},\\ f(n+1)\beta&=-f(n-1)\beta+\frac{2f(n\beta)f\beta}{R},\\ F(n+1)\beta&=-F(n-1)\beta+\frac{2F(n\beta)F\beta}{R},\end{aligned}\right.\tag{34}\]
where \(R=1+c^2e^2\varphi^2(n\beta)\varphi^2\beta\).

These formulas give the value of \(\varphi(n+1)\beta\) in terms of \(\varphi(n-1)\beta\) and \(\varphi(n\beta)\); that of \(f(n+1)\beta\) in terms of \(f(n-1)\beta\) and \(f(n\beta)\), and that of \(F(n+1)\beta\) in terms of \(F(n-1)\beta\) and \(F(n\beta)\). So by putting \(n=1, 2, 3\ldots\) in turn, we find in succession the values of the functions
\[\begin{aligned}&\varphi(2\beta),\quad \varphi(3\beta),\quad \varphi(4\beta)\ldots\varphi(n\beta),\\ &f(2\beta),\quad f(3\beta),\quad f(4\beta)\ldots f(n\beta),\\ &F(2\beta),\quad F(3\beta),\quad F(4\beta)\ldots F(n\beta),\end{aligned}\]
expressed as rational functions of the three quantities
\[\varphi\beta,\quad f\beta,\quad F\beta.\]
Putting \(n=1\), for example, we have
\[\left\{\begin{aligned}\varphi(2\beta)&=\frac{2\varphi\beta.f\beta.F\beta}{1+e^2c^2\varphi^4\beta},\\ f(2\beta)&=-1+\frac{2f^2\beta}{1+e^2c^2\varphi^4\beta},\\ F(2\beta)&=-1+\frac{2F^2\beta}{1+e^2c^2\varphi^4\beta}.\end{aligned}\right.\tag{35}\]

Since the functions \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\) are rational functions of \(\varphi\beta\), \(f\beta\), \(F\beta\), we can always reduce them to the form \(\frac{P}{Q}\), where \(P\) and \(Q\) are \NFolio{I}{280}integral functions of \(\varphi\beta\), \(f\beta\), \(F\beta\). Likewise, it is clear that the denominator \(Q\) has the same value for the three functions we are considering. Let, then,
\[\varphi(n\beta)=\frac{P_n}{Q_n},\quad f(n\beta)=\frac{P_n'}{Q_n},\quad F(n\beta)=\frac{P_n''}{Q_n}.\tag{35'}\]
We likewise have
\[\begin{aligned}&\varphi(n+1)\beta=\frac{P_{n+1}}{Q_{n+1}},\quad f(n+1)\beta=\frac{P_{n+1}'}{Q_{n+1}},\quad F(n+1)\beta=\frac{P_{n+1}''}{Q_{n+1}},\\ &\varphi(n-1)\beta=\frac{P_{n-1}}{Q_{n-1}},\quad f(n-1)\beta=\frac{P_{n-1}'}{Q_{n-1}},\quad F(n-1)\beta=\frac{P_{n-1}''}{Q_{n-1}}.\end{aligned}\]
Substituting these values, the first of formulas (34) becomes
\[\frac{P_{n+1}}{Q_{n+1}}=-\frac{P_{n-1}}{Q_{n-1}}+\frac{2f\beta.F\beta\frac{P_n}{Q_n}}{1+c^2e^2\varphi^2\beta\frac{P_n^2}{Q_n^2}},\]
or equivalently
\[\frac{P_{n+1}}{Q_{n+1}}=\frac{-P_{n-1}(Q_n^2+c^2e^2\varphi^2\beta.P_n^2)+2P_nQ_nQ_{n-1}f\beta.F\beta}{Q_{n-1}(Q_n^2+e^2c^2\varphi^2\beta.P_n^2)}.\]

Equating the numerators and denominators of these two fractions, we have
\[P_{n+1}=-P_{n-1}(Q_n^2+c^2e^2\varphi^2\beta.P_n^2)+2f\beta.F\beta.P_nQ_nQ_{n-1},\tag{36}\]
\[Q_{n+1}=Q_{n-1}(Q_n^2+e^2c^2\varphi^2\beta.P_n^2).\tag{37}\]
The second and third of equations (34) give in the same way
\[P_{n+1}'=-P_{n-1}'(Q_n^2+c^2e^2\varphi^2\beta.P_n^2)+2f\beta.P_n'Q_nQ_{n-1},\tag{38}\]
\[P_{n+1}''=-P_{n-1}''(Q_n^2+c^2e^2\varphi^2\beta.P_n^2)+2F\beta.P_n''Q_nQ_{n-1}.\tag{39}\]
By putting \(n=1, 2, 3\ldots\) in these four formulas, and noting that we have
\[\begin{aligned}&Q_0=1,\quad Q_1=1,\quad P_0=0,\quad P_1=\varphi\beta,\\ &P_0'=1,\quad P_1'=f\beta,\quad P_0''=1,\quad P_1''=F\beta,\end{aligned}\]
we find the integral functions \(Q_n\), \(P_n\), \(P_n'\), \(P_n''\) in succession for all values of \(n\).

For brevity let
\[\varphi\beta=x,\quad f\beta=y,\quad F\beta=z,\tag{40}\]
\[R_n=Q_n^2+e^2c^2x^2P_n^2.\tag{41}\]
\NFolio{I}{281}The preceding formulas give
\[\left\{\begin{aligned}Q_{n+1}&=Q_{n-1}R_n,\\ P_{n+1}&=-P_{n-1}R_n+2yzP_nQ_nQ_{n-1},\\ P_{n+1}'&=-P_{n-1}'R_n+2yP_n'Q_nQ_{n-1},\\ P_{n+1}''&=-P_{n-1}''R_n+2zP_n''Q_nQ_{n-1}.\end{aligned}\right.\tag{42}\]
Putting \(n=1, 2\), we have
\[\left\{\begin{aligned}R_1&=Q_1^2+e^2c^2x^2P_1^2=1+e^2c^2x^4,\\ Q_2&=Q_0R_1=1+e^2c^2x^4,\\ P_2&=-P_0R_1+2yzP_1Q_1Q_0=2xyz,\\ P_2'&=-P_0'R_1+2yP_1'Q_1Q_0=-1-e^2c^2x^4+2y^2,\\ P_2''&=-P_0''R_1+2zP_1''Q_1Q_0=-1-e^2c^2x^4+2z^2,\end{aligned}\right.\tag{43}\]
\[\left\{\begin{aligned}R_2&=Q_2^2+e^2c^2x^2P_2^2=(1+e^2c^2x^4)^2+e^2c^2x^2.4x^2y^2z^2,\\ Q_3&=Q_1R_2=R_2,\\ P_3&=-P_1R_2+2yzP_2Q_2Q_1=-xR_2+4y^2z^2xQ_2\\ &=x(4y^2z^2Q_2-R_2),\\ P_3'&=-P_1'R_2+2yP_2'Q_2Q_1=-yR_2+2yP_2'Q_2\\ &=y(2Q_2P_2'-R_2),\\ P_3''&=z(2Q_2P_2''-R_2).\end{aligned}\right.\tag{44}\]
Continuing in this way and noting that \(y^2=1-c^2x^2\), \(z^2=1+e^2x^2\), we readily see that the quantities
\[Q_n,\quad \frac{P_{2n}}{xyz},\quad \frac{P_{2n+1}}{x},\quad P_{2n}',\quad \frac{P_{2n+1}'}{y},\quad P_{2n}'',\quad \frac{P_{2n+1}''}{z}\]
are integral functions of the three quantities \(x^2\), \(y^2\), \(z^2\), and consequently also of any one of these quantities, for any integer value of \(n\).

This shows that the expressions for \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\) are of the following form:
\[\left\{\begin{aligned}&\varphi(2n\beta)=\varphi\beta.f\beta.F\beta.T,\quad \varphi(2n+1)\beta=\varphi\beta.T',\\ &f(2n\beta)=T_1,\quad f(2n+1)\beta=f\beta.T'',\\ &F(2n\beta)=T_2,\quad F(2n+1)\beta=F\beta.T''',\end{aligned}\right.\tag{45}\]
where \(T\) and so on stand for rational functions of the quantities \((\varphi\beta)^2\), \((f\beta)^2\), \((F\beta)^2\).

\NFolio{I}{282}\Head{\SecMark{I-16-s68}{§ III. Solution of the equations φ(nβ)=Pn/Qn, f(nβ)=Pn'/Qn, F(nβ)=Pn''/Qn.}§ III.}
\Head{\emph{Solution of the equations \(\varphi(n\beta)=\frac{P_n}{Q_n}\), \(f(n\beta)=\frac{P_n'}{Q_n}\), \(F(n\beta)=\frac{P_n''}{Q_n}\).}}
\Head{10.}
As we have seen, the functions \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\) can be expressed rationally in terms of \(x\), \(y\), \(z\). The converse does not hold, since equations (35') are in general of very high degree. For that reason they have a number of roots. We will see how easily all these roots can be expressed by means of the functions \(\varphi\), \(f\), \(F\).

A. Consider first the equation \(\varphi(n\beta)=\frac{P_n}{Q_n}\), or \(Q_n.\varphi(n\beta)=P_n\), and let us look for all the values of \(x\). We must distinguish two cases, depending on whether \(n\) is even or odd:

1) \emph{If \(n\) is an even number.}

As we saw in the preceding section (45), in this case we have
\[\varphi(2n\beta)=xyz.\psi(x^2),\]
or, by the formulas
\[y=\sqrt{1-c^2x^2},\quad z=\sqrt{1+e^2x^2},\]
\[\varphi(2n\beta)=x.\psi(x^2)\sqrt{(1-c^2x^2)(1+e^2x^2)}.\]
So the equation in \(x\) becomes
\[\varphi^2(2n\beta)=x^2(\psi x^2)^2(1-c^2x^2)(1+e^2x^2).\]
Denoting the right-hand side by \(\theta(x^2)\), we have
\[\varphi^2(2n\beta)=\theta(x^2).\]
Since \(\varphi\beta\) is one of the values of \(x\), we have
\[\varphi^2(2n\beta)=\theta(\varphi^2\beta),\tag{46}\]
an equation that holds whatever the value of \(\beta\). We find the other values of \(x\) as follows. Let \(x=\varphi\alpha\) be any root; we must have
\[\varphi^2(2n\beta)=\theta(\varphi^2\alpha).\]
\NFolio{I}{283}Now, putting \(\alpha\) in place of \(\beta\) in (46), we get
\[\varphi^2(2n\alpha)=\theta(\varphi^2\alpha),\]
so
\[\varphi^2(2n\beta)=\varphi^2(2n\alpha),\tag{47}\]
which comes down to the following two equations:
\[\varphi(2n\alpha)=\varphi(2n\beta)\quad\text{and}\quad \varphi(2n\alpha)=-\varphi(2n\beta).\]
The first gives, by (31),
\[2n\alpha=(-1)^{m+\mu}2n\beta+m\omega+\mu\varpi i,\]
where \(m\) and \(\mu\) are any two integers, positive or negative, including zero.

The second gives the same values of \(2n\alpha\), but with the opposite sign, as is easy to see by writing it as follows:
\[\varphi(-2n\alpha)=\varphi(2n\beta).\]
So every value of \(2n\alpha\) that satisfies equation (47) can be represented by
\[2n\alpha=\pm[(-1)^{m+\mu}2n\beta+m\omega+\mu\varpi i].\]
From this, dividing by \(2n\), we get the value of \(\alpha\), namely
\[\alpha=\pm\left((-1)^{m+\mu}\beta+\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right).\]
Once we have the value of \(\alpha\), we have
\[\varphi\alpha=\pm\varphi\left((-1)^{m+\mu}\beta+\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right)=x.\tag{48}\]
So all the values of \(x\) are contained in this expression, and we find them by giving the numbers \(m\) and \(\mu\) all integer values from \(-\infty\) to \(+\infty\). Now to get all those that differ from one another, it is enough to give \(m\) and \(\mu\) integer values less than \(2n\). For whatever these numbers may be, we can always suppose them reduced to the form:
\[m=2nk+m',\quad \mu=2nk'+\mu',\]
where \(k\), \(k'\) are integers, and \(m'\), \(\mu'\) are integers less than \(2n\). Substituting these values in the expression for \(x\), it becomes:
\[x=\pm\varphi\left((-1)^{m'+\mu'}\beta+\frac{m'}{2n}\omega+\frac{\mu'}{2n}\varpi i+k\omega+k'\varpi i\right).\]
\NFolio{I}{284}Now by (22) this expression reduces to
\[x=\pm\varphi\left((-1)^{m'+\mu'}\beta+\frac{m'}{2n}\omega+\frac{\mu'}{2n}\varpi i\right).\tag{49}\]
This value of \(x\) is of the same form as the preceding one (48), except that \(m\) and \(\mu\) are replaced by \(m'\) and \(\mu'\), which are both nonnegative and less than \(2n\); so we get all the different values of \(x\) by giving \(m\) and \(\mu\) only the integer values from zero up to but not including \(2n\). All these values are necessarily different from one another. Indeed, suppose for example that we have
\[\begin{aligned}&\pm\varphi\left((-1)^{m'+\mu'}\beta+\frac{m'}{2n}\omega+\frac{\mu'}{2n}\varpi i\right)\\ &=\pm\varphi\left((-1)^{m+\mu}\beta+\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right).\end{aligned}\]
It follows by (31) that
\[(-1)^{m'+\mu'}\beta+\frac{m'}{2n}\omega+\frac{\mu'}{2n}\varpi i=\pm\left((-1)^{m+\mu}\beta+\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right)+k\omega+k'\varpi i,\]
where \(k\) and \(k'\) are integers. This equation gives
\[\mu'=k'.2n\pm\mu,\quad m'=k.2n\pm m,\quad (-1)^{m'+\mu'}=\pm(-1)^{m+\mu}.\]
The first two equations cannot hold unless \(k'=1\), \(k=1\), \(\mu'=2n-\mu\), \(m'=2n-m\), and then the last becomes
\[(-1)^{4n-m-\mu}=-(-1)^{m+\mu},\]
which gives
\[(-1)^{2m+2\mu}=-1,\]
an absurd result. So all the values of \(x\) contained in formula (48) differ from one another if \(m\) and \(\mu\) are nonnegative and less than \(2n\).

The total number of values of \(x\) is, as is easy to see, equal to \(2(2n)^2=8n^2\); now the equation \(\varphi^2(2n\beta)=\theta(x^2)\) cannot have equal roots, for in that case we would have \(\frac{d\theta(x^2)}{dx}=0\), which would give a value of \(x\) independent of \(\beta\). So the degree of the equation \(\varphi^2(2n\beta)=\theta(x^2)\) equals the number of roots, that is, \(8n^2\). If, for example, \(n=1\), we have the equation
\[\varphi^2(2\beta)=\theta(x^2)=\frac{4x^2(1-c^2x^2)(1+e^2x^2)}{(1+e^2c^2x^4)^2},\]
\NFolio{I}{285}or equivalently
\[(1+e^2c^2x^4)^2\varphi^2(2\beta)=4x^2(1-c^2x^2)(1+e^2x^2);\]
and by formula (48) the eight roots of this equation are:
\[\begin{gathered} x=\pm\varphi\beta,\quad x=\pm\varphi\left(-\beta+\frac{\omega}{2}\right),\\ x=\pm\varphi\left(-\beta+\frac{\varpi}{2}i\right),\quad x=\pm\varphi\left(\beta+\frac{\omega}{2}+\frac{\varpi}{2}i\right). \end{gathered}\]

2) \emph{If \(n\) is an odd number, equal to \(2n+1\).}

In this case \(\frac{P_{2n+1}}{Q_{2n+1}}\) is, as we have seen, a rational function of \(x\), and consequently the equation in \(x\) is:
\[\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}.\tag{50}\]

We find, just as in the preceding case, that all the roots of this equation can be represented by
\[x=\varphi\left((-1)^{m+\mu}\beta+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right),\tag{51}\]
where we must give \(m\) and \(\mu\) all integer values from \(-n\) to \(+n\) inclusive. So the number of different roots is \((2n+1)^2\). This is also the degree of the equation in question. We can also express the roots by
\[x=(-1)^{m+\mu}.\varphi\left(\beta+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right).\]

If, for example, \(n=1\), we have an equation of degree \(3^2=9\). Formula (51) gives the following 9 values for \(x\):
\[\begin{aligned} &\varphi(\beta);\\ &\varphi\left(-\beta-\frac{\omega}{3}\right),\\ &\varphi\left(-\beta+\frac{\omega}{3}\right),\\ &\varphi\left(-\beta-\frac{\varpi}{3}i\right),\\ &\varphi\left(-\beta+\frac{\varpi}{3}i\right) \end{aligned}\]
\NFolio{I}{286}\[\begin{aligned} &\varphi\left(\beta-\frac{\omega}{3}-\frac{\varpi}{3}i\right),\\ &\varphi\left(\beta-\frac{\omega}{3}+\frac{\varpi}{3}i\right),\\ &\varphi\left(\beta+\frac{\omega}{3}-\frac{\varpi}{3}i\right),\\ &\varphi\left(\beta+\frac{\omega}{3}+\frac{\varpi}{3}i\right). \end{aligned}\]

B. Now consider the equation
\[f(n\beta)=\frac{P_n'}{Q_n},\tag{52}\]
and let us look for the values of \(y\) that satisfy it. As we saw above, the function \(\frac{P_n'}{Q_n}\) is rational in \(y\); so if we put \(\frac{P_n'}{Q_n}=\psi y\), the equation in \(y\) is
\[f(n\beta)=\psi y.\]
One root of this equation is \(y=f\beta\), so whatever the value of \(\beta\),
\[f(n\beta)=\psi(f\beta).\tag{53}\]
To find the other values of \(y\), let \(\alpha\) denote a new unknown such that \(y=f\alpha\); we have
\[f(n\beta)=\psi(f\alpha).\]
Now by (53) the right-hand side equals \(f(n\alpha)\); so to determine \(\alpha\) we have the equation
\[f(n\alpha)=f(n\beta).\]
By formula (32) this equation gives as the general expression for \(n\alpha\):
\[n\alpha=\pm n\beta+2m\omega+\mu\varpi i,\]
where \(m\) and \(\mu\) are two positive or negative integers, including zero. From this we get
\[\alpha=\pm\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i,\]
and consequently:
\[f\alpha=f\left(\pm\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\right)=y.\]
This is the general value of \(y\).

\NFolio{I}{287}Now, to get the different values of \(y\), I say that it is enough to take \(\beta\) with the sign \(+\) and to give \(m\) and \(\mu\) all integer values less than \(n\). Indeed, since \(f(+\alpha)=f(-\alpha)\), we first have
\[f\left(-\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\right)=f\left(\beta-\frac{2m}{n}\omega-\frac{\mu}{n}\varpi i\right).\]
So in the expression for \(y\) we can always take \(\beta\) with the sign \(+\). Thus all the values of \(y\) are contained in the expression
\[y=f\left(\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\right).\tag{54}\]
Now whatever the numbers \(m\) and \(\mu\), we can always suppose
\[m=k.n+m',\quad \mu=k'.n+\mu',\]
where \(k\), \(k'\), \(m'\), \(\mu'\) are integers, the last two being nonnegative and less than \(n\).

Substituting gives
\[y=f\left(\beta+\frac{2m'}{n}\omega+\frac{\mu'}{n}\varpi i+2k\omega+k'\varpi i\right).\]
Now by formula (22), the right-hand side of this equation equals
\[f\left(\beta+\frac{2m'}{n}\omega+\frac{\mu'}{n}\varpi i\right)=y,\tag{55}\]
a quantity of the same form as the right-hand side of (54), except that \(m'\) and \(\mu'\) are nonnegative and less than \(n\). So, etc.

Giving \(m\) and \(\mu\) all possible values less than \(n\), we find \(n^2\) values of \(y\). Now in general all these quantities differ from one another. Indeed, suppose for example that
\[f\left(\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\right)=f\left(\beta+\frac{2m'}{n}\omega+\frac{\mu'}{n}\varpi i\right).\]
By formula (32), denoting two integers by \(k\), \(k'\), we have
\[\beta+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i=\pm\left(\beta+\frac{2m'}{n}\omega+\frac{\mu'}{n}\varpi i\right)+2k\omega+k'\varpi i.\]
Since \(\beta\) can have any value, it is clear that this equation \NFolio{I}{288}can hold only if we take the upper sign on the right-hand side. This gives
\[\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i=\frac{2m'}{n}\omega+\frac{\mu'}{n}\varpi i+2k\omega+k'\varpi i,\]
from which, equating the real and imaginary parts, we get
\[m=m'+kn,\quad \mu=\mu'+k'n,\]
absurd equations when we note that the numbers \(m\), \(m'\), \(\mu\), and \(\mu'\) are all nonnegative and less than \(n\). So in general the equation
\[f(n\beta)=\psi y\]
has \(n^2\) different roots and no more. Now in general all the roots of this equation differ from one another. Indeed, if two of them were equal, we would have at the same time
\[f(n\beta)=\psi y\quad\text{and}\quad 0=\psi'y,\]
and that is impossible, for we should note that the coefficients of \(y\) in \(\psi y\) do not contain \(\beta\). So in general equation (52) is necessarily of degree \(n^2\).

C. Treating the equation
\[F(n\beta)=\frac{P_n''}{Q_n}\tag{56}\]
as an equation in \(z\), in just the same way as we treated the equation \(f(n\beta)=\frac{P_n'}{Q_n}\) as an equation in \(y\), gives the general expression for the values of \(z\):
\[z=F\left(\beta+\frac{m}{n}\omega+\frac{2\mu}{n}\varpi i\right),\tag{57}\]
where \(m\) and \(\mu\) are nonnegative integers less than \(n\). The number of values of \(z\) is \(n^2\), and in general they all differ from one another.

So in general equation (56) is of degree \(n^2\).

\Head{11.}
We found above all the roots of the equations
\[\varphi(n\beta)=\frac{P_n}{Q_n},\quad f(n\beta)=\frac{P_n'}{Q_n},\quad F(n\beta)=\frac{P_n''}{Q_n},\]
\NFolio{I}{289}roots expressed by formulas (48), (51), (54), (57). All these roots differ from one another except for particular values of \(\beta\); but for those values the different roots are contained in the same formulas. — In this last case a number of the values of the quantities \(x\), \(y\), \(z\) are equal; but it is clear that all these values, equal or unequal, are nevertheless roots of the equations in question. We see this by letting \(\beta\) tend to a particular value that gives equal values of \(x\), or of \(y\), or of \(z\).

Putting \(\beta=\frac{\alpha}{2n}\) in formula (48), we have the equation
\[\varphi^2\alpha=\frac{P_{2n}^2}{Q_{2n}^2},\]
whose roots are
\[x=\pm\varphi\left((-1)^{m+\mu}\frac{\alpha}{2n}+\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right),\tag{58}\]
where \(m\) and \(\mu\) take all nonnegative integer values less than \(2n\).

Similarly, putting \(\beta=\frac{\alpha}{2n+1}\) in formula (50), we have the equation \(\varphi\alpha=\frac{P_{2n+1}}{Q_{2n+1}}\), whose roots are
\[x=(-1)^{m+\mu}\varphi\left(\frac{\alpha}{2n+1}+\frac{m\omega+\mu\varpi i}{2n+1}\right),\tag{59}\]
with \(m\) and \(\mu\) taking all integer values from \(-n\) to \(+n\).

Finally, putting \(\beta=\frac{\alpha}{n}\) in formulas (52), (56), we have the equation \(f\alpha=\frac{P_n'}{Q_n}\), whose roots are
\[y=f\left(\frac{\alpha}{n}+\frac{2m}{n}\omega+\frac{\mu}{n}\varpi i\right),\tag{60}\]
and the equation \(F\alpha=\frac{P_n''}{Q_n}\), whose roots are
\[z=F\left(\frac{\alpha}{n}+\frac{m}{n}\omega+\frac{2\mu}{n}\varpi i\right),\tag{61}\]
where \(m\) and \(\mu\) lie between the limits \(0\) and \(n-1\) inclusive. If \(n\) is odd and equal to \(2n+1\), we can also put
\[y=(-1)^mf\left(\frac{\alpha}{2n+1}+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right),\]
\NFolio{I}{290}\[z=(-1)^\mu F\left(\frac{\alpha}{2n+1}+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right),\]
with \(m\) and \(\mu\) taking all integer values from \(-n\) to \(+n\).

In all these equations the quantity \(\alpha\) can have any value.

We should note the following particular cases:

1) Putting \(\alpha=0\) in (58) and (59), we have the equations
\[\left\{\begin{aligned} P_{2n}^2=0,&\quad\text{whose roots are}\quad x=\pm\varphi\left(\frac{m}{2n}\omega+\frac{\mu}{2n}\varpi i\right)\\ &\quad\text{(the limits of \(m\) and \(\mu\) being \(0\) and \(2n-1\)),}\\ P_{2n+1}=0,&\quad\text{whose roots are}\quad x=\varphi\left(\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right)\\ &\quad\text{(the limits of \(m\) and \(\mu\) being \(-n\) and \(+n\)).}.\end{aligned}\right.\tag{62}\]

2) Putting \(\alpha=\frac{\omega}{2}\) in (60) and \(\alpha=\frac{\varpi}{2}i\) in (61), and noting that \(f\left(\frac{\omega}{2}\right)=0\), \(F\left(\frac{\varpi}{2}i\right)=0\), we get the two equations
\[P_n'=0,\quad\text{whose roots are}\quad y=f\left((2m+\frac{1}{2})\frac{\omega}{n}+\frac{\mu}{n}\varpi i;\right)\tag{63}\]
\[\begin{aligned} P_n''=0,&\quad\text{whose roots are}\quad z=F\left(\frac{m}{n}\omega+(2\mu+\frac{1}{2})\frac{\varpi i}{n}\right)\\ &\quad\text{(the limits of \(m\) and \(\mu\) being \(0\) and \(n-1\)).}.\end{aligned}\tag{64}\]

3) Putting \(\alpha=\frac{\omega}{2}+\frac{\varpi}{2}i\) in (58), and noting that \(\varphi\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}\), we have the equation
\[Q_{2n}^2=0,\]
whose roots are
\[x=\pm\varphi\left([m+\frac{1}{2}(-1)^{m+\mu}]\frac{\omega}{2n}+[\mu+\frac{1}{2}(-1)^{m+\mu}]\frac{\varpi i}{2n}\right).\]

The values of \(x\) must be equal in pairs, and it is easy to see that the unequal values can be represented by
\[x=\varphi\left((m+\frac{1}{2})\frac{\omega}{2n}+(\mu+\frac{1}{2})\frac{\varpi i}{2n}\right),\tag{65}\]
if we give \(m\) and \(\mu\) all integer values from \(0\) to \(2n-1\). So these are the roots of the equation in \(x\)
\[Q_{2n}=0.\]

\NFolio{I}{291}Similarly, putting \(\alpha=\frac{\omega}{2}+\frac{\varpi}{2}i\) in (59), we have the equation
\[Q_{2n+1}=0,\]
whose roots are
\[\left\{\begin{aligned} x&=(-1)^{m+\mu}\varphi\left((m+\frac{1}{2})\frac{\omega}{2n+1}+(\mu+\frac{1}{2})\frac{\varpi i}{2n+1}\right),\\ y&=(-1)^mf\left((m+\frac{1}{2})\frac{\omega}{2n+1}+(\mu+\frac{1}{2})\frac{\varpi i}{2n+1}\right),\\ z&=(-1)^\mu F\left((m+\frac{1}{2})\frac{\omega}{2n+1}+(\mu+\frac{1}{2})\frac{\varpi i}{2n+1}\right), \end{aligned}\right.\tag{66}\]
with \(m\) and \(\mu\) taking all integer values from \(-n\) to \(+n\).

Among the values of \(x\), \(y\), \(z\), we should note those that correspond to \(m=n\), \(\mu=n\). Then we have
\[\begin{aligned} x&=\varphi\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}.\\ y&=(-1)^nf\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}.\\ z&=(-1)^nF\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}. \end{aligned}\]

These infinite values show that the degree of the equation \(Q_{2n+1}=0\) is one less than that of the equations from which it comes. Discarding these values, the remaining \((2n+1)^2-1\) values are the roots of the equation \(Q_{2n+1}=0\).

\Head{\SecMark{I-16-s101}{§ IV. Algebraic solution of the equations φα=P2n+1Q2n+1, fα=P'2n+1Q2n+1, Fα=P''2n+1Q2n+1.}§ IV.}
\Head{\emph{Algebraic solution of the equations} \(\varphi\alpha=\frac{P_{2n+1}}{Q_{2n+1}}\), \(f\alpha=\frac{P'_{2n+1}}{Q_{2n+1}}\), \(F\alpha=\frac{P''_{2n+1}}{Q_{2n+1}}\).}
\Head{12.}
We saw in the preceding section how easily the roots of the equations in question can be expressed by means of the functions \(\varphi\), \(f\), \(F\). We will now use this to solve those same equations, or in other words to determine the functions \(\varphi\frac{\alpha}{n}\), \(f\frac{\alpha}{n}\), \(F\frac{\alpha}{n}\) as functions of \(\varphi\alpha\), \(f\alpha\), \(F\alpha\).

\NFolio{I}{292}Since we have
\[\varphi\frac{\alpha}{m\mu}=\varphi\left(\frac{1}{m}\frac{\alpha}{\mu}\right),\]
we may suppose that \(n\) is a prime number. We will first consider the case where \(n=2\), and then the case where \(n\) is odd.

\Head{A. \emph{Expressions for the functions \(\varphi\frac{\alpha}{2}\), \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\).}}
\Head{13.}
The values of \(\varphi\frac{\alpha}{2}\), \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\) can be found very easily as follows. If we suppose \(\beta=\frac{\alpha}{2}\) in formulas (35) and put
\[x=\varphi\frac{\alpha}{2},\quad y=f\frac{\alpha}{2},\quad z=F\frac{\alpha}{2},\]
we get
\[f\alpha=\frac{y^2-c^2x^2z^2}{1+e^2c^2x^4},\quad F\alpha=\frac{z^2+e^2y^2x^2}{1+e^2c^2x^4},\]
or, on substituting the values of \(y^2\) and \(z^2\) in terms of \(x^2\),
\[f\alpha=\frac{1-2c^2x^2-c^2e^2x^4}{1+e^2c^2x^4},\quad F\alpha=\frac{1+2e^2x^2-e^2c^2x^4}{1+e^2c^2x^4}.\]
These equations give
\[\begin{gathered} 1+f\alpha=\frac{2(1-c^2x^2)}{1+e^2c^2x^4},\quad 1-f\alpha=\frac{2c^2x^2(1+e^2x^2)}{1+e^2c^2x^4},\\ F\alpha-1=\frac{2e^2x^2(1-c^2x^2)}{1+e^2c^2x^4},\quad F\alpha+1=\frac{2(1+e^2x^2)}{1+e^2c^2x^4}, \end{gathered}\]
which gives
\[\frac{F\alpha-1}{1+f\alpha}=e^2x^2,\quad \frac{1-f\alpha}{F\alpha+1}=c^2x^2,\]
and so, noting that \(y^2=1-c^2x^2\), \(z^2=1+e^2x^2\),
\[z^2=\frac{F\alpha+f\alpha}{1+f\alpha},\quad y^2=\frac{F\alpha+f\alpha}{1+F\alpha}.\]

Taking square roots in these equations and replacing \(x\), \(y\), \(z\) by their values \(\varphi\frac{\alpha}{2}\), \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\), we get \NFolio{I}{293}\[\left\{\begin{aligned} &\varphi\frac{\alpha}{2}=\frac{1}{c}\sqrt{\frac{1-f\alpha}{1+F\alpha}}=\frac{1}{e}\sqrt{\frac{F\alpha-1}{f\alpha+1}},\\ &f\frac{\alpha}{2}=\sqrt{\frac{F\alpha+f\alpha}{1+F\alpha}},\quad F\frac{\alpha}{2}=\sqrt{\frac{F\alpha+f\alpha}{1+f\alpha}}. \end{aligned}\right.\tag{67}\]
These are the simplest forms we can give to the values of the functions \(\varphi\frac{\alpha}{2}\), \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\). In this way we can express \(\varphi\frac{\alpha}{2}\), \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\) algebraically in terms of \(f\alpha\), \(F\alpha\). In the same way \(\varphi\frac{\alpha}{4}\), \(f\frac{\alpha}{4}\), \(F\frac{\alpha}{4}\) can be expressed in terms of \(f\frac{\alpha}{2}\), \(F\frac{\alpha}{2}\), and so on. So in general, by taking square roots, we can express the functions \(\varphi\frac{\alpha}{2^n}\), \(f\frac{\alpha}{2^n}\), \(F\frac{\alpha}{2^n}\) as functions of the three quantities \(\varphi\alpha\), \(f\alpha\), \(F\alpha\).

To apply the formulas found above for \emph{bisection} to an example, suppose \(\alpha=\frac{\omega}{2}\). Then we have \(f\frac{\omega}{2}=0\), \(F\frac{\omega}{2}=\frac{\sqrt{e^2+c^2}}{c}\), so substituting gives
\[\begin{aligned} \varphi\frac{\omega}{4}&=\frac{1}{c}\sqrt{\frac{1}{1+\frac{1}{c}\sqrt{e^2+c^2}}}=\frac{1}{e}\sqrt{\frac{1}{c}\sqrt{e^2+c^2}-1},\\ f\frac{\omega}{4}&=\sqrt{\frac{\frac{1}{c}\sqrt{e^2+c^2}}{1+\frac{1}{c}\sqrt{e^2+c^2}}},\\ F\frac{\omega}{4}&=\sqrt{\frac{1}{c}\sqrt{e^2+c^2}}, \end{aligned}\]
or equivalently
\[\begin{aligned} \varphi\frac{\omega}{4}&=\frac{1}{\sqrt{c^2+c\sqrt{e^2+c^2}}}=\frac{\sqrt{c\sqrt{e^2+c^2}-c^2}}{ec},\\ f\frac{\omega}{4}&=\frac{\sqrt[4]{e^2+c^2}}{\sqrt{c+\sqrt{e^2+c^2}}}=\frac{1}{e}\sqrt{e^2+c^2-c\sqrt{e^2+c^2}},\\ F\frac{\omega}{4}&=\sqrt[4]{1+\frac{e^2}{c^2}}=\sqrt{F\frac{\omega}{2}}. \end{aligned}\]

\NFolio{I}{294}\Head{B. \emph{Expressions for the functions \(\varphi\frac{\alpha}{2n+1}\), \(f\frac{\alpha}{2n+1}\), \(F\frac{\alpha}{2n+1}\) as algebraic functions of the quantities \(\varphi\alpha\), \(f\alpha\), \(F\alpha\).}}
\Head{14.}
To find the values of \(\varphi\frac{\alpha}{2n+1}\), \(f\frac{\alpha}{2n+1}\), \(F\frac{\alpha}{2n+1}\) in terms of \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), we must solve the equations
\[\varphi\alpha=\frac{P_{2n+1}}{Q_{2n+1}},\quad f\alpha=\frac{P'_{2n+1}}{Q_{2n+1}},\quad F\alpha=\frac{P''_{2n+1}}{Q_{2n+1}},\]
which are all of degree \((2n+1)^2\). We will see that it is always possible to solve them algebraically.

Let
\[\varphi_1\beta=\Sum{m}{-n}{+n}\varphi\left(\beta+\frac{2m\omega}{2n+1}\right)\tag{68}\]
and
\[\psi\beta=\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right),\quad \psi_1\beta=\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta-\frac{2\mu\varpi i}{2n+1}\right),\tag{69}\]
where \(\theta\) is any imaginary root of the equation \(\theta^{2n+1}-1=0\). With this settled, I say that the two quantities
\[\psi\beta.\psi_1\beta\quad\text{and}\quad (\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}\]
can be expressed rationally in terms of \(\varphi(2n+1)\beta\).

First, writing \(\varphi_1\beta\) as follows:
\[\begin{aligned} \varphi_1\beta&=\varphi\beta+\Sum{m}{1}{n}\left[\varphi\left(\beta+\frac{2m\omega}{2n+1}\right)+\varphi\left(\beta-\frac{2m\omega}{2n+1}\right)\right]\\ &=\varphi\beta+\Sum{m}{1}{n}\frac{2\varphi\beta.f\left(\frac{2m\omega}{2n+1}\right)F\left(\frac{2m\omega}{2n+1}\right)}{1+e^2c^2\varphi^2\left(\frac{2m\omega}{2n+1}\right)\varphi^2\beta}, \end{aligned}\]
we see that \(\varphi_1\beta\) can be expressed rationally in terms of \(\varphi\beta\). So if we put \(\varphi_1\beta=\chi(\varphi\beta)\), we likewise have
\[\begin{aligned} \varphi_1\left(\beta\pm\frac{2\mu\varpi i}{2n+1}\right)&=\chi\left[\varphi\left(\beta\pm\frac{2\mu\varpi i}{2n+1}\right)\right]\\ &=\chi\left\{\frac{\varphi\beta.f\left(\frac{2\mu\varpi i}{2n+1}\right)F\left(\frac{2\mu\varpi i}{2n+1}\right)\pm\varphi\left(\frac{2\mu\varpi i}{2n+1}\right)f\beta.F\beta}{1+e^2c^2\varphi^2\left(\frac{2\mu\varpi i}{2n+1}\right)\varphi^2\beta}\right\}, \end{aligned}\]
\NFolio{I}{295}or, putting
\[\varphi\beta=x,\quad f\left(\frac{2\mu\varpi i}{2n+1}\right)F\left(\frac{2\mu\varpi i}{2n+1}\right)=a,\quad \varphi\left(\frac{2\mu\varpi i}{2n+1}\right)=b\]
and substituting for \(f\beta\) and \(F\beta\) their values \(\sqrt{1-c^2x^2}\) and \(\sqrt{1+e^2x^2}\),
\[\varphi_1\left(\beta\pm\frac{2\mu\varpi i}{2n+1}\right)=\chi\left(\frac{ax\pm b\sqrt{(1-c^2x^2)(1+e^2x^2)}}{1+e^2c^2b^2x^2}\right).\]
Now since \(\chi\) denotes a rational function, the right-hand side of this equation can be put in the form
\[R_\mu\pm R_\mu'\sqrt{(1-c^2x^2)(1+e^2x^2)},\]
where \(R_\mu\) and \(R_\mu'\) are rational functions of \(x\). So we have
\[\varphi_1\left(\beta\pm\frac{2\mu\varpi i}{2n+1}\right)=R_\mu\pm R_\mu'\sqrt{(1-c^2x^2)(1+e^2x^2)}.\]
Substituting in the expressions for \(\psi\beta\) and \(\psi_1\beta\), we get
\[\left\{\begin{aligned} \psi\beta&=\Sum{\mu}{-n}{+n}\theta^\mu R_\mu+\sqrt{(1-c^2x^2)(1+e^2x^2)}\Sum{\mu}{-n}{+n}\theta^\mu R_\mu',\\ \psi_1\beta&=\Sum{\mu}{-n}{+n}\theta^\mu R_\mu-\sqrt{(1-c^2x^2)(1+e^2x^2)}\Sum{\mu}{-n}{+n}\theta^\mu R_\mu'. \end{aligned}\right.\tag{70}\]
Now since \(R_\mu\) and \(R_\mu'\) are rational functions of \(x\), so are the quantities \(\Sum{\mu}{-n}{+n}\theta^\mu R_\mu\) and \(\Sum{\mu}{-n}{+n}\theta^\mu R_\mu'\). So if we raise \(\psi\beta\) and \(\psi_1\beta\) to the \((2n+1)\)th power, the two quantities \((\psi\beta)^{2n+1}\) and \((\psi_1\beta)^{2n+1}\) can be put in the form:
\[\begin{aligned} (\psi\beta)^{2n+1}&=t+t'\sqrt{(1-c^2x^2)(1+e^2x^2)},\\ (\psi_1\beta)^{2n+1}&=t-t'\sqrt{(1-c^2x^2)(1+e^2x^2)}, \end{aligned}\]
where \(t\) and \(t'\) are rational functions of \(x\). Taking the sum of the values of \((\psi\beta)^{2n+1}\) and \((\psi_1\beta)^{2n+1}\), we have
\[(\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}=2t.\]
So the quantity \((\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}\) can be expressed rationally in terms of \(x\). The same is true of the product \(\psi\beta.\psi_1\beta\), as we see from equations (70). So we can put
\[\left\{\begin{aligned} &\psi\beta.\psi_1\beta=\lambda x,\\ &(\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}=\lambda_1x, \end{aligned}\right.\tag{71}\]
\NFolio{I}{296}where \(\lambda x\) and \(\lambda_1x\) denote rational functions of \(x\). Now these functions have the property that they do not change value when we put any other root of the equation
\[\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}\]
in place of \(x\).

Consider first the function \(\lambda x\). Putting back the value of \(x=\varphi\beta\), we have
\[\psi\beta.\psi_1\beta=\lambda(\varphi\beta),\]
from which, putting \(\beta+\frac{2k\omega}{2n+1}+\frac{2k'\varpi i}{2n+1}\) in place of \(\beta\), we get
\[\lambda\left[\varphi\left(\beta+\frac{2k\omega}{2n+1}+\frac{2k'\varpi i}{2n+1}\right)\right]=\psi\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right).\psi_1\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right).\]
With this settled, we note that
\[\Sum{m}{-n}{+n}\psi(m+k)=\Sum{m}{-n}{+n}\psi(m)+\Sum{m}{1}{k}[\psi(m+n)-\psi(m-n-1)].\tag{72}\]
So on putting \(\beta=\beta+\frac{2k\omega}{2n+1}\) in the expression for \(\varphi_1\beta\), we have
\[\begin{aligned} \varphi_1\left(\beta+\frac{2k\omega}{2n+1}\right)&=\Sum{m}{-n}{+n}\varphi\left(\beta+\frac{2(k+m)}{2n+1}\omega\right)\\ &=\varphi_1\beta+\Sum{m}{1}{k}\left[\varphi\left(\beta+\frac{2(m+n)\omega}{2n+1}\right)-\varphi\left(\beta+\frac{2(m-n-1)\omega}{2n+1}\right)\right]. \end{aligned}\]
Now
\[\varphi\left(\beta+\frac{2(m-n-1)}{2n+1}\omega\right)=\varphi\left(\beta+\frac{2(m+n)}{2n+1}\omega-2\omega\right)=\varphi\left(\beta+\frac{2(m+n)}{2n+1}\omega\right),\]
so
\[\varphi_1\left(\beta+\frac{2k\omega}{2n+1}\right)=\varphi_1\beta.\tag{73}\]

Putting \(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\) in place of \(\beta\) in the expression for \(\psi\beta\), we find
\[\psi\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right)=\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2(k'+\mu)\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right).\]
Now by formula (73) we have
\[\varphi_1\left(\beta+\frac{2(k'+\mu)\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right)=\varphi_1\left(\beta+\frac{2(k'+\mu)\varpi i}{2n+1}\right),\]
\NFolio{I}{297}so
\[\psi\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right)=\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2(k'+\mu)\varpi i}{2n+1}\right).\]
By formula (72) we have
\[\begin{aligned} &\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2(k'+\mu)\varpi i}{2n+1}\right)\\ &\quad=\theta^{-k'}\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right)+\Sum{\mu}{1}{k'}\theta^{n+\mu-k'}\varphi_1\left(\beta+\frac{2(\mu+n)\varpi i}{2n+1}\right)\\ &\quad\quad-\Sum{\mu}{1}{k'}\theta^{\mu-n-1-k'}\varphi_1\left(\beta+\frac{2(\mu-n-1)\varpi i}{2n+1}\right), \end{aligned}\]
so, noting that \(\theta^{n+\mu-k'}=\theta^{\mu-n-1-k'}\) and that
\[\varphi_1\left(\beta+\frac{2(\mu-n-1)\varpi i}{2n+1}\right)=\varphi_1\left(\beta+\frac{2(\mu+n)\varpi i}{2n+1}-2\varpi i\right)=\varphi_1\left(\beta+\frac{2(\mu+n)\varpi i}{2n+1}\right),\]
we get
\[\psi\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right)=\theta^{-k'}\psi\beta.\tag{74}\]
In the same way we find
\[\psi_1\left(\beta+\frac{2k'\varpi i}{2n+1}+\frac{2k\omega}{2n+1}\right)=\theta^{k'}\psi_1\beta.\]
These two equations give
\[\begin{gathered} \psi\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right).\psi_1\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)=\psi\beta.\psi_1\beta,\\ \left[\psi\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)\right]^{2n+1}+\left[\psi_1\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)\right]^{2n+1}=(\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}. \end{gathered}\]
By these equations, putting \(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\) in place of \(\beta\) in the values of \(\lambda(\varphi\beta)\) and \(\lambda_1(\varphi\beta)\), we get
\[\begin{aligned} \lambda(\varphi\beta)&=\lambda\left[\varphi\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)\right],\\ \lambda_1(\varphi\beta)&=\lambda_1\left[\varphi\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)\right]. \end{aligned}\]
Now \(\varphi\left(\beta+\frac{2k\omega+2k'\varpi i}{2n+1}\right)\) expresses any root of the equation
\[\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}.\]

\NFolio{I}{298}So, as we said, the functions \(\lambda x\) and \(\lambda_1x\) have the same values whatever root we put in place of \(x\). Let \(x_0\), \(x_1\), \(x_2\ldots x_{2\nu}\) be these roots; we have
\[\begin{aligned} \lambda x&=\frac{1}{2\nu+1}(\lambda x_0+\lambda x_1+\cdots+\lambda x_{2\nu}),\\ \lambda_1x&=\frac{1}{2\nu+1}(\lambda_1x_0+\lambda_1x_1+\cdots+\lambda_1x_{2\nu}). \end{aligned}\]
Now the right-hand side of each of these equations is a \emph{rational and symmetric} function of the roots of the equation \(\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}\), so \(\lambda x\) and \(\lambda_1x\) can be expressed rationally in terms of \(\varphi(2n+1)\beta\). Putting
\[\lambda x=B,\quad \lambda_1x=2A,\]
equations (71) give
\[(\psi\beta)^{2n+1}(\psi_1\beta)^{2n+1}=B^{2n+1},\quad (\psi\beta)^{2n+1}+(\psi_1\beta)^{2n+1}=2A,\]
from which we get
\[\psi\beta=\sqrt[2n+1]{A+\sqrt{A^2-B^{2n+1}}}=\Sum{\mu}{-n}{+n}\theta^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right).\tag{75}\]

\Head{15.}
Having found the value of \(\psi\beta\), we can easily deduce that of \(\varphi_1\beta\). For if we take for \(\theta\) all the imaginary roots of the equation \(\theta^{2n+1}-1=0\) in turn, and denote the corresponding values of \(A\) and \(B\) by \(A_1\), \(B_1\), \(A_2\), \(B_2\), and so on, we get
\[\begin{aligned} \sqrt[2n+1]{A_1+\sqrt{A_1^2-B_1^{2n+1}}}&=\Sum{\mu}{-n}{+n}\theta_1^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right),\\ \sqrt[2n+1]{A_2+\sqrt{A_2^2-B_2^{2n+1}}}&=\Sum{\mu}{-n}{+n}\theta_2^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right),\\ \Dots\\ \sqrt[2n+1]{A_{2n}+\sqrt{A_{2n}^2-B_{2n}^{2n+1}}}&=\Sum{\mu}{-n}{+n}\theta_{2n}^\mu\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right). \end{aligned}\]
We also know the sum of the roots:
\[\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}\varphi\left(\beta+\frac{2m\omega}{2n+1}+\frac{2\mu\varpi i}{2n+1}\right)=\Sum{\mu}{-n}{+n}\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right),\]
\NFolio{I}{299}which equals \((2n+1)\varphi(2n+1)\beta\), as we will see later. Adding these equations side by side, after multiplying the first by \(\theta_1^{-k}\), the second by \(\theta_2^{-k}\), the third by \(\theta_3^{-k}\ldots\) and the \((2n)\)th by \(\theta_{2n}^{-k}\), we get
\[\begin{aligned} &\Sum{\mu}{-n}{+n}(1+\theta_1^{\mu-k}+\theta_2^{\mu-k}+\cdots+\theta_{2n}^{\mu-k})\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right)\\ &\quad=(2n+1)\varphi(2n+1)\beta+\Sum{\mu}{1}{2n}\theta_\mu^{-k}\sqrt[2n+1]{A_\mu+\sqrt{A_\mu^2-B_\mu^{2n+1}}}. \end{aligned}\]
Now the sum
\[1+\theta_1^{\mu-k}+\theta_2^{\mu-k}+\cdots+\theta_{2n}^{\mu-k}\]
reduces to zero for all values of \(k\) except \(k=\mu\). In that case it equals \(2n+1\). So the left-hand side of the preceding equation becomes
\[(2n+1)\varphi_1\left(\beta+\frac{2k\varpi i}{2n+1}\right);\]
substituting and dividing by \((2n+1)\), we therefore have
\[\begin{aligned} &\varphi_1\left(\beta+\frac{2k\varpi i}{2n+1}\right)=\\ &\varphi(2n+1)\beta+\frac{1}{2n+1}\left[\theta_1^{-k}\sqrt[2n+1]{A_1+\sqrt{A_1^2-B_1^{2n+1}}}+\theta_2^{-k}\sqrt[2n+1]{A_2+\sqrt{A_2^2-B_2^{2n+1}}}\right.\\ &\quad\left.+\cdots+\theta_{2n}^{-k}\sqrt[2n+1]{A_{2n}+\sqrt{A_{2n}^2-B_{2n}^{2n+1}}}\right]. \end{aligned}\tag{76}\]
For \(k=0\), we have
\[\begin{aligned} \varphi_1\beta&=\varphi(2n+1)\beta+\frac{1}{2n+1}\left[\sqrt[2n+1]{A_1+\sqrt{A_1^2-B_1^{2n+1}}}+\sqrt[2n+1]{A_2+\sqrt{A_2^2-B_2^{2n+1}}}\right.\\ &\quad\left.+\cdots+\sqrt[2n+1]{A_{2n}+\sqrt{A_{2n}^2-B_{2n}^{2n+1}}}\right]. \end{aligned}\tag{77}\]

\Head{16.}
Having found the value of \(\varphi_1\beta\) in this way, we need to get that of \(\varphi\beta\) from it. Now this can be done easily as follows. Let
\[\psi_2\beta=\Sum{m}{-n}{+n}\theta^m\varphi\left(\beta+\frac{2m\omega}{2n+1}\right),\quad \psi_3\beta=\Sum{m}{-n}{+n}\theta^m\varphi\left(\beta-\frac{2m\omega}{2n+1}\right).\tag{78}\]
\NFolio{I}{300}We have
\[\varphi\left(\beta\pm\frac{2m\omega}{2n+1}\right)=\frac{\varphi\beta.f\left(\frac{2m\omega}{2n+1}\right)F\left(\frac{2m\omega}{2n+1}\right)\pm f\beta.F\beta.\varphi\left(\frac{2m\omega}{2n+1}\right)}{1+e^2c^2\varphi^2\left(\frac{2m\omega}{2n+1}\right)\varphi^2\beta}.\]
It follows that we can put
\[\psi_2\beta=r+f\beta.F\beta.s,\quad \psi_3\beta=r-f\beta.F\beta.s,\]
where \(r\) and \(s\) are rational functions of \(\varphi\beta\). From this we get
\[\left\{\begin{aligned} \psi_2\beta.\psi_3\beta&=\chi(\varphi\beta),\\ (\psi_2\beta)^{2n+1}+(\psi_3\beta)^{2n+1}&=\chi_1(\varphi\beta), \end{aligned}\right.\tag{79}\]
where \(\chi(\varphi\beta)\) and \(\chi_1(\varphi\beta)\) are two rational functions of \(\varphi\beta\).

With this settled, I say that \(\chi(\varphi\beta)\) and \(\chi_1(\varphi\beta)\) can be expressed rationally in terms of \(\varphi_1\beta\). We saw that
\[\varphi_1\beta=\varphi\beta+\Sum{m}{1}{n}\frac{2\varphi\beta.f\left(\frac{2m\omega}{2n+1}\right)F\left(\frac{2m\omega}{2n+1}\right)}{1+e^2c^2\varphi^2\left(\frac{2m\omega}{2n+1}\right)\varphi^2\beta}.\tag{80}\]
Putting \(\varphi\beta=x\), we have an equation in \(x\) of degree \((2n+1)\). One root of this equation is \(x=\varphi\beta\); now when we put \(\beta+\frac{2k\omega}{2n+1}\) in place of \(\beta\), \(\varphi_1\beta\) does not change value; so \(x=\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\) is a root whatever the integer \(k\). Now if we give \(k\) all integer values from \(-n\) to \(+n\), \(\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\) takes \(2n+1\) different values, so these \(2n+1\) quantities are precisely the \(2n+1\) roots of the equation in \(x\).

With this settled, putting \(\beta+\frac{2k\omega}{2n+1}\) in place of \(\beta\) in the expression for \(\psi_2\beta\), we get by equation (72)
\[\begin{aligned} \psi_2\left(\beta+\frac{2k\omega}{2n+1}\right)&=\Sum{m}{-n}{+n}\theta^m\varphi\left(\beta+\frac{2(k+m)\omega}{2n+1}\right)\\ &=\theta^{-k}\psi_2\beta+\Sum{m}{1}{k}\theta^{m+n-k}\varphi\left(\beta+\frac{2(m+n)\omega}{2n+1}\right)\\ &\quad-\Sum{m}{1}{k}\theta^{m-n-1-k}\varphi\left(\beta+\frac{2(m-n-1)\omega}{2n+1}\right). \end{aligned}\]
So, since \(\theta^{m+n-k}=\theta^{m-n-1-k}\) and \(\varphi\left(\beta+\frac{2(m-n-1)}{2n+1}\omega\right)=\varphi\left(\beta+\frac{2(m+n)\omega}{2n+1}\right)\), \NFolio{I}{301}we get
\[\psi_2\left(\beta+\frac{2k\omega}{2n+1}\right)=\theta^{-k}\psi_2\beta.\tag{81}\]
Likewise we have
\[\psi_3\left(\beta+\frac{2k\omega}{2n+1}\right)=\theta^{+k}\psi_3\beta.\]
We see from these relations that the equations giving the values of the functions \(\chi(\varphi\beta)\) and \(\chi_1(\varphi\beta)\) lead to these two equalities:
\[\begin{aligned} \chi\left[\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\right]&=\chi(\varphi\beta),\\ \chi_1\left[\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\right]&=\chi_1(\varphi\beta). \end{aligned}\]
From this we get
\[\begin{aligned} \chi(\varphi\beta)&=\frac{1}{2n+1}\Sum{k}{-n}{+n}\chi\left[\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\right],\\ \chi_1(\varphi\beta)&=\frac{1}{2n+1}\Sum{k}{-n}{+n}\chi_1\left[\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)\right]. \end{aligned}\]
Now these values of \(\chi(\varphi\beta)\) and \(\chi_1(\varphi\beta)\) are rational and symmetric functions of all the roots of equation (80). So they can be expressed rationally in terms of the coefficients of that equation, that is, rationally in terms of \(\varphi_1\beta\).

Let
\[\chi(\varphi\beta)=D,\quad \chi_1(\varphi\beta)=2C.\]
Equations (79) give
\[\psi_2\beta=\sqrt[2n+1]{C+\sqrt{C^2-D^{2n+1}}},\]
so, putting back the value of \(\psi_2\beta\), we have
\[\sqrt[2n+1]{C+\sqrt{C^2-D^{2n+1}}}=\Sum{m}{-n}{+n}\theta^m\varphi\left(\beta+\frac{2m\omega}{2n+1}\right).\tag{82}\]
From this, putting \(\theta_\mu\) in place of \(\theta\) and denoting the corresponding values of \(C\) and \(D\) by \(C_\mu\) and \(D_\mu\), we get
\[\theta_\mu^{-k}\sqrt[2n+1]{C_\mu+\sqrt{C_\mu^2-D_\mu^{2n+1}}}=\Sum{m}{-n}{+n}\theta_\mu^{m-k}\varphi\left(\beta+\frac{2m\omega}{2n+1}\right).\]
Taking this together with the equation \NFolio{I}{302}\[\varphi_1\beta=\Sum{m}{-n}{+n}\varphi\left(\beta+\frac{2m\omega}{2n+1}\right),\]
we readily get
\[(2n+1).\varphi\left(\beta+\frac{2k\omega}{2n+1}\right)=\varphi_1\beta+\Sum{\mu}{1}{2n}\theta_\mu^{-k}\sqrt[2n+1]{C_\mu+\sqrt{C_\mu^2-D_\mu^{2n+1}}}.\tag{83}\]
Supposing \(k=0\), we get
\[\varphi\beta=\frac{1}{2n+1}\left(\varphi_1\beta+\sqrt[2n+1]{C_1+\sqrt{C_1^2-D_1^{2n+1}}}+\cdots+\sqrt[2n+1]{C_{2n}+\sqrt{C_{2n}^2-D_{2n}^{2n+1}}}\right).\tag{84}\]
This equation gives \(\varphi\beta\) as an algebraic function of \(\varphi_1\beta\); now we previously found \(\varphi_1\beta\) as an algebraic function of \(\varphi(2n+1)\beta\). So by putting \(\frac{\alpha}{2n+1}\) in place of \(\beta\), we have \(\varphi\left(\frac{\alpha}{2n+1}\right)\) as an algebraic function of \(\varphi\alpha\).

By a very similar analysis we find \(f\left(\frac{\alpha}{2n+1}\right)\) as a function of \(f\alpha\) and \(F\left(\frac{\alpha}{2n+1}\right)\) as a function of \(F\alpha\).

\Head{17.}
The expressions we have just found for the quantities \(\varphi_1\beta\) and \(\varphi\beta\), the first in terms of \(\varphi(2n+1)\beta\) and the second in terms of \(\varphi_1\beta\), each contain the sum of \(2n\) different radicals of degree \((2n+1)\). This gives \((2n+1)^{2n}\) values for \(\varphi\beta\), \(\varphi_1\beta\), whereas each of these quantities is a root of an equation of degree \((2n+1)\). But we can give the expressions for \(\varphi\beta\) and \(\varphi_1\beta\) a form in which the number of values of these quantities is precisely \(2n+1\). For this, let
\[\theta=\cos\frac{2\pi}{2n+1}+i.\sin\frac{2\pi}{2n+1}.\]
We can put
\[\theta_1=\theta,\quad \theta_2=\theta^2,\quad \theta_3=\theta^3,\ldots\theta_{2n}=\theta^{2n}.\]
Likewise, let
\[\left\{\begin{aligned} \psi^k\beta&=\Sum{\mu}{-n}{+n}\theta^{k\mu}\varphi_1\left(\beta+\frac{2\mu\varpi i}{2n+1}\right),\\ \psi_1^k\beta&=\Sum{\mu}{-n}{+n}\theta^{k\mu}\varphi_1\left(\beta-\frac{2\mu\varpi i}{2n+1}\right). \end{aligned}\right.\tag{85}\]
\NFolio{I}{303}By equation (74) we have
\[\begin{aligned} \psi^k\left(\beta+\frac{2\nu\varpi i}{2n+1}\right)&=\theta^{-k\nu}\psi^k\beta,\\ \psi_1^k\left(\beta+\frac{2\nu\varpi i}{2n+1}\right)&=\theta^{+k\nu}\psi_1^k\beta,\\ \psi^1\left(\beta+\frac{2\nu\varpi i}{2n+1}\right)&=\theta^{-\nu}\psi^1\beta,\\ \psi_1^1\left(\beta+\frac{2\nu\varpi i}{2n+1}\right)&=\theta^{+\nu}\psi_1^1\beta. \end{aligned}\]
Now let
\[\left\{\begin{aligned} &\frac{\psi^k\beta}{(\psi^1\beta)^k}+\frac{\psi_1^k\beta}{(\psi_1^1\beta)^k}=P(\varphi\beta),\\ &\frac{\psi^k\beta}{(\psi^1\beta)^{k-2n-1}}+\frac{\psi_1^k\beta}{(\psi_1^1\beta)^{k-2n-1}}=Q(\varphi\beta). \end{aligned}\right.\tag{86}\]
Then \(P(\varphi\beta)\) and \(Q(\varphi\beta)\) are rational functions of \(\varphi\beta\). Now on putting \(\beta+\frac{2m\omega+2\mu\varpi i}{2n+1}\) in place of \(\beta\), it is clear by the preceding formulas that \(P\) and \(Q\) do not change value; so we have
\[P(\varphi\beta)=\frac{1}{(2n+1)^2}.\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}P\left[\varphi\left(\beta+\frac{2m\omega+2\mu\varpi i}{2n+1}\right)\right].\]
Now the right-hand side is a symmetric and rational function of the roots of the equation \(\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}\), so \(P(\varphi\beta)\) can be expressed rationally in terms of \(\varphi(2n+1)\beta\). The same is true of \(Q(\varphi\beta)\). Once these two quantities are known, equations (86) give
\[\frac{\psi^k\beta}{(\psi^1\beta)^k}\left[1-\left(\frac{\psi^1\beta}{\psi_1^1\beta}\right)^{2n+1}\right]=P(\varphi\beta)-\frac{Q(\varphi\beta)}{(\psi_1^1\beta)^{2n+1}}.\]
Now
\[\begin{aligned} (\psi^1\beta)^{2n+1}&=A_1+\sqrt{A_1^2-B_1^{2n+1}},\\ (\psi_1^1\beta)^{2n+1}&=A_1-\sqrt{A_1^2-B_1^{2n+1}}, \end{aligned}\]
so
\[\frac{\psi^k\beta}{(\psi^1\beta)^k}2\sqrt{A_1^2-B_1^{2n+1}}=Q(\varphi\beta)-(A_1-\sqrt{A_1^2-B_1^{2n+1}})P(\varphi\beta).\]
We therefore have
\[\psi^k\beta=(\psi^1\beta)^k.(F_k+H_k\sqrt{A_1^2-B_1^{2n+1}}),\]
where \(F_k\) and \(H_k\) are rational functions of \(\varphi(2n+1)\beta\). Replacing \NFolio{I}{304}\(A_1\) and \(B_1\) by \(A\) and \(B\) and substituting the values of \(\psi^k\beta\) and \((\psi^1\beta)^k\), we get
\[\sqrt[2n+1]{A_k+\sqrt{A_k^2-B_k^{2n+1}}}=(A+\sqrt{A^2-B^{2n+1}})^{\frac{k}{2n+1}}(F_k+H_k\sqrt{A^2-B^{2n+1}}),\]
so the value of \(\varphi_1\beta\) becomes
\[\begin{aligned} \varphi_1\beta=\varphi(2n+1)\beta+\frac{1}{2n+1}&\left[(A+\sqrt{A^2-B^{2n+1}})^{\frac{1}{2n+1}}\right.\\ &+(F_2+H_2\sqrt{A^2-B^{2n+1}})(A+\sqrt{A^2-B^{2n+1}})^{\frac{2}{2n+1}}\\ &\left.+\cdots+(F_{2n}+H_{2n}\sqrt{A^2-B^{2n+1}})(A+\sqrt{A^2-B^{2n+1}})^{\frac{2n}{2n+1}}\right]. \end{aligned}\tag{87}\]
By a very similar procedure we find
\[\begin{aligned} \varphi\beta=\frac{1}{2n+1}&\left[\varphi_1\beta+(C+\sqrt{C^2-D^{2n+1}})^{\frac{1}{2n+1}}\right.\\ &+(K_2+L_2\sqrt{C^2-D^{2n+1}})(C+\sqrt{C^2-D^{2n+1}})^{\frac{2}{2n+1}}\\ &\left.+\cdots+(K_{2n}+L_{2n}\sqrt{C^2-D^{2n+1}})(C+\sqrt{C^2-D^{2n+1}})^{\frac{2n}{2n+1}}\right], \end{aligned}\tag{88}\]
where \(K_2\), \(L_2\), \(K_3\), \(L_3\ldots K_{2n}\), \(L_{2n}\) are rational functions of \(\varphi_1\beta\).

These expressions for \(\varphi_1\beta\) and \(\varphi\beta\) have only \(2n+1\) different values, which we get by giving the radicals their \(2n+1\) values. It follows from our analysis that we can take \(\sqrt{A^2-B^{2n+1}}\) and \(\sqrt{C^2-D^{2n+1}}\) with whichever sign we like.

\Head{18.}
The value we found for \(\varphi\beta\) or \(\varphi\left(\frac{\alpha}{2n+1}\right)\) contains, in addition to the function \(\varphi\alpha\), the following:
\[\begin{gathered} e,\quad c,\quad \theta,\\ \varphi\left(\frac{m\omega}{2n+1}\right),\quad \varphi\left(\frac{m\varpi i}{2n+1}\right),\quad f\left(\frac{m\omega}{2n+1}\right),\\ f\left(\frac{m\varpi i}{2n+1}\right),\quad F\left(\frac{m\omega}{2n+1}\right),\quad F\left(\frac{m\varpi i}{2n+1}\right), \end{gathered}\]
for any values of \(m\) from \(1\) to \(2n\). Now whatever the value of \(m\), we can always express \(\varphi\left(\frac{m\omega}{2n+1}\right)\), \NFolio{I}{305}\(f\left(\frac{m\omega}{2n+1}\right)\), \(F\left(\frac{m\omega}{2n+1}\right)\) algebraically in terms of \(\varphi\left(\frac{\omega}{2n+1}\right)\), and \(\varphi\left(\frac{m\varpi i}{2n+1}\right)\), \(f\left(\frac{m\varpi i}{2n+1}\right)\), \(F\left(\frac{m\varpi i}{2n+1}\right)\) in terms of \(\varphi\left(\frac{\varpi i}{2n+1}\right)\). So everything in the expression for \(\varphi\left(\frac{\alpha}{2n+1}\right)\) is known except for the two quantities independent of \(\alpha\), \(\varphi\left(\frac{\omega}{2n+1}\right)\), \(\varphi\left(\frac{\varpi i}{2n+1}\right)\). These quantities depend only on \(c\) and \(e\), and they can be found by solving an equation of degree \((2n+1)^2-1\), namely the equation \(\frac{P_{2n+1}}{x}=0\). In the next section we will see how to reduce this to solving equations of lower degree.

\Head{\SecMark{I-16-s132}{§ V. C. On the equation P2n+1=0.}§ V.}
\Head{C. \emph{On the equation} \(P_{2n+1}=0\).}
\Head{19.}
The expression we have just found for \(\varphi\left(\frac{\alpha}{2n+1}\right)\) contains, as we have seen, the two constant quantities \(\varphi\left(\frac{\omega}{2n+1}\right)\) and \(\varphi\left(\frac{\varpi i}{2n+1}\right)\). We find these quantities by solving the equation
\[P_{2n+1}=0,\]
whose roots are represented by
\[x=\varphi\left(\frac{m\omega+\mu\varpi i}{2n+1}\right),\tag{89}\]
where \(m\) and \(\mu\) may be any integers from \(-n\) to \(+n\). One of these roots, corresponding to \(m=0\), \(\mu=0\), is equal to zero. So \(P_{2n+1}\) is divisible by \(x\). Removing this factor, we have an equation of degree \((2n+1)^2-1\),
\[R=0.\tag{90}\]
Putting \(x^2=r\), the equation in \(r\), \(R=0\), is of degree \(\frac{(2n+1)^2-1}{2}=2n(n+1)\), and the roots of this equation are
\[r=\varphi^2\left(\frac{m\omega\pm\mu\varpi i}{2n+1}\right),\tag{91}\]
where \(\mu\) and \(m\) take all nonnegative values below \(n+1\), leaving aside the root zero.

\NFolio{I}{306}We will now see how to reduce the solution of the equation \(R=0\) to that of two equations, one of degree \(n\) and the other of degree \(2n+2\). First, I say that we can represent all the values of \(r\) by
\[\varphi^2\left(\frac{m\omega}{2n+1}\right)\quad\text{and}\quad \varphi^2\left(m.\frac{\mu\omega+\varpi i}{2n+1}\right),\tag{92}\]
giving \(\mu\) all integer values from zero to \(2n\), and \(m\) all those from \(1\) to \(n\). For \(\varphi^2\left(\frac{m\omega}{2n+1}\right)\) already represents \(n\) values of \(r\); now the others can be represented by \(\varphi^2\left(m\frac{\mu\omega+\varpi i}{2n+1}\right)\). To prove this, let \(m\mu=(2n+1)k+m'\), where \(m'\) is an integer between the limits \(-n\) and \(+n\). Substituting, we have
\[\begin{aligned} \varphi^2\left(m\frac{\mu\omega+\varpi i}{2n+1}\right)&=\varphi^2\left(k\omega+\frac{m'\omega+m\varpi i}{2n+1}\right)\\ &=\varphi^2\left(\frac{m'\omega+m\varpi i}{2n+1}\right)=\varphi^2\left(\frac{-m'\omega-m\varpi i}{2n+1}\right). \end{aligned}\]
So \(\varphi^2\left(m\frac{\mu\omega+\varpi i}{2n+1}\right)\) is a value of \(r\); now to each value of \(\mu\) there corresponds a different value of \(m'\). For if we had
\[m\mu_1=(2n+1)k_1+m',\]
it would follow that
\[m(\mu-\mu_1)=(2n+1)(k-k_1),\]
which is impossible since \(2n+1\) is a prime number. So \(\varphi^2\left(m\frac{\mu\omega+\varpi i}{2n+1}\right)\), together with \(\varphi^2\left(\frac{m\omega}{2n+1}\right)\), represents all the values of \(r\).

With this settled, let
\[\begin{aligned} &\left[r-\varphi^2\left(\frac{\omega}{2n+1}\right)\right]\left[r-\varphi^2\left(\frac{2\omega}{2n+1}\right)\right]\ldots\left[r-\varphi^2\left(\frac{n\omega}{2n+1}\right)\right]\\ &\quad=r^n+p_{n-1}r^{n-1}+p_{n-2}r^{n-2}+\cdots+p_1r+p_0. \end{aligned}\tag{93}\]
The quantities \(p_0\), \(p_1,\ldots p_{n-1}\) are rational and symmetric functions of \(\varphi^2\left(\frac{\omega}{2n+1}\right)\), \(\varphi^2\left(\frac{2\omega}{2n+1}\right)\ldots\) \(\varphi^2\left(\frac{n\omega}{2n+1}\right)\); these functions can be found by means of an equation of degree \(2n+2\). Let \(p\) be any rational and symmetric function of \(\varphi^2\left(\frac{\omega'}{2n+1}\right)\), \(\varphi^2\left(\frac{2\omega'}{2n+1}\right)\ldots\) \NFolio{I}{307}\(\varphi^2\left(\frac{n\omega'}{2n+1}\right)\), where \(\omega'\) denotes the quantity \(m\omega+\mu\varpi i\). By the formulas we gave above for expressing \(\varphi(n\beta)\) in terms of \(\varphi\beta\), it is clear that we can express \(\varphi^2\left(m'\frac{\omega'}{2n+1}\right)\) as a rational function of \(\varphi^2\left(\frac{\omega'}{2n+1}\right)\). So we can put
\[p=\psi\left[\varphi^2\left(\frac{\omega'}{2n+1}\right)\right]=\theta\left[\varphi^2\left(\frac{\omega'}{2n+1}\right),\varphi^2\left(\frac{2\omega'}{2n+1}\right)\ldots\varphi^2\left(\frac{n\omega'}{2n+1}\right)\right],\tag{94}\]
where \(\theta\) denotes a symmetric and rational function. Putting \(\nu\omega'\) in place of \(\omega'\), we get
\[\psi\left[\varphi^2\left(\frac{\nu\omega'}{2n+1}\right)\right]=\theta\left[\varphi^2\left(\frac{\nu\omega'}{2n+1}\right),\varphi^2\left(\frac{2\nu\omega'}{2n+1}\right)\ldots\varphi^2\left(\frac{n\nu\omega'}{2n+1}\right)\right].\tag{95}\]
Now if we put
\[a\nu=(2n+1)k_a'+k_a,\]
where \(k_a\) is an integer between \(-n\) and \(+n\), the sequence
\[k_1,\quad k_2,\ldots k_n\]
has, apart from signs, the same terms as the following:
\[1,\quad 2,\quad 3\ldots n.\]
So it is clear that the right-hand side of equation (95) has the same value as \(p\). Therefore
\[\psi\left[\varphi^2\left(\frac{\nu\omega'}{2n+1}\right)\right]=\psi\left[\varphi^2\left(\frac{\omega'}{2n+1}\right)\right].\tag{96}\]
This equation, on putting \(\omega'=\omega\) and \(\omega'=m\omega+\varpi i\), gives the following two:
\[\left\{\begin{aligned} &\psi\left[\varphi^2\left(\frac{\nu\omega}{2n+1}\right)\right]=\psi\left[\varphi^2\left(\frac{\omega}{2n+1}\right)\right],\\ &\psi\left[\varphi^2\left(\nu\frac{m\omega+\varpi i}{2n+1}\right)\right]=\psi\left[\varphi^2\left(\frac{m\omega+\varpi i}{2n+1}\right)\right]. \end{aligned}\right.\tag{97}\]
So, putting for brevity
\[\varphi^2\left(\frac{\nu\omega}{2n+1}\right)=r_\nu,\quad \varphi^2\left(\nu\frac{m\omega+\varpi i}{2n+1}\right)=r_{\nu,m},\tag{98}\]
we get
\[\psi r_\nu=\psi r_1;\quad \psi r_{\nu,m}=\psi r_{1,m}.\tag{99}\]

With this settled, let \NFolio{I}{308}\[\left\{\begin{aligned} &(p-\psi r_1)(p-\psi r_{1,0})(p-\psi r_{1,1})(p-\psi r_{1,2})\ldots(p-\psi r_{1,2n})\\ &\quad=q_0+q_1.p+q_2.p^2+\cdots+q_{2n+1}.p^{2n+1}+p^{2n+2}. \end{aligned}\right.\tag{100}\]
I say that we can express the coefficients \(q_0\), \(q_1\), and so on rationally in terms of \(e\) and \(c\). First, by the known formulas, we can express these coefficients rationally in terms of \(t_1\), \(t_2\ldots t_{2n+2}\), if we put, for brevity,
\[t_k=(\psi r_1)^k+(\psi r_{1,0})^k+(\psi r_{1,1})^k+\cdots+(\psi r_{1,2n})^k.\tag{101}\]
So we need to find the quantities \(t_1\), \(t_2\ldots\); now this can easily be done by means of relations (99). Indeed, after raising both sides to the \(k\)th power, we put \(\nu=1\), \(2\ldots n\) in turn and get at once:
\[\left\{\begin{aligned} (\psi r_1)^k&=\frac{1}{n}[(\psi r_1)^k+(\psi r_2)^k+\cdots+(\psi r_n)^k],\\ (\psi r_{1,m})^k&=\frac{1}{n}[(\psi r_{1,m})^k+(\psi r_{2,m})^k+\cdots+(\psi r_{n,m})^k]. \end{aligned}\right.\tag{102}\]
So putting all the integers \(0\), \(1\ldots 2n\) in place of \(m\) and then substituting in the expression for \(t_k\), we get:
\[\left\{\begin{aligned} n.t_k=&(\psi r_1)^k+(\psi r_2)^k+\cdots+(\psi r_n)^k\\ &+(\psi r_{1,0})^k+(\psi r_{2,0})^k+\cdots+(\psi r_{n,0})^k\\ &+(\psi r_{1,1})^k+(\psi r_{2,1})^k+\cdots+(\psi r_{n,1})^k\\ &+\cdots\\ &+(\psi r_{1,2n})^k+(\psi r_{2,2n})^k+\cdots+(\psi r_{n,2n})^k. \end{aligned}\right.\tag{103}\]
This value of \(t_k\) is, as we see, a rational and symmetric function of the \(n(2n+2)\) quantities \(r_1\), \(r_2\ldots r_n\), \(r_{1,0}\), \(r_{2,0}\ldots r_{n,0}\ldots r_{1,2n}\), \(r_{2,2n}\ldots r_{n,2n}\), which are the \(n(2n+2)\) roots of the equation \(R=0\). So, as we know, \(t_k\) can be expressed rationally in terms of the coefficients of this equation, and consequently as a rational function of \(e\) and \(c\). Having thus found the quantities \(t_k\), we deduce from them the values of \(q_0\), \(q_1\ldots q_{2n+1}\), which are likewise rational functions of \(e\) and \(c\).

\Head{20.}
With this settled, setting
\[0=q_0+q_1p+q_2p^2+\cdots+q_{2n+1}p^{2n+1}+p^{2n+2}\tag{104}\]
\NFolio{I}{309}gives an equation of the \((2n+2)\)th degree whose roots are
\[\psi r_1,\quad \psi r_{1,0},\quad \psi r_{1,1},\quad \psi r_{1,2}\ldots\psi r_{1,2n}.\]
The function \(\psi r_1\), that is, any rational and symmetric function of the roots \(r_1\), \(r_2\), \(r_3\ldots r_n\), can therefore be found by means of an equation of degree \(2n+2\). In this way we find the coefficients \(p_0\), \(p_1\ldots p_{n-1}\) by solving \(n\) equations, each of the \((2n+2)\)th degree.

Having found \(p_0\), \(p_1\ldots\), we solve the equation
\[0=p_0+p_1r+\cdots+p_{n-1}r^{n-1}+r^n\tag{105}\]
to find the values of the quantities
\[r_1,\quad r_2\ldots r_n;\quad r_{1,0},\quad r_{2,0}\ldots r_{n,0};\quad r_{1,1},\quad r_{2,1}\ldots r_{n,1}\quad\text{etc.},\]
the first of which is equal to \(\varphi^2\left(\frac{\omega}{2n+1}\right)\). So finding this quantity, or solving the equation \(R=0\), which is of degree \((2n+2)n\), comes down to solving equations of degrees \((2n+2)\) and \(n\).

But we can simplify the preceding procedure still further. For, as we shall see, to find the quantities \(p_0\), \(p_1\ldots\), it is enough to know any one of them, and then we can express the others rationally in terms of that one. More generally, let \(p\), \(q\) be two rational and symmetric functions of the quantities \(r_1\), \(r_2\ldots r_n\). As we have seen, we can set
\[p=\psi r_1,\quad q=\theta r_1,\]
where \(\psi r_1\) and \(\theta r_1\) denote two rational functions of \(r_1\) with the property that they do not change if we replace \(r_1\) by any other of the quantities \(r_1\), \(r_2\ldots r_n\). Suppose now that
\[s_k=(\psi r_1)^k\theta r_1+(\psi r_{1,0})^k\theta r_{1,0}+(\psi r_{1,1})^k\theta r_{1,1}+\cdots+(\psi r_{1,2n})^k\theta r_{1,2n}.\]
I say that \(s_k\) can be expressed rationally in terms of \(e\) and \(c\). For we have
\[\begin{aligned} (\psi r_1)^k\theta r_1&=(\psi r_\nu)^k\theta r_\nu=\frac{1}{n}[(\psi r_1)^k\theta r_1+(\psi r_2)^k\theta r_2+\cdots+(\psi r_n)^k\theta r_n],\\ (\psi r_{1,m})^k\theta r_{1,m}&=(\psi r_{\nu,m})^k\theta r_{\nu,m}=\frac{1}{n}[(\psi r_{1,m})^k\theta r_{1,m}+(\psi r_{2,m})^k\theta r_{2,m}+\cdots\\ &\quad+(\psi r_{n,m})^k\theta r_{n,m}]. \end{aligned}\]
By setting \(m=0\), \(1\), \(2\ldots 2n\) and substituting in the expression for \(s_k\), we see that \(s_k\) is a rational and symmetric function of the roots \(r_1\), \(r_2\) \NFolio{I}{310}\(\ldots r_{1,0}\ldots\) of the equation \(R=0\); so \(s_k\) can be expressed rationally in terms of \(e\) and \(c\).

Knowing \(s_k\), we get, by setting \(k=0\), \(1\), \(2\ldots 2n\), \(2n+1\) equations, from which we easily find the value of \(\theta r_1\) as a rational function of \(\psi r_1\). So, given a function of the form \(p\), we can express any other function of the same form as a rational function of \(p\). Thus, as we said, we can express the coefficients \(p_0\), \(p_1,\ldots p_{n-1}\) rationally in terms of any one of them. So in the end, to find their values we need only solve one equation of degree \(2n+2\), and consequently, to find the roots of the equation \(R=0\), we need only solve one equation of degree \(2n+2\) and \(2n+2\) equations of degree \(n\).

\Head{21.}
Now, among the equations on which the quantities \(\varphi\left(\frac{\omega}{2n+1}\right)\), \(\varphi\left(\frac{\varpi i}{2n+1}\right)\) depend, those of degree \(n\) can be solved algebraically. The procedure by which we shall solve them is exactly like the one due to Mr. Gauss for solving the equation
\[\theta^{2n+1}-1=0.\]

Let the given equation be
\[0=p_0+p_1r+p_2r^2+\cdots+p_{n-1}r^{n-1}+r^n,\tag{106}\]
whose roots are
\[\varphi^2\left(\frac{\omega'}{2n+1}\right),\quad \varphi^2\left(\frac{2\omega'}{2n+1}\right),\ldots\varphi^2\left(\frac{n\omega'}{2n+1}\right),\]
where \(\omega'\) has one of the values \(\omega\), \(m\omega+\varpi i\). Denote by \(\alpha\) one of the primitive roots of the number \(2n+1\), that is, an integer such that \(\mu=2n+1\) is the smallest number that makes \(\alpha^{\mu-1}-1\) divisible by \(2n+1\). I say that the roots of equation (106) can also be represented by
\[\varphi^2(\varepsilon),\quad \varphi^2(\alpha\varepsilon),\quad \varphi^2(\alpha^2\varepsilon),\quad \varphi^2(\alpha^3\varepsilon)\ldots\varphi^2(\alpha^{n-1}\varepsilon),\tag{107}\]
where \(\varepsilon=\frac{\omega'}{2n+1}\).

Let \NFolio{I}{311}\[\alpha^m=(2n+1)k_m\pm a_m,\]
where \(k_m\) is an integer and \(a_m\) is a positive integer less than \(n+1\). I say that the terms of the sequence
\[1,\quad a_1,\quad a_2\ldots a_{n-1}\]
are all different from one another. For if
\[a_m=a_\mu,\]
then either
\[\alpha^m-\alpha^\mu=(2n+1)(k_m-k_\mu)\]
or
\[\alpha^m+\alpha^\mu=(2n+1)(k_m+k_\mu).\]
So one of the quantities \(\alpha^m-\alpha^\mu\), \(\alpha^m+\alpha^\mu\) must be divisible by \(2n+1\). Now suppose \(m>\mu\), as we may. Then \(\alpha^{m-\mu}-1\) or \(\alpha^{m-\mu}+1\) must be divisible by \(2n+1\); but this is impossible, since \(m-\mu\) is less than \(n\). So the quantities \(1\), \(a_1\), \(a_2\ldots a_{n-1}\) are different from one another, and consequently they coincide, but in a different order, with the numbers \(1\), \(2\), \(3\), \(4\ldots n\). So, noting that
\[\varphi^2[((2n+1)k_m\pm a_m)\varepsilon]=\varphi^2(a_m\varepsilon),\]
we see that the quantities (107) are the same as these:
\[\varphi^2(\varepsilon),\quad \varphi^2(2\varepsilon)\ldots\varphi^2(n\varepsilon),\]
that is, the roots of equation (106). q.e.d.

Note also that, since
\[\alpha^n=(2n+1)k_n-1,\]
we have
\[\alpha^{n+m}=(2n+1)k_n\alpha^m-\alpha^m,\]
so
\[a_{n+m}=-a_m\]
and
\[\varphi^2(\alpha^{n+m}\varepsilon)=\varphi^2(\alpha^m\varepsilon).\]

With this settled, let \(\theta\) be any imaginary root of the equation
\[\theta^n-1=0,\]
and let
\[\psi(\varepsilon)=\varphi^2(\varepsilon)+\varphi^2(\alpha\varepsilon)\theta+\varphi^2(\alpha^2\varepsilon)\theta^2+\cdots+\varphi^2(\alpha^{n-1}\varepsilon)\theta^{n-1}.\tag{108}\]
By what we saw before, the right-hand side of \NFolio{I}{312}this equation can be transformed into a \emph{rational} function of \(\varphi^2(\varepsilon)\). Let us set
\[\psi\varepsilon=\chi(\varphi^2\varepsilon).\tag{109}\]
Putting \(\alpha^m\varepsilon\) in place of \(\varepsilon\) in the first expression for \(\psi(\varepsilon)\) gives
\[\begin{aligned} \psi(\alpha^m\varepsilon)&=\varphi^2(\alpha^m\varepsilon)+\varphi^2(\alpha^{m+1}\varepsilon)\theta+\varphi^2(\alpha^{m+2}\varepsilon)\theta^2+\cdots\\ &\quad+\varphi^2(\alpha^{n-1}\varepsilon)\theta^{n-m-1}+\varphi^2(\alpha^n\varepsilon)\theta^{n-m}+\cdots+\varphi^2(\alpha^{n+m-1}\varepsilon)\theta^{n-1}. \end{aligned}\]
But we saw that \(\varphi^2(\alpha^{n+m}\varepsilon)=\varphi^2(\alpha^m\varepsilon)\), so
\[\begin{aligned} \psi(\alpha^m\varepsilon)&=\theta^{n-m}\varphi^2(\varepsilon)+\theta^{n-m+1}\varphi^2(\alpha\varepsilon)+\theta^{n-m+2}\varphi^2(\alpha^2\varepsilon)+\cdots\\ &\quad+\theta^{n-1}\varphi^2(\alpha^{m-1}\varepsilon)+\varphi^2(\alpha^m\varepsilon)+\theta\varphi^2(\alpha^{m+1}\varepsilon)+\cdots+\theta^{n-m-1}\varphi^2(\alpha^{n-1}\varepsilon). \end{aligned}\]
On multiplying by \(\theta^m\), the right-hand side becomes equal to \(\psi\varepsilon\), so
\[\psi(\alpha^m\varepsilon)=\theta^{-m}\psi\varepsilon,\tag{110}\]
or
\[\psi\varepsilon=\theta^m\chi[\varphi^2(\alpha^m\varepsilon)].\]
Raising both sides to the \(n\)th power and taking account of the relation \(\theta^{mn}=1\), we get
\[(\psi\varepsilon)^n=[\chi(\varphi^2(\alpha^m\varepsilon))]^n.\tag{111}\]

Setting \(m=0\), \(1\), \(2\), \(3\ldots n-1\) in succession in this formula gives \(n\) equations. Adding them side by side gives the following:
\[\begin{aligned} n(\psi\varepsilon)^n&=[\chi(\varphi^2\varepsilon)]^n+[\chi(\varphi^2(\alpha\varepsilon))]^n+[\chi(\varphi^2(\alpha^2\varepsilon))]^n+\cdots\\ &\quad+[\chi(\varphi^2(\alpha^{n-1}\varepsilon))]^n. \end{aligned}\tag{112}\]
Now the right-hand side of this equation is a rational and symmetric function of the quantities \(\varphi^2\varepsilon\), \(\varphi^2(\alpha\varepsilon)\ldots\varphi^2(\alpha^{n-1}\varepsilon)\), that is, of the roots of equation (106). So \((\psi\varepsilon)^n\) can be expressed as a rational function of \(p_0\), \(p_1\ldots p_{n-1}\), and consequently as a rational function of any one of these quantities. Let \(v\) be the value of \((\psi\varepsilon)^n\). We have
\[\sqrt[n]{v}=\varphi^2\varepsilon+\theta\varphi^2(\alpha\varepsilon)+\theta^2\varphi^2(\alpha^2\varepsilon)+\cdots+\theta^{n-1}\varphi^2(\alpha^{n-1}\varepsilon).\tag{113}\]
This settled, let \(\theta=\cos\frac{2\pi}{n}+i\sin\frac{2\pi}{n}\). The imaginary roots of the equation \(\theta^n-1=0\) can be represented by
\[\theta,\quad \theta^2,\ldots\theta^{n-1}.\]
\NFolio{I}{313}So, setting \(\theta\) equal to each of these roots in succession and denoting the corresponding values of \(v\) by \(v_1\), \(v_2\ldots v_{n-1}\), we get
\[\begin{aligned} \sqrt[n]{v_1}&=\varphi^2(\varepsilon)+\theta\varphi^2(\alpha\varepsilon)+\cdots+\theta^{n-1}\varphi^2(\alpha^{n-1}\varepsilon),\\ \sqrt[n]{v_2}&=\varphi^2(\varepsilon)+\theta^2\varphi^2(\alpha\varepsilon)+\cdots+\theta^{2n-2}\varphi^2(\alpha^{n-1}\varepsilon),\\ \Dots\\ \sqrt[n]{v_{n-1}}&=\varphi^2(\varepsilon)+\theta^{n-1}\varphi^2(\alpha\varepsilon)+\cdots+\theta^{(n-1)^2}\varphi^2(\alpha^{n-1}\varepsilon). \end{aligned}\]
Combining these equations with the following:
\[-p_{n-1}=\varphi^2(\varepsilon)+\varphi^2(\alpha\varepsilon)+\cdots+\varphi^2(\alpha^{n-1}\varepsilon),\]
we easily get
\[\begin{aligned} \varphi^2(\alpha^m\varepsilon)&=\frac{1}{n}(-p_{n-1}+\theta^{-m}\sqrt[n]{v_1}+\theta^{-2m}\sqrt[n]{v_2}+\theta^{-3m}\sqrt[n]{v_3}+\cdots\\ &\quad+\theta^{-(n-1)m}\sqrt[n]{v_{n-1}}), \end{aligned}\tag{114}\]
and for \(m=0\),
\[\varphi^2(\varepsilon)=\frac{1}{n}(-p_{n-1}+\sqrt[n]{v_1}+\sqrt[n]{v_2}+\cdots+\sqrt[n]{v_{n-1}}).\tag{115}\]

\Head{22.}
All the roots of equation (106) are contained in formula (115), but since there are only \(n\) of them, it remains to give \(\varphi^2(\varepsilon)\) a form that contains no roots foreign to the problem. Now this is easily done as follows. Let
\[s_k=\frac{\sqrt[n]{v_k}}{(\sqrt[n]{v_1})^k}.\]
On putting \(\alpha^m\varepsilon\) in place of \(\varepsilon\) here, \(\sqrt[n]{v_k}\) changes to \(\theta^{-km}\sqrt[n]{v_k}\) and \(\sqrt[n]{v_1}\) to \(\theta^{-m}\sqrt[n]{v_1}\), so \(s_k\) changes to
\[\frac{\theta^{-km}\sqrt[n]{v_k}}{(\theta^{-m}\sqrt[n]{v_1})^k}=\frac{\sqrt[n]{v_k}}{(\sqrt[n]{v_1})^k}.\]
The function \(s_k\), as we see, does not change value when we put \(\alpha^m\varepsilon\) \NFolio{I}{314}in place of \(\varepsilon\). Now \(s_k\) is a rational function of \(\varphi^2(\varepsilon)\). So, denoting \(s_k\) by \(\lambda[\varphi^2(\varepsilon)]\), we have
\[s_k=\lambda[\varphi^2(\alpha^m\varepsilon)],\]
whatever the integer \(m\) may be. From this, in the same way that we found \((\psi\varepsilon)^n\), we get the value of \(s_k\) as a rational function of one of the quantities \(p_0\), \(p_1\ldots p_{n-1}\). Knowing \(s_k\), we have
\[\sqrt[n]{v_k}=s_k(\sqrt[n]{v_1})^k.\]
So, putting \(v\) in place of \(v_1\), the expression for \(\varphi^2(\alpha^m\varepsilon)\) becomes
\[\varphi^2(\alpha^m\varepsilon)=\frac{1}{n}\left(-p_{n-1}+\theta^{-m}v^{\frac{1}{n}}+s_2\theta^{-2m}v^{\frac{2}{n}}+\cdots+s_{n-1}\theta^{-(n-1)m}v^{\frac{n-1}{n}}\right);\tag{116}\]
for \(m=0\):
\[\varphi^2(\varepsilon)=\frac{1}{n}\left(-p_{n-1}+v^{\frac{1}{n}}+s_2v^{\frac{2}{n}}+s_3v^{\frac{3}{n}}+\cdots+s_{n-1}v^{\frac{n-1}{n}}\right).\tag{117}\]
This expression has only \(n\) different values, corresponding to the \(n\) values of \(v^{\frac{1}{n}}\). So in the end, solving the equation \(P_{2n+1}=0\) comes down to solving only one equation of degree \(2n+2\); but \emph{in general} this equation does not appear to be algebraically solvable. Nevertheless, it can be solved completely in several particular cases, for instance when \(e=c\), \(e=c\sqrt{3}\), \(e=c(2\pm\sqrt{3})\), etc. In the course of this memoir I shall deal with these cases, of which the first is especially remarkable, both for the simplicity of the solution and for its beautiful application in geometry.

Indeed, among other theorems, I have arrived at this one:

“The entire circumference of the lemniscate can be divided into \(m\) equal parts \emph{with ruler and compass alone} if \(m\) is of the form \(2^n\) or \(2^n+1\), the latter number also being prime, or if \(m\) is a product of several numbers of these two forms.”

This theorem, as we see, is exactly the same as Mr. Gauss's theorem for the circle.

\NFolio{I}{315}\Head{\SecMark{I-16-s156}{§ VI. Various expressions for the functions φ(nβ), f(nβ), F(nβ).}§ VI.}
\Head{\emph{Various expressions for the functions \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\).}}
\Head{23.}
Using the known formulas that give the coefficients of an algebraic equation as functions of its roots, we can derive several expressions for the functions \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\) from the formulas of the preceding section. I will consider the most remarkable ones. To shorten the formulas, I will use the following notation. I will denote:

1) By \(\Sum{m}{k}{k'}\psi m\) the sum, and by \(\Prod{m}{k}{k'}\psi m\) the product, of all the quantities of the form \(\psi m\) that we get by giving \(m\) all integer values from \(k\) to \(k'\), including the limits \(k\) and \(k'\).

2) By \(\Sum{m}{k}{k'}\Sum{\mu}{\nu}{\nu'}\psi(m,\mu)\) the sum, and by \(\Prod{m}{k}{k'}\Prod{\mu}{\nu}{\nu'}\psi(m,\mu)\) the product, of all the quantities of the form \(\psi(m,\mu)\) that we get by giving \(m\) all integer values from \(k\) to \(k'\) and \(\mu\) the integer values from \(\nu\) to \(\nu'\), always including the limits.

With this notation it is clear that we have
\[\Sum{m}{k}{k'}\psi(m)=\psi(k)+\psi(k+1)+\cdots+\psi(k'),\tag{119}\]
\[\Prod{m}{k}{k'}\psi(m)=\psi(k).\psi(k+1)\ldots\psi(k'),\tag{120}\]
\[\Sum{m}{k}{k'}\Sum{\mu}{\nu}{\nu'}\psi(m,\mu)=\Sum{\mu}{\nu}{\nu'}\psi(k,\mu)+\Sum{\mu}{\nu}{\nu'}\psi(k+1,\mu)+\cdots+\Sum{\mu}{\nu}{\nu'}\psi(k',\mu),\tag{121}\]
\[\Prod{m}{k}{k'}\Prod{\mu}{\nu}{\nu'}\psi(m,\mu)=\Prod{\mu}{\nu}{\nu'}\psi(k,\mu).\Prod{\mu}{\nu}{\nu'}\psi(k+1,\mu)\ldots\Prod{\mu}{\nu}{\nu'}\psi(k',\mu).\tag{122}\]

With this settled, consider the equations
\[\left\{\begin{aligned} \varphi(2n+1)\beta&=\frac{P_{2n+1}}{Q_{2n+1}},\\ f(2n+1)\beta&=\frac{P'_{2n+1}}{Q_{2n+1}},\\ F(2n+1)\beta&=\frac{P''_{2n+1}}{Q_{2n+1}}. \end{aligned}\right.\tag{123}\]

We saw that \(P_{2n+1}\) is a rational function of \(x\) of degree \NFolio{I}{316}\((2n+1)^2\) and of the form \(x.\psi(x^2)\). Likewise, \(P'_{2n+1}\) and \(P''_{2n+1}\) are functions of the same form, the first in \(y\) and the second in \(z\). Finally, \(Q_{2n+1}\) is a function that, expressed in any one of \(x\), \(y\) or \(z\), is of degree \((2n+1)^2-1\) and contains only even powers. So we have
\[\begin{aligned} P_{2n+1}&=Ax^{(2n+1)^2}+\cdots+Bx,\\ P'_{2n+1}&=A'y^{(2n+1)^2}+\cdots+B'y,\\ P''_{2n+1}&=A''z^{(2n+1)^2}+\cdots+B''z,\\ Q_{2n+1}&=Cx^{(2n+1)^2-1}+\cdots+D,\\ Q_{2n+1}&=C'y^{(2n+1)^2-1}+\cdots+D',\\ Q_{2n+1}&=C''z^{(2n+1)^2-1}+\cdots+D''. \end{aligned}\]
Substituting these values in equation (123) gives
\[\begin{aligned} (Ax^{(2n+1)^2}+\cdots+Bx)&=\varphi(2n+1)\beta.(Cx^{(2n+1)^2-1}+\cdots+D),\\ (A'y^{(2n+1)^2}+\cdots+B'y)&=f(2n+1)\beta.(C'y^{(2n+1)^2-1}+\cdots+D'),\\ (A''z^{(2n+1)^2}+\cdots+B''z)&=F(2n+1)\beta.(C''z^{(2n+1)^2-1}+\cdots+D''). \end{aligned}\]
In the first of these equations \(A\) is the coefficient of the first term, \(-\varphi(2n+1)\beta.C\) that of the second, and \(-\varphi(2n+1)\beta.D\) the last term. So \(\frac{C}{A}\varphi(2n+1)\beta\) is equal to the sum, and \(\frac{D}{A}\varphi(2n+1)\beta\) to the product, of the roots of the equation in question, which is the same as
\[\varphi(2n+1)\beta=\frac{P_{2n+1}}{Q_{2n+1}}.\tag{124}\]
So, noting that \(A\), \(C\) and \(D\) (and in general all the coefficients) are independent of \(\beta\), we see that \(\varphi(2n+1)\beta\) is equal, up to a constant coefficient, to the sum and to the product of all the roots of equation (124).

In the same way we see that \(f(2n+1)\beta\) and \(F(2n+1)\beta\) are equal to the product or the sum of the roots of their respective equations
\[f(2n+1)\beta=\frac{P'_{2n+1}}{Q_{2n+1}},\quad F(2n+1)\beta=\frac{P''_{2n+1}}{Q_{2n+1}},\]
provided we multiply the result by a suitably chosen constant coefficient.

Now, according to no. 11, the roots of equations (123) are, respectively: \NFolio{I}{317}\[\begin{aligned} x&=(-1)^{m+\mu}\varphi\left(\beta+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right),\\ y&=(-1)^mf\left(\beta+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right),\\ z&=(-1)^\mu F\left(\beta+\frac{m}{2n+1}\omega+\frac{\mu}{2n+1}\varpi i\right), \end{aligned}\]
where the limits of \(m\) and \(\mu\) are \(-n\) and \(+n\). So by what we have just seen, and using the notation we have adopted, we have the following formulas:
\[\left\{\begin{aligned} \varphi(2n+1)\beta&=A\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^{m+\mu}\varphi\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ f(2n+1)\beta&=A'\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^mf\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ F(2n+1)\beta&=A''\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^\mu F\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right);\\ \varphi(2n+1)\beta&=B\Prod{m}{-n}{+n}\Prod{\mu}{-n}{+n}\varphi\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ f(2n+1)\beta&=B'\Prod{m}{-n}{+n}\Prod{\mu}{-n}{+n}f\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ F(2n+1)\beta&=B''\Prod{m}{-n}{+n}\Prod{\mu}{-n}{+n}F\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right). \end{aligned}\right.\tag{125}\]

To find the constants \(A\), \(A'\), \(A''\), \(B\), \(B'\), \(B''\), we must give \(\beta\) a particular value. Thus, setting \(\beta=\frac{\omega}{2}+\frac{\varpi}{2}i\) in the first three formulas after dividing both sides by \(\varphi\beta\), and noting that \(\varphi\left(\frac{\omega}{2}+\frac{\varpi}{2}i\right)=\frac{1}{0}\), we get
\[\left.\begin{aligned} A&=\frac{\varphi(2n+1)\beta}{\varphi\beta}\\ A'&=\frac{f(2n+1)\beta}{f\beta}\\ A''&=\frac{F(2n+1)\beta}{F\beta} \end{aligned}\right\}\quad\text{for}\quad \beta=\frac{\omega}{2}+\frac{\varpi}{2}i.\]
Let \(\beta=\frac{\omega}{2}+\frac{\varpi}{2}i+\alpha\). We have \NFolio{I}{318}\[\left.\begin{aligned} A&=\frac{\varphi\left((2n+1)\alpha+n\omega+n\varpi i+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{\varphi\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}\\ &=\frac{\varphi\left((2n+1)\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{\varphi\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}=\frac{\varphi\alpha}{\varphi(2n+1)\alpha},\\ A'&=\frac{f\left((2n+1)\alpha+n\omega+n\varpi i+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{f\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}\\ &=(-1)^n\frac{f\left((2n+1)\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{f\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}=(-1)^n\frac{f\left(\alpha+\frac{\omega}{2}\right)}{f\left((2n+1)\alpha+\frac{\omega}{2}\right)},\\ A''&=\frac{F\left((2n+1)\alpha+n\omega+n\varpi i+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{F\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}\\ &=(-1)^n\frac{F\left((2n+1)\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}{F\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}=(-1)^n\frac{F\left(\alpha+\frac{\varpi}{2}i\right)}{F\left((2n+1)\alpha+\frac{\varpi}{2}i\right)}. \end{aligned}\right\}\quad\text{for}\quad \alpha=0.\]

These expressions for \(A\), \(A'\), \(A''\) take the form \(\frac{0}{0}\) when we set \(\alpha=0\), so by the known rules we find
\[A=\frac{1}{2n+1},\quad A'=A''=\frac{(-1)^n}{2n+1}.\]
Accordingly, the first three formulas become
\[\left\{\begin{aligned} \varphi(2n+1)\beta&=\frac{1}{2n+1}\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^{m+\mu}\varphi\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ f(2n+1)\beta&=\frac{(-1)^n}{2n+1}\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^mf\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right),\\ F(2n+1)\beta&=\frac{(-1)^n}{2n+1}\Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}(-1)^\mu F\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right). \end{aligned}\right.\tag{126}\]

To find the values of the constants \(B\), \(B'\), \(B''\), I note that
\[\begin{aligned} \Prod{m}{-n}{+n}\Prod{\mu}{-n}{+n}\psi(m,\mu)&=\psi(0,0)\Prod{m}{1}{n}\psi(m,0)\psi(-m,0)\Prod{\mu}{1}{n}\psi(0,\mu)\psi(0,-\mu)\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\psi(m,\mu)\psi(-m,-\mu)\Prod{m}{1}{n}\Prod{\mu}{1}{n}\psi(m,-\mu)\psi(-m,\mu). \end{aligned}\tag{127}\]
\NFolio{I}{319}Applying this transformation to formulas (125), dividing the first by \(\varphi\beta\), the second by \(f\beta\) and the third by \(F\beta\), and then setting \(\beta=0\) in the first, \(\beta=\frac{\omega}{2}\) in the second and \(\beta=\frac{\varpi}{2}i\) in the third, we note that \(\frac{\varphi(2n+1)\beta}{\varphi\beta}=2n+1\) for \(\beta=0\), that \(\frac{f(2n+1)\beta}{f\beta}=(-1)^n(2n+1)\) for \(\beta=\frac{\omega}{2}\), and that \(\frac{F(2n+1)\beta}{F\beta}=(-1)^n(2n+1)\) for \(\beta=\frac{\varpi}{2}i\), and find
\[\left\{\begin{aligned} (2n+1)&=B\Prod{m}{1}{n}\varphi^2\left(\frac{m\omega}{2n+1}\right)\Prod{\mu}{1}{n}\varphi^2\left(\frac{\mu\varpi i}{2n+1}\right)\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\varphi^2\left(\frac{m\omega+\mu\varpi i}{2n+1}\right)\varphi^2\left(\frac{m\omega-\mu\varpi i}{2n+1}\right),\\ (-1)^n(2n+1)&=B'\Prod{m}{1}{n}f^2\left(\frac{\omega}{2}+\frac{m\omega}{2n+1}\right)\Prod{\mu}{1}{n}f^2\left(\frac{\omega}{2}+\frac{\mu\varpi i}{2n+1}\right)\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}f^2\left(\frac{\omega}{2}+\frac{m\omega+\mu\varpi i}{2n+1}\right)f^2\left(\frac{\omega}{2}+\frac{m\omega-\mu\varpi i}{2n+1}\right),\\ (-1)^n(2n+1)&=B''\Prod{m}{1}{n}F^2\left(\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)\Prod{\mu}{1}{n}F^2\left(\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}F^2\left(\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)F^2\left(\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right). \end{aligned}\right.\tag{128}\]
Finding the values of \(B\), \(B'\), \(B''\) from these equations and then substituting them in the transformed formulas gives \NFolio{I}{320}\[\left\{\begin{aligned} &\varphi(2n+1)\beta=\\ &\quad(2n+1)\varphi\beta\Prod{m}{1}{n}\frac{\varphi\left(\beta+\frac{m\omega}{2n+1}\right)\varphi\left(\beta-\frac{m\omega}{2n+1}\right)}{\varphi^2\left(\frac{m\omega}{2n+1}\right)}\Prod{\mu}{1}{n}\frac{\varphi\left(\beta+\frac{\mu\varpi i}{2n+1}\right)\varphi\left(\beta-\frac{\mu\varpi i}{2n+1}\right)}{\varphi^2\left(\frac{\mu\varpi i}{2n+1}\right)}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{\varphi\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right)\varphi\left(\beta-\frac{m\omega+\mu\varpi i}{2n+1}\right)}{\varphi^2\left(\frac{m\omega+\mu\varpi i}{2n+1}\right)}\frac{\varphi\left(\beta+\frac{m\omega-\mu\varpi i}{2n+1}\right)\varphi\left(\beta-\frac{m\omega-\mu\varpi i}{2n+1}\right)}{\varphi^2\left(\frac{m\omega-\mu\varpi i}{2n+1}\right)},\\ &f(2n+1)\beta=\\ &\quad(-1)^n(2n+1)f\beta\Prod{m}{1}{n}\frac{f\left(\beta+\frac{m\omega}{2n+1}\right)f\left(\beta-\frac{m\omega}{2n+1}\right)}{f^2\left(\frac{\omega}{2}+\frac{m\omega}{2n+1}\right)}\Prod{\mu}{1}{n}\frac{f\left(\beta+\frac{\mu\varpi i}{2n+1}\right)f\left(\beta-\frac{\mu\varpi i}{2n+1}\right)}{f^2\left(\frac{\omega}{2}+\frac{\mu\varpi i}{2n+1}\right)}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{f\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right)f\left(\beta-\frac{m\omega+\mu\varpi i}{2n+1}\right)}{f^2\left(\frac{\omega}{2}+\frac{m\omega+\mu\varpi i}{2n+1}\right)}\frac{f\left(\beta+\frac{m\omega-\mu\varpi i}{2n+1}\right)f\left(\beta-\frac{m\omega-\mu\varpi i}{2n+1}\right)}{f^2\left(\frac{\omega}{2}+\frac{m\omega-\mu\varpi i}{2n+1}\right)},\\ &F(2n+1)\beta=\\ &\quad(-1)^n(2n+1)F\beta\Prod{m}{1}{n}\frac{F\left(\beta+\frac{m\omega}{2n+1}\right)F\left(\beta-\frac{m\omega}{2n+1}\right)}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}\Prod{\mu}{1}{n}\frac{F\left(\beta+\frac{\mu\varpi i}{2n+1}\right)F\left(\beta-\frac{\mu\varpi i}{2n+1}\right)}{F^2\left(\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{F\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right)F\left(\beta-\frac{m\omega+\mu\varpi i}{2n+1}\right)}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}\frac{F\left(\beta+\frac{m\omega-\mu\varpi i}{2n+1}\right)F\left(\beta-\frac{m\omega-\mu\varpi i}{2n+1}\right)}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}. \end{aligned}\right.\tag{129}\]

We can give these expressions simpler forms by using the following formulas:
\[\begin{gathered} \frac{\varphi(\beta+\alpha)\varphi(\beta-\alpha)}{\varphi^2\alpha}=-\frac{1-\frac{\varphi^2\beta}{\varphi^2\alpha}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}},\\ \frac{f(\beta+\alpha)f(\beta-\alpha)}{f^2\left(\frac{\omega}{2}+\alpha\right)}=-\frac{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\alpha\right)}}{1-\frac{f^2\beta}{f^2\left(\alpha+\frac{\omega}{2}+\frac{\varpi}{2}i\right)}},\\ \frac{F(\beta+\alpha)F(\beta-\alpha)}{F^2\left(\frac{\varpi}{2}i+\alpha\right)}=-\frac{1-\frac{F^2\beta}{F^2\left(\frac{\varpi}{2}i+\alpha\right)}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\alpha\right)}}, \end{gathered}\]
\NFolio{I}{321}which are easily verified by means of formulas (13), (16), (18).

By these formulas it is clear that we can put equations (129) in the form
\[\left\{\begin{aligned} &\varphi(2n+1)\beta=\\ &\quad(2n+1)\varphi\beta\Prod{m}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{m\omega}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{m\omega+\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{m\omega-\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}},\\ &f(2n+1)\beta=\\ &\quad(-1)^n(2n+1)f\beta\Prod{m}{1}{n}\frac{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{m\omega}{2n+1}\right)}}{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}\Prod{\mu}{1}{n}\frac{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{\mu\varpi i}{2n+1}\right)}}{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}\frac{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}{1-\frac{f^2\beta}{f^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}},\\ &F(2n+1)\beta=\\ &\quad(-1)^n(2n+1)F\beta\Prod{m}{1}{n}\frac{1-\frac{F^2\beta}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}\Prod{\mu}{1}{n}\frac{1-\frac{F^2\beta}{F^2\left(\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{F^2\beta}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}\frac{1-\frac{F^2\beta}{F^2\left(\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}. \end{aligned}\right.\tag{130}\]

\NFolio{I}{322}These formulas, as we see, give the values of \(\varphi(2n+1)\beta\), \(f(2n+1)\beta\) and \(F(2n+1)\beta\) as rational functions of \(\varphi\beta\), \(f\beta\) and \(F\beta\), respectively, in the form of products.

We will also give the values of \(f(2n+1)\beta\), \(F(2n+1)\beta\) in another form, which will be useful later.

We have \(f^2\beta=1-c^2\varphi^2\beta\), so
\[1-\frac{f^2\beta}{f^2\alpha}=\frac{c^2(\varphi^2\beta-\varphi^2\alpha)}{f^2\alpha}\]
and
\[1-\frac{f^2\beta}{f^2\left(\frac{\varpi}{2}i+\alpha\right)}=\frac{c^2\left[\varphi^2\beta-\varphi^2\left(\frac{\varpi}{2}i+\alpha\right)\right]}{f^2\left(\frac{\varpi}{2}i+\alpha\right)}.\]
Now by equation (18) we have
\[f^2\left(\frac{\varpi}{2}i+\alpha\right)=\frac{e^2+c^2}{e^2}\cdot\frac{1}{f^2\alpha},\]
so
\[\frac{1-\frac{f^2\beta}{f^2\alpha}}{1-\frac{f^2\beta}{f^2\left(\frac{\varpi}{2}i+\alpha\right)}}=\frac{1}{f^4\alpha}\frac{e^2+c^2}{e^2}\cdot\frac{\varphi^2\alpha}{\varphi^2\left(\frac{\varpi}{2}i+\alpha\right)}\frac{1-\frac{\varphi^2\beta}{\varphi^2\alpha}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\varpi}{2}i+\alpha\right)}}.\]
In the same way we find
\[\frac{1-\frac{F^2\beta}{F^2\alpha}}{1-\frac{F^2\beta}{F^2\left(\frac{\omega}{2}+\alpha\right)}}=\frac{1}{F^4\alpha}\frac{e^2+c^2}{c^2}\cdot\frac{\varphi^2\alpha}{\varphi^2\left(\frac{\omega}{2}+\alpha\right)}\frac{1-\frac{\varphi^2\beta}{\varphi^2\alpha}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\alpha\right)}}.\]

By these formulas, and by setting \(\beta=0\) to find the constant factor, we can clearly write the expressions for \(f(2n+1)\beta\), \(F(2n+1)\beta\) as follows: \NFolio{I}{323}\[\left\{\begin{aligned} &f(2n+1)\beta=f\beta\Prod{m}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{m\omega}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}},\\ &F(2n+1)\beta=F\beta\Prod{m}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega}{2n+1}\right)}}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{\mu\varpi i}{2n+1}\right)}}\\ &\quad\times\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega+\mu\varpi i}{2n+1}\right)}}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}{1-\frac{\varphi^2\beta}{\varphi^2\left(\frac{\omega}{2}+\frac{\varpi}{2}i+\frac{m\omega-\mu\varpi i}{2n+1}\right)}}. \end{aligned}\right.\tag{130'}\]

In this section we have considered the functions \(\varphi(n\beta)\), \(f(n\beta)\), \(F(n\beta)\) only for odd values of \(n\). We could find analogous expressions for these functions for even values of \(n\); but as this presents no difficulty, and besides, the formulas we have reached are the ones that will be most useful to us later, I will not go into it.

\Head{\SecMark{I-16-s177}{§ VII. Expansion of the functions φα, fα, Fα in infinite series and products.}§ VII.}
\Head{\emph{Expansion of the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) in infinite series and products.}}
\Head{24.}
By setting \(\beta=\frac{\alpha}{2n+1}\) in the formulas of the preceding section, we get expressions for the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) that, because of the indeterminate number \(n\), can be varied in infinitely many ways.

\NFolio{I}{324}Of all the formulas we get in this way, the most remarkable are those that result from taking \(n\) infinite. The functions \(\varphi\), \(f\), \(F\) then disappear from the values of \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), and we get algebraic expressions for these functions, but made up of infinitely many terms. To find these expressions, we must set \(\beta=\frac{\alpha}{2n+1}\) in formulas (126), (130), and then find the limit of the right-hand side of these equations as \(n\) keeps increasing. For brevity, let \(v\) be a quantity whose limit is zero as \(n\) keeps increasing. With this settled, consider the three formulas (126) in turn.

Setting \(\beta=\frac{\alpha}{2n+1}\) in the first of formulas (126) and noting that
\[\begin{aligned} \Sum{m}{-n}{+n}\Sum{\mu}{-n}{+n}\theta(m,\mu)=\theta(0,0)&+\Sum{m}{1}{n}[\theta(m,0)+\theta(-m,0)]+\Sum{\mu}{1}{n}[\theta(0,\mu)+\theta(0,-\mu)]\\ &+\Sum{m}{1}{n}\Sum{\mu}{1}{n}[\theta(m,\mu)+\theta(-m,-\mu)+\theta(m,-\mu)+\theta(-m,\mu)], \end{aligned}\tag{131}\]
we can clearly put the formula in question in the form
\[\begin{aligned} \varphi\alpha={}&\frac{1}{2n+1}\cdot\varphi\left(\frac{\alpha}{2n+1}\right)+\frac{1}{2n+1}\Sum{m}{1}{n}(-1)^m\left[\varphi\left(\frac{\alpha+m\omega}{2n+1}\right)+\varphi\left(\frac{\alpha-m\omega}{2n+1}\right)\right]\\ &+\frac{1}{2n+1}\Sum{\mu}{1}{n}(-1)^\mu\left[\varphi\left(\frac{\alpha+\mu\varpi i}{2n+1}\right)+\varphi\left(\frac{\alpha-\mu\varpi i}{2n+1}\right)\right]\\ &-\frac{i}{ec}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^{m+\mu}\psi(n-m,n-\mu)\\ &+\frac{i}{ec}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^{m+\mu}\psi_1(n-m,n-\mu), \end{aligned}\tag{132}\]
where for brevity we have set
\[\left\{\begin{aligned} \psi(m,\mu)&=\frac{1}{2n+1}\cdot\left\{\frac{1}{\varphi\left(\frac{\alpha+(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\right)}+\frac{1}{\varphi\left(\frac{\alpha-(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i}{2n+1}\right)}\right\},\\ \psi_1(m,\mu)&=\frac{1}{2n+1}\cdot\left\{\frac{1}{\varphi\left(\frac{\alpha+(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i}{2n+1}\right)}+\frac{1}{\varphi\left(\frac{\alpha-(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\right)}\right\}. \end{aligned}\right.\tag{133}\]

Now, noting that
\[\varphi\left(\frac{\alpha+m\omega}{2n+1}\right)+\varphi\left(\frac{\alpha-m\omega}{2n+1}\right)=\frac{2\varphi\left(\frac{\alpha}{2n+1}\right).f\left(\frac{m\omega}{2n+1}\right).F\left(\frac{m\omega}{2n+1}\right)}{1+e^2c^2.\varphi^2\left(\frac{m\omega}{2n+1}\right).\varphi^2\left(\frac{\alpha}{2n+1}\right)}=\frac{A_m}{2n+1},\]
\NFolio{I}{325}\[\varphi\left(\frac{\alpha+\mu\varpi i}{2n+1}\right)+\varphi\left(\frac{\alpha-\mu\varpi i}{2n+1}\right)=\frac{2\varphi\left(\frac{\alpha}{2n+1}\right).f\left(\frac{\mu\varpi i}{2n+1}\right).F\left(\frac{\mu\varpi i}{2n+1}\right)}{1+e^2c^2.\varphi^2\left(\frac{\mu\varpi i}{2n+1}\right).\varphi^2\left(\frac{\alpha}{2n+1}\right)}=\frac{B_\mu}{2n+1},\]
where \(A_m\) and \(B_\mu\) are finite quantities, we see that the right-hand side of equation (132), up to the term with the sign \(-\), takes the form
\[\frac{1}{2n+1}\varphi\frac{\alpha}{2n+1}+\frac{1}{(2n+1)^2}\Sum{m}{1}{n}(-1)^m(A_m+B_m).\]
Now the limit of this quantity is obviously zero, so, taking the limit in formula (132), we have
\[\begin{aligned} \varphi\alpha=&-\frac{i}{ec}\operatorname{lim.}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^{m+\mu}\psi(n-m,n-\mu)\\ &+\frac{i}{ec}\operatorname{lim.}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^{m+\mu}\psi_1(n-m,n-\mu), \end{aligned}\]
or
\[\begin{aligned} \varphi\alpha=&-\frac{i}{ec}\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi(m,\mu)\\ &+\frac{i}{ec}\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi_1(m,\mu). \end{aligned}\tag{134}\]

It is enough to know one of these limits, for we get the other just by changing the sign of \(i\). Let us find the limit of
\[\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi(m,\mu).\]
To do this, we must try to put the preceding quantity in the form
\[P+v,\]
where \(P\) is independent of \(n\) and \(v\) is a quantity with limit zero; for then \(P\) is precisely the limit in question.

\Head{25.}
Consider first the expression
\[\Sum{\mu}{0}{n-1}(-1)^\mu\psi(m,\mu).\]

Let
\[\theta(m,\mu)=\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i]^2}\tag{135}\]
\NFolio{I}{326}and set
\[\psi(m,\mu)-\theta(m,\mu)=\frac{2\alpha}{(2n+1)^2}R_\mu.\tag{136}\]
We have
\[\Sum{\mu}{0}{n-1}(-1)^\mu\psi(m,\mu)-\Sum{\mu}{0}{n-1}(-1)^\mu\theta(m,\mu)=2\alpha\Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}.\tag{137}\]

With this settled, I say that the right-hand side of this equation is a quantity of the form \(\frac{v}{2n+1}\).

By formulas (12), (13) we have
\[\frac{1}{\varphi(\beta+\varepsilon)}+\frac{1}{\varphi(\beta-\varepsilon)}=\frac{\varphi(\beta+\varepsilon)+\varphi(\beta-\varepsilon)}{\varphi(\beta+\varepsilon).\varphi(\beta-\varepsilon)}=\frac{2\varphi\beta.f\varepsilon.F\varepsilon}{\varphi^2\beta-\varphi^2\varepsilon},\]
so, setting \(\beta=\frac{\alpha}{2n+1}\) and \(\varepsilon=\frac{(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}=\frac{\varepsilon_\mu}{2n+1}\) and \(f\varepsilon.F\varepsilon=\theta\varepsilon\), we have
\[\psi(m,\mu)=\frac{1}{2n+1}\cdot\frac{2\varphi\left(\frac{\alpha}{2n+1}\right).\theta\left(\frac{\varepsilon_\mu}{2n+1}\right)}{\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}.\]
Now we have
\[\varphi\left(\frac{\alpha}{2n+1}\right)=\frac{\alpha}{2n+1}+\frac{A\alpha^3}{(2n+1)^3},\]
so
\[\psi(m,\mu)=\frac{\theta\left(\frac{\varepsilon_\mu}{2n+1}\right)}{\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}\left(\frac{2\alpha}{(2n+1)^2}+\frac{2A\alpha^3}{(2n+1)^4}\right),\]
and consequently
\[\begin{aligned} \psi(m,\mu)-\theta(m,\mu)=\frac{2\alpha}{(2n+1)^2}&\left\{\frac{\theta\left(\frac{\varepsilon_\mu}{2n+1}\right)}{\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}-\frac{1}{\left(\frac{\alpha}{2n+1}\right)^2-\left(\frac{\varepsilon_\mu}{2n+1}\right)^2}\right\}\\ &+\frac{2A\alpha^3}{(2n+1)^4}\cdot\frac{\theta\left(\frac{\varepsilon_\mu}{2n+1}\right)}{\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}. \end{aligned}\]
So the value of \(R_\mu\) becomes
\[R_\mu=\frac{\theta\left(\frac{\varepsilon_\mu}{2n+1}\right)}{\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}\left(1+\frac{A\alpha^2}{(2n+1)^2}\right)-\frac{1}{\left(\frac{\alpha}{2n+1}\right)^2-\left(\frac{\varepsilon_\mu}{2n+1}\right)^2}.\tag{138}\]

\NFolio{I}{327}With this settled, there are two cases to consider, according as \(\frac{\varepsilon_\mu}{2n+1}\) has limit zero or not.

\emph{a}) If \(\frac{\varepsilon_\mu}{2n+1}\) has limit zero, we have
\[\begin{gathered} \varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)=\frac{\varepsilon_\mu^2}{(2n+1)^2}+\frac{B_\mu\varepsilon_\mu^4}{(2n+1)^4},\\ \theta\left(\frac{\varepsilon_\mu}{2n+1}\right)=\sqrt{1-c^2\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}\sqrt{1+e^2\varphi^2\left(\frac{\varepsilon_\mu}{2n+1}\right)}=1+\frac{C_\mu\varepsilon_\mu^2}{(2n+1)^2},\\ \varphi^2\left(\frac{\alpha}{2n+1}\right)=\frac{\alpha^2}{(2n+1)^2}+\frac{D\alpha^4}{(2n+1)^4}, \end{gathered}\]
where \(B_\mu\), \(C_\mu\), \(D\) have finite limits. So, substituting, we get
\[\begin{aligned} R_\mu=A\alpha^2.&\frac{\frac{1}{\varepsilon_\mu^2}+\frac{C_\mu}{(2n+1)^2}}{\frac{\alpha^2}{\varepsilon_\mu^2}-1+\frac{D\alpha^4}{(2n+1)^2.\varepsilon_\mu^2}-B_\mu\frac{\varepsilon_\mu^2}{(2n+1)^2}}\\ &+\frac{C_\mu\frac{\alpha^2}{\varepsilon_\mu^2}-\frac{D\alpha^4}{\varepsilon_\mu^4}-C_\mu+B_\mu}{\left(1-\frac{\alpha^2}{\varepsilon_\mu^2}\right)^2-\left(1-\frac{\alpha^2}{\varepsilon_\mu^2}\right)\left(\frac{D\alpha^4}{(2n+1)^2\varepsilon_\mu^2}-B_\mu\frac{\varepsilon_\mu^2}{(2n+1)^2}\right)}. \end{aligned}\tag{139}\]
Now, whether \(\varepsilon_\mu\) is finite or infinite, this quantity clearly always converges to a finite quantity as \(n\) keeps increasing. So we have
\[R_\mu=r_\mu+v_\mu,\tag{140}\]
where \(r_\mu\) is a finite quantity independent of \(n\).

\emph{b}) If \(\frac{\varepsilon_\mu}{2n+1}\) has a finite quantity for its limit, then, calling this limit \(\delta_\mu\), we clearly have
\[R_\mu=-\frac{\theta(\delta_\mu)}{\varphi^2(\delta_\mu)}+\frac{1}{\delta_\mu^2}+v_\mu'.\tag{141}\]
With this settled, consider the expression \(\Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}\). We have
\[\begin{aligned} &\Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{1}{(2n+1)^2}\cdot[R_0-R_1+R_2-R_3+\cdots\\ &+(-1)^{\nu-1}R_{\nu-1}+(-1)^\nu(R_\nu-R_{\nu+1}+R_{\nu+2}-R_{\nu+3}+\cdots+(-1)^{n-\nu-1}R_{n-1})]. \end{aligned}\tag{142}\]
\NFolio{I}{328}First suppose that \(\frac{\varepsilon_\mu}{2n+1}\) tends to a finite quantity, whatever the value of \(\mu\). Then, noting that
\[\delta_{\mu+1}=\delta_\mu,\]
we have
\[R_\mu-R_{\mu+1}=v_\mu'-v'_{\mu+1},\]
so
\[\begin{aligned} \Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{1}{(2n+1)^2}(&v_0'-v_1'+v_2'-v_3'+\cdots\\ &+v'_{k-2}-v'_{k-1})+\frac{B}{(2n+1)^2}, \end{aligned}\]
where \(k=n\) or \(n-1\) according as \(n\) is even or odd. The quantity \(B\) always has a finite limit, since \(B=0\) if \(n\) is even and \(B=R_{n-1}\) if \(n\) is odd.

Now we know that a sum such as
\[v_0'-v_1'+v_2'-\cdots+v'_{k-2}-v'_{k-1}\]
can be put in the form \(kv\), with \(v\) tending to zero. So, substituting, we get
\[\sum\limits_0^{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{kv+B}{(2n+1)^2}.\]
Now, since \(k\) is equal to \(n\) or \(n-1\) and \(B\) is finite, the limit of \(\frac{kv+B}{2n+1}\) is zero, so
\[\sum\limits_0^{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{v}{2n+1}.\tag{143}\]

Suppose now that \(\frac{m}{2n+1}\) has limit zero. Then \(\frac{\varepsilon_\mu}{2n+1}\) also has limit zero, unless at the same time \(\frac{\mu}{2n+1}\) tends to a finite quantity. Let \(\nu\) in this case be the integer immediately below \(\sqrt{n}\), and consider the sum
\[R_0-R_1+R_2-R_3+\cdots+(-1)^{\nu-1}R_{\nu-1}.\]
If \(\mu\) is one of the numbers \(0\), \(1\), \(\ldots\nu\), it is clear that \(\frac{\varepsilon_\mu}{(2n+1)}=\frac{(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\) has limit zero. So, by what we have seen, \(R_\mu\) is a finite quantity, and consequently
\[R_0-R_1+R_2-\cdots+(-1)^{\nu-1}R_{\nu-1}=\nu.R,\]
\NFolio{I}{329}where \(R\) is also a finite quantity.

Consider now the sum
\[(-1)^\nu(R_\nu-R_{\nu+1}+R_{\nu+2}-\cdots+(-1)^{n-\nu-1}.R_{n-1}).\]
If \(\frac{\varepsilon_\mu}{2n+1}\) tends to a quantity other than zero, we have, as we saw,
\[R_\mu-R_{\mu+1}=v_\mu'-v'_{\mu+1}.\]
If, on the contrary, \(\frac{\varepsilon_\mu}{2n+1}\) has limit zero, we have
\[R_\mu=r_\mu+v_\mu'.\]
Now if at the same time \(\mu>\sqrt{n}\), it is clear from the value of \(R_\mu\) that
\[r_\mu=B_\mu-C_\mu.\]
Now \(B_\mu\) and \(C_\mu\) clearly both tend to quantities independent of \(\mu\), so, calling these limits \(B\) and \(C\), we have
\[R_\mu=B-C+v_\mu,\]
and hence, in this case too,
\[R_\mu-R_{\mu+1}=v_\mu-v_{\mu+1}.\]
So, just as in the case where \(\frac{\varepsilon_\mu}{2n+1}\) has a nonzero limit for all values of \(\mu\), we can prove that
\[\frac{(-1)^\nu}{(2n+1)^2}(R_\nu-R_{\nu+1}+\cdots+(-1)^{n-\nu-1}R_{n-1})=\frac{v}{(2n+1)}.\]
Now, combining the equations above, we get
\[\Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{1}{(2n+1)^2}\cdot\nu R+\frac{v}{2n+1}.\]
But \(\frac{\nu}{2n+1}\) has limit zero, so
\[\Sum{\mu}{0}{n-1}(-1)^\mu\frac{R_\mu}{(2n+1)^2}=\frac{v}{2n+1}.\]
Thus this formula always holds, and consequently formula (137) becomes
\[\Sum{\mu}{0}{n-1}(-1)^\mu\psi(m,\mu)-\Sum{\mu}{0}{n-1}(-1)^\mu\theta(m,\mu)=\frac{v}{2n+1}.\tag{144}\]

\NFolio{I}{330}With this settled, we must put \(\Sum{\mu}{0}{n-1}(-1)^\mu\theta(m,\mu)\) in the form \(P+\frac{v}{2n+1}\). Now this can be done as follows. We have
\[\left\{\begin{aligned} &\Sum{\mu}{0}{n-1}(-1)^\mu\theta(m,\mu)=\Sum{\mu}{0}{\infty}(-1)^\mu\theta(m,\mu)-\Sum{\mu}{n}{\infty}(-1)^\mu\theta(m,\mu),\\ &\Sum{\mu}{n}{\infty}(-1)^\mu\theta(m,\mu)=(-1)^n[\theta(m,n)-\theta(m,n+1)+\theta(m,n+2)-\cdots]. \end{aligned}\right.\tag{145}\]
Now by a known formula we have
\[\begin{aligned} &\theta(m,n)-\theta(m,n+1)+\theta(m,n+2)-\cdots\\ &\quad=\frac{1}{2}\theta(m,n)+A\frac{d\theta(m,n)}{dn}+B\frac{d^3\theta(m,n)}{dn^3}+\cdots, \end{aligned}\]
where \(A\), \(B\ldots\) are numbers. But
\[\theta(m,n)=\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]^2},\]
so, substituting, we get
\[\begin{aligned} &\theta(m,n)-\theta(m,n+1)+\cdots\\ &\quad=\frac{\alpha}{\alpha^2-[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]^2}+\frac{4A\alpha\varpi i[(m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i]}{[\alpha^2-((m+\frac{1}{2})\omega+(n+\frac{1}{2})\varpi i)^2]^2}+\cdots.\end{aligned}\]
It follows that
\[\theta(m,n)-\theta(m,n+1)+\cdots=\frac{\alpha}{\varpi^2n^2}+\frac{v}{n^2}=\frac{v}{2n+1}.\]
So by equations (145),
\[\Sum{\mu}{0}{n-1}(-1)^\mu\theta(m,\mu)=\Sum{\mu}{0}{\infty}(-1)^\mu.\theta(m,\mu)+\frac{v}{2n+1},\]
and consequently
\[\Sum{\mu}{0}{n-1}(-1)^\mu\psi(m,\mu)=\Sum{\mu}{0}{\infty}(-1)^\mu.\theta(m,\mu)+\frac{v}{2n+1}.\tag{146}\]

\Head{26.}
Having transformed the quantity \(\Sum{\mu}{0}{n-1}(-1)^\mu.\psi(m,\mu)\) in this way, we get from equation (146) \NFolio{I}{331}\[\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi(m,\mu)=\sum\limits_0^{n-1}(-1)^m.\varrho_m+\sum\limits_0^{n-1}\frac{v_m}{2n+1},\tag{147}\]
on setting
\[\varrho_m=\Sum{\mu}{0}{\infty}(-1)^\mu.\theta(m,\mu).\tag{148}\]
Now
\[\sum\limits_0^{n-1}\frac{v_m}{2n+1}=\frac{v_0+v_1+v_2+\cdots+v_{n-1}}{2n+1}=\frac{nv}{2n+1}=\frac{v}{2},\]
with \(v\) tending to zero. So equation (147), on letting \(n\) go to infinity, gives
\[\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi(m,\mu)=\sum\limits_0^{\infty}(-1)^m.\varrho_m.\tag{149}\]
Likewise, if for brevity we set
\[\left\{\begin{aligned} &\theta_1(m,\mu)=\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i]^2},\\ &\varrho_m'=\Sum{\mu}{0}{\infty}(-1)^\mu\theta_1(m,\mu), \end{aligned}\right.\tag{150}\]
we have
\[\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi_1(m,\mu)=\sum\limits_0^{\infty}(-1)^m\varrho_m'.\tag{151}\]
Having found the two quantities that make up the expression for \(\varphi\alpha\), we get by substitution
\[\varphi\alpha=-\frac{i}{ec}\sum\limits_0^{\infty}(-1)^m\varrho_m+\frac{i}{ec}\sum\limits_0^{\infty}(-1)^m\varrho_m'=\frac{i}{ec}\cdot\sum\limits_0^{\infty}(-1)^m(\varrho_m'-\varrho_m),\]
or, restoring the values of \(\varrho_m'\) and \(\varrho_m\),
\[\begin{aligned} &\varphi\alpha=\\ &\frac{i}{ec}\Sum{m}{0}{\infty}(-1)^m\left[\Sum{\mu}{0}{\infty}(-1)^\mu\left(\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i]^2}-\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i]^2}\right)\right]. \end{aligned}\tag{152}\]
Now
\[\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega\pm(\mu+\frac{1}{2})\varpi i]^2}=\frac{1}{\alpha-(m+\frac{1}{2})\omega\mp(\mu+\frac{1}{2})\varpi i}+\frac{1}{\alpha+(m+\frac{1}{2})\omega\pm(\mu+\frac{1}{2})\varpi i},\]
so
\[\begin{aligned} &\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i]^2}-\frac{2\alpha}{\alpha^2-[(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i]^2}\\ &\quad=\frac{(2\mu+1)\varpi i}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{(2\mu+1)\varpi i}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}. \end{aligned}\]
\NFolio{I}{332}So the expression for \(\varphi\alpha\) takes the real form
\[\begin{aligned} &\varphi\alpha=\\ &\frac{1}{ec}\cdot\Sum{m}{0}{\infty}(-1)^m\Sum{\mu}{0}{\infty}(-1)^\mu\left(\frac{(2\mu+1)\varpi}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{(2\mu+1)\varpi}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}\right), \end{aligned}\tag{153}\]
that is,
\[\begin{aligned} \varphi\alpha=&\frac{\varpi}{ec}(\delta_0-\delta_1+\delta_2-\delta_3+\cdots+(-1)^m\delta_m\ldots)\\ &-\frac{\varpi}{ec}(\delta_0'-\delta_1'+\delta_2'-\delta_3'+\cdots+(-1)^m\delta_m'\ldots), \end{aligned}\tag{154}\]
where
\[\left\{\begin{aligned} \delta_m&=\frac{1}{[\alpha-(m+\frac{1}{2})\omega]^2+\frac{\varpi^2}{4}}-\frac{3}{[\alpha-(m+\frac{1}{2})\omega]^2+\frac{9\varpi^2}{4}}+\frac{5}{[\alpha-(m+\frac{1}{2})\omega]^2+\frac{25\varpi^2}{4}}-\cdots,\\ \delta_m'&=\frac{1}{[\alpha+(m+\frac{1}{2})\omega]^2+\frac{\varpi^2}{4}}-\frac{3}{[\alpha+(m+\frac{1}{2})\omega]^2+\frac{9\varpi^2}{4}}+\frac{5}{[\alpha+(m+\frac{1}{2})\omega]^2+\frac{25\varpi^2}{4}}-\cdots. \end{aligned}\right.\tag{155}\]

If, in finding the limit of the function \(\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^{m+\mu}\psi(m,\mu)\), we begin with the limit of \(\sum\limits_0^{n-1}(-1)^m\psi(m,\mu)\), and not, as we did above, with the limit of \(\sum\limits_0^{n-1}(-1)^\mu\psi(m,\mu)\), we get, in place of formula (153), the following:
\[\begin{aligned} &\varphi\alpha=\\ &\frac{1}{ec}\cdot\Sum{\mu}{0}{\infty}(-1)^\mu\Sum{m}{0}{\infty}(-1)^m\left(\frac{(2\mu+1)\varpi}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{(2\mu+1)\varpi}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}\right), \end{aligned}\tag{156}\]
that is,
\[\begin{aligned} \varphi\alpha=&\frac{\varpi}{ec}(\varepsilon_0-3\varepsilon_1+5\varepsilon_2-7\varepsilon_3+\cdots+(-1)^\mu(2\mu+1)\varepsilon_\mu+\ldots)\\ &-\frac{\varpi}{ec}(\varepsilon_0'-3\varepsilon_1'+5\varepsilon_2'-7\varepsilon_3'+\cdots+(-1)^\mu(2\mu+1)\varepsilon_\mu'+\ldots), \end{aligned}\tag{157}\]
where
\[\left\{\begin{aligned} \varepsilon_\mu&=\frac{1}{\left(\alpha-\frac{\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{1}{\left(\alpha-\frac{3\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}+\frac{1}{\left(\alpha-\frac{5\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}-\cdots,\\ \varepsilon_\mu'&=\frac{1}{\left(\alpha+\frac{\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{1}{\left(\alpha+\frac{3\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}+\frac{1}{\left(\alpha+\frac{5\omega}{2}\right)^2+(\mu+\frac{1}{2})^2\varpi^2}-\cdots. \end{aligned}\right.\tag{158}\]

\NFolio{I}{333}\Head{27.}
Let us now find the expression for \(f\alpha\) by means of the second of formulas (126). By equation (131) the right-hand side takes the following form:
\[\begin{aligned} \frac{(-1)^n}{2n+1}f\beta&+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega}{2n+1}\right)+f\left(\beta-\frac{m\omega}{2n+1}\right)\right]\\ &+\frac{(-1)^n}{2n+1}\Sum{\mu}{1}{n}\left[f\left(\beta+\frac{\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{\mu\varpi i}{2n+1}\right)\right]\\ &+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{m\omega+\mu\varpi i}{2n+1}\right)\right]\\ &+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega-\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{m\omega-\mu\varpi i}{2n+1}\right)\right]. \end{aligned}\]
Setting \(\beta=\frac{\alpha}{2n+1}\) in it and noting that the limit of the quantities in the first two lines is then zero, we have
\[\begin{aligned} f\alpha=&\operatorname{lim.}(-1)^n\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m.\psi(n-m,n-\mu)\\ &+\operatorname{lim.}(-1)^n\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m.\psi_1(n-m,n-\mu), \end{aligned}\tag{159}\]
where for brevity we have set
\[\begin{aligned} \psi(n-m,n-\mu)&=\frac{1}{2n+1}\left[f\left(\frac{\alpha+m\omega+\mu\varpi i}{2n+1}\right)+f\left(\frac{\alpha-m\omega-\mu\varpi i}{2n+1}\right)\right],\\ \psi_1(n-m,n-\mu)&=\frac{1}{2n+1}\left[f\left(\frac{\alpha+m\omega-\mu\varpi i}{2n+1}\right)+f\left(\frac{\alpha-m\omega+\mu\varpi i}{2n+1}\right)\right]. \end{aligned}\]
Now we have
\[f(\beta+\varepsilon)+f(\beta-\varepsilon)=\frac{2f\beta.f\varepsilon}{1+e^2c^2\varphi^2\varepsilon.\varphi^2\beta}=\frac{f\varepsilon}{e^2c^2\varphi^2\varepsilon}\cdot\frac{2f\beta}{\varphi^2\beta+\frac{1}{e^2c^2\varphi^2\varepsilon}}.\]
Let
\[\varepsilon=\frac{m\omega+\mu\varpi i}{2n+1}.\]
We have
\[\frac{1}{\varphi\varepsilon}=-iec.\varphi\left(\frac{\omega}{2}+\frac{\varpi}{2}i-\varepsilon\right)=-iec.\varphi\left(\frac{(n-m+\frac{1}{2})\omega+(n-\mu+\frac{1}{2})\varpi i}{2n+1}\right),\]
\NFolio{I}{334}\[\begin{aligned} \frac{f\varepsilon}{\varphi\varepsilon}=-\frac{i\sqrt{e^2+c^2}}{F\left(\varepsilon-\frac{\varpi}{2}i\right)}&=-i\sqrt{e^2+c^2}\cdot\frac{c}{\sqrt{e^2+c^2}}\cdot F\left(\varepsilon-\frac{\omega}{2}-\frac{\varpi}{2}i\right)\\ &=-ci.F\left(\frac{(n-m+\frac{1}{2})\omega+(n-\mu+\frac{1}{2})\varpi i}{2n+1}\right). \end{aligned}\]
So, substituting and putting \(m\) and \(\mu\) in place of \(n-m\) and \(n-\mu\), respectively, we get
\[\psi(m,\mu)=-\frac{1}{e}\cdot\frac{2\varphi\left(\frac{(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\right).F\left(\frac{(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\right).f\left(\frac{\alpha}{2n+1}\right)}{(2n+1)\left[\varphi^2\left(\frac{\alpha}{2n+1}\right)-\varphi^2\left(\frac{(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i}{2n+1}\right)\right]}.\]
We get the value of \(\psi_1(m,\mu)\) just by changing the sign of \(i\). Now setting
\[\theta(m,\mu)=-\frac{(2m+1)\omega+(2\mu+1)\varpi i}{\alpha^2-[(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i]^2}\]
and
\[\theta_1(m,\mu)=-\frac{(2m+1)\omega-(2\mu+1)\varpi i}{\alpha^2-[(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i]^2},\]
and then finding the limit of the function
\[\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^m.\psi(m,\mu)\]
in the same way as before, we find
\[\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^m.\psi(m,\mu)=\frac{1}{e}\cdot\Sum{\mu}{0}{\infty}\left(\Sum{m}{0}{\infty}(-1)^m.\theta(m,\mu)\right)\]
and
\[\operatorname{lim.}\Sum{m}{0}{n-1}\Sum{\mu}{0}{n-1}(-1)^m.\psi_1(m,\mu)=\frac{1}{e}\cdot\Sum{\mu}{0}{\infty}\left(\Sum{m}{0}{\infty}(-1)^m.\theta_1(m,\mu)\right).\]
So, substituting in (159) and restoring the values of \(\theta(m,\mu)\) and \(\theta_1(m,\mu)\), we have
\[\begin{aligned} &f\alpha=\\ &-\frac{1}{e}\cdot\Sum{\mu}{0}{\infty}\Sum{m}{0}{\infty}(-1)^m\left(\frac{(2m+1)\omega+(2\mu+1)\varpi i}{\alpha^2-[(m+\frac{1}{2})\omega+(\mu+\frac{1}{2})\varpi i]^2}+\frac{(2m+1)\omega-(2\mu+1)\varpi i}{\alpha^2-[(m+\frac{1}{2})\omega-(\mu+\frac{1}{2})\varpi i]^2}\right). \end{aligned}\tag{160}\]

The quantity inside the brackets can also be put in the form
\[\frac{2[\alpha-(m+\frac{1}{2})\omega]}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}-\frac{2[\alpha+(m+\frac{1}{2})\omega]}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2},\]
\NFolio{I}{335}so we also have
\[\begin{aligned} &f\alpha=\\ &\frac{1}{e}\cdot\Sum{\mu}{0}{\infty}\left(\Sum{m}{0}{\infty}(-1)^m\frac{2[\alpha+(m+\frac{1}{2})\omega]}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}-\Sum{m}{0}{\infty}(-1)^m.\frac{2[\alpha-(m+\frac{1}{2})\omega]}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}\right). \end{aligned}\tag{161}\]

In the same way we get
\[\begin{aligned} &F\alpha=\\ &\frac{1}{c}\cdot\Sum{m}{0}{\infty}\left(\Sum{\mu}{0}{\infty}(-1)^\mu.\frac{(2\mu+1)\varpi}{[\alpha-(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}+\Sum{\mu}{0}{\infty}(-1)^\mu.\frac{(2\mu+1)\varpi}{[\alpha+(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}\right). \end{aligned}\tag{162}\]

\Head{28.}
Let us now turn to formulas (130). To find the value of the right-hand side after setting \(\beta=\frac{\alpha}{2n+1}\) and taking \(n\) infinite, we will first find the limit of the following expression:
\[t=\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}},\tag{163}\]
where \(k\) and \(l\) are two quantities independent of \(n\), \(m\), \(\mu\).

Taking the logarithm and setting, for brevity,
\[\psi(m,\mu)=\log\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}},\tag{164}\]
we have
\[\log t=\Sum{m}{1}{n}\Sum{\mu}{1}{n}\psi(m,\mu).\tag{165}\]

Consider first the expression \(\Sum{\mu}{1}{n}\psi(m,\mu)\). Let \NFolio{I}{336}\[\theta(m,\mu)=\log\frac{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+l)^2}}.\tag{166}\]
We have
\[\psi(m,\mu)-\theta(m,\mu)=\log\left\{\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}\cdot\frac{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+l)^2}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}}\right\}.\]
With this settled, I say that for every value of \(m\) and \(\mu\) the right-hand side of this equation is of the form
\[\psi(m,\mu)-\theta(m,\mu)=\frac{v}{(2n+1)^2}.\]
To prove this we must distinguish two cases, according as the limit of \(\frac{m\omega+\mu\varpi i}{2n+1}\) is different from zero or equal to zero.

\emph{a}) In the first case, calling the limit in question \(a\), we have
\[\begin{gathered} \varphi^2\left(\frac{m\omega+\mu\varpi i+k}{2n+1}\right)=\varphi^2a+v,\\ \varphi^2\left(\frac{m\omega+\mu\varpi i+l}{2n+1}\right)=\varphi^2a+v',\\ \varphi^2\left(\frac{\alpha}{2n+1}\right)=\frac{\alpha^2}{(2n+1)^2}+\frac{v''}{(2n+1)^2}, \end{gathered}\]
so
\[\begin{gathered} 1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}=1-\frac{\alpha^2}{(2n+1)^2\varphi^2a}+\frac{v}{(2n+1)^2},\\ 1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}=1-\frac{\alpha^2}{(2n+1)^2\varphi^2a}+\frac{v'}{(2n+1)^2}. \end{gathered}\]
Likewise, we have
\[\begin{aligned} &1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}=1-\frac{\alpha^2}{(2n+1)^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]^2}=1-\frac{\alpha^2}{(2n+1)^2a^2}+\frac{v}{(2n+1)^2},\\ &1-\frac{\alpha^2}{(m\omega+\mu\varpi i+l)^2}=1-\frac{\alpha^2}{(2n+1)^2a^2}+\frac{v'}{(2n+1)^2}. \end{aligned}\]

\NFolio{I}{337}Substituting these values, the expression for \(\psi(m,\mu)-\theta(m,\mu)\) takes the form
\[\psi(m,\mu)-\theta(m,\mu)=\log\left\{\frac{1-\frac{v}{(2n+1)^2}}{1-\frac{v'}{(2n+1)^2}}\cdot\frac{1-\frac{v_1}{(2n+1)^2}}{1-\frac{v_1'}{(2n+1)^2}}\right\},\]
with the quantities \(v\), \(v'\), \(v_1\), \(v_1'\) all tending to zero. We have
\[\log\left(1-\frac{v}{(2n+1)^2}\right)=\frac{v}{(2n+1)^2}\quad\text{etc.};\]
consequently
\[\psi(m,\mu)-\theta(m,\mu)=\frac{v}{(2n+1)^2}.\]

\emph{b}) If the limit of the quantity \(\frac{m\omega+\mu\varpi i}{2n+1}\) is zero, we have
\[\begin{gathered} \varphi^2\left(\frac{m\omega+\mu\varpi i+k}{2n+1}\right)=\frac{(m\omega+\mu\varpi i+k)^2}{(2n+1)^2}+A.\frac{(m\omega+\mu\varpi i+k)^4}{(2n+1)^4},\\ \varphi^2\left(\frac{\alpha}{2n+1}\right)=\frac{\alpha^2}{(2n+1)^2}+A'.\frac{\alpha^4}{(2n+1)^4}, \end{gathered}\]
so
\[1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}=1-\frac{\alpha^2+A'\frac{\alpha^4}{(2n+1)^2}}{(m\omega+\mu\varpi i+k)^2+A\frac{(m\omega+\mu\varpi i+k)^4}{(2n+1)^2}}.\]

If now \(m\omega+\mu\varpi i\) does not increase indefinitely with \(n\), we have
\[1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}=1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}+\frac{B}{(2n+1)^2};\]
likewise,
\[1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}=1-\frac{\alpha^2}{(m\omega+\mu\varpi i+l)^2}+\frac{C}{(2n+1)^2}.\]
So in this case
\[\psi(m,\mu)-\theta(m,\mu)=\log\frac{1-\frac{B'}{(2n+1)^2}}{1-\frac{C'}{(2n+1)^2}},\]
with \(B'\) and \(C'\) tending to finite limits, or \NFolio{I}{338}\[\psi(m,\mu)-\theta(m,\mu)=\frac{D}{(2n+1)^2},\]
the limit of \(D\) also being a finite quantity.

If, on the contrary, the quantity \(m\omega+\mu\varpi i\) increases indefinitely with \(n\), we have
\[\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}=1+\frac{\alpha^2}{(2n+1)^2}\cdot\frac{A-A'\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}{1+A\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]^2}\frac{1}{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}.\]
Now the quantities \(\frac{1}{m\omega+\mu\varpi i+k}\), \(\frac{m\omega+\mu\varpi i+k}{2n+1}\) tend to zero, so the preceding quantity is of the form
\[1+\frac{\alpha^2}{(2n+1)^2}\cdot A'',\]
with \(A''\) tending to a finite quantity. Changing \(k\) to \(l\) and denoting the corresponding value of \(A''\) by \(A_1''\), we find that the value of \(\psi(m,\mu)-\theta(m,\mu)\) becomes
\[\psi(m,\mu)-\theta(m,\mu)=\log\frac{1+\frac{\alpha^2}{(2n+1)^2}A''}{1+\frac{\alpha^2}{(2n+1)^2}A_1''}=\frac{\alpha^2(A''-A_1'')}{(2n+1)^2}+\frac{v}{(2n+1)^2}.\]
Now the limit of \(A''\) is the same as that of \(A\). And this last limit is clearly independent of \(k\), \(m\), \(\mu\) (it is in fact equal to the coefficient of \(\alpha^4\) in the expansion of \(\varphi^2\alpha\)). So we have
\[A''=M+v,\]
and on changing \(k\) to \(l\),
\[A_1''=M+v',\]
which gives \(A''-A_1''=v-v'=v\). So \(A''-A_1''\) tends to zero, and consequently we have
\[\psi(m,\mu)-\theta(m,\mu)=\frac{v}{(2n+1)^2}.\]

We have thus proved that, if we set
\[\psi(m,\mu)-\theta(m,\mu)=\frac{A_{m,\mu}}{(2n+1)^2},\tag{167}\]
\NFolio{I}{339}the limit of \(A_{m,\mu}\) is zero whenever \(m\omega+\mu\varpi i\) increases indefinitely with \(n\), and is a finite quantity otherwise.

\Head{29.}
With this settled, consider the quantity \(\Sum{\mu}{1}{n}\psi(m,\mu)\). Substituting the value of \(\psi(m,\mu)\) gives
\[\Sum{\mu}{1}{n}\psi(m,\mu)=\Sum{\mu}{1}{n}\theta(m,\mu)+\frac{1}{(2n+1)^2}\cdot\Sum{\mu}{1}{n}A_{m,\mu}.\tag{168}\]
Let \(\nu\) be the greatest integer not exceeding \(\sqrt{n}\). We can write
\[\begin{aligned} \Sum{\mu}{1}{n}A_{m,\mu}=&A_{m,1}+A_{m,2}+\cdots+A_{m,\nu}\\ &+A_{m,\nu+1}+A_{m,\nu+2}+\cdots+A_{m,n}. \end{aligned}\]
Now, from the nature of the quantities \(A_{m,\mu}\), the sum in the first line is equal to \(\nu.A_m\), and the second to \(A_m'(n-\nu)\), where \(A_m\) is a finite quantity and \(A_m'\) a quantity that tends to zero. So
\[\Sum{\mu}{1}{n}A_{m,\mu}=\nu A_m+(n-\nu)A_m'=(2n+1)B_m,\]
where
\[B_m=\frac{\nu}{2n+1}A_m+\frac{n-\nu}{2n+1}A_m'.\]
Thus the quantity \(B_m\) tends to zero, since \(\nu\) does not exceed \(\sqrt{n}\). The expression for \(\Sum{\mu}{1}{n}\psi(m,\mu)\) then becomes
\[\Sum{\mu}{1}{n}\psi(m,\mu)=\Sum{\mu}{1}{n}\theta(m,\mu)+\frac{B_m}{2n+1}.\tag{169}\]

To find the limit of \(\Sum{\mu}{1}{n}\theta(m,\mu)\), I write
\[\Sum{\mu}{1}{n}\theta(m,\mu)=\Sum{\mu}{1}{\infty}\theta(m,\mu)-\Sum{\mu}{n+1}{\infty}\theta(m,\mu)=\Sum{\mu}{1}{\infty}\theta(m,\mu)-\Sum{\mu}{1}{\infty}\theta(m,\mu+n).\]
Now we can find the value of \(\Sum{\mu}{1}{\infty}\theta(m,\mu+n)\) as follows. We have \NFolio{I}{340}\[\begin{aligned} \theta(m,\mu+n)=&\log\frac{1-\frac{\alpha^2}{[m\omega+(\mu+n)\varpi i+k]^2}}{1-\frac{\alpha^2}{[m\omega+(\mu+n)\varpi i+l]^2}}\\ =&\alpha^2\left(\frac{1}{[m\omega+(\mu+n)\varpi i+l]^2}-\frac{1}{[m\omega+(\mu+n)\varpi i+k]^2}\right)\\ &+\frac{1}{2}\alpha^4\left(\frac{1}{[m\omega+(\mu+n)\varpi i+l]^4}-\frac{1}{[m\omega+(\mu+n)\varpi i+k]^4}\right)+\cdots.\end{aligned}\]
From this we get
\[\Sum{\mu}{1}{\mu}\theta(m,\mu+n)=\frac{\alpha^2}{n}\cdot\sum\frac{1}{n}\theta\left(\frac{\mu}{n}\right)+\frac{\alpha^4}{2n^3}\cdot\sum\frac{1}{n}\theta_1\left(\frac{\mu}{n}\right)+\cdots,\]
where
\[\begin{aligned} \theta\left(\frac{\mu}{n}\right)&=\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i+\frac{\mu}{n}\varpi i\right]^2}-\frac{1}{\left[\frac{m\omega+k}{n}+\varpi i+\frac{\mu}{n}\varpi i\right]^2},\\ \theta_1\left(\frac{\mu}{n}\right)&=\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i+\frac{\mu}{n}\varpi i\right]^4}-\frac{1}{\left[\frac{m\omega+k}{n}+\varpi i+\frac{\mu}{n}\varpi i\right]^4},\quad\text{etc.}\end{aligned}\]
Now we know that the limit of \(\Sum{\mu}{1}{\mu}\frac{1}{n}\theta\left(\frac{\mu}{n}\right)\) is equal to \(\int_0^x\theta x.dx\), so
\[\begin{aligned} \Sum{\mu}{1}{\mu}\frac{1}{n}\theta\left(\frac{\mu}{n}\right)&=\int_0^x\theta x.dx+v,\\ \Sum{\mu}{1}{\mu}\frac{1}{n}\theta_1\left(\frac{\mu}{n}\right)&=\int_0^x\theta_1x.dx+v_1,\quad\text{etc.}, \end{aligned}\]
and consequently, substituting,
\[\Sum{\mu}{1}{\mu}\theta(m,\mu+n)=\frac{\alpha^2}{n}\cdot\int_0^x\theta x.dx+\frac{\alpha^4}{2n^3}\cdot\int_0^x\theta_1x.dx+\cdots+\frac{v\alpha^2}{n}+\frac{v_1\alpha^4}{2n^3}+\cdots.\]
Now
\[\theta x=\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i+x\varpi i\right]^2}-\frac{1}{\left[\frac{m\omega+k}{n}+\varpi i+x\varpi i\right]^2},\quad\text{etc.},\]
so we have
\[\begin{aligned} &\int_0^x\theta x.dx=\\ &\frac{1}{\varpi i}\cdot\left\{\frac{1}{\left[\frac{m\omega+k}{n}+\varpi i+x\varpi i\right]}-\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i+x\varpi i\right]}\right\}-\frac{1}{\varpi i}\cdot\left\{\frac{1}{\left[\frac{m\omega+k}{n}+\varpi i\right]}-\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i\right]}\right\}\\ &=\frac{1}{\varpi i}\frac{l-k}{n}\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i+x\varpi i\right]\left[\frac{m\omega+k}{n}+\varpi i+x\varpi i\right]}-\frac{1}{\varpi i}\frac{l-k}{n}\frac{1}{\left[\frac{m\omega+l}{n}+\varpi i\right]\left[\frac{m\omega+k}{n}+\varpi i\right]}. \end{aligned}\]

\NFolio{I}{341}The limit of this expression for \(\int_0^x\theta x.dx\) is zero for any value of \(x\). In the same way we find that the limit of \(\int_0^x\theta_1x.dx\) is zero, so
\[\begin{aligned} \Sum{\mu}{1}{\mu}\theta(m,\mu+n)&=\frac{\alpha^2}{n}v+\frac{\alpha^4}{2n^3}v'+\frac{\alpha^6}{3n^5}v''+\cdots\\ &=\frac{\alpha^2}{2n+1}\cdot\left(v+\frac{\alpha^2}{2n^2}v'+\frac{\alpha^4}{3n^4}v''+\cdots\right)\frac{2n+1}{n}=\frac{v}{2n+1}. \end{aligned}\]
Thus, setting \(\mu=\infty\), we also have
\[\Sum{\mu}{1}{\infty}\theta(m,\mu+n)=\frac{v}{2n+1},\]
which gives
\[\Sum{\mu}{1}{n}\theta(m,\mu)=\Sum{\mu}{1}{\infty}\theta(m,\mu)-\frac{v}{2n+1}\]
and
\[\Sum{\mu}{1}{n}\psi(m,\mu)=\Sum{\mu}{1}{\infty}\theta(m,\mu)+\frac{v_m}{2n+1},\tag{170}\]
with \(v_m\) tending to zero. From this we get
\[\Sum{m}{1}{n}\Sum{\mu}{1}{n}\psi(m,\mu)=\Sum{m}{1}{n}\left(\Sum{\mu}{1}{\infty}\theta(m,\mu)\right)+\sum\limits_1^n\frac{v_m}{2n+1}.\]
Taking the limit on both sides and noting that
\[\sum\limits_1^n\frac{v_m}{2n+1}=\frac{v_1+v_2+\cdots+v_n}{2n+1}=v,\]
we have
\[\operatorname{lim.}\Sum{m}{1}{n}\Sum{\mu}{1}{n}\psi(m,\mu)=\Sum{m}{1}{\infty}\left(\Sum{\mu}{1}{\infty}\theta(m,\mu)\right).\tag{171}\]
Restoring the values of \(\psi(m,\mu)\) and \(\theta(m,\mu)\) and passing from the logarithms to the numbers themselves, we get
\[\operatorname{lim.}\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+\mu\varpi i+l}{2n+1}\right]}}=\Prod{m}{1}{\infty}\left\{\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+k)^2}}{1-\frac{\alpha^2}{(m\omega+\mu\varpi i+l)^2}}\right\}.\tag{172}\]

\NFolio{I}{342}By an analysis just like the preceding one, but simpler, we likewise find
\[\operatorname{lim.}\Prod{m}{1}{n}\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+k}{2n+1}\right]}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{m\omega+l}{2n+1}\right]}}=\Prod{m}{1}{\infty}\frac{1-\frac{\alpha^2}{(m\omega+k)^2}}{1-\frac{\alpha^2}{(m\omega+l)^2}},\tag{173}\]
\[\operatorname{lim.}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{\mu\varpi i+k}{2n+1}\right]}}{1-\frac{\varphi^2\left[\frac{\alpha}{2n+1}\right]}{\varphi^2\left[\frac{\mu\varpi i+l}{2n+1}\right]}}=\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{(\mu\varpi i+k)^2}}{1-\frac{\alpha^2}{(\mu\varpi i+l)^2}}.\tag{174}\]

\Head{30.}
Now nothing is easier than finding the values of \(\varphi\alpha\), \(f\alpha\), \(F\alpha\). Consider first the first formula (130). We have
\[e^2c^2\varphi^2\left(\frac{m\omega+\mu\varpi i}{2n+1}\right)=-\frac{1}{\varphi^2\left[\frac{m\omega+\mu\varpi i}{2n+1}-\frac{\omega}{2}-\frac{\varpi}{2}i\right]}=-\frac{1}{\varphi^2\left[\frac{(n-m+\frac{1}{2})\omega+(n-\mu+\frac{1}{2})\varpi i}{2n+1}\right]},\]
so
\[\begin{aligned} \Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left[\frac{m\omega+\mu\varpi i}{2n+1}\right]}}{1+e^2c^2\varphi^2\left[\frac{m\omega+\mu\varpi i}{2n+1}\right]\varphi^2\beta}&=\frac{\Prod{m}{1}{n}\Prod{\mu}{1}{n}\left\{1-\frac{\varphi^2\beta}{\varphi^2\left[\frac{m\omega+\mu\varpi i}{2n+1}\right]}\right\}}{\Prod{m}{1}{n}\Prod{\mu}{1}{n}\left\{1-\frac{\varphi^2\beta}{\varphi^2\left[\frac{(n-m+\frac{1}{2})\omega+(n-\mu+\frac{1}{2})\varpi i}{2n+1}\right]}\right\}}\\ &=\Prod{m}{1}{n}\Prod{\mu}{1}{n}\frac{1-\frac{\varphi^2\beta}{\varphi^2\left[\frac{m\omega+\mu\varpi i}{2n+1}\right]}}{1-\frac{\varphi^2\beta}{\varphi^2\left\{\frac{\left[m\omega+\mu\varpi i-\frac{\omega}{2}-\frac{\varpi}{2}i\right]}{2n+1}\right\}}}. \end{aligned}\]

With this settled, if we set \(\beta=\frac{\alpha}{2n+1}\) and take \(n\) infinite, we get, \NFolio{I}{343}using formulas (172), (173), (174) and noting that the limit of \((2n+1)\varphi\left(\frac{\alpha}{2n+1}\right)\) is equal to \(\alpha\),
\[\begin{aligned} \varphi\alpha=&\alpha\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{(m\omega)^2}\right)\cdot\Prod{\mu}{1}{\infty}\left(1+\frac{\alpha^2}{(\mu\varpi)^2}\right)\\ &\times\Prod{m}{1}{\infty}\left\{\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{(m\omega+\mu\varpi i)^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega+(\mu-\frac{1}{2})\varpi i]^2}}\cdot\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{(m\omega-\mu\varpi i)^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega-(\mu-\frac{1}{2})\varpi i]^2}}\right\}. \end{aligned}\tag{175}\]

In the same way, setting \(\beta=\frac{\alpha}{2n+1}\) and noting that \(f(0)=1\), \(F(0)=1\), the two formulas (130') give
\[\begin{aligned} &f\alpha=\\ &\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{(m-\frac{1}{2})^2\omega^2}\right)\cdot\Prod{m}{1}{\infty}\left\{\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega+\mu\varpi i]^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega+(\mu-\frac{1}{2})\varpi i]^2}}\cdot\frac{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega-\mu\varpi i]^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega-(\mu-\frac{1}{2})\varpi i]^2}}\right\}, \end{aligned}\tag{176}\]
\[\begin{aligned} &F\alpha=\\ &\Prod{\mu}{1}{\infty}\left(1+\frac{\alpha^2}{(\mu-\frac{1}{2})^2\varpi^2}\right)\cdot\Prod{m}{1}{\infty}\left\{\Prod{\mu}{1}{\infty}\frac{1-\frac{\alpha^2}{[m\omega+(\mu-\frac{1}{2})\varpi i]^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega+(\mu-\frac{1}{2})\varpi i]^2}}\cdot\frac{1-\frac{\alpha^2}{[m\omega-(\mu-\frac{1}{2})\varpi i]^2}}{1-\frac{\alpha^2}{[(m-\frac{1}{2})\omega-(\mu-\frac{1}{2})\varpi i]^2}}\right\}. \end{aligned}\tag{177}\]

We can also give the preceding expressions a real form, as follows:
\[\begin{aligned} \varphi\alpha=&\alpha.\Prod{\mu}{1}{\infty}\left(1+\frac{\alpha^2}{\mu^2\varpi^2}\right)\cdot\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{m^2\omega^2}\right)\\ &\times\Prod{m}{1}{\infty}\Prod{\mu}{1}{\infty}\frac{1+\frac{(\alpha+m\omega)^2}{\mu^2\varpi^2}}{1+\frac{[\alpha+(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\frac{1+\frac{(\alpha-m\omega)^2}{\mu^2\varpi^2}}{1+\frac{[\alpha-(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\left\{\frac{1+\frac{(m-\frac{1}{2})^2\omega^2}{(\mu-\frac{1}{2})^2\varpi^2}}{1+\frac{m^2\omega^2}{\mu^2\varpi^2}}\right\}^2, \end{aligned}\tag{178}\]
\[\begin{aligned} f\alpha=&\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{(m-\frac{1}{2})^2\omega^2}\right)\\ &\times\Prod{m}{1}{\infty}\Prod{\mu}{1}{\infty}\frac{1+\frac{[\alpha+(m-\frac{1}{2})\omega]^2}{\mu^2\varpi^2}}{1+\frac{[\alpha+(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\frac{1+\frac{[\alpha-(m-\frac{1}{2})\omega]^2}{\mu^2\varpi^2}}{1+\frac{[\alpha-(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\left\{\frac{1+\frac{(m-\frac{1}{2})^2\omega^2}{(\mu-\frac{1}{2})^2\varpi^2}}{1+\frac{(m-\frac{1}{2})^2\omega^2}{\mu^2\varpi^2}}\right\}^2, \end{aligned}\tag{179}\]
\[\begin{aligned} F\alpha=&\Prod{\mu}{1}{\infty}\left(1+\frac{\alpha^2}{(\mu-\frac{1}{2})^2\varpi^2}\right)\\ &\times\Prod{m}{1}{\infty}\Prod{\mu}{1}{\infty}\frac{1+\frac{(\alpha+m\omega)^2}{(\mu-\frac{1}{2})^2\varpi^2}}{1+\frac{[\alpha+(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\frac{1+\frac{(\alpha-m\omega)^2}{(\mu-\frac{1}{2})^2\varpi^2}}{1+\frac{[\alpha-(m-\frac{1}{2})\omega]^2}{(\mu-\frac{1}{2})^2\varpi^2}}\cdot\left\{\frac{1+\frac{(m-\frac{1}{2})^2\omega^2}{(\mu-\frac{1}{2})^2\varpi^2}}{1+\frac{m^2\omega^2}{(\mu-\frac{1}{2})^2\varpi^2}}\right\}^2. \end{aligned}\tag{180}\]

\NFolio{I}{344}These transformations are easily made by means of the formula
\[\begin{aligned} &\left(1-\frac{\alpha^2}{(a+bi)^2}\right)\left(1-\frac{\alpha^2}{(a-bi)^2}\right)\\ &\quad=\left(1+\frac{\alpha}{a+bi}\right)\left(1+\frac{\alpha}{a-bi}\right)\left(1-\frac{\alpha}{a+bi}\right)\left(1-\frac{\alpha}{a-bi}\right)\\ &\quad=\frac{(\alpha+a)^2+b^2}{a^2+b^2}\cdot\frac{(\alpha-a)^2+b^2}{a^2+b^2}=\left(1+\frac{(\alpha+a)^2}{b^2}\right)\left(1+\frac{(\alpha-a)^2}{b^2}\right)\cdot\frac{1}{\left[1+\frac{a^2}{b^2}\right]^2}. \end{aligned}\]

\Head{31.}
In what precedes we have arrived at two kinds of expressions for the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\). The first give these functions decomposed into partial fractions, which together form infinite double series; the others give the same functions decomposed into infinitely many factors, each of which is in turn made up of infinitely many factors. Now we can simplify the preceding formulas considerably by means of exponential and circular functions. This is what we shall see next.

Consider first equations (178), (179), (180). By known formulas we have
\[\frac{\mathit{sin}y}{y}=\Prod{\mu}{1}{\infty}\left(1-\frac{y^2}{\mu^2\pi^2}\right);\quad\cos y=\Prod{\mu}{1}{\infty}\left(1-\frac{y^2}{(\mu-\frac{1}{2})^2\pi^2}\right),\]
so
\[\Prod{\mu}{1}{\infty}\frac{\left[1-\frac{z^2}{\mu^2\pi^2}\right]}{\left[1-\frac{y^2}{(\mu-\frac{1}{2})^2\pi^2}\right]}=\frac{\sin z}{z\cos y};\quad\Prod{\mu}{1}{\infty}\left\{\frac{1-\frac{z^2}{(\mu-\frac{1}{2})^2\pi^2}}{1-\frac{y^2}{(\mu-\frac{1}{2})^2\pi^2}}\right\}=\frac{\cos z}{\cos y}.\]

By these formulas it is clear that the expressions for \(\varphi\alpha\), \(f\alpha\), \(F\alpha\) can be put in the form
\[\begin{aligned} \varphi\alpha=&\frac{\varpi}{\pi}\frac{\sin\left[\alpha\frac{\pi i}{\varpi}\right]}{i}\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{m^2\omega^2}\right)\\ &\times\Prod{m}{1}{\infty}\left\{\frac{\sin(\alpha+m\omega)\frac{\pi i}{\varpi}\cdot\sin(\alpha-m\omega)\frac{\pi i}{\varpi}\cdot\cos^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}}{\cos[\alpha+(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cos[\alpha-(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\sin^2m\omega\frac{\pi i}{\varpi}}\cdot\frac{\left[m\omega\frac{\pi i}{\varpi}\right]^2}{(\alpha+m\omega)(\alpha-m\omega)\frac{\pi^2i^2}{\varpi^2}}\right\},\\ f\alpha=&\Prod{m}{1}{\infty}\left(1-\frac{\alpha^2}{(m-\frac{1}{2})^2\omega^2}\right)\\ &\times\Prod{m}{1}{\infty}\left(\operatorname{tang}[\alpha+(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\operatorname{tang}[\alpha-(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cot^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}\cdot\frac{(m-\frac{1}{2})^2\omega^2}{\alpha^2-(m-\frac{1}{2})^2\omega^2}\right), \end{aligned}\]
\NFolio{I}{345}\[F\alpha=\cos\alpha\frac{\pi i}{\varpi}\cdot\Prod{m}{1}{\infty}\frac{\cos(\alpha+m\omega)\frac{\pi i}{\varpi}\cdot\cos(\alpha-m\omega)\frac{\pi i}{\varpi}\cdot\cos^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}}{\cos[\alpha+(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cos[\alpha-(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cos^2m\omega\frac{\pi i}{\varpi}}.\]

We find real expressions by replacing the circular functions with their expressions in terms of exponential functions. We have
\[\begin{gathered} \sin(a-b).\sin(a+b)=\sin^2a-\sin^2b,\\ \cos(a+b).\cos(a-b)=\cos^2a-\sin^2b, \end{gathered}\]
so
\[\begin{gathered} \frac{\sin(\alpha+m\omega)\frac{\pi i}{\varpi}\cdot\sin(\alpha-m\omega)\frac{\pi i}{\varpi}}{\sin^2m\omega\frac{\pi i}{\varpi}}=-\left\{1-\frac{\sin^2\alpha\frac{\pi i}{\varpi}}{\sin^2m\omega\frac{\pi i}{\varpi}}\right\},\\ \frac{\cos[\alpha+(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cos[\alpha-(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}}{\cos^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}}=1-\frac{\sin^2\alpha\frac{\pi i}{\varpi}}{\cos^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}},\\ \operatorname{tang}[\alpha+(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\operatorname{tang}[\alpha-(m-\frac{1}{2})\omega]\frac{\pi i}{\varpi}\cdot\cot^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}\\ =-\frac{1-\frac{\sin^2\alpha\frac{\pi i}{\varpi}}{\sin^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}}}{1-\frac{\sin^2\alpha\frac{\pi i}{\varpi}}{\cos^2(m-\frac{1}{2})\omega\frac{\pi i}{\varpi}}}. \end{gathered}\]
From this, and noting that
\[\frac{m^2\omega^2}{\alpha^2-m^2\omega^2}=-\frac{1}{1-\frac{\alpha^2}{m^2\omega^2}}\quad\text{and}\quad\frac{(m-\frac{1}{2})^2\omega^2}{\alpha^2-(m-\frac{1}{2})^2\omega^2}=-\frac{1}{1-\frac{\alpha^2}{(m-\frac{1}{2})^2\omega^2}},\]
we clearly have
\[\varphi\alpha=\frac{\varpi}{\pi}\frac{\sin\frac{\alpha}{\varpi}\pi i}{i}\Prod{m}{1}{\infty}\frac{1-\frac{\sin^2\alpha\frac{\pi}{\varpi}i}{\sin^2m\omega\frac{\pi}{\varpi}i}}{1-\frac{\sin^2\alpha\frac{\pi}{\varpi}i}{\cos^2(m-\frac{1}{2})\omega\frac{\pi}{\varpi}i}},\tag{181}\]
\NFolio{I}{346}\[f\alpha=\Prod{m}{0}{\infty}\frac{1-\frac{\sin^2\alpha\frac{\pi}{\varpi}i}{\sin^2(m+\frac{1}{2})\omega\frac{\pi}{\varpi}i}}{1-\frac{\sin^2\alpha\frac{\pi}{\varpi}i}{\cos^2(m+\frac{1}{2})\omega\frac{\pi}{\varpi}i}},\tag{182}\]
\[F\alpha=\cos\left(\frac{\alpha}{\varpi}\pi i\right)\Prod{m}{1}{\infty}\frac{1-\frac{\sin^2\frac{\alpha}{\varpi}\pi i}{\cos^2m\frac{\omega}{\varpi}\pi i}}{1-\frac{\sin^2\frac{\alpha}{\varpi}\pi i}{\cos^2(m-\frac{1}{2})\frac{\omega}{\varpi}\pi i}}.\tag{183}\]

Substituting for the cosines and sines of imaginary arcs their values in terms of exponential quantities, these formulas become
\[\varphi\alpha=\frac{1}{2}\frac{\varpi}{\pi}\left(h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}\right)\Prod{m}{1}{\infty}\frac{1-\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{m\frac{\omega}{\varpi}\pi}-h^{-m\frac{\omega}{\varpi}\pi}}\right\}^2}{1+\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{(m-\frac{1}{2})\frac{\omega}{\varpi}\pi}+h^{-(m-\frac{1}{2})\frac{\omega}{\varpi}\pi}}\right\}^2},\tag{184}\]
\[f\alpha=\Prod{m}{0}{\infty}\frac{1-\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{(m+\frac{1}{2})\frac{\omega}{\varpi}\pi}-h^{-(m+\frac{1}{2})\frac{\omega}{\varpi}\pi}}\right\}^2}{1+\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{(m+\frac{1}{2})\frac{\omega}{\varpi}\pi}+h^{-(m+\frac{1}{2})\frac{\omega}{\varpi}\pi}}\right\}^2},\tag{185}\]
\[F\alpha=\frac{1}{2}\left(h^{\frac{\alpha}{\varpi}\pi}+h^{-\frac{\alpha}{\varpi}\pi}\right)\Prod{m}{1}{\infty}\frac{1+\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{m\frac{\omega}{\varpi}\pi}+h^{-m\frac{\omega}{\varpi}\pi}}\right\}^2}{1+\left\{\frac{h^{\frac{\alpha}{\varpi}\pi}-h^{-\frac{\alpha}{\varpi}\pi}}{h^{(m-\frac{1}{2})\frac{\omega}{\varpi}\pi}+h^{-(m-\frac{1}{2})\frac{\omega}{\varpi}\pi}}\right\}^2},\tag{186}\]
where \(h\) is the number \(2,718281\ldots\).

We can transform these formulas further in the following way. If we replace \(\alpha\) by \(\alpha i\), we get the values of \(\varphi(\alpha i)\), \(f(\alpha i)\), \(F(\alpha i)\). Now, on changing \(c\) to \(e\) and \(e\) to \(c\), the quantities \NFolio{I}{347}\[\omega,\quad\varpi,\quad\varphi(\alpha i),\quad f(\alpha i),\quad F(\alpha i)\]
change respectively to
\[\varpi,\quad\omega,\quad i\varphi\alpha,\quad F\alpha,\quad f\alpha,\]
so the preceding formulas give
\[\varphi\alpha=\frac{\omega}{\pi}\sin\frac{\alpha\pi}{\omega}\Prod{m}{1}{\infty}\frac{1+\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{m\varpi\pi}{\omega}}-h^{-\frac{m\varpi\pi}{\omega}}\right]^2}}{1-\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{(2m-1)\varpi\pi}{2\omega}}+h^{-\frac{(2m-1)\varpi\pi}{2\omega}}\right]^2}},\tag{187}\]
\[F\alpha=\Prod{m}{0}{\infty}\frac{1+\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{(2m+1)\varpi\pi}{2\omega}}-h^{-\frac{(2m+1)\varpi\pi}{2\omega}}\right]^2}}{1-\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{(2m+1)\varpi\pi}{2\omega}}+h^{-\frac{(2m+1)\varpi\pi}{2\omega}}\right]^2}},\tag{188}\]
\[f\alpha=\cos\left(\frac{\alpha\pi}{\omega}\right)\Prod{m}{1}{\infty}\frac{1-\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{m\varpi\pi}{\omega}}+h^{-\frac{m\varpi\pi}{\omega}}\right]^2}}{1-\frac{4\sin^2\left[\frac{\alpha\pi}{\omega}\right]}{\left[h^{\frac{(2m-1)\varpi\pi}{2\omega}}+h^{-\frac{(2m-1)\varpi\pi}{2\omega}}\right]^2}}.\tag{189}\]

\Head{32.}
Consider now formulas (160), (161), (162). We have
\[\Sum{\mu}{0}{\infty}(-1)^\mu\frac{(2\mu+1)\pi}{y^2+(\mu+\frac{1}{2})^2\pi^2}=\frac{2}{h^y+h^{-y}},\]
so, setting
\[y=[\alpha\pm(m+\frac{1}{2})\omega]\frac{\pi}{\varpi},\]
we get
\[\Sum{\mu}{0}{\infty}(-1)^\mu\frac{(2\mu+1)\varpi}{[\alpha\pm(m+\frac{1}{2})\omega]^2+(\mu+\frac{1}{2})^2\varpi^2}=\frac{2\pi}{\varpi}\cdot\frac{1}{h^{(\alpha\pm(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}+h^{-(\alpha\pm(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}}.\]
\NFolio{I}{348}By this formula it is easy to see that expressions (153), (162) for \(\varphi\alpha\) and \(F\alpha\) become
\[\begin{aligned} &\varphi\alpha=\\ &\frac{2}{ec}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}(-1)^m\left\{\frac{1}{h^{(\alpha-(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}+h^{-(\alpha-(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}}-\frac{1}{h^{(\alpha+(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}+h^{-(\alpha+(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}}\right\}, \end{aligned}\tag{190}\]
\[\begin{aligned} &F\alpha=\\ &\frac{2}{c}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}\left\{\frac{1}{h^{(\alpha-(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}+h^{-(\alpha-(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}}+\frac{1}{h^{(\alpha+(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}+h^{-(\alpha+(m+\frac{1}{2})\omega)\frac{\pi}{\varpi}}}\right\}. \end{aligned}\tag{191}\]

The preceding expressions for \(\varphi\alpha\), \(F\alpha\) can be put in many other forms. I will give the most remarkable ones. First, combining the terms on the right-hand side, we find
\[\varphi\alpha=\frac{2}{ec}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}(-1)^m\frac{\left[h^{\frac{\alpha\pi}{\varpi}}-h^{-\frac{\alpha\pi}{\varpi}}\right]\left[h^{(m+\frac{1}{2})\frac{\omega\pi}{\varpi}}-h^{-(m+\frac{1}{2})\frac{\omega\pi}{\varpi}}\right]}{h^{\frac{2\alpha\pi}{\varpi}}+h^{-\frac{2\alpha\pi}{\varpi}}+h^{(2m+1)\frac{\omega\pi}{\varpi}}+h^{-(2m+1)\frac{\omega\pi}{\varpi}}},\tag{192}\]
\[F\alpha=\frac{2}{c}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}\left\{\frac{\left[h^{\frac{\alpha\pi}{\varpi}}+h^{-\frac{\alpha\pi}{\varpi}}\right]\left[h^{(m+\frac{1}{2})\frac{\omega\pi}{\varpi}}+h^{-(m+\frac{1}{2})\frac{\omega\pi}{\varpi}}\right]}{h^{\frac{2\alpha\pi}{\varpi}}+h^{-\frac{2\alpha\pi}{\varpi}}+h^{(2m+1)\frac{\omega\pi}{\varpi}}+h^{-(2m+1)\frac{\omega\pi}{\varpi}}}\right\}.\tag{193}\]
If, for brevity, we suppose
\[h^{\frac{\alpha\pi}{\varpi}}=\varepsilon\quad\text{and}\quad h^{\frac{\omega\pi}{\varpi}}=r^2,\tag{194}\]
then, on expanding the right-hand side, these formulas become
\[\begin{aligned} &\varphi\alpha=\\ &\frac{2}{ec}\frac{\pi}{\varpi}\left(\varepsilon-\frac{1}{\varepsilon}\right)\left\{\frac{r-\frac{1}{r}}{r^2+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^2}}-\frac{r^3-\frac{1}{r^3}}{r^6+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^6}}+\frac{r^5-\frac{1}{r^5}}{r^{10}+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^{10}}}-\cdots\right\}, \end{aligned}\tag{195}\]
\[\begin{aligned} &F\alpha=\\ &\frac{2}{c}\frac{\pi}{\varpi}\left(\varepsilon+\frac{1}{\varepsilon}\right)\left\{\frac{r+\frac{1}{r}}{r^2+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^2}}+\frac{r^3+\frac{1}{r^3}}{r^6+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^6}}+\frac{r^5+\frac{1}{r^5}}{r^{10}+\varepsilon^2+\frac{1}{\varepsilon^2}+\frac{1}{r^{10}}}+\cdots\right\}. \end{aligned}\tag{196}\]

Putting \(\alpha i\) in place of \(\alpha\) in formulas (192), (193), then changing \(c\) to \(e\) and \(e\) to \(c\), and noting that the quantities \NFolio{I}{349}\[\omega,\quad\varpi,\quad\varphi(\alpha i),\quad F(\alpha i),\quad h^{\alpha i\frac{\pi}{\varpi}}-h^{-\alpha i\frac{\pi}{\varpi}},\quad h^{\alpha i\frac{\pi}{\varpi}}+h^{-\alpha i\frac{\pi}{\varpi}}\]
change respectively to
\[\varpi,\quad\omega,\quad i\varphi(\alpha),\quad f\alpha,\quad 2i.\sin\alpha\frac{\pi}{\omega},\quad 2\cos\alpha\frac{\pi}{\omega},\]
we get
\[\varphi\alpha=\frac{4}{ec}\frac{\pi}{\omega}\Sum{m}{0}{\infty}(-1)^m\left\{\frac{\sin\frac{\alpha\pi}{\omega}\cdot\left[h^{(m+\frac{1}{2})\frac{\varpi\pi}{\omega}}-h^{-(m+\frac{1}{2})\frac{\varpi\pi}{\omega}}\right]}{h^{(2m+1)\frac{\varpi\pi}{\omega}}+2\cos2\alpha\frac{\pi}{\omega}+h^{-(2m+1)\frac{\varpi\pi}{\omega}}}\right\},\tag{197}\]
\[f\alpha=\frac{4}{e}\frac{\pi}{\omega}\Sum{m}{0}{\infty}\left\{\frac{\cos\frac{\alpha\pi}{\omega}\cdot\left[h^{(m+\frac{1}{2})\frac{\varpi\pi}{\omega}}+h^{-(m+\frac{1}{2})\frac{\varpi\pi}{\omega}}\right]}{h^{(2m+1)\frac{\varpi\pi}{\omega}}+2\cos2\alpha\frac{\pi}{\omega}+h^{-(2m+1)\frac{\varpi\pi}{\omega}}}\right\}.\tag{198}\]

Setting, for brevity,
\[h^{\frac{\varpi\pi}{2\omega}}=\varrho\tag{199}\]
and expanding, we get
\[\begin{aligned} &\varphi\left(\alpha\frac{\omega}{2}\right)=\\ &\frac{4}{ec}\frac{\pi}{\omega}\sin\left(\alpha\frac{\pi}{2}\right)\left\{\frac{\varrho-\frac{1}{\varrho}}{\varrho^2+2\cos(\alpha\pi)+\frac{1}{\varrho^2}}-\frac{\varrho^3-\frac{1}{\varrho^3}}{\varrho^6+2\cos(\alpha\pi)+\frac{1}{\varrho^6}}+\frac{\varrho^5-\frac{1}{\varrho^5}}{\varrho^{10}+2\cos(\alpha\pi)+\frac{1}{\varrho^{10}}}-\cdots\right\}, \end{aligned}\tag{200}\]
\[\begin{aligned} &f\left(\alpha\frac{\omega}{2}\right)=\\ &\frac{4}{e}\frac{\pi}{\omega}\cos\left(\alpha\frac{\pi}{2}\right)\left\{\frac{\varrho+\frac{1}{\varrho}}{\varrho^2+2\cos(\alpha\pi)+\frac{1}{\varrho^2}}+\frac{\varrho^3+\frac{1}{\varrho^3}}{\varrho^6+2\cos(\alpha\pi)+\frac{1}{\varrho^6}}+\frac{\varrho^5+\frac{1}{\varrho^5}}{\varrho^{10}+2\cos(\alpha\pi)+\frac{1}{\varrho^{10}}}+\cdots\right\}. \end{aligned}\tag{201}\]

Substituting the values \(\varepsilon\) and \(r\) for \(h^{\alpha\frac{\pi}{\varpi}}\) and \(h^{\frac{\omega\pi}{2\varpi}}\) in formulas (190), (191), we get
\[\varphi\alpha=\frac{2}{ec}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}(-1)^m\left(\frac{1}{\varepsilon r^{-(2m+1)}+\varepsilon^{-1}r^{2m+1}}-\frac{1}{\varepsilon r^{2m+1}+\varepsilon^{-1}r^{-(2m+1)}}\right),\tag{202}\]
\[F\alpha=\frac{2}{c}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}\left(\frac{1}{\varepsilon r^{-2m-1}+\varepsilon^{-1}r^{2m+1}}+\frac{1}{\varepsilon r^{2m+1}+\varepsilon^{-1}r^{-2m-1}}\right).\tag{203}\]

Supposing now that \(\alpha<\frac{\omega}{2}\), we have \NFolio{I}{350}\[\begin{gathered} \frac{1}{\varepsilon r^{-2m-1}+\varepsilon^{-1}r^{2m+1}}=\frac{\varepsilon r^{-2m-1}}{1+\varepsilon^2r^{-4m-2}}=\varepsilon r^{-2m-1}-\varepsilon^3r^{-6m-3}+\varepsilon^5r^{-10m-5}-\cdots,\\ \frac{1}{\varepsilon r^{2m+1}+\varepsilon^{-1}r^{-2m-1}}=\frac{\varepsilon^{-1}r^{-2m-1}}{1+\varepsilon^{-2}r^{-4m-2}}=\varepsilon^{-1}r^{-2m-1}-\varepsilon^{-3}r^{-6m-3}+\varepsilon^{-5}r^{-10m-5}-\cdots, \end{gathered}\]
so
\[\begin{aligned} \varphi\alpha&=\frac{2}{ec}\frac{\pi}{\varpi}\Sum{m}{0}{\infty}(-1)^m[(\varepsilon-\varepsilon^{-1})r^{-2m-1}-(\varepsilon^3-\varepsilon^{-3})r^{-6m-3}+(\varepsilon^5-\varepsilon^{-5})r^{-10m-5}-\cdots]\\ &=\frac{2}{ec}\frac{\pi}{\varpi}\left[(\varepsilon-\varepsilon^{-1})\Sum{m}{0}{\infty}(-1)^mr^{-2m-1}-(\varepsilon^3-\varepsilon^{-3})\Sum{m}{0}{\infty}(-1)^mr^{-6m-3}+\cdots\right]. \end{aligned}\]
Now
\[\begin{gathered} \Sum{m}{0}{\infty}(-1)^mr^{-2m-1}=r^{-1}-r^{-3}+r^{-5}-\cdots=\frac{r^{-1}}{1+r^{-2}}=\frac{r}{r^2+1},\\ \Sum{m}{0}{\infty}(-1)^mr^{-6m-3}=r^{-3}-r^{-9}+r^{-15}-\cdots=\frac{r^{-3}}{1+r^{-6}}=\frac{r^3}{r^6+1},\quad\text{etc.}, \end{gathered}\]
so
\[\varphi\alpha=\frac{2}{ec}\frac{\pi}{\varpi}\left(\frac{\varepsilon-\varepsilon^{-1}}{r+r^{-1}}-\frac{\varepsilon^3-\varepsilon^{-3}}{r^3+r^{-3}}+\frac{\varepsilon^5-\varepsilon^{-5}}{r^5+r^{-5}}-\cdots\right).\tag{204}\]
In the same way we find
\[F\alpha=\frac{2}{c}\frac{\pi}{\varpi}\left(\frac{\varepsilon+\varepsilon^{-1}}{r-r^{-1}}-\frac{\varepsilon^3+\varepsilon^{-3}}{r^3-r^{-3}}+\frac{\varepsilon^5+\varepsilon^{-5}}{r^5-r^{-5}}-\cdots\right).\tag{205}\]
On putting \(\alpha\frac{\varpi}{2}i\) in place of \(\alpha\), and then changing \(e\) to \(c\) and \(c\) to \(e\),
\[\omega,\quad\varpi,\quad\varphi\left(\alpha\frac{\varpi}{2}i\right),\quad F\left(\alpha\frac{\varpi}{2}i\right),\quad r,\quad\varepsilon^m+\varepsilon^{-m},\quad\varepsilon^m-\varepsilon^{-m}\]
change to
\[\varpi,\quad\omega,\quad i\varphi\left(\alpha\frac{\omega}{2}\right),\quad f\left(\alpha\frac{\omega}{2}\right),\quad\varrho,\quad 2\cos\left(m\alpha\frac{\pi}{2}\right),\quad 2i\sin\left(m\alpha\frac{\pi}{2}\right).\]
So
\[\varphi\left(\alpha\frac{\omega}{2}\right)=\frac{4}{ec}\frac{\pi}{\omega}\left\{\frac{\sin\left[\alpha\frac{\pi}{2}\right]}{\varrho+\frac{1}{\varrho}}-\frac{\sin\left[3\alpha\frac{\pi}{2}\right]}{\varrho^3+\frac{1}{\varrho^3}}+\frac{\sin\left[5\alpha\frac{\pi}{2}\right]}{\varrho^5+\frac{1}{\varrho^5}}-\cdots\right\},\tag{206}\]
\[f\left(\alpha\frac{\omega}{2}\right)=\frac{4}{e}\frac{\pi}{\omega}\left\{\frac{\cos\left[\alpha\frac{\pi}{2}\right]}{\varrho-\frac{1}{\varrho}}-\frac{\cos\left[3\alpha\frac{\pi}{2}\right]}{\varrho^3-\frac{1}{\varrho^3}}+\frac{\cos\left[5\alpha\frac{\pi}{2}\right]}{\varrho^5-\frac{1}{\varrho^5}}-\cdots\right\}.\tag{207}\]

These last four formulas give very simple expressions for the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\). By differentiation or integration we can derive a host of others, more or less remarkable.

\NFolio{I}{351}\Head{33.}
When \(e=c\), the preceding formulas take a simpler form because of the relation \(\omega=\varpi\), which holds in this case. For greater simplicity, let \(e=c=1\). We have
\[r=h^{\frac{\omega\pi}{2\varpi}}=h^{\frac{\pi}{2}},\quad\varrho=h^{\frac{\varpi\pi}{2\omega}}=h^{\frac{\pi}{2}},\]
so, substituting and setting \(\alpha=\alpha\frac{\varpi}{2}\) in (204), (205), we get
\[\begin{aligned} \varphi\left(\alpha\frac{\omega}{2}\right)&=2\frac{\pi}{\omega}\left\{\frac{h^{\frac{\alpha\pi}{2}}-h^{-\frac{\alpha\pi}{2}}}{h^{\frac{\pi}{2}}+h^{-\frac{\pi}{2}}}-\frac{h^{\frac{3\alpha\pi}{2}}-h^{-\frac{3\alpha\pi}{2}}}{h^{\frac{3\pi}{2}}+h^{-\frac{3\pi}{2}}}+\frac{h^{\frac{5\alpha\pi}{2}}-h^{-\frac{5\alpha\pi}{2}}}{h^{\frac{5\pi}{2}}+h^{-\frac{5\pi}{2}}}-\cdots\right\},\\ F\left(\alpha\frac{\omega}{2}\right)&=2\frac{\pi}{\omega}\left\{\frac{h^{\frac{\alpha\pi}{2}}+h^{-\frac{\alpha\pi}{2}}}{h^{\frac{\pi}{2}}-h^{-\frac{\pi}{2}}}-\frac{h^{\frac{3\alpha\pi}{2}}+h^{-\frac{3\alpha\pi}{2}}}{h^{\frac{3\pi}{2}}-h^{-\frac{3\pi}{2}}}+\frac{h^{\frac{5\alpha\pi}{2}}+h^{-\frac{5\alpha\pi}{2}}}{h^{\frac{5\pi}{2}}-h^{-\frac{5\pi}{2}}}-\cdots\right\},\\ \varphi\left(\alpha\frac{\omega}{2}\right)&=\frac{4\pi}{\omega}\left\{\sin\left(\alpha\frac{\pi}{2}\right)\frac{h^{\frac{\pi}{2}}}{1+h^\pi}-\sin\left(3\alpha\frac{\pi}{2}\right)\frac{h^{3\frac{\pi}{2}}}{1+h^{3\pi}}+\sin\left(5\alpha\frac{\pi}{2}\right)\frac{h^{5\frac{\pi}{2}}}{1+h^{5\pi}}-\cdots\right\},\\ f\left(\alpha\frac{\omega}{2}\right)&=\frac{4\pi}{\omega}\left\{\cos\left(\alpha\frac{\pi}{2}\right)\frac{h^{\frac{\pi}{2}}}{h^\pi-1}-\cos\left(3\alpha\frac{\pi}{2}\right)\frac{h^{3\frac{\pi}{2}}}{h^{3\pi}-1}+\cos\left(5\alpha\frac{\pi}{2}\right)\frac{h^{5\frac{\pi}{2}}}{h^{5\pi}-1}-\cdots\right\}. \end{aligned}\]
The functions \(\varphi\), \(f\), \(F\) are determined by the equations
\[\begin{gathered} \alpha\frac{\omega}{2}=\int_0^x\frac{dx}{\sqrt{1-x^4}};\quad\frac{\omega}{2}=\int_0^1\frac{dx}{\sqrt{1-x^4}};\\ x=\varphi\left(\alpha\frac{\omega}{2}\right);\quad\sqrt{1-x^2}=f\left(\alpha\frac{\omega}{2}\right);\quad\sqrt{1+x^2}=F\left(\alpha\frac{\omega}{2}\right). \end{gathered}\]

If we set \(\alpha=0\) in the last two formulas and note that the value of \(\frac{\varphi\left[\alpha\frac{\omega}{2}\right]}{\sin\left[\alpha\frac{\pi}{2}\right]}\) is then equal to \(\frac{\omega}{\pi}\), and that of \(\frac{\sin\left[m\alpha\frac{\pi}{2}\right]}{\sin\left[\alpha\frac{\pi}{2}\right]}\) is equal to \(m\), we find
\[\begin{gathered} \frac{\omega}{2}=2\pi\left\{\frac{h^{\frac{\pi}{2}}}{h^\pi-1}-\frac{h^{\frac{3\pi}{2}}}{h^{3\pi}-1}+\frac{h^{\frac{5\pi}{2}}}{h^{5\pi}-1}-\cdots\right\}=\int_0^1\frac{dx}{\sqrt{1-x^4}},\\ \frac{\omega^2}{4}=\pi^2\left\{\frac{h^{\frac{\pi}{2}}}{h^\pi+1}-3\frac{h^{\frac{3\pi}{2}}}{h^{3\pi}+1}+5\frac{h^{\frac{5\pi}{2}}}{h^{5\pi}+1}-\cdots\right\}=\left(\int_0^1\frac{dx}{\sqrt{1-x^4}}\right)^2. \end{gathered}\]

\NFolio{I}{352}\Head{\SecMark{I-16-s243}{§ VIII. Algebraic expression for the function φ(ω/n ) when e=c=1. Application to the lemniscate*The first part of this memoir, containing the first seven sections, appeared in the second volume of the Journal für die reine und angewandte Mathematik; the second part is in the third volume. Editors' note..}§ VIII.}
\Head{\emph{Algebraic expression for the function \(\varphi\left(\frac{\omega}{n}\right)\) when \(e=c=1\). Application to the lemniscate}\Fn{The first part of this memoir, containing the first seven sections, appeared in the second volume of the Journal für die reine und angewandte Mathematik; the second part is in the third volume. \Right{Editors' note.}}.}
\Head{34.}
In the fifth section we dealt with the equation \(P_n=0\), on which the functions \(\varphi\left(\frac{\omega}{n}\right)\) and \(\varphi\left(\frac{\varpi i}{n}\right)\) depend. This equation, taken in its full generality, hardly appears to be algebraically solvable for arbitrary values of \(e\) and \(c\). Nevertheless, there are particular cases in which we can solve it completely and thus find algebraic expressions for the quantities \(\varphi\left(\frac{\omega}{n}\right)\) and \(\varphi\left(\frac{\varpi i}{n}\right)\) as functions of \(e\) and \(c\). This always happens if \(\varphi\left(\frac{\varpi i}{n}\right)\) can be expressed rationally in terms of \(\varphi\left(\frac{\omega}{n}\right)\) and known quantities, which is the case for infinitely many values of \(\frac{c}{e}\). In all these cases the equation \(P_n=0\) can be solved by one and the same uniform method, which applies to infinitely many other equations of all degrees. I will explain this method in a separate memoir, and for the moment I will confine myself to the simplest case, which comes from supposing \(e=c=1\) and \(n=4\nu+1\). In this case we have
\[\begin{gathered} \alpha=\int_0\frac{dx}{\sqrt{1-x^4}},\quad\text{where}\quad x=\varphi\alpha,\\ f\alpha=\sqrt{1-\varphi^2\alpha},\quad F\alpha=\sqrt{1+\varphi^2\alpha}. \end{gathered}\tag{208}\]
Likewise,
\[\varphi(\alpha i)=i.\varphi\alpha,\tag{209}\]
as we see by putting \(xi\) in place of \(x\). This formula then gives \NFolio{I}{353}\[f(\alpha i)=F\alpha;\quad F(\alpha i)=f\alpha.\tag{210}\]
Since the two quantities \(e\) and \(c\) are equal, clearly the same is true of the two quantities we denoted by \(\omega\) and \(\varpi\). Indeed, we have
\[\frac{\omega}{2}=\frac{\varpi}{2}=\int_0^1\frac{dx}{\sqrt{1-x^4}}.\tag{211}\]

\Head{35.}
Putting \(\beta i\) in place of \(\beta\) in formulas (10) and taking account of equations (209) and (210), we get
\[\left\{\begin{aligned} \varphi(\alpha+\beta i)&=\frac{\varphi\alpha.f\beta.F\beta+i.\varphi\beta.f\alpha.F\alpha}{1-\varphi^2\alpha.\varphi^2\beta},\\ f(\alpha+\beta i)&=\frac{f\alpha.F\beta-i.\varphi\alpha.\varphi\beta.F\alpha.f\beta}{1-\varphi^2\alpha.\varphi^2\beta},\\ F(\alpha+\beta i)&=\frac{F\alpha.f\beta+i.\varphi\alpha.\varphi\beta.f\alpha.F\beta}{1-\varphi^2\alpha.\varphi^2\beta}. \end{aligned}\right.\tag{212}\]

So to find the functions \(\varphi\), \(f\), \(F\) for any imaginary value of the variable, it is enough to know their values for real values of the variable.

Supposing \(\alpha=m\delta\), \(\beta=\mu\delta\), we see that \(\varphi(m+\mu i)\delta\), \(f(m+\mu i)\delta\), \(F(m+\mu i)\delta\) can be expressed rationally in terms of the following six functions:
\[\begin{gathered} \varphi(m\delta),\quad\varphi(\mu\delta),\quad f(m\delta),\\ f(\mu\delta),\quad F(m\delta),\quad F(\mu\delta), \end{gathered}\]
and hence also as rational functions of the three functions \(\varphi\delta\), \(f\delta\), \(F\delta\), if \(m\) and \(\mu\) are integers. If we carry out this calculation, we also see without difficulty that when \(m+\mu\) is an odd number, we have
\[\varphi(m+\mu i)\delta=\varphi\delta.T,\]
where \(T\) is a rational function of \((\varphi\delta)^2\), \((f\delta)^2\), \((F\delta)^2\), that is, of \((\varphi\delta)^2\). So, setting \(\varphi\delta=x\), we have
\[\varphi(m+\mu i)\delta=x.\psi(x^2).\]

\NFolio{I}{354}On changing \(\delta\) to \(\delta i\), \(\varphi\delta\) changes to \(\varphi(\delta i)=i.\varphi\delta=ix\), and the function \(\varphi(m+\mu i)\delta\) to \(i\varphi(m+\mu i)\delta\), so
\[\varphi(m+\mu i)\delta=x.\psi(-x^2).\]
Consequently we must have \(\psi(-x^2)=\psi(x^2)\), which shows that the function \(\psi(x^2)\) contains only powers of the form \(x^{4n}\). So we have
\[\varphi(m+\mu i)\delta=x.T,\tag{213}\]
where \(T\) is a rational function of \(x^4\).

Let us find, for example, the expression for \(\varphi(2+i)\delta\) in terms of \(x\). By formulas (212), setting \(\alpha=2\delta\) and \(\beta=\delta\), we have
\[\varphi(2+i)\delta=\frac{\varphi(2\delta).f\delta.F\delta+i\varphi\delta.f(2\delta).F(2\delta)}{1-(\varphi2\delta)^2.\varphi^2\delta}.\]
Now formulas (10) give
\[\varphi(2\delta)=\frac{2\varphi\delta.f\delta.F\delta}{1+(\varphi\delta)^4};\quad f(2\delta)=\frac{(f\delta)^2-(\varphi\delta)^2.(F\delta)^2}{1+(\varphi\delta)^4};\quad F(2\delta)=\frac{(F\delta)^2+(\varphi\delta)^2.(f\delta)^2}{1+(\varphi\delta)^4},\]
that is, noting that \(\varphi\delta=x\), \(f\delta=\sqrt{1-x^2}\) and \(F\delta=\sqrt{1+x^2}\),
\[\varphi(2\delta)=\frac{2x\sqrt{1-x^4}}{1+x^4};\quad f(2\delta)=\frac{1-2x^2-x^4}{1+x^4};\quad F(2\delta)=\frac{1+2x^2-x^4}{1+x^4}.\]
Substituting these values and simplifying, we get
\[\varphi(2+i)\delta=x\frac{2-2x^8+i(1-6x^4+x^8)}{1-2x^4+5x^8}=xi\frac{1-2i-x^4}{1-(1-2i)x^4}.\tag{215}\]

\Head{\emph{Algebraic expression for \(\varphi\left(\frac{\omega}{4\nu+1}\right)\).}}
\Head{36.}
As we know, the number \(4\nu+1\) can be written as a sum of two squares. So we can suppose
\[\alpha^2+\beta^2=4\nu+1=(\alpha+\beta i)(\alpha-\beta i).\]
We will first find the value of \(\varphi\left(\frac{\omega}{\alpha+\beta i}\right)\), for once we have it, we can easily deduce the value of \(\varphi\left(\frac{\omega}{4\nu+1}\right)\).

\NFolio{I}{355}Since the sum of the two squares \(\alpha^2\) and \(\beta^2\) is odd, one of the numbers \(\alpha\) and \(\beta\) is even and the other odd. So the sum \(\alpha+\beta\) is odd. Thus by formula (213) we have
\[\varphi(\alpha+\beta i)\delta=x\frac{T}{S},\tag{216}\]
where \(T\) and \(S\) are integral functions of \(x^4=(\varphi\delta)^4\). If we suppose \(\delta=\frac{\omega}{\alpha+\beta i}\), the left-hand side of equation (216) reduces to zero, and consequently \(x=\varphi\left(\frac{\omega}{\alpha+\beta i}\right)\) is a root of the equation
\[T=0.\tag{217}\]
So we find the value of \(\varphi\left(\frac{\omega}{\alpha+\beta i}\right)\) by solving this equation.

First, we can find all the roots of the equation \(T=0\) by means of the function \(\varphi\), as follows. If \(T=0\), we must have
\[\varphi(\alpha+\beta i)\delta=0,\]
from which we get, by (27),
\[(\alpha+\beta i)\delta=m\omega+\mu\varpi i=(m+\mu i)\omega,\]
and from this
\[\delta=\frac{m+\mu i}{\alpha+\beta i}\omega\]
and
\[x=\varphi\left(\frac{m+\mu i}{\alpha+\beta i}\omega\right).\tag{218}\]
This expression consequently contains all the roots of the equation \(T=0\). We find them by giving \(m\) and \(\mu\) all integer values from \(-\infty\) to \(+\infty\).

Now I say that the values of \(x\) that are different from one another can be represented by the formula
\[x=\varphi\left(\frac{\varrho\omega}{\alpha+\beta i}\right),\tag{218'}\]
where \(\varrho\) takes all integer values from \(-\frac{\alpha^2+\beta^2-1}{2}\) to \(+\frac{\alpha^2+\beta^2-1}{2}\). To prove it, let \(\lambda\) and \(\lambda'\) be two integers satisfying the indeterminate equation
\[\alpha.\lambda'-\beta.\lambda=1.\]
\NFolio{I}{356}Let \(t\) also be an indeterminate integer, and set
\[k=\mu\lambda+t\alpha,\quad k'=-\mu\lambda'-t\beta.\]
We easily deduce
\[\mu+\beta k+\alpha k'=0,\]
and if we set
\[\varrho=m+\alpha k-\beta k',\]
we easily verify the equation
\[\frac{m+\mu i}{\alpha+\beta i}=\frac{\varrho}{\alpha+\beta i}-k-k'i.\]
From this we get
\[\varphi\left(\frac{m+\mu i}{\alpha+\beta i}\omega\right)=\varphi\left(\frac{\varrho\omega}{\alpha+\beta i}-k\omega-k'\omega i.\right)\]
Now by relation (22) the right-hand side reduces to
\[(-1)^{-k-k'}\varphi\left(\frac{\varrho\omega}{\alpha+\beta i}\right),\]
so
\[\varphi\left(\frac{m+\mu i}{\alpha+\beta i}\omega\right)=(-1)^{-k-k'}\varphi\left(\frac{\varrho\omega}{\alpha+\beta i}\right)=\varphi\left(\frac{\pm\varrho\omega}{\alpha+\beta i}\right).\]
Now substituting the values of \(k\) and \(k'\) in the expression for \(\varrho\) gives
\[\varrho=m+\mu(\lambda\alpha+\lambda'\beta)+t(\alpha^2+\beta^2),\]
from which we see that we can take \(t\) so that \(\varrho\), whether positive or negative, is less in magnitude than \(\frac{\alpha^2+\beta^2}{2}\). So, etc.

All the roots of the equation \(T=0\) are represented by formula (218'); now all these roots are different from one another. For if, for example, we had
\[\varphi\left(\frac{\varrho\omega}{\alpha+\beta i}\right)=\varphi\left(\frac{\varrho'\omega}{\alpha+\beta i}\right),\]
then by formula (31), noting that \(\varpi=\omega\), we would have
\[\frac{\varrho\omega}{\alpha+\beta i}=(-1)^{m+n}\frac{\varrho'\omega}{\alpha+\beta i}+(m+ni)\omega,\]
giving
\[\alpha n+\beta m=0;\quad \varrho=(-1)^{m+n}\varrho'+\alpha m-\beta n.\]
\NFolio{I}{357}The first of these equations gives \(n=-\beta t\); \(m=\alpha t\), where \(t\) is an indeterminate integer. By these relations the expression for \(\varrho\) would become
\[\varrho=(-1)^{m+n}\varrho'+(\alpha^2+\beta^2)t,\]
from which we get
\[\frac{\varrho\pm\varrho'}{\alpha^2+\beta^2}=t.\]
This is impossible, for we must remember that \(\varrho\), \(\varrho'\) are both less than \(\frac{\alpha^2+\beta^2}{2}\). So there are \(\alpha^2+\beta^2-1\) different roots of the equation \(T=0\). We still have to see whether the equation has equal roots. Differentiating equation (216) and noting that \(d\varphi\alpha=d\alpha.f\alpha.F\alpha\), we get
\[\begin{aligned}(\alpha+\beta i).f(\alpha+\beta i)\delta.F(\alpha+\beta i)\delta.S+\left(\frac{dS}{d\delta}\right)\cdot\varphi(\alpha+\beta i)\delta&\\=x\frac{dT}{dx}\cdot f\delta.F\delta+T.f\delta.F\delta.&.\end{aligned}\]
Now if \(T\) has equal factors, \(T\) and \(\frac{dT}{dx}\) must be zero at the same time, so the preceding equation gives
\[S.f(\alpha+\beta i)\delta.F(\alpha+\beta i)\delta=0.\]
Now we have \(\varphi(\alpha+\beta i)\delta=0\), so \(f(\alpha+\beta i)\delta=\pm 1=F(\alpha+\beta i)\delta\), and consequently
\[S=0.\]
This is impossible, for we suppose, as we may, that \(T\) and \(S\) have no common factors. This shows that the equation
\[T=0\]
is of degree \(\alpha^2+\beta^2-1\) in \(x\), and has as its roots the quantities
\[\pm\varphi\left(\frac{\omega}{\alpha+\beta i}\right),\quad \pm\varphi\left(\frac{2\omega}{\alpha+\beta i}\right),\cdots\pm\varphi\left(\frac{\alpha^2+\beta^2-1}{2}\cdot\frac{\omega}{\alpha+\beta i}\right).\]
Setting \(x^2=r\), we get an equation
\[R=0\tag{219}\]
of degree \(\frac{\alpha^2+\beta^2-1}{2}=2\nu\), whose roots are \NFolio{I}{358}\[\varphi^2(\delta), \varphi^2(2\delta), \varphi^2(3\delta)\ldots\varphi^2(2\nu\delta),\tag{220}\]
where for brevity we have put \(\delta=\frac{\omega}{\alpha+\beta i}\).

With this settled, we can easily solve the equation \(R=0\) by Mr. Gauss's method.

Let \(\varepsilon\) be a primitive root of \(\alpha^2+\beta^2\). I say that we can express the roots as follows:
\[\varphi^2(\delta), \varphi^2(\varepsilon\delta), \varphi^2(\varepsilon^2\delta), \varphi^2(\varepsilon^3\delta)\ldots\varphi^2(\varepsilon^{2\nu-1}\delta).\tag{221}\]
For, setting
\[\varepsilon^m=\pm a_m+t(\alpha^2+\beta^2),\tag{222}\]
where \(a_m\) is less than \(\frac{\alpha^2+\beta^2}{2}\), we have
\[\varphi(\varepsilon^m\delta)=\varphi\left(\pm a_m\delta+\frac{t(\alpha^2+\beta^2)}{\alpha+\beta i}\omega\right)=\varphi[\pm a_m\delta+t(\alpha-\beta i)\omega],\]
or, by formula (22),
\[\varphi(\varepsilon^m\delta)=\pm\varphi(a_m\delta),\]
and hence
\[\varphi^2(\varepsilon^m\delta)=\varphi^2(a_m\delta).\]
I say now that all the numbers \(1\), \(a_1\), \(a_2\), \(a_3,\ldots a_{2\nu-1}\) are unequal. For suppose, for example, that \(a_m=a_n\). We have
\[\varepsilon^n=\pm a_m+t'(\alpha^2+\beta^2).\tag{223}\]
Eliminating \(a_m\) from the two equations (222) and (223) gives
\[\frac{\varepsilon^m\pm\varepsilon^n}{\alpha^2+\beta^2}=\text{an integer}.\]
So, multiplying by \(\varepsilon^m\mp\varepsilon^n\), we find that \(\frac{\varepsilon^{2m}-\varepsilon^{2n}}{\alpha^2+\beta^2}\) is an integer, and hence so is \(\frac{\varepsilon^{2m-2n}-1}{\alpha^2+\beta^2}\). This is impossible, for \(\varepsilon\) is a primitive root of \(\alpha^2+\beta^2\), and \(2m-2n\) is less than \(\alpha^2+\beta^2-1\). So the \(2\nu\) numbers \(1\), \(a_1\), etc. are different from one another and consequently, taken in a different order, are the same as the following:
\[1, 2, 3, 4\ldots 2\nu.\]
We see from the formula \(\varphi^2(\varepsilon^m\delta)=\varphi^2(a_m\delta)\) that the quantities (220) and (221) coincide, but in a different order.

\NFolio{I}{359}Now we can solve the equation \(R=0\) in exactly the same way as equation (106). We find, by (116),
\[\begin{aligned}\varphi^2(\varepsilon^m\delta)=\frac{1}{2\nu}\Bigl(+A+\theta^{-m}.v^{\frac{1}{2\nu}}+s_2\theta^{-2m}.v^{\frac{2}{2\nu}}+\cdots&\\+s_{2\nu-1}\theta^{-(2\nu-1)m}.v^{\frac{2\nu-1}{2\nu}}\Bigr),&,\end{aligned}\tag{224}\]
where \(\theta\) is an imaginary root of the equation \(\theta^{2\nu}-1=0\), and \(v\), \(s_2\), \(s_3,\ldots s_{2\nu-1}\), \(A\) are determined by the expressions
\[\begin{aligned}v&=[\varphi^2(\delta)+\theta.\varphi^2(\varepsilon\delta)+\theta^2.\varphi^2(\varepsilon^2\delta)+\cdots+\theta^{2\nu-1}.\varphi^2(\varepsilon^{2\nu-1}\delta)]^{2\nu},\\s_k&=\frac{\varphi^2(\delta)+\theta^k.\varphi^2(\varepsilon\delta)+\theta^{2k}.\varphi^2(\varepsilon^2\delta)+\cdots+\theta^{(2\nu-1)k}.\varphi^2(\varepsilon^{2\nu-1}\delta)}{[\varphi^2(\delta)+\theta.\varphi^2(\varepsilon\delta)+\theta^2\varphi^2(\varepsilon^2\delta)+\cdots+\theta^{2\nu-1}.\varphi^2(\varepsilon^{2\nu-1}\delta)]^k},\\A&=\varphi^2(\delta)+\varphi^2(\varepsilon\delta)+\varphi^2(\varepsilon^2\delta)+\cdots+\varphi^2(\varepsilon^{2\nu-1}\delta),\end{aligned}\]
which, by the procedure on pp. 312, 313, 314, can be expressed \emph{rationally} in terms of the coefficients of the equation \(R=0\). These coefficients are of the form \(A+Bi\), where \(A\) and \(B\) are rational numbers. So formula (224) gives the algebraic expression for all the roots of the equation \(R=0\), and consequently the values of the functions
\[\varphi\left(\frac{\omega}{\alpha+\beta i}\right),\quad \varphi\left(\frac{2\omega}{\alpha+\beta i}\right),\cdots\varphi\left(\frac{(2\nu-1)\omega}{\alpha+\beta i}\right),\quad \varphi\left(\frac{2\nu\omega}{\alpha+\beta i}\right).\]

\Head{37.}
Having found the value of \(\varphi\left(\frac{m\omega}{\alpha+\beta i}\right)\) from what precedes, we deduce the value of the function
\[\varphi\left(\frac{\omega}{\alpha^2+\beta^2}\right)=\varphi\left(\frac{\omega}{4\nu+1}\right)\]
as follows. The value of \(\varphi\left(\frac{m\omega}{\alpha+\beta i}\right)\) gives that of \(\varphi\left(\frac{m\omega}{\alpha-\beta i}\right)\) just by changing \(i\) to \(-i\). From this we get the value of \(\varphi\left(\frac{m\omega}{\alpha+\beta i}+\frac{m\omega}{\alpha-\beta i}\right)\) by formula (10), namely
\[\begin{aligned}&\varphi\left(\frac{m\omega}{\alpha+\beta i}+\frac{m\omega}{\alpha-\beta i}\right)\\&\quad=\frac{\varphi\left(\frac{m\omega}{\alpha+\beta i}\right)\sqrt{1-\varphi^4\left(\frac{m\omega}{\alpha-\beta i}\right)}+\varphi\left(\frac{m\omega}{\alpha-\beta i}\right)\cdot\sqrt{1-\varphi^4\left(\frac{m\omega}{\alpha+\beta i}\right)}}{1+\varphi^2\left(\frac{m\omega}{\alpha+\beta i}\right)\cdot\varphi^2\left(\frac{m\omega}{\alpha-\beta i}\right)}.\end{aligned}\tag{226}\]
\NFolio{I}{360}Now
\[\frac{m\omega}{\alpha+\beta i}+\frac{m\omega}{\alpha-\beta i}=\frac{2m\alpha\omega}{\alpha^2+\beta^2}=\frac{2m\alpha\omega}{4\nu+1},\]
so we have the value of the function
\[\varphi\left(\frac{2m\alpha\omega}{4\nu+1}\right).\]

Now to find the value of \(\varphi\left(\frac{n\omega}{4\nu+1}\right)\), where \(n\) has any definite value, it is enough to determine \(m\) and \(t\) so that
\[n=2m\alpha-(4\nu+1)t,\]
which is always possible, since the two numbers \(2\alpha\) and \(4\nu+1\) are relatively prime. For then we get
\[\varphi\left(\frac{2m\alpha\omega}{4\nu+1}\right)=\varphi\left(\frac{n\omega}{4\nu+1}+t\omega\right)=(-1)^t\varphi\left(\frac{n\omega}{4\nu+1}\right).\]
Setting \(n=1\), for example, we get the value of \(\varphi\left(\frac{\omega}{4\nu+1}\right)\).

\Head{38.}
The case in which \(4\nu+1\) has the form \(1+2^n\) is the most remarkable, for then the expression for \(\varphi\left(\frac{\omega}{4\nu+1}\right)\) contains only square roots. For in this case we have \(2\nu=2^{n-1}\), and hence formula (224) shows that we can deduce \(\varphi(\varepsilon^m\delta)\) from \(\theta\) and \(v\) by extracting only square roots. Now \(v\) is a rational function of \(\theta\) and \(\sqrt{-1}\), and \(\theta\) is determined by the equation \(\theta^{2^{n-1}}=1\), from which we get \(\theta\) by means of square roots. So we also find \(v\) and the function
\[\varphi(\varepsilon^m\delta)=\varphi\left(\frac{a_m\omega}{\alpha+\beta i}\right).\]
Knowing \(\varphi\left(\frac{m\omega}{\alpha+\beta i}\right)\) in this way, we likewise get \(\varphi\left(\frac{m\omega}{\alpha-\beta i}\right)\), and from this, by formula (226), the value of \(\varphi\left(\frac{n\omega}{\alpha^2+\beta^2}\right)=\varphi\left(\frac{n\omega}{4\nu+1}\right)\), by extracting square roots.

\NFolio{I}{361}\Head{39.}
Another case in which the value of \(\varphi\left(\frac{m\omega}{n}\right)\) can be found by means of square roots is when \(n\) is a power of 2, as we saw in no. 13. So we know the function \(\varphi\left(\frac{m\omega}{2^n}\right)\), and we likewise know the function \(\varphi\left(\frac{m\omega}{1+2^n}\right)\) if \(1+2^n\) is a prime number.

Now let \(1+2^{n_1}\), \(1+2^{n_2},\ldots 1+2^{n_\mu}\) be several prime numbers. We know the functions
\[\varphi\left(\frac{m\omega}{2^n}\right),\quad \varphi\left(\frac{m_1\omega}{1+2^{n_1}}\right),\quad \varphi\left(\frac{m_2\omega}{1+2^{n_2}}\right),\cdots\varphi\left(\frac{m_\mu\omega}{1+2^{n_\mu}}\right),\]
and hence the function
\[\begin{aligned}\varphi\left(\frac{m}{2^n}+\frac{m_1}{1+2^{n_1}}+\frac{m_2}{1+2^{n_2}}+\cdots+\frac{m_\mu}{1+2^{n_\mu}}\right)\omega&\\=\varphi\left(\frac{m'\omega}{2^n(1+2^{n_1})(1+2^{n_2})\cdots(1+2^{n_\mu})}\right),&,\end{aligned}\]
where \(m'\) is an integer that, because of the indeterminates \(m\), \(m_1\), \(m_2,\ldots m_\mu\), can have any value. We can therefore state the following theorem: “The value of the function \(\varphi\left(\frac{m\omega}{n}\right)\) can be expressed by means of \emph{square roots} whenever \(n\) is a number of the form \(2^n\) or a prime number of the form \(1+2^n\), or even a product of several numbers of these two forms.”

\Head{40.}
\FigLemniscate
Applying what precedes to the lemniscate, we arrive at the theorem stated in no. 22.

If the arc is \(AM=\alpha\), the chord \(AM=x\), and the angle \(MAP=\theta\), we have
\[d\alpha=\frac{dx}{\sqrt{1-x^4}}.\]
\NFolio{I}{362}For the polar equation of the lemniscate is
\[x=\sqrt{\cos 2\theta},\]
which gives
\[d\theta=-\frac{dx.\sqrt{\cos 2\theta}}{\sin 2\theta}\]
and
\[d\alpha^2=dx^2+x^2d\theta^2,\]
so
\[d\alpha^2=dx^2\left(1+\frac{x^2\cos 2\theta}{(\sin 2\theta)^2}\right).\]
But from the equation \(x=\sqrt{\cos 2\theta}\) we get \(\cos 2\theta=x^2\), \(\cos^2 2\theta=x^4\), \(1-\cos^2 2\theta=1-x^4=(\sin 2\theta)^2\), so
\[d\alpha^2=dx^2\left(1+\frac{x^4}{1-x^4}\right)=\frac{dx^2}{1-x^4},\]
and hence
\[d\alpha=\frac{dx}{\sqrt{1-x^4}}\]
and
\[x=\varphi\alpha.\]

If we suppose \(x=1\), we have \(\alpha=AMB=\frac{\omega}{2}\). So the circumference is \(AMBN=\omega\). Now suppose we want to divide this circumference into \(n\) equal parts, and let the arc be \(AM=\frac{m}{n}\cdot AMBN=\frac{m}{n}\omega\). We have
\[AM=\varphi\left(\frac{m\omega}{n}\right).\]
So we have the chord, and hence the \(m\)\emph{th} point of division, if we know the function \(\varphi\left(\frac{m\omega}{n}\right)\). Now this is always the case when \(n\) can be decomposed into prime numbers of the form \(2\) and \(1+2^n\), as we saw in the preceding article. So in this case we can construct the points of division with ruler and compass alone, or, what comes to the same thing, by intersecting straight lines and circles.

\NFolio{I}{363}\Head{\SecMark{I-16-s276}{§ IX. Use of the functions φ, f, F in the transformation of elliptic functions.}§ IX.}
\Head{\emph{Use of the functions \(\varphi\), \(f\), \(F\) in the transformation of elliptic functions.}}
\Head{41.}
Mr. Legendre showed in his Exercices de calc. int. how the integral \(\int\frac{d\varphi}{\sqrt{1-c^2\sin^2\varphi}}\), which becomes \(\int\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\) on setting \(\sin\varphi=x\), can be transformed into other integrals of the same form, with a different modulus. I have been able to generalize this theory by the following theorem:

If we denote by \(\alpha\) the quantity \(\frac{(m+\mu)\omega+(m-\mu)\varpi i}{2n+1}\), where at least one of the two integers \(m\) and \(\mu\) is relatively prime to \(2n+1\), we have
\[\left\{\begin{aligned}&\int\frac{dy}{\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}}=\pm a\int\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}},\\&\text{where}\\&y=f.x.\frac{(\varphi^2\alpha-x^2)(\varphi^2 2\alpha-x^2)\cdots(\varphi^2n\alpha-x^2)}{(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^2 2\alpha.x^2)\cdots(1+e^2c^2\varphi^2n\alpha.x^2)},\\&\frac{1}{c_1}=\frac{f}{c}\left[\varphi\left(\frac{\omega}{2}+\alpha\right).\varphi\left(\frac{\omega}{2}+2\alpha\right)\ldots\varphi\left(\frac{\omega}{2}+n\alpha\right)\right]^2,\\&\frac{1}{e_1}=\frac{f}{e}\left[\varphi\left(\frac{\varpi i}{2}+\alpha\right).\varphi\left(\frac{\varpi i}{2}+2\alpha\right)\ldots\varphi\left(\frac{\varpi i}{2}+n\alpha\right)\right]^2,\\&a=f.(\varphi\alpha.\varphi 2\alpha.\varphi 3\alpha\ldots\varphi n\alpha)^2,\end{aligned}\right.\tag{227}\]
with \(f\) an indeterminate, so that there is only one relation between the quantities \(c_1\), \(e_1\), \(c\), \(e\). The quantities \(e^2\) and \(c^2\) may be positive or negative.

By this theorem we can find infinitely many transformations that differ from one another and from Mr. Legendre's.

\Head{42.}
Let \(m\) and \(\mu\) be two integers, and for brevity set
\[\alpha=\frac{(m+\mu)\omega+(m-\mu)\varpi i}{2n+1},\tag{228}\]
\NFolio{I}{364}where we suppose that one of the two numbers \(m\), \(\mu\) is relatively prime to \(2n+1\).

If \(\theta\) denotes any quantity, we get by formula (22)
\[\varphi[\theta+(2n+1)\alpha]=\varphi\theta.\tag{229}\]
Putting \(\theta-n\alpha\) in place of \(\theta\), we get
\[\varphi[\theta+(n+1)\alpha]=\varphi(\theta-n\alpha).\tag{230}\]

With this settled, consider the following expression:
\[\varphi_1\theta=\varphi\theta+\varphi(\theta+\alpha)+\cdots+\varphi(\theta+n\alpha)+\cdots+\varphi(\theta+2n\alpha).\tag{231}\]
Putting \(\theta+\alpha\) in place of \(\theta\) gives, by equation (229),
\[\varphi_1(\theta+\alpha)=\varphi_1\theta,\tag{232}\]
so if \(m\) denotes any integer,
\[\varphi_1(\theta+m\alpha)=\varphi_1\theta.\tag{233}\]

By equation (230) we can write the expression for \(\varphi_1\theta\) as follows:
\[\begin{aligned}\varphi_1\theta=\varphi\theta+\varphi(\theta+\alpha)+\varphi(\theta-\alpha)+\varphi(\theta+2\alpha)+\varphi(\theta-2\alpha)+\cdots&\\+\varphi(\theta+n\alpha)+\varphi(\theta-n\alpha),&,\end{aligned}\tag{234}\]
or, by the formula
\[\varphi(\theta+\nu\alpha)+\varphi(\theta-\nu\alpha)=\frac{2\varphi\theta.f(\nu\alpha)F(\nu\alpha)}{1+e^2c^2(\varphi\theta)^2(\varphi\nu\alpha)^2},\]
\[\begin{aligned}&\varphi_1\theta=\varphi\theta\\&\quad+\frac{2\varphi\theta.f\alpha.F\alpha}{1+e^2c^2\varphi^2\alpha.\varphi^2\theta}+\frac{2\varphi\theta.f2\alpha.F2\alpha}{1+e^2c^2\varphi^2 2\alpha.\varphi^2\theta}+\cdots+\frac{2\varphi\theta.fn\alpha.Fn\alpha}{1+e^2c^2\varphi^2n\alpha.\varphi^2\theta}.\end{aligned}\tag{235}\]
On setting \(\varphi\theta=x\), \(\varphi_1\theta\) becomes a rational function of \(x\). Denoting it by \(\psi x\), we have
\[\psi x=x.\left(1+\frac{2f\alpha.F\alpha}{1+e^2c^2\varphi^2\alpha.x^2}+\cdots+\frac{2fn\alpha.Fn\alpha}{1+e^2c^2\varphi^2n\alpha.x^2}\right).\tag{236}\]

\Head{43.}
Now let \(\varepsilon\) be any quantity. I say that we have \NFolio{I}{365}\[1-\frac{\psi x}{\varphi_1\varepsilon}=\frac{\left(1-\frac{x}{\varphi\varepsilon}\right)\left(1-\frac{x}{\varphi(\varepsilon+\alpha)}\right)\left(1-\frac{x}{\varphi(\varepsilon+2\alpha)}\right)\cdots\left(1-\frac{x}{\varphi(\varepsilon+2n\alpha)}\right)}{(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^2 2\alpha.x^2)\cdots(1+e^2c^2\varphi^2n\alpha.x^2)}.\tag{237}\]
For it is clear that the function
\[R=\left(1-\frac{\psi x}{\varphi_1\varepsilon}\right)(1+e^2c^2\varphi^2\alpha.x^2)\ldots(1+e^2c^2\varphi^2n\alpha.x^2)\tag{238}\]
is an integral function of degree \(2n+1\). But on setting \(x=\varphi\varepsilon\), \(\psi x\) becomes equal to \(\varphi_1\varepsilon\), and hence \(R\) reduces to zero for this value of \(x\). Likewise, on setting \(x=\varphi(\varepsilon+m\alpha)\), where \(m\) is an integer, we have \(\psi x=\varphi_1(\varepsilon+m\alpha)\), or, by equation (233), \(\psi x=\varphi_1\varepsilon\). So \(1-\frac{\psi x}{\varphi_1\varepsilon}=0\), and consequently \(x=\varphi(\varepsilon+m\alpha)\) is a root of the equation \(R=0\), whatever the integer \(m\) may be. Now in general all the quantities
\[\varphi\varepsilon, \varphi(\varepsilon+\alpha), \varphi(\varepsilon+2\alpha),\ldots\varphi(\varepsilon+2n\alpha)\tag{239}\]
are different from one another. For if we had
\[\varphi(\varepsilon+m'\alpha)=\varphi(\varepsilon+\mu'\alpha),\]
it would follow by formula (31) that
\[\varepsilon+m'\alpha=(-1)^{k+k'}(\varepsilon+\mu'\alpha)+k\omega+k'\varpi i,\]
giving
\[\begin{aligned}&k+k'=2k'',\\&k=k''+l,\quad k'=k''-l,\\&(m'-\mu')\alpha=(k''+l)\omega+(k''-l)\varpi i.\end{aligned}\]
From this, substituting the value \(\alpha=\frac{(m+\mu)\omega+(m-\mu)\varpi i}{2n+1}\), we get
\[\begin{aligned}&(m'-\mu')(m+\mu)=(2n+1)(k''+l),\\&(m'-\mu')(m-\mu)=(2n+1)(k''-l)\end{aligned}\]
and
\[m'-\mu'=(2n+1)\frac{k''}{m}=(2n+1)\frac{l}{\mu},\]
an equation that gives a contradiction, because we have supposed that one of the two numbers \(m\) and \(\mu\) is relatively prime to \(2n+1\), and \(m'-\mu'\) is always less than \(2n+1\). Now, since the \(2n+1\) quantities (239) are different from one another, they are precisely the \(2n+1\) roots of the equation \(R=0\). So we have \NFolio{I}{366}\[R=A\left(1-\frac{x}{\varphi\varepsilon}\right)\left(1-\frac{x}{\varphi(\varepsilon+\alpha)}\right)\cdots\left(1-\frac{x}{\varphi(\varepsilon+2n\alpha)}\right),\tag{240}\]
where \(A\) is a constant coefficient that we find by giving \(x\) a particular value. For example, setting \(x=0\), we have \(R=A\). Now equation (238) gives \(R=1\) for \(x=0\), so \(A=1\), and consequently equation (237) holds.

Multiplying this equation by \(\varphi\varepsilon\) and then setting \(\varepsilon=0\) gives
\[\psi(x)=gx\frac{\left(1-\frac{x}{\varphi\alpha}\right)\left(1-\frac{x}{\varphi 2\alpha}\right)\cdots\left(1-\frac{x}{\varphi 2n\alpha}\right)}{(1+e^2c^2\varphi^2\alpha.x^2)\cdots(1+e^2c^2\varphi^2n\alpha.x^2)},\tag{241}\]
where \(g\) is the value of \(\frac{\varphi_1\varepsilon}{\varphi\varepsilon}\) for \(\varepsilon=0\). Setting \(\theta=0\) in formula (235) after dividing by \(\varphi\theta\), we find the following expression for this constant:
\[g=1+2f\alpha.F\alpha+2f2\alpha.F2\alpha+\cdots+2fn\alpha.Fn\alpha.\tag{242}\]

Setting \(\theta=n\alpha-(m'+1)\alpha\) in formula (230), we find
\[\varphi(2n\alpha-m'\alpha)=\varphi[-(m'+1)\alpha]=-\varphi(m'+1)\alpha.\]
So we can write the expression for \(\psi x\) as follows:
\[\psi x=gx\frac{\left(1-\frac{x^2}{\varphi^2\alpha}\right)\left(1-\frac{x^2}{\varphi^2 2\alpha}\right)\cdots\left(1-\frac{x^2}{\varphi^2n\alpha}\right)}{(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^2 2\alpha.x^2)\cdots(1+e^2c^2\varphi^2n\alpha.x^2)}.\tag{243}\]

\Head{44.}
Now let us set \(\varepsilon=\frac{\omega}{2}\) in the expression for \(1-\frac{\psi x}{\varphi_1\varepsilon}\). Supposing, for brevity, that
\[\varrho=(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^2 2\alpha.x^2)\cdots(1+e^2c^2\varphi^2n\alpha.x^2),\tag{244}\]
we have
\[1-\frac{\psi x}{\varphi_1\frac{\omega}{2}}=\left\{1-\frac{x}{\varphi\frac{\omega}{2}}\right\}\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+\alpha\right)}\right\}\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+2\alpha\right)}\right\}\cdots\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+2n\alpha\right)}\right\}\cdot\frac{1}{\varrho}.\]
Now, setting \NFolio{I}{367}\[\theta=\frac{\omega}{2}+(n-m'-1)\alpha\]
in formula (230), we have
\[\varphi\left(\frac{\omega}{2}+(2n-m')\alpha\right)=\varphi\left(\frac{\omega}{2}-(m'+1)\alpha\right),\]
so by the formula (17),
\[\varphi\left(\frac{\omega}{2}-\alpha\right)=\varphi\left(\frac{\omega}{2}+\alpha\right),\]
we get
\[\varphi\left(\frac{\omega}{2}+(2n-m')\alpha\right)=\varphi\left(\frac{\omega}{2}+(m'+1)\alpha\right).\]

This equation shows that we can write the expression for \(1-\frac{\psi x}{\varphi_1\frac{\omega}{2}}\) as follows:
\[\begin{aligned}&1-\frac{\psi x}{\varphi_1\frac{\omega}{2}}\\&=(1-cx)\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+\alpha\right)}\right\}^2\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+2\alpha\right)}\right\}^2\cdots\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+n\alpha\right)}\right\}^2\cdot\frac{1}{\varrho}.\end{aligned}\tag{245}\]
Putting \(-x\) in place of \(+x\), we likewise have
\[\begin{aligned}&1+\frac{\psi x}{\varphi_1\frac{\omega}{2}}\\&=(1+cx)\left\{1+\frac{x}{\varphi\left(\frac{\omega}{2}+\alpha\right)}\right\}^2\left\{1+\frac{x}{\varphi\left(\frac{\omega}{2}+2\alpha\right)}\right\}^2\cdots\left\{1+\frac{x}{\varphi\left(\frac{\omega}{2}+n\alpha\right)}\right\}^2\cdot\frac{1}{\varrho}.\end{aligned}\tag{246}\]
So if we set
\[y=k.\psi x,\quad c_1=\frac{1}{k.\varphi_1\frac{\omega}{2}},\tag{247}\]
where \(k\) is indeterminate, and
\[\left\{\begin{aligned}t&=\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+\alpha\right)}\right\}\cdots\left\{1-\frac{x}{\varphi\left(\frac{\omega}{2}+n\alpha\right)}\right\},\\t_1&=\left\{1+\frac{x}{\varphi\left(\frac{\omega}{2}+\alpha\right)}\right\}\cdots\left\{1+\frac{x}{\varphi\left(\frac{\omega}{2}+n\alpha\right)}\right\},\end{aligned}\right.\tag{248}\]
\NFolio{I}{368}we have
\[1-c_1y=(1-cx)\frac{t^2}{\varrho};\quad 1+c_1y=(1+cx)\frac{t_1^2}{\varrho}.\tag{249}\]
In the same way, setting
\[\left\{\begin{aligned}s&=\left\{1-\frac{x}{\varphi\left(\frac{\varpi}{2}i+\alpha\right)}\right\}\cdots\left\{1-\frac{x}{\varphi\left(\frac{\varpi}{2}i+n\alpha\right)}\right\},\\s_1&=\left\{1+\frac{x}{\varphi\left(\frac{\varpi}{2}i+\alpha\right)}\right\}\cdots\left\{1+\frac{x}{\varphi\left(\frac{\varpi}{2}i+n\alpha\right)}\right\}\end{aligned}\right.\tag{250}\]
and
\[e_1=\pm\frac{i}{k.\varphi_1\left(\frac{\varpi}{2}i\right)},\tag{251}\]
we find these two equations:
\[1\mp e_1iy=(1-eix)\frac{s_1^2}{\varrho};\quad 1\pm e_1iy=(1+eix)\frac{s^2}{\varrho}.\tag{252}\]

Equations (249) and (252) give
\[(1-c_1^2y^2)=(1-c^2x^2)\frac{t^2t_1^2}{\varrho^2};\quad (1+e_1^2y^2)=(1+e^2x^2)\frac{s^2s_1^2}{\varrho^2},\]
and consequently
\[\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}=\pm\frac{tt_1ss_1}{\varrho^2}\sqrt{(1-c^2x^2)(1+e^2x^2)}.\tag{253}\]
Now the expression for \(y\) gives \(dy=\frac{P}{\varrho^2}dx\), where \(P\) is an integral function of \(x\) of degree \(4n\), so
\[\frac{dy}{\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}}=\pm\frac{P}{tt_1ss_1}\cdot\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}.\]
Now I say that the function \(\frac{P}{tt_1ss_1}\) reduces to a constant quantity. For we have
\[1-c_1y=(1-cx)\frac{t^2}{\varrho}.\]
Differentiating, and putting in place of \(dy\) its value \(\frac{Pdx}{\varrho^2}\), we have \NFolio{I}{369}\[P=\frac{t}{c_1}\left[ct\varrho-(1-cx)\left(2\varrho\frac{dt}{dx}-t\frac{d\varrho}{dx}\right)\right].\]
We see from this that \(P\) is divisible by \(t\). In the same way we prove that \(P\) is divisible by the three functions \(t_1\), \(s\), \(s_1\). So if no two of the four functions \(t\), \(t_1\), \(s\), \(s_1\) have a common factor, \(P\) is divisible by their product. Now we can easily see this from the expressions for these functions. So \(\frac{P}{tt_1ss_1}\) is an integral function of \(x\). Now \(P\) is of degree \(4n\), and each of the functions \(t\), \(t_1\), \(s\), \(s_1\) is of degree \(n\). This proves that \(\frac{P}{tt_1ss_1}\) is a constant quantity. Denoting it by \(a\), we get
\[\frac{dy}{\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}}=\pm a\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}.\tag{254}\]
To find \(a\), we need only give \(x\) a particular value. For example, setting \(x=0\), we have
\[t=t_1=s=s_1=1;\quad P=\varrho^2\frac{dy}{dx}=\frac{dy}{dx}=k\psi'x.\]
Now differentiating the expression for \(\psi x\) and then setting \(x=0\) gives \(\psi'x=g\), so
\[a=kg.\tag{255}\]

We can give the expressions for \(c_1\), \(e_1\), \(g\), \(a\) other, simpler forms, which bring out several remarkable properties of these quantities.

From formula (240) we see that the coefficient of \(x^{2n+1}\) in the function \(R\) is \(-\frac{A}{\varphi\varepsilon.\varphi(\varepsilon+\alpha)\ldots\varphi(\varepsilon+2n\alpha)}\). Now by equations (238) and (243) the same coefficient is
\[-\frac{(-1)^n}{\varphi_1\varepsilon}\cdot\frac{g}{(\varphi\alpha.\varphi 2\alpha\ldots\varphi n\alpha)^2},\]
so, since \(A=1\),
\[\varphi_1(\varepsilon)=\frac{(-1)^ng}{(\varphi\alpha.\varphi 2\alpha\ldots\varphi n\alpha)^2}\varphi\varepsilon.\varphi(\varepsilon+\alpha).\varphi(\varepsilon+2\alpha)\ldots\varphi(\varepsilon+2n\alpha).\]

\NFolio{I}{370}Setting \(x=\frac{1}{0}\) in equations (236), (243) after dividing by \(x\), we get two values for \(\frac{\psi x}{x}\), namely
\[1\quad\text{and}\quad\frac{g(-1)^n}{(ec)^{2n}(\varphi\alpha.\varphi 2\alpha\ldots\varphi n\alpha)^4}.\]
So, equating them, we get
\[g=(-1)^n(ec)^{2n}(\varphi\alpha.\varphi 2\alpha\ldots\varphi n\alpha)^4,\tag{256}\]
and consequently
\[\begin{aligned}\varphi_1(\varepsilon)&=(ec)^{2n}(\varphi\alpha.\varphi 2\alpha\ldots\varphi n\alpha)^2\varphi\varepsilon.\varphi(\varepsilon+\alpha).\varphi(\varepsilon+2\alpha)\ldots\varphi(\varepsilon+2n\alpha)\\&=\varphi(\varepsilon)+\varphi(\varepsilon+\alpha)+\varphi(\varepsilon+2\alpha)+\cdots+\varphi(\varepsilon+2n\alpha).\end{aligned}\tag{257}\]
This equation expresses a remarkable property of the function \(\varphi\). Setting \(\varepsilon=\frac{\omega}{2}\) and \(\varepsilon=\frac{\varpi}{2}i\) in it gives
\[\left\{\begin{aligned}\varphi_1\left(\frac{\omega}{2}\right)&=\frac{1}{kc_1}=(ec)^{2n}\delta^2.\varphi\left(\frac{\omega}{2}\right).\varphi\left(\frac{\omega}{2}+\alpha\right)\ldots\varphi\left(\frac{\omega}{2}+2n\alpha\right),\\\varphi_1\left(\frac{\varpi}{2}i\right)&=\frac{\pm i}{ke_1}=(ec)^{2n}\delta^2.\varphi\left(\frac{\varpi}{2}i\right).\varphi\left(\frac{\varpi}{2}i+\alpha\right)\ldots\varphi\left(\frac{\varpi}{2}i+2n\alpha\right),\end{aligned}\right.\tag{258}\]
where for brevity we have set
\[\delta=\varphi\alpha.\varphi 2\alpha.\varphi 3\alpha\ldots\varphi n\alpha.\tag{259}\]
Noting that
\[\varphi\left(\frac{\omega}{2}+(2n-m')\alpha\right)=\varphi\left(\frac{\omega}{2}+(m'+1)\alpha\right)\]
and
\[\varphi\left(\frac{\varpi}{2}i+(2n-m')\alpha\right)=\varphi\left(\frac{\varpi}{2}i+(m'+1)\alpha\right),\]
and setting
\[k(e^2c^2)^n\delta^2=f,\tag{260}\]
we get from these equations
\[\left\{\begin{aligned}\frac{1}{c_1}&=\frac{f}{c}\left[\varphi\left(\frac{\omega}{2}+\alpha\right).\varphi\left(\frac{\omega}{2}+2\alpha\right)\ldots\varphi\left(\frac{\omega}{2}+n\alpha\right)\right]^2,\\\frac{1}{e_1}&=\pm\frac{f}{e}\left[\varphi\left(\frac{\varpi}{2}i+\alpha\right).\varphi\left(\frac{\varpi}{2}i+2\alpha\right)\ldots\varphi\left(\frac{\varpi}{2}i+n\alpha\right)\right]^2.\end{aligned}\right.\tag{261}\]

Multiplying and noting that by (18) we have \NFolio{I}{371}\[\varphi\left(\frac{\omega}{2}+\alpha\right)\varphi\left(\frac{\varpi}{2}i+\alpha\right)=\frac{i}{ec},\]
we get
\[\pm\frac{1}{c_1e_1}=\frac{(-1)^nf^2}{(ec)^{2n+1}},\]
which gives
\[c_1e_1=\pm\frac{(-1)^n.(ec)^{2n+1}}{f^2}.\tag{262}\]
Likewise, dividing, we get
\[\left\{\begin{aligned}\pm\frac{e_1}{c_1}&=(-1)^n\frac{e}{c}(ec)^{2n}\left[\varphi\left(\frac{\omega}{2}+\alpha\right).\varphi\left(\frac{\omega}{2}+2\alpha\right)\ldots\varphi\left(\frac{\omega}{2}+n\alpha\right)\right]^4,\\\pm\frac{c_1}{e_1}&=(-1)^n\frac{c}{e}(ec)^{2n}\left[\varphi\left(\frac{\varpi}{2}i+\alpha\right).\varphi\left(\frac{\varpi}{2}i+2\alpha\right)\ldots\varphi\left(\frac{\varpi}{2}i+n\alpha\right)\right]^4.\end{aligned}\right.\tag{263}\]
We found before that \(a=kg\), and \(g=(-1)^n(ec)^{2n}\delta^4\), so
\[a=(-1)^nf.\delta^2.\tag{264}\]
We also have \(y=k.\psi x\), so by equation (243),
\[y=(-1)^nf.x\frac{(\varphi^2\alpha-x^2)(\varphi^2 2\alpha-x^2)(\varphi^2 3\alpha-x^2)\ldots(\varphi^2n\alpha-x^2)}{(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^2 2\alpha.x^2)\ldots(1+e^2c^2\varphi^2n\alpha.x^2)}.\tag{265}\]
So the preceding values of \(c_1\), \(e_1\), \(a\) and \(y\) give
\[\frac{dy}{\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}}=\pm\frac{adx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}},\tag{266}\]
from which we get
\[\int\frac{dy}{\sqrt{(1-c_1^2y^2)(1+e_1^2y^2)}}=\pm a\int\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}.\tag{267}\]

\Head{45.}
Formulas (261) give the values of the quantities \(c_1\) and \(e_1\) expressed in terms of \(c\) and \(e\) by means of the function \(\varphi\). Now we can also find them by means of an algebraic equation. For we have
\[\left[\varphi\left(\frac{\omega}{2}+\alpha\right)\right]^2=\frac{1}{c^2}\left(\frac{f\alpha}{F\alpha}\right)^2=\frac{1}{c^2}\cdot\frac{1-c^2\varphi^2\alpha}{1+e^2\varphi^2\alpha}\]
and
\[\left[\varphi\left(\frac{\varpi}{2}i+\alpha\right)\right]^2=-\frac{1}{e^2}\left(\frac{F\alpha}{f\alpha}\right)^2=-\frac{1}{e^2}\cdot\frac{1+e^2\varphi^2\alpha}{1-c^2\varphi^2\alpha}.\]
\NFolio{I}{372}So it is clear that the values of \(c_1\) and \(e_1\) can be expressed as rational and symmetric functions of the quantities \(\varphi\alpha\), \(\varphi 2\alpha,\ldots\varphi n\alpha\). So if \(2n+1\) is a prime number, we can, by what we saw in § V, find \(c_1\) and \(e_1\) by means of an algebraic equation of the \((2n+2)\)\emph{th} degree. We can also prove that the same holds when \(2n+1\) is a composite number. We can then even find \(c_1\) and \(e_1\) by means of an equation of degree less than \(2n+2\).

So we have a certain number of transformations corresponding to each value of \(2n+1\).

\Head{46.}
In what precedes we supposed that \(e\) and \(c\) were real and positive quantities. But having expressed \(c_1\) and \(e_1\) in terms of \(e\) and \(c\) by algebraic equations, it is clear that formula (266) also holds when we give \(e\) and \(c\) any real or imaginary values. When \(e^2\), \(c^2\) are real, we can even use expressions (261), (265). But then \(\omega\) and \(\varpi\) will not always be real quantities. As for the two quantities \(c_1\) and \(e_1\), because of the indeterminate \(f\) we can choose one of them at will; we need only exclude the values zero and infinity.

\Head{47.}
If we suppose that \(c\) and \(e\) are real and \(2n+1\) is prime, the values of \(c_1\) and \(e_1\) are imaginary, except for two, one corresponding to
\[\alpha=\frac{2m\omega}{2n+1}\]
and the other to
\[\alpha=\frac{2\mu\varpi i}{2n+1}.\]

A. Suppose first that
\[\alpha=\frac{2m\omega}{2n+1}.\]
In this case we have by (261)
\[\frac{1}{c_1}=\frac{f}{c}\left[\varphi\left(\frac{\omega}{2}+\frac{2m\omega}{2n+1}\right)\cdot\varphi\left(\frac{\omega}{2}+2\frac{2m\omega}{2n+1}\right)\cdots\varphi\left(\frac{\omega}{2}+n\frac{2m\omega}{2n+1}\right)\right]^2.\]
\NFolio{I}{373}Let \(\mu.2m=(2n+1)t\pm a_\mu\), where \(t\) is an integer and \(a_\mu\) a positive integer less than \(\frac{2n+1}{2}\). We have
\[\begin{aligned}\varphi\left(\frac{\omega}{2}+\mu\frac{2m\omega}{2n+1}\right)=\varphi\left(\frac{\omega}{2}\pm\frac{a_\mu\omega}{2n+1}+t\omega\right)=(-1)^t\varphi\left(\frac{\omega}{2}\pm\frac{a_\mu\omega}{2n+1}\right)&\\=\pm\varphi\left(\frac{2n+1-2a_\mu}{2n+1}\frac{\omega}{2}\right).&.\end{aligned}\]
Now the numbers \(a_1\), \(a_2\), \(a_3,\ldots a_n\) are the same as the following numbers \(1\), \(2\), \(3,\ldots n\), but in a different order. So the expression for \(\frac{1}{c_1}\) can be put in the form
\[\frac{1}{c_1}=\frac{f}{c}\left[\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^2.\tag{268}\]
Likewise, equation (263) gives
\[\frac{e_1}{c_1}=\pm(-1)^n\frac{e}{c}(ec)^{2n}\left[\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^4.\tag{269}\]
Now let \(c=1\), \(c_1=1\). Setting \(\pm(-1)^n=1\), we have
\[e_1=e^{2n+1}\left[\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^4,\tag{269'}\]
\[\int\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}=\pm a\int\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}+\text{Const.},\tag{270}\]
\[\begin{aligned}&y=\\&(-1)^nf.x\frac{\left[\varphi^2\left(\frac{\omega}{2n+1}\right)-x^2\right]\left[\varphi^2\left(\frac{2\omega}{2n+1}\right)-x^2\right]\ldots\left[\varphi^2\left(\frac{n\omega}{2n+1}\right)-x^2\right]}{\left[1+e^2\varphi^2\left(\frac{\omega}{2n+1}\right)x^2\right]\left[1+e^2\varphi^2\left(\frac{2\omega}{2n+1}\right)x^2\right]\ldots\left[1+e^2.\varphi^2\left(\frac{n\omega}{2n+1}\right)x^2\right]},\end{aligned}\tag{271}\]
\[f=\frac{e^{n+\frac{1}{2}}}{\sqrt{e_1}},\]
\[a=(-1)^nf.\left[\varphi\left(\frac{\omega}{2n+1}\right)\cdot\varphi\left(\frac{2\omega}{2n+1}\right)\cdots\varphi\left(\frac{n\omega}{2n+1}\right)\right]^2,\tag{272}\]
or
\[a=(-1)^n\left\{\frac{\varphi\left(\frac{\omega}{2n+1}\right)\cdot\varphi\left(\frac{2\omega}{2n+1}\right)\cdots\varphi\left(\frac{n\omega}{2n+1}\right)}{\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\cdot\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)}\right\}^2.\tag{273}\]
If we suppose that \(e\) is less than or equal to one, \(e_1\) is always \NFolio{I}{374}less than \(e\), and when \(2n+1\) is a very large number, \(e_1\) is extremely small.

\Head{48.}
The sign of the right-hand side of equation (270) depends on the magnitude of \(x\). It can be decided easily as follows. From what precedes, we have
\[\sqrt{(1-y^2)(1+e_1^2y^2)}=\pm\frac{tt_1ss_1}{\varrho^2}\sqrt{(1-x^2)(1+e^2x^2)}.\]
If we suppose \(x\) real, \(\varrho^2\) is always finite and positive, as are \(\sqrt{1+e_1^2y^2}\) and \(\sqrt{1+e^2x^2}\). So the sign of the right-hand side of the equation is the same as that of the quantity
\[tt_1ss_1\sqrt{\frac{1-x^2}{1-y^2}}.\]
Now we have
\[ss_1=\left\{1-\frac{x^2}{\varphi^2\left(\frac{\varpi}{2}i+\alpha\right)}\right\}\ldots\left\{1-\frac{x^2}{\varphi^2\left(\frac{\varpi}{2}i+n\alpha\right)}\right\}.\]
But \(\varphi\left(\frac{\varpi}{2}i+\alpha\right)=\frac{i}{e}\cdot\frac{F\alpha}{f\alpha}\), etc., so
\[ss_1=\left[1+\left(\frac{ef\alpha.x}{F\alpha}\right)^2\right]\cdots\left[1+\left(\frac{efn\alpha.x}{Fn\alpha}\right)^2\right].\]
So, noting that \(\alpha\) is real in the case we are considering, we see that \(ss_1\) is always positive. Now \(tt_1\) is real, so the quantity \(\sqrt{\frac{1-x^2}{1-y^2}}\) is positive as well, and consequently the sign in question is the same as that of \(tt_1\). It is not difficult to see that, by using formula (248) and putting in place of \(\alpha\) its value \(\frac{2m\omega}{2n+1}\), we have
\[tt_1=\left\{1-\frac{x^2}{\varphi^2\left(\frac{1}{2n+1}\frac{\omega}{2}\right)}\right\}\left\{1-\frac{x^2}{\varphi^2\left(\frac{3}{2n+1}\frac{\omega}{2}\right)}\right\}\cdots\left\{1-\frac{x^2}{\varphi^2\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)}\right\},\]
a quantity that is positive from \(x=0\) to \(x=\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\), negative \NFolio{I}{375}from \(x=\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\) to \(x=\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\), positive from \(x=\varphi\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\) to \(x=\varphi\left(\frac{5}{2n+1}\frac{\omega}{2}\right)\), etc.

If \(x\) is greater than one, \(tt_1\) always has the same sign, namely \((-1)^n\). So in this case equation (270), on integrating from \(x=1\), gives
\[\int_1^y\frac{dy}{\sqrt{(y^2-1)(1+e_1^2y^2)}}=(-1)^na\int_1^x\frac{dx}{\sqrt{(x^2-1)(1+e^2x^2)}}.\tag{274}\]

If the value of \(x\) is less than one, we have
\[\int\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}=a\int\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}+\text{Const.}\tag{275}\]
between the limits \(x=\varphi\left(\frac{4m-1}{2n+1}\frac{\omega}{2}\right)\) and \(x=\varphi\left(\frac{4m+1}{2n+1}\frac{\omega}{2}\right)\), and
\[-\int\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}=a\int\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}+\text{Const.}\tag{276}\]
between the limits \(x=\varphi\left(\frac{4m+1}{2n+1}\frac{\omega}{2}\right)\) and \(x=\varphi\left(\frac{4m+3}{2n+1}\frac{\omega}{2}\right)\).

If, for example, we suppose \(x\) lies between the limits
\[-\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\quad\text{and}\quad+\varphi\left(\frac{1}{2n+1}\frac{\omega}{2},\right)\]
then, integrating from \(x=0\), we have
\[\int_0^y\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}=a\int_0^x\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}.\tag{277}\]
Setting \(x=\varphi\left(\frac{\omega}{(2n+1).2}\right)\), we have \(y=(-1)^n\), and hence
\[\int_0^1\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}=\frac{a\omega}{2(2n+1)}(-1)^n,\]
which gives
\[(-1)^na=\frac{4n+2}{\omega}\int_0^1\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}}.\tag{278}\]
This expression for \(a\) is very convenient for calculation. Neglecting quantities of order \(e_1^2\), we get \NFolio{I}{376}\[(-1)^na=(2n+1)\frac{\pi}{\omega}.\tag{279}\]
Substituting and still neglecting \(e_1^2\), formula (277) gives
\[\left\{\begin{aligned}&\int_0^x\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}=\frac{(-1)^n\omega}{(2n+1)\pi}\operatorname{arc.\,sin}(y),\\&y=(-1)^n(2n+1)\frac{\pi}{\omega}x\frac{\left\{1-\frac{x^2}{\varphi^2\left(\frac{\omega}{2n+1}\right)}\right\}\ldots\left\{1-\frac{x^2}{\varphi^2\left(\frac{n\omega}{2n+1}\right)}\right\}}{\left[1+e^2\varphi^2\left(\frac{\omega}{2n+1}\right)x^2\right]\ldots\left[1+e^2\varphi^2\left(\frac{n\omega}{2n+1}\right)x^2\right]}.\end{aligned}\right.\tag{280}\]

B. When \(\alpha=\frac{2\mu\varpi i}{2n+1}\), we find in the same way the following formula:
\[\int_0^x\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}=a'\int_0^y\frac{dy}{\sqrt{(1-y^2)(1+e_1^2y^2)}},\tag{281}\]
where
\[e_1=\frac{1}{e^{2n-1}\left[\varphi\left(\frac{1}{2n+1}\frac{\varpi i}{2}\right)\varphi\left(\frac{3}{2n+1}\frac{\varpi i}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\varpi i}{2}\right)\right]^4},\]
\[a'=\frac{1}{e^{2n}\left[\varphi\left(\frac{1}{2n+1}\frac{\varpi}{2}i\right).\varphi\left(\frac{2}{2n+1}\frac{\varpi}{2}i\right)\varphi\left(\frac{3}{2n+1}\frac{\varpi}{2}i\right)\ldots\varphi\left(\frac{2n}{2n+1}\frac{\varpi}{2}i\right)\right]^2},\]
\[y=\frac{e^{n+\frac{1}{2}}}{\sqrt{e_1}}x\frac{\left[x^2-\varphi^2\left(\frac{\varpi i}{2n+1}\right)\right]\left[x^2-\varphi^2\left(\frac{2\varpi i}{2n+1}\right)\right]\ldots\left[x^2-\varphi^2\left(\frac{n\varpi i}{2n+1}\right)\right]}{\left[1+e^2\varphi^2\left(\frac{\varpi i}{2n+1}\right)x^2\right]\left[1+e^2\varphi^2\left(\frac{2\varpi i}{2n+1}\right)x^2\right]\ldots\left[1+e^2\varphi^2\left(\frac{n\varpi i}{2n+1}\right)x^2\right]}.\]

The preceding formula holds for all values of \(x\) less than one.

\Head{49.}
To have a complete theory of the transformation of elliptic functions, we would have to know all possible transformations. Now I have been able to prove that we get them all by combining Mr. Legendre's transformation with those contained in the formula above, \emph{even when we look for the most general relation between any number of elliptic functions.}

\NFolio{I}{377}This theorem, whose consequences embrace almost the whole theory of elliptic functions, has led me to a great many beautiful properties of these functions.

\Head{\SecMark{I-16-s317}{§ X. On integrating the separated equation dy/√((1-y²)(1+μy²))=adx/√((1-x²)(1+μx²)).}§ X.}
\Head{\emph{On integrating the separated equation} \(\frac{dy}{\sqrt{(1-y^2)(1+\mu y^2)}}=a\frac{dx}{\sqrt{(1-x^2)(1+\mu x^2)}}.\)}
\Head{50.}
As we know, the complete integral of this equation can always be put in algebraic form when the constant quantity \(a\) is a \emph{rational number}, whatever the real or imaginary value of \(\mu\) may be. But if \(a\) is not a rational number, this does not hold. On this point I have arrived at the following theorems:

\emph{Theorem} I. If we suppose \(a\) real and the equation algebraically integrable, then \(a\) must necessarily be a rational number.

\emph{Theorem} II. If we suppose \(a\) \emph{imaginary} and the equation \emph{algebraically integrable}, then \(a\) must necessarily be of the form \(m\pm\sqrt{-1}.\sqrt{n}\), where \(m\) and \(n\) are rational numbers. In this case the quantity \(\mu\) is not arbitrary; it must satisfy an equation that has infinitely many real and imaginary roots. Each such value of \(\mu\) solves the problem.

The proof of these theorems forms part of a very extensive theory of elliptic functions that I am working on at present and that will appear as soon as I can publish it. Here I confine myself to a particular case that can be deduced from the formulas of the preceding section.

If in formula (270) we set
\[e_1=\frac{1}{e},\]
and if we replace \(y\) by \(\frac{ey}{i}\), we get
\[\frac{dy}{\sqrt{(1-y^2)(1+e^2y^2)}}=a\sqrt{-1}\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}},\tag{282}\]
where \NFolio{I}{378}\[y=\pm\sqrt{-1}.e^nx\frac{\left[\varphi^2\left(\frac{\omega}{2n+1}\right)-x^2\right]\ldots\left[\varphi^2\left(\frac{n\omega}{2n+1}\right)-x^2\right]}{\left[1+e^2\varphi^2\left(\frac{\omega}{2n+1}\right)x^2\right]\ldots\left[1+e^2\varphi^2\left(\frac{n\omega}{2n+1}\right)x^2\right]}.\tag{283}\]
The quantity \(e\) is determined by equation (269'), which becomes
\[\left\{\begin{aligned}&\quad 1=e^{n+1}\left[\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^2,\\&\text{and \(a\) by}\\&\quad a=\pm\frac{1}{e}\left\{\frac{\varphi\left(\frac{\omega}{2n+1}\right)\cdots\varphi\left(\frac{n\omega}{2n+1}\right)}{\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)\cdots\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)}\right\}^2.\end{aligned}\right.\tag{284}\]

So we know a particular integral of equation (282), and consequently we can find its complete integral.

In the case we are considering, the value of \(a\) is \(\sqrt{2n+1}\), as we can easily prove as follows:

Setting \(y=z\sqrt{-1}\) in equation (282) and integrating between the limits zero and \(\varphi\left(\frac{\omega}{4n+2}\right)\) gives
\[\frac{\varpi}{2}=\int_0^{\frac{1}{e}}\frac{dz}{\sqrt{(1+z^2)(1-e^2z^2)}}=a\frac{\omega}{4n+2},\]
since the limits for \(z\) are zero and \(\frac{1}{e}\). Similarly, setting \(x\sqrt{-1}=z\) and integrating between the limits zero and \(\frac{1}{e}\), we find that the limits for \(y\) are zero and one, and consequently
\[\int_0^1\frac{dy}{\sqrt{(1-y^2)(1+e^2y^2)}}=\frac{\omega}{2}=a\int_0^{\frac{1}{e}}\frac{dz}{\sqrt{(1+z^2)(1-e^2z^2)}}=a\frac{\varpi}{2}.\]

So we have
\[\frac{\varpi}{2}=\frac{a}{2n+1}\frac{\omega}{2}\]
and
\[\frac{\omega}{2}=a\frac{\varpi}{2},\]
from which we get
\[a=\sqrt{2n+1},\tag{285}\]
\[\frac{\omega}{\varpi}=\sqrt{2n+1}.\tag{286}\]

\NFolio{I}{379}So the differential equation becomes
\[\frac{dy}{\sqrt{(1-y^2)(1+e^2y^2)}}=\sqrt{-1}.\sqrt{2n+1}\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}.\tag{287}\]

\Head{51.}
To give an example, consider the cases \(n=1\) and \(n=2\).

A. If \(n=1\), we have
\[\begin{gathered}\frac{dy}{\sqrt{(1-y^2)(1+e^2y^2)}}=\sqrt{-3}\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}},\\y=\sqrt{-1}.ex\frac{\varphi^2\left(\frac{\omega}{3}\right)-x^2}{1+e^2.\varphi^2\left(\frac{\omega}{3}\right).x^2}.\end{gathered}\]
The quantity \(e\) is determined by the equation
\[1=e^2\left[\varphi\left(\frac{1}{3}\frac{\omega}{2}\right)\right]^2.\]
We have
\[\varphi\left(\frac{\omega}{6}\right)=\varphi\left(\frac{\omega}{2}-\frac{\omega}{3}\right)=\varphi\left(\frac{\omega}{2}\right)\frac{f\left(\frac{\omega}{3}\right)}{F\left(\frac{\omega}{3}\right)}=\frac{\sqrt{1-\varphi^2\left(\frac{\omega}{3}\right)}}{\sqrt{1+e^2\varphi^2\left(\frac{\omega}{3}\right)}},\]
so
\[\begin{gathered}1=e^2\frac{1-\varphi^2\left(\frac{\omega}{3}\right)}{1+e^2\varphi^2\left(\frac{\omega}{3}\right)}=\frac{e^2-e^2\varphi^2\left(\frac{\omega}{3}\right)}{1+e^2\varphi^2\left(\frac{\omega}{3}\right)},\\a=\frac{\varphi^2\left(\frac{\omega}{3}\right)}{\varphi^2\left(\frac{\omega}{6}\right)}\cdot\frac{1}{e}.\end{gathered}\]

Now combining these equations and restoring the value \(\sqrt{3}\) for \(a\), we find
\[\sqrt{3}=e\varphi^2\left(\frac{\omega}{3}\right),\]
so
\[\varphi^2\left(\frac{\omega}{3}\right)=\frac{\sqrt{3}}{e},\]
and hence \NFolio{I}{380}\[1=\frac{e^2-e\sqrt{3}}{1+e\sqrt{3}},\]
which gives
\[e^2-2\sqrt{3}.e=1\]
and
\[e=\sqrt{3}+2.\]

Having found \(e\), we have
\[\varphi^2\left(\frac{\omega}{3}\right)=\frac{\sqrt{3}}{2+\sqrt{3}}=2\sqrt{3}-3.\]
So we have the differential equation
\[\frac{dy}{\sqrt{(1-y^2)[1+(2+\sqrt{3})^2y^2]}}=\sqrt{-3}.\frac{dx}{\sqrt{(1-x^2)[1+(2+\sqrt{3})^2x^2]}},\tag{288}\]
which is satisfied by the algebraic integral
\[y=\sqrt{-1}.x\frac{\sqrt{3}-(2+\sqrt{3})x^2}{1+\sqrt{3}(2+\sqrt{3})x^2}.\]

If we put \(x\sqrt{2-\sqrt{3}}\) in place of \(x\), and \(y\sqrt{2-\sqrt{3}}.\sqrt{-1}\) in place of \(y\), we get the equation
\[\frac{dy}{\sqrt{1-2\sqrt{3}.y^2-y^4}}=\sqrt{3}\frac{dx}{\sqrt{1+2\sqrt{3}.x^2-x^4}},\tag{289}\]
which is satisfied by
\[y=x\frac{\sqrt{3}-x^2}{1+\sqrt{3}.x^2}.\]

B. If \(n=2\), we have the differential equation
\[\frac{dy}{\sqrt{(1-y^2)(1+e^2y^2)}}=\sqrt{-5}\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}},\]
where
\[y=\sqrt{-1}.e^2x\frac{\varphi^2\left(\frac{\omega}{5}\right)-x^2}{1+e^2\varphi^2\left(\frac{\omega}{5}\right).x^2}\cdot\frac{\varphi^2\left(\frac{2\omega}{5}\right)-x^2}{1+e^2\varphi^2\left(\frac{2\omega}{5}\right)\cdot x^2},\]
\[1=e^3\varphi^2\left(\frac{\omega}{10}\right)\varphi^2\left(\frac{3\omega}{10}\right);\quad \sqrt{5}=e^2\varphi^2\left(\frac{\omega}{5}\right)\varphi^2\left(\frac{2\omega}{5}\right).\tag{290}\]
We have \NFolio{I}{381}\[\left\{\begin{aligned}\varphi^2\left(\frac{\omega}{10}\right)&=\varphi^2\left(\frac{\omega}{2}-\frac{2\omega}{5}\right)=\frac{f^2\left(\frac{2\omega}{5}\right)}{F^2\left(\frac{2\omega}{5}\right)},\\\varphi^2\left(\frac{3\omega}{10}\right)&=\varphi^2\left(\frac{\omega}{2}-\frac{\omega}{5}\right)=\frac{f^2\left(\frac{\omega}{5}\right)}{F^2\left(\frac{\omega}{5}\right)},\end{aligned}\right.\tag{291}\]
\[\begin{aligned}\frac{f\left(\frac{2\omega}{5}+\frac{\omega}{5}\right)}{F\left(\frac{2\omega}{5}+\frac{\omega}{5}\right)}&=\frac{f\left(\frac{3\omega}{5}\right)}{F\left(\frac{3\omega}{5}\right)}=\frac{f\left(\frac{2\omega}{5}\right)f\left(\frac{\omega}{5}\right)-\varphi\left(\frac{2\omega}{5}\right)\varphi\left(\frac{\omega}{5}\right)F\left(\frac{2\omega}{5}\right)F\left(\frac{\omega}{5}\right)}{F\left(\frac{2\omega}{5}\right)F\left(\frac{\omega}{5}\right)+e^2\varphi\left(\frac{2\omega}{5}\right)\varphi\left(\frac{\omega}{5}\right)f\left(\frac{2\omega}{5}\right)f\left(\frac{\omega}{5}\right)},\\\frac{f\left(\frac{2\omega}{5}-\frac{\omega}{5}\right)}{F\left(\frac{2\omega}{5}-\frac{\omega}{5}\right)}&=\frac{f\left(\frac{\omega}{5}\right)}{F\left(\frac{\omega}{5}\right)}=\frac{f\left(\frac{2\omega}{5}\right)f\left(\frac{\omega}{5}\right)+\varphi\left(\frac{2\omega}{5}\right)\varphi\left(\frac{\omega}{5}\right)F\left(\frac{2\omega}{5}\right)F\left(\frac{\omega}{5}\right)}{F\left(\frac{2\omega}{5}\right)F\left(\frac{\omega}{5}\right)-e^2\varphi\left(\frac{2\omega}{5}\right)\varphi\left(\frac{\omega}{5}\right)f\left(\frac{2\omega}{5}\right)f\left(\frac{\omega}{5}\right)}.\end{aligned}\]
Multiplying these values of \(\frac{f\left(\frac{3\omega}{5}\right)}{F\left(\frac{3\omega}{5}\right)}\) and \(\frac{f\left(\frac{\omega}{5}\right)}{F\left(\frac{\omega}{5}\right)}\) together and noting that
\[\begin{aligned}f\left(\frac{3\omega}{5}\right)&=-f\left(\frac{2\omega}{5}\right),\\F\left(\frac{3\omega}{5}\right)&=F\left(\frac{2\omega}{5}\right),\end{aligned}\]
we get
\[-P=\frac{P^2-\varphi^2\left(\frac{\omega}{5}\right)\varphi^2\left(\frac{2\omega}{5}\right)}{1-e^4.\varphi^2\left(\frac{\omega}{5}\right)\varphi^2\left(\frac{2\omega}{5}\right)\cdot P^2},\]
where for brevity we have set
\[P=\frac{f\left(\frac{2\omega}{5}\right)f\left(\frac{\omega}{5}\right)}{F\left(\frac{2\omega}{5}\right)F\left(\frac{\omega}{5}\right)}.\]
With this settled, equations (290, 291) give
\[1=e^3P^2,\quad \varphi^2\left(\frac{\omega}{5}\right)\varphi^2\left(\frac{2\omega}{5}\right)=\frac{\sqrt{5}}{e^2},\]
so, substituting, we have
\[-\frac{1}{e\sqrt{e}}=\frac{\frac{1}{e^3}-\frac{\sqrt{5}}{e^2}}{1-\frac{\sqrt{5}}{e}}=\frac{1}{e^2}\frac{1-e\sqrt{5}}{e-\sqrt{5}},\]
\NFolio{I}{382}which gives
\[\begin{gathered}-\sqrt{e}=\frac{1-e\sqrt{5}}{e-\sqrt{5}},\\e^3-1-(5+2\sqrt{5})e(e-1)=0.\end{gathered}\]
The roots of this equation are
\[e=1,\quad e=2+\sqrt{5}-2\sqrt{2+\sqrt{5}},\quad e=2+\sqrt{5}+2\sqrt{2+\sqrt{5}}.\]
The last of these roots,
\[e=2+\sqrt{5}+2\sqrt{2+\sqrt{5}}=\left[\frac{\sqrt{5}+1}{2}+\sqrt{\frac{\sqrt{5}+1}{2}}\right]^2,\]
is the one that answers the question, for the equation
\[1=e^3\varphi^2\left(\frac{\omega}{10}\right)\varphi^2\left(\frac{3\omega}{10}\right)\]
shows that \(e\) must be greater than one. Knowing \(e\), we find the values of the quantities \(\varphi\left(\frac{\omega}{5}\right)\) and \(\varphi\left(\frac{2\omega}{5}\right)\) as follows.

We have
\[1=e^3P^2=e^3\frac{f^2\left(\frac{\omega}{5}\right)f^2\left(\frac{2\omega}{5}\right)}{F^2\left(\frac{\omega}{5}\right)F^2\left(\frac{2\omega}{5}\right)}.\]
Now setting \(\varphi\left(\frac{\omega}{5}\right)=\alpha\) and \(\varphi\left(\frac{2\omega}{5}\right)=\beta\) gives
\[\begin{aligned}&f^2\left(\frac{\omega}{5}\right)=1-\alpha^2,\quad f^2\left(\frac{2\omega}{5}\right)=1-\beta^2,\\&F^2\left(\frac{\omega}{5}\right)=1+e^2\alpha^2,\quad F^2\left(\frac{2\omega}{5}\right)=1+e^2\beta^2,\end{aligned}\]
so
\[\begin{gathered}(1+e^2\alpha^2)(1+e^2\beta^2)=e^3(1-\alpha^2)(1-\beta^2),\\1+e^2(\alpha^2+\beta^2)+e^4\alpha^2\beta^2=e^3-e^3(\alpha^2+\beta^2)+e^3\alpha^2\beta^2,\\e^3-1-e^3(e-1)\alpha^2\beta^2=e^2(e+1)(\alpha^2+\beta^2).\end{gathered}\]
Now we found above that \(\alpha^2\beta^2=\frac{\sqrt{5}}{e^2}\), so
\[e^3-1-e(e-1)\sqrt{5}=e^2(e+1)(\alpha^2+\beta^2).\]
\NFolio{I}{383}So we know \(\alpha^2\beta^2\) and \(\alpha^2+\beta^2\), and hence \(\alpha^2\) and \(\beta^2\) by solving an equation of the second degree. So we also have the value of \(y\), which satisfies the equation
\[\begin{aligned}&\frac{dy}{\sqrt{(1-y^2)[1+(2+\sqrt{5}+2\sqrt{2+\sqrt{5}})^2y^2]}}\\&\quad=\sqrt{-5}\frac{dx}{\sqrt{(1-x^2)[1+(2+\sqrt{5}+2\sqrt{2+\sqrt{5}})^2x^2]}}.\end{aligned}\tag{292}\]
If we put \(\frac{x}{\sqrt{e}}\) in place of \(x\), and \(\frac{y\sqrt{-1}}{\sqrt{e}}\) in place of \(y\), we get the equation
\[\frac{dy}{\sqrt{1-4\sqrt{2+\sqrt{5}}.y^2-y^4}}=\sqrt{5}\frac{dx}{\sqrt{1+4\sqrt{2+\sqrt{5}}.x^2-x^4}},\tag{293}\]
where
\[y=x\cdot\frac{\sqrt{5}-\sqrt{10+10\sqrt{5}}.x^2+x^4}{1+\sqrt{10+10\sqrt{5}}.x^2+\sqrt{5}.x^4}.\]

\Head{52.}
In the two cases we have just considered, it was not difficult to find the value of the quantity \(e\). But when the value of \(n\) is larger, we arrive at algebraic equations that may not be algebraically solvable.

Nevertheless, we can in every case express the value of \(e\) by series, and as their form is very remarkable, I will give them here.

Setting \(\alpha=1\) in formula (206) and noting that \(c=1\), \(\varphi\left(\frac{\omega}{2}\right)=\frac{1}{c}\), we have
\[e\omega=4\pi\left(\frac{\varrho}{\varrho^2+1}+\frac{\varrho^3}{\varrho^6+1}+\frac{\varrho^5}{\varrho^{10}+1}+\cdots\right),\tag{294}\]
where
\[\varrho=h^{\frac{\varpi}{\omega}\frac{\pi}{2}}.\]

Likewise, setting \(\alpha=\frac{\varpi}{2}i\) in formula (204), we have \(\varphi\left(\frac{\varpi}{2}i\right)=\frac{i}{e}\); \(\varepsilon=h^{\frac{\pi}{2}i}=\cos\frac{\pi}{2}+i\sin\frac{\pi}{2}=i\), so \NFolio{I}{384}\[\frac{i}{e}=\frac{2}{e}\frac{\pi}{\varpi}\left(\frac{i-i^{-1}}{r+r^{-1}}-\frac{i^3-i^{-3}}{r^3+r^{-3}}+\cdots\right),\]
that is,
\[\varpi=4\pi\left(\frac{r}{r^2+1}+\frac{r^3}{r^6+1}+\frac{r^5}{r^{10}+1}+\cdots\right),\]
where
\[r=h^{\frac{\omega}{\varpi}\frac{\pi}{2}}.\]
Now in the case we are considering, we have
\[\frac{\omega}{\varpi}=\sqrt{2n+1},\]
and consequently
\[\omega=4\pi\sqrt{2n+1}\left\{\frac{h^{\frac{\pi}{2}\sqrt{2n+1}}}{h^{\pi\sqrt{2n+1}}+1}+\frac{h^{\frac{3\pi}{2}\sqrt{2n+1}}}{h^{3\pi\sqrt{2n+1}}+1}+\cdots\right\}.\tag{295}\]
This formula gives the value of
\[\omega=2\int_0^1\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}.\]
We then get the value of \(e\) by formula (294), which gives, on substituting for \(\varrho\) its value \(h^{\frac{\varpi}{\omega}\frac{\pi}{2}}=h^{\frac{1}{\sqrt{2n+1}}\frac{\pi}{2}}\),
\[e=\frac{4\pi}{\omega}\left\{\frac{h^{\frac{\pi}{2}\frac{1}{\sqrt{2n+1}}}}{h^{\frac{\pi}{\sqrt{2n+1}}}+1}+\frac{h^{\frac{3\pi}{2}\frac{1}{\sqrt{2n+1}}}}{h^{\frac{3\pi}{\sqrt{2n+1}}}+1}+\cdots\right\}.\tag{296}\]
The number \(h\) is \(2,7182818\ldots\).

\ShortRule
\Head{\SecMark{I-16-s344}{Addition to the preceding memoir.}\emph{Addition to the preceding memoir.}}
After I had finished the preceding memoir on elliptic functions, I came across a note on the same functions by Mr. C. G. J. Jacobi, published in no. 123, for the year 1827, of Mr. Schumacher's journal, entitled “\emph{Astronomische Nachrichten}.” Mr. Jacobi gives the following theorem:

\NFolio{I}{385}Let \(p\) be an odd number and \(\theta'\) an angle such that, denoting the integral \(\int\frac{d\theta}{\sqrt{1-k^2\sin^2\theta}}\) taken from \(0\) to \(\theta\) by \(F(k,\theta)\), we have
\[F(k,\theta')=\frac{1}{p}F(k,90^\circ),\]
and more generally let \(\theta^{(m)}\) be an angle such that
\[F(k,\theta^{(m)})=\frac{m}{p}F(k,90^\circ).\]
Let the angle \(\psi\) also be determined by the equation
\[\operatorname{tang}(45^\circ-\frac{1}{2}\psi)=\frac{\operatorname{tang}\frac{1}{2}(\theta'-\theta)}{\operatorname{tang}\frac{1}{2}(\theta'+\theta)}\cdot\frac{\operatorname{tang}\frac{1}{2}(\theta'''+\theta)}{\operatorname{tang}\frac{1}{2}(\theta'''-\theta)}\cdots\frac{\operatorname{tang}\frac{1}{2}(\theta^{(p-2)}\pm\theta)}{\operatorname{tang}\frac{1}{2}(\theta^{(p-2)}\mp\theta)}\operatorname{tang}(45^\circ\mp\frac{1}{2}\theta).\]
Then we have
\[F(k,\theta)=\mu.F(\lambda,\psi).\]

We must take the upper sign if \(p\) is of the form \(4n+1\), and the lower sign if \(p\) is of the form \(4n-1\). We must take \(\psi\) between \(\frac{m}{2}\pi\) and \(\frac{m+1}{2}\pi\) if \(\theta\) falls between \(\theta^{(m)}\) and \(\theta^{(m+1)}\). The constants \(\mu\) and \(\lambda\) can be found in different ways. For example, we have
\[\begin{aligned}\mu&=\frac{1}{2(\operatorname{cosec}\theta'-\operatorname{cosec}\theta'''+\cdots\mp\operatorname{cosec}\theta^{(p-2)}\pm\frac{1}{2})},\\\lambda&=2k\mu(\sin\theta'-\sin\theta'''+\cdots\mp\sin\theta^{(p-2)}\pm\frac{1}{2}).\end{aligned}\]

This elegant theorem, which Mr. Jacobi gives without proof, is contained as a particular case in formula (227) of the preceding memoir, and is at bottom the same as the theorem of formula (270). We will prove it.

Setting \(x=\sin\theta\) in the integral
\[\alpha=\int_0^x\frac{dx}{\sqrt{(1-x^2)(1-k^2x^2)}}\]
gives
\[\alpha=\int_0^\theta\frac{d\theta}{\sqrt{1-k^2\sin^2\theta}}.\]
But
\[x=\varphi\alpha,\]
\NFolio{I}{386}so
\[\alpha=F(k,\theta)\quad\text{gives}\quad\sin\theta=\varphi\alpha.\]

If \(\theta=90^\circ\), we have \(x=1\), so
\[\frac{\omega}{2}=F(k,90^\circ).\]
So, setting \(\theta=\theta^{(m)}\), we have
\[F(k,\theta^{(m)})=\frac{m}{p}\frac{\omega}{2}\quad\text{and}\quad\sin\theta^{(m)}=\varphi\left(\frac{m}{p}\frac{\omega}{2}\right).\]
With this settled, let us set, in formulas (269') and (270),
\[\begin{gathered}e_1^2=-\lambda^2,\quad e^2=-k^2,\quad \mu=\frac{(-1)^n}{a},\\x=(-1)^n\sin\theta,\quad y=\sin\psi,\quad 2n+1=p.\end{gathered}\]
We get
\[\int\frac{d\theta}{\sqrt{1-k^2\sin^2\theta}}=\pm\mu\int\frac{d\psi}{\sqrt{1-\lambda^2\sin^2\psi}}+C,\tag{1}\]
where the quantities \(\mu\), \(\lambda\), \(\psi\) are determined by the equations
\[\begin{aligned}\lambda&=k^{2n+1}(\sin\theta'.\sin\theta'''\ldots\sin\theta^{(2n-1)})^4,\\\mu&=\left(\frac{\sin\theta'.\sin\theta'''\ldots\sin\theta^{(2n-1)}}{\sin\theta''.\sin\theta''''\ldots\sin\theta^{(2n)}}\right)^2,\end{aligned}\]
\[\begin{aligned}&\sin\psi\\&=\frac{k^{n+\frac{1}{2}}}{\sqrt{\lambda}}\sin\theta\frac{(\sin^2\theta''-\sin^2\theta)(\sin^2\theta''''-\sin^2\theta)\ldots(\sin^2\theta^{(2n)}-\sin^2\theta)}{(1-k^2\sin^2\theta''\sin^2\theta)(1-k^2\sin^2\theta''''\sin^2\theta)\ldots(1-k^2\sin^2\theta^{(2n)}\sin^2\theta)}.\end{aligned}\tag{2}\]
We suppose \(k\) less than one, for otherwise \(\omega\) would be an imaginary quantity.

With this settled, consider equations (249). Noting that \(c_1=c=1\), we get from them
\[\sqrt{\frac{1-y}{1+y}}=\frac{t}{t_1}\sqrt{\frac{1-x}{1+x}},\]
where
\[\frac{t}{t_1}=\frac{\varphi\left(\frac{\omega}{2}+\alpha\right)-x}{\varphi\left(\frac{\omega}{2}+\alpha\right)+x}\cdot\frac{\varphi\left(\frac{\omega}{2}+2\alpha\right)-x}{\varphi\left(\frac{\omega}{2}+2\alpha\right)+x}\cdots\frac{\varphi\left(\frac{\omega}{2}+n\alpha\right)-x}{\varphi\left(\frac{\omega}{2}+n\alpha\right)+x},\]
\NFolio{I}{387}or, setting \(\alpha=\frac{2m\omega}{2n+1}\) and \(m=-1\),
\[\frac{t}{t_1}=\frac{\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)+x}{\varphi\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)-x}\cdot\frac{\varphi\left(\frac{2n-3}{2n+1}\frac{\omega}{2}\right)-x}{\varphi\left(\frac{2n-3}{2n+1}\frac{\omega}{2}\right)+x}\cdots\frac{(-1)^n\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)-x}{(-1)^n\varphi\left(\frac{1}{2n+1}\frac{\omega}{2}\right)+x}.\]
Now we have
\[x=(-1)^n\sin\theta,\quad\text{and}\quad\varphi\left(\frac{m}{2n+1}\frac{\omega}{2}\right)=\sin\theta^{(m)},\]
so by substitution we get
\[\sqrt{\frac{1-\sin\psi}{1+\sin\psi}}=\sqrt{\frac{1-(-1)^n\sin\theta}{1+(-1)^n\sin\theta}}\cdot\frac{\sin\theta'-\sin\theta}{\sin\theta'+\sin\theta}\cdot\frac{\sin\theta'''+\sin\theta}{\sin\theta'''-\sin\theta}\cdots\frac{\sin\theta^{(2n-1)}+(-1)^n\sin\theta}{\sin\theta^{(2n-1)}-(-1)^n\sin\theta},\]
and from this
\[\begin{aligned}&\operatorname{tang}(45^\circ-\frac{1}{2}\psi)\\&\quad=\frac{\operatorname{tang}\frac{1}{2}(\theta'-\theta)}{\operatorname{tang}\frac{1}{2}(\theta'+\theta)}\cdot\frac{\operatorname{tang}\frac{1}{2}(\theta'''+\theta)}{\operatorname{tang}\frac{1}{2}(\theta'''-\theta)}\cdots\frac{\operatorname{tang}\frac{1}{2}[\theta^{(2n-1)}+(-1)^n\theta]}{\operatorname{tang}\frac{1}{2}[\theta^{(2n-1)}-(-1)^n\theta]}\operatorname{tang}[45^\circ-(-1)^n\frac{1}{2}\theta].\end{aligned}\]
This is precisely Mr. Jacobi's formula.

In formula (1) we can always suppose that the right-hand side is positive. For on differentiating, we have
\[\pm\mu d\psi=\frac{\sqrt{1-\lambda^2\sin^2\psi}}{\sqrt{1-k^2\sin^2\theta}}\cdot d\theta.\]
Suppose \(\theta\) is always increasing. Then the right-hand side is always positive. So if we determine the value of \(\psi\) so that it increases and decreases at the same time as \(\theta\), we must take the upper sign. We therefore have
\[\int_0\frac{d\theta}{\sqrt{1-k^2\sin^2\theta}}=\mu\int_0\frac{d\psi}{\sqrt{1-\lambda^2\sin^2\psi}},\]
or
\[F(k,\theta)=\mu F(\lambda,\psi).\]
Noting that \(\psi\) must increase and decrease at the same time as \(\theta\), and taking account of formula (2), we easily conclude that \(\psi\) must fall between \(\frac{m}{2}\pi\) and \(\frac{m+1}{2}\pi\) if \(\theta\) falls between \(\theta^{(m)}\) and \(\theta^{(m+1)}\).

\NFolio{I}{388}As for the quantities \(\lambda\) and \(\mu\), they obviously must have the same values as Mr. Jacobi's. But the expressions I have given are more convenient to use and show clearly that \(\lambda\) is extremely small if \(n\) is at all large. Besides, we can prove without difficulty, by means of formula (257), that the expressions are identical.

\PaperStart{I-17}{2}{I, XVII. The equation φx+φy=ψ(xfy+yfx)}{1}
\NFolio{I}{389}\PaperNo{XVII.}
\PaperTitle{On the functions that satisfy the equation $\varphi x+\varphi y=\psi(xfy+yfx)$}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 2, Berlin 1827.}
\ShortRule
The equation
\[\varphi x+\varphi y=\psi(xfy+yfx)\]
is satisfied when
\[fy=\frac{1}{2}y\quad\text{and}\quad\varphi x=\psi x=\log x;\]
for this gives
\[\log x+\log y=\log xy.\]
It is likewise satisfied when
\[fy=\sqrt{1-y^2}\quad\text{and}\quad\varphi x=\psi x=\operatorname{arc\,sin}x,\]
which gives
\[\operatorname{arc\,sin}x+\operatorname{arc\,sin}y=\operatorname{arc\,sin}(x\sqrt{1-y^2}+y\sqrt{1-x^2}).\]

It may be possible to satisfy the same equation in still other ways. This is what we are going to examine. If, for brevity, we put
\[xfy+yfx=r,\]
the equation of condition becomes
\[\varphi x+\varphi y=\psi r.\tag{1}\]
Differentiating this equation with respect to \(x\) and \(y\), we have, using Lagrange’s notation, \NFolio{I}{390}\[\varphi'x=\psi'r\frac{dr}{dx}\quad\text{and}\quad\varphi'y=\psi'r\frac{dr}{dy}.\]
Eliminating the function \(\psi'r\) from these equations gives
\[\varphi'x\frac{dr}{dy}=\varphi'y\frac{dr}{dx}.\]
Now the expression for \(r\) gives
\[\frac{dr}{dx}=fy+yf'x\quad\text{and}\quad\frac{dr}{dy}=fx+xf'y;\tag{2}\]
so by substitution,
\[\varphi'y(fy+yf'x)=\varphi'x(fx+xf'y).\tag{3}\]
If we now give the variable quantity \(y\) the particular value zero, which we may do because \(x\) and \(y\) are independent of each other, and put, for brevity,
\[\varphi'(0)=a,\quad f(0)=\alpha,\quad f'(0)=\alpha',\]
equation (3) takes the form
\[a\alpha-\varphi'x(fx+\alpha'x)=0,\]
from which, by putting \(y\) in place of \(x\), we get
\[a\alpha-\varphi'y(fy+\alpha'y)=0.\]
These two equations give
\[\varphi'x=\frac{a\alpha}{fx+\alpha'x}\quad\text{and}\quad\varphi'y=\frac{a\alpha}{fy+\alpha'y};\tag{4}\]
so by integrating,
\[\varphi x=a\alpha\int\frac{dx}{fx+\alpha'x}.\tag{5}\]

The function \(\varphi x\) is thus determined by \(fx\). So we have to find the function \(fx\). Substituting the expressions (4) for the functions \(\varphi'x\) and \(\varphi'y\) in equation (3) and simplifying, we find
\[(fx+\alpha'x)(fy+yf'x)=(fy+\alpha'y)(fx+xf'y),\tag{6}\]
which on expanding gives
\[\begin{aligned}&fx.fy+\alpha'xfy+yfx.f'x+\alpha'xyf'x\\&\quad-fx.fy-\alpha'yfx-xfy.f'y-\alpha'xyf'y=0,\end{aligned}\tag{7}\]
\NFolio{I}{391}or else
\[x(\alpha'fy-fy.f'y-\alpha'yf'y)-y(\alpha'fx-fx.f'x-\alpha'xf'x)=0,\tag{8}\]
or, dividing by \(xy\),
\[\frac{1}{y}(\alpha'fy-fy.f'y-\alpha'yf'y)-\frac{1}{x}(\alpha'fx-fx.f'x-\alpha'xf'x)=0.\tag{9}\]
Since the quantities \(x\) and \(y\) are independent of each other, this equation cannot hold unless
\[\frac{1}{y}(\alpha'fy-fy.f'y-\alpha'yf'y)=\frac{1}{x}(\alpha'fx-fx.f'x-\alpha'xf'x)=\text{Const.}.\]
So let
\[\frac{1}{x}(\alpha'fx-fx.f'x-\alpha'xf'x)=m;\tag{10}\]
we then have
\[f'x(fx+\alpha'x)+(mx-\alpha'fx)=0.\tag{11}\]
This equation determines the function \(fx\). We can integrate it by putting
\[fx=xz;\]
for then we have
\[f'x.dx=zdx+xdz,\]
from which by substitution we get
\[(zdx+xdz)(xz+\alpha'x)+(mx-\alpha'xz)dx=0.\]
Dividing by \(x\) gives
\[(zdx+xdz)(z+\alpha')+(m-\alpha'z)dx=0,\]
or
\[[z(z+\alpha')+m-\alpha'z]dx+xdz(z+\alpha')=0,\]
or else
\[(z^2+m)dx+xdz(z+\alpha')=0,\]
or, dividing by \(x(z^2+m)\),
\[\frac{dx}{x}=-\frac{dz(z+\alpha')}{z^2+m};\]
so by integrating,
\[\int\frac{dx}{x}=-\int\frac{zdz}{z^2+m}-\alpha'\int\frac{dz}{z^2+m}.\]
\NFolio{I}{392}Let \(m=-n^2\); we have
\[\int\frac{dx}{x}=\log x,\quad\int\frac{zdz}{z^2-n^2}=\frac{1}{2}\log(z^2-n^2),\quad\int\frac{dz}{z^2-n^2}=\frac{1}{2n}\log\frac{z-n}{z+n}.\]
So by substituting and adding a constant \(c\) we get
\[\log c-\log x=\frac{1}{2}\log(z^2-n^2)+\frac{\alpha'}{2n}\log\frac{z-n}{z+n},\]
or
\[\log\frac{c}{x}=\log\left\{(z^2-n^2)^{\frac{1}{2}}\left(\frac{z-n}{z+n}\right)^{\frac{\alpha'}{2n}},\right\}\]
which gives
\[\frac{c}{x}=(z^2-n^2)^{\frac{1}{2}}\left(\frac{z-n}{z+n}\right)^{\frac{\alpha'}{2n}}.\]
But we had \(fx=xz\); so \(z=\frac{fx}{x}\), and hence by substitution,
\[\frac{c}{x}=\frac{[(fx)^2-n^2x^2]^{\frac{1}{2}}}{x}\left(\frac{fx-nx}{fx+nx}\right)^{\frac{\alpha'}{2n}},\]
or else
\[c=(fx-nx)^{\frac{1}{2}+\frac{\alpha'}{2n}}(fx+nx)^{\frac{1}{2}-\frac{\alpha'}{2n}},\]
or, raising to the \(2n\)th power,
\[c^{2n}=(fx-nx)^{n+\alpha'}(fx+nx)^{n-\alpha'}.\tag{12}\]
Putting \(x=0\) gives \(c=\alpha\), since \(f(0)=\alpha\).

This is the equation on which the function \(fx\) depends. It cannot in general be solved, because \(n\) and \(\alpha'\) are two indeterminate quantities, which may even be imaginary. Equation (12) contains the most general form of the function \(fx\), and we can prove that it satisfies the given equation of condition in all its generality. Indeed, the function \(fx\) satisfies equation (11), and we see from the form of equation (9) that it satisfies that equation too. Now equation (6) is equation (9) in a different form. So the function \(fx\) also satisfies equation (6). From equation (6) we get equation (3) by putting \(\varphi'x=\frac{a\alpha}{fx+\alpha'x}\), and equation (3) gives, on putting \(xfy+yfx=r\),
\[\varphi'x\frac{dr}{dy}-\varphi'y\frac{dr}{dx}=0.\]
\NFolio{I}{393}Integrating this partial differential equation by the known rules, we find
\[r=F(\varphi x+\varphi y),\]
which gives
\[\varphi x+\varphi y=\psi r,\]
or else
\[\varphi x+\varphi y=\psi(xfy+yfx),\]
which is the given equation of condition.

We still have to find the function \(\psi\). For this purpose let \(y=0\); then, since \(f(0)=\alpha\), we have
\[\varphi x=\psi(\alpha x)-\varphi(0),\]
or, putting \(\frac{x}{\alpha}\) in place of \(x\),
\[\psi x=\varphi\left(\frac{x}{\alpha}\right)+\varphi(0).\]

To sum up, then, we find that the most general forms of the functions satisfying the equation of condition
\[\varphi x+\varphi y=\psi(xfy+yfx)\]
are the following:
\[\varphi x=a\alpha\int\frac{dx}{fx+\alpha'x}\]
and
\[\psi x=\varphi(0)+\varphi\left(\frac{x}{\alpha}\right)=a\alpha\int\frac{dx}{\alpha f\left(\frac{x}{\alpha}\right)+\alpha'x}+\varphi(0),\]
where \(fx\) depends on the equation
\[\alpha^{2n}=(fx-nx)^{n+\alpha'}(fx+nx)^{n-\alpha'}.\]

Take, for example,
\[n=\alpha'=\frac{1}{2};\]
we have
\[\alpha=fx-\frac{1}{2}x,\]
so
\[fx=\alpha+\frac{1}{2}x,\]
and hence
\[\begin{gathered}\varphi x=a\alpha\int\frac{dx}{\alpha+x}=a\alpha\log(\alpha+x)+k,\\\psi x=\varphi(0)+\varphi\left(\frac{x}{\alpha}\right)=2k+a\alpha\log\alpha+a\alpha\log\left(\alpha+\frac{x}{\alpha}\right),\end{gathered}\]
\NFolio{I}{394}or
\[\psi x=2k+a\alpha\log(\alpha^2+x).\]

The equation of condition therefore becomes
\[\begin{aligned}&k+a\alpha\log(\alpha+x)+k+a\alpha\log(\alpha+y)\\&\quad=2k+a\alpha\log[\alpha^2+x(\alpha+\frac{1}{2}y)+y(\alpha+\frac{1}{2}x)];\end{aligned}\]
and this does indeed hold, for both sides of the equation reduce to
\[2k+a\alpha\log(\alpha^2+\alpha x+\alpha y+xy).\]

We found the function \(\varphi x\) above in the form of an integral. We can also find a finite expression for this function by means of logarithms, supposing the function \(fx\) known. Let
\[fx+nx=v\quad\text{and}\quad fx-nx=t;\]
equation (12) gives
\[\alpha^{2n}=v^{n-\alpha'}t^{n+\alpha'},\]
so
\[t^{n+\alpha'}=\alpha^{2n}v^{\alpha'-n},\]
which gives
\[t=\alpha^{\frac{2n}{n+\alpha'}}v^{\frac{\alpha'-n}{\alpha'+n}}.\]
Now \(fx=\frac{1}{2}(v+t)\) and \(nx=\frac{1}{2}(v-t)\), so
\[fx=\frac{1}{2}\left(v+\alpha^{\frac{2n}{n+\alpha'}}v^{\frac{\alpha'-n}{\alpha'+n}}\right)\]
and
\[x=\frac{1}{2n}v-\frac{1}{2n}\alpha^{\frac{2n}{n+\alpha'}}v^{\frac{\alpha'-n}{\alpha'+n}},\]
from which by differentiating we get
\[dx=\left\{\frac{1}{2n}-\frac{\alpha'-n}{2n(\alpha'+n)}\alpha^{\frac{2n}{n+\alpha'}}v^{\frac{-2n}{\alpha'+n}}\right\}dv.\]
We find in the same way
\[fx+\alpha'x=\left(\frac{1}{2}+\frac{\alpha'}{2n}\right)v+\left(\frac{1}{2}-\frac{\alpha'}{2n}\right)\alpha^{\frac{2n}{n+\alpha'}}v^{\frac{\alpha'-n}{\alpha'+n}},\]
or else
\[fx+\alpha'x=(n+\alpha')\left\{\frac{1}{2n}-\frac{\alpha'-n}{2n(\alpha'+n)}\alpha^{\frac{2n}{n+\alpha'}}v^{-\frac{2n}{\alpha'+n}}\right\}v;\]
so \NFolio{I}{395}\[\frac{dx}{fx+\alpha'x}=\frac{dv}{(n+\alpha')v}.\]
Integrating gives
\[\int\frac{dx}{fx+\alpha'x}=\frac{1}{n+\alpha'}\log cv=\frac{\varphi x}{a\alpha},\]
where \(c\) is an arbitrary constant. Thus, putting its value \(fx+nx\) in place of \(v\), we have
\[\varphi x=\frac{a\alpha}{n+\alpha'}\log(cnx+cfx).\tag{13}\]

In the two cases \(\alpha'=\infty\) and \(n=0\), the function \(fx\) takes a particular value. To find it, we must go back to differential equation (11).

Let \(n=0\) first. Since \(m=-n^2\), equation (11) gives
\[f'x(fx+\alpha'x)-\alpha'fx=0.\]
Let
\[fx=zx;\]
we find
\[\frac{dx}{x}=-\frac{dz(z+\alpha')}{z^2}=-\frac{dz}{z}-\frac{\alpha'dz}{z^2},\]
and by integrating,
\[\log c'+\log x=-\log z+\frac{\alpha'}{z},\quad\text{or}\quad\log(c'xz)=\frac{\alpha'}{z},\]
or, since \(z=\frac{fx}{x}\),
\[\log(c'fx)=\frac{\alpha'x}{fx},\quad\text{or}\quad\alpha'x=fx.\log(c'fx).\]

For \(x=0\) we have \(0=\alpha\log c'\alpha\), so \(c'\alpha=1\) and \(c'=\frac{1}{\alpha}\); thus
\[\alpha'x=fx.\log\left(\frac{fx}{\alpha}\right),\tag{14}\]
or
\[e^{\alpha'x}=\left(\frac{fx}{\alpha}\right)^{fx}.\]

This equation therefore determines the function \(fx\) when \(n=0\). In this case equation (13) gives
\[\varphi x=\frac{a\alpha}{\alpha'}\log(cfx)=\frac{a\alpha}{\alpha'}\log(c\alpha)+\frac{a\alpha}{\alpha'}\log\left(\frac{fx}{\alpha}\right);\]
\NFolio{I}{396}by (14) we have
\[\log\left(\frac{fx}{\alpha}\right)=\frac{\alpha'x}{fx},\]
so
\[\varphi x=\frac{a\alpha}{\alpha'}\log c\alpha+\frac{a\alpha x}{fx}.\tag{15}\]
In addition,
\[\psi x=\varphi(0)+\varphi\left(\frac{x}{\alpha}\right)=\frac{2a\alpha}{\alpha'}\log c\alpha+\frac{ax}{f\left(\frac{x}{\alpha}\right)}.\tag{16}\]
The equation of condition therefore becomes
\[\frac{a\alpha}{\alpha'}\log c\alpha+\frac{a\alpha x}{fx}+\frac{a\alpha}{\alpha'}\log c\alpha+\frac{a\alpha y}{fy}=\frac{2a\alpha}{\alpha'}\log c\alpha+\frac{a(xfy+yfx)}{f\left(\frac{xfy+yfx}{\alpha}\right)},\]
that is, we have
\[\alpha f\left(\frac{xfy+yfx}{\alpha}\right)=fx.fy.\tag{17}\]

To examine this equation, we put in place of \(x\) and \(y\) their values \(\frac{fx}{\alpha'}\log\frac{fx}{\alpha}\) and \(\frac{fy}{\alpha'}\log\frac{fy}{\alpha}\) from equation (14). This gives
\[\alpha f\left\{\frac{fx.fy\log\frac{fx.fy}{\alpha^2}}{\alpha\alpha'}\right\}=fy.fx=\alpha fr,\tag{18}\]
where, for brevity, we have put
\[\frac{fx.fy.\log\frac{fx.fy}{\alpha^2}}{\alpha\alpha'}=r.\tag{19}\]
It follows that
\[2\log\alpha+\log\frac{fr}{\alpha}=\log(fx.fy).\]
Now by equation (14) we have \(\log\frac{fr}{\alpha}=\frac{\alpha'r}{fr}\), so by substituting,
\[2\log\alpha+\frac{\alpha'r}{fr}=\log(fx.fy).\tag{20}\]
But since \(fr=\frac{fx.fy}{\alpha}\) (18), we have by (19) \(\frac{fr.\log\left(\frac{fx.fy}{\alpha^2}\right)}{\alpha'}=r\), so \(\frac{\alpha'r}{fr}=\log\left(\frac{fx.fy}{\alpha^2}\right)\), and consequently \(2\log\alpha+\log\left(\frac{fx.fy}{\alpha^2}\right)=\log(fx.fy)\), which does indeed hold, as is easy to see.

\NFolio{I}{397}Let \(\alpha'=\infty\) next. If we put equation (11) in the form
\[\frac{fx.f'x}{\alpha'}+xf'x+\frac{mx}{\alpha'}-fx=0\]
in this case, it is clear that we must have \(xf'x-fx=0\) when \(m\) is finite. We must therefore have
\[\frac{f'x.dx}{fx}=\frac{dx}{x},\quad\text{or}\quad fx=cx.\]

If
\[m=-p\alpha',\]
we have
\[xf'x-px-fx=0.\]
Let
\[fx=xz;\]
we have
\[x(xdz+zdx)-(px+xz)dx=0,\]
or
\[xdz=pdx;\]
so
\[z=p\log cx=\frac{fx}{x},\]
and hence
\[fx=px\log cx.\]

To find \(\varphi x\), we substitute the value of the function \(fx\) in equation (3). Since \(f'x=p\log cx+p\), we have
\[\varphi'y(py\log cy+yp\log cx+py)-\varphi'x(px\log cx+xp\log cy+px)=0;\]
so, dividing by \(p(\log c^2xy+1)\),
\[y\varphi'y-x\varphi'x=0,\]
and thus
\[x\varphi'x=k\quad\text{and}\quad d\varphi x=\frac{kdx}{x},\]
which gives
\[\varphi x=k\log mx.\]

The given equation of condition therefore becomes
\[k\log mx+k\log my=\psi(xpy\log cy+ypx\log cx),\]
or
\[k\log m^2xy=\psi(pxy\log c^2xy),\]
or, putting \(pxy\log c^2xy=r\) and \(xy=v\), \NFolio{I}{398}\[\psi r=k\log m^2v.\]

By the same method that gave us the functions satisfying the equation
\[\varphi x+\varphi y=\psi(xfy+yfx)\]
above, we can find the unknown functions in any other equation in two variable quantities. Indeed, by differentiating successively with respect to the two variable quantities, we can find as many equations as we need to eliminate any functions we choose, so that we arrive at an equation containing only one of these functions, which is in general a differential equation of a certain order. So in general we can find each of these functions from a single equation. It follows that such an equation is only very rarely possible. For since the form of any function contained in the given equation of condition must, by the equation itself, be independent of the forms of the other functions, it is clear that in general none of these functions can be taken as given. So, for example, the equation above could no longer be satisfied if the function \(fx\) had a form different from the one we have just found.

\PaperStart{I-18}{2}{I, XVIII. Note on a memoir by Mr. Olivier}{1}
\NFolio{I}{399}\PaperNo{XVIII.}
\PaperTitle{Note on a memoir by Mr. L. Olivier entitled “Remarks on infinite series and their convergence”}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 3, Berlin 1828.}
\ShortRule
On p. 34 of this memoir we find the following theorem for deciding whether a series is convergent or divergent:

“If, in an infinite series, the \(n\)th term, or the \(n\)th of the groups of terms that keep the same sign, multiplied by \(n\), is found to be zero for \(n=\infty\), this circumstance alone can be taken as a sign that the series is convergent; and conversely, the series cannot be convergent if the product \(n.a_n\) is not zero for \(n=\infty\).”

The last part of this theorem is quite right, but the first does not seem to be. For example, the series
\[\frac{1}{2\log 2}+\frac{1}{3\log 3}+\frac{1}{4\log 4}+\cdots+\frac{1}{n\log n}+\cdots\]
is divergent, although \(na_n=\frac{1}{\log n}\) is zero for \(n=\infty\). Indeed, the hyperbolic logarithms in question are always less than their arguments minus 1; that is, we always have \(\log(1+x)<x\). If \(x>1\) this is obvious. If \(x<1\) we have
\[\log(1+x)=x-x^2(\frac{1}{2}-\frac{1}{3}x)-x^4(\frac{1}{4}-\frac{1}{5}x)-\cdots,\]
so in this last case too \(\log(1+x)<x\), since \(\frac{1}{2}-\frac{1}{3}x\), \(\frac{1}{4}-\frac{1}{5}x\) \(\ldots\) are all positive. Putting \(x=\frac{1}{n}\) gives \NFolio{I}{400}\[\log\left(1+\frac{1}{n}\right)<\frac{1}{n}\quad\text{or else}\quad\log\frac{1+n}{n}<\frac{1}{n},\]
or
\[\log(1+n)<\frac{1}{n}+\log n=\left(1+\frac{1}{n\log n}\right)\log n;\]
so
\[\log\log(1+n)<\log\log n+\log\left(1+\frac{1}{n\log n}\right).\]
But since \(\log(1+x)<x\), we have \(\log\left(1+\frac{1}{n\log n}\right)<\frac{1}{n\log n}\), and so by the preceding expression,
\[\log\log(1+n)<\log\log n+\frac{1}{n\log n}.\]
Putting \(n=2,\penalty300 3,\penalty300 4,\penalty300 \ldots\) in turn, we find
\[\begin{gathered}\log\log 3<\log\log 2+\frac{1}{2\log 2},\\\log\log 4<\log\log 3+\frac{1}{3\log 3},\\\log\log 5<\log\log 4+\frac{1}{4\log 4},\\\Dots\\\log\log(1+n)<\log\log n+\frac{1}{n\log n},\end{gathered}\]
so by taking the sum,
\[\log\log(1+n)<\log\log 2+\frac{1}{2\log 2}+\frac{1}{3\log 3}+\frac{1}{4\log 4}+\cdots+\frac{1}{n\log n}.\]
But \(\log\log(1+n)=\infty\) for \(n=\infty\), so the sum of the given series \(\frac{1}{2\log 2}+\frac{1}{3\log 3}+\frac{1}{4\log 4}+\cdots+\frac{1}{n\log n}+\cdots\) is infinitely large, and consequently the series is divergent. So the theorem stated in the passage cited fails in this case.

In general, we can prove that it is impossible to find a function \(\varphi n\) such that every series \(a_0+a_1+a_2+a_3+\cdots+a_n+\cdots\), all of whose terms we suppose positive, is convergent if \(\varphi n.a_n\) is zero for \(n=\infty\), and divergent otherwise. We can show this with the aid of the following theorem:

If the series \(a_0+a_1+a_2+\cdots+a_n+\cdots\) is divergent, so is the following: \NFolio{I}{401}\[\frac{a_1}{a_0}+\frac{a_2}{a_0+a_1}+\frac{a_3}{a_0+a_1+a_2}+\cdots+\frac{a_n}{a_0+a_1+\cdots+a_{n-1}}+\cdots.\]

Indeed, since the quantities \(a_0\), \(a_1\), \(a_2\), \(\ldots\) are positive, by the theorem \(\log(1+x)<x\) proved above we have
\[\log(a_0+a_1+a_2+\cdots+a_n)-\log(a_0+a_1+a_2+\cdots+a_{n-1})<\frac{a_n}{a_0+a_1+a_2+\cdots+a_{n-1}},\]
that is,
\[\log\left(1+\frac{a_n}{a_0+a_1+a_2+\cdots+a_{n-1}}\right)<\frac{a_n}{a_0+a_1+a_2+\cdots+a_{n-1}}.\]
So, putting \(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\) in turn, we have
\[\begin{aligned}&\log(a_0+a_1)-\log a_0<\frac{a_1}{a_0},\\&\log(a_0+a_1+a_2)-\log(a_0+a_1)<\frac{a_2}{a_0+a_1},\\&\log(a_0+a_1+a_2+a_3)-\log(a_0+a_1+a_2)<\frac{a_3}{a_0+a_1+a_2},\\&\Dots\\&\log(a_0+a_1+\cdots+a_n)-\log(a_0+a_1+\cdots+a_{n-1})<\frac{a_n}{a_0+a_1+\cdots+a_{n-1}},\end{aligned}\]
and taking the sum gives
\[\log(a_0+a_1+\cdots+a_n)-\log a_0<\frac{a_1}{a_0}+\frac{a_2}{a_0+a_1}+\cdots+\frac{a_n}{a_0+a_1+\cdots+a_{n-1}}.\]
But if the series \(a_0+a_1+a_2+\cdots+a_n+\cdots\) is divergent, its sum is infinite, and so is the logarithm of that sum. Thus the sum of the series \(\frac{a_1}{a_0}+\frac{a_2}{a_0+a_1}+\cdots+\frac{a_n}{a_0+a_1+\cdots+a_{n-1}}+\cdots\) is also infinitely large, and this series is consequently divergent if the series \(a_0+a_1+a_2+\cdots+a_n+\cdots\) is. With this settled, suppose that \(\varphi n\) is a function of \(n\) such that the series \(a_0+a_1+a_2+\cdots+a_n+\cdots\) is convergent or divergent according as \(\varphi n.a_n\) is zero or not for \(n=\infty\). Then the series
\[\frac{1}{\varphi(1)}+\frac{1}{\varphi(2)}+\frac{1}{\varphi(3)}+\frac{1}{\varphi(4)}+\cdots+\frac{1}{\varphi n}+\cdots\]
is divergent, and the series \NFolio{I}{402}\[\begin{aligned}&\frac{1}{\varphi(2).\frac{1}{\varphi(1)}}+\frac{1}{\varphi(3)\left(\frac{1}{\varphi(1)}+\frac{1}{\varphi(2)}\right)}+\frac{1}{\varphi(4)\left(\frac{1}{\varphi(1)}+\frac{1}{\varphi(2)}+\frac{1}{\varphi(3)}\right)}+\cdots\\&\quad+\frac{1}{\varphi n\left(\frac{1}{\varphi(1)}+\frac{1}{\varphi(2)}+\frac{1}{\varphi(3)}+\cdots+\frac{1}{\varphi(n-1)}\right)}+\cdots\end{aligned}\]
convergent; for in the first we have \(a_n\varphi n=1\) and in the second \(a_n\varphi n=0\) for \(n=\infty\). Now by the theorem proved above, the second series is necessarily divergent whenever the first is; so there is no function \(\varphi n\) of the kind we supposed. Putting \(\varphi n=n\), we get for the two series in question
\[1+\frac{1}{2}+\frac{1}{3}+\frac{1}{4}+\cdots+\frac{1}{n}+\cdots\]
and
\[\frac{1}{2.1}+\frac{1}{3(1+\frac{1}{2})}+\frac{1}{4(1+\frac{1}{2}+\frac{1}{3})}+\cdots+\frac{1}{n\left(1+\frac{1}{2}+\frac{1}{3}+\cdots+\frac{1}{n-1}\right)}+\cdots,\]
which are consequently both divergent.

\PaperStart{I-19}{2}{I, XIX. The transformation of elliptic functions}{1}
\NFolio{I}{403}\PaperNo{XIX.}
\PaperTitle{Solution of a general problem concerning the transformation of elliptic functions}
\ShortRule
\Center{Astronomische Nachrichten, edited by Schumacher, vol. 6, no. 138. Altona 1828.}
\ShortRule
In number 127 of this journal Mr. Jacobi proves a very elegant theorem on the transformation of elliptic functions. This theorem is a particular case of another, more general one that I reached long ago without knowing Mr. Jacobi’s memoir. Its proof can be found in a memoir published in Mr. Crelle’s journal, entitled “Recherches sur les fonctions elliptiques.” But we can look at this theory from a much more general point of view by setting ourselves, as a problem in indeterminate analysis, to find all possible transformations of an elliptic function that can be carried out in a certain way. I have succeeded in solving a large number of problems of this kind completely. Among them is the following, which is of great importance in the theory of elliptic functions:

“Find all possible cases in which we can satisfy the differential equation
\[\frac{dy}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}}=\pm a\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}}\tag{1}\]
by taking \(y\) to be an algebraic function of \(x\), rational or irrational.”

Given the generality of the function \(y\), this problem looks quite difficult at first \NFolio{I}{404}sight, but it can be reduced to the case where we suppose \(y\) rational. For we can prove that if equation (1) holds for an irrational value of \(y\), we can always deduce another equation of the same form in which \(y\) is rational, by changing the coefficient \(a\) suitably while the quantities \(c_1\), \(e_1\), \(c\), \(e\) stay the same. The first method that comes to mind for solving the problem when \(y\) is rational is the method of undetermined coefficients; but you would soon be worn out, so extremely complicated are the equations that have to be satisfied. I therefore think that the following method, which leads to a complete solution in the simplest way, may deserve the attention of mathematicians.

If we put
\[\theta=\int_0\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}},\tag{2}\]
the quantity \(x\) is a certain function of \(\theta\); we denote it by \(\lambda\theta\). Likewise, we denote by \(\frac{\omega}{2}\) and \(\frac{\omega'}{2}\) the values of \(\theta\) corresponding to \(x=\frac{1}{c}\) and \(x=\frac{1}{e}\), in that order, and by \(\Delta\theta\) the function \(\sqrt{(1-c^2x^2)(1-e^2x^2)}\). With this settled, we can prove the following theorems:

\emph{Theorem} I. Writing \(\theta\) and \(\theta'\) for any two quantities, we always have
\[\lambda(\theta\pm\theta')=\frac{\lambda\theta.\Delta\theta'\pm\lambda\theta'.\Delta\theta}{1-c^2e^2\lambda^2\theta.\lambda^2\theta'}.\tag{3}\]
(See Exercices de calcul int., vol. I, \Go{en-f-I-23}{p. 23}.)

\emph{Theorem} II. We satisfy the equation
\[\lambda\theta'=\lambda\theta\]
in the most general way by taking
\[\theta'=(-1)^{m+m'}\theta+m\omega+m'\omega',\]
where \(m\) and \(m'\) are any integers, positive or negative. So we have
\[\lambda[(-1)^{m+m'}\theta+m\omega+m'\omega']=\lambda\theta.\tag{4}\]

This theorem holds in general, whatever the quantities \(e\) and \(c\) may be, real or imaginary. I proved it for the case where \(e^2\) is negative and \(c^2\) positive in the memoir cited above (Crelle's Journal für die reine und \NFolio{I}{405}angewandte Mathematik, Bd. 2, p. 114). The ratio of the quantities \(\omega\), \(\omega'\) is always imaginary. Moreover, they play the same role in the theory of elliptic functions as the number \(\pi\) in the theory of circular functions.

We are going to see how, with the aid of these two theorems, we can easily determine the general expression for \(y\) and the values that follow from it for \(c_1\) and \(e_1\).

Let
\[y=\psi(x)\tag{5}\]
be the rational function we are looking for. If we consider \(x\) as a function of \(y\), its value is determined by equation (5), which has a certain number of roots. Now there are relations between these roots that lead us to the expression for \(\psi(x)\).

If equation (5) is of higher than the first degree in \(x\), let \(x_1\) denote another root and \(\theta_1\) the corresponding value of \(\theta\), so that \(x_1=\lambda\theta_1\), \(y=\psi(x)=\psi(x_1)\).

By formula (2), equation (1) becomes, if we denote the radical on the left-hand side by \(\sqrt{R}\),
\[\frac{dy}{\sqrt{R}}=\pm ad\theta.\]
If we replace \(x\) by \(x_1\), or, what comes to the same thing, \(\theta\) by \(\theta_1\), the value of \(y\) stays the same, and consequently \(\frac{dy}{\sqrt{R}}\) either stays the same or becomes \(-\frac{dy}{\sqrt{R}}\). So we have
\[\pm\frac{dy}{\sqrt{R}}=\pm ad\theta_1,\]
and hence \(d\theta_1=\pm d\theta\), from which by integrating we get \(\theta_1=\alpha\pm\theta\), where \(\alpha\) is a quantity independent of \(\theta\). Consequently we have \(x_1=\lambda(\alpha\pm\theta)\). It is enough to take \(\theta\) with the sign \(+\); for by formula (4), with \(m=1\), \(m'=0\), we have \(\lambda\theta=\lambda(\omega-\theta)\), so \(\lambda(\alpha-\theta)=\lambda(\omega-\alpha+\theta)\), where \(\omega-\alpha\) is a new constant. We can therefore put \(x_1=\lambda(\theta+\alpha)\). This establishes the following theorem.

\emph{Theorem} III. “If a root of the equation \(y=\psi(x)\) is represented by \(\lambda\theta\), any other root has the form \(\lambda(\theta+\alpha)\), where \(\alpha\) is a constant quantity.”

\NFolio{I}{406}If we could find all the values of \(\alpha\), nothing would be easier than to determine the value of \(y\) afterward. Now this is what we are going to do with the aid of Theorem II. Since the quantities \(\lambda\theta\) and \(\lambda(\theta+\alpha)\) are roots, we have at the same time
\[y=\psi(\lambda\theta)=\psi[\lambda(\theta+\alpha)],\]
an equation that must hold for any value of \(\theta\). Putting \(\theta+\alpha\), \(\theta+2\alpha\), \(\ldots\) \(\theta+k\alpha\) in place of \(\theta\) in turn gives
\[\psi(\lambda\theta)=\psi[\lambda(\theta+\alpha)]=\psi[\lambda(\theta+2\alpha)]=\cdots=\psi[\lambda(\theta+k\alpha)];\]
so we have
\[y=\psi[\lambda(\theta+k\alpha)],\]
where \(k\) is any integer. We see from this that not only \(\lambda(\theta+\alpha)\) but every quantity of the form \(\lambda(\theta+k\alpha)\) is a root of the equation \(y=\psi(x)\). Now since \(k\) can have infinitely many different values, several of the quantities \(\lambda(\theta+k\alpha)\) must be equal for different values of \(k\), for the equation \(y=\psi(x)\) has only a limited number of roots.

So let \(\lambda(\theta+k\alpha)=\lambda(\theta+k'\alpha)\), where we suppose \(k\) greater than \(k'\). Putting \(\theta-k'\alpha\) in place of \(\theta\) gives \(\lambda[\theta+(k-k')\alpha]=\lambda\theta\), or else, putting \(k-k'=n\),
\[\lambda(\theta+n\alpha)=\lambda\theta.\tag{6}\]
This equation determines the value of \(\alpha\), for by Theorem II it gives
\[\theta+n\alpha=(-1)^{m+m'}\theta+m\omega+m'\omega'.\]
Since \(\theta\) is variable, this gives \((-1)^{m+m'}=1\) and \(n\alpha=m\omega+m'\omega'\); so \(m+m'\) must be an even number, and then we have
\[\alpha=\frac{m}{n}\omega+\frac{m'}{n}\omega',\tag{7}\]
where \(\frac{m}{n}\) and \(\frac{m'}{n}\) may denote any rational quantities. We see, then, that for the quantity \(\lambda(\theta+\alpha)\) to be a root of the equation \(y=\psi(x)\) at the same time as \(\lambda\theta\), the constant \(\alpha\) must have the form
\[\alpha=\mu\omega+\mu'\omega',\tag{8}\]
where \(\mu\) and \(\mu'\) are positive or negative rational quantities. When the quantity \NFolio{I}{407}\(\alpha\) has such a value, the expression \(\lambda(\theta+k\alpha)\) has only a limited number of different values; for since \(\lambda(\theta+n\alpha)=\lambda\theta\), we likewise have \(\lambda[\theta+(n+1)\alpha]=\lambda(\theta+\alpha)\); \(\lambda[\theta+(n+2)\alpha]=\lambda(\theta+2\alpha)\), etc.

With this settled, if the degree of the equation \(y=\psi(x)\) exceeds the number of unequal values of \(\lambda(\theta+k\alpha)\), let \(\lambda(\theta+\alpha_1)\) be a new root, different from the roots \(\lambda(\theta+k\alpha)\). In the same way we must have \(\alpha_1=\mu_1\omega+\mu_1'\omega'\) and \(\psi(\lambda\theta)=\psi[\lambda(\theta+k_1\alpha_1)]\). Putting \(\theta+k\alpha\) in place of \(\theta\) and noting that \(\psi[\lambda(\theta+k\alpha)]=\psi(\lambda\theta)=y\), we get
\[y=\psi[\lambda(\theta+k\alpha+k_1\alpha_1)],\]
so \(\lambda(\theta+k\alpha+k_1\alpha_1)\) is a root whatever the integers \(k\) and \(k_1\) may be. If the degree of the equation \(y=\psi(x)\) now exceeds the number of unequal values of the expression \(\lambda(\theta+k\alpha+k_1\alpha_1)\), let \(\lambda(\theta+\alpha_2)\) be a new root. We must have \(\alpha_2=\mu_2\omega+\mu_2'\omega'\) and \(\psi(\lambda\theta)=\psi[\lambda(\theta+k_2\alpha_2)]\), from which, putting \(\theta+k\alpha+k_1\alpha_1\) in place of \(\theta\), we get
\[y=\psi[\lambda(\theta+k\alpha+k_1\alpha_1+k_2\alpha_2)].\]
Consequently, all the quantities contained in the expression \(\lambda(\theta+k\alpha+k_1\alpha_1+k_2\alpha_2)\) are roots, whatever the integers \(k\), \(k_1\), \(k_2\) may be. Continuing this reasoning until we have exhausted all the roots of the equation \(y=\psi(x)\), we get the following theorem:

\emph{Theorem} IV. All the roots of the equation \(y=\psi(x)\) can be represented by the unequal values of the expression
\[\lambda(\theta+k_1\alpha_1+k_2\alpha_2+k_3\alpha_3+\cdots+k_\nu\alpha_\nu),\]
on giving \(k_1\), \(k_2\), \(\ldots\) \(k_\nu\) all integer values, the quantities \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_\nu\) being of the form
\[\mu\omega+\mu'\omega',\]
where \(\mu\) and \(\mu'\) are rational quantities.

With this settled, denote these values of the expression \(\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu)\) by \(\lambda(\theta)\), \(\lambda(\theta+\alpha_1)\), \(\lambda(\theta+\alpha_2)\), \(\ldots\) \(\lambda(\theta+\alpha_{m-1})\), and put \(\psi(x)=\frac{p}{q}\), where \(p\) and \(q\) are integral functions of \(x\) with no common divisor. We then have
\[p-qy=A(x-\lambda\theta)[x-\lambda(\theta+\alpha_1)][x-\lambda(\theta+\alpha_2)]\ldots[x-\lambda(\theta+\alpha_{m-1})],\]
an equation that holds for any value of \(x\). \(A\) is the coefficient \NFolio{I}{408}of \(x^m\) in \(p-qy\), so it has the form \(f-gy\), where \(f\) and \(g\) are constants. Consequently we have
\[p-qy=(f-gy)[x-\lambda\theta][x-\lambda(\theta+\alpha_1)]\ldots[x-\lambda(\theta+\alpha_{m-1})].\tag{9}\]

From this we get an expression for \(y\) in terms of \(\theta\), either by giving \(x\) a particular value or by comparing the coefficients of the same power of \(x\) on the two sides. Such an expression for \(y\) contains three unknown constant quantities, and the problem now reduces to finding all the cases in which these three quantities can be determined so that the given equation is satisfied. Now we will see in a moment that this is always possible, whatever the quantities \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_\nu\) may be, by suitably determining two of the quantities \(a\), \(e_1\), \(c_1\). But before considering the general case, we begin with the case where \(p\) and \(q\) are of the first degree, for a theorem that follows from it will help us reach the solution of the general problem.

So let
\[y=\frac{f'+fx}{g'+gx};\]
we get
\[\begin{gathered}1\pm c_1y=\frac{g'\pm c_1f'+(g\pm c_1f)x}{g'+gx},\quad 1\pm e_1y=\frac{g'\pm e_1f'+(g\pm e_1f)x}{g'+gx},\\dy=\frac{fg'-f'g}{(g'+gx)^2}dx.\end{gathered}\]

Substituting these expressions, equation (1) becomes
\[\begin{gathered}\frac{fg'-f'g}{\sqrt{(g'^2-c_1^2f'^2)(g'^2-e_1^2f'^2)}}\cdot\frac{dx}{\sqrt{\left(1+\frac{g+c_1f}{g'+c_1f'}x\right)\left(1+\frac{g-c_1f}{g'-c_1f'}x\right)\left(1+\frac{g+e_1f}{g'+e_1f'}x\right)\left(1+\frac{g-e_1f}{g'-e_1f'}x\right)}}\\=\pm a\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}}.\end{gathered}\]
We readily find that this formula can be satisfied only in one of the following ways:
\[y=ax,\quad c_1^2=\frac{c^2}{a^2},\quad e_1^2=\frac{e^2}{a^2};\tag{10}\]
\[y=\frac{a}{ec}\cdot\frac{1}{x},\quad c_1^2=\frac{c^2}{a^2},\quad e_1^2=\frac{e^2}{a^2};\tag{11}\]
\NFolio{I}{409}\[\left\{\begin{aligned}&y=m\frac{1-x\sqrt{ec}}{1+x\sqrt{ec}},\quad c_1=\frac{1}{m}\frac{\sqrt{c}-\sqrt{e}}{\sqrt{c}+\sqrt{e}},\\&e_1=\frac{1}{m}\frac{\sqrt{c}+\sqrt{e}}{\sqrt{c}-\sqrt{e}},\quad a=\frac{m\sqrt{-1}}{2}(c-e).\end{aligned}\right.\tag{12}\]
We can take the quantities \(c\), \(e\), \(\sqrt{c}\), \(\sqrt{e}\) with whatever signs we please.

With this settled, let us return to equation (9). Denoting by \(f'\) and \(g'\) the coefficients of \(x^{m-1}\) in \(p\) and \(q\), we have
\[f'-g'y=-(f-gy)[\lambda\theta+\lambda(\theta+\alpha_1)+\lambda(\theta+\alpha_2)+\cdots+\lambda(\theta+\alpha_{m-1})],\]
from which, on putting for brevity
\[\varphi\theta=\lambda\theta+\lambda(\theta+\alpha_1)+\lambda(\theta+\alpha_2)+\cdots+\lambda(\theta+\alpha_{m-1}),\tag{13}\]
we get
\[y=\frac{f'+f.\varphi\theta}{g'+g.\varphi\theta},\tag{14}\]
an equation that serves to determine the function \(y\) except when \(\varphi\theta\) reduces to a constant quantity.

By hypothesis, \(y\) must be a rational function of \(x\), so the function \(\varphi\theta\) must be rational as well. We must therefore first examine in what cases this can hold.

Let \(\lambda(\theta+\alpha)\) be any one of the quantities \(\lambda(\theta+\alpha_1)\), \(\lambda(\theta+\alpha_2)\), \(\ldots\). It follows from what precedes that \(\lambda(\theta+k\alpha)\) is likewise equal to one of them. Now let \(\lambda(\theta+n\alpha)=\lambda\theta\), which always holds if we choose the integer \(n\) suitably. Putting \(\theta-\alpha\) in place of \(\theta\), we have \(\lambda[\theta+(n-1)\alpha]=\lambda(\theta-\alpha)\); so \(\lambda(\theta-\alpha)\) is also among the quantities in question. It follows that if \(\lambda(\theta-\alpha_1)\) differs from \(\lambda(\theta+\alpha_1)\), the quantity \(\lambda(\theta-\alpha_1)\) is equal to one of the quantities \(\lambda(\theta+\alpha_2)\), \(\lambda(\theta+\alpha_3)\), \(\ldots\). Let us therefore first find the values of \(\alpha\) that give \(\lambda(\theta-\alpha)=\lambda(\theta+\alpha)\), that is, \(\lambda(\theta+2\alpha)=\lambda\theta\). By equation (7) we have
\[\alpha=\frac{m}{2}\omega+\frac{m'}{2}\omega',\]
where \(m+m'\) is an even number. If we give \(m\) and \(m'\) all integer values starting from zero such that \(m+m'\) is even, \(\lambda(\theta+\alpha)\) takes the following values: \NFolio{I}{410}\[\begin{gathered}\lambda\theta,\quad\lambda(\theta+\omega),\quad\lambda(\theta+\omega'),\quad\lambda\left(\theta+\frac{\omega}{2}+\frac{\omega'}{2}\right),\quad\lambda\left(\theta+\frac{3\omega}{2}+\frac{\omega'}{2}\right),\\\lambda(\theta+\omega+\omega'),\quad\text{etc.};\end{gathered}\]
but by Theorem II it is clear that the only ones of these values that differ from one another are
\[\lambda\theta,\quad\lambda(\theta+\omega),\quad\lambda\left(\theta+\frac{\omega}{2}+\frac{\omega'}{2}\right),\quad\lambda\left(\theta+\frac{3\omega}{2}+\frac{\omega'}{2}\right).\]
So since \(\lambda(\theta+\alpha)\) must differ from \(\lambda\theta\), \(\lambda(\theta+\alpha)\) can have only one of these three values:
\[\lambda(\theta+\omega),\quad\lambda\left(\theta+\frac{\omega}{2}+\frac{\omega'}{2}\right),\quad\lambda\left(\theta+\frac{3\omega}{2}+\frac{\omega'}{2}\right).\]
Except for these quantities, then, there always corresponds to \(\lambda(\theta+\alpha)\) another term \(\lambda(\theta-\alpha)\). It follows that we can write the expression for \(\varphi\theta\) as follows:
\[\begin{aligned}&\varphi\theta=\lambda\theta+k.\lambda(\theta+\omega)+k'.\lambda\left(\theta+\frac{\omega}{2}+\frac{\omega'}{2}\right)+k''.\lambda\left(\theta+\frac{3\omega}{2}+\frac{\omega'}{2}\right)\\&+\lambda(\theta+\alpha_1)+\lambda(\theta-\alpha_1)+\lambda(\theta+\alpha_2)+\lambda(\theta-\alpha_2)+\cdots+\lambda(\theta+\alpha_n)+\lambda(\theta-\alpha_n),\end{aligned}\tag{15}\]
where \(k\), \(k'\), \(k''\) are equal to zero or one.

To get the expression for \(\varphi\theta\) in terms of \(x\), we now go back to formula (3). First putting \(\theta'=\frac{\omega}{2}\) in it, we have \(\lambda\theta'=\frac{1}{c}\), so \(\Delta(\theta')=0\), and consequently
\[\lambda\left(\theta\pm\frac{\omega}{2}\right)=\pm\frac{1}{c}\cdot\frac{\Delta\theta}{1-e^2\lambda^2\theta}.\]
Now \(\Delta\theta=\sqrt{(1-e^2x^2)(1-c^2x^2)}\), so
\[\lambda\left(\theta\pm\frac{\omega}{2}\right)=\pm\frac{1}{c}\sqrt{\frac{1-c^2x^2}{1-e^2x^2}}.\]
In the same way, putting \(\theta'=\frac{\omega'}{2}\), we have
\[\lambda\left(\theta+\frac{\omega'}{2}\right)=\frac{1}{e}\sqrt{\frac{1-e^2x^2}{1-c^2x^2}}.\]
The first formula gives
\[\lambda\left(\theta-\frac{\omega}{2}\right)=-\lambda\left(\theta+\frac{\omega}{2}\right);\tag{16}\]
\NFolio{I}{411}so, putting \(\theta+\frac{\omega}{2}\) in place of \(\theta\),
\[\lambda(\theta+\omega)=-\lambda\theta=-x.\tag{17}\]
Multiplying \(\lambda\left(\theta-\frac{\omega}{2}\right)\) by \(\lambda\left(\theta+\frac{\omega'}{2}\right)\) gives
\[\lambda\left(\theta-\frac{\omega}{2}\right).\lambda\left(\theta+\frac{\omega'}{2}\right)=-\frac{1}{ec},\tag{18}\]
from which, by putting \(\theta+\frac{\omega}{2}\) and \(\theta+\frac{3\omega}{2}\) in place of \(\theta\), we get
\[\left\{\begin{aligned}&\lambda\left(\theta+\frac{\omega}{2}+\frac{\omega'}{2}\right)=-\frac{1}{ec}\cdot\frac{1}{\lambda\theta}=-\frac{1}{ec}\cdot\frac{1}{x},\\&\lambda\left(\theta+\frac{3\omega}{2}+\frac{\omega'}{2}\right)=-\frac{1}{ec}\cdot\frac{1}{\lambda(\theta+\omega)}=\frac{1}{ec}\cdot\frac{1}{x}.\end{aligned}\right.\tag{19}\]
Formula (3) also gives, on putting \(\theta'=\alpha\),
\[\lambda(\theta+\alpha)+\lambda(\theta-\alpha)=\frac{2x.\Delta\alpha}{1-e^2c^2\lambda^2\alpha.x^2}.\tag{20}\]

We see from this that the expression for \(\varphi\theta\) is always a rational function of \(x\), namely
\[\varphi\theta=(1-k)x+\frac{k''-k'}{ec}\cdot\frac{1}{x}+\sum\frac{2x.\Delta\alpha}{1-e^2c^2\lambda^2\alpha.x^2},\tag{21}\]
using the summation sign \(\sum\) for brevity.

With this settled, we must consider several cases according to the different values of \(k\), \(k'\), \(k''\).

\Head{\emph{First case. If \(k=k'=k''=0\).}}
If the three quantities \(k\), \(k'\), \(k''\) are equal to zero, the expression for \(\varphi\theta\) becomes
\[\begin{aligned}&\varphi\theta=\lambda\theta+\lambda(\theta+\alpha_1)+\lambda(\theta-\alpha_1)+\lambda(\theta+\alpha_2)+\lambda(\theta-\alpha_2)+\cdots\\&\quad+\lambda(\theta+\alpha_n)+\lambda(\theta-\alpha_n)\end{aligned}\tag{22}\]
and
\[\varphi\theta=x+2x\sum\frac{\Delta\alpha}{1-e^2c^2\lambda^2\alpha.x^2}.\tag{23}\]
So the first condition, that \(y\) be rational in \(x\), is satisfied. We must \NFolio{I}{412}now substitute its expression in the given equation and see whether the equation can be satisfied.

First, equation (14) gives
\[\begin{gathered}1\pm c_1y=\frac{g'\pm c_1f'+(g\pm c_1f)\varphi\theta}{g'+g\varphi\theta},\\1\pm e_1y=\frac{g'\pm e_1f'+(g\pm e_1f)\varphi\theta}{g'+g\varphi\theta}.\end{gathered}\]

With this settled, let \(\delta\), \(\delta'\), \(\varepsilon\), \(\varepsilon'\) denote values of \(\theta\) corresponding, in order, to \(y=+\frac{1}{c_1}\), \(y=-\frac{1}{c_1}\), \(y=+\frac{1}{e_1}\), \(y=-\frac{1}{e_1}\). We must have
\[\left\{\begin{aligned}&g'-c_1f'+(g-c_1f)\varphi\delta=0,\quad g'+c_1f'+(g+c_1f)\varphi\delta'=0,\\&g'-e_1f'+(g-e_1f)\varphi\varepsilon=0,\quad g'+e_1f'+(g+e_1f)\varphi\varepsilon'=0.\end{aligned}\right.\tag{24}\]
By these equations the values of \(1-c_1y\), \(1+c_1y\), \(1-e_1y\), \(1+e_1y\) become, if we put for brevity
\[g'+g\varphi\theta=r,\tag{25}\]
\[\left\{\begin{aligned}&1-c_1y=\frac{g'-c_1f'}{r}\left(1-\frac{\varphi\theta}{\varphi\delta}\right),\\&1+c_1y=\frac{g'+c_1f'}{r}\left(1-\frac{\varphi\theta}{\varphi\delta'}\right),\\&1-e_1y=\frac{g'-e_1f'}{r}\left(1-\frac{\varphi\theta}{\varphi\varepsilon}\right),\\&1+e_1y=\frac{g'+e_1f'}{r}\left(1-\frac{\varphi\theta}{\varphi\varepsilon'}\right).\end{aligned}\right.\tag{26}\]
Substituting the expression for \(\varphi\theta\) in terms of \(x\) in \(1-\frac{\varphi\theta}{\varphi\delta}\) gives a result of the form
\[1-\frac{\varphi\theta}{\varphi\delta}=\frac{1+A_1x+A_2x^2+\cdots+A_{2n+1}x^{2n+1}}{(1-e^2c^2\lambda^2\alpha_1x^2)(1-e^2c^2\lambda^2\alpha_2x^2)\cdots(1-e^2c^2\lambda^2\alpha_nx^2)}.\]

Putting \(\theta=\delta\) makes the right-hand side vanish, but it is clear from what precedes that \(\varphi(\theta)\) does not change value if we put any one of the quantities \(\theta\pm\alpha_1\), \(\theta\pm\alpha_2\) \(\ldots\) \(\theta\pm\alpha_n\) in place of \(\theta\). So the numerator on the right-hand side must vanish whenever \(x\) has one of the values \(\lambda\delta\), \(\lambda(\delta\pm\alpha_1)\), \(\lambda(\delta\pm\alpha_2)\), \(\ldots\) \(\lambda(\delta\pm\alpha_n)\). So, since the number of \NFolio{I}{413}these values, which are in general all different from one another, is \(2n+1\), it follows that
\[\begin{aligned}&1+A_1x+\cdots+A_{2n+1}x^{2n+1}=\left(1-\frac{x}{\lambda\delta}\right)\left(1-\frac{x}{\lambda(\delta+\alpha_1)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_1)}\right)\\&\quad\cdots\left(1-\frac{x}{\lambda(\delta+\alpha_n)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_n)}\right).\end{aligned}\]
Substituting, then, and putting for brevity
\[\varrho=(1-e^2c^2\lambda^2\alpha_1x^2)(1-e^2c^2\lambda^2\alpha_2x^2)\ldots(1-e^2c^2\lambda^2\alpha_nx^2),\tag{27}\]
we get
\[\begin{aligned}&1-\frac{\varphi\theta}{\varphi\delta}=\frac{1}{\varrho}\cdot\left(1-\frac{x}{\lambda\delta}\right)\left(1-\frac{x}{\lambda(\delta+\alpha_1)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_1)}\right)\\&\quad\cdots\left(1-\frac{x}{\lambda(\delta+\alpha_n)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_n)}\right),\end{aligned}\tag{28}\]
a formula that holds for any values of \(\delta\) and \(\theta\).

With the aid of this formula it is easy to find the cases in which we can satisfy the given equation. We can write this equation as follows:
\[\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}=\frac{1}{a}\frac{dy}{dx}\sqrt{(1-c^2x^2)(1-e^2x^2)}.\tag{29}\]
This shows us that one of the four functions \(1\pm c_1y\), \(1\pm e_1y\) must vanish when we give \(x\) one of the four values \(\pm\frac{1}{c}\), \(\pm\frac{1}{e}\), that is, when we give \(\theta\) one of the values \(\pm\frac{\omega}{2}\), \(\pm\frac{\omega'}{2}\).

Suppose first that \(1-c_1y=0\) for \(\theta=\frac{\omega}{2}\), \(1+c_1y=0\) for \(\theta=-\frac{\omega}{2}\), \(1-e_1y=0\) for \(\theta=\frac{\omega'}{2}\), \(1+e_1y=0\) for \(\theta=-\frac{\omega'}{2}\). We can take \(\delta=\frac{\omega}{2}\), \(\delta'=-\frac{\omega}{2}\), \(\varepsilon=\frac{\omega'}{2}\), \(\varepsilon'=-\frac{\omega'}{2}\). Substituting these values in equations (24) and noting that \(\varphi\left(-\frac{\omega}{2}\right)=-\varphi\left(\frac{\omega}{2}\right)\), \(\varphi\left(-\frac{\omega'}{2}\right)=-\varphi\left(\frac{\omega'}{2}\right)\), we get
\[g'=c_1f.\varphi\left(\frac{\omega}{2}\right)=e_1f.\varphi\left(\frac{\omega'}{2}\right);\quad f'=\frac{g}{c_1}\varphi\left(\frac{\omega}{2}\right)=\frac{g}{e_1}\varphi\left(\frac{\omega'}{2}\right).\]
We satisfy these equations by taking \NFolio{I}{414}\[g=f'=0,\quad\frac{f}{g'}=\frac{1}{k},\quad c_1=\frac{k}{\varphi\left(\frac{\omega}{2}\right)},\quad e_1=\frac{k}{\varphi\left(\frac{\omega'}{2}\right)},\tag{30}\]
where \(k\) is arbitrary.

The value of \(y\) becomes
\[y=\frac{1}{k}\varphi\theta,\tag{31}\]
and we then have
\[1\pm c_1y=1\pm\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)},\quad 1\pm e_1y=1\pm\frac{\varphi\theta}{\varphi\left(\frac{\omega'}{2}\right)}.\]
With this settled, put \(\delta=\pm\frac{\omega}{2}\), \(\pm\frac{\omega'}{2}\) in formula (28). We get
\[\begin{aligned}&1-\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}=\frac{1}{\varrho}\left\{1-\frac{x}{\lambda\frac{\omega}{2}}\right\}\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}+\alpha_1\right)}\right\}\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}-\alpha_1\right)}\right\}\cdots\\&\quad\cdots\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}+\alpha_n\right)}\right\}\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}-\alpha_n\right)}\right\}.\end{aligned}\tag{32}\]
Now \(\lambda\left(\frac{\omega}{2}\right)=\frac{1}{c}\), and by formula (16) we have \(\lambda\left(\frac{\omega}{2}+\alpha\right)=\lambda\left(\frac{\omega}{2}-\alpha\right)\), so
\[\begin{aligned}&1-\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}=\frac{1}{\varrho}(1-cx)\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}-\alpha_1\right)}\right\}^2\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}-\alpha_2\right)}\right\}^2\cdots\\&\quad\cdots\left\{1-\frac{x}{\lambda\left(\frac{\omega}{2}-\alpha_n\right)}\right\}^2.\end{aligned}\tag{33}\]
We get analogous expressions for \(1+\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\), \(1\pm\frac{\varphi\theta}{\varphi\left(\frac{\omega'}{2}\right)}\) by putting \(\delta=-\frac{\omega}{2}\), \(\delta=\pm\frac{\omega'}{2}\).

Putting, then, for brevity,
\[\left\{\begin{aligned}&t=\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_1\right)}\right\}\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_2\right)}\right\}\cdots\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_n\right)}\right\},\\&t'=\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega'}{2}-\alpha_1\right)}\right\}\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega'}{2}-\alpha_2\right)}\right\}\cdots\left\{1-\frac{x^2}{\lambda^2\left(\frac{\omega'}{2}-\alpha_n\right)}\right\},\end{aligned}\right.\tag{34}\]
\NFolio{I}{415}we find
\[1-c_1^2y^2=(1-c^2x^2)\frac{t^2}{\varrho^2},\quad 1-e_1^2y^2=(1-e^2x^2)\frac{t'^2}{\varrho^2},\tag{35}\]
and from this
\[\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}=\pm\frac{tt'}{\varrho^2}\sqrt{(1-c^2x^2)(1-e^2x^2)}.\tag{36}\]
Now the two equations (35) show us that \(\varrho^2\frac{dy}{dx}\) is an integral function of \(x\) divisible by both integral functions \(t\) and \(t'\); so, since these functions have no common divisor, it follows that \(\varrho^2\frac{dy}{dx}\) is divisible by their product. But the degree of the function \(\varrho^2\frac{dy}{dx}\) is exactly the same as that of the function \(tt'\), namely \(4n\). So the expression \(\frac{\varrho^2\frac{dy}{dx}}{tt'}\) reduces to a constant. Denoting it by \(a\), we have
\[dy=a\frac{tt'}{\varrho^2}dx,\tag{37}\]
and hence equation (36) gives
\[\frac{dy}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}}=\pm a\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}},\tag{38}\]
that is, the given equation.

To determine the coefficient \(a\), put \(x\) equal to infinity in (37). From the values of the functions \(\varrho\), \(t\), \(t'\) we get
\[\frac{dy}{dx}=\frac{a}{(-e^2c^2)^{2n}.\lambda^4\alpha_1\ldots\lambda^4\alpha_n.\lambda^2\left(\frac{\omega}{2}-\alpha_1\right)\ldots\lambda^2\left(\frac{\omega}{2}-\alpha_n\right).\lambda^2\left(\frac{\omega'}{2}-\alpha_1\right)\ldots\lambda^2\left(\frac{\omega'}{2}-\alpha_n\right)}.\]
But by formula (18) we have \(\lambda^2\left(\frac{\omega}{2}-\alpha\right).\lambda^2\left(\frac{\omega'}{2}-\alpha\right)=\frac{1}{c^2e^2}\), so
\[\frac{dy}{dx}=\frac{a}{\lambda^4\alpha_1.\lambda^4\alpha_2\ldots\lambda^4\alpha_n}\cdot\frac{1}{(e^2c^2)^n}.\tag{39}\]
Now, differentiating the equation
\[y=\frac{1}{k}\varphi\theta=\frac{1}{k}\left(x+2x\sum\frac{\Delta(\alpha)}{1-e^2c^2\lambda^2\alpha.x^2}\right)\tag{40}\]
\NFolio{I}{416}and then putting \(x=\frac{1}{0}\), we have \(\frac{dy}{dx}=\frac{1}{k}\). Equating this value to the preceding one gives
\[a=(e^2c^2)^n\frac{1}{k}\lambda^4\alpha_1.\lambda^4\alpha_2\ldots\lambda^4\alpha_n.\tag{41}\]

We can give the expression for \(y\) another form that is simpler in some respects. Multiplying both sides of equation (28) by \(\varphi\delta\) and then putting \(\delta=0\) gives
\[\varphi\theta=\frac{Ax}{\varrho}\left(1-\frac{x^2}{\lambda^2\alpha_1}\right)\left(1-\frac{x^2}{\lambda^2\alpha_2}\right)\cdots\left(1-\frac{x^2}{\lambda^2\alpha_n}\right),\]
where \(A\) is a constant quantity. Giving \(x\) the value \(\frac{1}{0}\) after dividing by \(x\), we find
\[A=(e^2c^2)^n.\lambda^4\alpha_1.\lambda^4\alpha_2\ldots\lambda^4\alpha_n=ak.\tag{42}\]
The expression for \(y\) therefore becomes
\[y=a\frac{x\left(1-\frac{x^2}{\lambda^2\alpha_1}\right)\left(1-\frac{x^2}{\lambda^2\alpha_2}\right)\cdots\left(1-\frac{x^2}{\lambda^2\alpha_n}\right)}{(1-e^2c^2\lambda^2\alpha_1x^2)(1-e^2c^2\lambda^2\alpha_2x^2)\ldots(1-e^2c^2\lambda^2\alpha_nx^2)}.\tag{43}\]

There is yet another very simple way to express \(y\). Putting \(x=\frac{1}{0}\) in (28) after dividing both sides by \(x\), we find
\[\begin{aligned}&\varphi\delta=\\&(e^2c^2)^n\lambda^2\alpha_1.\lambda^2\alpha_2\ldots\lambda^2\alpha_n.\lambda\delta.\lambda(\alpha_1+\delta)\lambda(\alpha_1-\delta)\ldots\lambda(\alpha_n+\delta)\lambda(\alpha_n-\delta)\\&\quad=\lambda\delta+\lambda(\delta+\alpha_1)+\lambda(\delta-\alpha_1)+\cdots+\lambda(\delta+\alpha_n)+\lambda(\delta-\alpha_n),\end{aligned}\tag{44}\]
a formula that holds for any value of \(\delta\).

So putting \(\theta\) in place of \(\delta\) and multiplying by \(\frac{1}{k}\), we have \(y\) expressed as follows:
\[y=\frac{1}{k}(ec)^{2n}b.\lambda\theta.\lambda(\alpha_1+\theta).\lambda(\alpha_1-\theta)\ldots\lambda(\alpha_n+\theta).\lambda(\alpha_n-\theta),\tag{45}\]
where, for brevity, we have put
\[b=\lambda^2\alpha_1.\lambda^2\alpha_2.\lambda^2\alpha_3\ldots\lambda^2\alpha_n.\tag{46}\]

\NFolio{I}{417}Putting \(\theta=+\frac{\omega}{2}\), \(\theta=+\frac{\omega'}{2}\), we get \(\frac{1}{c_1}\) and \(\frac{1}{e_1}\) as the corresponding values of \(y\), so:
\[\left\{\begin{aligned} &\frac{1}{c_1}=(-1)^n\frac{b}{k}e^{2n}.c^{2n-1}.\left[\lambda\left(\frac{\omega}{2}-\alpha_1\right).\lambda\left(\frac{\omega}{2}-\alpha_2\right)\ldots\lambda\left(\frac{\omega}{2}-\alpha_n\right)\right]^2\\ &\frac{1}{e_1}=(-1)^n\frac{b}{k}e^{2n-1}.c^{2n}.\left[\lambda\left(\frac{\omega'}{2}-\alpha_1\right).\lambda\left(\frac{\omega'}{2}-\alpha_2\right)\ldots\lambda\left(\frac{\omega'}{2}-\alpha_n\right)\right]^2. \end{aligned}\right.\tag{47}\]

If, then, the quantities \(c_1\), \(e_1\), \(a\), \(y\) have the values given by equations (41), (43), (45), (47), equation (1) is satisfied when we choose the sign of the right-hand side suitably. We must note that this sign is not the same for all values of \(x\), but it is always the same for values of \(x\) between certain limits. We must take the sign \(+\) if \(x\) is very small and then keep the same sign up to a certain limit. In every case the sign to take is determined by equation (36).

The preceding results contain Mr. Jacobi’s theorem as a particular case. For we get it by putting \(\alpha_1=\frac{2\omega}{2n+1}\), \(c=1\), \(c_1=1\). We then find \(\alpha_2=\frac{4\omega}{2n+1}\), \(\alpha_3=\frac{6\omega}{2n+1},\cdots\alpha_n=\frac{2n\omega}{2n+1}\),
\[\left\{\begin{aligned} &k=b.e^{2n}\left[\lambda\left(\frac{1}{2n+1}\frac{\omega}{2}\right).\lambda\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\lambda\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^2,\\ &e_1=e^{2n+1}.\left[\lambda\left(\frac{1}{2n+1}\frac{\omega}{2}\right).\lambda\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\lambda\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^4,\\ &a=\left\{\frac{\lambda\left(\frac{\omega}{2n+1}\right).\lambda\left(\frac{2\omega}{2n+1}\right).\lambda\left(\frac{3\omega}{2n+1}\right)\cdots\lambda\left(\frac{n\omega}{2n+1}\right)}{\lambda\left(\frac{1}{2n+1}\frac{\omega}{2}\right).\lambda\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\lambda\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)}\right\}^2,\\ &y=\frac{\lambda\theta.\lambda\left(\frac{2\omega}{2n+1}+\theta\right).\lambda\left(\frac{2\omega}{2n+1}-\theta\right)\cdots\lambda\left(\frac{2n\omega}{2n+1}+\theta\right).\lambda\left(\frac{2n\omega}{2n+1}-\theta\right)}{\left[\lambda\left(\frac{1}{2n+1}\frac{\omega}{2}\right).\lambda\left(\frac{3}{2n+1}\frac{\omega}{2}\right)\cdots\lambda\left(\frac{2n-1}{2n+1}\frac{\omega}{2}\right)\right]^2},\\ &\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}=\pm a\frac{dx}{\sqrt{(1-x^2)(1-e^2x^2)}}=\pm ad\theta. \end{aligned}\right.\tag{48}\]
We must take the upper sign if \(x\) lies between the limits \NFolio{I}{418}\(+\lambda\left(\frac{4m+1}{2n+1}\frac{\omega}{2}\right)\) and \(+\lambda\left(\frac{4m+3}{2n+1}\frac{\omega}{2}\right)\), and the lower sign if \(x\) lies between the limits \(\lambda\left(\frac{4m+3}{2n+1}\frac{\omega}{2}\right)\) and \(\lambda\left(\frac{4m+5}{2n+1}\frac{\omega}{2}\right)\).

Putting \(\alpha_1=\frac{m\omega+m'\omega'}{2n+1}\) in our general formula, where \(m+m'\) is an even number and the three numbers \(m\), \(m'\), \(2n+1\) are not divisible by a common factor, gives a formula more general than Mr. Jacobi’s, namely the one I proved in “Recherches sur les fonctions elliptiques.” In this case, putting \(\alpha=\frac{m\omega+m'\omega'}{2n+1}\), we have \(\alpha_1=\alpha\), \(\alpha_2=2\alpha\), \(\alpha_3=3\alpha,\ldots\alpha_n=n\alpha\), which is enough to determine the quantities \(c_1\), \(e_1\), \(a\) and \(y\).

In what precedes we proved that we get a suitable value of the function \(y\) by taking \(f'=g=0\) in the general expression for this function, \(y=\frac{f'+f.\varphi\theta}{g'+g.\varphi\theta}\). We can easily find all the other possible solutions with the aid of formulas (10), (11), (12). Let
\[y_1=\frac{f'+f.\varphi\theta}{g'+g.\varphi\theta},\tag{49}\]
and let \(c_2\), \(e_2\) denote the corresponding values of \(c_1\) and \(e_1\). We must have
\[\frac{dy_1}{\sqrt{(1-c_2^2y_1^2)(1-e_2^2y_1^2)}}=\pm a_1\frac{dx}{\sqrt{(1-e^2x^2)(1-c^2x^2)}};\tag{50}\]
but if we put \(y=\frac{1}{k}\varphi\theta\), the right-hand side is, by what precedes, equal to \(\pm\frac{a_1}{a}\frac{dy}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}}\), so we must have
\[\frac{dy_1}{\sqrt{(1-c_2^2y_1^2)(1-e_2^2y_1^2)}}=\pm\frac{a_1}{a}\frac{dy}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}},\tag{51}\]
where
\[y_1=\frac{f'+fy}{g'+gy}.\]
By equations (10), (11), (12), we satisfy these equations in the most general way by taking \NFolio{I}{419}\[\left\{\begin{aligned} &\text{a.}\quad y_1=\pm\frac{a_1}{a}y,\quad c_2^2=\frac{c_1^2a^2}{a_1^2},\quad e_2^2=\frac{e_1^2a^2}{a_1^2},\\ &\text{b.}\quad y_1=\pm\frac{a_1}{ae_1c_1}\frac{1}{y},\quad c_2^2=\frac{c_1^2a^2}{a_1^2},\quad e_2^2=\frac{e_1^2a^2}{a_1^2},\\ &\text{c.}\quad y_1=m\frac{1-y\sqrt{\pm e_1c_1}}{1+y\sqrt{\pm e_1c_1}},\quad c_2=\frac{1}{m}\left(\frac{\sqrt{c_1}-\sqrt{\pm e_1}}{\sqrt{c_1}+\sqrt{\pm e_1}}\right),\\ &\frac{a_1}{a}=\frac{m\sqrt{-1}}{2}(c_1\mp e_1),\quad e_2=\frac{1}{m}\left(\frac{\sqrt{c_1}+\sqrt{\pm e_1}}{\sqrt{c_1}-\sqrt{\pm e_1}}\right). \end{aligned}\right.\tag{52}\]

These three formulas, with \(y=\frac{1}{k}\varphi\theta\), therefore contain all possible ways of satisfying equation (50).

We can put \(k=1\) without loss of generality. The first of these formulas is the same as the one that follows from \(y=\frac{1}{k}\varphi\theta\). The second follows from it by putting \(\frac{1}{e_1c_1}\frac{1}{y}\) in place of \(y\). The moduli stay the same under this substitution. The third is in general different from the first two.

\Head{\emph{Second case. If \(k\) is zero and one of the quantities \(k'\), \(k''\) is equal to one.}}
If \(k\) is zero and one of the quantities \(k'\), \(k''\) is equal to one, the other must be zero. For if we had \(k'=k''=1\), the roots \(\lambda\left(\theta+\frac{\omega+\omega'}{2}\right)\), \(\lambda\left(\theta+\frac{3\omega+\omega'}{2}\right)\) would give the root \(\lambda\left(\theta+\frac{3\omega+\omega'}{2}-\frac{\omega+\omega'}{2}\right)=\lambda(\theta+\omega)\), so \(k\) would not be zero, contrary to what we supposed. Let \(\beta\), then, denote one of the quantities \(\frac{\omega+\omega'}{2}\), \(\frac{3\omega+\omega'}{2}\). The expression for \(\varphi\theta\) becomes
\[\begin{aligned} \varphi\theta=\lambda\theta+\lambda(\theta+\beta)+\lambda(\theta+\alpha_1)+\lambda(\theta-\alpha_1)+\cdots&\\ +\lambda(\theta+\alpha_n)+\lambda(\theta-\alpha_n),&,\end{aligned}\tag{53}\]
or, expressed as a function of \(x\),
\[\varphi\theta=x\pm\frac{1}{ec}\frac{1}{x}+2x\sum\frac{\Delta(\alpha)}{1-e^2c^2\lambda^2\alpha.x^2}.\tag{54}\]
Let \(1-c_1y=0\) for \(x=\frac{1}{c}\) as in the first case. We have \NFolio{I}{420}\[1\pm c_1y=\frac{g'\pm c_1f'}{r}\left(1\pm\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\right),\]
\[1-c_1^2y^2=\frac{g'^2-c_1^2f'^2}{r^2}\left[1-\left(\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\right)^2\right].\tag{55}\]
Now, just as we proved formula (28) before, we can prove the following one:
\[\begin{aligned} 1-\frac{\varphi\theta}{\varphi\delta}=-\frac{1}{\varphi\delta.\varrho}.\left(1-\frac{x}{\lambda\delta}\right)\left(1-\frac{x}{\lambda(\delta+\beta)}\right)\left(1-\frac{x}{\lambda(\delta+\alpha_1)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_1)}\right)\cdots&\\ \cdots\left(1-\frac{x}{\lambda(\delta+\alpha_n)}\right)\left(1-\frac{x}{\lambda(\delta-\alpha_n)}\right),&,\end{aligned}\tag{56}\]
where, for brevity, we have put
\[\varrho=\pm ecx(1-e^2c^2\lambda^2\alpha_1.x^2)(1-e^2c^2\lambda^2\alpha_2.x^2)\ldots(1-e^2c^2\lambda^2\alpha_n.x^2).\tag{57}\]
Putting \(\delta=\pm\frac{\omega}{2}\) gives the values of \(1+\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\) and \(1-\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\), which, when multiplied together, give the value of \(1-\left(\frac{\varphi\theta}{\varphi\left(\frac{\omega}{2}\right)}\right)^2\). Substituting this value in the expression for \(1-c_1^2y^2\) (55) gives
\[\begin{aligned} 1-c_1^2y^2=\frac{c_1^2f'^2-g'^2}{\varphi^2\left(\frac{\omega}{2}\right).r^2\varrho^2}(1-c^2x^2)(1-e^2x^2)\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_1\right)}\right)^2\cdots&\\ \cdots\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_n\right)}\right)^2,&,\end{aligned}\]
and consequently, if we put
\[t=\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_1\right)}\right)\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_2\right)}\right)\cdots\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega}{2}-\alpha_n\right)}\right),\tag{58}\]
we have
\[\sqrt{1-c_1^2y^2}=\frac{\sqrt{c_1^2f'^2-g'^2}}{\varphi\left(\frac{\omega}{2}\right).r\varrho}t\sqrt{(1-c^2x^2)(1-e^2x^2)}.\tag{59}\]
Substituting this value in equation (29) gives
\[\sqrt{1-e_1^2y^2}=\frac{\varphi\left(\frac{\omega}{2}\right)}{a\sqrt{c_1^2f'^2-g'^2}}\frac{r\varrho}{t}\frac{dy}{dx}.\tag{60}\]

We thus see that \(\sqrt{1-e_1^2y^2}\) must be a rational function of \(x\). \NFolio{I}{421}It is not hard to prove that we satisfy this condition by supposing that \(1-e_1^2y^2\) vanishes for \(x=\pm\lambda\left(\frac{\omega-\beta}{2}\right)\); we then have
\[\begin{aligned} \sqrt{1-e_1^2y^2}=\frac{\sqrt{e_1^2f'^2-g'^2}}{\varphi\left(\frac{\omega-\beta}{2}\right).r\varrho}\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega-\beta}{2}\right)}\right)\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega-\beta}{2}-\alpha_1\right)}\right)\cdots&\\ \cdots\left(1-\frac{x^2}{\lambda^2\left(\frac{\omega-\beta}{2}-\alpha_n\right)}\right).&.\end{aligned}\tag{61}\]
Equations (24) give in this case
\[\begin{aligned} &g'=c_1f\varphi\left(\frac{\omega}{2}\right)=e_1f\varphi\left(\frac{\omega-\beta}{2}\right),\\ &f'=\frac{g}{c_1}\varphi\left(\frac{\omega}{2}\right)=\frac{g}{e_1}\varphi\left(\frac{\omega-\beta}{2}\right), \end{aligned}\]
and we satisfy them by taking
\[\begin{gathered} f=g'=0,\\ \frac{f'}{g}=\frac{\varphi\left(\frac{\omega}{2}\right)}{c_1}=\frac{\varphi\left(\frac{\omega-\beta}{2}\right)}{e_1}. \end{gathered}\]
It follows that
\[\begin{gathered} c_1=k.\varphi\left(\frac{\omega}{2}\right);\quad e_1=k.\varphi\left(\frac{\omega-\beta}{2}\right)\\ y=\frac{1}{k\varphi\theta},\quad a=\pm\frac{ec}{k}. \end{gathered}\tag{62}\]
Now that we know one solution of the given equation, we can find all the others with the aid of formulas (10), (11), (12). The simplest case is when \(n=0\). Then, putting \(c_1=c=1\), \(\beta=\frac{3\omega}{2}+\frac{\omega'}{2}\), we have
\[\varphi\theta=\lambda\theta+\lambda(\theta+\beta)=x+\frac{1}{ex},\]
\[\left\{\begin{aligned} &y=(1+e)\frac{x}{1+ex^2},\quad e_1=\frac{2\sqrt{e}}{1+e},\\ &\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}=(1+e)\frac{dx}{\sqrt{(1-x^2)(1-e^2x^2)}}. \end{aligned}\right.\tag{63}\]

\NFolio{I}{422}\Head{\emph{Third case. If \(k=1\).}}
In this case expression (15) for \(\varphi\theta\) becomes
\[\varphi\theta=\lambda\theta+\lambda(\theta+\omega)+\lambda(\theta+\alpha_1)+\lambda(\theta-\alpha_1)+\cdots+\lambda(\theta+\alpha_n)+\lambda(\theta-\alpha_n).\]
Now this quantity reduces to zero for any value of \(\theta\). We can easily see this by noting that \(\varphi\theta\) must stay the same when we replace \(\theta\) by \(\theta+\omega\).

Since the function \(\varphi\theta\) is zero, if we denote by \(\frac{1}{2}(f'-g'y)\) the coefficient of \(x^{m-2}\) on the left-hand side of equation (9), we have, on putting for brevity,
\[\begin{gathered} F\theta=\lambda^2\theta+\lambda^2(\theta+\alpha_1)+\cdots+\lambda^2(\theta+\alpha_{m-1}):\\ f'-g'y=-(f-gy)F\theta, \end{gathered}\]
which gives
\[y=\frac{f'+f.F\theta}{g'+g.F\theta}.\tag{64}\]

It is not hard now to find all the solutions in this third case by using expression (64). I will not stop here to develop the formulas themselves; I will only give a theorem more general than the one expressed by formulas (48).

\emph{Theorem.} We have
\[\left\{\begin{aligned} &\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}=\pm\frac{adx}{\sqrt{(1-x^2)(1-e^2x^2)}}=\pm ad\theta,\\ &\text{where}\\ &a=k.\lambda\frac{\omega}{n}.\lambda\frac{2\omega}{n}\cdots\lambda\frac{(n-1)\omega}{n},\quad e_1=e^n\left(\lambda\frac{\omega}{2n}.\lambda\frac{3\omega}{2n}\cdots\lambda(n-\frac{1}{2})\frac{\omega}{n}\right)^2,\\ &1=k.\lambda\frac{\omega}{2n}.\lambda\frac{3\omega}{2n}\cdots\lambda(n-\frac{1}{2})\frac{\omega}{n},\\ &y=k.\lambda\theta.\lambda\left(\theta+\frac{\omega}{n}\right)\lambda\left(\theta+\frac{2\omega}{n}\right)\cdots\lambda\left(\theta+\frac{(n-1)\omega}{n}\right),\\ &n\text{ being any integer,}\quad\frac{\omega}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-e^2x^2)}}. \end{aligned}\right.\tag{65}\]
When we suppose \(n\) odd, formula (65) is the same as the one we found in (48).

If we put \(x=\sin\varphi\), \(y=\sin\psi\), we get \NFolio{I}{423}\[\frac{d\psi}{\sqrt{1-e_1^2\sin^2\psi}}=a\frac{d\varphi}{\sqrt{1-e^2\sin^2\varphi}},\tag{66}\]
where we can express the quantity \(\psi\) as follows:
\[\begin{aligned} \psi=\varphi&+\operatorname{arc\,tang}\left\{\operatorname{tang}\varphi.\sqrt{1-e^2\lambda^2\left(\frac{\omega}{n}\right)}\right\}\\ &+\operatorname{arc\,tang}\left\{\operatorname{tang}\varphi.\sqrt{1-e^2\lambda^2\left(\frac{2\omega}{n}\right)}\right\}\\ &+\Dots\\ &+\operatorname{arc\,tang}\left\{\operatorname{tang}\varphi.\sqrt{1-e^2\lambda^2\left(\frac{n-1}{n}\omega\right)}\right\}. \end{aligned}\tag{67}\]
Supposing \(n=2\), we have
\[\psi=\varphi+\operatorname{arc\,tang}(\operatorname{tang}\varphi.\sqrt{1-e^2}),\]
or else
\[\operatorname{tang}(\psi-\varphi)=\operatorname{tang}\varphi.\sqrt{1-e^2}.\]
(See Legendre, Exercices, vol. I, \Go{en-f-I-84}{p. 84}.)

If we suppose \(n\) very large, we have approximately \(e_1=0\), so
\[\psi=a\int_0^\varphi\frac{d\varphi}{\sqrt{1-e^2\sin^2\varphi}}=\Sum{m}{0}{n-1}\operatorname{arc\,tang}\left\{\operatorname{tang}\varphi.\sqrt{1-e^2\lambda^2\left(\frac{m\omega}{n}\right)}\right\}.\]
Let \(\varphi=\frac{\pi}{2}\); we have \(\psi=n\frac{\pi}{2}\), so \(n\frac{\pi}{2}=a\frac{\omega}{2}\), and thus \(\frac{1}{a}=\frac{1}{\pi}\frac{\omega}{n}\). From this, on making \(n\) infinite, we get
\[\int_0^\varphi\frac{d\varphi}{\sqrt{1-e^2\sin^2\varphi}}=\frac{1}{\pi}\int_0^\omega\operatorname{arc\,tang}(\operatorname{tang}\varphi.\sqrt{1-e^2\lambda^2x})dx.\]

We saw above that the number of unequal values of the expression \(\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu)\) is always finite. In every case we can find these values as follows.

Let
\[\left\{\begin{aligned} &\lambda(\theta+n_1\alpha_1)=\lambda\theta,\\ &\lambda(\theta+n_2\alpha_2)=\lambda(\theta+m_1\alpha_1),\\ &\lambda(\theta+n_3\alpha_3)=\lambda(\theta+m_1\alpha_1+m_2\alpha_2),\\ &\Dots\\ &\lambda(\theta+n_\nu\alpha_\nu)=\lambda(\theta+m_1\alpha_1+m_2\alpha_2+\cdots+m_{\nu-1}\alpha_{\nu-1}), \end{aligned}\right.\tag{68}\]
\NFolio{I}{424}where \(n_1\), \(n_2\), \(n_3,\ldots n_\nu\) are the smallest possible integers that can satisfy equations of this form, and \(m_1\), \(m_2,\ldots m_{\nu-1}\) are integers that can differ from one equation to another. With this settled, I say that we get all the unequal values of the expression \(\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu)\) by giving \(k_1\), \(k_2,\ldots k_\nu\) all positive integer values less than \(n_1\), \(n_2,\ldots n_\nu\), respectively. For if we had
\[\lambda(\theta+k_1'\alpha_1+k_2'\alpha_2+\cdots+k_\nu'\alpha_\nu)=\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu),\]
without also having all the equalities
\[k_1'=k_1,\quad k_2'=k_2,\ldots k_\nu'=k_\nu,\]
then putting \(\theta-k_1\alpha_1-k_2\alpha_2-\cdots-k_{m-1}\alpha_{m-1}-k_m'\alpha_m-k_{m+1}\alpha_{m+1}-\cdots-k_\nu\alpha_\nu\) in place of \(\theta\) would give
\[\lambda[\theta+(k_m-k_m')\alpha_m]=\lambda[\theta+(k_1'-k_1)\alpha_1+\cdots+(k_{m-1}'-k_{m-1})\alpha_{m-1}],\]
where we have supposed that \(k_m-k_m'\) is the first of the quantities \(k_\nu-k_\nu'\), \(k_{\nu-1}-k_{\nu-1}',\ldots\) that differs from zero. Now if we suppose, as we may, that \(k_m-k_m'\) is positive, this number is also less than \(n_m\), contrary to the hypothesis. The total number of unequal values of the expression \(\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu)\) is therefore equal to
\[n_1n_2n_3\ldots n_\nu,\]
for it is clear that we get no new values by giving \(k_1\), \(k_2,\ldots k_\nu\) values greater than \(n_1\), \(n_2,\ldots n_\nu\), respectively.

The degree of the equation \(p-qy=0\) is therefore
\[m=n_1n_2n_3\ldots n_\nu.\]
So if this degree is to be a prime number, we must have \(\nu=1\) and \(m=n_1\). The roots of the equation \(p-qy=0\) in this case are therefore
\[\begin{gathered} \lambda\theta,\quad\lambda(\theta+\alpha),\quad\lambda(\theta+2\alpha),\ldots\lambda[\theta+(n-1)\alpha],\\ \lambda(\theta+n\alpha)=\lambda\theta,\quad\text{and}\quad\alpha=\frac{m\omega+m'\omega'}{n}, \end{gathered}\]
where \(m\) and \(m'\) are two integers whose sum is even and which, together with \(n\), have no common divisor.

We should note that several different solutions of the general problem always correspond to the same value of \(m\). The total number of these solutions is in general equal to \(3m\).

\NFolio{I}{425}From what precedes we can deduce a large number of remarkable theorems on elliptic functions. Among these we should single out the following.

a. If equation (1) can be satisfied by supposing \(y=\psi(x)=\frac{p}{q}\), where the degree of the integral functions \(p\) and \(q\) is equal to a composite number \(mn\), we can always find rational functions \(\varphi\) and \(f\) such that, on putting
\[\left\{\begin{aligned} &x_1=\varphi x=\frac{p'}{q'},\quad\text{we have}\quad y=f(x_1)=\frac{p_1}{q_1},\\ &\frac{dx_1}{\sqrt{(1-c_2^2x_1^2)(1-e_2^2x_1^2)}}=a_1\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}},\\ &\frac{dy}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}}=a_2\frac{dx_1}{\sqrt{(1-c_2^2x_1^2)(1-e_2^2x_1^2)}}, \end{aligned}\right.\tag{69}\]
where the degree of the integral functions \(p'\) and \(q'\) is equal to one of the factors \(m\), \(n\), and the degree of \(p_1\) and \(q_1\) is equal to the other.

b. Whatever the degree of the equation \(p-qy=0\), we can always get from it the value of \(x\) in terms of \(y\) by means of algebraic operations. Here, then, is a class of equations that are algebraically solvable. The roots have the following form:
\[x=\text{rat. funct.}\left(y,r_1^{\frac{1}{n_1}},r_2^{\frac{1}{n_2}},r_3^{\frac{1}{n_3}}\ldots r_\nu^{\frac{1}{n_\nu}}\right),\tag{70}\]
where \(n_1\), \(n_2,\ldots n_\nu\) are relatively prime integers whose product is equal to the degree of the equation in question, and \(r_1\), \(r_2,\ldots r_\nu\) are of the form
\[\zeta+t\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)},\tag{71}\]
where \(\zeta\) and \(t\) are integral functions of \(y\).

c. There is a remarkable case of the general problem, namely when we ask for all possible solutions of the equation
\[\frac{dy}{\sqrt{(1-c^2y^2)(1-e^2y^2)}}=a\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}}.\]
On this point we have the following theorem:

\NFolio{I}{426}If the preceding equation admits an \emph{algebraic} solution in \(x\) and \(y\), whether \(y\) is rational in \(x\) or not, the constant quantity \(a\) must have the form
\[\mu'+\sqrt{-\mu},\]
where \(\mu'\) and \(\mu\) denote two rational numbers, the latter being essentially \emph{positive.} By giving \(a\) such a value, we can find infinitely many different values of \(e\) and \(c\) that make the problem possible. All these values are expressible by \emph{radicals.}

So if we suppose that \(a\) is a real quantity, it must also be rational. In this case we know, moreover, that we can satisfy the differential equation in question whatever the values of the quantities \(c\) and \(e\) may be.

d. From the preceding theorem, by a simple change of variables, we can deduce this one:

If the equation
\[\frac{dy}{\sqrt{(1-y^2)(1-b^2y^2)}}=a\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\]
where \(b^2=1-c^2\), admits an algebraic solution relating \(x\) and \(y\), the coefficient \(a\) must have the following form:
\[\sqrt{\mu}+\mu'\sqrt{-1},\]
where \(\mu'\) and \(\mu\) have the same meaning as before. So if we want \(a\) to be real, it must be equal to the square root of a rational quantity. Once this condition is met, the problem has infinitely many solutions. As a particular case we deduce the following theorem:

If, with \(\varphi\) and \(\psi\) supposed real and the modulus \(c\) less than one, the equation
\[\frac{d\psi}{\sqrt{1-b^2\sin^2\psi}}=a\frac{d\varphi}{\sqrt{1-c^2\sin^2\varphi}}\tag{72}\]
has an algebraic integral in \(\sin\varphi\) and \(\sin\psi\), then \(a\) must be equal to the square root of a positive rational quantity.

Thus, for example, if in formula (65) we suppose \(e_1^2=1-e^2\), we have \(a=\sqrt{n}\), as we are about to see. Putting \(\theta=\frac{\omega}{2n}\) in the expression \NFolio{I}{427}for \(y\), we find, by the value of \(k\), that \(y=1\), so
\[\int_0^1\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}=a\int_0^{\lambda\left(\frac{\omega}{2n}\right)}\frac{dx}{\sqrt{(1-x^2)(1-e^2x^2)}}=\frac{a\omega}{2n},\tag{73}\]
noting that we must take the upper sign on the right-hand side of equation (65) from \(x=0\) to \(x=\lambda\left(\frac{\omega}{2n}\right)\). With this settled, noting that \(\lambda\left(\theta+\frac{m\omega}{n}\right)=\lambda\left(\frac{(n-m)\omega}{n}-\theta\right)\), it is clear that we have
\[y=k.\lambda\theta.\lambda\left(\frac{\omega}{n}-\theta\right).\lambda\left(\frac{2\omega}{n}-\theta\right)\ldots\lambda\left(\frac{(n-1)\omega}{n}-\theta\right).\]
Multiplying this value by the one given by formula (65), and using the formula
\[\lambda(\alpha+\theta).\lambda(\alpha-\theta)=\frac{\lambda^2\alpha-\lambda^2\theta}{1-e^2\lambda^2\alpha.\lambda^2\theta}=\frac{\lambda^2\alpha-x^2}{1-e^2\lambda^2\alpha.x^2},\]
which we get with the aid of Theorem 1, gives
\[y^2=k^2x^2\frac{\lambda^2\frac{\omega}{n}-x^2}{1-e^2\lambda^2\frac{\omega}{n}.x^2}\cdots\frac{\lambda^2\frac{(n-1)\omega}{n}-x^2}{1-e^2\lambda^2\frac{(n-1)\omega}{n}.x^2}.\]
Now putting \(x=p\sqrt{-1}\), \(y=z\sqrt{-1}\), we have, supposing \(p\) real, for all values of this quantity,
\[\int_0^z\frac{dz}{\sqrt{(1+z^2)(1+e_1^2z^2)}}=a\int_0^p\frac{dp}{\sqrt{(1+p^2)(1+e^2p^2)}}.\]
But if we put \(p=\frac{1}{0}\), we likewise have \(z=\frac{1}{0}\), so
\[\int_0^{\frac{1}{0}}\frac{dz}{\sqrt{(1+z^2)(1+e_1^2z^2)}}=a\int_0^{\frac{1}{0}}\frac{dp}{\sqrt{(1+p^2)(1+e^2p^2)}}.\]
The left-hand side of this equation is the same as \(\frac{\omega}{2}\), and the right-hand side the same as \(a\int_0^1\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}\), which is easy to prove; so \NFolio{I}{428}\[\frac{\omega}{2}=a\int_0^1\frac{dy}{\sqrt{(1-y^2)(1-e_1^2y^2)}}.\]
Combining this equation with (73) gives
\[\frac{\omega}{2}=a\frac{a\omega}{2n},\]
that is,
\[a=\sqrt{n}.\]

\Right{Christiania, May 27, 1828.}
\PaperStart{I-20}{2}{I, XX. Addition to the preceding memoir}{0}
\NFolio{I}{429}\PaperNo{XX.}
\PaperTitle{Addition to the preceding memoir}
\ShortRule
\Center{Astronomische Nachrichten, edited by Schumacher, vol. 7, no. 147. Altona 1829.}
\ShortRule
In number 138 of this journal I showed how to find all possible transformations, real or imaginary, of a given elliptic function. The moduli \(c\), \(e\), \(c_1\), \(e_1\) may be any quantities. The most remarkable case is when we suppose the moduli real. In this case the general problem can be solved by a particular method, entirely different from the one we gave in the memoir cited. Since this new method is remarkable for its great simplicity, I will give it here in a few words.

The general problem we are going to solve completely is the following:

“Find all possible cases in which the differential equation
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=a\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\tag{1}\]
can be satisfied by an \emph{algebraic equation} between the variables \(x\) and \(y\), supposing the moduli \(c\) and \(c_1\) less than one and the coefficient \(a\) real or imaginary.”

Denoting by \(\lambda\theta\) the inverse function of
\[\theta=\int_0\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\]
\NFolio{I}{430}so that \(x=\lambda\theta\), we have by formula (4) in number 138
\[\lambda[(-1)^{m+m'}\theta+m\omega+m'\omega']=\lambda\theta,\]
where the constant quantities \(\omega\), \(\omega'\) are determined by the formulas
\[\begin{aligned} &\frac{\omega}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\\ &\frac{\omega'}{2}=\int_0^{\frac{1}{c}}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}. \end{aligned}\tag{2}\]
In the case we are considering, the quantity \(\omega\) is real, but \(\omega'\) is imaginary. For we have
\[\frac{\omega'}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}+\int_1^{\frac{1}{c}}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\]
that is,
\[\frac{\omega'}{2}=\frac{\omega}{2}+\sqrt{-1}.\int_1^{\frac{1}{c}}\frac{dx}{\sqrt{(x^2-1)(1-c^2x^2)}},\]
where it is clear that the coefficient of \(\sqrt{-1}\) is a real quantity. Putting \(x=\frac{1}{\sqrt{1-b^2y^2}}\), where \(b=\sqrt{1-c^2}\), we find
\[\frac{\omega'}{2}=\frac{\omega}{2}+\sqrt{-1}.\frac{\varpi}{2},\]
where
\[\frac{\varpi}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-b^2x^2)}}.\tag{3}\]
Theorem II in number 138 therefore gives the following:

“We satisfy the equation
\[\lambda\theta'=\lambda\theta\]
in the most general way by taking
\[\theta'=(-1)^m\theta+m\omega+m'\varpi\sqrt{-1},\tag{4}\]
where \(m\) and \(m'\) are any integers, and \(\omega\) and \(\varpi\) are two real quantities given by formulas (2) and (3).”

With this settled, let
\[f(y,x)=0\tag{5}\]
be the algebraic equation between \(y\) and \(x\) that must satisfy differential equation \NFolio{I}{431}(1). If we put \(x=\lambda\theta\) and \(y=\lambda_1\theta'\), where \(\theta\) and \(\theta'\) are two new variables and \(\lambda_1\) is the elliptic function corresponding to the modulus \(c_1\), so that
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=d\theta'\quad\text{for}\quad y=\lambda_1\theta',\tag{6}\]
equation (1) becomes
\[d\theta'=\pm ad\theta,\]
from which by integrating we get \(\theta'=\varepsilon\pm a\theta\), where \(\varepsilon\) is a constant. So we have
\[y=\lambda_1(\varepsilon\pm a\theta),\]
or else, putting \(+a\) for \(\pm a\),
\[y=\lambda_1(\varepsilon+a\theta).\tag{7}\]
Equation (5) between \(x\) and \(y\) therefore gives
\[f[\lambda_1(\varepsilon+a\theta),\lambda\theta]=0,\tag{8}\]
which contains only the one variable \(\theta\) and holds whatever the value of this quantity.

It would not be hard to find the function \(f(y,x)\) with the aid of formula (8); but for our purpose it is enough to know the coefficient \(a\) and a certain relation between the complete functions. Here is how we find them. Putting \(\theta+2m\omega\) in place of \(\theta\) and noting that by equation (4)
\[\lambda(\theta+2m\omega)=\lambda\theta,\]
we get this other equation:
\[f[\lambda_1(\varepsilon+2ma\omega+a\theta),\lambda\theta]=0.\tag{9}\]
Likewise, putting \(\theta+m\varpi i\) in place of \(\theta\), where \(i=\sqrt{-1}\), we have
\[f[\lambda_1(\varepsilon+ma\varpi i+a\theta),\lambda\theta]=0.\tag{10}\]

In these two equations \(m\) can be any integer. So, putting \(x=\lambda\theta\), we see that the algebraic equation
\[f(y,x)=0\]
is satisfied by putting in place of \(y\) any quantity of either of the two forms
\[\lambda_1(\varepsilon+2ma\omega+a\theta),\quad\lambda_1(\varepsilon+ma\varpi i+a\theta).\]
But \(m\) can take infinitely many values, while the equation \NFolio{I}{432}in question has only a limited number of roots. It must therefore be possible to find two integers \(k\) and \(k'\) such that
\[\lambda_1(\varepsilon+2k'a\omega+a\theta)=\lambda_1(\varepsilon+2ka\omega+a\theta),\tag{11}\]
and two others \(\nu\) and \(\nu'\) such that
\[\lambda_1(\varepsilon+\nu'a\varpi i+a\theta)=\lambda_1(\varepsilon+\nu a\varpi i+a\theta).\tag{12}\]
By formula (4) these two equations give, respectively,
\[\left\{\begin{aligned} &2k'a\omega=2ka\omega+2m\omega_1+m'\varpi_1\sqrt{-1},\\ &\nu'a\varpi i=\nu a\varpi i+2\mu\omega_1+\mu'\varpi_1\sqrt{-1}, \end{aligned}\right.\tag{13}\]
where \(\omega_1\) and \(\varpi_1\) denote the values of \(\omega\) and \(\varpi\) corresponding to the modulus \(c_1\); that is, we have
\[\left\{\begin{aligned} &\frac{\omega_1}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-c_1^2x^2)}}\\ &\frac{\varpi_1}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-b_1^2x^2)}},\quad\text{where}\quad b_1=\sqrt{1-c_1^2}. \end{aligned}\right.\tag{14}\]
With this settled, equations (13), on writing \(\nu\) for \(k'-k\) and \(\nu'\) for \(\nu'-\nu\), give
\[\left\{\begin{aligned} &a=\frac{m}{\nu}\frac{\omega_1}{\omega}+\frac{m'}{2\nu}\frac{\varpi_1}{\omega}\sqrt{-1},\\ &a=\frac{\mu'}{\nu'}\frac{\varpi_1}{\varpi}-\frac{2\mu}{\nu'}\frac{\omega_1}{\varpi}\sqrt{-1}, \end{aligned}\right.\tag{15}\]
from which, by comparing real and imaginary parts, we get
\[\frac{m}{\nu}\frac{\omega_1}{\omega}=\frac{\mu'}{\nu'}\frac{\varpi_1}{\varpi};\quad\frac{m'}{2\nu}\frac{\varpi_1}{\omega}=-\frac{2\mu}{\nu'}\frac{\omega_1}{\varpi}.\tag{16}\]
These two equations give
\[\frac{\omega^2}{\varpi^2}=-\frac{1}{4}\frac{mm'}{\mu\mu'}\frac{\nu'^2}{\nu^2},\quad\frac{\omega_1^2}{\varpi_1^2}=-\frac{1}{4}\frac{m'\mu'}{m\mu}.\tag{17}\]
Now \(\frac{\omega^2}{\varpi^2}\) is a continuous function of \(c\), so equations (17) can hold only for particular values of the moduli \(c\) and \(c_1\). Thus if we suppose \(c\) indeterminate, one of the equations
\[m'=\mu=0\tag{18}\]
\NFolio{I}{433}\[m=\mu'=0\tag{19}\]
must hold. Equations (15) and (16) reduce in the first case to
\[\left\{\begin{aligned} &a=\frac{m}{\nu}\frac{\omega_1}{\omega}=\frac{\mu'}{\nu'}\frac{\varpi_1}{\varpi},\\ &\frac{\omega_1}{\varpi_1}=\frac{\nu\mu'}{\nu'm}\frac{\omega}{\varpi}, \end{aligned}\right.\tag{20}\]
and in the second to
\[\left\{\begin{aligned} &a=\frac{m'}{2\nu}\frac{\varpi_1}{\omega}\sqrt{-1}=-\frac{2\mu}{\nu'}\frac{\omega_1}{\varpi}\sqrt{-1}\\ &\frac{\omega_1}{\varpi_1}=-\frac{1}{4}\frac{m'\nu'}{\mu\nu}\frac{\varpi}{\omega}. \end{aligned}\right.\tag{21}\]
But if the value of the modulus \(c\) is such that the first of equations (17) holds, we must also have
\[\frac{\omega}{\varpi}=\frac{1}{2}\frac{\nu'}{\nu}\sqrt{-\frac{mm'}{\mu\mu'}},\quad\frac{\omega_1}{\varpi_1}=\frac{1}{2}\sqrt{-\frac{m'\mu'}{m\mu}},\tag{22}\]
and then \(a\) is given by either of equations (15).

As for the numbers \(m\), \(m'\), \(\mu\), \(\mu'\), \(\nu\), \(\nu'\), we must take them so that \(\omega\), \(\omega_1\), \(\varpi\), \(\varpi_1\) are positive quantities, as their nature requires. So if we suppose, as we may, that \(\nu\) and \(\nu'\) are positive, \(m\) and \(\mu'\) must have the same sign and \(m'\) and \(\mu\) opposite signs. Moreover, without loss of generality we can suppose \(m'\), \(m\) and \(\mu'\) positive and \(\mu\) negative.

From what we have just seen we immediately deduce the following theorem:

\emph{Theorem} I. For equation (1) to have an algebraic integral in \(x\) and \(y\), the moduli \(c_1\) and \(c\) must be related in such a way that one of the two quantities \(\frac{\omega_1}{\varpi_1}\) and \(\frac{\varpi_1}{\omega_1}\) is in a \emph{rational} ratio to \(\frac{\omega}{\varpi}\); that is, one of the equations
\[\frac{\omega_1}{\varpi_1}=k\frac{\omega}{\varpi};\quad\frac{\varpi_1}{\omega_1}=k'\frac{\omega}{\varpi}\tag{23}\]
must hold, where \(k\) and \(k'\) are rational numbers. If the first of these equations holds, but not the second, we also have
\[a=\delta\frac{\omega_1}{\omega},\tag{24}\]
\NFolio{I}{434}where \(\delta\) is a rational number. If the second equation holds, but not the first, we also have
\[a=\delta\frac{\varpi_1}{\omega}\sqrt{-1}.\tag{25}\]
Finally, if both equations (23) hold at once, the moduli \(c\) and \(c_1\) are both determined, namely by the respective equations
\[\frac{\varpi}{\omega}=\sqrt{kk'},\quad\frac{\varpi_1}{\omega_1}=\sqrt{\frac{k'}{k}},\tag{26}\]
and then the coefficient \(a\) must have the form
\[a=\delta\frac{\omega_1}{\omega}+\delta'\frac{\varpi_1}{\omega}\sqrt{-1},\tag{27}\]
where \(\delta\) and \(\delta'\) are rational numbers.

The conditions stated in this theorem must therefore be met for equation (1) to have an algebraic integral. The most important point still remains, namely to determine whether these conditions are sufficient. Now we are going to show that they are, with the aid of formula (65) in number 138. This formula can easily be proved by actually substituting for \(y\); but there is another proof, drawn from entirely different considerations, which we give here using a formula proved in the “\emph{Recherches sur les fonctions elliptiques.}” This is formula (185) of that memoir (Crelle's Journal für die reine und angewandte Mathematik, Bd. 2, p. 176), namely
\[f\alpha=\Prod{m}{0}{\infty}\frac{1-\left(\frac{\varrho-\varrho^{-1}}{r^{m+\frac{1}{2}}-r^{-m-\frac{1}{2}}}\right)^2}{1+\left(\frac{\varrho-\varrho^{-1}}{r^{m+\frac{1}{2}}+r^{-m-\frac{1}{2}}}\right)^2},\tag{28}\]
where
\[\varrho=e^{\frac{\alpha\pi}{\varpi'}},\quad r=e^{\frac{\omega'\pi}{\varpi'}},\tag{29}\]
the quantities \(\omega'\) and \(\varpi'\) being given by the equations
\[\begin{aligned} &\frac{\omega'}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}},\\ &\frac{\varpi'}{2}=\int_0^{\frac{1}{e}}\frac{dx}{\sqrt{(1-e^2x^2)(1+x^2)}}. \end{aligned}\tag{30}\]
We have in addition \NFolio{I}{435}\[f\alpha=\sqrt{1-x^2},\tag{31}\]
where \(x\) is related to \(\alpha\) by the equation
\[\alpha=\int_0\frac{dx}{\sqrt{(1-x^2)(1+e^2x^2)}}.\tag{32}\]
If we put \(e=\frac{c}{\sqrt{1-c^2}}=\frac{c}{b}\), \(x=\sqrt{1-y^2}\), we find
\[\begin{gathered} \frac{\omega'}{2}=b\frac{\omega}{2};\quad\frac{\varpi'}{2}=b\frac{\varpi}{2};\quad\frac{\omega'}{\varpi'}=\frac{\omega}{\varpi},\\ d\alpha=-b\frac{dy}{\sqrt{(1-y^2)(1-c^2y^2)}}, \end{gathered}\]
which gives
\[y=\lambda\left(\frac{\omega}{2}-\frac{\alpha}{b}\right).\]
Now the equation \(x=\sqrt{1-y^2}\) gives \(y=\sqrt{1-x^2}=f\alpha\), so
\[f\alpha=\lambda\left(\frac{\omega}{2}-\frac{\alpha}{b}\right),\]
from which, by putting \(b\frac{\omega}{2}-b\alpha\) in place of \(\alpha\), we get
\[\lambda\alpha=f\left(b\frac{\omega}{2}-b\alpha\right).\tag{33}\]

With this settled, if we put \(b\frac{\omega}{2}-b\alpha\) in place of \(\alpha\) in formula (28), after a few easy simplifications we find
\[\lambda\alpha=A\frac{(1-t^2)(1-t^2r^2)(1-t^{-2}r^2)(1-t^2r^4)(1-t^{-2}r^4)\ldots}{(1+t^2)(1+t^2r^2)(1+t^{-2}r^2)(1+t^2r^4)(1+t^{-2}r^4)\ldots},\tag{34}\]
where
\[t=e^{-\frac{\alpha\pi}{\varpi}},\quad r=e^{-\frac{\omega}{\varpi}\pi}\tag{35}\]
and \(A\) is a quantity independent of \(\alpha\). If we put for brevity
\[\frac{1-e^{-2x}}{1+e^{-2x}}=\psi(x),\tag{35'}\]
we have
\[\lambda\alpha=A.\psi\left(\alpha\frac{\pi}{\varpi}\right).\psi(\omega+\alpha)\frac{\pi}{\varpi}.\psi(\omega-\alpha)\frac{\pi}{\varpi}.\psi(2\omega+\alpha)\frac{\pi}{\varpi}.\psi(2\omega-\alpha)\frac{\pi}{\varpi}\cdots.\tag{36}\]

If we now put in turn \NFolio{I}{436}\[\alpha=\theta,\quad\theta+\frac{\omega}{n},\quad\theta+\frac{2\omega}{n},\cdots\theta+\frac{n-1}{n}\omega,\]
we get the values of \(\lambda\theta\), \(\lambda\left(\theta+\frac{\omega}{n}\right)\cdots\lambda\left(\theta+\frac{n-1}{n}\omega\right)\), which, multiplied together, immediately give
\[\begin{aligned} &\lambda\theta.\lambda\left(\theta+\frac{\omega}{n}\right).\lambda\left(\theta+\frac{2\omega}{n}\right)\cdots\lambda\left(\theta+\frac{n-1}{n}\omega\right)\\ &\quad=A^n.\psi\delta\frac{\pi}{\varpi_1}.\psi(\omega_1+\delta)\frac{\pi}{\varpi_1}.\psi(\omega_1-\delta)\frac{\pi}{\varpi_1}.\psi(2\omega_1+\delta)\frac{\pi}{\varpi_1}\cdots, \end{aligned}\tag{37}\]
where for brevity we have put
\[\delta=\frac{\varpi_1}{\varpi}\theta,\quad\frac{\omega_1}{\varpi_1}=\frac{1}{n}\frac{\omega}{\varpi}.\tag{38}\]
Now if we put the modulus \(c_1\) in place of \(c\) in formula (36), and denote the corresponding values of
\[\lambda\theta,\quad\omega,\quad\varpi,\quad A\]
respectively by
\[\lambda_1\theta,\quad\omega_1,\quad\varpi_1,\quad A_1,\]
we get
\[\lambda_1\alpha=A_1.\psi\alpha\frac{\pi}{\varpi_1}.\psi(\omega_1+\alpha)\frac{\pi}{\varpi_1}.\psi(\omega_1-\alpha)\frac{\pi}{\varpi_1}\cdots.\]
The right-hand side of formula (37) is thus the same as \(\frac{A^n}{A_1}\lambda_1\delta=\frac{A^n}{A_1}\lambda_1\left(\frac{\varpi_1}{\varpi}\theta\right)\), and consequently we have the formula
\[\lambda_1\left(\frac{\varpi_1}{\varpi}\theta\right)=\frac{A_1}{A^n}.\lambda\theta.\lambda\left(\theta+\frac{\omega}{n}\right).\lambda\left(\theta+\frac{2\omega}{n}\right)\ldots\lambda\left(\theta+\frac{n-1}{n}\omega\right).\tag{39}\]
Thus this equation always holds if the modulus \(c_1\) is such that
\[\frac{\omega_1}{\varpi_1}=\frac{1}{n}\frac{\omega}{\varpi},\tag{40}\]
whatever the integer \(n\) may be.

If we put \(\lambda\theta=x\), \(\lambda_1\left(\frac{\varpi_1}{\varpi}\theta\right)=y\), we have the equation
\[\frac{\varpi dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{\varpi_1dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\varpi_1d\theta,\tag{41}\]
which is consequently satisfied by the algebraic expression \NFolio{I}{437}\[y=\frac{A_1}{A^n}.\lambda\theta.\lambda\left(\theta+\frac{\omega}{n}\right)\ldots\lambda\left(\theta+\frac{n-1}{n}\omega\right).\tag{42}\]
The value of \(y\) is always an algebraic function of \(x\). For if \(n\) is an odd number, we have
\[y=\frac{A_1}{A^n}.x.\frac{\lambda^2\left(\frac{\omega}{n}\right)-x^2}{1-c^2.\lambda^2\left(\frac{\omega}{n}\right).x^2}\cdots\frac{\lambda^2\left(\frac{n-1}{2}\frac{\omega}{n}\right)-x^2}{1-c^2\lambda^2\left(\frac{n-1}{2}\frac{\omega}{n}\right).x^2},\tag{43}\]
and if \(n\) is an even number,
\[y=\frac{A_1}{A^n}.x.\frac{\lambda^2\left(\frac{\omega}{n}\right)-x^2}{1-c^2\lambda^2\left(\frac{\omega}{n}\right)x^2}\cdots\frac{\lambda^2\left(\frac{n-2}{2}\frac{\omega}{n}\right)-x^2}{1-c^2\lambda^2\left(\frac{n-2}{2}\frac{\omega}{n}\right)x^2}.\frac{\sqrt{1-x^2}}{\sqrt{1-c^2x^2}}.\tag{44}\]
Let us now consider the three cases of our general problem.

\Head{\emph{First case. If \(a\) is real.}}
In this case, as we have seen, we must have \(a=\delta\frac{\varpi_1}{\varpi}=\frac{\mu}{\nu}\frac{\varpi_1}{\varpi}\), where \(\mu\) and \(\nu\) are integers. The given equation becomes
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{\mu}{\nu}\frac{\varpi_1}{\varpi}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\tag{45}\]
In addition we must have \(\frac{\omega_1}{\varpi_1}=k\frac{\omega}{\varpi}=\frac{m}{n}\frac{\omega}{\varpi}\), where \(m\) and \(n\) are integers. If we put \(x=\lambda(\nu\varpi\theta)\) and \(y=\lambda_1(\mu\varpi_1\theta)\), where \(\theta\) is a new variable, equation (45) is satisfied, for both sides reduce to \(\mu\varpi_1d\theta\). So to get an integral in \(x\) and \(y\), we must eliminate \(\theta\) from the two equations
\[x=\lambda(\nu\varpi\theta);\quad y=\lambda_1(\mu\varpi_1\theta).\tag{46}\]
We are going to see that the result of the elimination is an algebraic equation in \(x\) and \(y\).

Let \(c'\) be a new modulus and let
\[\lambda'\theta,\quad\omega',\quad\varpi',\quad A'\]
denote the corresponding values of
\[\lambda\theta,\quad\omega,\quad\varpi,\quad A.\]

With this settled, if we suppose the modulus \(c'\) to be such that \(\frac{\omega'}{\varpi'}=\frac{1}{n}\frac{\omega}{\varpi}\), then by formula (39), on putting \(\mu\nu\theta\varpi\) in place of \(\theta\), we have \NFolio{I}{438}\[\lambda'(\mu\nu\varpi'\theta)=\frac{A'}{A^n}\lambda(\mu\nu\varpi\theta).\lambda\left(\mu\nu\varpi\theta+\frac{\omega}{n}\right)\ldots\lambda\left(\mu\nu\varpi\theta+\frac{n-1}{n}\omega\right).\tag{47}\]
Now since \(\frac{\omega'}{\varpi'}=\frac{1}{n}\frac{\omega}{\varpi}\) and \(\frac{\omega_1}{\varpi_1}=\frac{m}{n}\frac{\omega}{\varpi}\), we get \(\frac{\omega'}{\varpi'}=\frac{1}{m}\frac{\omega_1}{\varpi_1}\); so the same formula gives
\[\lambda'(\mu\nu\varpi'\theta)=\frac{A'}{A_1^m}\lambda_1(\mu\nu\varpi_1\theta).\lambda_1\left(\mu\nu\varpi_1\theta+\frac{\omega_1}{m}\right)\ldots\lambda_1\left(\mu\nu\varpi_1\theta+\frac{m-1}{m}\omega_1\right).\tag{48}\]
Equating these two expressions for \(\lambda'(\mu\nu\varpi'\theta)\) and putting for brevity
\[\nu\varpi\theta=\delta,\quad\mu\varpi_1\theta=\delta_1,\tag{49}\]
we get
\[\left\{\begin{aligned} &\frac{1}{A^n}\lambda(\mu\delta).\lambda\left(\mu\delta+\frac{\omega}{n}\right)\ldots\lambda\left(\mu\delta+\frac{n-1}{n}\omega\right)\\ =&\frac{1}{A_1^m}\lambda_1(\nu\delta_1).\lambda_1\left(\nu\delta_1+\frac{\omega_1}{m}\right)\ldots\lambda_1\left(\nu\delta_1+\frac{m-1}{m}\omega_1\right). \end{aligned}\right.\tag{50}\]

The left-hand side of this equation is an algebraic function of \(\lambda(\mu\delta)\) and the right-hand side an algebraic function of \(\lambda_1(\nu\delta_1)\). But \(\lambda(\mu\delta)\) is in turn an algebraic function of \(\lambda\delta=x\), and \(\lambda_1(\nu\delta_1)\) an algebraic function of \(\lambda_1\delta_1=y\). So the two sides of equation (50) are, finally, algebraic functions of \(x\) and \(y\) respectively. Thus this equation gives the required integral of differential equation (45) in \(x\) and \(y\). For the complete integral we need only add an arbitrary constant quantity to \(\delta\) or to \(\delta_1\). As for the quantities \(A\) and \(A_1\), we should note that
\[A=\frac{1}{\sqrt{c}},\quad A_1=\frac{1}{\sqrt{c_1}}.\tag{51}\]
To give an example, suppose we are asked for an algebraic integral of the equation
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{\varpi_1}{\varpi}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\]
in the case where \(\frac{\omega_1}{\varpi_1}=\frac{2}{3}\frac{\omega}{\varpi}\). We then have \(\mu=\nu=1\), \(m=2\), \(n=3\). Equation (50) therefore becomes
\[c\sqrt{c}.\lambda\delta.\lambda\left(\delta+\frac{\omega}{3}\right).\lambda\left(\delta+\frac{2\omega}{3}\right)=c_1.\lambda_1\delta_1.\lambda_1\left(\delta_1+\frac{\omega_1}{2}\right),\]
\NFolio{I}{439}that is,
\[y\frac{\sqrt{1-y^2}}{\sqrt{1-c_1^2y^2}}=\frac{c\sqrt{c}}{c_1}x\frac{\lambda^2\frac{\omega}{3}-x^2}{1-c^2\lambda^2\frac{\omega}{3}.x^2}.\]

\Head{\emph{Second case. If \(a\sqrt{-1}\) is real.}}
In this case, by equation (25), we must have \(a=\frac{\mu}{\nu}\frac{\varpi_1}{\omega}\sqrt{-1}\), where \(\mu\) and \(\nu\) are integers. We must likewise have \(\frac{\omega_1}{\varpi_1}=\frac{m}{n}\frac{\varpi}{\omega}\). The given equation (1) becomes
\[\frac{\nu}{\mu}\frac{\omega}{\varpi_1}\sqrt{-1}.\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\tag{52}\]

To reduce this case to the preceding one, we need only put \(x=\frac{z\sqrt{-1}}{\sqrt{1-z^2}}\), with \(z\) a new variable. We then have \(\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\sqrt{-1}.\frac{dz}{\sqrt{(1-z^2)(1-b^2z^2)}}\), where \(b\) is equal to \(\sqrt{1-c^2}\), and hence equation (52) becomes
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{\mu}{\nu}\frac{\varpi_1}{\omega}\frac{dz}{\sqrt{(1-z^2)(1-b^2z^2)}},\]
whose algebraic integral is given by formula (50), putting \(z=\lambda\delta=\frac{x}{\sqrt{x^2-1}}\) in it and replacing \(\omega\) by \(\varpi\).

Suppose, for example, that we want to find an algebraic integral of the equation
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{\varpi_1}{\omega}\sqrt{-1}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\]
in the case where \(\frac{\omega_1}{\varpi_1}=2.\frac{\varpi}{\omega}\). With \(\mu=\nu=1\) and \(m=2\), \(n=1\), equation (50) becomes
\[\sqrt{b}.\lambda\delta=c_1.\lambda_1(\delta_1).\lambda_1\left(\delta_1+\frac{\omega_1}{2}\right),\]
or, restoring the values of \(\lambda\delta\) and \(\lambda_1\delta_1\),
\[y\frac{\sqrt{1-y^2}}{\sqrt{1-c_1^2y^2}}=\frac{\sqrt{b}}{c_1}\frac{x}{\sqrt{x^2-1}}.\]

\NFolio{I}{440}\Head{\emph{Third case. If \(\frac{\varpi}{\omega}=\sqrt{kk'}\), \(\frac{\omega_1}{\varpi_1}=\sqrt{\frac{k}{k'}}\).}}
In this case we must have, by Theorem I, \(a=\frac{\mu}{\nu}\frac{\varpi_1}{\varpi}+\frac{\mu'}{\nu'}\frac{\varpi_1}{\omega}\sqrt{-1}\), where \(\mu\), \(\nu\), \(\mu'\), \(\nu'\) are integers. The given equation therefore becomes
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\left(\frac{\mu}{\nu}\frac{\varpi_1}{\varpi}+\frac{\mu'}{\nu'}\frac{\varpi_1}{\omega}\sqrt{-1}\right)\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\tag{53}\]
and this equation is always algebraically integrable. Indeed, since we have
\[\frac{\omega_1}{\varpi_1}=k\frac{\omega}{\varpi}\quad\text{and}\quad\frac{\omega_1}{\varpi_1}=\frac{1}{k'}\frac{\varpi}{\omega},\]
where \(k'\) and \(k\) are rational numbers, we can, by what we have just seen in the first two cases, satisfy the equations
\[\begin{gathered} \frac{dz}{\sqrt{(1-z^2)(1-c_1^2z^2)}}=\frac{\mu}{\nu}\frac{\varpi_1}{\varpi}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\\ \frac{dv}{\sqrt{(1-v^2)(1-c_1^2v^2)}}=\frac{\mu'}{\nu'}\frac{\varpi_1}{\omega}\sqrt{-1}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}} \end{gathered}\]
algebraically. Equation (53) thus becomes
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=\frac{dz}{\sqrt{(1-z^2)(1-c_1^2z^2)}}+\frac{dv}{\sqrt{(1-v^2)(1-c_1^2v^2)}}.\]
As we know, we satisfy it by taking
\[y=\frac{z\sqrt{(1-v^2)(1-c_1^2v^2)}+v\sqrt{(1-z^2)(1-c_1^2z^2)}}{1-c_1^2z^2v^2}.\tag{54}\]
Substituting the values of \(v\) and \(z\) in terms of \(x\), we get an integral of the equation, algebraic in \(x\) and \(y\).

We have thus proved that the necessary conditions stated in Theorem I are also sufficient.

From what was set out in the first case, we have the following theorem at once:

For two real elliptic functions \(F(c',\theta')\), \(F(c,\theta)\) to be reducible to one another, it is necessary and sufficient that the following relation hold between the complete functions \(F^1(c)\), \(F^1(b)\), \(F^1(c')\), \(F^1(b')\): \NFolio{I}{441}\[n.F^1(c').F^1(b)=m.F^1(b').F^1(c),\tag{55}\]
where \(m\) and \(n\) are integers. If this condition is met, we can establish an algebraic relation between \(\sin\theta'\) and \(\sin\theta\) such that
\[F(c',\theta')=k\frac{F^1(b')}{F^1(b)}F(c,\theta),\tag{56}\]
where \(k\) is a rational number. We can add that when \(k=1\), \(\theta'\) is related to \(\theta\) by the equation
\[\left\{\begin{aligned} &\theta'+\operatorname{arc\,tang}(a_1'\operatorname{tang}\theta')+\cdots+\operatorname{arc\,tang}(a_{m-1}'\operatorname{tang}\theta')\\ =&\theta+\operatorname{arc\,tang}(a_1\operatorname{tang}\theta)+\cdots+\operatorname{arc\,tang}(a_{n-1}\operatorname{tang}\theta), \end{aligned}\right.\tag{57}\]
where \(a_1\), \(a_2\ldots a_1'\), \(a_2'\ldots\) are constant quantities given by the formulas
\[\left\{\begin{aligned} &a_\mu=\sqrt{1-c^2\sin^2\theta_\mu},\\ &a_\mu'=\sqrt{1-c'^2\sin^2\theta_\mu'}, \end{aligned}\right.\tag{58}\]
after determining \(\theta_\mu\) and \(\theta_\mu'\) so that
\[\left\{\begin{aligned} &F(c,\theta_\mu)=\frac{2\mu}{n}F^1(c)=\frac{\mu}{n}\int_0^\pi\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\\ &F(c',\theta_\mu')=\frac{2\mu}{m}F^1(c')=\frac{\mu}{m}\int_0^\pi\frac{d\theta}{\sqrt{1-c'^2\sin^2\theta}}. \end{aligned}\right.\tag{59}\]
Taking \(m=1\) gives formula (67) in number 138.

There is a case of the general problem that deserves notice: it is when we suppose the two moduli equal, or in other words, when we ask for all the cases in which it is possible to integrate the differential equation
\[\frac{dy}{\sqrt{(1-y^2)(1-c^2y^2)}}=a\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\tag{60}\]
algebraically. In this case we have \(\omega_1=\omega\), \(\varpi_1=\varpi\), and consequently equations (15) become
\[a=\frac{m}{\nu}+\frac{m'}{2\nu}\frac{\varpi}{\omega}\sqrt{-1}=\frac{\mu'}{\nu'}-\frac{2\mu}{\nu'}\frac{\omega}{\varpi}\sqrt{-1},\]
which gives
\[\frac{m}{\nu}=\frac{\mu'}{\nu'},\quad\frac{m'}{2\nu}.\frac{\varpi}{\omega}=-\frac{2\mu}{\nu'}.\frac{\omega}{\varpi}.\]
\NFolio{I}{442}If we want \(a\) to be real, we have \(a=\frac{m}{\nu}\), \(m'=\mu=0\). In this case there is no condition on the value of \(c\), which can be anything, but we see that \(a\) must be a rational number. If, on the contrary, we admit imaginary values of \(a\), the modulus \(c\) must be such that \(\frac{m'}{2\nu}.\frac{\varpi}{\omega}=-\frac{2\mu}{\nu'}.\frac{\omega}{\varpi}\); from this we get
\[\frac{\omega}{\varpi}=\frac{1}{2}\sqrt{-\frac{m'\nu'}{\mu\nu}}.\]

By this expression the value of \(a\) becomes
\[a=\frac{\mu'}{\nu'}-\frac{\mu}{\nu'}\sqrt{-\frac{m'\nu'}{\mu\nu}}.\sqrt{-1}.\]
Let \(\frac{\omega}{\varpi}=\sqrt{k}\); we have
\[a=\delta+\delta'\sqrt{k}.\sqrt{-1},\]
where \(k\), \(\delta\), \(\delta'\) can denote any rational numbers. We see that, for equation (60) to be algebraically integrable when \(a\) is supposed imaginary, it is necessary and sufficient that we have
\[\frac{\omega}{\varpi}=\sqrt{k},\quad a=\delta+\delta'\sqrt{k}.\sqrt{-1};\]
\(k\) is essentially positive.

We can express the modulus \(c\) by infinite products as follows:
\[\sqrt[4]{c}=\frac{1-e^{-\pi\sqrt{k}}}{1+e^{-\pi\sqrt{k}}}.\frac{1-e^{-3\pi\sqrt{k}}}{1+e^{-3\pi\sqrt{k}}}.\frac{1-e^{-5\pi\sqrt{k}}}{1+e^{-5\pi\sqrt{k}}}\cdots.\]
We get this expression from formula (34), putting \(\alpha=\frac{\omega}{2}\) and noting that \(\frac{\omega}{\varpi}=\sqrt{k}\), and \(A=\frac{1}{\sqrt{c}}\). At the same time we get the modulus \(b\) by the formula
\[\sqrt[4]{b}=\frac{1-e^{-\frac{\pi}{\sqrt{k}}}}{1+e^{-\frac{\pi}{\sqrt{k}}}}.\frac{1-e^{-\frac{3\pi}{\sqrt{k}}}}{1+e^{-\frac{3\pi}{\sqrt{k}}}}.\frac{1-e^{-\frac{5\pi}{\sqrt{k}}}}{1+e^{-\frac{5\pi}{\sqrt{k}}}}\cdots.\]
It also follows from what precedes that if the modulus \(c\) has the value above, the equation
\[\frac{dy}{\sqrt{(1-y^2)(1-b^2y^2)}}=k'\sqrt{k}\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\]
\NFolio{I}{443}is always algebraically integrable, whatever the rational numbers \(k\) and \(k'\) may be, provided \(k\) is positive.

There is still a great deal to say about the transformation of elliptic functions. Further developments on this subject, as well as on the theory of elliptic functions in general, will be found in a memoir about to appear in Mr. Crelle’s Journal.

\Right{Christiania, September 25, 1828.}
\PaperStart{I-21}{2}{I, XXI. General properties of transcendental functions}{1}
\NFolio{I}{444}\PaperNo{XXI.}
\PaperTitle{Remarks on some general properties of a certain sort of transcendental functions}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 3, Berlin 1828.}
\ShortRule
\Head{1.}
If \(\psi x\) denotes the most general elliptic function, that is, if
\[\psi x=\int\frac{r dx}{\sqrt{R}},\]
where \(r\) is any rational function of \(x\) and \(R\) is an integral function of the same variable of at most the fourth degree, then this function has, as we know, the very remarkable property that the sum of any number of these functions can be expressed as a single function of the same form plus a certain algebraic and logarithmic expression.

It seems that in the theory of transcendental functions mathematicians have confined themselves to functions of this form. Yet there is an analogous property for a very broad class of other functions.

I mean the functions that can be regarded as \emph{integrals of arbitrary algebraic differentials.} If we cannot express the sum of any number of given functions by a single function of the same kind, as we can in the case of elliptic functions, we can at least in every case express such a sum as the sum of a definite number of other functions of the same nature as \NFolio{I}{445}the original ones, with a certain algebraic and logarithmic expression added\Fn{I presented a memoir on these functions to the Royal Academy of Sciences in Paris toward the end of 1826.}. We will prove this property in one of the next issues of this journal. For now I will consider a particular case that includes elliptic functions, namely the case of the functions covered by the formula
\[\psi x=\int\frac{r dx}{\sqrt{R}},\tag{1}\]
where \(R\) is any rational integral function and \(r\) is a rational function.

\Head{2.}
We will first establish the following theorem:

\emph{Theorem} I. \emph{Let \(\varphi x\) be an integral function of \(x\), split in any way into two integral factors \(\varphi_1x\) and \(\varphi_2x\), so that \(\varphi x=\varphi_1x.\varphi_2x\). Let \(fx\) be any other integral function, and let}
\[\psi x=\int\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}},\tag{2}\]
\emph{where \(\alpha\) is any constant quantity. Denote by \(a_0,\penalty300 a_1,\penalty300 a_2 \ldots c_0,\penalty300 c_1,\penalty300 c_2,\penalty300 \ldots\) arbitrary quantities, at least one of which is variable. With this settled, if we set}
\[\left\{\begin{aligned}&(a_0+a_1x+\cdots+a_nx^n)^2\varphi_1x-(c_0+c_1x+\cdots+c_mx^m)^2\varphi_2x\\&\quad=A(x-x_1)(x-x_2)(x-x_3)\ldots(x-x_\mu),\end{aligned}\right.\tag{3}\]
\emph{where \(A\) does not depend on \(x\), I say that we have}
\[\begin{aligned}&\varepsilon_1\psi x_1+\varepsilon_2\psi x_2+\varepsilon_3\psi x_3+\cdots+\varepsilon_\mu\psi x_\mu\\&=-\frac{f\alpha}{\sqrt{\varphi\alpha}}\log\frac{(a_0+a_1\alpha+\cdots+a_n\alpha^n)\sqrt{\varphi_1\alpha}+(c_0+c_1\alpha+\cdots+c_m\alpha^m)\sqrt{\varphi_2\alpha}}{(a_0+a_1\alpha+\cdots+a_n\alpha^n)\sqrt{\varphi_1\alpha}-(c_0+c_1\alpha+\cdots+c_m\alpha^m)\sqrt{\varphi_2\alpha}}+r+C,\end{aligned}\tag{4}\]
\emph{where \(C\) is a constant quantity and \(r\) is the coefficient of \(\frac{1}{x}\) in the expansion of the function}
\[\frac{fx}{(x-\alpha)\sqrt{\varphi x}}\cdot\log\frac{(a_0+a_1x+\cdots+a_nx^n)\sqrt{\varphi_1x}+(c_0+c_1x+\cdots+c_mx^m)\sqrt{\varphi_2x}}{(a_0+a_1x+\cdots+a_nx^n)\sqrt{\varphi_1x}-(c_0+c_1x+\cdots+c_mx^m)\sqrt{\varphi_2x}}\]
\emph{in descending powers of \(x\). The quantities \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_\mu\) are} \NFolio{I}{446}\emph{equal to \(+1\) or to \(-1\), and their values depend on those of the quantities \(x_1, x_2, \ldots x_\mu\).}

Denote the left-hand side of equation (3) by \(Fx\), and for brevity put
\[\left\{\begin{aligned}\theta x&=a_0+a_1x+a_2x^2+\cdots+a_nx^n,\\\theta_1x&=c_0+c_1x+c_2x^2+\cdots+c_mx^m.\end{aligned}\right.\tag{5}\]
Then we have
\[Fx=(\theta x)^2\varphi_1x-(\theta_1x)^2\varphi_2x.\tag{6}\]
With this settled, let \(x\) be any one of the quantities \(x_1, x_2, \ldots x_\mu\). We have the equation
\[Fx=0.\tag{7}\]
Differentiating this gives
\[F'x.dx+\delta Fx=0,\tag{8}\]
where \(F'x\) denotes the derivative of \(Fx\) with respect to \(x\), and \(\delta Fx\) the differential of the same function with respect to the quantities \(a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 c_2,\penalty300 \ldots\). Now, since \(\varphi_1x\) and \(\varphi_2x\) are independent of these last variables, equation (6) gives
\[\delta Fx=2\theta x.\varphi_1x.\delta\theta x-2\theta_1x.\varphi_2x.\delta\theta_1x,\tag{9}\]
so by (8)
\[F'x.dx=2\theta_1x.\varphi_2x.\delta\theta_1x-2\theta x.\varphi_1x.\delta\theta x.\tag{10}\]
Now from \(Fx=0=(\theta x)^2\varphi_1x-(\theta_1x)^2\varphi_2x\) we get
\[\theta x\sqrt{\varphi_1x}=\varepsilon\theta_1x\sqrt{\varphi_2x},\tag{11}\]
where \(\varepsilon=\pm1\). From this we have
\[\begin{aligned}\theta x.\varphi_1x&=\varepsilon\theta_1x\sqrt{\varphi_1x.\varphi_2x}=\varepsilon\theta_1x\sqrt{\varphi x},\\\theta_1x.\varphi_2x&=\varepsilon\theta x\sqrt{\varphi_2x.\varphi_1x}=\varepsilon\theta x\sqrt{\varphi x},\end{aligned}\]
so the expression for \(F'x.dx\) can be put in the form
\[F'x.dx=2\varepsilon(\theta x.\delta\theta_1x-\theta_1x.\delta\theta x)\sqrt{\varphi x}.\tag{12}\]
Multiplying by \(\varepsilon\frac{fx}{\sqrt{\varphi x}}\frac{1}{F'x}\frac{1}{x-\alpha}\) gives
\[\varepsilon\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}=\frac{2fx(\theta x.\delta\theta_1x-\theta_1x.\delta\theta x)}{(x-\alpha)F'x}.\tag{13}\]
\NFolio{I}{447}For brevity, put
\[\lambda(x)=2fx(\theta x.\delta\theta_1x-\theta_1x.\delta\theta x).\tag{14'}\]
This gives
\[\varepsilon\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}=\frac{\lambda x}{(x-\alpha)F'x},\tag{14}\]
where \(\lambda x\) is a function that is \emph{integral} in \(x\).

Denote by \(\sum\Gamma x\) the quantity
\[\Gamma x_1+\Gamma x_2+\Gamma x_3+\cdots+\Gamma x_\mu,\]
and note that equation (14) still holds if we put any one of the quantities \(x_1, x_2, \ldots x_\mu\) in place of \(x\); this equation gives
\[\sum\varepsilon\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}=\sum\frac{\lambda x}{(x-\alpha)F'x}=\delta v.\tag{15}\]
With this settled, we can remove the quantities \(x_1, x_2, \ldots x_\mu\) from the right-hand side without difficulty.

Indeed, whatever the integral function \(\lambda x\) may be, we can suppose that
\[\lambda x=(x-\alpha)\lambda_1x+\lambda\alpha,\tag{16}\]
where \(\lambda_1x\) is an integral function of \(x\), namely \(\frac{\lambda x-\lambda\alpha}{x-\alpha}\). Substituting this value in (15) gives
\[\delta v=\sum\frac{\lambda_1x}{F'x}+\lambda\alpha\sum\frac{1}{(x-\alpha)F'x}.\tag{16'}\]
Now by a known formula we have
\[\sum\frac{1}{(x-\alpha)F'x}=-\frac{1}{F\alpha},\tag{17}\]
since
\[F\alpha=A(\alpha-x_1)(\alpha-x_2)\ldots(\alpha-x_\mu).\]
So
\[\delta v=-\frac{\lambda\alpha}{F\alpha}+\sum\frac{\lambda_1x}{F'x}.\tag{18}\]
It remains to find \(\sum\frac{\lambda_1x}{F'x}\). Now we can do this by using formula (17). For if we expand \(\frac{1}{\alpha-x}\) in descending powers of \(\alpha\), we have \NFolio{I}{448}\[\frac{1}{F\alpha}=\frac{1}{\alpha}\sum\frac{1}{F'x}+\frac{1}{\alpha^2}\sum\frac{x}{F'x}+\cdots+\frac{1}{\alpha^{k+1}}\sum\frac{x^k}{F'x}+\cdots,\tag{19}\]
from which we see that \(\sum\frac{x^k}{F'x}\) is equal to the coefficient of \(\frac{1}{\alpha^{k+1}}\) in the expansion of \(\frac{1}{F\alpha}\), or to that of \(\frac{1}{\alpha}\) in the expansion of \(\frac{\alpha^k}{F\alpha}\). From this we easily see that \(\sum\frac{\lambda_1x}{F'x}\), where \(\lambda_1x\) is any integral function of \(x\), is equal to the coefficient of \(\frac{1}{x}\) in the expansion of the function \(\frac{\lambda_1x}{Fx}\) in ascending powers of \(\frac{1}{x}\). If for brevity we denote by \(\Pi r\) this coefficient for any function \(r\) that can be expanded in this way, we have
\[\sum\frac{\lambda_1x}{F'x}=\Pi\frac{\lambda_1x}{Fx}.\tag{20}\]
Now dividing formula (16) by \((x-\alpha)Fx\) gives
\[\Pi\frac{\lambda x}{(x-\alpha)Fx}=\Pi\frac{\lambda_1x}{Fx},\tag{21}\]
since \(\Pi\frac{\lambda\alpha}{(x-\alpha)Fx}\) is always equal to zero. So expression (16') for \(\delta v\) becomes
\[\delta v=-\frac{\lambda\alpha}{F\alpha}+\Pi\frac{\lambda x}{(x-\alpha)Fx}.\tag{22}\]
Now by (14') we have
\[\lambda x=2fx.(\theta x.\delta\theta_1x-\theta_1x.\delta\theta x),\]
so, putting \(\alpha\) in place of \(x\),
\[\lambda\alpha=2f\alpha.(\theta\alpha.\delta\theta_1\alpha-\theta_1\alpha.\delta\theta\alpha).\]
Substituting these expressions in the value of \(\delta v\) and putting the value \((\theta\alpha)^2\varphi_1\alpha-(\theta_1\alpha)^2\varphi_2\alpha\) in place of \(F\alpha\), we get
\[\delta v=-\frac{2f\alpha.(\theta\alpha.\delta\theta_1\alpha-\theta_1\alpha.\delta\theta\alpha)}{(\theta\alpha)^2.\varphi_1\alpha-(\theta_1\alpha)^2.\varphi_2\alpha}+\Pi\frac{2fx}{x-\alpha}\cdot\frac{\theta x.\delta\theta_1x-\theta_1x.\delta\theta x}{(\theta x)^2.\varphi_1x-(\theta_1x)^2.\varphi_2x}.\]
The integral of this expression is easy to find; for \(f\alpha\), \(\varphi_1\alpha\), \(\varphi_2\alpha\), \(fx\), \(x-\alpha\), \(\varphi_1x\), \(\varphi_2x\) are constant quantities, and the formula \NFolio{I}{449}\[\int\frac{pdq-qdp}{p^2m-q^2n}=\frac{1}{2\sqrt{mn}}\log\frac{p\sqrt{m}+q\sqrt{n}}{p\sqrt{m}-q\sqrt{n}}\]
gives
\[\begin{aligned}v=C&-\frac{f\alpha}{\sqrt{\varphi\alpha}}\log\frac{\theta\alpha\sqrt{\varphi_1\alpha}+\theta_1\alpha\sqrt{\varphi_2\alpha}}{\theta\alpha\sqrt{\varphi_1\alpha}-\theta_1\alpha\sqrt{\varphi_2\alpha}}\\&+\Pi\frac{fx}{(x-\alpha)\sqrt{\varphi x}}\log\frac{\theta x\sqrt{\varphi_1x}+\theta_1x\sqrt{\varphi_2x}}{\theta x\sqrt{\varphi_1x}-\theta_1x\sqrt{\varphi_2x}}.\end{aligned}\tag{23}\]
Now equation (15) gives
\[\sum\varepsilon\int\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}=v,\]
so if we put
\[\psi(x)=\int\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}}\tag{24}\]
and denote by \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_\mu\) quantities of the form \(\pm1\), we have the formula
\[\left\{\begin{aligned}&\varepsilon_1\psi x_1+\varepsilon_2\psi x_2+\varepsilon_3\psi x_3+\cdots+\varepsilon_\mu\psi x_\mu\\&\quad=C-\frac{f\alpha}{\sqrt{\varphi\alpha}}\log\frac{\theta\alpha\sqrt{\varphi_1\alpha}+\theta_1\alpha\sqrt{\varphi_2\alpha}}{\theta\alpha\sqrt{\varphi_1\alpha}-\theta_1\alpha\sqrt{\varphi_2\alpha}}\\&\quad+\Pi\frac{fx}{(x-\alpha)\sqrt{\varphi x}}\log\frac{\theta x\sqrt{\varphi_1x}+\theta_1x\sqrt{\varphi_2x}}{\theta x\sqrt{\varphi_1x}-\theta_1x\sqrt{\varphi_2x}},\end{aligned}\right.\tag{25}\]
which agrees exactly with formula (4).

The values of \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_\mu\) are not arbitrary; they depend on the values of \(x_1, x_2, \ldots x_\mu\), and the latter are determined by the equation
\[\theta x\sqrt{\varphi_1x}=\varepsilon\theta_1x\sqrt{\varphi_2x},\]
which is equivalent to the equations
\[\begin{aligned}&\theta x_1\sqrt{\varphi_1x_1}=\varepsilon_1\theta_1x_1\sqrt{\varphi_2x_1};\quad\theta x_2\sqrt{\varphi_1x_2}=\varepsilon_2\theta_1x_2\sqrt{\varphi_2x_2};\ldots\\&\quad\theta x_\mu\sqrt{\varphi_1x_\mu}=\varepsilon_\mu\theta_1x_\mu\sqrt{\varphi_2x_\mu}.\end{aligned}\tag{26}\]
Moreover, the quantities \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_\mu\) keep the same values for all values of \(x_1, x_2, \ldots x_\mu\) within certain limits. The same holds for the constant \(C\).

\Head{3.}
The preceding proof assumes that all the quantities \(x_1, x_2, \ldots x_\mu\) are different from one another, for otherwise \(F'x\) would be zero for \NFolio{I}{450}a certain number of values of \(x\), and the right-hand side of formula (14) would then take the form \(\frac{0}{0}\). Nevertheless, it is obvious that formula (25) still holds when several of the quantities \(x_1, x_2, \ldots x_\mu\) are equal to one another.

Setting \(x_2=x_1\), we have by (26)
\[\theta x_1\sqrt{\varphi_1x_1}=\varepsilon_1\theta_1x_1\sqrt{\varphi_2x_1}=\varepsilon_2\theta_1x_1\sqrt{\varphi_2x_1},\]
and this gives, on the assumption that \(\theta_1x.\varphi_2x\) and \(\theta x.\varphi_1x\) have no common divisor,
\[\varepsilon_2=\varepsilon_1.\]
This remark gives us the following theorem:

\emph{Theorem} II. \emph{If we put}
\[(\theta x)^2\varphi_1x-(\theta_1x)^2\varphi_2x=A(x-x_1)^{m_1}(x-x_2)^{m_2}\ldots(x-x_\mu)^{m_\mu},\tag{27}\]
\emph{where the integral functions \(\theta x.\varphi_1x\) and \(\theta_1x.\varphi_2x\) have no common divisor, we have}
\[\left\{\begin{aligned}&\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\varepsilon_3m_3\psi x_3+\cdots+\varepsilon_\mu m_\mu\psi x_\mu\\&\quad=C-\frac{f\alpha}{\sqrt{\varphi\alpha}}\log\frac{\theta\alpha\sqrt{\varphi_1\alpha}+\theta_1\alpha\sqrt{\varphi_2\alpha}}{\theta\alpha\sqrt{\varphi_1\alpha}-\theta_1\alpha\sqrt{\varphi_2\alpha}}\\&\quad+\Pi\frac{fx}{(x-\alpha)\sqrt{\varphi x}}\log\frac{\theta x\sqrt{\varphi_1x}+\theta_1x\sqrt{\varphi_2x}}{\theta x\sqrt{\varphi_1x}-\theta_1x\sqrt{\varphi_2x}}.\end{aligned}\right.\tag{28}\]

\Head{4.}
If we suppose \(fx\) is divisible by \(x-\alpha\), we have \(f\alpha=0\), so putting \((x-\alpha)fx\) in place of \(fx\) gives:

\emph{Theorem} III. \emph{With the same assumptions as in Theorem} II, \emph{if we put}
\[\psi x=\int\frac{fx.dx}{\sqrt{\varphi x}},\]
\emph{where \(fx\) is any integral function, we have}
\[\begin{aligned}&\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\cdots+\varepsilon_\mu m_\mu\psi x_\mu\\&\quad=C+\Pi\frac{fx}{\sqrt{\varphi x}}\log\frac{\theta x\sqrt{\varphi_1x}+\theta_1x\sqrt{\varphi_2x}}{\theta x\sqrt{\varphi_1x}-\theta_1x\sqrt{\varphi_2x}}.\end{aligned}\tag{29}\]

\NFolio{I}{451}\Head{5.}
If in formula (28) we suppose that the degree of the integral function \(f(x)\) is less than half that of \(\varphi x\), it is clear that the part of the right-hand side marked with the sign \(\Pi\) vanishes. So we have this theorem:

\emph{Theorem} IV. \emph{If the degree of the integral function \((fx)^2\) is less than that of \(\varphi x\), and if we put}
\[\psi x=\int\frac{fx.dx}{(x-\alpha)\sqrt{\varphi x}},\]
\emph{we have}
\[\begin{aligned}&\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\cdots+\varepsilon_\mu m_\mu\psi x_\mu\\&\quad=C-\frac{f\alpha}{\sqrt{\varphi\alpha}}\cdot\log\frac{\theta\alpha\sqrt{\varphi_1\alpha}+\theta_1\alpha\sqrt{\varphi_2\alpha}}{\theta\alpha\sqrt{\varphi_1\alpha}-\theta_1\alpha\sqrt{\varphi_2\alpha}}.\end{aligned}\tag{30}\]

\Head{6.}
Setting \(f\alpha=1\) in the preceding theorem and differentiating \(k-1\) times in succession, we have the following theorem:

\emph{Theorem} V. \emph{If we put}
\[\psi x=\int\frac{dx}{(x-\alpha)^k\sqrt{\varphi x}},\]
\emph{we have}
\[\begin{aligned}&\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\cdots+\varepsilon_\mu m_\mu\psi x_\mu\\&\quad=C-\frac{1}{1.2\ldots(k-1)}\cdot\frac{d^{k-1}}{d\alpha^{k-1}}\left(\frac{1}{\sqrt{\varphi\alpha}}\cdot\log\frac{\theta\alpha\sqrt{\varphi_1\alpha}+\theta_1\alpha\sqrt{\varphi_2\alpha}}{\theta\alpha\sqrt{\varphi_1\alpha}-\theta_1\alpha\sqrt{\varphi_2\alpha}}\right).\end{aligned}\]

\Head{7.}
If in Theorem III we suppose that the degree of \((fx)^2\) is less than that of \(\varphi x\) minus two, the right-hand side reduces to a constant. This readily gives the theorem that follows:

\emph{Theorem} VI. \emph{If we denote by \(\psi x\) the function}
\[\int\frac{(\delta_0+\delta_1x+\delta_2x^2+\cdots+\delta_{\nu'}x^{\nu'})dx}{\sqrt{\beta_0+\beta_1x+\beta_2x^2+\cdots+\beta_\nu x^\nu}},\]
\emph{where \(\nu'=\frac{\nu-1}{2}-1\) if \(\nu\) is odd and \(\nu'=\frac{\nu}{2}-2\) if \(\nu\) is even, we always have} \NFolio{I}{452}\[\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\cdots+\varepsilon_\mu m_\mu\psi x_\mu=\text{\emph{constant}}.\tag{31}\]
We see that \(\nu'\) has the same value for \(\nu=2m-1\) and for \(\nu=2m\), namely \(\nu'=m-2\).

\Head{8.}
Now let
\[\psi x=\int\frac{rdx}{\sqrt{\varphi x}},\]
where \(r\) is any rational function of \(x\). Whatever the form of \(r\) may be, we can always put
\[r=fx+\frac{f_1x}{(x-\alpha_1)^{k_1}}+\frac{f_2x}{(x-\alpha_2)^{k_2}}+\cdots+\frac{f_\omega x}{(x-\alpha_\omega)^{k_\omega}},\tag{32}\]
where \(fx,\penalty300 f_1x,\penalty300 f_2x,\penalty300 \ldots f_\omega x\) are integral functions. With this settled, it is clear that Theorems III and V give us the following theorem:

\emph{Theorem} VII. \emph{Whatever the rational function \(r\) expressed by formula} (32) \emph{may be, if we put}
\[\psi x=\int\frac{rdx}{\sqrt{\varphi x}}\quad\text{and}\quad\frac{\theta x\sqrt{\varphi_1x}+\theta_1x\sqrt{\varphi_2x}}{\theta x\sqrt{\varphi_1x}-\theta_1x\sqrt{\varphi_2x}}=\chi x,\tag{33}\]
\emph{we always have}
\[\left\{\begin{aligned}&\varepsilon_1m_1\psi x_1+\varepsilon_2m_2\psi x_2+\cdots+\varepsilon_\mu m_\mu\psi x_\mu=C+\Pi\frac{r}{\sqrt{\varphi x}}\log\chi x\\&\quad-\frac{1}{\Gamma k_1}\frac{d^{k_1-1}}{d\alpha_1^{k_1-1}}\left(\frac{f_1\alpha_1}{\sqrt{\varphi\alpha_1}}\log\chi\alpha_1\right)-\frac{1}{\Gamma k_2}\frac{d^{k_2-1}}{d\alpha_2^{k_2-1}}\left(\frac{f_2\alpha_2}{\sqrt{\varphi\alpha_2}}\log\chi\alpha_2\right)-\cdots\\&\quad-\frac{1}{\Gamma k_\omega}\frac{d^{k_\omega-1}}{d\alpha_\omega^{k_\omega-1}}\left(\frac{f_\omega\alpha_\omega}{\sqrt{\varphi\alpha_\omega}}\log\chi\alpha_\omega\right),\end{aligned}\right.\tag{34}\]
\emph{where \(\Gamma k\) stands for the product \(1.2.3\ldots(k-1)\).}

\Head{9.}
We have so far considered the quantities \(x_1, x_2, \ldots x_\mu\) as functions of \(a_0,\penalty300 a_1,\penalty300 a_2,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 c_2,\penalty300 \ldots\). Let us now suppose that a certain number of the quantities \(x_1, x_2, \ldots x_\mu\) are given and treated as independent variables, and let \(x_1, x_2, \ldots x_{\mu'}\) be these quantities. We must then determine \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\) so that the left-hand side of equation (3) is divisible by \NFolio{I}{453}\[(x-x_1)(x-x_2)\ldots(x-x_{\mu'}).\]
We do this by using equations (26). The first \(\mu'\) equations,
\[\left\{\begin{aligned}\theta x_1\sqrt{\varphi_1x_1}&=\varepsilon_1.\theta_1x_1\sqrt{\varphi_2x_1},\\\theta x_2\sqrt{\varphi_1x_2}&=\varepsilon_2.\theta_1x_2\sqrt{\varphi_2x_2},\\\Dots\\\theta x_{\mu'}\sqrt{\varphi_1x_{\mu'}}&=\varepsilon_{\mu'}.\theta_1x_{\mu'}\sqrt{\varphi_2x_{\mu'}},\end{aligned}\right.\tag{35}\]
give \(\mu'\) of the quantities \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\) expressed as rational functions of the others and of \(x_1,\penalty300 x_2,\penalty300 \ldots x_{\mu'},\penalty300 \sqrt{\varphi x_1},\penalty300 \sqrt{\varphi x_2},\penalty300 \ldots \sqrt{\varphi x_{\mu'}}\).

The number of indeterminates \(a_0,\penalty300 a_1,\penalty300 \ldots a_n,\penalty300 c_0,\penalty300 c_1,\penalty300 \ldots c_m\) is equal to \(m+n+2\); so, as we can easily see from the form of equations (35), we can set \(\mu'=m+n+1\). With this settled, when we substitute the values of \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\) in the functions \(\theta x, \theta_1x, \ldots\), the integral function \((\theta x)^2\varphi_1x-(\theta_1x)^2\varphi_2x\) becomes divisible by
\[(x-x_1)(x-x_2)\ldots(x-x_{\mu'}).\]
Denoting the quotient by \(R\), we have
\[R=A(x-x_{\mu'+1})(x-x_{\mu'+2})\ldots(x-x_\mu).\tag{36}\]
So the \(\mu-\mu'\) quantities \(x_{\mu'+1}, x_{\mu'+2}, \ldots x_\mu\) are the roots of an equation, \(R=0\), of degree \(\mu-\mu'\), all of whose coefficients are expressed rationally in terms of the quantities \(x_1,\penalty300 x_2,\penalty300 x_3,\penalty300 \ldots x_{\mu'},\penalty300 \sqrt{\varphi x_1},\penalty300 \sqrt{\varphi x_2},\penalty300 \ldots \sqrt{\varphi x_{\mu'}}\).

Let us put
\[\begin{gathered}\varepsilon_1=\varepsilon_2=\varepsilon_3=\cdots=\varepsilon_{\mu_1}=1,\\\varepsilon_{\mu_1+1}=\varepsilon_{\mu_1+2}=\cdots=\varepsilon_{\mu'}=-1,\\x_{\mu_1+1}=x_1',\quad x_{\mu_1+2}=x_2',\ldots x_{\mu'}=x'_{\mu_2},\\x_{\mu'+1}=y_1,\quad x_{\mu'+2}=y_2,\ldots x_\mu=y_{\nu'}.\end{gathered}\]
Then, if we denote by \(\psi(x)\) the function \(\int\frac{rdx}{\sqrt{\varphi x}}\), we have
\[\left\{\begin{aligned}&\psi x_1+\psi x_2+\cdots+\psi x_{\mu_1}-\psi x_1'-\psi x_2'-\cdots-\psi x_{\mu_2}'\\&\quad=v-\varepsilon_{\mu'+1}\psi y_1-\varepsilon_{\mu'+2}\psi y_2-\varepsilon_{\mu'+3}\psi y_3-\cdots-\varepsilon_\mu\psi y_{\nu'},\end{aligned}\right.\tag{37}\]
where \(v\) is an algebraic and logarithmic expression. The quantities \(x_1, x_2,\) \NFolio{I}{454}\(\ldots x_{\mu_1}; x_1', x_2', \ldots x_{\mu_2}'\) are arbitrary variable quantities, and \(y_1, y_2, \ldots y_{\nu'}\) can be determined by means of an equation of degree \(\nu'\).

We will now see that we can always make \(\nu'\) independent of the number \(\mu_1+\mu_2\) of given functions. To see this, let us look for the least value of \(\nu'\). If we suppose all the quantities \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\) are undetermined, it is clear that \(\mu\) is equal to one of the two numbers \(2n+\nu_1\) and \(2m+\nu_2\), where \(\nu_1\) and \(\nu_2\) are the degrees of the functions \(\varphi_1x\), \(\varphi_2x\). Suppose, for example, that
\[\mu=2n+\nu_1.\]
We must also have
\[\mu=\quad\text{or}\quad>2m+\nu_2,\]
so by adding we get
\[\mu=\quad\text{or}\quad>m+n+\frac{\nu_1+\nu_2}{2}.\]
Now
\[\nu'=\mu-\mu'=\mu-m-n-1,\]
so
\[\nu'=\quad\text{or}\quad>\frac{\nu_1+\nu_2}{2}-1,\]
or, denoting the degree of \(\varphi x\) by \(\nu\),
\[\nu'=\quad\text{or}\quad>\frac{\nu}{2}-1.\tag{38}\]
We see from this that the least value of \(\nu'\) is \(\frac{\nu-1}{2}\) or \(\frac{\nu}{2}-1\), according as \(\nu\) is odd or even. So this value is independent of the number \(\mu_1+\mu_2\) of given functions; it is exactly the same as the total number of coefficients \(\delta_0,\penalty300 \delta_1,\penalty300 \delta_2,\penalty300 \ldots\) in the sixth theorem. We now have this theorem:

\emph{Theorem} VIII. \emph{Let \(\psi x=\int\frac{rdx}{\sqrt{\varphi x}}\), where \(r\) is any rational function of \(x\) and \(\varphi x\) is an integral function of degree \(2\nu-1\) or \(2\nu\), and let \(x_1,\penalty300 x_2,\penalty300 \ldots x_{\mu_1},\penalty300 x_1',\penalty300 x_2',\penalty300 \ldots x_{\mu_2}'\) be given variables. With this settled, whatever the number \(\mu_1+\mu_2\) of variables may be, we can always find, by means of an algebraic equation, \(\nu-1\) quantities \(y_1, y_2, \ldots y_{\nu-1}\) such that}
\[\left\{\begin{aligned}&\psi x_1+\psi x_2+\cdots+\psi x_{\mu_1}-\psi x_1'-\psi x_2'-\cdots-\psi x_{\mu_2}'\\&\quad=v+\varepsilon_1\psi y_1+\varepsilon_2\psi y_2+\cdots+\varepsilon_{\nu-1}\psi y_{\nu-1},\end{aligned}\right.\tag{39}\]
\NFolio{I}{455}\emph{where \(v\) is algebraic and logarithmic, and \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_{\nu-1}\) are equal to \(+1\) or to \(-1\).}

We can add that the functions \(y_1, y_2, \ldots y_{\nu-1}\) remain the same, whatever the form of the rational function \(r\) may be, and that the function \(v\) does not change value if we add to \(r\) any integral function of degree \(\nu-2\).

\Head{10.}
Equations (35), which determine the quantities \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\), become
\[\left\{\begin{aligned}\theta x_1\sqrt{\varphi_1x_1}&=\theta_1x_1\sqrt{\varphi_2x_1},&\theta x_1'\sqrt{\varphi_1x_1'}&=-\theta_1x_1'\sqrt{\varphi_2x_1'},\\\theta x_2\sqrt{\varphi_1x_2}&=\theta_1x_2\sqrt{\varphi_2x_2},&\theta x_2'\sqrt{\varphi_1x_2'}&=-\theta_1x_2'\sqrt{\varphi_2x_2'},\\\Dots\\\theta x_{\mu_1}\sqrt{\varphi_1x_{\mu_1}}&=\theta_1x_{\mu_1}\sqrt{\varphi_2x_{\mu_1}},&\theta x_{\mu_2}'\sqrt{\varphi_1x_{\mu_2}'}&=-\theta_1x_{\mu_2}'\sqrt{\varphi_2x_{\mu_2}'}.\end{aligned}\right.\tag{40}\]
To determine \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_{\nu-1}\), we have the equations:
\[\left\{\begin{aligned}\theta y_1\sqrt{\varphi_1y_1}&=-\varepsilon_1\theta_1y_1\sqrt{\varphi_2y_1},\\\theta y_2\sqrt{\varphi_1y_2}&=-\varepsilon_2\theta_1y_2\sqrt{\varphi_2y_2},\\\Dots\\\theta y_{\nu-1}\sqrt{\varphi_1y_{\nu-1}}&=-\varepsilon_{\nu-1}\theta_1y_{\nu-1}\sqrt{\varphi_2y_{\nu-1}}.\end{aligned}\right.\tag{41}\]

The functions \(y_1, y_2, \ldots y_{\nu-1}\) are the roots of the equation
\[\frac{(\theta y)^2.\varphi_1y-(\theta_1y)^2.\varphi_2y}{(y-x_1)(y-x_2)\ldots(y-x_{\mu_1})(y-x_1')(y-x_2')\ldots(y-x_{\mu_2}')}=0.\tag{42}\]
The degree of the function \(\theta y\) is \(n=\frac{\mu_1+\mu_2+\nu-1-\nu_1}{2}\), and that of \(\theta_1y\) is \(m=n+\nu_1-\nu\).

\Head{11.}
Formula (39) holds if several of the quantities \(x_1,\penalty300 x_2,\penalty300 \ldots x_1',\penalty300 x_2',\penalty300 \ldots\) are equal to one another, but in this case equations (40) no longer suffice to determine the quantities \(a_0,\penalty300 a_1,\penalty300 \ldots c_0,\penalty300 c_1,\penalty300 \ldots\); for if, for example, \(x_1=x_2=\cdots=x_k\), the first \(k\) equations in (40) become identical. To get the equations we need in this case, let us put, for brevity, \NFolio{I}{456}\[\theta x.\sqrt{\varphi_1x}-\theta_1x.\sqrt{\varphi_2x}=\lambda x.\]
The expression \(\frac{\lambda x}{(x-x_1)^k}\) must have a finite value when we set \(x=x_1\). From this, by the principles of the differential calculus, we deduce the \(k\) equations
\[\lambda x_1=0,\quad\lambda'x_1=0,\quad\lambda''x_1=0,\ldots\lambda^{(k-1)}x_1=0,\tag{43}\]
and these are the ones we must put in place of the equations
\[\lambda x_1=0,\quad\lambda x_2=0,\ldots\lambda x_k=0\]
in the case where \(x_1=x_2=\cdots=x_k\).

\ShortRule
\PaperStart{I-22}{2}{I, XXII. The number of different transformations}{1}
\NFolio{I}{457}\PaperNo{XXII.}
\PaperTitle{On the number of different transformations that an elliptic function can undergo when a rational function whose degree is a given prime number is substituted}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 3, Berlin 1828.}
\ShortRule
For brevity, let us put
\[\Delta^2=(1-x^2)(1-c^2x^2),\quad\Delta'^2=(1-y^2)(1-c'^2y^2)\tag{1}\]
and suppose that we satisfy the differential equation
\[\frac{dy}{\Delta'}=a\frac{dx}{\Delta}\tag{2}\]
by substituting for \(y\) a rational function of \(x\) of the form
\[y=\frac{A_0+A_1x+\cdots+A_{2n+1}x^{2n+1}}{B_0+B_1x+\cdots+B_{2n+1}x^{2n+1}},\tag{3}\]
where \(2n+1\) is a prime number and at least one of the coefficients \(A_{2n+1}\) and \(B_{2n+1}\) is not zero. If we suppose, as we may, that the preceding fraction has been reduced to its simplest form, we will say that \(\frac{dy}{\Delta'}\) is transformed into \(a\frac{dx}{\Delta}\) by the substitution of a function of degree \(2n+1\).

The problem now is to find all the different values of \(y\) that correspond to the same value of \(2n+1\). If we put
\[\frac{\omega}{2}=\int_0^1\frac{dx}{\Delta}\quad\text{and}\quad\frac{\omega'}{2}=\int_0^{\frac{1}{c}}\frac{dx}{\Delta}\tag{4}\]
\NFolio{I}{458}and denote by \(\lambda\theta\) a function of \(\theta\) such that
\[d\theta=\frac{dx}{\Delta}\quad\text{for}\quad x=\lambda\theta\]
and also
\[\lambda(0)=0,\]
it follows immediately from what I said about the general problem of the transformation of elliptic functions in no. 138 of Mr. Schumacher's astronomical journal\Fn{Memoir XIX of this edition.} that we satisfy the equation \(\frac{dy}{\Delta'}=a\frac{dx}{\Delta}\) in the most general way, in the case where \(B_{2n+1}=0\), by taking
\[\left\{\begin{aligned}y&=a\frac{x\left(1-\frac{x^2}{\lambda^2\alpha}\right)\left(1-\frac{x^2}{\lambda^22\alpha}\right)\cdots\left(1-\frac{x^2}{\lambda^2n\alpha}\right)}{(1-c^2\lambda^2\alpha.x^2)[1-c^2\lambda^2(2\alpha).x^2]\ldots[1-c^2\lambda^2(n\alpha).x^2]},\\c'&=c^{2n+1}\left[\lambda\left(\frac{\omega}{2}+\alpha\right).\lambda\left(\frac{\omega}{2}+2\alpha\right)\ldots\lambda\left(\frac{\omega}{2}+n\alpha\right)\right]^4,\\a&=\frac{c^{n+\frac{1}{2}}}{\sqrt{c'}}[\lambda\alpha.\lambda(2\alpha)\ldots\lambda(n\alpha)]^2,\end{aligned}\right.\tag{5}\]
where \(\alpha\) is a quantity of the form
\[\alpha=\frac{m\omega+m'\omega'}{2n+1},\tag{6}\]
with \(m\) and \(m'\) two integers. Now that we have found this solution, it also follows from formula (51) of the memoir cited that all the other values of \(y\) are of the form \(\frac{f'+fy}{g'+gy}\), where \(y\) is given by (5) and \(f'\), \(f\), \(g\), \(g'\) are constant quantities that must satisfy the equation
\[\begin{aligned}&\left(1+\frac{g+f}{g'+f'}x\right)\left(1+\frac{g-f}{g'-f'}x\right)\left(1+\frac{g+c''f}{g'+c''f'}x\right)\left(1+\frac{g-c''f}{g'-c''f'}x\right)\\&\quad=(1-x^2)(1-c'^2x^2).\end{aligned}\tag{7}\]
This equation gives twenty-four different systems of values. We thus find that each value of \(\alpha\) corresponds to 24 values of \(y\) and twelve values of the modulus \(c'\). But since the values of \(y\) come in pairs that differ only in sign, we will count only twelve. For the same reason we reduce the number of values of \(c'\) to six. With this settled, if for brevity we put \NFolio{I}{459}\[\left\{\begin{aligned}&p=x\left(1-\frac{x^2}{\lambda^2\alpha}\right)\cdots\left(1-\frac{x^2}{\lambda^2(n\alpha)}\right);\quad v=(1-c^2\lambda^2\alpha.x^2)\ldots[1-c^2\lambda^2(n\alpha)x^2];\\&\varepsilon=c^{n+\frac{1}{2}}\left[\lambda\left(\frac{\omega}{2}+\alpha\right)\ldots\lambda\left(\frac{\omega}{2}+n\alpha\right)\right]^2;\quad\delta=c^{n+\frac{1}{2}}[\lambda\alpha.\lambda(2\alpha)\ldots\lambda(n\alpha)]^2,\end{aligned}\right.\tag{8}\]
we easily find the following corresponding values of the three quantities \(c'\), \(a\), \(y\):
\[\begin{array}{rcccccc}&\text{I.}&\text{II.}&\text{III.}&\text{IV.}&\text{V.}&\text{VI.}\\c'=&\varepsilon^2,&\frac{1}{\varepsilon^2},&\left(\frac{1-\varepsilon}{1+\varepsilon}\right)^2,&\left(\frac{1+\varepsilon}{1-\varepsilon}\right)^2,&\left(\frac{1-\varepsilon i}{1+\varepsilon i}\right)^2,&\left(\frac{1+\varepsilon i}{1-\varepsilon i}\right)^2,\\a=&\pm\frac{\delta}{\varepsilon},&\mp\delta\varepsilon,&\pm\frac{\delta}{2\varepsilon}(1+\varepsilon)^2i,&\mp\frac{\delta}{2\varepsilon}(1-\varepsilon)^2i,&\pm\frac{\delta}{2\varepsilon}(1+\varepsilon i)^2i,&\mp\frac{\delta}{2\varepsilon}(1-\varepsilon i)^2i,\\y=&\left\{\begin{aligned}&\frac{\delta}{\varepsilon}\frac{p}{v},\\&\frac{1}{\delta\varepsilon}\frac{v}{p},\end{aligned}\right.&\begin{aligned}&\frac{\varepsilon}{\delta}\frac{v}{p}\\&\delta\varepsilon\frac{p}{v}\end{aligned},&\frac{1+\varepsilon}{1-\varepsilon}\cdot\frac{v\pm\delta p}{v\mp\delta p},&\frac{1-\varepsilon}{1+\varepsilon}\cdot\frac{v\pm\delta p}{v\mp\delta p},&\frac{1+\varepsilon i}{1-\varepsilon i}\cdot\frac{v\pm\delta pi}{v\mp\delta pi},&\frac{1-\varepsilon i}{1+\varepsilon i}\cdot\frac{v\pm\delta pi}{v\mp\delta pi},\end{array}\tag{9}\]
\[(\text{where}\quad i=\sqrt{-1}).\]

We see that each value of \(c'\) corresponds to two different values of the function \(y\). Now if we give the numbers \(m\) and \(m'\) all possible integer values, we have all the solutions of our problem. Now only finitely many of these solutions are different from one another. Let us first look for the different solutions that correspond to the first case, namely \(c'=\varepsilon^2\) and \(y=\frac{\delta}{\varepsilon}\cdot\frac{p}{v}\). To find them, let \(\alpha'\) be a value of \(\alpha\), and denote the corresponding values of \(y\), \(p\), \(v\), \(\delta\), \(\varepsilon\) by \(y'\), \(p'\), \(v'\), \(\delta'\), \(\varepsilon'\). With this settled, it is obvious that if \(y'\) is to be equal to \(\pm y\), we must have
\[p'=p,\quad v'=v,\quad\frac{\delta'}{\varepsilon'}=\pm\frac{\delta}{\varepsilon}.\]
Now by equation (8) we cannot have \(p'=p\) unless the quantities \(\lambda^2\alpha, \lambda^2(2\alpha), \ldots \lambda^2(n\alpha)\) are equal, though in a different order, to the following:
\[\lambda^2\alpha',\quad\lambda^2(2\alpha'),\ldots\lambda^2(n\alpha').\]
So let
\[\lambda^2\alpha'=\lambda^2(\mu\alpha),\]
where \(\mu\) is less than \(n+1\). We get \(\lambda\alpha'=\pm\lambda(\mu\alpha)\), from which, by Theorem II in no. 138 of the astronomical journal, we have \NFolio{I}{460}\[\alpha'=k\omega+k'\omega'\pm\mu\alpha,\]
where \(k\) and \(k'\) denote any integers. This gives
\[\lambda^2(\mu'\alpha')=\lambda^2(\mu'\mu\alpha),\]
and since \(\lambda^2[\theta+(2n+1)\alpha]=\lambda^2\theta\) and \(2n+1\) is a prime number, it follows that
\[p'=p,\quad v'=v,\quad\delta'=\delta,\quad\varepsilon'=\varepsilon.\]

So the solutions that correspond to \(\alpha\) and \(\alpha'\) are exactly equal to one another.

First let \(m'=0\), so that \(\alpha=\frac{m\omega}{2n+1}\). If we set \(k'=0\) and determine the numbers \(k\) and \(\mu\) so as to satisfy the equation
\[k\pm\frac{\mu m}{2n+1}=\frac{1}{2n+1},\]
we have
\[\alpha'=\frac{\omega}{2n+1}.\]
We see from this that the solution corresponding to \(\alpha=\frac{m\omega}{2n+1}\) is the same as the one corresponding to \(\alpha=\frac{\omega}{2n+1}\), whatever \(m\) may be.

Now suppose that \(m'\) is not zero. We have
\[\alpha'=k\omega+k'\omega'\pm\frac{m\mu\omega+m'\mu\omega'}{2n+1}.\]
If we determine the two integers \(\mu\) and \(k'\) by the equation
\[k'\pm\frac{m'\mu}{2n+1}=\frac{1}{2n+1}\]
and \(k\) by the equation
\[k\pm\frac{\mu m}{2n+1}=\frac{\nu}{2n+1},\]
where \(\nu\) is positive and less than \(2n+1\), we have
\[\alpha'=\frac{\omega'+\nu\omega}{2n+1}.\]
We see from this that to get all the different values of \(v\) and \(p\), we need only give \(\alpha\) the values
\[\frac{\omega}{2n+1},\quad\frac{\omega'}{2n+1},\quad\frac{\omega'+\omega}{2n+1},\quad\frac{\omega'+2\omega}{2n+1},\ldots\frac{\omega'+2n\omega}{2n+1}.\tag{10}\]
\NFolio{I}{461}Now all the solutions we get this way are indeed different from one another; for if we give \(\alpha\) and \(\alpha'\) two different values from the sequence (10), it is clear that we cannot satisfy the equation
\[\alpha'=k\omega+k'\omega'\pm\mu\alpha,\]
which expresses a necessary condition for the two solutions corresponding to \(\alpha\) and \(\alpha'\) to be identical.

So the number of different solutions corresponding to \(y=\frac{\delta}{\varepsilon}\cdot\frac{p}{v}\) is \(2n+2\). Now if we give \(\alpha\) all the values in (10), formulas (9) give \(12(2n+2)\) solutions, and it is obvious that all the \(12(2n+2)\) corresponding values of \(y\) are necessarily different from one another. Yet these \(24(n+1)\) solutions give only \(12(n+1)\) values of the modulus. We should note that the preceding conclusion does not hold in the particular case where \(n=0\). For in that case \(y\) has only twelve different values, since the two values \(\alpha=\omega\), \(\alpha=\omega'\), to which the quantities (10) then reduce, give the same value for \(y\), namely \(y=x\). We should also note that the modulus \(c\) must not have the values zero or one. In those cases the function \(\int\frac{dx}{\Delta}\) is no longer an elliptic function, but a circular or logarithmic one.

We can put the last eight values of \(y\) in (9) in another form that is in some respects more elegant. For we can prove that we have
\[\left\{\begin{aligned}&v-\delta p=(1-x.\sqrt{c})(1-2k_1x\sqrt{c}+c.x^2)(1-2k_2x\sqrt{c}+cx^2)\ldots\\&\quad\ldots(1-2k_nx\sqrt{c}+cx^2),\\&v-\delta p\sqrt{-1}=(1-x\sqrt{-c})(1-2k_1'x\sqrt{-c}-cx^2)(1-2k_2'x\sqrt{-c}-cx^2)\ldots\\&\quad\ldots(1-2k_n'x\sqrt{-c}-cx^2).\end{aligned}\right.\tag{11}\]
Changing the sign of \(x\) gives similar expressions for \(v+\delta p\) and \(v+\delta p\sqrt{-1}\). The quantities \(k_1,\penalty300 k_2,\penalty300 k_3,\penalty300 \ldots k_n\) are given by the formula
\[k_\mu=\frac{\Delta(\mu\alpha)}{1-c.\lambda^2(\mu\alpha)}.\]
Likewise we have
\[k_\mu'=\frac{\Delta(\mu\alpha)}{1+c.\lambda^2(\mu\alpha)},\]
where \(\Delta(\theta)\) denotes the quantity \NFolio{I}{462}\[\frac{d\lambda\theta}{d\theta}=\pm\sqrt{(1-\lambda^2\theta)(1-c^2\lambda^2\theta)}.\]

So the numerator and denominator of fraction (3), which expresses the value of \(y\), are factored in every case.

When the modulus \(c\) is less than one, equations (9) show us that in general the moduli of the transformed functions are imaginary, except for those that correspond to
\[\alpha=\frac{\omega}{2n+1}\quad\text{and to}\quad\alpha=\frac{\omega'-\omega}{2n+1}\]
and at the same time to one of the solutions I, II, III, IV. So there are only eight real moduli. If we want only those less than one, we have just four. Still, it can happen, for particular values of \(c\), that a greater number of the transformed moduli are real. On another occasion I will show how to find all these particular values. For now I will give a way to express all the values of the modulus \(c'\) by means of infinite products.

If \(c\) is less than one, \(\omega\) is a real quantity, whereas \(\omega'\) is imaginary; for we have
\[\omega'=2.\int_0^{\frac{1}{c}}\frac{dx}{\Delta}=\omega+2\sqrt{-1}.\int_1^{\frac{1}{c}}\frac{dx}{\sqrt{(x^2-1)(1-c^2x^2)}},\]
that is, if we put
\[\frac{\varpi}{2}=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-b^2x^2)}},\]
where
\[b=\sqrt{1-c^2},\]
we have
\[\omega'=\omega+\varpi\sqrt{-1},\]
where \(\varpi\) is a real quantity like \(\omega\). With this settled, the \(2n+2\) values of \(\alpha\) become
\[\frac{\omega}{2n+1},\quad\frac{\varpi i+\omega}{2n+1},\ldots\frac{\varpi i+(2n+1)\omega}{2n+1}.\]
In place of these values we can also put the following:
\[\frac{\omega}{2n+1},\quad\frac{\varpi i}{2n+1},\quad\frac{\varpi i+2\omega}{2n+1},\quad\frac{\varpi i+4\omega}{2n+1},\ldots\frac{\varpi i+4n\omega}{2n+1},\]
where \(i=\sqrt{-1}\).

\NFolio{I}{463}If we set \(c=1\), \(e=\frac{c}{b}\) (formula 189, vol. II, \Go{en-f-II-177}{p. 177}\Fn{See p. 347 of this edition.}), then put \(b\omega\) and \(b\varpi\) in place of \(\omega\) and \(\varpi\), and finally set \(\alpha=b\left(\frac{\omega}{2}-\theta\right)\), we find \(\lambda\theta=f\alpha\), and after a few easy simplifications the formula gives
\[\lambda\theta=\frac{2}{\sqrt{c}}\sqrt[4]{q}.\sin\left(\frac{\pi}{\omega}\theta\right)\cdot\frac{\left[1-2q^2\cos\left(\frac{2\pi}{\omega}\theta\right)+q^4\right]\left[1-2q^4\cos\left(\frac{2\pi}{\omega}\theta\right)+q^8\right]\cdots}{\left[1-2q.\cos\left(\frac{2\pi}{\omega}\theta\right)+q^2\right]\left[1-2q^3\cos\left(\frac{2\pi}{\omega}\theta\right)+q^6\right]\cdots},\tag{12}\]
where \(q=e^{-\frac{\varpi}{\omega}\pi}\).

To calculate the value of \(\varepsilon\) from equation (8), we need only find the values of \(\lambda\left(\frac{\omega}{2}+\alpha\right)\), \(\lambda\left(\frac{\omega}{2}+2\alpha\right)\), \(\ldots\) \(\lambda\left(\frac{\omega}{2}+n\alpha\right)\) by using the preceding formula, and then multiply them together. If we first put \(\alpha=\frac{\omega}{2n+1}\), we easily find
\[\varepsilon=2.\sqrt[4]{q^{2n+1}}.\left(\frac{1+q^{2(2n+1)}}{1+q^{2n+1}}\cdot\frac{1+q^{4(2n+1)}}{1+q^{3(2n+1)}}\cdots\right)^2.\tag{13}\]
Likewise, if we put
\[\alpha=\frac{\varpi i+2\mu\omega}{2n+1},\]
and for brevity set
\[\delta_1=\cos\frac{2\pi}{2n+1}+\sqrt{-1}.\sin\frac{2\pi}{2n+1},\]
we arrive at this formula:
\[\varepsilon=2.\sqrt[4]{\delta_1^\mu.q^{\frac{1}{2n+1}}}.\left\{\frac{1+\left(\delta_1^\mu.q^{\frac{1}{2n+1}}\right)^2}{1+\delta_1^\mu.q^{\frac{1}{2n+1}}}\cdot\frac{1+\left(\delta_1^\mu.q^{\frac{1}{2n+1}}\right)^4}{1+\left(\delta_1^\mu.q^{\frac{1}{2n+1}}\right)^3}\cdots\right\}^2.\tag{14}\]
So we see that to get all the values of \(\varepsilon\) we need only substitute in the expression
\[2.\sqrt[4]{q}.\left(\frac{1+q^2}{1+q}\cdot\frac{1+q^4}{1+q^3}\cdots\frac{1+q^{2m}}{1+q^{2m-1}}\cdots\right)^2,\tag{15}\]
in place of \(q\), the \(2n+2\) values \(q^{2n+1},\penalty300 q^{\frac{1}{2n+1}},\penalty300 \delta_1q^{\frac{1}{2n+1}},\penalty300 \delta_1^2q^{\frac{1}{2n+1}},\penalty300 \ldots \delta_1^{2n}q^{\frac{1}{2n+1}}\), where \(1,\penalty300 \delta_1,\penalty300 \delta_1^2,\penalty300 \ldots\) are the roots of the equation \(\delta^{2n+1}=1\). Only two \NFolio{I}{464}of the values of \(\varepsilon\) are real, namely those corresponding to substituting \(q^{2n+1}\) and \(q^{\frac{1}{2n+1}}\), that is, to
\[\alpha=\frac{\omega}{2n+1}\quad\text{and}\quad\alpha=\frac{\varpi i}{2n+1}.\]

It also follows from the preceding formulas that all the \(2n+2\) values of \(\varepsilon\) are necessarily different from one another, except perhaps for certain particular values of the modulus \(c\). Once we have found the values of \(\varepsilon\), we have those of the modulus \(c'\) by using equations (9). Note that expression (15) is exactly the value of \(\sqrt{c}\), as we can see by setting \(\theta=\frac{\omega}{2}\). If we suppose \(y\) is of the form \(\frac{\delta}{\varepsilon}\cdot\frac{p}{v}\), the modulus \(c'\) is equal to \(\varepsilon^2\) by formulas (9), so \(\sqrt{c'}=\varepsilon\). Consequently, in this case the modulus \(c\) changes in turn into all the values of the modulus \(c'\) if in the formula
\[\sqrt{c}=2.\sqrt[4]{q}.\left(\frac{1+q^2}{1+q}\cdot\frac{1+q^4}{1+q^3}\cdots\right)^2\tag{16}\]
we replace \(q\) by \(q^{2n+1},\penalty300 \sqrt[2n+1]{q},\penalty300 \delta_1\sqrt[2n+1]{q},\penalty300 \delta_1^2\sqrt[2n+1]{q},\penalty300 \ldots \delta_1^{2n}\sqrt[2n+1]{q}\).

This theorem agrees exactly with the theorem stated by Mr. Jacobi in vol. III, p. 193 of this journal. The only difference is that in the passage cited the function of \(q\) that expresses the value of \(\sqrt{c}\) is given in another form. So we would find this mathematician's theorem immediately if we could prove the identity of the two functions
\[\sqrt[4]{q}.\left(\frac{1+q^2}{1+q}\cdot\frac{1+q^4}{1+q^3}\cdots\right)^2=\frac{q^{\frac{1}{4}}+q^{\frac{9}{4}}+q^{\frac{25}{4}}+\cdots}{1+2q+2q^4+2q^9+\cdots}.\tag{17}\]

We can also prove that we get the \(2n+2\) values of \(c'\) by putting in the formula
\[\sqrt[4]{c}=\frac{1-r}{1+r}\cdot\frac{1-r^3}{1+r^3}\cdot\frac{1-r^5}{1+r^5}\cdots\tag{18}\]
the quantities \(r^{2n+1},\penalty300 \sqrt[2n+1]{r},\penalty300 \delta_1\sqrt[2n+1]{r},\penalty300 \delta_1^2\sqrt[2n+1]{r},\penalty300 \ldots \delta_1^{2n}\sqrt[2n+1]{r}\) in place of \(r\), the letter \(r\) denoting the quantity \(e^{-\frac{\omega}{\varpi}\pi}\). This quantity is related to \(q\) by the equation
\[\log\left(\frac{1}{r}\right).\log\left(\frac{1}{q}\right)=\pi^2.\]

\NFolio{I}{465}To find the value of the coefficient \(a\), we need to know that of \(\delta\) in (8). Now we can easily deduce it from formula (12) by setting \(\theta=\alpha, 2\alpha, \ldots n\alpha\) in it. We find in this way that the values of \(\delta\) corresponding, in order, to
\[\alpha=\frac{\omega}{2n+1},\quad\frac{\varpi i}{2n+1},\quad\frac{\varpi i+2\omega}{2n+1},\ldots\frac{\varpi i+4n\omega}{2n+1}\]
are equal to the values taken by the expression
\[\delta=2\frac{\pi}{\omega}\sqrt[4]{q}\left(\frac{1-q^2}{1-q}\cdot\frac{1-q^4}{1-q^3}\cdots\right)^2\tag{19}\]
when we substitute the values \(q^{2n+1},\penalty300 \sqrt[2n+1]{q},\penalty300 \delta_1\sqrt[2n+1]{q},\penalty300 \delta_1^2\sqrt[2n+1]{q},\penalty300 \ldots \delta_1^{2n}\sqrt[2n+1]{q}\) in place of \(q\).

\PaperStart{I-23}{2}{I, XXIII. General theorem on transformation}{1}
\NFolio{I}{466}\PaperNo{XXIII.}
\PaperTitle{General theorem on the transformation of elliptic functions of the second and third kind}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 3, Berlin 1828.}
\ShortRule
If an algebraic integral \(f(y,x)=0\) satisfies the equation
\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=a.\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\]
we always have
\[\int\frac{A+Bx^2}{1-\frac{x^2}{n^2}}\cdot\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\int\frac{A'+B'y^2}{1-\frac{y^2}{m^2}}\cdot\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}+k\log p,\]
where \(A\), \(B\), \(n\) are given quantities, \(A'\), \(B'\), \(m\), \(k\) are constant quantities that are functions of the former, and \(p\) is a certain algebraic function of \(y\) and \(x\). It is very remarkable that the parameters \(m\) and \(n\) are related to one another by the same equation as \(y\) and \(x\), namely \(f(m,n)=0\). If \(n\) is infinite, the left-hand side becomes a function of the second kind only, and in this case we can prove that
\[\int(A+Bx^2)\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\int(A'+B'y^2)\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}+v,\tag{\(a\)}\]
where \(v\) is an algebraic function of the variables \(x\) and \(y\).

As for formula (\(a\)), it is easy to prove. We need only differentiate the equation
\[a\int\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=\int\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}\]
with respect to the modulus \(c\). I will leave a fuller development of the theorem above for another memoir.

\PaperStart{I-24}{2}{I, XXIV. Note on some elliptic formulas}{1}
\NFolio{I}{467}\PaperNo{XXIV.}
\PaperTitle{Note on some elliptic formulas}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 4, Berlin 1829.}
\ShortRule
In the second volume of this journal I gave several formulas for the expansion of the functions \(\varphi\alpha\), \(f\alpha\), \(F\alpha\), in the case where the moduli \(e\) and \(c\) are real. It will be easy to deduce analogous formulas for the case where \(e^2\) is a negative quantity, as we shall see.

For simplicity, let \(c=1\). With this settled, if we put
\[\lambda\alpha=f\left(\frac{\omega}{2}-b\alpha\right),\quad\text{where}\quad b=\frac{1}{\sqrt{1+e^2}},\tag{1}\]
we easily find from the definition of the function \(f\) that we have
\[\alpha=\int_0\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\tag{2}\]
on setting
\[x=\lambda\alpha\quad\text{and}\quad c=\frac{e}{\sqrt{1+e^2}}.\]
So the modulus \(c\) is less than one, and since we have \(b=\sqrt{1-c^2}\), \(b\) is its complement.

We also find
\[\left\{\begin{aligned}\frac{\omega}{2}&=b\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=b\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\\\frac{\varpi}{2}&=b\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-b^2x^2)}}=b\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-b^2\sin^2\theta}}.\end{aligned}\right.\tag{3}\]
\NFolio{I}{468}If we put
\[\lambda'\alpha=\sqrt{1-\lambda^2\alpha},\quad\lambda''\alpha=\sqrt{1-c^2\lambda^2\alpha},\tag{4}\]
we also have
\[\lambda'\alpha=\varphi\left(\frac{\omega}{2}-b\alpha\right),\quad\lambda''\alpha=bF\left(\frac{\omega}{2}-b\alpha\right),\tag{5}\]
and on putting
\[\frac{\omega'}{2}=\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\quad\frac{\varpi'}{2}=\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-b^2\sin^2\theta}},\tag{6}\]
we have by (3)
\[\frac{\omega'}{\varpi'}=\frac{\omega}{\varpi},\quad\omega=b\omega',\quad\varpi=b\varpi'.\tag{7}\]

Now consider first formula (185), p. 176\Fn{P. 346 of this edition.}, which gives the value of \(f\alpha\). To deduce from it the value of the function \(\lambda\alpha\), we need only put \(\frac{\omega}{2}-b\alpha\) in place of \(\alpha\). So let us set \(\alpha=\frac{\omega}{2}-b\theta\), and put for brevity
\[\varrho=e^{-\frac{\theta\pi}{\varpi'}},\quad r=e^{-\frac{\omega'}{\varpi'}\pi}.\tag{8}\]
Then formula (185) immediately gives
\[\lambda\theta=A.\Prod{m}{0}{\infty}\frac{(1-r^{2m+1})^2-(\varrho r^m-\varrho^{-1}r^{m+1})^2}{(1+r^{2m+1})^2+(\varrho r^m-\varrho^{-1}r^{m+1})^2},\]
where
\[A^{\frac{1}{2}}=\frac{(1+r)(1+r^3)\ldots}{(1-r)(1-r^3)\ldots}.\tag{8'}\]
Now we have
\[(1-r^{2m+1})^2-(\varrho r^m-\varrho^{-1}r^{m+1})^2=(1-\varrho^2r^{2m})(1-\varrho^{-2}r^{2m+2})\]
and
\[(1+r^{2m+1})^2+(\varrho r^m-\varrho^{-1}r^{m+1})^2=(1+\varrho^2r^{2m})(1+\varrho^{-2}r^{2m+2}),\]
so expanding the expression for \(\lambda\theta\) gives
\[\lambda\theta=A.\frac{1-\varrho^2}{1+\varrho^2}\cdot\frac{1-\varrho^2r^2}{1+\varrho^2r^2}\cdot\frac{1-\varrho^{-2}r^2}{1+\varrho^{-2}r^2}\cdot\frac{1-\varrho^2r^4}{1+\varrho^2r^4}\cdot\frac{1-\varrho^{-2}r^4}{1+\varrho^{-2}r^4}\cdots.\tag{9}\]
Just as easily, by setting \(\alpha=\frac{\omega}{2}-b\theta\) in formulas (184) and (186), we get \NFolio{I}{469}\[\lambda'\theta=A'.\frac{2\varrho}{1+\varrho^2}\cdot\frac{(1-\varrho^2r)(1-\varrho^{-2}r)(1-\varrho^2r^3)(1-\varrho^{-2}r^3)\ldots}{(1+\varrho^2r^2)(1+\varrho^{-2}r^2)(1+\varrho^2r^4)(1+\varrho^{-2}r^4)\ldots},\tag{10}\]
\[\lambda''\theta=A''.\frac{2\varrho}{1+\varrho^2}\cdot\frac{(1+\varrho^2r)(1+\varrho^{-2}r)(1+\varrho^2r^3)(1+\varrho^{-2}r^3)\ldots}{(1+\varrho^2r^2)(1+\varrho^{-2}r^2)(1+\varrho^2r^4)(1+\varrho^{-2}r^4)\ldots},\tag{11}\]
where \(A'\), \(A''\) are given by the formulas
\[\sqrt{A'}=\frac{(1+r^2)(1+r^4)(1+r^6)\ldots}{(1-r)(1-r^3)(1-r^5)\ldots},\tag{12}\]
\[\sqrt{A''}=\frac{(1+r^2)(1+r^4)(1+r^6)\ldots}{(1+r)(1+r^3)(1+r^5)\ldots}.\tag{13}\]
We can find other, much simpler expressions for \(A\), \(A'\), \(A''\) that give very remarkable formulas.

If in formula (9) we set \(\theta=\frac{\omega'}{2}+\frac{\varpi'}{2}i\), we have
\[\lambda\theta=f\left(\frac{\varpi}{2}i\right)=\frac{\sqrt{1+e^2}}{e}=\frac{1}{c},\quad\text{and}\quad\varrho^2=e^{-\pi i-\frac{\omega'}{\varpi'}\pi}=-r,\]
so on substituting we get
\[\frac{1}{c}=A\left(\frac{1+r}{1-r}\cdot\frac{1+r^3}{1-r^3}\cdot\frac{1+r^5}{1-r^5}\cdots\right)^2,\]
that is, by formula (8'),
\[\frac{1}{c}=A^2,\]
which gives
\[A=\frac{1}{\sqrt{c}}.\]

Setting \(\theta=\frac{\omega'}{2}+\frac{\varpi'}{2}i\) in the expression for \(\lambda'\theta\), we have
\[\lambda'\theta=-\varphi\left(\frac{\varpi i}{2}\right)=-\frac{i}{e}=-i\frac{\sqrt{1-c^2}}{c},\quad\text{and}\quad\varrho^2=-r,\]
so
\[i.\frac{b}{c}=4A'i\sqrt{r}\left(\frac{1+r^2}{1-r}\cdot\frac{1+r^4}{1-r^3}\cdots\right)^2,\]
from which we get, by equation (12),
\[A'=\frac{1}{2\sqrt[4]{r}}\cdot\sqrt{\frac{b}{c}}.\]
\NFolio{I}{470}Finally, if in formula (11) we set \(\theta=\frac{\omega'}{2}\), we find
\[\lambda''\theta=\sqrt{1-c^2}=b,\quad\varrho^2=r,\]
so
\[b=4A''\sqrt{r}\left(\frac{1+r^2}{1+r}\cdot\frac{1+r^4}{1+r^3}\cdots\right)^2=4A''\sqrt{r}.A'',\]
and hence
\[A''=\frac{\sqrt{b}}{2\sqrt[4]{r}}.\]
Comparing these values of \(A\), \(A'\), \(A''\) with those given above, we deduce the following formulas:
\[\sqrt[4]{c}=\frac{1-r}{1+r}\cdot\frac{1-r^3}{1+r^3}\cdot\frac{1-r^5}{1+r^5}\cdots,\tag{14}\]
\[\sqrt[4]{\frac{b}{c}}=\sqrt{2}.\sqrt[8]{r}.\frac{1+r^2}{1-r}\cdot\frac{1+r^4}{1-r^3}\cdot\frac{1+r^6}{1-r^5}\cdots,\tag{15}\]
\[\sqrt[4]{b}=\sqrt{2}.\sqrt[8]{r}.\frac{1+r^2}{1+r}\cdot\frac{1+r^4}{1+r^3}\cdot\frac{1+r^6}{1+r^5}\cdots,\tag{16}\]
one of which follows from the other two.

If in the expression for \(\lambda\theta\) we set \(\theta=0\) after dividing both sides by
\[1-\varrho^2=2\frac{\theta\pi}{\varpi'}+\cdots,\]
and note that \(\frac{\lambda\theta}{\theta}=1\) at \(\theta=0\), we get
\[\sqrt[4]{c}.\sqrt{\frac{\varpi'}{\pi}}=\frac{(1-r^2)(1-r^4)(1-r^6)\ldots}{(1+r^2)(1+r^4)(1+r^6)\ldots}.\tag{17}\]
From this, by substituting the value of \(\sqrt[4]{c}\), we get
\[\begin{aligned}\sqrt{\frac{\varpi'}{\pi}}&=\frac{(1+r)(1-r^2)(1+r^3)(1-r^4)\ldots}{(1-r)(1+r^2)(1-r^3)(1+r^4)\ldots}\\&=(1+r)^2(1+r^3)^2(1+r^5)^2\ldots\times(1-r^2)(1-r^4)(1-r^6)\ldots\\&=[(1+r)(1+r^3)(1+r^5)\ldots]^2.(1+r)(1+r^2)(1+r^3)\ldots\\&\quad\times(1-r)(1-r^2)(1-r^3)\ldots.\end{aligned}\tag{18}\]
With formulas (16, 14, 18) it is easy to find expressions for the infinite products \NFolio{I}{471}\[(1+r)(1+r^2)(1+r^3)\ldots,\quad(1-r)(1-r^2)(1-r^3)\ldots.\]

Indeed, if for brevity we put
\[\left\{\begin{aligned}P&=(1+r)(1+r^3)(1+r^5)\ldots,\\P'&=(1+r^2)(1+r^4)(1+r^6)\ldots\end{aligned}\right.\tag{19}\]
and take account of the formula
\[\frac{1}{(1-r)(1-r^3)(1-r^5)\ldots}=(1+r)(1+r^2)(1+r^3)\ldots=P.P',\]
formulas (14, 16) give immediately
\[\sqrt[4]{c}=\frac{1}{P^2.P'},\quad\sqrt[4]{b}=\sqrt{2}.\sqrt[8]{r}.\frac{P'}{P},\]
from which we get
\[P=\sqrt[6]{2}.\sqrt[24]{\frac{r}{b^2c^2}},\quad P'=\frac{\sqrt[6]{b}.\sqrt[24]{r}}{\sqrt[3]{2}.\sqrt[12]{c}}\cdot\frac{1}{\sqrt[8]{r}}.\tag{20}\]
So we know the products \(P\) and \(P'\). Multiplying them together gives
\[(1+r)(1+r^2)(1+r^3)(1+r^4)\cdots=\frac{\sqrt[12]{b}}{\sqrt[6]{2c}.\sqrt[24]{r}}.\tag{21}\]
Likewise, by substituting the values of \(P\), \(P'\) in formula (18), we have
\[\sqrt{\frac{\varpi'}{\pi}}=P^3.P'.(1-r)(1-r^2)(1-r^3)\ldots,\]
and from this we get
\[(1-r)(1-r^2)(1-r^3)\ldots=\frac{\sqrt[12]{b}.\sqrt[3]{c}}{\sqrt[6]{2}.\sqrt[24]{r}}\cdot\sqrt{\frac{\varpi'}{\pi}},\tag{22}\]
a formula due to Mr. Jacobi (vol. III, p. 193, where this mathematician gives several other very remarkable and very elegant ones).

We can easily derive a great many other formulas from those proved above. Here are some of the most remarkable.

If for brevity we put
\[q=e^{-\frac{\varpi'}{\omega'}\pi},\tag{23}\]
we have \NFolio{I}{472}\[\lambda\left(\frac{\omega'}{\pi}x\right)=\frac{2}{\sqrt{c}}\cdot\sqrt[4]{q}.\sin x.\frac{1-2q^2\cos2x+q^4}{1-2q\cos2x+q^2}\cdot\frac{1-2q^4\cos2x+q^8}{1-2q^3\cos2x+q^6}\cdots,\tag{24}\]
\[\lambda'\left(\frac{\omega'}{\pi}x\right)=2\sqrt{\frac{b}{c}}\cdot\sqrt[4]{q}.\cos x.\frac{1+2q^2\cos2x+q^4}{1-2q\cos2x+q^2}\cdot\frac{1+2q^4\cos2x+q^8}{1-2q^3\cos2x+q^6}\cdots,\tag{25}\]
\[\lambda''\left(\frac{\omega'}{\pi}x\right)=\sqrt{b}.\frac{1+2q\cos2x+q^2}{1-2q\cos2x+q^2}\cdot\frac{1+2q^3\cos2x+q^6}{1-2q^3\cos2x+q^6}\cdots.\tag{26}\]
These formulas were deduced from formulas (11, 10, 9), in that order, by changing \(c\) to \(b\) and then setting
\[\theta=\frac{\varpi'}{2}+\frac{\omega'}{2}\sqrt{-1}+\frac{\omega'}{\pi}x\sqrt{-1}.\]

Comparing these values with those that Mr. Jacobi gave for the same functions in the passage cited, we arrive at some remarkable results. Thus if we set \(k=c\) in Mr. Jacobi's formula (3), we have
\[\left\{\begin{aligned}&\frac{1+2q\cos2x+2q^4\cos4x+2q^9\cos6x+\cdots}{1-2q\cos2x+2q^4\cos4x-2q^9\cos6x+\cdots}\\&=\frac{(1+2q\cos2x+q^2)(1+2q^3\cos2x+q^6)(1+2q^5\cos2x+q^{10})\ldots}{(1-2q\cos2x+q^2)(1-2q^3\cos2x+q^6)(1-2q^5\cos2x+q^{10})\ldots},\end{aligned}\right.\tag{27}\]
a formula that must hold for any real values of \(x\) and \(q\), assuming that \(q\) is less than one.

Taking the logarithms of the values of \(\lambda\left(\frac{\omega'}{\pi}x\right)\), etc., we find after a few easy simplifications:
\[\begin{aligned}\log\lambda\left(\frac{\omega'}{\pi}x\right)&=\log2-\frac{1}{2}\log c-\frac{1}{4}\frac{\varpi'}{\omega'}\pi+\log\sin x\\&\quad+2\left(\cos2x.\frac{q}{1+q}+\frac{1}{2}\cos4x.\frac{q^2}{1+q^2}+\frac{1}{3}\cos6x.\frac{q^3}{1+q^3}+\cdots\right),\end{aligned}\tag{28}\]
\[\begin{aligned}\log\lambda'\left(\frac{\omega'}{\pi}x\right)&=\log2+\frac{1}{2}\log b-\frac{1}{2}\log c-\frac{1}{4}\frac{\varpi'}{\omega'}\pi+\log\cos x\\&\quad+2\left(\cos2x.\frac{q}{1-q}+\frac{1}{2}\cos4x.\frac{q^2}{1+q^2}+\frac{1}{3}\cos6x.\frac{q^3}{1-q^3}+\cdots\right),\end{aligned}\tag{29}\]
\[\log\lambda''\left(\frac{\omega'}{\pi}x\right)=\frac{1}{2}\log b+4\left(\cos2x.\frac{q}{1-q^2}+\frac{1}{3}\cos6x.\frac{q^3}{1-q^6}+\cdots\right).\tag{30}\]
Setting \(x=0\), we find
\[\log\left(\frac{1}{b}\right)=8.\left(\frac{q}{1-q^2}+\frac{1}{3}\cdot\frac{q^3}{1-q^6}+\frac{1}{5}\cdot\frac{q^5}{1-q^{10}}+\cdots\right),\tag{31}\]
\NFolio{I}{473}\[\begin{aligned}\log\left(\frac{1}{c}\right)&=\frac{1}{2}\cdot\frac{\varpi'}{\omega'}\pi-2\log2+4\left(\frac{q}{1+q}-\frac{1}{2}\cdot\frac{q^2}{1+q^2}+\frac{1}{3}\cdot\frac{q^3}{1+q^3}-\cdots\right)\\&=8.\left(\frac{r}{1-r^2}+\frac{1}{3}\cdot\frac{r^3}{1-r^6}+\frac{1}{5}\cdot\frac{r^5}{1-r^{10}}+\cdots\right).\end{aligned}\tag{32}\]
If we set \(\alpha=1-\frac{2x}{\pi}\) in formulas (206) and (207), vol. II, \Go{en-f-II-180}{p. 180}\Fn{P. 350 of this edition.}, we find the following expressions:
\[\lambda\left(\frac{\omega'}{\pi}x\right)=\frac{4\pi}{c\omega'}\cdot\sqrt{q}.\left(\sin x.\frac{1}{1-q}+\sin3x.\frac{q}{1-q^3}+\sin5x.\frac{q^2}{1-q^5}+\cdots\right),\tag{33}\]
\[\lambda'\left(\frac{\omega'}{\pi}x\right)=\frac{4\pi}{c\omega'}\cdot\sqrt{q}.\left(\cos x.\frac{1}{1+q}+\cos3x.\frac{q}{1+q^3}+\cos5x.\frac{q^2}{1+q^5}+\cdots\right).\tag{34}\]
These formulas are perhaps the simplest that can be found for expressing elliptic functions in terms of known quantities.

Here are two more formulas that we deduce from equations (204) and (205), vol. II, \Go{en-f-II-179}{p. 179}\Fn{P. 350 of this edition.}, by setting \(\alpha=\frac{\omega}{2}-\omega x\) in them:
\[\lambda'(\omega'x)=\frac{2\pi}{c\varpi'}\cdot\left(\frac{r^x-r^{1-x}}{1+r}-\frac{r^{3x}-r^{3-3x}}{1+r^3}+\frac{r^{5x}-r^{5-5x}}{1+r^5}-\cdots\right),\tag{35}\]
\[\lambda''(\omega'x)=\frac{2\pi}{\varpi'}\cdot\left(\frac{r^x+r^{1-x}}{1-r}-\frac{r^{3x}+r^{3-3x}}{1-r^3}+\frac{r^{5x}+r^{5-5x}}{1-r^5}-\cdots\right),\tag{36}\]
where \(r\) denotes the same thing as before.

Note that the quantities \(r\) and \(q\) are related by the equation
\[\log r.\log q=\pi^2.\tag{37}\]

Using the expressions given above for the moduli \(c\) and \(b\), we can find a general relation between the moduli of two elliptic functions that are reducible to one another. In fact we can prove, as I did in one of the latest issues of “Astronomische Nachrichten”\Fn{Memoir XX of this edition.}, that if two \emph{real} elliptic functions
\[F(c,\theta)=\int_0\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}},\quad F(c',\theta')=\int_0\frac{d\theta'}{\sqrt{1-c'^2\sin^2\theta'}},\tag{38}\]
\NFolio{I}{474}whose moduli \(c\) and \(c'\) are less than one, are reducible to one another by means of an algebraic relation between \(\sin\theta\) and \(\sin\theta'\), we can find two integers \(m\) and \(n\) such that the equation
\[\begin{aligned}&n.\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-c^2\sin^2\theta}}\cdot\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-b'^2\sin^2\theta}}\\&\quad=m.\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-b^2\sin^2\theta}}\cdot\int_0^{\frac{\pi}{2}}\frac{d\theta}{\sqrt{1-c'^2\sin^2\theta}}\end{aligned}\tag{39}\]
is satisfied; \(b'\) is the complement of \(c'\), namely \(b'=\sqrt{1-c'^2}\).

If this condition is satisfied, we can always determine \(\sin\theta'\) \emph{algebraically} in terms of \(\sin\theta\) so that
\[F(c',\theta')=a.F(c,\theta),\tag{40}\]
where \(a\) is a constant coefficient.

With this settled, denote by \(\omega''\), \(\varpi''\), \(r'\), \(q'\) the values of \(\omega'\), \(\varpi'\), \(r\), \(q\) corresponding to the modulus \(c'\). By formula (14) we have
\[\sqrt[4]{c'}=\frac{(1-r')(1-r'^3)(1-r'^5)\ldots}{(1+r')(1+r'^3)(1+r'^5)\ldots},\]
where \(r'\) is equal to \(e^{-\frac{\omega''}{\varpi''}\pi}\). But equation (39) gives
\[\frac{\omega''}{\varpi''}=\frac{n}{m}\cdot\frac{\omega'}{\varpi'},\]
so
\[r'=e^{-\frac{n}{m}\cdot\frac{\omega'}{\varpi'}\pi},\]
that is,
\[r'=r^{\frac{n}{m}}.\]
So we have this theorem:

Given a real elliptic function, if its modulus \(c\) is given by the formula
\[\sqrt[4]{c}=\frac{(1-r)(1-r^3)(1-r^5)\ldots}{(1+r)(1+r^3)(1+r^5)\ldots},\tag{41}\]
we get the modulus of every other real elliptic function reducible to the first by putting in place of \(r\) the power \(r^{\frac{n}{m}}\), where \(n\) and \(m\) are any two positive integers; in other words, if we denote the modulus of the new function by \(c'\), we have \NFolio{I}{475}\[\sqrt[4]{c'}=\frac{\left(1-r^{\frac{n}{m}}\right)\left(1-r^{3\frac{n}{m}}\right)\left(1-r^{5\frac{n}{m}}\right)\ldots}{\left(1+r^{\frac{n}{m}}\right)\left(1+r^{3\frac{n}{m}}\right)\left(1+r^{5\frac{n}{m}}\right)\ldots}.\tag{42}\]
If we put
\[\sqrt[4]{c}=\sqrt{2}.\sqrt[8]{q}.\frac{1+q^2}{1+q}\cdot\frac{1+q^4}{1+q^3}\cdot\frac{1+q^6}{1+q^5}\cdots,\tag{43}\]
we also have the following formula:
\[\sqrt[4]{c'}=\sqrt{2}.\left(\sqrt[8]{q}\right)^{\frac{m}{n}}.\frac{1+q^{2\frac{m}{n}}}{1+q^{\frac{m}{n}}}\cdot\frac{1+q^{4\frac{m}{n}}}{1+q^{3\frac{m}{n}}}\cdot\frac{1+q^{6\frac{m}{n}}}{1+q^{5\frac{m}{n}}}\cdots.\tag{44}\]

In the particular case where the modulus \(c\) is \(\sqrt{\frac{1}{2}}\), we have \(\varpi'=\omega'\), so
\[r=e^{-\pi}=q.\]
From this it follows that the modulus \(c\) of any real elliptic function reducible to the function \(\int_0\frac{d\theta}{\sqrt{1-\frac{1}{2}.\sin^2\theta}}\) is given by the formula
\[\begin{aligned}\sqrt[4]{c}&=\frac{1-e^{-\mu\pi}}{1+e^{-\mu\pi}}\cdot\frac{1-e^{-3\mu\pi}}{1+e^{-3\mu\pi}}\cdot\frac{1-e^{-5\mu\pi}}{1+e^{-5\mu\pi}}\cdots\\&=\sqrt{2}.e^{-\frac{\pi}{8\mu}}\frac{1+e^{-\frac{2\pi}{\mu}}}{1+e^{-\frac{\pi}{\mu}}}\cdot\frac{1+e^{-\frac{4\pi}{\mu}}}{1+e^{-\frac{3\pi}{\mu}}}\cdot\frac{1+e^{-\frac{6\pi}{\mu}}}{1+e^{-\frac{5\pi}{\mu}}}\cdots,\end{aligned}\tag{45}\]
where \(\mu\) is any rational number.

Moreover, in this case \(c\) can always be expressed in finite terms by means of radicals.

If we suppose that \(b'=c\), we have \(c'=b\), \(\omega''=\varpi'\), \(\varpi''=\omega'\); but
\[\frac{\omega''}{\varpi''}=\frac{n}{m}\cdot\frac{\omega'}{\varpi'}=\frac{\varpi'}{\omega'},\]
so
\[\frac{\omega'}{\varpi'}=\sqrt{\frac{m}{n}}=\sqrt{\mu}.\]

From this we conclude:

If two real elliptic functions whose moduli are each the complement of the other are reducible to one another, the modulus is given by the formula
\[\sqrt[4]{c}=\frac{1-e^{-\pi\sqrt{\mu}}}{1+e^{-\pi\sqrt{\mu}}}\cdot\frac{1-e^{-3\pi\sqrt{\mu}}}{1+e^{-3\pi\sqrt{\mu}}}\cdot\frac{1-e^{-5\pi\sqrt{\mu}}}{1+e^{-5\pi\sqrt{\mu}}}\cdots,\tag{46}\]
\NFolio{I}{476}and its complement \(b\) by the following:
\[\sqrt[4]{b}=\frac{1-e^{-\frac{\pi}{\sqrt{\mu}}}}{1+e^{-\frac{\pi}{\sqrt{\mu}}}}\cdot\frac{1-e^{-\frac{3\pi}{\sqrt{\mu}}}}{1+e^{-\frac{3\pi}{\sqrt{\mu}}}}\cdot\frac{1-e^{-\frac{5\pi}{\sqrt{\mu}}}}{1+e^{-\frac{5\pi}{\sqrt{\mu}}}}\cdots,\tag{47}\]
where \(\mu\) is any rational number.

We add that at the same time we have
\[F(b,\theta')=k\sqrt{\mu}.F(c,\theta),\tag{48}\]
where \(k\) is another rational number. This immediately gives the following theorem:

If the differential equation
\[\frac{dy}{\sqrt{A-By^2+Cy^4}}=a.\frac{dx}{\sqrt{A+Bx^2+Cx^4}}\tag{49}\]
is algebraically integrable, the coefficient \(a\) must be equal \emph{to the square root of a positive rational number}, assuming that the quantities \(A\), \(B\), \(C\), \(a\) are real; and if \(a\) is of this form, we can find infinitely many suitable values for \(A\), \(B\), \(C\).

We will end these remarks by proving a curious formula that we deduce from the first of equations (20), namely from the formula
\[(1+r)(1+r^3)(1+r^5)\cdots=\sqrt[6]{2}.\frac{\sqrt[24]{r}}{\sqrt[12]{bc}}.\]
If in it we change \(c\) to \(b\), \(b\) changes to \(c\) and \(r\) to \(q\), so
\[(1+q)(1+q^3)(1+q^5)\cdots=\sqrt[6]{2}.\frac{\sqrt[24]{q}}{\sqrt[12]{bc}}.\]
Comparing these formulas, we see that the equation
\[\frac{1}{\sqrt[24]{r}}\cdot(1+r)(1+r^3)(1+r^5)\cdots=\frac{1}{\sqrt[24]{q}}(1+q)(1+q^3)(1+q^5)\ldots\tag{50}\]
holds whenever the quantities \(r\) and \(q\) are less than one and are related by the equation
\[\log r.\log q=\pi^2.\]

\NFolio{I}{477}There are a great many similar relations between \(q\) and \(r\), for instance the following:
\[\sqrt[4]{\log\frac{1}{r}}\cdot(\frac{1}{2}+r+r^4+r^9+\ldots)=\sqrt[4]{\log\frac{1}{q}}\cdot(\frac{1}{2}+q+q^4+q^9+\ldots),\]
which is due to Mr. Cauchy (Exercices de mathématiques). We can deduce it from the formula
\[\sqrt{\frac{\omega'}{\pi}}=1+2q+2q^4+2q^9+\cdots,\]
given by Mr. Jacobi, by changing \(c\) to \(b\) in it.

\PaperStart{I-25}{2}{I, XXV. A class of algebraically solvable equations}{1}
\NFolio{I}{478}\PaperNo{XXV.}
\PaperTitle{Memoir on a particular class of algebraically solvable equations}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 4, Berlin 1829.}
\ShortRule
Although the algebraic solution of equations is not possible in general, there are nevertheless particular equations of every degree that admit such a solution. The equations of the form \(x^n-1=0\) are examples. The solution of these equations rests on certain relations among the roots. I have tried to generalize this method by supposing that two roots of a given equation are so related that one can be expressed rationally in terms of the other, and I have arrived at this result: such an equation can always be solved with the help of a certain number of equations \emph{of lower degree}. There are even cases where we can solve the given equation itself \emph{algebraically}. This happens, for example, whenever the given equation is irreducible and its degree is a prime number. The same holds if all the roots of an equation can be expressed by
\[x, \theta x, \theta^2x, \theta^3x, \ldots \theta^{n-1}x, \quad\text{where}\quad \theta^nx=x,\]
with \(\theta x\) a rational function of \(x\), and \(\theta^2x\), \(\theta^3x, \ldots\) functions of the same form as \(\theta x\), taken twice, three times, and so on.

The equation \(\frac{x^n-1}{x-1}=0\), where \(n\) is a prime number, is of this kind. For if we denote by \(\alpha\) a primitive root for the modulus \(n\), we can, as we know, express the \(n-1\) roots by \NFolio{I}{479}\[x, x^\alpha, x^{\alpha^2}, x^{\alpha^3}, \ldots x^{\alpha^{n-2}}, \quad\text{where}\quad x^{\alpha^{n-1}}=x,\]
that is, on setting \(x^\alpha=\theta x\), by
\[x, \theta x, \theta^2x, \theta^3x, \ldots \theta^{n-2}x, \quad\text{where}\quad \theta^{n-1}x=x.\]

The same property belongs to a certain class of equations that I arrived at through the theory of elliptic functions.

In general I have proved the following theorem:

“If the roots of an equation of any degree are so related that \emph{all} these roots can be expressed rationally in terms of one of them, which we will denote by \(x\); if, moreover, on denoting any two other roots by \(\theta x\), \(\theta_1x\), we have
\[\theta\theta_1x=\theta_1\theta x,\]
the equation in question is always algebraically solvable. Likewise, if we suppose the equation irreducible and its degree expressed by
\[\alpha_1^{\nu_1}.\alpha_2^{\nu_2}\ldots\alpha_\omega^{\nu_\omega},\]
where \(\alpha_1, \alpha_2, \ldots \alpha_\omega\) are different prime numbers, we can reduce the solution of this equation to that of \(\nu_1\) equations of degree \(\alpha_1\), \(\nu_2\) equations of degree \(\alpha_2\), \(\nu_3\) equations of degree \(\alpha_3\), and so on.”

After setting out this theory in general, I will apply it to circular and elliptic functions.

\Head{\SecMark{I-25-s11}{§ 1.}§ 1.}
We will first consider the case where we suppose two roots of an irreducible equation\Fn{An equation \(\varphi x=0\) whose coefficients are rational functions of a certain number of known quantities \(a,\penalty300 b,\penalty300 c,\penalty300 \ldots\) is called \emph{irreducible} when none of its roots can be expressed by an equation of lower degree whose coefficients are likewise rational functions of \(a, b, c\ldots\).} to be so related that one can be expressed rationally in terms of the other.

Let
\[\varphi x=0\tag{1}\]
be an equation of degree \(\mu\), and let \(x'\) and \(x_1\) be the two roots related by the equation \NFolio{I}{480}\[x'=\theta x_1,\tag{2}\]
where \(\theta x\) denotes a rational function of \(x\) and of known quantities. Since \(x'\) is a root of the equation, we have \(\varphi(x')=0\), and by equation (2),
\[\varphi(\theta x_1)=0.\tag{3}\]

Now I say that this equation still holds if we put any other root of the given equation in place of \(x_1\). Indeed, we have the following theorem\Fn{This theorem is easily proved as follows. Whatever the rational function \(fx\) may be, we can always set \(fx=\frac{M}{N}\), where \(M\) and \(N\) are integral functions of \(x\) with no common factor. But an integral function of \(x\) can always be put in the form \(P+Q.\varphi x\), where \(P\) and \(Q\) are integral functions such that the degree of \(P\) is less than that of the function \(\varphi x\). So on setting \(M=P+Q.\varphi x\), we have \(fx=\frac{P+Q.\varphi x}{N}\). With this settled, let \(x_1\) be the root of \(\varphi x=0\) that also satisfies \(fx=0\); \(x_1\) is also a root of the equation \(P=0\). Now unless \(P\) is zero for every value of \(x\), this equation gives \(x_1\) as a root of an equation of lower degree than \(\varphi x=0\), contrary to the hypothesis. So \(P=0\) and consequently \(fx=\varphi x\frac{Q}{N}\), from which we see that \(fx\) is zero whenever \(\varphi x\) is. q.e.d.}.

\emph{Theorem} I. “If one of the roots of an irreducible equation \(\varphi x=0\) satisfies another equation \(fx=0\), where \(fx\) denotes a rational function of \(x\) and of the known quantities supposed to occur in \(\varphi x\), this last equation is also satisfied if we put in place of \(x\) any root of the equation \(\varphi x=0\).”

Now the left-hand side of equation (3) is a rational function of \(x\), so we have
\[\varphi(\theta x)=0, \quad\text{if}\quad \varphi x=0,\tag{4}\]
that is, if \(x\) is a root of the equation \(\varphi x=0\), the quantity \(\theta x\) is one too.

Now by what we have just seen, \(\theta x_1\) is a root of the equation \(\varphi x=0\), so \(\theta\theta x_1\) is one too; \(\theta\theta\theta x_1\), and so on, are also roots if we repeat the operation denoted by \(\theta\) any number of times.

\NFolio{I}{481}For short, let us write
\[\theta\theta x_1=\theta^2x_1; \quad \theta\theta^2x_1=\theta^3x_1; \quad \theta\theta^3x_1=\theta^4x_1 \text{ etc.};\]
we then have a series of quantities,
\[x_1, \theta x_1, \theta^2x_1, \theta^3x_1, \theta^4x_1, \ldots,\tag{5}\]
all of which are roots of the equation \(\varphi x=0\). The series (5) has infinitely many terms, but the equation \(\varphi x=0\) has only a finite number of different roots, so several quantities in the series (5) must be equal to one another.

Let us therefore suppose that
\[\theta^mx_1=\theta^{m+n}x_1,\]
or
\[\theta^n(\theta^mx_1)-\theta^mx_1=0,\tag{6}\]
noting that \(\theta^{m+n}x_1=\theta^n\theta^mx_1\).

The left-hand side of equation (6) is a rational function of \(\theta^mx_1\). Now this quantity is a root of the equation \(\varphi x=0\), so by the theorem stated above we can put \(x_1\) in place of \(\theta^mx_1\). This gives
\[\theta^nx_1=x_1,\tag{7}\]
where we can suppose that \(n\) has the smallest possible value, so that all the quantities
\[x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1\tag{8}\]
are different from one another.

Equation (7) gives
\[\theta^k\theta^nx_1=\theta^kx_1, \quad\text{or}\quad \theta^{n+k}x_1=\theta^kx_1.\]

This formula shows that from the term \(\theta^{n-1}x_1\) onward the terms of the sequence (8) recur in the same order. So the \(n\) quantities (8) are the only ones in the series (5) that are different from one another.

With this settled, if \(\mu>n\), let \(x_2\) be another root of the given equation, not contained in the sequence (8). It follows from Theorem I that all the quantities
\[x_2, \theta x_2, \theta^2x_2, \ldots \theta^{n-1}x_2, \ldots\tag{9}\]
are also roots of the given equation. Now I say that this \NFolio{I}{482}sequence contains only \(n\) quantities distinct from one another and from the quantities (8). Indeed, since \(\theta^nx_1-x_1=0\), we have by Theorem I \(\theta^nx_2=x_2\), and consequently
\[\theta^{n+k}x_2=\theta^kx_2.\]
So the only quantities in the series (9) that \emph{can} be different from one another are the first \(n\):
\[x_2, \theta x_2, \theta^2x_2, \ldots \theta^{n-1}x_2.\tag{10}\]
Now these are necessarily different from one another and from the quantities (8). For if we had
\[\theta^mx_2=\theta^\nu x_2,\]
where \(m\) and \(\nu\) are less than \(n\), it would follow that \(\theta^mx_1=\theta^\nu x_1\), which is impossible, since the quantities (8) are all different from one another. If, on the other hand, we had
\[\theta^mx_2=\theta^\nu x_1,\]
it would follow that
\[\theta^{n-m}\theta^\nu x_1=\theta^{n-m}\theta^mx_2=\theta^{n-m+m}x_2=\theta^nx_2=x_2,\]
so
\[x_2=\theta^{n-m+\nu}x_1.\]
That is, the root \(x_2\) would be contained in the series (8), contrary to the hypothesis.

There are \(2n\) roots in (8) and (10), so \(\mu\) is either equal to \(2n\) or greater than that number.

In the latter case, let \(x_3\) be a root different from the roots (8) and (10). We have a new series of roots
\[x_3, \theta x_3, \theta^2x_3, \ldots \theta^{n-1}x_3, \ldots,\]
and we prove in precisely the same way that the first \(n\) of these roots are different from one another and from the roots (8) and (10).

If we continue this procedure until all the roots of the equation \(\varphi x=0\) have been exhausted, we see that the \(\mu\) roots of this equation fall into several groups of \(n\) terms. So \(\mu\) is divisible by \(n\), and if we call the number of groups \(m\), we have
\[\mu=m.n.\tag{11}\]

The roots themselves are \NFolio{I}{483}\[\left\{\begin{aligned} &x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1, \\ &x_2, \theta x_2, \theta^2x_2, \ldots \theta^{n-1}x_2, \\ &x_3, \theta x_3, \theta^2x_3, \ldots \theta^{n-1}x_3, \\ &\Dots \\ &x_m, \theta x_m, \theta^2x_m, \ldots \theta^{n-1}x_m. \end{aligned}\right.\tag{12}\]
If \(m=1\), we have \(n=\mu\), and the \(\mu\) roots of the equation \(\varphi x=0\) are expressed by
\[x_1, \theta x_1, \theta^2x_1, \ldots \theta^{\mu-1}x_1.\tag{13}\]
In this case the equation \(\varphi x=0\) is algebraically solvable, as we will see in what follows. But the same does not always hold when \(m\) is greater than one. We can only reduce the solution of the equation \(\varphi x=0\) to that of an equation of the \(n\)th degree whose coefficients depend on an equation of the \(m\)th degree. This is what we will prove in the next section.

\Head{\SecMark{I-25-s28}{§ 2.}§ 2.}
Let us consider any one of the groups (12), say the first, and set
\[\left\{\begin{aligned} &(x-x_1)(x-\theta x_1)(x-\theta^2x_1)\ldots(x-\theta^{n-1}x_1) \\ &\quad =x^n+A_1'x^{n-1}+A_1''x^{n-2}+\cdots+A_1^{(n-1)}x+A_1^{(n)}=0. \end{aligned}\right.\tag{14}\]
The roots of this equation are
\[x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1,\]
and the coefficients \(A_1', A_1'', \ldots A_1^{(n)}\) are rational and symmetric functions of these quantities. We will see that we can find these coefficients by solving only one equation of degree \(m\).

To show this, let us consider, in general, any rational and symmetric function of \(x_1,\penalty300 \theta x_1,\penalty300 \theta^2x_1,\penalty300 \ldots \theta^{n-1}x_1\), and let
\[y_1=f(x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1)\tag{15}\]
be this function.

On putting \(x_2, x_3, \ldots x_m\) successively in place of \(x_1\), the function \(y_1\) \NFolio{I}{484}takes \(m\) different values, which we will denote by \(y_1,\penalty300 y_2,\penalty300 y_3,\penalty300 \ldots y_m\). With this settled, if we form an equation of degree \(m\),
\[y^m+p_1y^{m-1}+p_2y^{m-2}+\cdots+p_{m-1}y+p_m=0,\tag{16}\]
whose roots are \(y_1,\penalty300 y_2,\penalty300 y_3,\penalty300 \ldots y_m\), I say that the coefficients of this equation can be expressed rationally in terms of the known quantities supposed to occur in the given equation.

Since the quantities \(\theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1\) are rational functions of \(x_1\), so is the function \(y_1\). Let
\[\left\{\begin{gathered} y_1=Fx_1, \\ \text{then we also have} \\ y_2=Fx_2, \quad y_3=Fx_3, \ldots y_m=Fx_m. \end{gathered}\right.\tag{17}\]

If we put \(\theta x_1,\penalty300 \theta^2x_1,\penalty300 \theta^3x_1,\penalty300 \ldots \theta^{n-1}x_1\) successively in place of \(x_1\) in equation (15), and note that \(\theta^nx_1=x_1\), \(\theta^{n+1}x_1=\theta x_1\), \(\theta^{n+2}x_1=\theta^2x_1\) and so on, it is clear that the function \(y_1\) does not change value. So we have
\[y_1=Fx_1=F(\theta x_1)=F(\theta^2x_1)=\cdots=F(\theta^{n-1}x_1).\]
Likewise,
\[\begin{aligned} &y_2=Fx_2=F(\theta x_2)=F(\theta^2x_2)=\cdots=F(\theta^{n-1}x_2), \\ &\Dots \\ &y_m=Fx_m=F(\theta x_m)=F(\theta^2x_m)=\cdots=F(\theta^{n-1}x_m). \end{aligned}\]

Raising each side of these equations to the \(\nu\)th power, we get
\[\left\{\begin{aligned} &y_1^\nu=\frac{1}{n}\cdot[(Fx_1)^\nu+(F\theta x_1)^\nu+\cdots+(F\theta^{n-1}x_1)^\nu], \\ &y_2^\nu=\frac{1}{n}\cdot[(Fx_2)^\nu+(F\theta x_2)^\nu+\cdots+(F\theta^{n-1}x_2)^\nu], \\ &\Dots \\ &y_m^\nu=\frac{1}{n}\cdot[(Fx_m)^\nu+(F\theta x_m)^\nu+\cdots+(F\theta^{n-1}x_m)^\nu]. \end{aligned}\right.\tag{18}\]

Adding these last equations, we have the value of
\[y_1^\nu+y_2^\nu+y_3^\nu+\cdots+y_m^\nu\]
\NFolio{I}{485}expressed as a \emph{rational} and \emph{symmetric} function of all the roots of the equation \(\varphi x=0\), namely:
\[y_1^\nu+y_2^\nu+y_3^\nu+\cdots+y_m^\nu=\frac{1}{n}\sum(Fx)^\nu.\tag{19}\]

The right-hand side of this equation can be expressed rationally in terms of the coefficients of \(\varphi x\) and \(\theta x\), that is, in terms of known quantities. So on setting
\[r_\nu=y_1^\nu+y_2^\nu+y_3^\nu+\cdots+y_m^\nu,\tag{20}\]
we have the value of \(r_\nu\) for any integer value of \(\nu\). Now if we know \(r_1, r_2, \ldots r_m\), we can find the value of any symmetric function of the quantities \(y_1, y_2, \ldots y_m\) by rational operations. We can therefore find all the coefficients of equation (16) in this way, and consequently determine any rational and symmetric function of \(x_1,\penalty300 \theta x_1,\penalty300 \theta^2x_1,\penalty300 \ldots \theta^{n-1}x_1\) with the help of an equation of the \(m\)th degree. This then gives us the coefficients of equation (14), which we can solve to find the value of \(x_1\) and so on.

We see from this that we can reduce the solution of the equation \(\varphi x=0\), which is of degree \(\mu=m.n\), to that of a certain number of equations of degrees \(m\) and \(n\). In fact, as we will see, it is enough to solve only one equation of degree \(m\) and \(m\) equations of degree \(n\).

Let \(\psi x_1\) be any one of the coefficients \(A_1', A_1'', \ldots A_1^{(n)}\); set
\[t_\nu=y_1^\nu.\psi x_1+y_2^\nu.\psi x_2+y_3^\nu.\psi x_3+\cdots+y_m^\nu.\psi x_m.\tag{21}\]
Since \(y_1^\nu\psi x_1\) is a symmetric function of the quantities \(x_1, \theta x_1, \ldots \theta^{n-1}x_1\), we have, on noting that \(\theta^nx_1=x_1\), \(\theta^{n+1}x_1=\theta x_1\) and so on,
\[y_1^\nu\psi x_1=(Fx_1)^\nu.\psi x_1=(F\theta x_1)^\nu.\psi\theta x_1=\cdots=(F\theta^{n-1}x_1)^\nu.\psi\theta^{n-1}x_1,\]
so
\[y_1^\nu\psi x_1=\frac{1}{n}\cdot[(Fx_1)^\nu\psi x_1+(F\theta x_1)^\nu\psi\theta x_1+\cdots+(F\theta^{n-1}x_1)^\nu\psi\theta^{n-1}x_1].\]
We have similar expressions for \(y_2^\nu\psi x_2, y_3^\nu\psi x_3, \ldots y_m^\nu\psi x_m\) if we put \(x_2, x_3, \ldots x_m\) in place of \(x_1\). On substituting these values, we see that \(t_\nu\) becomes a \emph{rational} and \emph{symmetric} function of all the roots of the equation \(\varphi x=0\). Indeed, we have
\[t_\nu=\frac{1}{n}\sum(Fx)^\nu\psi x.\tag{22}\]
\NFolio{I}{486}So we can express \(t_\nu\) rationally in terms of known quantities.

With this settled, if we set \(\nu=0,\penalty300 1,\penalty300 2,\penalty300 3,\penalty300 \ldots m-1\), formula (21) gives
\[\begin{aligned} &\psi x_1+\psi x_2+\cdots+\psi x_m=t_0, \\ &y_1\psi x_1+y_2\psi x_2+\cdots+y_m\psi x_m=t_1, \\ &y_1^2\psi x_1+y_2^2\psi x_2+\cdots+y_m^2\psi x_m=t_2, \\ &\Dots \\ &y_1^{m-1}\psi x_1+y_2^{m-1}\psi x_2+\cdots+y_m^{m-1}\psi x_m=t_{m-1}. \end{aligned}\]
From these equations, which are linear in \(\psi x_1, \psi x_2, \ldots \psi x_m\), we can easily find the values of these quantities as rational functions of \(y_1,\penalty300 y_2,\penalty300 y_3,\penalty300 \ldots y_m\). Indeed, on setting
\[\begin{aligned} &(y-y_2)(y-y_3)\ldots(y-y_m) \\ &\quad =y^{m-1}+R_{m-2}y^{m-2}+R_{m-3}y^{m-3}+\cdots+R_1y+R_0, \end{aligned}\tag{23}\]
we have
\[\psi x_1=\frac{t_0R_0+t_1R_1+t_2R_2+\cdots+t_{m-2}R_{m-2}+t_{m-1}}{R_0+R_1y_1+R_2y_1^2+\cdots+R_{m-2}y_1^{m-2}+y_1^{m-1}}.\tag{24}\]

The quantities \(R_0, R_1, \ldots R_{m-2}\) are rational functions of \(y_2,\penalty300 y_3,\penalty300 y_4,\penalty300 \ldots y_m\), but we can express them in terms of \(y_1\) alone. Indeed, multiplying equation (23) by \(y-y_1\) gives
\[\begin{aligned} (y-y_1)(y-y_2)\ldots(y-y_m)&=y^m+p_1y^{m-1}+p_2y^{m-2}+\cdots+p_{m-1}y+p_m \\ &=y^m+(R_{m-2}-y_1)y^{m-1}+(R_{m-3}-y_1R_{m-2})y^{m-2}+\cdots, \end{aligned}\]
from which, by comparing equal powers of \(y\), we get
\[\left\{\begin{aligned} &R_{m-2}=y_1+p_1, \\ &R_{m-3}=y_1R_{m-2}+p_2=y_1^2+p_1y_1+p_2, \\ &R_{m-4}=y_1R_{m-3}+p_3=y_1^3+p_1y_1^2+p_2y_1+p_3, \\ &\Dots \\ &R_0=y_1^{m-1}+p_1y_1^{m-2}+p_2y_1^{m-3}+\cdots+p_{m-1}. \end{aligned}\right.\tag{25}\]
On substituting these values, the expression for \(\psi x_1\) becomes a rational function of \(y_1\) and known quantities, and we see that we can always find \(\psi x_1\) this way, provided the denominator
\[R_0+R_1y_1+R_2y_1^2+\cdots+R_{m-2}y_1^{m-2}+y_1^{m-1}\]
\NFolio{I}{487}is not zero. Now we can give the function \(y_1\) infinitely many forms for which the denominator cannot be zero. For example, if we set
\[y_1=(\alpha-x_1)(\alpha-\theta x_1)(\alpha-\theta^2x_1)\cdots(\alpha-\theta^{n-1}x_1),\tag{26}\]
where \(\alpha\) is an indeterminate, the denominator in question cannot vanish. For since this denominator is the same as
\[(y_1-y_2)(y_1-y_3)\ldots(y_1-y_m),\]
if it were zero we would have
\[y_1=y_k,\]
that is,
\[(\alpha-x_1)(\alpha-\theta x_1)\ldots(\alpha-\theta^{n-1}x_1)=(\alpha-x_k)(\alpha-\theta x_k)\ldots(\alpha-\theta^{n-1}x_k),\]
which is impossible, since all the roots \(x_1,\penalty300 \theta x_1,\penalty300 \theta^2x_1,\penalty300 \ldots \theta^{n-1}x_1\) are different from the roots \(x_k,\penalty300 \theta x_k,\penalty300 \theta^2x_k,\penalty300 \ldots \theta^{n-1}x_k\).

The coefficients \(A_1', A_1'', \ldots A_1^{(n)}\) can therefore be expressed rationally in terms of one and the same function \(y_1\), which in turn is found from an equation of degree \(m\).

The roots of equation (14) are
\[x_1, \theta x_1, \theta^2x_1\ldots \theta^{n-1}x_1.\]

If we replace \(y_1\) by \(y_2, y_3, \ldots y_m\) in the coefficients \(A_1', A_1''\) and so on, we get \(m-1\) other equations, whose roots, in order, are:
\[\begin{aligned} &x_2, \theta x_2, \ldots \theta^{n-1}x_2, \\ &x_3, \theta x_3, \ldots \theta^{n-1}x_3, \\ &\Dots \\ &x_m, \theta x_m, \ldots \theta^{n-1}x_m. \end{aligned}\]

\emph{Theorem} II. The given equation \(\varphi x=0\) can thus be decomposed into \(m\) equations of degree \(n\), the coefficients of each being rational functions of one and the same root of a single equation of degree \(m\).

This last equation is not algebraically solvable in general when its degree is higher than four, but equation (14) and the other equations like it always are, if we suppose that the coefficients \(A_1', A_1''\) and so on are known, as we will see in the next section.

\NFolio{I}{488}\Head{\SecMark{I-25-s46}{§ 3.}§ 3.}
In the preceding section we considered the case where \(m\) is greater than one. Now we will deal with the case where \(m=1\). In this case we have \(\mu=n\), and the roots of the equation \(\varphi x=0\) are
\[x_1, \theta x_1, \theta^2x_1, \ldots \theta^{\mu-1}x_1.\tag{27}\]
I say that any equation whose roots can be expressed in this way is algebraically solvable.

Let \(\alpha\) be any root of the equation \(\alpha^\mu-1=0\), and set
\[\psi x=(x+\alpha\theta x+\alpha^2\theta^2x+\alpha^3\theta^3x+\cdots+\alpha^{\mu-1}\theta^{\mu-1}x)^\mu.\tag{28}\]
Then \(\psi x\) is a rational function of \(x\). Now this function can be expressed rationally in terms of the coefficients of \(\varphi x\) and \(\theta x\). On putting \(\theta^mx\) in place of \(x\), we have
\[\psi\theta^mx=(\theta^mx+\alpha\theta^{m+1}x+\cdots+\alpha^{\mu-m}\theta^\mu x+\alpha^{\mu-m+1}\theta^{\mu+1}x+\cdots+\alpha^{\mu-1}\theta^{\mu+m-1}x)^\mu.\]
Now we have
\[\theta^\mu x=x, \quad \theta^{\mu+1}x=\theta x, \ldots \theta^{\mu+m-1}x=\theta^{m-1}x,\]
so
\[\begin{aligned} &\psi\theta^mx= \\ &\quad (\alpha^{\mu-m}x+\alpha^{\mu-m+1}\theta x+\cdots+\alpha^{\mu-1}\theta^{m-1}x+\theta^mx+\alpha\theta^{m+1}x+\cdots+\alpha^{\mu-m-1}\theta^{\mu-1}x)^\mu. \end{aligned}\]
Now \(\alpha^\mu=1\), so
\[\begin{aligned} \psi\theta^mx&=[\alpha^{\mu-m}(x+\alpha\theta x+\alpha^2\theta^2x+\cdots+\alpha^{\mu-1}\theta^{\mu-1}x)]^\mu \\ &=\alpha^{\mu(\mu-m)}(x+\alpha\theta x+\cdots+\alpha^{\mu-1}\theta^{\mu-1}x)^\mu. \end{aligned}\]
Thus, since \(\alpha^{\mu(\mu-m)}=1\), we see that
\[\psi\theta^mx=\psi x.\]
If we set \(m=0,\penalty300 1,\penalty300 2,\penalty300 3,\penalty300 \ldots \mu-1\) and then add, we find
\[\psi x=\frac{1}{\mu}(\psi x+\psi\theta x+\psi\theta^2x+\cdots+\psi\theta^{\mu-1}x).\tag{29}\]
So \(\psi x\) is a rational and symmetric function of all the roots of the equation \(\varphi x=0\), and consequently we can express it rationally in terms of known quantities.

\NFolio{I}{489}Set \(\psi x=v\). From equation (28) we get
\[\sqrt[\mu]{v}=x+\alpha\theta x+\alpha^2\theta^2x+\cdots+\alpha^{\mu-1}\theta^{\mu-1}x.\tag{30}\]
With this settled, denote the \(\mu\) roots of the equation
\[\alpha^\mu-1=0\]
by
\[1, \alpha_1, \alpha_2, \alpha_3, \ldots \alpha_{\mu-1},\tag{31}\]
and the corresponding values of \(v\) by
\[v_0, v_1, v_2, v_3, \ldots v_{\mu-1}.\tag{32}\]
On putting \(1,\penalty300 \alpha_1,\penalty300 \alpha_2,\penalty300 \alpha_3,\penalty300 \ldots \alpha_{\mu-1}\) successively in place of \(\alpha\), equation (30) gives
\[\left\{\begin{aligned} \sqrt[\mu]{v_0}&=x+\theta x+\theta^2x+\cdots+\theta^{\mu-1}x, \\ \sqrt[\mu]{v_1}&=x+\alpha_1\theta x+\alpha_1^2\theta^2x+\cdots+\alpha_1^{\mu-1}\theta^{\mu-1}x, \\ \sqrt[\mu]{v_2}&=x+\alpha_2\theta x+\alpha_2^2\theta^2x+\cdots+\alpha_2^{\mu-1}\theta^{\mu-1}x, \\ &\Dots \\ \sqrt[\mu]{v_{\mu-1}}&=x+\alpha_{\mu-1}\theta x+\alpha_{\mu-1}^2\theta^2x+\cdots+\alpha_{\mu-1}^{\mu-1}\theta^{\mu-1}x. \end{aligned}\right.\tag{33}\]
Adding these equations, we have
\[x=\frac{1}{\mu}\left[-A+\sqrt[\mu]{v_1}+\sqrt[\mu]{v_2}+\sqrt[\mu]{v_3}+\cdots+\sqrt[\mu]{v_{\mu-1}}\right],\tag{34}\]
where we have replaced \(\sqrt[\mu]{v_0}\), which is a constant quantity, by \(-A\).

This gives us the root \(x\). In general we find the root \(\theta^mx\) by multiplying the first of equations (33) by \(1\), the second by \(\alpha_1^{-m}\), the third by \(\alpha_2^{-m}\) and so on, and adding. This gives
\[\theta^mx=\frac{1}{\mu}\left[-A+\alpha_1^{-m}.\sqrt[\mu]{v_1}+\alpha_2^{-m}.\sqrt[\mu]{v_2}+\cdots+\alpha_{\mu-1}^{-m}.\sqrt[\mu]{v_{\mu-1}}\right].\tag{35}\]
Giving \(m\) the values \(0,\penalty300 1,\penalty300 2,\penalty300 \ldots \mu-1\), we have the values of all the roots of the equation.

The preceding expression for the roots generally contains \(\mu-1\) different radicals of the form \(\sqrt[\mu]{v}\). It therefore has \(\mu^{\mu-1}\) values, whereas the \NFolio{I}{490}root of the equation \(\varphi x=0\) has only \(\mu\). But we can give the expression for the roots another form that is not subject to this difficulty. Indeed, once the value of \(\sqrt[\mu]{v_1}\) is fixed, the values of the other radicals are fixed too, as we will see.

Whatever the number \(\mu\) may be, prime or not, we can always find a root \(\alpha\) of the equation \(\alpha^\mu-1=0\) such that the roots
\[\alpha_1, \alpha_2, \alpha_3, \ldots \alpha_{\mu-1}\]
can be represented by
\[\alpha, \alpha^2, \alpha^3, \ldots \alpha^{\mu-1}.\tag{36}\]
With this settled, we have
\[\left\{\begin{aligned} \sqrt[\mu]{v_k}&=x+\alpha^k.\theta x+\alpha^{2k}\theta^2x+\cdots+\alpha^{(\mu-1)k}.\theta^{\mu-1}x, \\ \sqrt[\mu]{v_1}&=x+\alpha.\theta x+\alpha^2\theta^2x+\cdots+\alpha^{\mu-1}.\theta^{\mu-1}x, \end{aligned}\right.\tag{37}\]
which gives
\[\left\{\begin{aligned} \sqrt[\mu]{v_k}.(\sqrt[\mu]{v_1})^{\mu-k}&=(x+\alpha^k\theta x+\alpha^{2k}\theta^2x+\cdots+\alpha^{(\mu-1)k}\theta^{\mu-1}x) \\ &\times(x+\alpha\theta x+\alpha^2\theta^2x+\cdots+\alpha^{\mu-1}\theta^{\mu-1}x)^{\mu-k}. \end{aligned}\right.\tag{38}\]
The right-hand side of this equation is a rational function of \(x\) that does not change value if we put any other root \(\theta^mx\) in place of \(x\), as we can easily see by making this substitution and taking account of the equation \(\theta^{\mu+\nu}x=\theta^\nu x\). So, denoting the function in question by \(\psi x\), we have
\[\sqrt[\mu]{v_k}.(\sqrt[\mu]{v_1})^{\mu-k}=\psi x=\psi\theta x=\psi\theta^2x=\cdots=\psi\theta^{\mu-1}x,\]
which gives
\[\sqrt[\mu]{v_k}.(\sqrt[\mu]{v_1})^{\mu-k}=\frac{1}{\mu}(\psi x+\psi\theta x+\psi\theta^2x+\cdots+\psi\theta^{\mu-1}x).\tag{39}\]
The right-hand side of this equation is a rational and symmetric function of the roots, so we can express it in terms of known quantities. Denoting it by \(a_k\), we have
\[\sqrt[\mu]{v_k}(\sqrt[\mu]{v_1})^{\mu-k}=a_k,\tag{40}\]
which gives \NFolio{I}{491}\[\sqrt[\mu]{v_k}=\frac{a_k}{v_1}(\sqrt[\mu]{v_1})^k.\tag{41}\]
With this formula the expression for the root \(x\) becomes
\[x=\frac{1}{\mu}\left(-A+\sqrt[\mu]{v_1}+\frac{a_2}{v_1}(\sqrt[\mu]{v_1})^2+\frac{a_3}{v_1}(\sqrt[\mu]{v_1})^3+\cdots+\frac{a_{\mu-1}}{v_1}(\sqrt[\mu]{v_1})^{\mu-1}\right).\tag{42}\]
This expression for \(x\) has only \(\mu\) different values, which we get by putting in place of \(\sqrt[\mu]{v_1}\) the \(\mu\) values
\[\sqrt[\mu]{v_1}, \alpha\sqrt[\mu]{v_1}, \alpha^2\sqrt[\mu]{v_1}, \ldots \alpha^{\mu-1}\sqrt[\mu]{v_1}.\]

The method we have just followed to solve the equation \(\varphi x=0\) is essentially the same as the one Mr. Gauss used in his “Disquisitiones arithmeticae,” art. 359 and following, to solve a certain class of equations that he arrived at in his investigations of the equation \(x^n-1=0\). These equations have the same property as our equation \(\varphi x=0\), namely that all the roots can be represented by
\[x, \theta x, \theta^2x, \ldots \theta^{\mu-1}x,\]
with \(\theta x\) a rational function.

From what we have just seen we can state the following theorem:

\emph{Theorem} III. If the roots of an algebraic equation can be represented by
\[x, \theta x, \theta^2x, \ldots \theta^{\mu-1}x,\]
where \(\theta^\mu x=x\), and where \(\theta x\) denotes a rational function of \(x\) and of known quantities, then this equation is always algebraically solvable.

From this we get the following corollary:

\emph{Theorem} IV. If two roots of an \emph{irreducible} equation whose degree is a \emph{prime} number are so related that we can express one \emph{rationally} in terms of the other, then this equation is algebraically solvable.

Indeed, this follows immediately from equation (11),
\[\mu=m.n,\]
for we must have \(m=1\) if \(\mu\) is a prime number, and consequently the roots are expressed by \(x,\penalty300 \theta x,\penalty300 \theta^2x,\penalty300 \ldots \theta^{\mu-1}x\).

\NFolio{I}{492}When all the known quantities in \(\varphi x\) and \(\theta x\) are \emph{real}, the roots of the equation \(\varphi x=0\) have a remarkable property that we will now prove.

We see from what precedes that \(a_{\mu-1}\) can be expressed rationally in terms of the coefficients of \(\varphi x\) and \(\theta x\), and in terms of \(\alpha\). So if these coefficients are real, \(a_{\mu-1}\) must have the form
\[a_{\mu-1}=a+b\sqrt{-1},\]
where \(\sqrt{-1}\) occurs only because of the quantity \(\alpha\), which is in general imaginary and can generally have the value
\[\alpha=\cos\frac{2\pi}{\mu}+\sqrt{-1}.\sin\frac{2\pi}{\mu}.\]

So, changing the sign of \(\sqrt{-1}\) in \(\alpha\) and denoting by \(a'_{\mu-1}\) the corresponding value of \(a_{\mu-1}\), we have
\[a'_{\mu-1}=a-b\sqrt{-1}.\]
Now by formula (40) it is evident that \(a'_{\mu-1}=a_{\mu-1}\). So \(b=0\) and
\[a_{\mu-1}=a.\tag{43}\]

Thus \(a_{\mu-1}\) always has a real value. In the same way we prove that
\[v_1=c+d\sqrt{-1} \quad\text{and}\quad v_{\mu-1}=c-d\sqrt{-1},\]
where \(c\) and \(d\) are real.

So
\[\begin{aligned} v_1+v_{\mu-1}&=2c, \\ v_1v_{\mu-1}&=a^\mu. \end{aligned}\]
From this we get
\[v_1=c+\sqrt{-1}.\sqrt{a^\mu-c^2},\tag{44}\]
and consequently \(\sqrt{a^\mu-c^2}=d\), which shows that \(\sqrt{a^\mu-c^2}\) always has a real value.

With this settled, we can set
\[c=(\sqrt{\varrho})^\mu\cos\delta, \quad \sqrt{a^\mu-c^2}=(\sqrt{\varrho})^\mu\sin\delta,\tag{45}\]
where \(\varrho\) is a positive quantity.

From this we get
\[c^2+(\sqrt{a^\mu-c^2})^2=(\sqrt{\varrho})^{2\mu},\]
\NFolio{I}{493}that is,
\[a^\mu=\varrho^\mu.\tag{46}\]
Consequently \(\varrho\) is equal to the numerical value of \(a\). We see, further, that \(a\) is always positive if \(\mu\) is an odd number.

Once we know \(\varrho\) and \(\delta\), we have
\[v_1=(\sqrt{\varrho})^\mu.(\cos\delta+\sqrt{-1}.\sin\delta),\]
and consequently
\[\sqrt[\mu]{v_1}=\sqrt{\varrho}.\left[\cos\left(\frac{\delta+2m\pi}{\mu}\right)+\sqrt{-1}.\sin\left(\frac{\delta+2m\pi}{\mu}\right)\right].\]

If we substitute this value of \(\sqrt[\mu]{v_1}\) in expression (42) for \(x\), it takes the form
\[\begin{aligned} x=\frac{1}{\mu}&\left[-A+\sqrt{\varrho}.\left(\cos\frac{\delta+2m\pi}{\mu}+\sqrt{-1}.\sin\frac{\delta+2m\pi}{\mu}\right)\right. \\ &+(f+g\sqrt{-1})\left(\cos\frac{2(\delta+2m\pi)}{\mu}+\sqrt{-1}.\sin\frac{2(\delta+2m\pi)}{\mu}\right) \\ &+(F+G\sqrt{-1})\sqrt{\varrho}.\left(\cos\frac{3(\delta+2m\pi)}{\mu}+\sqrt{-1}.\sin\frac{3(\delta+2m\pi)}{\mu}\right) \\ &+(f_1+g_1\sqrt{-1})\left(\cos\frac{4(\delta+2m\pi)}{\mu}+\sqrt{-1}.\sin\frac{4(\delta+2m\pi)}{\mu}\right) \\ &\left.+\Dots\vphantom{\frac{1}{\mu}}\right], \end{aligned}\tag{47}\]
where \(\varrho,\penalty300 A,\penalty300 f,\penalty300 g,\penalty300 F,\penalty300 G\) and so on are rational functions of \(\cos\frac{2\pi}{\mu}\), \(\sin\frac{2\pi}{\mu}\) and of the coefficients of \(\varphi x\) and \(\theta x\). We get all the roots by giving \(m\) the values \(0,\penalty300 1,\penalty300 2,\penalty300 3,\penalty300 \ldots \mu-1\).

The preceding expression for \(x\) gives this result:

\emph{Theorem} V. To solve the equation \(\varphi x=0\), we need only:

1) divide the entire circumference of the circle into \(\mu\) equal parts,

2) divide an angle \(\delta\), which we can then construct, into \(\mu\) equal parts,

3) extract the square root of just one quantity \(\varrho\).

This theorem is only an extension of a similar theorem that Mr. Gauss gives without proof in the work cited above, art. 360.

Notice also that the roots of the equation \(\varphi x=0\) are \NFolio{I}{494}either all real or all imaginary. For if a root \(x\) is real, so are the others, as we see from the expressions
\[\theta x, \theta^2x, \ldots \theta^{\mu-1}x,\]
which contain only real quantities. If, on the other hand, \(x\) is imaginary, the other roots are too, for if, for example, \(\theta^mx\) were real, then \(\theta^{\mu-m}(\theta^mx)=\theta^\mu x=x\) would also be real, contrary to the hypothesis. In the first case \(a\) is positive, and in the second it is negative. If \(\mu\) is an odd number, all the roots are real.

The method we have given in this section for solving the equation \(\varphi x=0\) applies in every case, whether the number \(\mu\) is prime or not. But if \(\mu\) is a composite number, there is another method that gives some simplifications, and we will now describe it in a few words.

Let \(\mu=m.n\). The roots
\[x, \theta x, \theta^2x, \ldots \theta^{\mu-1}x\]
can be grouped as follows:
\[\begin{array}{rrrl} x, & \theta^mx, & \theta^{2m}x, & \ldots \theta^{(n-1)m}x, \\ \theta x, & \theta^{m+1}x, & \theta^{2m+1}x, & \ldots \theta^{(n-1)m+1}x, \\ \theta^2x, & \theta^{m+2}x, & \theta^{2m+2}x, & \ldots \theta^{(n-1)m+2}x, \\ \multicolumn{4}{c}{\Dots} \\ \theta^{m-1}x, & \theta^{2m-1}x, & \theta^{3m-1}x, & \ldots \theta^{mn-1}x. \end{array}\]

Putting, for short,
\[\theta^mx=\theta_1x\tag{48}\]
and
\[x=x_1, \quad \theta x=x_2, \quad \theta^2x=x_3, \ldots \theta^{m-1}x=x_m,\tag{49}\]
we can write the roots as follows:
\[\left\{\begin{aligned} &1') \quad x_1, \theta_1x_1, \theta_1^2x_1, \ldots \theta_1^{n-1}x_1, \\ &2') \quad x_2, \theta_1x_2, \theta_1^2x_2, \ldots \theta_1^{n-1}x_2, \\ &\Dots \\ &m') \quad x_m, \theta_1x_m, \theta_1^2x_m, \ldots \theta_1^{n-1}x_m. \end{aligned}\right.\tag{50}\]

So by what we saw in § 2 we can decompose the equation \(\varphi x=0\), which is of degree \(m.n\), into \(m\) equations of degree \(n\) whose coefficients \NFolio{I}{495}depend on an equation of degree \(m\). The roots of these \(m\) equations are the roots in \(1', 2', \ldots m'\), respectively.

If \(n\) is a composite number \(m_1n_1\), we can decompose each of the equations of degree \(n\) in the same way into \(m_1\) equations of degree \(n_1\) whose coefficients depend on an equation of degree \(m_1\). If \(n_1\) is again a composite number, we can continue the decomposition in the same way.

\emph{Theorem} VI. In general, if we suppose that
\[\mu=m_1.m_2.m_3\ldots m_n,\tag{51}\]
the solution of the given equation \(\varphi x=0\) reduces to that of \(n\) equations of degrees
\[m_1, m_2, m_3, \ldots m_n.\]

It is even enough to know only one root of each of these equations. For if we know one root of the given equation, we have all the other roots expressed as rational functions of that one.

The preceding method is essentially the same as the one Mr. Gauss gave for reducing the binomial equation \(x^\mu-1=0\).

To show more clearly how the preceding decomposition of the equation \(\varphi x=0\) into equations of lower degree works, let us suppose, for example, that \(\mu=30=5.3.2\).

In this case the roots are
\[x, \theta x, \theta^2x, \ldots \theta^{29}x.\]

We first form an equation of the 6th degree whose roots are
\[x, \theta^5x, \theta^{10}x, \theta^{15}x, \theta^{20}x, \theta^{25}x.\]
Let \(R=0\) be this equation. We can find its coefficients rationally in terms of one and the same quantity \(y\), which is a root of an equation of the fifth degree, \(P=0\).

Since the degree of the equation \(R=0\) is itself a composite number, we form an equation of the 3rd degree, \(R_1=0\), whose roots are
\[x, \theta^{10}x, \theta^{20}x\]
and whose coefficients are rational functions of \(y\) and of one and the same quantity \(z\), which is a root of an equation of the second degree, \(P_1=0\), with coefficients expressed rationally in terms of \(y\).

\NFolio{I}{496}Here is the table of operations:
\[\begin{aligned} &x^3+f(y,z).x^2+f_1(y,z).x+f_2(y,z)=0, \\ &z^2+fy.z+f_1y=0, \\ &y^5+A_1.y^4+A_2.y^3+A_3.y^2+A_4.y+A_5=0. \end{aligned}\]

We can also start with an equation of the 2nd degree in \(x\), or with an equation of the 5th degree.

Let us return to the general equation \(\varphi x=0\). Supposing that \(\mu=m.n\), we can write
\[x^n+fy.x^{n-1}+f_1y.x^{n-2}+\cdots=0,\tag{52}\]
where \(y\) is determined by an equation of the \(m\)th degree,
\[y^m+A.y^{m-1}+\cdots=0,\tag{53}\]
all of whose coefficients are expressed rationally in terms of known quantities.

With this settled, let
\[\left\{\begin{aligned} &\quad \mu=m_1.m_2.m_3\ldots m_\omega \\ &\text{and} \\ &\quad \mu=m_1n_1, \quad \mu=m_2n_2; \ldots \mu=m_\omega n_\omega \end{aligned}\right.\tag{54}\]
be several ways of decomposing the number \(\mu\) into two factors. We can then decompose the given equation \(\varphi x=0\) into two others in the following \(\omega\) ways:
\[\left\{\begin{aligned} &F_1(x,y_1)=0, \text{ whose roots are } x, \theta^{m_1}x, \theta^{2m_1}x, \ldots \theta^{(n_1-1)m_1}x \\ &\text{and whose coefficients are rational functions of a quantity } y_1, \text{ a root} \\ &\text{of an equation } f_1y_1=0, \text{ of degree } m_1; \end{aligned}\right.\tag{1}\]
\[\left\{\begin{aligned} &F_2(x,y_2)=0, \text{ whose roots are } x, \theta^{m_2}x, \theta^{2m_2}x, \ldots \theta^{(n_2-1)m_2}x \\ &\text{and whose coefficients are rational functions of one and the same quantity} \\ &y_2, \text{ a root of an equation } f_2y_2=0, \text{ of degree } m_2; \end{aligned}\right.\tag{2}\]
\[\Dots\]
\[\left\{\begin{aligned} &F_\omega(x,y_\omega)=0, \text{ whose roots are } x, \theta^{m_\omega}x, \theta^{2m_\omega}x, \ldots \theta^{(n_\omega-1)m_\omega}x \\ &\text{and whose coefficients are rational functions of one and the same quantity} \\ &y_\omega, \text{ a root of an equation } f_\omega y_\omega=0, \text{ of degree } m_\omega. \end{aligned}\right.\tag{\(\omega\)}\]

Now suppose that \(m_1, m_2, \ldots m_\omega\) are relatively prime when taken two at a time. I say that we can express the value of \(x\) rationally \NFolio{I}{497}in terms of the quantities \(y_1,\penalty300 y_2,\penalty300 y_3,\penalty300 \ldots y_\omega\). Indeed, if \(m_1, m_2, \ldots m_\omega\) are relatively prime, it is clear that only one root satisfies all the equations
\[F_1(x,y_1)=0, \quad F_2(x,y_2)=0, \ldots F_\omega(x,y_\omega)=0\tag{55}\]
at once, namely the root \(x\). So by a known theorem we can express \(x\) rationally in terms of the coefficients of these equations and consequently in terms of the quantities \(y_1, y_2, \ldots y_\omega\).

So the solution of the given equation is reduced to that of \(\omega\) equations: \(f_1y_1=0\); \(f_2y_2=0\); \(\ldots f_\omega y_\omega=0\), which are of degrees \(m_1, m_2, \ldots m_\omega\) in that order, and whose coefficients are rational functions of the coefficients of \(\varphi x\) and \(\theta x\).

If we want the equations
\[f_1y_1=0, \quad f_2y_2=0, \ldots f_\omega y_\omega=0\tag{56}\]
to be of the lowest degrees possible, we must choose \(m_1, m_2, \ldots m_\omega\) so that these numbers are powers of prime numbers. For example, if the given equation \(\varphi x=0\) is of degree
\[\mu=\varepsilon_1^{\nu_1}.\varepsilon_2^{\nu_2}\ldots\varepsilon_\omega^{\nu_\omega},\tag{57}\]
where \(\varepsilon_1, \varepsilon_2, \ldots \varepsilon_\omega\) are different prime numbers, we have
\[m_1=\varepsilon_1^{\nu_1}, \quad m_2=\varepsilon_2^{\nu_2}, \ldots m_\omega=\varepsilon_\omega^{\nu_\omega}.\tag{58}\]

Since the given equation is algebraically solvable, so are equations (56), for the roots of these equations are rational functions of \(x\). We can easily solve them as follows.

The quantity \(y\) is a rational and symmetric function of the roots of equation (52), that is, of
\[x, \theta^mx, \theta^{2m}x, \ldots \theta^{(n-1)m}x.\tag{59}\]
Let
\[y=Fx=f(x, \theta^mx, \theta^{2m}x, \ldots \theta^{(n-1)m}x).\tag{60}\]
The roots of equation (53) are
\[Fx; \quad F(\theta x); \quad F(\theta^2x); \ldots F(\theta^{m-1}x).\tag{61}\]
Now I say that we can express these roots as follows:
\[y, \lambda y, \lambda^2y, \ldots \lambda^{m-1}y,\tag{62}\]
\NFolio{I}{498}where \(\lambda y\) is a rational function of \(y\) and of known quantities.

We have
\[F(\theta x)=f[\theta x, \theta(\theta^mx), \theta(\theta^{2m}x), \ldots \theta(\theta^{(n-1)m}x)],\tag{63}\]
so \(F(\theta x)\), like \(Fx\), is a rational and symmetric function of the roots \(x, \theta^mx, \ldots \theta^{(n-1)m}x\). So by the procedure found in (24) we can express \(F(\theta x)\) rationally in terms of \(Fx\). Let us therefore set
\[F\theta x=\lambda Fx=\lambda y.\]
Then, on replacing (by Theorem I) \(x\) by \(\theta x, \theta^2x, \ldots \theta^{m-1}x\), we have
\[\begin{aligned} &F\theta^2x=\lambda F\theta x=\lambda^2y, \\ &F\theta^3x=\lambda F\theta^2x=\lambda^3y, \\ &\Dots \\ &F\theta^{m-1}x=\lambda F\theta^{m-2}x=\lambda^{m-1}y. \end{aligned}\]
q.e.d.

Now that the roots of equation (53) can be represented by
\[y, \lambda y, \lambda^2y, \ldots \lambda^{m-1}y,\]
we can solve this equation algebraically in the same way as the equation \(\varphi x=0\). (See Theorem III.)

If \(m\) is a power of a prime number, \(m=\varepsilon^\nu\), we can also find \(y\) with the help of \(\nu\) equations of degree \(\varepsilon\). (See Theorem VI.)

If in Theorem VI we suppose that \(\mu\) is a power of \(2\), we get the following corollary:

\emph{Theorem} VII. If the roots of an equation of degree \(2^\omega\) can be represented by
\[x, \theta x, \theta^2x, \ldots \theta^{2^\omega-1}x, \quad\text{where}\quad \theta^{2^\omega}x=x,\]
this equation can be solved by extracting \(\omega\) square roots.

Applied to the equation \(\frac{x^{1+2^\omega}-1}{x-1}=0\), where \(1+2^\omega\) is a prime number, this theorem gives Mr. Gauss's theorem for the circle.

\NFolio{I}{499}\Head{\SecMark{I-25-s102}{§ 4. On equations whose roots can all be expressed rationally in terms of one of them.}§ 4.}
\Head{\emph{On equations whose roots can all be expressed rationally in terms of one of them.}}
We saw earlier (Theorem III) that an equation of any degree whose roots can be expressed by
\[x, \theta x, \theta^2x, \ldots \theta^{\mu-1}x\]
is always algebraically solvable. In this case all the roots are expressed rationally in terms of one of them, but an equation whose roots have this property is not always algebraically solvable. Nevertheless, besides the case considered earlier, there is another in which it is. We have the following theorem:

\emph{Theorem} VIII. Let \(\chi x=0\) be any algebraic equation whose roots can all be expressed rationally in terms of one of them, which we will denote by \(x\). Let \(\theta x\) and \(\theta_1x\) be any two other roots. The given equation is algebraically solvable if \(\theta\theta_1x=\theta_1\theta x\).

We can reduce the proof of this theorem at once to the theory set out in § 2, as we will see.

If we know the root \(x\), we have all the others at the same time, so we need only find the value of \(x\).

If the equation
\[\chi x=0\tag{64}\]
is not irreducible, let
\[\varphi x=0\tag{65}\]
be the equation of lowest degree that the root \(x\) can satisfy, with coefficients containing only known quantities. Then the roots of the equation \(\varphi x=0\) are among those of the equation \(\chi x=0\) (see the first theorem), and consequently they can be expressed rationally in terms of one of them.

With this settled, let \(\theta x\) be a root different from \(x\). By what we saw in the first section, the roots of the equation \(\varphi x=0\) can be expressed as follows: \NFolio{I}{500}\[\begin{aligned} &x, \theta x, \theta^2x, \ldots \theta^{n-1}x, \\ &x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1, \\ &\Dots \\ &x_{m-1}, \theta x_{m-1}, \theta^2x_{m-1}, \ldots \theta^{n-1}x_{m-1}. \end{aligned}\]
If we form the equation
\[x^n+A'x^{n-1}+A''x^{n-2}+A'''x^{n-3}+\cdots+A^{(n-1)}x+A^{(n)}=0,\tag{66}\]
whose roots are \(x,\penalty300 \theta x,\penalty300 \theta^2x,\penalty300 \ldots \theta^{n-1}x\), the coefficients \(A', A'', \ldots A^{(n)}\) can be expressed rationally in terms of one and the same quantity \(y\), which is a root of an irreducible equation\Fn{It is easy to prove that this equation cannot be reducible. Let \(R=0\) be the irreducible equation in \(y\), and \(\nu\) its degree. Eliminating \(y\), we get an equation in \(x\) of degree \(n\nu\). So \(n\nu\geqq\mu\). But we have
\[\mu=m.n,\]
so
\[\nu\geqq m,\]
which is impossible, since \(\nu\) is less than \(m\).}:
\[y^m+p_1y^{m-1}+p_2y^{m-2}+\cdots+p_{m-1}y+p_m=0,\tag{67}\]
whose coefficients are known quantities (see § 2).

We can find \(x\) with the help of equations (66) and (67). The first of these equations is algebraically solvable if we suppose its coefficients known, that is, the quantity \(y\) (see Theorem III). As for the equation in \(y\), we will prove that its roots have the same property as those of the given equation \(\varphi x=0\), namely that they can be expressed rationally in terms of one of them.

The quantity \(y\) is (see 15) a certain rational and symmetric function of the roots \(x,\penalty300 \theta x,\penalty300 \theta^2x,\penalty300 \ldots \theta^{n-1}x\). On setting
\[\left\{\begin{gathered} y=f(x, \theta x, \theta^2x, \ldots \theta^{n-1}x), \\ \text{the other roots of equation (67) are} \\ y_1=f(x_1, \theta x_1, \theta^2x_1, \ldots \theta^{n-1}x_1), \\ \Dots \\ y_{m-1}=f(x_{m-1}, \theta x_{m-1}, \theta^2x_{m-1}, \ldots \theta^{n-1}x_{m-1}). \end{gathered}\right.\tag{68}\]
\NFolio{I}{501}Now in the case we are considering, \(x_1, \ldots x_{m-1}\) are rational functions of the root \(x\). Let us therefore set
\[x_1=\theta_1x, \quad x_2=\theta_2x, \ldots x_{m-1}=\theta_{m-1}x.\]
The roots of equation (67) have the form
\[y_1=f(\theta_1x, \theta\theta_1x, \theta^2\theta_1x, \ldots \theta^{n-1}\theta_1x).\]
By hypothesis the functions \(\theta\) and \(\theta_1\) have the property that
\[\theta\theta_1x=\theta_1\theta x,\]
an equation that, by Theorem I, holds if we substitute any other root of the equation \(\varphi x=0\) in place of \(x\). This gives, in succession,
\[\begin{aligned} &\theta^2\theta_1x=\theta\theta_1\theta x=\theta_1\theta^2x, \\ &\theta^3\theta_1x=\theta\theta_1\theta^2x=\theta_1\theta^3x, \\ &\Dots \\ &\theta^{n-1}\theta_1x=\theta\theta_1\theta^{n-2}x=\theta_1\theta^{n-1}x. \end{aligned}\]
The expression for \(y_1\) thus becomes
\[y_1=f(\theta_1x, \theta_1\theta x, \theta_1\theta^2x, \ldots \theta_1\theta^{n-1}x),\]
and we see that \(y_1\), like \(y\), is a \emph{rational} and \emph{symmetric} function of the roots
\[x, \theta x, \theta^2x, \ldots \theta^{n-1}x.\]
So (§ 2) we can express \(y_1\) rationally in terms of \(y\) and of known quantities. The same reasoning applies to any other root of equation (67).

Now let \(\lambda y\), \(\lambda_1y\) be any two roots. I say that we have
\[\lambda\lambda_1y=\lambda_1\lambda y.\]
Indeed, suppose, for example, that
\[\lambda y=f(\theta_1x, \theta\theta_1x, \ldots \theta^{n-1}\theta_1x),\]
where
\[y=f(x, \theta x, \ldots \theta^{n-1}x).\]
On putting \(\theta_2x\) in place of \(x\), we have
\[\lambda y_2=f(\theta_1\theta_2x, \theta\theta_1\theta_2x, \ldots \theta^{n-1}\theta_1\theta_2x),\]
where \NFolio{I}{502}\[y_2=f(\theta_2x, \theta\theta_2x, \ldots \theta^{n-1}\theta_2x)=\lambda_1y.\]
So
\[\lambda\lambda_1y=f(\theta_1\theta_2x, \theta\theta_1\theta_2x, \ldots \theta^{n-1}\theta_1\theta_2x),\]
and likewise
\[\lambda_1\lambda y=f(\theta_2\theta_1x, \theta\theta_2\theta_1x, \ldots \theta^{n-1}\theta_2\theta_1x).\]
So, since \(\theta_1\theta_2x=\theta_2\theta_1x\),
\[\lambda\lambda_1y=\lambda_1\lambda y.\]

So the roots of equation (67) have precisely the same property as those of the equation \(\varphi x=0\).

With this settled, we can apply to equation (67) the same procedure as to the equation \(\varphi x=0\). That is, we can find \(y\) with the help of two equations, one of which is algebraically solvable, while the other has the property of the equation \(\varphi x=0\). So the same procedure can be applied again to this last equation. If we continue, it is clear that we can find \(x\) with the help of a certain number of equations, all of them algebraically solvable. So in the end the equation \(\varphi x=0\) can be solved by algebraic operations, if we suppose that the quantities which, together with \(x\), make up the functions
\[\varphi x, \theta x, \theta_1x, \theta_2x, \ldots \theta_{m-1}x\]
are known.

It is clear that each equation to which we reduce the problem of finding \(x\) has a degree that is a factor of the number \(\mu\) giving the degree of the equation \(\varphi x=0\); and:

\emph{Theorem} IX. If we denote the degrees of these equations in order by
\[n, n_1, n_2, \ldots n_\omega,\]
we have
\[\mu=n.n_1.n_2\ldots n_\omega.\]

Putting this together with what we set out in § 3, we have the following theorem:

\emph{Theorem} X. If we suppose the degree \(\mu\) of the equation \(\varphi x=0\) decomposed as follows:
\[\mu=\varepsilon_1^{\nu_1}.\varepsilon_2^{\nu_2}.\varepsilon_3^{\nu_3}\ldots\varepsilon_\alpha^{\nu_\alpha},\tag{69}\]
where \(\varepsilon_1,\penalty300 \varepsilon_2,\penalty300 \varepsilon_3,\penalty300 \ldots \varepsilon_\alpha\) are prime numbers, we can find \(x\) by solving \(\nu_1\) equations of degree \(\varepsilon_1\), \(\nu_2\) equations \NFolio{I}{503}of degree \(\varepsilon_2\), and so on, and all these equations are algebraically solvable.

If \(\mu=2^\nu\), we can find the value of \(x\) by extracting \(\nu\) square roots.

\Head{\SecMark{I-25-s120}{§ 5. Application to circular functions.}§ 5.}
\Head{\emph{Application to circular functions.}}
Denoting the quantity \(\frac{2\pi}{\mu}\) by \(a\), we know that we can find an algebraic equation of degree \(\mu\) whose roots are the \(\mu\) quantities
\[\cos a, \cos 2a, \cos 3a, \ldots \cos\mu a\]
and whose coefficients are rational numbers. This equation is
\[x^\mu-\frac{1}{4}\mu x^{\mu-2}+\frac{1}{16}\frac{\mu(\mu-3)}{1.2}\cdot x^{\mu-4}-\cdots=0.\tag{70}\]

We will see that this equation has the same property as the equation \(\chi x=0\) considered in the preceding section.

Let \(\cos a=x\). By a known formula, whatever \(a\) may be, we have
\[\cos ma=\theta(\cos a),\tag{71}\]
where \(\theta\) denotes an integral function. So \(\cos ma\), which expresses any root of equation (70), is a rational function of the root \(x\). Let \(\theta_1x\) be another root. I say that we have
\[\theta\theta_1x=\theta_1\theta x.\]
Indeed, let \(\theta_1x=\cos m'a\). Putting \(m'a\) in place of \(a\) in formula (71) gives
\[\cos(mm'a)=\theta(\cos m'a)=\theta\theta_1x.\]
In the same way we have
\[\cos(m'ma)=\theta_1(\cos ma)=\theta_1\theta x,\]
so
\[\theta\theta_1x=\theta_1\theta x.\]

So, by what we saw in the preceding section,
\[x \quad\text{or}\quad \cos a=\cos\frac{2\pi}{\mu}\]
can be found algebraically. This is known.

\NFolio{I}{504}Now suppose that \(\mu\) is a prime number \(2n+1\). The roots of equation (70) are
\[\cos\frac{2\pi}{2n+1}, \quad \cos\frac{4\pi}{2n+1}, \cdots \cos\frac{4n\pi}{2n+1}, \quad \cos 2\pi.\]
The last root \(\cos 2\pi\) is equal to one, so equation (70) is divisible by \(x-1\). The other roots are always equal in pairs, for we have \(\cos\frac{2m\pi}{2n+1}=\cos\frac{(2n+1-m)2\pi}{2n+1}\). Thus we can find an equation whose roots are
\[\cos\frac{2\pi}{2n+1}, \quad \cos\frac{4\pi}{2n+1}, \cdots \cos\frac{2n\pi}{2n+1}.\tag{72}\]
This equation is
\[\begin{aligned} &x^n+\frac{1}{2}x^{n-1}-\frac{1}{4}(n-1)x^{n-2}-\frac{1}{8}(n-2)x^{n-3} \\ &\quad +\frac{1}{16}\frac{(n-2)(n-3)}{1.2}x^{n-4}+\frac{1}{32}\frac{(n-3)(n-4)}{1.2}x^{n-5}-\cdots=0. \end{aligned}\tag{73}\]
With this settled, let
\[\cos\frac{2\pi}{2n+1}=x=\cos a.\]
From what precedes we have
\[\cos\frac{2m\pi}{2n+1}=\theta x=\cos ma.\]
Equation (73) is thus satisfied by the roots
\[x, \theta x, \theta^2x, \theta^3x, \ldots.\tag{74}\]
Whatever the value of \(a\), we have
\[\theta(\cos a)=\cos ma.\]
From this we get in succession:
\[\begin{aligned} &\theta^2(\cos a)=\theta(\cos ma)=\cos m^2a, \\ &\theta^3(\cos a)=\theta(\cos m^2a)=\cos m^3a, \\ &\Dots \\ &\theta^\mu(\cos a)=\theta(\cos m^{\mu-1}a)=\cos m^\mu a. \end{aligned}\]

So the roots (74) become
\[\cos a, \cos ma, \cos m^2a, \cos m^3a, \ldots \cos m^\mu a, \ldots.\tag{75}\]

\NFolio{I}{505}With this settled, if \(m\) is a primitive root for the modulus \(2n+1\) (see Gauss, Disquis. arithm., art. 57), I say that all the roots
\[\cos a, \cos ma, \cos m^2a, \ldots \cos m^{n-1}a\tag{76}\]
are different from one another. For if we had
\[\cos m^\mu a=\cos m^\nu a,\]
with \(\mu\) and \(\nu\) less than \(n\), we would get
\[m^\mu a=\pm m^\nu a+2k\pi,\]
where \(k\) is an integer. On restoring the value \(\frac{2\pi}{2n+1}\) of \(a\), this gives
\[m^\mu=\pm m^\nu+k(2n+1),\]
so
\[m^\mu\mp m^\nu=m^\nu(m^{\mu-\nu}\mp1)=k(2n+1).\]
Consequently \(m^{2(\mu-\nu)}-1\) would be divisible by \(2n+1\), which is impossible, for \(2(\mu-\nu)\) is less than \(2n\), and we have supposed that \(m\) is a primitive root.

We also have
\[\cos m^na=\cos a,\]
for \(m^{2n}-1\) or \((m^n-1)(m^n+1)\) is divisible by \(2n+1\), so
\[m^n=-1+k(2n+1),\]
and consequently
\[\cos m^na=\cos(-a+k.2\pi)=\cos a.\]

This shows that the \(n\) roots of equation (73) can be expressed by (76), that is, by
\[x, \theta x, \theta^2x, \theta^3x, \ldots \theta^{n-1}x, \quad\text{where}\quad \theta^nx=x.\]
So by Theorem III this equation is algebraically solvable.

On setting \(n=m_1.m_2\ldots m_\omega\), we can divide the entire circumference of the circle into \(2n+1\) equal parts with the help of \(\omega\) equations of degrees \(m_1,\penalty300 m_2,\penalty300 m_3,\penalty300 \ldots m_\omega\). If the numbers \(m_1, m_2, \ldots m_\omega\) are relatively prime, the coefficients of these equations are rational numbers.

If we suppose that \(n=2^\omega\), we get the known theorem on regular polygons that can be constructed geometrically.

By Theorem V we see that to divide the entire circumference of the circle into \(2n+1\) equal parts, it is enough to

\NFolio{I}{506}1) divide the entire circumference of the circle into \(2n\) equal parts,

2) divide an arc, which we can then construct, into \(2n\) equal parts,

3) and extract the square root of just one quantity \(\varrho\).

Mr. Gauss stated this theorem in his Disquis., and he adds that the quantity whose root we must extract is equal to \(2n+1\). This is easy to prove as follows.

We saw in (40, 38, 46) that \(\varrho\) is the numerical value of the quantity
\[(x+\alpha\theta x+\alpha^2\theta^2x+\cdots+\alpha^{n-1}\theta^{n-1}x)(x+\alpha^{n-1}\theta x+\alpha^{n-2}\theta^2x+\cdots+\alpha\theta^{n-1}x),\]
where \(\alpha=\cos\frac{2\pi}{n}+\sqrt{-1}.\sin\frac{2\pi}{n}\). Substituting the values \(\cos a,\penalty300 \cos ma,\penalty300 \cos m^2a,\penalty300 \ldots\) for \(x, \theta x, \ldots\), we have
\[\begin{aligned} \pm\varrho&=(\cos a+\alpha\cos ma+\alpha^2\cos m^2a+\cdots+\alpha^{n-1}\cos m^{n-1}a) \\ &\times(\cos a+\alpha^{n-1}\cos ma+\alpha^{n-2}\cos m^2a+\cdots+\alpha\cos m^{n-1}a). \end{aligned}\]
Expanding and putting \(\pm\varrho\) in the form
\[\pm\varrho=t_0+t_1\alpha+t_2\alpha^2+\cdots+t_{n-1}\alpha^{n-1},\]
we easily find
\[\begin{aligned} t_\mu&=\cos a.\cos m^\mu a+\cos ma.\cos m^{\mu+1}a+\cdots+\cos m^{n-1-\mu}a.\cos m^{n-1}a \\ &+\cos m^{n-\mu}a.\cos a+\cos m^{n-\mu+1}a.\cos ma+\cdots+\cos m^{n-1}a.\cos m^{\mu-1}a. \end{aligned}\]
Now we have
\[\cos m^\nu a.\cos m^{\mu+\nu}a=\frac{1}{2}\cos(m^{\mu+\nu}a+m^\nu a)+\frac{1}{2}\cos(m^{\mu+\nu}a-m^\nu a),\]
so
\[\begin{aligned} t_\mu&=\frac{1}{2}[\cos(m^\mu+1)a+\cos(m^\mu+1)ma+\cdots+\cos(m^\mu+1)m^{n-1}a] \\ &+\frac{1}{2}[\cos(m^\mu-1)a+\cos(m^\mu-1)ma+\cdots+\cos(m^\mu-1)m^{n-1}a]. \end{aligned}\]

If we set \((m^\mu+1)a=a'\), \((m^\mu-1)a=a''\), we have
\[\begin{aligned} t_\mu&=\frac{1}{2}[\cos a'+\theta(\cos a')+\theta^2(\cos a')+\cdots+\theta^{n-1}(\cos a')] \\ &+\frac{1}{2}[\cos a''+\theta(\cos a'')+\theta^2(\cos a'')+\cdots+\theta^{n-1}(\cos a'')]. \end{aligned}\]

With this settled, there are two cases: namely, \(\mu\) is either different from zero or not.

In the first case, it is clear that \(\cos a'\) and \(\cos a''\) are roots of equation (73), so \(\cos a'=\theta^\delta x\), \(\cos a''=\theta^\varepsilon x\). Substituting these and noting that \(\theta^nx=x\), we get \NFolio{I}{507}\[\begin{aligned} t_\mu&=\frac{1}{2}(\theta^\delta x+\theta^{\delta+1}x+\cdots+\theta^{n-1}x+x+\theta x+\cdots+\theta^{\delta-1}x) \\ &+\frac{1}{2}(\theta^\varepsilon x+\theta^{\varepsilon+1}x+\cdots+\theta^{n-1}x+x+\theta x+\cdots+\theta^{\varepsilon-1}x), \end{aligned}\]
so
\[t_\mu=x+\theta x+\theta^2x+\cdots+\theta^{n-1}x.\]
That is, \(t_\mu\) is equal to the sum of the roots. Consequently, by equation (73),
\[t_\mu=-\frac{1}{2}.\]

When \(\mu=0\), the value of \(t_\mu\) becomes
\[t_0=\frac{1}{2}(\cos 2a+\cos 2ma+\cdots+\cos 2m^{n-1}a)+\frac{1}{2}n.\]
Now \(\cos 2a\) is a root of equation (73), so on setting
\[\cos 2a=\theta^\delta x,\]
we have
\[\begin{aligned} &\cos 2a+\cos 2ma+\cdots+\cos 2m^{n-1}a \\ &\quad =\theta^\delta x+\theta^{\delta+1}x+\cdots+\theta^{n-1}x+x+\theta x+\cdots+\theta^{\delta-1}x=-\frac{1}{2}, \end{aligned}\]
and consequently
\[t_0=\frac{1}{2}n-\frac{1}{4}.\]
With these values of \(t_0\) and \(t_\mu\), the value of \(\pm\varrho\) becomes
\[\pm\varrho=\frac{1}{2}n-\frac{1}{4}-\frac{1}{2}(\alpha+\alpha^2+\alpha^3+\cdots+\alpha^{n-1}).\]
But \(\alpha+\alpha^2+\alpha^3+\cdots+\alpha^{n-1}=-1\), so
\[\pm\varrho=\frac{1}{2}n+\frac{1}{4},\]
and since \(\varrho\) is necessarily positive,
\[\varrho=\frac{2n+1}{4}.\]
This value of \(\varrho\) gives
\[\sqrt{\varrho}=\frac{1}{2}.\sqrt{2n+1},\]
so the square root we must extract is that of the number \(2n+1\), as Mr. Gauss says\Fn{When \(n\) is an odd number, we can even dispense with extracting this square root.}.

Christiania, March 29, 1828.

\ShortRule
\PaperStart{I-26}{2}{I, XXVI. Theorems on elliptic functions}{1}
\NFolio{I}{508}\PaperNo{XXVI.}
\PaperTitle{Theorems on elliptic functions}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 4, Berlin 1829.}
\ShortRule
The formula Mr. Jacobi gave in vol. III, p. 86 of this journal can easily be established with the help of a theorem that we will prove in what follows.

On setting \(\varphi\theta=x\), we have, by what we saw in § III of memoir no. 12, vol. II of this journal\Fn{Memoir XVI of this edition.},
\[\varphi(2n+1)\theta=R,\tag{1}\]
where \(R\) is a rational function of \(x\), with numerator of degree \((2n+1)^2\) and denominator of degree \((2n+1)^2-1\). Equation (1) is therefore of degree \((2n+1)^2\), and its roots can be expressed by the formula
\[x=\varphi\left(\theta+\frac{2m\omega+2\mu\varpi i}{2n+1}\right),\tag{2}\]
by giving \(m\) and \(\mu\) all integer values from zero through \(2n\).

Let us put, for short,
\[\frac{2\omega}{2n+1}=\alpha,\quad\frac{2\varpi i}{2n+1}=\beta.\tag{3}\]
The expression for the roots is
\[x=\varphi(\theta+m\alpha+\mu\beta).\tag{4}\]
\NFolio{I}{509}With this settled, we will prove the following theorem:

\emph{Theorem} I. Let \(\psi\theta\) be any \emph{integral} function of the quantities \(\varphi(\theta+m\alpha+\mu\beta)\) that remains the same when \(\theta\) is changed to \(\theta+\alpha\) and to \(\theta+\beta\). Let \(\nu\) be the highest exponent of the quantity \(\varphi\theta\) in the function \(\psi\theta\). We always have
\[\psi\theta=p+q.f(2n+1)\theta.F(2n+1)\theta,\tag{5}\]
with \(p\) and \(q\) two \emph{integral} functions of \(\varphi(2n+1)\theta\), the first of degree \(\nu\) and the second of degree \(\nu-2\).

\emph{Proof.} By formula (10), vol. II, \Go{en-f-II-105}{p. 105}\Fn{P. 268 of this edition.}, we have
\[\varphi(\theta+m\alpha+\mu\beta)=\frac{\varphi\theta.f(m\alpha+\mu\beta).F(m\alpha+\mu\beta)+\varphi(m\alpha+\mu\beta).f\theta.F\theta}{1+e^2c^2.\varphi^2(m\alpha+\mu\beta).\varphi^2\theta},\]
from which it follows that we can express \(\psi\theta\) rationally in terms of \(\varphi\theta\) and \(f\theta.F\theta\). Now the square of \(f\theta.F\theta\) is rational in \(\varphi\theta\), for
\[(f\theta.F\theta)^2=(1-c^2\varphi^2\theta)(1+e^2\varphi^2\theta).\]
So we can arrange that the expression for \(\psi\theta\) contains the quantity \(f\theta.F\theta\) only to the first power. We can therefore write
\[\psi\theta=\psi_1(\varphi\theta)+\psi_2(\varphi\theta).f\theta.F\theta,\tag{7}\]
where \(\psi_1(\varphi\theta)\) and \(\psi_2(\varphi\theta)\) are rational functions of \(\varphi\theta\).

If we put \(\omega-\theta\) in place of \(\theta\), we have, noting that \(\varphi(\omega-\theta)=\varphi\theta\), \(f(\omega-\theta)=-f\theta\), \(F(\omega-\theta)=F\theta\),
\[\psi(\omega-\theta)=\psi_1(\varphi\theta)-\psi_2(\varphi\theta).f\theta.F\theta.\tag{8}\]
From equations (7) and (8) we get
\[\psi_1(\varphi\theta)=\frac{1}{2}.[\psi\theta+\psi(\omega-\theta)]\tag{9}\]
and
\[\psi_2(\varphi\theta).f\theta.F\theta=\frac{1}{2}.[\psi\theta-\psi(\omega-\theta)].\tag{10}\]

First let us consider the function \(\psi_1(\varphi\theta)\). Putting \(\theta+\alpha\) in place of \(\theta\) gives
\[\psi_1[\varphi(\theta+\alpha)]=\frac{1}{2}.[\psi(\theta+\alpha)+\psi(\omega-\alpha-\theta)].\]
Now we have \(\psi(\theta+\alpha)=\psi\theta\), and consequently also, on putting \(\omega-\alpha-\theta\) in place of \(\theta\), \NFolio{I}{510}\[\psi(\omega-\theta)=\psi(\omega-\alpha-\theta).\]
So
\[\psi_1[\varphi(\theta+\alpha)]=\frac{1}{2}[\psi\theta+\psi(\omega-\theta)],\]
that is,
\[\psi_1[\varphi(\theta+\alpha)]=\psi_1(\varphi\theta).\]
In the same way we have
\[\psi_1[\varphi(\theta+\beta)]=\psi_1(\varphi\theta).\]
The first of these equations gives, on putting \(\theta+\alpha\), \(\theta+2\alpha\), \(\ldots\) successively in place of \(\theta\),
\[\psi_1[\varphi(\theta+m\alpha)]=\psi_1(\varphi\theta),\tag{11}\]
where \(m\) is any integer. Likewise, the second equation gives
\[\psi_1[\varphi(\theta+\mu\beta)]=\psi_1(\varphi\theta),\]
from which, on putting \(\theta+m\alpha\) in place of \(\theta\) and taking account of equation (11), we get
\[\psi_1[\varphi(\theta+m\alpha+\mu\beta)]=\psi_1(\varphi\theta).\tag{12}\]
So the function \(\psi_1(\varphi\theta)\) remains the same when we substitute any other root of equation (1) for \(\varphi\theta\). Giving \(m\) and \(\mu\) all integer values from zero through \(2n\) and adding, we get from formula (12)
\[\psi_1(\varphi\theta)=\frac{1}{(2n+1)^2}\cdot\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\psi_1[\varphi(\theta+m\alpha+\mu\beta)].\tag{13}\]
The right-hand side of this equation is a \emph{rational} and \emph{symmetric} function of the roots of equation (1), so we can express it rationally in terms of the coefficients of this equation, that is, in terms of \(\varphi(2n+1)\theta\). So let
\[\psi_1(\varphi\theta)=p.\]
The quantity \(p\) is a rational function of \(\varphi(2n+1)\theta\). Now I say that \(p\) is always integral. Indeed, let \(\varphi(2n+1)\theta=y\) and \(p=\frac{p'}{q'}\), where \(p'\) and \(q'\) are integral functions of \(y\) with no common divisor. Let \(y=\varphi(2n+1)\delta\) be a root of the equation \(q'=0\). The quantity \(p=\frac{1}{2}[\psi\theta+\psi(\omega-\theta)]\) is infinite when \(\theta=\delta\), so we have \(\psi\delta+\psi(\omega-\delta)=\frac{1}{0}\). Now it is evident from the form of the function \(\psi\theta\) that this equation cannot hold unless a quantity of the form
\[\varphi(\delta+m\alpha+\mu\beta)\quad\text{or}\quad\varphi(\omega-\delta+m\alpha+\mu\beta)\]
\NFolio{I}{511}has an infinite value. Suppose, then, that \(\varphi(\delta+m\alpha+\mu\beta)=\frac{1}{0}\). By equation (30), vol. II, \Go{en-f-II-113}{p. 113}\Fn{The formulas cited are on pp. 275--281 of this edition.}, we have
\[\delta=(m'+\frac{1}{2})\omega+(n'+\frac{1}{2})\varpi i-m\alpha-\mu\beta,\]
where \(m'\) and \(n'\) are integers. Now this value of \(\delta\) gives
\[\varphi(2n+1)\delta=\varphi\left[[(2n+1)m'+n-2m]\omega+[(2n+1)n'+n-2\mu]\varpi i+\frac{\omega}{2}+\frac{\varpi}{2}i\right],\]
that is, by (26, p. 111*),
\[\varphi(2n+1)\delta=\frac{1}{0}.\]
But this is impossible, for any root of the equation \(q'=0\) must be finite. We find likewise that \(\varphi(\omega-\delta+m\alpha+\mu\beta)=\frac{1}{0}\) gives \(\varphi(2n+1)\delta=\frac{1}{0}\). So the quantity \(p\) is an integral function of \(\varphi(2n+1)\theta\).

Now let us consider equation (10). Dividing both sides by \(f(2n+1)\theta.F(2n+1)\theta\), we have
\[\frac{\psi_2(\varphi\theta).f\theta.F\theta}{f(2n+1)\theta.F(2n+1)\theta}=\frac{1}{2}\cdot\frac{\psi\theta-\psi(\omega-\theta)}{f(2n+1)\theta.F(2n+1)\theta}\cdot.\]
By what we saw in (45) (vol. II, \Go{en-f-II-117}{p. 117}*), we have \(f(2n+1)\theta=f\theta.u\), \(F(2n+1)\theta=F\theta.v\), where \(u\) and \(v\) are rational functions of \(\varphi\theta\). So the right-hand side of the preceding equation is a rational function of \(\varphi\theta\). Denoting it by \(\chi(\varphi\theta)\), we have
\[\chi(\varphi\theta)=\frac{1}{2}\cdot\frac{\psi\theta-\psi(\omega-\theta)}{f(2n+1)\theta.F(2n+1)\theta}\cdot.\]

Putting \(\theta+\alpha\) in place of \(\theta\) gives
\[\begin{gathered}\psi(\theta+\alpha)=\psi\theta,\quad\psi[\omega-(\theta+\alpha)]=\psi(\omega-\theta),\\f(2n+1)(\theta+\alpha)=f[(2n+1)\theta+2m\omega+2\mu\varpi i]=f(2n+1)\theta,\\F(2n+1)(\theta+\alpha)=F[(2n+1)\theta+2m\omega+2\mu\varpi i]=F(2n+1)\theta,\end{gathered}\]
so we have
\[\chi[\varphi(\theta+\alpha)]=\chi(\varphi\theta).\]
In the same way we find
\[\chi[\varphi(\theta+\beta)]=\chi(\varphi\theta).\]
From this we deduce, as above for the function \(\psi_1(\varphi\theta)\), that \(\chi(\varphi\theta)\) can be expressed as an integral function of \(\varphi(2n+1)\theta\). So let \NFolio{I}{512}\[\chi(\varphi\theta)=q.\]
We have
\[\psi_2(\varphi\theta).f\theta.F\theta=q.f(2n+1)\theta.F(2n+1)\theta,\]
and finally
\[\psi\theta=p+q.f(2n+1)\theta.F(2n+1)\theta,\tag{14}\]
where \(p\) and \(q\) are integral functions of \(\varphi(2n+1)\theta\).

To find the degrees of these functions, let \((\varphi\theta)^{\nu}.\chi\theta\) be the term of \(\psi\theta\) in which \(\varphi\theta\) is raised to the highest power. Supposing \(\varphi\theta\) to be infinite, we have
\[\psi\theta=A.(\varphi\theta)^{\nu},\]
where \(A\) is a constant. Likewise we have
\[\psi(\omega-\theta)=A'.(\varphi\theta)^{\nu},\]
and consequently
\[p=\frac{1}{2}(A+A').(\varphi\theta)^{\nu}.\]
But with \(\varphi\theta\) infinite we have \(\varphi(2n+1)\theta=B.\varphi\theta\), where \(B\) is a constant. It follows that \(p\) is of degree \(\nu\) in \(\varphi(2n+1)\theta\). We prove in the same way that the function \(q\) is of degree at most \(\nu-2\).

Our theorem is thus proved.

When the quantity \(\varphi\theta\) occurs only to the first power in \(\psi\theta\), we have \(\nu=1\). Consequently \(q\) is of degree \(-1\), that is, \(q=0\). So in this case we have
\[\psi\theta=A+B.\varphi(2n+1)\theta,\tag{15}\]
where \(A\) and \(B\) are constant quantities, easily found by setting \(\theta=0\) and \(\varphi\theta=\frac{1}{0}\).

For example, let \(\pi\theta\) be the product of any number of the roots of equation (1), and set
\[\psi\theta=\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\pi(\theta+m\alpha+\mu\beta).\]
It is clear that we have \(\psi(\theta)=\psi(\theta+\alpha)=\psi(\theta+\beta)\), if we note that
\[\pi[\theta+(2n+1)\alpha+\mu\beta]=\pi(\theta+\mu\beta)\]
and
\[\pi[\theta+(2n+1)\beta+m\alpha]=\pi(\theta+m\alpha).\]
So \NFolio{I}{513}\[\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\pi(\theta+m\alpha+\mu\beta)=A+B.\varphi(2n+1)\theta.\tag{16}\]
Notice that one of the quantities \(A\) and \(B\) is always equal to zero. We have \(A=0\) if the number of factors of \(\pi\theta\) is odd, and \(B=0\) if that number is even. In the latter case the quantity \(\psi\theta\) is independent of the value of \(\theta\). Consequently, setting \(\theta=0\), we have
\[\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\pi(\theta+m\alpha+\mu\beta)=\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\pi(m\alpha+\mu\beta).\tag{17}\]
If, for example, we set
\[\pi\theta=\varphi\theta.\varphi(\theta+k\alpha+k'\beta),\]
we have
\[\left\{\begin{aligned}&\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\varphi(\theta+m\alpha+\mu\beta).\varphi[\theta+(m+k)\alpha+(\mu+k')\beta]\\={}&\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\varphi(m\alpha+\mu\beta).\varphi[(m+k)\alpha+(\mu+k')\beta],\end{aligned}\right.\tag{18}\]
where \(k\) and \(k'\) are any integers less than \(2n+1\). We cannot, however, suppose both \(k=0\) and \(k'=0\). For then \(\pi\theta=(\varphi\theta)^2\), and consequently \(\nu=2\), whereas we must have
\[\nu=1.\]

In the same way as we proved the preceding theorem, we can also establish the following two:

\emph{Theorem} II. Let \(\psi\theta\) be any integral function of the quantities of the form \(f(\theta+m\alpha+\mu\beta)\), such that
\[\psi\theta=\psi(\theta+\alpha)=\psi(\theta+\beta).\]
We have
\[\psi\theta=p+q.\varphi(2n+1)\theta.F(2n+1)\theta,\]
where \(p\) and \(q\) are integral functions of \(f(2n+1)\theta\), the first of degree \(\nu\) and the second of degree \(\nu-2\), at most, if we denote by \(\nu\) the highest exponent of \(f\theta\) in \(\psi\theta\).

\emph{Theorem} III. Let \(\psi\theta\) be any integral function of the quantities of the form \(F(\theta+m\alpha+\mu\beta)\), such that
\[\psi(\theta)=\psi(\theta+\alpha)=\psi(\theta+\beta).\]
We have
\[\psi\theta=p+q.\varphi(2n+1)\theta.f(2n+1)\theta,\]
\NFolio{I}{514}where \(p\) and \(q\) are integral functions of \(F(2n+1)\theta\), the first of degree \(\nu\) and the second of degree \(\nu-2\), at most, if we denote by \(\nu\) the highest exponent of \(F\theta\) in \(\psi\theta\).

By the first theorem we see without difficulty that the value of \(\varphi\left(\frac{\theta}{2n+1}\right)\), expressed as a function of \(\varphi\theta\), is
\[\varphi\left(\frac{\theta}{2n+1}\right)=\frac{1}{2n+1}\cdot\Sum{m}{0}{4n^2+4n}\sqrt[2n+1]{p_m+q_m.f\theta.F\theta},\]
where \(p_m\) and \(q_m\) are two integral functions of \(\varphi\theta\), the first odd and of degree \(2n+1\), the second even and of degree \(2n-2\). Moreover, these functions are determined by the equation
\[p_m^2-q_m^2(f\theta)^2.(F\theta)^2=(\varphi^2\theta-a_m^2)^{2n+1},\]
where \(a_m\) is a constant.

\Center{Christiania, August 27, 1828.}
\PaperStart{I-27}{2}{I, XXVII. A general property of transcendental functions}{1}
\NFolio{I}{515}\PaperNo{XXVII.}
\PaperTitle{Proof of a general property of a certain class of transcendental functions}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 4, Berlin 1829.}
\ShortRule
\emph{Theorem.} Let \(y\) be a function of \(x\) that satisfies an arbitrary irreducible equation of the form
\[0=p_0+p_1y+p_2y^2+\cdots+p_{n-1}y^{n-1}+y^n,\tag{1}\]
where \(p_0\), \(p_1\), \(p_2\), \(\ldots\) \(p_{n-1}\) are integral functions of the variable \(x\). Likewise let
\[0=q_0+q_1y+q_2y^2+\cdots+q_{n-1}y^{n-1}\tag{2}\]
be a similar equation, with \(q_0\), \(q_1\), \(q_2\), \(\ldots\) \(q_{n-1}\) also integral functions of \(x\), and suppose that the coefficients of the various powers of \(x\) in these functions are variable. We will denote these coefficients by \(a\), \(a'\), \(a''\) \(\ldots\) By the two equations (1) and (2), \(x\) is a function of \(a\), \(a'\), \(a''\), \(\ldots\) and we find its values by eliminating the quantity \(y\). Denote the result of the elimination by
\[\varrho=0,\tag{3}\]
so that \(\varrho\) contains only the variables \(x\), \(a\), \(a'\), \(a''\), \(\ldots\) Let \(\mu\) be the degree of this equation with respect to \(x\), and denote by
\[x_1, x_2, x_3, \ldots x_{\mu}\tag{4}\]
\NFolio{I}{516}its \(\mu\) roots, each of which is a function of \(a\), \(a'\), \(a''\), \(\ldots\) With this settled, if we put
\[\psi x=\int f(x,y)dx,\tag{5}\]
where \(f(x,y)\) denotes any \emph{rational} function of \(x\) and of \(y\), I say that the transcendental function \(\psi x\) has the general property expressed by the following equation:
\[\psi x_1+\psi x_2+\cdots+\psi x_{\mu}=u+k_1\log v_1+k_2\log v_2+\cdots+k_n\log v_n,\tag{6}\]
where \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_n\) are rational functions of \(a\), \(a'\), \(a''\), \(\ldots\), and \(k_1\), \(k_2\), \(\ldots\) \(k_n\) are constants.

\emph{Proof.} To establish this theorem it is enough to express the differential of the left-hand side of equation (6) as a function of \(a\), \(a'\), \(a''\), \(\ldots\); for it then reduces to a rational differential, as we will see. First, the two equations (1) and (2) give \(y\) as a rational function of \(x\), \(a\), \(a'\), \(a''\), \(\ldots\) Likewise, equation (3), \(\varrho=0\), gives for \(dx\) an expression of the form
\[dx=\alpha.da+\alpha'.da'+\alpha''.da''+\cdots,\]
where \(\alpha\), \(\alpha'\), \(\alpha''\), \(\ldots\) are rational functions of \(x\), \(a\), \(a'\), \(a''\), \(\ldots\) It follows that we can put the differential \(f(x,y)dx\) in the form
\[f(x,y)dx=\varphi x.da+\varphi_1x.da'+\varphi_2x.da''+\cdots,\]
where \(\varphi x\), \(\varphi_1x\), \(\ldots\) are rational functions of \(x\), \(a\), \(a'\), \(a''\), \(\ldots\) Integrating gives
\[\psi x=\int(\varphi x.da+\varphi_1x.da'+\cdots),\]
and from this, noting that this equation holds for each of the \(\mu\) values of \(x\), we get
\[\begin{aligned}&\psi x_1+\psi x_2+\cdots+\psi x_{\mu}\\={}&\int[(\varphi x_1+\varphi x_2+\cdots+\varphi x_{\mu})da+(\varphi_1x_1+\varphi_1x_2+\cdots+\varphi_1x_{\mu})da'+\cdots].\end{aligned}\tag{7}\]
In this equation the coefficients of the differentials \(da\), \(da'\), \(\ldots\) are rational functions of \(a\), \(a'\), \(a''\), \(\ldots\) and of \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\), but they are also symmetric in \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\). So by a known theorem we can express these functions rationally in terms of \(a\), \(a'\), \(a''\), \(\ldots\) and of the coefficients of the equation \(\varrho=0\). But these are themselves \NFolio{I}{517}rational functions of the variables \(a\), \(a'\), \(a''\), \(\ldots\), so in the end the coefficients of \(da\), \(da'\), \(da''\), \(\ldots\) in equation (7) are rational functions of these variables too. So, integrating, we have an equation of the form (6).

I will develop on another occasion the many applications of this theorem, which will shed light on the nature of the transcendental functions in question.

\Center{Christiania, January 6, 1829.}
\PaperStart{I-28}{2}{I, XXVIII. Outline of a theory of elliptic functions}{1}
\NFolio{I}{518}\PaperNo{XXVIII.}
\PaperTitle{Outline of a theory of elliptic functions}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 4, Berlin 1829.}
\ShortRule
\Head{\SecMark{I-28-s5}{Introduction.}Introduction.}
The theory of elliptic functions, created by Mr. Legendre, is one of the most interesting parts of analysis. Having tried, for my part, to give this theory new developments, I have, if I am not mistaken, arrived at several results that seem to me to deserve some attention. Above all, I have tried to make my investigations general by setting myself problems of wide scope. If I have not been fortunate enough to solve them completely, I have at least given means of doing so. Taken together, my investigations on this subject will form a work of some length, which circumstances have not yet allowed me to publish. I will therefore give here an outline of the method I followed, together with the general results to which it led me. This memoir will be divided into two parts.

In \emph{the first} I consider elliptic functions as indefinite integrals, without adding anything about the nature of the real or imaginary quantities of which they are composed. I will use the following notation:
\[\begin{aligned}\Delta(x,c)&=\pm\sqrt{(1-x^2)(1-c^2x^2)},\\\varpi(x,c)&=\int\frac{dx}{\Delta(x,c)},\\\varpi_0(x,c)&=\int\frac{x^2dx}{\Delta(x,c)}\end{aligned}\]
\NFolio{I}{519}\[\Pi(x,c,a)=\int\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta(x,c)}\]
so that
\[\varpi(x,c),\quad\varpi_0(x,c),\quad\Pi(x,c,a)\]
stand for the functions of the first, second, and third kind, in that order.

With this settled, I set myself this general problem: “Find all possible cases in which an equation of the form
\[\left\{\begin{aligned}&\alpha_1\varpi(x_1,c_1)+\alpha_2\varpi(x_2,c_2)+\cdots+\alpha_n\varpi(x_n,c_n)\\&+\alpha_1'\varpi_0(x_1',c_1')+\alpha_2'\varpi_0(x_2',c_2')+\cdots+\alpha_m'\varpi_0(x_m',c_m')\\&+\alpha_1''\Pi(x_1'',c_1'',a_1)+\alpha_2''\Pi(x_2'',c_2'',a_2)+\cdots+\alpha_{\mu}''\Pi(x_{\mu}'',c_{\mu}'',a_{\mu})\\&\quad=u+A_1\log v_1+A_2\log v_2+\cdots+A_{\nu}\log v_{\nu}\end{aligned}\right.\tag{a}\]
can be satisfied, where
\[\begin{gathered}\alpha_1,\alpha_2,\ldots\alpha_n;\quad\alpha_1',\alpha_2',\ldots\alpha_m';\\\alpha_1'',\alpha_2'',\ldots\alpha_{\mu}'';\quad A_1,A_2,\ldots A_{\nu}\end{gathered}\]
are constant quantities; \(x_1\), \(x_2\), \(\ldots\) \(x_n\); \(x_1'\), \(x_2'\), \(\ldots\) \(x_m'\); \(x_1''\), \(x_2''\), \(\ldots\) \(x_{\mu}''\) are \emph{variables} linked by \emph{algebraic} equations; and \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_{\nu}\) are \emph{algebraic} functions of these variables.”

I first establish the fundamental properties of elliptic functions, that is, those concerning their summation, by a particular method that applies just as easily to infinitely many other, more complicated transcendental functions. With these fundamental properties to build on, I then consider the equation in all its generality. I take the first step by proving a general theorem on the form that can be given to the integral of any algebraic function, assuming that this integral is expressible by \emph{algebraic}, \emph{logarithmic}, and \emph{elliptic} functions. This theorem is of great use throughout the integral calculus because of its great generality.

From it I deduce the following theorem as a corollary:

“If \(\int\frac{rdx}{\Delta(x,c)}\), where \(r\) is any rational function of \(x\), is expressible by algebraic and logarithmic functions and by elliptic functions \(\psi\), \(\psi_1\), \(\psi_2\), \(\ldots\), we can always suppose that
\[\begin{aligned}\int\frac{rdx}{\Delta(x,c)}&=p\Delta(x,c)+\alpha\psi(y)+\alpha'\psi_1(y_1)+\alpha''\psi_2(y_2)+\cdots\\&\quad\cdots+A_1\log\frac{q_1+q_1'\Delta(x,c)}{q_1-q_1'\Delta(x,c)}+A_2\log\frac{q_2+q_2'\Delta(x,c)}{q_2-q_2'\Delta(x,c)}+\cdots,\end{aligned}\tag{b}\]
\NFolio{I}{520}where all the quantities \(p\), \(q_1\), \(q_2\), \(\ldots\) \(q_1'\), \(q_2'\), \(\ldots\) \(y\), \(y_1\), \(y_2\), \(\ldots\) are \emph{rational functions} of \(x\)”\Fn{This theorem also holds if \(\Delta(x,c)\) is the square root of an integral function of \emph{any} degree.}.

From this theorem I then draw the following one:

“If any equation of the form (\emph{a}) holds, and if we denote by \(c\) any one of the moduli that occur in it, then among the other moduli there is at least one, \(c'\), such that we can satisfy the differential equation
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}\]
by taking \(y\) to be a \emph{rational} function of \(x\), and vice versa.”

These theorems are very important in the theory of elliptic functions. They reduce the general problem to finding the most general solution of the equation
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)},\]
or to transforming functions of the first kind. I give the complete solution of this problem and then deduce from it the general transformation of functions of the first kind. I show that the moduli must be linked by an algebraic equation. We need only consider the case in which the degree of the function \(y\) is a prime number, including unity. If this degree is denoted by \(\mu\), \(c'\) can have \(6(\mu+1)\) different values, except for \(\mu=1\), when this number drops to 6.

\emph{The second part} deals with functions whose moduli are real and less than unity. In place of the functions \(\varpi(x,c)\), \(\varpi_0(x,c)\), \(\Pi(x,c,a)\) I introduce three others, starting with the function \(\lambda(\theta)\), determined by the equation
\[\theta=\int_0^{\lambda\theta}\frac{dx}{\Delta(x,c)}.\]
This is the inverse of the function of the first kind. Putting \(x=\lambda\theta\) in the expressions for \(\varpi_0(x,c)\), \(\Pi(x,c,a)\) gives them the form
\[\begin{aligned}\varpi_0(x,c)&=\int\lambda^2\theta.d\theta;\\\Pi(x,c,a)&=\int\frac{d\theta}{1-\frac{\lambda^2\theta}{a^2}}\cdot.\end{aligned}\]
\NFolio{I}{521}In this form elliptic functions have very remarkable properties and are much easier to deal with. It is above all the function \(\lambda\theta\) that deserves particular attention. This function was the subject of a memoir published in volumes II and III of this journal\Fn{Memoir XVI in this edition.}, where I was the first to prove some of its fundamental properties. More of them will be found in the present memoir. I will briefly indicate some of the results I have reached:

1. The function \(\lambda\theta\) has the remarkable property of being periodic in two different ways, namely, not only for real values of the variable but also for imaginary values. Indeed, if we put, for brevity,
\[\frac{\varpi}{2}=\int_0^1\frac{dx}{\Delta(x,c)},\quad\frac{\omega}{2}=\int_0^1\frac{dx}{\Delta(x,b)},\]
where \(b=\sqrt{1-c^2}\) and \(\sqrt{-1}=i\), we have
\[\lambda(\theta+2\varpi)=\lambda\theta;\quad\lambda(\theta+\omega i)=\lambda\theta.\]

2. The function \(\lambda\theta\) takes the values zero and infinity for infinitely many real and imaginary values of \(\theta\):
\[\lambda(m\varpi+n\omega i)=0,\quad\lambda[m\varpi+(n+\frac{1}{2})\omega i]=\frac{1}{0},\tag{c}\]
where \(m\) and \(n\) are arbitrary integers, positive or negative. Likewise we have
\[\lambda\theta'=\lambda\theta\]
if
\[\theta'=(-1)^m\theta+m\varpi+n\omega i;\]
this relation is necessary.

3. The fundamental property of \(\lambda\theta\) is expressed by the equation
\[\lambda(\theta'+\theta).\lambda(\theta'-\theta)=\frac{\lambda^2\theta'-\lambda^2\theta}{1-c^2\lambda^2\theta.\lambda^2\theta'},\]
where \(\theta'\) and \(\theta\) are arbitrary variables, real or imaginary.

4. The function \(\lambda\theta\) can be expanded into factors and into fractions in many ways. For example, if we put, for brevity,
\[q=e^{-\frac{\omega}{\varpi}\pi},\quad p=e^{-\frac{\varpi}{\omega}\pi},\]
\NFolio{I}{522}we have
\[\begin{aligned}\lambda(\theta\varpi)&=\frac{2}{\sqrt{c}}\sqrt[4]{q}.\sin(\pi\theta)\frac{[1-2q^2\cos(2\theta\pi)+q^4][1-2q^4\cos(2\theta\pi)+q^8]\ldots}{[1-2q\cos(2\theta\pi)+q^2][1-2q^3\cos(2\theta\pi)+q^6]\ldots}\\&=\frac{4\sqrt{q}}{c}\cdot\frac{\pi}{\varpi}\cdot\left(\frac{1}{1-q}\sin(\theta\pi)+\frac{q}{1-q^3}\sin(3\theta\pi)+\frac{q^2}{1-q^5}\sin(5\theta\pi)+\cdots\right),\\\lambda\left(\frac{\varpi}{2}-\theta\omega\right)&=\frac{1}{\sqrt{c}}\cdot\frac{(1-pe^{-2\pi\theta})(1-pe^{2\pi\theta})(1-p^3e^{-2\pi\theta})(1-p^3e^{2\pi\theta})\ldots}{(1+pe^{-2\pi\theta})(1+pe^{2\pi\theta})(1+p^3e^{-2\pi\theta})(1+p^3e^{2\pi\theta})\ldots}\cdot.\end{aligned}\]
The functions of the second and third kind can be expressed in a similar way. The two preceding formulas are essentially the same as formulas (\emph{c}).

5. One of the most fruitful properties of the function \(\lambda\theta\) is the following: [For brevity we have put \(\Delta\theta=\pm\sqrt{(1-\lambda^2\theta)(1-c^2\lambda^2\theta)}\)].

“If the equation
\[(\lambda\theta)^{2n}+a_{n-1}(\lambda\theta)^{2n-2}+\cdots+a_1(\lambda\theta)^2+a_0=[b_0\lambda\theta+b_1(\lambda\theta)^3+\cdots+b_{n-2}(\lambda\theta)^{2n-3}]\Delta\theta\]
is satisfied when \(\theta\) is replaced by \(2n\) quantities \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{2n}\) such that \(\lambda^2\theta_1\), \(\lambda^2\theta_2\), \(\ldots\) \(\lambda^2\theta_{2n}\) are all different, we always have
\[\begin{gathered}\lambda(\theta_1+\theta_2+\cdots+\theta_{2n})=0,\\-\lambda(\theta_{2n})=+\lambda(\theta_1+\theta_2+\cdots+\theta_{2n-1})=\frac{-a_0}{\lambda\theta_1.\lambda\theta_2\ldots\lambda\theta_{2n-1}};\end{gathered}\]
the coefficients \(a_0\), \(a_1\), \(\ldots\), \(b_0\), \(b_1\), \(\ldots\) may be arbitrary, and it is easy to see that we can choose them so that \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{2n-1}\) are given.”

Here is another, more general property:

“If we put
\[p^2-q^2(1-x^2)(1-c^2x^2)=A(x-\lambda\theta_1)(x-\lambda\theta_2)\ldots(x-\lambda\theta_{\mu}),\]
where \(p\) and \(q\) are any integral functions of the \emph{indeterminate} \(x\), we can always choose the quantities \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{\mu}\) so that the expression
\[\lambda(\theta_1+\theta_2+\theta_3+\cdots+\theta_{\mu})\]
is equal to zero or infinity.”

Thus, for example, if
\[p^2-q^2(1-x^2)(1-c^2x^2)=A(x^2-\lambda^2\theta)^{\mu},\tag{d}\]
\NFolio{I}{523}one of the functions \(p\) and \(q\) being even and the other odd, we have:

1) if \(p\) is even:
\[\begin{aligned}&\lambda(\mu\theta)=0,\quad\text{if }\mu\text{ is even and}\\&\lambda(\mu\theta)=\frac{1}{0},\quad\text{if }\mu\text{ is odd;}\end{aligned}\]

2) if \(p\) is odd:
\[\begin{aligned}&\lambda(\mu\theta)=0,\quad\text{if }\mu\text{ is odd and}\\&\lambda(\mu\theta)=\frac{1}{0},\quad\text{if }\mu\text{ is even.}\end{aligned}\]

It also follows that if equation (\emph{d}) holds, we always have
\[\lambda\theta=\lambda\left(\frac{m\varpi+\frac{1}{2}n\omega i}{\mu}\right),\]
where \(m\) and \(n\) are integers less than \(\mu\).

6. There are very remarkable relations between the quantities \(\lambda\left(\frac{m\varpi+n\omega i}{2\mu+1}\right)\) and the \((2\mu+1)\)th roots of unity. Namely, if we put, for brevity,
\[\delta=\cos\frac{2\pi}{2\mu+1}+\sqrt{-1}.\sin\frac{2\pi}{2\mu+1},\]
then whatever the integers \(m\) and \(\mu\) may be, we have
\[\begin{aligned}0&=\lambda\left(\frac{2m\varpi}{2\mu+1}\right)+\delta^k.\lambda\left(\frac{2m\varpi+\omega i}{2\mu+1}\right)+\delta^{2k}.\lambda\left(\frac{2m\varpi+2\omega i}{2\mu+1}\right)+\delta^{3k}.\lambda\left(\frac{2m\varpi+3\omega i}{2\mu+1}\right)\\&\quad+\cdots+\delta^{2\mu k}.\lambda\left(\frac{2m\varpi+2\mu\omega i}{2\mu+1}\right),\\0&=\lambda\left(\frac{m\omega i}{2\mu+1}\right)+\delta^{k'}.\lambda\left(\frac{2\varpi+m\omega i}{2\mu+1}\right)+\delta^{2k'}.\lambda\left(\frac{4\varpi+m\omega i}{2\mu+1}\right)+\delta^{3k'}.\lambda\left(\frac{6\varpi+m\omega i}{2\mu+1}\right)\\&\quad+\cdots+\delta^{2\mu k'}.\lambda\left(\frac{4\mu\varpi+m\omega i}{2\mu+1}\right).\end{aligned}\]
Moreover, all the quantities \(\lambda\left(\frac{m\varpi+n\omega i}{2\mu+1}\right)\) are roots of the same equation of degree \((2\mu+1)^2\), whose coefficients are rational functions of \(c^2\).

7. If the function
\[\int\frac{dx}{\Delta(x,c)},\]
whose modulus \(c\) is real and less than unity, can be transformed into another function
\[\varepsilon\int\frac{dy}{\Delta(y,c')},\]
\NFolio{I}{524}whose modulus \(c'\) is real or imaginary, by taking \(y\) to be some algebraic function of \(x\), no matter which, then the modulus \(c'\) must be determined by one of the two equations
\[\begin{aligned}\sqrt[4]{c'}&=\sqrt{2}.\sqrt[8]{q_1}\cdot\frac{(1+q_1^2)(1+q_1^4)(1+q_1^6)\ldots}{(1+q_1)(1+q_1^3)(1+q_1^5)\ldots},\\\sqrt[4]{c'}&=\frac{1-q_1}{1+q_1}\cdot\frac{1-q_1^3}{1+q_1^3}\cdot\frac{1-q_1^5}{1+q_1^5}\cdots,\end{aligned}\]
where \(q_1=q^{\mu}\) with \(\mu\) rational; or, what amounts to the same thing,
\[q_1=e^{\left(-\mu\frac{\omega}{\varpi}+\mu'i\right)\pi},\]
where \(\mu\) and \(\mu'\) are arbitrary rational numbers.

8. The theory of transformation becomes very easy with the help of the simplest properties of the function \(\lambda\theta\). To give an example, let us set the following problem: satisfy the equation
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}\]
in the most general way, assuming that \(c\) and \(c'\) are less than unity and that \(y\) is a rational function of \(x\), real or imaginary.

Let \(x=\lambda\theta\) and \(y=\lambda'\theta'\), where \(\lambda'\) denotes the function corresponding to the modulus \(c'\). The differential equation then becomes \(d\theta'=\varepsilon d\theta\), which gives
\[\theta'=\varepsilon\theta+a,\]
where \(a\) is a constant. With this settled, let
\[y=\frac{\varphi x}{fx};\]
we have
\[\lambda'(\varepsilon\theta+a)=\frac{\varphi(\lambda\theta)}{f(\lambda\theta)}\cdot.\]
If we put \(\theta+2\varpi\), \(\theta+\omega i\) in place of \(\theta\), \(\lambda\theta\) does not change value, so we must have
\[\begin{aligned}\lambda'(\varepsilon\theta+2\varepsilon\varpi+a)&=\lambda'(\varepsilon\theta+a),\\\lambda'(\varepsilon\theta+\varepsilon\omega i+a)&=\lambda'(\varepsilon\theta+a).\end{aligned}\]
So if we denote by \(\varpi'\) and \(\omega'\) the values of \(\varpi\) and \(\omega\) corresponding to the modulus \(c'\), we have by equation (2): \NFolio{I}{525}\[\begin{aligned}2\varepsilon\varpi&=2m\varpi'+n\omega'i,\\\varepsilon\omega i&=2m'\varpi'+n'\omega'i,\end{aligned}\]
which gives
\[\varepsilon=m.\frac{\varpi'}{\varpi}+\frac{n}{2}\cdot\frac{\omega'}{\varpi}i=n'\frac{\omega'}{\omega}-2m'\frac{\varpi'}{\omega}i;\]
so
\[m\frac{\varpi'}{\varpi}=n'\frac{\omega'}{\omega},\quad\frac{n}{2}\cdot\frac{\omega'}{\varpi}=-2m'\frac{\varpi'}{\omega},\]
or
\[\frac{\varpi'}{\omega'}=\frac{n'}{m}\cdot\frac{\varpi}{\omega}=-\frac{n}{4m'}\cdot\frac{\omega}{\varpi}\cdot.\]
Now, if \(c\) is indeterminate, this equation cannot hold unless either \(n=0\), \(m'=0\), or \(n'=0\), \(m=0\). In the first case \(\varepsilon\) is real and equal to
\[m\frac{\varpi'}{\varpi}=n'\frac{\omega'}{\omega},\]
and in the second case \(\varepsilon\) is imaginary and equal to
\[\frac{n}{2}\cdot\frac{\omega'}{\varpi}i=-2m'\frac{\varpi'}{\omega}i.\]
Let us suppose that \(\varepsilon\) is real. We then have this theorem:

“If two real functions can be transformed into one another, this relation must hold among the complete functions \(\varpi\), \(\omega\), \(\varpi'\), \(\omega'\):
\[\frac{\varpi'}{\omega'}=\frac{n'}{m}\cdot\frac{\varpi}{\omega},\]
where \(n'\) and \(m\) are integers.”

It can be proved that if this condition is met, the equation
\[\int\frac{dy}{\Delta(y,c')}=m\frac{\varpi'}{\varpi}\int\frac{dx}{\Delta(x,c)}\cdot\]
can in fact be satisfied. Nothing is easier than finding the expression for \(y\). We need only find the roots of the two equations \(\varphi x=0\), \(fx=0\).

Let \(\lambda\delta\) denote any root of the first equation and \(\lambda\delta'\) any root of the second. To find \(\delta\) and \(\delta'\) we have these two equations:
\[\lambda'(\varepsilon\delta+a)=0,\quad\lambda'(\varepsilon\delta'+a)=\frac{1}{0},\]
which give \NFolio{I}{526}\[\delta=-\frac{a}{\varepsilon}+\frac{k}{\varepsilon}\varpi'+\frac{k'}{\varepsilon}\omega'i;\quad\delta'=-\frac{a}{\varepsilon}+\frac{k}{\varepsilon}\varpi'+(k'+\frac{1}{2})\frac{\omega'}{\varepsilon}i,\]
that is,
\[\delta=-\frac{a}{\varepsilon}+\frac{k}{m}\varpi+\frac{k'}{n'}\omega i;\quad\delta'=-\frac{a}{\varepsilon}+\frac{k}{m}\varpi+(k'+\frac{1}{2})\frac{\omega}{n'}i,\]
where \(k\) and \(k'\) are integers. To find \(a\), we need only note that \(\lambda\theta\) does not change value when we put \(\varpi-\theta\) in place of \(\theta\). So we have
\[\lambda'(\varepsilon\varpi-\varepsilon\theta+a)=\lambda'(\varepsilon\theta+a),\]
which gives
\[a=\frac{1}{2}[(2\mu+1-m)\varpi'+\mu'\omega'i].\]
When \(m\) is odd, we can always set \(a=0\).

Once we know the values of \(\delta\) and \(\delta'\), we immediately have the roots of the two equations \(\varphi x=0\), \(fx=0\), and hence the expressions for the functions \(\varphi x\) and \(fx\) as products of factors. The simplest formulas correspond to the cases \(m=1\) or \(n'=1\), and they are the only ones needed, as is easy to see from the equation \(\frac{\varpi'}{\omega'}=\frac{n'}{m}\cdot\frac{\varpi}{\omega}\cdot\) We can also use the expressions given above for the function \(\lambda\theta\) in infinite products. I showed this in a memoir that was sent to Mr. Schumacher for publication in his journal\Fn{Memoir XX in this edition.}.

9. The case in which a modulus \(c\) can be transformed into its complement \(\sqrt{1-c^2}=b\) deserves particular attention. By the equation \(\frac{\varpi'}{\omega'}=\frac{n}{m}\cdot\frac{\varpi}{\omega}\), we then have
\[\frac{\varpi}{\omega}=\sqrt{\frac{m}{n}}\quad\text{and}\quad\frac{dy}{\Delta(y,b)}=\sqrt{mn}\frac{dx}{\Delta(x,c)}\cdot.\]
The modulus \(c\) is determined by an algebraic equation that seems to be solvable by radicals; at least it is so if \(\frac{m}{n}\) is a perfect square. In all cases it is easy to express \(c\) by infinite products. Indeed, if \(\frac{\varpi}{\omega}=\sqrt{\frac{m}{n}}\), we have \NFolio{I}{527}\[\begin{aligned}\sqrt[4]{c}=\sqrt{2}.e^{-\frac{1}{8}\pi\sqrt{\frac{n}{m}}}.&\frac{\left(1+e^{-2\pi\sqrt{\frac{n}{m}}}\right)\left(1+e^{-4\pi\sqrt{\frac{n}{m}}}\right)\ldots}{\left(1+e^{-\pi\sqrt{\frac{n}{m}}}\right)\left(1+e^{-3\pi\sqrt{\frac{n}{m}}}\right)\ldots}\\=&\frac{\left(1-e^{-\pi\sqrt{\frac{m}{n}}}\right)\left(1-e^{-3\pi\sqrt{\frac{m}{n}}}\right)\ldots}{\left(1+e^{-\pi\sqrt{\frac{m}{n}}}\right)\left(1+e^{-3\pi\sqrt{\frac{m}{n}}}\right)\ldots}.\end{aligned}\]
If two moduli \(c'\) and \(c\) can be transformed into one another, they are linked by an algebraic relation. In general it does not seem possible to use this relation to find \(c'\) in terms of \(c\) by means of radicals\Fn{For example, when \(y\) is of the form
\[y=\sqrt{\frac{c^5}{c'}}\cdot\frac{x(a^2-x^2)(a_1^2-x^2)}{(1-c^2a^2x^2)(1-c^2a_1^2x^2)},\]
the equation relating \(c'\) and \(c\) is of the sixth degree. Now I have succeeded in proving rigorously that if an equation of the sixth degree is solvable by means of \emph{radicals,} one of two things must happen: either the equation can be decomposed into two equations of the third degree whose coefficients depend on an equation of the second degree, or it can be decomposed into three equations of the second degree whose coefficients are determined by an equation of the third degree. The equation relating \(c'\) and \(c\) scarcely seems to admit such a decomposition.}, but it is remarkable that this is always possible if \(c\) can be transformed into its complement, for example if \(c^2=\frac{1}{2}\).

Moreover, modular equations have the remarkable property that all their roots can be expressed \emph{rationally} in terms of two of them. Likewise, all the roots can be expressed in terms of one of them by means of radicals.

10. The function \(\lambda\theta\) can be expanded as follows:
\[\lambda\theta=\frac{\theta+a\theta^3+a'\theta^5+\cdots}{1+b'\theta^4+b''\theta^6+\cdots},\]
where the numerator and denominator are series that always converge. If we put
\[\begin{aligned}\varphi\theta&=\theta+a\theta^3+a'\theta^5+\cdots\\f\theta&=1+b'\theta^4+b''\theta^6+\cdots,\end{aligned}\]
these two functions have the property expressed by the two equations \NFolio{I}{528}\[\begin{aligned}\varphi(\theta'+\theta).\varphi(\theta'-\theta)&=(\varphi\theta'.f\theta)^2-(\varphi\theta.f\theta')^2,\\f(\theta'+\theta).f(\theta'-\theta)&=(f\theta.f\theta')^2-c^2(\varphi\theta.\varphi\theta')^2,\end{aligned}\]
where \(\theta'\) and \(\theta\) are two independent variables. For example, if we put \(\theta'=\theta\), we have
\[f(2\theta)=(f\theta)^4-c^2(\varphi\theta)^4.\]
These functions have many remarkable properties.

11. The formulas given above hold, with some restrictions, if the modulus \(c\) is arbitrary, real or imaginary.

\ShortRule
\Head{\SecMark{I-28-s41}{FIRST PART. ELLIPTIC FUNCTIONS IN GENERAL.}FIRST PART.}
\Head{ELLIPTIC FUNCTIONS IN GENERAL.}
\ShortRule
\Head{\SecMark{I-28-s44}{CHAPTER I. General properties of elliptic functions.}CHAPTER I.}
\Head{\emph{General properties of elliptic functions.}}
Elliptic functions have, as we know, this remarkable property: the sum of any number of functions can be expressed by a single function of the same kind, with the addition of a certain \emph{algebraic} and \emph{logarithmic} expression. The discovery of this property is due, if I am not mistaken, to Mr. Legendre. The proof given by this eminent mathematician rests on the algebraic integration of the differential equation
\[\frac{dy}{\sqrt{\alpha+\beta y+\gamma y^2+\delta y^3+\varepsilon y^4}}=\frac{dx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}}\cdot.\]
The aim of this chapter is to prove this property of elliptic functions, but from considerations different from Mr. Legendre's.

\Head{\SecMark{I-28-s47}{§ 1. Proof of a fundamental theorem.}§ 1.}
\Head{\emph{Proof of a fundamental theorem.}}
We will begin by establishing a general theorem that will serve as the \NFolio{I}{529}foundation for everything set out in this memoir and that at the same time expresses a very remarkable property of elliptic functions.

\emph{Theorem} I. Let \(fx\) and \(\varphi x\) be any two \emph{integral} functions of \(x\), one even and the other odd, and suppose that their coefficients are variable. With this settled, if we decompose the even integral function
\[(fx)^2-(\varphi x)^2(\Delta x)^2\]
into factors of the form \(x^2-x_1^2\), so that
\[(fx)^2-(\varphi x)^2(\Delta x)^2=A(x^2-x_1^2)(x^2-x_2^2)(x^2-x_3^2)\ldots(x^2-x_{\mu}^2),\tag{1}\]
where \(A\) is independent of the indeterminate \(x\), I say that we have
\[\Pi x_1+\Pi x_2+\Pi x_3+\cdots+\Pi x_{\mu}=C-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a},\tag{2}\]
where \(a\) denotes the parameter of the function \(\Pi x\), so that
\[\Pi x=\int\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta x}\cdot.\tag{3}\]
The quantity \(C\) is the constant of integration.

\emph{Proof.} Suppose first that all the coefficients of the various powers of \(x\) in the functions \(fx\) and \(\varphi x\) are the independent variables. Then all the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\) are obviously unequal and are functions of these variables. If we denote any one of them by \(x\), equation (1) gives
\[(fx)^2-(\varphi x)^2(\Delta x)^2=0,\tag{4}\]
which gives
\[fx+\varphi x.\Delta x=0.\tag{5}\]
With this settled, let us put, for brevity,
\[\psi x=(fx)^2-(\varphi x)^2(\Delta x)^2,\]
and denote by \(\psi'x\) the derivative of this function with respect to \(x\) alone. Similarly, let the symbol \(\delta\) denote differentiation with respect to the independent variables alone. Then, on differentiating equation (4), we get
\[\psi'x.dx+2fx.\delta fx-2\varphi x.\delta\varphi x.(\Delta x)^2=0;\]
but by equation (5) we have \NFolio{I}{530}\[\begin{aligned}fx&=-\varphi x.\Delta x,\\\varphi x(\Delta x)^2&=-fx.\Delta x,\end{aligned}\]
so substitution gives
\[\psi'x.dx-2\Delta x(\varphi x.\delta fx-fx.\delta\varphi x)=0.\]
Dividing by \(\left(1-\frac{x^2}{a^2}\right)\Delta x\), we get
\[\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta x}=\frac{2(\varphi x.\delta fx-fx.\delta\varphi x)}{\left(1-\frac{x^2}{a^2}\right)\psi'x},\]
and integrating gives
\[\Pi x=\int\frac{2(\varphi x.\delta fx-fx.\delta\varphi x)}{\left(1-\frac{x^2}{a^2}\right)\psi'x}\cdot.\]
Now if we put \(x=x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\), add the results, and set, for brevity,
\[2(\varphi x.\delta fx-fx.\delta\varphi x)=\theta x,\]
we get
\[\begin{aligned}&\Pi x_1+\Pi x_2+\cdots+\Pi x_{\mu}\\&\quad=\int\left(\frac{\theta x_1}{\left(1-\frac{x_1^2}{a^2}\right)\psi'x_1}+\frac{\theta x_2}{\left(1-\frac{x_2^2}{a^2}\right)\psi'x_2}+\cdots+\frac{\theta x_{\mu}}{\left(1-\frac{x_{\mu}^2}{a^2}\right)\psi'x_{\mu}}\right)\cdot.\end{aligned}\tag{6}\]
Now \(\theta x\) is an integral function of \(x\) whose degree is obviously less than that of the function \(\psi x\), so by a known theorem on decomposing rational functions into partial fractions, the right-hand side reduces to
\[\int\frac{a\theta a}{2\psi a},\]
or, on substituting the values of \(\theta a\) and \(\psi a\), to
\[a\int\frac{\varphi a.\delta fa-fa.\delta\varphi a}{(fa)^2-(\varphi a)^2(\Delta a)^2}\cdot.\]
This integral is easy to find. Indeed, since \(\Delta a\) is constant, integrating by the usual rules gives
\[C-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a},\]
where \(C\) is the constant of integration. Putting this function in place of the right-hand side of equation (6) gives exactly the formula (2) that we had to prove.

\NFolio{I}{531}The property of the function \(\Pi(x)\) expressed by formula (2) is all the more remarkable because it still holds if we suppose that the function \(\Delta x\) is the square root of any even integral function of \(x\). For the preceding proof rests on this property alone of the function \(\Delta x\). We thus have a general property of a very broad class of transcendental functions\Fn{See a memoir on this subject in vol. III, p. 313, of this journal. A much more general theorem can be found in vol. IV, p. 200.}.

Now that formula (2) has been proved for the case in which the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\) are unequal, it is obvious that it still holds if we impose any relations among the independent variables that may make several of the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\) equal.

Note that the signs of the radicals \(\Delta x_1\), \(\Delta x_2\), \(\ldots\) \(\Delta x_{\mu}\) are not arbitrary. They must be chosen to satisfy equations
\[fx_1+\varphi x_1.\Delta x_1=0,\quad fx_2+\varphi x_2.\Delta x_2=0,\ldots fx_{\mu}+\varphi x_{\mu}.\Delta x_{\mu}=0,\tag{7}\]
which follow from equation (5) on putting the values \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\) in place of \(x\).

Formula (2) expresses a property of the function of the third kind \(\Pi(x)\). Now nothing is easier than to deduce similar properties for the functions
\[\varpi x=\int\frac{dx}{\Delta x}\quad\text{and}\quad\varpi_0x=\int\frac{x^2dx}{\Delta x}\cdot.\tag{8}\]
First, if we make \(a\) infinite, we have \(\Pi x=\varpi x\); but it is clear that the logarithmic part of formula (2) vanishes in this case. The right-hand side therefore reduces to a constant, and consequently we have
\[\varpi x_1+\varpi x_2+\cdots+\varpi x_{\mu}=C.\tag{9}\]
Likewise, if we expand both sides of equation (2) in ascending powers of \(\frac{1}{a}\) and compare the coefficients of \(\frac{1}{a^2}\) on the two sides, we have
\[\varpi_0x_1+\varpi_0x_2+\cdots+\varpi_0x_{\mu}=C-p,\tag{10}\]
where \(p\) is an \emph{algebraic} function of the variables, namely the coefficient of \(\frac{1}{a^2}\) in the expansion of the function \NFolio{I}{532}\[\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}\]
in ascending powers of \(\frac{1}{a}\cdot\)

By formulas (2, 9, 10), it is clear that if we denote by \(\psi x\) any function of the form
\[\left\{\begin{aligned}&\quad\psi x=\int\left\{A+Bx^2+\frac{\alpha}{1-\frac{x^2}{a^2}}+\frac{\alpha_1}{1-\frac{x^2}{a_1^2}}+\cdots+\frac{\alpha_{\nu}}{1-\frac{x^2}{a_{\nu}^2}}\right\}\frac{dx}{\Delta x},\\&\text{we have}\\&\quad\psi x_1+\psi x_2+\cdots+\psi x_{\mu}=C-B.p-\frac{\alpha a}{2\Delta a}\log\frac{fa+\varphi a\Delta a}{fa-\varphi a\Delta a}\\&\quad\quad-\frac{\alpha_1a_1}{2\Delta a_1}\log\frac{fa_1+\varphi a_1\Delta a_1}{fa_1-\varphi a_1\Delta a_1}-\cdots-\frac{\alpha_{\nu}a_{\nu}}{2\Delta a_{\nu}}\log\frac{fa_{\nu}+\varphi a_{\nu}\Delta a_{\nu}}{fa_{\nu}-\varphi a_{\nu}\Delta a_{\nu}}\cdot.\end{aligned}\right.\tag{11}\]
We see that this equation holds whatever the constant \(A\) may be.

\Head{\SecMark{I-28-s57}{§ 2. Fundamental property of elliptic functions, deduced from the preceding formulas.}§ 2.}
\Head{\emph{Fundamental property of elliptic functions, deduced from the preceding formulas.}}
In what precedes, we have treated the quantities \(x_1\), \(x_2\), \(x_3\), \(\ldots\) \(x_{\mu}\) as functions of the variable coefficients in \(fx\) and \(\varphi x\). Suppose now that we choose these coefficients so that a certain number of the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\) take given but variable values. Let
\[x_1,x_2,\ldots x_m\]
be independent variables. Then the coefficients in \(fx\), \(\varphi x\) become functions of these quantities. When we substitute them into the equation
\[(fx)^2-(\varphi x)^2(\Delta x)^2=0,\]
the left-hand side is divisible by the product
\[(x^2-x_1^2)(x^2-x_2^2)\cdots(x^2-x_m^2),\]
and setting the quotient equal to zero gives an equation of degree \(\mu-m\) in \(x^2\), whose roots are the \(\mu-m\) quantities
\[x_{m+1}^2,x_{m+2}^2,\ldots x_{\mu}^2,\]
which are therefore algebraic functions of \(x_1\), \(x_2\), \(\ldots\) \(x_m\).

\NFolio{I}{533}The simplest and most important case is the one in which the number \(\mu-m\) has its smallest possible value. To reach this minimum, we must give the functions \(fx\) and \(\varphi x\) the most general form for which the equation \((fx)^2-(\varphi x)^2(\Delta x)^2=0\) has degree \(2\mu\).

It is easy to see that the largest number of coefficients we can introduce into \(fx\) and \(\varphi x\) is \(\mu\). But since the form of equations (7) allows us to take one of these coefficients equal to unity without losing generality, we really have only \(\mu-1\) indeterminates. So we can set \(m=\mu-1\), and all the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu}\) except one are independent variables. This gives us at once the fundamental property of elliptic functions mentioned at the beginning of the chapter.

There are two different cases to consider, depending on whether \(\mu\) is even or odd.

\emph{First case, when \(\mu\) is even and equal to} \(2n\).

\emph{A.} If the function \(fx\) is even and \(\varphi x\) odd, it is clear that \(fx\) must have degree \(2n\), and \(\varphi x\) degree \(2n-3\). So let us put
\[\left\{\begin{aligned}fx&=a_0+a_1x^2+a_2x^4+\cdots+a_{n-1}x^{2n-2}+x^{2n},\\\varphi x&=(b_0+b_1x^2+b_2x^4+\cdots+b_{n-2}x^{2n-4})x\end{aligned}\right.\tag{12}\]
and
\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=(x^2-x_1^2)(x^2-x_2^2)\ldots(x^2-x_{2n-1}^2)(x^2-y^2),\tag{13}\]
where we have put \(y\) in place of \(x_{2n}\), which is a function of the variables \(x_1\), \(x_2\), \(\ldots\) \(x_{2n-1}\). The coefficients \(a_0\), \(a_1\), \(a_2\), \(\ldots\) \(a_{n-1}\), \(b_0\), \(b_1\), \(\ldots\) \(b_{n-2}\) are determined as functions of \(x_1\), \(x_2\), \(\ldots\) by the \(\mu-1\) equations (7), namely:
\[fx_1+\varphi x_1.\Delta x_1=0,\quad fx_2+\varphi x_2.\Delta x_2=0,\ldots fx_{2n-1}+\varphi x_{2n-1}.\Delta x_{2n-1}=0.\tag{13'}\]
These equations are linear in the unknowns, so they give the unknowns as \emph{rational} functions of the quantities
\[x_1,x_2,\ldots x_{2n-1},\quad\Delta x_1,\Delta x_2,\ldots\Delta x_{2n-1}.\]
It is clear that the radicals \(\Delta x_1\), \(\Delta x_2\), \(\ldots\) \(\Delta x_{2n-1}\) can be given arbitrary signs.

To find the value of \(y\), let us put \(x=0\) in equation (13). This gives
\[a_0^2=x_1^2x_2^2\ldots x_{2n-1}^2.y^2,\]
from which we get \NFolio{I}{534}\[y=-\frac{a_0}{x_1.x_2\ldots x_{2n-1}}\cdot.\tag{14}\]
The quantity \(y\) is therefore a rational function of the variables \(x_1\), \(x_2\), \(\ldots\) and of the corresponding radicals. If \(y\) now has this value and if we also set
\[\Delta x_{2n}=-\Delta y,\]
formulas (2, 9, 10) give
\[\left\{\begin{aligned}\varpi x_1+\varpi x_2+\cdots+\varpi x_{2n-1}&=\varpi y+C,\\\varpi_0x_1+\varpi_0x_2+\cdots+\varpi_0x_{2n-1}&=\varpi_0y-b_{n-2}+C,\\\Pi x_1+\Pi x_2+\cdots+\Pi x_{2n-1}&=\Pi y-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}+C.\end{aligned}\right.\tag{15}\]
As for the functions \(\varpi y\), \(\varpi_0y\), \(\Pi y\), be sure to note that the sign of the radical \(\Delta y\) is not always the same. It is determined in every case by the last of equations (7), which becomes, when we put \(x_{2n}\) and \(\Delta x_{2n}\) equal to their values \(y\) and \(-\Delta y\),
\[fy-\varphi y.\Delta y=0.\]
From this we get
\[\Delta y=\frac{fy}{\varphi y},\tag{16}\]
which shows that the radical \(\Delta y\), like \(y\), is a \emph{rational} function of the quantities \(x_1\), \(x_2\), \(\ldots\) \(\Delta x_1\), \(\Delta x_2\) \(\ldots\).

The function \(y\) has the property of vanishing at the same time as the variables \(x_1\), \(x_2\), \(\ldots\) \(x_{2n-1}\). Indeed, if we put
\[x_1=x_2=\cdots=x_{2n-1}=0,\]
equation (13) cannot hold unless all the coefficients \(a_0\), \(a_1\), \(\ldots\) \(a_{n-1}\), \(b_0\), \(b_1\), \(\ldots\) \(b_{n-2}\) are zero. So the equation reduces to
\[x^{4n}=x^{4n-2}(x^2-y^2),\]
and hence \(y=0\).

We could reverse the sign of the right-hand side of equation (14). With the sign we have chosen, the radical \(\Delta y\) reduces to \(+1\) when we suppose that \(x_1=x_2=x_3=\cdots=x_{2n-1}=0\) and at the same time \(\Delta x_1=\Delta x_2=\cdots=\Delta x_{2n-1}=+1\). To prove this, suppose that \(x_1\), \(x_2\), \(\ldots\) \(x_{2n-1}\) are infinitely small. We then have \NFolio{I}{535}\[\Delta x_1=\Delta x_2=\cdots=\Delta x_{2n-1}=1,\]
and consequently equations (13') show that \(x_1\), \(x_2\), \(\ldots\) \(x_{2n-1}\) satisfy the equation
\[x^{2n}+a_{n-1}x^{2n-2}+b_{n-2}x^{2n-3}+\cdots+b_0x+a_0=0.\tag{17}\]
Since this equation has degree \(2n\), it must have one more root. Denoting it by \(z\), we have
\[a_0=z.x_1.x_2\ldots x_{2n-1},\]
so by equation (14),
\[z=-y.\]
The equation is therefore satisfied if we put \(x=-y\). Now this gives
\[y^{2n}+a_{n-1}y^{2n-2}+\cdots+a_1y^2+a_0=(b_0+b_1y^2+\cdots+b_{n-2}y^{2n-4})y,\]
so by equation (16),
\[\Delta y=+1.\tag{18}\]
We can also note that \(y\) reduces to \(x_1+x_2+\cdots+x_{2n-1}\) for infinitely small values of \(x_1\), \(x_2\), \(\ldots\) \(x_{2n-1}\). We see this from equation (17): with no second term, it gives zero for the sum of the roots, that is,
\[x_1+x_2+\cdots+x_{2n-1}-y=0,\]
so
\[y=x_1+x_2+\cdots+x_{2n-1}.\tag{19}\]

\emph{B.} If \(fx\) is odd and \(\varphi x\) even, \(fx\) must have degree \(2n-1\) and \(\varphi x\) degree \(2n-2\). So in this case we have \(2n-1\) undetermined coefficients and arrive at formulas similar to formulas (15), but the function \(y\) has a different value. It is easy to prove that this value is \(\frac{1}{cy}\), with the value of \(y\) determined by equation (14).

\emph{Second case, when \(\mu\) is an odd number equal to} \(2n+1\).

\emph{A.} If \(fx\) is odd and \(\varphi x\) even, we have
\[\left\{\begin{aligned}fx&=(a_0+a_1x^2+a_2x^4+\cdots+a_{n-1}x^{2n-2}+x^{2n})x,\\\varphi x&=b_0+b_1x^2+b_2x^4+\cdots+b_{n-1}x^{2n-2}\end{aligned}\right.\tag{20}\]
and
\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=(x^2-x_1^2)(x^2-x_2^2)\ldots(x^2-x_{2n}^2)(x^2-y^2).\tag{21}\]
\NFolio{I}{536}The coefficients \(a_0\), \(a_1\), \(\ldots\) \(a_{n-1}\), \(b_0\), \(b_1\), \(\ldots\) \(b_{n-1}\) are determined by the \(2n\) linear equations
\[fx_1+\varphi x_1.\Delta x_1=0,\quad fx_2+\varphi x_2.\Delta x_2=0,\ldots fx_{2n}+\varphi x_{2n}.\Delta x_{2n}=0.\tag{22}\]
The function \(y\) is determined by the equation
\[y=\frac{b_0}{x_1.x_2\ldots x_{2n}},\tag{23}\]
which we get by putting \(x=0\) in (21). Finally the radical \(\Delta y\) is determined by
\[\Delta y=\frac{fy}{\varphi y}\cdot.\tag{24}\]

With this settled, we have
\[\left\{\begin{aligned}\varpi x_1+\varpi x_2+\cdots+\varpi x_{2n}&=\varpi y+C,\\\varpi_0x_1+\varpi_0x_2+\cdots+\varpi_0x_{2n}&=\varpi_0y-b_{n-1}+C,\\\Pi x_1+\Pi x_2+\cdots+\Pi x_{2n}&=\Pi y-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}+C.\end{aligned}\right.\tag{25}\]
As in the preceding case, the functions \(y\) and \(\Delta y\) are rational functions of the variables \(x_1\), \(x_2\), \(\ldots\) \(x_{2n}\) and of the radicals \(\Delta x_1\), \(\Delta x_2\), \(\ldots\) \(\Delta x_{2n}\). We prove in the same way that for infinitely small values of \(x_1\), \(x_2\), \(\ldots\) \(x_{2n}\) we have
\[y=x_1+x_2+\cdots+x_{2n},\quad\Delta y=+1\tag{26}\]
if we suppose at the same time that the radicals \(\Delta x_1\), \(\Delta x_2\), \(\ldots\) \(\Delta x_{2n}\) reduce to \(+1\); so \(y\) vanishes at the same time as the variables.

We can also deduce formulas (25) at once from those of the first case by setting \(x_{2n-1}=0\) in them and then replacing \(n\) with \(n+1\).

\emph{B.} If \(fx\) is even and \(\varphi x\) odd, we arrive at similar formulas. The value this gives for the function \(y\) is \(\frac{1}{cy}\), where \(y\) is determined by formula (23).

We see from formulas (15, 25) that the sum of a given number of functions can always be expressed by a single function of the same kind by adding, for functions of the first kind, a \emph{constant}, for those of the second kind a certain \emph{algebraic} function, and for those of the third kind a \emph{logarithmic} function.

\NFolio{I}{537}Since any integral of the form
\[\int\frac{\theta x.dx}{\Delta x}\]
can be reduced to the functions \(\varpi x\) and \(\varpi_0x\) and a certain number of functions of the third kind, with the addition of an algebraic and logarithmic expression, it is clear that if we put
\[\psi x=\int\frac{\theta x.dx}{\Delta x},\]
we have the relation
\[\psi x_1+\psi x_2+\psi x_3+\cdots=\psi y+v+C,\tag{27}\]
where \(v\) is expressible by algebraic and logarithmic functions.

By formulas (15, 25), it is clear that the function \(v\) does not change value if we add any constant quantity to the rational function \(\theta x\), so we may equally well suppose
\[\psi x=\int(A+\theta x)\frac{dx}{\Delta x}\cdot.\]
I say now that the function \(\psi\) is the only one that can satisfy equation (27). For if we differentiate this equation with respect to one of the independent variables \(x_1\), \(x_2\), \(\ldots\), say with respect to \(x_1\), we have
\[\psi'x_1.dx_1=\psi'y\frac{dy}{dx_1}dx_1+\frac{dv}{dx_1}dx_1.\]
With this settled, if we take all the quantities \(x_3\), \(x_4\), \(\ldots\) \(y\) equal to definite constants, then we have, on putting \(x\) in place of \(x_1\) and setting
\[\begin{gathered}\psi'y=A,\quad\frac{dv}{dx_1}=p,\quad\frac{dy}{dx_1}=q:\\\psi'x.dx=Aqdx+pdx,\end{gathered}\]
which gives
\[\psi x=\int(Aq+p)dx.\]
The function \(\psi x\) can therefore contain only one undetermined constant \(A\), and consequently
\[\psi x=\int(A+\theta x)\frac{dx}{\Delta x}\]
is its general expression.

The properties expressed by the formulas in this section therefore belong \NFolio{I}{538}only to elliptic functions. That is why I have called them \emph{fundamental.}

In the formulas we have given, \(y\) has a unique value, but we can satisfy the same formulas by taking \(y\) to be an algebraic expression containing an arbitrary constant. Indeed, to find such an expression, we need only set one of the variables \(x_1\), \(x_2\), \(x_3\), \(\ldots\) equal to an arbitrary constant. The value of \(y\) we find in this way is the most general possible, as we know from the theory of integrating differential equations of the first order, whose complete integral contains only one arbitrary constant.

By formulas (15, 25) we can express the sum of any number of functions by a single function. It is easy to deduce the following formulas from them:
\[\left\{\begin{aligned}\frac{\mu_1}{\mu}\varpi x_1+\frac{\mu_2}{\mu}\varpi x_2+\cdots+\frac{\mu_n}{\mu}\varpi x_n&=C+\varpi y,\\\frac{\mu_1}{\mu}\varpi_0x_1+\frac{\mu_2}{\mu}\varpi_0x_2+\cdots+\frac{\mu_n}{\mu}\varpi_0x_n&=\varpi_0y-p+C,\\\frac{\mu_1}{\mu}\Pi x_1+\frac{\mu_2}{\mu}\Pi x_2+\cdots+\frac{\mu_n}{\mu}\Pi x_n&=\Pi y-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}+C,\end{aligned}\right.\tag{28}\]
where \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_n\), \(\mu\) denote arbitrary integers, and where \(y\) is an \emph{algebraic} function of the variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\), as are the coefficients of \(fa\) and \(\varphi a\). To get these formulas, we need only suppose that in (13) and (21) a certain number of the quantities \(x_1\), \(x_2\), \(\ldots\) \(y\) are equal to one another.

To find \(y\), \(fx\), \(\varphi x\), we have this equation
\[\begin{aligned}&(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)\\&\quad=(x^2-x_1^2)^{\mu_1}(x^2-x_2^2)^{\mu_2}\ldots(x^2-x_n^2)^{\mu_n}(x^2-y^2)^{\mu},\end{aligned}\tag{29}\]
which must hold for any value of \(x\).

\Head{\SecMark{I-28-s81}{§ 3. Application to the case of two given functions.}§ 3.}
\Head{\emph{Application to the case of two given functions.}}
To reduce two functions to one, we need only put \(n=1\) in formulas (25). We then have
\[fx=a_0x+x^3,\quad\varphi x=b_0,\]
\NFolio{I}{539}and to find the two constants \(a_0\) and \(b_0\) we have the two equations
\[a_0x_1+x_1^3+b_0\Delta x_1=0,\quad a_0x_2+x_2^3+b_0\Delta x_2=0,\]
which give
\[a_0=\frac{x_2^3\Delta x_1-x_1^3\Delta x_2}{x_1\Delta x_2-x_2\Delta x_1},\quad b_0=\frac{x_2x_1^3-x_1x_2^3}{x_1\Delta x_2-x_2\Delta x_1}\cdot.\]
Once we know \(b_0\), formula (23) gives the value of \(y\), namely, for \(n=1\),
\[y=\frac{b_0}{x_1x_2};\]
so
\[y=\frac{x_1^2-x_2^2}{x_1\Delta x_2-x_2\Delta x_1},\tag{30}\]
or, on multiplying numerator and denominator by \(x_1\Delta x_2+x_2\Delta x_1\),
\[y=\frac{x_1\Delta x_2+x_2\Delta x_1}{1-c^2x_1^2x_2^2}\cdot.\tag{31}\]
If we express \(a_0\) and \(b_0\) in terms of \(x_1\), \(x_2\), \(y\), we get these very simple expressions:
\[b_0=x_1x_2y,\quad a_0=\frac{1}{2}(c^2x_1^2x_2^2y^2-x_1^2-x_2^2-y^2).\tag{32}\]
The expression for \(a_0\) follows from the equation
\[(a_0x+x^3)^2-b_0^2(1-x^2)(1-c^2x^2)=(x^2-x_1^2)(x^2-x_2^2)(x^2-y^2)\]
by equating the coefficients of \(x^4\) on the two sides.

With the functions \(a_0\) and \(y\) determined as we have just seen, formulas (25) give, on putting \(n=1\),
\[\left\{\begin{aligned}\varpi x_1+\varpi x_2&=\varpi y+C,\\\varpi_0x_1+\varpi_0x_2&=\varpi_0y-x_1x_2y+C,\\\Pi x_1+\Pi x_2&=\Pi y-\frac{a}{2\Delta a}\log\frac{a_0a+a^3+x_1x_2y\Delta a}{a_0a+a^3-x_1x_2y\Delta a}+C.\end{aligned}\right.\tag{33}\]
As for the value of the radical \(\Delta y\), it is given by equation (24):
\[\Delta y=\frac{fy}{\varphi y}=\frac{a_0y+y^3}{b_0},\]
that is,
\[\Delta y=\frac{a_0+y^2}{x_1x_2}\cdot.\tag{34}\]
To reduce the difference of two functions to one, we need only change \NFolio{I}{540}the sign of \(x_2\) in the preceding formulas. The value of \(y\) then becomes
\[y=\frac{x_1\Delta x_2-x_2\Delta x_1}{1-c^2x_1^2x_2^2}=\frac{x_1^2-x_2^2}{x_1\Delta x_2+x_2\Delta x_1}\cdot.\tag{35}\]
If in formulas (33) we set \(x_2\) equal to an arbitrary constant, we get the relation that must hold between the variables of two functions for the functions to be reducible to one another. Putting \(x_2=e\), \(x_1=x\), we have
\[y=\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2}\quad\text{and}\quad\varpi x=\varpi y+C.\tag{36}\]
On differentiating, we get
\[\frac{dy}{\Delta y}=\frac{dx}{\Delta x}\cdot.\tag{37}\]
The complete integral of this equation is therefore expressed by the algebraic equation (36), where \(e\) is the arbitrary constant. Among the particular integrals, notice the following:

1) \(y=x\), which corresponds to \(e=0\), \(\Delta y=\Delta x\),

2) \(y=\pm\frac{1}{cx}\), which corresponds to \(e=\frac{1}{0}\), \(\Delta y=\mp\frac{\Delta x}{cx^2}\),

3) \(y=\sqrt{\frac{1-x^2}{1-c^2x^2}}\), which corresponds to \(e=1\), \(\Delta y=\frac{(c^2-1)x}{1-c^2x^2}\),

4) \(y=\frac{1}{c}\sqrt{\frac{1-c^2x^2}{1-x^2}}\), which corresponds to \(e=\frac{1}{c}\), \(\Delta y=\frac{(1-c^2)x}{(1-x^2)c}\cdot\)

\Head{\SecMark{I-28-s89}{§ 4. Application to the case in which all the given functions are equal.}§ 4.}
\Head{\emph{Application to the case in which all the given functions are equal.}}
If in formulas (15, 25) we put
\[x_1=x_2=x_3=\cdots=x,\quad\Delta x_1=\Delta x_2=\Delta x_3=\cdots=\Delta x,\]
we have these formulas:
\[\left\{\begin{aligned}\mu\varpi x&=\varpi y+C,\\\mu\varpi_0x&=\varpi_0y-p+C,\\\mu\Pi x&=\Pi y-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}+C,\end{aligned}\right.\tag{38}\]
\NFolio{I}{541}where
\[(fz)^2-(\varphi z)^2(1-z^2)(1-c^2z^2)=(z^2-x^2)^{\mu}(z^2-y^2),\tag{39}\]
with \(z\) indeterminate.

The function \(y\) is determined by equations (14, 23):
\[y=-\frac{a_0}{x^{\mu}},\quad y=\frac{b_0}{x^{\mu}}\cdot.\tag{40}\]
The first holds if \(\mu=2n-1\), the second if \(\mu=2n\). Equations (13', 22), which are to determine the coefficients \(a_0\), \(a_1\), \(a_2\), \(\ldots\), \(b_0\), \(b_1\), \(b_2\), \(\ldots\), reduce in the case we are considering to a single equation, namely
\[fx+\varphi x.\Delta x=0.\]
But by the principles of the differential calculus, this equation must still hold when differentiated with respect to \(x\) alone any number of times less than \(\mu\). So we have altogether \(\mu\) linear equations in the \(\mu\) unknowns. From them we get their values as rational functions of the variable \(x\) and of the radical \(\Delta x\). Once we know \(a_0\), \(a_1\), \(a_2\), \(\ldots\), \(b_0\), \(b_1\), \(b_2\), \(\ldots\), we then find the value of \(\Delta y\) from the equation
\[\Delta y=\frac{fy}{\varphi y}\cdot.\]
We could find all the necessary quantities in this way, but to get a better understanding of the properties of the function \(y\), we will treat the problem in another way, which leads in succession to the values of \(y\) corresponding to the values 1, 2, 3, etc. of \(\mu\).

Let \(x_{\mu}\) denote the value of \(y\) corresponding to \(\mu\). We have
\[\varpi x_{\mu}=C+\mu\varpi x,\]
so
\[\varpi(x_{\mu+m})=C+\varpi x_{\mu}+\varpi x_m;\]
but if we put
\[y=\frac{x_m\Delta x_{\mu}+x_{\mu}\Delta x_m}{1-c^2x_m^2x_{\mu}^2},\]
then by equations (31, 33) we have
\[\varpi x_m+\varpi x_{\mu}=\varpi y,\]
so
\[\varpi x_{\mu+m}=C+\varpi y.\tag{41}\]
The most general value of \(x_{\mu+m}\) that satisfies this equation is \NFolio{I}{542}\[x_{\mu+m}=\frac{y\Delta e+e\Delta y}{1-c^2e^2y^2},\tag{41'}\]
where \(e\) is a constant. To find it, let \(x\) be infinitely small. We then have
\[x_m=mx,\quad x_{\mu}=\mu x,\quad x_{\mu+m}=(m+\mu)x,\quad\Delta x_m=\Delta x_{\mu}=1,\]
so
\[y=(m+\mu)x,\quad\Delta y=1.\]
Equation (41') therefore gives
\[(m+\mu)x=(m+\mu)x\Delta e+e,\]
so \(e=0\), \(\Delta e=1\), and hence \(x_{m+\mu}=y\), that is,
\[x_{\mu+m}=\frac{x_{\mu}\Delta x_m+x_m\Delta x_{\mu}}{1-c^2x_m^2x_{\mu}^2}\cdot.\tag{42}\]
In the same way we have
\[x_{\mu-m}=\frac{x_{\mu}\Delta x_m-x_m\Delta x_{\mu}}{1-c^2x_m^2x_{\mu}^2}\cdot.\tag{43}\]
The first of these formulas gives \(x_{\mu+m}\) when \(x_m\) and \(x_{\mu}\) are known. We can therefore form the functions
\[x_2,x_3,x_4,x_5,\ldots\]
in succession, noting that \(x_1=x\), \(\Delta x_1=\Delta x\).

If we put \(m=1\), we find
\[x_{\mu+1}=-x_{\mu-1}+\frac{2x_{\mu}\Delta x}{1-c^2x^2x_{\mu}^2}\cdot.\tag{44}\]
Noting that
\[x_0=0,\quad x_1=x,\]
we see from this formula that \(x_{\mu}\) is a rational function of \(x\) if \(\mu\) is an odd number, and is of the form \(p\Delta x\), where \(p\) is rational, if \(\mu\) is an even number. In the first case \(\frac{\Delta x_{\mu}}{\Delta x}\) is rational, and in the second case \(\Delta x_{\mu}\) is rational. We also see that \(x_{\mu}\) vanishes at the same time as \(\Delta x\) if \(\mu\) is an even number. The quantities
\[x_{2\mu+1},\quad\frac{\Delta x_{2\mu+1}}{\Delta x},\quad\frac{x_{2\mu}}{\Delta x},\quad\Delta x_{2\mu}\]
are therefore rational functions of \(x\).

Multiplying formulas (42, 43) together gives \NFolio{I}{543}\[x_{\mu+m}.x_{\mu-m}=\frac{x_{\mu}^2-x_m^2}{1-c^2x_{\mu}^2x_m^2},\tag{44'}\]
an equation that seems to be the simplest relation we can establish among the functions \(x_{\mu}\). Putting \(m=\mu-1\) in it gives
\[x_{2\mu-1}=\frac{1}{x}\frac{x_{\mu}^2-x_{\mu-1}^2}{1-c^2x_{\mu}^2x_{\mu-1}^2}\cdot.\tag{45}\]
Likewise, if in formula (42) we put \(m=\mu\), we have
\[x_{2\mu}=\frac{2x_{\mu}\Delta x_{\mu}}{1-c^2x_{\mu}^4}\cdot.\tag{46}\]
These two formulas seem to be the most convenient for calculating the functions \(x_2\), \(x_3\), \(x_4\), \(\ldots\) in succession.

To find the simplest expressions for \(x_{\mu}\), suppose
\[x_{\mu}=\frac{p_{\mu}}{q_{\mu}},\quad\Delta x_{\mu}=\frac{r_{\mu}}{q_{\mu}^2},\tag{47}\]
where \(p_{\mu}^2\), \(q_{\mu}\) are integral functions of \(x\) with no common divisor. Putting these values into equation (46), we have
\[\frac{p_{2\mu}}{q_{2\mu}}=\frac{2p_{\mu}q_{\mu}r_{\mu}}{q_{\mu}^4-c^2p_{\mu}^4}\cdot.\]
Now it is obvious that the fraction on the right-hand side is in its simplest form. So we have, separately,
\[p_{2\mu}=2p_{\mu}q_{\mu}r_{\mu},\quad q_{2\mu}=q_{\mu}^4-c^2p_{\mu}^4.\tag{48}\]
Making the same substitutions in equation (45), we get
\[\frac{x.p_{2\mu-1}}{q_{2\mu-1}}=\frac{p_{\mu}^2q_{\mu-1}^2-q_{\mu}^2p_{\mu-1}^2}{q_{\mu}^2q_{\mu-1}^2-c^2p_{\mu}^2p_{\mu-1}^2}\cdot.\tag{49}\]
Now I say that the fraction on the right-hand side is necessarily in its simplest form. For if, for one and the same value of \(x\), we had
\[p_{\mu}^2q_{\mu-1}^2-q_{\mu}^2p_{\mu-1}^2=0,\quad q_{\mu}^2q_{\mu-1}^2-c^2p_{\mu}^2p_{\mu-1}^2=0,\]
we would also have
\[x_{\mu}^2=x_{\mu-1}^2,\quad1-c^2x_{\mu}^2x_{\mu-1}^2=0.\]
But in general we have
\[x_{2\mu-1}=\frac{x_{\mu}\Delta x_{\mu-1}+x_{\mu-1}\Delta x_{\mu}}{1-c^2x_{\mu}^2x_{\mu-1}^2}=\frac{x_{\mu}^2-x_{\mu-1}^2}{x_{\mu}\Delta x_{\mu-1}-x_{\mu-1}\Delta x_{\mu}},\]
so also
\[x_{\mu}\Delta x_{\mu-1}=x_{\mu-1}\Delta x_{\mu}=0,\]
\NFolio{I}{544}or
\[x_{\mu}^2(1-x_{\mu-1}^2)(1-c^2x_{\mu-1}^2)=0=x_{\mu-1}^2(1-x_{\mu}^2)(1-c^2x_{\mu}^2),\]
which is impossible, since we would also need
\[x_{\mu}^2=\pm\frac{1}{c}\cdot.\]
With this settled, equation (49) gives
\[p_{2\mu-1}=\frac{1}{x}(p_{\mu}^2q_{\mu-1}^2-q_{\mu}^2p_{\mu-1}^2),\quad q_{2\mu-1}=q_{\mu}^2q_{\mu-1}^2-c^2p_{\mu}^2p_{\mu-1}^2.\tag{50}\]
So if we find the functions
\[p_2,q_2,p_3,q_3,p_4,q_4,\ldots\]
in succession by equations (48, 50), \(\frac{p_{\mu}}{q_{\mu}}\) is always in its simplest form.

We can put \(p_1=x\), \(q_1=1\). From the form of expressions (48, 50) it is clear that

1) \(p_{2\mu-1}\) is an odd integral function of \(x\) of degree \((2\mu-1)^2\),

2) \(p_{2\mu}=p'\Delta x\), where \(p'\) is an odd integral function of degree \((2\mu)^2-3\),

3) \(q_{\mu}\) is an even integral function of degree \(\mu^2-1\) or \(\mu^2\), according as \(\mu\) is odd or even. The functions \(x_{2\mu-1}\) and \(x_{2\mu}\) therefore have the following form:
\[x_{2\mu-1}=\frac{x(A_0+A_2x^2+A_4x^4+\cdots+A_{(2\mu-1)^2-1}x^{(2\mu-1)^2-1})}{1+A_2^1x^2+A_4^1x^4+\cdots+A_{(2\mu-1)^2-1}^1x^{(2\mu-1)^2-1}}\tag{51}\]
and
\[x_{2\mu}=\frac{x\Delta x(B_0+B_2x^2+B_4x^4+\cdots+B_{4\mu^2-4}x^{(2\mu)^2-4})}{1+B_2^1x^2+B_4^1x^4+\cdots+B_{4\mu^2}^1x^{(2\mu)^2}}\cdot.\tag{52}\]
For example, we have
\[x_2=\frac{2x\Delta x}{1-c^2x^4},\quad x_3=x\frac{3-4(1+c^2)x^2+6c^2x^4-c^4x^8}{1-6c^2x^4+4c^2(1+c^2)x^6-3c^4x^8}\cdot.\tag{53}\]

It is easy to see that the coefficients \(A_0\), \(A_2\), \(\ldots\) \(A_2^1\), \(A_4^1\), \(\ldots\) \(B_0\), \(B_2\), \(\ldots\) \(B_2^1\), \(B_4^1\), \(\ldots\) are integral functions of \(c^2\). We always have
\[A_0=2\mu-1,\quad B_0=2\mu\quad\text{and}\quad A_2^1=B_2^1=0.\]

The function \(x_{2\mu}\) is, as we see, irrational. Now it is easy to find a rational function \(y\) that satisfies the equation
\[\frac{dy}{\Delta y}=2\mu\frac{dx}{\Delta x}\cdot.\]
\NFolio{I}{545}One such function is
\[y=\sqrt{\frac{1-x_{2\mu}^2}{1-c^2x_{2\mu}^2}}=\frac{\Delta x_{2\mu}}{1-c^2x_{2\mu}^2},\tag{54}\]
for by relation (37) we have
\[\frac{dy}{\Delta y}=\frac{dx_{2\mu}}{\Delta x_{2\mu}},\]
and \(y\) is rational because the functions \(\Delta x_{2\mu}\) and \(x_{2\mu}^2\) are. It is easy to see that this function \(y\) has the form
\[y=\frac{1+\alpha x^2+\cdots+\beta x^{(2\mu)^2}}{1+\alpha'x^2+\cdots+\beta'x^{(2\mu)^2}}.\tag{55}\]
For \(\mu=1\), we have
\[y=\frac{1-2x^2+c^2x^4}{1-2c^2x^2+c^2x^4}.\tag{56}\]
We will see in what follows how to decompose the functions \(x_\mu\) and \(y\) into factors and partial fractions.

We will also show that the preceding equations can always be solved \emph{algebraically} for \(x\), so that \(x\) can be expressed in terms of \(x_\mu\) by means of \emph{radicals.}

\Head{\SecMark{I-28-s104}{CHAPTER II. On the most general possible relation among any number of elliptic functions.}CHAPTER II.}
\Head{\emph{On the most general possible relation among any number of elliptic functions.}}
Now that we have established the fundamental properties of elliptic functions in the preceding chapter, we will apply them to the general problem we set ourselves. We will show that solving it comes down to solving a few other, simpler problems.

\Head{\SecMark{I-28-s107}{§ 1. On the form that can be given to the integral of any algebraic differential, assuming that the integral is expressible by algebraic, logarithmic, and elliptic functions.}§ 1.}
\Head{\emph{On the form that can be given to the integral of any algebraic differential, assuming that the integral is expressible by algebraic, logarithmic, and elliptic functions.}}
Let \(x_1\), \(x_2\), \(x_3\), \(\ldots\) \(x_\mu\) be any number of variables linked by algebraic equations fewer in number than \NFolio{I}{546}the variables. Let \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\) be any algebraic functions of these variables, and suppose that the differential
\[y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu\]
is exact and that its integral is expressible by means of algebraic, logarithmic, and elliptic functions, so that we have
\[\begin{aligned}\int(y_1dx_1&+y_2dx_2+\cdots+y_\mu dx_\mu)\\&=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu\\&\quad+\alpha_1.\psi_1t_1+\alpha_2.\psi_2t_2+\cdots+\alpha_n.\psi_nt_n,\end{aligned}\tag{57}\]
where \(A_1\), \(A_2\), \(\ldots\) \(A_\nu\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) are constant quantities, \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_\nu\), \(t_1\), \(t_2\), \(\ldots\) \(t_n\) are \emph{algebraic} functions of the variables \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), and \(\psi_1\), \(\psi_2\), \(\psi_3\), \(\ldots\) \(\psi_n\) are any elliptic functions of the three kinds, with \emph{arbitrary moduli and parameters.} Let \(c_1\), \(c_2\), \(\ldots\) \(c_n\) denote the respective moduli of these functions, and let us put, for brevity,
\[\pm\sqrt{(1-x^2)(1-c_m^2x^2)}=\Delta_mx,\tag{58}\]
so that in general
\[\psi_mx=\int\frac{\theta'dx}{\Delta_mx},\tag{59}\]
where \(\theta'\) is a rational function of \(x^2\) of one of the three forms
\[1,\quad x^2,\quad\frac{1}{1-\frac{x^2}{a^2}},\]
according as \(\psi_mx\) is a function of the first, second, or third kind. We can even suppose that \(\theta'\) is any rational function of \(x\).

We can take a certain number of the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\) as independent variables. Let these be the first \(m\):
\[x_1, x_2, x_3, \ldots x_m;\tag{60}\]
then all the quantities
\[x_{m+1}, x_{m+2}, \ldots x_\mu; t_1, t_2, \ldots t_n; u; v_1, v_2, \ldots v_\nu; y_1, y_2, \ldots y_\mu\tag{61}\]
are algebraic functions of \(x_1\), \(x_2\), \(\ldots\) \(x_m\).

With this settled, suppose we have an algebraic function \(\theta\) such that all the functions
\[u, v_1, v_2, \ldots v_\nu; t_1, t_2, \ldots t_n, \Delta_1(t_1), \Delta_2(t_2), \ldots \Delta_n(t_n)\tag{62}\]
can be expressed \NFolio{I}{547}rationally in terms of
\[\theta, x_1, x_2, x_3, \ldots x_\mu, y_1, y_2, y_3, \ldots y_\mu.\tag{63}\]
There are infinitely many functions \(\theta\) with this property. One such function, for example, is the sum of all the functions (62), each multiplied by an undetermined constant coefficient. This is easy to prove by the theory of algebraic equations. Since the quantity \(\theta\) is an algebraic function of the variables \(x_1\), \(x_2\), \(\ldots\), it can satisfy an algebraic equation whose coefficients are all \emph{rational} functions of \(x_1\), \(x_2\), \(\ldots\). Now instead of taking these coefficients to be rational in \(x_1\), \(x_2\), \(\ldots\), we take them to be rational in
\[x_1, x_2, x_3, \ldots x_\mu, y_1, y_2, y_3, \ldots y_\mu,\tag{64}\]
for we are free to do so and it greatly simplifies the reasoning. So let
\[V=0\tag{65}\]
be the equation in \(\theta\); denote its degree by \(\delta\) and suppose, as we may, that the function \(\theta\) cannot be a root of another equation of the same form but of degree less than \(\delta\).

Now suppose we differentiate equation (57) with respect to the independent variables \(x_1\), \(x_2\), \(\ldots\) \(x_m\). It is easy to see that the resulting differential is of the form
\[p_1dx_1+p_2dx_2+\cdots+p_mdx_m=0,\tag{66}\]
where \(p_1\), \(p_2\), \(\ldots\) \(p_m\) are \emph{rational} functions of the quantities
\[\begin{gathered}x_1, x_2, \ldots x_m, x_{m+1}, \ldots x_\mu, y_1, y_2, \ldots y_\mu, u, v_1, v_2, v_3, \ldots v_\nu,\\t_1, t_2, \ldots t_n, \Delta_1(t_1), \Delta_2(t_2), \ldots \Delta_n(t_n).\end{gathered}\]
So when we introduce the function \(\theta\), \(p_1\), \(p_2\), \(\ldots\) \(p_m\) become rational functions of
\[\theta, x_1, x_2, \ldots x_\mu, y_1, y_2, \ldots y_\mu.\tag{67}\]
With this settled, equation (66) gives, separately,
\[p_1=0, p_2=0, p_3=0, \ldots p_m=0,\tag{68}\]
and it is clear that if these equations are satisfied, the given equation (57) is satisfied as well. Now equations (68) are all equations in \(\theta\) of the same form as \(V=0\), or can easily be reduced to this \NFolio{I}{548}form. But by hypothesis \(V=0\) is an irreducible equation in \(\theta\), so by a known theorem all equations (68) are still satisfied when any root of equation \(V=0\) is put in place of \(\theta\). Thus equation (57) holds whatever the value of \(\theta\), provided it satisfies equation \(V=0\).

Let
\[\theta_1, \theta_2, \ldots \theta_\delta\tag{69}\]
denote the roots of equation \(V=0\), and
\[u', u'', \ldots u^{(\delta)}; v_m', v_m'', \ldots v_m^{(\delta)}; t_m', t_m'', \ldots t_m^{(\delta)}\tag{70}\]
the corresponding values of the functions \(u\), \(v_m\), \(t_m\). Then, in the right-hand side of equation (57), we first substitute the expressions for the quantities \(u\), \(v_1\), \(v_2\), \(\ldots\) \(t_1\), \(t_2\), \(\ldots\), \(\Delta_1(t_1)\), \(\Delta_2(t_2)\), \(\ldots\) as rational functions of \(\theta\), \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\), and then put the \(\delta\) values \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_\delta\) successively in place of \(\theta\). Equation (57), I say, then gives \(\delta\) similar equations, which, added together, lead to this one:
\[\left\{\begin{aligned}&\delta\int(y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu)=u'+u''+\cdots+u^{(\delta)}\\&+A_1(\log v_1'+\log v_1''+\cdots+\log v_1^{(\delta)})+\cdots+A_\nu(\log v_\nu'+\log v_\nu''+\cdots+\log v_\nu^{(\delta)})\\&+\alpha_1(\psi_1t_1'+\psi_1t_1''+\cdots+\psi_1t_1^{(\delta)})+\cdots+\alpha_n(\psi_nt_n'+\psi_nt_n''+\cdots+\psi_nt_n^{(\delta)}).\end{aligned}\right.\tag{71}\]
The right-hand side of this equation can be reduced to a much simpler form. Let us first consider the algebraic part
\[u'+u''+\cdots+u^{(\delta)}=U.\tag{72}\]
This function is expressed \emph{rationally} in terms of
\[x_1, x_2, \ldots x_\mu, y_1, y_2, \ldots y_\mu, \theta_1, \theta_2, \ldots \theta_\delta,\]
but it is also symmetric in \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_\delta\), so by a known theorem on symmetric rational functions we can express the function \(U\) \emph{rationally} in terms of
\[x_1, x_2, \ldots x_\mu, y_1, y_2, \ldots y_\mu\tag{73}\]
and of the coefficients of equation \(V=0\). But these coefficients are themselves rational functions of the quantities (73), so the function \(U\) is too.

Now let
\[\log V_m=\log v_m'+\log v_m''+\cdots+\log v_m^{(\delta)}.\tag{74}\]
\NFolio{I}{549}We have
\[V_m=v_m'v_m''\ldots v_m^{(\delta)},\]
so the function \(V_m\) is also a rational function of the quantities (73, 69) and is symmetric in \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_\delta\). So we prove in the same way that \(V_m\) can be expressed rationally in terms of the quantities (73) alone.

It remains to consider the elliptic part of equation (71). Now by the formulas of the preceding chapter we can always write
\[\left\{\begin{aligned}&\psi_mt_m'+\psi_mt_m''+\cdots+\psi_mt_m^{(\delta)}\\&=\psi_mT_m+p+B_1\log q_1+B_2\log q_2+\cdots+B_\nu\log q_\nu,\end{aligned}\right.\tag{75}\]
where all the quantities
\[T_m, \Delta_m(T_m), p, q_1, q_2, \ldots q_\nu\tag{76}\]
are rational functions of the functions
\[t_m', t_m'', \ldots t_m^{(\delta)}, \Delta_m(t_m'), \Delta_m(t_m''), \ldots \Delta_m(t_m^{(\delta)}).\]
Now the latter are rational functions of the quantities (69, 73), and it is clear that the quantities in (76) are symmetric in \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_\delta\). So in the end we can express the functions (76) rationally in terms of the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\); \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\).

By what we have just seen, we can put the right-hand side of equation (71) in the form
\[\begin{aligned}&r+A'\log\varrho'+A''\log\varrho''+\cdots+A^{(k)}\log\varrho^{(k)}\\&+\alpha_1.\psi_1T_1+\alpha_2.\psi_2T_2+\cdots+\alpha_n.\psi_nT_n.\end{aligned}\]
We have thus arrived at this general theorem:

\emph{Theorem} II. If any integral of the form
\[\int(y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu),\]
where \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\) are \emph{algebraic} functions of \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\) and the latter are linked by any number of \emph{algebraic} equations, can be expressed by algebraic, logarithmic, and elliptic functions so that we have
\[\begin{aligned}\int(y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu)&=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu\\&\quad+\alpha_1.\psi_1t_1+\alpha_2.\psi_2t_2+\cdots+\alpha_n.\psi_nt_n,\end{aligned}\]
\NFolio{I}{550}where \(A_1\), \(A_2\), \(\ldots\) \(\alpha_1\), \(\alpha_2\), \(\ldots\) are constants, \(u\), \(v_1\), \(v_2\), \(\ldots\) \(t_1\), \(t_2\), \(\ldots\) are \emph{algebraic} functions of \(x_1\), \(x_2\), \(\ldots\), and \(\psi_1\), \(\psi_2\), \(\ldots\) are any elliptic functions, then I say that we can always express the same integral as follows:
\[\begin{aligned}\delta\int(y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu)&=r+A'\log\varrho'+A''\log\varrho''+\cdots\\+A^{(k)}\log\varrho^{(k)}&+\alpha_1.\psi_1\theta_1+\alpha_2.\psi_2\theta_2+\cdots+\alpha_n.\psi_n\theta_n,\end{aligned}\]
where \(\delta\) is an integer; \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) are the same as in the given equation; \(A'\), \(A''\), \(\ldots\) are constants; and
\[\theta_1, \Delta_1(\theta_1), \theta_2, \Delta_2(\theta_2), \ldots \theta_n, \Delta_n(\theta_n), r, \varrho', \varrho'', \ldots \varrho^{(k)}\]
are \emph{rational} functions of the quantities
\[x_1, x_2, \ldots x_\mu; y_1, y_2, \ldots y_\mu.\]

This theorem is not only of great importance in solving our general problem; it is also the foundation of everything to do with using algebraic, logarithmic, and elliptic functions to integrate \emph{algebraic} differential expressions. I have deduced from it a large number of new and general results, which I will submit to the judgment of mathematicians on another occasion.

As a corollary of this theorem, note the following:

\emph{Theorem} III. If an integral of the form
\[\int(y_1dx_1+y_2dx_2+\cdots+y_\mu dx_\mu)\]
can be expressed by an algebraic and logarithmic function of the form
\[u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu,\]
we can always suppose that \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_\nu\) are \emph{rational} functions of \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), \(y_1\), \(y_2\), \(\ldots\) \(y_\mu\). So if we have the integral \(\int ydx\), where \(y\) is linked to \(x\) by any algebraic equation, we can suppose that \(u\), \(v_1\), \(v_2\) etc. are rational functions of \(y\) and \(x\)\Fn{I have based on this theorem a new theory for integrating algebraic differential expressions, which circumstances have not yet allowed me to publish. This theory goes far beyond the known results. Its aim is to make \emph{all possible reductions} of the integrals of algebraic expressions by means of algebraic and logarithmic functions. In this way we reach the smallest possible number of integrals needed to represent in finite form all the integrals belonging to the same class.}.

\NFolio{I}{551}\Head{\SecMark{I-28-s121}{§ 2. Applying the theorem of the preceding section to the general relation among algebraic, logarithmic, and elliptic functions.}§ 2.}
\Head{\emph{Applying the theorem of the preceding section to the general relation among algebraic, logarithmic, and elliptic functions.}}
From the general theorem proved in the preceding section we can immediately deduce several important propositions about the theory of elliptic functions.

Let
\[\alpha_1\psi_1x_1+\alpha_2\psi_2x_2+\cdots+\alpha_\mu\psi_\mu x_\mu=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu\tag{77}\]
be any relation among the elliptic functions
\[\psi_1x_1, \psi_2x_2, \ldots \psi_\mu x_\mu,\]
with moduli \(c_1\), \(c_2\), \(\ldots\) \(c_\mu\) in that order. If for brevity we put \(\pm\sqrt{(1-x^2)(1-c_m^2x^2)}=\Delta_mx\), the left-hand side is the same as
\[\int\left(\frac{\alpha_1r_1}{\Delta_1x_1}dx_1+\frac{\alpha_2r_2}{\Delta_2x_2}dx_2+\cdots+\frac{\alpha_\mu r_\mu}{\Delta_\mu x_\mu}dx_\mu\right),\]
where \(r_1\), \(r_2\), \(\ldots\) \(r_\mu\) are rational functions of \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), respectively. So by Theorem III we can state the following:

\emph{Theorem} IV. If equation (77) holds when \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_\nu\) are assumed to be \emph{algebraic} functions of the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), we can always suppose, without losing generality, that \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_\nu\) are expressed rationally in terms of \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\), \(\Delta_1x_1\), \(\Delta_2x_2\), \(\ldots\) \(\Delta_\mu x_\mu\).

Writing the general equation (77) as
\[\begin{aligned}&\int\left(\frac{\alpha_1r_1dx_1}{\Delta_1x_1}+\frac{\alpha_2r_2dx_2}{\Delta_2x_2}+\cdots+\frac{\alpha_mr_mdx_m}{\Delta_mx_m}\right)\\&=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu-\alpha_{m+1}\psi_{m+1}x_{m+1}-\cdots-\alpha_\mu\psi_\mu x_\mu,\end{aligned}\tag{78}\]
we have the following by Theorem II:

\emph{Theorem} V. If equation (77) holds, we can always deduce another of the form
\[\begin{aligned}\delta\alpha_1\psi_1x_1+\delta\alpha_2\psi_2x_2+\cdots&+\delta\alpha_m\psi_mx_m+\alpha_{m+1}\psi_{m+1}\theta_1+\cdots+\alpha_\mu\psi_\mu\theta_{\mu-m}\\&=r+A'\log\varrho'+A''\log\varrho''+\cdots+A^{(k)}\log\varrho^{(k)},\end{aligned}\tag{79}\]
where \(\delta\) is an integer and the quantities \NFolio{I}{552}\[\theta_1, \Delta_{m+1}\theta_1, \theta_2, \Delta_{m+2}\theta_2, \ldots \theta_{\mu-m}, \Delta_\mu\theta_{\mu-m}, r, \varrho', \varrho'', \ldots \varrho^{(k)}\]
are \emph{rational} functions of
\[x_1, x_2, \ldots x_m, \Delta_1x_1, \Delta_2x_2, \ldots \Delta_mx_m.\]

We also have the following corollary:

\emph{Theorem} VI. If any relation among the elliptic functions \(\psi_1x_1\), \(\psi_2x_2\), \(\ldots\) \(\psi_\mu x_\mu\) of the three kinds has the form expressed by equation (77), we can deduce another of the form
\[\begin{aligned}\delta\alpha_m.\psi_mx=&-\alpha_1.\psi_1\theta_1-\alpha_2.\psi_2\theta_2-\cdots-\alpha_{m-1}.\psi_{m-1}\theta_{m-1}\\&-\alpha_{m+1}.\psi_{m+1}\theta_{m+1}-\cdots-\alpha_\mu.\psi_\mu\theta_\mu\\&+r+A'\log\varrho'+A''\log\varrho''+\cdots+A^{(k)}\log\varrho^{(k)},\end{aligned}\tag{80}\]
where \(\delta\) is an integer and all the quantities
\[\theta_1, \Delta_1\theta_1, \theta_2, \Delta_2\theta_2, \ldots r, \varrho', \varrho'', \ldots\]
are rational functions of the variable \(x\) and the corresponding radical \(\Delta_mx\). All these functions can therefore be put in the form
\[p+q.\Delta_mx,\]
where \(p\) and \(q\) are \emph{rational} functions of \(x\) alone.

This is the theorem that will lead us, as we will see below, to the solution of our problem.

If we suppose that the variables \(x_1\), \(x_2\), \(\ldots\) \(x_\mu\) are all equal to one another and to \(x\), and that the functions \(\psi_1\), \(\psi_2\), \(\ldots\) \(\psi_\mu\) also have the same modulus, which we denote by \(c\), then the left-hand side of equation (77) is the same as \(\int\frac{rdx}{\Delta x}\), where \(r\) is a rational function of \(x\). So by Theorem III we can state the following:

\emph{Theorem} VII. If there is any relation among the functions \(\varpi x\), \(\varpi_0x\), \(\Pi_1x\), \(\Pi_2x\), \(\ldots\) \(\Pi_\mu x\), where \(\Pi_1\), \(\Pi_2\), \(\ldots\) \(\Pi_\mu\) denote functions of the third kind with arbitrary parameters but with the same modulus \(c\) as the two functions of the first and second kind \(\varpi x\) and \(\varpi_0x\), and if this relation has the form
\[\left\{\begin{aligned}\alpha\varpi x+\alpha_0\varpi_0x&+\alpha_1\Pi_1x+\alpha_2\Pi_2x+\cdots+\alpha_\mu\Pi_\mu x\\&=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu,\end{aligned}\right.\tag{81}\]
we can always suppose that the quantities \NFolio{I}{553}\[u, v_1, v_2, \ldots v_\nu\]
are of the form \(p+q\Delta x\), where \(p\) and \(q\) are rational functions of \(x\) alone.

This theorem too is of great importance in the theory of elliptic functions. In Chapter IV we will develop the consequences most important for our purpose.

\Head{\SecMark{I-28-s134}{§ 3. Reduction of the general problem.}§ 3.}
\Head{\emph{Reduction of the general problem.}}
Let us return to the formula of Theorem VI. On differentiating it, we get a result of the form
\[P+Q\Delta_mx=0,\]
where \(P\) and \(Q\) are rational functions of \(x\). So we must have \(P=0\), \(Q=0\) separately, and hence \(P-Q.\Delta_mx=0\). Thus formula (80) still holds if we change the sign of the radical \(\Delta_mx\). Now if we make this change and denote by \(\theta_1'\), \(\theta_2'\), \(\theta_3'\) etc. the corresponding values of \(\theta_1\), \(\theta_2\), \(\ldots\), we have
\[-\delta\alpha_m\psi_mx=-\sum\alpha\psi\theta'+v',\]
where for brevity we have used the summation sign \(\sum\), with \(v'\) the algebraic and logarithmic part. Subtracting this equation from equation (80) gives
\[2\delta\alpha_m\psi_mx=\sum\alpha(\psi\theta'-\psi\theta)+v-v'.\tag{82}\]
With this settled, let \(c\) be the modulus of the function \(\psi\), and let \(\Delta x\) denote the function \(\pm\sqrt{(1-x^2)(1-c^2x^2)}\); then by what we saw in Chapter I (35) we have
\[\psi\theta'-\psi\theta=\psi y-v''\]
if we put
\[y=\frac{\theta'\Delta\theta-\theta\Delta\theta'}{1-c^2\theta^2\theta'^2},\]
with \(v''\) an algebraic and logarithmic expression.

Now let
\[\theta=p+q\Delta_mx,\quad\Delta\theta=r+\varrho\Delta_mx,\]
where \(p\), \(q\), \(r\), \(\varrho\) are rational functions of \(x\). Changing the sign of the radical \(\Delta_mx\) gives the values of \(\theta'\) and \(\Delta\theta'\), namely \NFolio{I}{554}\[\theta'=p-q\Delta_mx,\quad\Delta\theta'=r-\varrho\Delta_mx.\]
Substituting these values into the expression for \(y\), we see clearly that this function takes the form
\[y=t\Delta_mx,\tag{83}\]
where \(t\) is rational in \(x\). By formula (34) we see in the same way that \(\Delta y\) is rational in \(x\).

If we now put
\[z=\frac{y\Delta e+e\Delta y}{1-c^2e^2y^2},\]
where \(e\) is constant, we also have
\[\psi y=\psi z+v''',\]
and hence
\[\psi\theta'-\psi\theta=\psi z+v_1.\]
Now I say that we can make \(z\) a rational function of \(x\). For we need only give the constant \(e\) a value that makes \(\Delta e\) zero.

For example, let \(e=1\). We have
\[z=\frac{\Delta y}{1-c^2y^2}\quad\text{which gives}\quad\Delta z=\frac{c^2-1}{1-c^2y^2}y;\tag{84}\]
but, as we have just seen, \(y^2\) and \(\Delta y\) are rational functions of \(x\), so \(z\) is too.

Formula (82) therefore takes the following form:
\[2\delta\alpha_m\psi_mx=\sum\alpha.\psi z+V,\tag{85}\]
where \(V\) is an algebraic and logarithmic function, which by Theorem II can be put in the form
\[u+A_1\log v_1+A_2\log v_2+\cdots,\]
with all the quantities \(u\), \(v_1\), \(v_2\), \(\ldots\) of the form \(p+q\Delta_mx\).

Expanding the right-hand side of equation (85), we also have the formula
\[\left\{\begin{aligned}2\delta\alpha_m.\psi_mx=\alpha_1.\psi_1z_1&+\alpha_2.\psi_2z_2+\cdots+\alpha_{m-1}.\psi_{m-1}z_{m-1}\\&+\alpha_{m+1}.\psi_{m+1}z_{m+1}+\cdots+\alpha_\mu.\psi_\mu z_\mu+V,\end{aligned}\right.\tag{86}\]
where by the two equations (84, 83) all the quantities
\[z_1, \frac{\Delta_1z_1}{\Delta_mx}, z_2, \frac{\Delta_2z_2}{\Delta_mx}, z_3, \frac{\Delta_3z_3}{\Delta_mx}, \ldots z_\mu, \frac{\Delta_\mu z_\mu}{\Delta_mx}\]
\NFolio{I}{555}are rational functions of the variable \(x\). This formula is therefore a necessary consequence of the general formula (77). Notice that \(\delta\) is an integer and that the coefficients \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_\mu\) are exactly the same in both formulas. This is an essential remark.

By means of formula (86) we can now reduce the general formula (77) to a simpler one. Indeed, by eliminating the function \(\psi_mx\) between these two equations, we find an equation of the same form as the given one but containing fewer elliptic functions. Put \(m=\mu\) and put \(x_\mu\) in place of \(x\) in formula (86). We have
\[2\delta\alpha_\mu.\psi_\mu x_\mu=\alpha_1.\psi_1z_1+\alpha_2.\psi_2z_2+\cdots+\alpha_{\mu-1}.\psi_{\mu-1}z_{\mu-1}+V.\]
Eliminating the function \(\psi_\mu x_\mu\) between the two equations gives
\[\alpha_1(2\delta\psi_1x_1-\psi_1z_1)+\cdots+\alpha_{\mu-1}(2\delta\psi_{\mu-1}x_{\mu-1}-\psi_{\mu-1}z_{\mu-1})=V'.\tag{87}\]
But since \(2\delta\) is an integer, by what we saw in the preceding chapter we can find algebraic functions \(x_1'\), \(x_2'\), \(\ldots\) \(x_{\mu-1}'\) such that
\[\begin{gathered}2\delta\psi_1x_1-\psi_1z_1=\psi_1x_1'+V_1,\\2\delta\psi_2x_2-\psi_2z_2=\psi_2x_2'+V_2\\\text{etc.}\end{gathered}\]
So formula (87) gives this one:
\[\left\{\begin{aligned}\alpha_1.\psi_1x_1'&+\alpha_2.\psi_2x_2'+\cdots+\alpha_{\mu-1}.\psi_{\mu-1}x_{\mu-1}'\\&=u'+A_1'\log v_1'+A_2'\log v_2'+\cdots+A_{\nu'}'\log v_{\nu'}'.\end{aligned}\right.\tag{88}\]
This equation is exactly of the same form as the given one; it no longer contains the function \(\psi_\mu\), that is all. We can treat it in the same way and remove another function, for example \(\psi_{\mu-1}\). Continuing in this way, we finally reach an equation that contains only algebraic and logarithmic functions and presents no difficulty.

We see, then, that the general problem can be reduced to this one:

\emph{To satisfy in the most general way the equation}
\[\left\{\begin{aligned}\psi x=\beta_1.\psi_1y_1&+\beta_2.\psi_2y_2+\cdots+\beta_n.\psi_ny_n\\&+u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu,\end{aligned}\right.\tag{89}\]
\emph{where \(\psi\), \(\psi_1\), \(\psi_2\), \(\ldots\) \(\psi_n\) denote elliptic functions of the three kinds, on the assumption that} \NFolio{I}{556}\[y_1, y_2, \ldots y_n\]
\emph{are rational functions of \(x\) and that \(\Delta_1y_1\), \(\Delta_2y_2\), \(\ldots\) \(\Delta_ny_n\) are of the form \(p\Delta x\), where \(p\) is rational in \(x\) and \(\Delta x\) denotes the radical that occurs in the function \(\psi x\).}

Let
\[\Delta_1y_1=p_1\Delta x,\quad\Delta_2y_2=p_2\Delta x, \ldots \Delta_ny_n=p_n\Delta x.\]
Suppose these equations are satisfied, and let
\[\psi x=\int\frac{\theta x.dx}{\Delta x},\quad\psi_1x=\int\frac{\theta_1x.dx}{\Delta_1x}, \ldots \psi_nx=\int\frac{\theta_nx.dx}{\Delta_nx},\]
where \(\theta x\), \(\theta_1x\), \(\ldots\) \(\theta_nx\) are always rational functions, whose form depends on the nature of the functions \(\psi\), \(\psi_1\), \(\ldots\) \(\psi_n\). We have
\[\psi_my_m=\int\frac{\theta_my_m}{p_m}.\frac{dy_m}{dx}.\frac{dx}{\Delta x}.\]
Now \(\frac{\theta_my_m}{p_m}.\frac{dy_m}{dx}\) is a rational function of \(x\), so the integral on the right-hand side can be reduced to the form
\[\psi_my_m=r+A\varpi x+A_0\varpi_0x+A'\Pi(x,a')+A''\Pi(x,a'')+\cdots,\]
where \(r\) is an algebraic and logarithmic expression. If we transform all the functions \(\psi x\), \(\psi_1y_1\), \(\psi_2y_2\), \(\ldots\) in this way, equation (89) takes this form:
\[\left\{\begin{aligned}\alpha\varpi x+\alpha_0\varpi_0x&+\alpha_1\Pi(x,a_1)+\alpha_2\Pi(x,a_2)+\cdots+\alpha_\mu\Pi(x,a_\mu)\\&=u+A_1\log v_1+A_2\log v_2+\cdots.\end{aligned}\right.\tag{90}\]
From what we have just seen, it is clear that solving problem (89) can be reduced to solving the following problems:

\emph{Problem A.} Find all possible cases in which the equation
\[(1-y^2)(1-c'^2y^2)=p^2(1-x^2)(1-c^2x^2)\tag{91}\]
can be satisfied, supposing that \(y\) and \(p\) are rational functions of the indeterminate \(x\) and that \(c\) and \(c'\) are constants.

\emph{Problem B.} With equation (91) satisfied, reduce the three functions
\[\varpi(y,c'),\quad\varpi_0(y,c'),\quad\Pi(y,c',a)\]
to the form
\[r+A\varpi x+A_0\varpi_0x+A'\Pi(x,a')+A''\Pi(x,a'')+\cdots,\]
\NFolio{I}{557}where \(r\) is an algebraic and logarithmic expression.

\emph{Problem C.} Find the most general relation among functions with the same modulus and the same variable, that is, find the necessary and sufficient conditions for a function of the form
\[\alpha\varpi x+\alpha_0\varpi_0x+\alpha_1\Pi(x,a_1)+\alpha_2\Pi(x,a_2)+\cdots\]
to be expressible by algebraic functions and logarithms.

Solving these three problems completely will be the main object of our further investigations. We will begin with the last, which is the simplest.

\Head{\SecMark{I-28-s150}{CHAPTER III. Finding the most general possible relation between any number of elliptic functions of the same variable and the same modulus; or, the solution of problem C.}CHAPTER III.}
\Head{\emph{Finding the most general possible relation between any number of elliptic functions of the same variable and the same modulus; or, the solution of problem C.}}
As before, let
\[\Delta x=\pm\sqrt{(1-x^2)(1-c^2x^2)};\]
let \(\varpi x\), \(\varpi_0x\) be the functions of the first two kinds, and \(\Pi\alpha_1\), \(\Pi\alpha_2\), \(\ldots\) \(\Pi\alpha_\mu\) functions of the third kind with parameters \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_\mu\), so that
\[\varpi x=\int\frac{dx}{\Delta x},\quad\varpi_0x=\int\frac{x^2dx}{\Delta x},\quad\Pi\alpha_m=\int\frac{dx}{\left(1-\frac{x^2}{\alpha_m^2}\right)\Delta x}.\]
With this settled, we are to satisfy the equation
\[\left\{\begin{aligned}\beta\varpi x+\beta_0\varpi_0x&+\beta_1\Pi\alpha_1+\beta_2\Pi\alpha_2+\cdots+\beta_n\Pi\alpha_n\\&=u+A_1\log v_1+A_2\log v_2+\cdots+A_\nu\log v_\nu\end{aligned}\right.\tag{92}\]
in the most general way. By theorem VI we may suppose that \(u\), \(v_1\), \(v_2\), \(\ldots\) \(v_\nu\) are of the form \(p+q\Delta x\), where \(p\) and \(q\) are rational in \(x\).

We suppose, as we may, that no similar relation can be found that does not contain all the functions \(\Pi\alpha_1\), \(\Pi\alpha_2\), \(\ldots\) \(\Pi\alpha_n\). We suppose also that none of the parameters \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) is equal to \(\pm1\) or to \(\pm\frac{1}{c}\); for in that case, as we know, we could reduce the corresponding function of the third kind to the functions \(\varpi x\) and \(\varpi_0x\).

\NFolio{I}{558}With this settled, denote the left-hand side of equation (92) by \(\psi x\) and the right-hand side by \(u+\sum A\log v\). We have
\[\psi x=u+\sum A\log v.\tag{93}\]

It is clear that this equation still holds if the radical \(\Delta x\) changes sign. So, denoting the corresponding values of \(u\) and \(v\) by \(u'\) and \(v'\), we have
\[-\psi x=u'+\sum A\log v'.\]
This gives
\[2\psi x=u-u'+\sum A\log\frac{v}{v'}.\]
Put \(-x\) in place of \(+x\) here. We may suppose that \(\Delta x\) stays unchanged; the function \(\psi x\) changes sign, and consequently, denoting the corresponding values of \(u\), \(u'\), \(v\), \(v'\) by \(u''\), \(u'''\), \(v''\), \(v'''\), we have
\[-2\psi x=u''-u'''+\sum A\log\frac{v''}{v'''}.\]
From this we get
\[\psi x=\frac{1}{4}(u-u'-u''+u''')+\frac{1}{4}\sum A\log\frac{vv'''}{v'v''}.\]
Let
\[v=p+qx+(p'+q'x)\Delta x,\]
where \(p\), \(q\), \(p'\), \(q'\) are even functions. Then we have
\[\begin{aligned}v'&=p+qx-(p'+q'x)\Delta x,\\v''&=p-qx+(p'-q'x)\Delta x,\\v'''&=p-qx-(p'-q'x)\Delta x,\end{aligned}\]
so
\[\begin{aligned}vv'''&=p^2-q^2x^2-(p'^2-q'^2x^2)(\Delta x)^2+2x(pq'-qp')\Delta x,\\v'v''&=p^2-q^2x^2-(p'^2-q'^2x^2)(\Delta x)^2-2x(pq'-qp')\Delta x,\end{aligned}\]
and consequently
\[\frac{vv'''}{v'v''}=\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x},\]
where \(fx\) and \(\varphi x\) are integral functions, one \emph{even} and the other \emph{odd.} We suppose, as we may, that they have no common divisor.

The algebraic part \(\frac{1}{4}(u-u'+u'''-u'')\) is obviously of the form \(r\Delta x\), where \(r\) is an odd function of \(x\). If we write \(A\) in place of \(\frac{1}{4}A\), the expression for \(\psi x\) takes the following form: \NFolio{I}{559}\[\psi x=r\Delta x+\sum A\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x}.\tag{94}\]
As for the coefficients \(A_1\), \(A_2\), \(\ldots\) \(A_\nu\), we may suppose that there can be no relation among them of the form
\[m_1A_1+m_2A_2+\cdots+m_\nu A_\nu=0,\tag{95}\]
where \(m_1\), \(m_2\), \(\ldots\) \(m_\nu\) are integers. For if this equation held, we would have
\[\sum A\log v=\frac{1}{m_\nu}\left\{A_1\log\frac{v_1^{m_\nu}}{v_\nu^{m_1}}+A_2\log\frac{v_2^{m_\nu}}{v_\nu^{m_2}}+\cdots+A_{\nu-1}\log\frac{v_{\nu-1}^{m_\nu}}{v_\nu^{m_{\nu-1}}}\right\},\]
that is,
\[\sum A\log v=A_1'\log v_1'+A_2'\log v_2'+\cdots+A_{\nu-1}'\log v_{\nu-1}',\]
an equation whose right-hand side contains fewer logarithms than its left-hand side. We can repeat this reduction until an equation like (95) is impossible. With this settled, we must take the differential of both sides and compare the resulting algebraic functions.

Consider first the logarithmic part of the right-hand side of formula (94). For brevity, let
\[\varrho=\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x}.\tag{96}\]
On differentiating we get an expression of the form
\[d\varrho=\frac{v.dx}{[(fx)^2-(\varphi x)^2(\Delta x)^2]\Delta x},\tag{97}\]
where \(v\) is an even integral function of \(x\), namely
\[v=2(fx.\varphi'x-\varphi x.f'x)(\Delta x)^2-2fx.\varphi x.[(1+c^2)x-2c^2x^3].\tag{98}\]
If we put
\[\theta x=(fx)^2-(\varphi x)^2(\Delta x)^2,\tag{99}\]
we can also write \(v\) in this form:
\[v\varphi x=2f'x.\theta x-fx.\theta'x,\tag{100}\]
an equation that is easy to verify.

With this settled, let us decompose the integral function \(\theta x\) into factors of the form \((x^2-a^2)^m\) and accordingly put
\[(fx)^2-(\varphi x)^2(\Delta x)^2=(x^2-a_1^2)^{m_1}(x^2-a_2^2)^{m_2}\ldots(x^2-a_\mu^2)^{m_\mu}=\theta x.\tag{101}\]
\NFolio{I}{560}Now equation (100) shows that if \(\theta x\) has the factor \((x^2-a^2)^m\), then \(v\) necessarily has the factor \((x^2-a^2)^{m-1}\); so the rational function \(\frac{v}{\theta x}\) can be decomposed as follows:
\[\frac{v}{\theta x}=t+\frac{\beta_1'}{a_1^2-x^2}+\frac{\beta_2'}{a_2^2-x^2}+\cdots+\frac{\beta_\mu'}{a_\mu^2-x^2},\tag{102}\]
where \(t\) is the integral part and \(\beta_1'\), \(\beta_2'\), \(\ldots\) \(\beta_\mu'\) are constants. First I say that \(t\) is a constant. For the expression (98) for \(v\) shows that the degree of this function can never exceed that of \(\theta x\). To find the coefficients \(\beta_1'\), \(\beta_2'\), \(\ldots\), call any one of them \(\beta'\), corresponding to the factor \((x^2-a^2)^m\) of \(\theta x\). We have
\[\beta'=\frac{v(a^2-x^2)}{\theta x}\quad\text{when}\quad x=a,\]
but if we put
\[\theta x=R(a^2-x^2)^m,\]
we have by equation (100)
\[\frac{v(a^2-x^2)}{\theta x}=\frac{2f'x}{\varphi x}(a^2-x^2)-\frac{fx}{\varphi x}\frac{dR}{R.dx}(a^2-x^2)+2mx\frac{fx}{\varphi x}.\]
So, putting \(x=a\), we get
\[\beta'=2ma\frac{fa}{\varphi a}.\]
Now we have \((fa)^2-(\varphi a)^2(\Delta a)^2=0\), so
\[fa+\varphi a.\Delta a=0,\]
and hence
\[\beta'=-2ma\Delta a.\]
We therefore have
\[\frac{v}{\theta x}=k-\frac{2m_1a_1\Delta a_1}{a_1^2-x^2}-\frac{2m_2a_2\Delta a_2}{a_2^2-x^2}-\cdots-\frac{2m_\mu a_\mu\Delta a_\mu}{a_\mu^2-x^2}.\tag{103}\]
Multiplying by \(\frac{dx}{\Delta x}\) gives the value of \(d\varrho\). So formula (94), on differentiation, gives
\[\begin{aligned}\beta+\beta_0x^2+\frac{\alpha_1^2\beta_1}{\alpha_1^2-x^2}+\frac{\alpha_2^2\beta_2}{\alpha_2^2-x^2}+\cdots+\frac{\alpha_n^2\beta_n}{\alpha_n^2-x^2}&=\frac{dr}{dx}(\Delta x)^2-r[(1+c^2)x-2c^2x^3]\\&+A_1\left(k_1-\frac{2m_1a_1\Delta a_1}{a_1^2-x^2}-\frac{2m_2a_2\Delta a_2}{a_2^2-x^2}-\cdots\right)\\&+A_2\left(k_2-\frac{2m_1'a_1'\Delta a_1'}{a_1'^2-x^2}-\frac{2m_2'a_2'\Delta a_2'}{a_2'^2-x^2}-\cdots\right)\\&+\text{etc.}\end{aligned}\]
\NFolio{I}{561}If we substitute any rational function of \(x\) for \(r\), we see without difficulty that it is impossible to satisfy this equation unless \(r\) is equal to zero. Recalling that we supposed it impossible to find a relation between fewer of the functions \(\Pi\alpha_1\), \(\Pi\alpha_2\), \(\ldots\) \(\Pi\alpha_n\), and bearing in mind the impossibility of an equation of the form (95), we can easily see that all the coefficients \(A_1\), \(A_2\), \(\ldots\) \(A_\nu\) must be zero except one. So let
\[A_2=A_3=\cdots=A_\nu=0\quad\text{and}\quad A_1=1.\]
We have
\[\begin{aligned}\beta+\beta_0x^2&+\frac{\alpha_1^2\beta_1}{\alpha_1^2-x^2}+\frac{\alpha_2^2\beta_2}{\alpha_2^2-x^2}+\cdots+\frac{\alpha_n^2\beta_n}{\alpha_n^2-x^2}\\&=k_1-\frac{2m_1a_1\Delta a_1}{a_1^2-x^2}-\frac{2m_2a_2\Delta a_2}{a_2^2-x^2}-\cdots-\frac{2m_\mu a_\mu\Delta a_\mu}{a_\mu^2-x^2},\end{aligned}\]
so
\[\begin{gathered}\beta=k_1,\quad\beta_0=0,\quad\alpha_1=a_1,\quad\alpha_2=a_2, \ldots\\\beta_1=-\frac{2m_1\Delta a_1}{a_1},\quad\beta_2=-\frac{2m_2\Delta a_2}{a_2}, \ldots.\end{gathered}\]
With this settled, the general formula (94) takes the form
\[\beta.\varpi x-\frac{2m_1\Delta\alpha_1}{\alpha_1}\Pi\alpha_1-\cdots-\frac{2m_n\Delta\alpha_n}{\alpha_n}\Pi\alpha_n=\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x}+C,\tag{104}\]
where the parameters \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) must satisfy the equation
\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=(x^2-\alpha_1^2)^{m_1}(x^2-\alpha_2^2)^{m_2}\ldots(x^2-\alpha_n^2)^{m_n},\tag{105}\]
one of the functions \(fx\), \(\varphi x\) being even and the other odd.

This, then, is the most general relation between functions with the same modulus and the same variable. It is remarkable that the function of the second kind does not enter into this relation. As for the constant quantity \(\beta\) that multiplies the function of the first kind \(\varpi x\), it can reduce to zero in certain circumstances.

Equation (105), which gives the necessary relations between the parameters \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), is of exactly the same form as the one we considered in chapter I. If we regard \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) as variables, it gives, by theorem I,
\[\left\{\begin{aligned}&m_1\Pi'\alpha_1+m_2\Pi'\alpha_2+\cdots+m_n\Pi'\alpha_n=C-\frac{a}{2\Delta a}\log\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a},\\&m_1\varpi\alpha_1+m_2\varpi\alpha_2+\cdots+m_n\varpi\alpha_n=C,\end{aligned}\right.\tag{106}\]
\NFolio{I}{562}\[\text{where}\quad\Pi'\alpha=\int\frac{d\alpha}{\left(1-\frac{\alpha^2}{a^2}\right)\Delta\alpha}.\]
The parameters \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) therefore satisfy the differential equation
\[\frac{m_1d\alpha_1}{\Delta\alpha_1}+\frac{m_2d\alpha_2}{\Delta\alpha_2}+\cdots+\frac{m_nd\alpha_n}{\Delta\alpha_n}=0.\tag{107}\]

To find all functions of the third kind that are reducible to the first kind as indefinite integrals, we must put \(n=1\). Setting \(\alpha_1=\alpha\), \(m_1=m\), we have
\[\Pi\alpha=\frac{\beta\alpha}{2m\Delta\alpha}\varpi x-\frac{\alpha}{2m\Delta\alpha}\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x}.\tag{108}\]
To determine the parameter \(\alpha\), we have in this case the equation
\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=(x^2-\alpha^2)^m,\tag{109}\]
so that \(\alpha\) depends on an equation that is generally of degree \(m^2\). The simplest case is when \(m=2\). In this case we have
\[\varphi x=\frac{1}{c}\sqrt{-1},\quad fx=ax,\]
so
\[(x^2-\alpha^2)^2=x^4-\left(\frac{1+c^2}{c^2}-a^2\right)x^2+\frac{1}{c^2}=\left(x^2\pm\frac{1}{c}\right)^2;\]
thus \(\alpha\) can have the two values \(\frac{1}{\sqrt{c}}\), \(\frac{1}{\sqrt{-c}}\). The corresponding values of \(a\) are \(1-\frac{1}{c}\), \(1+\frac{1}{c}\). We thus have
\[\Pi\left(\frac{1}{\sqrt{c}}\right)=\int\frac{dx}{(1-cx^2)\Delta x}=k\varpi x+\frac{1}{4}\frac{\sqrt{-1}}{c-1}\log\frac{(c-1)x+\sqrt{-1}.\Delta x}{(c-1)x-\sqrt{-1}.\Delta x},\]
where we may change the sign of \(c\).

If \(m=3\), then in the case where \(fx\) is odd we have
\[fx=x^3+ax,\quad\varphi x=b,\]
so
\[(x^3+ax)^2-b^2(1-x^2)(1-c^2x^2)=(x^2-\alpha^2)^3.\]
From this we get
\[\alpha^3=b,\quad\alpha^3+a\alpha+b\Delta\alpha=0,\quad2a-c^2b^2=-3\alpha^2,\quad a^2+(1+c^2)b^2=3\alpha^4,\]
and so, eliminating \(a\) and \(b\), we find
\[a=\frac{1}{2}(c^2\alpha^6-3\alpha^2),\]
\NFolio{I}{563}\[\Delta\alpha=\frac{1}{2}(1-c^2\alpha^4).\]
So if \(\alpha\) is a root of this equation, we have
\[\Pi\alpha=\int\frac{dx}{\left(1-\frac{x^2}{\alpha^2}\right)\Delta x}=k\varpi x-\frac{1}{3}\frac{\alpha}{1-c^2\alpha^4}\log\frac{x^3+\frac{1}{2}(c^2\alpha^6-3\alpha^2)x+\alpha^3.\Delta x}{x^3+\frac{1}{2}(c^2\alpha^6-3\alpha^2)x-\alpha^3.\Delta x}.\]

In general, for any \(m\), the quantity \(\alpha\) is a root of one of the two equations
\[x_m=0,\quad x_m=\frac{1}{0},\tag{110}\]
where \(x_m\) is the function of \(x\) we considered in section 4 of chapter I, such that
\[\frac{dx_m}{\Delta x_m}=m\frac{dx}{\Delta x}\]
and at the same time
\[x_m=0\quad\text{when}\quad x=0.\]
We may also note that if we denote a root of \(x_m=0\) by \(\alpha\), then \(\frac{1}{c\alpha}\) is a root of the equation \(x_m=\frac{1}{0}\). To prove that \(\alpha\) satisfies one of equations (110), we need only note that by (39) we have
\[p^2-q^2(\Delta x)^2=(x^2-\alpha^2)^m(x^2-\alpha_m^2),\tag{111}\]
where \(\alpha_m\) denotes the same function of \(\alpha\) as \(x_m\) does of \(x\). Multiplying the two equations (109, 111) side by side gives
\[[pfx\pm q\varphi x(\Delta x)^2]^2-(p\varphi x\pm qfx)^2(\Delta x)^2=(x^2-\alpha^2)^{2m}(x^2-\alpha_m^2).\tag{111'}\]
Now from the same equations we get
\[p^2(fx)^2-q^2(\varphi x)^2(\Delta x)^4=(x^2-\alpha^2)^m.R,\]
where \(R\) is an integral function. It follows that one of the two functions
\[pfx+q\varphi x(\Delta x)^2,\quad pfx-q\varphi x(\Delta x)^2\]
is divisible by \((x^2-\alpha^2)^m\); so, dividing equation (111') by \((x^2-\alpha^2)^{2m}\), we get an equation of the form
\[r^2-\varrho^2(\Delta x)^2=x^2-\alpha_m^2,\]
where one of the functions \(r\) and \(\varrho\) is even and the other odd. We must therefore have first \(\varrho=0\), and then \(r^2=x^2-\alpha_m^2\), which gives \(\alpha_m=0\), or \(\alpha_m=\frac{1}{0}\). Conversely, if one of these equations holds, it is clear from the form of \NFolio{I}{564}equation (111) that we can satisfy equation (109). Note that in the case we are considering, \(\beta\) can never be zero. So there is no function of the third kind expressible by algebraic and logarithmic functions.

The most remarkable particular case of the general formula (104) is when \(n=3\) and \(m_1=m_2=m_3=1\). In this case, putting \(\alpha_3=\alpha\), \(\Delta\alpha_3=-\Delta\alpha\), we have
\[\frac{\Delta\alpha_1}{\alpha_1}\Pi\alpha_1+\frac{\Delta\alpha_2}{\alpha_2}\Pi\alpha_2=\frac{\Delta\alpha}{\alpha}\Pi\alpha+\beta.\varpi x-\frac{1}{2}\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x},\tag{112}\]
where
\[\left\{\begin{aligned}&\qquad fx=x^3+ax,\quad\varphi x=b,\\&\text{so that}\\&\qquad(x^3+ax)^2-b^2(1-x^2)(1-c^2x^2)=(x^2-\alpha^2)(x^2-\alpha_1^2)(x^2-\alpha_2^2),\end{aligned}\right.\tag{113}\]
from which we get, as in section 3 of chapter I,
\[\left\{\begin{aligned}\alpha&=\frac{\alpha_1\Delta\alpha_2+\alpha_2\Delta\alpha_1}{1-c^2\alpha_1^2\alpha_2^2},\\b&=\alpha\alpha_1\alpha_2;\quad a=\frac{1}{2}(c^2\alpha^2\alpha_1^2\alpha_2^2-\alpha^2-\alpha_1^2-\alpha_2^2),\\\frac{\Delta\alpha}{\alpha}&=\frac{\alpha^2+a}{\alpha\alpha_1\alpha_2};\quad\beta=-c^2\alpha\alpha_1\alpha_2.\end{aligned}\right.\tag{114}\]
The two parameters \(\alpha_1\), \(\alpha_2\) are therefore arbitrary.

As a particular case, we should note the one where \(\alpha_2\) is infinite. In this case we have
\[\alpha=\pm\frac{1}{c\alpha_1}.\]
So we can reduce one of two functions to the other when their parameters are \(\alpha\), \(\frac{1}{c\alpha}\), respectively. The formula for making this reduction is
\[\Pi\alpha+\Pi\left(\frac{1}{c\alpha}\right)=\varpi x+\frac{1}{2}\frac{\alpha}{\Delta\alpha}\log\frac{x\Delta\alpha+\alpha\Delta x}{x\Delta\alpha-\alpha\Delta x}.\tag{115}\]
To find all functions that are reducible one to another, we need only put \(n=2\) in formula (104). This gives
\[m_1\frac{\Delta\alpha_1}{\alpha_1}\Pi\alpha_1+m_2\frac{\Delta\alpha_2}{\alpha_2}\Pi\alpha_2=\beta.\varpi x-\frac{1}{2}\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x},\tag{116}\]
where the parameters \(\alpha_1\) and \(\alpha_2\) are related by the equation \NFolio{I}{565}\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=(x^2-\alpha_1^2)^{m_1}(x^2-\alpha_2^2)^{m_2},\tag{117}\]
which gives a single equation between \(\alpha_1\) and \(\alpha_2\).

\Head{\SecMark{I-28-s166}{CHAPTER IV. On the equation (1-y²)(1-c'²y²)=r²(1-x²)(1-c²x²).}CHAPTER IV.}
\Head{\emph{On the equation} \((1-y^2)(1-c'^2y^2)=r^2(1-x^2)(1-c^2x^2)\).}
Consider now problem (\(A\)), namely to satisfy in the most general way the equation
\[(1-y^2)(1-c'^2y^2)=r^2(1-x^2)(1-c^2x^2),\tag{118}\]
where \(y\) and \(r\) are rational functions of \(x\). The first method that suggests itself for solving this problem is the method of undetermined coefficients, but it hardly seems applicable if the degree of the function \(y\) is at all high; at least it would be very laborious to apply. I will indicate another that leads quite simply to the solution of this problem, which seems to me the most important in the theory of elliptic functions.

\Head{\SecMark{I-28-s169}{§ 1. Reducing the problem to that of satisfying the equation: dy/(y,c')=/(x,c).}§ 1.}
\Head{\emph{Reducing the problem to that of satisfying the equation:} \(\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}\).}
We will first see that if equation (118) holds, we must have
\[r=\frac{1}{\varepsilon}\frac{dy}{dx},\]
where \(\varepsilon\) is constant.

It is easy to see that the two factors \(1-y^2\), \(1-c'^2y^2\) cannot vanish at the same time, for that would give \(c'^2=1\), but this case is excluded. So we must have separately
\[1-y^2=r_1^2\varrho,\quad1-c'^2y^2=r_2^2\varrho',\tag{119}\]
where \(r_1\) and \(r_2\) are rational functions whose product is equal to \(r\). We also have
\[\varrho\varrho'=(1-x^2)(1-c^2x^2).\]
Now, differentiating the two equations (119), we get
\[\left\{\begin{aligned}-2ydy&=r_1(r_1d\varrho+2\varrho dr_1),\\-2c'^2ydy&=r_2(r_2d\varrho'+2\varrho'dr_2).\end{aligned}\right.\tag{120}\]
\NFolio{I}{566}But it is clear that \(y\) cannot have a common factor with either \(r_1\) or \(r_2\), so the numerator of the rational fraction \(\frac{dy}{dx}\) must be divisible by \(r_1\) and by \(r_2\); but these two functions cannot vanish at the same time, so we must have
\[\frac{dy}{dx}=r_1r_2v=rv,\tag{121}\]
where \(v\) is a rational function of \(x\) that does not become infinite when we give \(x\) a value that gives \(r=0\). Let \(y=\frac{p}{q}\), where \(p\) and \(q\) are two integral functions of \(x\) with no common divisor. We obviously have
\[\left\{\begin{aligned}&\qquad r=\frac{\theta}{q^2},\\&\text{so}\\&\qquad q^2\frac{dy}{dx}=\theta v=\frac{qdp-pdq}{dx}.\end{aligned}\right.\tag{122}\]
This shows that \(v\) is an integral function. Now I say that \(v\) reduces to a constant. Denote the degrees of the functions \(p\) and \(q\) by \(m\) and \(n\), and those of \(\theta\) and \(v\) by \(\mu\) and \(\nu\). With this settled, there are three cases to consider:

1) \emph{If \(m>n\).} In this case equation
\[(q^2-p^2)(q^2-c'^2p^2)=\theta^2(1-x^2)(1-c^2x^2)\tag{123}\]
shows that we must have
\[4m=2\mu+4;\]
but since we have
\[\theta v=\frac{qdp-pdq}{dx},\]
it follows that
\[\mu+\nu=m+n-1,\]
so
\[\nu<2m-\mu-1,\]
or, since \(2m-\mu=2\),
\[\nu<1,\]
so
\[\nu=0,\]
and consequently \(v\) is constant.

2) \emph{If \(n>m\).} In the same way we have \NFolio{I}{567}\[\begin{gathered}4n=2\mu+4,\quad2n-\mu=2,\\\nu<2n-\mu-1,\quad\nu<1,\quad\nu=0,\end{gathered}\]
so in this case too \(v\) is equal to a constant.

3) \emph{If \(n=m\).} In this case it can happen that the degree of one of the functions
\[q-p,\quad q+p,\quad q-c'p,\quad q+c'p\]
is less than \(n=m\). So let, for example,
\[q-p=\varphi,\]
where the degree of \(\varphi\), which we denote by \(m-k\), cannot exceed \(m\). By equation (123) we have
\[4m-k=2\mu+4,\]
which gives
\[2m-\mu=2+\frac{1}{2}k.\]
Now, if we substitute the value \(q=p+\varphi\), we have
\[\theta v=\frac{qdp-pdq}{dx}=\frac{\varphi dp-pd\varphi}{dx},\]
so
\[\mu+\nu=m+m-k-1=2m-k-1\]
if \(k>0\), and
\[\mu+\nu=m+m-k-2=2m-k-2\]
if \(k=0\). In the first case we have
\[\nu=2m-\mu-k-1=1-\frac{1}{2}k=0,\]
and in the second
\[\nu=2m-\mu-2=0.\]
So the degree of the integral function \(v\) is zero in every case, and consequently \(v\) reduces to a constant. Denoting it by \(\varepsilon\), we have
\[\varepsilon r=\frac{dy}{dx}.\tag{124}\]

With this settled, the equation
\[(1-y^2)(1-c'^2y^2)=\left(\frac{dy}{dx}\right)^2\varepsilon^{-2}(1-x^2)(1-c^2x^2)\]
gives the following: \NFolio{I}{568}\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\frac{\varepsilon.dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\tag{125}\]
The problem thus comes down to satisfying this equation in the most general way, supposing \(y\) rational in \(x\). On integrating we have
\[\varpi(y,c')=\varepsilon.\varpi(x,c)+C.\tag{126}\]
Comparing this result with what we proved in chapter II gives the following theorem:

\emph{Theorem} VIII. “If there is any relation between any number of elliptic functions, and we denote by \(c\) the modulus of any one we choose, then among the other functions we find at least one with modulus \(c'\) such that between \emph{the functions of the first kind} corresponding to the moduli \(c'\) and \(c\) we have this very simple relation
\[\varpi(y,c')=\varepsilon.\varpi(x,c)+C,\]
where \(y\) is a rational function of \(x\) and \(\varepsilon\) is a constant quantity.”

This theorem is of the greatest importance in the theory of elliptic functions.

We must now find all the values of \(y\) and of the moduli \(c'\) and \(c\) that satisfy equation (125). If the function \(y\) contains powers of \(x\) higher than the first, it has a certain property that leads to its general expression once we know the complete solution in the case where \(y\) contains \(x\) only to the first power. This is why we will give the solution for this case first.

\Head{\SecMark{I-28-s180}{§ 2. Solving the problem when y=α+βx/α'+β'x.}§ 2.}
\Head{\emph{Solving the problem when \(y=\frac{\alpha+\beta x}{\alpha'+\beta'x}\).}}
Once we substitute this value of \(y\) in the equation
\[\varepsilon^2(1-y^2)(1-c'^2y^2)=(1-x^2)(1-c^2x^2)\left(\frac{dy}{dx}\right)^2,\]
nothing is easier than finding all the possible solutions. I will just write them down:
\[\text{I.}\quad c'=\pm c,\quad y=\pm x,\quad y=\pm\frac{1}{cx},\quad\varepsilon=\pm1\]
\NFolio{I}{569}\[\begin{aligned}&\text{II.}\quad c'=\pm\frac{1}{c},\quad y=\pm cx,\quad y=\pm\frac{1}{x},\quad\varepsilon=\pm c,\\&\text{III.}\quad c'=\pm\left(\frac{1-\sqrt{c}}{1+\sqrt{c}}\right)^2,\quad y=\pm\frac{1+\sqrt{c}}{1-\sqrt{c}}.\frac{1\pm x\sqrt{c}}{1\mp x\sqrt{c}},\quad\varepsilon=\pm\frac{1}{2}\sqrt{-1}(1+\sqrt{c})^2,\\&\text{IV.}\quad c'=\pm\left(\frac{1+\sqrt{c}}{1-\sqrt{c}}\right)^2,\quad y=\pm\frac{1-\sqrt{c}}{1+\sqrt{c}}.\frac{1\pm x\sqrt{c}}{1\mp x\sqrt{c}},\quad\varepsilon=\pm\frac{1}{2}\sqrt{-1}(1-\sqrt{c})^2,\\&\text{V.}\quad c'=\pm\left(\frac{1-\sqrt{-c}}{1+\sqrt{-c}}\right)^2,\quad y=\pm\frac{1+\sqrt{-c}}{1-\sqrt{-c}}.\frac{1\pm x\sqrt{-c}}{1\mp x\sqrt{-c}},\quad\varepsilon=\pm\frac{1}{2}\sqrt{-1}(1+\sqrt{-c})^2,\\&\text{VI.}\quad c'=\pm\left(\frac{1+\sqrt{-c}}{1-\sqrt{-c}}\right)^2,\quad y=\pm\frac{1-\sqrt{-c}}{1+\sqrt{-c}}.\frac{1\pm x\sqrt{-c}}{1\mp x\sqrt{-c}},\quad\varepsilon=\pm\frac{1}{2}\sqrt{-1}(1-\sqrt{-c})^2.\end{aligned}\]
We see that the modulus \(c'\) has six different values. The function \(y\) has twelve, for each value of \(c'\) corresponds to two different values of \(y\). These formulas will be useful in solving the general problem.

\Head{\SecMark{I-28-s183}{§ 3. A general property of the rational function y that satisfies an equation of the form: dy/'y=/x.}§ 3.}
\Head{\emph{A general property of the rational function \(y\) that satisfies an equation of the form:} \(\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\).}
For brevity, let
\[\sqrt{(1-y^2)(1-c'^2y^2)}=\Delta'y\quad\text{and}\quad\sqrt{(1-x^2)(1-c^2x^2)}=\Delta x.\]
Equation (125), which we are to satisfy, then takes the form
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\tag{127}\]
where \(y\) is supposed to be a \emph{rational} function of \(x\). Let
\[y=\psi x\tag{128}\]
be the function we are looking for. If, when we reduce \(\psi x\) to its simplest expression, the variable \(x\) occurs in it to powers up to and including the \(\mu\)th, we say for short that \(\psi x\) is a rational function of \(x\) of degree \(\mu\). Its general form is therefore
\[\psi x=\frac{A_0+A_1x+A_2x^2+\cdots+A_\mu x^\mu}{B_0+B_1x+B_2x^2+\cdots+B_\mu x^\mu},\tag{129}\]
with the numerator and denominator having no common divisor, and the two coefficients \(A_\mu\) and \(B_\mu\) not both zero.

\NFolio{I}{570}With this settled, if we regard \(x\) as a function of \(y\), the equation \(y=\psi x\) gives \(\mu\) values for \(x\), which are necessarily unequal if we suppose \(y\) arbitrary. It is obvious that all these values of \(x\) also satisfy the differential equation
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}.\]
So, denoting two of them by \(x\) and \(x'\), we have at the same time
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx'}{\Delta x'}.\]
Equating these two values of \(\frac{dy}{\Delta'y}\) gives
\[\frac{dx'}{\Delta x'}=\frac{dx}{\Delta x}.\]
Such a relation therefore always holds between any two roots of the equation
\[y=\psi x.\]
It is easy to get an algebraic equation between \(x'\) and \(x\) from this. For by equation (36) the complete integral of this equation is
\[x'=\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2},\tag{130}\]
where \(e\) is a constant. Now since \(x\) and \(x'\) are both roots of the equation \(y=\psi x\), we have
\[y=\psi x,\quad y=\psi x',\]
so
\[\psi x'=\psi x,\tag{131}\]
and since \(y\) is variable, this equation must hold for any value of \(x\). We therefore have this theorem at once:

\emph{Theorem} IX. “For a rational function \(y\) of \(x\) of degree \(\mu\) to satisfy a differential equation of the form
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\]
the function \(y\) must remain unchanged when \(x\) is replaced by \(\mu\) different values of the form
\[\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2},\]
where \(e\) is constant.”

\NFolio{I}{571}As we are about to see, this theorem leads in the simplest way to the general expression for \(y\). We need only determine suitable values of the constant \(e\); for once these are found, nothing is easier than determining all the other necessary conditions. Let us first look for this constant.

\Head{\SecMark{I-28-s189}{§ 4. Finding all the roots of the equation y=ψx.}§ 4.}
\Head{\emph{Finding all the roots of the equation \(y=\psi x\).}}
For brevity, put
\[\theta x=\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2}.\tag{132}\]
Then, from what we have just seen (131), we have
\[\psi(\theta x)=\psi x,\tag{133}\]
where the sign of the radical \(\Delta x\) is obviously arbitrary. Now I note that since this equation holds for any value of \(x\), it still holds if we put \(\theta x\) in place of \(x\). So we have
\[\psi[\theta(\theta x)]=\psi(\theta x)=\psi x.\]
If we again put \(\theta x\) in place of \(x\) and continue in this way, we have
\[y=\psi x=\psi(\theta x)=\psi(\theta^2x)=\psi(\theta^3x)=\cdots=\psi(\theta^nx)=\text{etc.},\]
where for brevity we have put
\[\theta^2x=\theta\theta x,\quad\theta^3x=\theta\theta^2x, \ldots\quad\text{etc.}\quad\theta^nx=\theta\theta^{n-1}x\]

It follows that all the quantities in the sequence
\[x, \theta x, \theta^2x, \ldots \theta^nx, \ldots\tag{134}\]
are roots of the equation \(y=\psi x\). Now since this equation has only a limited number of roots, namely \(\mu\), several of the quantities in sequence (134) must be equal. The question is whether this is possible. To see this, we must first have the general expression for \(\theta^nx\) as a function of \(x\) and \(e\). Let us for the moment regard \(e\) as an independent variable. Then by equation (132) we have
\[\begin{gathered}\theta^nx=\frac{\theta^{n-1}x.\Delta e+e\Delta(\theta^{n-1}x)}{1-c^2e^2(\theta^{n-1}x)^2},\\\frac{d(\theta^nx)}{\Delta(\theta^nx)}=\frac{d(\theta^{n-1}x)}{\Delta(\theta^{n-1}x)}+\frac{de}{\Delta e}.\end{gathered}\]
\NFolio{I}{572}If we put \(n-1\), \(n-2\), \(\ldots\) 2, 1 successively in place of \(n\) in this equation and use, as we may, the same signs for the radicals \(\Delta(\theta^nx)\), \(\Delta(\theta^{n-1}x)\) \(\ldots\) \(\Delta(\theta x)\), \(\Delta x\) in consecutive equations, we have at once
\[\frac{d(\theta^nx)}{\Delta(\theta^nx)}=\frac{dx}{\Delta x}+n\frac{de}{\Delta e}.\]
With this settled, let us determine, by the rules in section 4 of chapter I, a rational function \(e_n\) of \(e\) such that
\[\frac{de_n}{\Delta e_n}=n\frac{de}{\Delta e}.\]
We have
\[\frac{d(\theta^nx)}{\Delta(\theta^nx)}=\frac{dx}{\Delta x}+\frac{de_n}{\Delta e_n}.\]
But if we put
\[x'=\frac{x\Delta e_n+e_n\Delta x}{1-c^2e_n^2x^2},\]
we have
\[\frac{dx'}{\Delta x'}=\frac{dx}{\Delta x}+\frac{de_n}{\Delta e_n},\]
so
\[\frac{d(\theta^nx)}{\Delta(\theta^nx)}=\frac{dx'}{\Delta x'}.\]
This last equation gives the following:
\[\theta^nx=\frac{x'\Delta e'+e'\Delta x'}{1-c^2e'^2x'^2},\]
where \(e'\) is a constant.

To determine this constant, put \(e=0\); then we have \(e_n=0\) and \(\Delta e_n=1\). The value of \(x'\) then becomes \(x'=x\), and hence the value of \(\theta^nx\) is
\[\theta^nx=\frac{x\Delta e'+e'\Delta x}{1-c^2e'^2x^2}.\]
But since we have \(\theta x=x\), we also have \(\theta^nx=x\), so
\[x=\frac{x\Delta e'+e'\Delta x}{1-c^2e'^2x^2}.\]
This equation must hold for any value of \(x\), and that is possible only if we have separately \(e'=0\) and \(\Delta e'=1\); so we have
\[\theta^nx=x',\]
\NFolio{I}{573}that is,
\[\theta^nx=\frac{x\Delta e_n+e_n\Delta x}{1-c^2e_n^2x^2}.\tag{135}\]
This is the expression for \(\theta^nx\) for any value of the integer \(n\). As we see, it has the form that any root of the equation \(y=\psi x\) must have.

With this settled, let \(\theta^mx\) and \(\theta^{m+n}x\) be two equal quantities in sequence (134); by the remark above, there are always two such quantities. We have
\[\theta^{m+n}x=\theta^mx,\]
but \(\theta^{m+n}x\) is obviously the same as \(\theta^n(\theta^mx)\), so putting \(x\) in place of \(\theta^mx\) gives
\[\theta^nx=x.\tag{136}\]
Such an equation must therefore always hold, whatever \(x\) may be. If it does hold, it is clear that sequence (134) contains only \(n\) different terms, for after \(\theta^{n-1}x\) the terms repeat in the same order, since \(\theta^{n+1}x=\theta x\), \(\theta^{n+2}x=\theta^2x\), etc. If we suppose, as we may, that \(n\), in the equation \(\theta^nx=x\), has the least possible value for the given value of \(e\), it is equally clear that the \(n\) quantities
\[x, \theta x, \theta^2x, \ldots \theta^{n-1}x\tag{137}\]
are necessarily different from one another. For if, for example, we had
\[\theta^mx=\theta^{m+\mu}x,\]
it would follow that \(\theta^\mu x=x\), contrary to our supposition, since \(\mu\) is less than \(n\).

So we have to satisfy the equation
\[\theta^nx=x.\]
Substituting in it the expression for \(\theta^nx\) given by formula (135) gives
\[x=\frac{x\Delta e_n+e_n\Delta x}{1-c^2e_n^2x^2}.\]
Now it is impossible to satisfy this equation for an arbitrary value of \(x\) unless we have both equations separately:
\[e_n=0,\quad\Delta e_n=1.\tag{138}\]
Conversely, if these equations are satisfied, so is the equation \(\theta^nx=x\). Now I say that it is always possible to satisfy both equations at once.

\NFolio{I}{574}First, if \(n\) is odd, the two quantities \(e_n\) and \(\frac{\Delta e_n}{\Delta e}\) are rational functions of \(e\), as we saw in chapter I, § 4. So if we denote any root of the equation
\[e_n=0\tag{139}\]
by \(e\), to satisfy the equation \(\Delta e_n=1\) we need only determine the radical \(\Delta e\) so that
\[\Delta e=\frac{\Delta e}{\Delta e_n},\tag{140}\]
after putting the right-hand side of this expression in the form of a rational function of \(e\). We see this by noting that if \(e_n=0\), the quantity \(\Delta e_n=\pm\sqrt{(1-e_n^2)(1-c^2e_n^2)}\) can have only one of the two values \(+1\), \(-1\).

If, on the other hand, \(n\) is an even number, we saw that \(\Delta e_n\) is a \emph{rational} function of \(e\), as is \(\frac{\Delta e_n}{1-c^2e_n^2}\). Denoting the latter by \(\varepsilon_n\), we must have by equations (138)
\[\varepsilon_n=1.\tag{141}\]
Now I say that if \(e\) is any root of this equation, we have both \(e_n=0\), \(\Delta e_n=1\). For from
\[\varepsilon_n=\frac{\Delta e_n}{1-c^2e_n^2}=\frac{\sqrt{1-e_n^2}}{\sqrt{1-c^2e_n^2}}=1\]
we get on squaring
\[1-e_n^2=1-c^2e_n^2,\]
and this gives
\[e_n=0,\]
since \(c^2\) differs from one. Now with \(e_n=0\) and \(\varepsilon_n=1\), we obviously have \(\Delta e_n=1\); so etc.

We can therefore satisfy both equations
\[e_n=0,\quad\Delta e_n=1\]
at once, and we always have \(n^2\) different and suitable values of \(e\), for by formulas (51, 55) the equations \(e_n=0\), \(\varepsilon_n=1\) are of degree \(n^2\) in \(e\).

We must now choose the values of \(e\) that make all the \(n\) quantities \(x\), \(\theta x\), \(\ldots\) \(\theta^{n-1}x\) different from one another, for that is a second condition that \(e\) must satisfy.

\NFolio{I}{575}Now for this we need only reject all values of \(e\) that could give \(\theta^\mu x=x\), where \(\mu\) is less than \(n\). We can always suppose \(\mu\) to be a factor of \(n\). For let \(k\) be the greatest common divisor of \(\mu\) and \(n\). We can find two integers \(\mu'\) and \(n'\) such that
\[\mu'\mu=n'n+k.\]
Now the equation \(\theta^\mu x=x\) gives
\[\theta^{\mu'\mu}x=x,\]
so
\[\theta^{n'n+k}x=x=\theta^k\theta^{n'n}x;\]
but by \(\theta^nx=x\) we also have
\[\theta^{n'n}x=x,\]
so finally
\[\theta^kx=x.\]
So if \(\theta^\mu x=x\), we also have \(\theta^kx=x\), where \(k\) is a divisor of \(n\). We therefore need only reject all values of \(e\) that could satisfy these two equations at the same time:
\[e_\mu=0,\quad\Delta e_\mu=1,\]
where \(\mu\) is a factor of \(n\); and we must reject them all, for if we have \(\theta^\mu x=x\), we necessarily have \(\theta^nx=x\).

In this way we can easily determine an equation in \(e\), all of whose roots give suitable values of this constant. If \(n\) is an odd prime number, we have \(\mu=1\); so the only root of the equation \(e_n=0\) that we must reject is
\[e=0.\]
We therefore have \(n^2-1\) suitable values of \(e\). For the equation \(e_n=0\) is of degree \(n^2\).

There is an essential point to note about the quantities
\[x, \theta x, \theta^2x, \ldots \theta^{n-1}x:\]
we always have at the same time
\[\theta^mx=\frac{x\Delta e_m+e_m\Delta x}{1-c^2x^2e_m^2},\quad\theta^{n-m}x=\frac{x\Delta e_m-e_m\Delta x}{1-c^2x^2e_m^2}.\tag{142}\]
For by (43) we have
\[e_{n-m}=\frac{e_n\Delta e_m-e_m\Delta e_n}{1-c^2e_n^2e_m^2};\]
but \(e_n=0\), \(\Delta e_n=1\), so \NFolio{I}{576}\[e_{n-m}=-e_m.\]
We also have by (42)
\[e_n=\frac{e_m\Delta e_{n-m}+e_{n-m}\Delta e_m}{1-c^2e_m^2e_{n-m}^2}=0,\]
so since \(e_{n-m}=-e_m\), we have
\[\Delta e_{n-m}=\Delta e_m.\]
Substituting these values of \(e_{n-m}\), \(\Delta e_{n-m}\) in the equation
\[\theta^{n-m}x=\frac{x\Delta e_{n-m}+e_{n-m}\Delta x}{1-c^2e_{n-m}^2x^2}\]
gives exactly the second of equations (142).

If we multiply the values of \(\theta^mx\) and \(\theta^{n-m}x\), the product is rational, and we find
\[\theta^mx.\theta^{n-m}x=\frac{x^2-e_m^2}{1-c^2e_m^2x^2}.\tag{143}\]
In the same way we have
\[\theta^mx+\theta^{n-m}x=\frac{2x\Delta e_m}{1-c^2e_m^2x^2}.\tag{144}\]
These formulas will be useful in what follows.

From what precedes, the \(n\) quantities
\[x, \theta x, \theta^2x, \ldots \theta^{n-1}x\]
are different from one another and are roots of the equation \(y=\psi x\). The degree \(\mu\) of this equation is therefore equal to \(n\) if it does not exceed this number. We will see below that it is enough to consider the case where \(\mu=n\). We may even suppose \(n\) prime.

\Head{\SecMark{I-28-s205}{§ 5. Finding all the values of y that can correspond to the same values of the roots, once a single such value is known.}§ 5.}
\Head{\emph{Finding all the values of \(y\) that can correspond to the same values of the roots, once a single such value is known.}}
To simplify the solution of the general problem, let us first see whether several different values of the function \(y\) and of the modulus \(c'\) can correspond to the same roots of the equation \(y=\psi x\). Nothing is easier than finding all the values of \(y\) and \(c'\). For let \(\psi z=\frac{p}{q}\), where \(p\) and \(q\) are integral functions of \(z\) with no common divisor. Denoting by \NFolio{I}{577}\[x, x', x'' \ldots x^{(\mu-1)}\]
all the roots of the equation
\[y=\psi x,\]
we have
\[p-qy=(a-by)(z-x)(z-x')(z-x'')\ldots(z-x^{(\mu-1)}),\]
where \(a\) and \(b\) are constants. Now let \(y'\) be another value of \(y\) that corresponds to the same values of \(x\), \(x'\), \(x''\) \(\ldots\). Denoting the corresponding values of the functions \(p\) and \(q\) by \(p'\) and \(q'\), we have
\[p'-q'y'=(a'-b'y')(z-x)(z-x')(z-x'')\ldots(z-x^{(\mu-1)}),\]
so
\[\frac{p-qy}{p'-q'y'}=\frac{a-by}{a'-b'y'}.\]
If we give \(z\) a constant value, it is clear that this equation gives an expression for \(y'\) of the form
\[y'=\frac{\alpha+\beta y}{\alpha'+\beta'y},\tag{145}\]
where \(\alpha\), \(\beta\), \(\alpha'\), \(\beta'\) are constants. Now denoting by \(c''\) the modulus corresponding to \(y'\), we have at the same time
\[\frac{dy'}{\sqrt{(1-y'^2)(1-c''^2y'^2)}}=\varepsilon'\frac{dx}{\Delta x},\quad\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\]
so
\[\frac{dy'}{\sqrt{(1-y'^2)(1-c''^2y'^2)}}=\frac{\varepsilon'}{\varepsilon}.\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}.\tag{146}\]
Substituting the expression for \(y'\) in terms of \(y\) gives the equations needed to determine \(y'\), \(c''\), \(\varepsilon'\). This is exactly the same problem as in section 2. So we see that a single solution of the equation
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\]
immediately gives five others, which in general are different from one another. The function \(y\) always has two values corresponding to the same modulus \(c'\), namely \(y\) and \(\frac{1}{c'y}\).

\NFolio{I}{578}\Head{\SecMark{I-28-s208}{§ 6. Complete solution of the problem when μ=n.}§ 6.}
\Head{\emph{Complete solution of the problem when \(\mu=n\).}}
Suppose now that the equation \(y=\psi x\) has no roots other than these:
\[x, \theta x, \theta^2x, \ldots \theta^{n-1}x.\]
This is always the case when \(\mu\) is a prime number, as we will see below. Then, if \(p\) and \(q\) mean the same as in the preceding section, we have
\[p-qy=(a-by)(z-x)(z-\theta x)(z-\theta^2x)\ldots(z-\theta^{n-1}x).\tag{147}\]
Giving \(z\) a particular value gives an expression for \(y\) in which everything is determined except three constant quantities. We will see that we can always determine them so that the given differential equation is satisfied. For this, let us consider two cases, according as \(n\) is an odd number or not.

\emph{Case} I. \emph{If \(n\) is an odd number.} In this case put \(n=2\mu+1\). Then, on giving \(z\) the particular value zero, equation (147) gives
\[a'-b'y=-(a-by)x.\theta x.\theta^2x\ldots\theta^{2\mu}x,\]
which gives
\[y=\frac{a'+a.x.\theta x.\theta^2x\ldots\theta^{2\mu}x}{b'+b.x.\theta x.\theta^2x\ldots\theta^{2\mu}x}.\tag{148}\]
Now, noting that by equation (143)
\[\theta^mx.\theta^{2\mu+1-m}x=\frac{x^2-e_m^2}{1-c^2e_m^2x^2},\]
it is clear that the preceding expression for \(y\) is a rational function of \(x\) of degree \(2\mu+1\). So, since this function remains unchanged when we put in place of \(x\) the \(2\mu+1\) values
\[x, \theta x, \theta^2x \ldots \theta^{2\mu}x,\]
which is obvious since \(\theta^{2\mu+1}x=x\), we conclude that equation (147) holds with this function in place of \(y\) and the corresponding expressions in \(z\) in place of \(p\) and \(q\). We can write this equation as follows:
\[\begin{aligned}p-qy=(a-by)(z-x)(z-\theta x)&(z-\theta^{2\mu}x)(z-\theta^2x)(z-\theta^{2\mu-1}x)\ldots\\&\ldots(z-\theta^\mu x)(z-\theta^{\mu+1}x).\end{aligned}\tag{149}\]
\NFolio{I}{579}With this settled, put
\[x=1,\quad-1,\quad\frac{1}{c},\quad-\frac{1}{c},\]
and denote the corresponding values of \(y\) by
\[\alpha, \beta, \gamma, \delta.\]
Since for these values of \(x\) we have \(\Delta x=0\), it follows from the two equations (142) of section 4 that
\[\theta^mx=\theta^{2\mu+1-m}x=\frac{x\Delta e_m}{1-c^2x^2e_m^2},\]
which shows that the factors on the right-hand side of equation (149) are equal in pairs, apart from the first factor \(z-x\). So we have
\[\left\{\begin{aligned}p-q\alpha&=(a-b\alpha)(1-z).\varrho^2,\\p-q\beta&=(a-b\beta)(1+z).\varrho'^2,\\p-q\gamma&=(a-b\gamma)(1-cz).\varrho''^2,\\p-q\delta&=(a-b\delta)(1+cz).\varrho'''^2,\end{aligned}\right.\tag{150}\]
where \(\varrho\), \(\varrho'\), \(\varrho''\), \(\varrho'''\) are integral functions of \(z\) of degree \(\mu\). But since we must have
\[(q^2-p^2)(q^2-c'^2p^2)=r^2(1-z^2)(1-c^2z^2),\tag{151}\]
the preceding equations show that the four constants \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) must be the same as these:
\[+1,\quad-1,\quad+\frac{1}{c'},\quad-\frac{1}{c'}.\]
And if this condition holds, the four equations (150) obviously give one of the form (151), and hence we have
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\tag{152}\]
by what we saw in the first section of this chapter.

Since it is enough to know a single value of \(y\), we may put, for example,
\[\alpha=1,\quad\beta=-1,\quad\gamma=\frac{1}{c'},\quad\delta=-\frac{1}{c'}.\tag{153}\]

With this settled, we still have to satisfy these equations. Now if we put for a moment \NFolio{I}{580}\[\varphi x=x.\theta x.\theta^2x\ldots\theta^{2\mu}x=\frac{x(x^2-e^2)(x^2-e_2^2)\ldots(x^2-e_\mu^2)}{(1-c^2e^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_\mu^2x^2)},\tag{154}\]
the expression for \(y\) becomes
\[y=\frac{a'+a.\varphi x}{b'+b.\varphi x},\tag{155}\]
from which, noting that \(\varphi(-x)=-\varphi x\) and putting \(x=1\), \(-1\), \(\frac{1}{c}\), \(-\frac{1}{c}\), we get
\[\alpha=\frac{a'+a\varphi(1)}{b'+b\varphi(1)},\quad\beta=\frac{a'-a\varphi(1)}{b'-b\varphi(1)},\quad\gamma=\frac{a'+a\varphi\left(\frac{1}{c}\right)}{b'+b\varphi\left(\frac{1}{c}\right)},\quad\delta=\frac{a'-a\varphi\left(\frac{1}{c}\right)}{b'-b\varphi\left(\frac{1}{c}\right)}.\]
So by equations (153) we have
\[\begin{gathered}a'-b'+(a-b)\varphi(1)=0,\quad a'+b'-(a+b)\varphi(1)=0,\\a'-\frac{b'}{c'}+\left(a-\frac{b}{c'}\right)\varphi\left(\frac{1}{c}\right)=0,\quad a'+\frac{b'}{c'}-\left(a+\frac{b}{c'}\right)\varphi\left(\frac{1}{c}\right)=0.\end{gathered}\]

It is impossible to satisfy these equations unless one of the quantities \(a'\), \(b'\) is zero. So put \(a'=0\); we then also have \(b=0\). Two of the preceding equations therefore give
\[\frac{b'}{a}=\varphi(1)=c'.\varphi\left(\frac{1}{c}\right),\]
from which we get the value of \(c'\), namely
\[c'=\frac{\varphi(1)}{\varphi\left(\frac{1}{c}\right)}.\]
The value of \(y\) becomes
\[y=\frac{a}{b'}\varphi x=\frac{\varphi x}{\varphi(1)}.\]
As for the values of \(\varphi(1)\) and of \(\varphi\left(\frac{1}{c}\right)\), the expression for \(\varphi x\) gives
\[\begin{aligned}\varphi(1)&=\frac{1-e^2}{1-c^2e^2}\frac{1-e_2^2}{1-c^2e_2^2}\cdots\frac{1-e_\mu^2}{1-c^2e_\mu^2},\\\varphi\left(\frac{1}{c}\right)&=\frac{1}{c^{2\mu+1}}\frac{1-c^2e^2}{1-e^2}\frac{1-c^2e_2^2}{1-e_2^2}\cdots\frac{1-c^2e_\mu^2}{1-e_\mu^2},\end{aligned}\]
so
\[\varphi\left(\frac{1}{c}\right)=\frac{1}{c^{2\mu+1}\varphi(1)},\]
and
\[c'=c^{2\mu+1}[\varphi(1)]^2,\quad\varphi(1)=\frac{\sqrt{c'}}{c^{\mu+\frac{1}{2}}}.\]
\NFolio{I}{581}Finally, to find the value of the coefficient \(\varepsilon\), we need only put \(x=0\) after differentiating the expression for \(y\). We have
\[\frac{dy}{dx}=\pm e^2e_2^2e_3^2\ldots e_\mu^2\frac{1}{\varphi(1)},\]
but since we have
\[\frac{dy}{dx}=\varepsilon\frac{\Delta'y}{\Delta x},\]
it follows, on putting \(x=0\), that
\[\frac{dy}{dx}=\pm\varepsilon,\]
so we may put
\[\varepsilon=e^2e_2^2e_3^2\ldots e_\mu^2\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}.\]
From what precedes we can now state the following theorem:

\emph{Theorem} X. “Let \(e\) be any root of the equation \(e_{2\mu+1}=0\) that cannot be a root of another equation of the same form \(e_{2m+1}=0\), where \(2m+1\) is a divisor of \(2\mu+1\). With this settled, if we determine the function \(y\), the modulus \(c'\), and the coefficient \(\varepsilon\) by the formulas
\[\left\{\begin{aligned}&y=\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}\frac{x(e^2-x^2)(e_2^2-x^2)(e_3^2-x^2)\ldots(e_\mu^2-x^2)}{(1-c^2e^2x^2)(1-c^2e_2^2x^2)(1-c^2e_3^2x^2)\ldots(1-c^2e_\mu^2x^2)},\\&c'=c^{2\mu+1}\left(\frac{(1-e^2)(1-e_2^2)(1-e_3^2)\ldots(1-e_\mu^2)}{(1-c^2e^2)(1-c^2e_2^2)(1-c^2e_3^2)\ldots(1-c^2e_\mu^2)}\right)^2,\\&\varepsilon=\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}e^2e_2^2e_3^2\ldots e_\mu^2,\\&\text{we always have}\\&\qquad\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\pm\varepsilon\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}},\end{aligned}\right.\tag{156}\]
choosing the sign of the right-hand side suitably.”

Once we know one system of values of \(y\), \(c'\), \(\varepsilon\) in this way, we get five others, as we saw in the preceding section, by means of the formulas in section 2. So to each value of \(e\) there correspond six systems of values of \(y\), \(c'\), \(\varepsilon\). We even have twelve values of \(y\), for each value of \(c'\) corresponds to two different values of this function. We will return below to the question of the total number of solutions corresponding to the same value of \(\mu\).

To give an example of the preceding formulas, let \(\mu=1\). Since \NFolio{I}{582}in this case \(2\mu+1=3\) is a prime number, we may, by what we saw above, take for \(e\) any root of the equation \(e_3=0\) except the root zero. By formula (53), which gives the expression for \(x_3\), this equation is of the eighth degree, namely
\[0=3-4(1+c^2)e^2+6c^2e^4-c^4e^8.\]
If the quantity \(e\) is any root of this equation, we have
\[\begin{gathered} \frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\pm\varepsilon\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}, \\ c'=c^3\left(\frac{1-e^2}{1-c^2e^2}\right)^2, \quad \varepsilon=c\sqrt{\frac{c}{c'}}e^2, \quad y=\frac{c\sqrt{c}}{\sqrt{c'}}\frac{x(e^2-x^2)}{1-c^2e^2x^2}. \end{gathered}\]
Since \(e^2\) is determined from \(c\) by an equation of the fourth degree, the modulus \(c'\) can be determined in the same way. This equation is
\[(c'-c)^2=4\sqrt{cc'}(1-\sqrt{cc'})^2.\]
The general expression for \(y\) given above (156) is in the form of a product. Nothing is easier than decomposing this fraction into partial fractions. For since the roots of the equation
\[0=\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}z(z^2-e^2)(z^2-e_2^2)\ldots(z^2-e_\mu^2)+(-1)^{\mu+1}y(1-c^2e^2z^2)\ldots(1-c^2e_\mu^2z^2)\]
are the following \(2\mu+1\) quantities
\[x, \theta x, \theta^2x\ldots\theta^{2\mu}x,\]
their sum is equal to the coefficient of \(z^{2\mu}\) divided by that of \(z^{2\mu+1}\) and taken with the minus sign, so
\[x+\theta x+\theta^2x+\cdots+\theta^{2\mu}x=\frac{c^{2\mu}e^2e_2^2\ldots e_\mu^2}{c^{\mu+\frac{1}{2}}.c'^{-\frac{1}{2}}}y.\]
So by the equation
\[\theta^mx+\theta^{2\mu+1-m}x=\frac{2\Delta e_m.x}{1-c^2e_m^2x^2},\]
we have the following expression for \(y\):
\[y=\left(x+\frac{2\Delta e.x}{1-c^2e^2x^2}+\frac{2\Delta e_2.x}{1-c^2e_2^2x^2}+\cdots+\frac{2\Delta e_\mu.x}{1-c^2e_\mu^2x^2}\right)\frac{\sqrt{c}}{c^\mu\sqrt{c'}}\frac{1}{e^2e_2^2\cdots e_\mu^2}.\tag{157}\]

\emph{Case} II. \emph{If \(n\) is an even number.} Put \(n=2\mu\). Since we have
\[\theta^mx=\frac{x\Delta e_m+e_m\Delta x}{1-c^2e_m^2x^2}, \quad \theta^{2\mu-m}x=\frac{x\Delta e_m-e_m\Delta x}{1-c^2e_m^2x^2},\]
\NFolio{I}{583}on putting \(m=\mu\) we have
\[\theta^\mu x=\frac{x\Delta e_\mu+e_\mu\Delta x}{1-c^2e_\mu^2x^2}=\frac{x\Delta e_\mu-e_\mu\Delta x}{1-c^2e_\mu^2x^2}.\]
This equality cannot hold unless \(e_\mu\) has one of the two values zero or infinity. This gives us two cases to consider separately:

\emph{A.} If \(e_\mu=\frac{1}{0}\), we have
\[\theta^\mu x=\pm\frac{1}{cx}.\]
Substituting \(\theta^mx\) in place of \(x\) gives
\[\theta^{\mu+m}x=\pm\frac{1}{c\theta^mx}.\]
So the roots of the equation \(y=\psi x\) become
\[x, \pm\frac{1}{cx}, \theta x, \theta^2x, \ldots\theta^{\mu-1}x, \theta^{\mu+1}x, \theta^{\mu+2}x, \ldots\theta^{2\mu-1}x,\]
and consequently we have
\[\begin{aligned} p-qy=(a-by)(z-x)\left(z\mp\frac{1}{cx}\right)(z-\theta x)(z-\theta^{2\mu-1}x)\ldots& \\ \ldots(z-\theta^{\mu-1}x)(z-\theta^{\mu+1}x).&.\end{aligned}\tag{158}\]

Denoting by \(a'\) and \(b'\) the coefficients of \(z^{2\mu-1}\) in the two integral functions \(p\) and \(q\), we have
\[\begin{aligned} a'-b'y&=-(a-by)\left(x\pm\frac{1}{cx}+\theta x+\theta^{2\mu-1}x+\cdots+\theta^{\mu-1}x+\theta^{\mu+1}x\right) \\ &=(by-a)\left(x\pm\frac{1}{cx}+\frac{2\Delta e.x}{1-c^2e^2x^2}+\frac{2\Delta e_2x}{1-c^2e_2^2x^2}+\cdots+\frac{2\Delta e_{\mu-1}x}{1-c^2e_{\mu-1}^2x^2}\right). \end{aligned}\]
The expression we get for \(y\) is obviously a rational function of \(x\) of degree \(2\mu\), and since it remains unchanged when we put in place of \(x\) the \(2\mu\) quantities\Fn{We have
\[y=\frac{a'+a(x+\theta x+\theta^2x+\cdots+\theta^{2\mu-1}x)}{b'+b(x+\theta x+\theta^2x+\cdots+\theta^{2\mu-1}x)} \quad\text{and}\quad \theta^{2\mu}x=x.\]
}
\[x, \theta x, \theta^2x, \ldots\theta^{2\mu-1}x,\]
equation (158) holds when we put this value in place of \(y\) and the corresponding expressions in \(z\) in place of \(p\) and \(q\).

We will see that we get a suitable value of \(y\) by putting
\[a=b'=0.\]
\NFolio{I}{584}This gives
\[y=\frac{a'}{b}\frac{1}{x\pm\frac{1}{cx}+\frac{2\Delta e.x}{1-c^2e^2x^2}+\cdots+\frac{2\Delta e_{\mu-1}x}{1-c^2e_{\mu-1}^2x^2}},\]
an expression that is obviously of the form
\[y=A\frac{x(1-c^2e^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_{\mu-1}^2x^2)}{1+a_1x^2+a_2x^4+\cdots+a_\mu x^{2\mu}}=A.\varphi x.\tag{159}\]

To determine the value of \(A\), note that if we put \(x=1\), then \(y\) must have one of the values \(\pm1\), \(\pm\frac{1}{c'}\). If, for example, \(y=1\) when \(x=1\), we have
\[A=\frac{1}{\varphi(1)}.\tag{160}\]
With this settled, put \(x=1\) in equation (158). Noting that \(a=0\), we have
\[q-p=(1-z)(1\mp cz)\varrho^2,\]
where \(\varrho\) is an integral function of \(z\), for when \(x=1\) we have
\[\theta^mx=\theta^{2\mu-m}x=\frac{\Delta e_m}{1-c^2e_m^2}.\]
Changing the sign of \(z\) in the preceding equation, and noting that \(q\) is an even function and \(p\) an odd function, gives
\[q+p=(1+z)(1\pm cz)\varrho'^2.\]
This gives
\[q^2-p^2=(1-z^2)(1-c^2z^2)(\varrho\varrho')^2.\]
Now since we must have
\[(q^2-p^2)(q^2-c'^2p^2)=(1-z^2)(1-c^2z^2)r^2,\tag{161}\]
this shows that the function \(q^2-c'^2p^2\) must be a perfect square. Now we can always determine \(c'\) so that this condition is met. Put
\[x=\frac{1}{\sqrt{\pm c}}\]
in equation (158). We have
\[\theta^{\mu+m}x=\theta^m(\theta^\mu x)=\theta^m\left(\pm\frac{1}{cx}\right)=\theta^m\left(\frac{1}{\sqrt{\pm c}}\right),\]
so
\[\theta^{\mu+m}x=\theta^mx.\]

\NFolio{I}{585}So if we denote by \(\alpha\) the value of \(y\) corresponding to \(x=\frac{1}{\sqrt{\pm c}}\), the roots of the equation \(\alpha=\psi x\), that is, of
\[p-\alpha q=0,\]
are equal in pairs; so \(p-\alpha q\) is a perfect square. Changing the sign of \(z\) gives \(p+\alpha q\), which is consequently also a square. So on multiplying we have
\[p^2-\alpha^2q^2=t^2,\]
where \(t\) is an integral function of \(z\). So if we put
\[c'=\frac{1}{\alpha},\]
equation (161) holds, and hence we have
\[\frac{dv}{\Delta'v}=\varepsilon\frac{dz}{\Delta z}, \quad\text{where}\quad \frac{p}{q}=v,\]
that is, on changing \(z\) to \(x\),
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}.\]

To determine the coefficient \(\varepsilon\), we have first, by the last equation,
\[\varepsilon=\frac{dy}{dx}, \quad\text{when}\quad x=0.\]
But the expression for \(y\) gives
\[\frac{dy}{dx}=A=\frac{1}{\varphi(1)},\]
so
\[\varepsilon=\frac{1}{\varphi(1)}.\]

The numerator of the fraction giving the value of \(y\) is decomposed into factors; namely, if we put \(y=\frac{p'}{q'}\), we have
\[p'=\frac{1}{\varphi(1)}x(1-c^2e^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_{\mu-1}^2x^2).\]
We can easily factor the denominator \(q'\) in the same way, as we will see.

Dividing both sides of formula (147) by \(y\) gives, since \(a=0\): \NFolio{I}{586}\[\frac{p}{y}-q=-b(z-x)(z-\theta x)(z-\theta^2x)\ldots(z-\theta^{2\mu-1}x).\]
With this settled, let \(\delta\) be a value of \(x\) that makes \(y\) infinite, that is, one of the roots of the equation \(q'=0\). We have
\[q=b(z-\delta)(z-\theta\delta)(z-\theta^2\delta)\ldots(z-\theta^{2\mu-1}\delta).\]
So it is enough to know a single value of \(\delta\). Now one such value is \(\frac{1}{\sqrt{\mp c}}\). For we must have \(y=\frac{1}{0}\), and since
\[y=\frac{a'}{b}\frac{1}{x+\theta x+\theta^2x+\cdots+\theta^{2\mu-1}x},\]
this means that we must have
\[r=x+\theta x+\theta^2x+\cdots+\theta^{2\mu-1}x=0.\]
Let, for any value of \(x\),
\[p_m=\theta^mx+\theta^{2\mu-m}x+\theta^{\mu+m}x+\theta^{3\mu-m}x.\]
Then, noting that \(\theta^{2\mu}x=x\), we obviously have
\[p_0+p_1+p_2+\cdots+p_{2\mu-1}=4r.\]
Now I say that if we put
\[x=\frac{1}{\sqrt{\mp c}},\]
we have
\[p_m=0\]
for any value of \(m\). For to begin with we have
\[\theta^mx+\theta^{2\mu-m}x=\frac{2x.\Delta e_m}{1-c^2e_m^2x^2};\]
so, putting \(\theta^\mu x\) in place of \(x\) and noting that \(\theta^\mu x=\pm\frac{1}{cx}\), we have
\[\theta^{m+\mu}x+\theta^{3\mu-m}x=\frac{\pm2\Delta e_m}{cx(1-e_m^2x^{-2})}.\]
Putting now
\[x=\frac{1}{\sqrt{\mp c}},\]
we have
\[\theta^mx+\theta^{2\mu-m}x=\frac{2\Delta e_m}{\sqrt{\mp c}(1\pm ce_m^2)}=-(\theta^{m+\mu}x+\theta^{3\mu-m}x),\]
and hence
\[p_m=0.\]
\NFolio{I}{587}So we may put
\[\delta=\frac{1}{\sqrt{\mp c}}.\]
Noting that \(q'=1\) when \(x=0\), we put \(x\) in place of \(z\) in the expression for \(q\) and get
\[q'=\left(1-\frac{x}{\delta}\right)\left(1-\frac{x}{\theta\delta}\right)\left(1-\frac{x}{\theta^2\delta}\right)\ldots\left(1-\frac{x}{\theta^{2\mu-1}\delta}\right).\]

From what precedes we may state this theorem:

\emph{Theorem} XI. “Let \(e\) be any root of the equation \(e_\mu=\frac{1}{0}\) that does not at the same time satisfy two equations of the form \(e_m=0\), \(\Delta e_m=1\), where \(m\) is a factor of \(2\mu\). With this settled, if we determine the three quantities \(y\), \(c'\), \(\varepsilon\) by the formulas
\[\left\{\begin{aligned} &\pm\frac{\varepsilon}{c}\cdot\frac{1}{y}=x\pm\frac{1}{cx}+\frac{2\Delta e.x}{1-c^2e^2x^2}+\frac{2\Delta e_2.x}{1-c^2e_2^2x^2}+\cdots+\frac{2\Delta e_{\mu-1}.x}{1-c^2e_{\mu-1}^2x^2}, \\ &\pm\varepsilon=c\left(1\pm\frac{1}{c}+\frac{2\Delta e}{1-c^2e^2}+\frac{2\Delta e_2}{1-c^2e_2^2}+\cdots+\frac{2\Delta e_{\mu-1}}{1-c^2e_{\mu-1}^2}\right), \\ &\text{we always have} \\ &\quad\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\frac{\varepsilon.dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\text{”}\end{aligned}\right.\tag{162}\]

The simplest case of this formula is when \(\mu=1\). We then have
\[\left\{\begin{aligned} &\varepsilon=\pm c\left(1\pm\frac{1}{c}\right)=1\pm c, \\ &y=(1\pm c)\frac{x}{1\pm cx^2}, \quad c'=\frac{2\sqrt{\pm c}}{1\pm c}, \\ &\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=(1\pm c)\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}. \end{aligned}\right.\tag{163}\]

Once we have determined a system of values for \(y\), \(c'\), \(\varepsilon\) by the preceding theorem, we get five other solutions by means of the formulas in the second section of this chapter.

\emph{B.} If \(e_\mu=0\), the radical \(\Delta e_\mu\) can have only one of the two values \(+1\) or \(-1\); but here we must take \(\Delta e_\mu=-1\), for if we had both \(e_\mu=0\), \(\Delta e_\mu=1\), it would follow that \(\theta^\mu x=x\), which is not the case. But since we have \NFolio{I}{588}\[\theta^\mu x=\frac{x\Delta e_\mu+e_\mu\Delta x}{1-c^2e_\mu^2x^2},\]
this gives
\[\theta^\mu x=-x,\]
and putting \(\theta^mx\) in place of \(x\) gives
\[\theta^{\mu+m}x=-\theta^mx.\]
In this case the roots of the equation \(y=\psi x\) are equal in pairs, but with opposite signs, and consequently \(\psi x\) is an even function of \(x\). Putting
\[\psi z=\frac{p}{q},\]
we have
\[p-qy=(a-by)(z^2-x^2)[z^2-(\theta x)^2][z^2-(\theta^2x)^2]\ldots[z^2-(\theta^{\mu-1}x)^2].\tag{164}\]

If we put \(z=0\) and denote the corresponding values of \(p\) and \(q\) by \(a'\) and \(b'\), we have
\[a'-b'y=\pm(a-by)(x.\theta x.\theta^2x\ldots\theta^{\mu-1}x)^2,\]
which gives a rational expression for \(y\) of degree \(2\mu\). As in the first two cases, we can easily prove that it is always possible to determine the constants \(a\), \(b\), \(a'\), \(b'\) so that the equation
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\]
is satisfied, by giving the modulus \(c'\) and the coefficient \(\varepsilon\) suitable values. I will consider only the simplest case, where \(\mu=1\). Then we have
\[a'-b'y=(-a+by)x^2,\]
and hence
\[y=\frac{a'+ax^2}{b'+bx^2}.\]
Putting this value in the equation
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\]
we easily find a solution, namely
\[y=\frac{1+cx^2}{1-cx^2}, \quad c'=\frac{1-c}{1+c}, \quad \varepsilon=(1+c)\sqrt{-1}.\tag{165}\]
Once we know one solution in this way, we get the other five from the formulas of the second section, so that the equation \NFolio{I}{589}\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\]
can be satisfied in the following six ways:
\[c'=\frac{1\pm c}{1\mp c}, \quad \frac{1\pm\sqrt{1-c^2}}{1\mp\sqrt{1-c^2}}\Sic{E589}, \quad \frac{c\pm\sqrt{c^2-1}}{c\mp\sqrt{c^2-1}}.\tag{166}\]

\Head{\SecMark{I-28-s233}{§ 7. Reducing the general problem to the case where the degree of the rational function y is a prime number.}§ 7.}
\Head{\emph{Reducing the general problem to the case where the degree of the rational function \(y\) is a prime number.}}
Now let \(y=\psi x\) be any rational function that satisfies the differential equation
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}.\]
As we saw in section 4, the equation
\[y=\psi x\]
always has \(n\) roots of the form
\[x, \theta x, \theta^2x, \ldots\theta^{n-1}x, \quad\text{where}\quad \theta^nx=x.\tag{167}\]
With this settled, denote by \(x'\) a new root different from these, so that
\[\psi x'=\psi x=y.\]
We have
\[\psi(\theta^mx)=\psi x,\]
hence also
\[\psi(\theta^mx')=\psi x'=y.\]
It follows that the \(n\) quantities
\[x', \theta x', \theta^2x', \ldots\theta^{n-1}x',\tag{168}\]
which are different from one another, are roots of the equation in question. Now all these \(n\) roots are different from the roots (167). For if we had \(\theta^mx'=\theta^\mu x\), it would follow that
\[\theta^{n-m}\theta^mx'=\theta^{n-m+\mu}x,\]
that is,
\[x'=\theta^{n-m+\mu}x,\]
contrary to our supposition. So the degree \(\mu\) of the equation \(y=\psi x\) is \NFolio{I}{590}equal to \(2n\) or greater than this number. In the latter case, if we denote by \(x''\) a root different from the preceding \(2n\) roots, we also have the following roots:
\[x'', \theta x'', \theta^2x''\ldots\theta^{n-1}x'',\]
which are different from one another and from the roots (167, 168). So \(\mu\) is equal to \(3n\) or greater than this number. Continuing until we have exhausted all the roots, we see that \(\mu\) must be a multiple of \(n\), and if we accordingly put
\[\mu=m.n,\]
the \(\mu\) roots fall into \(m\) groups of \(n\) terms each, namely
\[\left\{\begin{aligned} &x, \theta x, \theta^2x\ldots\theta^{n-1}x, \\ &x', \theta x', \theta^2x'\ldots\theta^{n-1}x', \\ &\Dots \\ &x^{(m-1)}, \theta x^{(m-1)}, \theta^2x^{(m-1)}\ldots\theta^{n-1}x^{(m-1)}. \end{aligned}\right.\tag{169}\]
With this settled, let
\[\psi z=\frac{p}{q},\]
where \(p\) and \(q\) are integral functions of \(z\) with no common divisor. We have
\[\begin{aligned} p-qy=(a-by)&(z-x)(z-\theta x)(z-\theta^2x)\ldots(z-\theta^{n-1}x) \\ \times&(z-x')(z-\theta x')(z-\theta^2x')\ldots(z-\theta^{n-1}x') \\ &\Dots \\ \times&(z-x^{(m-1)})(z-\theta x^{(m-1)})(z-\theta^2x^{(m-1)})\cdots(z-\theta^{n-1}x^{(m-1)}), \end{aligned}\tag{170}\]
and from what was shown in the preceding section, we can find a rational function, \(y_1=\psi_1x\), such that the roots of the equation
\[y_1=\psi_1x\]
are the \(n\) quantities
\[x, \theta x, \theta^2x, \ldots\theta^{n-1}x,\]
and \(y_1\) satisfies a differential equation of the form
\[\frac{dy_1}{\sqrt{(1-y_1^2)(1-c_1^2y_1^2)}}=\varepsilon_1\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\tag{171}\]
Put
\[\psi_1z=\frac{p'}{q'}.\]
\NFolio{I}{591}With \(p'\) and \(q'\) integral functions of degree \(n\), we have
\[p'-q'y_1=(a'-b'y_1)(z-x)(z-\theta x)\ldots(z-\theta^{n-1}x),\tag{172}\]
where \(a'\) and \(b'\) are constants.

Putting in place of \(x\) in succession the \(m\) values
\[x, x', x'', \ldots x^{(m-1)}\]
and then multiplying the resulting equations gives, by equation (170),
\[\frac{p-qy}{a-by}=\frac{p'-q'y_1}{a'-b'y_1}\cdot\frac{p'-q'y_2}{a'-b'y_2}\cdots\frac{p'-q'y_m}{a'-b'y_m},\tag{173}\]
where
\[y_2, y_3, \cdots y_m\]
are the values of the function \(y_1\) corresponding to the values
\[x', x'', \ldots x^{(m-1)}\]
of \(x\).

With this settled, give \(x\) two particular values \(\alpha\), \(\beta\), such that
\[\psi\alpha=0, \quad \psi\beta=\frac{1}{0}.\]
Denoting by
\[\alpha_1, \alpha_2, \ldots\alpha_m, \beta_1, \beta_2, \ldots\beta_m\]
the values of \(y_1\), \(y_2\), \(\ldots y_m\) corresponding respectively to the values \(\alpha\) and \(\beta\) of \(x\), equation (173) gives
\[\left\{\begin{aligned} p&=A'(p'-\alpha_1q')(p'-\alpha_2q')\ldots(p'-\alpha_mq'), \\ q&=A''(p'-\beta_1q')(p'-\beta_2q')\ldots(p'-\beta_mq'), \end{aligned}\right.\tag{174}\]
where \(A'\) and \(A''\) are two constants. Dividing \(p\) by \(q\), we see that \(\frac{p}{q}=\psi z\) is a rational function of \(\frac{p'}{q'}=\psi_1z\). Putting \(x\) in place of \(z\), we have
\[\frac{p}{q}=y, \quad \frac{p'}{q'}=y_1,\]
so
\[y=A\frac{(y_1-\alpha_1)(y_1-\alpha_2)(y_1-\alpha_3)\ldots(y_1-\alpha_m)}{(y_1-\beta_1)(y_1-\beta_2)(y_1-\beta_3)\cdots(y_1-\beta_m)},\tag{175}\]
with \(A=\frac{A'}{A''}\) constant.

So we see that \(y\) can be expressed by a rational function of \(y_1\) of degree \(m\).

\NFolio{I}{592}Now combining equation (171) with the equation
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x},\]
which must hold, gives
\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\frac{\varepsilon}{\varepsilon_1}\frac{dy_1}{\sqrt{(1-y_1^2)(1-c_1^2y_1^2)}}.\tag{176}\]
So the function \(y\), rational in \(y_1\) and of degree \(m\), must satisfy this equation. Conversely, if this equation holds, the equation
\[\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\]
also holds, for the function \(y_1\) is determined in terms of \(x\) so as to satisfy formula (171). Thus the general problem is reduced to satisfying equation (176) in the most general way. Now this is exactly the same problem as the one we are dealing with; only the degree of the function \(y\) in \(y_1\) is \(m\), while \(y\), as a function of \(x\), is of degree \(m.n\), which is greater than \(m\). So we can apply to equation (176) the same procedure as to the equation \(\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}\), and it is obvious that we reach the general expression for \(y\) in this way, for the degrees of the successive functions keep decreasing.

Suppose now that the degree \(\mu\) of the function \(y\) in \(x\) is a prime number. Since \(\mu=m.n\), we necessarily have \(m=1\), \(\mu=n\). Hence
\[y=A\frac{y_1-\alpha_1}{y_1-\beta_1}.\]
We know the expression for \(y_1\) in terms of \(x\) from the formulas in the preceding section. Substituting the expression for \(y\) in terms of \(y_1\) in equation (176), we determine all the possible solutions by means of the formulas in section 2.

From what precedes we can therefore state the following theorem:

\emph{Theorem} XII. Let \(y\) be a rational function of \(x\) of any degree \(\mu\), satisfying the differential equation
\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\varepsilon\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}.\]
We can always decompose \(\mu\) into two factors \(n\) and \(m\), one of which, \(n\), is a prime number, so that we have \NFolio{I}{593}\[\frac{dy_1}{\sqrt{(1-y_1^2)(1-c_1^2y_1^2)}}=\varepsilon_1\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\]
and
\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\frac{\varepsilon}{\varepsilon_1}\frac{dy_1}{\sqrt{(1-y_1^2)(1-c_1^2y_1^2)}},\]
with \(y\) a rational function of \(y_1\) of degree \(m\), and \(y_1\) a rational function of \(x\) of degree \(n\).

So if we denote by \(n\), \(n_1\), \(n_2\), \(\ldots n_\nu\) prime numbers whose product is \(\mu\), and put for brevity
\[\Delta(x,c)=\sqrt{(1-x^2)(1-c^2x^2)},\]
we can write
\[\frac{dy}{\Delta(y,c')}=\varepsilon_\nu\frac{dy_\nu}{\Delta(y_\nu,c_\nu)}=\varepsilon_{\nu-1}\frac{dy_{\nu-1}}{\Delta(y_{\nu-1},c_{\nu-1})}=\cdots=\varepsilon_1\frac{dy_1}{\Delta(y_1,c_1)}=\varepsilon\frac{dx}{\Delta x},\]
\[\begin{array}{lccccclccl} y_1&\text{being}&\text{a}&\text{function}&\text{rational}&\text{in}&x&\text{of}&\text{degree}&n, \\ y_2&\text{-}&\text{-}&\text{-}\quad\text{-}&\text{-}\quad\text{-}&\text{-}&y_1&\text{-}&\text{-}&n_1, \\ y_3&\text{-}&\text{-}&\text{-}\quad\text{-}&\text{-}\quad\text{-}&\text{-}&y_2&\text{-}&\text{-}&n_2. \\ \multicolumn{10}{c}{\Dots} \\ y_\nu&\text{-}&\text{-}&\text{-}\quad\text{-}&\text{-}\quad\text{-}&\text{-}&y_{\nu-1}&\text{-}&\text{-}&n_{\nu-1}, \\ y&\text{-}&\text{-}&\text{-}\quad\text{-}&\text{-}\quad\text{-}&\text{-}&y_\nu&\text{-}&\text{-}&n_\nu. \end{array}\]

By this theorem the solution of the general problem is reduced to the case where the degree of the function \(y\) is a prime number. The formulas in the preceding section give all the solutions for this case, and so the problem we set ourselves at the beginning of this chapter may be taken as solved.

\Head{\SecMark{I-28-s245}{§ 8. On the form of the function y.}§ 8.}
\Head{\emph{On the form of the function \(y\).}}
Denote by \(x\), \(x'\), \(x''\ldots x^{(\mu-1)}\) the roots of the equation
\[y=\psi x.\]
If we put \(\psi z=\frac{p}{q}\), where \(p\) and \(q\) are integral functions of \(z\), we have
\[p-qy=(a-by)(z-x)(z-x')(z-x'')\ldots(z-x^{(\mu-1)}),\tag{177}\]
\NFolio{I}{594}where \(a\) and \(b\) are constants. With this settled, let \(\alpha\) be a root of the equation \(y=0\). On putting \(x=\alpha\), we have
\[p=a(z-\alpha)(z-\alpha')(z-\alpha'')\ldots(z-\alpha^{(\mu-1)}).\tag{178}\]
Likewise let \(\beta\) be a root of the equation \(y=\frac{1}{0}\). This gives, on putting \(x=\beta\) after dividing both sides of equation (177) by \(y\),
\[q=b(z-\beta)(z-\beta')(z-\beta'')\ldots(z-\beta^{(\mu-1)}).\tag{179}\]
With these values of \(p\) and \(q\), and putting \(x\) in place of \(z\), we get
\[y=A\frac{(x-\alpha)(x-\alpha')\ldots(x-\alpha^{(\mu-1)})}{(x-\beta)(x-\beta')\ldots(x-\beta^{(\mu-1)})},\tag{180}\]
where \(A\) is a constant coefficient that we determine by noting that if we put \(x=1\), then \(y\) must have one of the values \(\pm1\), \(\pm\frac{1}{c'}\).

But there are two cases to consider separately: namely, one of the two quantities \(a\) and \(b\) may be zero, and in that case one of the roots of the equations \(y=0\), \(y=\frac{1}{0}\) is zero or infinite.

\emph{First case}, \emph{if} \(b=0\). We have
\[p-qy=a(z-x)(z-x')\ldots(z-x^{(\mu-1)}),\tag{181}\]
and \(p\) is of degree \(\mu\), and \(q\) only of degree \(\mu-1\). Equating the coefficient of \(z^{\mu-1}\) on the two sides gives
\[a'-b'y=-a(x+x'+x''+\cdots+x^{(\mu-1)}),\tag{182}\]
where \(a'\) and \(b'\) are constants. Now if
\[x'=\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2}\]
is a root of \(y=\psi x\), the quantity
\[\frac{x\Delta e-e\Delta x}{1-c^2e^2x^2}\]
is also a root. So if these two quantities are different for all values of \(e\), then \(\mu\) is an odd number, and on putting \(\mu=2n+1\) we have
\[a'-b'y=-a\left(x+\frac{2x\Delta e_1}{1-c^2e_1^2x^2}+\frac{2x\Delta e_2}{1-c^2e_2^2x^2}+\cdots+\frac{2x\Delta e_n}{1-c^2e_n^2x^2}\right).\tag{183}\]
Now if we put \(x=\pm1\), \(\pm\frac{1}{c}\), we must have \(y=\pm1\), \(y=\pm\frac{1}{c'}\), \NFolio{I}{595}from which it is easy to conclude that \(a'\) is equal to zero. So \(y\) is an odd function of \(x\), of the form
\[y=Ax\left(1+\frac{2\Delta e_1}{1-c^2e_1^2x^2}+\cdots+\frac{2\Delta e_n}{1-c^2e_n^2x^2}\right).\tag{184}\]
This shows that
\[q=(1-c^2e_1^2z^2)\ldots(1-c^2e_n^2z^2).\]
To find \(p\), we need only put \(x=0\) in equation (181), which gives
\[p=az(z^2-e_1^2)\ldots(z^2-e_n^2),\]
so we have
\[y=a\frac{x(e_1^2-x^2)(e_2^2-x^2)\ldots(e_n^2-x^2)}{(1-c^2e_1^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_n^2x^2)}.\tag{185}\]
This, then, is the form of the function \(y\) when the degree of its numerator is odd and greater than that of its denominator.

If for some value of \(e\) the two quantities
\[\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2}, \quad \frac{x\Delta e-e\Delta x}{1-c^2e^2x^2}\]
were equal, we would have
\[e=0, \quad\text{or}\quad e=\frac{1}{0}.\]
First let \(e=\frac{1}{0}\). We then have \(x'=\pm\frac{1}{cx}\), and hence the right-hand side of equation (182) is an odd function of \(x\) whose degree is an even number. We find that this gives \(a'=0\); so on putting \(\mu=2n\), we have
\[y=A\left(x\pm\frac{1}{cx}+\frac{2x\Delta e_1}{1-c^2e_1^2x^2}+\cdots+\frac{2x\Delta e_{n-1}}{1-c^2e_{n-1}^2x^2}\right),\tag{186}\]
and hence \(y\) is expressed as a product of factors as follows:
\[y=\frac{a(1-\delta_1^2x^2)(1-\delta_2^2x^2)\ldots(1-\delta_n^2x^2)}{x(1-c^2e_1^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_{n-1}^2x^2)}.\tag{187}\]

If, on the other hand, \(e=0\), we also have
\[x'=-x.\]
So in this case \(y\) is an even function of \(x\). But then the degree of the numerator must be the same as that of the denominator, as it is easy to see. Consequently expression (187) applies to \(y\) whenever the degree of the numerator is an even number and at the same time greater than that of the denominator.

\NFolio{I}{596}\emph{Second case}, \emph{if} \(a=0\). We then have
\[p-qy=-by(z-x)(z-x')\ldots(z-x^{(\mu-1)}).\]

Reasoning as above, we easily find that if \(\mu\) is an odd number, \(y\) is an odd function of \(x\) of the form
\[y=a\frac{(1-c^2e_1^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_n^2x^2)}{x(e_1^2-x^2)(e_2^2-x^2)\ldots(e_n^2-x^2)}.\tag{188}\]
If \(\mu\) is even, \(y\) is an odd function of \(x\) of the form
\[y=a\frac{x(1-c^2e_1^2x^2)\ldots(1-c^2e_{n-1}^2x^2)}{(1-\delta_1^2x^2)\ldots(1-\delta_n^2x^2)}.\tag{189}\]

\Head{\SecMark{I-28-s254}{§ 9. On the function x2μ+1.}§ 9.}
\Head{\emph{On the function \(x_{2\mu+1}\).}}
We saw in chapter I, section 4, that the differential equation
\[\frac{dy}{\Delta y}=(2\mu+1)\frac{dx}{\Delta x}\]
can be satisfied by putting in place of \(y\) an odd function of \(x\) of degree \((2\mu+1)^2\) that vanishes with \(x\). Denoting it by \(x_{2\mu+1}\), as we did there, and putting for brevity \((2\mu+1)^2-1=2n\), we see from the preceding section that this function must have the following form:
\[x_{2\mu+1}=a\frac{x(e_1^2-x^2)(e_2^2-x^2)\ldots(e_n^2-x^2)}{(1-c^2e_1^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_n^2x^2)},\tag{190}\]
and at the same time we have
\[x_{2\mu+1}=A\left(x+\frac{2\Delta e_1.x}{1-c^2e_1^2x^2}+\frac{2\Delta e_2.x}{1-c^2e_2^2x^2}+\cdots+\frac{2\Delta e_n.x}{1-c^2e_n^2x^2}\right).\tag{191}\]
To determine the coefficients \(a\) and \(A\), put \(x=\frac{1}{0}\). We then find
\[Ac^{2n}e_1^2e_2^2\ldots e_n^2=a.\]
If we make \(x\) infinitely small, the first formula gives
\[x_{2\mu+1}=ae_1^2e_2^2\ldots e_n^2x,\]
but the differential equation in this case gives
\[x_{2\mu+1}=(2\mu+1)x,\]
so \NFolio{I}{597}\[ae_1^2e_2^2\ldots e_n^2=2\mu+1.\]
Likewise, if we make \(x\) infinitely large, the second expression for \(x_{2\mu+1}\) gives \(x_{2\mu+1}=Ax\), but in the same case the differential equation gives
\[\frac{dx_{2\mu+1}}{cx_{2\mu+1}^2}=\frac{dx}{cAx^2}=(2\mu+1)\frac{dx}{cx^2};\]
so
\[A=\frac{1}{2\mu+1}.\tag{192}\]
Once we know \(A\), we then have
\[e_1^2e_2^2\ldots e_n^2=\frac{2\mu+1}{c^n}, \quad a=c^n=c^{2\mu^2+2\mu}.\tag{193}\]

The quantities \(e_1\), \(e_2\), \(\ldots e_n\) have remarkable relations to one another that we are now going to develop. Consider the equation
\[x_{2\mu+1}=y.\]
The roots of this equation are the \((2\mu+1)^2\) quantities
\[x, \quad \frac{x\Delta e_1\pm e_1\Delta x}{1-c^2e_1^2x^2}, \quad \frac{x\Delta e_2\pm e_2\Delta x}{1-c^2e_2^2x^2}, \cdots \frac{x\Delta e_n\pm e_n\Delta x}{1-c^2e_n^2x^2}.\]
Let \(\theta x=\frac{x\Delta e+e\Delta x}{1-c^2e^2x^2}\) be any one of these roots. The \(2\mu+1\) quantities
\[x, \theta x, \theta^2x\ldots\theta^{2\mu}x\]
are also roots and are different from one another if we take for \(e\) a quantity that is not a root of an equation
\[x_{2m+1}=0,\]
where \(2m+1\) is a factor of \(2\mu+1\). Likewise let
\[\theta_1x=\frac{x\Delta e'+e'\Delta x}{1-c^2e'^2x^2}\]
be another root. We then have these further roots:
\[\theta_1x, \theta_1^2x, \ldots\theta_1^{2\mu}x,\]
which are different from one another.

With this settled, put
\[x_{2\mu+1}=\psi x.\]
We have in general
\[\psi(\theta^mx)=\psi(\theta_1^kx),\]
\NFolio{I}{598}whatever the integers \(m\) and \(k\) may be. Putting \(\theta^mx\) in place of \(x\), we have
\[\psi(\theta_1^k\theta^mx)=\psi(\theta^{2m}x)=x_{2\mu+1};\]
so any quantity of the form
\[\theta_1^k\theta^mx\]
is a root of the equation \(y=\psi x\). Now I say that if we give \(k\) and \(m\) all integer values less than \(2\mu+1\), the resulting values of the function \(\theta_1^k\theta^mx\) are all different from one another. For if we had
\[\theta_1^k\theta^mx=\theta_1^{k'}\theta^{m'}x,\]
it would follow, on putting \(\theta^{2\mu+1-m'}x\) in place of \(x\) and noting that \(\theta^{2\mu+1}x=x\), that
\[\theta_1^k\theta^{n'}x=\theta_1^{k'}x,\]
where we have put \(n'=m+2\mu+1-m'\).

This gives
\[\theta_1^{2\mu+1-k}\theta_1^k\theta^{n'}x=\theta_1^{k''}x,\]
where we put \(k''=2\mu+1-k+k'\), that is,
\[\theta^{n'}x=\theta_1^{k''}x,\]
and hence
\[\theta^{n'\mu'}x=\theta_1^{k''\mu'}x.\]
Now since \(2\mu+1\) is a prime number, we can put
\[k''\mu'=(2\mu+1)\beta+1,\]
so
\[\theta_1^{(2\mu+1)\beta}\theta_1x=\theta_1x=\theta^{n'\mu'}x,\]
that is, \(\theta_1x\) would be one of the quantities
\[x, \theta x, \ldots\theta^{2\mu}x,\]
contrary to our supposition.

So the expression \(\theta_1^k\theta^mx\) has \((2\mu+1)^2\) different values, and consequently these values are the roots of the equation
\[x_{2\mu+1}=y.\]
Now let
\[x'=\theta_1^kx, \quad x''=\theta_1^k\theta^mx, \quad x'''=\theta^mx.\]
Regarding \(e\) and \(e'\) as variables, we have
\[\frac{dx'}{\Delta x'}=\frac{dx}{\Delta x}+k\frac{de'}{\Delta e'},\]
\NFolio{I}{599}\[\frac{dx'''}{\Delta x'''}=\frac{dx}{\Delta x}+m\frac{de}{\Delta e}.\]
If we put \(x'''\) in place of \(x\) in the first formula, \(x'\) changes to \(x''\), so
\[\frac{dx''}{\Delta x''}=\frac{dx'''}{\Delta x'''}+k\frac{de'}{\Delta e'},\]
and so
\[\frac{dx''}{\Delta x''}=\frac{dx}{\Delta x}+k\frac{de'}{\Delta e'}+m\frac{de}{\Delta e}.\]
Now put
\[\begin{gathered} k\frac{de'}{\Delta e'}=\frac{de_k'}{\Delta e_k'}, \quad m\frac{de}{\Delta e}=\frac{de_m}{\Delta e_m}: \\ \frac{dx''}{\Delta x''}=\frac{dx}{\Delta x}+\frac{de_k'}{\Delta e_k'}+\frac{de_m}{\Delta e_m}. \end{gathered}\]
Then, if we set
\[e_{m,k}=\frac{e_m\Delta e_k'+e_k'\Delta e_m}{1-c^2e_m^2e_k'^2},\tag{194}\]
we have
\[\frac{dx''}{\Delta x''}=\frac{dx}{\Delta x}+\frac{de_{m,k}}{\Delta e_{m,k}},\]
from which, supposing that \(e_m\) and \(e_k'\) vanish with \(e\) and \(e'\), we get
\[x''=\frac{x\Delta e_{m,k}+e_{m,k}\Delta x}{1-c^2e_{m,k}^2x^2}=\theta_1^k\theta^mx.\tag{195}\]
All the roots of the equation \(y=x_{2\mu+1}\) can therefore be represented by this same formula.

So to know all the roots, we need only know the values of the two quantities \(e\) and \(e'\), which are two roots of the equation
\[x_{2\mu+1}=0.\]
All the roots of this equation
\[x_{2\mu+1}=0,\]
which by what precedes are the \((2\mu+1)^2\) quantities
\[0, \pm e_1, \pm e_2, \ldots\pm e_n,\]
are therefore expressed by the formula
\[e_{m,k},\]
when we give \(m\) and \(k\) all values less than \(2\mu+1\). It is easy to see that we can express \(e_{m,k}\) as a rational function of the two quantities \NFolio{I}{600}\(e\), \(e'\). So we see that all the roots of the equation \(x_{2\mu+1}=0\) can be expressed rationally in terms of two of them and the modulus \(c\).

If we want to express \(x_{2\mu+1}\) by means of the functions \(\theta_1x\) and \(\theta x\), we can do so quite simply. For, noting that the last term of an equation is the product of all its roots, we have at once
\[\begin{aligned} x_{2\mu+1}=c^{2\mu^2+2\mu}.&x.\theta x.\theta^2x\ldots\theta^{2\mu}x \\ \times&\theta_1x.\theta_1\theta x.\theta_1\theta^2x\ldots\theta_1\theta^{2\mu}x \\ \times&\theta_1^2x.\theta_1^2\theta x.\theta_1^2\theta^2x\ldots\theta_1^2\theta^{2\mu}x \\ &\Dots \\ \times&\theta_1^{2\mu}x.\theta_1^{2\mu}\theta x.\theta_1^{2\mu}\theta^2x\ldots\theta_1^{2\mu}\theta^{2\mu}x. \end{aligned}\tag{196}\]
We also have
\[x_{2\mu+1}=\frac{1}{2\mu+1}\Sum{m}{0}{2\mu}\Sum{n}{0}{2\mu}(\theta_1^m\theta^nx).\tag{197}\]

\Head{\SecMark{I-28-s263}{§ 10. On the equation x2μ+1=0.}§ 10.}
\Head{\emph{On the equation \(x_{2\mu+1}=0\).}}
From what precedes, the roots of the equation \(x_{2\mu+1}=0\) are expressed by \(e_{m,k}\) when we give \(m\) and \(k\) all values less than \(2\mu+1\). One of these values is zero, namely \(e_{0,0}\).

Dividing the numerator of the fraction \(x_{2\mu+1}\) by \(x\) and setting the quotient equal to zero gives an equation
\[P=0\tag{198}\]
of degree \(4\mu^2+4\mu\). I say that this equation can be solved by means of equations of degree \(2\mu+2\) and of degree \(2\mu\).

Let \(p\) be any symmetric rational function of the quantities \(e_1\), \(e_2\), \(\ldots e_{2\mu}\). If we put in place of \(e_2\), \(e_3\), \(\ldots e_{2\mu}\) their expressions as rational functions of \(e_1\), then \(p\) becomes a rational function of this root as well. Put
\[p=\varphi e_1.\tag{199}\]
We obviously have
\[\varphi e_1=\varphi e_2=\varphi e_3=\cdots=\varphi e_{2\mu},\tag{200}\]
equations that hold whatever the root \(e\) may be. With this settled, put \(e_{m,1}\) in place of \(e\). It is clear that \NFolio{I}{601}\[e_2, e_3, \ldots e_{2\mu}\]
change respectively into
\[e_{2m,2}, e_{3m,3}, \ldots e_{2\mu m,2\mu}.\]
So we have
\[\varphi e_{m,1}=\varphi e_{2m,2}=\cdots=\varphi e_{2\mu m,2\mu}.\tag{201}\]

Form the equation
\[\left\{\begin{aligned} &(p-\varphi e_1)(p-\varphi e_{0,1})(p-\varphi e_{1,1})(p-\varphi e_{2,1})\ldots(p-\varphi e_{2\mu,1}) \\ &=p^{2\mu+2}-q_{2\mu+1}.p^{2\mu+1}+q_{2\mu}.p^{2\mu}-\cdots-q_1.p+q_0=0. \end{aligned}\right.\tag{202}\]
Then \(q_0\), \(q_1\), \(\ldots q_{2\mu+1}\) are symmetric rational functions of \(\varphi e_1\), \(\varphi e_{0,1}\), \(\ldots\varphi e_{2\mu,1}\). Now we can express them rationally in terms of \(c\). For we need only know the value of
\[(\varphi e_1)^k+(\varphi e_{0,1})^k+\cdots+(\varphi e_{2\mu,1})^k=\varrho_k.\tag{203}\]
By equations (200, 201) this quantity can be written as follows:
\[\begin{aligned} 2\mu\varrho_k=&(\varphi e_1)^k+(\varphi e_2)^k+(\varphi e_3)^k+\cdots+(\varphi e_{2\mu})^k \\ +&(\varphi e_{0,1})^k+(\varphi e_{0,2})^k+(\varphi e_{0,3})^k+\cdots+(\varphi e_{0,2\mu})^k \\ +&(\varphi e_{1,1})^k+(\varphi e_{2,2})^k+(\varphi e_{3,3})^k+\cdots+(\varphi e_{2\mu,2\mu})^k \\ &\Dots \\ +&(\varphi e_{2\mu,1})^k+(\varphi e_{4\mu,2})^k+(\varphi e_{6\mu,3})^k+\cdots+(\varphi e_{4\mu\mu,2\mu})^k. \end{aligned}\]
Now the right-hand side of this equation is a rational symmetric function of the roots of the equation \(P=0\). So we can express \(\varrho_k\) rationally in terms of the coefficients of this equation, that is, in terms of \(c\).

So we see that the coefficients of equation (202), \(q_0\), \(q_1\), \(q_2\), \(\ldots\), are rational functions of \(c\). Thus any symmetric function of the roots
\[e_1, e_2, e_3, \ldots e_{2\mu}\]
can be determined from the modulus \(c\) by means of an equation of degree \(2\mu+2\). With this settled, put
\[\begin{aligned} (e-e_1)(e-e_2)\ldots(e-e_{2\mu})=& \\ e^{2\mu}+p_{\mu-1}.e^{2\mu-2}+p_{\mu-2}.e^{2\mu-4}+\cdots+p_1.e^2+p_0=0.&.\end{aligned}\tag{204}\]
The coefficients \(p_0\), \(p_1\), \(p_2\), \(\ldots p_{\mu-1}\) are rational symmetric functions of \(e_1\), \(e_2\), \(\ldots e_{2\mu}\); so, as we have just seen, we can \NFolio{I}{602}determine them by means of equations of degree \(2\mu+2\). Thus to find the roots of the equation \(P=0\), we need only solve equations of degrees \(2\mu\) and \(2\mu+2\).

What precedes has an important application. The modulus \(c'\), expressed by formula (156), is, as we see, a rational symmetric function of \(e\), \(e_2\), \(e_3\), \(\ldots e_{2\mu}\). So by the property just proved we can determine the modulus \(c'\) from \(c\) by means of an equation of degree \(2\mu+2\). This equation hardly seems to be algebraically solvable except when \(2\mu+1=3\). In this case it is of the fourth degree.

Applying theorem XII to the equation
\[\frac{dx_{2\mu+1}}{\Delta x_{2\mu+1}}=(2\mu+1)\frac{dx}{\Delta x},\]
and noting that the degree of the function \(x_{2\mu+1}\) is \((2\mu+1)^2\) and that \(2\mu+1\) is a prime number, we have
\[\frac{dx_{2\mu+1}}{\Delta x_{2\mu+1}}=\frac{2\mu+1}{\varepsilon}\frac{dy}{\Delta'y}=(2\mu+1)\frac{dx}{\Delta x},\]
with \(y\) a function of \(x\) of degree \(2\mu+1\), and \(x_{2\mu+1}\) a function of \(y\) of the same degree. We have
\[y=\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}\cdot\frac{x(e^2-x^2)(e_2^2-x^2)\ldots(e_\mu^2-x^2)}{(1-c^2e^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_\mu^2x^2)}\]
and
\[\begin{gathered} x_{2\mu+1}=\frac{c'^{\mu+\frac{1}{2}}}{\sqrt{c}}\cdot\frac{y(e'^2-y^2)(e_2'^2-y^2)\ldots(e_\mu'^2-y^2)}{(1-c'^2e'^2y^2)(1-c'^2e_2'^2y^2)\ldots(1-c'^2e_\mu'^2y^2)}, \\ c'=c^{2\mu+1}\left(\frac{1-e^2}{1-c^2e^2}\cdot\frac{1-e_2^2}{1-c^2e_2^2}\cdots\frac{1-e_\mu^2}{1-c^2e_\mu^2}\right)^2, \\ c=c'^{2\mu+1}\left(\frac{1-e'^2}{1-c'^2e'^2}\cdot\frac{1-e_2'^2}{1-c'^2e_2'^2}\cdots\frac{1-e_\mu'^2}{1-c'^2e_\mu'^2}\right)^2, \\ \varepsilon=\frac{c^{\mu+\frac{1}{2}}}{\sqrt{c'}}e^2e_2^2\ldots e_\mu^2. \end{gathered}\]
The quantity \(e'\) is determined from \(c'\) in the same way as \(e\) is from \(c\). So if we change \(c\) to \(c'\), \(e\) changes to \(e'\). It follows that the equation between the moduli \(c'\) and \(c\) must remain the same if we simultaneously change \(c\) to \(c'\) and \(c'\) to \(c\).

Since \(c'\) depends on an equation of degree \(2\mu+2\), the function \(y\) can be given \(2\mu+2\) different values.

\NFolio{I}{603}\Head{\SecMark{I-28-s273}{§ 11. The different transformations that correspond to the same degree of the function y.}§ 11.}
\Head{\emph{The different transformations that correspond to the same degree of the function \(y\).}}
Let
\[y=\frac{A_0+A_1x+A_2x^2+\cdots+A_\mu x^\mu}{B_0+B_1x+B_2x^2+\cdots+B_\mu x^\mu}\]
and
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}.\tag{205}\]

Suppose \(\mu\) prime, and first take \(\mu=1\). In this case, by the formulas in section 2, the modulus \(c'\) has six different values, and the function \(y\) has twelve.

If \(\mu=2\), we get all the possible solutions by combining the two formulas (163, 165) with the six formulas in section 2, which gives 18 different values of the modulus \(c'\).

If we put
\[c_1=\frac{1-c}{1+c}, \quad c_2=\frac{2\sqrt{c}}{1+c}, \quad c_3=\frac{2\sqrt{-c}}{1-c},\]
we get these 18 values by taking the six functions
\[\pm c, \quad \pm\frac{1}{c}, \quad \pm\left(\frac{1-\sqrt{c}}{1+\sqrt{c}}\right)^2, \quad \pm\left(\frac{1+\sqrt{c}}{1-\sqrt{c}}\right)^2, \quad \pm\left(\frac{1-\sqrt{-c}}{1+\sqrt{-c}}\right)^2, \quad \pm\left(\frac{1+\sqrt{-c}}{1-\sqrt{-c}}\right)^2\]
and putting the three quantities \(c_1\), \(c_2\), \(c_3\) in place of \(c\).

If \(\mu\) is an odd prime number \(2n+1\), we first have \(2n+2\) values of the modulus \(c'\) that correspond to the following form of \(y\):
\[y=\frac{c^{n+\frac{1}{2}}}{\sqrt{c'}}\frac{x(e^2-x^2)(e_2^2-x^2)\ldots(e_n^2-x^2)}{(1-c^2e^2x^2)(1-c^2e_2^2x^2)\ldots(1-c^2e_n^2x^2)}.\]
Now from each value of \(y\) of this form we get, by the six formulas in section 2, five other values of the form
\[\begin{gathered} c'y, \quad \frac{1+\sqrt{c'}}{1-\sqrt{c'}}\cdot\frac{1\pm y\sqrt{c'}}{1\mp y\sqrt{c'}}, \quad \frac{1-\sqrt{c'}}{1+\sqrt{c'}}\cdot\frac{1\pm y\sqrt{c'}}{1\mp y\sqrt{c'}}, \quad \frac{1-\sqrt{-c'}}{1+\sqrt{-c'}}\cdot\frac{1\pm y\sqrt{-c'}}{1\mp y\sqrt{-c'}}, \\ \frac{1+\sqrt{-c'}}{1-\sqrt{-c'}}\cdot\frac{1\pm y\sqrt{-c'}}{1\mp y\sqrt{-c'}}, \end{gathered}\]
to which correspond, in order, the moduli: \NFolio{I}{604}\[\frac{1}{c'}, \quad \left(\frac{1-\sqrt{c'}}{1+\sqrt{c'}}\right)^2, \quad \left(\frac{1+\sqrt{c'}}{1-\sqrt{c'}}\right)^2, \quad \left(\frac{1+\sqrt{-c'}}{1-\sqrt{-c'}}\right)^2, \quad \left(\frac{1-\sqrt{-c'}}{1+\sqrt{-c'}}\right)^2.\]

So there are in all \(6(2n+2)=6(\mu+1)\) different values for the modulus \(c'\). There are twice as many for the function \(y\).

\Head{\SecMark{I-28-s281}{§ 12. Solving the equation y=ψx.}§ 12.}
\Head{\emph{Solving the equation \(y=\psi x\).}}
The algebraic equation \(y=\psi x\), where \(\psi x\) is any \emph{rational} function of \(x\) satisfying a differential equation of the form (205), has the remarkable property of being solvable for \(x\) by means of radicals. This is easy to prove from the form of the roots of this equation. First, if the degree \(\mu\) is a composite number \(=n.n_1.n_2\ldots n_\nu\), we may put, as we have just seen in § 7,
\[y=\psi_\nu y_\nu, \quad y_\nu=\psi_{\nu-1}y_{\nu-1}, \ldots y_2=\psi_1y_1, \quad y_1=\psi x,\]
where \(\psi_\nu\), \(\psi_{\nu-1}\), \(\ldots\psi_1\), \(\psi\) denote rational functions of degrees \(n_\nu\), \(n_{\nu-1}\), \(\ldots n_1\), \(n\), respectively, these last numbers being prime. So we find the value of \(x\) in terms of \(y\) by solving \(\nu+1\) equations of degrees \(n\), \(n_1\), \(\ldots n_\nu\), respectively. It is therefore enough to solve the equation \(y=\psi x\) when the degree \(\mu\) is a prime number. If \(\mu=2\), the known rules give the expression for \(x\). So let \(\mu\) be odd \(=2\mu+1\). Then the roots of the equation \(y=\psi x\) are the \(2\mu+1\) quantities
\[x, \theta x, \theta^2x\ldots\theta^{2\mu}x.\]

With this settled, let \(\delta\) be an imaginary root of the equation
\[\delta^{2\mu+1}=1,\]
and put
\[\begin{aligned} v&=x+\delta.\theta x+\delta^2.\theta^2x+\cdots+\delta^{2\mu}.\theta^{2\mu}x, \\ v'&=x+\delta.\theta^{2\mu}x+\delta^2.\theta^{2\mu-1}x+\cdots+\delta^{2\mu}.\theta x. \end{aligned}\]
Substituting for the quantities \(\theta^mx\) their values
\[\theta^mx=\frac{x\Delta e_m+e_m\Delta x}{1-c^2e_m^2x^2},\]
and noting that
\[\theta^{2\mu+1-m}x=\frac{x\Delta e_m-e_m\Delta x}{1-c^2e_m^2x^2},\]
\NFolio{I}{605}we clearly have
\[v=p+q\Delta x, \quad v'=p-q\Delta x,\]
where \(p\) and \(q\) are rational functions of \(x\). This shows that \(vv'\) and \(v^{2\mu+1}+v'^{2\mu+1}\) are rational functions of \(x\); now I say that we can express these quantities as rational functions of \(y\). For from the form of \(v\) and \(v'\) it is clear that if we put
\[vv'=\varphi x, \quad v^{2\mu+1}+v'^{2\mu+1}=fx,\]
the two functions \(\varphi x\) and \(fx\) do not change value when we put in place of \(x\) the \(2\mu+1\) quantities
\[x, \theta x, \ldots\theta^{2\mu}x.\]
So we have
\[\begin{aligned} \varphi x&=\frac{1}{2\mu+1}(\varphi x+\varphi\theta x+\cdots+\varphi\theta^{2\mu}x)=vv', \\ fx&=\frac{1}{2\mu+1}(fx+f\theta x+\cdots+f\theta^{2\mu}x)=v^{2\mu+1}+v'^{2\mu+1}. \end{aligned}\]
These expressions for the quantities \(vv'\), \(v^{2\mu+1}+v'^{2\mu+1}\) are \emph{rational symmetric} functions of the roots of the equation \(y=\psi x\). So we can express them rationally in terms of the coefficients of this equation, that is, in terms of \(y\).

So put
\[\begin{gathered} vv'=s \\ v^{2\mu+1}+v'^{2\mu+1}=t. \end{gathered}\]
Then \(s\) and \(t\) are rational functions of \(y\). From this we get
\[v=\sqrt[2\mu+1]{\frac{t}{2}+\sqrt{\frac{t^2}{4}-s^{2\mu+1}}}.\]
So we know the function \(v\). With this settled, if we denote by \(v_0\), \(v_1\), \(v_2\), \(\ldots v_{2\mu}\) the values of \(v\) corresponding respectively to the roots \(1\), \(\delta\), \(\delta^2\), \(\delta^3\), \(\ldots\delta^{2\mu}\) of the equation \(\delta^{2\mu+1}=1\), we have at once
\[\begin{aligned} x&=\frac{1}{2\mu+1}(v_0+v_1+v_2+\cdots+v_{2\mu}), \\ \theta^mx&=\frac{1}{2\mu+1}(v_0+\delta^{-m}v_1+\delta^{-2m}v_2+\cdots+\delta^{-2m\mu}v_{2\mu}), \end{aligned}\]
which is the general expression for the roots.

\NFolio{I}{606}We thus get a very extensive class of algebraic equations of all degrees that are algebraically solvable. We will not go into detail on this subject here, but we refer our readers to the second part of this memoir, where we will develop it at length because of the beautiful properties of elliptic functions that can be deduced from it.

As a particular case we may note the equation
\[x_\mu=y,\]
where \(x_\mu\) denotes the rational function of \(x\) of degree \(\mu^2\) that satisfies the equation
\[\frac{dx_\mu}{\Delta x_\mu}=\mu\frac{dx}{\Delta x}.\]

So we can always find the value of \(x\) in terms of \(y\) by means of radicals. If \(\mu\) is an odd number, we can give the roots this very simple form:
\[x=\frac{1}{\mu}[ay+(p_1+q_1\Delta y)^{\frac{1}{\mu}}+(p_2+q_2\Delta y)^{\frac{1}{\mu}}+\cdots+(p_{\mu^2-1}+q_{\mu^2-1}\Delta y)^{\frac{1}{\mu}}],\]
where \(p_1\), \(p_2\), \(p_3\ldots\) are \emph{odd integral} functions of \(y\) of degree \(\mu\), and \(q_1\), \(q_2\), \(q_3\ldots\) are even functions of \(y\) of degree \(\mu-3\). The quantities \(p_m\) and \(q_m\) are determined by the equation
\[p_m^2-q_m^2(1-y^2)(1-c^2y^2)=(y^2-e_m^2)^\mu,\]
where \(e_m\) is a constant, namely a root of the equation \(x_\mu=0\).

\Head{\SecMark{I-28-s289}{CHAPTER V. General theory of the transformation of elliptic functions with respect to the modulus.}CHAPTER V.}
\Head{\emph{General theory of the transformation of elliptic functions with respect to the modulus.}}
By means of the theorems we have established in the preceding chapters, we can now give the solution to this problem:

\emph{“Given an elliptic function with any modulus, express this function in terms of other functions in the most general way.”}

\NFolio{I}{607}\Head{\SecMark{I-28-s293}{§ 1. The general condition for transformation.}§ 1.}
\Head{\emph{The general condition for transformation.}}
Given an integral of the form
\[\int\frac{rdx}{\Delta x},\]
we ask whether it is possible to express this integral by algebraic and logarithmic functions and by elliptic functions whose moduli are \(c_1\), \(c_2\), \(\ldots c_m\), so that
\[\int\frac{rdx}{\Delta x}=A_1.\psi_1x_1+A_2.\psi_2x_2+\cdots+A_m.\psi_mx_m+V,\]
where \(A_1\), \(A_2\), \(\ldots A_m\) are constants, \(x_1\), \(x_2\), \(\ldots x_m\) are algebraic functions of \(x\), and \(V\) is an algebraic and logarithmic function; \(\psi_1\), \(\psi_2\), \(\ldots\psi_m\) denote elliptic functions with moduli \(c_1\), \(c_2\), \(\ldots c_m\), respectively.

With this settled, by formula (86) this equation gives
\[\int\frac{rdx}{\Delta x}=k_1.\psi_1y_1+k_2.\psi_2y_2+\cdots+k_m.\psi_my_m+V',\]
where the quantities
\[y_1, y_2, y_3, \ldots y_m,\]
as well as
\[\frac{\Delta_1y_1}{\Delta x}, \quad \frac{\Delta_2y_2}{\Delta x}, \quad \frac{\Delta_3y_3}{\Delta x}, \cdots \frac{\Delta_my_m}{\Delta x},\]
are rational functions of \(x\).

If we suppose, as we may, that it is impossible to express
\[\int\frac{rdx}{\Delta x}\]
by fewer of the functions \(\psi_1\), \(\psi_2\), \(\ldots\psi_m\), it is clear that none of the quantities \(y_1\), \(y_2\), \(\ldots y_m\) can be constant.

So by the theorem proved in the first section of the preceding chapter we must have separately
\[\frac{dy_1}{\Delta_1y_1}=\varepsilon_1\frac{dx}{\Delta x}, \quad \frac{dy_2}{\Delta_2y_2}=\varepsilon_2\frac{dx}{\Delta x}, \cdots \frac{dy_m}{\Delta_my_m}=\varepsilon_m\frac{dx}{\Delta x},\]
where \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\varepsilon_m\) are constants. On integrating this gives
\[\varpi(y_1,c_1)=\varepsilon_1\varpi x, \quad \varpi(y_2,c_2)=\varepsilon_2\varpi x, \ldots \varpi(y_m,c_m)=\varepsilon_m\varpi x,\]
\NFolio{I}{608}apart from a constant that must be added to each of these equations. We can therefore state this theorem:

\emph{Theorem} XIII. No relation between elliptic functions with moduli \(c\), \(c_1\), \(c_2\), \(\ldots c_m\) can hold unless we have between the corresponding functions of the first kind the relation
\[\varpi(x,c)=\frac{1}{\varepsilon_1}\varpi(y_1,c_1)=\frac{1}{\varepsilon_2}\varpi(y_2,c_2)=\cdots=\frac{1}{\varepsilon_m}\varpi(y_m,c_m),\tag{206}\]
where \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\varepsilon_m\) are constants and \(y_1\), \(y_2\), \(\ldots y_m\) are rational functions of the variable \(x\).

So we can also satisfy the following equations:
\[\left\{\begin{aligned} &\varpi(x_1,c)=\varepsilon'\varpi(x,c_1), \\ &\varpi(x_2,c)=\varepsilon''\varpi(x,c_2), \\ &\Dots \\ &\varpi(x_m,c)=\varepsilon^{(m)}\varpi(x,c_m), \end{aligned}\right.\tag{207}\]
with \(x_1\), \(x_2\), \(\ldots x_m\) rational functions of \(x\); or, if we denote by \(c\) and \(c'\) the moduli of any two of the functions between which we have a relation, we can always satisfy the equation
\[\varpi(x',c')=\varepsilon\varpi(x,c),\tag{208}\]
supposing that \(x'\) is a rational function of \(x\), or that \(x\) is a rational function of \(x'\). This equation gives
\[\frac{dx'}{\Delta(x',c')}=\varepsilon\frac{dx}{\Delta(x,c)}.\tag{209}\]
Now let \(x'\) be a rational function of \(x\); if \(r'\) denotes any rational function of \(x'\), we can transform \(r'\) into a function of the same kind in \(x\). Denoting it by \(r\), we have \(r'=r\). So, multiplying the differential equation above by \(r'\) and integrating, we have
\[\int\frac{r'dx'}{\Delta(x',c')}=\varepsilon\int\frac{rdx}{\Delta(x,c)}.\tag{210}\]
Whatever the rational function \(r\) may be, we can always, as we know, express
\[\int\frac{rdx}{\Delta(x,c)}\]
by elliptic functions of the three kinds with modulus \(c\). So we have this theorem:

\NFolio{I}{609}\emph{Theorem} XIV. If any elliptic function \(\varphi x\) with modulus \(c'\) can be expressed by other functions whose moduli are \(c_1\), \(c_2\), \(\ldots c_m\), we can always express the same function \(\varphi x\) by elliptic functions of a single modulus \(c\), where \(c\) is any one of the moduli \(c_1\), \(c_2\), \(\ldots c_m\), and we can do so as follows:
\[\varphi y=\int\frac{rdx}{\Delta(x,c)},\tag{211}\]
where \(y\) and \(r\) are rational functions of \(x\).

\ShortRule
\Center{The continuation, from an unpublished manuscript.}
\ShortRule
By this theorem, everything concerning the transformation of elliptic functions with respect to the modulus comes down to expressing the integral \(\int\frac{rdx}{\Delta(x,c)}\) by elliptic functions.

\Head{\SecMark{I-28-s306}{§ 2. Transformation of functions of the first and second kinds.}§ 2.}
\Head{\emph{Transformation of functions of the first and second kinds.}}
Suppose first that \(\varphi x\) is a function of the first kind, so that
\[\varphi x=\int\frac{dx}{\Delta(x,c')}.\]
In this case the function \(r\) reduces to a constant, and hence we have
\[\varpi(y,c')=\varepsilon.\varpi(x,c),\tag{212}\]
where \(y\) is rational in \(x\). This equation is the same as
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}.\]
We gave its solution in the preceding chapter. Let us turn to functions of the second kind: \NFolio{I}{610}\[\varphi x=\int\frac{x^2dx}{\Delta(x,c')}=\varpi_0(x,c').\]
We then have
\[\varpi_0(y,c')=\varepsilon\int\frac{y^2dx}{\Delta(x,c)}.\tag{213}\]
Since \(y\) is a rational function of \(x\), the integral on the right-hand side seems to contain functions of the third kind, but we will see that we can always reduce it to an expression of the form
\[A.\varpi(x,c)+B.\varpi_0(x,c)+v,\]
where \(v\) is an algebraic function of \(x\). There is a very simple way to prove this, namely by differentiating the equation
\[\varpi(y,c')=\varepsilon.\varpi(x,c)\]
with respect to the modulus \(c\). This equation amounts to the following:
\[\int dy(1-y^2)^{-\frac{1}{2}}(1-c'^2y^2)^{-\frac{1}{2}}=\varepsilon\int dx(1-x^2)^{-\frac{1}{2}}(1-c^2x^2)^{-\frac{1}{2}}.\]
Differentiating it with respect to \(c\) and noting that the three quantities \(y\), \(c'\), \(\varepsilon\) contain this quantity, we have
\[c'\frac{dc'}{dc}\int\frac{y^2dy}{(1-c'^2y^2)\Delta(y,c')}+\frac{dy}{dc}\cdot\frac{1}{\Delta(y,c')}=\frac{d\varepsilon}{dc}\int\frac{dx}{\Delta(x,c)}+c\varepsilon\int\frac{x^2dx}{(1-c^2x^2)\Delta(x,c)};\]
but we have
\[\begin{gathered} \int\frac{x^2dx}{(1-c^2x^2)\Delta(x,c)}=\frac{1}{c^2-1}\cdot\frac{x(1-x^2)}{\Delta(x,c)}+\frac{1}{1-c^2}\int\frac{(1-x^2)dx}{\Delta(x,c)}, \\ \int\frac{y^2dy}{(1-c'^2y^2)\Delta(y,c')}=\frac{1}{c'^2-1}\cdot\frac{y(1-y^2)}{\Delta(y,c')}+\frac{1}{1-c'^2}\int\frac{(1-y^2)dy}{\Delta(y,c')}. \end{gathered}\]
Substituting gives
\[\begin{aligned} \frac{c'}{1-c'^2}\cdot\frac{dc'}{dc}\left\{\varpi(y,c')-\varpi_0(y,c')-\frac{y(1-y^2)}{\Delta(y,c')}\right\}+\frac{dy}{dc}\cdot\frac{1}{\Delta(y,c')}& \\ =\frac{d\varepsilon}{dc}\varpi(x,c)+\frac{c\varepsilon}{1-c^2}\left\{\varpi(x,c)-\varpi_0(x,c)-\frac{x(1-x^2)}{\Delta(x,c)}\right\},&,\end{aligned}\]
and then, replacing \(\varpi(y,c')\) by its value \(\varepsilon\varpi(x,c)\), we have
\[\varpi_0(y,c')=A\varpi(x,c)+B\varpi_0(x,c)+p,\tag{214}\]
where for brevity we have put \NFolio{I}{611}\[\left\{\begin{aligned} &A=\varepsilon\left\{1-\frac{cdc(1-c'^2)}{c'dc'(1-c^2)}\right\}-\frac{d\varepsilon(1-c'^2)}{c'dc'}, \\ &B=\frac{\varepsilon c(1-c'^2)dc}{c'(1-c^2)dc'}, \\ &p=\frac{(1-c'^2)dc}{c'dc'}\cdot\frac{dy}{dc}\cdot\frac{1}{\Delta(y,c')}+B\frac{x(1-x^2)}{\Delta(x,c)}-\frac{y(1-y^2)}{\Delta(y,c')}. \end{aligned}\right.\tag{215}\]

Now we can get the expression for \(\varpi_0(y,c')\) more directly, namely by decomposing the rational function \(y^2\) into partial fractions.

Let \(x-a\) be a factor of the denominator of \(y\). We have
\[y^2=\frac{A}{(x-a)^2}+\frac{B}{x-a}+S,\tag{216}\]
where \(A\) and \(B\) are constants. Putting \(y=\frac{1}{\varphi x}\), we find by the known rules
\[A=\frac{1}{(\varphi'a)^2}; \quad B=-\frac{\varphi''a}{(\varphi'a)^3}.\tag{217}\]
Now if we put \(\frac{1}{\varphi x}\) in place of \(y\) in the equation
\[\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)},\]
we get
\[\begin{aligned} (1-x^2)(1-c^2x^2)(\varphi'x)^2=\varepsilon^2[(\varphi x)^2-1][(\varphi x)^2-c'^2]& \\ =\varepsilon^2(\varphi x)^4-\varepsilon^2(1+c'^2)(\varphi x)^2+\varepsilon^2c'^2.&.\end{aligned}\tag{218}\]
Putting \(x=a\) gives \(\varphi x=0\), so
\[(1-a^2)(1-c^2a^2)(\varphi'a)^2=\varepsilon^2c'^2.\]
Likewise, if we differentiate equation (218) with respect to \(x\) and then put \(x=a\), we have
\[2(1-a^2)(1-c^2a^2)\varphi'a.\varphi''a-[2(1+c^2)a-4c^2a^3](\varphi'a)^2=0.\]
So we have
\[\left\{\begin{aligned} \frac{1}{(\varphi'a)^2}&=\frac{(1-a^2)(1-c^2a^2)}{\varepsilon^2c'^2}=A, \\ -\frac{\varphi''a}{(\varphi'a)^3}&=\frac{-(1+c^2)a+2c^2a^3}{\varepsilon^2c'^2}=B. \end{aligned}\right.\tag{219}\]
With these values of \(A\) and \(B\), it is easy to find the expression for \(\int y^2\frac{dy}{\Delta(y,c')}\). For if we multiply the expression for \(y^2\) by \(\frac{dy}{\Delta(y,c')}=\varepsilon\frac{dx}{\Delta(x,c)}\), \NFolio{I}{612}we get
\[\begin{aligned} \int\frac{y^2dy}{\Delta(y,c')}=\frac{1}{\varepsilon c'^2}\int\left\{\frac{(1-a^2)(1-c^2a^2)}{(x-a)^2}+\frac{2c^2a^3-(1+c^2)a}{x-a}\right\}\frac{dx}{\Delta(x,c)}& \\ +\varepsilon\int\frac{Sdx}{\Delta(x,c)}.&.\end{aligned}\tag{220}\]
Now if we differentiate the function
\[\frac{\Delta(x,c)}{x-a}=r,\]
we find
\[dr=-\left\{\frac{(1-a^2)(1-c^2a^2)}{(x-a)^2}+\frac{2c^2a^3-(1+c^2)a}{x-a}+c^2a^2-c^2x^2\right\}\frac{dx}{\Delta(x,c)},\]
so the first integral on the right-hand side of equation (220) is the same as
\[\int(c^2x^2-c^2a^2)\frac{dx}{\Delta(x,c)}-\frac{\Delta(x,c)}{x-a}=\frac{\Delta(x,c)}{a-x}-c^2a^2\varpi(x,c)+c^2\varpi_0(x,c).\]
So the expression for \(\int\frac{y^2dy}{\Delta(y,c')}\) becomes
\[\int\frac{y^2dy}{\Delta(y,c')}=\frac{1}{\varepsilon c'^2}\left\{\frac{\Delta(x,c)}{a-x}-c^2a^2\varpi(x,c)+c^2\varpi_0(x,c)\right\}+\varepsilon\int\frac{Sdx}{\Delta(x,c)}.\]
Therefore, denoting all the roots of the equation \(\frac{1}{y}=0\) by \(a_1\), \(a_2\), \(\ldots a_\mu\), we have
\[\begin{aligned} \varepsilon c'^2\varpi_0(y,c')=\mu c^2\varpi_0(x,c)-[c^2(a_1^2+a_2^2+\cdots+a_\mu^2)-\varepsilon^2c'^2k^2]\varpi(x,c)& \\ +\Delta(x,c)\left\{\frac{1}{a_1-x}+\frac{1}{a_2-x}+\cdots+\frac{1}{a_\mu-x}\right\},&,\end{aligned}\tag{221}\]
where \(k\) is a constant quantity, namely the value of \(y\) when \(x=\frac{1}{0}\).

This formula corresponds to a rational function \(y\) of degree \(\mu\), namely
\[y=k\frac{(x-\alpha_1)(x-\alpha_2)(x-\alpha_3)\ldots(x-\alpha_\mu)}{(x-a_1)(x-a_2)(x-a_3)\ldots(x-a_\mu)}.\]
But there are two cases to consider separately: one of the quantities \(a_\mu\) and \(\alpha_\mu\) may be infinite. First let \(\alpha_\mu=\frac{1}{0}\). Then we have \(k=0\). In this case the function \(y\) is an odd function of \(x\) whose numerator is of lower degree than its denominator. If \(\mu\) is even, then on putting \(2\mu\) in place of \(\mu\) we have
\[y=\varepsilon\frac{x(1-\beta_1^2x^2)(1-\beta_2^2x^2)\ldots(1-\beta_{\mu-1}^2x^2)}{(1-\delta_1^2x^2)(1-\delta_2^2x^2)\ldots(1-\delta_\mu^2x^2)},\]
\NFolio{I}{613}and formula (221) becomes
\[\begin{aligned} \varepsilon c'^2\varpi_0(y,c')=2\mu c^2\varpi_0(x,c)-2c^2\left\{\frac{1}{\delta_1^2}+\frac{1}{\delta_2^2}+\cdots+\frac{1}{\delta_\mu^2}\right\}\varpi(x,c)& \\ +2x.\Delta(x,c)\left\{\frac{\delta_1^2}{1-\delta_1^2x^2}+\frac{\delta_2^2}{1-\delta_2^2x^2}+\cdots+\frac{\delta_\mu^2}{1-\delta_\mu^2x^2}\right\}.&.\end{aligned}\tag{222}\]
If \(\mu\) is an odd number, then on putting \(2\mu+1\) in place of \(\mu\) we have
\[y=\frac{(1-c^2a_1^2x^2)(1-c^2a_2^2x^2)\ldots(1-c^2a_\mu^2x^2)}{x(a_1^2-x^2)(a_2^2-x^2)\ldots(a_\mu^2-x^2)}\cdot\frac{a_1^2.a_2^2\ldots a_\mu^2}{\varepsilon c'},\tag{223}\]
and formula (221) becomes
\[\begin{aligned} \varepsilon c'^2\varpi_0(y,c')=(2\mu+1)c^2\varpi_0(x,c)-2c^2(a_1^2+a_2^2+\cdots+a_\mu^2)\varpi(x,c)& \\ +2x\Delta(x,c)\left\{-\frac{1}{2x^2}+\frac{1}{a_1^2-x^2}+\cdots+\frac{1}{a_\mu^2-x^2}\right\}.&.\end{aligned}\tag{224}\]
Suppose now that \(a_\mu=\frac{1}{0}\). Then we have \(k=\frac{1}{0}\). The function \(y\) is odd, but the denominator is of lower degree than the numerator. To find the formulas for this case, we need only put \(\frac{1}{cz}\) in place of \(x\) in the two equations (222, 224). This gives
\[\begin{gathered} \Delta(x,c)=\sqrt{\left(1-\frac{1}{c^2z^2}\right)\left(1-\frac{1}{z^2}\right)}=-\frac{\Delta(z,c)}{cz^2}, \\ \varpi(x,c)=+\int\frac{dz}{\Delta(z,c)}=+\varpi(z,c), \\ c^2\varpi_0(x,c)=+\int\frac{dz}{z^2\Delta(z,c)}=+c^2\varpi_0(z,c)-\frac{\Delta(z,c)}{z}. \end{gathered}\]
So, substituting in formula (224) and putting \(z=x\), we have
\[\begin{aligned} \varepsilon c'^2\varpi_0(y,c')=(2\mu+1)c^2\varpi_0(x,c)-2c^2(a_1^2+a_2^2+\cdots+a_\mu^2)\varpi(x,c)& \\ +2x\Delta(x,c)\left\{\frac{c^2a_1^2}{1-c^2a_1^2x^2}+\frac{c^2a_2^2}{1-c^2a_2^2x^2}+\cdots+\frac{c^2a_\mu^2}{1-c^2a_\mu^2x^2}\right\}.&.\end{aligned}\tag{225}\]
By formula (223) the expression for \(y\) is
\[y=\frac{\varepsilon}{a_1^2.a_2^2\ldots a_\mu^2}\cdot\frac{x(a_1^2-x^2)(a_2^2-x^2)\ldots(a_\mu^2-x^2)}{(1-c^2a_1^2x^2)(1-c^2a_2^2x^2)\ldots(1-c^2a_\mu^2x^2)}.\]
To give an example, let
\[c'=\frac{2\sqrt{c}}{1+c}, \quad y=(1+c)\frac{x}{1+cx^2}, \quad \varepsilon=1+c.\]
\NFolio{I}{614}Then we have \(\mu=2\), and formula (222) gives, for \(\mu=1\),
\[\varpi_0(y,c')=\frac{c(1+c)}{2}\varpi_0(x,c)+\frac{1+c}{2}\varpi(x,c)-\frac{1+c}{2}\cdot\frac{x\Delta(x,c)}{1+cx^2}.\]

\Head{\SecMark{I-28-s312}{§ 3. Transformation of functions of the third kind.}§ 3.}
\Head{\emph{Transformation of functions of the third kind.}}
Now let
\[\varphi y=\int\frac{dy}{\left(1-\frac{y^2}{a'^2}\right)\Delta(y,c')}=\Pi(y,c',a').\]
Putting the value of \(\frac{dy}{\Delta(y,c')}\), namely \(\varepsilon\frac{dx}{\Delta(x,c)}\), in its place gives
\[\Pi(y,c',a')=\varepsilon\int\frac{dx}{\left(1-\frac{y^2}{a'^2}\right)\Delta(x,c)}.\tag{226}\]

To reduce the right-hand side to elliptic functions, we must decompose the rational fraction \(\frac{1}{1-\frac{y^2}{a'^2}}\) into partial fractions. So first let
\[\frac{1}{a'-y}=k'+\frac{A_1}{a_1-x}+\frac{A_2}{a_2-x}+\cdots+\frac{A_\mu}{a_\mu-x}=k'+\sum\frac{A}{a-x},\]
where it is clear that \(k'\) is a constant. To determine \(A_1\), \(A_2\), \(\ldots\), we have first
\[A=\frac{(a-x)}{a'-y} \quad\text{when}\quad x=a,\]
so
\[A=\frac{dx}{dy}.\]
Now we have
\[\varepsilon\Delta(y,c')=\frac{dy}{dx}\Delta(x,c),\]
so, putting \(x=a\) and noting that the value of \(y\) then becomes \(a'\), we have
\[\varepsilon\Delta(a',c')=\frac{dy}{dx}\Delta(a,c),\]
and consequently
\[A=\frac{\Delta(a,c)}{\varepsilon\Delta(a',c')}.\]
\NFolio{I}{615}Substituting therefore gives
\[\frac{1}{a'-y}=k'+\frac{1}{\varepsilon\Delta(a',c')}\left\{\frac{\Delta(a_1,c)}{a_1-x}+\frac{\Delta(a_2,c)}{a_2-x}+\cdots+\frac{\Delta(a_\mu,c)}{a_\mu-x}\right\}.\tag{227}\]
Denoting the roots of the equation \(a'+y=0\) in the same way by \(b_1\), \(b_2\), \(\ldots b_\mu\), we have
\[\frac{1}{a'+y}=k''+\frac{1}{\varepsilon\Delta(a',c')}\left\{\frac{\Delta(b_1,c)}{b_1-x}+\frac{\Delta(b_2,c)}{b_2-x}+\cdots+\frac{\Delta(b_\mu,c)}{b_\mu-x}\right\}.\]
Adding these values of \(\frac{1}{a'-y}\) and \(\frac{1}{a'+y}\) gives the value of \(\frac{2a'}{a'^2-y^2}\). But we need only consider formula (227). Multiplying it by \(\frac{dy}{\Delta(y,c')}\) and integrating gives
\[\Delta(a',c')\int\frac{dy}{(a'-y)\Delta(y,c')}=k_1\varpi(x,c)+\sum\Delta(a,c)\int\frac{dx}{(a-x)\Delta(x,c)}.\tag{228}\]
With this settled, since \(\frac{1}{a-x}=\frac{a+x}{a^2-x^2}\), we get
\[\int\frac{dx}{(a-x)\Delta(x,c)}=\frac{1}{a}\Pi(x,c,a)+\int\frac{xdx}{(a^2-x^2)\Delta(x,c)}.\]
In the same way we have
\[\int\frac{dy}{(a'-y)\Delta(y,c')}=\frac{1}{a'}\Pi(y,c',a')+\int\frac{ydy}{(a'^2-y^2)\Delta(y,c')}.\]
So on substituting, formula (228) gives
\[\left\{\begin{aligned} &\frac{\Delta(a',c')}{a'}\Pi(y,c',a')+\Delta(a',c')\int\frac{ydy}{(a'^2-y^2)\Delta(y,c')} \\ &\quad=k_1\varpi(x,c)+\sum\frac{\Delta(a,c)}{a}\Pi(x,c,a)+\sum\Delta(a,c)\int\frac{xdx}{(a^2-x^2)\Delta(x,c)}. \end{aligned}\right.\tag{229}\]
As we see, the integrals still present in this formula are expressible by logarithms.

Consequently we have
\[\frac{\Delta(a',c')}{a'}\Pi(y,c',a')=k_1\varpi(x,c)+\sum\frac{\Delta(a,c)}{a}\Pi(x,c,a)+v'.\tag{230}\]
Note that this formula contains no functions of the second kind.

The function of the third kind \(\Pi(y,c',a')\) is thus reduced to the function of the first kind \(\varpi(x,c)\) and to \(\mu\) functions of the third kind. \NFolio{I}{616}Now I say that we can always express the \(\mu\) functions on the right-hand side by a single one. This is easy to prove by means of the formulas established in the preceding chapters. First, if we determine a quantity \(\alpha\) so that the equation
\[(fx)^2-(\varphi x)^2[\Delta(x,c)]^2=(x^2-a_1^2)(x^2-a_2^2)\ldots(x^2-a_\mu^2)(x^2-\alpha^2)\]
is satisfied, with \(fx\) and \(\varphi x\) integral functions of \(x\), one even and the other odd, we have at once by formula (104)
\[\sum\frac{\Delta(a,c)}{a}\Pi(x,c,a)=k_2\varpi(x,c)+\frac{\Delta(\alpha,c)}{\alpha}\Pi(x,c,\alpha)-\frac{1}{2}\log\left\{\frac{fx+\varphi x\Delta(x,c)}{fx-\varphi x\Delta(x,c)}\right\}.\]
So on substituting we get
\[\begin{aligned} \frac{\Delta(a',c')}{a'}\Pi(y,c',a')=(k_1+k_2)\varpi(x,c)+\frac{\Delta(\alpha,c)}{\alpha}\Pi(x,c,\alpha)& \\ +v'-\frac{1}{2}\log\left\{\frac{fx+\varphi x\Delta(x,c)}{fx-\varphi x\Delta(x,c)}\right\}.&.\end{aligned}\tag{231}\]
As for the coefficients of the powers of \(x\) in the two functions \(fx\) and \(\varphi x\), they are determined by the following \(\mu\) equations:
\[\begin{aligned} &fa_1+\varphi a_1.\Delta(a_1,c)=0, \\ &fa_2+\varphi a_2.\Delta(a_2,c)=0, \\ &\Dots \\ &fa_\mu+\varphi a_\mu.\Delta(a_\mu,c)=0, \end{aligned}\]
to which we must add
\[f\alpha-\varphi\alpha.\Delta(\alpha,c)=0\]
to determine the sign of the radical \(\Delta(\alpha,c)\).

We can also reduce the functions on the right-hand side of equation (230) in another way: we can express them in terms of any one of them, as we are about to see.

Let \(a\) be any one of the quantities \(a_1\), \(a_2\), \(\ldots a_\mu\). Now since they are the roots of the equation
\[a'=y=\psi(x),\]
by what was proved in the third section of the preceding chapter they all have the form
\[\frac{a\Delta(e,c)+e\Delta(a,c)}{1-c^2e^2a^2},\]
\NFolio{I}{617}where \(e\) is a constant independent of \(a\). So let
\[a_m=\frac{a\Delta(e_m,c)+e_m\Delta(a,c)}{1-c^2e_m^2a^2}.\tag{232}\]
By formula (112) we have
\[\begin{aligned} \frac{\Delta(a_m,c)}{a_m}.\Pi(x,c,a_m)=&\frac{\Delta(a,c)}{a}\Pi(x,c,a) \\ &+\beta_m\varpi(x,c)+\frac{\Delta(e_m,c)}{e_m}\Pi(x,c,e_m)+\log S_m. \end{aligned}\]

So on substituting, formula (230) becomes
\[\begin{aligned} \frac{\Delta(a',c')}{a'}\Pi(y,c',a')=&(k_1+\beta_1+\beta_2+\cdots+\beta_{\mu-1})\varpi(x,c) \\ &+\mu\frac{\Delta(a,c)}{a}\Pi(x,c,a)+\sum\frac{\Delta(e_m,c)}{e_m}\Pi(x,c,e_m) \\ &+v'+\log S_1+\log S_2+\cdots+\log S_{\mu-1}. \end{aligned}\tag{233}\]
I now say that \(\sum\frac{\Delta(e_m,c)}{e_m}\Pi(x,c,e_m)\) reduces to zero. For if the expression for \(a_m\) is a root of the equation \(a'-y=0\), it is still a root when we put \(-e_m\) in place of \(e_m\). So if \(\mu\) is an odd number, the terms of the expression \(\sum\frac{\Delta(e_m,c)}{e_m}\Pi(x,c,e_m)\) are equal in pairs and have opposite signs. If \(\mu\) is an even number, the expression in question reduces to a single term \(\frac{\Delta(e,c)}{e}\Pi(x,c,e)\), where \(e\) is zero or infinite. If \(e\) is zero, so is this term. If \(e=\frac{1}{0}\), the corresponding value of \(a_m\) is \(\pm\frac{1}{ca}\), so by formula (115) \(\ldots\)

\PaperStart{I-29}{2}{I, XXIX. Theorems and problems}{1}
\NFolio{I}{618}\PaperNo{XXIX.}
\PaperTitle{Theorems and problems}
\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 2, Berlin 1827.}
\ShortRule
\emph{Theorem.} If the sum of the infinite series
\[a_0+a_1x+a_2x^2+a_3x^3+\cdots+a_mx^m+\cdots\]
is equal to zero for all values of \(x\) between two real limits \(\alpha\) and \(\beta\), we necessarily have
\[a_0=0, \quad a_1=0, \quad a_2=0, \ldots a_m=0\ldots,\]
so that the sum of the series vanishes for any value of \(x\).

\emph{Problem.} Supposing that the series
\[fx=a_0+a_1x+a_2x^2+\cdots\]
converges for every positive value \emph{less} than the positive quantity \(\alpha\), find the limit to which the value of the function \(fx\) converges as \(x\) tends to the limit \(\alpha\).

\emph{Theorem.} If the separated differential equation
\[\frac{adx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}}=\frac{dy}{\sqrt{\alpha+\beta y+\gamma y^2+\delta y^3+\varepsilon y^4}},\]
where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(a\) are \emph{real} quantities, is algebraically integrable, the quantity \(a\) must be a \emph{rational} number.

\NFolio{I}{619}\emph{Problem.} Find an \emph{algebraic} integral of the two separated equations:
\[\begin{gathered} \frac{dx\sqrt{3}}{\sqrt{3+3x^2+x^4}}=\frac{dy}{\sqrt{3-3y^2+y^4}}, \\ \frac{dx\sqrt{3}}{\sqrt{1+x^2+x^4}}=\frac{dy}{\sqrt{1-y^2+y^4}}. \end{gathered}\]

\ShortRule
\Center{Journal für die reine und angewandte Mathematik, edited by Crelle, vol. 3, Berlin 1828.}
\ShortRule
\emph{Problem.} Can the number \(\alpha^{\mu-1}-1\) be divisible by \(\mu^2\), with \(\mu\) a prime number and \(\alpha\) an integer less than \(\mu\) and greater than one?

\PaperStart{I-errata}{2}{I. Errata of volume I}{0}
\begingroup\sloppy
\NFolio{I}{620}\PaperTitle{Errata of volume I}
\ShortRule
\Ours{The corrections of this list are carried out in the English text, except the one for p.~589, which is itself mistaken (\Go{sic-E589}{list of misprints}). The list itself stands in the French text.}

\NFolio{I}{621}

\par\endgroup
\clearpage\VolumeStart{II}{Volume II}
\VolumeTitle{COMPLETE}{WORKS}{OF NIELS HENRIK ABEL}{NEW EDITION}{PUBLISHED AT THE EXPENSE OF THE NORWEGIAN STATE}{BY L. SYLOW AND S. LIE}{VOLUME TWO}{CONTAINING THE POSTHUMOUS MEMOIRS OF ABEL}{CHRISTIANIA\\PRINTED BY GRØNDAHL \& SØN\\[4pt]1881}

\clearpage\TocStart{II}{Contents of the volume}
\TocHead{CONTENTS OF VOLUME TWO.}{PAGES}
\TocEntry{II-1}{II-1}{I.\enspace The transcendental functions $\sum\frac{1}{a^2}$, $\sum\frac{1}{a^3}$, $\sum\frac{1}{a^4}$, $\ldots\sum\frac{1}{a^n}$ expressed by definite integrals}{1.}
\TocEntry{II-2}{II-7}{II.\enspace On the definite integral $\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx$}{7.}
\TocEntry{II-3}{II-14}{III.\enspace Summation of the series $y=\varphi(0)+\varphi(1)x+\varphi(2)x^2+\varphi(3)x^3+\cdots+\varphi(n)x^n$, where $n$ is a positive integer, finite or infinite, and $\varphi(n)$ is a rational algebraic function of $n$}{14.}
\TocEntry{II-4}{II-19}{IV.\enspace On the differential equation $dy+(p+qy+ry^2)dx=0$, where $p$, $q$ and $r$ are functions of $x$ alone}{19.}
\TocEntry{II-5}{II-26}{V.\enspace On the differential equation $(y+s)dy+(p+qy+ry^2)dx=0$}{26.}
\TocEntry{II-6}{II-36}{VI.\enspace Determination of a function by means of an equation that contains only a single variable}{36.}
\TocEntry{II-7}{II-40}{VII.\enspace Remarkable properties of the function $y=\varphi x$ determined by the equation $fy\,dy-dx\sqrt{(a-y)(a_1-y)(a_2-y)\ldots(a_m-y)}=0$, where $fy$ is any function of $y$ that does not become zero or infinite when $y=a$, $a_1$, $a_2,\ldots a_m$}{40.}
\TocEntry{II-8}{II-43}{VIII.\enspace On a remarkable property of a very extensive class of transcendental functions}{43.}
\TocEntry{II-9}{II-47}{IX.\enspace Extension of the preceding theory}{47.}
\TocEntry{II-10}{II-55}{X.\enspace On the comparison of transcendental functions}{55.}
\TocEntry{II-11}{II-67}{XI.\enspace On generating functions and their determining functions}{67.}
\TocEntry{II-12}{II-82}{XII.\enspace On some definite integrals}{82.}
\TocEntry{II-13}{II-87}{XIII.\enspace Theory of the elliptic transcendental functions}{87.}
\TocEntry{II-14}{II-189}{XIV.\enspace Note on the function $\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots+\frac{x^n}{n^2}+\cdots$}{189.}
\TocEntry{II-15}{II-194}{XV.\enspace Proof of some elliptic formulas}{194.}
\TocEntry{II-16}{II-197}{XVI.\enspace On series}{197.}
\TocEntry{II-17}{II-206}{XVII.\enspace Memoir on the transcendental functions of the form $\int y dx$, where $y$ is an algebraic function of $x$}{206.}
\TocEntry{II-18}{II-217}{XVIII.\enspace On the algebraic solution of equations}{217.}
\TocEntry{II-19}{II-244}{XIX.\enspace Fragments on elliptic functions}{244.}
\TocEntry{II-20}{II-254}{Extracts from some letters to Holmboe}{254.}
\TocEntry{II-21}{II-263}{Extract from a letter to Hansteen}{263.}
\TocEntry{II-22}{II-266}{Extracts from some letters to Crelle}{266.}
\TocEntry{II-23}{II-271}{Letter to Legendre}{271.}
\TocEntry{II-mss}{II-283}{Survey of the manuscripts of Abel that have been preserved}{283.}
\TocEntry{II-notes1}{II-290}{Notes to the memoirs of volume I}{290.}
\TocEntry{II-notes2}{II-324}{Notes to the memoirs of volume II}{324.}
\TocEntry{II-table}{II-339}{Table to help in finding citations}{339.}

\PaperStart{II-1}{2}{II, I. The functions ∑1/aⁿ expressed by integrals}{1}
\NFolio{II}{1}\PaperNo{I.}
\PaperTitle{The transcendental functions $\sum\frac{1}{a^2}$, $\sum\frac{1}{a^3}$, $\sum\frac{1}{a^4}$, $\ldots\sum\frac{1}{a^n}$ expressed by definite integrals}
\ShortRule
If we differentiate the function \(\sum\frac{1}{a}\) several times in succession, we have
\[\begin{aligned} \frac{d\sum\frac{1}{a}}{da}&=\frac{\sum d\frac{1}{a}}{da}=-\sum\frac{1}{a^2},\\ \frac{d^2\sum\frac{1}{a}}{da^2}&=\frac{\sum d^2\left(\frac{1}{a}\right)}{da^2}=+2\sum\frac{1}{a^3},\\ \frac{d^3\sum\frac{1}{a}}{da^3}&=\frac{\sum d^3\left(\frac{1}{a}\right)}{da^3}=-2.3\sum\frac{1}{a^4},\\ \Dots\\ \frac{d^n\sum\frac{1}{a}}{da^n}&=\frac{\sum d^n\left(\frac{1}{a}\right)}{da^n}=\pm 2.3.4\ldots n.\sum\frac{1}{a^{n+1}} \end{aligned}\]
where the sign \(+\) is used when \(n\) is even, and the sign \(-\) when \(n\) is odd.

Conversely, we conclude from this that
\[\sum\frac{1}{a^2}=-\frac{d\sum\frac{1}{a}}{da},\quad \sum\frac{1}{a^3}=+\frac{d^2\sum\frac{1}{a}}{2.da^2},\quad \sum\frac{1}{a^4}=-\frac{d^3\sum\frac{1}{a}}{2.3.da^3}+\text{etc.}\]
\NFolio{II}{2}\[\sum\frac{1}{a^n}=\pm\frac{d^{n-1}\sum\frac{1}{a}}{1.2.3\ldots(n-1)da^{n-1}}=\pm\frac{d^{n-1}L(a)}{2.3\ldots(n-1)da^{n-1}}.\]
Now we have \(\sum\frac{1}{a}=L(a)=\int_0^1\frac{x^{a-1}-1}{x-1}dx\). Differentiating with respect to \(a\) gives
\[\begin{aligned} \frac{d\sum\frac{1}{a}}{da}&=\int_0^1\frac{x^{a-1}(lx)}{x-1}dx,\\ \frac{d^2\sum\frac{1}{a}}{da^2}&=\int_0^1\frac{x^{a-1}(lx)^2}{x-1}dx,\\ \frac{d^3\sum\frac{1}{a}}{da^3}&=\int_0^1\frac{x^{a-1}(lx)^3}{x-1}dx,\\ \Dots\\ \frac{d^{n-1}\sum\frac{1}{a}}{da^{n-1}}&=\int_0^1\frac{x^{a-1}(lx)^{n-1}}{x-1}dx. \end{aligned}\]
Substituting these values, we have
\[\begin{aligned} \sum\frac{1}{a^2}&=-\int_0^1\frac{x^{a-1}lx}{x-1}dx,\\ \sum\frac{1}{a^3}&=\frac{1}{2}\int_0^1\frac{x^{a-1}(lx)^2}{x-1}dx,\\ \sum\frac{1}{a^4}&=-\frac{1}{2.3}\int_0^1\frac{x^{a-1}(lx)^3}{x-1}dx,\\ \Dots\\ \sum\frac{1}{a^{2n}}&=-\frac{1}{2.3.4\ldots(2n-1)}\int_0^1\frac{x^{a-1}(lx)^{2n-1}}{x-1}dx,\\ \sum\frac{1}{a^{2n+1}}&=+\frac{1}{2.3.4\ldots 2n}\int_0^1\frac{x^{a-1}(lx)^{2n}}{x-1}dx. \end{aligned}\]
In general, whatever \(\alpha\) may be, we have
\[\sum\frac{1}{a^\alpha}=\frac{1}{\Gamma(\alpha)}\int_0^1\frac{x^{a-1}\left(l\frac{1}{x}\right)^{\alpha-1}}{x-1}dx.\]

Let us denote \(\sum\frac{1}{a^\alpha}\) by \(L(a,\alpha)\). We have \NFolio{II}{3}\[L(a,\alpha)=\frac{1}{\Gamma(\alpha)}\int_0^1\frac{x^{a-1}\left(l\frac{1}{x}\right)^{\alpha-1}}{x-1}dx+C.\tag{1}\]
Expanding \(\frac{x^{a-1}}{x-1}\) in an infinite series gives
\[\begin{aligned} L(a,\alpha)=\frac{1}{\Gamma(\alpha)}\left[\int_0^1 x^{a-2}\left(l\frac{1}{x}\right)^{\alpha-1}dx+\int_0^1 x^{a-3}\left(l\frac{1}{x}\right)^{\alpha-1}dx\right.&\\ \left.+\int_0^1 x^{a-4}\left(l\frac{1}{x}\right)^{\alpha-1}dx+\cdots\right];&;\end{aligned}\]
now \(\int_0^1 x^{a-k-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx=\frac{\Gamma(\alpha)}{(a-k)^\alpha}\), so
\[L(a,\alpha)=\frac{1}{(a-1)^\alpha}+\frac{1}{(a-2)^\alpha}+\frac{1}{(a-3)^\alpha}+\cdots+C\]
where \(C\) is a constant independent of \(a\). To find it, let us set \(a=1\) in (1). This gives \(L(1,\alpha)=0\) and \(x^{a-1}=x^0=1\); consequently
\[C=-\frac{1}{\Gamma(\alpha)}\int_0^1\frac{\left(l\frac{1}{x}\right)^{\alpha-1}}{x-1}dx.\]
From this we find
\[L(a,\alpha)=\frac{1}{\Gamma(\alpha)}\int_0^1\frac{x^{a-1}-1}{x-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx\]
where \(\alpha\) can be positive, negative, or zero. We have
\[x^{a-1}=\left(\frac{1}{x}\right)^{-a+1}=1-(a-1)\left(l\frac{1}{x}\right)+\frac{(a-1)^2}{2}\cdot\left(l\frac{1}{x}\right)^2-\frac{(a-1)^3}{2.3}\left(l\frac{1}{x}\right)^3+\text{etc.}\]

Substituting this value, we have
\[\begin{aligned} &L(a,\alpha)=\\ &\frac{1}{\Gamma(\alpha)}\left\{(a-1)\int_0^1\frac{\left(l\frac{1}{x}\right)^{\alpha}}{1-x}dx-\frac{(a-1)^2}{2}\int_0^1\frac{\left(l\frac{1}{x}\right)^{\alpha+1}}{1-x}dx+\frac{(a-1)^3}{2.3}\int_0^1\frac{\left(l\frac{1}{x}\right)^{\alpha+2}}{1-x}dx-\cdots\right\}. \end{aligned}\]
Consider the expression \(\int_0^1\frac{\left(l\frac{1}{x}\right)^k}{1-x}dx\). Expanding \(\frac{1}{1-x}\) gives
\[\int\frac{\left(l\frac{1}{x}\right)^k}{1-x}dx=\int\left(l\frac{1}{x}\right)^k dx+\int x\left(l\frac{1}{x}\right)^k dx+\int x^2\left(l\frac{1}{x}\right)^k dx+\cdots;\]
now \(\int_0^1 x^n\left(l\frac{1}{x}\right)^k dx=\frac{\Gamma(k+1)}{(n+1)^{k+1}}\), so \NFolio{II}{4}\[\int_0^1\frac{\left(l\frac{1}{x}\right)^k}{1-x}dx=\Gamma(k+1)\left(1+\frac{1}{2^{k+1}}+\frac{1}{3^{k+1}}+\frac{1}{4^{k+1}}+\cdots\right)\]
and finally
\[\begin{aligned} L(a,\alpha)=&\frac{(a-1).\Gamma(\alpha+1)}{\Gamma(\alpha)}\left(1+\frac{1}{2^{\alpha+1}}+\frac{1}{3^{\alpha+1}}+\frac{1}{4^{\alpha+1}}+\cdots\right)\\ -&\frac{(a-1)^2.\Gamma(\alpha+2)}{2.\Gamma(\alpha)}\left(1+\frac{1}{2^{\alpha+2}}+\frac{1}{3^{\alpha+2}}+\frac{1}{4^{\alpha+2}}+\cdots\right)\\ +&\frac{(a-1)^3.\Gamma(\alpha+3)}{2.3.\Gamma(\alpha)}\left(1+\frac{1}{2^{\alpha+3}}+\frac{1}{3^{\alpha+3}}+\frac{1}{4^{\alpha+3}}+\cdots\right)\\ \Dots.\end{aligned}\]
Now we have \(\Gamma(\alpha+1)=\alpha\Gamma(\alpha)\), \(\Gamma(\alpha+2)=\alpha(\alpha+1)\Gamma(\alpha)\), and in general \(\Gamma(\alpha+k)=\alpha(\alpha+1)(\alpha+2)\ldots(\alpha+k-1)\Gamma(\alpha)\). Substituting these values gives
\[\begin{aligned} L(a,\alpha)=&\frac{a-1}{1}\alpha\left(1+\frac{1}{2^{\alpha+1}}+\frac{1}{3^{\alpha+1}}+\frac{1}{4^{\alpha+1}}+\cdots\right)\\ -&\frac{(a-1)^2}{1.2}\alpha(\alpha+1)\left(1+\frac{1}{2^{\alpha+2}}+\frac{1}{3^{\alpha+2}}+\frac{1}{4^{\alpha+2}}+\cdots\right)\\ +&\frac{(a-1)^3}{1.2.3}\alpha(\alpha+1)(\alpha+2)\left(1+\frac{1}{2^{\alpha+3}}+\frac{1}{3^{\alpha+3}}+\frac{1}{4^{\alpha+3}}+\cdots\right)\\ \Dots.\end{aligned}\]

If we set \(a\) equal to infinity, we have
\[L(\infty,\alpha)=1+\frac{1}{2^\alpha}+\frac{1}{3^\alpha}+\frac{1}{4^\alpha}+\cdots\]
so, denoting \(L(\infty,\alpha)\) by \(L'(\alpha)\), we have
\[\begin{aligned} &L(a,\alpha)=\\ &\alpha.(a-1)L'(\alpha+1)-\frac{\alpha(\alpha+1)}{2}(a-1)^2L'(\alpha+2)+\frac{\alpha(\alpha+1)(\alpha+2)}{2.3}(a-1)^3L'(\alpha+3)-\cdots.\end{aligned}\]

If in formula (1) we put \(\frac{m}{a}\) in place of \(a\), we have
\[L\left(\frac{m}{a},\alpha\right)=\frac{1}{\Gamma(\alpha)}\int_0^1\frac{\left(x^{\frac{m}{a}-1}-1\right)\left(l\frac{1}{x}\right)^{\alpha-1}}{x-1}dx.\]
Setting \(x^{\frac{1}{a}}=y\), we find that \(x\) becomes \(=y^a\), \(dx=ay^{a-1}dy\), \(\left(l\frac{1}{x}\right)^{\alpha-1}=a^{\alpha-1}\left(l\frac{1}{y}\right)^{\alpha-1}\), and hence
\[L\left(\frac{m}{a},\alpha\right)=\frac{a^\alpha}{\Gamma(\alpha)}\int_0^1\frac{(y^{m-a}-1)\left(l\frac{1}{y}\right)^{\alpha-1}y^{a-1}}{y^a-1}dy=\frac{a^\alpha}{\Gamma(\alpha)}\int_0^1\frac{y^{m-1}-y^{a-1}}{y^a-1}\left(l\frac{1}{y}\right)^{\alpha-1}dy.\]
\NFolio{II}{5}From this we find
\[L\left(\frac{m}{a},\alpha\right)=-\frac{1}{\Gamma(\alpha)}\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{y-1}dy+\frac{a^\alpha}{\Gamma(\alpha)}\int_0^1\frac{y^{m-1}\left(l\frac{1}{y}\right)^{\alpha-1}}{y^a-1}dy.\]

If now \(m-1<a\), as we may suppose, the fraction \(\frac{y^{m-1}}{y^a-1}\) can be resolved into partial fractions of the form \(\frac{A}{1-cy}\). So we have
\[L\left(\frac{m}{a},\alpha\right)=\left\{A\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1-cy}dy+A'\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1-c'y}dy+\cdots\right\}\frac{a^\alpha}{\Gamma(\alpha)}.\]

If we expand \(\frac{1}{1-cy}\) in a series, we see that
\[\int\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1-cy}dy=\int\left(l\frac{1}{y}\right)^{\alpha-1}dy+c\int y\left(l\frac{1}{y}\right)^{\alpha-1}dy+c^2\int y^2\left(l\frac{1}{y}\right)^{\alpha-1}dy+\cdots.\]
Now \(\int_0^1\left(l\frac{1}{y}\right)^{\alpha-1}y^k dy=\frac{\Gamma(\alpha)}{(k+1)^\alpha}\), so
\[\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1-cy}dy=\Gamma(\alpha)\left(1+\frac{c}{2^\alpha}+\frac{c^2}{3^\alpha}+\frac{c^3}{4^\alpha}+\cdots\right);\]
so, denoting \(1+\frac{c}{2^\alpha}+\frac{c^2}{3^\alpha}+\frac{c^3}{4^\alpha}+\cdots\) by \(L'(\alpha,c)\), we have
\[\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1-cy}.dy=\Gamma(\alpha).L'(\alpha,c).\]
Thus we finally find:
\[L\left(\frac{m}{a},\alpha\right)=a^\alpha[A.L'(\alpha,c)+A'.L'(\alpha,c')+A''.L'(\alpha,c'')+\text{etc.}].\]

The function \(L\left(\frac{m}{a},\alpha\right)\) can therefore be expressed in finite form, when \(m\) and \(a\) are integers, by means of the functions \(\Gamma(\alpha)\) and \(L'(\alpha,c)\). Let, for example, \(m=1\), \(a=2\). We have
\[L(\frac{1}{2},\alpha)=\frac{2^\alpha}{\Gamma(\alpha)}\int_0^1\frac{1-y}{y^2-1}\left(l\frac{1}{y}\right)^{\alpha-1}dy=-\frac{2^\alpha}{\Gamma(\alpha)}\int_0^1\frac{\left(l\frac{1}{y}\right)^{\alpha-1}}{1+y}dy.\]
Consequently we have \(A=-1\) and \(c=-1\), so
\[L(\frac{1}{2},\alpha)=-2^\alpha.L'(\alpha,-1)=-2^\alpha\left(1-\frac{1}{2^\alpha}+\frac{1}{3^\alpha}-\frac{1}{4^\alpha}+\cdots\right).\]

\NFolio{II}{6}When \(\alpha\) is an integer, we know that the sum of this series can be expressed by the number \(\pi\) or by the logarithm of 2. Let \(\alpha=1\). We have \(1-\frac{1}{2}+\frac{1}{3}-\frac{1}{4}+\cdots=\log 2\), so \(L(\frac{1}{2},1)=L(\frac{1}{2})=-2\log 2\).

Setting \(\alpha=2\), we have \(1-\frac{1}{2^2}+\frac{1}{3^2}-\frac{1}{4^2}+\cdots=\frac{\pi^2}{12}\), so
\[L(\frac{1}{2},2)=-\frac{\pi^2}{3}.\]

In general, we can express \(L(\frac{1}{2},2n)\) by \(-M\pi^{2n}\), where \(M\) is a rational number.

\PaperStart{II-2}{2}{II, II. On a definite integral}{1}
\NFolio{II}{7}\PaperNo{II.}
\PaperTitle{On the definite integral $\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx$}
\ShortRule
In Mr. Legendre’s Exercices de calcul intégral we find the following expression:
\[\int_0^1 x^{a-1}(1-x)^{c-1}dx=\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}\tag{1}\]
so
\[\log\int_0^1 x^{a-1}(1-x)^{c-1}dx=\log\Gamma a+\log\Gamma c-\log\Gamma(a+c).\]

Differentiating with respect to \(a\) and \(c\), and noting that
\[\frac{dl\Gamma(a)}{da}=La-C\]
we have
\[\begin{gathered} \frac{\int_0^1 x^{a-1}(1-x)^{c-1}lx.dx}{\int_0^1 x^{a-1}(1-x)^{c-1}dx}=La-L(a+c),\\ \frac{\int_0^1 x^{a-1}(1-x)^{c-1}l(1-x).dx}{\int_0^1 x^{a-1}(1-x)^{c-1}dx}=Lc-L(a+c). \end{gathered}\]
These two equations, combined with equation (1), give
\[\int_0^1 x^{a-1}(1-x)^{c-1}lx.dx=[La-L(a+c)]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}\]
\NFolio{II}{8}\[\int_0^1 x^{a-1}(1-x)^{c-1}l(1-x)dx=[Lc-L(a+c)]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}.\]
The last equation can also be deduced from the preceding one by interchanging \(a\) and \(c\) and putting \(1-x\) in place of \(x\).

When \(c=1\), since \(L(1+a)=\frac{1}{a}+L(a)\) and \(\Gamma(a+1)=a\Gamma(a)\), we have
\[\int_0^1 x^{a-1}lx.dx=-\frac{1}{a^2},\]
a known result, and
\[\int_0^1 x^{a-1}l(1-x)dx=-\frac{L(1+a)}{a}\]
so
\[L(1+a)=-a\int_0^1 x^{a-1}l(1-x)dx.\]

Expanding \((1-x)^{c-1}\) in a series, we find
\[\begin{aligned} \int_0^1 x^{a-1}(1-x)^{c-1}l\left(\frac{1}{x}\right)dx=\int_0^1 x^{a-1}l\left(\frac{1}{x}\right)dx-(c-1)\int_0^1 x^a l\left(\frac{1}{x}\right)dx&\\ +\frac{(c-1)(c-2)}{2}\int_0^1 x^{a+1}l\left(\frac{1}{x}\right)dx-\cdots;&;\end{aligned}\]
now \(\int_0^1 x^k l\left(\frac{1}{x}\right)dx=\frac{1}{(k+1)^2}\), so
\[\begin{gathered} \int_0^1 x^{a-1}(1-x)^{c-1}l\left(\frac{1}{x}\right)dx\\ =\frac{1}{a^2}-(c-1)\frac{1}{(a+1)^2}+\frac{(c-1)(c-2)}{2}\cdot\frac{1}{(a+2)^2}-\frac{(c-1)(c-2)(c-3)}{2.3}\cdot\frac{1}{(a+3)^2}+\cdots; \end{gathered}\]
but \(\int_0^1 x^{a-1}(1-x)^{c-1}l\left(\frac{1}{x}\right)dx=[L(a+c)-La]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}\), so
\[\begin{aligned} &[L(a+c)-La]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}\\ &=\frac{1}{a^2}-(c-1)\frac{1}{(a+1)^2}+\frac{(c-1)(c-2)}{2}\cdot\frac{1}{(a+2)^2}-\frac{(c-1)(c-2)(c-3)}{2.3}\cdot\frac{1}{(a+3)^2}+\cdots.\end{aligned}\tag{2}\]

Let, for example, \(c=1-a\). We have
\[\begin{gathered} L(a+c)-La=-La,\quad \Gamma(a+c)=1,\\ \Gamma a.\Gamma c=\Gamma a.\Gamma(1-a)=\frac{\pi}{\sin a\pi}; \end{gathered}\]
so \NFolio{II}{9}\[-La\cdot\frac{\pi}{\sin a\pi}=\frac{1}{a^2}+\frac{a}{(a+1)^2}+\frac{a(a+1)}{2(a+2)^2}+\frac{a(a+1)(a+2)}{2.3.(a+3)^2}+\cdots.\]
Let \(a=\frac{1}{2}\). We have \(-La=2\log 2\), \(\sin\frac{\pi}{2}=1\), so
\[2\pi\log 2=2^2+\frac{2}{3^2}+\frac{3}{2.5^2}+\frac{3.5}{2^2.3.7^2}+\frac{3.5.7}{2^3.3.4.9^2}+\cdots.\]
Let \(a=1-x\), \(c=2x-1\). Noting that \(L(1-x)-Lx=\pi\cot\pi x\), we have
\[\begin{aligned} &-\pi.\cot\pi x\cdot\frac{\Gamma(1-x).\Gamma(2x-1)}{\Gamma x}\\ &=\frac{1}{(1-x)^2}-\frac{2x-2}{(2-x)^2}+\frac{(2x-2)(2x-3)}{2(3-x)^2}-\frac{(2x-2)(2x-3)(2x-4)}{2.3.(4-x)^2}+\cdots.\end{aligned}\]

Interchanging \(a\) and \(c\) in equation (2) gives
\[[L(a+c)-Lc]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}=\frac{1}{c^2}-(a-1)\frac{1}{(c+1)^2}+\frac{(a-1)(a-2)}{2(c+2)^2}-\cdots.\]
Dividing equation (2) by this one side by side, we have
\[\frac{L(a+c)-L(a)}{L(a+c)-L(c)}=\frac{\frac{1}{a^2}-\frac{c-1}{(a+1)^2}+\frac{(c-1)(c-2)}{2(a+2)^2}-\cdots}{\frac{1}{c^2}-\frac{a-1}{(c+1)^2}+\frac{(a-1)(a-2)}{2(c+2)^2}-\cdots}.\]

From this equation, setting \(c=1\), we find
\[L(1+a)=a-\frac{a(a-1)}{2^2}+\frac{a(a-1)(a-2)}{2.3^2}-\cdots\]
so, writing \(-a\) for \(a\),
\[L(1-a)=-\left(a+\frac{a(a+1)}{2^2}+\frac{a(a+1)(a+2)}{2.3^2}+\cdots\right)\]
and, putting \(a-1\) in place of \(a\),
\[La=(a-1)-\frac{(a-1)(a-2)}{2^2}+\frac{(a-1)(a-2)(a-3)}{2.3^2}-\cdots;\]
from this we find
\[\begin{aligned} &L(1-a)-La=\pi.\cot\pi a\\ &=-\left(2a-1+\frac{a(a+1)-(a-1)(a-2)}{2^2}+\frac{a(a+1)(a+2)+(a-1)(a-2)(a-3)}{2.3^2}+\cdots\right). \end{aligned}\]

If in equation (2) we set \(a=1\), we have
\[[L(c+1)-L(1)]\frac{\Gamma(1)\quad\Gamma c}{\Gamma(c+1)}=\frac{L(1+c)}{c}=1-\frac{(c-1)}{2^2}+\frac{(c-1)(c-2)}{2.3^2}-\cdots\]
\NFolio{II}{10}as before. Setting \(c=0\) gives
\[\frac{L(1)}{0}=\frac{0}{0}=1+\frac{1}{2^2}+\frac{1}{3^2}+\frac{1}{4^2}+\cdots=\frac{\pi^2}{6}.\]

We have seen that
\[\int_0^1 x^{a-1}(1-x)^{c-1}l\left(\frac{1}{x}\right)dx=[L(a+c)-La]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}.\]
Differentiating this equation logarithmically gives
\[\frac{\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^2dx}{\int_0^1 x^{a-1}(1-x)^{c-1}l\left(\frac{1}{x}\right)dx}=-\frac{\frac{dL(a+c)}{da}-\frac{dL(a)}{da}}{L(a+c)-La}+L(a+c)-L(a).\]
Now we have \(\frac{dLa}{da}=-\sum\frac{1}{a^2}\); let \(\sum\frac{1}{a^2}=L'(a)\). We have
\[\begin{aligned} &\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^2.dx\\ &=[(L'(a+c)-L'a)+(L(a+c)-La)^2]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}. \end{aligned}\]

If we denote \(\sum\frac{1}{a^3}\) by \(L''a\), \(\sum\frac{1}{a^4}\) by \(L'''a\), etc., repeated differentiation gives
\[\begin{gathered} \int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^3dx=[2(L''(a+c)-L''a)+\\ 3(L'(a+c)-L'a)(L(a+c)-La)+(L(a+c)-La)^3]\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}.\\ \int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^4dx=\text{etc.}\end{gathered}\]

Differentiating equation (2) with respect to \(a\), we have
\[\begin{aligned} &\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^2dx\\ &=2\left(\frac{1}{a^3}-\frac{c-1}{1}\cdot\frac{1}{(a+1)^3}+\frac{(c-1)(c-2)}{1.2}\cdot\frac{1}{(a+2)^3}-\frac{(c-1)(c-2)(c-3)}{1.2.3}\cdot\frac{1}{(a+3)^3}+\cdots\right),\\ &\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^3dx\\ &=2.3\left(\frac{1}{a^4}-\frac{c-1}{1}\cdot\frac{1}{(a+1)^4}+\frac{(c-1)(c-2)}{1.2}\cdot\frac{1}{(a+2)^4}-\frac{(c-1)(c-2)(c-3)}{1.2.3}\cdot\frac{1}{(a+3)^4}+\cdots\right) \end{aligned}\]
and in general \NFolio{II}{11}\[\begin{aligned} &\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx\\ &=\Gamma\alpha\left(\frac{1}{a^\alpha}-\frac{c-1}{1}\cdot\frac{1}{(a+1)^\alpha}+\frac{(c-1)(c-2)}{1.2}\cdot\frac{1}{(a+2)^\alpha}-\frac{(c-1)(c-2)(c-3)}{1.2.3}\cdot\frac{1}{(a+3)^\alpha}+\cdots\right). \end{aligned}\]
Now the function \(\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx\) is expressible by the functions \(\Gamma\), \(L\), \(L'\), \(L''\), \(\ldots L^{(\alpha-1)}\), so the sum of the infinite series
\[\frac{1}{a^\alpha}-\frac{c-1}{1}\cdot\frac{1}{(a+1)^\alpha}+\frac{(c-1)(c-2)}{1.2}\cdot\frac{1}{(a+2)^\alpha}-\cdots\]
is expressible by these same functions.

There are still other integrals that can be expressed by the same functions. Indeed, let
\[\int_0^1 x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx=\varphi(a,c).\]
Differentiating successively with respect to \(c\), we find
\[\begin{aligned} \int_0^1 x^{a-1}(1-x)^{c-1}l(1-x)\left(l\frac{1}{x}\right)^{\alpha-1}dx&=\varphi'c,\\ \int_0^1 x^{a-1}(1-x)^{c-1}[l(1-x)]^2\left(l\frac{1}{x}\right)^{\alpha-1}dx&=\varphi''c,\\ \int_0^1 x^{a-1}(1-x)^{c-1}[l(1-x)]^3\left(l\frac{1}{x}\right)^{\alpha-1}dx&=\varphi'''c \end{aligned}\]
and in general
\[\int_0^1 x^{a-1}(1-x)^{c-1}[l(1-x)]^{\beta-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx=\varphi^{(\beta-1)}c.\]
Now we have \(\varphi(a,c)=(-1)^{\alpha-1}\frac{d^{\alpha-1}\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}}{da^{\alpha-1}}\), so substituting this value gives the following general expression:
\[\int_0^1 x^{a-1}(1-x)^{c-1}[l(1-x)]^n(lx)^m dx=\frac{d^{m+n}\frac{\Gamma a.\Gamma c}{\Gamma(a+c)}}{da^m.dc^n}\]
and this function, as we have just seen, is expressible by the functions \(\Gamma\), \(L\), \(L'\), \(L''\), \(\ldots L^{(n-1)}\ldots L^{(m-1)}\).

\ShortRule
\NFolio{II}{12}We know that
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}dx=\Gamma\alpha.\tag{A}\]
Differentiating with respect to \(\alpha\), we have
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}ll\left(\frac{1}{x}\right)dx=\frac{d\Gamma\alpha}{d\alpha}=\frac{\frac{d\Gamma\alpha}{\Gamma\alpha}\Gamma\alpha}{d\alpha}=\Gamma\alpha.\frac{dl\Gamma\alpha}{d\alpha};\]
now \(\frac{dl\Gamma\alpha}{d\alpha}=L\alpha-C\), so
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}ll\left(\frac{1}{x}\right)dx=\Gamma\alpha.(L\alpha-C);\]
differentiating again gives
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}\left(ll\frac{1}{x}\right)^2dx=\Gamma\alpha[(L\alpha-C)^2-L'\alpha].\]

A general expression for the function
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}\left(ll\frac{1}{x}\right)^n dx\]
is easy to find as follows. Differentiating equation (A) \(n\) times in succession, we have:
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}\left(ll\frac{1}{x}\right)^n dx=\frac{d^n\Gamma\alpha}{d\alpha^n}.\]
Now \(\frac{dl\Gamma\alpha}{d\alpha}=L\alpha-C\), so
\[l\Gamma\alpha=\int(L\alpha-C)d\alpha\quad\text{and}\quad\Gamma\alpha=e^{\int[L\alpha-C]d\alpha}\]
and therefore
\[\int_0^1\left(l\frac{1}{x}\right)^{\alpha-1}\left(ll\frac{1}{x}\right)^n dx=\frac{d^n e^{\int(L\alpha-C)d\alpha}}{d\alpha^n},\]
a function expressible by the functions \(\Gamma\), \(L\), \(L'\), \(L''\ldots L^{(n-1)}\).

If we put \(e^y\) in place of \(x\), we have \(l\frac{1}{x}=-y\), \(ll\frac{1}{x}=l(-y)\), \(dx=e^y dy\); so
\[\int_{-\infty}^0(-y)^{\alpha-1}[l(-y)]^n e^y dy=\frac{d^n e^{\int(L\alpha-C)d\alpha}}{d\alpha^n}\]
or, changing \(y\) to \(-y\),
\[\int_\infty^0 y^{\alpha-1}(ly)^n e^{-y}dy=-\frac{d^n e^{\int(L\alpha-C)d\alpha}}{d\alpha^n}.\]
\NFolio{II}{13}Setting \(y=z^{\frac{1}{\alpha}}\), we have \(y^{\alpha-1}dy=\frac{1}{\alpha}d(y)^\alpha=\frac{1}{\alpha}dz\), \(ly=\frac{1}{\alpha}lz\), \(e^{-y}=e^{-\left(z^{\frac{1}{\alpha}}\right)}\), and hence
\[\int_0^\infty(lz)^n e^{-\left(z^{\frac{1}{\alpha}}\right)}dz=\alpha^{n+1}\frac{d^n e^{\int(L\alpha-C)d\alpha}}{d\alpha^n}.\]

Putting \(\alpha\) in place of \(\frac{1}{\alpha}\), we have, on setting \(n=0\),
\[\int_0^\infty e^{-x^\alpha}.dx=\frac{1}{\alpha}\Gamma\left(\frac{1}{\alpha}\right);\]
on setting \(n=1\),
\[\int_0^\infty l\left(\frac{1}{x}\right)e^{-x^\alpha}dx=-\frac{1}{\alpha^2}\Gamma\left(\frac{1}{\alpha}\right)\left[L\left(\frac{1}{\alpha}\right)-C\right].\]
If, for example, \(\alpha=2\), we have
\[\int_0^\infty e^{-x^2}dx=\frac{1}{2}\Gamma(\frac{1}{2})=\frac{1}{2}\sqrt{\pi}\quad\text{and}\quad\int_0^\infty l\left(\frac{1}{x}\right)e^{-x^2}dx=\frac{1}{4}\sqrt{\pi}(C+2\log 2)\]
on noting that \(L(\frac{1}{2})=-2\log 2\). We must remember that the constant \(C\) is equal to \(0,57721566\ldots\)

If in equation (A) we set \(x=y^n\), we find
\[\begin{aligned} \int_0^1 y^{n-1}\left(l\frac{1}{y}\right)^{\alpha-1}dy&=\frac{\Gamma\alpha}{n^\alpha},\quad\text{when \(n\) is positive,}\\ \int_\infty^1 y^{n-1}\left(l\frac{1}{y}\right)^{\alpha-1}dy&=\frac{\Gamma\alpha}{n^\alpha},\quad\text{when \(n\) is negative.}\end{aligned}\]
Differentiating this equation with respect to \(\alpha\), we have, when \(n\) is positive,
\[\int_0^1 y^{n-1}\left(l\frac{1}{y}\right)^{\alpha-1}ll\left(\frac{1}{y}\right)dy=\frac{\Gamma\alpha}{n^\alpha}(L\alpha-C-\log n).\]
Let \(y=e^{-x}\). We find
\[\int_0^\infty e^{-nx}x^{\alpha-1}lx.dx=\frac{\Gamma\alpha}{n^\alpha}(L\alpha-C-\log n),\]
a result that can also be deduced easily from the equation
\[\int_0^\infty e^{-x^\alpha}l\left(\frac{1}{x}\right)dx=-\frac{1}{\alpha^2}\Gamma\left(\frac{1}{\alpha}\right)\left[L\left(\frac{1}{\alpha}\right)-C\right].\]

\PaperStart{II-3}{2}{II, III. Summation of a series}{1}
\NFolio{II}{14}\PaperNo{III.}
\PaperTitle{Summation of the series $y=\varphi(0)+\varphi(1)x+\varphi(2)x^2+\varphi(3)x^3+\cdots+\varphi(n)x^n$, where $n$ is a positive integer, finite or infinite, and $\varphi(n)$ is a rational algebraic function of $n$}
\ShortRule
Since the function \(\varphi(n)\) is algebraic and rational, it can be resolved into terms of the form \(An^\alpha\) and \(\frac{B}{(a+n)^\beta}\); \(y\) can therefore be resolved into several series of the form
\[\begin{aligned} p&=A.0^\alpha+Ax+A.2^\alpha x^2+A.3^\alpha x^3+\cdots+An^\alpha x^n\quad\text{and}\\ q&=\frac{B}{a^\beta}+\frac{Bx}{(a+1)^\beta}+\frac{Bx^2}{(a+2)^\beta}+\frac{Bx^3}{(a+3)^\beta}+\cdots+\frac{Bx^n}{(a+n)^\beta}. \end{aligned}\]
Thus summing the given series reduces to summing these two series.

First consider the quantity \(p\). Since \(A.0^\alpha\) is a constant quantity and \(A\) is a factor in every term of the series, we set
\[\frac{p-A.0^\alpha}{A}=f(\alpha,x).\]
We therefore have
\[f(\alpha,x)=x+2^\alpha x^2+3^\alpha x^3+4^\alpha x^4+\cdots+n^\alpha x^n;\]
dividing by \(x\) gives
\[\frac{f(\alpha,x)}{x}=1+2^\alpha x+3^\alpha x^2+\ldots+n^\alpha x^{n-1};\]
\NFolio{II}{15}multiplying by \(dx\) and integrating gives
\[\int\frac{f(\alpha,x)}{x}dx=x+2^{\alpha-1}x^2+3^{\alpha-1}x^3+\cdots+n^{\alpha-1}x^n;\]
comparing this series with the preceding one, we see that
\[\int\frac{f(\alpha,x)}{x}dx=f(\alpha-1,x).\]
Differentiating and multiplying by \(x\) gives
\[f(\alpha,x)=\frac{x.df(\alpha-1,x)}{dx}\]
or, writing \(f\alpha\) in place of \(f(\alpha,x)\),
\[f\alpha=\frac{x.df(\alpha-1)}{dx}.\]
Once we know the value of \(f(\alpha-1)\), we can deduce that of \(f(\alpha)\).

Putting \(\alpha-1\) in place of \(\alpha\), we have
\[f(\alpha-1)=\frac{x.df(\alpha-2)}{dx};\]
substituting this value in the preceding equation gives
\[f\alpha=\frac{x.d[x.df(\alpha-2)]}{dx^2};\]
putting \(\alpha-2\), \(\alpha-3\), etc. in place of \(\alpha\) as well, we find
\[\begin{aligned} f(\alpha-2)&=\frac{x.df(\alpha-3)}{dx},\\ f(\alpha-3)&=\frac{x.df(\alpha-4)}{dx},\\ f(\alpha-4)&=\frac{x.df(\alpha-5)}{dx},\\ \Dots\\ f(2)&=\frac{x.df(1)}{dx},\\ f(1)&=\frac{x.df(0)}{dx}. \end{aligned}\]
Substituting these values gives
\[f\alpha=\frac{x.d(x.d(x\ldots d(x.df(0)\ldots)))}{dx^\alpha}.\]
Thus the function \(f\alpha\) is determined by the function \(f(0)\). Now we have
\[f(0)=x+x^2+x^3+x^4+\cdots+x^n=\frac{x(1-x^n)}{1-x}\]
so \NFolio{II}{16}\[f(\alpha)=x+2^\alpha x^2+3^\alpha x^3+\cdots+n^\alpha x^n=\frac{x.d\left(x.d\left(x\ldots d\frac{x(1-x^n)}{1-x}\cdots\right)\right)}{dx^\alpha}.\]
We thus know the function \(f(\alpha)\), and hence we also know the function \(p\). If the series goes on to infinity, we have \(f(0)=\frac{x}{1-x}\), and consequently
\[x+2^\alpha x^2+3^\alpha x^3+4^\alpha x^4+\cdots=\frac{x.d\left(x.d\left(x\ldots d\frac{x}{1-x}\cdots\right)\right)}{dx^\alpha}.\]
Setting \(\alpha=0,1,2,3\), etc. in succession gives
\[\begin{gathered} x+x^2+x^3+x^4+\cdots=\frac{x}{1-x}\\ x+2x^2+3x^3+4x^4+\cdots=\frac{x.d\frac{x}{1-x}}{dx}=\frac{x}{(1-x)^2}\\ x+2^2x^2+3^2x^3+4^2x^4+\cdots=\frac{x.d\left(x.d\frac{x}{1-x}\right)}{dx^2}=\frac{x(1+x)}{(1-x)^3}.\\ \Dots.\end{gathered}\]

Next consider the other series, namely
\[F\alpha=\frac{1}{a^\alpha}+\frac{x}{(a+1)^\alpha}+\frac{x^2}{(a+2)^\alpha}+\frac{x^3}{(a+3)^\alpha}+\cdots+\frac{x^n}{(a+n)^\alpha};\]
multiplying by \(x^a\) and differentiating gives
\[\frac{d(F\alpha.x^a)}{dx}=\frac{x^{a-1}}{a^{\alpha-1}}+\frac{x^a}{(a+1)^{\alpha-1}}+\frac{x^{a+1}}{(a+2)^{\alpha-1}}+\cdots+\frac{x^{n+a-1}}{(a+n)^{\alpha-1}}\]
or
\[\frac{d(F\alpha.x^a)}{dx}=x^{a-1}\left(\frac{1}{a^{\alpha-1}}+\frac{x}{(a+1)^{\alpha-1}}+\frac{x^2}{(a+2)^{\alpha-1}}+\cdots+\frac{x^n}{(a+n)^{\alpha-1}}\right).\]
From this we see that
\[\frac{d(F\alpha.x^a)}{dx}=x^{a-1}F(\alpha-1);\]
multiplying by \(dx\) and integrating gives
\[F\alpha=\frac{\int dx.x^{a-1}F(\alpha-1)}{x^a}.\]
We can therefore determine \(F\alpha\) from \(F(\alpha-1)\).

Now putting \(\alpha-1\), \(\alpha-2\), etc. in place of \(\alpha\), we have
\[F(\alpha-1)=\frac{\int dx.x^{a-1}F(\alpha-2)}{x^a}\]
\NFolio{II}{17}\[\begin{aligned} F(\alpha-2)&=\frac{\int dx.x^{a-1}F(\alpha-3)}{x^a},\\ \Dots\\ F(2)&=\frac{\int dx.x^{a-1}F(1)}{x^a},\\ F(1)&=\frac{\int dx.x^{a-1}F(0)}{x^a}. \end{aligned}\]
We can therefore determine \(F(\alpha)\) from \(F(0)\), for substitution gives:
\[F(\alpha)=\frac{1}{x^a}\int\frac{dx}{x}\int\frac{dx}{x}\int\frac{dx}{x}\cdots\int\frac{dx}{x}\int\frac{dx}{x}\int dx.x^{a-1}F(0).\]
Now \(F(0)=1+x+x^2+\cdots+x^n=\frac{1-x^{n+1}}{1-x}\), so
\[F\alpha=\frac{1}{x^a}\int\frac{dx}{x}\int\frac{dx}{x}\cdots\int\frac{dx}{x}\int\frac{dx.(x^{a-1}-x^{n+a})}{1-x}.\]
If the series goes on to infinity, we have \(F(0)=\frac{1}{1-x}\), and hence
\[F\alpha=\frac{1}{x^a}\int\frac{dx}{x}\int\frac{dx}{x}\cdots\int\frac{dx}{x}\int dx\frac{x^{a-1}}{1-x}.\]
The constants introduced by the successive integrations must be particular values of the functions \(F(0)\), \(F(1)\), \(F(2)\ldots F(\alpha)\).

Having thus determined the functions \(f\alpha\) and \(F\alpha\), we easily deduce the sum of the given series
\[\varphi(0)+\varphi(1)x+\varphi(2)x^2+\varphi(3)x^3+\cdots+\varphi(n)x^n.\]

The method we used to find the sum of this series with the aid of the series \(1+x+x^2+\cdots+x^n\) can also be used to find the sum of the series
\[z=f(0)\varphi(0)+f(1)\varphi(1)x+f(2)\varphi(2)x^2+\cdots+f(n)\varphi(n)x^n\]
with the aid of the series
\[f(0)+f(1)x+f(2)x^2+\cdots+f(n)x^n\]
where \(fn\) denotes any function and \(\varphi n\) a rational function. For the series \(z\) can be resolved into several series of the form
\[\begin{gathered} A(f(1)x+2^\alpha f(2)x^2+3^\alpha f(3)x^3+\cdots+n^\alpha f(n)x^n),\quad\text{and}\\ A'\left(\frac{f(0)}{a^\alpha}+\frac{f(1)x}{(a+1)^\alpha}+\frac{f(2)x^2}{(a+2)^\alpha}+\cdots+\frac{f(n)x^n}{(a+n)^\alpha}\right). \end{gathered}\]

\NFolio{II}{18}If we set \(f(0)+f(1)x+f(2)x^2+\cdots+f(n)x^n=s\), we find in exactly the same way as above:
\[\begin{aligned} &f(1)x+2^\alpha f(2)x^2+3^\alpha f(3)x^3+\cdots+n^\alpha f(n)x^n=\frac{x.d(x.d(x\ldots d(x.ds)))}{dx^\alpha}\\ &\frac{f(0)}{a^\alpha}+\frac{f(1)}{(a+1)^\alpha}\cdot x+\frac{f(2)}{(a+2)^\alpha}\cdot x^2+\cdots+\frac{f(n)}{(a+n)^\alpha}\cdot x^n\\ &=\frac{1}{x^a}\int\frac{dx}{x}\int\frac{dx}{x}\cdots\int\frac{dx}{x}\int dx.x^{a-1}.s. \end{aligned}\]

Let, for example, \(s=e^x=1+x+\frac{x^2}{2}+\frac{x^3}{2.3}+\frac{x^4}{2.3.4}+\cdots\). We have
\[\begin{gathered} \frac{1}{a}+\frac{x}{a+1}+\frac{1}{2}\frac{x^2}{a+2}+\frac{1}{2.3}\frac{x^3}{a+3}+\cdots=\frac{1}{x^a}\int dx.x^{a-1}e^x\\ =\frac{e^x}{x}\left(1-\frac{(a-1)}{x}+\frac{(a-1)(a-2)}{x^2}-\frac{(a-1)(a-2)(a-3)}{x^3}+\cdots\right)+\frac{c}{x^a}. \end{gathered}\]

\PaperStart{II-4}{2}{II, IV. The equation dy+(p+qy+ry²)dx=0}{1}
\NFolio{II}{19}\PaperNo{IV.}
\PaperTitle{On the differential equation $dy+(p+qy+ry^2)dx=0$, where $p$, $q$ and $r$ are functions of $x$ alone}
\ShortRule
We can always reduce the equation \(dy+(p+qy+ry^2)dx=0\) to another of the form
\[dy+(P+Qy^2)dx=0.\]

\emph{First method.} Let \(y=z+r'\). We have
\[dz+dr'+(p+qr'+r'^2r)dx+z(q+2rr')dx+rz^2dx=0.\]
For the term multiplied by \(z\) to disappear, we must set \(q+2rr'=0\), which gives \(r'=-\frac{q}{2r}\). Substituting this value for \(r'\) gives
\[dz+\left(p-\frac{q^2}{4r}-\frac{dq}{dx}\frac{1}{2r}+\frac{dr}{dx}\frac{q}{2r^2}+rz^2\right)dx=0;\tag{1}\]
so
\[\begin{gathered} dz+(P+Qz^2)dx=0,\\ \text{where}\quad P=p-\frac{q^2}{4r}-\frac{dq}{dx}\frac{1}{2r}+\frac{dr}{dx}\frac{q}{2r^2}\quad\text{and}\quad Q=r. \end{gathered}\]

\emph{Second method.} Let \(y=zr'\) and consequently \(dy=r'dz+zdr'\). We have
\[r'dz+pdx+z(dr'+r'qdx)+z^2r'^2rdx=0.\]
To make \(z\) disappear, we set \(dr'+r'qdx=0\), which gives
\[r'=e^{-\int qdx}.\]
\NFolio{II}{20}Substituting this value for \(r'\) gives
\[dz+(pe^{\int qdx}+re^{-\int qdx}z^2)dx=0.\tag{2}\]
Thus, if we can solve equations (1) or (2), we can also solve the given equation, and conversely.

Equation (2) can be solved in the case where
\[pe^{\int qdx}=are^{-\int qdx};\]
for then we have
\[\frac{dz}{a+z^2}=-\frac{p}{a}e^{\int qdx}dx;\]
so
\[\operatorname{arc\,tang}\frac{z}{\sqrt{a}}=-\frac{1}{\sqrt{a}}\int pdxe^{\int qdx}\]
and from this
\[z=-\sqrt{a}\operatorname{tang}\left(\frac{1}{\sqrt{a}}\int pdxe^{\int qdx}\right).\]
But \(y=zr'=ze^{-\int qdx}\), so
\[y=-\sqrt{a}.e^{-\int qdx}\operatorname{tang}\left(\frac{1}{\sqrt{a}}\int e^{\int qdx}pdx\right).\]
Now \(pe^{\int qdx}=are^{-\int qdx}\), so
\[\begin{gathered} e^{2\int qdx}=\frac{ar}{p},\quad e^{\int qdx}=\sqrt{\frac{ar}{p}},\\ \int qdx=\frac{1}{2}\log\frac{ar}{p},\quad qdx=\frac{1}{2}\frac{dr}{r}-\frac{1}{2}\frac{dp}{p},\quad q=\frac{1}{2}\left(\frac{1}{r}\frac{dr}{dx}-\frac{1}{p}\frac{dp}{dx}\right). \end{gathered}\]

The equation \(dy+(p+qy+ry^2)dx=0\) thus becomes
\[dy+\left[p+\frac{1}{2}\left(\frac{dr}{rdx}-\frac{dp}{pdx}\right)y+ry^2\right]dx=0\]
and its integral is
\[y=-\sqrt{\frac{p}{r}}\operatorname{tang}\left(\int\sqrt{rp}dx\right)\]
or, putting the exponential expression for the tangent in its place,
\[y=\sqrt{-\frac{p}{r}}\cdot\frac{1-e^{2\int dx\sqrt{-pr}}}{1+e^{2\int dx\sqrt{-pr}}}.\]

Let, for example, \(p=-r=\frac{1}{x}\). We have \NFolio{II}{21}\[\begin{gathered} dy+\left(\frac{1}{x}-\frac{y^2}{x}\right)dx=0,\\ y=\frac{1-e^{2\int\frac{dx}{x}}}{1+e^{2\int\frac{dx}{x}}}=\frac{1-cx^2}{1+cx^2}. \end{gathered}\]

Supposing \(p=x^m\) and \(r=x^n\), we have \(\frac{dr}{rdx}=\frac{n}{x}\) and \(\frac{dp}{pdx}=\frac{m}{x}\),
\[\sqrt{\frac{p}{r}}=x^{\frac{m-n}{2}},\quad \int dx\sqrt{pr}=\int x^{\frac{m+n}{2}}dx=c+\frac{2}{m+n+2}x^{\frac{1}{2}(m+n+2)}\]
so
\[\begin{gathered} dy+\left(x^m+\frac{1}{2}(n-m)\frac{y}{x}+x^ny^2\right)dx=0,\\ y=-x^{\frac{m-n}{2}}\operatorname{tang}\left(c+\frac{2}{m+n+2}x^{\frac{1}{2}(m+n+2)}\right). \end{gathered}\]
Let \(n=-m-2\). We have
\[\begin{gathered} dy+\left(x^m-(m+1)\frac{y}{x}+\frac{y^2}{x^{m+2}}\right)dx=0,\\ y=-x^{m+1}\operatorname{tang}(k+\log x)=-x^{m+1}\operatorname{tang}(\log k'x) \end{gathered}\]
from which we find
\[k'x=e^{-\operatorname{arc\,tang}\left(yx^{-m-1}\right)}.\]

If in equation (2) we put \(-\frac{1}{z}\) in place of \(z\), we have
\[dz+(re^{-\int qdx}+pe^{\int qdx}z^2)dx=0\]
and since \(y=-\frac{1}{z}e^{-\int qdx}\), we have
\[dy+(p+qy+ry^2)dx=0.\]
When \(p=0\), we have \(dy+(qy+ry^2)dx=0\),
\[\begin{gathered} dz=-r.e^{-\int qdx}dx,\quad z=-\int re^{-\int qdx}dx,\\ y=\frac{1}{e^{\int qdx}\int e^{-\int qdx}rdx}. \end{gathered}\]
This, then, is the integral of the equation
\[dy+(qy+ry^2)dx=0.\]

If in the given equation we set \(\frac{p}{c}=\frac{q}{2a}=r\), we find \NFolio{II}{22}\[cdy+(c+2ay+y^2)pdx=0\]
so
\[\int\frac{cdy}{c+2ay+y^2}=-\int pdx.\]
Now \(\frac{dy}{y^2+2ay+c}=\frac{1}{2\sqrt{a^2-c}}\left(\frac{dy}{y+a-\sqrt{a^2-c}}-\frac{dy}{y+a+\sqrt{a^2-c}}\right)\), so
\[-\int pdx=\frac{c}{2\sqrt{a^2-c}}\left[\log\left(y+a-\sqrt{a^2-c}\right)-\log\left(y+a+\sqrt{a^2-c}\right)\right]\]
or
\[-\int pdx=\log\left(\frac{y+a-\sqrt{a^2-c}}{y+a+\sqrt{a^2-c}}\right)^{\frac{c}{2\sqrt{a^2-c}}}\]
and from this
\[\begin{gathered} \frac{y+a-\sqrt{a^2-c}}{y+a+\sqrt{a^2-c}}=e^{-\frac{2}{c}\sqrt{a^2-c}\int pdx},\\ y=-a+\sqrt{a^2-c}\frac{1+e^{-\frac{2}{c}\sqrt{a^2-c}\int pdx}}{1-e^{-\frac{2}{c}\sqrt{a^2-c}\int pdx}}. \end{gathered}\]
In this case equation (2) becomes
\[cdz+\left(ce^{\frac{2a}{c}\int pdx}+e^{-\frac{2a}{c}\int pdx}z^2\right)pdx=0;\]
but we have
\[z=\frac{y}{r'}=ye^{\int qdx}=ye^{\frac{2a}{c}\int pdx}\]
so we have
\[z=e^{\frac{2a}{c}\int pdx}\left\{-a+\sqrt{a^2-c}\frac{1+e^{-\frac{2}{c}\sqrt{a^2-c}\int pdx}}{1-e^{-\frac{2}{c}\sqrt{a^2-c}\int pdx}}\right\}.\]

If we set \(p=1\), which does not lessen the generality, we have \(\int pdx=x+k\), and so
\[\begin{gathered} cdz+\left(ce^{\frac{2a}{c}(x+k)}+e^{-\frac{2a}{c}(x+k)}z^2\right)dx=0;\\ z=e^{\frac{2a}{c}(x+k)}\left\{-a+\sqrt{a^2-c}\frac{1+e^{-\frac{2}{c}(x+k)\sqrt{a^2-c}}}{1-e^{-\frac{2}{c}(x+k)\sqrt{a^2-c}}}\right\}. \end{gathered}\]

Once we know a value of \(y\) that satisfies the equation
\[dy+(p+qy+ry^2)dx=0\]
\NFolio{II}{23}we can easily find the complete integral. Let \(y'\) be this particular value. We set \(y=y'+z\), and have
\[dz+dy'+(p+qy'+ry'^2)dx+[z(q+2ry')+rz^2]dx=0.\]
Now by hypothesis we have \(dy'+(p+qy'+ry'^2)dx=0\); so
\[dz+[(q+2ry')z+rz^2]dx=0\]
from which we find by integration
\[z=\frac{1}{e^{\int(q+2ry')dx}\int e^{-\int(q+2ry')dx}rdx}.\]
But \(y=z+y'\), so
\[y=y'+\frac{e^{-\int(q+2ry')dx}}{\int e^{-\int(q+2ry')dx}rdx}.\]
Take, for example,
\[dy+\left(\frac{1}{x^2}+\frac{ay}{x}+cy^2\right)dx=0.\]
Setting \(y=\frac{b}{x}\), we find
\[-b+1+ab+cb^2=0\]
and from this
\[b=-\frac{a-1}{2c}\pm\sqrt{\left(\frac{a-1}{2c}\right)^2-\frac{1}{c}};\]
so \(y'=\left\{\frac{1-a}{2c}\pm\sqrt{\left(\frac{1-a}{2c}\right)^2-\frac{1}{c}}\right\}\frac{1}{x}\) is a particular integral, and since we have \(q=\frac{a}{x}\), \(r=c\), the complete integral of the given equation is
\[y=\left\{\frac{1-a}{2c}\pm\sqrt{\left(\frac{1-a}{2c}\right)^2-\frac{1}{c}}\right\}\frac{1}{x}+\frac{e^{-\left\{1\pm\sqrt{(1-a)^2-4c}\right\}\int\frac{dx}{x}}}{c\int dxe^{-\left\{1\pm\sqrt{(1-a)^2-4c}\right\}\int\frac{dx}{x}}}\]
and, carrying out the integrations,
\[y=\left\{\frac{1-a}{2c}\pm\sqrt{\left(\frac{1-a}{2c}\right)^2-\frac{1}{c}}\right\}\frac{1}{x}+\frac{kx^{-\left\{1\pm\sqrt{(1-a)^2-4c}\right\}}}{C\mp\frac{ck}{\sqrt{(1-a)^2-4c}}x^{\mp\sqrt{(1-a)^2-4c}}}\]
where \(k\) and \(C\) are the arbitrary constants introduced by the integrations.

Although, as we have just seen, several cases can be solved by suitable substitutions, it still seems more convenient, when integrating differential equations, to look for the factor by which the equation \NFolio{II}{24}must be multiplied to make it integrable. Let \(z\) be this factor, so that the equation
\[zdy+z(p+qy^2)dx=0\]
is an exact differential. We must have, as we know,
\[\frac{dz}{dx}=\frac{d[z(p+qy^2)]}{dy}\]
and carrying out the differentiation gives
\[\frac{dz}{dx}=(p+qy^2)\frac{dz}{dy}+2qyz.\]
Let \(z=e^r\). We have
\[\frac{dr}{dx}=(p+qy^2)\frac{dr}{dy}+2qy.\]
Although this equation is in general no easier to solve than the given one, it can still help us discover several particular cases in which the latter can be solved.

Suppose, for example, that \(r=a\log(\alpha+\beta y)\), where \(a\) is a constant quantity, and \(\alpha\) and \(\beta\) are functions of \(x\) alone. Substituting this value of \(r\) gives
\[\frac{a\alpha'+a\beta'y}{\alpha+\beta y}-\frac{a\beta(p+qy^2)}{\alpha+\beta y}-2qy=0\]
where \(\alpha'=\frac{d\alpha}{dx}\) and \(\beta'=\frac{d\beta}{dx}\). Multiplying by \(\alpha+\beta y\) gives
\[a\alpha'-a\beta p+(a\beta'-2\alpha q)y-(a\beta q+2\beta q)y^2=0\]
from which
\[a\alpha'-a\beta p=0,\quad a\beta'-2\alpha q=0,\quad a\beta q+2\beta q=0.\]
The last equation gives \(a=-2\), and substituting this value in the other two gives
\[\alpha'-\beta p=0,\quad \beta'+\alpha q=0.\]
If we were to solve these two equations for \(\alpha\) and \(\beta\) in terms of \(p\) and \(q\), we would come to a second-order differential equation; but we find \(p=\frac{\alpha'}{\beta}\) and \(q=-\frac{\beta'}{\alpha}\); so if these two conditions hold, we have \(r=-2\log(\alpha+\beta y)\), and hence \(z=e^r=\frac{1}{(\alpha+\beta y)^2}\).

It follows that the differential equation
\[dy+\left(\frac{\alpha'}{\beta}-\frac{\beta'}{\alpha}\cdot y^2\right)dx=0\]
\NFolio{II}{25}can be integrated, and that the factor that makes it integrable is \(\frac{1}{(\alpha+\beta y)^2}\). The integral is
\[\int\frac{dy}{(\alpha+\beta y)^2}+fx=0\]
that is,
\[fx-\frac{1}{\beta(\alpha+\beta y)}=0.\]
To find \(fx\), we must differentiate, which gives
\[\left(f'x+\frac{\alpha'\beta+\alpha\beta'+2\beta\beta'y}{\beta^2(\alpha+\beta y)^2}\right)dx+\frac{dy}{(\alpha+\beta y)^2}=0;\]
but \(dy=-\frac{(\alpha\alpha'-\beta\beta'y^2)}{\alpha\beta}dx\), so
\[f'x+\frac{\alpha'\beta+\alpha\beta'+2\beta\beta'y}{\beta^2(\alpha+\beta y)^2}-\frac{\alpha\alpha'-\beta\beta'y^2}{\alpha\beta(\alpha+\beta y)^2}=0\]
which simplifies to
\[f'x=-\frac{\beta'}{\alpha\beta^2}\quad\text{and}\quad fx=-\int\frac{\beta'}{\alpha\beta^2}dx.\]
The integral of the equation
\[dy+\left(\frac{\alpha'}{\beta}-\frac{\beta'}{\alpha}y^2\right)dx=0\]
is therefore
\[\frac{1}{\beta(\alpha+\beta y)}+\int\frac{\beta'}{\alpha\beta^2}dx=0\]
from which we find
\[y=-\frac{\alpha}{\beta}+\frac{1}{\beta^2\left(C-\int\frac{\beta'}{\alpha\beta^2}dx\right)}.\]
Suppose \(\beta'=\alpha=\frac{dp}{dx}\). We have
\[\begin{gathered} dy+\left(\frac{d^2p}{pdx^2}-y^2\right)dx=0,\\ y=-\frac{dp}{pdx}+\frac{1}{p^2\left(C-\int\frac{dx}{p^2}\right)}. \end{gathered}\]
See Memorie della società Italiana, vol. III, p. 236.

\ShortRule
\PaperStart{II-5}{2}{II, V. The equation (y+s)dy+(p+qy+ry²)dx=0}{1}
\NFolio{II}{26}\PaperNo{V.}
\PaperTitle{On the differential equation $(y+s)dy+(p+qy+ry^2)dx=0$}
\ShortRule
This equation can always be reduced to the form
\[zdz+(P+Qz)dx=0.\]
To do this I set \(y=\alpha+\beta z\); so \(dy=d\alpha+\beta dz+zd\beta\); so, substituting:
\[(\alpha+s+\beta z)(d\alpha+zd\beta+\beta dz)+(p+q\alpha+q\beta z+r\alpha^2+2r\alpha\beta z+r\beta^2z^2)dx=0\]
or
\[\begin{gathered} \left(z+\frac{\alpha+s}{\beta}\right)dz+\frac{(s+\alpha)d\alpha+(p+q\alpha+r\alpha^2)dx}{\beta^2}\\ +z\frac{(\alpha+s)d\beta+\beta[d\alpha+(q+2r\alpha)dx]}{\beta^2}+\left(rdx+\frac{d\beta}{\beta}\right)z^2=0. \end{gathered}\]
For this equation to be of the form \(zdz+(P+Qz)dx=0\), the following two equations must hold:
\[\frac{\alpha+s}{\beta}=0,\quad\text{and}\quad rdx+\frac{d\beta}{\beta}=0\]
so
\[\begin{gathered} \alpha=-s,\quad \beta=e^{-\int rdx},\\ P=(p-qs+rs^2)e^{2\int rdx},\quad Q=\left[q-2rs-\frac{ds}{dx}\right]e^{\int rdx}. \end{gathered}\]

So if in the equation \((y+s)dy+(p+qy+ry^2)dx=0\) we put \(\alpha+\beta z=-s+ze^{-\int rdx}\) in place of \(y\), we find \NFolio{II}{27}\[zdz+\left[(p-qs+rs^2)e^{2\int rdx}+\left(q-2rs-\frac{ds}{dx}\right)e^{\int rdx}z\right]dx=0.\]
Thus if this equation can be solved, so can the other. This is the case if
\[p-qs+rs^2=0\]
or if
\[q-2rs-\frac{ds}{dx}=0.\]
In the first case we have
\[dz+\left(q-2rs-\frac{ds}{dx}\right)e^{\int rdx}dx=0\]
which gives
\[z=\int\left(2rs+\frac{ds}{dx}-q\right)e^{\int rdx}dx;\]
and in the second case
\[zdz+(p-qs+rs^2)e^{2\int rdx}dx=0\]
which gives
\[z=\sqrt{2\int(qs-p-rs^2)e^{2\int rdx}dx}.\]
The differential equation
\[(y+s)dy+(qs-rs^2+qy+ry^2)dx=0\]
therefore has the integral
\[y=-s+e^{-\int rdx}\int\left(2rs+\frac{ds}{dx}-q\right)e^{\int rdx}dx;\]
and this one:
\[(y+s)dy+\left[p+\left(2rs+\frac{ds}{dx}\right)y+ry^2\right]dx=0\]
has the integral
\[y=-s+e^{-\int rdx}\sqrt{2\int\left(rs^2-p+\frac{sds}{dx}\right)e^{2\int rdx}dx}.\]

The equation
\[zdz+(P+Qz)dx=0\]
can also be put in another form. Putting \(y+\alpha\) in place of \(z\), we have
\[(y+\alpha)(dy+d\alpha)+[P+Q(y+\alpha)]dx=0\]
that is,
\[(y+\alpha)dy+\alpha d\alpha+Pdx+Q\alpha dx+y(Qdx+d\alpha)=0.\]
\NFolio{II}{28}Now setting
\[Qdx+d\alpha=0,\quad\text{or}\quad\alpha=-\int Qdx\]
we have
\[(y-\int Qdx)dy+Pdx=0\]
and setting \(-\int Qdx=R\) and consequently \(Q=-\frac{dR}{dx}\), we have
\[(y+R)dy+Pdx=0,\quad\text{which gives}\quad dy+\frac{P}{y+R}dx=0.\]
If we set \(Pdx=dv\), we have
\[dv+(y+fv)dy=0.\]

I will now look for the factor that makes the equation
\[ydy+(p+qy)dx=0\]
an exact differential. Let \(z\) be this factor. We have
\[\frac{d(zy)}{dx}=\frac{d[z(p+qy)]}{dy}\]
or
\[y\frac{dz}{dx}-(p+qy)\frac{dz}{dy}-zq=0.\]
Let \(z=e^r\). We have
\[\frac{dz}{dx}=z\frac{dr}{dx}\quad\text{and}\quad\frac{dz}{dy}=z\frac{dr}{dy}.\]
So
\[y\frac{dr}{dx}-(p+qy)\frac{dr}{dy}-q=0.\]

Suppose \(r=\alpha+\beta y\). We have
\[y\left(\frac{d\alpha}{dx}+y\frac{d\beta}{dx}\right)-(p+qy)\beta-q=0\]
that is,
\[y^2\frac{d\beta}{dx}+y\left(\frac{d\alpha}{dx}-q\beta\right)-p\beta-q=0.\]
From this we find
\[\frac{d\beta}{dx}=0,\quad \frac{d\alpha}{dx}-q\beta=0,\quad p\beta+q=0\]
and consequently
\[\beta=-c,\quad \alpha=-c\int qdx,\quad -cp+q=0.\]
The factor we are looking for is therefore
\[e^r=e^{-c\left(y+\int qdx\right)}.\]

\NFolio{II}{29}Now let \(r=\alpha+\beta y+\gamma y^2\). We have
\[y\left(\frac{d\alpha}{dx}+y\frac{d\beta}{dx}+y^2\frac{d\gamma}{dx}\right)-(p+qy)(\beta+2\gamma y)-q=0;\]
so, expanding,
\[y^3\frac{d\gamma}{dx}+y^2\left(\frac{d\beta}{dx}-2q\gamma\right)+y\left(\frac{d\alpha}{dx}-\beta q-2p\gamma\right)-q-p\beta=0.\]
We conclude that
\[\frac{d\gamma}{dx}=0,\quad \frac{d\beta}{dx}-2q\gamma=0,\quad \frac{d\alpha}{dx}-\beta q-2p\gamma=0,\quad q+p\beta=0\]
which gives
\[\begin{gathered} \gamma=c,\quad \beta=2c\int qdx,\quad q+2cp\int qdx=0,\\ \alpha=2c\int dx(q\int qdx+p)=2c\int qdx\int qdx-\int\frac{qdx}{\int qdx}. \end{gathered}\]
The equation thus becomes
\[ydy-\frac{qdx}{2c\int qdx}+qydx=0\]
and the factor is \(e^r\), where
\[r=2c\int qdx\int qdx-\int\frac{qdx}{\int qdx}+2cy\int qdx+cy^2.\]
Setting \(q=1\) and writing \(-c\) in place of \(2c\), we have \(\frac{qdx}{\int qdx}=\frac{dx}{x+a}\) and
\[ydy+\left(\frac{1}{c(x+a)}+y\right)dx=0;\]
and the factor becomes
\[\frac{1}{x+a}e^{-\frac{c}{2}(x+y+a)^2}.\]
When \(a=0\), we have
\[ydy+\left(y+\frac{1}{cx}\right)dx=0\]
and the factor is \(\frac{1}{x}e^{-\frac{c}{2}(x+y)^2}\). The integral is therefore
\[\frac{1}{x}\int ye^{-\frac{c}{2}(y+x)^2}dy+fx=0\]
or \NFolio{II}{30}\[\int ye^{-\frac{c}{2}(y+x)^2}dy+Fx=0.\]

Suppose in general that
\[r=\alpha+\alpha_1y+\alpha_2y^2+\alpha_3y^3+\cdots+\alpha_ny^n.\]
Differentiating successively with respect to \(x\) and \(y\), we have:
\[\begin{aligned} \frac{dr}{dx}&=\frac{d\alpha}{dx}+\frac{d\alpha_1}{dx}y+\frac{d\alpha_2}{dx}y^2+\frac{d\alpha_3}{dx}y^3+\cdots+\frac{d\alpha_n}{dx}y^n,\\ \frac{dr}{dy}&=\alpha_1+2\alpha_2y+3\alpha_3y^2+\cdots+n\alpha_ny^{n-1}. \end{aligned}\]
Substituting these values in the equation
\[y\frac{dr}{dx}-(p+qy)\frac{dr}{dy}-q=0\]
and simplifying gives
\[\begin{aligned} &\frac{d\alpha_n}{dx}y^{n+1}+\left(\frac{d\alpha_{n-1}}{dx}-nq\alpha_n\right)y^n+\left(\frac{d\alpha_{n-2}}{dx}-(n-1)q\alpha_{n-1}-np\alpha_n\right)y^{n-1}\\ &+\left(\frac{d\alpha_{n-3}}{dx}-(n-2)q\alpha_{n-2}-(n-1)p\alpha_{n-1}\right)y^{n-2}+\cdots\\ &\cdots+\left(\frac{d\alpha_1}{dx}-2q\alpha_2-3p\alpha_3\right)y^2+\left(\frac{d\alpha}{dx}-q\alpha_1-2p\alpha_2\right)y-q-p\alpha_1=0. \end{aligned}\]
So we have the equations
\[\begin{gathered} \frac{d\alpha_n}{dx}=0,\quad \frac{d\alpha_{n-1}}{dx}-nq\alpha_n=0,\quad \frac{d\alpha_{n-2}}{dx}-(n-1)q\alpha_{n-1}-np\alpha_n=0\quad\text{etc.},\\ \frac{d\alpha_1}{dx}-2q\alpha_2-3p\alpha_3=0,\quad \frac{d\alpha}{dx}-q\alpha_1-2p\alpha_2=0,\quad q+p\alpha_1=0. \end{gathered}\]
Here are \(n+2\) equations, but since there are only \(n+1\) unknown quantities, once we eliminate them there remains an equation of condition between \(p\) and \(q\), which must therefore hold for the factor to have the assumed form. Integrating gives
\[\begin{gathered} \alpha_n=c,\quad \alpha_{n-1}=n\int\alpha_nqdx,\quad \alpha_{n-2}=(n-1)\int\alpha_{n-1}qdx+n\int\alpha_npdx,\\ \alpha_{n-3}=(n-2)\int\alpha_{n-2}qdx+(n-1)\int\alpha_{n-1}pdx,\ldots\\ \alpha_{n-m}=(n-m+1)\int\alpha_{n-m+1}qdx+(n-m+2)\int\alpha_{n-m+2}pdx,\ldots\\ \alpha_1=2\int\alpha_2qdx+3\int\alpha_3pdx,\quad \alpha=\int\alpha_1qdx+2\int\alpha_2pdx,\quad q+p\alpha_1=0 \end{gathered}\]
or
\[\alpha_n=c,\quad \alpha_{n-1}=nc\int qdx,\quad \alpha_{n-2}=n(n-1)c\int qdx\int qdx+nc\int pdx\]
\NFolio{II}{31}\[\begin{aligned} \alpha_{n-3}=n(n-1)(n-2)c\int qdx\int qdx\int qdx+n(n-2)c\int qdx\int pdx&\\ +n(n-1)c\int pdx\int qdx\quad\text{etc.}&.\end{aligned}\]
Let, for example, \(n=3\). We have
\[\begin{gathered} \alpha_3=c,\quad \alpha_2=3c\int qdx,\quad \alpha_1=6c\int qdx\int qdx+3c\int pdx,\\ \alpha=6c\int qdx\int qdx\int qdx+3c\int qdx\int pdx+6c\int pdx\int qdx. \end{gathered}\]
The equation of condition thus becomes
\[q+6cp\int qdx\int qdx+3cp\int pdx=0.\]

Let \(r=\frac{1}{\alpha+\beta y}\). We have \(\frac{dr}{dx}=-\frac{\frac{d\alpha}{dx}+y\frac{d\beta}{dx}}{(\alpha+\beta y)^2}\), \(\frac{dr}{dy}=-\frac{\beta}{(\alpha+\beta y)^2}\); so we have
\[\frac{-y\left(\frac{d\alpha}{dx}+\frac{d\beta}{dx}y\right)}{(\alpha+\beta y)^2}+\frac{\beta(p+qy)}{(\alpha+\beta y)^2}-q=0\]
which simplifies to
\[y^2\left(\frac{d\beta}{dx}+\beta^2q\right)+y\left(\frac{d\alpha}{dx}-\beta q+2\alpha\beta q\right)+\alpha^2q-\beta p=0;\]
so
\[\frac{d\beta}{dx}+\beta^2q=0,\quad \frac{d\alpha}{dx}-\beta q+2\alpha\beta q=0,\quad \alpha^2q-\beta p=0\]
and hence
\[\beta=\frac{1}{\int qdx},\quad \alpha=\sqrt{\frac{p}{q\int qdx}},\quad \frac{d\alpha}{dx}=\frac{1}{2}\sqrt{\frac{q\int qdx}{p}}\cdot\frac{d}{dx}\frac{p}{q\int qdx};\]
and consequently
\[\frac{1}{2}\sqrt{\frac{q\int qdx}{p}}\cdot\frac{d}{dx}\frac{p}{q\int qdx}-\frac{q}{\int qdx}+2\sqrt{\frac{p}{q\int qdx}}\cdot\frac{q}{\int qdx}=0.\]
If we set \(q=-\frac{d\beta}{\beta^2dx}\), we have
\[\frac{d\alpha}{dx}+\frac{d\beta}{\beta dx}-2\alpha\frac{d\beta}{\beta dx}=0\]
from which we find in succession
\[\alpha=C\beta^2+\frac{1}{2}=\frac{C}{\left(\int qdx\right)^2}+\frac{1}{2}\]
\NFolio{II}{32}\[(C\beta^2+\frac{1}{2})^2q-\beta p=0,\quad p=\frac{(C\beta^2+\frac{1}{2})^2q}{\beta};\]
but \(\beta=\frac{1}{\int qdx}\), so
\[p=\left(\frac{C}{\left(\int qdx\right)^2}+\frac{1}{2}\right)^2q\int qdx.\]
Thus we make the equation
\[ydy+\left[\left(\frac{C}{\left(\int qdx\right)^2}+\frac{1}{2}\right)^2q\int qdx+qy\right]dx=0\]
integrable by multiplying it by the factor \(e^{\frac{1}{\alpha+\beta y}}\), where
\[\alpha+\beta y=\frac{C}{\left(\int qdx\right)^2}+\frac{1}{2}+\frac{y}{\int qdx}.\]
Setting \(q=1\) gives
\[ydy+\left[\left(\frac{C}{(x+a)^2}+\frac{1}{2}\right)^2(x+a)+y\right]dx=0\]
and the factor becomes \(e^{\frac{(x+a)^2}{C+(x+a)y+\frac{1}{2}(x+a)^2}}\). If \(a=0\) and \(C=a\), we have
\[ydy+\left(\frac{a^2}{x^3}+\frac{a}{x}+\frac{1}{4}x+y\right)dx=0\]
and the factor is \(e^{\frac{1}{\frac{a}{x^2}+\frac{y}{x}+\frac{1}{2}}}\).

Now suppose \(r=a\log(\alpha+\beta y)\). We have
\[\frac{dr}{dx}=\frac{a\frac{d\alpha}{dx}+ay\frac{d\beta}{dx}}{\alpha+\beta y},\quad \frac{dr}{dy}=\frac{a\beta}{\alpha+\beta y};\]
consequently
\[y\left\{\frac{a\frac{d\alpha}{dx}+ay\frac{d\beta}{dx}}{\alpha+\beta y}\right\}-(p+qy)\frac{a\beta}{\alpha+\beta y}-q=0\]
and, simplifying,
\[y^2a\frac{d\beta}{dx}+y\left(a\frac{d\alpha}{dx}-a\beta q-\beta q\right)-ap\beta-\alpha q=0;\]
so
\[\frac{d\beta}{dx}=0,\quad a\frac{d\alpha}{dx}-a\beta q-\beta q=0,\quad ap\beta+\alpha q=0\]
and hence
\[\beta=c,\quad \alpha=\frac{(a+1)c}{a}\int qdx,\quad acp+\frac{(a+1)c}{a}q\int qdx=0,\quad p=-\frac{a+1}{a^2}q\int qdx.\]
\NFolio{II}{33}The equation thus becomes
\[ydy-\left(\frac{a+1}{a^2}q\int qdx-qy\right)dx=0\]
and the factor is
\[e^r=\left(\frac{(a+1)c}{a}\int qdx+cy\right)^a.\]
Let \(q=1\). We have
\[ydy-\left(\frac{a+1}{a^2}(x+b)-y\right)dx=0,\quad\text{and the factor is}\quad\left(\frac{(a+1)}{a}(x+b)+y\right)^a;\]
but since the equation is homogeneous, there is no difficulty in solving it.

Next let \(r=a\log(y+\alpha)+a'\log(y+\alpha')\); so
\[\begin{gathered} \frac{dr}{dx}=\frac{a\frac{d\alpha}{dx}}{y+\alpha}+\frac{a'\frac{d\alpha'}{dx}}{y+\alpha'},\quad \frac{dr}{dy}=\frac{a}{y+\alpha}+\frac{a'}{y+\alpha'},\\ y\left\{\frac{a\frac{d\alpha}{dx}}{y+\alpha}+\frac{a'\frac{d\alpha'}{dx}}{y+\alpha'}\right\}-(p+qy)\left(\frac{a}{y+\alpha}+\frac{a'}{y+\alpha'}\right)-q=0 \end{gathered}\]
and simplifying gives
\[\begin{gathered} y^2\left(a\frac{d\alpha}{dx}+a'\frac{d\alpha'}{dx}-(a+a'+1)q\right)\\ +y\left(a\alpha'\frac{d\alpha}{dx}+a'\alpha\frac{d\alpha'}{dx}-(a+a')p-q(a\alpha'+a'\alpha+\alpha+\alpha')\right)\\ -p(a\alpha'+a'\alpha)-q\alpha\alpha'=0. \end{gathered}\]
We therefore have the following three equations:
\[\begin{gathered} a\frac{d\alpha}{dx}+a'\frac{d\alpha'}{dx}-(a+a'+1)q=0,\\ a\alpha'\frac{d\alpha}{dx}+a'\alpha\frac{d\alpha'}{dx}-(a+a')p-q(a\alpha'+a'\alpha+\alpha+\alpha')=0,\\ p(a\alpha'+a'\alpha)+q\alpha\alpha'=0. \end{gathered}\]
The first equation gives
\[a\alpha+a'\alpha'=(a+a'+1)\int qdx;\]
so
\[\alpha'=\frac{(a+a'+1)\int qdx-a\alpha}{a'}=\left(1+\frac{1+a}{a'}\right)\int qdx-\frac{a}{a'}\alpha.\]
Substituting this value in the second and third equations gives \NFolio{II}{34}\[\begin{gathered} \left[\left(a+\frac{a}{a'}(1+a)\right)\int qdx-\frac{a^2}{a'}\alpha\right]\frac{d\alpha}{dx}+\alpha\left((a'+a+1)q-a\frac{d\alpha}{dx}\right)-(a+a')p\\ -q\left[(a+1)\left(1+\frac{1+a}{a'}\right)\int qdx-(a+1)\frac{a}{a'}\alpha+(a'+1)\alpha\right]=0 \end{gathered}\]
or
\[\begin{gathered} \frac{d\alpha}{dx}\left[\left(a+\frac{a(a+1)}{a'}\right)\int qdx-\alpha\left(\frac{a^2}{a'}+a\right)\right]\\ +\alpha\left[(a'+a+1)q+q\left((a+1)\frac{a}{a'}-(a'+1)\right)\right]-(a+a')p\\ -q\left(a+1+\frac{(a+1)^2}{a'}\right)\int qdx=0 \end{gathered}\]
and
\[p\left[\left(a+\frac{a}{a'}(1+a)\right)\int qdx-\frac{a^2}{a'}\alpha+a'\alpha\right]+q\alpha\left[\left(1+\frac{1+a}{a'}\right)\int qdx-\frac{a}{a'}\alpha\right]=0.\]

Let \(a+a'=0\), or \(a'=-a\). We have
\[\frac{d\alpha}{dx}\int qdx+\alpha q-\frac{a+1}{a}q\int qdx=0\]
so
\[\frac{d\alpha}{dx}+\alpha\frac{q}{\int qdx}-\frac{a+1}{a}q=0\]
and integrating gives
\[\alpha=\frac{a+1}{a}e^{-\int\frac{qdx}{\int qdx}}\int e^{\int\frac{qdx}{\int qdx}}qdx.\]
Now \(\int\frac{qdx}{\int qdx}=\log(\int qdx)\); so
\[\alpha=\frac{(a+1)\int(\int qdx)qdx}{a\int qdx}\]
that is,
\[\alpha=\frac{(a+1)[C+\frac{1}{2}(\int qdx)^2]}{a\int qdx}=\frac{a+1}{2a}\int qdx+\frac{k}{\int qdx}\]
or
\[\alpha=\frac{1}{2}\left(1+\frac{1}{a}\right)\int qdx+\frac{k}{\int qdx};\]
so
\[\alpha'=\frac{1}{2}\left(1-\frac{1}{a}\right)\int qdx+\frac{k}{\int qdx}.\]
Now we have
\[p=-\frac{q\alpha\alpha'}{a\alpha'+a'\alpha}=\frac{q}{4\int qdx}\left[\left(\int qdx+\frac{2k}{\int qdx}\right)^2-\frac{1}{a^2}(\int qdx)^2\right].\]

\NFolio{II}{35}It follows that the equation
\[ydy+\left\{\frac{q}{4\int qdx}\left[\left(\int qdx+\frac{2k}{\int qdx}\right)^2-\frac{1}{a^2}(\int qdx)^2\right]+qy\right\}dx=0\]
becomes integrable when we multiply it by the factor
\[e^r=\left\{\frac{y+\frac{1}{2}\int qdx+\frac{k}{\int qdx}+\frac{1}{2a}\int qdx}{y+\frac{1}{2}\int qdx+\frac{k}{\int qdx}-\frac{1}{2a}\int qdx}\right\}^a.\]
Setting \(q=1\), the equation becomes
\[ydy+\left\{\frac{1}{4x}\left[\left(x+\frac{2k}{x}\right)^2-\frac{x^2}{a^2}\right]+y\right\}dx=0\]
and the factor is
\[\left\{\frac{y+\frac{x}{2}\left(1+\frac{1}{a}\right)+\frac{k}{x}}{y+\frac{x}{2}\left(1-\frac{1}{a}\right)+\frac{k}{x}}\right\}^a.\]

\PaperStart{II-6}{2}{II, VI. Determination of a function by an equation}{1}
\NFolio{II}{36}\PaperNo{VI.}
\PaperTitle{Determination of a function by means of an equation that contains only a single variable}
\ShortRule
\Head{1.}
Given the function \(fx\), find the function \(\varphi x\) from the equation
\[\varphi x+1=\varphi(fx).\]
Let \(x=\psi y\) and \(fx=\psi(y+1)\). We have
\[1+\varphi\psi y=\varphi\psi(y+1)\]
or
\[\varphi\psi(y+1)-\varphi\psi y=1\]
that is,
\[\Delta\varphi\psi y=1;\]
so integrating gives
\[\varphi\psi y=y+\chi y\]
where \(\chi y\) denotes any periodic function of \(y\), so that
\[\chi(y+1)=\chi y.\]
Now \(\psi y=x\), which gives \(y={}'\psi x\), and consequently
\[\varphi x={}'\psi x+\chi({}'\psi x). \tag{1}\]
We now have to find the function \({}'\psi x\). This is done as follows. We have \(x=\psi y\) and \(fx=\psi(y+1)\); so
\[\psi(y+1)=f\psi y. \tag{2}\]
\NFolio{II}{37}Here is an equation in finite differences, from which we find \(\psi y\), and once this function is known, we have
\[x=\psi y\quad\text{which gives}\quad y={}'\psi x.\]
From what precedes we see that the problem can always be solved, and that it even has infinitely many solutions.

Suppose, for example, that \(fx=x^n\). Equation (2) becomes
\[\psi(y+1)=(\psi y)^n.\]
Putting \(y+1\), \(y+2\), etc. in place of \(y\) here in succession, we have
\[\begin{gathered}\psi(y+2)=[\psi(y+1)]^n=(\psi y)^{n^2},\\ \psi(y+3)=[\psi(y+2)]^n=(\psi y)^{n^3}\end{gathered}\]
and in general
\[\psi(y+x)=(\psi y)^{n^x}.\]
Setting \(y=0\) and \(\psi(0)=a\), we have \(\psi x=a^{n^x}\), and hence \(\psi y=a^{n^y}\); now \(\psi y=x\); so \(a^{n^y}=x\), which gives \(n^y=\frac{\log x}{\log a}\), and
\[y=\frac{\log\log x-\log\log a}{\log n};\]
so
\[{}'\psi x=\frac{\log\log x-\log\log a}{\log n}.\]
Equation (1) thus becomes
\[\varphi x=\frac{\log\log x-\log\log a}{\log n}+\chi\left(\frac{\log\log x-\log\log a}{\log n}\right)\]
which gives the function we were looking for.

If we put \(x^n\) in place of \(x\), we have
\[\begin{aligned}\varphi(x^n)&=\frac{\log\log x^n-\log\log a}{\log n}+\chi\left(\frac{\log\log x^n-\log\log a}{\log n}\right)\\ &=\frac{\log n+\log\log x-\log\log a}{\log n}+\chi\left(\frac{\log n+\log\log x-\log\log a}{\log n}\right)\\ &=1+\frac{\log\log x-\log\log a}{\log n}+\chi\left(1+\frac{\log\log x-\log\log a}{\log n}\right)=1+\varphi x.\end{aligned}\]
The function therefore has the required property. The simplest case is where \(\chi y=0\) and \(a=e\), with \(\log e\) being \(=1\); we then have
\[\varphi x=\frac{\log\log x}{\log n},\quad\text{and}\quad\frac{\log\log x}{\log n}+1=\frac{\log\log x^n}{\log n}.\]

\NFolio{II}{38}\Head{2.}
Consider in general the equation
\[F[x,\varphi(fx),\varphi(\psi x)]=0\]
where \(F\), \(f\), and \(\psi\) are given functions, and we are looking for the function \(\varphi\).

Let \(fx=y_t\) and \(\psi x=y_{t+1}\). The equation becomes
\[F(x,\varphi y_t,\varphi y_{t+1})=0.\]
Let \(\varphi y_t=u_t\). We have \(\varphi y_{t+1}=u_{t+1}\), and consequently
\[F(x,u_t,u_{t+1})=0.\]
From the equation \(fx=y_t\) we deduce \(x={}'fy_t\); so substituting this value in the equation \(\psi x=y_{t+1}\) gives
\[y_{t+1}=\psi({}'fy_t). \tag{1}\]
From this equation we find \(y_t\), and consequently also \(x={}'fy_t\), as a function of \(t\). Substituting this value in the equation \(F(x,u_t,u_{t+1})=0\) gives
\[F({}'fy_t,u_t,u_{t+1})=0. \tag{2}\]
From this equation we find \(u_t=\theta t=\varphi(y_t)\). Setting \(y_t=z\), we find \(t={}'y_z\); so finally
\[\varphi z=\theta({}'y_z).\]

Example. Find the function \(\varphi\) determined by the equation
\[(\varphi x)^2=\varphi(2x)+2.\]
Let \(\varphi x=u_t=\varphi y_t\), and \(\varphi(2x)=u_{t+1}=\varphi(y_{t+1})\). We have
\[(u_t)^2=u_{t+1}+2.\]
From this we find
\[u_{t+1}=u_t^2-2.\]
Suppose
\[u_1=a+\frac{1}{a}.\]
Then
\[\begin{gathered}u_2=a^2+\frac{1}{a^2},\\ u_3=a^4+\frac{1}{a^4}\end{gathered}\]
and in general
\[u_t=a^{2^{t-1}}+\frac{1}{a^{2^{t-1}}}.\]
\NFolio{II}{39}Since \(x=y_t\) and \(2x=y_{t+1}\), we have \(y_{t+1}=2y_t\), from which we find
\[y_t=c.2^{t-1}=x;\]
so
\[2^{t-1}=\frac{x}{c}.\]

Substituting this value in the equation
\[\varphi x=u_t=a^{2^{t-1}}+a^{-2^{t-1}}\]
gives
\[\varphi x=a^{\frac{x}{c}}+a^{-\frac{x}{c}}=\left(a^{\frac{1}{c}}\right)^x+\left(a^{\frac{1}{c}}\right)^{-x}\]
or
\[\varphi x=b^x+b^{-x}.\]
For we have
\[(b^x+b^{-x})^2=b^{2x}+b^{-2x}+2.\]

\PaperStart{II-7}{2}{II, VII. Remarkable properties of a function}{1}
\NFolio{II}{40}\PaperNo{VII.}
\PaperTitle{Remarkable properties of the function $y=\varphi x$ determined by the equation $fy\,dy-dx\sqrt{(a-y)(a_1-y)(a_2-y)\ldots(a_m-y)}=0$, where $fy$ is any function of $y$ that does not become zero or infinite when $y=a$, $a_1$, $a_2,\ldots a_m$}
\ShortRule
For brevity, let \((a-y)(a_1-y)\ldots(a_m-y)=\psi y\). We have
\[\frac{dy}{dx}=\frac{1}{fy}\sqrt{\psi y}.\]
Differentiating gives a result of the form
\[\frac{d^2y}{dx^2}=\frac{P}{\sqrt{\psi y}}\cdot\frac{dy}{dx}=\frac{P}{fy}\]
where \(P\) is a function that does not become infinite when \(\psi y=0\). Differentiating again gives
\[\frac{d^3y}{dx^3}=P_1\frac{dy}{dx}=\frac{P_1}{fy}\sqrt{\psi y};\]
likewise
\[\begin{gathered}\frac{d^4y}{dx^4}=\frac{P_2}{\sqrt{\psi y}}\cdot\frac{dy}{dx}=\frac{P_2}{fy},\quad\frac{d^5y}{dx^5}=P_3\frac{dy}{dx}=\frac{P_3}{fy}\sqrt{\psi y},\\ \text{etc.}\end{gathered}\]
where \(P\), \(P_1\), \(P_2\), \(P_3\), etc. are functions of \(y\) that do not become infinite when \(\psi y=0\).

\NFolio{II}{41}With this settled, consider the equation
\[\begin{aligned}\varphi(x+v)=y&+v^2Q_2+v^4Q_4+v^6Q_6+\cdots\\ &+\sqrt{\psi y}(vQ_1+v^3Q_3+v^5Q_5+\cdots)\end{aligned}\]
where \(Q_1\), \(Q_2\), \(Q_3\), \(Q_4\), etc. are functions that do not become infinite when \(\psi y=0\). Suppose \(y\) has a value that makes \(\psi y\) equal to zero, for example \(y=a\). We have
\[\varphi(\alpha+v)=a+v^2Q_2+v^4Q_4+v^6Q_6+\cdots;\]
\(Q_2\), \(Q_4\), etc. are constants here, and \(\alpha\) is the value of \(x\) that corresponds to \(y=a\) and is determined by the expression
\[\alpha=\int^a\frac{fy.dy}{\sqrt{\psi y}}.\]
The function \(\varphi(\alpha+v)\) is therefore an even function of \(v\). Consequently we have
\[\varphi(\alpha+v)=\varphi(\alpha-v)\]
from which, putting \(\alpha-v\) in place of \(v\), we deduce
\[\varphi(2\alpha-v)=\varphi v.\]

With this settled, we likewise have
\[\varphi(2\alpha_1-v)=\varphi v\]
if we denote the expression \(\int^{a_1}\frac{fydy}{\sqrt{\psi y}}\) by \(\alpha_1\), so also
\[\varphi(2\alpha-v)=\varphi(2\alpha_1-v)\]
from which, putting \(2\alpha_1-v\) in place of \(v\), we find
\[\varphi(2\alpha-2\alpha_1+v)=\varphi v\]
which shows us that the function \(\varphi\) is periodic. From this we then deduce without difficulty
\[\varphi[\pm 2n(\alpha-\alpha_1)+v]=\varphi v\]
where \(n\) is any integer.

In the same way we have
\[\varphi[\pm 2n(\alpha-\alpha_2)+v]=\varphi v\]
so
\[\varphi[\pm 2n(\alpha-\alpha_1)+v]=\varphi[\pm 2n_1(\alpha-\alpha_2)+v]\]
which gives
\[\varphi[v\pm 2n(\alpha-\alpha_1)\pm 2n_1(\alpha-\alpha_2)]=\varphi v.\]
\NFolio{II}{42}In general we have
\[\varphi v=\varphi[v+2n(\alpha-\alpha_1)+2n_1(\alpha-\alpha_2)+2n_2(\alpha-\alpha_3)+\cdots+2n_{m-1}(\alpha-\alpha_m)]\]
where \(n\), \(n_1\), \(n_2\), etc. are any integers, positive or negative. Or
\[\begin{gathered}\varphi v=\varphi(v+2n\alpha+2n_1\alpha_1+2n_2\alpha_2+\cdots+2n_m\alpha_m),\\ \text{where}\quad n+n_1+n_2+\cdots+n_m=0.\end{gathered}\]

If we suppose that \(\varphi k=0\), setting \(v=k\) gives
\[\varphi(k+2n\alpha+2n_1\alpha_1+\cdots+2n_m\alpha_m)=0.\]
So we can find infinitely many solutions of the equation
\[\varphi x=0\]
namely
\[\begin{gathered}x=k+2(n\alpha+n_1\alpha_1+\cdots+n_m\alpha_m),\\ \text{where}\quad n+n_1+n_2+\cdots+n_m=0.\end{gathered}\]

We can also find infinitely many values of \(x\) that make \(\varphi x\) infinite. For to do so we need only change \(y\) to \(\frac{1}{z}\) in the equation
\[x=\int\frac{fy.dy}{\sqrt{\psi y}}\]
and then use the preceding method to find the values of \(x\) that make \(z=0\).

To make what precedes clearer, I will give an example. Let \(fy=1\), \(\psi y=1-y^2=(1-y)(1+y)\). We have
\[x=\int\frac{dy}{\sqrt{1-y^2}}=\operatorname{arc\,sin}y\]
so
\[y=\sin x=\varphi x.\]
In this example we have \(a=1\), \(a_1=-1\), \(\alpha=\frac{\pi}{2}\), \(\alpha_1=-\frac{\pi}{2}\), so we have
\[\begin{gathered}\varphi\left(\frac{\pi}{2}-v\right)=\varphi\left(\frac{\pi}{2}+v\right),\\ \varphi\left(-\frac{\pi}{2}-v\right)=\varphi\left(-\frac{\pi}{2}+v\right),\\ \varphi(\pi-v)=\varphi v,\quad\varphi v=\varphi(v\pm 2n\pi),\quad 0=\varphi(\pm n\pi).\end{gathered}\]

\ShortRule
\PaperStart{II-8}{2}{II, VIII. A remarkable property of transcendental functions}{1}
\NFolio{II}{43}\PaperNo{VIII.}
\PaperTitle{On a remarkable property of a very extensive class of transcendental functions}
\ShortRule
Let \(y\) be a function of \(x\) determined by the equation
\[0=sy+t\frac{dy}{dx}\]
where \(s\) and \(t\) are two integral functions of \(x\). Suppose also that
\[\int rydx=tvy.\]
Differentiating gives
\[ry=\left(v\frac{dt}{dx}+t\frac{dv}{dx}\right)y+vt\frac{dy}{dx}.\]
Now \(t\frac{dy}{dx}=-sy\), so
\[r=v\left(\frac{dt}{dx}-s\right)+t\frac{dv}{dx}.\]

With this settled, let \(v=\frac{1}{x-a}\). We have
\[r=\frac{\frac{dt}{dx}-s}{x-a}-\frac{t}{(x-a)^2}\]
or, setting \(t=\varphi x\) and \(s=fx\),
\[r=\frac{\varphi'x-fx}{x-a}-\frac{\varphi x}{(x-a)^2}.\]
\NFolio{II}{44}Now it is easy to see that
\[\begin{gathered}\frac{\varphi'x-fx}{x-a}=\frac{\varphi'a-fa}{x-a}+\varphi''a-f'a+\frac{\varphi'''a-f''a}{2}(x-a)+\frac{\varphi''''a-f'''a}{2.3}(x-a)^2+\cdots,\\ \frac{\varphi x}{(x-a)^2}=\frac{\varphi a}{(x-a)^2}+\frac{\varphi'a}{x-a}+\frac{\varphi''a}{2}+\frac{\varphi'''a}{2.3}(x-a)+\frac{\varphi''''a}{2.3.4}(x-a)^2+\cdots\end{gathered}\]
so we have
\[r=-\frac{\varphi a}{(x-a)^2}-\frac{fa}{x-a}+R\]
from which, multiplying by \(ydx\) and integrating, we find
\[vty=-\varphi a\int\frac{ydx}{(x-a)^2}-fa\int\frac{ydx}{x-a}+\int Rydx.\]

With this settled, let \(z=\int\frac{ydx}{x-a}\). Differentiating gives
\[\frac{dz}{da}=\int\frac{ydx}{(x-a)^2}\]
so, substituting,
\[vty=-\varphi a\frac{dz}{da}-fa.z+\int Rydx.\]

Let \(z=qp\). Substituting gives
\[\int Rydx-vty=\varphi a.p\frac{dq}{da}+\varphi a.q\frac{dp}{da}+pq.fa.\]
Let
\[\varphi a\frac{dq}{da}+fa.q=0.\]
Setting \(y=\psi x\), we have
\[q=\psi a,\quad\int Rydx-\frac{t.\psi x}{x-a}=\varphi a.\psi a\frac{dp}{da}\]
so
\[p=\iint\frac{R.\psi x}{\varphi a.\psi a}dxda-\int\frac{\psi x.\varphi x}{\psi a.\varphi a}\frac{da}{x-a}\]
and hence
\[\frac{1}{\psi a}\int\frac{\psi x.dx}{x-a}-\psi x.\varphi x\int\frac{da}{(a-x)\psi a.\varphi a}=\iint\frac{R.\psi x}{\varphi a.\psi a}dxda \tag{1}\]
where we have
\[R=\frac{1}{2}\varphi''a-f'a+(\frac{1}{3}\varphi'''a-\frac{1}{2}f''a)(x-a)+\left(\frac{1}{2.4}\varphi''''a-\frac{1}{2.3}f'''a\right)(x-a)^2+\cdots.\]

The right-hand side of equation (1), as we see, can always be expanded into several terms of the form: \NFolio{II}{45}\[A_{m,n}\int\frac{a^m.da}{\varphi a.\psi a}\int x^n\psi x.dx.\]
Setting
\[\begin{aligned}\varphi x&=\alpha+\alpha_1x+\alpha_2x^2+\alpha_3x^3+\cdots,\\ fx&=\beta+\beta_1x+\beta_2x^2+\beta_3x^3+\cdots\end{aligned}\]
we easily find
\[A_{m,n}=(n+1)\alpha_{m+n+2}-\beta_{m+n+1};\]
so we have the general formula:
\[\begin{aligned}\frac{1}{\psi a}\int\frac{\psi x.dx}{x-a}&-\psi x.\varphi x\int\frac{da}{(a-x)\varphi a.\psi a}\\ &=\sum[(n+1)\alpha_{m+n+2}-\beta_{m+n+1}]\int\frac{a^mda}{\varphi a.\psi a}\int x^n\psi x.dx.\end{aligned} \tag{2}\]
Note that the integrals with respect to \(x\) must be taken from a value of \(x\) that makes the function \(\psi x.\varphi x\) zero, and those with respect to \(a\) from a value of this variable that makes the function \(\frac{1}{\psi a}\) zero.

Since the function \(y=\psi x\) is determined by the equation
\[y.fx+\varphi x\frac{dy}{dx}=0\]
it is clear that we have
\[y=e^{-\int\frac{fx}{\varphi x}dx};\]
so \(y\) has the form
\[\psi x=\frac{e^p}{(x-\delta)^m(x-\delta_1)^{m_1}\ldots}\]
where \(m\), \(m_1\), etc. are positive numbers less than one. \(p\) is a rational function that vanishes when all the factors of \(\varphi x\) are unequal, provided that the degree of \(fx\) is also less than that of \(\varphi x\).

Now suppose we take the integrals between two limits of \(x\) that make the function \(\varphi x.\psi x\) equal to zero. We have
\[\int\frac{\psi x.dx}{x-a}=\psi a\sum[(n+1)\alpha_{m+n+2}-\beta_{m+n+1}]\int x^n\psi xdx.\int\frac{a^mda}{\varphi a.\psi a}. \tag{3}\]
If we likewise give \(a\) a value such that \(\frac{1}{\psi a}\) becomes equal to zero, we have
\[0=\sum[(n+1)\alpha_{m+n+2}-\beta_{m+n+1}]\int x^n\psi xdx.\int\frac{a^mda}{\varphi a.\psi a}. \tag{4}\]

\NFolio{II}{46}There is a remarkable case that it is important to consider separately, namely the one in which
\[\frac{1}{\psi x}=\varphi x.\psi x.\]
We then have
\[\psi x=y=\frac{1}{\sqrt{\varphi x}}\]
so
\[\frac{dy}{dx}=-\frac{1}{2}\frac{\varphi'x}{(\sqrt{\varphi x})^3}.\]
The equation \(y.fx+\varphi x\frac{dy}{dx}=0\) thus becomes
\[fx-\frac{1}{2}\varphi'x=0\]
so
\[\beta_m=\frac{1}{2}(m+1)\alpha_{m+1}.\]
Equation (2) becomes in this case:
\[\sqrt{\varphi a}\int\frac{dx}{(x-a)\sqrt{\varphi x}}-\sqrt{\varphi x}\int\frac{da}{(a-x)\sqrt{\varphi a}}=\sum\frac{1}{2}(n-m)\alpha_{m+n+2}\int\frac{x^ndx}{\sqrt{\varphi x}}\int\frac{a^mda}{\sqrt{\varphi a}}. \tag{5}\]

To verify this formula in a particular case, let \(\varphi x=1-x^2\). We have \(\alpha=1\), \(\alpha_1=0\), \(\alpha_2=-1\),
\[\sqrt{1-a^2}\int\frac{dx}{(x-a)\sqrt{1-x^2}}-\sqrt{1-x^2}\int\frac{da}{(a-x)\sqrt{1-a^2}}=0\]
which is true, for we have
\[\begin{aligned}\int\frac{dx}{(x-a)\sqrt{1-x^2}}&=\frac{1}{2\sqrt{1-a^2}}\log\frac{ax-1+\sqrt{1-a^2}\sqrt{1-x^2}}{ax-1-\sqrt{1-a^2}\sqrt{1-x^2}}\\ \int\frac{da}{(a-x)\sqrt{1-a^2}}&=\frac{1}{2\sqrt{1-x^2}}\log\frac{ax-1+\sqrt{1-a^2}\sqrt{1-x^2}}{ax-1-\sqrt{1-a^2}\sqrt{1-x^2}}.\end{aligned}\]

If we set \(\varphi x=(1-x^2)(1-c^2x^2)\), we have \(\alpha=1\), \(\alpha_1=0\), \(\alpha_2=-(1+c^2)\), \(\alpha_3=0\), \(\alpha_4=c^2\), so
\[\begin{aligned}&\sqrt{(1-a^2)(1-c^2a^2)}\int\frac{dx}{(x-a)\sqrt{(1-x^2)(1-c^2x^2)}}\\ &\quad-\sqrt{(1-x^2)(1-c^2x^2)}\int\frac{da}{(a-x)\sqrt{(1-a^2)(1-c^2a^2)}}\\ &=c^2\int\frac{x^2dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\int\frac{da}{\sqrt{(1-a^2)(1-c^2a^2)}}\\ &\quad-c^2\int\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\int\frac{a^2da}{\sqrt{(1-a^2)(1-c^2a^2)}}.\end{aligned}\]
This formula contains implicitly the remarkable properties of elliptic functions that Mr. Legendre gave in his Ex. de calc. int., vol. 1, p. 134 ff.

\ShortRule
\PaperStart{II-9}{2}{II, IX. Extension of the preceding theory}{1}
\NFolio{II}{47}\PaperNo{IX.}
\PaperTitle{Extension of the preceding theory}
\ShortRule
Let \(y\) be a function that satisfies the equation
\[0=sy+s_1\frac{dy}{dx}+s_2\frac{d^2y}{dx^2}+\cdots+s_m\frac{d^my}{dx^m} \tag{1}\]
where \(s\), \(s_1\), \(s_2\ldots\) are integral functions of \(x\).

Suppose also that
\[\int rydx=vy+v_1\frac{dy}{dx}+\cdots+v_{m-2}\frac{d^{m-2}y}{dx^{m-2}}+ts_m\frac{d^{m-1}y}{dx^{m-1}}.\]
Differentiating gives:
\[ry=\frac{dv}{dx}y+\left(v+\frac{dv_1}{dx}\right)\frac{dy}{dx}+\left(v_1+\frac{dv_2}{dx}\right)\frac{d^2y}{dx^2}+\cdots+\left(v_{m-2}+\frac{d(ts_m)}{dx}\right)\frac{d^{m-1}y}{dx^{m-1}}+ts_m\frac{d^my}{dx^m}.\]
Now
\[s_m\frac{d^my}{dx^m}=-sy-s_1\frac{dy}{dx}-s_2\frac{d^2y}{dx^2}-\cdots-s_{m-1}\frac{d^{m-1}y}{dx^{m-1}};\]
so substituting and then setting the various coefficients equal to zero gives:
\[\begin{aligned}-r&=st-\frac{dv}{dx},\\ v&=s_1t-\frac{dv_1}{dx},\\ v_1&=s_2t-\frac{dv_2}{dx},\\ &\Dots\\ v_{m-2}&=s_{m-1}t-\frac{d(ts_m)}{dx}.\end{aligned}\]
\NFolio{II}{48}From this we easily find
\[\left\{\begin{aligned}v_{\mu-1}&=s_\mu t-\frac{d(s_{\mu+1}t)}{dx}+\frac{d^2(s_{\mu+2}t)}{dx^2}-\cdots,\\ -r&=s.t-\frac{d(s_1t)}{dx}+\frac{d^2(s_2t)}{dx^2}-\cdots\pm\frac{d^{m-1}(s_{m-1}t)}{dx^{m-1}}\mp\frac{d^m(s_mt)}{dx^m}.\end{aligned}\right. \tag{2}\]
With this settled, let \(t=\frac{1}{x-a}\), and suppose that
\[\left\{\begin{aligned}st&=\frac{s'}{x-a}+R,\\ s_1t&=\frac{s_1'}{x-a}+R_1,\\ s_2t&=\frac{s_2'}{x-a}+R_2,\\ &\Dots\\ s_{m-1}t&=\frac{s_{m-1}'}{x-a}+R_{m-1},\\ s_mt&=\frac{s_m'}{x-a}+R_m\end{aligned}\right. \tag{3}\]
where \(s'\), \(s_1'\), \(s_2'\), etc. are constants and \(R\), \(R_1\), \(R_2\ldots\) are integral functions of \(x\); it is clear that \(s_\mu'\) is the same function of \(a\) as \(s_\mu\) is of \(x\). Differentiating gives
\[\frac{d^\mu(s_\mu t)}{dx^\mu}=(-1)^\mu\Gamma(\mu+1)\frac{s_\mu'}{(x-a)^{\mu+1}}+\frac{d^\mu R_\mu}{dx^\mu}\]
so the value of \(-r\) becomes
\[-r=\frac{s'}{x-a}+\frac{s_1'}{(x-a)^2}+\Gamma(3)\frac{s_2'}{(x-a)^3}+\cdots+\Gamma(m+1)\frac{s_m'}{(x-a)^{m+1}}+\varrho \tag{4}\]
if we set
\[\varrho=R-\frac{dR_1}{dx}+\frac{d^2R_2}{dx^2}-\cdots\mp\frac{d^mR_m}{dx^m}.\]

With this settled, let
\[z=\int\frac{ydx}{x-a}.\]
Differentiating with respect to \(a\), we have
\[\begin{aligned}\frac{dz}{da}&=\int\frac{ydx}{(x-a)^2},\\ \frac{d^2z}{da^2}&=\Gamma(3)\int\frac{ydx}{(x-a)^3},\\ &\Dots\end{aligned}\]
\NFolio{II}{49}\[\frac{d^mz}{da^m}=\Gamma(m+1)\int\frac{ydx}{(x-a)^{m+1}}.\]
Now multiplying the value of \(r\) by \(ydx\) and integrating gives
\[-\chi'=s'\int\frac{ydx}{x-a}+s_1'\int\frac{ydx}{(x-a)^2}+s_2'\Gamma(3)\int\frac{ydx}{(x-a)^3}+\cdots+s_m'\Gamma(m+1)\int\frac{ydx}{(x-a)^{m+1}}+\int\varrho ydx\]
where for short we have set
\[\chi=vy+v_1\frac{dy}{dx}+\cdots+v_{m-2}\frac{d^{m-2}y}{dx^{m-2}}+s_mt\frac{d^{m-1}y}{dx^{m-1}},\quad\text{and}\quad\chi'=\chi-\chi_0.\]
So we have the following equation in \(z\):
\[-\chi'-\int\varrho ydx=s'z+s_1'\frac{dz}{da}+s_2'\frac{d^2z}{da^2}+\cdots+s_m'\frac{d^mz}{da^m}. \tag{5}\]

Now suppose we know the complete integral of the differential equation that determines the function \(y\), and let
\[y=c_1y_1+c_2y_2+c_3y_3+\cdots+c_my_m\]
be this integral. We then find, as we can easily see,
\[z=y_1'\int p_1da+y_2'\int p_2da+y_3'\int p_3da+\cdots+y_m'\int p_mda\]
where \(y_\mu'\) is the same function of \(a\) as \(y_\mu\) is of \(x\), and \(p_1\), \(p_2\ldots\) are rational functions of \(y_1'\), \(y_2'\), \(y_3'\ldots\) and their derivatives, and integral functions of \(\chi'+\int\varrho ydx\) of the form
\[p_\mu=\frac{\theta_\mu(\chi'+\int\varrho ydx)}{s_m'}.\]
So we have
\[\int\frac{ydx}{x-a}=y_1'\int\frac{da.\theta_1(\chi'+\int\varrho ydx)}{s_m'}+y_2'\int\frac{da.\theta_2(\chi'+\int\varrho ydx)}{s_m'}+\cdots+y_m'\int\frac{da.\theta_m(\chi'+\int\varrho ydx)}{s_m'}. \tag{6}\]

As for the quantities \(\theta_1\), \(\theta_2\), etc., we may note that they are determined by the following equations:
\[\left\{\begin{aligned}0&=y_1'\theta_1+y_2'\theta_2+y_3'\theta_3+\cdots+y_m'\theta_m,\\ 0&=\frac{dy_1'}{da}\theta_1+\frac{dy_2'}{da}\theta_2+\frac{dy_3'}{da}\theta_3+\cdots+\frac{dy_m'}{da}\theta_m,\\ &\Dots\\ 0&=\frac{d^{m-2}y_1'}{da^{m-2}}\theta_1+\frac{d^{m-2}y_2'}{da^{m-2}}\theta_2+\frac{d^{m-2}y_3'}{da^{m-2}}\theta_3+\cdots+\frac{d^{m-2}y_m'}{da^{m-2}}\theta_m,\\ -1&=\frac{d^{m-1}y_1'}{da^{m-1}}\theta_1+\frac{d^{m-1}y_2'}{da^{m-1}}\theta_2+\frac{d^{m-1}y_3'}{da^{m-1}}\theta_3+\cdots+\frac{d^{m-1}y_m'}{da^{m-1}}\theta_m.\end{aligned}\right. \tag{7}\]

\NFolio{II}{50}The quantities \(\theta_1\), \(\theta_2\), \(\theta_3\ldots\) are therefore functions of \(a\) alone. To apply what precedes, suppose \(m=1\) and \(m=2\).

1. If \(m=1\), we have
\[-1=y_1'\theta_1,\quad\text{so}\quad\theta_1=-\frac{1}{y_1'};\]
likewise, supposing \(\chi_0=0\),
\[\chi'=\chi=s_1ty=\frac{s_1y}{x-a}\]
so equation (6) becomes
\[\int\frac{ydx}{x-a}=-y_1'\int da\frac{1}{s_1'y_1'}\left(\frac{s_1y}{x-a}+\int\varrho ydx\right)\]
that is,
\[\int\frac{ydx}{x-a}+s_1y_1'y\int\frac{da}{(x-a)y_1's_1'}=-y_1'\iint\varrho\frac{y}{y_1's_1'}dxda\]
the same equation as equation (1) of the preceding memoir.

2. If \(m=2\), we have
\[0=y_1'\theta_1+y_2'\theta_2,\quad-1=\frac{dy_1'}{da}\theta_1+\frac{dy_2'}{da}\theta_2\]
from which we find
\[\theta_1=\frac{y_2'}{y_1'\frac{dy_2'}{da}-y_2'\frac{dy_1'}{da}},\quad\theta_2=\frac{y_1'}{y_2'\frac{dy_1'}{da}-y_1'\frac{dy_2'}{da}}.\]
Now from the two equations
\[\begin{gathered}\frac{d^2y_1'}{da^2}+\frac{s_1'}{s_2'}\frac{dy_1'}{da}+\frac{s'}{s_2'}y_1'=0,\\ \frac{d^2y_2'}{da^2}+\frac{s_1'}{s_2'}\frac{dy_2'}{da}+\frac{s'}{s_2'}y_2'=0\end{gathered}\]
we deduce
\[y_2'\frac{d^2y_1'}{da^2}-y_1'\frac{d^2y_2'}{da^2}+\frac{s_1'}{s_2'}\left(y_2'\frac{dy_1'}{da}-y_1'\frac{dy_2'}{da}\right)=0;\]
so
\[y_2'\frac{dy_1'}{da}-y_1'\frac{dy_2'}{da}=e^{-\int\frac{s_1'}{s_2'}da};\]
consequently
\[\theta_1=-y_2'e^{\int\frac{s_1'}{s_2'}da};\quad\theta_2=y_1'e^{\int\frac{s_1'}{s_2'}da}.\]

We likewise have
\[\chi=vy+s_2t\frac{dy}{dx}.\]
Now \(v=s_1t-\frac{d(s_2t)}{dx}=\frac{s_1'}{x-a}+\frac{s_2'}{(x-a)^2}+R_1-\frac{dR_2}{dx}\), and \(s_2t=\frac{s_2'}{x-a}+R_2\), so \NFolio{II}{51}\[\chi=\frac{s_1'y+s_2'\frac{dy}{dx}}{x-a}+\frac{s_2'y}{(x-a)^2}+\left(R_1-\frac{dR_2}{dx}\right)y+R_2\frac{dy}{dx}.\]
Equation (6) thus becomes in this case
\[\begin{aligned}\int\frac{ydx}{x-a}=&-y_1'y^1\int\frac{da}{x^1-a}\cdot\frac{s_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}y_2'-y_1'\frac{dy^1}{dx^1}\int\frac{da}{x^1-a}e^{\int\frac{s_1'}{s_2'}da}y_2'\\ &+y_1'y^0\int\frac{da}{x^0-a}\cdot\frac{s_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}y_2'+y_1'\frac{dy^0}{dx^0}\int\frac{da}{x^0-a}e^{\int\frac{s_1'}{s_2'}da}y_2'\\ &+y_2'y^1\int\frac{da}{x^1-a}\cdot\frac{s_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}y_1'+y_2'\frac{dy^1}{dx^1}\int\frac{da}{x^1-a}e^{\int\frac{s_1'}{s_2'}da}y_1'\\ &-y_2'y^0\int\frac{da}{x^0-a}\cdot\frac{s_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}y_1'-y_2'\frac{dy^0}{dx^0}\int\frac{da}{x^0-a}e^{\int\frac{s_1'}{s_2'}da}y_1'\\ &-y_1'y^1\int\frac{da}{(x^1-a)^2}e^{\int\frac{s_1'}{s_2'}da}y_2'+y_1'y^0\int\frac{da}{(x^0-a)^2}e^{\int\frac{s_1'}{s_2'}da}y_2'\\ &+y_2'y^1\int\frac{da}{(x^1-a)^2}e^{\int\frac{s_1'}{s_2'}da}y_1'-y_2'y^0\int\frac{da}{(x^0-a)^2}e^{\int\frac{s_1'}{s_2'}da}y_1'\\ &-y_1'\iint\frac{y_2'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}\varrho ydxda+y_2'\iint\frac{y_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}\varrho ydxda\\ &-y_1'y^1\int\frac{da}{s_2'}\left(R_1^1-\frac{dR_2^1}{dx^1}\right)e^{\int\frac{s_1'}{s_2'}da}y_2'+y_1'y^0\int\frac{da}{s_2'}\left(R_1^0-\frac{dR_2^0}{dx^0}\right)e^{\int\frac{s_1'}{s_2'}da}y_2'\\ &+y_2'y^1\int\frac{da}{s_2'}\left(R_1^1-\frac{dR_2^1}{dx^1}\right)e^{\int\frac{s_1'}{s_2'}da}y_1'-y_2'y^0\int\frac{da}{s_2'}\left(R_1^0-\frac{dR_2^0}{dx^0}\right)e^{\int\frac{s_1'}{s_2'}da}y_1'\\ &-y_1'\frac{dy^1}{dx^1}\int\frac{da}{s_2'}R_2^1e^{\int\frac{s_1'}{s_2'}da}y_2'+y_1'\frac{dy^0}{dx^0}\int\frac{da}{s_2'}R_2^0e^{\int\frac{s_1'}{s_2'}da}y_2'\\ &+y_2'\frac{dy^1}{dx^1}\int\frac{da}{s_2'}R_2^1e^{\int\frac{s_1'}{s_2'}da}y_1'-y_2'\frac{dy^0}{dx^0}\int\frac{da}{s_2'}R_2^0e^{\int\frac{s_1'}{s_2'}da}y_1'\end{aligned}\]
or, setting
\[\chi=\left[\left(s_1-\frac{ds_2}{dx}\right)y+s_2\frac{dy}{dx}\right]\frac{1}{x-a}+\frac{ys_2}{(x-a)^2}=\frac{p}{x-a}+\frac{q}{(x-a)^2}\]
and
\[\chi'=\frac{p^1}{x^1-a}-\frac{p^0}{x^0-a}+\frac{q^1}{(x^1-a)^2}-\frac{q^0}{(x^0-a)^2}\]
\NFolio{II}{52}\[\left\{\begin{aligned}\int\frac{ydx}{x-a}=&y_1'\iint\frac{\theta_1}{s_2'}\varrho ydadx+y_2'\iint\frac{\theta_2}{s_2'}\varrho ydadx\\ &+y_1'p^1\int\frac{\theta_1}{s_2'}\cdot\frac{da}{x^1-a}-y_1'p^0\int\frac{\theta_1}{s_2'}\cdot\frac{da}{x^0-a}\\ &+y_2'p^1\int\frac{\theta_2}{s_2'}\cdot\frac{da}{x^1-a}-y_2'p^0\int\frac{\theta_2}{s_2'}\cdot\frac{da}{x^0-a}\\ &+y_1'q^1\int\frac{\theta_1}{s_2'}\cdot\frac{da}{(x^1-a)^2}-y_1'q^0\int\frac{\theta_1}{s_2'}\cdot\frac{da}{(x^0-a)^2}\\ &+y_2'q^1\int\frac{\theta_2}{s_2'}\cdot\frac{da}{(x^1-a)^2}-y_2'q^0\int\frac{\theta_2}{s_2'}\cdot\frac{da}{(x^0-a)^2}.\end{aligned}\right. \tag{8}\]
If we suppose \(s_1=0\), \(s_2=0\) for \(x=x^1\) and \(x=x^0\), we have the formula:
\[\int\frac{ydx}{x-a}=c\left(y_1'\iint\frac{y_2'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}\varrho ydadx-y_2'\iint\frac{y_1'}{s_2'}e^{\int\frac{s_1'}{s_2'}da}\varrho ydadx\right). \tag{9}\]
In formula (8) we can set \(y=\sqrt[n]{p+\sqrt{p^2-q^n}}+\frac{q}{\sqrt[n]{p+\sqrt{p^2-q^n}}}\).

\ShortRule
Let
\[z=\int\left(\frac{\alpha_1}{x-a}+\frac{\alpha_2}{(x-a)^2}+\frac{\Gamma(3)\alpha_3}{(x-a)^3}+\frac{\Gamma(4)\alpha_4}{(x-a)^4}+\cdots+\frac{\Gamma m.\alpha_m}{(x-a)^m}\right)ydx\]
where \(\alpha_1\), \(\alpha_2\ldots\alpha_m\) are functions of \(a\). Let us see whether we can make \(z\) satisfy the equation
\[\beta z+\gamma\frac{dz}{da}=\int\varrho ydx+vy+v_1\frac{dy}{dx}+\cdots+v_{m-2}\frac{d^{m-2}y}{dx^{m-2}}+\frac{s_m}{x-a}\cdot\frac{d^{m-1}y}{dx^{m-1}}.\]
Differentiating the expression for \(z\) with respect to \(a\) gives
\[\frac{dz}{da}=\int\left\{\frac{\frac{d\alpha_1}{da}}{x-a}+\frac{\alpha_1+\frac{d\alpha_2}{da}}{(x-a)^2}+\frac{\left(\alpha_2+\frac{d\alpha_3}{da}\right)\Gamma(3)}{(x-a)^3}+\frac{\left(\alpha_3+\frac{d\alpha_4}{da}\right)\Gamma(4)}{(x-a)^4}+\cdots\right\}ydx;\]
so substituting gives an equation of the form
\[\int rydx=\chi\]
\NFolio{II}{53}where
\[\begin{aligned}-r=\varrho&-\frac{\beta\alpha_1+\gamma\frac{d\alpha_1}{da}}{x-a}-\frac{\beta\alpha_2+\gamma\left(\alpha_1+\frac{d\alpha_2}{da}\right)}{(x-a)^2}-\frac{\left[\beta\alpha_3+\gamma\left(\alpha_2+\frac{d\alpha_3}{da}\right)\right]\Gamma(3)}{(x-a)^3}-\cdots\\ &\cdots-\frac{\left[\beta\alpha_m+\gamma\left(\alpha_{m-1}+\frac{d\alpha_m}{da}\right)\right]\Gamma m}{(x-a)^m}-\frac{\gamma\alpha_m\Gamma(m+1)}{(x-a)^{m+1}}.\end{aligned}\]
Now we have seen that
\[-r=\varrho+\frac{s'}{x-a}+\frac{s_1'}{(x-a)^2}+\frac{s_2'\Gamma(3)}{(x-a)^3}+\cdots+\frac{s_m'\Gamma(m+1)}{(x-a)^{m+1}};\]
so we have the following equations:
\[\begin{aligned}&s'+\beta\alpha_1+\gamma\frac{d\alpha_1}{da}=0,\\ &s_1'+\beta\alpha_2+\gamma\left(\alpha_1+\frac{d\alpha_2}{da}\right)=0,\\ &s_2'+\beta\alpha_3+\gamma\left(\alpha_2+\frac{d\alpha_3}{da}\right)=0,\\ &s_3'+\beta\alpha_4+\gamma\left(\alpha_3+\frac{d\alpha_4}{da}\right)=0,\\ &\Dots\\ &s_{m-1}'+\beta\alpha_m+\gamma\left(\alpha_{m-1}+\frac{d\alpha_m}{da}\right)=0,\\ &s_m'+\gamma\alpha_m=0.\end{aligned}\]
Thus
\[\alpha_n=-\frac{s_n'}{\gamma}-\frac{\beta}{\gamma}\alpha_{n+1}-\frac{d\alpha_{n+1}}{da}\]
or
\[\alpha_n=\delta_n+\varepsilon\alpha_{n+1}-\frac{d\alpha_{n+1}}{da}\]
where for short we have set \(-\frac{s_n'}{\gamma}=\delta_n\) and \(-\frac{\beta}{\gamma}=\varepsilon\). From this we find
\[\alpha_{n+1}=\delta_{n+1}+\varepsilon\alpha_{n+2}-\frac{d\alpha_{n+2}}{da};\]
so
\[\alpha_n=\delta_n+\varepsilon\delta_{n+1}+\left(\varepsilon^2-\frac{d\varepsilon}{da}\right)\alpha_{n+2}-2\varepsilon\frac{d\alpha_{n+2}}{da}-\frac{d\delta_{n+1}}{da}+\frac{d^2\alpha_{n+2}}{da^2}.\]
Since we have \(m+1\) equations and \(m+2\) indeterminates, we can take \(\varepsilon\) to be constant; then we have
\[\alpha_n=\delta_n+\varepsilon\delta_{n+1}-\frac{d\delta_{n+1}}{da}+\varepsilon^2\alpha_{n+2}-2\varepsilon\frac{d\alpha_{n+2}}{da}+\frac{d^2\alpha_{n+2}}{da^2}.\]
\NFolio{II}{54}It is clear that \(\alpha_n\) has the form
\[\begin{aligned}\alpha_n=\delta_n&+\varepsilon\delta_{n+1}-\frac{d\delta_{n+1}}{da}\\ &+\varepsilon^2\delta_{n+2}-2\varepsilon\frac{d\delta_{n+2}}{da}+\frac{d^2\delta_{n+2}}{da^2}\\ &+\varepsilon^3\delta_{n+3}-3\varepsilon^2\frac{d\delta_{n+3}}{da}+3\varepsilon\frac{d^2\delta_{n+3}}{da^2}-\frac{d^3\delta_{n+3}}{da^3}+\cdots.\end{aligned}\]

Setting \(n=0\), we have
\[\begin{aligned}0=\delta&+\varepsilon\delta_1-\frac{d\delta_1}{da}\\ &+\varepsilon^2\delta_2-2\varepsilon\frac{d\delta_2}{da}+\frac{d^2\delta_2}{da^2}\\ &+\varepsilon^3\delta_3-3\varepsilon^2\frac{d\delta_3}{da}+3\varepsilon\frac{d^2\delta_3}{da^2}-\frac{d^3\delta_3}{da^3}\\ &+\Dots\\ &+\varepsilon^m\delta_m-m\varepsilon^{m-1}\frac{d\delta_m}{da}+\frac{m(m-1)}{2}\varepsilon^{m-2}\frac{d^2\delta_m}{da^2}-\cdots\pm\frac{d^m\delta_m}{da^m}.\end{aligned}\]
This equation determines the function \(\gamma\).

Replacing \(\delta_n\) by its value \(-\frac{s_n'}{\gamma}=s_n'\omega\), we have a linear equation in \(\omega\).

Having thus found all the unknowns, we have
\[\gamma\left(\frac{dz}{da}-\varepsilon z\right)=\chi+\int\varrho ydx\]
from which we find the value of \(z\).

\PaperStart{II-10}{2}{II, X. On the comparison of transcendental functions}{1}
\NFolio{II}{55}\PaperNo{X.}
\PaperTitle{On the comparison of transcendental functions}
\ShortRule
Let \(y\) be any algebraic function determined by the equation
\[0=\alpha+\alpha_1y+\alpha_2y^2+\cdots+\alpha_my^m \tag{1}\]
where \(\alpha\), \(\alpha_1\), \(\alpha_2\ldots\) are integral functions of \(x\). Suppose also that
\[0=q+q_1y+q_2y^2+q_3y^3+\cdots+q_{m-1}y^{m-1} \tag{2}\]
where \(q\), \(q_1\), \(q_2\), etc. are integral functions of \(x\) and of any number of other variables, namely the coefficients of the various powers of \(x\) in the functions \(q\), \(q_1\), \(q_2\), etc. Let \(a\), \(a_1\), \(a_2\), \(a_3\ldots\) be these coefficients. With this settled, we can use the two equations (1) and (2) to express the function \(y\) rationally in terms of \(x\) and \(a\), \(a_1\), \(a_2\), etc. Let \(r\) be this function; we have
\[y=r. \tag{3}\]

Substituting this value of \(y\) in one of the equations (1) and (2) gives an equation
\[s=0 \tag{4}\]
where \(s\) is an integral function of \(x\), \(a\), \(a_1\), \(a_2\ldots\).

This equation gives \(x\) as a function of the quantities \(a\), \(a_1\), \(a_2\), etc. Differentiating with respect to these quantities gives
\[\frac{ds}{dx}dx+d's=0\]
where the symbol \(d'\) refers only to the quantities \(a\), \(a_1\), \(a_2\), etc. \NFolio{II}{56}From this we find
\[dx=-\frac{d's}{\frac{ds}{dx}}\]
and, multiplying by \(f(y,x)\), where \(f\) denotes a rational function of \(y\) and \(x\),
\[f(y,x)dx=-\frac{f(r,x)}{\frac{ds}{dx}}d's \tag{5}\]
where we have put \(r\) in place of \(y\) on the right-hand side. So, expanding the differential \(d's\), we have an equation of this form:
\[f(y,x)dx=\varphi x.da+\varphi_1x.da_1+\varphi_2x.da_2+\cdots \tag{6}\]
where \(\varphi x\), \(\varphi_1x\), etc. are rational functions of \(x\), \(a\), \(a_1\), \(a_2\), etc.

With this settled, let \(x_1\), \(x_2\), \(x_3\ldots x_n\) be the roots of the equation \(s=0\). Substituting these values in place of \(x\) in equation (6) gives \(n\) similar equations, which on addition give this one:
\[\begin{aligned}f(y_1,x_1)dx_1&+f(y_2,x_2)dx_2+\cdots+f(y_n,x_n)dx_n\\ &=[\varphi x_1+\varphi x_2+\varphi x_3+\cdots+\varphi x_n]da\\ &+[\varphi_1x_1+\varphi_1x_2+\varphi_1x_3+\cdots+\varphi_1x_n]da_1\\ &+[\varphi_2x_1+\varphi_2x_2+\varphi_2x_3+\cdots+\varphi_2x_n]da_2\\ &+\Dots\end{aligned}\]
that is,
\[f(y_1,x_1)dx_1+f(y_2,x_2)dx_2+\cdots+f(y_n,x_n)dx_n=Rda+R_1da_1+R_2da_2+\cdots\]
where \(R\), \(R_1\), \(R_2\ldots\) are, as is easy to see, rational functions of \(a\), \(a_1\), \(a_2\ldots\).

Now the left-hand side of this equation is an exact differential; so the right-hand side too can be integrated at once. Denoting
\[\int(Rda+R_1da_1+R_2da_2+\cdots)\]
by \(\varrho\), then, it is clear that \(\varrho\) is an algebraic and logarithmic function of \(a\), \(a_1\), \(a_2\ldots\).

So, integrating and denoting \(\int f(y,x)dx\) by \(\psi x\), we have
\[\psi x_1+\psi x_2+\psi x_3+\cdots+\psi x_n=C+\varrho. \tag{7}\]

As we see, this equation expresses a property of the function \(\psi x\), which in general is transcendental.

\NFolio{II}{57}Since the quantities \(x_1\), \(x_2\), \(x_3\ldots x_n\) are functions of the independent variables \(a\), \(a_1\), \(a_2\ldots\), it is clear that if we suppose there are \(\mu\) of these variables, we can regard \(\mu\) of the quantities \(x_1\), \(x_2\), \(x_3\ldots x_n\) as indeterminate, and the other \(n-\mu\) as functions of these. We can find these functions as follows.

Let \(x_1\), \(x_2\), \(x_3\ldots x_\mu\) be given, and set
\[p=(x-x_1)(x-x_2)(x-x_3)\ldots(x-x_\mu).\]
Dividing the equation \(s=0\) by \(p\) gives an equation
\[s'=0\]
whose roots are the quantities \(x_{\mu+1}\), \(x_{\mu+2},\ldots x_n\).

In this equation the coefficients contain the quantities \(a\), \(a_1\), \(a_2\ldots a_{\mu-1}\); so we must express these quantities by means of the quantities \(x_1\), \(x_2\), \(x_3\ldots x_\mu\). The easiest way to do this is to put \(x_1\), \(x_2\), \(x_3\ldots x_\mu\) successively in place of \(x\) in equation (2). For we then have \(\mu\) linear equations in \(a\), \(a_1\), \(a_2\ldots a_{\mu-1}\) that serve to determine them. Substituting these values in the equation \(s'=0\) then gives an equation of degree \(n-\mu\), all of whose coefficients are functions of the quantities \(x_1\), \(x_2\), \(x_3\ldots x_\mu\); so from this equation we can determine the functions \(x_{\mu+1}\), \(x_{\mu+2}\ldots x_n\).

It is not hard to see that, whatever the number \(\mu\) may be, we can always make \(n-\mu\) independent of \(\mu\). By means of equation (7) we can therefore express the sum of any number of functions of the form \(\psi x\) by a definite number of functions of the same form, namely:
\[\psi x_1+\psi x_2+\cdots+\psi x_\mu=C+\varrho-(\psi z_1+\psi z_2+\psi z_3+\cdots+\psi z_\nu)\]
where we have set
\[x_{\mu+k}=z_k\quad\text{and}\quad n-\mu=\nu.\]

We can determine the constant by giving each of the quantities \(x_1\), \(x_2\ldots x_\mu\) a particular value. The formula then becomes
\[\begin{aligned}\psi x_1+\psi x_2+\cdots+\psi x_\mu=\varrho&+\psi x_1'+\psi x_2'+\cdots+\psi x_\mu'\\ -\varrho'&-\psi z_1-\psi z_2-\cdots-\psi z_\nu\\ &+\psi z_1'+\psi z_2'+\cdots+\psi z_\nu'\end{aligned} \tag{8}\]
where \(z_k'\) denotes the value of \(z_k\) when we give the variables \(x_1\), \(x_2,\ldots x_\mu\) the values \(x_1'\), \(x_2'\ldots x_\mu'\).

\NFolio{II}{58}When \(\mu\) is greater than \(\nu\), we can find a much simpler formula. Indeed, suppose we have the following relations among the quantities \(x_1\), \(x_2\ldots x_\mu\):
\[c_1=z_1,\quad c_2=z_2,\quad c_3=z_3,\ldots\quad c_\nu=z_\nu. \tag{9}\]
We also have
\[\psi x_1+\psi x_2+\cdots+\psi x_\mu=c+\varrho\]
or
\[\psi x_1+\psi x_2+\cdots+\psi x_\mu=\varrho-\varrho'+\psi x_1'+\psi x_2'+\cdots+\psi x_\mu'.\]

Among the quantities \(x_1\), \(x_2\ldots x_\mu\), \(\mu-\nu\) are independent variables; the others are functions of these, determined by equations (9). We can therefore set
\[\psi x_{\nu+1}'=0,\quad\psi x_{\nu+2}'=0\ldots\psi x_\mu'=0 \tag{10}\]
and then we have
\[\psi x_1+\psi x_2+\cdots+\psi x_\mu=\varrho-\varrho'+\psi x_1'+\psi x_2'+\cdots+\psi x_\nu'. \tag{11}\]

The quantities \(x_1\), \(x_2\), \(x_3\ldots x_\mu\) are related by equations (9), but since these equations contain \(\mu+\nu\) indeterminates, namely
\[x_1,\quad x_2,\quad x_3\ldots x_\mu,\quad c_1,\quad c_2,\quad c_3\ldots c_\nu\]
it is clear that we can regard the \(\mu\) quantities \(x_1\), \(x_2\), \(x_3\ldots x_\mu\) as variables. The quantities \(x_1'\), \(x_2'\), \(x_3'\ldots x_\nu'\) are determined by equations (10). To find them, let
\[z_k=\varphi_k(x_1,x_2,x_3\ldots x_\mu).\]
We have the equations
\[\begin{gathered}c_1=\varphi_1(x_1',x_2'\ldots x_\mu'),\quad c_2=\varphi_2(x_1',x_2'\ldots x_\mu'),\ldots c_\nu=\varphi_\nu(x_1',x_2'\ldots x_\mu')\\ c_1=\varphi_1(x_1,x_2\ldots x_\mu),\quad c_2=\varphi_2(x_1,x_2\ldots x_\mu),\ldots c_\nu=\varphi_\nu(x_1,x_2\ldots x_\mu).\end{gathered}\]
Now equations (10) give
\[x_{\nu+1}'=\beta_1,\quad x_{\nu+2}'=\beta_2,\ldots x_\mu'=\beta_{\mu-\nu};\]
so substituting these values gives the following \(\nu\) equations:
\[\left\{\begin{aligned}\varphi_1(x_1,x_2\ldots x_\mu)&=\varphi_1(x_1',x_2'\ldots x_\nu',\beta_1,\beta_2\ldots\beta_{\mu-\nu}),\\ \varphi_2(x_1,x_2\ldots x_\mu)&=\varphi_2(x_1',x_2'\ldots x_\nu',\beta_1,\beta_2\ldots\beta_{\mu-\nu}),\\ \varphi_3(x_1,x_2\ldots x_\mu)&=\varphi_3(x_1',x_2'\ldots x_\nu',\beta_1,\beta_2\ldots\beta_{\mu-\nu}),\\ &\Dots\\ \varphi_\nu(x_1,x_2\ldots x_\mu)&=\varphi_\nu(x_1',x_2'\ldots x_\nu',\beta_1,\beta_2\ldots\beta_{\mu-\nu})\end{aligned}\right. \tag{12}\]
which give the values of the quantities \(x_1'\), \(x_2'\), \(x_3'\ldots x_\nu'\).

\NFolio{II}{59}These equations are very complicated; it is simpler to use the following method.

If in equation (7) we suppose \(n=\mu+\nu\) and \(x_{\mu+1}=c_1\), \(x_{\mu+2}=c_2,\ldots x_n=c_\nu\), this equation becomes
\[\psi x_1+\psi x_2+\cdots+\psi x_\mu=C+\varrho\]
where the quantities \(x_1\), \(x_2\ldots x_\mu\) are related by the following equations:
\[\theta x_1=0,\quad\theta x_2=0,\quad\theta x_3=0,\ldots\theta x_\mu=0, \tag{13}\]
\[\theta c_1=0,\quad\theta c_2=0,\quad\theta c_3=0,\ldots\theta c_\nu=0. \tag{14}\]

With this settled, if we set \(x_1=x_1'\), \(x_2=x_2',\ldots x_\nu=x_\nu'\), and \(x_{\nu+1}'=\beta_1\), \(x_{\nu+2}'=\beta_2,\ldots x_\mu'=\beta_{\mu-\nu}\), we have
\[\begin{gathered}C=-\varrho'+\psi x_1'+\psi x_2'+\cdots+\psi x_\nu'\\ \psi x_1+\psi x_2+\cdots+\psi x_\mu=\varrho-\varrho'+\psi x_1'+\psi x_2'+\cdots+\psi x_\nu'\end{gathered}\]
where \(x_1'\), \(x_2'\ldots x_\nu'\) are determined by the equations
\[\theta x_1'=0,\quad\theta x_2'=0,\quad\theta x_3'=0,\ldots\theta x_\nu'=0, \tag{15}\]
\[\theta\beta_1=0,\quad\theta\beta_2=0,\quad\theta\beta_3=0,\ldots\theta\beta_{\mu-\nu}=0, \tag{16}\]
\[\theta c_1=0,\quad\theta c_2=0,\quad\theta c_3=0,\ldots\theta c_\nu=0. \tag{17}\]

Now denoting the function \(s\) by \(\theta_1x\), it is clear that we also have
\[\theta_1x_k'=0,\quad\theta_1\beta_k=0,\quad\theta_1c_k=0\]
provided that \(a\), \(a_1\), \(a_2\ldots a_{\mu-1}\) are determined by equations (16) and (17).

We therefore have
\[\begin{aligned}\theta_1x=&(x-x_1')(x-x_2')(x-x_3')\ldots(x-x_\nu')\\ &\times(x-\beta_1)(x-\beta_2)(x-\beta_3)\ldots(x-\beta_{\mu-\nu})\\ &\times(x-c_1)(x-c_2)(x-c_3)\ldots(x-c_\nu).\end{aligned}\]

Dividing the equation \(\theta_1x=0\) by the product
\[(x-\beta_1)(x-\beta_2)\ldots(x-\beta_{\mu-\nu})(x-c_1)(x-c_2)\ldots(x-c_\nu)\]
gives an equation of degree \(\nu\) whose different roots are the quantities \(x_1'\), \(x_2'\ldots x_\nu'\).

In what precedes, note that if several of the quantities \(\beta_1\), \(\beta_2\), etc. are equal, for example if
\[\beta_1=\beta_2=\ldots=\beta_k\]
\NFolio{II}{60}then in place of the equations
\[\theta_1\beta_1=0,\quad\theta_1\beta_2=0,\ldots\theta_1\beta_k=0\]
we have these:
\[\theta_1\beta_1=0,\quad\theta_1'\beta_1=0,\quad\theta_1''\beta_1=0,\ldots\theta_1^{(k-1)}\beta_1=0.\]

The same holds if some of the quantities \(x_1\), \(x_2\ldots x_\mu\) are equal to one another.

Having thus determined the quantities \(x_1'\), \(x_2'\), \(x_3'\ldots x_\nu'\) as functions of \(c_1\), \(c_2\), \(c_3\ldots c_\nu\), it is clear that we can regard these latter quantities as variables determined by equations (13) and (14). The quantities \(x_1\), \(x_2\ldots x_\mu\) then become independent, and \(x_1'\), \(x_2'\ldots x_\mu'\) become functions of these variables.

\Head{\emph{Application of the preceding theory.}}
I will now clarify the preceding theory by several examples. Let
\[0=\alpha+\alpha_1y.\]
In this case we have \(m=1\), and consequently equation (2) becomes
\[0=q=a+a_1x+a_2x^2+\cdots+a_{n-1}x^{n-1}+x^n=s \tag{18}\]
from which we find by differentiation
\[ydx=\frac{da+xda_1+x^2da_2+\cdots+x^{n-1}da_{n-1}}{\frac{ds}{dx}}\cdot\frac{\alpha}{\alpha_1}. \tag{19}\]

So, denoting \(\int ydx\) by \(\psi x\), equation (7) becomes
\[\psi x_1+\psi x_2+\psi x_3+\cdots+\psi x_n=\varrho\]
where
\[\left\{\begin{aligned}-d\varrho=&\left\{\frac{y_1}{\frac{ds_1}{dx_1}}+\frac{y_2}{\frac{ds_2}{dx_2}}+\frac{y_3}{\frac{ds_3}{dx_3}}+\cdots+\frac{y_n}{\frac{ds_n}{dx_n}}\right\}da\\ +&\left\{\frac{x_1y_1}{\frac{ds_1}{dx_1}}+\frac{x_2y_2}{\frac{ds_2}{dx_2}}+\cdots+\frac{x_ny_n}{\frac{ds_n}{dx_n}}\right\}da_1\\ +&\Dots\\ +&\left\{\frac{x_1^{n-1}y_1}{\frac{ds_1}{dx_1}}+\frac{x_2^{n-1}y_2}{\frac{ds_2}{dx_2}}+\cdots+\frac{x_n^{n-1}y_n}{\frac{ds_n}{dx_n}}\right\}da_{n-1}.\end{aligned}\right. \tag{20}\]

\NFolio{II}{61}Since the number of variables \(x_1\), \(x_2\), \(x_3\ldots x_n\) is the same as the number of quantities \(a\), \(a_1\), \(a_2\ldots a_{n-1}\), all the quantities \(x_1\), \(x_2\ldots x_n\) are independent variables.

From the equation we have just found, we can deduce two formulas that will be of great use in these investigations. First let \(y=x^m\). We have
\[\int ydx=\frac{x^{m+1}}{m+1}=\psi x.\]

Formula (20) thus becomes
\[\begin{aligned}\frac{1}{m+1}(x_1^{m+1}&+x_2^{m+1}+\cdots+x_n^{m+1})\\ &=-\int(P_mda+P_{m+1}da_1+P_{m+2}da_2+\cdots+P_{m+n-1}da_{n-1})\end{aligned} \tag{21}\]
where for short we have set
\[P_m=\frac{x_1^m}{\frac{ds_1}{dx_1}}+\frac{x_2^m}{\frac{ds_2}{dx_2}}+\frac{x_3^m}{\frac{ds_3}{dx_3}}+\cdots+\frac{x_n^m}{\frac{ds_n}{dx_n}}. \tag{22}\]

Now the left-hand side of equation (21) can be expressed by a rational integral function of the quantities \(a\), \(a_1\), \(a_2\ldots a_{n-1}\). Denoting this function, then, by \(\frac{1}{m+1}Q_{m+1}\), it is clear that we have
\[P_{m+k}=-\frac{1}{m+1}\frac{dQ_{m+1}}{da_k}.\]
Setting \(m=0\), we have
\[P_k=-\frac{dQ_1}{da_k}.\]

Now \(Q_1=x_1+x_2+x_3+\cdots+x_n=-a_{n-1}\). So the function \(Q_1\) contains only the variable \(a_{n-1}\). Consequently we have
\[P_0=0,\quad P_1=0,\quad P_2=0,\ldots P_{n-2}=0,\quad P_{n-1}=1.\]

Now let \(y=\frac{1}{(x-\alpha)^m}\). We have
\[\int ydx=-\frac{1}{m-1}\cdot\frac{1}{(x-\alpha)^{m-1}}=\psi x;\]
so
\[\begin{aligned}&\frac{1}{m-1}\left(\frac{1}{(x_1-\alpha)^{m-1}}+\frac{1}{(x_2-\alpha)^{m-1}}+\cdots+\frac{1}{(x_n-\alpha)^{m-1}}\right)\\ &=\int(P_m^{(0)}da+P_m^{(1)}da_1+P_m^{(2)}da_2+\cdots+P_m^{(n-1)}da_{n-1})\end{aligned}\]
where for short we have set \NFolio{II}{62}\[P_m^{(k)}=\frac{x_1^k}{(x_1-\alpha)^m\frac{ds_1}{dx_1}}+\frac{x_2^k}{(x_2-\alpha)^m\frac{ds_2}{dx_2}}+\cdots+\frac{x_n^k}{(x_n-\alpha)^m\frac{ds_n}{dx_n}}.\]
If we set
\[\frac{1}{(x_1-\alpha)^{m-1}}+\frac{1}{(x_2-\alpha)^{m-1}}+\cdots+\frac{1}{(x_n-\alpha)^{m-1}}=Q_{m-1}'\]
we have
\[P_m^{(k)}=\frac{1}{m-1}\cdot\frac{dQ_{m-1}'}{da_k}.\]

If \(m=1\), this equation breaks down. Now in this case we have
\[\int ydx=\log(x-\alpha)\]
so if we set
\[t=(x_1-\alpha)(x_2-\alpha)\ldots(x_n-\alpha)=(-1)^n(a+a_1\alpha+a_2\alpha^2+\cdots+a_{n-1}\alpha^{n-1}+\alpha^n)\]
we have
\[P_1^{(k)}=-\frac{dt}{da_k}\cdot\frac{1}{t}=-\frac{\alpha^k}{a+a_1\alpha+a_2\alpha^2+\cdots+a_{n-1}\alpha^{n-1}+\alpha^n}.\]

In equation (20) the function \(\varrho\) is in general a logarithmic and algebraic function, but we can always establish relations among the quantities \(x_1\), \(x_2\), etc. that make this quantity equal to zero.

Indeed, let
\[0=\delta+\delta_1x+\delta_2x^2+\cdots+\alpha_1(a+a_1x+a_2x^2+\cdots+a_{\mu-1}x^{\mu-1}+x^\mu)=s.\]
Differentiating gives
\[0=\left(\frac{ds}{dx}\right)dx+\alpha_1(da+xda_1+x^2da_2+\cdots+x^{\mu-1}da_{\mu-1})\]
so
\[ydx=\frac{\alpha(da+xda_1+x^2da_2+\cdots+x^{\mu-1}da_{\mu-1})}{\frac{ds}{dx}}\]
and
\[\psi x_1+\psi x_2+\cdots+\psi x_n=\varrho\]
where \(\varrho\) is in general an integral function that vanishes when the degree of \(\alpha\) is less than that of \(\alpha_1\). In this case, then, we have
\[\psi x_1+\psi x_2+\cdots+\psi x_n=C. \tag{23}\]

The quantities \(x_1\), \(x_2\), \(x_3\ldots x_n\) are related by the equations
\[a+a_1x_1+a_2x_1^2+\cdots+a_{\mu-1}x_1^{\mu-1}+x_1^\mu=\frac{fx_1}{\varphi x_1}\]
\NFolio{II}{63}\[\begin{gathered}a+a_1x_2+a_2x_2^2+\cdots+a_{\mu-1}x_2^{\mu-1}+x_2^\mu=\frac{fx_2}{\varphi x_2},\\ \Dots\\ a+a_1x_n+a_2x_n^2+\cdots+a_{\mu-1}x_n^{\mu-1}+x_n^\mu=\frac{fx_n}{\varphi x_n}\end{gathered}\]
where for short we have set
\[\alpha_1=\varphi x,\quad\text{and}\quad-(\delta+\delta_1x+\delta_2x^2+\cdots+\delta_{n-1}x^{n-1})=fx.\]

Setting \(x_1=x_1'\), \(x_2=x_2'\), etc. in equation (23), we have
\[\psi x_1+\psi x_2+\cdots+\psi x_n=\psi x_1'+\psi x_2'+\cdots+\psi x_n'.\]

In this equation we can regard \(\delta\), \(\delta_1\), etc. as variables; consequently we can regard \(x_1\), \(x_2\), \(x_3\ldots\) as independent variables, and arrange that \(\psi x_n'=0\), \(\psi x_{n-1}'=0\ldots\psi x_{\mu+1}'=0\).

We therefore have the formula
\[\psi x_1+\psi x_2+\cdots+\psi x_n=\psi x_1'+\psi x_2'+\cdots+\psi x_\mu'. \tag{24}\]

Let, for example, \(\alpha=1\), \(\alpha_1=x\). We have \(\psi x=-\int\frac{dx}{x}=-\log x\),
\[\begin{gathered}0=\delta+ax+a_1x^2+\cdots+a_{\mu-1}x^\mu+x^{\mu+1},\\ \delta=(-1)^{\mu+1}x_1x_2x_3\ldots x_{\mu+1},\\ \delta=(-1)^{\mu+1}x_1'x_2'x_3'\ldots x_{\mu+1}';\end{gathered}\]
so if we set \(x_2'=x_3'=\cdots=x_{\mu+1}'=1\), we have
\[x_1'=x_1x_2x_3\ldots x_{\mu+1};\]
consequently
\[\log x_1+\log x_2+\cdots+\log x_{\mu+1}=\log(x_1x_2x_3\ldots x_{\mu+1})\]
as we know.

Now let \(\alpha=1\), \(\alpha_1=1+x^2\). We have
\[\begin{gathered}\psi x=-\operatorname{arc\,tang}x,\\ 0=\delta+\delta_1x_1+(1+x_1^2)(a+x_1),\\ 0=\delta+\delta_1x_2+(1+x_2^2)(a+x_2),\\ 0=\delta+\delta_1x_3+(1+x_3^2)(a+x_3),\\ \operatorname{arc\,tang}x_1+\operatorname{arc\,tang}x_2+\operatorname{arc\,tang}x_3=C;\\ x_1x_2x_3=-\delta-a;\quad x_1+x_2+x_3=-a;\quad x_1x_2+x_1x_3+x_2x_3=\delta_1+1;\end{gathered}\]
so \NFolio{II}{64}\[\left\{\begin{aligned}&x_1+x_2+x_3-x_1x_2x_3=\delta\\ &x_1x_2+x_1x_3+x_2x_3-1=\delta_1.\end{aligned}\right. \tag{25}\]

To determine \(C\), let \(x_3=x_2'\), \(x_2=-x_2'\), \(x_1=x_1'\). We have
\[C=\operatorname{arc\,tang}x_1',\quad x_1'+x_1'(x_2')^2=\delta,\quad 1+(x_2')^2=-\delta_1.\]
Eliminating \(x_2'\) from the last two equations gives
\[-\frac{\delta}{\delta_1}=x_1';\]
now equations (25) give
\[-\frac{\delta}{\delta_1}=\frac{x_1+x_2+x_3-x_1x_2x_3}{1-x_1x_2-x_1x_3-x_2x_3}\]
so, substituting, we have
\[\operatorname{arc\,tang}x_1+\operatorname{arc\,tang}x_2+\operatorname{arc\,tang}x_3=\operatorname{arc\,tang}\frac{x_1+x_2+x_3-x_1x_2x_3}{1-x_1x_2-x_1x_3-x_2x_3}.\]

\ShortRule
To find the value of \(d\varrho\), we must, as we have seen, express in terms of \(a\), \(a_1\), \(a_2\ldots\) symmetric functions of \(x_1\), \(x_2\ldots x_n\) of the form
\[\frac{fx_1}{\frac{ds_1}{dx_1}}+\frac{fx_2}{\frac{ds_2}{dx_2}}+\cdots+\frac{fx_n}{\frac{ds_n}{dx_n}};\]
but since this is generally very laborious by the ordinary methods, I will develop a few formulas that are of great use in these investigations and can be deduced from the preceding theory.

In what precedes, let \(y\) be a rational function \(fx\). We have \(m=1\), and consequently
\[0=q=a+a_1x+a_2x^2+\cdots+a_nx^n=s=\varphi x\]
from which we find by differentiation
\[fx.dx=-\frac{da+xda_1+x^2da_2+\cdots+x^nda_n}{\varphi'x}fx\]
so equation (20) becomes \NFolio{II}{65}\[\begin{gathered}\int fx_1.dx_1+\int fx_2.dx_2+\int fx_3.dx_3+\cdots+\int fx_n.dx_n=\varrho,\quad\text{where}\\ \begin{aligned}-d\varrho=&da\left(\frac{fx_1}{\varphi'x_1}+\frac{fx_2}{\varphi'x_2}+\cdots+\frac{fx_n}{\varphi'x_n}\right)\\ +&da_1\left(\frac{x_1.fx_1}{\varphi'x_1}+\frac{x_2.fx_2}{\varphi'x_2}+\cdots+\frac{x_n.fx_n}{\varphi'x_n}\right)\\ +&\Dots\\ +&da_n\left(\frac{x_1^n.fx_1}{\varphi'x_1}+\frac{x_2^n.fx_2}{\varphi'x_2}+\cdots+\frac{x_n^n.fx_n}{\varphi'x_n}\right).\end{aligned}\end{gathered}\]

With this settled, let
\[\int fxdx=\psi x+\sum A\log(x-\delta).\]
We have
\[\varrho=\psi x_1+\psi x_2+\cdots+\psi x_n+\sum A\log(x_1-\delta)(x_2-\delta)(x_3-\delta)\ldots(x_n-\delta).\]

The quantity \(\psi x_1+\psi x_2+\cdots+\psi x_n\) is a symmetric function of \(x_1\), \(x_2\), \(x_3\ldots x_n\); so we can express this function by a rational function of \(a\), \(a_1\), \(a_2\ldots a_n\). Let \(p\) be this function. The quantity \((x_1-\delta)(x_2-\delta)\ldots(x_n-\delta)\) is the same as \((-1)^n\frac{\varphi\delta}{a_n}\); so we have
\[\varrho=p+\sum A(\log\varphi\delta-\log a_n)\]
from which we find
\[\frac{d\varrho}{da_m}=\frac{dp}{da_m}+\sum A\left[\frac{1}{\varphi\delta}\cdot\frac{d\varphi\delta}{da_m}-\frac{1}{a_n}\cdot\frac{da_n}{da_m}\right].\]
We also have
\[\frac{d\varrho}{da_m}=-\left(\frac{x_1^m.fx_1}{\varphi'x_1}+\frac{x_2^m.fx_2}{\varphi'x_2}+\cdots+\frac{x_n^m.fx_n}{\varphi'x_n}\right);\]
so
\[Q_m=\frac{x_1^mfx_1}{\varphi'x_1}+\frac{x_2^mfx_2}{\varphi'x_2}+\cdots+\frac{x_n^mfx_n}{\varphi'x_n}=-\frac{dp}{da_m}-\sum A\left[\frac{1}{\varphi\delta}\cdot\frac{d\varphi\delta}{da_m}-\frac{1}{a_n}\cdot\frac{da_n}{da_m}\right].\]
Now \(\frac{d\varphi\delta}{da_m}=\delta^m\), so
\[\frac{x_1^mfx_1}{\varphi'x_1}+\frac{x_2^mfx_2}{\varphi'x_2}+\cdots+\frac{x_n^mfx_n}{\varphi'x_n}=-\frac{dp}{da_m}-\sum\frac{A\delta^m}{\varphi\delta}+\sum\frac{A}{a_n}(\frac{1}{2}\pm\frac{1}{2}). \tag{26}\]
The sign \(+\) is used if \(m=n\), and the sign \(-\) if \(m<n\).

If we set \(m=0\), we have
\[\frac{fx_1}{\varphi'x_1}+\frac{fx_2}{\varphi'x_2}+\cdots+\frac{fx_n}{\varphi'x_n}=-\frac{dp}{da}-\sum\frac{A}{\varphi\delta}.\]

From equation (26) we easily deduce this one:
\[\frac{Fx_1.fx_1}{\varphi'x_1}+\frac{Fx_2.fx_2}{\varphi'x_2}+\frac{Fx_3.fx_3}{\varphi'x_3}+\cdots+\frac{Fx_n.fx_n}{\varphi'x_n}\tag{27}\]
\NFolio{II}{66}\[=-\beta\frac{dp}{da}-\beta_1\frac{dp}{da_1}-\beta_2\frac{dp}{da_2}-\cdots-\beta_n\frac{dp}{da_n}-\sum\frac{A.F\delta}{\varphi\delta}+\frac{\beta_n}{a_n}\sum A\]
where \(F(x)=\beta+\beta_1x+\beta_2x^2+\cdots+\beta_nx^n\).

Setting \(fx=1\), we have \(\psi x=x\), so
\[p=x_1+x_2+x_3+\cdots+x_n=-\frac{a_{n-1}}{a_n},\quad A=0;\]
so
\[\frac{Fx_1}{\varphi'x_1}+\frac{Fx_2}{\varphi'x_2}+\cdots+\frac{Fx_n}{\varphi'x_n}=\frac{\beta_{n-1}}{a_n}-\frac{\beta_na_{n-1}}{a_n^2}.\]

It follows that
\[\frac{x_1^m}{\varphi'x_1}+\frac{x_2^m}{\varphi'x_2}+\cdots+\frac{x_n^m}{\varphi'x_n}=0 \tag{28}\]
if \(m\) is less than \(n-1\); that
\[\frac{x_1^{n-1}}{\varphi'x_1}+\frac{x_2^{n-1}}{\varphi'x_2}+\cdots+\frac{x_n^{n-1}}{\varphi'x_n}=\frac{1}{a_n} \tag{29}\]
and that
\[\frac{x_1^n}{\varphi'x_1}+\frac{x_2^n}{\varphi'x_2}+\cdots+\frac{x_n^n}{\varphi'x_n}=-\frac{a_{n-1}}{a_n^2}. \tag{30}\]

If we set \(fx=\frac{1}{x-\delta}\), we have \(p=0\), \(A=1\), so
\[\frac{Fx_1}{(x_1-\delta)\varphi'x_1}+\frac{Fx_2}{(x_2-\delta)\varphi'x_2}+\cdots+\frac{Fx_n}{(x_n-\delta)\varphi'x_n}=\frac{\beta_n}{a_n}-\frac{F\delta}{\varphi\delta}. \tag{31}\]

Differentiating this equation \(m\) times in succession with respect to \(\delta\) gives
\[\frac{Fx_1}{(x_1-\delta)^{m+1}\varphi'x_1}+\frac{Fx_2}{(x_2-\delta)^{m+1}\varphi'x_2}+\cdots+\frac{Fx_n}{(x_n-\delta)^{m+1}\varphi'x_n}=-\frac{1}{\Gamma(m+1)}\cdot\frac{d^m\left(\frac{F\delta}{\varphi\delta}\right)}{(d\delta)^m} \tag{32}\]
or, expanding the right-hand side of this equation,
\[\left\{\begin{gathered}\frac{Fx_1}{(x_1-\delta)^{m+1}\varphi'x_1}+\frac{Fx_2}{(x_2-\delta)^{m+1}\varphi'x_2}+\cdots+\frac{Fx_n}{(x_n-\delta)^{m+1}\varphi'x_n}=\\ -\frac{1}{\Gamma(m+1)}\left\{\frac{d^m\left(\frac{1}{\varphi\delta}\right)}{d\delta^m}F\delta+m\frac{d^{m-1}\left(\frac{1}{\varphi\delta}\right)}{d\delta^{m-1}}\cdot\frac{dF\delta}{d\delta}+\cdots+\frac{m(m-1)\ldots(n+1)}{1.2.3\ldots(m-n)}\cdot\frac{d^nF\delta}{d\delta^n}\cdot\frac{d^{m-n}\left(\frac{1}{\varphi\delta}\right)}{d\delta^{m-n}}\right\}.\end{gathered}\right. \tag{33}\]

For example, if \(m=1\), we have
\[\frac{Fx_1}{(x_1-\delta)^2.\varphi'x_1}+\frac{Fx_2}{(x_2-\delta)^2.\varphi'x_2}+\cdots+\frac{Fx_n}{(x_n-\delta)^2.\varphi'x_n}=-\frac{F'\delta}{\varphi\delta}+\frac{F\delta.\varphi'\delta}{(\varphi\delta)^2}.\]

\ShortRule
\PaperStart{II-11}{2}{II, XI. Generating functions and their determining functions}{1}
\NFolio{II}{67}\PaperNo{XI.}
\PaperTitle{On generating functions and their determining functions}
\ShortRule
Let \(\varphi(x, y, z\ldots)\) be any function of several variables \(x, y, z\ldots\). We can always find a function \(f(u, v, p\ldots)\) such that
\[\varphi(x, y, z\ldots)=\int e^{xu+yv+zp+\cdots}f(u, v, p\ldots)du dv dp.\tag{1}\]
In this equation I will call \(\varphi\) the generating function of \(f\), and \(f\) the determining function of \(\varphi\), and I will use the following notation:
\[\left\{\begin{aligned}\varphi(x, y, z\ldots)&=\mathrm{fg} f(u, v, p\ldots)\\ f(u, v, p\ldots)&=\mathrm{D}\varphi(x, y, z\ldots).\end{aligned}\right.\tag{2}\]

With this settled, consider first functions of a single variable, and let
\[\varphi x=\int e^{vx}fv.dv.\tag{3}\]
We have
\[\begin{aligned}\varphi x&=\mathrm{fg}.fv,\\ fv&=\mathrm{D}\varphi x.\end{aligned}\tag{4}\]

Likewise, let
\[\varphi_1x=\int e^{xv}f_1v.dv.\]
We have
\[\varphi x+\varphi_1x=\int e^{xv}(fv+f_1v)dv\]
so
\[\mathrm{D}(\varphi x+\varphi_1x)=fv+f_1v;\]
\NFolio{II}{68}now \(fv=\mathrm{D}\varphi x\), \(f_1v=\mathrm{D}\varphi_1x\), so
\[\mathrm{D}(\varphi x+\varphi_1x)=\mathrm{D}\varphi x+\mathrm{D}\varphi_1x.\]

In general we have
\[\mathrm{D}(\varphi x+\varphi_1x+\varphi_2x+\varphi_3x+\cdots)=\mathrm{D}\varphi x+\mathrm{D}\varphi_1x+\mathrm{D}\varphi_2x+\mathrm{D}\varphi_3x+\cdots\tag{5}\]
and so also
\[\mathrm{fg}(fv+f_1v+f_2v+\cdots)=\mathrm{fg}fv+\mathrm{fg}f_1v+\mathrm{fg}f_2v+\cdots,\tag{6}\]
\[\left\{\begin{aligned}\mathrm{D}(a\varphi x)&=a\mathrm{D}\varphi x,\\ \mathrm{fg}(afv)&=a.\mathrm{fg}fv.\end{aligned}\right.\tag{7}\]

Putting \(x+\alpha\) in place of \(x\), we have
\[\varphi(x+\alpha)=\int e^{xv}e^{\alpha v}fv.dv\]
so
\[\left\{\begin{aligned}&\mathrm{D}\varphi(x+\alpha)=e^{\alpha v}\mathrm{D}\varphi x,\\ &\mathrm{fg}(e^{\alpha v}\mathrm{D}\varphi x)=\varphi(x+\alpha)=\mathrm{fg}(e^{\alpha v}fv).\end{aligned}\right.\tag{8}\]

Differentiating equation (3) gives
\[\frac{d\varphi x}{dx}=\int e^{xv}vfv.dv\]
so
\[\left\{\begin{aligned}&\mathrm{D}\left(\frac{d\varphi x}{dx}\right)=vfv=v\mathrm{D}\varphi x,\\ &\mathrm{fg}(vfv)=\mathrm{fg}(v\mathrm{D}\varphi x)=\frac{d\varphi x}{dx}.\end{aligned}\right.\tag{9}\]
In the same way, differentiating equation (3) \(n\) times in succession gives
\[\frac{d^n\varphi x}{dx^n}=\int e^{vx}v^nfv.dv\]
so
\[\left\{\begin{aligned}&\mathrm{D}\left(\frac{d^n\varphi x}{dx^n}\right)=v^n.fv=v^n.\mathrm{D}\varphi x,\\ &\mathrm{fg}(v^nfv)=\mathrm{fg}(v^n\mathrm{D}\varphi x)=\frac{d^n\varphi x}{dx^n}.\end{aligned}\right.\tag{10}\]
Likewise:
\[\left\{\begin{aligned}&\mathrm{D}(\int^n\varphi xdx^n)=v^{-n}fv=v^{-n}\mathrm{D}\varphi x,\\ &\mathrm{fg}(v^{-n}fv)=\mathrm{fg}(v^{-n}\mathrm{D}\varphi x)=\int^n\varphi xdx^n.\end{aligned}\right.\tag{11}\]
Taking the finite difference of equation (3) \(n\) times in succession gives
\[\Delta_\alpha^n\varphi x=\int e^{vx}(e^{v\alpha}-1)^nfv.dv\]
\NFolio{II}{69}with \(\alpha\) denoting the increment of \(x\); so
\[\left\{\begin{aligned}&\mathrm{D}\Delta_\alpha^n\varphi x=(e^{v\alpha}-1)^nfv,\\ &\mathrm{fg}[(e^{v\alpha}-1)^nfv]=\Delta_\alpha^n\varphi x,\\ &\mathrm{D}\sum_\alpha^n(\varphi x)=(e^{v\alpha}-1)^{-n}fv,\\ &\mathrm{fg}[(e^{v\alpha}-1)^{-n}fv]=\sum_\alpha^n\varphi x.\end{aligned}\right.\tag{12}\]

In the same way we find
\[\left\{\begin{aligned}&\mathrm{D}[\Delta_\alpha^n\Delta_{\alpha'}^{n'}\Delta_{\alpha''}^{n''}\ldots d^m\varphi(x+\beta)]=e^{v\beta}v^m(e^{v\alpha}-1)^n(e^{v\alpha'}-1)^{n'}(e^{v\alpha''}-1)^{n''}\ldots fv,\\ &\mathrm{fg}[e^{v\beta}v^m(e^{v\alpha}-1)^n(e^{v\alpha'}-1)^{n'}(e^{v\alpha''}-1)^{n''}\ldots fv]=\Delta_\alpha^n\Delta_{\alpha'}^{n'}\Delta_{\alpha''}^{n''}\ldots d^m\varphi(x+\beta).\end{aligned}\right.\tag{13}\]

Let, in general,
\[\delta(\varphi x)=A_{n,\alpha}\frac{d^n\varphi(x+\alpha)}{dx^n}+A_{n',\alpha'}\frac{d^{n'}\varphi(x+\alpha')}{dx^{n'}}+\cdots.\tag{14}\]
We have
\[\delta(\varphi x)=\int e^{vx}fv(A_{n,\alpha}v^ne^{v\alpha}+A_{n',\alpha'}v^{n'}e^{v\alpha'}+\cdots)dv\]
so
\[\mathrm{D}(\delta\varphi x)=fv(A_{n,\alpha}v^ne^{v\alpha}+A_{n',\alpha'}v^{n'}e^{v\alpha'}+\cdots).\]
Let
\[A_{n,\alpha}v^ne^{v\alpha}+A_{n',\alpha'}v^{n'}e^{v\alpha'}+\cdots=\psi v.\tag{15}\]
We have
\[\mathrm{D}(\delta\varphi x)=\psi v.fv=\psi v.\mathrm{D}\varphi x.\tag{16}\]
Likewise, let
\[\left\{\begin{aligned}&\mathrm{D}(\delta_1\varphi x)=\psi_1v.\mathrm{D}\varphi x,\\ &\mathrm{D}(\delta_2\varphi x)=\psi_2v.\mathrm{D}\varphi x,\\ &\Dots\\ &\mathrm{D}(\delta_\mu\varphi x)=\psi_\mu v.\mathrm{D}\varphi x.\end{aligned}\right.\tag{17}\]
We easily find
\[\begin{aligned}\mathrm{D}(\delta\delta_1\varphi x)&=\psi v.\psi_1v.fv,\\ \mathrm{D}(\delta\delta_1\delta_2\varphi x)&=\psi v.\psi_1v.\psi_2v.fv\end{aligned}\]
and in general
\[\left\{\begin{aligned}&\mathrm{D}(\delta\delta_1\delta_2\ldots\delta_\mu\varphi x)=\psi v.\psi_1v.\psi_2v\ldots\psi_\mu v.fv,\\ &\mathrm{D}(\delta^n\varphi x)=(\psi v)^n.\mathrm{D}\varphi x,\\ &\mathrm{D}(\delta^n\delta_1^{n_1}\delta_2^{n_2}\ldots\delta_\mu^{n_\mu}\varphi x)=(\psi v)^n(\psi_1v)^{n_1}(\psi_2v)^{n_2}\ldots(\psi_\mu v)^{n_\mu}\mathrm{D}\varphi x,\\ &\mathrm{fg}[(\psi v)^n(\psi_1v)^{n_1}\ldots(\psi_\mu v)^{n_\mu}\mathrm{D}\varphi x]=\delta^n\delta_1^{n_1}\ldots\delta_\mu^{n_\mu}\varphi x.\end{aligned}\right.\tag{18}\]

\NFolio{II}{70}\Head{\emph{Application of the preceding theory.}}
The preceding theory of generating functions is very fruitful for expanding functions in series.

Suppose, for example, that we want to expand \(\varphi(x+\alpha)\) in the derivatives of \(\varphi x\). The determining function of \(\varphi(x+\alpha)\) is \(e^{v\alpha}fv\), and that of \(\frac{d^n\varphi x}{dx^n}\) is \(v^nfv\). So all we have to do is expand \(e^{v\alpha}\) in terms of the form \(A_nv^n\); now we have
\[e^{v\alpha}=1+v\alpha+\frac{v^2}{1.2}\alpha^2+\frac{v^3}{1.2.3}\alpha^3+\cdots+\frac{v^n}{1.2.3\ldots n}\alpha^n+\cdots\]
so
\[e^{v\alpha}fv=fv+\alpha vfv+\frac{\alpha^2}{1.2}v^2fv+\frac{\alpha^3}{1.2.3}v^3fv+\cdots.\]
Taking the generating function of each side of this equation and noting that \(\mathrm{fg}(e^{v\alpha}fv)=\varphi(x+\alpha)\), and \(\mathrm{fg}(v^nfv)=\frac{d^n\varphi x}{dx^n}\), we have
\[\varphi(x+\alpha)=\varphi x+\alpha\frac{d\varphi x}{dx}+\frac{\alpha^2}{1.2}\cdot\frac{d^2\varphi x}{dx^2}+\cdots\]
as we know.

Suppose in general that we have any relation among several functions of the form \(\psi v\), \(\psi_1v,\ldots\) etc., made up of terms of the form
\[A_{n,n_1,n_2\ldots n_\mu}(\psi v)^n(\psi_1v)^{n_1}\ldots(\psi_\mu v)^{n_\mu}\]
and denote this relation by
\[\sum A_{n,n_1,n_2\ldots n_\mu}(\psi v)^n(\psi_1v)^{n_1}\ldots(\psi_\mu v)^{n_\mu}=0.\tag{19}\]
Multiplying by \(fv\) and taking the generating function gives
\[\sum A_{n,n_1,n_2\ldots n_\mu}\mathrm{fg}[fv.(\psi v)^n(\psi_1v)^{n_1}\ldots(\psi_\mu v)^{n_\mu}]=0;\]
that is,
\[\sum A_{n,n_1,n_2\ldots n_\mu}\delta^n\delta_1^{n_1}\delta_2^{n_2}\ldots\delta_\mu^{n_\mu}\varphi x=0.\tag{20}\]
This equation expresses a general relation among the different operations denoted by the letters \(\delta,\penalty300 \delta_1,\penalty300 \delta_2,\ldots\).

\emph{Problem} I. Let \(\delta\varphi x=\varphi(x+\alpha)+a\varphi x\), and let us seek to expand \(\delta^n\varphi x\) in terms of the form \(A_m\varphi(x+m\alpha)\). Since the determining function of \(\varphi(x+\alpha)\) is \(e^{v\alpha}fv\), and that of \(\varphi x\) is \(fv\), it is clear that \NFolio{II}{71}\[\mathrm{D}\delta\varphi x=(e^{v\alpha}+a)fv\]
so
\[\mathrm{D}\delta^n\varphi x=(e^{v\alpha}+a)^nfv;\]
since we likewise have \(\mathrm{D}\varphi(x+m\alpha)=e^{vm\alpha}fv\), we must expand \((e^{v\alpha}+a)^n\) in powers of \(e^{v\alpha}\). Now we have
\[(a+e^{v\alpha})^n=a^n+na^{n-1}e^{v\alpha}+\frac{n(n-1)}{2}a^{n-2}e^{2v\alpha}+\cdots\]
so
\[\delta^n\varphi x=a^n\varphi x+na^{n-1}\varphi(x+\alpha)+\frac{n(n-1)}{2}a^{n-2}\varphi(x+2\alpha)+\cdots.\]
We also have
\[(a+e^{v\alpha})^n=e^{nv\alpha}+nae^{(n-1)v\alpha}+\frac{n(n-1)}{2}a^2e^{(n-2)v\alpha}+\cdots\]
so
\[\delta^n\varphi x=\varphi(x+n\alpha)+na\varphi[x+(n-1)\alpha]+\frac{n(n-1)}{2}a^2\varphi[x+(n-2)\alpha]+\cdots.\]
Setting \(a=-1\), we have \(\delta^n\varphi x=\Delta_\alpha^n\varphi x\), so
\[\Delta_\alpha^n\varphi x=\varphi(x+n\alpha)-n\varphi[x+(n-1)\alpha]+\frac{n(n-1)}{2}\varphi[x+(n-2)\alpha]-\cdots.\]

\emph{Problem} II. Let \(\delta\varphi x=\varphi(x+\alpha)+a\varphi x\), \(\delta_1\varphi x=\varphi(x+\alpha_1)+a_1\varphi x\), and let us seek to express the operation \(\delta_1^n\) in terms of \(\delta^m\). We have
\[\mathrm{D}\delta^m\varphi x=(e^{v\alpha}+a)^mfv,\quad \mathrm{D}\delta_1^n\varphi x=(e^{v\alpha_1}+a_1)^nfv.\]
So we must express \((e^{v\alpha_1}+a_1)^n\) in terms of the form \(A_m(e^{v\alpha}+a)^m\). Let \(e^{v\alpha_1}+a_1=y\), \(e^{v\alpha}+a=z\). We have
\[e^v=(y-a_1)^{\frac{1}{\alpha_1}}=(z-a)^{\frac{1}{\alpha}};\]
so
\[\begin{aligned}y&=a_1+(z-a)^{\frac{\alpha_1}{\alpha}},\\ y^n&=\left(a_1+(z-a)^{\frac{\alpha_1}{\alpha}}\right)^n,\\ y^n&=\sum A_mz^m\end{aligned}\]
and hence
\[\delta_1^n\varphi x=\sum A_m\delta^m\varphi x.\]

Let, for example, \(\alpha_1=\alpha\). We have
\[y^n=(a_1-a+z)^n=(a_1-a)^n+n(a_1-a)^{n-1}z+\cdots=z^n+n(a_1-a)z^{n-1}+\cdots\]
so
\[\delta_1^n\varphi x=(a_1-a)^n\varphi x+n(a_1-a)^{n-1}\delta\varphi x+\frac{n(n-1)}{2}(a_1-a)^{n-2}\delta^2\varphi x+\cdots\]
\NFolio{II}{72}\[\delta_1^n\varphi x=\delta^n\varphi x+n(a_1-a)\delta^{n-1}\varphi x+\frac{n(n-1)}{2}(a_1-a)^2\delta^{n-2}\varphi x+\cdots.\]
Setting \(a_1=0\), we have \(\delta_1^n\varphi x=\varphi(x+n\alpha)\), so
\[\varphi(x+n\alpha)=\delta^n\varphi x-na\delta^{n-1}\varphi x+\frac{n(n-1)}{2}a^2\delta^{n-2}\varphi x-\cdots;\]
if \(a=-1\), we have
\[\varphi(x+n\alpha)=\Delta_\alpha^n\varphi x+n\Delta_\alpha^{n-1}\varphi x+\frac{n(n-1)}{2}\Delta_\alpha^{n-2}\varphi x+\cdots.\]

\emph{Problem} III. Let \(\delta\varphi x=\varphi(x+\alpha)-a\varphi x\) and \(\delta_1\varphi x=c\varphi x+k\frac{d\varphi x}{dx}\), and let us seek to determine \(\delta_1^n\) from \(\delta\). We have
\[\mathrm{D}\delta_1\varphi x=(c+kv)fv\]
so
\[\mathrm{D}\delta_1^n\varphi x=(c+kv)^nfv.\]
Now
\[\mathrm{D}\delta\varphi x=(e^{v\alpha}-a)fv;\]
so we must expand \((c+kv)^n\) in powers of \(e^{v\alpha}-a\). Let \(c+kv=y\), \(e^{v\alpha}-a=z\). We have
\[\begin{gathered}v=\frac{1}{\alpha}\log(z+a),\quad y=c+\frac{k}{\alpha}\log(z+a).\\ y=c+\frac{k}{\alpha}\log a+\frac{k}{\alpha}\left(\frac{z}{a}-\frac{1}{2}\frac{z^2}{a^2}+\frac{1}{3}\frac{z^3}{a^3}-\cdots\right),\\ y^n=\left[c+\frac{k}{\alpha}\log a+\frac{k}{\alpha}\left(\frac{z}{a}-\frac{1}{2}\frac{z^2}{a^2}+\frac{1}{3}\frac{z^3}{a^3}-\cdots\right)\right]^n=\sum A_mz^m\end{gathered}\]
so
\[\delta_1^n\varphi x=\sum A_m\delta^m\varphi x.\]

Let \(c=0\), \(a=1\), \(k=1\). We have \(\delta_1^n\varphi x=\frac{d^n\varphi x}{dx^n}\), so
\[\frac{d^n\varphi x}{dx^n}=\sum A_m.\Delta_\alpha^m\varphi x\]
where
\[\sum A_mz^m=\frac{1}{\alpha^n}(z-\frac{1}{2}z^2+\frac{1}{3}z^3-\cdots)^n;\]
setting \(n=1\), we have
\[\frac{d\varphi x}{dx}=\frac{1}{\alpha}(\Delta\varphi x-\frac{1}{2}\Delta^2\varphi x+\frac{1}{3}\Delta^3\varphi x-\cdots).\]

\emph{Problem} IV. Expand the function \(\varphi(x+\alpha)\) in terms of the form
\[\frac{d^n\varphi(x+n\beta)}{dx^n}.\]
\NFolio{II}{73}We have \(\mathrm{D}\varphi(x+\alpha)=e^{\alpha v}fv\), and \(\mathrm{D}\frac{d^n\varphi(x+n\beta)}{dx^n}=e^{n\beta v}v^nfv\). So we have to expand \(e^{\alpha v}\) in powers of \(ve^{\beta v}\). Now we have (Legendre, Exerc. de calc. int., vol. 2, p. 234)
\[b^v=1+lb.vc^v+lb(lb-2lc)\frac{(v.c^v)^2}{2}+lb(lb-3lc)^2\frac{(v.c^v)^3}{2.3}+\cdots.\]
Let \(b=e^\alpha\), \(c=e^\beta\). We have \(lb=\alpha\), \(lc=\beta\), so
\[e^{\alpha v}=1+\alpha ve^{\beta v}+\alpha(\alpha-2\beta)\frac{v^2e^{2\beta v}}{2}+\alpha(\alpha-3\beta)^2\frac{v^3.e^{3\beta v}}{2.3}+\cdots\]
and hence
\[\begin{aligned}\varphi(x+\alpha)=\varphi x+\alpha\frac{d\varphi(x+\beta)}{dx}&+\frac{\alpha(\alpha-2\beta)}{2}\cdot\frac{d^2\varphi(x+2\beta)}{dx^2}+\frac{\alpha(\alpha-3\beta)^2}{2.3}\cdot\frac{d^3\varphi(x+3\beta)}{dx^3}+\cdots\\ &+\frac{\alpha(\alpha-n\beta)^{n-1}}{1.2.3\ldots n}\cdot\frac{d^n\varphi(x+n\beta)}{dx^n}+\cdots.\end{aligned}\]
Setting \(x=0\), and then writing \(x\) in place of \(\alpha\), we have
\[\varphi x=\varphi(0)+x\varphi'(\beta)+\frac{x(x-2\beta)}{2}\varphi''(2\beta)+\frac{x(x-3\beta)^2}{2.3}\varphi'''(3\beta)+\cdots.\]

Let \(\varphi x=x^m\). We have \(\varphi(x+n\beta)=(x+n\beta)^m\), so
\[\varphi^{(n)}(x+n\beta)=m(m-1)(m-2)\ldots(m-n+1)(x+n\beta)^{m-n}\]
and hence
\[\begin{aligned}(x+\alpha)^m=x^m&+\frac{m}{1}\alpha(x+\beta)^{m-1}+\frac{m(m-1)}{2}\alpha(\alpha-2\beta)(x+2\beta)^{m-2}+\cdots\\ \cdots&+\frac{m(m-1)(m-2)\ldots(m-n+1)}{1.2.3\ldots n}\alpha(\alpha-n\beta)^{n-1}(x+n\beta)^{m-n}+\cdots.\end{aligned}\]

Let \(\varphi x=\log x\). We have \(\varphi(x+n\beta)=\log(x+n\beta)\); so
\[\varphi^{(n)}(x+n\beta)=\pm\frac{1.2.3\ldots(n-1)}{(x+n\beta)^n}\]
and hence
\[\log(x+\alpha)=\log x+\frac{\alpha}{x+\beta}+\frac{1}{2}\cdot\frac{\alpha}{x+2\beta}\cdot\frac{2\beta-\alpha}{x+2\beta}+\frac{1}{3}\cdot\frac{\alpha}{x+3\beta}\cdot\left(\frac{3\beta-\alpha}{x+3\beta}\right)^2+\cdots.\]
Let \(x=1\). We have
\[\begin{aligned}\log(1+\alpha)&=\frac{\alpha}{1+\beta}+\frac{1}{2}\cdot\frac{\alpha}{1+2\beta}\cdot\frac{2\beta-\alpha}{1+2\beta}+\frac{1}{3}\cdot\frac{\alpha}{1+3\beta}\cdot\left(\frac{3\beta-\alpha}{1+3\beta}\right)^2+\cdots,\\ \log(1+\alpha)&=\frac{\alpha}{1+\beta}+\frac{1}{2}\cdot\frac{\alpha}{1+2\beta}\left(1-\frac{1+\alpha}{1+2\beta}\right)+\frac{1}{3}\cdot\frac{\alpha}{1+3\beta}\left(1-\frac{1+\alpha}{1+3\beta}\right)^2+\cdots.\end{aligned}\]
Let \(\alpha=2\beta\). We have
\[\log(1+2\beta)=\frac{2\beta}{1+\beta}+\frac{2}{3}\cdot\frac{\beta^3}{(1+3\beta)^3}+\frac{1}{4}\frac{2.2^3.\beta^4}{(1+4\beta)^4}+\cdots\]
\NFolio{II}{74}\[\log(3)=1+\frac{2}{3}(\frac{1}{4})^3+\frac{2}{4}\cdot\frac{1}{5}\cdot(\frac{2}{5})^3+\frac{2}{5}\cdot\frac{1}{6}\cdot(\frac{3}{6})^4+\frac{2}{6}\cdot\frac{1}{7}\cdot(\frac{4}{7})^5+\cdots+\frac{2}{n}\frac{1}{n+1}\left(\frac{n-2}{n+1}\right)^{n-1}+\cdots.\]

\emph{Problem} V. Expand \(\Delta_\alpha^n\varphi x\) in powers of \(n\). We have
\[\mathrm{D}\Delta_\alpha^n\varphi x=(e^{v\alpha}-1)^nfv;\]
so
\[\mathrm{D}\Delta_\alpha^n\varphi x=fv\left(1+n\log(e^{v\alpha}-1)+\frac{n^2}{2}[\log(e^{v\alpha}-1)]^2+\cdots\right)\]
from which, taking the generating function, we find
\[\Delta_\alpha^n\varphi x=\varphi x+n\mathrm{fg}[\log(e^{v\alpha}-1)fv]+\frac{n^2}{2}\mathrm{fg}[(\log(e^{v\alpha}-1))^2fv]+\cdots.\]

Let
\[\mathrm{fg}[\log(e^{v\alpha}-1)fv]=\delta\varphi x.\]
We have
\[\mathrm{fg}[(\log(e^{v\alpha}-1))^nfv]=\delta^n\varphi x;\]
so
\[\Delta_\alpha^n\varphi x=\varphi x+n\delta\varphi x+\frac{n^2}{2}\delta^2\varphi x+\frac{n^3}{2.3}\delta^3\varphi x+\cdots.\]
To determine \(\delta\varphi x\) we must expand the quantity \(\log(e^{v\alpha}-1)\). We have
\[\log(e^{v\alpha}-1)=\log[e^{v\alpha}(1-e^{-v\alpha})]=v\alpha-e^{-v\alpha}-\frac{1}{2}e^{-2v\alpha}-\frac{1}{3}e^{-3v\alpha}-\cdots\]
so
\[\delta\varphi x=\alpha\frac{d\varphi x}{dx}-\varphi(x-\alpha)-\frac{1}{2}\varphi(x-2\alpha)-\frac{1}{3}\varphi(x-3\alpha)-\frac{1}{4}\varphi(x-4\alpha)-\cdots.\]
Differentiating this expression with respect to \(\alpha\), we have
\[d(\delta\varphi x)=d\alpha\left(\frac{d\varphi x}{dx}+\varphi'(x-\alpha)+\varphi'(x-2\alpha)+\varphi'(x-3\alpha)+\cdots\right).\]
Let
\[\varphi x+\varphi(x-\alpha)+\varphi(x-2\alpha)+\cdots=\delta_1\varphi x.\]
We have
\[\mathrm{D}\varphi x+\mathrm{D}\varphi(x-\alpha)+\mathrm{D}\varphi(x-2\alpha)+\cdots=\mathrm{D}\delta_1\varphi x;\]
so
\[(1+e^{-\alpha v}+e^{-2\alpha v}+\cdots)fv=\frac{fv}{1-e^{-\alpha v}}=\mathrm{D}\delta_1\varphi x\]
and hence
\[\mathrm{D}\delta_1\varphi x=\frac{e^{\alpha v}fv}{e^{\alpha v}-1}=[1+(e^{\alpha v}-1)^{-1}]fv;\]
so
\[\delta_1\varphi x=\varphi x+\Delta_\alpha^{-1}\varphi x\]
and therefore
\[\delta_1\varphi'x=\varphi'x+\Delta_\alpha^{-1}\varphi'x;\]
\NFolio{II}{75}so
\[\frac{d(\delta\varphi x)}{d\alpha}=\varphi'x+\sum_\alpha\varphi'x\]
and
\[\delta\varphi x=\alpha\varphi'x+\int d\alpha\sum_\alpha\varphi'x.\]

If we want to express \(\delta\varphi x\) by \(\frac{d^n\varphi x}{dx^n}\), we must expand \(\log(e^{v\alpha}-1)\) in powers of \(v\). We have
\[e^{v\alpha}-1=v\alpha+\frac{v^2\alpha^2}{2}+\frac{v^3\alpha^3}{2.3}+\cdots\]
so, setting
\[\log\left(\alpha v+\frac{\alpha^2}{2}v^2+\cdots\right)=\log v+\log\alpha+\alpha A_1v+\alpha^2A_2v^2+\cdots\]
we have
\[\delta\varphi x=\mathrm{fg}(\log v.fv)+\log\alpha.\varphi x+\alpha A_1\varphi'x+\alpha^2A_2\varphi''x+\alpha^3A_3\varphi'''x+\cdots.\]

\emph{Problem} VI. Expand \(\frac{d^n\varphi x}{dx^n}\) in powers of \(n\). We have
\[\mathrm{D}\left(\frac{d^n\varphi x}{dx^n}\right)=v^nfv=fv\left(1+n\log v+\frac{n^2}{2}(\log v)^2+\cdots\right);\]
so
\[\frac{d^n\varphi x}{dx^n}=\varphi x+n.\delta\varphi x+\frac{n^2}{2}\delta^2\varphi x+\frac{n^3}{2.3}\delta^3\varphi x+\cdots\]
where
\[\mathrm{D}(\delta\varphi x)=\log v.fv.\]
Now
\[\log v=-\log\left(1+\frac{1}{v}\right)+\log(1+v)=v-\frac{1}{v}-\frac{1}{2}\left(v^2-\frac{1}{v^2}\right)+\frac{1}{3}\left(v^3-\frac{1}{v^3}\right)+\cdots\]
so
\[\delta\varphi x=\left\{\begin{aligned}&\varphi'x-\frac{1}{2}\varphi''x+\frac{1}{3}\varphi'''x-\cdots\\ &-\int\varphi x.dx+\frac{1}{2}\int^2\varphi x.dx^2-\frac{1}{3}\int^3\varphi x.dx^3+\cdots.\end{aligned}\right.\]

We can express \(\delta\varphi x\) in several other ways. For example, let
\[\log v=\log(1+v-1)=v-1-\frac{1}{2}(v-1)^2+\frac{1}{3}(v-1)^3-\cdots.\]
We have
\[\delta\varphi x=\delta_1\varphi x-\frac{1}{2}\delta_1^2\varphi x+\frac{1}{3}\delta_1^3\varphi x-\cdots\]
where
\[\delta_1\varphi x=\varphi'x-\varphi x.\]

\emph{Problem} VII. Expand \(\frac{d^n(e^x\varphi x)}{dx^n}\) in powers of \(n\). We have \NFolio{II}{76}\[\frac{d^n(e^x\varphi x)}{dx^n}=e^x\left(\varphi x+n\varphi'x+\frac{n(n-1)}{2}\varphi''x+\cdots\right)=e^x\psi x;\]
so
\[\begin{aligned}\mathrm{D}\psi x&=\left(1+nv+\frac{n(n-1)}{2}v^2+\cdots\right)fv=(1+v)^nfv,\\ \mathrm{D}\psi x&=fv\left(1+n\log(1+v)+\frac{n^2}{2}[\log(1+v)]^2+\cdots\right)\end{aligned}\]
and hence
\[\psi x=\varphi x+n\delta\varphi x+\frac{n^2}{2}\delta^2\varphi x+\frac{n^3}{2.3}\delta^3\varphi x+\cdots;\]
so
\[\frac{d^n(e^x\varphi x)}{dx^n}=e^x\left(\varphi x+n\delta\varphi x+\frac{n^2}{2}\delta^2\varphi x+\frac{n^3}{2.3}\delta^3\varphi x+\cdots\right)\]
where
\[\mathrm{D}\delta\varphi x=\log(1+v).fv=fv(v-\frac{1}{2}v^2+\frac{1}{3}v^3-\cdots);\]
so
\[\delta\varphi x=\varphi'x-\frac{1}{2}\varphi''x+\frac{1}{3}\varphi'''x-\cdots.\]

\ShortRule
We have
\[\mathrm{D}\varphi(x+\alpha)=e^{\alpha v}fv;\]
so
\[\mathrm{D}\varphi(x+\alpha\sqrt{-1})=e^{\alpha v\sqrt{-1}}fv\quad\text{and}\quad\mathrm{D}\varphi(x-\alpha\sqrt{-1})=e^{-\alpha v\sqrt{-1}}fv\]
from which we find
\[\begin{aligned}\mathrm{D}\frac{\varphi(x+\alpha\sqrt{-1})+\varphi(x-\alpha\sqrt{-1})}{2}&=\cos\alpha v.fv,\\ \mathrm{D}\frac{\varphi(x+\alpha\sqrt{-1})-\varphi(x-\alpha\sqrt{-1})}{2\sqrt{-1}}&=\sin\alpha v.fv.\end{aligned}\]
Now, as we know, we have
\[\frac{1}{2}=\cos\alpha v-\cos2\alpha v+\cos3\alpha v-\cdots\]
so, multiplying by \(fv\) and taking the generating function,
\[\begin{aligned}\frac{1}{2}\varphi x=&\frac{\varphi(x+\alpha\sqrt{-1})+\varphi(x-\alpha\sqrt{-1})}{2}-\frac{\varphi(x+2\alpha\sqrt{-1})+\varphi(x-2\alpha\sqrt{-1})}{2}\\ &+\frac{\varphi(x+3\alpha\sqrt{-1})+\varphi(x-3\alpha\sqrt{-1})}{2}-\frac{\varphi(x+4\alpha\sqrt{-1})+\varphi(x-4\alpha\sqrt{-1})}{2}\\ &+\text{etc.}\end{aligned}\]
\NFolio{II}{77}or
\[\begin{aligned}\varphi x=&\varphi(x+\alpha)+\varphi(x-\alpha)-\varphi(x+2\alpha)-\varphi(x-2\alpha)\\ &+\varphi(x+3\alpha)+\varphi(x-3\alpha)-\varphi(x+4\alpha)-\varphi(x-4\alpha)\\ &+\text{etc.}\end{aligned}\]

\ShortRule
Suppose we have
\[\psi v=\int f(v,t)dt\tag{21}\]
and let
\[\psi v.fv=\mathrm{D}\delta\varphi x.\]
By the definition of the determining function, we have
\[\delta\varphi x=\int e^{vx}\psi v.fv.dv\]
that is,
\[\delta\varphi x=\int e^{vx}fv.dv\int f(v,t)dt=\int dt\int e^{vx}fv.f(v,t)dv.\]

With this settled, let
\[fv.f(v,t)=\mathrm{D}\delta_1\varphi x.\]
We have
\[\delta_1\varphi x=\int e^{vx}fv.f(v,t)dv\]
so
\[\delta\varphi x=\int dt.\delta_1\varphi x;\tag{22}\]
now we have \(\mathrm{D}\delta\varphi x=\int\mathrm{D}\delta_1\varphi x.dt\), so
\[\mathrm{D}\int dt.\delta_1\varphi x=\int\mathrm{D}\delta_1\varphi x.dt,\quad\text{and}\quad\int dt.\mathrm{fg}[fv.f(v,t)]=\mathrm{fg}[\int dtfv.f(v,t)].\tag{23}\]
These equations can be used to express \(\delta\varphi x\) in terms of another operation \(\delta_1\varphi x\) by means of a definite integral.

For example, we have
\[(e^{v\alpha}-1)^{-1}-(v\alpha)^{-1}+\frac{1}{2}=2\int_0^{\frac{1}{0}}\frac{dt.\sin(v\alpha t)}{e^{2\pi t}-1};\]
so, taking the generating function,
\[\sum_\alpha\varphi x-\frac{1}{\alpha}\int\varphi xdx+\frac{1}{2}\varphi x=2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})-\varphi(x-\alpha t\sqrt{-1})}{2\sqrt{-1}}.\]
\NFolio{II}{78}We have
\[\int_{a'}^ae^{(1-\alpha v)t}dt=e^ae^{-a\alpha v}\frac{1}{1-\alpha v}-e^{a'}.e^{-a'\alpha v}\frac{1}{1-\alpha v}\]
that is,
\[\begin{aligned}\int_{a'}^ae^te^{-\alpha vt}dt=&e^a(e^{-\alpha av}+\alpha ve^{-\alpha av}+\alpha^2v^2e^{-\alpha av}+\cdots)\\ &-e^{a'}(e^{-\alpha a'v}+\alpha ve^{-\alpha a'v}+\alpha^2v^2e^{-\alpha a'v}+\cdots).\end{aligned}\]
Multiplying by \(fv\) and taking the generating function, and noting that \(\mathrm{fg}(v^ne^{-\alpha av}fv)=\frac{d^n\varphi(x-\alpha a)}{dx^n}\) and \(\mathrm{fg}(e^{-\alpha vt}fv)=\varphi(x-\alpha t)\), we have
\[\begin{aligned}&\int_{a'}^ae^t\varphi(x-\alpha t)dt\\ &=e^a[\varphi(x-\alpha a)+\alpha\varphi'(x-\alpha a)+\alpha^2\varphi''(x-\alpha a)+\alpha^3\varphi'''(x-\alpha a)+\cdots]\\ &-e^{a'}[\varphi(x-\alpha a')+\alpha\varphi'(x-\alpha a')+\alpha^2\varphi''(x-\alpha a')+\alpha^3\varphi'''(x-\alpha a')+\cdots];\end{aligned}\]
so, setting \(a=0\) and \(a'=-\frac{1}{0}\),
\[\varphi x+\alpha\varphi'x+\alpha^2\varphi''x+\alpha^3\varphi'''x+\cdots=\int_{-\frac{1}{0}}^0e^t\varphi(x-\alpha t)dt;\]
so, differentiating with respect to \(x\) and putting \(-\alpha\) in place of \(\alpha\),
\[\varphi'x-\alpha\varphi''x+\alpha^2\varphi'''x-\alpha^3\varphi''''x+\cdots=\int_{-\frac{1}{0}}^0e^t\varphi'(x+\alpha t)dt;\]
multiplying by \(d\alpha\) and integrating gives
\[\alpha\varphi'x-\frac{1}{2}\alpha^2\varphi''x+\frac{1}{3}\alpha^3\varphi'''x-\frac{1}{4}\alpha^4\varphi''''x+\cdots=C+\int_{-\frac{1}{0}}^0\frac{e^t\varphi(x+\alpha t)dt}{t}.\]
Setting \(\alpha=0\), we have \(C=-\int_{-\frac{1}{0}}^0\frac{e^tdt}{t}\varphi x\); so
\[\alpha\varphi'x-\frac{1}{2}\alpha^2\varphi''x+\frac{1}{3}\alpha^3\varphi'''x-\frac{1}{4}\alpha^4\varphi''''x+\cdots=\int_{-\frac{1}{0}}^0\frac{e^tdt}{t}[\varphi(x+\alpha t)-\varphi x]\]
and, when \(\alpha=1\),
\[\varphi'x-\frac{1}{2}\varphi''x+\frac{1}{3}\varphi'''x-\cdots=\int_{-\frac{1}{0}}^0\frac{e^t.dt}{t}[\varphi(x+t)-\varphi x].\]

It follows that we have
\[\frac{d^n(e^x\varphi x)}{dx^n}=e^x\left(\varphi x+n\delta\varphi x+\frac{n^2}{2}\delta^2\varphi x+\frac{n^3}{2.3}\delta^3\varphi x+\cdots\right),\]
\[\text{where}\quad\delta\varphi x=\int_{\frac{1}{0}}^0\frac{e^{-t}dt}{t}[\varphi(x-t)-\varphi x].\]

\NFolio{II}{79}We have
\[\frac{e^{\alpha av}}{\alpha v}-\frac{e^{\alpha a'v}}{\alpha v}=\int_{a'}^ae^{\alpha vt}dt\]
so, taking the generating function,
\[\int\varphi(x+\alpha a)dx-\int\varphi(x+\alpha a')dx=\alpha\int_{a'}^a\varphi(x+\alpha t)dt.\]

We have (Legendre, Exerc. de calc. int., vol. II, \Go{en-f-II-176}{p. 176})
\[\int_0^{\frac{1}{0}}\frac{dt.\cos(\alpha vt)}{1+t^2}=\frac{\pi}{2}e^{-\alpha v}\]
so
\[\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})+\varphi(x-\alpha t\sqrt{-1})}{2}=\frac{\pi}{2}\varphi(x\pm\alpha).\]
Let, for example, \(\varphi x=\frac{1}{x}\). We have
\[\int_0^{\frac{1}{0}}\frac{dt}{(1+t^2)(\alpha^2t^2+x^2)}=\frac{\pi}{2}\cdot\frac{1}{x(x\pm\alpha)}.\]
Indeed,
\[\int_0^{\frac{1}{0}}\frac{dt}{(1+t^2)(\alpha^2t^2+x^2)}=\frac{1}{x^2-\alpha^2}\left(\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}-\int_0^{\frac{1}{0}}\frac{\alpha^2dt}{x^2+\alpha^2t^2}\right)=\frac{\pi}{2}\cdot\frac{1}{x(x+\alpha)}.\]

Let \(\varphi x=\frac{1}{x^n}\). Setting \(\alpha t=z\sin\varphi\), \(x=z\cos\varphi\), we have
\[\frac{\varphi(x+\alpha t\sqrt{-1})+\varphi(x-\alpha t\sqrt{-1})}{2}=z^{-n}\cos n\varphi;\]
now \(z=\sqrt{x^2+\alpha^2t^2}\), \(\varphi=\operatorname{arc\,tang}\frac{\alpha t}{x}\), so
\[\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}\cdot\frac{\cos\left(n.\operatorname{arc\,tang}\frac{\alpha t}{x}\right)}{(x^2+\alpha^2t^2)^{\frac{n}{2}}}=\frac{\pi}{2}\cdot\frac{1}{(x+\alpha)^n}.\]
Let, for example, \(n=\frac{1}{2}\). We have \(\cos\frac{1}{2}\varphi=\sqrt{\frac{1+\cos\varphi}{2}}=\sqrt{\frac{1}{2}\left(1+\frac{x}{\sqrt{x^2+\alpha^2t^2}}\right)}\); so
\[\frac{\cos n\varphi}{z^n}=\frac{\cos\frac{1}{2}\varphi}{z^{\frac{1}{2}}}=\frac{\sqrt{\frac{1}{2}(x+\sqrt{x^2+\alpha^2t^2})}}{\sqrt{x^2+\alpha^2t^2}}\]
and hence
\[\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}\cdot\frac{\sqrt{x+\sqrt{x^2+\alpha^2t^2}}}{\sqrt{x^2+\alpha^2t^2}}=\frac{\pi}{\sqrt{2}}\cdot\frac{1}{\sqrt{x+\alpha}}.\]

\NFolio{II}{80}We have \(z=\frac{x}{\cos\varphi}=\frac{\alpha t}{\sin\varphi}\), so \(t=\frac{x}{\alpha}\operatorname{tang}\varphi\); from this we find
\[\begin{aligned}\frac{dt}{1+t^2}&=\frac{\alpha xd\varphi}{\alpha^2\cos^2\varphi+x^2\sin^2\varphi},\\ z^{-n}\cos n\varphi&=\frac{(\cos\varphi)^n}{x^n}\cos n\varphi;\end{aligned}\]
so
\[\frac{dt}{1+t^2}z^{-n}\cos n\varphi=\frac{\alpha}{x^{n-1}}\cdot\frac{(\cos\varphi)^n\cos n\varphi.d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi}\]
and hence
\[\frac{\pi}{2}\cdot\frac{x^{n-1}}{\alpha(x+\alpha)^n}=\int_0^{\frac{\pi}{2}}\frac{(\cos\varphi)^n\cos n\varphi.d\varphi}{(x\sin\varphi)^2+(\alpha\cos\varphi)^2}.\]
Let \(\alpha=x\). We have
\[\frac{\pi}{2^{n+1}}=\int_0^{\frac{\pi}{2}}(\cos\varphi)^n\cos n\varphi.d\varphi.\]

We find two further integrals in Mr. Legendre:
\[\begin{aligned}\int_0^{\frac{1}{0}}\frac{dt.\sin at}{t(1+t^2)}&=\frac{\pi}{2}(1-e^{-a}),\\ \int_0^{\frac{1}{0}}\frac{tdt.\sin at}{1+t^2}&=\frac{\pi}{2}e^{-a};\end{aligned}\]
so, setting \(a=\alpha v\) and taking the generating function, we have
\[\begin{aligned}\int_0^{\frac{1}{0}}\frac{dt}{t(1+t^2)}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})-\varphi(x-\alpha t\sqrt{-1})}{2\sqrt{-1}}&=\frac{\pi}{2}[\varphi x-\varphi(x\pm\alpha)]\\ \int_0^{\frac{1}{0}}\frac{tdt}{1+t^2}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})-\varphi(x-\alpha t\sqrt{-1})}{2\sqrt{-1}}&=\frac{\pi}{2}\varphi(x\pm\alpha).\end{aligned}\]
Adding gives a third formula,
\[\int_0^{\frac{1}{0}}\frac{dt}{t}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})-\varphi(x-\alpha t\sqrt{-1})}{2\sqrt{-1}}=\frac{\pi}{2}\varphi x\]
or, setting \(\alpha=1\):
\[\int_0^{\frac{1}{0}}\frac{dt}{t}\cdot\frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}=\frac{\pi}{2}\varphi x.\]

Let, for example, \(\varphi x=\frac{1}{x^n}\), \(t=x.\operatorname{tang}\varphi\). We have \NFolio{II}{81}\[\begin{gathered}\frac{dt}{t}=\frac{d\varphi}{\cos\varphi.\sin\varphi},\\ \frac{\varphi(x+t\sqrt{-1})-\varphi(x-t\sqrt{-1})}{2\sqrt{-1}}=-\left(\frac{\cos\varphi}{x}\right)^n\sin n\varphi,\\ \int_0^{\frac{\pi}{2}}\frac{d\varphi}{\sin\varphi}(\cos\varphi)^{n-1}\sin n\varphi=\frac{\pi}{2}.\end{gathered}\]

\PaperStart{II-12}{2}{II, XII. On some definite integrals}{1}
\NFolio{II}{82}\PaperNo{XII.}
\PaperTitle{On some definite integrals}
\ShortRule
We saw earlier that
\[\int_0^{\frac{\pi}{2}}\frac{(\cos\varphi)^n\cos n\varphi.d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi}=\frac{\pi}{2}\cdot\frac{x^{n-1}}{\alpha(x+\alpha)^n};\]
now
\[\begin{gathered}(\cos\varphi)^n=1+n\log\cos\varphi+\frac{n^2}{2}(\log\cos\varphi)^2+\cdots,\\ \cos n\varphi=1-\frac{n^2}{2}\varphi^2+\frac{n^4}{2.3.4}\varphi^4-\cdots\end{gathered}\]
so
\[\begin{aligned}(\cos\varphi)^n\cos n\varphi=1&+n\log\cos\varphi+\frac{n^2}{2}[(\log\cos\varphi)^2-\varphi^2]\\ &+\frac{n^3}{2.3}[(\log\cos\varphi)^3-3\varphi^2\log\cos\varphi]+\cdots+\frac{n^m}{\Gamma(m+1)}A_m+\cdots\end{aligned}\]
where, setting \(\log\cos\varphi=t\) for short, we have
\[\frac{A_m}{\Gamma(m+1)}=\frac{t^m}{\Gamma(m+1)}-\frac{t^{m-2}\varphi^2}{\Gamma(3)\Gamma(m-1)}+\frac{t^{m-4}\varphi^4}{\Gamma(5)\Gamma(m-3)}-\frac{t^{m-6}\varphi^6}{\Gamma(7)\Gamma(m-5)}+\cdots.\]
Now \(\frac{x^n}{(x+\alpha)^n}=1+n\log\frac{x}{x+\alpha}+\frac{n^2}{2}\left(\log\frac{x}{x+\alpha}\right)^2+\cdots\), so we have
\[\frac{\pi}{2}\cdot\frac{1}{x\alpha}\left(\log\frac{x}{x+\alpha}\right)^m=\int_0^{\frac{\pi}{2}}\frac{A_md\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi}.\]
\NFolio{II}{83}Thus we have
\[\begin{aligned}\frac{\pi}{2}\cdot\frac{1}{x\alpha}&=\int_0^{\frac{\pi}{2}}\frac{d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi},\\ \frac{\pi}{2}\cdot\frac{1}{x\alpha}\log\frac{x}{x+\alpha}&=\int_0^{\frac{\pi}{2}}\frac{\log\cos\varphi.d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi},\\ \frac{\pi}{2}\cdot\frac{1}{x\alpha}\left(\log\frac{x}{x+\alpha}\right)^2&=\int_0^{\frac{\pi}{2}}\frac{[(\log\cos\varphi)^2-\varphi^2]d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi}.\end{aligned}\]

Setting \(x=\alpha\), we have
\[\frac{\pi}{2}(\log\frac{1}{2})^m=\int_0^{\frac{\pi}{2}}A_md\varphi;\]
for example
\[\frac{\pi}{2}\log\frac{1}{2}=\int_0^{\frac{\pi}{2}}d\varphi.\log\cos\varphi.\]

Let \(\cos\varphi=y\). We have \(d\varphi=-\frac{dy}{\sqrt{1-y^2}}\), so
\[\frac{\pi}{2}\log2=\int_1^0\frac{\log y.dy}{\sqrt{1-y^2}}.\]
Indeed, we have
\[\int_0^1\frac{x^{p-1}dx\log\frac{1}{x}}{\sqrt[n]{(1-x^n)^{n-q}}}=\int_0^1\frac{x^{p-1}dx}{\sqrt[n]{(1-x^n)^{n-q}}}\cdot\int_0^1\frac{(x^{p-1}-x^{p+q-1})dx}{1-x^n}\]
so
\[\int_0^1\frac{\log\frac{1}{y}dy}{\sqrt{1-y^2}}=\int_0^1\frac{dy}{\sqrt{1-y^2}}\cdot\int_0^1\frac{1-y}{1-y^2}dy;\]
now
\[\int_0^1\frac{dy}{\sqrt{1-y^2}}=\frac{\pi}{2},\quad\text{and}\quad\int_0^1\frac{1-y}{1-y^2}dy=\log2.\]

\NFolio{II}{84}We have
\[\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}\cdot\frac{\varphi(x+\alpha t\sqrt{-1})+\varphi(x-\alpha t\sqrt{-1})}{2}=\frac{\pi}{2}\varphi(x+\alpha).\]
Let \(\varphi x=(\log x)^n\). We have
\[\int_0^{\frac{1}{0}}\frac{dt}{1+t^2}\cdot\frac{[\log(x+\alpha t\sqrt{-1})]^n+[\log(x-\alpha t\sqrt{-1})]^n}{2}=\frac{\pi}{2}[\log(x+\alpha)]^n.\]
Now we have
\[\begin{aligned}\log(x+\alpha t\sqrt{-1})&=\log x+\log\left(1+\frac{\alpha}{x}t\sqrt{-1}\right)\\ &=\log x+\frac{\log\left(1+\frac{\alpha}{x}t\sqrt{-1}\right)-\log\left(1-\frac{\alpha}{x}t\sqrt{-1}\right)}{2}+\frac{1}{2}\log\left(1+\frac{\alpha^2}{x^2}t^2\right)\\ &=\log x+\frac{1}{2}\log\left(1+\frac{\alpha^2}{x^2}t^2\right)+\sqrt{-1}.\operatorname{arc\,tang}\left(\frac{\alpha t}{x}\right)\\ &=\frac{1}{2}\log(x^2+\alpha^2t^2)+\sqrt{-1}.\operatorname{arc\,tang}\left(\frac{\alpha t}{x}\right).\end{aligned}\]

Let \(\frac{\alpha t}{x}=\operatorname{tang}\varphi\). We have
\[\begin{gathered}\log(x+\alpha t\sqrt{-1})=\log x-\log\cos\varphi+\varphi\sqrt{-1}\\ \frac{dt}{1+t^2}=\frac{\alpha x.d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi};\end{gathered}\]
so
\[\int_0^{\frac{\pi}{2}}\frac{d\varphi}{x^2\sin^2\varphi+\alpha^2\cos^2\varphi}\cdot\frac{\left(\log\frac{x}{\cos\varphi}+\varphi\sqrt{-1}\right)^n+\left(\log\frac{x}{\cos\varphi}-\varphi\sqrt{-1}\right)^n}{2}=\frac{\pi}{2x\alpha}[\log(x+\alpha)]^n.\]
Setting \(x=\alpha=1\), we have
\[\int_0^{\frac{\pi}{2}}d\varphi\left[\left(\log\frac{1}{\cos\varphi}-\varphi\sqrt{-1}\right)^n+\left(\log\frac{1}{\cos\varphi}+\varphi\sqrt{-1}\right)^n\right]=\pi(\log2)^n.\]

In general we also have, on setting \(t=\operatorname{tang}u\),
\[\int_0^{\frac{\pi}{2}}du[\varphi(x+\alpha\sqrt{-1}\operatorname{tang}u)+\varphi(x-\alpha\sqrt{-1}\operatorname{tang}u)]=\pi\varphi(x+\alpha);\]
so, setting \(x=\alpha=1\), we have
\[\int_0^{\frac{\pi}{2}}du[\varphi(1+\sqrt{-1}\operatorname{tang}u)+\varphi(1-\sqrt{-1}\operatorname{tang}u)]=\pi\varphi(2).\]

\NFolio{II}{85}Let \(\varphi x=\frac{x^m}{1+\alpha x^n}\). We have
\[\begin{aligned}\varphi(1+\sqrt{-1}\operatorname{tang}u)&=\frac{(1+\sqrt{-1}\operatorname{tang}u)^m}{1+\alpha(1+\sqrt{-1}\operatorname{tang}u)^n}=\frac{(\cos mu+\sqrt{-1}\sin mu)(\cos u)^{n-m}}{(\cos u)^n+\alpha\cos nu+\alpha\sqrt{-1}\sin nu}\\ &=\frac{(\cos u)^{n-m}}{[(\cos u)^n+\alpha\cos nu]^2+\alpha^2\sin^2nu}[(\cos u)^n\cos mu+\alpha\cos(m-n)u\\ &\quad+\sqrt{-1}((\cos u)^n\sin mu+\alpha\sin(m-n)u)]\end{aligned}\]
from which we find
\[\int_0^{\frac{\pi}{2}}\frac{(\cos u)^{n-m}[\cos mu(\cos u)^n+\alpha\cos(n-m)u]}{(\cos u)^{2n}+2\alpha\cos nu(\cos u)^n+\alpha^2}du=\frac{\pi}{2}\cdot\frac{2^m}{1+\alpha2^n}.\]
Let \(m=0\). We have
\[\int_0^{\frac{\pi}{2}}\frac{(\cos u)^n[(\cos u)^n+\alpha\cos nu]du}{(\cos u)^{2n}+2\alpha\cos nu(\cos u)^n+\alpha^2}=\frac{\pi}{2}\cdot\frac{1}{1+\alpha2^n}.\]
Let \(m=n\). We have
\[\int_0^{\frac{\pi}{2}}\frac{\cos nu(\cos u)^n+\alpha}{(\cos u)^{2n}+2\alpha\cos nu(\cos u)^n+\alpha^2}du=\frac{\pi}{2}\cdot\frac{2^n}{1+\alpha2^n}.\]
If, for example, \(n=1\), we have
\[\frac{\pi}{1+2\alpha}=\int_0^{\frac{\pi}{2}}\frac{(\cos u)^2+\alpha}{(\cos u)^2(1+2\alpha)+\alpha^2}du=\int_0^1\frac{y^2+\alpha}{y^2(1+2\alpha)+\alpha^2}\cdot\frac{dy}{\sqrt{1-y^2}}.\]

Let us return to the formula
\[\frac{\pi}{2}\cdot\frac{1}{2^n}=\int_0^{\frac{\pi}{2}}(\cos\varphi)^n\cos n\varphi.d\varphi.\]
Let \(n=\frac{m}{n}\). We have
\[\frac{\pi}{2}\frac{1}{2^{\frac{m}{n}}}=\int_0^{\frac{\pi}{2}}(\cos\varphi)^{\frac{m}{n}}\cos\frac{m}{n}\varphi.d\varphi.\]
Let \(\frac{\varphi}{n}=\theta\). We have
\[\frac{\pi}{2n}\cdot\frac{1}{2^{\frac{m}{n}}}=\int_0^{\frac{\pi}{2n}}(\cos n\theta)^{\frac{m}{n}}\cos m\theta.d\theta;\]
now
\[\cos n\theta=(\cos\theta)^n-\frac{n(n-1)}{2}(\cos\theta)^{n-2}\sin^2\theta+\frac{n(n-1)(n-2)(n-3)}{2.3.4}(\cos\theta)^{n-4}\sin^4\theta-\cdots\]
so, setting \(\cos\theta=y\), \(d\theta=-\frac{dy}{\sqrt{1-y^2}}\), \NFolio{II}{86}\[\frac{\pi}{2n}\cdot\frac{1}{2^{\frac{m}{n}}}=-\int_1^{\cos\frac{\pi}{2n}}\sqrt[n]{(\psi y)^m}fy\frac{dy}{\sqrt{1-y^2}}\]
where
\[\begin{aligned}\psi y&=y^n-\frac{n(n-1)}{2}y^{n-2}(1-y^2)+\frac{n(n-1)(n-2)(n-3)}{2.3.4}y^{n-4}(1-y^2)^2-\cdots,\\ fy&=y^m-\frac{m(m-1)}{2}y^{m-2}(1-y^2)+\frac{m(m-1)(m-2)(m-3)}{2.3.4}y^{m-4}(1-y^2)^2-\cdots.\end{aligned}\]
Let, for example, \(m=1\), \(n=4\). We have
\[\frac{\pi}{8}\cdot\frac{1}{\sqrt[4]{2}}=-\int_1^{\cos\frac{\pi}{8}}\sqrt[4]{1-8y^2+8y^4}\frac{ydy}{\sqrt{1-y^2}}.\]
If we set \(y^2=1-z^2\), we find
\[\frac{\pi}{8}\cdot\frac{1}{\sqrt[4]{2}}=\int_0^{\sin\frac{\pi}{8}}dz\sqrt[4]{1-8z^2+8z^4}.\]

\PaperStart{II-13}{2}{II, XIII. Theory of the elliptic transcendental functions}{1}
\NFolio{II}{87}\PaperNo{XIII.}
\PaperTitle{Theory of the elliptic transcendental functions}
\ShortRule
\Head{\SecMark{II-13-s3}{CHAPTER I. Reduction of the integral /√(α+βx+γx²+x³+x⁴) by algebraic functions.}CHAPTER I.}
\Head{\emph{Reduction of the integral \(\int\frac{Pdx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}}\) by algebraic functions.}}
\ShortRule
1. For simplicity I denote the radical by \(\sqrt{R}\), so the integral we have to consider is
\[\int\frac{Pdx}{\sqrt{R}},\]
with \(P\) denoting a rational algebraic function of \(x\). As we know, we can decompose \(P\) into several terms of the form
\[Ax^m\quad\text{and}\quad\frac{A}{(x-a)^m},\]
where \(m\) is any integer. The given integral \(\int\frac{Pdx}{\sqrt{R}}\) can therefore be decomposed at once into several other integrals of the form
\[\int\frac{x^mdx}{\sqrt{R}}\quad\text{and}\quad\int\frac{dx}{(x-a)^m.\sqrt{R}}.\]

Let us see what reductions are possible for these two integrals, considering them first separately and then together.

\NFolio{II}{88}\Head{\emph{Reduction of the integral \(\int\frac{x^m dx}{\sqrt{R}}\).}}
2. To find the general reduction that this integral admits by means of algebraic functions, we have to find the most general algebraic function whose differential can be decomposed into terms of the form \(\frac{Ax^mdx}{\sqrt{R}}\); for once we have integrated the differential thus decomposed, we will clearly have the most general relation that can be found between integrals of the form \(\int\frac{x^mdx}{\sqrt{R}}\).

Now we know from differential calculus that when we differentiate a function containing radicals, those same radicals occur in the differential as well; so the function we are looking for cannot possibly contain any radicals other than \(\sqrt{R}\). It is therefore of the form \(f(x,\sqrt{R})\), where \(f\) denotes a rational algebraic function of \(x\) and \(\sqrt{R}\). As we know, such a function can always be reduced to the form \(Q'+Q\sqrt{R}\), where \(Q'\) and \(Q\) denote two rational functions of \(x\). Now we can clearly disregard the first term \(Q'\), since its differential contains only rational quantities; so we have
\[f(x,\sqrt{R})=Q\sqrt{R}.\]

On differentiating \(Q\sqrt{R}\), we see at a glance that the differential will necessarily contain terms of the form \(\frac{A.dx}{(x-a)^m\sqrt{R}}\) if \(Q\) is fractional; for suppose \(Q\) contains a term \(\frac{1}{(x-a)^m}\). Differentiating \(\frac{\sqrt{R}}{(x-a)^m}\) gives
\[d\left(\frac{\sqrt{R}}{(x-a)^m}\right)=\left\{\frac{\frac{1}{2}.\frac{dR}{dx}}{(x-a)^m}-\frac{mR}{(x-a)^{m+1}}\right\}.\frac{dx}{\sqrt{R}}.\]
Now whatever \(m\) may be, the coefficient of \(\frac{dx}{\sqrt{R}}\) in the preceding expression cannot possibly be integral unless \(R\) contains two or more equal factors; but we must exclude this case, since the given integral would then be of the form \(\int\frac{Pdx}{\sqrt{\alpha+\beta x+\gamma x^2}}\). So, since the differential \NFolio{II}{89}must contain only terms of the form \(\frac{Ax^mdx}{\sqrt{R}}\), \(Q\) must be an integral algebraic function of \(x\); we therefore have
\[Q=f(0)+f(1)x+f(2)x^2+\cdots+f(n)x^n.\]

3. Let us now differentiate the function \(Q\sqrt{R}\) we have found. First we get
\[d(Q\sqrt{R})=dQ.\sqrt{R}+\frac{1}{2}.\frac{QdR}{\sqrt{R}},\]
so
\[\begin{gathered}d(Q\sqrt{R})=\frac{RdQ+\frac{1}{2}QdR}{dx}.\frac{dx}{\sqrt{R}}=S\frac{dx}{\sqrt{R}},\\ \text{where}\quad S=R\frac{dQ}{dx}+\frac{1}{2}Q\frac{dR}{dx}.\end{gathered}\]

We have
\[\begin{gathered}R=\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4,\\ Q=f(0)+f(1)x+f(2)x^2+\cdots+f(n)x^n,\end{gathered}\]
so by differentiation
\[\begin{aligned}\frac{dR}{dx}&=\beta+2\gamma x+3\delta x^2+4\varepsilon x^3,\\ \frac{dQ}{dx}&=f(1)+2f(2)x+3f(3)x^2+\cdots+nf(n)x^{n-1}.\end{aligned}\]
Substituting these values in the expression for \(S\) gives
\[\begin{aligned}S=&(\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4)[f(1)+2f(2)x+\cdots+nf(n)x^{n-1}]\\ &+\frac{1}{2}(\beta+2\gamma x+3\delta x^2+4\varepsilon x^3)[f(0)+f(1)x+\cdots+f(n)x^n].\end{aligned}\]
Let
\[S=\varphi(0)+\varphi(1)x+\cdots+\varphi(m-1)x^{m-1}+\varphi(m)x^m.\]
By expanding and comparing coefficients, we get the general equation
\[\begin{aligned}&\varphi(p)=(p+1)f(p+1).\alpha+pf(p).\beta+(p-1)f(p-1).\gamma+(p-2)f(p-2).\delta\\ &+(p-3)f(p-3).\varepsilon+\frac{1}{2}f(p).\beta+f(p-1).\gamma+\frac{3}{2}f(p-2).\delta+2f(p-3).\varepsilon,\end{aligned}\]
that is,
\[\left\{\begin{aligned}\varphi(p)=&(p+1)f(p+1).\alpha+(p+\frac{1}{2})f(p).\beta+pf(p-1).\gamma\\ &+(p-\frac{1}{2})f(p-2).\delta+(p-1)f(p-3).\varepsilon.\end{aligned}\right.\tag{a}\]
\NFolio{II}{90}By setting \(p=0,1,2,3\ldots m\) in turn, we get all the equations that follow from equating the two expressions for \(S\).

As for the value of \(n\), we find \(n+3=m\), so
\[n=m-3.\]

4. Integrating the equation \(d(Q\sqrt{R})=S\frac{dx}{\sqrt{R}}\) gives
\[Q\sqrt{R}=\int S\frac{dx}{\sqrt{R}},\]
and substituting the values of \(Q\) and \(S\) gives
\[\left\{\begin{aligned}&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\cdots+\varphi(m-1)\int\frac{x^{m-1}.dx}{\sqrt{R}}+\varphi(m)\int\frac{x^mdx}{\sqrt{R}}\\ &=\sqrt{R}[f(0)+f(1).x+f(2).x^2+\cdots+f(m-3).x^{m-3}].\end{aligned}\right.\tag{b}\]

This equation contains the most general relation that can be found by means of algebraic functions between several integrals of the form \(\int\frac{x^mdx}{\sqrt{R}}\), and it is from this equation that we must draw all the reductions that integrals of this form admit. The left-hand side of this equation is at the same time the most general integral of the form \(\int\frac{Pdx}{\sqrt{R}}\), with \(P\) denoting an integral function of \(x\), that can be integrated by algebraic functions.

5. Let us now consider equation (b). Since the function multiplying \(\sqrt{R}\) on the right-hand side must be integral, \(m\) must be equal to or greater than 3. It follows that we cannot find a relation between the integrals \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\), and consequently these three integrals are irreducible to one another by algebraic functions. If, on the other hand, \(m\) is equal to or greater than 3, we see that it is always possible to reduce the integral \(\int\frac{x^mdx}{\sqrt{R}}\) to integrals of the same form in which \(m\) is smaller, and it is obvious that the only irreducible integrals are the following three:
\[\int\frac{dx}{\sqrt{R}},\quad\int\frac{xdx}{\sqrt{R}},\quad\int\frac{x^2dx}{\sqrt{R}}.\]
\NFolio{II}{91}These integrals are therefore the only transcendental functions contained in the integral \(\int\frac{Pdx}{\sqrt{R}}\), where \(P\) is an integral function.

6. To reduce the integral \(\int\frac{x^mdx}{\sqrt{R}}\), let us set \(\varphi(m)=-1\) in equation (b); we get
\[\begin{aligned}\int\frac{x^mdx}{\sqrt{R}}=&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\cdots+\varphi(m-1)\int\frac{x^{m-1}dx}{\sqrt{R}}\\ &-\sqrt{R}[f(0)+f(1)x+f(2)x^2+\cdots+f(m-3)x^{m-3}].\end{aligned}\]
From what precedes we can set
\[\varphi(m-1)=\varphi(m-2)=\cdots=\varphi(3)=0,\]
so we have
\[\left\{\begin{aligned}\int\frac{x^mdx}{\sqrt{R}}=&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ &-\sqrt{R}[f(0)+f(1)x+f(2)x^2+\cdots+f(m-3)x^{m-3}].\end{aligned}\right.\tag{c}\]
It remains to determine the coefficients
\[\varphi(0),\varphi(1),\varphi(2),f(0),f(1),f(2)\ldots f(m-3).\]
For this, let us set \(p=0\), \(p=1,\ldots p=m\) in equation (a). We get the following \(m+1\) equations:
\[\begin{aligned}\varphi(0)&=f(1).\alpha+\frac{1}{2}f(0).\beta,\\ \varphi(1)&=2f(2).\alpha+\frac{3}{2}f(1).\beta+f(0).\gamma,\\ \varphi(2)&=3f(3).\alpha+\frac{5}{2}f(2).\beta+2f(1).\gamma+\frac{3}{2}f(0).\delta,\\ 0&=4f(4).\alpha+\frac{7}{2}f(3).\beta+3f(2).\gamma+\frac{5}{2}f(1).\delta+2f(0).\varepsilon,\\ 0&=5f(5).\alpha+\frac{9}{2}f(4).\beta+4f(3).\gamma+\frac{7}{2}f(2).\delta+3f(1).\varepsilon,\\ &\Dots\\ 0&=(m-3)f(m-3).\alpha+(m-\frac{7}{2})f(m-4).\beta+(m-4)f(m-5).\gamma\\ &\quad+(m-\frac{9}{2})f(m-6).\delta+(m-5)f(m-7).\varepsilon,\\ 0&=(m-\frac{5}{2})f(m-3).\beta+(m-3)f(m-4).\gamma+(m-\frac{7}{2})f(m-5).\delta+(m-4)f(m-6).\varepsilon,\\ 0&=(m-2)f(m-3).\gamma+(m-\frac{5}{2})f(m-4).\delta+(m-3)f(m-5).\varepsilon,\\ 0&=(m-\frac{3}{2})f(m-3).\delta+(m-2)f(m-4).\varepsilon,\\ -1&=(m-1)f(m-3).\varepsilon,\end{aligned}\]
bearing in mind that \(\varphi(m)=-1\), \(\varphi(3)=\varphi(4)=\cdots=\varphi(m-1)=0\).

\NFolio{II}{92}From the last \(m-2\) equations we can determine the \(m-2\) quantities \(f(0)\), \(f(1),\ldots f(m-3)\), and the first three will then serve to determine \(\varphi(0)\), \(\varphi(1)\), \(\varphi(2)\). By elimination we find
\[\begin{aligned}f(m-3)&=-\frac{1}{m-1}.\frac{1}{\varepsilon},\\ f(m-4)&=\frac{(m-\frac{3}{2})}{(m-1)(m-2)}.\frac{\delta}{\varepsilon^2},\\ f(m-5)&=\frac{(m-2)}{(m-1)(m-3)}.\frac{\gamma}{\varepsilon^2}-\frac{(m-\frac{3}{2})(m-\frac{5}{2})}{(m-1)(m-2)(m-3)}.\frac{\delta^2}{\varepsilon^3},\\ f(m-6)&=\frac{(m-\frac{5}{2})}{(m-1)(m-4)}.\frac{\beta}{\varepsilon^2}-\frac{(m-\frac{3}{2})(m-3)}{(m-1)(m-2)(m-4)}.\frac{\delta\gamma}{\varepsilon^3}-\frac{(m-2)(m-\frac{7}{2})}{(m-1)(m-3)(m-4)}.\frac{\delta\gamma}{\varepsilon^3}\\ &+\frac{(m-\frac{3}{2})(m-\frac{5}{2})(m-\frac{7}{2})}{(m-1)(m-2)(m-3)(m-4)}.\frac{\delta^3}{\varepsilon^4},\\ f(m-7)&=\frac{(m-3)}{(m-1)(m-5)}.\frac{\alpha}{\varepsilon^2}-\frac{(m-\frac{3}{2})(m-\frac{7}{2})}{(m-1)(m-2)(m-5)}.\frac{\beta\delta}{\varepsilon^3}-\frac{(m-\frac{5}{2})(m-\frac{9}{2})}{(m-1)(m-4)(m-5)}.\frac{\beta\delta}{\varepsilon^3}\\ &-\frac{(m-2)(m-4)}{(m-1)(m-3)(m-5)}.\frac{\gamma^2}{\varepsilon^3}+\frac{(m-\frac{3}{2})(m-\frac{5}{2})(m-4)}{(m-1)(m-2)(m-3)(m-5)}.\frac{\gamma\delta^2}{\varepsilon^4}\\ &+\frac{(m-\frac{3}{2})(m-3)(m-\frac{9}{2})}{(m-1)(m-2)(m-4)(m-5)}.\frac{\gamma\delta^2}{\varepsilon^4}+\frac{(m-2)(m-\frac{7}{2})(m-\frac{9}{2})}{(m-1)(m-3)(m-4)(m-5)}.\frac{\gamma\delta^2}{\varepsilon^4}\\ &-\frac{(m-\frac{3}{2})(m-\frac{5}{2})(m-\frac{7}{2})(m-\frac{9}{2})}{(m-1)(m-2)(m-3)(m-4)(m-5)}.\frac{\delta^4}{\varepsilon^5}.\end{aligned}\]

7. To express the coefficient \(f(m-p)\) in general, set \(\varepsilon=\varepsilon^{(0)}\), \(\delta=\varepsilon^{(1)}\), \(\gamma=\varepsilon^{(2)}\), \(\beta=\varepsilon^{(3)}\), \(\alpha=\varepsilon^{(4)}\). With this settled, it is easy to see that \(f(m-p)\) consists of terms of the form
\[\begin{gathered}(-1)^{n+1}.\frac{\left(m-\frac{k+1}{2}\right)\left(m-\frac{k'+k}{2}\right)\cdots\left(m-\frac{k^{(n)}+k^{(n-1)}}{2}\right)\left(m-\frac{k^{(n)}+p-2}{2}\right)}{(m-1)(m-k)(m-k')\ldots(m-k^{(n-1)})(m-k^{(n)})(m-p+2)}\\ \times\frac{\varepsilon^{(k-1)}.\varepsilon^{(k'-k)}.\varepsilon^{(k''-k')}\ldots\varepsilon^{(k^{(n)}-k^{(n-1)})}.\varepsilon^{(p-k^{(n)}-2)}}{\varepsilon^{n+3}},\end{gathered}\]
where the quantities \(k\), \(k'\), \(k''\), etc., up to \(p-2\), are in increasing order, so that \(k'>k\), \(k''>k'\), etc., \(p-2>k^{(n)}\).

By giving the quantities \(k\), \(k'\), \(k''\) etc. \(k^{(n)}\) all integer values subject to this restriction, and \(n\) all integer values from the greatest integer not exceeding \(\frac{p}{4}-2\) up to \(p-5\), and noting that each denominator has \(n+3\) binomial factors, we get all the terms that make up \(f(m-p)\). So we have \NFolio{II}{93}\[\left\{\begin{gathered}f(m-p)=\sum\frac{(-1)^{n+1}}{\varepsilon^{n+3}}.\frac{\left(m-\frac{k+1}{2}\right)\left(m-\frac{k'+k}{2}\right)\cdots\left(m-\frac{k^{(n)}+k^{(n-1)}}{2}\right)\left(m-\frac{k^{(n)}+p-2}{2}\right)}{(m-1)(m-k)(m-k')\ldots(m-k^{(n)})(m-p+2)}\\ \times\varepsilon^{(k-1)}.\varepsilon^{(k'-k)}.\varepsilon^{(k''-k')}\ldots\varepsilon^{(p-k^{(n)}-2)}.\end{gathered}\right.\tag{d}\]
Once we have found the quantities \(f(0)\), \(f(1)\), \(f(2)\ldots f(m-3)\), we then have
\[\left\{\begin{aligned}\varphi(0)&=\alpha.f(1)+\frac{1}{2}\beta.f(0),\\ \varphi(1)&=2\alpha.f(2)+\frac{3}{2}\beta.f(1)+\gamma.f(0),\\ \varphi(2)&=3\alpha.f(3)+\frac{5}{2}\beta.f(2)+2\gamma.f(1)+\frac{3}{2}\delta.f(0).\end{aligned}\right.\tag{e}\]

8. Let us apply what precedes to an example and set out to reduce the integral
\[\int\frac{x^4dx}{\sqrt{R}}.\]
We have \(m=4\), \(n=m-3=1\), so
\[\begin{gathered}\int\frac{x^4dx}{\sqrt{R}}=\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ -\sqrt{R}[f(0)+f(1).x].\end{gathered}\]
From the preceding equations, setting \(m=4\), we have
\[f(1)=-\frac{1}{3\varepsilon},\quad f(0)=\frac{5\delta}{12\varepsilon^2},\quad f(2)=f(3)=\text{etc.}=0.\]
Substituting these values in equations (e) gives
\[\begin{aligned}\varphi(0)&=\frac{5}{24}.\frac{\beta\delta}{\varepsilon^2}-\frac{1}{3}.\frac{\alpha}{\varepsilon},\\ \varphi(1)&=\frac{5}{12}.\frac{\gamma\delta}{\varepsilon^2}-\frac{1}{2}.\frac{\beta}{\varepsilon},\\ \varphi(2)&=\frac{5}{8}.\frac{\delta^2}{\varepsilon^2}-\frac{2}{3}.\frac{\gamma}{\varepsilon}.\end{aligned}\]
Substituting these values, we get
\[\begin{aligned}\int\frac{x^4dx}{\sqrt{R}}=&\left(\frac{5}{24}.\frac{\beta\delta}{\varepsilon^2}-\frac{1}{3}.\frac{\alpha}{\varepsilon}\right)\int\frac{dx}{\sqrt{R}}\\ &+\left(\frac{5}{12}.\frac{\gamma\delta}{\varepsilon^2}-\frac{1}{2}.\frac{\beta}{\varepsilon}\right)\int\frac{xdx}{\sqrt{R}}\\ &+\left(\frac{5}{8}.\frac{\delta^2}{\varepsilon^2}-\frac{2}{3}.\frac{\gamma}{\varepsilon}\right)\int\frac{x^2dx}{\sqrt{R}}\\ &-\left(\frac{5}{12}.\frac{\delta}{\varepsilon^2}-\frac{1}{3}.\frac{1}{\varepsilon}x\right)\sqrt{R}.\end{aligned}\]

\NFolio{II}{94}9. In the case where \(\beta=\gamma=\delta=0\), the value of \(f(m-p)\) becomes much simpler and reduces to a single term. Indeed, since \(\varepsilon^{(1)}=\varepsilon^{(2)}=\varepsilon^{(3)}=0\), \(\varepsilon^{(4)}=\alpha\), it is clear that all the terms in the expression for \(f(m-p)\) vanish except those for which \(k-1=k'-k=k''-k'=\cdots=p-2-k^{(n)}=4\). So we have \(k=5\), \(k'=9\), \(k''=13,\ldots k^{(n)}=4n+5\), \(p=4n+11\), which gives \(n=\frac{p-11}{4}\). Each of these quantities \(n\), \(k\), \(k',\ldots k^{(n)}\) therefore has only one value, so \(f(m-p)\) contains only one term. Moreover, since we have found \(p=4n+11\), it is clear that all the quantities \(f(m-p)\) vanish except those of the form \(f(m-4n-11)\), whose value is
\[(-1)^{n+1}\frac{(m-3)(m-7)(m-11)\ldots(m-4n-7)}{(m-1)(m-5)(m-9)\ldots(m-4n-9)}.\frac{\alpha^{n+2}}{\varepsilon^{n+3}},\]
or, putting \(n-3\) in place of \(n\),
\[f(m-4n+1)=(-1)^n\frac{(m-3)(m-7)(m-11)\ldots(m-4n+5)}{(m-1)(m-5)(m-9)\ldots(m-4n+3)}.\frac{\alpha^{n-1}}{\varepsilon^n}.\]
To determine \(\varphi(0)\), \(\varphi(1)\), \(\varphi(2)\), we must distinguish four cases:
\[\text{1) if}\quad m=4r,\quad\text{2) if}\quad m=4r+1,\quad\text{3) if}\quad m=4r+2,\quad\text{4) if}\quad m=4r+3.\]
In the first case we have
\[f(4r-4n+1)=(-1)^n\frac{(4r-3)(4r-7)\ldots(4r-4n+5)}{(4r-1)(4r-5)\ldots(4r-4n+3)}.\frac{\alpha^{n-1}}{\varepsilon^n}.\]
Setting \(n=r\), we have
\[\begin{gathered}f(1)=(-1)^r\frac{5.9.13\ldots(4r-3)}{3.7.11\ldots(4r-1)}.\frac{\alpha^{r-1}}{\varepsilon^r},\\ \varphi(0)=\alpha.f(1),\quad\varphi(1)=\varphi(2)=0.\end{gathered}\]
In the second case we have
\[f(4r-4n+2)=(-1)^n\frac{(4r-2)(4r-6)\ldots(4r-4n+6)}{4r(4r-4)\ldots(4r-4n+4)}.\frac{\alpha^{n-1}}{\varepsilon^n}.\]
Setting \(n=r\), we have
\[\begin{gathered}f(2)=(-1)^r\frac{6.10.14\ldots(4r-2)}{4.8.12\ldots4r}.\frac{\alpha^{r-1}}{\varepsilon^r},\\ \varphi(1)=2\alpha.f(2),\quad\varphi(0)=\varphi(2)=0.\end{gathered}\]
In the third case we have
\[f(4r-4n+3)=(-1)^n.\frac{(4r-1)(4r-5)\ldots(4r-4n+7)}{(4r+1)(4r-3)\ldots(4r-4n+5)}.\frac{\alpha^{n-1}}{\varepsilon^n}.\]
Setting \(n=r\), we have \NFolio{II}{95}\[\begin{gathered}f(3)=(-1)^r\frac{7.11.15\ldots(4r-1)}{5.9.13\ldots(4r+1)}.\frac{\alpha^{r-1}}{\varepsilon^r},\\ \varphi(2)=3\alpha.f(3),\quad\varphi(0)=\varphi(1)=0.\end{gathered}\]
In the fourth case we have
\[f(4r-4n+4)=(-1)^n.\frac{4r(4r-4)(4r-8)\ldots(4r-4n+8)}{(4r+2)(4r-2)\ldots(4r-4n+6)}.\frac{\alpha^{n-1}}{\varepsilon^n},\]
so
\[f(1)=f(2)=f(3)=0,\quad\varphi(0)=\varphi(1)=\varphi(2)=0.\]

10. We have seen that three transcendental functions are necessary to integrate the differential \(\int\frac{Pdx}{\sqrt{R}}\), where \(P\) is an integral function. So if we want to reduce this number, certain relations between the quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) must follow. If, for example, we want \(\int\frac{Pdx}{\sqrt{R}}\) to be algebraically integrable, we must set \(\varphi(0)=\varphi(1)=\varphi(2)=0\), which gives three relations between the five quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) by which we can determine three of them as functions of the other two. Let us, for example, determine \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) so that \(\int\frac{x^4dx}{\sqrt{R}}\) becomes algebraically integrable.

We saw above that in this case
\[\begin{aligned}\varphi(0)&=\frac{5}{24}.\frac{\beta\delta}{\varepsilon^2}-\frac{1}{3}.\frac{\alpha}{\varepsilon},\\ \varphi(1)&=\frac{5}{12}.\frac{\gamma\delta}{\varepsilon^2}-\frac{1}{2}.\frac{\beta}{\varepsilon},\\ \varphi(2)&=\frac{5}{8}.\frac{\delta^2}{\varepsilon^2}-\frac{2}{3}.\frac{\gamma}{\varepsilon}.\end{aligned}\]
Since these quantities must be set equal to zero, we find
\[\begin{aligned}\gamma&=\frac{3}{2}.\frac{5}{8}.\frac{\delta^2}{\varepsilon}=\frac{15}{16}.\frac{\delta^2}{\varepsilon},\\ \beta&=2.\frac{5}{12}.\frac{\gamma\delta}{\varepsilon}=\frac{5}{6}.\frac{15}{16}.\frac{\delta^3}{\varepsilon^2}=\frac{25}{32}.\frac{\delta^3}{\varepsilon^2},\\ \alpha&=\frac{5}{8}.\frac{\beta\delta}{\varepsilon}=\frac{125}{256}.\frac{\delta^4}{\varepsilon^3},\end{aligned}\]
so
\[R=\frac{125}{256}.\frac{\delta^4}{\varepsilon^3}+\frac{25}{32}.\frac{\delta^3}{\varepsilon^2}x+\frac{15}{16}.\frac{\delta^2}{\varepsilon}x^2+\delta x^3+\varepsilon x^4.\]
\NFolio{II}{96}So when \(R\) has this value, we have
\[\int\frac{x^4dx}{\sqrt{R}}=-\left(\frac{5}{12}.\frac{\delta}{\varepsilon^2}-\frac{1}{3}.\frac{1}{\varepsilon}x\right)\sqrt{R}.\]
Setting \(\delta=4\) and \(\varepsilon=5\) gives
\[\int\frac{x^4dx}{\sqrt{1+2x+3x^2+4x^3+5x^4}}=\frac{1}{15}(x-1)\sqrt{1+2x+3x^2+4x^3+5x^4}.\]

\Head{\emph{Reduction of the integral \(\int\frac{dx}{(x-a)^m\sqrt{R}}\).}}
11. To reduce this integral we must, as we saw above, differentiate \(Q\sqrt{R}\) with \(Q\) supposed fractional. First set
\[Q=\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\frac{\psi(3)}{(x-a)^3}+\cdots+\frac{\psi(m-1)}{(x-a)^{m-1}},\]
from which by differentiation we get
\[dQ=-\frac{\psi(1)dx}{(x-a)^2}-\frac{2\psi(2)dx}{(x-a)^3}-\frac{3\psi(3)dx}{(x-a)^4}-\cdots-\frac{(m-1)\psi(m-1)dx}{(x-a)^m}.\]

To make the calculations easier, set
\[R=\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4=\alpha'+\beta'(x-a)+\gamma'(x-a)^2+\delta'(x-a)^3+\varepsilon'(x-a)^4.\]
To determine \(\alpha'\), \(\beta'\), \(\gamma'\), \(\delta'\), \(\varepsilon'\), put \(x+a\) in place of \(x\); we have
\[\alpha'+\beta'x+\gamma'x^2+\delta'x^3+\varepsilon'x^4=\alpha+\beta(x+a)+\gamma(x+a)^2+\delta(x+a)^3+\varepsilon(x+a)^4.\]
From this we get
\[\begin{aligned}\alpha'&=\alpha+\beta a+\gamma a^2+\delta a^3+\varepsilon a^4,\\ \beta'&=\beta+2\gamma a+3\delta a^2+4\varepsilon a^3,\\ \gamma'&=\gamma+3\delta a+6\varepsilon a^2,\\ \delta'&=\delta+4\varepsilon a,\\ \varepsilon'&=\varepsilon.\end{aligned}\]
Differentiating \(R\) gives
\[\frac{dR}{dx}=\beta'+2\gamma'(x-a)+3\delta'(x-a)^2+4\varepsilon'(x-a)^3.\]
Now the differential of \(Q\sqrt{R}\) gives
\[d(Q\sqrt{R})=\frac{RdQ+\frac{1}{2}QdR}{\sqrt{R}};\]
\NFolio{II}{97}so substituting the values of \(R\), \(Q\), \(dR\) and \(dQ\) gives:
\[\begin{aligned}d(Q\sqrt{R})={}&[\alpha'+\beta'(x-a)+\gamma'(x-a)^2+\delta'(x-a)^3+\varepsilon'(x-a)^4]\\ &\qquad\times\left(-\frac{\psi(1)}{(x-a)^2}-\frac{2\psi(2)}{(x-a)^3}-\cdots-\frac{(m-1)\psi(m-1)}{(x-a)^m}\right)\frac{dx}{\sqrt{R}}\\ &+\frac{1}{2}[\beta'+2\gamma'(x-a)+3\delta'(x-a)^2+4\varepsilon'(x-a)^3]\\ &\qquad\times\left(\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\cdots+\frac{\psi(m-1)}{(x-a)^{m-1}}\right)\frac{dx}{\sqrt{R}}=S\frac{dx}{\sqrt{R}}.\end{aligned}\]
Suppose
\[S=\varphi'(0)+\varphi'(1)(x-a)+\varphi'(2)(x-a)^2+\frac{\chi(1)}{x-a}+\frac{\chi(2)}{(x-a)^2}+\cdots+\frac{\chi(m)}{(x-a)^m}.\]
With this settled, we readily find
\[\begin{aligned}\varphi'(0)&=-\frac{1}{2}\delta'\psi(2)-\varepsilon'\psi(3),\\ \varphi'(1)&=\frac{1}{2}\delta'\psi(1),\\ \varphi'(2)&=\varepsilon'\psi(1),\end{aligned}\]
\[\left\{\begin{aligned}\chi(p)=&-\alpha'(p-1)\psi(p-1)-\beta'(p-\frac{1}{2})\psi(p)-\gamma'p\psi(p+1)\\ &-\delta'(p+\frac{1}{2})\psi(p+2)-\varepsilon'(p+1)\psi(p+3).\end{aligned}\right.\tag{f}\]
Set
\[\varphi'(0)+\varphi'(1)(x-a)+\varphi'(2)(x-a)^2=\varphi(0)+\varphi(1)x+\varphi(2)x^2;\]
we have
\[\begin{aligned}\varphi(0)&=\varphi'(0)-a\varphi'(1)+a^2\varphi'(2)=-\varepsilon'\psi(3)-\frac{1}{2}\delta'\psi(2)-(\frac{1}{2}a\delta'-\varepsilon'a^2)\psi(1),\\ \varphi(1)&=\varphi'(1)-2a\varphi'(2)=(\frac{1}{2}\delta'-2a\varepsilon')\psi(1),\\ \varphi(2)&=\varphi'(2)=\varepsilon\psi(1),\end{aligned}\]
or, substituting the values of \(\delta'\) and \(\varepsilon'\),
\[\left\{\begin{aligned}\varphi(0)&=-(\frac{1}{2}a\delta+\varepsilon a^2)\psi(1)-\frac{1}{2}(\delta+4a\varepsilon)\psi(2)-\varepsilon\psi(3),\\ \varphi(1)&=\frac{1}{2}\delta\psi(1),\\ \varphi(2)&=\varepsilon\psi(1).\end{aligned}\right.\tag{g}\]

12. If we multiply the expression for \(S\) by \(\frac{dx}{\sqrt{R}}\) and then integrate each side, we get, on substituting the value of \(Q\),
\[\left\{\begin{aligned}&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ &+\chi(1)\int\frac{dx}{(x-a)\sqrt{R}}+\chi(2)\int\frac{dx}{(x-a)^2\sqrt{R}}+\cdots+\chi(m)\int\frac{dx}{(x-a)^m\sqrt{R}}\\ &=\sqrt{R}\left(\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\frac{\psi(3)}{(x-a)^3}+\cdots+\frac{\psi(m-1)}{(x-a)^{m-1}}\right).\end{aligned}\right.\tag{h}\]
\NFolio{II}{98}It is clear that by this equation we can always reduce the integral \(\int\frac{dx}{(x-a)^m\sqrt{R}}\) if \(m\) is different from 1; for the equation evidently presupposes \(m>1\). \(\int\frac{dx}{(x-a)^m\sqrt{R}}\) can therefore be expressed in terms of the three integrals \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\) and the integral \(\int\frac{dx}{(x-a)\sqrt{R}}\); but the latter is in general irreducible. I say in general, for we can imagine determining the quantities \(a\), \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) so that it becomes reducible, which does in fact happen, as we will see below.

By setting \(\chi(m)=-1\), \(\chi(2)=\chi(3)=\chi(4)=\cdots=\chi(m-1)=0\) in equation (h), we get
\[\left\{\begin{aligned}\int\frac{dx}{(x-a)^m\sqrt{R}}=&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}+\chi(1)\int\frac{dx}{(x-a)\sqrt{R}}\\ &-\sqrt{R}\left(\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\frac{\psi(3)}{(x-a)^3}+\cdots+\frac{\psi(m-1)}{(x-a)^{m-1}}\right).\end{aligned}\right.\tag{i}\]

13. To determine the coefficients, let us set \(p=1,2,3,\ldots m\) in equation (f); we have the following equations:
\[\begin{aligned}\chi(1)&=-\frac{1}{2}\beta'\psi(1)-\gamma'\psi(2)-\frac{3}{2}\delta'\psi(3)-2\varepsilon'\psi(4),\\ 0&=\alpha'\psi(1)+\frac{3}{2}\beta'\psi(2)+2\gamma'\psi(3)+\frac{5}{2}\delta'\psi(4)+3\varepsilon'\psi(5),\\ 0&=2\alpha'\psi(2)+\frac{5}{2}\beta'\psi(3)+3\gamma'\psi(4)+\frac{7}{2}\delta'\psi(5)+4\varepsilon'\psi(6),\\ 0&=3\alpha'\psi(3)+\frac{7}{2}\beta'\psi(4)+4\gamma'\psi(5)+\frac{9}{2}\delta'\psi(6)+5\varepsilon'\psi(7),\\ &\Dots\\ 0&=(m-3)\alpha'\psi(m-3)+(m-\frac{5}{2})\beta'\psi(m-2)+(m-2)\gamma'\psi(m-1),\\ 0&=(m-2)\alpha'\psi(m-2)+(m-\frac{3}{2})\beta'\psi(m-1),\\ 1&=(m-1)\alpha'\psi(m-1).\end{aligned}\]
By elimination we find
\[\begin{aligned}\psi(m-1)&=\frac{1}{m-1}.\frac{1}{\alpha'}\\ \psi(m-2)&=-\frac{(m-\frac{3}{2})}{(m-1)(m-2)}.\frac{\beta'}{\alpha'^2}\\ \psi(m-3)&=\frac{(m-\frac{3}{2})(m-\frac{5}{2})}{(m-1)(m-2)(m-3)}.\frac{\beta'^2}{\alpha'^3}-\frac{(m-2)}{(m-1)(m-3)}.\frac{\gamma'}{\alpha'^2}.\end{aligned}\]
To express the general coefficient, set \(R=fx\). From this we get \NFolio{II}{99}\[\alpha'=fa,\quad\beta'=\frac{dfa}{da},\quad\gamma'=\frac{d^2fa}{2.da^2},\quad\delta'=\frac{d^3fa}{2.3.da^3},\quad\varepsilon'=\frac{d^4fa}{2.3.4.da^4}.\]
With this settled, we have in general
\[\left\{\begin{aligned}&\psi(m-p)=\sum\frac{(-1)^n}{(fa)^{n+3}}\frac{\left(m-\frac{k+1}{2}\right)\left(m-\frac{k'+k}{2}\right)\cdots\left(m-\frac{k^{(n)}+k^{(n-1)}}{2}\right)\left(m-\frac{k^{(n)}+p}{2}\right)}{(m-1)(m-k)(m-k')\ldots(m-k^{(n)})(m-p)}\\ &\times\frac{d^{k-1}fa}{1.2\ldots(k-1)da^{k-1}}.\frac{d^{k'-k}fa}{1.2\ldots(k'-k)da^{k'-k}}\cdots\frac{d^{p-k^{(n)}}fa}{1.2\ldots(p-k^{(n)})da^{p-k^{(n)}}},\end{aligned}\right.\tag{k}\]
where the sign \(\sum\) has the same meaning as in equation (d).

Once we have found \(\psi(m-p)\), we get \(\varphi(0)\), \(\varphi(1)\), \(\varphi(2)\) from equations (g), and \(\chi(1)\) from the equation
\[\chi(1)=-\frac{1}{2}f'a\psi(1)-\frac{f''a}{1.2}\psi(2)-\frac{3}{2}\frac{f'''a}{1.2.3}\psi(3)-2\frac{f''''a}{1.2.3.4}\psi(4).\tag{l}\]

14. Take as an example \(\int\frac{dx}{(x-a)^2\sqrt{R}}\). We have \(m=2\), so
\[\begin{aligned}\int\frac{dx}{(x-a)^2\sqrt{R}}=&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}+\chi(1)\int\frac{dx}{(x-a)\sqrt{R}}\\ &-\sqrt{R}\frac{\psi(1)}{x-a},\end{aligned}\]
\[\begin{aligned}\psi(1)&=\frac{1}{fa}=\frac{1}{\alpha+\beta a+\gamma a^2+\delta a^3+\varepsilon a^4},\\ \chi(1)&=-\frac{1}{2}f'a.\psi(1)=-\frac{1}{2}\frac{f'a}{fa}=-\frac{1}{2}\frac{\beta+2\gamma a+3\delta a^2+4\varepsilon a^3}{\alpha+\beta a+\gamma a^2+\delta a^3+\varepsilon a^4},\\ \varphi(0)&=-(\frac{1}{2}a\delta+\varepsilon a^2)\frac{1}{fa},\\ \varphi(1)&=\frac{1}{2}\delta\frac{1}{fa},\\ \varphi(2)&=\frac{\varepsilon}{fa}.\end{aligned}\]
Substituting these values gives
\[\begin{aligned}\int\frac{dx}{(x-a)^2\sqrt{fx}}=&-\frac{(\varepsilon a^2+\frac{1}{2}\delta a)}{fa}\int\frac{dx}{\sqrt{fx}}+\frac{\delta}{2fa}\int\frac{xdx}{\sqrt{fx}}+\frac{\varepsilon}{fa}\int\frac{x^2dx}{\sqrt{fx}}\\ &-\frac{1}{2}\frac{f'a}{fa}\int\frac{dx}{(x-a)\sqrt{fx}}-\frac{\sqrt{fx}}{(x-a)fa}.\end{aligned}\]
If \(a=0\), we have
\[\int\frac{dx}{x^2\sqrt{R}}=\frac{\delta}{2\alpha}\int\frac{xdx}{\sqrt{R}}+\frac{\varepsilon}{\alpha}\int\frac{x^2dx}{\sqrt{R}}-\frac{1}{2}\frac{\beta}{\alpha}\int\frac{dx}{x\sqrt{R}}-\frac{\sqrt{R}}{\alpha x}.\]

\NFolio{II}{100}15. From the form we have found for the quantities \(\psi(1)\), \(\psi(2)\), etc., it is obvious that equation (i) can always be used if \(\alpha'\gtrless0\); but in this case it becomes unusable because the coefficients are infinite. So we must consider this case separately. Now since \(\alpha'\) is equal to zero, we have \(\chi(m)=0\), so equation (h) takes the following form:
\[\begin{aligned}&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ &+\chi(1)\int\frac{dx}{(x-a)\sqrt{R}}+\chi(2)\int\frac{dx}{(x-a)^2\sqrt{R}}+\cdots+\chi(m)\int\frac{dx}{(x-a)^m\sqrt{R}}\\ &=\sqrt{R}\left(\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\cdots+\frac{\psi(m)}{(x-a)^m}\right),\end{aligned}\]
where we have put \(m+1\) in place of \(m\). In this equation we can set \(m=1\). So in this case it is always possible to express the integral \(\int\frac{dx}{(x-a)^m\sqrt{R}}\) in terms of the three integrals
\[\int\frac{dx}{\sqrt{R}},\quad\int\frac{xdx}{\sqrt{R}},\quad\int\frac{x^2dx}{\sqrt{R}}.\]

To complete the reduction, set \(\chi(m)=-1\), \(\chi(1)=\chi(2)=\cdots=0\). This gives
\[\left\{\begin{aligned}\int\frac{dx}{(x-a)^m\sqrt{R}}=&\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ &-\sqrt{R}\left(\frac{\psi(1)}{x-a}+\frac{\psi(2)}{(x-a)^2}+\cdots+\frac{\psi(m)}{(x-a)^m}\right).\end{aligned}\right.\tag{l'}\]
Now setting \(p=1,2,3\ldots m\) in equation (f) gives the following equations:
\[\begin{aligned}0&=\frac{1}{2}\beta'\psi(1)+\gamma'\psi(2)+\frac{3}{2}\delta'\psi(3)+2\varepsilon'\psi(4),\\ 0&=\frac{3}{2}\beta'\psi(2)+2\gamma'\psi(3)+\frac{5}{2}\delta'\psi(4)+3\varepsilon'\psi(5),\\ 0&=\frac{5}{2}\beta'\psi(3)+3\gamma'\psi(4)+\frac{7}{2}\delta'\psi(5)+4\varepsilon'\psi(6),\\ &\Dots\\ 0&=(m-\frac{7}{2})\beta'\psi(m-3)+(m-3)\gamma'\psi(m-2)+(m-\frac{5}{2})\delta'\psi(m-1)+(m-2)\varepsilon'\psi(m),\\ 0&=(m-\frac{5}{2})\beta'\psi(m-2)+(m-2)\gamma'\psi(m-1)+(m-\frac{3}{2})\delta'\psi(m),\\ 0&=(m-\frac{3}{2})\beta'\psi(m-1)+(m-1)\gamma'\psi(m),\\ 1&=(m-\frac{1}{2})\beta'\psi(m).\end{aligned}\]

From these equations we get by elimination: \NFolio{II}{101}\[\begin{aligned}\psi(m)&=\frac{1}{(m-\frac{1}{2})\beta'},\\ \psi(m-1)&=-\frac{(m-1)}{(m-\frac{1}{2})(m-\frac{3}{2})}.\frac{\gamma'}{\beta'^2},\\ \psi(m-2)&=\frac{(m-1)(m-2)}{(m-\frac{1}{2})(m-\frac{3}{2})(m-\frac{5}{2})}.\frac{\gamma'^2}{\beta'^3}-\frac{(m-\frac{3}{2})}{(m-\frac{1}{2})(m-\frac{5}{2})}.\frac{\delta'}{\beta'^2},\\ &\text{etc.}\end{aligned}\]
The general coefficient can be expressed as follows:
\[\left\{\begin{aligned}&\psi(m-p)=\sum\frac{(-1)^n}{(f'a)^{n+3}}.\frac{\left(m-\frac{k}{2}\right)\left(m-\frac{k'+k-1}{2}\right)\cdots\left(m-\frac{k^{(n)}+k^{(n-1)}-1}{2}\right)\left(m-\frac{k^{(n)}+p}{2}\right)}{(m-\frac{1}{2})(m+\frac{1}{2}-k)(m+\frac{1}{2}-k')\ldots(m+\frac{1}{2}-k^{(n)})(m-p-\frac{1}{2})}\\ &\times\frac{d^kfa}{1.2\ldots k.da^k}.\frac{d^{k'-k+1}fa}{1.2\ldots(k'-k+1)da^{k'-k+1}}\cdots\frac{d^{p-k^{(n)}+1}fa}{1.2\ldots(p-k^{(n)}+1)da^{p-k^{(n)}+1}}.\end{aligned}\right.\tag{m}\]

16. Equation (l') holds if \(\alpha'=0\), that is, if \(\alpha+\beta a+\gamma a^2+\delta a^3+\varepsilon a^4=0\). It follows that \(x-a\) is a factor of \(R\). So:

“Whenever \(x-a\) is a factor of \(R\), we can express the integral \(\int\frac{dx}{(x-a)^m\sqrt{R}}\) in terms of the three integrals \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\). In every other case this is impossible, for equation (h) presupposes \(m>1\).”

Let us set out to reduce the integral \(\int\frac{dx}{(x-a)\sqrt{R}}\), where \(x-a\) is a factor of \(R\). Since \(m=1\), we have
\[\int\frac{dx}{(x-a)\sqrt{R}}=\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}-\sqrt{R}\frac{\psi(1)}{x-a}.\]
Equation (\emph{m}) gives \(\psi(1)=\frac{1}{\frac{1}{2}f'a}=\frac{2}{f'a}\), and equations (g) give
\[\begin{aligned}\varphi(0)&=-(\varepsilon a^2+\frac{1}{2}\delta a)\psi(1)=-\frac{(2\varepsilon a^2+\delta a)}{f'a},\\ \varphi(1)&=\frac{1}{2}\delta\psi(1)=\frac{\delta}{f'a},\\ \varphi(2)&=\varepsilon\psi(1)=\frac{2\varepsilon}{f'a}.\end{aligned}\]
Substituting these values gives
\[\int\frac{dx}{(x-a)\sqrt{R}}=-\frac{(2\varepsilon a^2+a\delta)}{f'a}\int\frac{dx}{\sqrt{R}}+\frac{\delta}{f'a}\int\frac{xdx}{\sqrt{R}}+\frac{2\varepsilon}{f'a}\int\frac{x^2dx}{\sqrt{R}}-\frac{2}{f'a}\frac{\sqrt{R}}{x-a}.\]
\NFolio{II}{102}Let
\[R=(x-a)(x-a')(x-a'')(x-a''')=fx;\]
we have
\[\begin{gathered}\delta=-(a+a'+a''+a'''),\quad\varepsilon=1,\quad f'x=(x-a')(x-a'')(x-a''')+\cdots\\ f'a=(a-a')(a-a'')(a-a''').\end{gathered}\]
Making these substitutions gives
\[\begin{aligned}\int\frac{dx}{(x-a)\sqrt{R}}=&-\frac{a^2-a(a'+a''+a''')}{(a-a')(a-a'')(a-a''')}\int\frac{dx}{\sqrt{R}}-\frac{a+a'+a''+a'''}{(a-a')(a-a'')(a-a''')}\int\frac{xdx}{\sqrt{R}}\\ &+\frac{2}{(a-a')(a-a'')(a-a''')}\int\frac{x^2dx}{\sqrt{R}}-\frac{2}{(a-a')(a-a'')(a-a''')}\frac{\sqrt{R}}{x-a}.\end{aligned}\]

17. Let us now look for a relation between integrals of the form \(\int\frac{dx}{(x-b)\sqrt{R}}\). To do this, set
\[\varphi(0)\int\frac{dx}{(x-b)\sqrt{R}}+\varphi(1)\int\frac{dx}{(x-b')\sqrt{R}}+\varphi(2)\int\frac{dx}{(x-b'')\sqrt{R}}+\cdots=Q\sqrt{R}.\]

By differentiating, we readily see that the most general form we can give to \(Q\) is the following:
\[Q=\frac{A}{x-a}+\frac{A'}{x-a'}+\frac{A''}{x-a''}+\frac{A'''}{x-a'''},\]
where \(x-a\), \(x-a'\), \(x-a''\), \(x-a'''\) are the four factors of \(R\). So we have
\[\begin{gathered}\varphi(0)\int\frac{dx}{(x-a)\sqrt{R}}+\varphi(1)\int\frac{dx}{(x-a')\sqrt{R}}+\varphi(2)\int\frac{dx}{(x-a'')\sqrt{R}}+\varphi(3)\int\frac{dx}{(x-a''')\sqrt{R}}\\ =\sqrt{R}\left(\frac{A}{x-a}+\frac{A'}{x-a'}+\frac{A''}{x-a''}+\frac{A'''}{x-a'''}\right),\end{gathered}\]
or, substituting the values of \(\int\frac{dx}{(x-a)\sqrt{R}}\), etc., found above,
\[\begin{gathered}-\left(\varphi(0)\frac{2\varepsilon a^2+a\delta}{f'a}+\varphi(1)\frac{2\varepsilon a'^2+a'\delta}{f'a'}+\varphi(2)\frac{2\varepsilon a''^2+a''\delta}{f'a''}+\varphi(3)\frac{2\varepsilon a'''^2+a'''\delta}{f'a'''}\right)\int\frac{dx}{\sqrt{R}}\\ +\left(\frac{\delta\varphi(0)}{f'a}+\frac{\delta\varphi(1)}{f'a'}+\frac{\delta\varphi(2)}{f'a''}+\frac{\delta\varphi(3)}{f'a'''}\right)\int\frac{xdx}{\sqrt{R}}\\ +\left(\frac{2\varepsilon\varphi(0)}{f'a}+\frac{2\varepsilon\varphi(1)}{f'a'}+\frac{2\varepsilon\varphi(2)}{f'a''}+\frac{2\varepsilon\varphi(3)}{f'a'''}\right)\int\frac{x^2dx}{\sqrt{R}}\\ =\sqrt{R}\left\{\frac{A+\frac{2\varphi(0)}{f'a}}{x-a}+\frac{A'+\frac{2\varphi(1)}{f'a'}}{x-a'}+\frac{A''+\frac{2\varphi(2)}{f'a''}}{x-a''}+\frac{A'''+\frac{2\varphi(3)}{f'a'''}}{x-a'''}\right\}.\end{gathered}\]
\NFolio{II}{103}So we have
\[\begin{gathered}A=-\frac{2\varphi(0)}{f'a},\quad A'=-\frac{2\varphi(1)}{f'a'},\quad A''=-\frac{2\varphi(2)}{f'a''},\quad A'''=-\frac{2\varphi(3)}{f'a'''},\\ A(2\varepsilon a^2+a\delta)+A'(2\varepsilon a'^2+a'\delta)+A''(2\varepsilon a''^2+a''\delta)+A'''(2\varepsilon a'''^2+a'''\delta)=0,\\ A+A'+A''+A'''=0.\end{gathered}\]
From this we see that we can set any one of the quantities \(A\), \(A'\), etc., equal to zero. Let \(A'''=0\), for example. We have
\[\begin{gathered}A''=-A-A',\\ A[2\varepsilon(a^2-a''^2)+\delta(a-a'')]+A'[2\varepsilon(a'^2-a''^2)+\delta(a'-a'')]=0,\end{gathered}\]
so
\[A'=-\frac{2\varepsilon(a^2-a''^2)+\delta(a-a'')}{2\varepsilon(a'^2-a''^2)+\delta(a'-a'')}A=2\varepsilon(a^2-a''^2)+\delta(a-a'')=(a-a'')(a+a''-a'-a'''),\]
on setting
\[A=2\varepsilon(a''^2-a'^2)+\delta(a''-a')=(a''-a')(a''+a'-a-a'''),\]
and consequently
\[A''=2\varepsilon(a'^2-a^2)+\delta(a'-a)=(a'-a)(a'+a-a''-a''').\]
From this we deduce
\[\begin{aligned}\varphi(0)&=\frac{1}{2}(a-a')(a-a'')(a-a''')(a'-a'')(a'+a''-a-a'''),\\ \varphi(1)&=\frac{1}{2}(a'-a)(a'-a'')(a'-a''')(a''-a)(a+a''-a'-a'''),\\ \varphi(2)&=\frac{1}{2}(a''-a)(a''-a')(a''-a''')(a-a')(a+a'-a''-a'''),\end{aligned}\]
\[\varphi(0)\int\frac{dx}{(x-a)\sqrt{R}}+\varphi(1)\int\frac{dx}{(x-a')\sqrt{R}}+\varphi(2)\int\frac{dx}{(x-a'')\sqrt{R}}=\sqrt{R}\left(\frac{A}{x-a}+\frac{A'}{x-a'}+\frac{A''}{x-a''}\right).\tag{n}\]
This equation, as we see, contains a relation between any three of the four integrals
\[\int\frac{dx}{(x-a)\sqrt{R}},\quad\int\frac{dx}{(x-a')\sqrt{R}},\quad\int\frac{dx}{(x-a'')\sqrt{R}},\quad\int\frac{dx}{(x-a''')\sqrt{R}},\]
so we can determine two of them in terms of the other two.

18. Let us now find the relations that must hold between the quantities \(\varphi(0)\), \(\varphi(1)\), \(\varphi(2)\) for the expression
\[\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\]
to be reducible to integrals of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\).

\NFolio{II}{104}It is easy to see from what precedes that \(x-a\) must be a factor of \(R\). So by equation (n) we can set:
\[\begin{gathered}\varphi(0)\int\frac{dx}{\sqrt{R}}+\varphi(1)\int\frac{xdx}{\sqrt{R}}+\varphi(2)\int\frac{x^2dx}{\sqrt{R}}\\ =A\int\frac{dx}{(x-a)\sqrt{R}}+A'\int\frac{dx}{(x-a')\sqrt{R}}-\sqrt{R}\left(\frac{B}{x-a}+\frac{B'}{x-a'}\right).\end{gathered}\]
Substituting the values of \(\int\frac{dx}{(x-a)\sqrt{R}}\) and \(\int\frac{dx}{(x-a')\sqrt{R}}\) given by the equation in No. 16, we get:
\[\begin{gathered}\left(\varphi(0)+A\frac{2\varepsilon a^2+a\delta}{f'a}+A'\frac{2\varepsilon a'^2+a'\delta}{f'a'}\right)\int\frac{dx}{\sqrt{R}}+\left(\varphi(1)-A\frac{\delta}{f'a}-A'\frac{\delta}{f'a'}\right)\int\frac{xdx}{\sqrt{R}}\\ +\left(\varphi(2)-A\frac{2\varepsilon}{f'a}-A'\frac{2\varepsilon}{f'a'}\right)\int\frac{x^2dx}{\sqrt{R}}+\sqrt{R}\left\{\frac{B+\frac{2A}{f'a}}{x-a}+\frac{B'+\frac{2A'}{f'a'}}{x-a'}\right\}=0.\end{gathered}\]
So we have
\[\begin{aligned}&A=-\frac{1}{2}B.f'a,\quad A'=-\frac{1}{2}B'.f'a',\\ &\varphi(0)-\frac{1}{2}B(2\varepsilon a^2+a\delta)-\frac{1}{2}B'(2\varepsilon a'^2+a'\delta)=0,\\ &\varphi(1)+\frac{1}{2}\delta(B+B')=0,\\ &\varphi(2)+\varepsilon(B+B')=0.\end{aligned}\]
Eliminating \(B+B'\) between the last two equations gives
\[2\varepsilon\varphi(1)-\delta\varphi(2)=0,\quad\text{which gives}\quad\varphi(2)=\frac{2\varepsilon}{\delta}\varphi(1).\]
This, then, is the relation that must hold between \(\varphi(2)\) and \(\varphi(1)\). Setting \(\varphi(1)=0\) and \(\varphi(0)=1\) gives
\[\begin{gathered}\varphi(2)=0,\quad B'=-B,\quad1=\frac{1}{2}B[2\varepsilon(a^2-a'^2)+\delta(a-a')],\\ B=\frac{2}{(a-a')(a+a'-a''-a''')}=-B',\end{gathered}\]
so by substitution,
\[\begin{gathered}\int\frac{dx}{\sqrt{R}}=\frac{(a-a'')(a-a''')}{(a''+a'''-a-a')}\int\frac{dx}{(x-a)\sqrt{R}}+\frac{(a'-a'')(a'-a''')}{(a''+a'''-a-a')}\int\frac{dx}{(x-a')\sqrt{R}}\\ -\frac{2\sqrt{R}}{(a+a'-a''-a''')(x-a)(x-a')}.\end{gathered}\]

If we set \(\varphi(0)=0\) and \(\varphi(2)=1\), we have
\[\varphi(1)=\frac{\delta}{2\varepsilon},\quad B'=-B-\frac{1}{\varepsilon},\]
\NFolio{II}{105}\[B[2\varepsilon(a^2-a'^2)+\delta(a-a')]-\left(2a'^2+a'\frac{\delta}{\varepsilon}\right)=0,\]
which gives
\[\begin{aligned}B&=\frac{a'(a'-a-a''-a''')}{(a+a'-a''-a''')(a-a')},\\ B'&=\frac{a(a-a'-a''-a''')}{(a+a'-a''-a''')(a'-a)}.\end{aligned}\]
Substituting these values gives
\[\begin{gathered}\int\frac{x^2dx}{\sqrt{R}}+\frac{\delta}{2}\int\frac{xdx}{\sqrt{R}}=\frac{a'(a'-a-a''-a''').f'a}{2(a'-a)(a+a'-a''-a''')}\int\frac{dx}{(x-a)\sqrt{R}}\\ +\frac{a(a-a'-a''-a''').f'a'}{2(a-a')(a+a'-a''-a''')}\int\frac{dx}{(x-a')\sqrt{R}}\\ -\frac{\sqrt{R}}{(a-a')(a+a'-a''-a''')}\left(\frac{a'(a'-a-a''-a''')}{x-a}-\frac{a(a-a'-a''-a''')}{x-a'}\right).\end{gathered}\]

19. From what precedes we see that we can express \(\int\frac{dx}{\sqrt{R}}\) in terms of the integrals \(\int\frac{dx}{(x-a)\sqrt{R}}\) and \(\int\frac{dx}{(x-a')\sqrt{R}}\); but this does not hold for the integrals \(\int\frac{x^2dx}{\sqrt{R}}\) and \(\int\frac{xdx}{\sqrt{R}}\). Only the expression \(\int\frac{x^2dx}{\sqrt{R}}+\frac{\delta}{2}\int\frac{xdx}{\sqrt{R}}\) can be expressed in this way. When \(a+a'=a''+a'''\), the two equations of the preceding section break down. In this same case we can find a relation between two of the integrals \(\int\frac{dx}{(x-a)\sqrt{R}}\), etc. For if we multiply one of the equations of the preceding section by \(a+a'-a''-a'''\), we get
\[(a-a'')(a-a''')\int\frac{dx}{(x-a)\sqrt{R}}+(a'-a'')(a'-a''')\int\frac{dx}{(x-a')\sqrt{R}}=-\frac{2\sqrt{R}}{(x-a)(x-a')};\]
or, since \(a-a'''=a''-a'\) and \(a'-a'''=a''-a\),
\[\begin{gathered}\int\frac{dx}{(x-a)\sqrt{R}}+\int\frac{dx}{(x-a')\sqrt{R}}=\frac{2\sqrt{R}}{(a''-a)(a''-a')(x-a)(x-a')},\\ R=(x-a)(x-a')(x-a'')(x-a-a'+a'').\end{gathered}\]

20. We have now exhausted the subject of this chapter, namely to reduce the integral \(\int\frac{Pdx}{\sqrt{R}}\) as far as possible by algebraic functions, and we have given equations that make it as \NFolio{II}{106}easy as possible to reduce any given integral of the preceding form.

Let us go over the general results:

1. When \(P\) is an integral function of \(x\), \(\int\frac{Pdx}{\sqrt{R}}\) is always reducible to the integrals \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\).

2. When \(P\) is a fractional function of \(x\), the integral \(\int\frac{Pdx}{\sqrt{R}}\) is reducible to the integrals \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\) and to integrals of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\).

3. When \(x-a\) is a factor of \(R\), the integral \(\int\frac{dx}{(x-a)^m\sqrt{R}}\) is reducible to the integrals \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\), but in every other case this is impossible.

4. It is impossible to find a relation between several integrals of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\) unless \(x-a\) is a factor of \(R\), but in that case we can find a relation between three integrals of this form. If, in addition, \(a+a'=a''+a'''\), we can find a relation between two of them.

5. The integral \(\int\frac{dx}{\sqrt{R}}\) can be expressed in terms of two integrals of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\), where \(x-a\) is a factor of \(R\), if \(a+a'\) differs from \(a''+a'''\). The integrals \(\int\frac{xdx}{\sqrt{R}}\) and \(\int\frac{x^2dx}{\sqrt{R}}\), on the other hand, cannot be expressed in this way.

\ShortRule
\Head{\SecMark{II-13-s54}{CHAPTER II. Reduction of the integral /√R by logarithmic functions.}CHAPTER II.}
\Head{\emph{Reduction of the integral \(\int\frac{Pdx}{\sqrt{R}}\) by logarithmic functions.}}
\ShortRule
21. In the preceding chapter we reduced the integral \(\int\frac{Pdx}{\sqrt{R}}\) by algebraic functions, and we found that integrating it requires the \NFolio{II}{107}following four functions \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\) and \(\int\frac{dx}{(x-a)\sqrt{R}}\), which in general are irreducible by algebraic functions. In this chapter we will look for the relations that can be found between these four integrals by logarithmic functions. To do this, we must find the most general logarithmic function whose differential can be decomposed into terms of the form
\[\frac{Ax^ndx}{\sqrt{R}},\quad\frac{Adx}{(x-a)^m\sqrt{R}};\]
for by integrating the differential thus decomposed and using the reductions of the preceding chapter, we get the most general relation that can be found by logarithmic functions between the four given integrals.

22. It is easy to see that the logarithmic function we are looking for must have the following form:
\[\begin{gathered}T'=A\log(P+Q\sqrt{R})+A'\log(P'+Q'\sqrt{R})\\ +A''\log(P''+Q''\sqrt{R})+\cdots+A^{(n)}\log(P^{(n)}+Q^{(n)}\sqrt{R}),\end{gathered}\]
where \(P\), \(Q\), \(P'\), \(Q'\), etc., are integral functions of \(x\), and \(A\), \(A'\), etc., are constant coefficients.

Consider any term \(T=A\log(P+Q\sqrt{R})\). Differentiating gives
\[dT=A\frac{dP+dQ.\sqrt{R}+\frac{1}{2}\frac{QdR}{\sqrt{R}}}{P+Q\sqrt{R}},\]
or, multiplying numerator and denominator by \(P-Q\sqrt{R}\),
\[dT=A\frac{PdP-Q(RdQ+\frac{1}{2}QdR)}{P^2-Q^2R}+A\frac{\frac{1}{2}PQdR+(PdQ-QdP)R}{(P^2-Q^2R)\sqrt{R}},\]
which gives
\[T=\frac{A}{2}\log(P^2-Q^2R)+A\int\frac{\frac{1}{2}PQdR+(PdQ-QdP)R}{(P^2-Q^2R)\sqrt{R}}.\]
It is easy to see that we can disregard the first term of \(dT\), which is rational and gives the term \(\frac{A}{2}\log(P^2-Q^2R)\) in the expression for \(T\). If we subtract that term from \(T\), then, what remains is
\[A\log(P+Q\sqrt{R})-\frac{A}{2}\log(P^2-Q^2R)=\frac{A}{2}\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
\NFolio{II}{108}So we may set
\[T'=A\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}+A'\log\frac{P'+Q'\sqrt{R}}{P'-Q'\sqrt{R}}+\cdots.\]

The differential of this expression contains no rational part; differentiating gives
\[\begin{gathered}dT'=A\frac{PQdR+2(PdQ-QdP)R}{(P^2-Q^2R)\sqrt{R}}+A'\frac{P'Q'dR+2(P'dQ'-Q'dP')R}{(P'^2-Q'^2R)\sqrt{R}}+\cdots\\ =S'\frac{dx}{\sqrt{R}}.\end{gathered}\]
To find \(S'\), consider the term
\[A\frac{PQdR+2(PdQ-QdP)R}{(P^2-Q^2R)\sqrt{R}}=\frac{M}{N}.\frac{dx}{\sqrt{R}}.\]
From this we get
\[\frac{M}{N}=A\frac{PQ\frac{dR}{dx}+2\left(P\frac{dQ}{dx}-Q\frac{dP}{dx}\right)R}{P^2-Q^2R}.\]
Differentiating \(N=P^2-Q^2R\) gives
\[dN=2PdP-2QdQ.R-Q^2dR,\]
which gives
\[PdN=2P^2dP-2PQdQ.R-Q^2PdR,\]
and substituting its value \(N+Q^2R\) for \(P^2\) gives
\[PdN=2NdP+2Q^2RdP-2PQRdQ-Q^2PdR;\]
that is,
\[\frac{2N\frac{dP}{dx}-P\frac{dN}{dx}}{Q}=\frac{PQdR+2(PdQ-QdP)R}{dx};\]
so
\[M=A\frac{2N\frac{dP}{dx}-P\frac{dN}{dx}}{Q},\quad N=P^2-Q^2R.\]

23. From the value we have just found for \(M\), we see that if \((x-a)^m\) is a divisor of \(N\), \((x-a)^{m-1}\) must be a divisor of \(M\). So \(\frac{M}{N}\) cannot contain any term of the form \(\frac{B}{(x-a)^m}\) with \(m\) greater than one. The fractional terms in the function \(\frac{M}{N}\) are therefore all of the form \(\frac{B}{x-a}\). If, in addition, \(x-a\) were a factor of \(R\), it would also be a factor of \(P\), so in this case \(M\) and \(N\) would have \(x-a\) as a common factor. So \NFolio{II}{109}\(\frac{M}{N}\) cannot contain any term of the form \(\frac{B}{x-a}\) with \(x-a\) a factor of \(R\).

To find the form of the integral part of \(\frac{M}{N}\), suppose that \(P\) is a polynomial of degree \(m\), and \(Q\) one of degree \(n\).

We must distinguish three cases:
\[\text{1) if}\quad m>n+2,\quad\text{2) if}\quad m<n+2,\quad\text{3) if}\quad m=n+2.\]

1) If \(m>n+2\), \(N\) is of degree \(2m\) and \(M\) of degree \(m+n+3\), so \(\frac{M}{N}\) is of degree at most 0, and the only integral part it can contain is therefore a constant quantity.

2) If \(m<n+2\), \(N\) is of degree \(2n+4\) and \(M\) of degree \(n+m+3\), so \(\frac{M}{N}\) is of degree at most 0, and consequently its integral part is a constant.

3) If \(m=n+2\), \(N\) can be of any degree less than \(2m\). Let \(N\) then be of degree \(\mu\). We see that \(M\) is of degree \(\mu+m-1-n=\mu+1\) if \(\mu\) is not equal to \(2n+4\); for when it is equal, \(M\) is of degree \(\mu\) and \(\frac{M}{N}\) is of degree 0. So in this case \(\frac{M}{N}\) is of degree at most 1, and its integral part is of the form \(Bx+B'\).

It follows from what precedes that \(\frac{M}{N}\) is always of the form
\[\frac{M}{N}=Bx+B'+\frac{C}{x-a}+\frac{C'}{x-a'}+\frac{C''}{x-a''}+\cdots,\]
where \(x-a\), \(x-a'\), \(x-a'',\ldots\) are not factors of \(R\).

It follows that the integral \(\int\frac{x^2dx}{\sqrt{R}}\) is irreducible in all cases; it therefore constitutes a distinct transcendental function.

From the expression for \(\frac{M}{N}\) it is easy to conclude that \(\frac{dT'}{dx}\) has the form
\[\frac{dT'}{dx}=\left(k+k'x+\frac{L}{x-a}+\frac{L'}{x-a'}+\frac{L''}{x-a''}+\cdots+\frac{L^{(\nu)}}{x-a^{(\nu)}}\right)\frac{1}{\sqrt{R}},\]
which gives
\[T'=k\int\frac{dx}{\sqrt{R}}+k'\int\frac{xdx}{\sqrt{R}}+L\int\frac{dx}{(x-a)\sqrt{R}}+\cdots+L^{(\nu)}\int\frac{dx}{(x-a^{(\nu)})\sqrt{R}}.\]

\NFolio{II}{110}This, then, is the most general relation that can be found between the given integrals.

24. To apply the preceding equation, I will solve the following five problems:

1. Express the two integrals \(\int\frac{dx}{\sqrt{R}}\) and \(\int\frac{(x+c)dx}{\sqrt{R}}\) in terms of the smallest possible number of integrals of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\).

2. Reduce the integral \(\int\frac{Pdx}{\sqrt{R}}\) to the smallest possible number of integrals of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\), where \(P\) is a fractional function of \(x\) and the integral can be decomposed into terms of the form \(\int\frac{dx}{(x-c)\sqrt{R}}\).

3. What is the smallest number of elliptic integrals between which a relation can be found?

4. Find all the integrals of the form \(\int\frac{(k+k'x)dx}{\sqrt{R}}\) that can be integrated by logarithms.

5. Find all the integrals of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\) that can be expressed in terms of the integrals \(\int\frac{dx}{\sqrt{R}}\) and \(\int\frac{xdx}{\sqrt{R}}\) by means of logarithms.

\ShortRule
\Head{\emph{Problem I.}}
\Head{\emph{Express the integral \(\int\frac{(k+k'x)dx}{\sqrt{R}}\) in terms of the smallest possible number of integrals of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\).}}
\ShortRule
25. Let \(P\), \(Q\), \(P'\), \(Q'\), \(P''\), \(Q'',\ldots P^{(r)}\), \(Q^{(r)}\) be of degrees \(m\), \(n\), \(m'\), \(n'\), \(m''\), \(n'',\ldots m^{(r)}\), \(n^{(r)}\) in that order. These quantities contain \(m+n+m'+n'+\cdots+m^{(r)}+n^{(r)}+r+1\) undetermined coefficients. In addition, the coefficients \(A\), \(A',\ldots A^{(r)}\) are \(r+1\) in number. So in all we have \(m+n+m'+n'+\cdots+m^{(r)}+n^{(r)}+2r+2=\alpha'\) undetermined coefficients.

\NFolio{II}{111}Suppose that
\[\begin{gathered}m=n+2,\quad m'=n'+2,\ldots m^{(p-1)}=n^{(p-1)}+2,\\ m^{(p)}>n^{(p)}+2,\quad m^{(p+1)}>n^{(p+1)}+2,\ldots m^{(p+p'-1)}>n^{(p+p'-1)}+2,\\ m^{(p+p')}<n^{(p+p')}+2,\ldots m^{(r)}<n^{(r)}+2.\end{gathered}\]

It follows that
\[\begin{aligned}&N\quad\text{is of degree}\quad2m,\\ &N'\ldots2m',\\ &N''\ldots2m'',\\ &\Dots\\ &N^{(p-1)}\ldots2m^{(p-1)},\\ &N^{(p)}\ldots2m^{(p)},\\ &\Dots\\ &N^{(p+p'-1)}\quad\text{is of degree}\quad2m^{(p+p'-1)},\\ &N^{(p+p')}\ldots2n^{(p+p')}+4,\\ &N^{(p+p'+1)}\ldots2n^{(p+p'+1)}+4,\\ &\Dots\\ &N^{(r)}\ldots2n^{(r)}+4.\end{aligned}\]
From this we see that
\[\begin{gathered}A\frac{M}{N}+A'\frac{M'}{N'}+A''\frac{M''}{N''}+\cdots+A^{(r)}\frac{M^{(r)}}{N^{(r)}}\\ =k+k'x+\frac{C+C_1x+C_2x^2+\cdots+C_{\nu'}x^{\nu'}}{D+D_1x+D_2x^2+\cdots+D_\nu x^\nu}=S,\end{gathered}\]
where
\[\begin{gathered}\nu=2m+2m'+2m''+\cdots+2m^{(p+p'-1)}+2n^{(p+p')}+2n^{(p+p'+1)}+\cdots+2n^{(r)}\\ +4(r-p-p'+1),\quad\text{and}\quad\nu'<\nu.\end{gathered}\]

Since there are \(\alpha'\) undetermined coefficients, we can make \(S\) take the form:
\[S=k+k'x+\frac{C+C_1x+\cdots+C_{\nu-\alpha'+1}.x^{\nu-\alpha'+1}}{D+D_1x+\cdots+D_{\nu-\alpha'+2}.x^{\nu-\alpha'+2}},\]
with \(k\) and \(k'\) arbitrary.

We can therefore express \(\int\frac{(k+k'x)dx}{\sqrt{R}}\) in terms of \(\nu-\alpha'+2\) integrals of the \NFolio{II}{112}form \(\int\frac{dx}{(x-a)\sqrt{R}}\). We now have to determine \(m\), \(n\), \(m'\), \(n'\), etc., and \(r\) so that the quantity \(\nu-\alpha'+2\) becomes as small as possible.

We have
\[\begin{gathered}\alpha'=2m+2m'+2m''+\cdots+2m^{(p-1)}-2p\\ +m^{(p)}+n^{(p)}+m^{(p+1)}+n^{(p+1)}+\cdots+n^{(r)}+2r+2.\end{gathered}\]
So
\[\begin{aligned}\nu-\alpha'+2=&m^{(p)}+m^{(p+1)}+m^{(p+2)}+\cdots+m^{(p+p'-1)}\\ &-n^{(p)}-n^{(p+1)}-n^{(p+2)}-\cdots-n^{(p+p'-1)}\\ &-m^{(p+p')}-m^{(p+p'+1)}-\cdots-m^{(r)}\\ &+n^{(p+p')}+n^{(p+p'+1)}+\cdots+n^{(r)}\\ &+4(r-p-p'+1)-2r+2p.\end{aligned}\]
We readily see that this expression attains its minimum when we set \(p'=0\) and \(r=p-1\). We then get \(\nu-\alpha'+2=2\), with \(r\) still arbitrary. It follows that we can set
\[\begin{gathered}A\frac{M}{N}+A'\frac{M'}{N'}+\cdots+A^{(r)}\frac{M^{(r)}}{N^{(r)}}=k+k'x+\frac{C+C_1x}{D+D_1x+D_2x^2}\\ =k+k'x+\frac{L}{x-a}+\frac{L'}{x-a'}.\end{gathered}\]
Multiplying by \(\frac{dx}{\sqrt{R}}\) and integrating gives
\[\int\frac{(k+k'x)dx}{\sqrt{R}}=T'-L\int\frac{dx}{(x-a)\sqrt{R}}-L'\int\frac{dx}{(x-a')\sqrt{R}}.\]

26. Since \(r\) is arbitrary, the simplest choice is to set \(r=0\), which gives
\[T'=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
Moreover, since \(n\) is arbitrary, let \(n=0\), which gives \(m=n+2=2\). Let us therefore set
\[P=f+f'x+f''x^2,\quad\text{and}\quad Q=1;\]
we have
\[\begin{gathered}N=P^2-Q^2R=(f+f'x+f''x^2)^2-R,\\ M=A\left(2N\frac{dP}{dx}-P\frac{dN}{dx}\right)=A\left(P\frac{dR}{dx}-2R\frac{dP}{dx}\right).\end{gathered}\]
Let
\[N=D+D_1x+D_2x^2;\]
\NFolio{II}{113}we have
\[\begin{aligned}D&=f^2-\alpha,\\ D_1&=2ff'-\beta,\\ D_2&=f'^2+2ff''-\gamma,\\ 0&=2f'f''-\delta,\\ 0&=f''^2-\varepsilon.\end{aligned}\]
From these equations we get \(f''=\sqrt{\varepsilon}\), \(f'=\frac{\delta}{2\sqrt{\varepsilon}}\). We also have
\[\begin{gathered}M=A[2(D+D_1x+D_2x^2)(f'+2f''x)-(D_1+2D_2x)(f+f'x+f''x^2)]\\ =C+C_1x+C_2x^2+C_3x^3.\end{gathered}\]
From this we get
\[\begin{aligned}C&=2ADf'-AD_1f,\\ C_1&=4ADf''+AD_1f'-2AD_2f,\\ C_2&=3AD_1f''=3AD_1\sqrt{\varepsilon},\\ C_3&=2AD_2f''=2AD_2\sqrt{\varepsilon},\end{aligned}\]
so
\[\frac{M}{N}=\frac{C+C_1x+C_2x^2+C_3x^3}{D+D_1x+D_2x^2}=\frac{C_3}{D_2}x+\frac{C_2D_2-C_3D_1}{D_2^2}+\frac{C'+C_1'x}{D+D_1x+D_2x^2},\]
where for brevity we have set
\[\begin{gathered}\frac{C_1D_2-C_3D}{D_2}-\frac{D_1(C_2D_2-C_3D_1)}{D_2^2}=C_1',\\ \text{and}\quad C-\frac{D(C_2D_2-C_3D_1)}{D_2^2}=C'.\end{gathered}\]
Let
\[\frac{C_3}{D_2}=k',\quad\frac{C_2D_2-C_3D_1}{D_2^2}=k.\]
Substituting the values of \(C_3\), \(C_2\), \(D_2\) and \(D_1\), we have
\[\begin{gathered}\frac{2AD_2\sqrt{\varepsilon}}{D_2}=2A\sqrt{\varepsilon}=k',\quad\text{so}\quad A=\frac{k'}{2\sqrt{\varepsilon}},\\ k=\frac{AD_1\sqrt{\varepsilon}}{D_2}=\frac{k'}{2}\frac{D_1}{D_2}=\frac{k'}{2}.\frac{2ff'-\beta}{f'^2+2ff''-\gamma}.\end{gathered}\]
Substituting the values of \(f'\) and \(f''\) gives
\[f=\frac{k(\delta^2-4\varepsilon\gamma)+2k'\varepsilon\beta}{2(\delta k'-4\varepsilon k)\sqrt{\varepsilon}}.\]
\NFolio{II}{114}Knowing \(f\), we have
\[\begin{aligned}D&=f^2-\alpha,\\ D_1&=\frac{\delta}{\sqrt{\varepsilon}}f-\beta,\\ D_2&=\frac{\delta^2}{4\varepsilon}+2f\sqrt{\varepsilon}-\gamma,\\ C_1'&=k\beta-k'\alpha-\frac{k'\delta\beta}{4\varepsilon}-\frac{k\delta-k'\gamma}{\sqrt{\varepsilon}}f-k'f^2,\\ C'&=\alpha k-\frac{\alpha\delta}{2\varepsilon}k'+\frac{k'\beta}{2\sqrt{\varepsilon}}f-kf^2.\end{aligned}\]
Now let
\[\frac{C'+C_1'x}{D+D_1x+D_2x^2}=\frac{L}{x-a}+\frac{L'}{x-a'};\]
we get
\[\begin{gathered}\int\frac{(k+k'x)dx}{\sqrt{R}}=-L\int\frac{dx}{(x-a)\sqrt{R}}-L'\int\frac{dx}{(x-a')\sqrt{R}}\\ +\frac{k'}{2\sqrt{\varepsilon}}\log\left\{\frac{f+\frac{\delta}{2\sqrt{\varepsilon}}.x+\sqrt{\varepsilon}.x^2+\sqrt{R}}{f+\frac{\delta}{2\sqrt{\varepsilon}}.x+\sqrt{\varepsilon}.x^2-\sqrt{R}}\right\},\end{gathered}\]
which is the reduction we wanted.

27. Let us apply this equation to the case where \(k=0\) and \(k'=1\). In this case we have
\[\begin{aligned}f&=\frac{\beta}{\delta}\sqrt{\varepsilon},\\ D&=\frac{\varepsilon\beta^2-\alpha\delta^2}{\delta^2},\\ D_1&=0,\\ D_2&=\frac{\delta^2}{4\varepsilon}+\frac{2\beta\varepsilon}{\delta}-\gamma,\\ C'&=\frac{\beta^2}{2\delta}-\frac{\alpha\delta}{2\varepsilon},\\ C_1'&=-\alpha-\frac{\beta\delta}{4\varepsilon}-\frac{\beta^2\varepsilon}{\delta^2}+\frac{\beta\gamma}{\delta},\end{aligned}\]
so
\[\frac{C'+C_1'x}{D+D_1x+D_2x^2}=\frac{\frac{C_1'}{D_2}x+\frac{C'}{D_2}}{x^2+\frac{D}{D_2}}=\frac{L}{x-\sqrt{-\frac{D}{D_2}}}+\frac{L'}{x+\sqrt{-\frac{D}{D_2}}},\]
where we find \NFolio{II}{115}\[\begin{aligned}L&=\frac{1}{2}\frac{C_1'}{D_2}+\frac{1}{2}C'\sqrt{-\frac{1}{DD_2}},\\ L'&=\frac{1}{2}\frac{C_1'}{D_2}-\frac{1}{2}C'\sqrt{-\frac{1}{DD_2}}.\end{aligned}\]
Substituting these values gives
\[\begin{gathered}\int\frac{xdx}{\sqrt{R}}=(G+H\sqrt{K})\int\frac{dx}{(x-\sqrt{K})\sqrt{R}}+(G-H\sqrt{K})\int\frac{dx}{(x+\sqrt{K})\sqrt{R}}\\ +\frac{1}{2\sqrt{\varepsilon}}.\log\frac{\frac{\beta}{\delta}\sqrt{\varepsilon}+\frac{\delta}{2\sqrt{\varepsilon}}.x+\sqrt{\varepsilon}.x^2+\sqrt{R}}{\frac{\beta}{\delta}\sqrt{\varepsilon}+\frac{\delta}{2\sqrt{\varepsilon}}.x+\sqrt{\varepsilon}.x^2-\sqrt{R}},\end{gathered}\]
where
\[\begin{aligned}G&=\frac{4\alpha\delta^2\varepsilon+\beta\delta^3+4\beta^2\varepsilon^2-4\beta\gamma\delta\varepsilon}{2(\delta^4+8\beta\delta\varepsilon^2-4\gamma\delta^2\varepsilon)},\\ H&=\frac{\delta}{4\varepsilon},\\ K&=\frac{4\varepsilon}{\delta}.\frac{\varepsilon\beta^2-\alpha\delta^2}{4\gamma\delta\varepsilon-8\beta\varepsilon^2-\delta^3}.\end{aligned}\]

28. We must consider separately the cases in which some of the coefficients \(K\), \(G\), \(H\) become infinite. If \(D_2=0\), we have
\[\begin{gathered}\frac{M}{N}=\frac{C+C_1x+C_2x^2}{D+D_1x}=\frac{C_2}{D_1}x+\frac{C_1D_1-DC_2}{D_1^2}+\frac{C-D\frac{C_1D_1-C_2D}{D_1^2}}{D+D_1x},\\ C=2ADf'-AD_1f=A\left(\frac{D\delta}{\sqrt{\varepsilon}}-D_1f\right),\\ C_1=4ADf''+AD_1f'=A\left(4D\sqrt{\varepsilon}+\frac{D_1\delta}{2\sqrt{\varepsilon}}\right),\\ \frac{\delta^2}{4\varepsilon}+2f\sqrt{\varepsilon}-\gamma=0,\quad\text{so}\quad f=\frac{4\varepsilon\gamma-\delta^2}{8\varepsilon\sqrt{\varepsilon}},\\ \frac{C_2}{D_1}=k',\quad\frac{C_1D_1-C_2D}{D_1^2}=k,\quad\text{so}\quad k'=3A\sqrt{\varepsilon},\quad A=\frac{k'}{3\sqrt{\varepsilon}}.\end{gathered}\]
We find \(k=\frac{k'}{6}\frac{\delta}{\varepsilon}+\frac{k'}{3}\frac{D}{D_1}\). Let \(\frac{D}{D_1}=\mu\); we have
\[\begin{gathered}\mu=\frac{6k\varepsilon-k'\delta}{2k'\varepsilon},\\ \frac{M}{N}=k'x+k+\frac{C-Dk}{D+D_1x}=k'x+k+\frac{\frac{C}{D_1}-\frac{D}{D_1}k}{\frac{D}{D_1}+x}.\end{gathered}\]
\NFolio{II}{116}Now \(\frac{C}{D_1}=-Af+\frac{A\delta}{\sqrt{\varepsilon}}\frac{D}{D_1}=-\frac{k'f}{3\sqrt{\varepsilon}}+\frac{k'\delta}{3\varepsilon}.\mu\), so
\[\frac{M}{N}=k'x+k+\frac{\left(\frac{k'\delta}{3\varepsilon}-k\right)\mu-\frac{k'}{3\sqrt{\varepsilon}}f}{x+\mu}.\]
We also find
\[\mu=\frac{f^2-\alpha}{f\delta-\beta\sqrt{\varepsilon}}.\sqrt{\varepsilon}.\]
From the expression for \(\frac{M}{N}\) it follows that we have
\[\begin{gathered}\int\frac{(k+k'x)dx}{\sqrt{R}}=\left[\frac{k'}{3\sqrt{\varepsilon}}f-\left(\frac{k'\delta}{3\varepsilon}-k\right)\mu\right]\int\frac{dx}{(x+\mu)\sqrt{R}}\\ +\frac{k'}{3\sqrt{\varepsilon}}\log\left\{\frac{f+\frac{\delta}{2\sqrt{\varepsilon}}x+\sqrt{\varepsilon}x^2+\sqrt{R}}{f+\frac{\delta}{2\sqrt{\varepsilon}}x+\sqrt{\varepsilon}x^2-\sqrt{R}}\right\},\end{gathered}\]
where
\[\begin{gathered}f=\frac{4\varepsilon\gamma-\delta^2}{8\varepsilon\sqrt{\varepsilon}},\\ \mu=\frac{6k\varepsilon-k'\delta}{2k'\varepsilon}=\frac{(f^2-\alpha)\sqrt{\varepsilon}}{f\delta-\beta\sqrt{\varepsilon}}.\end{gathered}\]
If we set \(k=0\), \(k'=1\), we have
\[\begin{gathered}\int\frac{xdx}{\sqrt{R}}=\frac{1}{3\varepsilon}(\mu'-\mu\delta)\int\frac{dx}{(x+\mu)\sqrt{R}}\\ +\frac{1}{3\sqrt{\varepsilon}}\log\left\{\frac{\frac{\mu'}{\sqrt{\varepsilon}}+\frac{\delta}{2\sqrt{\varepsilon}}x+\sqrt{\varepsilon}x^2+\sqrt{R}}{\frac{\mu'}{\sqrt{\varepsilon}}+\frac{\delta}{2\sqrt{\varepsilon}}x+\sqrt{\varepsilon}x^2-\sqrt{R}}\right\},\end{gathered}\]
where
\[\mu'=\frac{4\varepsilon\gamma-\delta^2}{8\varepsilon},\quad\mu=-\frac{\delta}{2\varepsilon}=\frac{\mu'^2-\alpha\varepsilon}{\mu'\delta-\beta\varepsilon}.\]

So we have the following relation between the coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\):
\[(4\varepsilon\gamma-\delta^2)^2+4\delta^2(4\varepsilon\gamma-\delta^2)-32\beta\delta\varepsilon^2-64\alpha\varepsilon^3=0.\]

29. In what precedes we reduced \(\frac{M}{N}\) to the form \(\frac{C+C_1x+C_2x^2+C_3x^3}{D+D_1x+D_2x^2}\) by setting \(P^2-Q^2R=D+D_1x+D_2x^2\). We can also do it as follows. Let
\[\begin{aligned}R&=(p+qx+rx^2)(p'+q'x+x^2)\\ P&=f(p'+q'x+x^2),\quad Q=1;\end{aligned}\]
\NFolio{II}{117}we have
\[N=P^2-Q^2R=f^2(p'+q'x+x^2)^2-(p'+q'x+x^2)(p+qx+rx^2),\]
or
\[N=(p'+q'x+x^2)[f^2(p'+q'x+x^2)-(p+qx+rx^2)].\]
Let
\[N=(p'+q'x+x^2)(D+D_1x+D_2x^2);\]
we have
\[\begin{aligned}D&=f^2p'-p,\\ D_1&=f^2q'-q,\\ D_2&=f^2-r.\end{aligned}\]
Now \(M=A\left(P\frac{dR}{dx}-2R\frac{dP}{dx}\right)\); so
\[M=A(p'+q'x+x^2)\left(f\frac{dR}{dx}-2(p+qx+rx^2)\frac{dP}{dx}\right),\]
that is,
\[M=A(p'+q'x+x^2)[f\beta+2f\gamma x+3f\delta x^2+4f\varepsilon x^3-2(p+qx+rx^2)(fq'+2fx)].\]
Let
\[M=(p'+q'x+x^2)(C+C_1x+C_2x^2+C_3x^3);\]
we get
\[\begin{aligned}C&=A(f\beta-2fpq'),\\ C_1&=A(2f\gamma-4fp-2fqq'),\\ C_2&=A(3f\delta-4fq-2frq'),\\ C_3&=A(4f\varepsilon-4fr)=0,\quad\text{since}\quad r=\varepsilon.\end{aligned}\]

Since \(C_3=0\), we see that it is impossible to reduce the integral \(\int\frac{(k+x)dx}{\sqrt{R}}\) in this way. But since \(f\) is then arbitrary, we can determine it so that \(\int\frac{dx}{\sqrt{R}}\) is reducible to a single integral of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\). To do this, set
\[D+D_1x+D_2x^2=D_2(x-a)^2,\]
from which it follows that
\[D_1^2=4DD_2.\]
Substituting the values of \(D\), \(D_1\), \(D_2\) gives
\[(f^2q'-q)^2=4(f^2p'-p)(f^2-r),\]
that is, \NFolio{II}{118}\[f^4(q'^2-4p')-f^2(2qq'-4p-4p'r)+q^2-4pr=0.\]
This equation will serve to determine \(f\). Knowing \(f\), we also have \(D\), \(D_1\), \(D_2\) and \(a\).

Since \(M\) must be divisible by \(x-a\), let
\[C+C_1x+C_2x^2=(x-a)(k+k'x);\]
from this we get
\[C=-ak,\quad C_1=k-ak',\quad C_2=k',\]
and on eliminating the quantities \(k\) and \(k'\),
\[C_1=-\frac{C}{a}-aC_2,\quad\text{or}\quad C_2a^2+C_1a+C=0,\]
which gives the value of \(a\), namely
\[a=-\frac{C_1}{2C_2}\pm\sqrt{\frac{C_1^2}{4C_2^2}-\frac{C}{C_2}}.\]
We have
\[\frac{M}{N}=\frac{C+C_1x+C_2x^2}{D+D_1x+D_2x^2}=\frac{(k+k'x)(x-a)}{D_2(x-a)^2},\]
so
\[\frac{M}{N}=\frac{k+k'x}{D_2(x-a)}=\frac{k'}{D_2}+\frac{k+ak'}{D_2(x-a)}.\]
Let \(\frac{k'}{D_2}=1\); we have \(k'=D_2\), so \(D_2=C_2\), or, substituting the values of these quantities,
\[f^2-r=A(3f\delta-4fq-2frq'),\]
which gives
\[A=\frac{f^2-r}{f(3\delta-4q-2rq')}.\]
Now \(\delta=rq'+q\), so
\[A=\frac{f^2-r}{f(rq'-q)}.\]
We found \(k=-\frac{C}{a}\), so by substitution,
\[k=-\frac{Af}{a}(\beta-2pq').\]
Now \(\beta=pq'+p'q\), so
\[\begin{gathered}k=\frac{Af}{a}(pq'-qp')=\frac{(f^2-r)(pq'-qp')}{a(rq'-q)},\\ D_2=f^2-r,\end{gathered}\]
hence \NFolio{II}{119}\[\frac{k}{D_2}=\frac{pq'-qp'}{a(rq'-q)},\]
and
\[\left(\frac{k}{D_2}+a\frac{k'}{D_2}\right)=a+\frac{pq'-qp'}{a(rq'-q)}=\frac{pq'-qp'+(rq'-q)a^2}{(rq'-q)a}=L.\]
Substituting this value in the expression for \(\frac{M}{N}\) gives
\[\frac{M}{N}=1+L\frac{1}{x-a},\]
so
\[\int\frac{dx}{\sqrt{R}}=-L\int\frac{dx}{(x-a)\sqrt{R}}+A.\log\frac{f(p'+q'x+x^2)+\sqrt{R}}{f(p'+q'x+x^2)-\sqrt{R}},\]
where
\[\begin{gathered}R=(p+qx+rx^2)(p'+q'x+x^2),\\ L=\frac{pq'-qp'+(rq'-q)a^2}{(rq'-q)a},\\ A=\frac{f^2-r}{f(rq'-q)},\quad a=\frac{q-q'f^2}{2(f^2-r)},\\ f^4(q'^2-4p')-f^2(2qq'-4p-4p'r)+q^2-4pr=0.\end{gathered}\]

30. Let us apply this formula to the case where \(r=1\), \(q'=-q\) and \(p'=p\). We have
\[\begin{gathered}R=(p+qx+x^2)(p-qx+x^2),\\ f^4(q^2-4p)+f^2(2q^2+8p)+q^2-4p=0.\end{gathered}\]
From this we get
\[f=\frac{q\pm2\sqrt{p}}{\sqrt{4p-q^2}}.\]
We have
\[a=\frac{q-q'f^2}{2(f^2-r)}=-\frac{1+f^2}{1-f^2}.\frac{q}{2}.\]
Substituting the value of \(f\) here and simplifying gives
\[a=\pm\sqrt{p}.\]
In the same way we have
\[A=\frac{f^2-r}{f(rq'-q)}=\frac{1-f^2}{2fq}=-\frac{1}{\sqrt{4p-q^2}}.\]
The expression for \(L\) gives
\[L=\frac{p}{a}+a=\pm2\sqrt{p}.\]
Substituting the values we have found gives \NFolio{II}{120}\[\begin{gathered}\int\frac{dx}{\sqrt{(p+qx+x^2)(p-qx+x^2)}}=-2\sqrt{p}\int\frac{dx}{(x-\sqrt{p})\sqrt{(p+qx+x^2)(p-qx+x^2)}}\\ -\frac{1}{\sqrt{4p-q^2}}.\log\frac{\frac{q+2\sqrt{p}}{\sqrt{4p-q^2}}\sqrt{p-qx+x^2}+\sqrt{p+qx+x^2}}{\frac{q+2\sqrt{p}}{\sqrt{4p-q^2}}\sqrt{p-qx+x^2}-\sqrt{p+qx+x^2}}.\end{gathered}\]

31. By supposing \(P=f+f'x+f''x^2\), we can reduce the integral \(\int\frac{dx}{\sqrt{R}}\) in several other ways, namely by making the following suppositions:
\[\begin{aligned}R&=\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4,\\ P&=f+f'x+f''x^2.\end{aligned}\]

1. \(N=P^2-R=k(x-a)^4\).

2. \(N=P^2-R=k(x+p)(x-a)^3\), where \(x+p\) is a factor of \(R\).

3. \(N=P^2-R=k(x^2+px+q)(x-a)^2\), where \(x^2+px+q\) is a factor of \(R\).

The third case is the one we have dealt with; let us consider the first as well. We have
\[(f+f'x+f''x^2)^2-(\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4)=k(x-a)^4,\]
so
\[\begin{aligned}f^2-\alpha&=ka^4,\\ 2ff'-\beta&=-4ka^3,\\ f'^2+2ff''-\gamma&=6ka^2,\\ 2f'f''-\delta&=-4ka,\\ f''^2-\varepsilon&=k.\end{aligned}\]

From these equations we can determine the five quantities \(k\), \(a\), \(f\), \(f'\), \(f''\); but we can find them more easily as follows. Let
\[R=\varepsilon(x-p)(x-p')(x-p'')(x-p''').\]
If in the equation
\[f+f'x+f''x^2=\sqrt{k(x-a)^4+R}\]
we substitute for \(x\) the values \(p\), \(p'\), \(p''\), \(p'''\), we get
\[\begin{aligned}f+pf'+p^2f''&=(p-a)^2\sqrt{k},\\ f+p'f'+p'^2f''&=i(p'-a)^2\sqrt{k},\\ f+p''f'+p''^2f''&=i'(p''-a)^2\sqrt{k},\\ f+p'''f'+p'''^2f''&=i''(p'''-a)^2\sqrt{k},\end{aligned}\]
\NFolio{II}{121}where \(i\), \(i'\) and \(i''\) denote the two signs \(\pm\). From this we get
\[(p-p')f'+(p^2-p'^2)f''=[(p-a)^2-i(p'-a)^2]\sqrt{k}.\]
Dividing by \(p-p'\) gives
\[f'+(p+p')f''=\frac{(p-a)^2-i(p'-a)^2}{p-p'}\sqrt{k}.\]
In the same way,
\[\begin{gathered}f'+(p+p'')f''=\frac{(p-a)^2-i'(p''-a)^2}{p-p''}\sqrt{k}.\\ f'+(p+p''')f''=\frac{(p-a)^2-i''(p'''-a)^2}{p-p'''}\sqrt{k}.\end{gathered}\]
From these equations we get in the same way
\[(p'-p'')f''=(p-a)^2\left(\frac{1}{p-p'}-\frac{1}{p-p''}\right)\sqrt{k}-\left(\frac{i(p'-a)^2}{p-p'}-\frac{i'(p''-a)^2}{p-p''}\right)\sqrt{k},\]
which gives
\[f''=\left(\frac{(p-a)^2}{(p-p')(p-p'')}-\frac{i(p'-a)^2}{(p-p')(p'-p'')}+\frac{i'(p''-a)^2}{(p-p'')(p'-p'')}\right)\sqrt{k}.\]
In the same way,
\[f''=\left(\frac{(p-a)^2}{(p-p')(p-p''')}-\frac{i(p'-a)^2}{(p-p')(p'-p''')}+\frac{i''(p'''-a)^2}{(p-p''')(p'-p''')}\right)\sqrt{k}.\]
So finally
\[\left.\begin{aligned}&(p-a)^2\left(\frac{1}{(p-p')(p-p'')}-\frac{1}{(p-p')(p-p''')}\right)\\ &-i(p'-a)^2\left(\frac{1}{(p-p')(p'-p'')}-\frac{1}{(p-p')(p'-p''')}\right)\\ &+\frac{i'(p''-a)^2}{(p-p'')(p'-p'')}-\frac{i''(p'''-a)^2}{(p-p''')(p'-p''')}\end{aligned}\right\}=0,\]
or
\[\left.\begin{aligned}&\frac{(p-a)^2}{(p-p')(p-p'')(p-p''')}+\frac{i.(p'-a)^2}{(p'-p)(p'-p'')(p'-p''')}\\ &+\frac{i'.(p''-a)^2}{(p''-p)(p''-p')(p''-p''')}+\frac{i''.(p'''-a)^2}{(p'''-p)(p'''-p')(p'''-p'')}\end{aligned}\right\}=0.\]
So
\[C-2C_1a+C_2a^2=0,\]
where
\[\begin{aligned}C&=\frac{p^2}{(p-p')(p-p'')(p-p''')}+\frac{ip'^2}{(p'-p)(p'-p'')(p'-p''')}+\cdots,\\ C_1&=\frac{p}{(p-p')(p-p'')(p-p''')}+\frac{ip'}{(p'-p)(p'-p'')(p'-p''')}+\cdots,\\ C_2&=\frac{1}{(p-p')(p-p'')(p-p''')}+\frac{i}{(p'-p)(p'-p'')(p'-p''')}+\cdots.\end{aligned}\]

\NFolio{II}{122}As for the values of \(i\), \(i'\) and \(i''\), we can only set \(i=1\), \(i'=-1\), \(i''=-1\), for in every other case we get \(f''=\sqrt{k}\), which gives \(\varepsilon=0\). Let \(i=1\), \(i'=-1\) and \(i''=-1\), then; we readily find
\[\begin{aligned} C&=-2\frac{pp'.(p''+p''')-p''p'''.(p+p')}{(p-p'')(p-p''')(p'-p'')(p'-p''')},\\ C_1&=-2\frac{pp'-p''p'''}{(p-p'')(p-p''')(p'-p'')(p'-p''')},\\ C_2&=-2\frac{p+p'-p''-p'''}{(p-p'')(p-p''')(p'-p'')(p'-p''')}, \end{aligned}\]
so
\[(p+p'-p''-p''')a^2-2(pp'-p''p''')a+pp'(p''+p''')-p''p'''(p+p')=0.\]
Knowing \(a\), we have
\[f''=\frac{p+p'+p''+p'''-4a}{p+p'-p''-p'''}\sqrt{k};\]
so on setting \(\varepsilon=1\), the equation \(f''^2-\varepsilon=k\) becomes
\[\left[\left(\frac{p+p'+p''+p'''-4a}{p+p'-p''-p'''}\right)^2-1\right]k=\varepsilon=1,\]
hence
\[\begin{gathered} k=\frac{(p+p'-p''-p''')^2}{[2(p''+p''')-4a][2(p+p')-4a]},\\ f''=\sqrt{1+k}=\frac{p+p'+p''+p'''-4a}{\sqrt{[2(p+p')-4a][2(p''+p''')-4a]}},\\ f=\sqrt{pp'p''p'''+ka^4},\\ f'=-\frac{p+p'+p''+p'''+4ka}{2\sqrt{1+k}}. \end{gathered}\]
It now remains to determine \(A\) and \(L\). We have
\[M=A\left(2N\frac{dP}{dx}-P\frac{dN}{dx}\right),\]
so
\[M=-Ak(x-a)^3[2af'+4f+(2f'+4af'')x],\]
and consequently
\[\begin{aligned} \frac{M}{N}&=-\frac{A(2af'+4f)+A(2f'+4af'')x}{x-a}\\ &=-A(2f'+4af'')-\frac{A(2af'+4f)+Aa(2f'+4af'')}{x-a}\\ &=1-\frac{L}{x-a}. \end{aligned}\]
\NFolio{II}{123}So
\[\begin{aligned} A&=-\frac{1}{2(f'+2af'')},\\ L&=-\frac{2(f+af'+a^2f'')}{f'+2af''}, \end{aligned}\]
or
\[\begin{aligned} A&=\frac{1}{2\sqrt{(p+p'-2a)(p''+p'''-2a)}},\\ L&=2\sqrt{\frac{(a-p)(a-p')(a-p'')(a-p''')}{[2a-(p+p')][2a-(p''+p''')]}}. \end{aligned}\]
Knowing these values, we have
\[\begin{aligned} \int\frac{dx}{\sqrt{(x-p)(x-p')(x-p'')(x-p''')}}&=L\int\frac{dx}{(x-a)\sqrt{(x-p)(x-p')(x-p'')(x-p''')}}\\ &+A.\log\frac{f+f'x+f''x^2+\sqrt{(x-p)(x-p')(x-p'')(x-p''')}}{f+f'x+f''x^2-\sqrt{(x-p)(x-p')(x-p'')(x-p''')}}. \end{aligned}\]

32. Let us apply this equation to the following cases:
\[\begin{aligned} &1.\quad p'=-p,\quad p'''=-p''.\\ &2.\quad p''=-p,\quad p'''=-p'. \end{aligned}\]
In the first case we have
\[\begin{gathered} A=-\frac{1}{4a},\quad L=\frac{\sqrt{(a^2-p^2)(a^2-p''^2)}}{a},\\ f''=-1,\quad f'=0,\quad f=pp'',\quad a=0. \end{gathered}\]
So \(A\) and \(L\) are infinite. In the second case we have
\[\begin{gathered} a=\sqrt{pp'},\\ A=\frac{1}{2}\frac{1}{\sqrt{4a^2-(p+p')^2}}=-\frac{1}{2(p-p')\sqrt{-1}},\quad L=-2\sqrt{pp'},\\ f''=\frac{2\sqrt{pp'}}{(p-p')\sqrt{-1}},\quad f'=-\frac{(p+p')^2}{(p-p')\sqrt{-1}},\quad f=\frac{2pp'\sqrt{pp'}}{(p-p')\sqrt{-1}}. \end{gathered}\]
So
\[P=\frac{1}{(p-p')\sqrt{-1}}[2pp'\sqrt{pp'}-(p+p')^2x+2\sqrt{pp'}x^2].\]
So
\[A.\log\frac{P+\sqrt{R}}{P-\sqrt{R}}=-\frac{1}{p-p'}.\operatorname{arc\,tang}\frac{\sqrt{R}}{P\sqrt{-1}},\]
and finally \NFolio{II}{124}\[\begin{aligned} \int\frac{dx}{\sqrt{(x^2-p^2)(x^2-p'^2)}}&=-2\sqrt{pp'}\int\frac{dx}{(x-\sqrt{pp'})\sqrt{(x^2-p^2)(x^2-p'^2)}}\\ &-\frac{1}{p-p'}.\operatorname{arc\,tang}\frac{(p-p')\sqrt{(x^2-p^2)(x^2-p'^2)}}{2pp'\sqrt{pp'}-(p+p')^2x+2\sqrt{pp'}.x^2}. \end{aligned}\]
We have
\[\begin{aligned} (x^2-p^2)(x^2-p'^2)&=(x-p)(x-p')(x+p)(x+p')\\ &=[x^2-(p+p')x+pp'][x^2+(p+p')x+pp']. \end{aligned}\]
Let \(p+p'=q\), and \(pp'=r\); we have
\[\begin{gathered} p^2-qp+r=0,\\ p=\frac{1}{2}q+\frac{1}{2}\sqrt{q^2-4r},\quad p'=\frac{1}{2}q-\frac{1}{2}\sqrt{q^2-4r}\\ p-p'=\sqrt{q^2-4r},\quad \sqrt{pp'}=\sqrt{r}. \end{gathered}\]
So
\[\begin{aligned} \int\frac{dx}{\sqrt{(x^2+qx+r)(x^2-qx+r)}}&=-2\sqrt{r}\int\frac{dx}{(x-\sqrt{r})\sqrt{(x^2+qx+r)(x^2-qx+r)}}\\ &-\frac{1}{\sqrt{q^2-4r}}.\operatorname{arc\,tang}\frac{\sqrt{q^2-4r}\sqrt{(x^2+qx+r)(x^2-qx+r)}}{2r\sqrt{r}-q^2x+2\sqrt{r}.x^2}, \end{aligned}\]
the same formula we found above, but in another form.

33. Notice that we can always suppose that \(P\) has no common factor with \(R\); for if \(R=R'r\) and \(P=P'r\), we have
\[\begin{aligned} &\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}=\log\frac{P'r+Q\sqrt{R'r}}{P'r-Q\sqrt{R'r}}\\ &=\log\frac{P'\sqrt{r}+Q\sqrt{R'}}{P'\sqrt{r}-Q\sqrt{R'}}=\frac{1}{2}\log\frac{(P'\sqrt{r}+Q\sqrt{R'})^2}{(P'\sqrt{r}-Q\sqrt{R'})^2}\\ &=\frac{1}{2}\log\frac{P'^2r+Q^2R'+2P'Q\sqrt{rR'}}{P'^2r+Q^2R'-2P'Q\sqrt{rR'}}=\frac{1}{2}\log\frac{P''+Q'\sqrt{R}}{P''-Q'\sqrt{R}}, \end{aligned}\]
an expression in which \(P''=P'^2r+Q^2R'\) and \(Q'=2P'Q\); and it is obvious that \(P''\) has no common factors with \(R\); so, etc.

This is why we found the same reduction formula for the integral \(\int\frac{dx}{\sqrt{R}}\) whether or not we supposed \(P\) to be a factor of \(R\). Nevertheless, it is useful to suppose that \(P\) is a factor of \(R\), since this makes the calculations simpler.

\ShortRule
\NFolio{II}{125}\Head{\emph{Problem II.}}
\Center{\emph{To find the conditions that are necessary for}}
\noindent \[\int\frac{x^m+k^{(m-1)}x^{m-1}+\cdots+k'x+k}{x^m+l^{(m-1)}x^{m-1}+\cdots+l'x+l}\cdot\frac{dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]

\ShortRule
34. An argument like the one we used in the preceding problem readily shows that we must set
\[\begin{aligned} Q&=e+e'x+e''x^2+\cdots+e^{(n-1)}x^{n-1}+x^n,\\ P&=f+f'x+f''x^2+\cdots+f^{(n+1)}x^{n+1}+f^{(n+2)}x^{n+2}, \end{aligned}\]
where \(n\) is any integer satisfying the condition:
\[2n+4\geqq m.\]
Let
\[x^m+l^{(m-1)}x^{m-1}+\cdots+l'x+l=(x-a)(x-a')(x-a'')\ldots(x-a^{(m-1)}).\]
For \(\frac{M}{N}\) to be reducible to the form
\[\frac{x^m+k^{(m-1)}x^{m-1}+\cdots+k}{x^m+l^{(m-1)}x^{m-1}+\cdots+l}=\frac{M'}{(x-a)(x-a')(x-a'')\ldots(x-a^{(m-1)})},\]
it is clear from what we saw above that we must set
\[\begin{gathered} N=P^2-Q^2R=C(x-a)^{\mu}(x-a')^{\mu'}\ldots(x-a^{(m-1)})^{\mu^{(m-1)}}=CS,\\ \text{where}\quad 2n+4=\mu+\mu'+\mu''+\cdots+\mu^{(m-1)}. \end{gathered}\tag{1}\]
We now have to satisfy this equation.

35. \emph{First method.} Suppose that
\[(x-a)^{\mu}(x-a')^{\mu'}\ldots(x-a^{(m-1)})^{\mu^{(m-1)}}=g+g'x+g''x^2+\cdots+g^{(2n+3)}x^{2n+3}+x^{2n+4};\]
we have \NFolio{II}{126}\[\begin{aligned} P^2-Q^2R&=C(g+g'x+g''x^2+\cdots+g^{(2n+3)}x^{2n+3}+x^{2n+4})\\ &=(f+f'x+f''x^2+\cdots+f^{(n+2)}x^{n+2})^2\\ &-(e+e'x+\cdots+e^{(n-1)}x^{n-1}+x^n)^2(\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4). \end{aligned}\]
Expanding and comparing coefficients gives the general equation:
\[\left\{\begin{aligned} &ff^{(p)}+f'f^{(p-1)}+f''f^{(p-2)}+f'''f^{(p-3)}+\cdots\\ &-\alpha(ee^{(p)}+e'e^{(p-1)}+e''e^{(p-2)}+e'''e^{(p-3)}+\cdots)\\ &-\beta(ee^{(p-1)}+e'e^{(p-2)}+e''e^{(p-3)}+e'''e^{(p-4)}+\cdots)\\ &-\gamma(ee^{(p-2)}+e'e^{(p-3)}+e''e^{(p-4)}+e'''e^{(p-5)}+\cdots)\\ &-\delta(ee^{(p-3)}+e'e^{(p-4)}+e''e^{(p-5)}+e'''e^{(p-6)}+\cdots)\\ &-\varepsilon(ee^{(p-4)}+e'e^{(p-5)}+e''e^{(p-6)}+e'''e^{(p-7)}+\cdots) \end{aligned}\right\}=\frac{1}{2}Cg^{(p)}.\tag{2}\]

By setting \(p=0,\penalty300 1,\penalty300 2,\penalty300 3,\penalty300 4\ldots 2n+3,\penalty300 2n+4\) in turn in this equation, we get \(2n+5\) equations, and these \(2n+5\) equations contain the conditions that follow from equation (1).

These equations allow us to determine the coefficients \(e\), \(e'\) etc. \(f\), \(f'\), \(f''\), etc., as functions of \(C\), \(a\), \(a'\), \(a''\), etc.

Let us now determine the value of \(g^{(p)}\). Taking the logarithm, we have
\[\log(g+g'x+g''x^2+\cdots+x^{2n+4})=\mu\log(x-a)+\mu'\log(x-a')+\cdots,\]
so by differentiation
\[\frac{g'+2g''x+\cdots+(2n+4)x^{2n+3}}{g+g'x+g''x^2+\cdots+x^{2n+4}}=\frac{\mu}{x-a}+\frac{\mu'}{x-a'}+\cdots,\]
hence
\[\begin{aligned} g'+2g''x+\cdots+(2n+4)x^{2n+3}&=\mu\frac{x^{2n+4}+g^{(2n+3)}x^{2n+3}+\cdots+g'x+g}{x-a}\\ &+\mu'\frac{x^{2n+4}+g^{(2n+3)}x^{2n+3}+\cdots+g'x+g}{x-a'}\\ &+\mu''\frac{x^{2n+4}+g^{(2n+3)}x^{2n+3}+\cdots+g'x+g}{x-a''}\\ &+\ldots.\end{aligned}\]
The coefficient of \(x^p\) in \(\frac{S}{x-a}\) is \(-\left(\frac{g^{(p)}}{a}+\frac{g^{(p-1)}}{a^2}+\cdots+\frac{g}{a^{p+1}}\right)\). So it is easy to see that we have \NFolio{II}{127}\[\left\{\begin{aligned} &g^{(p)}\left(\frac{\mu}{a}+\frac{\mu'}{a'}+\frac{\mu''}{a''}+\cdots\right)\\ &+g^{(p-1)}\left(\frac{\mu}{a^2}+\frac{\mu'}{a'^2}+\frac{\mu''}{a''^2}+\cdots\right)\\ &+g^{(p-2)}\left(\frac{\mu}{a^3}+\frac{\mu'}{a'^3}+\frac{\mu''}{a''^3}+\cdots\right)\\ &+\ldots\\ &+g'\left(\frac{\mu}{a^p}+\frac{\mu'}{a'^p}+\frac{\mu''}{a''^p}+\cdots\right)\\ &+g\left(\frac{\mu}{a^{p+1}}+\frac{\mu'}{a'^{p+1}}+\frac{\mu''}{a''^{p+1}}+\cdots\right) \end{aligned}\right\}=-(p+1)g^{(p+1)}.\tag{3}\]
Setting \(p=0,\penalty300 1,\penalty300 2,\penalty300 3\), etc., we readily determine the quantities \(g'\), \(g''\), etc., as functions of \(g\), and the latter is equal to \(a^{\mu}a'^{\mu'}a''^{\mu''}\ldots(a^{(m-1)})^{\mu^{(m-1)}}\).

36. \emph{Second method.} Let \(P=Fx\), \(Q=fx\), \(R=\varphi x\). First, by setting \(x=a, a', a''\), etc., we have the following \(m\) equations:
\[\begin{aligned} &(Fa)^2-(fa)^2\varphi a=0,\\ &(Fa')^2-(fa')^2\varphi a'=0,\\ &(Fa'')^2-(fa'')^2\varphi a''=0,\\ &\Dots\\ &(Fa^{(m-1)})^2-(fa^{(m-1)})^2\varphi a^{(m-1)}=0. \end{aligned}\]
From these equations we get
\[\left\{\begin{aligned} &Fa=\pm fa\sqrt{\varphi a}=ifa\sqrt{\varphi a},\\ &Fa'=\pm fa'\sqrt{\varphi a'}=i'fa'\sqrt{\varphi a'},\\ &Fa''=\pm fa''\sqrt{\varphi a''}=i''fa''\sqrt{\varphi a''},\\ &\Dots\\ &Fa^{(m-1)}=\pm fa^{(m-1)}.\sqrt{\varphi a^{(m-1)}}=i^{(m-1)}.fa^{(m-1)}.\sqrt{\varphi a^{(m-1)}}. \end{aligned}\right.\tag{4}\]

By differentiating the first \(\mu-1\) times, the second \(\mu'-1\) times, and so on, with respect to \(a\), we get equations that all take the form:
\[d^pFa=\pm\left(d^pfa\sqrt{\varphi a}+pd^{p-1}fa.d\sqrt{\varphi a}+\frac{p(p-1)}{2}d^{p-2}fa.d^2\sqrt{\varphi a}+\cdots+fa.d^p\sqrt{\varphi a}\right).\tag{5}\]

We have similar equations with respect to \(a'\), \(a''\), etc., and by setting in these equations \NFolio{II}{128}\[\begin{aligned} &p=0, 1, 2, 3, 4\ldots\mu-1,\\ &p=0, 1, 2, 3, 4\ldots\mu'-1,\\ &p=0, 1, 2, 3, 4\ldots\mu''-1,\\ &\text{etc.},\end{aligned}\]
we get the equations needed to determine \(e\), \(e'\), \(e''\), etc., \(f\), \(f'\), \(f''\), etc.

These equations have the advantage of being linear in \(e,\penalty300 e',\penalty300 e'',\ldots f,\penalty300 f',\penalty300 f''\ldots\), which makes these quantities much easier to determine.

37. It now remains to find the coefficients \(k,\penalty300 k',\penalty300 k'',\ldots\) and \(A\). We have
\[M=A\frac{\left(2N\frac{dP}{dx}-P\frac{dN}{dx}\right)}{Q}\]
and
\[\frac{M}{N}=A\frac{\left(2\frac{dP}{dx}-P\frac{dN}{Ndx}\right)}{Q};\]
now \(\frac{dN}{Ndx}=\frac{\mu}{x-a}+\frac{\mu'}{x-a'}+\frac{\mu''}{x-a''}+\cdots\), so
\[\frac{dN}{Ndx}=\frac{h+h'x+h''x^2+\cdots+h^{(m-1)}x^{m-1}}{l+l'x+l''x^2+\cdots+l^{(m-1)}x^{m-1}+x^m}=\frac{t}{S'},\]
and
\[\frac{M}{N}=A\frac{\left(2\frac{dP}{Qdx}S'-\frac{Pt}{Q}\right)}{S'}=\frac{k+k'x+k''x^2+\cdots+k^{(m-1)}x^{m-1}+x^m}{S'};\]
so
\[k+k'x+\cdots+k^{(m-1)}x^{m-1}+x^m=A\frac{2\frac{dP}{dx}S'-Pt}{Q}.\tag{6}\]
By expanding the right-hand side we readily get the values of the coefficients \(k\), \(k'\), \(k''\), etc., and \(A\).

These coefficients can also be determined as follows. Let \(x=a\); we have \(S'=0\) and \(t=\mu(a-a')(a-a'')(a-a''')\ldots\), so
\[k+k'a+k''a^2+\cdots+a^m=-\mu A\frac{Fa}{fa}(a-a')(a-a'')(a-a''')\ldots.\]
Now \(\frac{Fa}{fa}=\pm\sqrt{\varphi a}=i\sqrt{\varphi a}\); so
\[k+k'a+k''a^2+\cdots+a^m=-i\mu A\sqrt{\varphi a}.(a-a')(a-a'')\ldots,\]
\NFolio{II}{129}or, setting \(t=\psi x\),
\[k+k'a+k''a^2+k'''a^3+\cdots+a^m=-iA\sqrt{\varphi a}.\psi a.\]
Putting \(a\), \(a'\), \(a''\), etc., in place of \(a\) in turn, we get the following equations:
\[\left\{\begin{aligned} &k+k'a+k''a^2+\cdots+k^{(m-1)}a^{m-1}+a^m=-iA\sqrt{\varphi a}.\psi a,\\ &k+k'a'+k''a'^2+\cdots+k^{(m-1)}a'^{(m-1)}+a'^m=-i'A\sqrt{\varphi a'}.\psi a',\\ &k+k'a''+k''a''^2+\cdots+k^{(m-1)}a''^{(m-1)}+a''^m=-i''A\sqrt{\varphi a''}.\psi a'',\\ &\Dots\\ &k+k'a^{(m-1)}+k''a^{(m-1)^2}+\cdots+k^{(m-1)}a^{(m-1)^{(m-1)}}+a^{(m-1)^m}=-i^{(m-1)}A\sqrt{\varphi a^{(m-1)}}.\psi a^{(m-1)}. \end{aligned}\right.\tag{7}\]

With these equations it is easy to determine \(k\), \(k'\), \(k''\), \(k'''\), etc., as functions of \(A\), \(a\), \(a'\), \(a''\), etc. We find
\[A=\frac{1}{f^{(n+2)}[(2n+4)l^{(m-1)}-h^{(m-2)}]+f^{(n+1)}(2n+2-h^{(m-1)})}.\]
Now
\[\begin{gathered} h^{(m-1)}=\mu+\mu'+\mu''+\cdots=2n+4,\\ \left.\begin{aligned} h^{(m-2)}=&-\mu(a'+a''+a'''+\cdots)\\ &-\mu'(a+a''+a'''+\cdots)\\ &-\mu''(a+a'+a'''+\cdots)\\ &-\ldots \end{aligned}\right\}=\left\{\begin{aligned} &\mu(l^{(m-1)}+a)\\ &+\mu'(l^{(m-1)}+a')\\ &+\mu''(l^{(m-1)}+a'')\\ &+\ldots,\end{aligned}\right. \end{gathered}\]
so
\[h^{(m-2)}=(2n+4)l^{(m-1)}+\mu a+\mu'a'+\mu''a''+\cdots.\]
From this we get
\[A=-\frac{1}{(\mu a+\mu'a'+\mu''a''+\cdots)f^{(n+2)}+2f^{(n+1)}}.\tag{8}\]

38. Let us apply what precedes to the case where \(\mu=\mu'=\mu''=\cdots=1\). In this case we have \(m=2n+4\). The only equations needed in this case are equations (4) and (7). Let us first consider equations (4):
\[\begin{aligned} &f+f'a+f''a^2+\cdots+f^{(n+2)}a^{n+2}=ifa\sqrt{\varphi a},\\ &f+f'a'+f''a'^2+\cdots+f^{(n+2)}a'^{n+2}=i'fa'\sqrt{\varphi a'},\\ &f+f'a''+f''a''^2+\cdots+f^{(n+2)}a''^{n+2}=i''fa''\sqrt{\varphi a''},\\ &\Dots\\ &f+f'a^{(m-1)}+f''a^{(m-1)^2}+\cdots+f^{(n+2)}a^{(m-1)^{(n+2)}}=i^{(m-1)}fa^{(m-1)}\sqrt{\varphi a^{(m-1)}}. \end{aligned}\]
\NFolio{II}{130}We can readily eliminate the quantities \(f\), \(f'\), \(f''\), etc., as follows:

We have, as we know,
\[\frac{a^{m-p-2}}{(a-a')(a-a'')(a-a''')\ldots}+\frac{a'^{m-p-2}}{(a'-a)(a'-a'')\ldots}+\frac{a''^{m-p-2}}{(a''-a)(a''-a')\ldots}+\cdots=0,\]
where \(p\) is a positive integer; or
\[\frac{a^p}{\psi a}+\frac{a'^p}{\psi a'}+\frac{a''^p}{\psi a''}+\cdots+\frac{a^{(m-1)^p}}{\psi a^{(m-1)}}=0,\]
when \(p<m-1\), that is, \(p<2n+3\). So if we multiply the first of the preceding equations by \(\frac{a^p}{\psi a}\), the second by \(\frac{a'^p}{\psi a'}\), and so on, and then add them, it is easy to see that the sum of the left-hand sides is zero if \(p<n+1\). So we have
\[i\frac{a^p\sqrt{\varphi a}}{\psi a}fa+i'\frac{a'^p\sqrt{\varphi a'}}{\psi a'}fa'+\cdots=0.\tag{9}\]
By setting \(p=0,\penalty300 1,\penalty300 2,\penalty300 3,\ldots n\) in turn in this equation, we get \(n+1\) equations by which we determine the \(n\) quantities \(e,\penalty300 e',\penalty300 e'',\ldots e^{(n-1)}\), and we also find the relation that must hold between the quantities \(a\), \(a'\), \(a''\), \(a'''\), etc.

39. Suppose that \(n=0\). In this case we have
\[fa=fa'=fa''=\cdots=1;\]
so the preceding equation becomes
\[\begin{aligned} &\frac{i\sqrt{\varphi a}}{(a-a')(a-a'')(a-a''')}+\frac{i'\sqrt{\varphi a'}}{(a'-a)(a'-a'')(a'-a''')}\\ &+\frac{i''\sqrt{\varphi a''}}{(a''-a)(a''-a')(a''-a''')}+\frac{i'''\sqrt{\varphi a'''}}{(a'''-a)(a'''-a')(a'''-a'')}=0. \end{aligned}\]
This is the relation between the four quantities \(a\), \(a'\), \(a''\), \(a'''\).

Equations (4) become
\[\begin{aligned} &f+f'a+f''a^2=i\sqrt{\varphi a},\\ &f+f'a'+f''a'^2=i'\sqrt{\varphi a'},\\ &f+f'a''+f''a''^2=i''\sqrt{\varphi a''},\\ &f+f'a'''+f''a'''^2=i'''\sqrt{\varphi a'''}. \end{aligned}\]
\NFolio{II}{131}Multiplying the first by \(\frac{1}{a(a-a')(a-a'')(a-a''')}\), and so on, and then adding, we have
\[\begin{aligned} &f.\left(\frac{1}{a(a-a')(a-a'')(a-a''')}+\frac{1}{a'(a'-a)(a'-a'')(a'-a''')}+\cdots\right)\\ &=\frac{i\sqrt{\varphi a}}{a(a-a')(a-a'')(a-a''')}+\frac{i'\sqrt{\varphi a'}}{a'(a'-a)(a'-a'')(a'-a''')}+\cdots, \end{aligned}\]
which gives
\[\begin{aligned} &-f=i\frac{a'a''a'''}{(a-a')(a-a'')(a-a''')}\sqrt{\varphi a}+i'\frac{aa''a'''}{(a'-a)(a'-a'')(a'-a''')}\sqrt{\varphi a'}\\ &+i''\frac{aa'a'''}{(a''-a)(a''-a')(a''-a''')}\sqrt{\varphi a''}+i'''\frac{aa'a''}{(a'''-a)(a'''-a')(a'''-a'')}\sqrt{\varphi a'''}. \end{aligned}\]
In the same way,
\[f''=\frac{i\sqrt{\varphi a}}{(a-a')(a-a'')}+\frac{i'\sqrt{\varphi a'}}{(a'-a)(a'-a'')}+\frac{i''\sqrt{\varphi a''}}{(a''-a)(a''-a')},\]
and then
\[f'=\frac{i\sqrt{\varphi a}}{a-a'}+\frac{i'\sqrt{\varphi a'}}{a'-a}-(a+a')f''.\]
Knowing \(f\), \(f'\), \(f''\), we readily find the value of \(A\) from equation (8), which in this case becomes
\[A=-\frac{1}{(a+a'+a''+a''')f''+2f'}.\]
We determine \(k\), \(k'\), \(k''\) and \(k'''\) from equations (7).

We can also determine the coefficients as follows. Let
\[R=(x-p)(x-p')(x-p'')(x-p''').\]
If in the equations
\[P=\sqrt{R+C.S},\quad S=l+l'x+l''x^2+l'''x^3+x^4=\theta x\]
we set \(x=p,\penalty300 p',\penalty300 p'',\penalty300 p'''\), we get
\[\begin{aligned} &f+pf'+p^2f''=\sqrt{C}.\sqrt{\theta p},\\ &f+p'f'+p'^2f''=\sqrt{C}.\sqrt{\theta p'},\\ &f+p''f'+p''^2f''=\sqrt{C}.\sqrt{\theta p''},\\ &f+p'''f'+p'''^2f''=\sqrt{C}.\sqrt{\theta p'''}. \end{aligned}\]

Eliminating \(f\), \(f'\) and \(f''\) leaves the equation: \NFolio{II}{132}\[\begin{aligned} 0&=\frac{\sqrt{(p-a)(p-a')(p-a'')(p-a''')}}{(p-p')(p-p'')(p-p''')}+\frac{\sqrt{(p'-a)(p'-a')(p'-a'')(p'-a''')}}{(p'-p)(p'-p'')(p'-p''')}\\ &+\frac{\sqrt{(p''-a)(p''-a')(p''-a'')(p''-a''')}}{(p''-p)(p''-p')(p''-p''')}+\frac{\sqrt{(p'''-a)(p'''-a')(p'''-a'')(p'''-a''')}}{(p'''-p)(p'''-p')(p'''-p'')}, \end{aligned}\]
which expresses the relation between \(a\), \(a'\), \(a''\), \(a'''\), and is simpler than the one we found above.

40. Suppose now that \(m=2\). In this case we can make the following suppositions:
\[\begin{aligned} 1)&\quad P^2-Q^2R=C(x-a)(x-a')^{2n+3},\\ 2)&\quad P^2-Q^2R=C(x-a)^2(x-a')^{2n+2},\\ 3)&\quad P^2-Q^2R=C(x-a)^3(x-a')^{2n+1},\\ &\Dots\\ n+2)&\quad P^2-Q^2R=C(x-a)^{n+2}.(x-a')^{n+2}. \end{aligned}\]
In all these cases equations (7) become
\[\begin{aligned} &k+k'a+a^2=-A\mu(a-a').\sqrt{\varphi a},\\ &k+k'a'+a'^2=-A\mu'(a'-a).\sqrt{\varphi a'}, \end{aligned}\]
from which we get
\[\begin{aligned} &k'=-(a+a')-A(\mu\sqrt{\varphi a}+\mu'\sqrt{\varphi a'}),\\ &k=aa'+A(a'\mu\sqrt{\varphi a}+a\mu'\sqrt{\varphi a'}). \end{aligned}\]
The other coefficients are determined by equation (5). I will work them out in the cases where \(n=0\) and \(n=1\).

1. When \(n=0\), we can set
\[\begin{aligned} \text{a)}&\quad P^2-R=C(x-a)(x-a')^3,\\ \text{b)}&\quad P^2-R=C(x-a)^2(x-a')^2. \end{aligned}\]

a) Suppose that \(P^2-R=C(x-a)(x-a')^3\). In this case equation (5) gives
\[\begin{aligned} Fa&=\sqrt{\varphi a},\\ Fa'&=\sqrt{\varphi a'},\\ d(Fa')&=\frac{1}{2}\frac{d\varphi a'}{\sqrt{\varphi a'}},\\ d^2(Fa')&=\frac{1}{2}\frac{d^2\varphi a'}{\sqrt{\varphi a'}}-\frac{1}{4}\frac{(d\varphi a')^2}{\sqrt{(\varphi a')^3}}, \end{aligned}\]
\NFolio{II}{133}or
\[\begin{aligned} f+f'a+f''a^2&=\sqrt{\varphi a},\\ f+f'a'+f''a'^2&=\sqrt{\varphi a'},\\ f'+2f''a'&=\frac{1}{2}\cdot\frac{\varphi'a'}{\sqrt{\varphi a'}},\\ 2f''&=\frac{1}{2}\cdot\frac{\varphi''a'}{\sqrt{\varphi a'}}-\frac{1}{4}\cdot\frac{(\varphi'a')^2}{\sqrt{(\varphi a')^3}}; \end{aligned}\]
so
\[\begin{gathered} f''=\frac{1}{8}\cdot\frac{2\varphi a'.\varphi''a'-(\varphi'a')^2}{\varphi a'\sqrt{\varphi a'}},\\ f'=\frac{1}{2}\cdot\frac{\varphi'a'}{\sqrt{\varphi a'}}-\frac{a'}{4}\cdot\frac{2\varphi a'.\varphi''a'-(\varphi'a')^2}{\varphi a'\sqrt{\varphi a'}},\\ f=\sqrt{\varphi a'}-\frac{a'}{2}\cdot\frac{\varphi'a'}{\sqrt{\varphi a'}}+\frac{a'^2}{8}\cdot\frac{2\varphi a'.\varphi''a'-(\varphi'a')^2}{\varphi a'\sqrt{\varphi a'}}, \end{gathered}\]
and the relation between \(a\) and \(a'\) becomes
\[\sqrt{\varphi a}-\sqrt{\varphi a'}-\frac{1}{2}(a-a')\frac{\varphi'a'}{\sqrt{\varphi a'}}-\frac{1}{8}(a-a')^2\frac{2\varphi a'.\varphi''a'-(\varphi'a')^2}{\varphi a'\sqrt{\varphi a'}}=0,\]
or
\[\sqrt{\varphi a}.\sqrt{\varphi a'}=\varphi a'+\frac{1}{2}(a-a')\varphi'a'+\frac{1}{8}(a-a')^2\frac{2\varphi a'.\varphi''a'-(\varphi'a')^2}{\varphi a'}.\]
We then get \(A\) from the equation
\[A=-\frac{1}{(a+3a')f''+2f'}.\]

41. We can also find these equations as follows. We have
\[P=\sqrt{R+C(x-a)(x-a')^3}.\]
Let
\[R=(x-p)(x-p')(x-p'')(x-p''').\]
If we set \(x=p,\penalty300 p',\penalty300 p'',\penalty300 p'''\), we have
\[\begin{aligned} &f+f'p+f''p^2=\sqrt{C}.\sqrt{(p-a)(p-a')}.(p-a'),\\ &f+f'p'+f''p'^2=\sqrt{C}.\sqrt{(p'-a)(p'-a')}.(p'-a'),\\ &f+f'p''+f''p''^2=\sqrt{C}.\sqrt{(p''-a)(p''-a')}.(p''-a'),\\ &f+f'p'''+f''p'''^2=\sqrt{C}.\sqrt{(p'''-a)(p'''-a')}.(p'''-a'). \end{aligned}\]
Eliminating \(f\), \(f'\) and \(f''\) gives the following relation between \(a\) and \(a'\): \NFolio{II}{134}\[\left.\begin{aligned} &\frac{(p-a')\sqrt{(p-a)(p-a')}}{(p-p')(p-p'')(p-p''')}+\frac{(p'-a')\sqrt{(p'-a)(p'-a')}}{(p'-p)(p'-p'')(p'-p''')}\\ &+\frac{(p''-a')\sqrt{(p''-a)(p''-a')}}{(p''-p)(p''-p')(p''-p''')}+\frac{(p'''-a')\sqrt{(p'''-a)(p'''-a')}}{(p'''-p)(p'''-p')(p'''-p'')} \end{aligned}\right\}=0.\]

b) Suppose that \(P^2-R=C(x-a)^2(x-a')^2\). In this case equation (5) gives
\[\begin{aligned} f+f'a+f''a^2&=\sqrt{\varphi a},\\ f+f'a'+f''a'^2&=\sqrt{\varphi a'},\\ f'+2f''a&=\frac{1}{2}.\frac{\varphi'a}{\sqrt{\varphi a}},\\ f'+2f''a'&=\frac{1}{2}.\frac{\varphi'a'}{\sqrt{\varphi a'}}. \end{aligned}\]
From the last two equations we get
\[\begin{aligned} f''&=\frac{1}{4}\cdot\frac{\varphi'a}{(a-a')\sqrt{\varphi a}}+\frac{1}{4}\cdot\frac{\varphi'a'}{(a'-a)\sqrt{\varphi a'}},\\ f'&=\frac{1}{2}\cdot\frac{a'.\varphi'a}{(a'-a)\sqrt{\varphi a}}+\frac{1}{2}\cdot\frac{a.\varphi'a'}{(a-a')\sqrt{\varphi a'}}. \end{aligned}\]
Substituting these values in the first two equations gives
\[f=\frac{1}{4}\cdot\frac{aa'}{a-a'}\cdot\frac{\varphi'a}{\sqrt{\varphi a}}+\frac{1}{4}\cdot\frac{aa'}{a'-a}\cdot\frac{\varphi'a'}{\sqrt{\varphi a'}}-\frac{a'\sqrt{\varphi a}-a\sqrt{\varphi a'}}{a-a'},\]
and
\[\sqrt{\varphi a}-\sqrt{\varphi a'}-\frac{1}{4}(a-a')\left(\frac{\varphi'a}{\sqrt{\varphi a}}+\frac{\varphi'a'}{\sqrt{\varphi a'}}\right)=0.\]
We then have
\[A=-\frac{1}{2(a+a')f''+2f'}=-\frac{2}{\frac{\varphi'a}{\sqrt{\varphi a}}+\frac{\varphi'a'}{\sqrt{\varphi a'}}}.\]
Substituting these values in the expressions for \(k\) and \(k'\) gives:
\[\begin{aligned} k&=aa'-4\frac{a'\sqrt{\varphi a}+a\sqrt{\varphi a'}}{\frac{\varphi'a}{\sqrt{\varphi a}}+\frac{\varphi'a'}{\sqrt{\varphi a'}}}=aa'+2b,\\ k'&=-(a+a')+4\frac{\sqrt{\varphi a}+\sqrt{\varphi a'}}{\frac{\varphi'a}{\sqrt{\varphi a}}+\frac{\varphi'a'}{\sqrt{\varphi a'}}}=-(a+a')+2b'. \end{aligned}\]
With these values we have \NFolio{II}{135}\[\begin{aligned} \frac{k+k'x+x^2}{(x-a)(x-a')}&=\frac{aa'-(a+a')x+x^2+2b+2b'x}{(x-a)(x-a')}\\ &=1+\frac{2b+2b'x}{(x-a)(x-a')}. \end{aligned}\]
So we have
\[\int\frac{dx}{\sqrt{\varphi x}}=-\int\frac{(2b+2b'x)}{(x-a)(x-a')}\cdot\frac{dx}{\sqrt{\varphi x}}+A.\log\frac{P+\sqrt{\varphi x}}{P-\sqrt{\varphi x}}.\]
The relation between \(a\) and \(a'\) can also be expressed as follows:
\[\begin{aligned}&\frac{(p-a)(p-a')}{(p-p')(p-p'')(p-p''')}+\frac{(p'-a)(p'-a')}{(p'-p)(p'-p'')(p'-p''')}\\ &\quad-\frac{(p''-a)(p''-a')}{(p''-p)(p''-p')(p''-p''')}-\frac{(p'''-a)(p'''-a')}{(p'''-p)(p'''-p')(p'''-p'')}=0,\end{aligned}\]
or
\[(p+p'-p''-p''')aa'-(pp'-p''p''')(a+a')+pp'(p''+p''')-p''p'''(p+p')=0,\]
which gives
\[a'=\frac{(pp'-p''p''')a+(p+p')p''p'''-(p''+p''')pp'}{(p+p'-p''-p''')a-pp'+p''p'''}.\]

42. Suppose now that
\[P^2-R=C(x-p)(x-a)(x-a')^2,\]
where \(x-p\) is a factor of \(R\). So we have
\[P=(x-p)(f+f'x),\]
hence
\[(f+f'x)^2=\frac{(x-p')(x-p'')(x-p''')}{x-p}+C.\frac{(x-a)(x-a')^2}{x-p}.\]
Set \(x=p',\ p'', p'''\); we have
\[\begin{aligned} f+f'p'&=\frac{(p'-a')}{\sqrt{p'-p}}\sqrt{C}.\sqrt{p'-a},\\ f+f'p''&=\frac{p''-a'}{\sqrt{p''-p}}\sqrt{C}.\sqrt{p''-a},\\ f+f'p'''&=\frac{p'''-a'}{\sqrt{p'''-p}}\sqrt{C}.\sqrt{p'''-a}. \end{aligned}\]
Eliminating \(f\) and \(f'\) gives
\[\frac{(p'-a')\sqrt{p'-a}}{(p'-p'')(p'-p''')\sqrt{p'-p}}+\frac{(p''-a')\sqrt{p''-a}}{(p''-p')(p''-p''')\sqrt{p''-p}}+\frac{(p'''-a')\sqrt{p'''-a}}{(p'''-p')(p'''-p'')\sqrt{p'''-p}}=0,\]
from which we get
\[a'=\frac{Bp'\sqrt{p'-a}+B'p''\sqrt{p''-a}+B''p'''\sqrt{p'''-a}}{B\sqrt{p'-a}+B'\sqrt{p''-a}+B''\sqrt{p'''-a}},\]
\NFolio{II}{136}where for brevity we have set
\[\begin{gathered} B=\frac{1}{(p'-p'')(p'-p''').\sqrt{p'-p}},\quad B'=\frac{1}{(p''-p')(p''-p''').\sqrt{p''-p}},\\ B''=\frac{1}{(p'''-p')(p'''-p'')\sqrt{p'''-p}}. \end{gathered}\]

43. In the three preceding sections we considered the case where \(m=2\). Suppose now that \(m=1\). In this case we have
\[\begin{gathered} P^2-Q^2R=C(x-a)^{2n+4},\\ \int\frac{x+k}{x-a}\cdot\frac{dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}. \end{gathered}\]
We find \(k\) at once from equation (7), which gives
\[k=-a-\mu A.\sqrt{\varphi a}.\]
The quantities \(A\), \(a\), \(f\), \(f'\), etc., \(e\), \(e'\), \(e''\), etc., are determined by equation (5), which gives the following equations:
\[\begin{aligned} Fa&=fa.\sqrt{\varphi a},\\ dFa&=dfa.\sqrt{\varphi a}+fa.d\sqrt{\varphi a},\\ d^2Fa&=d^2fa.\sqrt{\varphi a}+2dfa.d\sqrt{\varphi a}+fa.d^2\sqrt{\varphi a},\\ &\Dots\\ d^{2n+3}Fa&=d^{2n+3}fa.\sqrt{\varphi a}+(2n+3)d^{2n+2}fa.d\sqrt{\varphi a}\\ &+\frac{(2n+3)(2n+2)}{2}.d^{2n+1}fa.d^2\sqrt{\varphi a}+\cdots. \end{aligned}\]

From these equations, all of which are linear in \(f\), \(f'\), \(f''\), etc., \(e\), \(e'\), \(e''\), etc., we can determine these quantities and \(a\), but the calculations are rather long. Later I will give a sure and direct method for determining these quantities in all cases. For now I will solve the problem on the supposition that
\[Q=1,\quad\text{and}\quad P^2-R=C(x-p)(x-a)^3,\]
where \(x-p\) is a factor of \(R\), and \(R=(x-p)(x-p')(x-p'')(x-p''')\). Let
\[P=(x-p)(f+f'x),\]
which gives
\[(f+f'x)^2=\frac{(x-p')(x-p'')(x-p''')}{x-p}+C\frac{(x-a)^3}{x-p}.\]
\NFolio{II}{137}Setting \(x=p', p'', p'''\) in turn gives
\[\begin{aligned} f+f'p'&=\sqrt{C}.(p'-a)\sqrt{\frac{p'-a}{p'-p}},\\ f+f'p''&=\sqrt{C}.(p''-a)\sqrt{\frac{p''-a}{p''-p}},\\ f+f'p'''&=\sqrt{C}.(p'''-a)\sqrt{\frac{p'''-a}{p'''-p}}. \end{aligned}\]
Moreover, setting \(x=0\), we have
\[f^2=\frac{p'p''p'''}{p}+\frac{C.a^3}{p}.\]
Eliminating \(f\) and \(f'\) between the first three equations gives
\[\frac{(p'-a)\sqrt{\frac{p'-a}{p'-p}}}{(p'-p'')(p'-p''')}+\frac{(p''-a)\sqrt{\frac{p''-a}{p''-p}}}{(p''-p')(p''-p''')}+\frac{(p'''-a)\sqrt{\frac{p'''-a}{p'''-p}}}{(p'''-p')(p'''-p'')}=0.\]
From this equation we can find the value of \(a\), and once it is known we readily find the values of \(f\), \(f'\) and \(C\), which I will not write out.

44. From the equation \(\int\frac{x+k}{x-a}\cdot\frac{dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\), on substituting the value \(k=-a-\mu A\sqrt{\varphi a}\), we get
\[\int\frac{dx}{\sqrt{R}}-\mu A\sqrt{\varphi a}\int\frac{dx}{(x-a)\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
so
\[\int\frac{dx}{(x-a)\sqrt{R}}=\frac{1}{\mu A\sqrt{\varphi a}}\cdot\int\frac{dx}{\sqrt{R}}-\frac{1}{\mu\sqrt{\varphi a}}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
In this way, then, we will find all the integrals of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\) that can be reduced to the integral \(\int\frac{dx}{\sqrt{R}}\) by means of a logarithmic function of the form \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\). I will give the solution of this problem in full generality later. As we have just seen, it depends on solving the equation
\[P^2-Q^2R=C(x-a)^{2n+4}.\]
For now I note that we can put it in the form
\[P'^2-Q'^2.R'=C.\]
\NFolio{II}{138}For let
\[\begin{aligned} P&=f_1+f_1'(x-a)+f_1''(x-a)^2+\cdots,\\ Q&=e_1+e_1'(x-a)+e_1''(x-a)^2+\cdots,\\ R&=\alpha'+\beta'(x-a)+\gamma'(x-a)^2+\delta'(x-a)^3+\varepsilon'(x-a)^4, \end{aligned}\]
and set \(y=\frac{1}{x-a}\). We have \(x-a=\frac{1}{y}\); so
\[\begin{aligned} P&=f_1+f_1'\frac{1}{y}+f_1''\frac{1}{y^2}+\cdots=\frac{P'}{y^{n+2}},\\ Q&=e_1+e_1'\frac{1}{y}+e_1''\frac{1}{y^2}+\cdots=\frac{Q'}{y^n},\\ R&=\alpha'+\frac{\beta'}{y}+\frac{\gamma'}{y^2}+\frac{\delta'}{y^3}+\frac{\varepsilon'}{y^4}=\frac{R'}{y^4}, \end{aligned}\]
and substituting and multiplying by \(y^{2n+4}\) gives
\[P'^2-Q'^2R'=C.\]
So if we can solve this equation, we can also solve the given equation.

The solution of the preceding equation will be given in the course of the next problem, which is to determine \(k\) and \(R\) so that the integral \(\int\frac{(x+k)dx}{\sqrt{R}}\) can be integrated by the logarithmic function \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\).

45. We saw above that if we have
\[\int\frac{x^m+k^{(m-1)}x^{m-1}+\cdots+k'x+k}{(x-a)(x-a')\ldots(x-a^{(m-1)})}\cdot\frac{dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
there must be \(m+1\) conditions between the \(2m\) quantities \(a,\penalty300 a',\penalty300 a'',\ldots a^{(m-1)},\penalty300 k,\penalty300 k'\ldots k^{(m-1)}\). So we can choose \(m-1\) of these quantities at will, but no more, and then determine the others. It follows that we can set
\[\begin{aligned} \frac{x^m+k^{(m-1)}x^{m-1}+\cdots+k'x+k}{(x-a)(x-a')\ldots(x-a^{(m-1)})}&=\frac{x^n+k_1^{(n-1)}x^{n-1}+\cdots+k_1'x+k_1}{(x-a)(x-a')\ldots(x-a^{(n-1)})}\\ &+\frac{L}{x-c}+\frac{L'}{x-c'}+\cdots+\frac{L^{(n-1)}}{x-c^{(n-1)}}+\frac{L^{(n)}}{x-c^{(n)}}, \end{aligned}\]
with \(k_1^{(n-1)},\penalty300 k_1^{(n-2)},\ldots k_1',\penalty300 k_1,\penalty300 a,\penalty300 a',\penalty300 a'',\ldots a^{(n-1)}\) arbitrary, so we can express the integral
\[\int\frac{x^n+k_1^{(n-1)}x^{n-1}+\cdots+k_1'x+k_1}{(x-a)(x-a')\ldots(x-a^{(n-1)})}\cdot\frac{dx}{\sqrt{R}}\]
\NFolio{II}{139}in terms of \(n+1\) integrals of the form \(\int\frac{dx}{(x-c)\sqrt{R}}\).

In the same way we see that we can express the integral \(\int\frac{dx}{\sqrt{R}}\) in terms of \(n\) integrals of the form \(\int\frac{dx}{(x-a)\sqrt{R}}\), and in \(n-1\) of these the value of \(a\) is arbitrary.

\ShortRule
\Head{\emph{Problem III.}}
\Center{\emph{To find all the integrals of the form \(\int\frac{(k+x)dx}{\sqrt{R}}\) that can be expressed by the function \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\).}}
\ShortRule
46. Since \(\int\frac{(x+k)dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\), differentiation gives
\[\begin{gathered} x+k=\frac{M}{N},\quad M=A\frac{\left(2N\frac{dP}{dx}-P\frac{dN}{dx}\right)}{Q},\\ N=P^2-Q^2R. \end{gathered}\]
For the equation \(\frac{M}{N}=x+k\) to hold, we must have \(N=\text{const.}=c\); so we have the two equations
\[\begin{gathered} c(x+k)=2Ac\frac{dP}{Q.dx},\\ c=P^2-Q^2R, \end{gathered}\]
or, if we suppose \(c=1\),
\[\begin{gathered} x+k=2A\frac{dP}{Q.dx},\\ 1=P^2-Q^2R. \end{gathered}\]

The first equation presents no difficulty. It readily gives the values of \(A\) and \(k\) when \(P\) and \(Q\) are known. For let
\[\begin{aligned} P&=f+f'x+\cdots+f^{(n+2)}x^{n+2},\\ Q&=e+e'x+\cdots+e^{(n)}x^n. \end{aligned}\]
\NFolio{II}{140}Substitution gives
\[x+k=2A\frac{(n+2)f^{(n+2)}x^{n+1}+(n+1)f^{(n+1)}x^n+\cdots}{e^{(n)}x^n+e^{(n-1)}x^{n-1}+\cdots},\]
from which we get
\[\begin{aligned} 1&=\frac{2A(n+2)f^{(n+2)}}{e^{(n)}},\\ k&=\frac{2Af'}{e}; \end{aligned}\]
so
\[\left\{\begin{aligned} A&=\frac{e^{(n)}}{(2n+4)f^{(n+2)}}\\ k&=\frac{f'e^{(n)}}{(n+2)ef^{(n+2)}}. \end{aligned}\right.\tag{1}\]
Let us now consider the equation
\[P^2-Q^2R=1\]
and try to find the values of \(P\) and \(Q\).

\emph{First method.}

47. The simplest method that suggests itself is that of undetermined coefficients. Substituting the values of \(P\) and \(Q\), we get
\[\begin{aligned} &(f+f'x+f''x^2+\cdots+f^{(n+2)}x^{n+2})^2\\ &-(e+e'x+\cdots+e^{(n)}x^n)^2(\alpha+\beta x+\cdots+\varepsilon x^4)=1. \end{aligned}\]
Expanding and comparing coefficients gives the following \(2n+5\) equations:
\[\begin{gathered} f^2-\alpha e^2=1,\\ \left\{\begin{aligned} &ff^{(p)}+f'f^{(p-1)}+f''f^{(p-2)}+f'''f^{(p-3)}+\cdots\\ &-\alpha(ee^{(p)}+e'e^{(p-1)}+e''e^{(p-2)}+\cdots)\\ &-\beta(ee^{(p-1)}+e'e^{(p-2)}+e''e^{(p-3)}+\cdots)\\ &-\gamma(ee^{(p-2)}+e'e^{(p-3)}+e''e^{(p-4)}+\cdots)\\ &-\delta(ee^{(p-3)}+e'e^{(p-4)}+e''e^{(p-5)}+\cdots)\\ &-\varepsilon(ee^{(p-4)}+e'e^{(p-5)}+e''e^{(p-6)}+\cdots) \end{aligned}\right\}=0. \end{gathered}\tag{2}\]

Setting \(p=1, 2, 3\), and so on up to \(2n+4\) in this equation gives the equations needed to satisfy \(P^2-Q^2R=1\). Since we have \(2n+5\) equations but only \(2n+4\) \NFolio{II}{141}undetermined coefficients, it is clear that we get a relation among the five quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\).

Setting \(p=2n+4\) in equation (2) gives
\[f^{(n+2)2}-\varepsilon e^{(n)2}=0,\]
so
\[f^{(n+2)}=e^{(n)}\sqrt{\varepsilon}.\]
Substituting this value into the expressions for \(A\) and \(k\), we get
\[\left\{\begin{aligned} A&=\frac{1}{(2n+4)\sqrt{\varepsilon}},\\ k&=\frac{1}{(n+2)\sqrt{\varepsilon}}\frac{f'}{e}. \end{aligned}\right.\tag{3}\]

48. Before going further, I will apply the preceding method with \(n=0\). In this case we have \(Q=e\), \(P=f+f'x+f''x^2\). Equations (2) thus become
\[\begin{aligned} f^2-\alpha e^2&=1,\\ 2ff'-\beta e^2&=0,\\ f'^2+2ff''-\gamma e^2&=0,\\ 2f'f''-\delta e^2&=0,\\ f''^2-\varepsilon e^2&=0. \end{aligned}\]
From these equations we get
\[\begin{aligned} f''&=e\sqrt{\varepsilon}=\frac{\delta\sqrt{\varepsilon}}{\sqrt{\beta^2\varepsilon-\alpha\delta^2}},\\ f'&=\frac{\delta e}{2\sqrt{\varepsilon}}=\frac{\delta^2}{2\sqrt{\beta^2\varepsilon^2-\alpha\varepsilon\delta^2}},\\ f&=\frac{\beta e}{\delta}\sqrt{\varepsilon}=\frac{\beta\sqrt{\varepsilon}}{\sqrt{\beta^2\varepsilon-\alpha\delta^2}},\\ e&=\frac{\delta}{\sqrt{\beta^2\varepsilon-\alpha\delta^2}}. \end{aligned}\]
Substituting these values into the equation \(f'^2+2ff''-\gamma e^2=0\) gives
\[\frac{\delta^2}{4\varepsilon}+\frac{2\beta\varepsilon}{\delta}-\gamma=0,\quad \gamma=\frac{\delta^2}{4\varepsilon}+\frac{2\beta\varepsilon}{\delta}.\]
This, then, is the relation that must hold among the quantities \(\beta\), \(\gamma\), \(\delta\), and \(\varepsilon\). It is remarkable that \(\alpha\) does not appear in it.

\NFolio{II}{142}Equations (3) then give
\[A=\frac{1}{4\sqrt{\varepsilon}},\quad k=\frac{\delta}{4\varepsilon}.\]
So we have
\[\int\frac{\left(x+\frac{\delta}{4\varepsilon}\right)dx}{\sqrt{\alpha+\beta x+\left(\frac{\delta^2}{4\varepsilon}+2\frac{\beta\varepsilon}{\delta}\right)x^2+\delta x^3+\varepsilon x^4}}=\frac{1}{4\sqrt{\varepsilon}}\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
This integral, for that matter, is easy to find: for if we set \(x+\frac{\delta}{4\varepsilon}=y\), we get
\[\int\frac{ydy}{\sqrt{\alpha'+\gamma'y^2+\varepsilon y^4}},\]
an integral easily found by the known methods.

49. Equations (2) have the drawback of not being linear. We can find a system of linear equations to replace them as follows. Putting \(\frac{1}{y}\) in place of \(x\) in the equation
\[P^2-Q^2R=1\]
gives an equation of the form
\[(Fy)^2-(fy)^2\varphi y=y^{2n+4},\]
in which
\[\begin{aligned} Fy&=fy^{n+2}+f'y^{n+1}+\cdots+f^{(n+2)},\\ fy&=ey^n+e'y^{n-1}+\cdots+e^{(n)},\\ \varphi y&=\alpha y^4+\beta y^3+\gamma y^2+\delta y+\varepsilon. \end{aligned}\]
It is clear that the equation
\[Fy=fy.\sqrt{\varphi y}\]
holds at \(y=0\), and still holds there when we differentiate it up to \(2n+3\) times in succession. So we have the following equations:
\[\begin{aligned} Fy&=fy.\sqrt{\varphi y},\\ dFy&=dfy.\sqrt{\varphi y}+fy.d\sqrt{\varphi y},\\ d^2Fy&=d^2fy.\sqrt{\varphi y}+2dfy.d\sqrt{\varphi y}+fy.d^2\sqrt{\varphi y},\\ &\Dots\\ d^{2n+3}Fy&=d^{2n+3}fy.\sqrt{\varphi y}+(2n+3)d^{2n+2}fy.d\sqrt{\varphi y}\\ &+\frac{(2n+3)(2n+2)}{2}d^{2n+1}fy.d^2\sqrt{\varphi y}+\cdots. \end{aligned}\]

\NFolio{II}{143}Setting \(y=0\) in these equations gives
\[\begin{aligned} Fy&=f^{(n+2)},\\ \frac{dFy}{dy}&=f^{(n+1)},\\ \frac{d^2Fy}{dy^2}&=1.2.f^{(n)},\\ &\Dots\\ \frac{d^pFy}{dy^p}&=1.2.3\ldots p.f^{(n+2-p)},\\ &\Dots\\ \frac{d^{n+2}Fy}{dy^{n+2}}&=1.2.3\ldots(n+2).f,\\ \frac{d^{n+2+p}Fy}{dy^{n+p+2}}&=0. \end{aligned}\]
Likewise,
\[\begin{aligned} fy&=e^{(n)},\\ \frac{dfy}{dy}&=e^{(n-1)},\\ \frac{d^2fy}{dy^2}&=1.2.e^{(n-2)},\\ &\Dots\\ \frac{d^nfy}{dy^n}&=1.2.3\ldots n.e,\\ \frac{d^{n+p}fy}{dy^{n+p}}&=0,\\ \sqrt{\varphi y}&=\sqrt{\varepsilon},\\ \frac{d\sqrt{\varphi y}}{dy}&=\frac{d\varphi y}{2dy.\sqrt{\varphi y}}=\frac{\delta}{2\sqrt{\varepsilon}},\\ \frac{d^2\sqrt{\varphi y}}{dy^2}&=\frac{d^2\varphi y}{2dy^2.\sqrt{\varphi y}}-\frac{(d\varphi y)^2}{4dy^2\varphi y\sqrt{\varphi y}}=\frac{\gamma}{\sqrt{\varepsilon}}-\frac{\delta^2}{4\varepsilon\sqrt{\varepsilon}},\\ \frac{d^3\sqrt{\varphi y}}{dy^3}&=\frac{1}{dy^3}\left(\frac{d^3\varphi y}{2\sqrt{\varphi y}}-\frac{3d\varphi y.d^2\varphi y}{4\varphi y\sqrt{\varphi y}}+\frac{3(d\varphi y)^3}{8(\varphi y)^2\sqrt{\varphi y}}\right),\\ \frac{d^3\sqrt{\varphi y}}{dy^3}&=\frac{3\beta}{\sqrt{\varepsilon}}-\frac{3\gamma\delta}{2\varepsilon\sqrt{\varepsilon}}+\frac{3\delta^3}{8\varepsilon^2\sqrt{\varepsilon}}. \end{aligned}\]
In the same way we find \(\frac{d^4\sqrt{\varphi y}}{dy^4}\) and so on at \(y=0\). For simplicity, I denote by \(c^{(p)}\) the value of \(\frac{d^p\sqrt{\varphi y}}{dy^p}\) when we set \(y=0\).

\NFolio{II}{144}Substituting the values just found gives the following equations:
\[\begin{aligned} f^{(n+2)}&=ce^{(n)},\\ f^{(n+1)}&=ce^{(n-1)}+c'e^{(n)},\\ f^{(n)}&=ce^{(n-2)}+c'e^{(n-1)}+\frac{1}{2}c''e^{(n)},\\ f^{(n-1)}&=ce^{(n-3)}+c'e^{(n-2)}+\frac{1}{2}c''e^{(n-1)}+\frac{1}{2.3}c'''e^{(n)},\\ &\Dots\\ f^{(n-p+2)}&=ce^{(n-p)}+c'e^{(n-p+1)}+\frac{c''}{2}e^{(n-p+2)}+\frac{c'''}{2.3}e^{(n-p+3)}+\cdots\\ &\cdots+\frac{c^{(k)}}{2.3\ldots k}.e^{(n-p+k)}+\cdots+\frac{c^{(p)}}{2.3\ldots p}e^{(n)},\\ &\Dots\\ f''&=ce+c'e'+\frac{c''}{2}e''+\frac{c'''}{2.3}e'''+\cdots+\frac{c^{(n)}}{2.3\ldots n}e^{(n)},\\ f'&=c'e+\frac{c''}{2}e'+\frac{c'''}{2.3}e''+\cdots+\frac{c^{(n+1)}}{2.3\ldots(n+1)}.e^{(n)},\\ f&=\frac{c''}{2}e+\frac{c'''}{2.3}e'+\frac{c''''}{2.3.4}e''+\cdots+\frac{c^{(n+2)}}{2.3\ldots(n+2)}e^{(n)},\\ 0&=\frac{c'''}{2.3}e+\frac{c''''}{2.3.4}e'+\frac{c'''''}{2.3.4.5}e''+\cdots+\frac{c^{(n+3)}}{2.3\ldots(n+3)}e^{(n)},\\ 0&=\frac{c''''}{2.3.4}e+\frac{c'''''}{2.3.4.5}e'+\cdots+\frac{c^{(n+4)}}{2.3\ldots(n+4)}e^{(n)},\\ &\Dots\\ 0&=\frac{c^{(p)}}{2.3\ldots p}e+\frac{c^{(p+1)}}{2.3\ldots(p+1)}e'+\cdots+\frac{c^{(n+p)}}{2.3\ldots(n+p)}e^{(n)},\\ &\Dots\\ 0&=\frac{c^{(n+3)}}{2.3\ldots(n+3)}e+\frac{c^{(n+4)}}{2.3\ldots(n+4)}e'+\cdots+\frac{c^{(2n+3)}}{2.3\ldots(2n+3)}e^{(n)}. \end{aligned}\]

50. As we see, these equations are very convenient for finding the coefficients \(e\), \(e'\), \(e''\), and so on, and \(f\), \(f'\), \(f''\), and so on. The last \(n+1\) give the coefficients \(e', e'',\ldots e^{(n)}\) in terms of \(e\), as well as a relation among the quantities \(c'''\), \(c''''\), and so on. The first \(n+3\) then give the coefficients \(f\), \(f'\), \(f''\), and so on, directly in terms of \(e\). This last quantity is arbitrary and, as is easy to see, drops out of the result. If we set \(k=0\), we get \(f'=0\), which gives a second relation among the quantities \(c'\), \(c''\), and so on. This assumption, in any case, does not make the problem less general; for if we set \(x=y+k\) in the result, we get the same integral as if we had not supposed \(k=0\). So let \(f'=0\). We see that \NFolio{II}{145}\[\int\frac{xdx}{\sqrt{\alpha+\beta x+\gamma x^2+\delta x^3+\varepsilon x^4}}\]
is expressible by logarithms whenever the quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) satisfy the two relations we get by eliminating \(e\), \(e'\), \(e''\), and so on from the \(n+2\) equations
\[\begin{aligned} 0&=c'e+\frac{c''}{2}e'+\cdots+\frac{c^{(n+1)}}{1.2\ldots(n+1)}e^{(n)},\\ 0&=\frac{c'''}{2.3}e+\frac{c''''}{2.3.4}e'+\cdots+\frac{c^{(n+3)}}{1.2\ldots(n+3)}e^{(n)},\\ &\Dots\\ 0&=\frac{c^{(n+3)}}{2.3\ldots(n+3)}e+\cdots+\frac{c^{(2n+3)}}{1.2.3\ldots(2n+3)}e^{(n)}. \end{aligned}\]

51. Let us apply what precedes to the cases \(n=0\) and \(n=1\). In the first case we have
\[f''=ce,\quad f'=c'e,\quad f=\frac{c''}{2}e,\quad 0=c'''.\]
The last equation gives
\[0=\frac{3\beta}{\sqrt{\varepsilon}}-\frac{3\gamma\delta}{2\varepsilon\sqrt{\varepsilon}}+\frac{3\delta^3}{8\varepsilon^2\sqrt{\varepsilon}},\]
so \(\gamma=\frac{2\varepsilon\beta}{\delta}+\frac{\delta^2}{4\varepsilon}\), as we found above.

Now let \(n=1\). In this case we have
\[\begin{aligned} 0&=c'e+\frac{c''}{2}e',\quad\text{which gives}\quad &0&=2c'+c''\frac{e'}{e},\\ 0&=\frac{c'''}{2.3}e+\frac{c''''}{2.3.4}e',&0&=4c'''+c''''\frac{e'}{e},\\ 0&=\frac{c''''}{2.3.4}e+\frac{c'''''}{2.3.4.5}e',&0&=5c''''+c'''''\frac{e'}{e}. \end{aligned}\]
Eliminating \(\frac{e'}{e}\) gives
\[\begin{aligned} c'c''''-2c''c'''&=0,\\ 2c'c'''''-5c''c''''&=0. \end{aligned}\]

From these two equations, setting \(\varepsilon=1\) and \(\beta=-\alpha\), as we may, we get
\[\delta=2\quad\text{and}\quad\gamma=-3.\]
So we have
\[R=x^4+2x^3-3x^2-\alpha x+\alpha.\]
\NFolio{II}{146}In the same way we find
\[c=1,\quad c'=1,\quad c''=-4,\quad c'''=-3\alpha+12,\]
so \(e'=-\frac{2c'}{c''}e=\frac{1}{2}e=1\) if we set \(e=2\), and
\[\begin{gathered} f'''=e'=1,\quad f''=e+e'=3,\quad f'=e-2e'=0,\\ f=\frac{1}{2}c''.e+\frac{1}{2.3}c'''.e'=-\frac{\alpha}{2}-2,\quad k=0,\quad A=\frac{1}{6}; \end{gathered}\]
hence
\[\int\frac{xdx}{\sqrt{x^4+2x^3-3x^2-\alpha x+\alpha}}=\frac{1}{6}\log\frac{x^3+3x^2-2-\frac{\alpha}{2}+(x+2)\sqrt{x^4+2x^3-3x^2-\alpha x+\alpha}}{x^3+3x^2-2-\frac{\alpha}{2}-(x+2)\sqrt{x^4+2x^3-3x^2-\alpha x+\alpha}}.\]

52. From the equation \(P^2-1=Q^2R\) we get
\[(P+1)(P-1)=Q^2R=P'^2Q'^2R'R''\]
by setting \(Q=P'Q'\) and \(R=R'R''\). We then have
\[\begin{gathered} P+1=P'^2R',\\ P-1=Q'^2R'', \end{gathered}\]
from which we get
\[P=\frac{1}{2}(P'^2R'+Q'^2R''),\quad 2=P'^2R'-Q'^2R''.\]
This equation is simpler than \(P^2-Q^2R=1\).

Multiplying by \(R'\) gives
\[(P'R')^2-Q'^2R=2R'.\]
We can therefore put \(P'R'\) and \(Q'\) in place of \(P\) and \(Q\) in the expression \(\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\); but we must note that \(A\) changes value.

To show how to use the equation
\[2=P'^2R'-Q'^2R'',\]
let
\[R'=x^2+2qx+p,\quad R''=x^2+2q'x+p',\]
and let \(P'\) and \(Q'\) be two constants. We have
\[\begin{gathered} 2=pP'^2-p'Q'^2+2(qP'^2-q'Q'^2)x+(P'^2-Q'^2)x^2,\\ P'^2=Q'^2,\quad q=q',\quad 2=pP'^2-p'Q'^2,\\ P'=Q'=\frac{\sqrt{2}}{\sqrt{p-p'}}, \end{gathered}\]
\NFolio{II}{147}\[\begin{gathered} P=P'^2R'-1=\frac{2}{p-p'}(x^2+2qx+p)-1=\frac{2x^2+4qx+p+p'}{p-p'},\\ Q=P'Q'=P'^2=\frac{2}{p-p'},\quad k=\frac{1}{2}\frac{f'}{e}=\frac{1}{2}\frac{\frac{4q}{p-p'}}{\frac{2}{p-p'}}=q,\quad A=\frac{1}{4}, \end{gathered}\]
and hence
\[\int\frac{(x+q)dx}{\sqrt{(x^2+2qx+p)(x^2+2qx+p')}}=\frac{1}{4}\log\frac{2x^2+4qx+p+p'+2\sqrt{R}}{2x^2+4qx+p+p'-2\sqrt{R}},\]
which is easy to verify by setting \(x+q=y\).

Now let
\[P'=\frac{x+m}{c},\quad Q'=\frac{x+m'}{c}.\]
We have
\[2c^2=(x^2+2mx+m^2)(x^2+2qx+p)-(x^2+2m'x+m'^2)(x^2+2q'x+p'),\]
which gives
\[\begin{aligned} 2c^2&=m^2p-m'^2p',\\ 0&=m^2q-m'^2q'+mp-m'p',\\ 0&=p-p'+4mq-4m'q'+m^2-m'^2,\\ 0&=q-q'+m-m'. \end{aligned}\]
Let \(q+q'=r\). We then have
\[\begin{aligned} 2q&=r+m'-m,\\ 2q'&=r+m-m',\\ p&=\frac{1}{2}r(3m'-m)+\frac{1}{2}m^2-\frac{1}{2}m'^2-mm',\\ p'&=\frac{1}{2}r(3m-m')+\frac{1}{2}m'^2-\frac{1}{2}m^2-mm',\\ 2c^2&=\frac{1}{2}r(m'-m)^3+\frac{1}{2}(m-m')(m^3-m^2m'-m'^2m+m'^3). \end{aligned}\]
This gives
\[\begin{gathered} P=P'^2R'-1=\frac{(x^2+2mx+m^2)(x^2+2qx+p)-c^2}{c^2},\\ Q=P'Q'=\frac{x^2+(m+m')x+mm'}{c^2}, \end{gathered}\]
so
\[e=\frac{mm'}{c^2},\quad f'=\frac{2mp+2m^2q}{c^2},\quad n=2,\]
and hence
\[k=\frac{1}{(n+2)\sqrt{\varepsilon}}\cdot\frac{f'}{e}=\frac{1}{4}\cdot\frac{2mp+2m^2q}{mm'}.\]
\NFolio{II}{148}Now
\[\begin{aligned} 2mp&=r(3mm'-m^2)+m^3-m'^2m-2m^2m',\\ 2m^2q&=rm^2+m'm^2-m^3, \end{aligned}\]
so
\[\begin{gathered} 2mp+2m^2q=3rmm'-m'^2m-m^2m',\\ k=\frac{1}{4}(3r-m'-m). \end{gathered}\]

The integral we are looking for thus has the form
\[\int\frac{(x+k)dx}{\sqrt{R}}.\]
Let \(k=0\). We have \(r=\frac{m+m'}{3}\), so
\[2q=\frac{4}{3}m'-\frac{2}{3}m,\quad 2q'=\frac{4}{3}m-\frac{2}{3}m',\]
which gives
\[\begin{gathered} m=2q'+q,\quad m'=2q+q',\\ 3m'-m=5q+q',\quad 3m-m'=5q'+q,\\ \frac{1}{2}m^2=2q'^2+2qq'+\frac{1}{2}q^2,\quad \frac{1}{2}m'^2=2q^2+2qq'+\frac{1}{2}q'^2,\\ mm'=5qq'+2q^2+2q'^2,\quad r=q+q', \end{gathered}\]
and hence
\[p=\frac{q+q'}{2}(5q+q')-\frac{1}{2}q'^2-\frac{7}{2}q^2-5qq',\]
that is,
\[p=-q^2-2qq'.\]
Likewise,
\[p'=-q'^2-2qq'.\]
Substituting, we have
\[\begin{gathered} R=(x^2+2qx-q^2-2qq')(x^2+2q'x-q'^2-2qq'),\\ \int\frac{x.dx}{\sqrt{(x^2+2qx-q^2-2qq')(x^2+2q'x-q'^2-2qq')}}=\frac{1}{4}\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\\ \begin{aligned} \text{where}\quad P&=(x^2+2qx-q^2-2qq')(x+q+2q'),\\ Q&=x+q'+2q, \end{aligned} \end{gathered}\]
or else
\[\begin{gathered} \int\frac{xdx}{\sqrt{(x^2+2qx-q^2-2qq')(x^2+2q'x-q'^2-2qq')}}\\ =\frac{1}{4}\log\frac{(x+q+2q')\sqrt{x^2+2qx-q^2-2qq'}+(x+q'+2q)\sqrt{x^2+2q'x-q'^2-2qq'}}{(x+q+2q')\sqrt{x^2+2qx-q^2-2qq'}-(x+q'+2q)\sqrt{x^2+2q'x-q'^2-2qq'}}. \end{gathered}\]

\NFolio{II}{149}53. \emph{Second method.}

In what precedes we reduced the solution of the equation
\[P^2-Q^2R=1\]
to that of a system of linear equations. But since eliminating the unknowns from these equations is rather laborious, and getting a general result from them is difficult, I will give another method for solving this equation, without the drawbacks of the preceding one. It gives a general relation that must hold among the constant quantities in \(R\) for the given equation to be solvable.

Let \(r^2\) be the greatest perfect square contained in \(R\). We can set
\[R=r^2+s,\]
where \(r\) is of the second degree and \(s\) of the first. Substituting this value of \(R\) into the given equation gives
\[P^2-Q^2r^2-Q^2s=1.\]
It is clear that the leading coefficient of \(P\) must be the same as that of \(Qr\); so we can set
\[P=Qr+Q_1,\]
with \(Q_1\) of lower degree than \(P\). Substituting this value of \(P\) gives
\[Q_1^2+2QQ_1r-Q^2s=1.\]
Let \(Q\) be of degree \(n\). It is clear that \(Q_1\) is of degree \(n-1\). Now let \(v\) be the greatest integral function contained in \(\frac{r}{s}\). It is clear that
\[r=sv+u,\]
with \(v\) of the first degree and \(u\) a constant. Putting this value in place of \(r\) in the equation above gives
\[Q_1^2+2QQ_1u+Qs(2vQ_1-Q)=1.\]
It is easy to see that if we set
\[Q=2vQ_1+Q_2,\]
the degree of \(Q_2\) is then less than that of \(Q\).

Substitution gives
\[(1+4uv)Q_1^2+2Q_1Q_2(u-sv)-sQ_2^2=1,\]
or \NFolio{II}{150}\[s_1Q_1^2-2r_1Q_1Q_2-sQ_2^2=1,\]
if we set
\[s_1=1+4uv,\quad r_1=r-2u.\]
Since the degree of \(Q_2\) is less than \(n\), it is easy to see that \(Q_2\) is of degree \(n-2\).

With this settled, let
\[r_1=s_1v_1+u_1,\]
with \(u_1\) a constant. We then have
\[s_1Q_1(Q_1-2v_1Q_2)-2Q_1Q_2u_1-sQ_2^2=1;\]
so if we set
\[Q_1=2v_1Q_2+Q_3,\]
\(Q_3\) is of lower degree than \(Q_1\). Substitution gives
\[s_1Q_3^2+2r_2Q_2Q_3-s_2Q_2^2=1\]
if we set \(s_2=s+4u_1v_1\), \(r_2=r_1-2u_1\), with \(Q_3\) of degree \(n-3\).

This equation is like the preceding one, so we can reduce it in the same way to the equation
\[s_3Q_3^2-2r_3Q_3Q_4-s_2Q_4^2=1,\]
in which we have
\[\begin{gathered} r_2=v_2s_2+u_2,\quad u_2\text{ being constant},\\ Q_2=2v_2Q_3+Q_4,\quad Q_4\text{ being of degree }n-4,\\ s_3=s_1+4u_2v_2,\\ r_3=r_2-2u_2. \end{gathered}\]

Reducing this equation in the same way, and so on, we finally reach an equation which, if \(n\) is an even number \(2\alpha\), is of the form
\[s_{2\alpha-1}Q_{2\alpha+1}^2+2r_{2\alpha}Q_{2\alpha}Q_{2\alpha+1}-s_{2\alpha}Q_{2\alpha}^2=1;\]
if \(n\) is an odd number \(2\alpha'+1\), it is of the form
\[s_{2\alpha'+1}Q_{2\alpha'+1}^2-2r_{2\alpha'+1}Q_{2\alpha'+1}Q_{2\alpha'+2}-s_{2\alpha'}Q_{2\alpha'+2}^2=1.\]
\(Q_{2\alpha+1}\) is of lower degree than \(Q_{2\alpha}\), and \(Q_{2\alpha'+2}\) is of lower degree than \(Q_{2\alpha'+1}\). Now \(Q_{2\alpha}\) is of degree \(n-2\alpha=0\), so \(Q_{2\alpha}\) is a constant quantity; thus \(Q_{2\alpha+1}=0\), and we have
\[-s_{2\alpha}Q_{2\alpha}^2=1.\]
\NFolio{II}{151}If \(n=2\alpha'+1\), we have likewise
\[s_{2\alpha'+1}Q_{2\alpha'+1}^2=1;\]
so in general
\[s_nQ_n^2=(-1)^{n+1},\]
with \(Q_n\) a constant quantity. It also follows that \(s_n\) is a constant quantity. Thus:

“Whenever the equation
\[P^2-Q^2R=1\]
is solvable in integral functions, one of the quantities
\[s, s_1, s_2, s_3, s_4,\quad\text{etc.}\]
must be constant, and conversely. Moreover, if \(s_n\) is the first of the quantities \(s\), \(s_1\), \(s_2\), and so on to be constant, \(P\) is of degree \(n+2\) and \(Q\) of degree \(n\).”

It follows that to find all the values that \(R\) can have, we must set \(s\), \(s_1\), \(s_2\), \(s_3\), and so on in turn equal to a constant quantity.

54. We must now find the quantities \(s_1\), \(s_2\), \(s_3\), and so on, \(r_1\), \(r_2\), \(r_3\), and so on, \(v_1\), \(v_2\), \(v_3\), and so on, \(u_1\), \(u_2\), \(u_3\), and so on. The equations from which we must find them have, as we can see from what precedes, the following forms:
\[s_m=s_{m-2}+4u_{m-1}v_{m-1},\tag{1}\]
\[r_m=r_{m-1}-2u_{m-1},\tag{2}\]
\[r_m=s_mv_m+u_m.\tag{3}\]
From these equations we can derive another that is of the greatest use in this investigation.

Multiplying the first of the preceding equations by \(s_{m-1}\) gives
\[s_{m-1}s_m=s_{m-2}s_{m-1}+4u_{m-1}v_{m-1}s_{m-1}.\]
From the second equation we get
\[2u_{m-1}=r_{m-1}-r_m,\]
so substitution gives
\[s_{m-1}s_m=s_{m-2}s_{m-1}+(r_{m-1}-r_m)2v_{m-1}s_{m-1}.\]
From equation (3), putting \(m-1\) in place of \(m\) and multiplying by 2, we get
\[2r_{m-1}=2s_{m-1}v_{m-1}+2u_{m-1}.\]
Adding this equation to equation (2) gives
\[2v_{m-1}s_{m-1}=r_{m-1}+r_m.\]
\NFolio{II}{152}So we have
\[s_{m-1}s_m=s_{m-1}s_{m-2}+(r_{m-1}+r_m)(r_{m-1}-r_m),\]
that is,
\[s_{m-1}s_m+r_m^2=s_{m-1}s_{m-2}+r_{m-1}^2.\]
It follows that the quantity
\[s_{m-1}s_m+r_m^2\]
is independent of \(m\), so
\[s_{m-1}s_m+r_m^2=ss_1+r_1^2.\]
But \(s_1=1+4uv\), and \(r_1=r-2u\); thus
\[ss_1+r_1^2=s+r^2+4u(vs-r+u).\]
Now \(vs=r-u\), so
\[ss_1+r_1^2=r^2+s=R.\]
Thus, whatever \(m\) may be, we have
\[s_{m-1}s_m+r_m^2=r^2+s=R,\tag{4}\]
which is very remarkable.

55. Set \(m=n\) in the preceding equation. We then have
\[\mu.s_{n-1}+r_n^2=r^2+s\]
if we suppose \(s_n=\text{const.}=\mu\). From this equation we get
\[r_n=r,\quad s_{n-1}=\frac{s}{\mu}.\]
Likewise,
\[s_{n-1}.s_{n-2}+r_{n-1}^2=r_1^2+ss_1=r^2+s,\]
so
\[\frac{s}{\mu}(s_{n-2}-\mu s_1)=r_1^2-r_{n-1}^2,\]
and hence
\[s_{n-2}=\mu s_1,\quad\text{if}\quad r_{n-1}=r_1.\]
This does in fact hold, for we have
\[r_n=s_nv_n+u_n=\mu v_n+u_n,\]
which gives
\[v_n=\frac{r_n}{\mu},\quad\text{and}\quad u_n=0.\]
Now
\[r_{n-1}=s_{n-1}v_{n-1}+u_{n-1}=\frac{s}{\mu}v_{n-1}+u_{n-1},\]
and \(r_{n-1}=r_n+2u_{n-1}=r+2u_{n-1}\), so \NFolio{II}{153}\[r=\frac{s}{\mu}v_{n-1}-u_{n-1}.\]
But \(r=sv+u\), so
\[v_{n-1}=\mu v,\quad u_{n-1}=-u;\]
thus
\[r_{n-1}=sv-u=r-2u=r_1,\]
and consequently
\[s_{n-2}=\mu s_1.\]

In the same way we prove that
\[\begin{aligned} r_{n-k}&=r_k,\\ s_{n-k}&=s_{k-1}\mu^{\pm1},\\ v_{n-k}&=v_{k-1}\mu^{\mp1},\\ u_{n-k}&=-u_{k-1}. \end{aligned}\]
The upper sign applies if \(k\) is even, and the lower if \(k\) is odd.

Let \(n\) be an odd number \(2\alpha+1\). Setting \(k=\alpha+1\) gives
\[\begin{aligned} r_\alpha&=r_{\alpha+1},\\ s_\alpha&=s_\alpha\mu^{\pm1},\\ v_\alpha&=v_\alpha\mu^{\mp1},\\ u_\alpha&=-u_\alpha, \end{aligned}\]
so \(\mu=1\). Thus, if \(n\) is an odd number, we have
\[\begin{aligned} s_{n-k}&=s_{k-1},\\ v_{n-k}&=v_{k-1}. \end{aligned}\]
We also have \(u_\alpha=0\). So:

“Whenever the equation \(P^2-Q^2R=1\) is solvable with \(Q\) a function of odd degree \(2\alpha+1\), we have \(u_\alpha=0\).” The converse also holds, as is easy to see.

When \(n\) is an even number \(2\alpha\), the condition for the solvability of the equation \(P^2-Q^2R=1\) is
\[u_{\alpha-1}+u_\alpha=0.\]
It is easy to see that these conditions are much simpler than the condition mentioned above, that \(s_n\) must be a constant quantity.

56. Once we know the value of \(Q_n\) from the equation
\[s_nQ_n^2=(-1)^{n+1},\]
\NFolio{II}{154}we get the values of \(P\) and \(Q\) from the following equations:
\[\begin{aligned} Q_{n-1}&=2v_{n-1}Q_n,\\ Q_{n-2}&=2v_{n-2}Q_{n-1}+Q_n,\\ Q_{n-3}&=2v_{n-3}Q_{n-2}+Q_{n-1},\\ &\Dots\\ Q_1&=2v_1Q_2+Q_3,\\ Q&=2vQ_1+Q_2,\\ P&=rQ+Q_1. \end{aligned}\]
The form of these equations leads us to express the quantity \(\frac{P}{Q}\) by a continued fraction.

Indeed, it is easy to see that we have
\[\frac{P}{Q}=r+\cfrac{1}{2v+\cfrac{1}{2v_1+\cfrac{1}{2v_2+\cfrac{1}{2v_3+\ddots+\cfrac{1}{2v_{n-2}+\cfrac{1}{2v_{n-1}}}}}}}.\]
So we get \(P\) and \(Q\) by transforming this fraction into an ordinary fraction.

From this expression we can also get the value of \(\sqrt{R}\) as a continued fraction. Indeed, taking \(n\) to be infinite gives \(\frac{P}{Q}=\sqrt{R}\), so
\[\sqrt{R}=r+\cfrac{1}{2v+\cfrac{1}{2v_1+\cfrac{1}{2v_2+\cfrac{1}{2v_3+\ddots}}}}.\]
When the equation \(P^2-Q^2R=1\) is solvable, this fraction takes a remarkable form: in this case it becomes periodic, as is easy to see from what we saw earlier.

We also see that if \(Q\) is of degree \(n\), the quantities \(v\), \(v_1\), \(v_2\), \(v_3\), and so on are of the first degree, except for
\[v_n, v_{2n+1}, v_{3n+2},\ldots v_{kn+k-1}\quad\text{etc.},\]
which are all of the second degree. Indeed,
\[\begin{aligned} v_n=v_{3n+2}=\cdots=v_{(2k+1)n+2k}&=\frac{r}{\mu},\\ v_{2n+1}=v_{4n+3}=\cdots=v_{2kn+2k-1}&=r. \end{aligned}\]

\NFolio{II}{155}57. I will now find the quantities \(v_m\), \(u_m\), \(s_m\), and \(r_m\) for every value of \(m\). To do so, let
\[\begin{aligned} r_m&=x^2+ax+b_m,\\ s_m&=c_m+p_mx,\\ v_m&=(g_m+x)\frac{1}{p_m}. \end{aligned}\]
\(a\) is the same for every value of \(m\), as is easy to see. Substituting these values of \(r_m\), \(s_m\), and \(v_m\) into equations (1), (2), and (3) gives
\[\begin{aligned} c_m+p_mx&=c_{m-2}+p_{m-2}x+4u_{m-1}(x+g_{m-1})\frac{1}{p_{m-1}},\\ x^2+ax+b_m&=x^2+ax+b_{m-1}-2u_{m-1},\\ x^2+ax+b_m&=(c_m+p_mx)(g_m+x)\frac{1}{p_m}+u_m. \end{aligned}\]
From these equations we readily get
\[\begin{aligned} c_m&=c_{m-2}+4\frac{u_{m-1}g_{m-1}}{p_{m-1}},\\ p_m&=p_{m-2}+4\frac{u_{m-1}}{p_{m-1}},\\ b_m&=b_{m-1}-2u_{m-1},\\ g_m&=a-\frac{c_m}{p_m},\\ u_m&=b_m-\frac{c_mg_m}{p_m},\\ b_m&=-b_{m-1}+2\frac{c_{m-1}}{p_{m-1}}\left(a-\frac{c_{m-1}}{p_{m-1}}\right). \end{aligned}\]

By these equations we can find all the quantities
\[c_m, u_m, g_m, p_m\quad\text{and}\quad b_m\]
in succession; but combining them with equation (4) gives the simplest way to find them. This equation gives
\[(c_{m-1}+p_{m-1}x)(c_m+p_mx)+(x^2+ax+b_m)^2=(x^2+ax+b)^2+c+px,\]
from which we get
\[\begin{aligned} c_{m-1}.c_m&=c+b^2-b_m^2,\\ p_{m-1}.p_m&=2(b-b_m),\\ c_{m-1}.p_m+c_m.p_{m-1}&=p+2a(b-b_m). \end{aligned}\]
\NFolio{II}{156}Multiplying the last equation by \(c_{m-1}p_{m-1}\) gives
\[c_{m-1}^2p_mp_{m-1}+p_{m-1}^2c_mc_{m-1}=[p+2a(b-b_m)]c_{m-1}p_{m-1}.\]
Substituting the values of \(p_mp_{m-1}\) and \(c_mc_{m-1}\) into this equation gives
\[2c_{m-1}^2(b-b_m)+p_{m-1}^2(c+b^2-b_m^2)=[p+2a(b-b_m)]c_{m-1}p_{m-1},\]
and dividing by \(p_{m-1}^2\) gives
\[2\frac{c_{m-1}^2}{p_{m-1}^2}(b-b_m)+c+b^2-b_m^2=[p+2a(b-b_m)]\frac{c_{m-1}}{p_{m-1}},\]
that is,
\[2\frac{c_{m-1}}{p_{m-1}}\left(a-\frac{c_{m-1}}{p_{m-1}}\right)(b-b_m)=c+b^2-b_m^2-p\frac{c_{m-1}}{p_{m-1}}.\]
But we have
\[2\frac{c_{m-1}}{p_{m-1}}\left(a-\frac{c_{m-1}}{p_{m-1}}\right)=b_m+b_{m-1},\]
so
\[(b_m+b_{m-1})(b-b_m)=c+b^2-b_m^2-p\frac{c_{m-1}}{p_{m-1}},\]
or
\[p\frac{c_{m-1}}{p_{m-1}}=c+b^2-bb_{m-1}-bb_m+b_mb_{m-1},\]
which gives
\[p\frac{c_{m-1}}{p_{m-1}}=c+(b-b_{m-1})(b-b_m).\]
Substituting this value into the equation
\[p^2(b_m+b_{m-1})=2p\frac{c_{m-1}}{p_{m-1}}\left(ap-p\frac{c_{m-1}}{p_{m-1}}\right)\]
gives
\[p^2(b_m+b_{m-1})=2[c+(b-b_{m-1})(b-b_m)][ap-c-(b-b_{m-1})(b-b_m)].\]
This equation gives a relation between \(b_m\) and \(b_{m-1}\) and some constant quantities. We can therefore find \(b_m\) from \(b_{m-1}\), and so find the value of \(b_m\) by successive substitutions. But since \(b_m\) rises to the second degree in this equation, it is easier to use the following method.

Putting \(m-1\) in place of \(m\) gives
\[p^2(b_{m-1}+b_{m-2})=2[c+(b-b_{m-2})(b-b_{m-1})][ap-c-(b-b_{m-2})(b-b_{m-1})],\]
or, on expanding,
\[p^2(b_{m-1}+b_{m-2})=2(ap-2c)(b-b_{m-2})(b-b_{m-1})+2c(ap-c)-2(b-b_{m-2})^2(b-b_{m-1})^2.\]
Subtracting this equation from the following one, \NFolio{II}{157}\[p^2(b_m+b_{m-1})=2(ap-2c)(b-b_m)(b-b_{m-1})+2c(ap-c)-2(b-b_m)^2(b-b_{m-1})^2,\]
gives
\[p^2(b_m-b_{m-2})=2(ap-2c)(b-b_{m-1})(b_{m-2}-b_m)-2(b-b_{m-1})^2(b_m-b_{m-2})(b_m+b_{m-2}-2b),\]
and dividing by \(b_m-b_{m-2}\) gives
\[p^2=-2(ap-2c)(b-b_{m-1})-2(b-b_{m-1})^2(b_m+b_{m-2}-2b),\]
from which we get
\[b_m=2b-b_{m-2}-\frac{(ap-2c)}{b-b_{m-1}}-\frac{\frac{1}{2}p^2}{(b-b_{m-1})^2}.\]
This is the equation that determines \(b_m\).

If we set \(b-b_m=q_m\), we have
\[q_m=-q_{m-2}+\frac{ap-2c}{q_{m-1}}+\frac{\frac{1}{2}p^2}{q_{m-1}^2},\]
or
\[q_m=\frac{\frac{1}{2}p^2+(ap-2c)q_{m-1}-q_{m-2}q_{m-1}^2}{q_{m-1}^2}.\]

58. Before giving the explicit expression for \(q_m\), I will show how to express the quantities \(u_m\), \(p_m\), \(c_m\), and \(g_m\) in terms of \(q_m\), \(q_{m-1}\), and so on.

First we have
\[u_m=\frac{b_m-b_{m+1}}{2}=\frac{1}{2}(q_{m+1}-q_m).\]
We likewise have
\[\frac{c_{m-1}}{p_{m-1}}=\frac{c+q_{m-1}q_m}{p},\]
so
\[\frac{c_m}{p_m}=\frac{c+q_mq_{m+1}}{p}.\]
But \(g_m=a-\frac{c_m}{p_m}\), so
\[g_m=a-\frac{c+q_mq_{m+1}}{p}.\]
We also have \(p_mp_{m-1}=2(b-b_m)=2q_m\), from which we get
\[p_m=\frac{2q_m}{p_{m-1}}=\frac{2q_m}{2q_{m-1}}p_{m-2},\]
and hence
\[\begin{aligned}p_{2\alpha}&=\frac{q_{2\alpha}}{q_{2\alpha-1}}.\frac{q_{2\alpha-2}}{q_{2\alpha-3}}.\frac{q_{2\alpha-4}}{q_{2\alpha-5}}\ldots\frac{q_2}{q_1}.p,\\ p_{2\alpha+1}&=2\frac{q_{2\alpha+1}}{q_{2\alpha}}.\frac{q_{2\alpha-1}}{q_{2\alpha-2}}.\frac{q_{2\alpha-3}}{q_{2\alpha-4}}\ldots\frac{q_3}{q_2}.\frac{q_1}{p}.\end{aligned}\]
\NFolio{II}{158}Once we have \(p_m\), we also have \(c_m\), for
\[c_m=(c+q_mq_{m+1})\frac{p_m}{p}.\]

Let us return now to the equation
\[q_m=\frac{\frac{1}{2}p^2+(ap-2c)q_{m-1}-q_{m-2}q_{m-1}^2}{q_{m-1}^2}.\]
From this equation we can find \(q_m\) if we know \(q\) and \(q_1\). So let us first find these quantities. We have \(q_m=b-b_m\), so \(q=b-b=0\), and \(q_1=b-b_1\). Now we have
\[b_m=-b_{m-1}+2\frac{c_{m-1}}{p_{m-1}}\left(a-\frac{c_{m-1}}{p_{m-1}}\right),\]
so setting \(m=1\) gives
\[b_1=-b+2\frac{c}{p}\left(a-\frac{c}{p}\right),\]
and hence
\[q_1=2\left[b-a\frac{c}{p}+\left(\frac{c}{p}\right)^2\right]=2\frac{bp^2-acp+c^2}{p^2}.\]

Let us now find \(q_m\). We see that \(q_m\) is a fractional rational function of \(a\), \(b\), \(c\), and \(p\). So let
\[q_m=\frac{y_m}{z_m},\]
with \(y_m\) and \(z_m\) two integral functions of the quantities \(a\), \(b\), \(c\), and \(p\). Substituting this value gives
\[\frac{y_m}{z_m}=\frac{\frac{1}{2}p^2z_{m-2}z_{m-1}^2+(ap-2c)y_{m-1}z_{m-2}z_{m-1}-y_{m-2}y_{m-1}^2}{y_{m-1}^2z_{m-2}}.\]
So we have
\[\begin{aligned}z_m&=z_{m-2}y_{m-1}^2\\ y_m&=\frac{1}{2}p^2z_{m-2}z_{m-1}^2+(ap-2c)y_{m-1}z_{m-1}z_{m-2}-y_{m-2}y_{m-1}^2.\end{aligned}\]
With these equations we can readily find \(z_m\) and \(y_m\) by successive substitutions. From the first equation we get
\[z_m=y_{m-1}^2y_{m-3}^2y_{m-5}^2\ldots y_{m-2k+1}^2z_{m-2k},\]
and hence
\[\begin{aligned}z_{2\alpha}&=y_{2\alpha-1}^2y_{2\alpha-3}^2y_{2\alpha-5}^2\ldots y_3^2.y_1^2,\\ z_{2\alpha+1}&=y_{2\alpha}^2y_{2\alpha-2}^2y_{2\alpha-4}^2\ldots y_2^2.z_1,\end{aligned}\]
two equations that give \(z_m\) as a function of \(y_2\), \(y_3\), \(\ldots\) \(y_{m-1}\).

Let us expand the values of some of the quantities \(z\), \(z_1\), \(z_2\), and so on, \(y\), \(y_1\), \(y_2\), and so on. Setting \(m=2\), \(3\), and so on gives \NFolio{II}{159}\[\begin{aligned}z_2&=y_1^2,\\ y_2&=\frac{1}{2}p^2z_1^2+(ap-2c)y_1z_1,\\ z_2&=4(bp^2-acp+c^2)^2,\\ y_2&=\frac{1}{2}p^6+2(ap-2c)p^2(bp^2-acp+c^2),\\ z_3&=z_1y_2^2=p^2y_2^2,\\ y_3&=\frac{1}{2}p^2z_1z_2^2+(ap-2c)y_2z_1z_2-y_1y_2^2,\\ &\text{etc.}\end{aligned}\]
When \(c=0\), these values simplify considerably, and then we have
\[\begin{aligned}b_1&=-b,\\ q_1&=2b=\frac{y_1}{z_1},\\ z_2&=y_1^2=4b^2,\\ y_2&=\frac{1}{2}p^2+2abp=\frac{1}{2}p(p+4ab),\\ z_3&=y_2^2=\frac{1}{4}p^2(p+4ab)^2,\\ y_3&=\frac{1}{2}p^2z_2^2+apy_2z_2-2by_2^2,\\ y_3&=\frac{1}{2}bp^2[16b^3-p(p+4ab)],\\ z_4&=z_2y_3^2=b^4p^4[16b^3-p(p+4ab)]^2,\\ y_4&=\frac{1}{2}p^2z_2z_3^2+apy_3z_3z_2-y_2y_3^2,\\ y_4&=4b^5p^5(p+4ab)[(p+2ab)(p+4ab)-8b^3],\\ &\text{etc.}\end{aligned}\]
Instead of setting \(c=0\), let us now suppose \(ap-2c=0\). We then have
\[q_m=\frac{\frac{1}{2}p^2-q_{m-2}q_{m-1}^2}{q_{m-1}^2}.\]

Setting \(m=2\), \(3\), \(4\), and so on gives
\[\begin{aligned}q_2&=\frac{\frac{1}{2}p^2}{q_1^2},\\ q_3&=\frac{\frac{1}{2}p^2-q_1q_2^2}{q_2^2}=\frac{\frac{1}{2}p^2-\frac{1}{4}\frac{p^4}{q_1^4}q_1}{\frac{\frac{1}{4}p^4}{q_1^4}},\\ q_3&=\frac{2q_1^4-q_1p^2}{p^2}=q_1\frac{2q_1^3-p^2}{p^2},\\ q_4&=\frac{\frac{1}{2}p^2-q_2q_3^2}{q_3^2}=\frac{p^2[p^4-(2q_1^3-p^2)^2]}{2q_1^2(2q_1^3-p^2)^2},\end{aligned}\]
\NFolio{II}{160}\[\begin{aligned}q_4&=\frac{2p^2q_1(p^2-q_1^3)}{(2q_1^3-p^2)^2},\\ q_5&=\frac{(2q_1^3-p^2)(4q_1^6-2q_1^3p^2-p^4)}{8q_1^2(p^2-q_1^3)^2}.\end{aligned}\]

59. Let us now apply what precedes to the integral
\[\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+c+px}}.\]
To make the results simpler, I set \(c=0\), which is allowed, as is easy to see. We have
\[\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+px}}=\frac{1}{2n+4}\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
or, since \(P^2-Q^2R=1\),
\[\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+px}}=\frac{1}{n+2}\log(P+Q\sqrt{R}).\]
For this equation to be possible, we must first of all have
\[P^2-Q^2R=1,\]
so the condition for integrability is
\[s_n=\text{const.}.\]
Now we have \(s_n=c_n+p_nx\). We must therefore have
\[p_n=0.\]

If this condition is met, we can always find \(k\) so that \(\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+px}}\) is equal to \(\frac{1}{n+2}\log(P+Q\sqrt{R})\).

Let us find this value of \(k\). We saw that if we set
\[\begin{aligned}P&=f+f'x+\cdots,\\ Q&=e+e'x+\cdots,\end{aligned}\]
\(k\) is equal to \(\frac{1}{n+2}.\frac{f'}{e}\) (no. 47). So we must find \(\frac{f'}{e}\). We have
\[\begin{aligned}P&=rQ+Q_1,\\ Q&=\frac{2}{p}(x+g)Q_1+Q_2,\\ Q_1&=\frac{2}{p_1}(x+g_1)Q_2+Q_3,\\ &\Dots,\end{aligned}\]
\NFolio{II}{161}\[\begin{aligned}Q_2&=\frac{2}{p_2}(x+g_2)Q_3+Q_4,\\ &\Dots\\ Q_{n-1}&=\frac{2}{p_{n-1}}(x+g_{n-1})Q_n,\\ Q_n&=\text{const.},\end{aligned}\]
from which we readily get
\[\begin{aligned}e^{(n)}&=\frac{2}{p}.\frac{2}{p_1}.\frac{2}{p_2}.\frac{2}{p_3}\ldots\frac{2}{p_{n-1}}Q_n,\\ e^{(n-1)}&=\frac{2}{p}.\frac{2}{p_1}.\frac{2}{p_2}.\frac{2}{p_3}\ldots\frac{2}{p_{n-1}}(g+g_1+g_2+\cdots+g_{n-1})Q_n,\end{aligned}\]
and hence
\[\frac{e^{(n-1)}}{e^{(n)}}=g+g_1+g_2+g_3+\cdots+g_{n-1}.\]

Now we have
\[x+k=2A\frac{(n+2)f^{(n+2)}x^{n+1}+(n+1)f^{(n+1)}x^n+\cdots}{e^{(n)}x^n+e^{(n-1)}x^{n-1}+\cdots},\]
so
\[(x+k)(e^{(n)}x^n+\cdots)=2A(n+2)f^{(n+2)}x^{n+1}+2A(n+1)f^{(n+1)}x^n+\cdots,\]
and hence
\[e^{(n)}k+e^{(n-1)}=2A(n+1)f^{(n+1)}=\frac{n+1}{n+2}f^{(n+1)}.\]
But \(f^{(n+1)}=e^{(n-1)}+ae^{(n)}\) (no. 49), so
\[e^{(n)}k+e^{(n-1)}=\frac{n+1}{n+2}e^{(n-1)}+\frac{n+1}{n+2}ae^{(n)},\]
and thus
\[k=\frac{n+1}{n+2}a-\frac{1}{n+2}.\frac{e^{(n-1)}}{e^{(n)}}.\]
It follows that
\[k=\frac{n+1}{n+2}a-\frac{1}{n+2}(g+g_1+g_2+\cdots+g_{n-1}).\]
We can also express \(k\) in another way. We have \(g_m=a-\frac{c_m}{p_m}\); so, substituting and noting that \(c_{n-1}=c=0\), we get
\[k=\frac{1}{n+2}a+\frac{1}{n+2}\left(\frac{c_1}{p_1}+\frac{c_2}{p_2}+\frac{c_3}{p_3}+\cdots+\frac{c_{n-2}}{p_{n-2}}\right).\]

60. We saw that the equation
\[p_n=0\]
\NFolio{II}{162}expresses the condition for
\[\int\frac{(x+k)dx}{\sqrt{R}}=2A\log(P+Q\sqrt{R}).\]
This condition is equivalent to
\[q_n=0,\]
for \(p_np_{n-1}=2q_n\) (no. 57). In the same case we also have
\[q_{n-k}=q_k.\]

Combining this with what we saw earlier gives the following rule for finding all integrals of the form
\[\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+px+c}}\]
that can be expressed by the logarithmic function
\[2A\log\left[P+Q\sqrt{(x^2+ax+b)^2+px+c}\right],\]
namely:

“Calculate all the quantities \(q_2\), \(q_3\), \(q_4\), and so on by the formula
\[q_m=\frac{\frac{1}{2}p^2+(ap-2c)q_{m-1}-q_{m-2}q_{m-1}^2}{q_{m-1}^2},\]
taking \(q=0\) and \(q_1=2\frac{bp^2-acp+c^2}{p^2}\). Then set in succession
\[q_1=0,\quad q_2=0,\quad q_3=0,\ldots q_n=0\quad\text{etc.},\]
where in general
\[q_{n-k}=q_k,\]
giving \(n\) all possible values. With this settled, we get all the values that \(R\) can have by eliminating one of the quantities \(a\), \(p\), \(b\), and \(c\) by one of these equations. Once we have found \(R\), we have
\[k=\frac{1}{n+2}a+\frac{1}{n+2}\left(\frac{c}{p}+\frac{c_1}{p_1}+\frac{c_2}{p_2}+\cdots+\frac{c_{n-1}}{p_{n-1}}\right),\]
where
\[\frac{c_m}{p_m}=\frac{c+q_mq_{m+1}}{p}.\]
Then setting
\[\begin{aligned}p_{2\alpha}&=\frac{q_{2\alpha}}{q_{2\alpha-1}}.\frac{q_{2\alpha-2}}{q_{2\alpha-3}}\ldots\frac{q_2}{q_1}.p,\\ p_{2\alpha+1}&=2\frac{q_{2\alpha+1}}{q_{2\alpha}}.\frac{q_{2\alpha-1}}{q_{2\alpha-2}}\ldots\frac{q_3}{q_2}.\frac{q_1}{p},\end{aligned}\]
\NFolio{II}{163}\[g_m=a-\frac{c+q_mq_{m+1}}{p},\]
we get the values of \(P\) and \(Q\) by transforming the continued fraction
\[\frac{P}{Q}=x^2+ax+b+\frac{1}{2\frac{x+g}{p}+\frac{1}{2\frac{x+g_1}{p_1}+\ddots+\frac{1}{2\frac{x+g_{n-2}}{p_{n-2}}+\frac{1}{2\frac{x+g_{n-1}}{p_{n-1}}}}}}\]
into an ordinary fraction, taking \(q_{n-k}=q_k\). Once these values are found, we finally have
\[\int\frac{(x+k)dx}{\sqrt{(x^2+ax+b)^2+c+px}}=\frac{1}{n+2}\log\left[P+Q\sqrt{(x^2+ax+b)^2+c+px}\right].\text{”}\]

Solving the problem thus depends on calculating the quantities \(q_1\), \(q_2\), \(q_3\), \(q_4\), and so on. The values of \(z_1\), \(y_1\), \(z_2\), \(y_2\), \(z_3\), \(y_3\), and so on found in no. 58 give some of these quantities directly when we suppose \(c=0\). Here they are:
\[\begin{aligned}q&=0,\\ q_1&=2b,\\ q_2&=\frac{p(p+4ab)}{8b^2},\\ q_3&=\frac{2b(16b^3-p(p+4ab))}{(p+4ab)^2},\\ q_4&=\frac{4bp(p+4ab)(p^2+6abp+8a^2b^2-8b^3)}{(16b^3-p(p+4ab))^2}.\end{aligned}\]

61. Let us now take a few examples.

1. Let \(n=1\). In this case we have \(q_1=0\), that is, \(b=0\); so
\[k=\frac{1}{3}a,\quad g=a.\]
This gives
\[\frac{P}{Q}=x^2+ax+\frac{1}{2\frac{x+a}{p}}=\frac{(x+a)^2x+\frac{1}{2}p}{x+a},\]
\[P=(x+a)^2x+\frac{1}{2}p,\quad Q=x+a,\]
and finally
\[\int\frac{(x+\frac{1}{3}a)dx}{\sqrt{(x^2+ax)^2+px}}=\frac{1}{3}\log\left[(x+a)^2x+\frac{1}{2}p+(x+a)\sqrt{(x^2+ax)^2+px}\right].\]

\NFolio{II}{164}2. Let \(n=2\). We have \(q_2=0\), so \(p=-4ab\), \(k=\frac{1}{4}a\); we therefore have
\[\int\frac{(x+\frac{1}{4}a)dx}{\sqrt{(x^2+ax+b)^2-4abx}}=\frac{1}{4}\log(P+Q\sqrt{R}).\]

3. Let \(n=3\). We have \(q_3=0\), so \(p^2+4abp=16b^3\), from which we get
\[\begin{aligned}p&=-2b(a\pm\sqrt{a^2+4b}),\\ k&=\frac{1}{5}a+\frac{1}{5}.\frac{c_1}{p_1},\\ \frac{c_1}{p_1}&=\frac{q_1q_2}{p}=\frac{q_1^2}{p}=\frac{4b^2}{p}=\frac{1}{2}(a\mp\sqrt{a^2+4b}),\end{aligned}\]
and hence
\[k=\frac{1}{5}(\frac{3}{2}a\mp\frac{1}{2}\sqrt{a^2+4b}).\]

We therefore have
\[\int\frac{[x+\frac{1}{10}(3a-\sqrt{a^2+4b})]dx}{\sqrt{(x^2+ax+b)^2-2b(a+\sqrt{a^2+4b})x}}=\frac{1}{5}\log(P+Q\sqrt{R}).\]
We have supposed \(c=0\) in these examples, but it is clear that we get the most general integrals by putting \(x+\alpha\) in place of \(x\), with \(\alpha\) an indeterminate quantity.

\ShortRule
\Head{\emph{Problem IV.}}
\Head{\emph{Find all integrals of the form \(\int\frac{x+k}{x+l}.\frac{dx}{\sqrt{R}}\) that can be expressed by the logarithmic function \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\).}}
\ShortRule
62. This problem is really a particular case of Problem II, but since solving it is very important in the theory of elliptic functions, I want to give another solution by means of the preceding problem. Let
\[\int\frac{(y+k')dy}{\sqrt{R'}}=A'.\log\frac{P'+Q'\sqrt{R'}}{P'-Q'\sqrt{R'}}\]
\NFolio{II}{165}be the most general integral of this form that can be expressed by
\[A'.\log\frac{P'+Q'\sqrt{R'}}{P'-Q'\sqrt{R'}}.\]
Substituting \(\frac{1}{x+l}\) for \(y\), we have
\[y+k'=k'+\frac{1}{x+l}=\frac{k'x+k'l+1}{x+l}=\frac{k'\left(x+l+\frac{1}{k'}\right)}{x+l}=\frac{k'(x+k)}{x+l}\]
if we set \(k=l+\frac{1}{k'}\). Likewise, \(dy=-\frac{dx}{(x+l)^2}\). Let
\[R'=(y^2+ay+b)^2+c+py.\]
We then have
\[\begin{aligned}R'&=\left(\frac{1}{(x+l)^2}+\frac{a}{x+l}+b\right)^2+c+\frac{p}{x+l},\\ R'&=\frac{[1+a(x+l)+b(x+l)^2]^2+p(x+l)^3+c(x+l)^4}{(x+l)^4},\end{aligned}\]
so
\[\sqrt{R'}=\frac{\sqrt{[1+a(x+l)+b(x+l)^2]^2+p(x+l)^3+c(x+l)^4}}{(x+l)^2}=\frac{\sqrt{R}}{(x+l)^2}.\]
Denote by \(\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\) what \(\frac{P'+Q'\sqrt{R'}}{P'-Q'\sqrt{R'}}\) becomes when we substitute \(\frac{1}{x+l}\) for \(y\). We then have
\[-k'\int\frac{(x+k)dx}{(x+l)\sqrt{R}}=A'.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
or, setting \(-\frac{A'}{k'}=A\),
\[\int\frac{x+k}{x+l}.\frac{dx}{\sqrt{R}}=A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
This is now the most general integral we are looking for, as is easy to see.

We must now find \(l\). We have
\[R=[1+(x+l)a+(x+l)^2b]^2+p(x+l)^3+c(x+l)^4,\]
that is,
\[R=1+2a(x+l)+(a^2+2b)(x+l)^2+(2ab+p)(x+l)^3+(b^2+c)(x+l)^4,\]
or
\[R=(b^2+c)(x^4+\delta x^3+\gamma x^2+\beta x+\alpha),\]
\NFolio{II}{166}where
\[\begin{aligned}\delta&=[4(b^2+c)l+2ab+p]:(b^2+c),\\ \gamma&=[6(b^2+c)l^2+3(2ab+p)l+a^2+2b]:(b^2+c),\\ \beta&=[4(b^2+c)l^3+3(2ab+p)l^2+2(a^2+2b)l+2a]:(b^2+c),\\ \alpha&=[(b^2+c)l^4+(2ab+p)l^3+(a^2+2b)l^2+2al+1]:(b^2+c).\end{aligned}\]
From these equations we get
\[\begin{aligned}2ab+p&=(b^2+c)(\delta-4l),\\ a^2+2b&=(b^2+c)(\gamma-3\delta l+6l^2),\\ 2a&=(b^2+c)(\beta-2\gamma l+3\delta l^2-4l^3),\\ 1&=(b^2+c)(\alpha-\beta l+\gamma l^2-\delta l^3+l^4),\end{aligned}\]
so, setting
\[\begin{aligned}\alpha'&=\alpha-\beta l+\gamma l^2-\delta l^3+l^4,\\ \beta'&=\beta-2\gamma l+3\delta l^2-4l^3,\\ \gamma'&=\gamma-3\delta l+6l^2,\\ \delta'&=\delta-4l,\end{aligned}\]
we get
\[\begin{aligned}a&=\frac{1}{2}.\frac{\beta'}{\alpha'},\\ b&=-\frac{1}{8}.\frac{\beta'^2}{\alpha'^2}+\frac{1}{2}.\frac{\gamma'}{\alpha'},\\ c&=\frac{1}{\alpha'}-\frac{1}{4}\left(\frac{\gamma'}{\alpha'}-\frac{1}{4}\frac{\beta'^2}{\alpha'^2}\right)^2,\\ p&=\frac{\delta'}{\alpha'}-\frac{1}{2}.\frac{\beta'}{\alpha'}\left(\frac{\gamma'}{\alpha'}-\frac{1}{4}\frac{\beta'^2}{\alpha'^2}\right).\end{aligned}\]
If we now substitute these values of \(a\), \(b\), \(c\), and \(p\) into the equation that expresses the relation among these quantities, we get an equation between \(l\), \(\alpha\), \(\beta\), \(\gamma\), and \(\delta\), from which we find the value of \(l\). So we finally have
\[\int\frac{(x+k)dx}{(x+l)\sqrt{x^4+\delta x^3+\gamma x^2+\beta x+\alpha}}=A\sqrt{b^2+c}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
From this equation we then get
\[\int\frac{dx}{\sqrt{R}}+(k-l)\int\frac{dx}{(x+l)\sqrt{R}}=A\sqrt{b^2+c}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
which gives
\[\int\frac{dx}{(x+l)\sqrt{R}}=\frac{1}{l-k}\int\frac{dx}{\sqrt{R}}-\frac{A\sqrt{b^2+c}}{l-k}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
\NFolio{II}{167}and in this way we get all integrals of the form
\[\int\frac{dx}{(x+l)\sqrt{R}}\]
that can be expressed by the integral \(\int\frac{dx}{\sqrt{R}}\) and the logarithmic function \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\).

Putting \(-l\) in place of \(l\) gives
\[\int\frac{dx}{(x-l)\sqrt{R}}=-\frac{1}{l+k}.\int\frac{dx}{\sqrt{R}}+\frac{A\sqrt{b^2+c}}{l+k}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}},\]
or (no. 44),
\[\int\frac{dx}{(x-l)\sqrt{R}}=-\frac{1}{l+k}.\int\frac{dx}{\sqrt{R}}-\frac{1}{(2n+4)\sqrt{\alpha+\beta l+\gamma l^2+\delta l^3+l^4}}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
If we suppose \(k+l=\frac{1}{k'}=\infty\), or \(k'=0\), we have
\[\int\frac{dx}{(x-l)\sqrt{R}}=-\frac{1}{(2n+4)\sqrt{\alpha+\beta l+\gamma l^2+\delta l^3+l^4}}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]

Let us take an example. We have (no. 51)
\[\int\frac{xdx}{\sqrt{x^4+2x^3-3x^2-\alpha'(x-1)}}=\frac{1}{6}.\log\frac{P'+Q'\sqrt{R'}}{P'-Q'\sqrt{R'}}.\]
Let \(x=\frac{1}{y-l}\). We then have
\[xdx=-\frac{dy}{(y-l)^3},\]
\[R=\frac{1+2(y-l)-3(y-l)^2-\alpha'(y-l)^3+\alpha'(y-l)^4}{(y-l)^4},\]
so
\[R=\frac{(y^4+\delta y^3+\gamma y^2+\beta y+\alpha)}{(y-l)^4}.\alpha',\]
from which we get
\[\begin{aligned}\delta&=-1-4l,\\ \gamma&=(-3+3\alpha'l+6\alpha'l^2):\alpha',\\ \beta&=(2+6l-3\alpha'l^2-4\alpha'l^3):\alpha',\\ \alpha&=(1-2l-3l^2+\alpha'l^3+\alpha'l^4):\alpha',\end{aligned}\]
and hence \NFolio{II}{168}\[l=-\frac{1+\delta}{4},\quad\alpha'=\frac{3}{6l^2+3l-\gamma},\quad\text{etc.}\]
Setting \(l=0\) gives
\[\int\frac{dx}{x\sqrt{1+2x-3x^2-\alpha'(x^3-x^4)}}=-\frac{1}{6}.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}.\]
Now
\[P'=x^3+3x^2-2-\frac{\alpha'}{2},\quad Q'=x+2,\]
so
\[P=1+3x-\left(2+\frac{\alpha'}{2}\right)x^3,\quad Q=1+2x.\]

In the third problem I gave a method for finding all integrals of the form \(\int\frac{(x+k)dx}{\sqrt{R}}\) that can be expressed by the logarithmic function \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\). In what follows on the theory of elliptic transcendental functions, I will show how to find infinitely many other integrals of the same form that can be integrated by other logarithmic functions, all made up of terms of the form \(A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}\), as we saw at the beginning of this chapter.

\ShortRule
\Head{\SecMark{II-13-s217}{CHAPTER III. On a remarkable relation among several integrals of the form /√R, /√R, ²dx/√R, /(x-a)√R.}CHAPTER III.}
\Head{\emph{On a remarkable relation among several integrals of the form \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\), \(\int\frac{dx}{(x-a)\sqrt{R}}\).}}
\ShortRule
63. We saw in the preceding chapter that it is in general impossible to express the integral \(\int\frac{dx}{(x-a)\sqrt{R}}\) by the integrals \(\int\frac{dx}{\sqrt{R}}\), \(\int\frac{xdx}{\sqrt{R}}\), \(\int\frac{x^2dx}{\sqrt{R}}\). Nevertheless, if we take this integral between suitable limits, \NFolio{II}{169}it is always possible to express the integral \(\int\frac{dx}{(x-a)\sqrt{R}}\) by the three integrals above. These limits, as we shall see, are the values of \(x\) that make \(R=0\). Let
\[p=\int\frac{dx}{(x-a)\sqrt{R}}.\]
Differentiating \(p\) with respect to \(a\) gives
\[\frac{dp}{da}=\int\frac{dx}{(x-a)^2\sqrt{R}}.\]
Now we saw in the first chapter that \(\int\frac{dx}{(x-a)^2\sqrt{R}}\) can always be reduced to the integral \(\int\frac{dx}{(x-a)\sqrt{R}}\). Indeed, we have (no. 14)
\[\begin{aligned}\int\frac{dx}{(x-a)^2\sqrt{R}}=\frac{1}{fa}.\int\frac{dx}{\sqrt{R}}(A+Bx+Cx^2)&-\frac{1}{2}\frac{f'a}{fa}\int\frac{dx}{(x-a)\sqrt{R}}\\ &-\frac{\sqrt{R}}{(x-a)fa}+\text{const.},\end{aligned}\]
where
\[A=-\varepsilon a^2-\frac{1}{2}\delta a,\quad B=\frac{1}{2}\delta,\quad C=\varepsilon,\quad R=fx.\]

So if we substitute for \(\int\frac{dx}{(x-a)\sqrt{R}}\) and \(\int\frac{dx}{(x-a)^2\sqrt{R}}\) their values \(p\) and \(\frac{dp}{da}\), and take the integrals so that they vanish when \(x=r\), with \(r\) a value of \(x\) that makes \(R=fx=0\), we get
\[\frac{dp}{da}+\frac{1}{2}\frac{f'a}{fa}p=\frac{\sqrt{fx}}{(a-x)fa}+\frac{1}{fa}\int\frac{dx}{\sqrt{fx}}(A+Bx+Cx^2).\]
This equation becomes integrable when we multiply it by \(\sqrt{fa}.da\), for we then have
\[\sqrt{fa}.dp+p.d\sqrt{fa}=\sqrt{fx}\frac{da}{(a-x)\sqrt{fa}}+\frac{da}{\sqrt{fa}}.\int\frac{dx}{\sqrt{fx}}(A+Bx+Cx^2).\]
Integrating gives
\[p\sqrt{fa}-\sqrt{fx}\int\frac{da}{(a-x)\sqrt{fa}}=\int\frac{da}{\sqrt{fa}}\int\frac{dx}{\sqrt{fx}}(A+Bx+Cx^2)+\text{const.}.\]
If we take the integral starting at \(a=r\), we have \(\text{const.}=0\), on noting that
\[A+Bx+Cx^2=\frac{1}{2}\delta x+\varepsilon x^2-(\frac{1}{2}\delta a+\varepsilon a^2).\]

\NFolio{II}{170}Now we have
\[\begin{aligned}&\int\frac{da}{\sqrt{fa}}\int\frac{dx}{\sqrt{fx}}(\frac{1}{2}\delta x+\varepsilon x^2-\frac{1}{2}\delta a-\varepsilon a^2)\\ &=\int\frac{da}{\sqrt{fa}}.\int\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int\frac{dx}{\sqrt{fx}}.\int\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}.\end{aligned}\]
So if we substitute this value and put back the value of \(p\), we get the following equation:
\[\left\{\begin{aligned}&\sqrt{fa}\int\frac{dx}{(x-a)\sqrt{fx}}-\sqrt{fx}\int\frac{da}{(a-x)\sqrt{fa}}\\ &=\int\frac{da}{\sqrt{fa}}.\int\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int\frac{dx}{\sqrt{fx}}.\int\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}.\end{aligned}\right.\tag{\(\alpha\)}\]
This equation gives the difference between the two integrals \(\sqrt{fa}.\int\frac{dx}{(x-a)\sqrt{fx}}\) and \(\sqrt{fx}.\int\frac{da}{(a-x)\sqrt{fa}}\) expressed by integrals of the form \(\int\frac{dy}{\sqrt{fy}}\) and \(\int\frac{(\frac{1}{2}\delta y+\varepsilon y^2)dy}{\sqrt{fy}}\), which is very remarkable.

Now suppose we take the integral \(\int\frac{dx}{(x-a)\sqrt{fx}}\) from \(x=r\) to \(x=r'\), where \(r'\) is another value that makes \(fx=0\). In this case we have
\[\sqrt{fa}\int_r^{r'}\frac{dx}{(x-a)\sqrt{fx}}=\int_r\frac{da}{\sqrt{fa}}.\int_r^{r'}\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int_r^{r'}\frac{dx}{\sqrt{fx}}.\int_r\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}.\tag{\(\beta\)}\]
This equation shows that we can express the definite integral \(\int_r^{r'}\frac{dx}{(x-a)\sqrt{fx}}\) by integrals of the form \(\int\frac{dy}{\sqrt{fy}}\) and \(\int\frac{(\frac{1}{2}\delta y+\varepsilon y^2)dy}{\sqrt{fy}}\), which is very important in the theory of elliptic transcendental functions.

Let \(r''\) be a third value that makes \(fx=0\), and suppose \(a=r''\). We have \(fa=0\) and
\[\int_r^{r''}\frac{da}{\sqrt{fa}}.\int_r^{r'}\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}=\int_r^{r'}\frac{dx}{\sqrt{fx}}.\int_r^{r''}\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}},\tag{\(\gamma\)}\]
an equation that expresses a relation among four definite integrals.

Suppose, in equation (\(\alpha\)), that \(x\) has a value such that the integral \(\int\frac{da}{(a-x)\sqrt{fa}}\) can be expressed by integrals of the form \(\int\frac{da}{\sqrt{fa}}\) and \(\int\frac{ada}{\sqrt{fa}}\), and let \NFolio{II}{171}\[\int\frac{da}{(a-x)\sqrt{fa}}=\int\frac{(A+Ba)da}{\sqrt{fa}}+w,\]
with \(w\) a logarithmic function.

Substituting this value gives
\[\begin{aligned}\sqrt{fa}\int_r^\omega\frac{dx}{(x-a)\sqrt{fx}}&=\sqrt{f\omega}\int_r\frac{(A+Ba).da}{\sqrt{fa}}+\sqrt{f\omega}.w\\ &+\int_r\frac{da}{\sqrt{fa}}.\int_r^\omega\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int_r^\omega\frac{dx}{\sqrt{fx}}.\int_r\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}.\end{aligned}\]
The integrals are taken from \(x=r\) to \(x=\omega\), with \(\omega\) a value such that
\[\int\frac{da}{(a-\omega)\sqrt{fa}}=\int\frac{(A+Ba)da}{\sqrt{fa}}+w.\]
Suppose, further, that we assign to \(a\) a value \(a=\omega'\) that gives
\[\int\frac{dx}{(x-\omega')\sqrt{fx}}=\int\frac{(A'+B'x)dx}{\sqrt{fx}}+w',\]
with \(w'\) a logarithmic function. We then have
\[\begin{aligned}w'\sqrt{f\omega'}-w\sqrt{f\omega}&=\sqrt{f\omega}\int_r^{\omega'}\frac{(A+Ba)da}{\sqrt{fa}}-\sqrt{f\omega'}\int_r^\omega\frac{(A'+B'x)dx}{\sqrt{fx}}\\ &+\int_r^{\omega'}\frac{da}{\sqrt{fa}}.\int_r^\omega\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int_r^\omega\frac{dx}{\sqrt{fx}}.\int_r^{\omega'}\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}.\end{aligned}\]

64. We can find a still more general relation among several definite integrals as follows.

Let \(s\) be any logarithmic function of the form
\[A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}+A'.\log\frac{P'+Q'\sqrt{R}}{P'-Q'\sqrt{R}}+\cdots.\]
Taking the differential of this expression gives, in accordance with what we saw earlier, a result of the form
\[ds=\frac{dx}{\sqrt{R}}\left(B+Cx+\frac{L}{x-a}+\frac{L'}{x-a'}+\frac{L''}{x-a''}+\cdots\right),\]
so integrating gives
\[s=\int\frac{B+Cx}{\sqrt{R}}dx+L\int\frac{dx}{(x-a)\sqrt{R}}+L'\int\frac{dx}{(x-a')\sqrt{R}}+\cdots.\]
\NFolio{II}{172}Then taking the integral from \(x=r\) to \(x=r'\) gives
\[\begin{aligned}s'-s&=\int_r^{r'}\frac{(B+Cx)dx}{\sqrt{fx}}\\ &+\frac{L}{\sqrt{fa}}\left(\int_r\frac{da}{\sqrt{fa}}.\int_r^{r'}\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int_r^{r'}\frac{dx}{\sqrt{fx}}.\int_r\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}\right)\\ &+\frac{L'}{\sqrt{fa'}}\left(\int_r\frac{da'}{\sqrt{fa'}}.\int_r^{r'}\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}-\int_r^{r'}\frac{dx}{\sqrt{fx}}.\int_r\frac{(\frac{1}{2}\delta a'+\varepsilon a'^2)da'}{\sqrt{fa'}}\right)\\ &+\Dots,\end{aligned}\]
or
\[\begin{aligned}s'-s&=\int_r^{r'}\frac{(B+Cx)dx}{\sqrt{fx}}\\ &-\int_r^{r'}\frac{dx}{\sqrt{fx}}\left(\frac{L}{\sqrt{fa}}\int_r\frac{(\frac{1}{2}\delta a+\varepsilon a^2)da}{\sqrt{fa}}+\frac{L'}{\sqrt{fa'}}\int_r\frac{(\frac{1}{2}\delta a'+\varepsilon a'^2)da'}{\sqrt{fa'}}+\cdots\right)\\ &+\int_r^{r'}\frac{(\frac{1}{2}\delta x+\varepsilon x^2)dx}{\sqrt{fx}}\left(\frac{L}{\sqrt{fa}}\int_r\frac{da}{\sqrt{fa}}+\frac{L'}{\sqrt{fa'}}\int_r\frac{da'}{\sqrt{fa'}}+\cdots\right).\end{aligned}\]
All the integrals in this formula are, as we see, of the form
\[\int\frac{dy}{\sqrt{fy}},\quad\int\frac{ydy}{\sqrt{fy}}\quad\text{and}\quad\int\frac{y^2dy}{\sqrt{fy}},\]
and so the equation expresses a very general relation among a system of integrals of this form.

\ShortRule
\Head{\emph{Reduction of the integral \(\int\frac{Pdx}{\sqrt{R}}\) to the form \(\int\frac{f(\sin^2\varphi).d\varphi}{\sqrt{1-c^2\sin^2\varphi}}\).}}
\Center{See Legendre, Exercices de calc. int.}
\ShortRule
\NFolio{II}{173}\Head{\emph{Reduction of the integral \(\int\frac{f(\sin^2\varphi).d\varphi}{\sqrt{1-c^2\sin^2\varphi}}\) to the integrals \(\int\frac{d\varphi}{\sqrt{1-c^2\sin^2\varphi}}\), \(\int d\varphi\sqrt{1-c^2\sin^2\varphi}\) and \(\int\frac{d\varphi}{(1+n\sin^2\varphi)\sqrt{1-c^2\sin^2\varphi}}\).}}
\Center{See Legendre, Exercices de calc. int.}
\ShortRule
\Head{\emph{Comparison of elliptic transcendental functions.}}
\Center{See Legendre, Exercices de calc. int.}
\ShortRule
\Head{\emph{Evaluation of elliptic transcendental functions by approximation.}}
\Center{See Legendre, Exercices de calc. int.}
\ShortRule
\Head{\emph{Reduction of elliptic transcendental functions of the third kind with respect to the parameter.}}
Let us consider the expression
\[\operatorname{arc\,tang}\frac{P\sqrt{R}}{Q}=s.\]
Differentiating it gives
\[ds=\frac{d\left(\frac{P\sqrt{R}}{Q}\right)}{1+\frac{P^2R}{Q^2}}=\frac{\frac{1}{2}\frac{P}{Q}.\frac{dR}{\sqrt{R}}+\frac{R(QdP-PdQ)}{Q^2\sqrt{R}}}{1+\frac{P^2R}{Q^2}},\]
or
\[ds=\frac{\frac{1}{2}PQ\frac{dR}{dx}+R\left(Q\frac{dP}{dx}-P\frac{dQ}{dx}\right)}{Q^2+P^2R}.\frac{dx}{\sqrt{R}}=\frac{M}{N}.\frac{dx}{\sqrt{R}}.\]
Let
\[\begin{gathered}N=Q^2+P^2R=k(1+nx^2)(1+n_1x^2)^2,\\ P=1,\quad\text{and}\quad Q=x(a+bx^2).\end{gathered}\]
\NFolio{II}{174}Substitution gives
\[x^2(a+bx^2)^2+(1-x^2)(1-c^2x^2)=k(1+nx^2)(1+n_1x^2)^2.\]
Setting \(x=1\) and \(x=\frac{1}{c}\) gives
\[\begin{gathered}(a+b)^2=k(1+n)(1+n_1)^2,\\ \frac{1}{c^2}\left(a+\frac{b}{c^2}\right)^2=k\left(1+\frac{n}{c^2}\right)\left(1+\frac{n_1}{c^2}\right)^2,\end{gathered}\]
from which we get
\[\begin{gathered}a+b=(1+n_1)\sqrt{1+n}.\sqrt{k}\\ \frac{1}{c}\left(a+\frac{b}{c^2}\right)=\left(1+\frac{n_1}{c^2}\right)\sqrt{1+\frac{n}{c^2}}.\sqrt{k},\end{gathered}\]
and hence
\[\begin{aligned}b\left(1-\frac{1}{c^2}\right)&=\left[(1+n_1)\sqrt{1+n}-c\left(1+\frac{n_1}{c^2}\right)\sqrt{1+\frac{n}{c^2}}\right]\sqrt{k},\\ a\left(1-\frac{1}{c^2}\right)&=\left[c\left(1+\frac{n_1}{c^2}\right)\sqrt{1+\frac{n}{c^2}}-\frac{1}{c^2}(1+n_1)\sqrt{1+n}\right]\sqrt{k}.\end{aligned}\]
Likewise,
\[\begin{aligned}b^2&=knn_1^2,\\ b&=n_1\sqrt{n}\sqrt{k}.\end{aligned}\]
Substituting this value gives
\[-n_1\sqrt{n}\left(\frac{1-c^2}{c^2}\right)=(1+n_1)\sqrt{1+n}-\frac{1}{c^2}(c^2+n_1)\sqrt{c^2+n},\]
or
\[n_1\left(-(1-c^2)\sqrt{n}-c^2\sqrt{1+n}+\sqrt{c^2+n}\right)=c^2\left(\sqrt{1+n}-\sqrt{c^2+n}\right),\]
so
\[n_1=\frac{c^2(\sqrt{1+n}-\sqrt{c^2+n})}{-(1-c^2)\sqrt{n}-c^2\sqrt{1+n}+\sqrt{c^2+n}}.\]
Multiplying the numerator and denominator by \(\sqrt{1+n}+\sqrt{c^2+n}\) and simplifying gives
\[n_1=\frac{c^2}{n-\sqrt{n}.\sqrt{n+1}+\sqrt{(1+n)(c^2+n)}-\sqrt{n(c^2+n)}},\]
that is,
\[n_1=\frac{c^2}{(\sqrt{n}-\sqrt{1+n})(\sqrt{n}-\sqrt{c^2+n})}.\]
Multiplying the numerator and denominator by \((\sqrt{n}+\sqrt{1+n})(\sqrt{n}+\sqrt{c^2+n})\), \NFolio{II}{175}we get
\[n_1=(\sqrt{1+n}+\sqrt{n})(\sqrt{c^2+n}+\sqrt{n}),\]
or finally
\[n_1=n\left(\sqrt{1+\frac{1}{n}}+1\right)\left(\sqrt{1+\frac{c^2}{n}}+1\right).\]
We have
\[k=1,\quad b=n_1\sqrt{n},\quad a=(1+n_1)\sqrt{1+n}-n_1\sqrt{n}.\]
In the same way we find
\[a=\frac{1}{c^2}\left((c^2+n_1)\sqrt{c^2+n}-n_1\sqrt{n}\right).\]
Let us now find the value of \(M\).

We have
\[Q^2+R=(1+nx^2)(1+n_1x^2)^2,\]
so differentiating gives
\[2QdQ+dR=2(1+n_1x^2)[(1+nx^2)2n_1x+(1+n_1x^2)nx]dx,\]
and hence
\[2Q\frac{dQ}{dx}+\frac{dR}{dx}=2(1+n_1x^2)(2n_1+n+3nn_1x^2)x.\]
Multiplying by \(Q\) and substituting for \(Q^2\) its value \((1+nx^2)(1+n_1x^2)^2-R\) gives
\[2(1+nx^2)(1+n_1x^2)^2\frac{dQ}{dx}-2R\frac{dQ}{dx}+Q\frac{dR}{dx}=2Q(1+n_1x^2)(2n_1+n+3nn_1x^2)x.\]
Now we have
\[M=\frac{1}{2}Q\frac{dR}{dx}-R\frac{dQ}{dx},\]
so
\[M=(1+n_1x^2)\left((2n_1+n+3nn_1x^2)xQ-(1+nx^2)(1+n_1x^2)\frac{dQ}{dx}\right).\]
But \(Q=ax+bx^3\), so \(\frac{dQ}{dx}=a+3bx^2\). From this we get
\[M=(1+n_1x^2)[(2nn_1a-(n_1+2n)b)x^4+(n_1a-3b)x^2-a].\]
Thus
\[\begin{aligned}\frac{M}{N}&=\frac{[2nn_1a-(n_1+2n)b]x^4+(n_1a-3b)x^2-a}{(1+nx^2)(1+n_1x^2)},\\ &=A+\frac{L}{1+nx^2}+\frac{L'}{1+n_1x^2},\end{aligned}\]
\NFolio{II}{176}where
\[\begin{aligned}A&=2a-\left(\frac{1}{n}+\frac{2}{n_1}\right)b,\\ L&=\frac{b}{n}-a=\frac{n_1}{\sqrt{n}}-a,\\ L'&=\frac{2b}{n_1}-2a=2\sqrt{n}-2a.\end{aligned}\]

Consequently,
\[\operatorname{arc\,tg.}\frac{\sqrt{R}}{Q}=\left[2a-\left(\frac{1}{n}+\frac{2}{n_1}\right)b\right]F+\left(\frac{n_1}{\sqrt{n}}-a\right)\Pi(n)+(2\sqrt{n}-2a)\Pi(n_1),\]
so
\[\Pi(n)=\frac{\sqrt{n}}{n_1-a\sqrt{n}}\operatorname{arc\,tg.}\frac{\sqrt{R}}{Q}-\frac{2a-\left(\frac{1}{n}+\frac{2}{n_1}\right)b}{\frac{n_1}{\sqrt{n}}-a}F+\frac{(2a-2\sqrt{n})\sqrt{n}}{n_1-a\sqrt{n}}\Pi(n_1).\]
We find
\[\frac{2a-\left(\frac{2}{n_1}+\frac{1}{n}\right)b}{\frac{n_1}{\sqrt{n}}-a}=\frac{2a\sqrt{n}-(2n+n_1)}{n_1-a\sqrt{n}}=-\frac{(\sqrt{c^2+n}-\sqrt{n})(\sqrt{1+n}-\sqrt{n})}{\sqrt{1+n}.\sqrt{c^2+n}}.\]
So we have
\[\Pi(n)=\frac{\sqrt{n}}{n_1-a\sqrt{n}}\operatorname{arc\,tg.}\frac{\sqrt{R}}{ax+bx^3}-\frac{2a\sqrt{n}-(2n+n_1)}{n_1-a\sqrt{n}}F+\frac{(2a-2\sqrt{n})\sqrt{n}}{n_1-a\sqrt{n}}\Pi(n_1)+C,\]
where
\[\begin{aligned}n_1&=\pm(\sqrt{n+1}\pm\sqrt{n})(\sqrt{n+c^2}\pm\sqrt{n})=f(n),\\ b&=\pm n_1\sqrt{n}=\pm f(n)\sqrt{n},\\ a&=(n_1+1)\sqrt{n+1}\mp n_1\sqrt{n}=\chi(n).\end{aligned}\]
Or, for brevity, if we set
\[\begin{aligned}\frac{\mp\sqrt{n}}{n_1\mp a\sqrt{n}}&=\alpha=\varphi(n),\\ -\frac{\pm2a\sqrt{n}-2n-n_1}{n_1\mp a\sqrt{n}}&=\beta=\theta(n),\\ \frac{\pm(2a\mp2\sqrt{n})\sqrt{n}}{n_1\mp a\sqrt{n}}&=\gamma=\psi(n)\quad\text{and}\quad C=\frac{\alpha\pi}{2},\end{aligned}\]
we get
\[\Pi(n)=\beta F+\gamma\Pi(n_1)+\alpha.\operatorname{arc\,tang}\frac{ax+bx^3}{\sqrt{R}}.\]
\NFolio{II}{177}Now let
\[\begin{array}{lll}n_2=f(n_1),&b_1=\pm\sqrt{n_1}.f(n_1),&a_1=\chi(n_1),\\ \alpha_1=\varphi(n_1),&\beta_1=\theta(n_1),&\gamma_1=\psi(n_1).\end{array}\]
In the same way we have
\[\Pi(n_1)=\beta_1F+\gamma_1\Pi(n_2)+\alpha_1\operatorname{arc\,tang}\frac{a_1x+b_1x^3}{\sqrt{R}}.\]
Deriving the quantities \(n_3\), \(\alpha_2\), \(\beta_2\), \(\gamma_2\), \(a_2\), \(b_2\) in the same way gives
\[\Pi(n_2)=\beta_2F+\gamma_2\Pi(n_3)+\alpha_2\operatorname{arc\,tang}\frac{a_2x+b_2x^3}{\sqrt{R}},\]
and so on.

By successive substitutions we therefore get
\[\begin{aligned}\Pi(n)&=(\beta+\beta_1\gamma+\beta_2\gamma\gamma_1+\beta_3\gamma\gamma_1\gamma_2+\cdots+\beta_{m-1}\gamma\gamma_1\gamma_2\ldots\gamma_{m-2})F\\ &+\gamma\gamma_1\gamma_2\gamma_3\ldots\gamma_{m-1}.\Pi(n_m)+\alpha.\operatorname{arc\,tang}\frac{(a+bx^2)x}{\sqrt{R}}\\ &+\alpha_1\gamma.\operatorname{arc\,tang}\frac{(a_1+b_1x^2)x}{\sqrt{R}}\\ &+\alpha_2\gamma\gamma_1.\operatorname{arc\,tang}\frac{(a_2+b_2x^2)x}{\sqrt{R}}\\ &\Dots\\ &+\alpha_{m-1}\gamma\gamma_1\gamma_2\gamma_3\ldots\gamma_{m-2}.\operatorname{arc\,tang}\frac{(a_{m-1}+b_{m-1}x^2)x}{\sqrt{R}}.\end{aligned}\]
Let us now consider the law that the quantities \(n\), \(n_1\), \(n_2\), and so on follow. \(n_1\) has the following four values:
\[\begin{array}{lrl}1)&n_1=&(\sqrt{n+1}+\sqrt{n})(\sqrt{n+c^2}+\sqrt{n}),\\ 2)&n_1=&(\sqrt{n+1}-\sqrt{n})(\sqrt{n+c^2}-\sqrt{n}),\\ 3)&n_1=&-(\sqrt{n+1}+\sqrt{n})(\sqrt{n+c^2}-\sqrt{n}),\\ 4)&n_1=&-(\sqrt{n+1}-\sqrt{n})(\sqrt{n+c^2}+\sqrt{n}).\end{array}\]

First let
\[n_1=(\sqrt{n+1}+\sqrt{n})(\sqrt{n+c^2}+\sqrt{n}).\]
It is easy to see that \(n_1>4n\), for since \(\sqrt{n+1}>\sqrt{n}\) and \(\sqrt{n+c^2}>\sqrt{n}\), we have
\[n_1>(\sqrt{n}+\sqrt{n})(\sqrt{n}+\sqrt{n}),\]
\NFolio{II}{178}that is,
\[n_1>4n.\]
Likewise,
\[\begin{gathered}n_2>4n_1>4^2n,\\ n_3>4n_2>4^3n,\\ \Dots\\ n_m>4n_{m-1}>4^mn.\end{gathered}\]
So we can make \(n_m\) as large as we like. It follows that we can express the function \(\Pi(n)\) by the function \(\Pi(n_m)\) with \(n_m\) greater than any given number.

Let us now consider the quantities \(a\), \(b\), \(\alpha\), \(\beta\), and so on. We have \(b=n_1\sqrt{n}\), so \(b\) is positive and very large if \(n\) is large. The value of \(a\) is
\[a=(n_1+1)\sqrt{n+1}-n_1\sqrt{n},\]
from which we readily see that \(a\) increases as \(n\) increases, and hence that the quantities \(a\), \(a_1\), \(a_2\), and so on go on increasing.

Likewise,
\[\alpha_{m-1}=\frac{-\sqrt{n_{m-1}}}{n_m-a_{m-1}\sqrt{n_{m-1}}}.\]
Substituting the values of \(n_m\) and \(a_{m-1}\) in terms of \(n_{m-1}\), we see that \(\alpha_{m-1}\) is a very small quantity of the order of \(\frac{1}{\sqrt{n_{m-1}}}\).

We have
\[\beta_{m-1}=\frac{(\sqrt{c^2+n_{m-1}}-\sqrt{n_{m-1}})(\sqrt{1+n_{m-1}}-\sqrt{n_{m-1}})}{\sqrt{c^2+n_{m-1}}\sqrt{1+n_{m-1}}},\]
from which it is easy to see that \(\beta\) always lies between the limits \(1\) and \(0\), and that the sequence of values of \(\beta\) keeps tending toward the latter limit when \(n\) is positive.

Finally we have
\[\gamma=\frac{(2a-2\sqrt{n})\sqrt{n}}{n_1-a\sqrt{n}}=2\sqrt{n}\frac{\sqrt{1+n}+\sqrt{c^2+n}}{\sqrt{1+n}.\sqrt{c^2+n}}.\]
We conclude that the sequence of values of \(\gamma\) keeps increasing toward the limit 4.

Let us now consider the second formula:
\[n_1=(\sqrt{n+1}-\sqrt{n})(\sqrt{n+c^2}-\sqrt{n}).\]
\NFolio{II}{179}First suppose that \(n\) is very large. We then have
\[\sqrt{n+1}=\sqrt{n}+\frac{1}{2\sqrt{n}},\quad\sqrt{n+c^2}=\sqrt{n}+\frac{c^2}{2\sqrt{n}},\]
so
\[n_1=\frac{c^2}{4n}.\]

So as \(n\) grows larger, \(n_1\) grows smaller, if \(n\) is greater than unity. The same holds if \(n\) is less than unity, as we can readily see by differentiating the value of \(n_1\), for we find
\[dn_1=-n_1\left(\frac{1}{\sqrt{n}\sqrt{n+1}}+\frac{1}{\sqrt{n}\sqrt{n+c^2}}\right)\frac{dn}{2}.\]
So, since the differential is negative, it is clear that \(n_1\) increases if \(n\) decreases, and conversely.

Let us now see whether the sequence of quantities \(n\), \(n_1\), \(n_2\), \(\ldots\) has a limit. If it has one, this limit is the value that \(n\) takes when we set \(n_1=n\). Let \(k\) be this value. We then have
\[k=(\sqrt{k+1}-\sqrt{k})(\sqrt{k+c^2}-\sqrt{k}).\]
Set \(n=k+\alpha\). We get
\[n_1=k\left[1-\frac{1}{2}\left(\frac{1}{\sqrt{k^2+k}}+\frac{1}{\sqrt{k^2+c^2k}}\right)\alpha\right]+\cdots,\]
so
\[n_1=k-\frac{1}{2}\left(\frac{\sqrt{k}}{\sqrt{k+1}}+\frac{\sqrt{k}}{\sqrt{k+c^2}}\right)\alpha+\cdots.\]
Now \(\frac{1}{2}\left(\frac{\sqrt{k}}{\sqrt{k+1}}+\frac{\sqrt{k}}{\sqrt{k+c^2}}\right)<1\), so
\[k-n_1<\alpha.\]
Thus \(n_1\) differs less from \(k\) than \(n\) does; so \(k\) is the limit of the quantities \(n\), \(n_1\), \(n_2\), and so on.

We can therefore reduce \(\Pi(n)\) to the function \(\Pi(n_m)\), where \(n_m\) differs from \(k\) by as little as we like. The function \(\Pi(k)\) can be expressed by the function \(F\) and logarithms, for we have
\[(1-\gamma)\Pi(k)=\beta F+\alpha.\operatorname{arc\,tang}\frac{(a+bx^2)x}{\sqrt{R}},\]
\[b=-n_1\sqrt{n}=-k^{\frac{3}{2}},\quad a=(k+1)^{\frac{3}{2}}+k^{\frac{3}{2}},\]
\NFolio{II}{180}\[\begin{array}{ll}\beta=\frac{2a+3\sqrt{k}}{a+\sqrt{k}},&\gamma=-2,\\ 1-\gamma=3,&\alpha=\frac{1}{a+\sqrt{k}},\end{array}\]
so
\[\Pi(k)=\frac{2a+3\sqrt{k}}{3(a+\sqrt{k})}F+\frac{1}{3(a+\sqrt{k})}.\operatorname{arc\,tang}\frac{ax-k^{\frac{3}{2}}x^3}{\sqrt{R}}.\]
\(k\) is determined by the equation
\[k=(\sqrt{k+1}-\sqrt{k})(\sqrt{k+c^2}-\sqrt{k}).\]

Let us now consider the third formula:
\[n_1=-(\sqrt{n+1}+\sqrt{n})(\sqrt{n+c^2}-\sqrt{n}).\]
\(n_1\) is therefore always negative. Differentiating gives
\[dn_1=-\frac{1}{2}n_1\left(\frac{1}{\sqrt{n^2+c^2n}}-\frac{1}{\sqrt{n^2+n}}\right)dn;\]
thus the increment of \(n_1\) is positive.

First let \(n\) be very large. We then have
\[n_1=-2\sqrt{n}\left(\frac{1}{2}\frac{c^2}{\sqrt{n}}\right)=-c^2.\]
So when \(n\) is very large, \(n_1\) differs very little from \(-c^2\), which is also the smallest value \(n_1\) can take. The largest is \(-c\), which we get by setting \(n=0\). All the values of \(n_1\) therefore lie between \(-c^2\) and \(-c\).

We can therefore always suppose \(n\) negative and between these two very close limits.

The last formula is
\[n_1=-(\sqrt{n+1}-\sqrt{n})(\sqrt{n+c^2}+\sqrt{n}).\]
If \(n\) is very large, we have
\[n_1=-\frac{1}{2}.\frac{1}{\sqrt{n}}.2\sqrt{n}=-1.\]
So when \(n\) is very large, \(n_1\) differs very little from \(-1\). This is the largest value \(n_1\) can have. We get its smallest value by setting \(n=0\), and we then have \(n_1=-c\). So \(n_1\) lies between \(-1\) and \(-c\).

\NFolio{II}{181}In what precedes we supposed \(n\) positive. Let us now consider the case where \(n\) is negative. Let \(n=-\alpha\), with \(\alpha\) positive, and first let
\[n_1=-\alpha_1=(\sqrt{-\alpha}+\sqrt{-\alpha+1})(\sqrt{-\alpha}+\sqrt{-\alpha+c^2}),\]
so
\[\alpha_1=\alpha\left(1+\sqrt{1-\frac{1}{\alpha}}\right)\left(1+\sqrt{1-\frac{c^2}{\alpha}}\right).\]
From this we see that \(\alpha_1>\alpha\), and if \(\alpha\) is extremely large, we have
\[\alpha_1=4\alpha.\]

When
\[\alpha_1=\alpha\left(1-\sqrt{1-\frac{1}{\alpha}}\right)\left(1-\sqrt{1-\frac{c^2}{\alpha}}\right),\]
we have \(\alpha_1<\alpha\), and if \(\alpha\) is very large, \(\alpha_1\) is very small.

When
\[\alpha_1=\alpha\left(1-\sqrt{1-\frac{1}{\alpha}}\right)\left(1+\sqrt{1-\frac{c^2}{\alpha}}\right),\]
we have, if \(\alpha\) is very large,
\[\alpha_1=\alpha\frac{1}{2\alpha}.2=1,\]
or, to a closer approximation,
\[\alpha_1=\alpha\left(\frac{1}{2\alpha}+\frac{1}{8\alpha^2}\right)\left(2-\frac{c^2}{2\alpha}\right)=1+\frac{1-c^2}{4}.\frac{1}{\alpha}.\]
So the smallest value of \(\alpha_1\) is equal to 1. \(\alpha_1\) takes its largest value when we set \(\alpha=1\); we then have
\[\alpha_1=1+\sqrt{1-c^2}.\]

When
\[\alpha_1=\alpha\left(1+\sqrt{1-\frac{1}{\alpha}}\right)\left(1-\sqrt{1-\frac{c^2}{\alpha}}\right),\]
all the values of \(\alpha_1\) lie between the limits
\[1-\sqrt{1-c^2}\quad\text{and}\quad c^2.\]

Let us now find the value of \(n\) in terms of \(n_1\). Taking the product of the following four expressions,
\[\begin{gathered}n_1-(\sqrt{n}+\sqrt{n+1})(\sqrt{n}+\sqrt{n+c^2}),\\ n_1-(\sqrt{n}-\sqrt{n+1})(\sqrt{n}-\sqrt{n+c^2}),\\ n_1-(\sqrt{n}-\sqrt{n+1})(\sqrt{n}+\sqrt{n+c^2}),\\ n_1-(\sqrt{n}+\sqrt{n+1})(\sqrt{n}-\sqrt{n+c^2}),\end{gathered}\]
\NFolio{II}{182}gives
\[n_1^4-4nn_1^3-[2c^2+4(1+c^2)n]n_1^2-4c^2nn_1+c^4=0,\]
from which we get
\[n=\frac{(n_1^2-c^2)^2}{4n_1(n_1+1)(n_1+c^2)}.\]

This value is very remarkable because it is rational in \(n_1\) and \(c^2\). It is also very convenient for calculation by logarithms, for we have
\[\log n=-\log4+2\log(n_1-c)+2\log(n_1+c)-\log n_1-\log(n_1+1)-\log(n_1+c^2).\]
The formula just found can also be used to find infinitely many elliptic functions of the third kind that are indefinitely reducible to the first kind. We need only set
\[n=n_m,\]
and we get an integral \(\Pi(n)\) determined by logarithms and the function \(F\).

For example, let \(n_1=n\). We then have
\[n=\frac{(n^2-c^2)^2}{4n(n+1)(n+c^2)},\]
or
\[3n^4+4(1+c^2)n^3+6c^2n^2-c^4=0,\]
from which we get four values of \(n\).

When we know a value of \(n\) such that \(\Pi(n)\) can be expressed by the elliptic function of the first kind, we can find infinitely many others with the same property. This is quite evident, for knowing \(\Pi(n)\), we also know
\[\begin{array}{llll}\Pi(n_1),&\Pi(n_2),&\Pi(n_3),&\text{etc.},\\ \Pi(n_{-1}),&\Pi(n_{-2}),&\Pi(n_{-3}),&\text{etc.},\end{array}\]
by continuing the sequence \(n\), \(n_1\), \(n_2\ldots\) in the opposite direction.

Thus we have, for example,
\[\Pi(c)=\frac{1}{2}F+\frac{\frac{1}{2}}{1+c}\operatorname{arc\,tang}\frac{(1+c)x}{\sqrt{R}},\]
so we also know \(\Pi(n_1)\), where
\[\begin{array}{ll}1)&n_1=(\sqrt{c+1}+\sqrt{c})(\sqrt{c^2+c}+\sqrt{c}),\\ 2)&n_1=(\sqrt{c+1}-\sqrt{c})(\sqrt{c^2+c}-\sqrt{c}),\end{array}\]
\NFolio{II}{183}\[\begin{array}{ll}3)&n_1=-(\sqrt{c+1}-\sqrt{c})(\sqrt{c^2+c}+\sqrt{c})\\ 4)&n_1=-(\sqrt{c+1}+\sqrt{c})(\sqrt{c^2+c}-\sqrt{c}).\end{array}\]
From these values we then derive new ones.

We also know
\[\Pi(-1+\sqrt{1-c^2}),\quad\text{so also}\quad\Pi(n_{-1}),\quad\text{where},\]
\[n_{-1}=\frac{[(-1+\sqrt{1-c^2})^2-c^2]^2}{4(-1+\sqrt{1-c^2}).\sqrt{1-c^2}.(c^2-1+\sqrt{1-c^2})}=-1.\]
But this value makes the formula fail, because \(1-x^2\) is a factor of \(R\).

\Head{\emph{Method for finding infinitely many reduction formulas for elliptic transcendental functions of the third kind.}}
To find a reduction formula for elliptic transcendental functions of the third kind, we must find a relation between two such functions that differ only in their parameter. This relation must be derived by differentiating a logarithmic function of the form
\[A.\log\frac{P+Q\sqrt{R}}{P-Q\sqrt{R}}+A'.\log\frac{P'+Q'\sqrt{R}}{P'-Q'\sqrt{R}}+\cdots,\]
an expression that can also be put in the form
\[A.\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}+A'.\operatorname{arc\,tang}\frac{Q'\sqrt{R}}{P'}+\cdots.\]
From what we saw in the second chapter, it is easy to see that the relation between the two functions must have the form
\[L\int\frac{dx}{(1+nx^2)\sqrt{R}}+L'\int\frac{dx}{(1+n_1x^2)\sqrt{R}}=C\int\frac{dx}{\sqrt{R}}+\sum A.\operatorname{arc\,tang}\frac{fx\sqrt{R}}{\varphi x}.\]
Putting \(-x\) in place of \(x\), we have
\[L\int\frac{dx}{(1+nx^2)\sqrt{R}}+L'\int\frac{dx}{(1+n_1x^2)\sqrt{R}}=C\int\frac{dx}{\sqrt{R}}-\sum A.\operatorname{arc\,tang}\frac{f(-x)\sqrt{R}}{\varphi(-x)}.\]
So \(\frac{fx}{\varphi x}\) must be an odd function, that is, of the form \(xF(x^2)\).

Let us consider only the function \(A.\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}=S\).

\NFolio{II}{184}Differentiating gives
\[dS=\frac{d\frac{Q\sqrt{R}}{P}}{1+\frac{Q^2R}{P^2}}=\frac{\frac{1}{2}PQ\frac{dR}{dx}+R\left(P\frac{dQ}{dx}-Q\frac{dP}{dx}\right)}{P^2+Q^2R}.\frac{dx}{\sqrt{R}}=\frac{M}{N}.\frac{dx}{\sqrt{R}}.\]
Since \(\frac{M}{N}\) must have the form \(C+\frac{L}{1+nx^2}+\frac{L'}{1+n_1x^2}\), we must have
\[P^2+Q^2R=(1+nx^2)^\mu(1+n_1x^2)^{\mu'}=N,\]
where \(\mu\) and \(\mu'\) are any positive integers.

Differentiating gives
\[2PdP+2QRdQ+Q^2dR=dN,\]
and multiplying by \(P\) and putting back the value of \(P^2\) gives
\[2(N-Q^2R)dP+2PQRdQ+PQ^2dR=PdN,\]
that is,
\[M=\frac{\frac{1}{2}P\frac{dN}{dx}-N\frac{dP}{dx}}{Q}.\]
Substituting the value of \(N\) gives
\[\begin{aligned}M=\frac{1}{Q}(1+nx^2)^{\mu-1}.(1+n_1x^2)^{\mu'-1}&\left(P[\mu nx(1+n_1x^2)+\right.\\ &\left.\mu'n_1x(1+nx^2)]-(1+nx^2)(1+n_1x^2)\frac{dP}{dx}\right),\end{aligned}\]
so
\[\frac{M}{N}=\frac{\frac{1}{Q}\left([(\mu n+\mu'n_1)x+(\mu+\mu')nn_1x^3]P-[1+(n+n_1)x^2+nn_1x^4]\frac{dP}{dx}\right)}{(1+nx^2)(1+n_1x^2)}.\]
The numerator of this fraction must be of the form
\[(k+k'x^2+x^4)A.\]
There are two cases to examine, depending on whether \(Q\) is an even or an odd function.

If \(Q\) is an even function, \(P\) is an odd function. In this case, if \(\mu+\mu'=2\nu\), the function \(Q\) is of degree \(2\nu-2\), and \(P\) of degree \(2\nu-1\); if instead \(\mu+\mu'=2\nu+1\), the function \(Q\) is of degree \(2\nu-2\), and \(P\) of degree \(2\nu+1\).

If \(Q\) is an odd function, \(P\) is an even function. In this case, if \(\mu+\mu'=2\nu\), \(Q\) is of degree \(2\nu-3\), and \(P\) of degree \(2\nu\); if instead \(\mu+\mu'=2\nu+1\), \(Q\) is of degree \(2\nu-1\), and \(P\) of degree \(2\nu\).

Let us now find the quantities \(k\) and \(k'\). \NFolio{II}{185}Setting \(Q=fx\) and \(P=\varphi x\), we have
\[\begin{aligned}M=\frac{1}{fx}[((\mu n+\mu'n_1)x+(\mu+\mu')nn_1x^3)\varphi x&-(1+nx^2)(1+n_1x^2)\varphi'x]\\ &=(k+k'x^2+x^4)A.\end{aligned}\]
Setting \(x^2=-\frac{1}{n}\) and \(x^2=-\frac{1}{n_1}\) gives
\[\begin{aligned}\left(k-\frac{1}{n}k'+\frac{1}{n^2}\right)A&=-\mu\sqrt{-n}\left(1-\frac{n_1}{n}\right)\frac{\varphi\left(\sqrt{-\frac{1}{n}}\right)}{f\left(\sqrt{-\frac{1}{n}}\right)},\\ \left(k-\frac{1}{n_1}k'+\frac{1}{n_1^2}\right)A&=-\mu'\sqrt{-n_1}\left(1-\frac{n}{n_1}\right)\frac{\varphi\left(\sqrt{-\frac{1}{n_1}}\right)}{f\left(\sqrt{-\frac{1}{n_1}}\right)}.\end{aligned}\]

But we have
\[(\varphi x)^2+(fx)^2(1-x^2)(1-c^2x^2)=(1+nx^2)^\mu(1+n_1x^2)^{\mu'},\]
so setting \(x^2=-\frac{1}{n}\) and \(x^2=-\frac{1}{n_1}\) gives
\[\begin{aligned}\frac{\varphi\left(\sqrt{-\frac{1}{n}}\right)}{f\left(\sqrt{-\frac{1}{n}}\right)}&=\sqrt{\left(1+\frac{1}{n}\right)\left(1+\frac{c^2}{n}\right)}.\sqrt{-1},\\ \frac{\varphi\left(\sqrt{-\frac{1}{n_1}}\right)}{f\left(\sqrt{-\frac{1}{n_1}}\right)}&=\sqrt{\left(1+\frac{1}{n_1}\right)\left(1+\frac{c^2}{n_1}\right)}.\sqrt{-1}.\end{aligned}\]
Substitution thus gives
\[\begin{aligned}k-\frac{1}{n}k'+\frac{1}{n^2}&=\frac{\mu}{A}.\frac{n-n_1}{\sqrt{n}}\sqrt{\left(1+\frac{1}{n}\right)\left(1+\frac{c^2}{n}\right)},\\ k-\frac{1}{n_1}k'+\frac{1}{n_1^2}&=\frac{\mu'}{A}.\frac{n_1-n}{\sqrt{n_1}}\sqrt{\left(1+\frac{1}{n_1}\right)\left(1+\frac{c^2}{n_1}\right)},\end{aligned}\]
or
\[\begin{aligned}k-\frac{1}{n}k'+\frac{1}{n^2}&=\frac{\mu}{A}.\frac{n-n_1}{n\sqrt{n}}\sqrt{(1+n)(c^2+n)},\\ k-\frac{1}{n_1}k'+\frac{1}{n_1^2}&=\frac{\mu'}{A}.\frac{n_1-n}{n_1\sqrt{n_1}}\sqrt{(1+n_1)(c^2+n_1)}.\end{aligned}\]
From this we get
\[k=\frac{1}{nn_1}+\frac{1}{A}\left(\frac{\mu\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}+\frac{\mu'\sqrt{(1+n_1)(c^2+n_1)}}{\sqrt{n_1}}\right),\]
\NFolio{II}{186}\[k'=\frac{1}{n}+\frac{1}{n_1}+\frac{1}{A}\left(\frac{\mu n_1\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}+\frac{\mu'n\sqrt{(1+n_1)(c^2+n_1)}}{\sqrt{n_1}}\right).\]

For brevity, let
\[\begin{aligned}k&=\frac{1}{nn_1}+\frac{l}{A},\\ k'&=\frac{1}{n}+\frac{1}{n_1}+\frac{l'}{A}.\end{aligned}\]
Substituting these values gives
\[(k+k'x^2+x^4)A=\left[\frac{1}{nn_1}+\left(\frac{1}{n}+\frac{1}{n_1}\right)x^2+x^4\right]A+l+l'x^2,\]
that is,
\[(k+k'x^2+x^4)A=\frac{(1+nx^2)(1+n_1x^2)}{nn_1}A+l+l'x^2.\]
Thus
\[\frac{M}{N}=\frac{A}{nn_1}+\frac{l+l'x^2}{(1+nx^2)(1+n_1x^2)}.\]
Let
\[\frac{l+l'x^2}{(1+nx^2)(1+n_1x^2)}=\frac{L}{1+nx^2}+\frac{L'}{1+n_1x^2}.\]
We have
\[L=\frac{ln-l'}{n-n_1},\quad L'=\frac{ln_1-l'}{n_1-n},\]
and substituting the values of \(l\) and \(l'\) gives
\[L=\frac{\mu\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}\quad\text{and}\quad L'=\frac{\mu'\sqrt{(1+n_1)(c^2+n_1)}}{\sqrt{n_1}},\]
so
\[\frac{M}{N}=\frac{A}{nn_1}+\frac{\mu\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}.\frac{1}{1+nx^2}+\frac{\mu'\sqrt{(1+n_1)(c^2+n_1)}}{\sqrt{n_1}}.\frac{1}{1+n_1x^2}.\]
Multiplying by \(\frac{dx}{\sqrt{R}}\) and integrating gives
\[\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}=\frac{A}{nn_1}F+\frac{\mu\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}\Pi(n)+\frac{\mu'\sqrt{(1+n_1)(c^2+n_1)}}{\sqrt{n_1}}\Pi(n_1);\]
or, denoting \(\frac{\sqrt{(1+n)(c^2+n)}}{\sqrt{n}}\) by \(\psi(n)\), we have
\[\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}=\frac{A}{nn_1}F+\mu\psi(n)\Pi(n)+\mu'\psi(n_1)\Pi(n_1).\]
\NFolio{II}{187}From this we get
\[\Pi(n)=-\frac{\mu'}{\mu}.\frac{\psi(n_1)}{\psi(n)}\Pi(n_1)-\frac{A}{\mu nn_1\psi(n)}F+\frac{1}{\mu\psi(n)}\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P},\]
which is the reduction formula we wanted. \(n_1\) is a function of \(n\); I denote it by \(\chi(n)\).

In putting \(n_1\) in place of \(n\), we must put \(\chi(n_1)=n_2\) in place of \(n_1\), so we have
\[\Pi(n_1)=-\frac{\mu'}{\mu}.\frac{\psi(n_2)}{\psi(n_1)}\Pi(n_2)-\frac{A'}{\mu n_1n_2\psi(n_1)}F+\frac{1}{\mu\psi(n_1)}\operatorname{arc\,tang}\frac{Q'\sqrt{R}}{P'}.\]
Substituting this value gives
\[\begin{aligned}\Pi(n)=\left(\frac{\mu'}{\mu}\right)^2\frac{\psi(n_2)}{\psi(n)}\Pi(n_2)&-\frac{1}{\mu\psi(n)}\left\{\frac{A}{nn_1}-\frac{A'\frac{\mu'}{\mu}}{n_1n_2}\right\}F\\ &+\frac{1}{\mu\psi(n)}\left(\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}-\frac{\mu'}{\mu}\operatorname{arc\,tang}\frac{Q'\sqrt{R}}{P'}\right).\end{aligned}\]
In general we have
\[\begin{aligned}&\Pi(n)=\pm\left(\frac{\mu'}{\mu}\right)^m\frac{\psi(n_m)}{\psi(n)}\Pi(n_m)\\ &-\frac{1}{\mu\psi(n)}\left\{\frac{A}{nn_1}-\frac{A'\left(\frac{\mu'}{\mu}\right)}{n_1n_2}+\frac{A''\left(\frac{\mu'}{\mu}\right)^2}{n_2n_3}-\frac{A'''\left(\frac{\mu'}{\mu}\right)^3}{n_3n_4}\cdots\pm\frac{A^{(m-1)}\left(\frac{\mu'}{\mu}\right)^{m-1}}{n_{m-1}n_m}\right\}F\\ &+\frac{1}{\mu\psi(n)}\left[\operatorname{arc\,tang}\frac{Q\sqrt{R}}{P}-\frac{\mu'}{\mu}.\operatorname{arc\,tang}\frac{Q'\sqrt{R}}{P'}+\right.\\ &\left.\left(\frac{\mu'}{\mu}\right)^2\operatorname{arc\,tang}\frac{Q''\sqrt{R}}{P''}-\cdots\pm\left(\frac{\mu'}{\mu}\right)^{m-1}\operatorname{arc\,tang}\frac{Q^{(m-1)}\sqrt{R}}{P^{(m-1)}}\right].\end{aligned}\]

For example, let \(P=1+bx^2\), \(Q=ex\). We have
\[(1+bx^2)^2+e^2x^2(1-x^2)(1-c^2x^2)=(1+nx^2)(1+n_1x^2)^2,\]
from which we get
\[\begin{gathered}1+b=(1+n_1)\sqrt{1+n},\\ c^2+b=(c^2+n_1)\sqrt{1+\frac{n}{c^2}},\end{gathered}\]
so
\[1-c^2=\sqrt{1+n}-c\sqrt{c^2+n}+n_1\left(\sqrt{1+n}-\sqrt{1+\frac{n}{c^2}}\right),\]
\NFolio{II}{188}which gives
\[n_1=\frac{1-c^2-\sqrt{1+n}+c\sqrt{c^2+n}}{\sqrt{1+n}-\sqrt{1+\frac{n}{c^2}}},\]
or, on simplifying,
\[n_1=\frac{c(c-\sqrt{c^2+n})(1-\sqrt{1+n})}{n}.\]

\PaperStart{II-14}{2}{II, XIV. Note on a function ψx}{1}
\NFolio{II}{189}\PaperNo{XIV.}
\PaperTitle{Note on the function $\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots+\frac{x^n}{n^2}+\cdots$}
\ShortRule
The function \(\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots+\frac{x^n}{n^2}+\cdots\) has several remarkable properties, which I will establish in this note. Some of these properties can be found in Legendre’s Exerc. de calc. int., vol. I, \Go{en-f-I-244}{p. 244} and following. The others, if I am not mistaken, are new. Since the series \(x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots\) is convergent only when \(x\) does not exceed unity, it follows that the function \(\psi x\) has a value only for \(x\) between the limits \(-1\) and \(+1\). For every other value of \(x\), the function does not exist, because it is expressed by a divergent series. We therefore always suppose \(x\) to lie between the limits \(-1\) and \(+1\).

Differentiating gives
\[d\psi x=dx\left(1+\frac{x}{2}+\frac{x^2}{3}+\cdots+\frac{x^{n-1}}{n}+\cdots\right),\]
that is,
\[d\psi x=-\frac{dx}{x}\log(1-x),\]
so
\[\psi x=-\int\frac{dx}{x}\log(1-x),\tag{1}\]
with the integral taken from \(x=0\).

From this expression for \(\psi x\) it is easy to derive the properties of this function. Putting \(1-x\) in place of \(x\) gives \NFolio{II}{190}\[\psi(1-x)=\int\frac{dx}{1-x}\log x,\]
and hence
\[\psi x+\psi(1-x)=-\int\left(\frac{dx}{x}\log(1-x)-\frac{dx}{1-x}\log x\right),\]
so
\[\psi x+\psi(1-x)=C-\log x.\log(1-x).\]
If we set \(x=0\) here, \(\log x.\log(1-x)\) disappears and we have \(\psi(1)=C\); but
\[\psi(1)=1+\frac{1}{2^2}+\frac{1}{3^2}+\frac{1}{4^2}+\cdots=\frac{\pi^2}{6}.\tag{2}\]
We conclude that
\[\psi x+\psi(1-x)=\frac{\pi^2}{6}-\log x.\log(1-x).\tag{3}\]
This formula gives the value of the function \(\psi x\) for all values of \(x\) between \(\frac{1}{2}\) and \(1\), when we know the value of the function for \(x\) between \(0\) and \(\frac{1}{2}\). When \(x=\frac{1}{2}\), this formula gives
\[\psi(\frac{1}{2})=\frac{\pi^2}{12}-\frac{1}{2}(\log2)^2.\tag{4}\]

If we put \(-x\) in place of \(x\) in the expression for \(\psi x\), we get
\[\psi(-x)=-x+\frac{x^2}{2^2}-\frac{x^3}{3^2}+\frac{x^4}{4^2}-\cdots,\]
so
\[\psi(x)+\psi(-x)=\frac{1}{2}\left(x^2+\frac{x^4}{2^2}+\frac{x^6}{3^2}+\cdots\right).\]
That is, since \(x^2+\frac{x^4}{2^2}+\frac{x^6}{3^2}+\cdots=\psi(x^2)\), we have
\[\psi(x)+\psi(-x)=\frac{1}{2}\psi(x^2).\tag{5}\]
This formula gives the function \(\psi x\) for negative values of \(x\) when we know the function for positive values of the variable. In the particular case where we set \(x=1\), we get
\[\psi(-1)=-\frac{1}{2}\psi(1)=-\frac{\pi^2}{12},\tag{6}\]
that is,
\[\frac{\pi^2}{12}=1-\frac{1}{2^2}+\frac{1}{3^2}-\frac{1}{4^2}+\cdots,\]
which is known.

\NFolio{II}{191}If in equation (1) we put \(\frac{x}{x+1}\) in place of \(x\), we get
\[\psi\left(\frac{x}{x+1}\right)=\int\left(\frac{dx}{x}-\frac{dx}{x+1}\right)\log(1+x)=\int\frac{dx}{x}\log(1+x)-\int\frac{dx}{x+1}\log(x+1).\]
Now we plainly have
\[\begin{aligned}\int\frac{dx}{x}\log(1+x)&=-\psi(-x),\\ \int\frac{dx}{1+x}\log(1+x)&=\frac{1}{2}[\log(1+x)]^2,\end{aligned}\]
so, noting that the arbitrary constant from integration is zero, we get
\[\psi\left(\frac{x}{1+x}\right)+\psi(-x)=-\frac{1}{2}[\log(1+x)]^2.\tag{7}\]
Eliminating the quantity \(\psi(-x)\) from equations (5) and (7) gives
\[\psi x=\frac{1}{2}[\log(1+x)]^2+\frac{1}{2}\psi(x^2)+\psi\left(\frac{x}{x+1}\right).\tag{8}\]
By this formula we can express a given function \(\psi x\) by other functions in which the variable is as small as we like. For when \(x\) is positive and less than unity, we have \(x^2<x\) and \(\frac{x}{x+1}<x\). If, for example, we set \(x=\frac{1}{2}\) and \(x=\frac{1}{3}\), the formula gives
\[\begin{aligned}\psi(\frac{1}{2})&=\frac{1}{2}(\log\frac{3}{2})^2+\frac{1}{2}\psi(\frac{1}{4})+\psi(\frac{1}{3}),\\ \psi(\frac{1}{3})&=\frac{1}{2}(\log\frac{4}{3})^2+\frac{1}{2}\psi(\frac{1}{9})+\psi(\frac{1}{4}).\end{aligned}\]
Combining these two equations with
\[\frac{\pi^2}{12}=\frac{1}{2}(\log2)^2+\psi(\frac{1}{2}),\]
we find
\[\begin{aligned}\psi(\frac{1}{3})&=\frac{\pi^2}{18}-\frac{1}{6}(\log3)^2+\frac{1}{6}\psi(\frac{1}{9}),\\ \psi(\frac{1}{4})&=\frac{\pi^2}{18}+2\log2.\log3-2(\log2)^2-\frac{2}{3}(\log3)^2-\frac{1}{3}\psi(\frac{1}{9}).\end{aligned}\]
In this way the functions \(\psi(\frac{1}{3})\) and \(\psi(\frac{1}{4})\) are expressed by known quantities and the function \(\psi(\frac{1}{9})\). If in equation (8) we set \(x=\frac{1}{9}\), we get
\[\begin{aligned}&\psi(\frac{1}{9})=\frac{1}{2}(\log\frac{10}{9})^2+\psi(\frac{1}{10})+\frac{1}{2}\psi(\frac{1}{81}).\\ &\text{etc.}\end{aligned}\]

\NFolio{II}{192}All the formulas proved above are found in the work of Mr. Legendre already cited. They contain, as we see, only one arbitrary quantity. I will now prove some others that contain two quantities independent of each other, and of which the preceding formulas are particular cases.

If in the equation
\[\psi x=-\int\frac{dx}{x}\log(1-x)\]
we put \(\frac{a}{1-a}\cdot\frac{y}{1-y}\) in place of \(x\), we have, treating \(a\) as constant,
\[\psi\left(\frac{a}{1-a}\cdot\frac{y}{1-y}\right)=-\int\left(\frac{dy}{y}+\frac{dy}{1-y}\right)\log\frac{1-a-y}{(1-a)(1-y)},\]
that is,
\[\begin{aligned}\psi\left(\frac{a}{1-a}\cdot\frac{y}{1-y}\right)=&-\int\frac{dy}{y}\log\left(1-\frac{y}{1-a}\right)+\int\frac{dy}{y}\log(1-y)\\ &-\int\frac{dy}{1-y}\log\left(1-\frac{a}{1-y}\right)+\int\frac{dy}{1-y}\log(1-a).\end{aligned}\]
All the integrals on the right-hand side of this equation can be expressed by the function \(\psi\). Indeed, we have
\[\begin{aligned}&\int\frac{dy}{y}\log\left(1-\frac{y}{1-a}\right)=-\psi\left(\frac{y}{1-a}\right),\\ &\int\frac{dy}{y}\log(1-y)=-\psi(y),\end{aligned}\]
so
\[\psi\left(\frac{a}{1-a}\cdot\frac{y}{1-y}\right)=\psi\left(\frac{y}{1-a}\right)-\psi y-\log(1-a)\log(1-y)-\int\frac{dy}{1-y}\log\left(1-\frac{a}{1-y}\right).\]
Let \(\frac{a}{1-y}=z\), or, what amounts to the same thing, \(1-y=\frac{a}{z}\), \(dy=\frac{adz}{z^2}\). We have \(\int\frac{dy}{1-y}\log\left(1-\frac{a}{1-y}\right)=\int\frac{dz}{z}\log(1-z)=-\psi(z)=-\psi\left(\frac{a}{1-y}\right)\), so the equation above gives
\[\psi\left(\frac{a}{1-a}\cdot\frac{y}{1-y}\right)=\psi\left(\frac{y}{1-a}\right)+\psi\left(\frac{a}{1-y}\right)-\psi y-\log(1-a)\log(1-y)+C.\]
To find the arbitrary constant, let \(y=0\); we then have \(C=-\psi(a)\). Consequently, writing \(x\) in place of \(a\), we have \NFolio{II}{193}\[\psi\left(\frac{x}{1-x}\cdot\frac{y}{1-y}\right)=\psi\left(\frac{y}{1-x}\right)+\psi\left(\frac{x}{1-y}\right)-\psi y-\psi x-\log(1-y)\log(1-x).\tag{9}\]
In this formula \(x\) and \(y\) must have such values that the quantities \(\frac{x}{1-x}\cdot\frac{y}{1-y}\), \(\frac{y}{1-x}\), \(\frac{x}{1-y}\), \(y\), \(x\) do not exceed unity. This holds when \(x\) and \(y\) are positive, if \(x+y<1\). If \(y\) is negative and equal to \(-m\), we must have \(x+m<1\); and if \(x\) and \(y\) are both negative, it is enough that neither of these quantities exceed unity.

\PaperStart{II-15}{2}{II, XV. Proof of some elliptic formulas}{1}
\NFolio{II}{194}\PaperNo{XV.}
\PaperTitle{Proof of some elliptic formulas}
\ShortRule
\Head{1.}
Let \(a_0,\penalty300 a_1,\penalty300 a_2\ldots b_0,\penalty300 b_1,\penalty300 b_2\ldots\) be any quantities, at least one of them variable. Let
\[\begin{aligned}p&=a_0+a_1x+a_2x^2+\cdots,\\ q&=b_0+b_1x+b_2x^2+\cdots,\end{aligned}\]
and suppose
\[p^2-q^2(1-c^2x^2)(1+e^2x^2)=A(x-\varphi\theta_1)(x-\varphi\theta_2)\ldots(x-\varphi\theta_\mu),\tag{1}\]
where \(A\) is a constant. Then I say that we have
\[\varphi(\pm\theta_1\pm\theta_2\pm\theta_3\pm\ldots\pm\theta_\mu)=C\]
if we suitably determine the signs of the quantities \(\theta_1, \theta_2,\ldots\theta_\mu\).

\emph{Proof}. In equation (1), setting \(x\) equal to one of the quantities \(\varphi\theta_1, \varphi\theta_2,\ldots\varphi\theta_\mu\) gives
\[p^2-q^2(1-c^2x^2)(1+e^2x^2)=0,\tag{2}\]
from which we get
\[p=\pm q\sqrt{(1-c^2x^2)(1+e^2x^2)},\]
or, setting \(x=\varphi\theta\),
\[p=\pm q.f\theta.F\theta.\]
Denote the left-hand side of equation (2) by \(R\). Differentiating with respect to \(x\) and \(a_0, a_1\ldots b_0, b_1\ldots\) gives
\[\frac{dR}{dx}dx+\delta R=0,\tag{3}\]
\NFolio{II}{195}where the sign \(\delta\) applies only to the quantities \(a_0, a_1\ldots b_0, b_1\ldots\). But
\[\begin{aligned}\delta R&=2p\delta p-2q\delta q(1-c^2x^2)(1+e^2x^2)\\ &=2p\delta p-2q\delta q(f\theta)^2(F\theta)^2.\end{aligned}\]
So, putting for \(p\) its value \(\pm qf\theta.F\theta\) and for \(q\) its value \(\pm\frac{p}{f\theta.F\theta}\), we get
\[\delta R=\pm2f\theta.F\theta(q\delta p-p\delta q).\]
Equation (3) thus becomes
\[\frac{dR}{dx}dx\pm2f\theta.F\theta(q\delta p-p\delta q)=0.\]
Now \(x=\varphi\theta\), so \(dx=d\theta.f\theta.F\theta\); hence
\[d\theta=\pm\frac{2(q\delta p-p\delta q)}{\frac{dR}{dx}}.\]
The numerator \(2(p\delta q-q\delta p)\) is an integral function of \(x\). Denoting it by \(\psi x\) and setting \(\frac{dR}{dx}=\lambda x\), we have
\[\pm d\theta=\frac{\psi x}{\lambda x}.\]
For brevity, let \(\varphi\theta_m=x_m\). The preceding equation gives
\[\pm d\theta_1=\frac{\psi x_1}{\lambda x_1},\quad\pm d\theta_2=\frac{\psi x_2}{\lambda x_2},\quad\cdots\pm d\theta_\mu=\frac{\psi x_\mu}{\lambda x_\mu}.\]
So
\[\pm d\theta_1\pm d\theta_2\pm\ldots\pm d\theta_\mu=\frac{\psi x_1}{\lambda x_1}+\frac{\psi x_2}{\lambda x_2}+\cdots+\frac{\psi x_\mu}{\lambda x_\mu}.\]

Now the degree of the integral function \(\psi x\) is necessarily less than that of \(\lambda x\), so, by a known theorem, the right-hand side of the preceding equation vanishes. Consequently,
\[\pm d\theta_1\pm d\theta_2\pm d\theta_3\pm\ldots\pm d\theta_\mu=0.\]
Integrating gives
\[\pm\theta_1\pm\theta_2\pm\theta_3\pm\ldots\pm\theta_\mu=\text{const.},\]
and hence
\[\varphi(\pm\theta_1\pm\theta_2\pm\theta_3\pm\ldots\pm\theta_\mu)=C,\]
q.e.d.

The signs of the quantities \(\theta_1, \theta_2\ldots\) are not arbitrary. They are the same as on the right-hand side of the equation
\[p=\pm qf\theta.F\theta.\]

\NFolio{II}{196}\Head{2.}
I have arrived at these two formulas:
\[\left\{\begin{aligned}\varphi\left(\alpha\frac{\omega}{2}\right)&=\frac{4\pi}{\omega}\left\{\sin\left(\frac{\alpha\pi}{2}\right)\frac{e^{\frac{\pi}{2}}}{e^\pi+1}-\sin\left(3\alpha\frac{\pi}{2}\right)\frac{e^{\frac{3\pi}{2}}}{e^{3\pi}+1}+\cdots\right\},\\ f\left(\alpha\frac{\omega}{2}\right)&=\frac{4\pi}{\omega}\left\{\cos\left(\frac{\alpha\pi}{2}\right)\frac{e^{\frac{\pi}{2}}}{e^\pi-1}-\cos\left(3\alpha\frac{\pi}{2}\right)\frac{e^{\frac{3\pi}{2}}}{e^{3\pi}-1}+\cdots\right\},\end{aligned}\right.\tag{1}\]
where \(\frac{\omega}{2}=\int_0^1\frac{dx}{\sqrt{1-x^4}}\), \(f\left(\alpha\frac{\omega}{2}\right)=\sqrt{1-\varphi^2\left(\alpha\frac{\omega}{2}\right)}\), and the function \(\varphi\) is determined by the formula
\[\theta=\int_0^x\frac{dx}{\sqrt{1-x^4}},\]
on setting \(x=\varphi\theta\).

If we expand the function \(\varphi\theta\) in powers of \(\theta\), it is clear that the result is of the form
\[\varphi\theta=\theta+\frac{A_1\theta^5}{1.2.3.4.5}+\frac{A_2\theta^9}{1.2.3\ldots9}+\cdots+\frac{A_n\theta^{4n+1}}{1.2.3\ldots(4n+1)}+\cdots,\]
where \(A_1, A_2\ldots A_n\ldots\) are rational numbers, in fact integers. Likewise, expanding the function \(f\theta\) gives
\[f\theta=1-\frac{1}{2}\theta^2+\frac{B_2\theta^4}{1.2.3.4}-\frac{B_3\theta^6}{1.2\ldots6}+\cdots\pm\frac{B_n\theta^{2n}}{1.2\ldots2n}\mp\cdots.\]

By these formulas, the two equations (1), expanded in powers of \(\alpha\), give
\[\begin{aligned}&\frac{e^{\frac{\pi}{2}}}{e^\pi+1}-3^{4n-1}\frac{e^{\frac{3\pi}{2}}}{e^{3\pi}+1}+5^{4n-1}\frac{e^{\frac{5\pi}{2}}}{e^{5\pi}+1}-\cdots=0.\\ &\frac{e^{\frac{\pi}{2}}}{e^\pi+1}-3^{4n+1}\frac{e^{\frac{3\pi}{2}}}{e^{3\pi}+1}+5^{4n+1}\frac{e^{\frac{5\pi}{2}}}{e^{5\pi}+1}-\cdots=\frac{1}{4}A_n\left(\frac{\omega}{\pi}\right)^{4n+2}.\\ &\frac{e^{\frac{\pi}{2}}}{e^\pi-1}-3^{2n}\frac{e^{\frac{3\pi}{2}}}{e^{3\pi}-1}+5^{2n}\frac{e^{\frac{5\pi}{2}}}{e^{5\pi}-1}-\cdots=\frac{1}{4}B_n\left(\frac{\omega}{\pi}\right)^{2n+1}.\end{aligned}\]
The first of these formulas was found by Mr. Cauchy in his Exercices de mathématiques, vol. II, \Go{en-f-II-267}{p. 267}.

\ShortRule
\PaperStart{II-16}{2}{II, XVI. On series}{1}
\NFolio{II}{197}\PaperNo{XVI.}
\PaperTitle{On series}
\ShortRule
\emph{Definition}. A series
\[u_0+u_1+u_2+\cdots+u_n+\cdots\]
is called convergent if in
\[s_n=u_0+u_1+\cdots+u_n\]
we can take \(n\) so that \(s_{n+m}\) differs from a definite quantity \(s\) by as little as we like. In this case \(s\) is called the sum of the series, and we write
\[s=u_0+u_1+u_2+\cdots.\]

If \(s_n\) lies between finite limits for all values of \(n\), the series is called indeterminate, and if \(s_n\) can exceed every limit, the series is called divergent.

It follows that:

\emph{Theorem}. For a series to be convergent, it is necessary and sufficient that the sum \(u_{n+1}+u_{n+2}+\cdots+u_{n+m}\), for any value of \(m\) and for every value of \(n\) greater than a certain limit that we can take as large as we like, lie between limits as close together as we like.

\Head{1. \emph{On the convergence of series all of whose terms are positive.}}
\emph{Theorem}. If the series
\[u_0+u_1+u_2+\cdots+u_n+\cdots\]
\NFolio{II}{198}is divergent, the following series
\[\frac{u_1}{s_0^\alpha}+\frac{u_2}{s_1^\alpha}+\frac{u_3}{s_2^\alpha}+\cdots+\frac{u_n}{s_{n-1}^\alpha}+\cdots\]
is also divergent if \(\alpha\) does not exceed unity.

We have
\[\log\frac{s_n}{s_{n-1}}=\log\left(1+\frac{u_n}{s_{n-1}}\right)<\frac{u_n}{s_{n-1}},\]
so
\[\begin{gathered}s_n'=\frac{u_1}{s_0}+\frac{u_2}{s_1}+\cdots+\frac{u_n}{s_{n-1}}>\log\frac{s_n}{s_{n-1}}+\log\frac{s_{n-1}}{s_{n-2}}+\cdots+\log\frac{s_1}{s_0},\\ s_n'>\log s_n-\log s_0.\end{gathered}\]
Thus, noting that \(s_n\) can exceed every limit, \(s'\) is divergent, and all the more so is the series
\[\frac{u_1}{s_0^\alpha}+\frac{u_2}{s_1^\alpha}+\cdots+\frac{u_n}{s_{n-1}^\alpha}+\cdots,\]
where \(\alpha<1\).

\emph{Theorem}. If the series \(\sum u_n\) is divergent, the series \(\sum\frac{u_n}{s_n^{\alpha+1}}\) is convergent if \(\alpha\) is positive.
\[s_{n-1}^{-\alpha}-s_n^{-\alpha}=(s_n-u_n)^{-\alpha}-s_n^{-\alpha}>s_n^{-\alpha}+\alpha s_n^{-\alpha-1}.u_n-s_n^{-\alpha}=\alpha.\frac{u_n}{s_n^{1+\alpha}}.\]
Consequently the series
\[\sum\frac{u_n}{s_n^{1+\alpha}}\]
is convergent.

\emph{Application}. Suppose \(u_n=1\). We have \(s_n=n\). Consequently the series
\[1+\frac{1}{2}+\frac{1}{3}+\frac{1}{4}+\cdots+\frac{1}{n}+\cdots\]
is divergent, and the series
\[1+\frac{1}{2^{\alpha+1}}+\frac{1}{3^{\alpha+1}}+\cdots+\frac{1}{n^{\alpha+1}}+\cdots\]
is convergent.

If a series \(\sum\varphi n\) is divergent, then for any series \(\sum u_n\) to be convergent, the least of the limits of \(\frac{u_n}{\varphi n}\) must be zero.

\NFolio{II}{199}For otherwise
\[u_n=p_n.\varphi n,\]
where \(p_n\) is not less than \(\alpha\). So
\[\sum u_n>\sum\alpha.\varphi n=\alpha\sum\varphi n,\]
and the series is consequently divergent.

We saw that \(\sum\frac{1}{n}\) is divergent, so for a series \(\sum u_n\) to be convergent, the least of the limits of \(nu_n\) must be zero.

But that is not enough. In general, we can prove that there is no function \(\varphi n\) such that every other series \(\sum u_n\) is convergent if \(\operatorname{lim.}(\varphi n.u_n)=0\), and divergent otherwise. For on that assumption the series
\[\sum\frac{1}{\varphi n}\]
would be divergent and the following one,
\[\sum\frac{1}{\varphi n.\sum\frac{1}{\varphi(n-1)}},\]
convergent; but we saw that this series is divergent when the preceding one is. So Mr. Olivier was seriously mistaken.

The series
\[\frac{1}{2}+\frac{1}{3\left(1+\frac{1}{2}\right)}+\frac{1}{4\left(1+\frac{1}{2}+\frac{1}{3}\right)}+\cdots+\frac{1}{n\left(1+\frac{1}{2}+\frac{1}{3}+\cdots+\frac{1}{n-1}\right)}+\cdots\]
is divergent. Now
\[\log(1+n)-\log n=\log\left(1+\frac{1}{n}\right)<\frac{1}{n},\]
so
\[1+\frac{1}{2}+\cdots+\frac{1}{n-1}>\log n.\]
Consequently the series
\[\frac{1}{2\log2}+\frac{1}{3\log3}+\frac{1}{4\log4}+\cdots+\frac{1}{n\log n}+\cdots\]
is divergent.

\ShortRule
\NFolio{II}{200}Let \(\varphi n\) be a continuous function of \(n\) that increases without bound. We have
\[\begin{gathered}\varphi(n+1)=\varphi(n)+\varphi'n+\frac{\varphi''(n+\theta)}{1.2},\\ \varphi(n+1)-\varphi n<\varphi'n,\\ \varphi'(0)+\varphi'(1)+\cdots+\varphi'(n)>\varphi(n+1)-\varphi(0),\end{gathered}\]
so the series
\[\varphi'(0)+\varphi'(1)+\cdots+\varphi'(n)+\cdots\]
is divergent.

Let
\[\varphi_mn=\log^m(n+a).\]
We have
\[\begin{gathered}\varphi'_mn=\frac{d}{dn}\log\varphi_{m-1}n=\frac{\varphi'_{m-1}n}{\varphi_{m-1}n},\\ \varphi'_mn=\frac{1}{(n+a).\log(n+a).\log^2(n+a)\ldots\log^{m-1}(n+a)},\end{gathered}\]
so the series
\[\sum\frac{1}{n.\log n.\log^2n.\log^3n\ldots\log^{m-1}n}\]
is divergent.
\[\begin{aligned}&\varphi n=\int_a^n\frac{d(\log^mn)}{(\log^mn)^\alpha}=\frac{(\log^mn)^{1-\alpha}}{1-\alpha},\\ &\varphi n=C-\frac{1}{\alpha-1}\cdot\frac{1}{(\log^mn)^{\alpha-1}},\\ &\varphi'n=\frac{d(\log^mn)}{dn}\cdot\frac{1}{(\log^mn)^\alpha},\\ &\varphi(n+1)-\varphi n=\varphi'(n+\lambda)>\varphi'(n+1),\quad(\lambda<1),\\ &\varphi'n<\frac{1}{\alpha-1}\left\{\frac{1}{[\log^m(n-1)]^{\alpha-1}}-\frac{1}{(\log^mn)^{\alpha-1}}\right\},\\ &\varphi'(n-1)<\frac{1}{\alpha-1}\left\{\frac{1}{[\log^m(n-2)]^{\alpha-1}}-\frac{1}{[\log^m(n-1)]^{\alpha-1}}\right\},\\ &\Dots\\ &\varphi'(a)+\varphi'(a+1)+\cdots+\varphi'n<\frac{1}{\alpha-1}\cdot\frac{1}{[\log^m(a-1)]^{\alpha-1}}.\end{aligned}\]
So the series \(\varphi'(a)+\varphi'(a+1)+\cdots+\varphi'(n)+\cdots\) is convergent.

The series
\[\sum\frac{1}{n.\log n.\log^2n.\log^3n\ldots\log^{m-1}n.(\log^mn)^{1+\alpha}}\]
is therefore convergent if \(\alpha>0\).

\NFolio{II}{201}If
\[\operatorname{lim.}\frac{\log\left(\frac{1}{u_n.n.\log n\ldots\log^{m-1}n}\right)}{\log^{m+1}n}>1,\]
the series is convergent; if \(<1\), it is divergent.

For in the first case we have
\[\begin{aligned}&\frac{1}{u_n.n.\log n\ldots\log^{m-1}n}>(\log^mn)^{1+\alpha},\\ &u_n<\frac{1}{n.\log n\ldots\log^{m-1}n.(\log^mn)^{1+\alpha}},\\ &\text{etc.}\end{aligned}\]

If
\[\begin{aligned}\operatorname{lim.}\frac{\log\left(\frac{1}{u_n}\cdot\frac{d}{dn}\log^mn\right)}{\log^{m+1}n}&>1,\quad\text{convergent;}\\ &<1,\quad\text{divergent;}\\ &=1,\quad\text{sometimes convergent, sometimes divergent.}.\end{aligned}\]

\ShortRule
If the series \(\sum a_nx^n\) is convergent between \(-\alpha\) and \(+\alpha\), we get the differentials by differentiating each term. These differentials are all continuous functions between the limits \(-\alpha\) and \(+\alpha\).

\ShortRule
If \(\varphi_0(y)+\varphi_1(y).x+\varphi_2(y).x^2+\cdots+\varphi_n(y).x^n+\cdots=f(y)\) is convergent for every value of \(x\) less than \(\alpha\), and for every value of \(y\) from \(\beta\), inclusive, to some other quantity, whatever it may be, we have
\[\begin{aligned}\operatorname*{lim.}_{y=\beta-\omega}f(y)&=\operatorname*{lim.}_{y=\beta-\omega}\varphi_0(y)+x.\operatorname*{lim.}_{y=\beta-\omega}\varphi_1(y)+\cdots\\ &=A_0+A_1x+\cdots+A_nx^n+\cdots=R\end{aligned}\]
whenever this last series is convergent.
\[\begin{aligned}[][f(\beta-\omega)-R]&=[\varphi_0(\beta-\omega)-A_0]+[\varphi_1(\beta-\omega)-A_1].x+\cdots+[\varphi_n(\beta-\omega)-A_n]x^n+\cdots\\ &=[\varphi_0(\beta-\omega)-A_0]+[x_1\varphi_1(\beta-\omega)-A_1x_1]x_2+\cdots+[\varphi_n(\beta-\omega).x_1^n-A_nx_1^n]x_2^n+\cdots,\end{aligned}\]
where \(x_1<\alpha\), \(x_2<1\).

\NFolio{II}{202}Let \([\varphi_m(\beta-\omega)x_1^m-A_mx_1^m]\) be the greatest of the terms
\[\varphi_0(\beta-\omega)-A_0,\quad\varphi_1(\beta-\omega).x_1-A_1x_1,\ldots.\]
We then have
\[f(\beta-\omega)=R+\frac{k}{1-x_2}\cdot[\varphi_m(\beta-\omega).x_1^m-A_mx_1^m],\]
where \(k\) lies between \(+1\) and \(-1\). The coefficient of \(k\) converges to zero as the values of \(\omega\) decrease, so
\[\operatorname*{lim.}_{y=\beta-\omega}f(y)=R=A_0+A_1x+A_2x^2+\cdots.\]

From this we get another theorem:

If \(\varphi_0y, \varphi_1y,\ldots\) are continuous functions of \(y\) between \(\beta\) and \(\alpha\), and if, moreover, the series
\[f(y)=\varphi_0(y)+\varphi_1(y).x+\varphi_2(y).x^2+\cdots\]
is convergent for all values of \(x\) less than \(\alpha\), then \(f(y)\) is likewise a continuous function of \(y\).

For example, the series
\[f(y)=1^y.x+2^y.x^2+3^y.x^3+4^y.x^4+\cdots+n^y.x^n+\cdots\]
is convergent if \(x<1\), whatever \(y\) may be. So \(f(y)\) is a continuous function of \(y\) from \(-\infty\) to \(+\infty\).
\[f(y)=\sin y.x+\frac{1}{2}\sin2y.x^2+\frac{1}{3}\sin3y.x^3+\cdots\]
is a continuous function of \(y\) if \(x<1\). If \(x=1\), the series is still convergent, but in this case \(f(y)\) is discontinuous for certain values of \(y\).
\[f(y)=\frac{y}{1+y^2}+\frac{y}{4+y^2}x+\frac{y}{9+y^2}x^2+\cdots\]
is convergent if \(x<1\), whatever \(y\) may be. So \(f(y)\) is a continuous function of \(y\). If, for example, \(y\) converges to \(\frac{1}{0}\), \(f(y)\) converges to zero. If instead \(x=1\), the series is still convergent, but as the values of \(y\) increase, \(f(y)\) then converges to \(\frac{\pi}{2}\), not to zero.

\emph{Remark} I. If a series
\[\varphi_0(y)+\varphi_1(y).x+\varphi_2(y).x^2+\cdots+\varphi_n(y).x^n+\cdots\]
is convergent for \(x<\alpha\) and \(y<\beta\), the following series is not always convergent:
\[A_0+A_1.x+A_2.x^2+\cdots+A_n.x^n+\cdots.\]
\NFolio{II}{203}For example,
\[\frac{\sin ay}{y}+\frac{\sin a^2y}{y}x+\cdots+\frac{\sin a^{n+1}y}{y}x^n+\cdots\]
is convergent if \(x<1\), \(y>0\); the series
\[A_0+A_1x+\cdots\quad\text{or}\quad a+a^2x+\cdots+a^{n+1}x^n+\cdots\]
is divergent if \(ax>1\).

\emph{Remark} II. \(\operatorname*{Lim.}_{y=\beta-\omega}[\varphi_0(y)+\varphi_1(y).x+\cdots+\varphi_n(y).x^n+\cdots]\) can be finite without the series \(A_0+A_1x+\cdots+A_nx^n+\cdots\) being convergent; for example,
\[\begin{aligned}1+a+\cdots+a^y&-[1+2a+\cdots+(y+1)a^y].x+\left(1+3a+\cdots+\frac{(y+1)(y+2)}{2}a^y\right)x^2-\cdots\\ &=\frac{1}{1+x}+\frac{a}{(1+x)^2}+\cdots+\frac{a^y}{(1+x)^{y+1}},\quad\operatorname*{lim.}_{y=\frac{1}{0}}(fy)=\frac{1}{1+x-a}.\end{aligned}\]

We saw that
\[\operatorname*{lim.}_{x=\beta\pm\omega}(a_0+a_1x+a_2x^2+\cdots)=a_0+a_1\beta+a_2\beta^2+a_3\beta^3+\cdots\]
if the last series is convergent. I say that if \(a_nx^n\) is eventually positive, then
\[P=\operatorname*{lim.}_{x=\alpha-\omega}(a_0+a_1x+\cdots)=\frac{1}{0}\]
if \(a_0+a_1\alpha+a_2\alpha^2+\cdots\) is divergent.

[Let]
\[R=\operatorname*{lim.}_{x=\alpha-\omega}(a_mx^m+a_{m+1}x^{m+1}+a_{m+2}x^{m+2}+\cdots+a_{m+n}x^{m+n}),\]
where \(a_m, a_{m+1},\ldots\) are positive, [and let]
\[\begin{gathered}(\alpha-\omega)^n=\alpha^n\delta,\\ \omega=\alpha\left(1-\sqrt[n]{\delta}\right).\end{gathered}\]
[We then have]
\[\begin{aligned}R&=a_m\alpha^m\delta^{\frac{m}{n}}+a_{m+1}\alpha^{m+1}\delta^{\frac{m+1}{n}}+\cdots+a_{m+n}\alpha^{m+n}.\delta^{\frac{m}{n}+1},\\ R&>(a_m\alpha^m+a_{m+1}\alpha^{m+1}+\cdots+a_{m+n}\alpha^{m+n})\delta^{\frac{m}{n}+1},\end{aligned}\]
so etc.

\ShortRule
\NFolio{II}{204}Let
\[\begin{aligned}fx=(a_0^{(0)}+a_1^{(0)}x+a_2^{(0)}x^2+\cdots)&+(a_0^{(1)}+a_1^{(1)}x+a_2^{(1)}x^2+\cdots)+\cdots\\ &+(a_0^{(n)}+a_1^{(n)}x+a_2^{(n)}x^2+\cdots)+\cdots\end{aligned}\]
be a series convergent if \(x<1\).

Let
\[\begin{aligned}A_0&=\operatorname*{lim.}_{n=\frac{1}{0}}(a_0^{(0)}+a_0^{(1)}+a_0^{(2)}+\cdots+a_0^{(n)}),\\ A_1&=\operatorname*{lim.}_{n=\frac{1}{0}}(a_1^{(0)}+a_1^{(1)}+a_1^{(2)}+\cdots+a_1^{(n)})\quad\text{etc.}\end{aligned}\]
We then have
\[fx=A_0+A_1x+A_2x^2+\cdots+A_mx^m+\cdots\]
if the last series is convergent.

[Set]
\[f_nx=A_0^{(n)}+A_1^{(n)}x+\cdots+A_m^{(n)}x^m+\cdots,\]
so
\[fx=A_0+A_1x+\cdots+A_mx^m+\cdots.\]

\ShortRule
Expansion of \(f(x+\omega)\) in powers of \(\omega\).
\[\begin{aligned}f(x+\omega)&=a_0+a_1(x+\omega)+a_2(x+\omega)^2+\cdots,\quad x+\omega<1;\\ f(x+\omega)&=a_0+(a_1x+a_1\omega)+(a_2x^2+2a_2x\omega+a_2\omega^2)+\cdots,\end{aligned}\]
so
\[f(x+\omega)=a_0+a_1x+a_2x^2+\cdots+(a_1+2a_2x+\cdots)\omega+\cdots,\]
that is,
\[f(x+\omega)=fx+\frac{f'x}{1}\omega+\frac{f''x}{1.2}\omega^2+\cdots,\]
if this series is convergent. Now it always is. We have
\[\begin{gathered}\frac{f^nx}{1.2\ldots n}=a_n+(n+1)a_{n+1}x+\frac{(n+1)(n+2)}{1.2}a_{n+2}x^2+\cdots,\\ x_1^n\frac{f^nx}{1.2.3\ldots n}=x_1^na_n+(n+1)a_{n+1}x_1^{n+1}x_2+\frac{(n+1)(n+2)}{1.2}a_{n+2}x_1^{n+2}x_2^2+\cdots,\\ x+\omega=x_1,\quad x_1<1,\end{gathered}\]
\NFolio{II}{205}\[\begin{gathered}x=x_1x_2,\quad x_2<1,\\ x_1^n\frac{f^nx}{1.2\ldots n}<v_n\frac{1}{(1-x_2)^{n+1}},\\ \omega^n\frac{f^nx}{1.2\ldots n}<v_n\frac{\omega^n}{x_1^n(1-x_2)^{n+1}}=v_n\left(\frac{\omega}{x_1-x_1x_2}\right)^n\frac{1}{1-x_2}=\frac{v_n}{1-x_2}\\ \operatorname*{lim.}_{n=\frac{1}{0}}\left\{\frac{\omega^nf^nx}{1.2\ldots n}\right\}=\text{zero},\quad\text{so etc.}\end{gathered}\]

\PaperStart{II-17}{2}{II, XVII. The transcendental functions ∫y dx}{1}
\NFolio{II}{206}\PaperNo{XVII.}
\PaperTitle{Memoir on the transcendental functions of the form $\int y dx$, where $y$ is an algebraic function of $x$}
\ShortRule
\Head{\SecMark{II-17-s3}{§ 1. On the form of the most general possible relation among any number of integrals of the form ∫y dx.}§ 1.}
\Head{\emph{On the form of the most general possible relation among any number of integrals of the form \(\int y dx\).}}
Let \(\int y_1dx\), \(\int y_2dx\), \(\ldots \int y_\mu dx\) be any number of integrals, and suppose that the following equation holds among these functions:
\[\varphi\left(\int y_1dx, \int y_2dx, \ldots \int y_\mu dx, x\right)=0=R,\]
where \(\varphi\) denotes an integral function of \(\int y_1dx\), \(\int y_2dx\), \(\ldots\) and of any number of algebraic functions.

Differentiating gives
\[R'=\varphi'(r_1).y_1+\varphi'(r_2)y_2+\cdots+\varphi'(r_\mu)y_\mu+\varphi'(x)=0.\]

We may suppose that \(R=0\) is irreducible with respect to \(r_\mu\); then we have
\[\begin{gathered} R=r_\mu^k+Pr_\mu^{k-1}+P_1r_\mu^{k-2}+\cdots=0, \\ R'=r_\mu^{k-1}(ky_\mu+P')+[(k-1)Py_\mu+P_1']r_\mu^{k-2}+\cdots=0, \\ ky_\mu+P'=0, \\ \int y_\mu dx=-\frac{1}{k}.P=r_\mu, \end{gathered}\]
so
\[k=1, \quad R=r_\mu+P=0.\]
\NFolio{II}{207}\[\begin{aligned} P={}&\sum\frac{S_k}{(r_{\mu-1}+t_k)^k}+\sum v_kr_{\mu-1}^k, \\ P'={}&\sum\left(-\frac{kS_k(y_{\mu-1}+t_k')}{(r_{\mu-1}+t_k)^{k+1}}+\frac{S_k'}{(r_{\mu-1}+t_k)^k}\right) \\ &+\sum(v_k'r_{\mu-1}^k+k.v_k.r_{\mu-1}^{k-1}y_{\mu-1})=-y_\mu, \end{aligned}\]
so
\[\begin{gathered} S_k=0, \\ y_\mu+v_k'r_{\mu-1}^k+(kv_ky_{\mu-1}+v'_{k-1})r_{\mu-1}^{k-1}+\cdots=0,\end{gathered}\]
and from this,
\[\begin{gathered} v_k'=0; \quad kv_ky_{\mu-1}+v'_{k-1}=0, \quad \text{unless} \quad k=1. \\ kv_k\int y_{\mu-1}dx+v_{k-1}=C, \\ kv_k.r_{\mu-1}+v_{k-1}=C, \end{gathered}\]
which is impossible. So
\[k=1, \quad \text{and} \quad P=v_1r_{\mu-1}+P_1.\]

Thus
\[\begin{gathered} R=r_\mu+P=0, \\ P=v_{\mu-1}r_{\mu-1}+P_1, \\ P_1=v_{\mu-2}r_{\mu-2}+P_2, \\ \Dots.\end{gathered}\]
In general we therefore have
\[r_\mu+v_{\mu-1}.r_{\mu-1}+v_{\mu-2}.r_{\mu-2}+\cdots+v_1.r_1+v_0=0,\]
where \(v_1\), \(v_2\ldots v_{\mu-1}\) are constants. So finally:

\emph{Theorem} I.
\[c_1\int y_1dx+c_2\int y_2dx+c_3\int y_3dx+\cdots+c_\mu\int y_\mu dx=P,\]
where \(P\) is an algebraic function of \(x\).

Let
\[P^k+R_1P^{k-1}+\cdots=0\]
be irreducible, with \(R_1\) and so on rational functions of
\[x, y_1, y_2, y_3, \ldots y_\mu.\]
We have
\[\begin{gathered} (kdP+dR_1)P^{k-1}+[(k-1)R_1dP+dR_2]P^{k-2}+\cdots=0; \\ \frac{dP}{dx}=c_1y_1+c_2y_2+c_3y_3+\cdots, \end{gathered}\]
\NFolio{II}{208}\[\begin{gathered} kdP+dR_1=0, \\ P=-\frac{R_1}{k}+C, \end{gathered}\]
and hence \(k=1\), \(P=-R_1\). Thus:

\emph{Theorem} II.
\[c_1\int y_1dx+c_2\int y_2dx+\cdots+c_\mu\int y_\mu dx=P,\]
where \(P\) is a rational function of \(x\), \(y_1\), \(y_2\), \(y_3\), \(\ldots y_\mu\).

\Head{\SecMark{II-17-s12}{§ 2. Find the most general possible relation among the integrals ∫y1dx; ∫y2dx; …∫yμdx; log v1; log v2; …log vm.}§ 2.}
\Head{\emph{Find the most general possible relation among the integrals \(\int y_1dx\); \(\int y_2dx\); \(\ldots \int y_\mu dx\); \(\log v_1\); \(\log v_2\); \(\ldots \log v_m\).}}
First we must have
\[c_1\int y_1dx+c_2\int y_2dx+\cdots+c_\mu\int y_\mu dx=P+a_1\log v_1+a_2\log v_2+\cdots+a_m\log v_m,\]
where
\[P=\text{rat. func.}(x, y_1, y_2, \ldots y_\mu, v_1, v_2, \ldots v_m).\]

Suppose \(v_m\) is an algebraic function of order \(n\) of the quantities \(x\), \(y_1\), \(y_2\), \(\ldots y_\mu\), \(v_1\), \(v_2\), \(\ldots v_{m-1}\), and let \(v_m'\), \(v_m''\), \(\ldots v_m^{(n)}\) be its \(n\) values. We have
\[c_1y_1+c_2y_2+\cdots+c_\mu y_\mu=\text{rat. func.}(x, y_1, y_2, \ldots y_\mu, v_1\ldots v_{m-1}, v_m),\]
an equation that holds for each of the values of \(v_m\), so
\[\begin{aligned} c_1\int y_1dx+c_2\int y_2dx+\cdots+c_\mu\int y_\mu dx=\frac{1}{n}(P'+P''+\cdots+P^{(n)}) \\ +a_1\log v_1+\cdots+a_{m-1}\log v_{m-1}+\frac{1}{n}a_m\log(v_m'v_m''\ldots v_m^{(n)}). \end{aligned}\]
In general:

\emph{Theorem} III.
\[c_1\int y_1dx+c_2\int y_2dx+\cdots+c_\mu\int y_\mu dx=P+\alpha_1\log t_1+\alpha_2\log t_2+\cdots+\alpha_m\log t_m,\]
where \(P\), \(t_1\), \(\ldots t_m\) are rational functions of \(x\), \(y_1\), \(y_2\), \(\ldots y_\mu\).

\emph{Theorem} IV.
\[\begin{aligned} \int\psi_1(x,y_1)dx+\int\psi_2(x,y_2)dx+\cdots+\int\psi_\mu(x,y_\mu)dx \\ =P+\alpha_1\log t_1+\alpha_2\log t_2+\cdots+\alpha_m\log t_m. \end{aligned}\]

\NFolio{II}{209}\emph{Theorem} V. If it is possible to express \(\int\psi(x,y)dx\) by an algebraic function of \(x\), \(y\), \(\log v_1\), \(\log v_2\ldots \log v_m\), we can always express the same integral as follows:
\[\int\psi(x,y)dx=P+\alpha_1\log t_1+\alpha_2\log t_2+\cdots+\alpha_m\log t_m.\]

\emph{Theorem} VI. Suppose that
\[\int\psi(x,y)dx+\int\psi_1(x,y_1)dx=R\]
and that it is impossible to have \(f(y,y_1,x)=0\). I say that
\[\int\psi(x,y)dx=R_1, \quad \int\psi_1(x,y_1)dx=R_2.\]
For
\[\psi(x,y)+\psi_1(x,y_1)=\frac{dR}{dx},\]
an equation that must hold if we replace \(y_1\) by any of the values of this function, \(y_1'\), \(y_1''\), \(\ldots y_1^{(n)}\), so
\[\begin{aligned} n.\psi(x,y)dx+[\psi_1(x,y_1')+\psi_1(x,y_1'')+\cdots+\psi_1(x,y_1^{(n)})]dx \\ =d(R'+R''+\cdots+R^{(n)}), \end{aligned}\]
and hence
\[\int\psi(x,y)dx=\frac{1}{n}(R'+R''+\cdots+R^{(n)})-\int f(x)dx=R_1.\]
It follows that
\[\int\psi_1(x,y_1)dx=R-R_1=R_2.\]

\emph{Theorem} VII. Let
\[y=p_0+p_1s^{-\frac{1}{n}}+p_2s^{-\frac{2}{n}}+\cdots+p_{n-1}s^{-\frac{n-1}{n}},\]
where \(p_0\), \(p_1\), \(\ldots p_{n-1}\), \(s\) are any algebraic functions such that it is impossible to express \(s^{\frac{1}{n}}\) rationally in \(p_0\), \(p_1\), \(\ldots p_{n-1}\), \(s\). I say that
\[\int ydx=R\]
implies the following:
\[\int p_0dx=R_0, \quad \int\frac{p_1dx}{s^{\frac{1}{n}}}=R_1, \quad \int\frac{p_2dx}{s^{\frac{2}{n}}}=R_2, \ldots \int\frac{p_{n-1}dx}{s^{\frac{n-1}{n}}}=R_{n-1}.\]
For, having
\[ydx=dR=df(s^{\frac{1}{n}})=\psi(s^{\frac{1}{n}})dx,\]
we must have at the same time \NFolio{II}{210}\[\begin{gathered} df(\alpha s^{\frac{1}{n}})=\psi(\alpha s^{\frac{1}{n}})dx, \\ df(\alpha^2s^{\frac{1}{n}})=\psi(\alpha^2s^{\frac{1}{n}})dx, \\ \Dots \\ df(\alpha^{n-1}s^{\frac{1}{n}})=\psi(\alpha^{n-1}s^{\frac{1}{n}})dx, \end{gathered}\]
so
\[\begin{aligned} &R_0+R_1+R_2+\cdots+R_{n-1}=f(s^{\frac{1}{n}}), \\ &R_0+\alpha^{-1}R_1+\alpha^{-2}R_2+\cdots+\alpha^{-(n-1)}R_{n-1}=f(\alpha s^{\frac{1}{n}}), \\ &\Dots \\ &R_0+\alpha^{-(n-1)}R_1+\alpha^{-2(n-1)}R_2+\cdots+\alpha^{-(n-1)^2}R_{n-1}=f(\alpha^{n-1}s^{\frac{1}{n}}), \end{aligned}\]
and hence
\[nR_m=f(s^{\frac{1}{n}})+\alpha^mf(\alpha s^{\frac{1}{n}})+\cdots+\alpha^{m(n-1)}f(\alpha^{n-1}s^{\frac{1}{n}})\]
and
\[\int\frac{p_mdx}{s^{\frac{m}{n}}}=\frac{1}{n}[f(\sqrt[n]{s})+\alpha^mf(\alpha\sqrt[n]{s})+\cdots+\alpha^{(n-1)m}f(\alpha^{n-1}\sqrt[n]{s})].\]
The rational and logarithmic function \(f\) can have any form.
\[\Dots\]

\Head{\SecMark{II-17-s21}{§ 5. On integrals of the form y=∫f(x, √(R1), √(R2), …√(Rn))dx.}§ 5.}
\Head{\emph{On integrals of the form \(y=\int f(x, \sqrt[m_1]{R_1}, \sqrt[m_2]{R_2}, \ldots \sqrt[m_n]{R_n})dx\).}}
We may first suppose
\[y=\int f[x, (x-a_1)^{\frac{1}{m_1}}, (x-a_2)^{\frac{1}{m_2}}, \ldots (x-a_n)^{\frac{1}{m_n}}]dx,\]
and from this we get
\[y=\int\sum\frac{pdx}{(x-a_1)^{\frac{k_1}{m_1}}(x-a_2)^{\frac{k_2}{m_2}}\ldots(x-a_n)^{\frac{k_n}{m_n}}},\]
where \(\frac{k_1}{m_1}\), \(\frac{k_2}{m_2}\), \(\frac{k_3}{m_3}\), \(\ldots\) are less than unity and written in lowest terms, and \(p\) is a rational function. From this we get
\[\int dx.p.(x-a_1)^{-\frac{k_1}{m_1}}(x-a_2)^{-\frac{k_2}{m_2}}\ldots(x-a_n)^{-\frac{k_n}{m_n}}=P.\]

\NFolio{II}{211}1. \(P\) an algebraic function.

Then we have
\[P=v(x-a_1)^{1-\frac{k_1}{m_1}}(x-a_2)^{1-\frac{k_2}{m_2}}\ldots(x-a_n)^{1-\frac{k_n}{m_n}},\]
where \(v\) is rational.

From this we get
\[\begin{aligned} &\frac{dP}{P}=\frac{dv}{v}+\frac{\left(1-\frac{k_1}{m_1}\right)dx}{x-a_1}+\frac{\left(1-\frac{k_2}{m_2}\right)dx}{x-a_2}+\cdots+\frac{\left(1-\frac{k_n}{m_n}\right)dx}{x-a_n}, \\ &\frac{dP}{P}=\frac{dv(x-a_1)(x-a_2)\ldots(x-a_n)+v(A_0+A_1x+\cdots+A_{n-1}x^{n-1})dx}{v(x-a_1)(x-a_2)\ldots(x-a_n)}, \\ &\frac{dP}{P}=\frac{pdx}{v(x-a_1)\ldots(x-a_n)}, \\ &p=v(A_0+A_1x+\cdots+A_{n-1}x^{n-1})+\frac{dv}{dx}(x-a_1)(x-a_2)\ldots(x-a_n). \end{aligned}\]

A) \(v=x^m\).
\[\begin{aligned} p={}&x^m(A_0+A_1x+\cdots+A_{n-1}x^{n-1}) \\ &+mx^{m-1}(B_0+B_1x+\cdots+B_{n-1}x^{n-1}+x^n), \\ p={}&mB_0x^{m-1}+(A_0+mB_1)x^m+(A_1+mB_2)x^{m+1}+\cdots \\ &\cdots+(A_{n-1}+m)x^{n+m-1}. \end{aligned}\]
\[\begin{gathered} \int x^\mu dx.(x-a_1)^{-\frac{k_1}{m_1}}\ldots(x-a_n)^{-\frac{k_n}{m_n}}=R_\mu, \\ \begin{aligned} x^m\left\{(x-a_1)^{1-\frac{k_1}{m_1}}\ldots(x-a_n)^{1-\frac{k_n}{m_n}}\right\}={}&mB_0R_{m-1}+(A_0+mB_1)R_m+\cdots \\ &\cdots+(A_{n-1}+m)R_{n+m-1}. \end{aligned} \end{gathered}\]
\(A_{n-1}=n-\left(\frac{k_1}{m_1}+\frac{k_2}{m_2}+\cdots+\frac{k_n}{m_n}\right)\) is positive, so \(A_{n-1}+m\) is never zero. Consequently we have
\[\begin{aligned} R_{m+n-1}={}&\frac{1}{m+A_{n-1}}x^m(x-a_1)^{1-\frac{k_1}{m_1}}\ldots(x-a_n)^{1-\frac{k_n}{m_n}} \\ &-\frac{mB_0}{m+A_{n-1}}.R_{m-1}-\cdots-\frac{A_{n-2}+mB_{n-1}}{A_{n-1}+m}R_{m+n-2}. \end{aligned}\]

We can therefore express
\[R_{m+n-1} \quad \text{in terms of} \quad R_0, R_1, R_2, \ldots R_{n-2}.\]

\NFolio{II}{212}B) \(v=\frac{1}{(x-\alpha)^m}\).
\[\begin{gathered} p=\frac{A_0+A_1x+\cdots+A_{n-1}x^{n-1}}{(x-\alpha)^m}-\frac{m(B_0+B_1x+\cdots+B_{n-1}x^{n-1}+x^n)}{(x-\alpha)^{m+1}}, \\ A_0+A_1x+\cdots+A_{n-1}x^{n-1}=\varphi x, \\ B_0+B_1x+\cdots+x^n=fx, \\ \varphi x=\varphi\alpha+(x-\alpha)\varphi'\alpha+(x-\alpha)^2\frac{\varphi''\alpha}{2}+\cdots+(x-\alpha)^{n-1}\frac{\varphi^{(n-1)}\alpha}{1.2\ldots(n-1)}, \\ fx=f\alpha+(x-\alpha)f'\alpha+(x-\alpha)^2\frac{f''\alpha}{2}+\cdots+(x-\alpha)^n\frac{f^n\alpha}{1.2\ldots n}, \\ \begin{aligned} &p=\frac{\varphi x}{(x-\alpha)^m}-\frac{mfx}{(x-\alpha)^{m+1}}= \\ &-\frac{mf\alpha}{(x-\alpha)^{m+1}}+\frac{\varphi\alpha-mf'\alpha}{(x-\alpha)^m}+\frac{\varphi'\alpha-\frac{mf''\alpha}{2}}{(x-\alpha)^{m-1}}+\cdots+\frac{\frac{\varphi^{(n-1)}\alpha}{1.2\ldots(n-1)}-m\frac{f^{(n)}\alpha}{1.2\ldots n}}{(x-\alpha)^{m-n+1}}. \end{aligned} \end{gathered}\]

Let
\[\int\frac{dx}{(x-\alpha)^\mu}(x-a_1)^{-\frac{k_1}{m_1}}\ldots(x-a_n)^{-\frac{k_n}{m_n}}=S_\mu.\]
We then have
\[\begin{aligned} \frac{(x-a_1)^{1-\frac{k_1}{m_1}}\ldots(x-a_n)^{1-\frac{k_n}{m_n}}}{(x-\alpha)^m}={}&-mf\alpha.S_{m+1}+(\varphi\alpha-mf'\alpha)S_m+\cdots \\ &+\left(\frac{\varphi^{(n-1)}\alpha}{1.2\ldots(n-1)}-\frac{mf^{(n)}\alpha}{1.2\ldots n}\right).S_{m-n+1}. \end{aligned}\]
So, unless \(f\alpha=0\), we can express \(S_{m+1}\) in terms of \(S_m\), \(S_{m-1}\), \(S_{m-2}\), \(\ldots S_1\); \(R_0\), \(R_1\), \(\ldots R_{n-2}\), and hence
\[S_{m+1} \quad \text{in terms of} \quad S_1, R_0, R_1, \ldots R_{n-2}.\]
If \(f\alpha=0\), we have, for example, \(\alpha=a_1\). So, unless \(\varphi\alpha-mf'\alpha=0\), we can express \(S_m\) in terms of \(S_{m-1}\), \(\ldots S_1\), \(R_0\), \(R_1\), \(\ldots R_{n-2}\), and hence
\[S_m \quad \text{in terms of} \quad R_0, R_1\ldots R_{n-2}.\]
Now we have
\[\begin{aligned} &fx=(x-a_1)(x-a_2)\ldots(x-a_n), \\ &\varphi x=\left(1-\frac{k_1}{m_1}\right)(x-a_2)\ldots(x-a_n)+(x-a_1).t, \end{aligned}\]
so \NFolio{II}{213}\[\begin{gathered} \varphi a_1=\left(1-\frac{k_1}{m_1}\right)(a_1-a_2)\ldots(a_1-a_n), \\ f'(a_1)=(a_1-a_2)\ldots(a_1-a_n). \end{gathered}\]
Thus
\[\varphi a_1-mf'a_1=\left(1-\frac{k_1}{m_1}-m\right)(a_1-a_2)\ldots(a_1-a_n),\]
which can never become equal to zero. So etc.

Suppose now that
\[\begin{aligned} c_0R_0+c_1R_1+\cdots+c_{n-2}R_{n-2}+\varepsilon_1t_1+\varepsilon_2t_2+\cdots+\varepsilon_\mu t_\mu \\ =v(x-a_1)^{1-\frac{k_1}{m_1}}\ldots(x-a_n)^{1-\frac{k_n}{m_n}}, \end{aligned}\]
where
\[t_\mu=\int\frac{dx}{(x-\alpha_\mu)}(x-a_1)^{-\frac{k_1}{m_1}}\ldots.\]
We then have
\[\begin{gathered} c_0+c_1x+\cdots+c_{n-2}x^{n-2}+\frac{\varepsilon_1}{x-\alpha_1}+\frac{\varepsilon_2}{x-\alpha_2}+\cdots+\frac{\varepsilon_\mu}{x-\alpha_\mu} \\ =v(A_0+A_1x+\cdots+A_{n-1}x^{n-1})+\frac{dv}{dx}(B_0+B_1x+\cdots+B_{n-1}x^{n-1}+x^n). \\ v=r(x-\beta)^{-\nu}, \\ \frac{dv}{dx}=\frac{dr}{dx}(x-\beta)^{-\nu}-\nu r(x-\beta)^{-\nu-1}, \\ (x-\beta)^{\nu+1}\frac{dv}{dx}=(x-\beta)\frac{dr}{dx}-\nu r, \\ \left(c_0+c_1x+\cdots+\frac{\varepsilon_1}{x-\alpha_1}+\cdots\right)(x-\beta)^{\nu+1}=r(x-\beta)\varphi x+\left(\frac{dr}{dx}(x-\beta)-\nu r\right)fx. \end{gathered}\]
\(x-\beta=0\), \(f(x)=0\), impossible. So \(v\) is an integral function, but this too is impossible. We therefore conclude that the integrals
\[t_1, t_2, \ldots t_\mu, R_0, R_1, R_2, \ldots R_{n-2}\]
are irreducible to one another.
\[(c_0R_0+c_1R_1+\cdots+c_{n-2}R_{n-2}+\varepsilon_1t_1+\varepsilon_2t_2+\cdots+\varepsilon_\mu t_\mu)\]
is therefore always a transcendental function.

We see that the number of transcendental functions contained in the integral is independent of the values of the numbers.
\[\Dots\]

\ShortRule
\NFolio{II}{214}\Head{\emph{Reduction of the integrals \(R_0\), \(R_1\), \(\ldots R_{n-2}\), \(S_1\) by means of logarithmic and algebraic functions.}}
Let
\[\begin{gathered} c_0R_0+c_1R_1+\cdots+c_{n-2}R_{n-2}+\varepsilon_1t_1+\varepsilon_2t_2+\cdots+\varepsilon_\mu t_\mu \\ =P+\alpha_1\log v_1+\alpha_2\log v_2+\cdots+\alpha_m\log v_m \\ =r_0+r_1\lambda_1+r_2\lambda_2+\cdots+r_{\nu-1}\lambda_{\nu-1}+\sum\alpha\log(s_0+s_1\lambda_1+s_2\lambda_2+\cdots+s_{\nu-1}\lambda_{\nu-1}) \\ =\int\frac{fx.dx}{\lambda_1} \\ (x-a_1)^{\frac{k_1}{m_1}}\ldots(x-a_n)^{\frac{k_n}{m_n}}=\lambda \\ \lambda=R^{\frac{1}{\nu}} \\ \lambda_1, \lambda_2, \ldots \lambda_{\nu-1} \\ \omega^\nu-1=0, \end{gathered}\]
with roots
\[\begin{gathered} 1, \omega, \omega^2, \ldots \omega^{\nu-1}. \\ \sum r_k\lambda_k+\sum\alpha\log(\sum s_k\lambda_k)=\int\frac{fx.dx}{\lambda_1}, \\ \sum r_k\lambda_k\omega^k+\sum\alpha\log(\sum s_k\lambda_k\omega^k)=\frac{1}{\omega}\int\frac{fx.dx}{\lambda_1}, \\ \sum r_k\lambda_k\omega^{2k}+\sum\alpha\log(\sum s_k\lambda_k\omega^{2k})=\frac{1}{\omega^2}\int\frac{fx.dx}{\lambda_1}, \\ \Dots \\ \sum r_k\lambda_k\omega^{(\nu-1)k}+\sum\alpha\log(\sum s_k\lambda_k\omega^{(\nu-1)k})=\frac{1}{\omega^{\nu-1}}\int\frac{fx.dx}{\lambda_1}. \\ \sum r_k\lambda_k(1+\omega^{k+1}+\omega^{2k+2}+\cdots+\omega^{(\nu-1)(k+1)})+\sum\alpha\sum\omega^{k'}\log(\sum s_k\lambda_k\omega^{k'k})=\nu\int\frac{fx.dx}{\lambda_1}. \\ \nu r_{\nu-1}\lambda_{\nu-1}+\sum\alpha\sum\omega^{k'}\log[\sum(s_k\lambda_k\omega^{k'k})]=\nu\int\frac{fx.dx}{\lambda_1}. \end{gathered}\]
\NFolio{II}{215}\[\begin{gathered} \begin{aligned} \int\frac{fx.dx}{\lambda_1}={}&\log(s_0+s_1\lambda_1+s_2\lambda_2+\cdots+s_{\nu-1}\lambda_{\nu-1}) \\ &+\omega\log(s_0+\omega s_1\lambda_1+\omega^2s_2\lambda_2+\cdots+\omega^{\nu-1}s_{\nu-1}\lambda_{\nu-1}) \\ &+\omega^2\log(s_0+\omega^2s_1\lambda_1+\omega^4s_2\lambda_2+\cdots+\omega^{2\nu-2}s_{\nu-1}\lambda_{\nu-1}) \\ &+\Dots \\ &+\omega^{\nu-1}\log(s_0+\omega^{\nu-1}s_1\lambda_1+\omega^{2(\nu-1)}s_2\lambda_2+\cdots+\omega^{(\nu-1)^2}s_{\nu-1}\lambda_{\nu-1}) \end{aligned} \\ =\theta(x,\lambda_1)=\log\theta(\lambda_1)+\omega\log\theta(\omega\lambda_1)+\omega^2\log\theta(\omega^2\lambda_1)+\cdots+\omega^{\nu-1}\log\theta(\omega^{\nu-1}\lambda_1). \\ \frac{fx}{\lambda_1} \quad \text{of degree at most} \quad -1, \\ fx \quad \text{of degree at most} \quad (\delta\lambda_1-1), \end{gathered}\]
so:

Degree of \(fx\) at most \(E\left(\frac{k_1}{m_1}+\frac{k_2}{m_2}+\cdots+\frac{k_n}{m_n}\right)-1\).
\[\begin{gathered} \theta(\lambda_1).\theta(\omega\lambda_1).\theta(\omega^2\lambda_1)\ldots\theta(\omega^{\nu-1}\lambda_1)=Fx, \\ Fx=(x-\beta_1)(x-\beta_2)\ldots(x-\beta_\mu), \\ fx=\frac{\varphi x}{Fx}=p+\sum\frac{M}{x-\beta}, \\ \frac{1}{\lambda_1}\left(p+\sum\frac{M}{x-\beta}\right)=\frac{d\theta(\lambda_1)}{\theta\lambda_1}+\omega\frac{d\theta(\omega\lambda_1)}{\theta(\omega\lambda_1)}+\cdots+\omega^{\nu-1}\frac{d\theta(\omega^{\nu-1}\lambda_1)}{\theta(\omega^{\nu-1}\lambda_1)}. \\ \lambda_1=\psi x, \\ \theta(\omega^k\psi\beta)=0. \\ \frac{x-\beta}{\psi x}\left(p+\sum\frac{M}{x-\beta}\right)=(x-\beta)\left\{\frac{d\theta(\psi x)}{\theta(\psi x)}+\omega\frac{d\theta(\omega\psi x)}{\theta(\omega\psi x)}+\cdots+\omega^{\nu-1}\frac{d\theta(\omega^{\nu-1}\psi x)}{\theta(\omega^{\nu-1}\psi x)}\right\}. \end{gathered}\]

If we set \(x=\beta\), we have, unless \(\psi\beta=0\),
\[\frac{M}{\psi\beta}=\frac{\omega^k(x-\beta)d\theta(\omega^k\psi x)}{\theta(\omega^k\psi x)}=\frac{\omega^kd\theta(\omega^k\psi x)+\omega^k(x-\beta)d^2\theta(\omega^k\psi x)}{d\theta(\omega^k\psi x)},\]
so
\[M=\omega^k\psi(\beta).\]
Thus, if
\[\theta(\omega^{\varepsilon_1}\psi\beta_1)=0, \quad \theta(\omega^{\varepsilon_2}\psi\beta_2)=0, \ldots \theta(\omega^{\varepsilon_\mu}\psi\beta_\mu)=0,\]
we have
\[M_1=\omega^{\varepsilon_1}\psi(\beta_1), \quad M_2=\omega^{\varepsilon_2}\psi(\beta_2), \ldots M_\mu=\omega^{\varepsilon_\mu}\psi(\beta_\mu),\]
\NFolio{II}{216}and hence
\[\theta(x,\lambda_1)=\int\frac{pdx}{\lambda_1}+\omega^{\varepsilon_1}\psi(\beta_1).\Pi(\beta_1)+\omega^{\varepsilon_2}\psi(\beta_2).\Pi(\beta_2)+\cdots+\omega^{\varepsilon_\mu}\psi(\beta_\mu).\Pi(\beta_\mu).\]

It remains to determine the integral function \(p\). Let
\[\frac{\varphi x}{Fx}=p+\sum\frac{M}{x-\beta}=c_0+c_1x+c_2x^2+\cdots+c_kx^k+\sum\frac{M}{x-\beta}.\]
\[\Dots\]

\PaperStart{II-18}{2}{II, XVIII. On the algebraic solution of equations}{1}
\NFolio{II}{217}\PaperNo{XVIII.}
\PaperTitle{On the algebraic solution of equations}
\ShortRule
One of the most interesting problems in algebra is the algebraic solution of equations. So we find that almost every mathematician of distinction has dealt with this subject. The general expression for the roots of equations of the first four degrees was found without difficulty. A uniform method of solving these equations was discovered, and it was thought that it could be applied to an equation of any degree; but for all the efforts of a Lagrange and of other distinguished mathematicians, the goal could not be reached. This led people to suspect that it was impossible to solve the general equations algebraically; but there was no deciding the question, since the method they had adopted could lead to certain conclusions only if the equations were solvable. In fact, they set out to solve the equations without knowing whether it was possible. They might well have found the solution, though there was no certainty of it; but if by bad luck the solution was impossible, they could have looked for it for an eternity and never found it. To be sure of getting somewhere in this matter, then, we must take another route. We must put the problem in a form in which it can always be solved, and this can always be done with any problem whatever. Instead of asking for a relation when we do not know whether it exists or not, we must ask whether such a relation is possible at all. For example, in integral calculus, instead of trying to integrate differential formulas by a kind of groping and guesswork, we should ask whether they can be integrated in this or that way. \NFolio{II}{218}When a problem is put this way, its very statement contains the germ of the solution and shows what route to take; and I believe there are few cases in which we do not arrive at propositions of some importance, even when the calculations are too complicated for us to answer the question completely. This method is unquestionably the only scientific one, because it is the only one we know in advance can lead to the intended goal. What has kept it from being much used in mathematics is the \emph{extreme complication} it seems to be subject to in most problems, especially when they have some generality; but in many cases this complication is only apparent and vanishes at the very outset. I have treated several branches of analysis in this way, and although I have often set myself problems that were beyond my powers, I have nevertheless arrived at a great many general results that shed a great deal of light on the nature of the quantities that mathematics seeks to understand. It is above all in integral calculus that this method is easy to apply. On another occasion I will give the results I have reached in these investigations and the procedure that led me to them. In this memoir I will treat the problem of the algebraic solution of equations in all its generality. The first and, if I am not mistaken, the only mathematician before me to try to prove that the general equations cannot be solved algebraically is Ruffini; but his memoir is so complicated that it is very difficult to judge whether his reasoning is sound. It seems to me that his reasoning is not always satisfactory. I believe that the proof I gave in the first issue of this journal\Fn{Vol. I, \Go{en-f-I-66}{pp. 66}--87 of this edition.} leaves nothing to be desired in rigor; but it is not as simple as it could be. In trying to solve a more general problem, I have arrived at another proof, based on the same principles but simpler.

We know that every algebraic expression can satisfy an equation of higher or lower degree, depending on the particular nature of the expression. There are thus infinitely many particular equations that are algebraically solvable. This naturally gives rise to the following two problems, whose complete solution comprises the whole theory of the algebraic solution of equations, namely:

\NFolio{II}{219}1. Find all equations of any fixed degree that are algebraically solvable.

2. Decide whether a given equation is algebraically solvable or not.

This memoir is concerned with these two problems, and although we do not give their complete solution, we will nevertheless point out sure ways of reaching it. We can see that the two problems are closely connected, so that the solution of the first must lead to that of the second. At bottom, the two problems are the same. In the course of the investigation we will arrive at several general propositions about the solvability of equations and the form of their roots. It is these general properties that really make up the theory of equations as far as their algebraic solution is concerned, for it matters little to know whether an equation of a particular form is solvable or not. One such general property, for example, is that it is impossible to solve the general equations algebraically beyond the fourth degree.

For greater clarity we will first analyze the problem before us in a few words.

First, what does it mean to satisfy an algebraic equation algebraically? Before anything else, we must fix the meaning of this expression. When we are dealing with a general equation, all of whose coefficients can consequently be regarded as independent variables, solving such an equation must consist in expressing its roots as algebraic functions of the coefficients. In the ordinary sense of the word, these functions can contain any constant quantities, algebraic or not. We can add, if we like, the special condition that these constants must themselves be algebraic quantities; this would change the problem a little. In general, there are two different cases, according as the coefficients contain variable quantities or not. In the first case, the coefficients are \emph{rational functions} of a certain number of quantities \(x\), \(z\), \(z'\), \(z''\), etc., which include at least one independent variable \(x\). We suppose that the others are arbitrary functions of that variable. In this case we will say that the given equation can be satisfied algebraically if we can satisfy it by putting an algebraic function of \(x\), \(z\), \(z'\), \(z''\), etc. in place of the unknown. We will likewise say that the equation is algebraically solvable if we can express all the roots in this way. The expression for a root can, in this \NFolio{II}{220}case of variable coefficients, contain any constant quantities, algebraic or not.

In the second case, where we take the coefficients to be constant quantities, we may think of them as formed from other constant quantities by rational operations. Let us denote these latter quantities by \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\); we will say that the given equation can be satisfied algebraically if it is possible to express one or more roots in terms of \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) by algebraic operations. If we can express all the roots in this way, we will say that the equation is algebraically solvable; \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) can, for that matter, be any quantities, algebraic or not. In the particular case in which all the coefficients are rational, the equation can therefore be satisfied algebraically if one or more of its roots are algebraic quantities.

We have distinguished two kinds of equations, those that are algebraically solvable and those that can be satisfied algebraically. For we know that there are equations that have one or more algebraic roots, although we cannot assert that all their roots are algebraic.

With this settled, the natural way to solve our problem suggests itself from its statement: namely, we must substitute the most general algebraic expression for the unknown in the given equation and then see whether we can satisfy it in this way. For that we need the general expression for an algebraic quantity and for an algebraic function. So our first problem is this:

“Find the most general form of an algebraic expression.”

Once we have found this form, we will have the expression for an algebraic root of any equation whatever.

The first condition this algebraic expression has to meet is that it must satisfy an algebraic equation. Now, as we know, it can do so in all its generality. So the first condition takes care of itself. To see now whether the expression can be specialized so as to satisfy the given equation, we must find all the equations it can satisfy and then compare them with the given equation. So we have this problem:

“Find all possible equations that an algebraic function can satisfy.”

It is clear that the same algebraic function can satisfy infinitely many different equations. So when the given equation can be satisfied \NFolio{II}{221}algebraically, there are two cases: either this equation is the equation of lowest degree that the function can satisfy, or there must be another of the same form that it can satisfy, which is of lower degree and is the simplest. In the first case we will say that the equation is irreducible, and in the other that it is reducible. The problem before us thus breaks up into these two:

1. “Decide whether a given equation is reducible or not.”

2. “Decide whether an irreducible equation can be satisfied algebraically or not.”

Let us consider the second problem first. Since the given equation is irreducible, it will be the simplest equation that the algebraic expression we are looking for can satisfy. So to find out whether the given equation can be satisfied or not, we must find the equation of lowest degree that an algebraic expression can satisfy and then compare it with the given equation. This gives rise to the problem:

“Find the equation of lowest degree that an algebraic function can satisfy.”

Solving this problem will be the subject of a second section. We will then have all the irreducible equations that can be satisfied algebraically. The analysis leads to the following theorems:

1. “If an irreducible equation can be satisfied algebraically, it is at the same time algebraically solvable, and all the roots can be represented by the same expression by giving certain radicals in it all their values.”

2. “If an algebraic expression satisfies any equation, we can always put it in a form in which it still satisfies the equation when all the different radicals it is made up of are given every value they can take.”

3. “The degree of an algebraically solvable irreducible equation is necessarily the product of a certain number of the exponents of radicals that occur in the expression for the roots.”

Now that we have shown how to arrive, for any algebraic expression whatever, at the equation of lowest degree that it satisfies, the most natural course would be to form this equation and compare it with the given equation, but here we run into difficulties that seem insurmountable. For although we have given a general rule for forming the simplest equation in each particular case, this is a long way from giving us \NFolio{II}{222}the equation itself. And even if we managed to find it, how could we tell whether such complicated coefficients could in fact be equal to those of the given equation? But I reached the intended goal by taking another route, namely, by generalizing the problem.

First, once the equation is given, its degree is given too. So the first problem that presents itself is this:

“Find the most general algebraic expression that can satisfy an equation of given degree.”

We are naturally led to consider two cases, according as the degree of the equation is a prime number or not.

Although we have not given the complete solution of this problem, the natural course of the solution has nevertheless led to several general propositions, very remarkable in themselves, which have led to the solution of the problem we are concerned with. The most important of these propositions are the following:

1. “If an irreducible equation of prime degree \(\mu\) is algebraically solvable, its roots have the following form:
\[y=A+\sqrt[\mu]{R_1}+\sqrt[\mu]{R_2}+\cdots+\sqrt[\mu]{R_{\mu-1}},\]
where \(A\) is a rational quantity and \(R_1\), \(R_2\), \(\ldots R_{\mu-1}\) are the roots of an equation of degree \(\mu-1\).”

2. “If an irreducible equation whose degree is a \emph{power of a prime number} \(\mu^\alpha\) is algebraically solvable, one of two things must happen: either the equation can be decomposed into \(\mu^{\alpha-\beta}\) equations, each of degree \(\mu^\beta\), whose coefficients depend on equations of degree \(\mu^{\alpha-\beta}\); or we can express any one of the roots by the formula
\[y=A+\sqrt[\mu]{R_1}+\sqrt[\mu]{R_2}+\cdots+\sqrt[\mu]{R_\nu},\]
where \(A\) is a rational quantity and \(R_1\), \(R_2\), \(\ldots R_\nu\) are roots of one and the same equation of degree \(\nu\), this last number being at most \(\mu^\alpha-1\).”

3. “If an irreducible equation of degree \(\mu\), divisible by different prime numbers, is algebraically solvable, we can always decompose \(\mu\) into two factors \(\mu_1\) and \(\mu_2\) so that the given equation can be decomposed into \(\mu_1\) equations, each of degree \(\mu_2\), whose coefficients depend on equations of degree \(\mu_1\).”

\NFolio{II}{223}4. “If an irreducible equation of degree \(\mu^\alpha\), where \(\mu\) is prime, is algebraically solvable, we can always express any one of its roots by the formula
\[y=f\left(\sqrt[\mu]{R_1}, \sqrt[\mu]{R_2}, \ldots \sqrt[\mu]{R_\alpha}\right),\]
where \(f\) denotes a rational and symmetric function of the radicals in parentheses, and \(R_1\), \(R_2\), \(\ldots R_\alpha\) are roots of one and the same equation, whose degree is at most \(\mu^\alpha-1\).”

These are the most remarkable theorems I have arrived at, but in the course of the memoir we will also find a host of other general properties of the roots, which it would take too long to give here. I will say only a word about the nature of the radicals that can occur in the expression for the roots. First, the third theorem shows that if the degree of an irreducible equation is represented by
\[\mu_1^{\alpha_1}.\mu_2^{\alpha_2}.\mu_3^{\alpha_3}\ldots\mu_\omega^{\alpha_\omega},\]
no radicals can occur in the expression for the roots other than those that can occur in the expression for the roots of equations of degrees \(\mu_1^{\alpha_1}\), \(\mu_2^{\alpha_2}\), \(\mu_3^{\alpha_3}\), \(\ldots \mu_\omega^{\alpha_\omega}\).

From the general theorems we have thus arrived at, we then deduce a general rule for recognizing whether a given equation is solvable or not. Indeed, we are led to the remarkable result that if an irreducible equation is algebraically solvable, we can in every case find the roots by the method Lagrange put forward for solving equations: namely, if we follow Lagrange's procedure, we must arrive at equations with at least one root that can be expressed rationally in terms of the coefficients. What is more, Lagrange has shown that we can reduce the solution of an equation of degree \(\qquad\) to that of \(\qquad\) equations of respective degrees \(\qquad\) by means of an equation of degree \(\qquad\). We will prove that it is this equation that must necessarily have at least one root expressible rationally in terms of its coefficients if the given equation is to be algebraically solvable.

So if this condition is not met, that is incontestable proof that the equation is not solvable; but notice that the condition can be met without the equation actually being algebraically solvable. To find out, we must also subject the auxiliary equations to the same examination. But when the degree of the given equation is a prime number, the first condition is always enough, as we will show. From what \NFolio{II}{224}precedes, it was then easy to draw the corollary that it is impossible to solve the general equations.

\Head{\SecMark{II-18-s38}{§ 1. Finding the general form of an algebraic expression.}§ 1.}
\Head{\emph{Finding the general form of an algebraic expression.}}
As we remarked above, first of all we must know the general form of an algebraic expression. This form must be deduced from a general definition; here it is:

“A quantity \(y\) is said to be expressible algebraically in terms of several other quantities when it can be formed from them by a finite number of the following operations:

1. Addition. 2. Subtraction. 3. Multiplication. 4. Division. 5. Extraction of roots with prime exponents.”

We have not counted raising to integer powers or extracting roots with composite exponents among these operations, because they are not needed: the first is included in multiplication and the second in extracting roots with prime exponents.

If only the first three operations above are needed to form the quantity \(y\), it is called rational and integral in the known quantities; if only the first four are needed, it is called rational. According to the nature of the known quantities we make the following distinctions:

1. A quantity that can be expressed algebraically in terms of unity is called an algebraic number; if it can be expressed rationally in terms of unity, it is called a rational number, and if it can be formed from unity by addition, subtraction, and multiplication, it is called an integer.

2. If the known quantities include one or more variable quantities, the quantity \(y\) is called an algebraic, rational, or integral function of those quantities, according to the nature of the operations needed to form it. In this case every constant quantity is taken to be known.

With these definitions we can establish without difficulty the following propositions, which have long been known:

1. A quantity \(y\) that is expressible integrally in terms of the quantities \(\alpha_1\), \(\alpha_2\), \(\ldots \alpha_n\) can be formed by adding several terms of the form
\[A.\alpha_1^{m_1}.\alpha_2^{m_2}\ldots\alpha_n^{m_n},\]
where \(A\) is an integer and \(m_1\), \(m_2\), \(\ldots m_n\) are integers, including zero.

\NFolio{II}{225}2. A quantity \(y\) that is expressible rationally in terms of \(\alpha_1\), \(\alpha_2\ldots \alpha_n\) can always be put in the form
\[y=\frac{y_1}{y_2},\]
where \(y_1\) and \(y_2\) are expressed integrally in terms of the same quantities.

3. A rational number can always be reduced to the form
\[\frac{y_1}{y_2},\]
where \(y_1\) and \(y_2\) are relatively prime positive integers.

4. An integral function \(y\) of several variable quantities \(x_1\), \(x_2\), \(\ldots x_n\) can always be formed by adding a finite number of terms of the form
\[A.x_1^{m_1}.x_2^{m_2}\ldots x_n^{m_n},\]
where \(A\) is a constant quantity and \(m_1\), \(m_2\), \(\ldots m_n\) are integers, including zero.

5. A rational function \(y\) of several quantities \(x_1\), \(x_2\ldots x_n\) can always be reduced to the form
\[\frac{y_1}{y_2},\]
where \(y_1\) and \(y_2\) are integral functions with no common factor.

With this settled, it remains to determine the form of algebraic expressions in general.

Whatever form an algebraic expression may have, it must first of all contain a finite number of radicals. Let us denote all the different radicals by
\[\sqrt[\mu_1]{R_1}, \sqrt[\mu_2]{R_2}, \sqrt[\mu_3]{R_3}, \ldots \sqrt[\mu_n]{R_n}.\]
It is clear that the given quantity can be expressed rationally in terms of these radicals and the known quantities. Let us denote this quantity by
\[y=f\left(\sqrt[\mu_1]{R_1}, \sqrt[\mu_2]{R_2}, \ldots \sqrt[\mu_n]{R_n}\right).\]

The radicals that make up an algebraic expression can be of two kinds: either they are needed to form the expression or they are not. If they are not needed, we can remove them, and the given expression then contains fewer radicals. It follows that we can always \NFolio{II}{226}suppose that the radicals are such that it is impossible to express the algebraic expression in terms of only some of the radicals it contains.

With this settled, since the number of radicals is finite, it follows that there must be at least one radical that is not contained under another. Suppose that \(\sqrt[\mu_1]{R_1}\) is such a radical. The quantity \(R_1\) can always be expressed rationally in terms of the other radicals and the known quantities.

Now \(y\) is a rational function of the radicals and the known quantities; so we can write
\[y=\frac{y_1}{y_2},\]
where \(y_1\) and \(y_2\) are integral expressions. So we can first write
\[y=\frac{y_1}{y_2}=\frac{P_0+P_1\sqrt[\mu_1]{R_1}+P_2\left(\sqrt[\mu_1]{R_1}\right)^2+\cdots+P_\nu\left(\sqrt[\mu_1]{R_1}\right)^\nu}{Q_0+Q_1\sqrt[\mu_1]{R_1}+Q_2\left(\sqrt[\mu_1]{R_1}\right)^2+\cdots+Q_{\nu'}\left(\sqrt[\mu_1]{R_1}\right)^{\nu'}},\]
where \(P_0\), \(P_1\), \(\ldots Q_0\), \(Q_1\), \(\ldots\) are rational expressions in the known quantities and the other radicals. Now we can simplify this expression a good deal further. First denote by
\[y_2', y_2'', \ldots y_2^{(\mu_1-1)}\]
the values that \(y_2\) takes when we put the values \(\omega\sqrt[\mu_1]{R_1}\), \(\omega^2\sqrt[\mu_1]{R_1}\ldots \omega^{\mu_1-1}\sqrt[\mu_1]{R_1}\) in place of \(\sqrt[\mu_1]{R_1}\), where \(\omega\) is an imaginary root of the equation \(\omega^{\mu_1}-1=0\); we know that the radical \(\sqrt[\mu_1]{R_1}\) and the quantity \(\omega\) disappear from the expression for the product
\[y_2y_2'y_2''\ldots y_2^{(\mu_1-1)},\]
and that the expression \(y_1y_2'y_2''\ldots y_2^{(\mu_1-1)}\) is rational in \(\sqrt[\mu_1]{R_1}\) without \(\omega\).

So we have
\[y=\frac{y_1.y_2'.y_2''\ldots y_2^{(\mu_1-1)}}{y_2.y_2'.y_2''\ldots y_2^{(\mu_1-1)}}=\frac{z}{z_1},\]
where \(z_1\) is an integral function of the known quantities and the radicals \(R_2^{\frac{1}{\mu_2}}\), \NFolio{II}{227}\(R_3^{\frac{1}{\mu_3}}\), \(\ldots\), and \(z\) is an integral function of the known quantities and the radicals \(R_1^{\frac{1}{\mu_1}}\), \(R_2^{\frac{1}{\mu_2}}\), \(R_3^{\frac{1}{\mu_3}}\ldots\).

So, on setting
\[z=P_0+P_1.R_1^{\frac{1}{\mu_1}}+P_2.R_1^{\frac{2}{\mu_1}}+\cdots+P_\nu.R_1^{\frac{\nu}{\mu_1}},\]
we have
\[y=\frac{P_0}{z_1}+\frac{P_1}{z_1}.R_1^{\frac{1}{\mu_1}}+\cdots+\frac{P_\nu}{z_1}.R_1^{\frac{\nu}{\mu_1}}.\]
Now we have
\[R_1^{\frac{\mu_1}{\mu_1}}=R_1, \quad R_1^{\frac{\mu_1+1}{\mu_1}}=R_1.R_1^{\frac{1}{\mu_1}} \quad \text{etc.};\]
so we can finally suppose that
\[y=P_0+P_1.R_1^{\frac{1}{\mu_1}}+P_2.R_1^{\frac{2}{\mu_1}}+\cdots+P_{\mu_1-1}.R_1^{\frac{\mu_1-1}{\mu_1}},\]
where \(P_0\), \(P_1\), \(\ldots P_{\mu_1-1}\) and \(R_1\) can be expressed \emph{rationally} in terms of the known quantities and the radicals \(R_2^{\frac{1}{\mu_2}}\), \(R_3^{\frac{1}{\mu_3}}\), etc.

Now the quantities \(P_0\), \(P_1\), \(\ldots R_1\) are algebraic expressions, but they contain one radical fewer, so we can put them in a form like that of \(y\). And if we denote by \(R_2^{\frac{1}{\mu_2}}\) a radical that is not contained under any of the other radicals, the expressions in question can be put in the form
\[P_0'+P_1'.R_2^{\frac{1}{\mu_2}}+P_2'.R_2^{\frac{2}{\mu_2}}+\cdots+P'_{\mu_2-1}.R_2^{\frac{\mu_2-1}{\mu_2}},\]
where \(R_2\), \(P_0'\), \(P_1'\), \(\ldots P'_{\mu_2-1}\) can be expressed rationally in terms of the known quantities and the radicals \(R_3^{\frac{1}{\mu_3}}\), \(R_4^{\frac{1}{\mu_4}}\), etc.

If we continue in this way, we must finally reach expressions that contain no radicals and are therefore rational in the known quantities.

In what follows we need to distinguish algebraic expressions by the number of radicals they contain. We will use the following term. An algebraic expression that contains only \(n\) radicals besides the known quantities will be called an algebraic expression of order \(n\). For example, if we take the quantities \(\sqrt{2}\) and \(\sqrt{\pi}\) to be known, the quantity \NFolio{II}{228}\[\sqrt{2}+\sqrt{3-\sqrt{2}+\sqrt{\pi}}+\sqrt[3]{5+\sqrt{\pi}+\sqrt{3-\sqrt{2}+\sqrt{\pi}}}\]
is an algebraic expression of the second order, for besides the quantities \(\sqrt{2}\), \(\sqrt{\pi}\), it contains only the two radicals
\[\sqrt{3-\sqrt{2}+\sqrt{\pi}}, \quad \sqrt[3]{5+\sqrt{\pi}+\sqrt{3-\sqrt{2}+\sqrt{\pi}}}.\]

\Head{\SecMark{II-18-s63}{§ 2. Finding the equation of lowest degree that a given algebraic expression can satisfy.}§ 2.}
\Head{\emph{Finding the equation of lowest degree that a given algebraic expression can satisfy.}}
To simplify the expressions we will use the following notation:

1. We will denote algebraic expressions of order \(m\) by \(A_m\), \(B_m\), \(C_m\), \(\ldots\).

2. If in \(A_m=p_0+p_1\sqrt[\mu]{R}+\cdots+p_{\mu-1}\left(\sqrt[\mu]{R}\right)^{\mu-1}\) we replace \(\sqrt[\mu]{R}\) in turn by \(\omega\sqrt[\mu]{R}\), \(\omega^2\sqrt[\mu]{R}\), \(\ldots \omega^{\mu-1}\sqrt[\mu]{R}\), where \(\omega\) is an imaginary root of the equation \(\omega^\mu-1=0\), we will denote the product of all the quantities so formed by \(\prod A_m\).

3. If all the coefficients of an equation
\[y^n+A_my^{n-1}+A_m'y^{n-2}+\cdots=0\]
are algebraic expressions of order \(m\), we will say that the equation is of order \(m\). We will denote its left-hand side by \(\varphi(y,m)\) and its degree by \(\delta\varphi(y,m)\).

With this settled, we will establish the following theorems in turn:

\emph{Theorem} I. An equation such as
\[t_0+t_1y_1^{\frac{1}{\mu_1}}+t_2y_1^{\frac{2}{\mu_1}}+\cdots+t_{\mu_1-1}y_1^{\frac{\mu_1-1}{\mu_1}}=0, \tag{\(\alpha\)}\]
where \(t_0\), \(t_1\), \(\ldots t_{\mu_1-1}\) are expressed rationally in terms of \(\omega\), the known quantities, and the radicals \(y_2^{\frac{1}{\mu_2}}\), \(y_3^{\frac{1}{\mu_3}}\), \(\ldots\), gives separately
\[t_0=0, \quad t_1=0, \quad t_2=0, \ldots t_{\mu_1-1}=0. \tag{\(\beta\)}\]

\NFolio{II}{229}\emph{Proof.} Let \(y_1^{\frac{1}{\mu_1}}=z\). We have the two equations
\[z^{\mu_1}-y_1=0, \tag{\(\gamma\)}\]
\[t_0+t_1z+\cdots+t_{\mu_1-1}z^{\mu_1-1}=0. \tag{\(\delta\)}\]

So if the coefficients \(t_0\), \(t_1\), etc. are not all zero, \(z\) is a root of equation \((\delta)\). Suppose that the equation
\[0=s_0+s_1z+\cdots+s_{k-1}z^{k-1}+z^k\]
is an irreducible equation that \(z\) can satisfy, with \(s_0\), \(s_1\), etc. quantities of the same kind as \(t_0\), \(t_1\), \(\ldots t_{\mu_1-1}\), and \(k\) a number necessarily smaller than \(\mu_1\). All the roots of this equation must be among those of the equation
\[z^{\mu_1}-y_1=0.\]

Now if \(z\) is one root, any other can be represented by \(\omega^\nu z\); so if \(k\) is greater than one, the equation must still be satisfied when we put \(\omega^\nu z\) in place of \(z\). This gives
\[0=s_0+s_1\omega^\nu z+\cdots+s_{k-1}\omega^{(k-1)\nu}z^{k-1}+\omega^{k\nu}z^k,\]
which, combined with the preceding equation, gives
\[0=s_1(\omega^\nu-1)+\cdots+(\omega^{k\nu}-1)z^{k-1}.\]

Now this equation, which is only of degree \(k-1\), cannot hold unless all its coefficients are separately equal to zero. So we must have
\[\omega^{k\nu}-1=0, \quad \text{or} \quad \omega^{k\nu}=1,\]
which is impossible, since \(\mu_1\) is a prime number. So we must have \(k=1\), but this gives
\[s_0+z=0,\]
which gives
\[z=\sqrt[\mu_1]{y_1}=-s_0,\]
and that is likewise impossible. The equations \((\beta)\) therefore hold.

\emph{Theorem} II. If an equation
\[\varphi(y,m)=0\]
is satisfied by an algebraic expression \NFolio{II}{230}\[y=p_0+p_1\sqrt[\mu_1]{y_1}+\cdots\]
of order \(n\), where \(n\) is greater than \(m\), it is still satisfied when we put each of the values \(\omega\sqrt[\mu_1]{y_1}\), \(\omega^2\sqrt[\mu_1]{y_1}\), etc. in place of \(\sqrt[\mu_1]{y_1}\).

\emph{Theorem} III. If the two equations
\[\varphi(y,m)=0 \quad \text{and} \quad \varphi_1(y,n)=0, \tag{\(\varepsilon\)}\]
the first of which is irreducible and for which \(n\leqq m\), have a common root, we must have
\[\varphi_1(y,n)=f(y,m).\varphi(y,m).\]

For whatever \(\varphi_1(y,n)\) may be, we can write
\[\varphi_1(y,n)=f(y,m).\varphi(y,m)+f_1(y,m),\]
where the degree of \(f_1(y,m)\) is lower than that of \(\varphi(y,m)\). So by the equations \((\varepsilon)\) we must have at the same time
\[f_1(y,m)=0,\]
which cannot hold unless all the coefficients of this equation are separately equal to zero. So whatever \(y\) may be, we have \(f_1(y,m)=0\), and consequently
\[\varphi_1(y,n)=f(y,m).\varphi(y,m).\]

\emph{Theorem} IV. If we have
\[\varphi_1(y,n)=f(y,m).\varphi(y,m), \tag{\(\zeta\)}\]
we must also have
\[\varphi_1(y,n)=f_1(y,m').\prod\varphi(y,m).\]

For if in equation \((\zeta)\) we change the outer radical \(\sqrt[\mu]{y_1}\) successively to \(\omega\sqrt[\mu]{y_1}\), \(\omega^2\sqrt[\mu]{y_1}\), etc., it is still satisfied. If we denote the corresponding values of \(\varphi(y,m)\) by \(\varphi'(y,m)\), \(\varphi''(y,m)\), \(\ldots \varphi^{(\mu-1)}(y,m)\), the function \(\varphi_1(y,n)\) is divisible by all these functions, and so also by their product, if they have no common factors. Now suppose, for example, that the two equations \(\varphi'(y,m)=0\), \(\varphi''(y,m)=0\) hold at the same time. This gives
\[\begin{gathered} y^\nu+A_my^{\nu-1}+B_my^{\nu-2}+\cdots=0, \\ y^\nu+A_m'y^{\nu-1}+B_m'y^{\nu-2}+\cdots=0. \end{gathered}\]

\NFolio{II}{231}Now if they have a common root, they must be identical. So the functions \(\varphi(y,m)\), \(\varphi'(y,m)\), etc. have no common factors, and consequently the function \(\varphi_1(y,n)\) is divisible by the product
\[\varphi(y,m).\varphi'(y,m)\ldots\varphi^{(\mu-1)}(y,m),\]
that is, by \(\prod\varphi(y,m)\). So
\[\varphi_1(y,n)=f_1(y,m').\prod\varphi(y,m).\]

\emph{Theorem} V. If the equation
\[\varphi(y,m)=0\]
is irreducible, so is this one:
\[\prod\varphi(y,m)=0=\varphi_1(y,m').\]

For if it were not, suppose that
\[\varphi_2(y,m')=0\]
is such an equation. Then the two equations \(\varphi_2(y,m')=0\) and \(\varphi(y,m)=0\) would have a common root, and consequently
\[\varphi_2(y,m')=f(y).\prod\varphi(y,m)=f(y).\varphi_1(y,m'),\]
which is impossible, for the degree of \(\varphi_2(y,m')\) is lower than that of \(\varphi_1(y,m')\). So, etc.

With this settled, nothing is easier than finding the equation of lowest degree that an algebraic expression can satisfy.

Let \(a_m\) be the expression in question, with
\[a_m=f\left(y_m^{\frac{1}{\mu_m}}, y_{m-1}^{\frac{1}{\mu_{m-1}}}, \ldots\right),\]
and let
\[\psi(y)=0\]
be the irreducible equation it must satisfy.

The function must first be divisible by \(y-a_m\). Now, if it is divisible by \(y-a_m\), it is also divisible by
\[\prod(y-a_m)=\varphi(y,m_1).\]
But \(\varphi(y,m_1)\) is irreducible, so \(\psi(y)\) is likewise divisible by
\[\prod\varphi(y,m_1)=\varphi_1(y,m_2),\]
then by \NFolio{II}{232}\[\begin{gathered} \prod\varphi_1(y,m_2)=\varphi_2(y,m_3), \\ \text{etc.}\end{gathered}\]

Now the numbers \(m\), \(m_1\), \(m_2\), \(\ldots\) form a decreasing sequence, so we must finally reach a function
\[\varphi_\nu(y,m_{\nu+1}),\]
where \(m_{\nu+1}=0\). The coefficients of this function are then rational, and since it must divide the function \(\psi(y)\), the equation
\[\varphi_\nu(y,0)=0\]
is precisely the equation we are looking for.

The degree of this equation is easy to find. In fact, we have in succession
\[\begin{aligned} &\delta\varphi(y,m_1)=\delta\prod(y-a_m)=\mu_m, \\ &\delta\varphi_1(y,m_2)=\delta\prod\varphi(y,m_1)=\mu_m.\mu_{m_1}, \\ &\delta\varphi_2(y,m_3)=\delta\prod\varphi_1(y,m_2)=\mu_m.\mu_{m_1}.\mu_{m_2}, \\ &\Dots \\ &\delta\varphi_\nu(y,m_{\nu+1})=\delta\prod\varphi_{\nu-1}(y,m_\nu)=\mu_m.\mu_{m_1}\ldots\mu_{m_\nu}. \end{aligned}\]
So the degree of the equation
\[\psi(y)=0\]
is
\[\mu_m.\mu_{m_1}.\mu_{m_2}\ldots\mu_{m_\nu}\]
in the case where \(m_{\nu+1}=0\).

We can now draw several important consequences from what precedes:

1. The degree of the irreducible equation that an algebraic expression satisfies is the product of a certain number of exponents of radicals occurring in the algebraic expression in question. The exponent of the outer radical is always among them.

2. The exponent of the outer radical is always a divisor of the degree of the irreducible equation that an algebraic expression satisfies.

3. If an irreducible equation can be satisfied algebraically, it is at the same time algebraically solvable. Indeed, we get all the roots by giving the radicals \(y_m^{\frac{1}{\mu_m}}\), \(y_{m_1}^{\frac{1}{\mu_{m_1}}}\), \(\ldots y_{m_\nu}^{\frac{1}{\mu_{m_\nu}}}\) in \(a_m\) all the values they can take.

\NFolio{II}{233}4. An algebraic expression that can satisfy an irreducible equation of degree \(\mu\) can take \(\mu\) different values and no more.

\Head{\SecMark{II-18-s93}{§ 3. On the form of the algebraic expression that can satisfy an irreducible equation of given degree.}§ 3.}
\Head{\emph{On the form of the algebraic expression that can satisfy an irreducible equation of given degree.}}
Suppose now that the degree of the equation
\[\psi(y)=0\]
that the algebraic expression \(a_m\) satisfies is denoted by \(\mu\); as we have seen, we must have
\[\mu=\mu_m.\mu_{m_1}.\mu_{m_2}\ldots\mu_{m_\nu}.\]

\emph{First case: if \(\mu\) is a prime number.}

If \(\mu\) is a prime number, we must have
\[\mu_m=\mu,\]
and consequently
\[a_m=p_0+p_1y_m^{\frac{1}{\mu}}+p_2y_m^{\frac{2}{\mu}}+\cdots+p_{\mu-1}y_m^{\frac{\mu-1}{\mu}}.\]
We find the other roots by putting in place of \(y_m^{\frac{1}{\mu}}\) the values
\[\omega y_m^{\frac{1}{\mu}}, \omega^2y_m^{\frac{1}{\mu}}, \ldots \omega^{\mu-1}y_m^{\frac{1}{\mu}}.\]
So if we denote the roots of the equation by \(z_1\), \(z_2\), \(\ldots z_\mu\), and set \(y_m=s\) for brevity, we have
\[\begin{aligned} &z_1=p_0+p_1s^{\frac{1}{\mu}}+p_2s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}s^{\frac{\mu-1}{\mu}}, \\ &z_2=p_0+p_1\omega s^{\frac{1}{\mu}}+p_2\omega^2s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}\omega^{\mu-1}s^{\frac{\mu-1}{\mu}}, \\ &\Dots \\ &z_\mu=p_0+p_1\omega^{\mu-1}s^{\frac{1}{\mu}}+p_2\omega^{\mu-2}s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}\omega s^{\frac{\mu-1}{\mu}}. \end{aligned}\]
Now for these quantities actually to be roots, we must get no new value when we give all the radicals in the quantities \(p_0\), \(p_1\), \(p_2\ldots p_{\mu-1}\) and \(s\) the values those radicals can take.

\NFolio{II}{234}Let \(p_0'\), \(p_1'\), \(p_2'\), \(\ldots p'_{\mu-1}\), \(s'\) be a system of values formed in this way. We must have
\[p_0'+p_1'\omega's'^{\frac{1}{\mu}}+\cdots+p'_{\mu-1}\omega'^{\mu-1}s'^{\frac{\mu-1}{\mu}}=p_0+p_1\omega s^{\frac{1}{\mu}}+\cdots+p_{\mu-1}\omega^{\mu-1}s^{\frac{\mu-1}{\mu}},\]
and different values of \(\omega'\) correspond to different values of \(\omega\). So by setting \(\omega'=1\), \(\omega\), \(\omega^2\), \(\ldots \omega^{\mu-1}\) and denoting the corresponding values of \(\omega\) by \(\omega_0\), \(\omega_1\), \(\omega_2\), \(\ldots \omega_{\mu-1}\), we have
\[\begin{aligned} &p_0+p_1\omega_0s^{\frac{1}{\mu}}+p_2\omega_0^2s^{\frac{2}{\mu}}+\cdots=p_0'+p_1's'^{\frac{1}{\mu}}+p_2's'^{\frac{2}{\mu}}+\cdots, \\ &p_0+p_1\omega_1s^{\frac{1}{\mu}}+p_2\omega_1^2s^{\frac{2}{\mu}}+\cdots=p_0'+p_1'\omega s'^{\frac{1}{\mu}}+p_2'\omega^2s'^{\frac{2}{\mu}}+\cdots, \\ &\Dots \\ &p_0+p_1\omega_{\mu-1}s^{\frac{1}{\mu}}+p_2\omega_{\mu-1}^2s^{\frac{2}{\mu}}+\cdots=p_0'+p_1'\omega^{\mu-1}s'^{\frac{1}{\mu}}+p_2'\omega^{\mu-2}s'^{\frac{2}{\mu}}+\cdots. \end{aligned}\]

Adding gives
\[\begin{gathered} \mu p_0=\mu p_0' \quad \text{that is} \quad p_0'=p_0, \\ \begin{aligned} \mu p_1's'^{\frac{1}{\mu}}={}&p_0(1+\omega^{-1}+\omega^{-2}+\cdots+\omega^{-\mu+1}) \\ &+p_1s^{\frac{1}{\mu}}(\omega_0+\omega_1\omega^{-1}+\omega_2\omega^{-2}+\cdots+\omega_{\mu-1}\omega^{-\mu+1})+\cdots. \end{aligned} \end{gathered}\]
From this we get
\[\begin{aligned} s'^{\frac{1}{\mu}}&=f\left(\omega, p, p', p_1, p_1', \ldots s', s^{\frac{1}{\mu}}\right), \\ s'^{\frac{1}{\mu}}&=q_0+q_1s^{\frac{1}{\mu}}+\cdots+q_{\mu-1}s^{\frac{\mu-1}{\mu}}, \\ s'&=\left(q_0+q_1s^{\frac{1}{\mu}}+\cdots+q_{\mu-1}s^{\frac{\mu-1}{\mu}}\right)^\mu, \\ s'&=t_0+t_1s^{\frac{1}{\mu}}+\cdots+t_{\mu-1}s^{\frac{\mu-1}{\mu}}; \end{aligned}\]
now I say that we must have
\[t_1=0, \quad t_2=0, \ldots t_{\mu-1}=0.\]
For otherwise we would have
\[s^{\frac{1}{\mu}}=f(s, s', p, p', p_1, p_1', \ldots p_{\mu-1}, p'_{\mu-1}), \tag{\(a\)}\]
and from that
\[z_1=f(s, p_0, p_1, \ldots s', p_0', p_1', \ldots).\]

\NFolio{II}{235}With this settled, we cannot express \(s'\), \(p_0'\), \(p_1'\ldots\) rationally as functions of \(s\), \(p_0\), \(p_1\), \(p_2\), \(\ldots\); for this would give \(s^{\frac{1}{\mu}}\) as a rational function of \(s\), \(p_0\), \(p_1\ldots\), which is impossible. But if we look for the irreducible equation that \(z_1\) can satisfy, we find that its degree must be a composite number, which it is not. So equation \((a)\) cannot hold, and consequently we must have \(t_1=0\), \(t_2=0\), \(\ldots t_{\mu-1}=0\).

This gives
\[\begin{gathered} \left(q_0+q_1\omega s^{\frac{1}{\mu}}+\cdots+q_{\mu-1}\omega^{\mu-1}s^{\frac{\mu-1}{\mu}}\right)^\mu=s', \\ \left(q_0+q_1\omega^2s^{\frac{1}{\mu}}+\cdots+q_{\mu-1}\omega^{\mu-2}s^{\frac{\mu-1}{\mu}}\right)^\mu=s', \\ \Dots.\end{gathered}\]
So
\[\begin{aligned} q_0+q_1\omega s^{\frac{1}{\mu}}+q_2\omega^2s^{\frac{2}{\mu}}+\cdots+q_{\mu-1}\omega^{\mu-1}s^{\frac{\mu-1}{\mu}}=\omega^\nu s'^{\frac{1}{\mu}} \\ =q_0\omega^\nu+q_1\omega^\nu s^{\frac{1}{\mu}}+q_2\omega^\nu s^{\frac{2}{\mu}}+\cdots+q_{\mu-1}\omega^\nu s^{\frac{\mu-1}{\mu}}, \end{aligned}\]
which gives
\[\begin{gathered} \omega^\nu q_0=q_0, \quad \omega^\nu q_1=\omega q_1, \quad \omega^\nu q_2=\omega^2q_2, \ldots \omega^\nu q_\nu=\omega^\nu q_\nu, \ldots \omega^\nu q_{\mu-1}=\omega^{\mu-1}q_{\mu-1}, \\ q_0=0, \quad q_1=0, \quad q_2=0, \ldots q_{\nu-1}=0, \quad q_{\nu+1}=0, \ldots q_{\mu-1}=0. \end{gathered}\]
So
\[\begin{gathered} s'^{\frac{1}{\mu}}=q_\nu.s^{\frac{\nu}{\mu}}, \quad s'^{\frac{2}{\mu}}=q_\nu^2.s^{\frac{2\nu}{\mu}}, \quad \text{etc.} \\ p_0'+p_1's'^{\frac{1}{\mu}}+p_2's'^{\frac{2}{\mu}}+\cdots=p_0+\omega p_1s^{\frac{1}{\mu}}+\cdots+\omega^\nu p_\nu s^{\frac{\nu}{\mu}}+\cdots, \end{gathered}\]
and consequently
\[p_1's'^{\frac{1}{\mu}}=\omega^\nu p_\nu s^{\frac{\nu}{\mu}}.\]
From this we get
\[p_1'^\mu s'=p_\nu^\mu s^\nu.\]
Now since \(\nu\) can have only one of the values \(2\), \(3\), \(\ldots \mu-1\), it follows that \(p_1^\mu s\) can take only \(\mu-1\) different values; so \(p_1^\mu s\) must satisfy an equation that is at most of degree \(\mu-1\).

\NFolio{II}{236}We can set \(p_1=1\), and then we have
\[\begin{aligned} &z_1=p_0+s^{\frac{1}{\mu}}+p_2s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}s^{\frac{\mu-1}{\mu}}, \\ &z_2=p_0+\omega s^{\frac{1}{\mu}}+p_2\omega^2s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}\omega^{\mu-1}s^{\frac{\mu-1}{\mu}}, \\ &\Dots \\ &z_\mu=p_0+\omega^{\mu-1}s^{\frac{1}{\mu}}+p_2\omega^{\mu-2}s^{\frac{2}{\mu}}+\cdots+p_{\mu-1}\omega s^{\frac{\mu-1}{\mu}}. \end{aligned}\]
I say now that the quantities \(p_2\), \(p_3\ldots p_{\mu-1}\) can be expressed rationally as functions of \(s\) and the known quantities.

We have
\[\begin{aligned} p_0&=\frac{1}{\mu}(z_1+z_2+\cdots+z_\mu)=\text{a known quantity}. \\ s^{\frac{1}{\mu}}&=\frac{1}{\mu}(z_1+\omega^{\mu-1}z_2+\cdots+\omega z_\mu), \\ p_2s^{\frac{2}{\mu}}&=\frac{1}{\mu}(z_1+\omega^{\mu-2}z_2+\cdots+\omega^2z_\mu), \\ &\Dots.\end{aligned}\]

This gives
\[\begin{gathered} p_2s=\left(\frac{1}{\mu}\right)^{\mu-1}(z_1+\omega^{-2}z_2+\cdots+\omega^{-2(\mu-1)}z_\mu)(z_1+\omega^{-1}z_2+\cdots+\omega^{-(\mu-1)}z_\mu)^{\mu-2}, \\ p_3s=\left(\frac{1}{\mu}\right)^{\mu-2}(z_1+\omega^{-3}z_2+\cdots+\omega^{-3(\mu-1)}z_\mu)(z_1+\omega^{-1}z_2+\cdots+\omega^{-(\mu-1)}z_\mu)^{\mu-3}, \\ \Dots \\ q_1+q_2+\cdots+q_\nu=a_0, \\ q_1s_1+q_2s_2+\cdots+q_\nu s_\nu=a_1, \\ q_1s_1^2+q_2s_2^2+\cdots+q_\nu s_\nu^2=a_2, \\ \Dots \\ q_1s_1^{\nu-1}+q_2s_2^{\nu-1}+\cdots+q_\nu s_\nu^{\nu-1}=a_{\nu-1}; \\ \begin{aligned} &q_1(s_1^{\nu-1}+R_{\nu-2}s_1^{\nu-2}+\cdots+R_1s_1+R_0) \\ &=a_0R_0+a_1R_1+a_2R_2+\cdots+a_{\nu-2}R_{\nu-2}+a_{\nu-1}, \end{aligned} \end{gathered}\]
that is,
\[q_1=f(s, \ldots),\]
as long as we do not have \NFolio{II}{237}\[s_1^{\nu-1}+\cdots+R_0=(s_1-s_2)(s_1-s_3)\ldots(s_1-s_\nu)=0.\]

Now suppose
\[\begin{gathered} s_1=s_n \\ (z_1+\omega^{-1}z_2+\omega^{-2}z_3+\cdots)^\mu=(z_1+\omega_1z_2+\omega_2z_3+\cdots)^\mu \\ \begin{aligned} \mu s^{\frac{1}{\mu}}={}&p_0+s^{\frac{1}{\mu}}+p_2s^{\frac{2}{\mu}}+\cdots \\ &+\omega_1p_0+\omega_1\omega s^{\frac{1}{\mu}}+p_2\omega_1\omega^2s^{\frac{2}{\mu}}+\cdots \\ &+\omega_2p_0+\omega_2\omega^2s^{\frac{1}{\mu}}+p_2\omega_2\omega^4s^{\frac{2}{\mu}}+\cdots \\ &+\Dots, \end{aligned} \\ 1+\omega_1\omega+\omega_2\omega^2+\cdots+\omega_{\mu-1}\omega^{\mu-1}=\mu, \end{gathered}\]
which is impossible. So
\[q_1=p_ms \quad \text{rational in \(s\) and in known quantities}.\]
So
\[z_1=p_0+s^{\frac{1}{\mu}}+f_2s.s^{\frac{2}{\mu}}+f_3s.s^{\frac{3}{\mu}}+\cdots+f_{\mu-1}s.s^{\frac{\mu-1}{\mu}}.\]

Let \(P=0\) be the equation of lowest degree in \(s\), of degree \(\nu\). The \(\nu\) roots of this equation will be of the form
\[\begin{gathered} s, p_{m'}^\mu s^{m'}, p_{m''}^\mu s^{m''}, \ldots p_{m^{(\nu-1)}}^\mu s^{m^{(\nu-1)}}, \\ m', m'', \ldots m^{(\nu-1)} \quad \text{occurring among the following} \\ 2, 3, 4, \ldots \mu-1. \\ s_1=p_0^\mu s^m, \\ s_2=p_1^\mu s_1^m, \\ \Dots \\ s=p_{k-1}^\mu s_{k-1}^m=p_{k-1}^\mu p_{k-2}^{\mu m}p_{k-3}^{\mu m^2}\ldots p_0^{\mu m^{k-1}}s^{m^k}, \\ \frac{m^k-1}{\mu}=\text{integer}, \\ k=\text{factor of} \quad \mu-1, \\ k=\nu, \quad \text{or} \quad k<\nu. \end{gathered}\]

Let \(m\) be a primitive root modulo \(\mu\). We can represent \(z_1\) by \NFolio{II}{238}\[z_1=p_0+s^{\frac{1}{\mu}}+p_1s^{\frac{m}{\mu}}+p_2s^{\frac{m^2}{\mu}}+\cdots+p_{\mu-2}s^{\frac{m^{\mu-2}}{\mu}}.\]
Let \(s_1\), \(s_2\), \(s_3\), \(\ldots s_{\nu-1}\) be the values of \(s\). We must have
\[\begin{gathered} s_1^{\frac{1}{\mu}}=p_\alpha s^{\frac{m^\alpha}{\mu}}, \\ s_2^{\frac{1}{\mu}}=p_\alpha's_1^{\frac{m^\alpha}{\mu}}, \\ \Dots \\ s^{\frac{1}{\mu}}=p_\alpha^{(k-1)}s_{k-1}^{\frac{m^\alpha}{\mu}}; \\ s^{\frac{1}{\mu}}=p_\alpha^{(k-1)}(p_\alpha^{(k-2)})^{m^\alpha}(p_\alpha^{(k-3)})^{m^{2\alpha}}\ldots(p_\alpha^0)^{m^{(k-1)\alpha}}.s^{\frac{m^{\alpha k}}{\mu}}, \\ \frac{m^{\alpha k}-1}{\mu}=\text{integer}, \\ k=\text{factor of} \quad \mu-1, \\ \alpha k=(\mu-1)n, \\ \frac{\mu-1}{k}=\beta, \\ \alpha=n\beta. \\ s_1^{\frac{1}{\mu}}=ps^{\frac{m^{n\beta}}{\mu}}, \\ s_2^{\frac{1}{\mu}}=p_1s_1^{\frac{m^{n\beta}}{\mu}}=p_1p^{m^{n\beta}}s^{\frac{m^{2n\beta}}{\mu}}, \\ \Dots.\end{gathered}\]
Let \(q^\mu s^{m^{\beta'}}\) be another root;
\[s'=q_1^{\mu}s^{m^{n\beta+n'\beta'}}\]
is another one still.

So we must have
\[\begin{gathered} k''(n\beta+n'\beta')=n''(\mu-1); \\ \beta=\alpha\beta'', \\ \beta'=\alpha'\beta'', \\ \mu-1=e\alpha\alpha'\beta''; \\ k''(n\alpha+n'\alpha')\beta''=n''e\alpha\alpha'\beta'', \\ k''(n\alpha+n'\alpha')=n''e\alpha\alpha' \end{gathered}\]
\NFolio{II}{239}\[\begin{gathered} k''=\alpha\alpha'.k''', \\ k'''(n\alpha+n'\alpha')=n''e; \\ s'^{\frac{1}{\mu}}=q_1s^{\frac{m^{(n\alpha+n'\alpha')\beta''}}{\mu}}, \\ n\alpha+n'\alpha'=1, \\ s'^{\frac{1}{\mu}}=q_1s^{\frac{m^{\beta''}}{\mu}}; \\ \mu-1=k\beta, \\ \mu-1=k'\beta', \\ \mu-1=k''\beta'', \end{gathered}\]
but \(\beta''<\beta\), \(\beta''<\beta'\); so \(k''>k\), \(k''>k'\), which is contrary to the hypothesis. So the roots of the equation
\[P=0\]
can be represented by
\[\begin{aligned} &s, \\ &s_1=(fs)^\mu.s^{m^\alpha}, \\ &s_2=(fs_1)^\mu.s_1^{m^\alpha}, \\ &\Dots \\ &s_{\nu-1}=(fs_{\nu-2})^\mu.s_{\nu-2}^{m^\alpha}, \end{aligned}\]
where
\[\begin{gathered} s=(fs_{\nu-1})^\mu.s_{\nu-1}^{m^\alpha} \\ \alpha=\frac{\mu-1}{\nu}. \end{gathered}\]
The degree of the equation \(P=0\) must therefore be a factor of \(\mu-1\).

Denote \((fs)^\mu.s^{m^\alpha}\) by \(\theta s\). The roots then become
\[s, \theta s, \theta^2s, \theta^3s, \ldots \theta^{\nu-1}s, \quad \text{where} \quad \theta^\nu s=s.\]
We also have
\[\begin{aligned} &s_1=(fs)^\mu s^{m^\alpha}, \\ &s_2=(fs_1)^\mu.(fs)^{\mu m^\alpha}s^{m^{2\alpha}}, \\ &s_3=(fs_2)^\mu.(fs_1)^{\mu m^\alpha}(fs)^{\mu m^{2\alpha}}s^{m^{3\alpha}}, \\ &\Dots\end{aligned}\]
\NFolio{II}{240}\[\begin{aligned} z_1=p_0&+s^{\frac{1}{\mu}}+f_1s.s^{\frac{m^\alpha}{\mu}}+f_2s.s^{\frac{m^{2\alpha}}{\mu}}+\cdots+f_{\nu-1}s.s^{\frac{m^{(\nu-1)\alpha}}{\mu}} \\ &+f_0's.s^{\frac{m}{\mu}}+f_1's.s^{\frac{m^{\alpha+1}}{\mu}}+f_2's.s^{\frac{m^{2\alpha+1}}{\mu}}+\cdots+f'_{\nu-1}s.s^{\frac{m^{(\nu-1)\alpha+1}}{\mu}} \\ &+f_0''s.s^{\frac{m^2}{\mu}}+f_1''s.s^{\frac{m^{\alpha+2}}{\mu}}+f_2''s.s^{\frac{m^{2\alpha+2}}{\mu}}+\cdots+f''_{\nu-1}s.s^{\frac{m^{(\nu-1)\alpha+2}}{\mu}} \\ &+\Dots \\ &+f_0^{(\alpha-1)}s.s^{\frac{m^{\alpha-1}}{\mu}}+f_1^{(\alpha-1)}s.s^{\frac{m^{2\alpha-1}}{\mu}}+f_2^{(\alpha-1)}s.s^{\frac{m^{3\alpha-1}}{\mu}}+\cdots+f_{\nu-1}^{(\alpha-1)}s.s^{\frac{m^{\nu\alpha-1}}{\mu}}. \end{aligned}\]
\[\begin{gathered} s_n^{\frac{1}{\mu}}=f_ns.s^{\frac{m^{n\alpha}}{\mu}}, \\ s_n^{\frac{m^\delta}{\mu}}=(f_ns)^{m^\delta}.s^{\frac{m^{\delta+n\alpha}}{\mu}}, \\ f_n^{(\delta)}s.(f_ns)^{-m^\delta}.s_n^{\frac{m^\delta}{\mu}}=f_n^{(\delta)}s.s^{\frac{m^{n\alpha+\delta}}{\mu}}. \end{gathered}\]
\[\begin{aligned} z_1=p_0&+s^{\frac{1}{\mu}}+s_1^{\frac{1}{\mu}}+s_2^{\frac{1}{\mu}}+\cdots+s_{\nu-1}^{\frac{1}{\mu}} \\ &+\varphi_1s.s^{\frac{m}{\mu}}+\varphi_1s_1.s_1^{\frac{m}{\mu}}+\varphi_1s_2.s_2^{\frac{m}{\mu}}+\cdots+\varphi_1s_{\nu-1}.s_{\nu-1}^{\frac{m}{\mu}} \\ &+\varphi_2s.s^{\frac{m^2}{\mu}}+\varphi_2s_1.s_1^{\frac{m^2}{\mu}}+\varphi_2s_2.s_2^{\frac{m^2}{\mu}}+\cdots+\varphi_2s_{\nu-1}.s_{\nu-1}^{\frac{m^2}{\mu}} \\ &+\Dots \\ &+\varphi_{\alpha-1}s.s^{\frac{m^{\alpha-1}}{\mu}}+\varphi_{\alpha-1}s_1.s_1^{\frac{m^{\alpha-1}}{\mu}}+\varphi_{\alpha-1}s_2.s_2^{\frac{m^{\alpha-1}}{\mu}}+\cdots+\varphi_{\alpha-1}s_{\nu-1}.s_{\nu-1}^{\frac{m^{\alpha-1}}{\mu}}. \end{aligned}\]
\[\begin{aligned} s^{\frac{1}{\mu}}&=A.a^{\frac{1}{\mu}}.a_1^{\frac{m^\alpha}{\mu}}.a_2^{\frac{m^{2\alpha}}{\mu}}\ldots a_{\nu-1}^{\frac{m^{(\nu-1)\alpha}}{\mu}}, \\ s_1^{\frac{1}{\mu}}&=A_1.a^{\frac{m^\alpha}{\mu}}.a_1^{\frac{m^{2\alpha}}{\mu}}.a_2^{\frac{m^{3\alpha}}{\mu}}\ldots a_{\nu-1}^{\frac{1}{\mu}}, \\ s_2^{\frac{1}{\mu}}&=A_2.a^{\frac{m^{2\alpha}}{\mu}}.a_1^{\frac{m^{3\alpha}}{\mu}}.a_2^{\frac{m^{4\alpha}}{\mu}}\ldots a_{\nu-1}^{\frac{m^\alpha}{\mu}}, \\ &\Dots \\ s_{\nu-1}^{\frac{1}{\mu}}&=A_{\nu-1}.a^{\frac{m^{(\nu-1)\alpha}}{\mu}}.a_1^{\frac{1}{\mu}}.a_2^{\frac{m^\alpha}{\mu}}\ldots a_{\nu-1}^{\frac{m^{(\nu-2)\alpha}}{\mu}} \end{aligned}\]
\NFolio{II}{241}\[\begin{gathered} \begin{aligned} &\frac{1}{\mu}\log s=\log A+\frac{1}{\mu}\log a+\frac{m^\alpha}{\mu}\log a_1+\frac{m^{2\alpha}}{\mu}\log a_2+\cdots \\ &\frac{1}{\mu}\log s_1=\log A_1+\frac{m^\alpha}{\mu}\log a+\frac{m^{2\alpha}}{\mu}\log a_1+\frac{m^{3\alpha}}{\mu}\log a_2+\cdots \\ &\Dots \end{aligned} \\ s^{\frac{m^\alpha}{\mu}}:s_1^{\frac{1}{\mu}}=(A^{m^\alpha}:A_1).a_{\nu-1}^{\frac{m^{\nu\alpha}-1}{\mu}}. \end{gathered}\]

\ShortRule
\noindent \[\begin{gathered} \psi(y) \\ y^m+f(s).y^{m-1}+f'(s).y^{m-2}+\cdots=0=\varphi(y,s) \\ y^m+f(s').y^{m-1}+f'(s').y^{m-2}+\cdots=0=\varphi(y,s') \\ \varphi\varrho=0 \\ \varrho, \varrho_1, \varrho_2, \ldots \varrho_{\nu-1} \\ \varphi(s,\varrho)=0 \\ s, s', s'', \ldots s^{(\mu-1)} \\ \varphi(s_1,\varrho_1)=0 \\ s_1, s_1', s_1'', \ldots s_1^{(\mu-1)} \\ \varphi(s_2,\varrho_2)=0 \\ s_2, s_2', s_2'', \ldots s_2^{(\mu-1)} \\ \Dots \\ f(y,s,\varrho)=0 \\ f(y,s_1,\varrho_1)=0 \\ f(y,s_2,\varrho_2)=0 \\ \Dots \\ f(y,s_{\nu-1},\varrho_{\nu-1})=0 \\ F(y, s, s_1, s_2, \ldots s_{\nu-1}, \varrho, \varrho_1, \varrho_2, \ldots \varrho_{\nu-1})=0 \\ s_{\nu-1}, s_{\nu-2}, s_{\nu-3}, \ldots s_\varepsilon\end{gathered}\]
rational functions of
\[s, s_1, s_2, \ldots s_{\varepsilon-1}, \varrho, \varrho_1, \varrho_2, \ldots \varrho_{\nu-1}.\]
\NFolio{II}{242}\(F(y, s, s_1, s_2, \ldots s_{\varepsilon-1}, \varrho, \varrho_1, \varrho_2, \ldots \varrho_{\nu-1})\) is a factor of \(\psi(y)\) for all values of \(s\), \(s_1\), \(s_2\), \(\ldots\).

So the degree of \(\psi(y)\) is divisible by \(\mu^\varepsilon\).

There are two cases:
\[\begin{aligned} &\text{if} \quad \delta\psi(y)=\mu^\varepsilon, \\ &\text{if} \quad \delta\psi(y)=\mu^\varepsilon.\mu'. \end{aligned}\]
In the first case,
\[y=f(s, s_1, s_2, \ldots s_{\varepsilon-1}, \varrho, \varrho_1, \varrho_2, \ldots \varrho_{\nu-1}).\]
In the second case,
\[\begin{gathered} \delta F(y, s, s_1, \ldots \varrho, \varrho_1, \ldots)=\mu', \\ \begin{aligned} F(y, s, s_1, \ldots \varrho, \varrho_1, \ldots)=y^{\mu'}&+f(s, s_1, \ldots \varrho, \varrho_1, \ldots)y^{\mu'-1} \\ &+f'(s, s_1, \ldots \varrho, \varrho_1, \ldots)y^{\mu'-2} \\ &+\Dots.\end{aligned} \end{gathered}\]
Let
\[z=F(\alpha, s, s_1, \ldots \varrho, \varrho_1, \ldots).\]
The different radicals give \(z\) only \(\mu^\varepsilon\) different values; so \(z\) is a root of an equation of degree \(\mu^\varepsilon\). Consequently
\[\psi(y)=0\]
gives
\[y^{\mu'}+f(z).y^{\mu'-1}+f'(z).y^{\mu'-2}+\cdots=0,\]
where \(z\) is determined by an equation of degree \(\mu^\varepsilon\). \NFolio{II}{243}\[\begin{gathered} f(y,s) \\ f\left(y, \sqrt[\mu]{R}, p, q, \ldots\right)=0 \\ f\left(y, \sqrt[\mu]{R_1}, p_1, q_1, \ldots\right)=0 \\ f\left(y, \sqrt[\mu]{R_2}, p_2, q_2, \ldots\right)=0 \\ \Dots \\ f\left(y, \sqrt[\mu]{R_{\nu-1}}, p_{\nu-1}, q_{\nu-1}, \ldots\right)=0 \\ \psi(y)=\prod f\left(y, \sqrt[\mu]{R}, p, q, \ldots\right)=\prod f\left(y, \sqrt[\mu]{R_1}, p_1, q_1, \ldots\right)=\cdots \\ \cdots=\prod f\left(y, \sqrt[\mu]{R_{\nu-1}}, p_{\nu-1}, q_{\nu-1}, \ldots\right)=0 \\ f\left(y, \sqrt[\mu]{R}, \sqrt[\mu]{R_1}, \sqrt[\mu]{R_2}, \ldots \sqrt[\mu]{R_{\nu-1}}, p, q, \ldots p_1, q_1, \ldots p_{\nu-1}, q_{\nu-1}\right)=0 \\ f\left(y, \sqrt[\mu]{R}, \sqrt[\mu]{R_1}, \ldots \sqrt[\mu]{R_{\varepsilon-1}}, p, q, \ldots p_1, q_1, \ldots p_{\nu-1}, q_{\nu-1}, R_\varepsilon, R_{\varepsilon+1}\ldots R_{\nu-1}\right)=0\end{gathered}\]

\PaperStart{II-19}{2}{II, XIX. Fragments on elliptic functions}{1}
\NFolio{II}{244}\PaperNo{XIX.}
\PaperTitle{Fragments on elliptic functions}
\ShortRule
\Head{I.}
\Head{RESEARCHES ON ELLIPTIC FUNCTIONS.}
\Head{SECOND MEMOIR.}
In the memoir on elliptic functions published in volumes II and III of this journal\Fn{See vol. I, \Go{en-f-I-263}{p. 263} of this edition.}, I developed several properties of these functions by considering the inverse functions. I will continue these investigations in this second memoir.

\Head{\SecMark{II-19-s7}{§ 1.}§ 1.}
Let
\[\alpha=\frac{(m+\mu)\omega+(m-\mu)\varpi i}{2n+1},\tag{1}\]
where \(m\), \(\mu\), \(n\) are integers such that \(m+\mu\), \(m-\mu\), \(2n+1\) are not all divisible by the same factor. It follows from equation (31) of the memoir cited that we have
\[\varphi(\theta+(2n+1)\alpha)=\varphi\theta,\tag{2}\]
and that all the quantities \(\varphi\theta\), \(\varphi(\theta+\alpha)\), \(\varphi(\theta+2\alpha)\), \(\ldots\) \(\varphi(\theta+2n\alpha)\) are \NFolio{II}{245}different from one another, with \(\theta\) standing for an indeterminate quantity. With this settled, let us set
\[\varphi_1\theta=\varphi\theta.\varphi(\alpha+\theta).\varphi(\alpha-\theta).\varphi(2\alpha+\theta).\varphi(2\alpha-\theta)\ldots\varphi(n\alpha+\theta).\varphi(n\alpha-\theta).\tag{3}\]
It is clear from equation (2) that we have
\[\varphi_1\theta=\varphi_1(\theta\pm\alpha)=\varphi_1(\theta\pm2\alpha)=\cdots.\tag{4}\]

By formula (13), vol. II, \Go{en-f-II-107}{p. 107},
\[\varphi(\alpha+\beta).\varphi(\alpha-\beta)=\frac{\varphi^2\alpha-\varphi^2\beta}{1+e^2c^2\varphi^2\alpha.\varphi^2\beta},\tag{5}\]
we can write the expression for \(\varphi_1\theta\) as follows:
\[\varphi_1\theta=\varphi\theta\frac{\varphi^2\alpha-\varphi^2\theta}{1+e^2c^2\varphi^2\alpha.\varphi^2\theta}\cdot\frac{\varphi^22\alpha-\varphi^2\theta}{1+e^2c^2\varphi^22\alpha.\varphi^2\theta}\cdots\frac{\varphi^2n\alpha-\varphi^2\theta}{1+e^2c^2\varphi^2n\alpha.\varphi^2\theta}.\tag{6}\]
Thus \(\varphi_1\theta\) is a rational function of \(\varphi\theta\). Set \(\varphi\theta=x\). We have the equation
\[\left\{\begin{aligned}&0=x(\varphi^2\alpha-x^2)(\varphi^22\alpha-x^2)\ldots(\varphi^2n\alpha-x^2)\\&-\varphi_1\theta.(1+e^2c^2\varphi^2\alpha.x^2)(1+e^2c^2\varphi^22\alpha.x^2)\ldots(1+e^2c^2\varphi^2n\alpha.x^2),\end{aligned}\right.\tag{7}\]
which is of degree \(2n+1\) in \(x\). One root of this equation is \(x=\varphi\theta\). Now by formula (4), \(\varphi_1\theta\) does not change value when we put \(\theta+\nu\alpha\) in place of \(\theta\), where \(\nu\) is any integer whatever; so \(\varphi(\theta+\nu\alpha)\) is also a root. So since the \(2n+1\) quantities
\[\varphi\theta,\quad\varphi(\theta+\alpha),\quad\varphi(\theta+2\alpha),\ldots\varphi(\theta+2n\alpha)\]
are different from one another, they are the roots of equation (7).

Now we will prove the following theorem:

Every rational function of the quantities
\[\varphi\theta,\quad\varphi(\theta+\alpha),\ldots\varphi(\theta+2n\alpha)\]
that does not change value when \(\theta+\alpha\) is put in place of \(\theta\) can be expressed by
\[p\pm q\sqrt{\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\omega}{2}}\right)^2\right]\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\varpi i}{2}}\right)^2\right]},\]
where \(p\) and \(q\) are rational functions of \(\varphi_1\theta\).

Let \(\psi\theta\) be the function in question, so that
\[\psi(\theta+\alpha)=\psi\theta.\tag{8}\]
\NFolio{II}{246}Since, by formula (10), vol. II, \Go{en-f-II-105}{p. 105}, we have
\[\varphi(\theta+\nu\alpha)=\frac{\varphi\theta.f\nu\alpha.F\nu\alpha+\varphi\nu\alpha.f\theta.F\theta}{1+e^2c^2\varphi^2\theta.\varphi^2\nu\alpha},\tag{9}\]
we see that \(\psi\theta\) can be expressed rationally in terms of \(\varphi\theta\) and \(f\theta.F\theta\). Now we have
\[(f\theta.F\theta)^2=(1-c^2\varphi^2\theta)(1+e^2\varphi^2\theta),\]
so \(\psi\theta\) can be put in the form
\[\psi\theta=\psi_1\theta+\psi_2\theta.f\theta.F\theta,\tag{10}\]
where \(\psi_1\theta\) and \(\psi_2\theta\) are rational functions of \(\varphi\theta\).

Now put \(-\alpha\) in place of \(\alpha\) in the function \(\psi\theta\), and denote the corresponding value of \(\psi\theta\) by \({}'\psi\theta\). It follows from equation (9) that we get the value of \({}'\psi\theta\) by changing the sign of the radical \(f\theta.F\theta\) in the expression for \(\psi\theta\). So
\[{}'\psi\theta=\psi_1\theta-\psi_2\theta.f\theta.F\theta.\tag{11}\]
It is likewise clear that the function \({}'\psi\theta\) does not change value when we put \(\theta+\alpha\) in place of \(\theta\), so that
\[{}'\psi(\theta+\alpha)={}'\psi\theta.\tag{12}\]
Equations (10) and (11) give
\[\left\{\begin{aligned}\psi_1\theta&=\frac{1}{2}(\psi\theta+{}'\psi\theta),\\\psi_2\theta.f\theta.F\theta&=\frac{1}{2}(\psi\theta-{}'\psi\theta).\end{aligned}\right.\tag{13}\]
Consider the function \(\psi_1\theta\) first. By equations (8) and (12) we have \(\psi_1(\theta+\alpha)=\psi_1\theta\); so on putting \(\theta+\alpha\), \(\theta+2\alpha\), \(\ldots\) in place of \(\theta\) in turn, we have
\[\psi_1\theta=\psi_1(\theta+\alpha)=\psi_1(\theta+2\alpha)=\cdots=\psi_1(\theta+2n\alpha),\]
from which we deduce
\[\psi_1\theta=\frac{1}{2n+1}\left\{\psi_1\theta+\psi_1(\theta+\alpha)+\psi_1(\theta+2\alpha)+\cdots+\psi_1(\theta+2n\alpha)\right\}.\]
Now \(\psi_1\theta\) is a rational function of \(\varphi\theta\), so the right-hand side of this equation is a rational and symmetric function. So by a known theorem of algebra we can express \(\psi_1\theta\) rationally in terms of the coefficients of equation (7), that is, \(\psi_1\theta\) is a rational function of \(\varphi_1\theta\).

If we square the function \(\psi_2\theta.f\theta.F\theta\), we have a \NFolio{II}{247}rational function of \(\varphi\theta\) that does not change value when we put \(\theta+\alpha\) in place of \(\theta\). So \((\psi_2\theta.f\theta.F\theta)^2\), like \(\psi_1\theta\), can be expressed rationally in terms of \(\varphi_1\theta\). We see, then, that we can write
\[\psi\theta=p\pm\sqrt{q'},\]
where \(p\) and \(q'\) are rational functions of \(\varphi_1\theta\).

Now we can extract the square root of the function \(q'\) in part. Let
\[\begin{aligned}\chi\theta=(\varphi\theta)^2\varphi(\theta+\alpha)+[\varphi(\theta+\alpha)]^2\varphi(\theta+2\alpha)+[\varphi(\theta+2\alpha)]^2\varphi(\theta+3\alpha)+\cdots\\\cdots+[\varphi(\theta+(2n-1)\alpha)]^2\varphi(\theta+2n\alpha)+[\varphi(\theta+2n\alpha)]^2\varphi\theta,\end{aligned}\]
and denote by \({}'\chi\theta\) the value of \(\chi\theta\) that comes from changing \(\alpha\) to \(-\alpha\). By what precedes, we have
\[\begin{aligned}\chi\theta&=\chi_1\theta+\chi_2\theta.f\theta.F\theta,\\{}'\chi\theta&=\chi_1\theta-\chi_2\theta.f\theta.F\theta,\end{aligned}\]
where \(\chi_1\theta\) and \(\chi_2\theta\) are rational functions of \(\varphi\theta\).

This gives
\[\frac{1}{2}(\chi\theta-{}'\chi\theta)=\chi_2\theta.f\theta.F\theta=\pm\sqrt{r},\tag{14}\]
where \(r\) is a rational function of \(\varphi_1\theta\). Once we know \(\sqrt{r}\), we can find \(\sqrt{q'}\) as follows.

Equations (13) and (14) give
\[\frac{\psi\theta-{}'\psi\theta}{\chi\theta-{}'\chi\theta}=\frac{\psi_2\theta}{\chi_2\theta}=\pi\theta,\]
where \(\pi\theta\) is a rational function of \(\varphi\theta\) that stays the same when we change \(\theta\) to \(\theta+\alpha\); so we can express \(\pi\theta\) rationally in terms of \(\varphi_1\theta\). So we have
\[\psi\theta-{}'\psi\theta=q(\chi\theta-{}'\chi\theta),\]
where \(q\) is a rational function of \(\varphi_1\theta\). So by equation (14),
\[\frac{1}{2}(\psi\theta-{}'\psi\theta)=\pm q\sqrt{r},\]
and consequently
\[\psi\theta=p\pm q\sqrt{r}.\]
The function \(r\), which has the same value whatever the form of \(\psi\theta\) may be, can be found as follows:

First, I say that \(r\) must be an integral function of \(\varphi_1\theta\). For if we had \(r=\frac{r''}{r'}\), where \(r''\) and \(r'\) are integral functions of \(\varphi_1\theta\), then \(r'\) would have \NFolio{II}{248}a factor \(\varphi_1\theta-\varphi_1\delta\) for which \(\varphi_1\delta\) is not infinite. Now if \(r'\) is divisible by \(\varphi_1\theta-\varphi_1\delta\), the function \(r\) is infinite for \(\theta=\delta\); that is, by equation (14) we have
\[\chi\delta-{}'\chi\delta=\frac{1}{0}.\]
But the expression for \(\chi\theta\) shows that this equation cannot hold unless a quantity of the form \(\varphi(\delta\pm\nu\alpha)\) is infinite. Now by equation (3) this would give \(\varphi_1\delta=\frac{1}{0}\), which is impossible. So we conclude that \(r\) must be an integral function of \(\varphi_1\theta\).

With this settled, let \(\varphi\theta=x\), and suppose we expand the functions \(\varphi_1\theta\) and \(\chi\theta\), \({}'\chi\theta\) in descending powers of \(x\). It is clear from the expressions for these functions that we have
\[\varphi_1\theta=ax+\varepsilon,\quad\chi\theta-{}'\chi\theta=Ax^2+\varepsilon',\]
where \(a\) and \(A\) are constants, and \(\varepsilon\) and \(\varepsilon'\) contain only powers lower than \(x\) and \(x^2\), respectively. So if we suppose that \(r\) is of degree \(\nu\) in \(\varphi_1\theta\), we have by equation (14)
\[\begin{gathered}r=\frac{1}{4}(\chi\theta-{}'\chi\theta)^2,\\a'.x^\nu+\cdots=\frac{1}{4}A^2.x^4+\cdots.\end{gathered}\]
So \(\nu=4\), and consequently \(r\) is of the fourth degree. Now equation (14) shows that the function \(r\) vanishes if we give \(\theta\) any one of the four values \(\frac{\omega}{2}\), \(-\frac{\omega}{2}\), \(\frac{\varpi}{2}i\), \(-\frac{\varpi}{2}i\). For we have \(f\left(\pm\frac{\omega}{2}\right)=0\) and \(F\left(\pm\frac{\varpi}{2}i\right)=0\). Noting, then, that \(\varphi_1\left(-\frac{\omega}{2}\right)=-\varphi_1\left(\frac{\omega}{2}\right)\) and \(\varphi_1\left(-\frac{\varpi}{2}i\right)=-\varphi_1\left(\frac{\varpi}{2}i\right)\), we see that \(r\) is divisible by the function
\[\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\omega}{2}}\right)^2\right]\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\varpi}{2}i}\right)^2\right],\]
for \(\varphi_1\frac{\varpi}{2}i\) is different from \(\varphi_1\frac{\omega}{2}\). Since \(r\) is of the fourth degree, we therefore have
\[r=C\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\omega}{2}}\right)^2\right]\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\varpi}{2}i}\right)^2\right],\]
where \(C\) is a constant. This proves our theorem.

\NFolio{II}{249}If \(\psi\theta\) is an integral function of the quantities \(\varphi\theta\), \(\varphi(\theta+\alpha)\), \(\varphi(\theta+2\alpha)\), \(\ldots\) \(\varphi(\theta+2n\alpha)\), \(p\) and \(q\) are likewise integral functions of \(\varphi_1\theta\). For this can be proved in just the same way as for the function \(r\). Likewise, if we denote by \(\nu\) the exponent of the highest power of the quantities \(\varphi\theta\), \(\varphi(\theta+\alpha)\), \(\ldots\) in the function \(\psi\theta\), we see, by expanding in descending powers of \(\varphi\theta\), that the functions \(p\) and \(q\) are of degrees at most \(\nu\) and \(\nu-2\) in \(\varphi_1\theta\), respectively. So we have the following theorem:

Any integral function \(P\) of the quantities
\[\varphi\theta,\quad\varphi(\theta+\alpha),\ldots\varphi(\theta+2n\alpha)\]
that does not change value when \(\theta+\alpha\) is put in place of \(\theta\) can be expressed by
\[P=p\pm q\sqrt{\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\omega}{2}}\right)^2\right]\left[1-\left(\frac{\varphi_1\theta}{\varphi_1\frac{\varpi}{2}i}\right)^2\right]},\]
where \(p\) and \(q\) are integral functions of \(\varphi_1\theta\), the first of degree \(\nu\) and the second of degree \(\nu-2\), supposing that \(P\) is of degree \(\nu\) in one of the quantities
\[\varphi\theta,\quad\varphi(\theta+\alpha),\ldots\varphi(\theta+2n\alpha).\]

If we suppose \(\nu=1\), \(q\) is equal to zero. In this case, then, \(P\) is an integral function of the form
\[P=A+B.\varphi_1\theta,\]
where \(A\) and \(B\) are constants. We find the value of \(A\) by setting \(\theta=0\), and that of \(B\) by setting \(\varphi\theta=\frac{1}{0}\) after dividing by \(\varphi\theta\).

For example, let
\[P=\pi(\theta)+\pi(\theta+\alpha)+\pi(\theta+2\alpha)+\cdots+\pi(\theta+2n\alpha),\]
where
\[\pi\theta=\varphi\theta.\varphi(\theta+\nu_1\alpha).\varphi(\theta+\nu_2\alpha)\ldots\varphi(\theta+\nu_\omega\alpha)\]
and where \(\nu_1\), \(\nu_2\), \(\ldots\) \(\nu_\omega\) are unequal integers less than \(2n+1\). On setting \(\theta=0\), we have
\[A=\pi(\alpha)+\pi(2\alpha)+\cdots+\pi(2n\alpha).\]
We find the value of \(B\) by differentiating and then setting \(\theta=0\), namely
\[B=\frac{dP}{d\theta}\quad\text{for}\quad\theta=0.\]
\NFolio{II}{250}Notice that one of the quantities \(A\) and \(B\) is always equal to zero: namely, we have \(B=0\) if \(\omega\) is an odd number, and \(A=0\) if \(\omega\) is an even number. So, for example, if \(\omega=0\),
\[\varphi\theta+\varphi(\theta+\alpha)+\varphi(\theta+2\alpha)+\cdots+\varphi(\theta+2n\alpha)=B.\varphi_1\theta,\]
and if \(\omega=1\), \(\nu_1=1\),
\[\begin{aligned}\varphi\theta.\varphi(\theta+\alpha)+\varphi(\theta+\alpha).\varphi(\theta+2\alpha)+\cdots+\varphi(\theta+2n\alpha)\varphi\theta\\=\varphi\alpha.\varphi2\alpha+\varphi2\alpha.\varphi3\alpha+\cdots+\varphi(2n-1)\alpha.\varphi2n\alpha.\end{aligned}\]

\ShortRule
\Head{II.}
We can find still other relations among the quantities of the form \(\varphi\left(\frac{m\omega+m'\varpi i}{2n+1}\right)\) by means of the formula
\[\psi\theta.\psi_1\theta=A(y^2-f^2).\]
For if we substitute for \(y\) and \(f\) their values \(\varphi_1(a\theta)\) and \(\varphi_1\left(\frac{m\varpi_1i}{2n+1}\right)=\varphi_1\left(\frac{m\varpi i}{2n+1}a\right)\), we have
\[\psi\theta.\psi_1\theta=A\left\{\varphi_1^2(a\theta)-\varphi_1^2\left(a\frac{m\varpi i}{2n+1}\right)\right\},\]
from which, on setting \(\theta=\frac{m\varpi i}{2n+1}\), we get
\[\psi\frac{m\varpi i}{2n+1}\cdot\psi_1\frac{m\varpi i}{2n+1}=0,\]
that is,
\[0=\varphi\left(\frac{m\varpi i}{2n+1}\right)+\delta^\mu\varphi\left(\frac{m\varpi i}{2n+1}+\alpha\right)+\delta^{2\mu}\varphi\left(\frac{m\varpi i}{2n+1}+2\alpha\right)+\cdots+\delta^{2n\mu}\varphi\left(\frac{m\varpi i}{2n+1}+2n\alpha\right),\]
if we choose the integer \(m\) suitably.

If for brevity we set \(\frac{m\varpi i}{2n+1}=\theta i\), we can write the preceding formula as follows:
\[\begin{gathered}0=\varphi(\theta i)+\delta^{n\mu}\varphi\left(\frac{\alpha}{2}-\theta i\right)-\delta^{-n\mu}\varphi\left(\frac{\alpha}{2}+\theta i\right)-\delta^{2n\mu}\varphi(\alpha-\theta i)+\delta^{-2n\mu}\varphi(\alpha+\theta i)+\cdots\\\Dots.\end{gathered}\]

\NFolio{II}{251}If we set \(n\mu=t(2n+1)+\nu\), we have
\[\begin{gathered}\delta^{n\mu}=\delta^\nu;\quad\varphi\left(k\frac{\alpha}{2}\pm\frac{2n^2\mu}{2n+1}\varpi i\right)=\varphi\left(k\frac{\alpha}{2}\pm2nt\varpi i\pm\frac{2n\nu}{2n+1}\varpi i\right)\\=\varphi\left(k\frac{\alpha}{2}\pm\frac{2n\nu}{2n+1}\varpi i\right)=\varphi\left(k\frac{\alpha}{2}\pm\nu\varpi i\mp\frac{\nu\varpi i}{2n+1}\right)=(-1)^\nu\varphi\left(k\frac{\alpha}{2}\mp\frac{\nu\varpi i}{2n+1}\right),\end{gathered}\]
so by substitution,
\[\begin{gathered}0=-\varphi\left(\frac{\nu\varpi i}{2n+1}\right)+\delta^\nu\varphi\left(\frac{\omega+\nu\varpi i}{2n+1}\right)-\delta^{-\nu}\varphi\left(\frac{\omega-\nu\varpi i}{2n+1}\right)-\delta^{2\nu}\varphi\left(\frac{2\omega+\nu\varpi i}{2n+1}\right)+\delta^{-2\nu}\varphi\left(\frac{2\omega-\nu\varpi i}{2n+1}\right)\\+\cdots+(-1)^{n+1}\left\{\delta^{n\nu}\varphi\left(\frac{n\omega+\nu\varpi i}{2n+1}\right)-\delta^{-n\nu}\varphi\left(\frac{n\omega-\nu\varpi i}{2n+1}\right)\right\},\end{gathered}\]
where \(\nu\) can be any integer whatever.

By changing \(c\) to \(e\) and \(e\) to \(c\), we deduce this other formula:
\[\begin{gathered}0=-\varphi\left(\frac{\nu\omega}{2n+1}\right)+\delta^\nu\varphi\left(\frac{\nu\omega-\varpi i}{2n+1}\right)+\delta^{-\nu}\varphi\left(\frac{\nu\omega+\varpi i}{2n+1}\right)-\delta^{2\nu}\varphi\left(\frac{\nu\omega-2\varpi i}{2n+1}\right)-\delta^{-2\nu}\varphi\left(\frac{\nu\omega+2\varpi i}{2n+1}\right)\\+\cdots+(-1)^{n+1}\left\{\delta^{n\nu}\varphi\left(\frac{\nu\omega-n\varpi i}{2n+1}\right)+\delta^{-n\nu}\varphi\left(\frac{\nu\omega+n\varpi i}{2n+1}\right)\right\}.\end{gathered}\]

If, for example, we set \(n=1=\nu\), we have
\[\Dots\]

\ShortRule
\Head{III.}
We spoke above of a particular way to determine the integral functions \(p\) and \(q\) in the formula\quad. We will set it out in what follows.

If, for brevity, we set \(f(2n+1)\theta.F(2n+1)\theta=r\), we have
\[(\psi\theta)^{2n+1}=p+qr,\]
and from this, by putting \(\omega-\theta\) in place of \(\theta\),
\[[\psi(\omega-\theta)]^{2n+1}=p-qr.\]
Consequently, on multiplying, we have
\[[\psi\theta.\psi(\omega-\theta)]^{2n+1}=p^2-q^2.r^2.\]
\NFolio{II}{252}Now we have \(\psi(\theta+\alpha)=\delta^{-k}.\psi\theta\). So on putting \(\omega-\alpha-\theta\) in place of \(\theta\), we have \(\psi(\omega-\theta)=\delta^{-k}.\psi\left(\omega-(\theta+\alpha)\right)\), which gives \(\psi\left(\omega-(\theta+\alpha)\right)=\delta^k\psi(\omega-\theta)\), and consequently
\[\psi(\theta+\alpha).\psi\left(\omega-(\theta+\alpha)\right)=\psi\theta.\psi(\omega-\theta).\]
In the same way we have
\[\psi(\theta+\beta).\psi\left(\omega-(\theta+\beta)\right)=\psi\theta.\psi(\omega-\theta).\]
The function \(\psi\theta.\psi(\omega-\theta)\), which, as is easy to see, is an integral function of the roots of the equation\quad, therefore has the property that it does not change value when we change \(\theta\) to \(\theta+\alpha\) or to \(\theta+\beta\). Consequently, by the 1st theorem, we have
\[\psi\theta.\psi(\omega-\theta)=v+v'.f(2n+1)\theta.F(2n+1)\theta,\]
where \(v\) and \(v'\) are integral functions of \(\varphi(2n+1)\theta\), the first of degree 2 and the second of degree zero. So \(v'\) is constant, and \(v\) is of the form \(A+B\varphi(2n+1)\theta+C[\varphi(2n+1)\theta]^2\). Changing \(\theta\) to \(\omega-\theta\) gives
\[\psi(\omega-\theta).\psi\theta=v-v'.f(2n+1)\theta.F(2n+1)\theta,\]
so \(v'=0\). We also have \(\psi(\omega+\theta)=-\psi\theta\) and \(\psi(-\theta)=-\psi(\omega-\theta)\), so \(v\) must stay the same when we change \(\theta\) to \(-\theta\). Consequently we have \(B=0\), and
\[\psi\theta.\psi(\omega-\theta)=C\{[\varphi(2n+1)\theta]^2-f^2\},\]
where \(C\) and \(f\) are two constants.

With this settled, the equation\quad gives this one:
\[p^2-q^2r^2=C^{2n+1}\{[\varphi(2n+1)\theta]^2-f^2\}^{2n+1}.\]
The integral functions \(p\) and \(q\) must therefore be such that they satisfy this equation for any value whatever of \(\varphi(2n+1)\theta\). Now this condition is enough to determine them if we only know the value of \(C\). We find it by setting, in the equation\quad, \(\varphi\theta=\frac{1}{0}\) after dividing both sides by \((\varphi\theta)^2\). We then find, on noting that
\[\begin{gathered}\frac{\psi\theta}{\varphi\theta}=1=\frac{\psi(\omega-\theta)}{\varphi\theta},\quad\text{and}\quad\frac{\varphi(2n+1)\theta}{\varphi\theta}=\frac{1}{2n+1},\\C=(2n+1)^2.\end{gathered}\]
Knowing \(C\), we find \(f\) by setting \(\theta=0\), namely
\[\psi0.\psi\omega=-Cf^2=-(2n+1)^2f^2.\]
\NFolio{II}{253}Now it is clear from the formula\quad that
\[\psi0=-\psi\omega=\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\varphi(m\alpha+\mu\beta).\delta^{mk+\mu k'},\]
so by substituting and extracting the square root we have
\[f=\frac{1}{2n+1}\cdot\Sum{m}{0}{2n}\Sum{\mu}{0}{2n}\varphi(m\alpha+\mu\beta).\delta^{mk+\mu k'}.\]
With this settled, let us return to the equation\quad. Setting \(\varphi(2n+1)\theta=y\) in it, we have
\[\begin{aligned}p&=a_0y+a_1y^3+a_2y^5+\cdots+a_ny^{2n+1},\\q&=b_0+b_1y^2+b_2y^4+\cdots+b_{n-1}y^{2n-2},\\r^2&=(1-c^2y^2)(1+e^2y^2),\end{aligned}\]
so
\[\begin{gathered}(a_0y+a_1y^3+\cdots+a_ny^{2n+1})^2-(b_0+b_1y^2+\cdots+b_{n-1}y^{2n-2})^2(1-c^2y^2)(1+e^2y^2)\\=(2n+1)^{4n+2}(y^2-f^2)^{2n+1}.\end{gathered}\]

\PaperStart{II-20}{2}{II. Letters to Holmboe}{1}
\NFolio{II}{254}\PaperNo{XX.}
\PaperTitle{Extracts from some letters to Holmboe}
\ShortRule
\Right{Copenhagen, in the year \(\sqrt[3]{6064321219}\)\Fn{August 3, 1823.}}
\Right{(counting the decimal fraction.)}
That little memoir, which, as you’ll remember, deals with inverse functions of elliptic transcendental functions, and in which I’d proved something impossible—I asked Mr. Degen to look it over, but he couldn’t find a flaw in the reasoning or see where the mistake was. I’ll be damned if I know how to get out of it.\Nor{1}

I’ve tried to prove that the equation
\[a^n=b^n+c^n\]
is impossible in integers when \(n\) is greater than 2, but all I’ve found are the following theorems, which are rather curious.

\Head{\emph{Theorem} I.}
The equation \(a^n=b^n+c^n\), where \(n\) is a prime number, is impossible when one or more of the quantities \(a\), \(b\), \(c\), \(a+b\), \(a+c\), \(b-c\), \(\sqrt[m]{a}\), \(\sqrt[m]{b}\), \(\sqrt[m]{c}\) are prime numbers.

\NFolio{II}{255}\Head{\emph{Theorem} II.}
If we have
\[a^n=b^n+c^n,\]
each of the quantities \(a\), \(b\), \(c\) can always be split into two relatively prime factors, so that if we set \(a=\alpha.a'\), \(b=\beta.b'\), \(c=\gamma.c'\), one of the following 5 cases holds:
\[\begin{array}{llll}\text{1.}&a=\frac{a'^n+b'^n+c'^n}{2},&b=\frac{a'^n+b'^n-c'^n}{2},&c=\frac{a'^n+c'^n-b'^n}{2}.\\\text{2.}&a=\frac{n^{n-1}a'^n+b'^n+c'^n}{2},&b=\frac{n^{n-1}a'^n+b'^n-c'^n}{2},&c=\frac{n^{n-1}a'^n+c'^n-b'^n}{2}.\\\text{3.}&a=\frac{a'^n+n^{n-1}b'^n+c'^n}{2},&b=\frac{a'^n+n^{n-1}b'^n-c'^n}{2},&c=\frac{a'^n+c'^n-n^{n-1}b'^n}{2}.\\\text{4.}&a=\frac{n^{n-1}(a'^n+b'^n)+c'^n}{2},&b=\frac{n^{n-1}(a'^n+b'^n)-c'^n}{2},&c=\frac{n^{n-1}(a'^n-b'^n)+c'^n}{2}.\\\text{5.}&a=\frac{a'^n+n^{n-1}(b'^n+c'^n)}{2},&b=\frac{a'^n+n^{n-1}(b'^n-c'^n)}{2},&c=\frac{a'^n-n^{n-1}(b'^n-c'^n)}{2}.\end{array}\]

\Head{\emph{Theorem} III.}
For the equation \(a^n=b^n+c^n\) to be possible, \(a\) must have one of the following three forms:
\[\begin{array}{ll}\text{1.}&a=\frac{x^n+y^n+z^n}{2},\\\text{2.}&a=\frac{x^n+y^n+n^{n-1}z^n}{2},\\\text{3.}&a=\frac{x^n+n^{n-1}(y^n+z^n)}{2},\end{array}\]
with \(x\), \(y\), and \(z\) having no common factors.

\Head{\emph{Theorem} IV.}
The quantity \(a\) cannot be less than \(\frac{9^n+5^n+4^n}{2}\), and the smallest of the quantities \(a\), \(b\), \(c\) cannot be less than \(\frac{9^n-5^n+4^n}{2}\).

\NFolio{II}{256}\Right{January 16, 1826.}
Since I arrived in Berlin, I’ve also been working on the solution to the following general problem: \emph{Find all the equations that are algebraically solvable.} I haven’t finished it yet, but as far as I can tell, I’ll succeed. As long as the degree of the equation is a prime number, it’s not so difficult, but when that number is composite, the devil takes a hand.\Nor{2} I applied this to equations of the fifth degree and was lucky enough to solve the problem in that case. I’ve found a great many solvable equations besides those known so far. When I’ve finished the memoir, as I hope to, I flatter myself that it will be a good one. It will be general, and there will be method to it, which seems to me the most important thing.

Another problem I’ve been thinking about a great deal is the summation of the series
\[\cos mx+m\cos(m-2)x+\frac{m(m-1)}{2}\cos(m-4)x+\cdots.\]
When \(m\) is a positive integer, the sum of this series is, as you know, \((2\cos x)^m\), but when \(m\) is not an integer, this no longer holds unless \(x\) is less than \(\frac{\pi}{2}\). No problem has occupied mathematicians more lately than this one. Poisson, Poinsot, Plana, Crelle, and a host of others have tried to solve it, and Poinsot was the first to find a correct sum, but his reasoning is all wrong, and no one has managed it yet. I was lucky enough to prove it rigorously.

I found
\[\begin{aligned}&\cos mx+m\cos(m-2)x+\cdots=(2+2\cos2x)^{\frac{m}{2}}\cos mk\pi\\&\sin mx+m\sin(m-2)x+\cdots=(2+2\cos2x)^{\frac{m}{2}}\sin mk\pi.\end{aligned}\]
Here \(m\) is a quantity between the limits \(-1\) and \(+\infty\), \(k\) is an integer, and \(x\) is a quantity between the limits \((k-\frac{1}{2})\pi\) and \((k+\frac{1}{2})\pi\). When \(m\) is between \(-1\) and \(-\infty\), the two series are divergent, and consequently they have no sum. Divergent series are on the whole something quite fatal, and it is a disgrace that anyone dares to base a \NFolio{II}{257}proof on them.\Nor{3} You can prove anything you like by using them, and they are the ones that have done so much harm and given birth to so many paradoxes. Can you imagine anything more horrible than spouting
\[0=1-2^n+3^n-4^n+\text{etc.},\]
with \(n\) a positive integer?\Nor{4} In short, my eyes have been opened in a striking way, for apart from the simplest cases, such as geometric series, there is hardly an infinite series in mathematics whose sum has been rigorously determined; in other words, the most essential part of mathematics has no foundation. For the most part the results are right, it’s true, but that’s a very strange thing. I’m trying to find out why, a very interesting problem. I think there are very few theorems involving infinite series that you could name whose proofs I couldn’t raise sound objections to. Do that, and I’ll answer you. The binomial formula itself still hasn’t been proved rigorously. I’ve found that
\[(1+x)^m=1+mx+\frac{m(m-1)}{2}x^2+\cdots\]
for all values of \(m\) when \(x\) is less than one. When \(x\) is equal to \(+1\), the same formula holds, but only if \(m\) is greater than \(-1\), and when \(x\) is equal to \(-1\), the formula holds only for positive values of \(m\). For all other values of \(x\) and \(m\), the series \(1+mx+\text{etc.}\) is divergent. Taylor’s theorem, the basis of all infinitesimal calculus, is no better founded. I’ve found only one rigorous proof of it, and that’s Mr. Cauchy’s, in his \emph{Résumé des leçons sur le calcul infinitésimal}, where he proved that
\[\varphi(x+\alpha)=\varphi x+\alpha\varphi'x+\frac{\alpha^2}{2}\varphi''x+\cdots\]
as long as the series is convergent; but people use it without a second thought in every case. To show by a general example (\emph{sit venia verbo}) how badly people reason and how much you have to be on your guard, I’ll take the following one. Let
\[a_0+a_1+a_2+a_3+\text{etc.}\]
be any infinite series. You know that a very common way to find its sum is to look for the sum of this one: \NFolio{II}{258}\[a_0+a_1x+a_2x^2+\cdots\]
and then set \(x=1\) in the result. That’s quite right, but it seems to me we shouldn’t accept it without proof; for even if it has been proved that
\[\varphi x=a_0+a_1x+a_2x^2+\cdots\]
for all values of \(x\) less than one, it doesn’t follow that the same holds for \(x\) equal to 1. The series \(a_0+a_1x+a_2x^2+\cdots\) might very well approach a quantity quite different from \(a_0+a_1+a_2+\cdots\) as \(x\) gets closer and closer to one. This is clear in the general case where the series is divergent, for then it has no sum. I’ve proved that this procedure is sound when the series is convergent. The following example shows how you can go wrong. It can be proved rigorously that for all values of \(x\) less than \(\pi\) we have
\[\frac{x}{2}=\sin x-\frac{1}{2}\sin2x+\frac{1}{3}\sin3x-\text{etc.}\]
It might seem that we could conclude that the same formula holds for \(x=\pi\); but that would give
\[\frac{\pi}{2}=\sin\pi-\frac{1}{2}\sin2\pi+\frac{1}{3}\sin3\pi-\text{etc.}=0,\]
an absurd result. You can find infinitely many examples like it.

The theory of infinite series in general is still on very shaky ground. People apply all the operations to infinite series as if they were finite; but is that really allowed? I don’t think so. Where has anyone proved that you get the differential of an infinite series by taking the differential of each term? Nothing is easier than giving examples where that isn’t right; for instance,
\[\frac{x}{2}=\sin x-\frac{1}{2}\sin2x+\frac{1}{3}\sin3x-\text{etc.}\]
Differentiating gives
\[\frac{1}{2}=\cos x-\cos2x+\cos3x-\text{etc.},\]
a completely false result, for this series is divergent.

The same goes for multiplication and division of infinite series. I’ve begun to examine the most important rules that (at present) are generally accepted for these operations, and to show when they’re right and when they’re not. It’s going quite well, and it interests me enormously.

\ShortRule
\NFolio{II}{259}\Right{Paris, October 24, 1826.}
How I long to hear from you! You have no idea. So don’t disappoint me: send me a few lines to cheer me up in my isolation; for, to tell you the truth, this capital, the noisiest on the continent, feels like a desert to me just now. I know hardly anyone; you see, in the warmer months everyone is in the country, so nobody is to be seen. So far I’ve met only Messrs. Legendre, Cauchy, and Hachette, and a few less famous though very able mathematicians: Mr. Saigey, editor of the Bulletin des Sciences, and Mr. Lejeune Dirichlet, a Prussian who came to see me the other day thinking I was a fellow countryman. He’s a mathematician of great insight. Together with Mr. Legendre he proved that it’s impossible to solve the equation \(x^5+y^5=z^5\) in integers, and some other very fine things. Legendre is extremely obliging, but unfortunately very old.\Nor{5} Cauchy is mad, and there is no getting on with him, although at the moment he is the one who knows how mathematics should be done. What he does is excellent, but very muddled. At first I understood hardly any of it; now I see it more clearly. He’s having a series of memoirs published under the title \emph{Exercices de mathématiques}. I buy them and read them faithfully. There have been 9 issues since the beginning of this year.\Nor{6} Cauchy is the only one doing pure mathematics at present. Poisson, Fourier, Ampère, and the others are working exclusively on magnetism and other subjects in physics. Mr. Laplace isn’t writing anything anymore, I think. His last work was a supplement to his \emph{Théorie des probabilités}. I’ve often seen him at the Institute. He’s a very lively little man. Poisson is a little gentleman; he knows how to carry himself with great dignity, and so does Mr. Fourier. Lacroix is very old.\Nor{7} Mr. Hachette is going to introduce me to several of these gentlemen.

The French are much more reserved with foreigners than the Germans. It’s very hard to get close to them, and I don’t dare set my sights that high; in any case, anyone just starting out has a hard time getting \NFolio{II}{260}noticed here. I’ve just finished a substantial treatise on a certain class of transcendental functions to present to the Institute, which I’m to do next Monday. I showed it to Mr. Cauchy, but he barely deigned to glance at it. And I venture to say, without boasting, that it’s good work. I’m curious to hear what the Institute thinks of it. I’ll be sure to tell you. I’ve written several other memoirs, chiefly for Mr. Crelle’s journal, of which 3 issues have come out, and some for Mr. Gergonne’s Annales as well. An extract from my memoir on the impossibility of solving algebraic equations was published in Mr. Férussac’s bulletin. I prepared it myself. I’ve written and will write other articles for this bulletin. It’s very tedious work\Nor{8} when you haven’t written the treatise yourself, but after all it’s for Mr. Crelle, the most honest man in the world. I keep up a steady correspondence with him. I’m working now on the theory of equations, my favorite subject, and I’ve at last found a way to solve this general problem: \emph{Determine the form of all algebraic equations that can be solved algebraically.} I’ve found infinitely many of the 5th, 6th, and 7th degrees that no one had caught a whiff of until now. At the same time I have the most direct solution of equations of the first 4 degrees, along with the obvious reason why these are the only solvable ones and the others aren’t. As for equations of the 5th degree, I’ve found that when such an equation is algebraically solvable, the root must have the following form:
\[x=A+\sqrt[5]{R}+\sqrt[5]{R'}+\sqrt[5]{R''}+\sqrt[5]{R'''},\]
where \(R\), \(R'\), \(R''\), \(R'''\) are the 4 roots of an equation of the 4th degree and can be expressed by square roots alone. The expressions and signs gave me a lot of trouble in this problem. I’m also working on imaginary quantities, where there’s still a great deal to do; then on integral calculus, and above all on the theory of infinite series, which has been so poorly founded up to now. Still, I can’t expect to see a satisfactory result from this before I’m settled at home, if that ever happens. I regret allowing two years for my travels; a year and a half would have been enough. I’m homesick, and already my time abroad, here or elsewhere, isn’t doing me as much good as you might think. I’m now familiar with everything of any importance that pure mathematics has to offer, and all I want is to be able to devote my time entirely to writing up what I’ve gathered. I have so much still to do, but as long as I’m abroad, \NFolio{II}{261}none of it goes very well. If only I had my professorship, just as Mr. Keilhau has his! My position isn’t secure, it’s true, but I’m not worried about it; if fortune deserts me in one respect, perhaps she’ll smile on me in another.

\ShortRule
\Right{[Paris, December 1826.]\Fn{This letter is undated.}}
You tell me you’ve read the first two issues of Mr. Crelle’s journal. The memoirs I’ve had published there, except for the one on equations, aren’t worth much, but that will come, you’ll see. I hope you’ll be pleased with a long memoir in the 3rd issue, on an integral; but the one that gives me the most pleasure is a memoir, now in press for the 4th issue, on the simple series \(1+mx+\frac{m(m-1)}{2}x^2+\cdots\). I venture to say it’s the first rigorous proof of the binomial formula in all possible cases, as well as of a great many other formulas, some of them known, it’s true, but very poorly proved. In the next issue (January) of Mr. Gergonne’s Annales, a short memoir of mine on elimination will appear. That was to see if he’d publish it. One of these days I’ll send him a better one on expanding continuous or discontinuous functions in cosines or sines of multiple arcs. In it I prove a known formula, but one that’s been proved rather carelessly up to now. I’ll also send Mr. Gergonne a long memoir on elliptic functions with many curious things in it that, I flatter myself, are bound to strike a few readers here and there. Among other things it deals with dividing the arc of the lemniscate. You’ll see how pretty it is. I’ve found that with ruler and compass you can divide the lemniscate into \(2^n+1\) equal parts when that number is prime. The division depends on an equation of degree \((2^n+1)^2-1\), but I’ve found its complete solution by means of square roots. That also let me get to the bottom of the mystery that has hung over Mr. Gauss’s theory of dividing the circumference of the circle. I can see as clear as day how he got there. What I’ve just said about the lemniscate is one of the \NFolio{II}{262}fruits of my research on the theory of equations. You can’t imagine how many delightful theorems I’ve found in it, for example this one: If an equation \(P=0\) of degree \(\mu\nu\), with \(\mu\) and \(\nu\) relatively prime, is solvable by radicals in any way whatever, then \(P\) can be split either into \(\mu\) factors of degree \(\nu\), whose coefficients depend on a single equation of degree \(\mu\), or into \(\nu\) factors of degree \(\mu\), whose coefficients depend on a single equation of degree \(\nu\).

\ShortRule
\Right{Berlin, March 4, 1827.}
About a month ago I sent you, through Mr. P., the 3rd issue of Mr. Crelle’s journal and a little more than half of the 4th, which is now complete. What do you think of my memoir in it? I tried to make it so rigorous that no one will be able to raise a sound objection to it. I’ve already prepared a full-length memoir with many curious things in it (elliptic functions). For one thing, I’ve found that with ruler and compass you can divide the circumference of the lemniscate into the same number of equal parts as Mr. Gauss showed you could for the circle, for instance into 17 parts. This is only a very special consequence, and [there are] a host of other, more general propositions. It was my general research on equations that led me to it. In the theory of equations I set myself and solved the following problem, which contains all the others: \emph{Find all the equations of a given degree that are algebraically solvable.} This led me to a host of magnificent theorems. But the finest thing I’ve done is my \emph{Theory of transcendental functions in general and of elliptic functions in particular}; but I’ll have to wait until I get back to tell you about it. In short, I’ve made a great many discoveries.\Nor{9} If only I’d put them in order and written them down; for most of them are still only plans. There’s no thinking about that until I’m well settled at home. Then I’ll work like a horse, but with pleasure, of course.\Nor{10} I’m eager to be home now, since I don’t see much to gain by staying here longer. At home we often have illusions about life abroad; we picture everything bigger than it really is. On the whole the world is a bit stupid, but not too dishonest.\Nor{11} Nowhere is it easier to make your way than in France and Germany. I hear you’ve been to Uppsala and Stockholm; why not Paris instead? I must go back there once before I die.

\ShortRule
\PaperStart{II-21}{2}{II. Letter to Hansteen}{0}
\NFolio{II}{263}\PaperNo{XXI.}
\PaperTitle{Extract from a letter to Hansteen}
\ShortRule
\Right{Dresden, March 29, 1826.}
I’ll be very glad to get home and work in peace. I hope my work will go well; it’s not material I’ll be short of. I have enough for several years, and more will probably come to me along the way, for right now my head is full of ideas. Pure mathematics, in the stricter sense of the word, must become my life’s study.\Nor{12} I’ll devote all my strength to shedding light on the vast darkness that prevails in analysis today. It is so utterly without plan or system that the only wonder is that so many people take it up—and worse, it has no rigor at all. In higher analysis very few propositions are proved with conclusive rigor. Everywhere you find that unfortunate habit of drawing general conclusions from special cases, and the wonderful thing is that when you go about it that way you find only rarely what are called paradoxes. It’s really very interesting to look for the reason for this. The reason, I think, must be that most of the functions analysis has dealt with so far can be expressed by powers. When other functions come into play, which, it is true, doesn’t happen often, you hardly get anywhere, and if you draw even a few false conclusions, they give rise to infinitely many faulty propositions that all hang together. I have examined several of these and have been lucky enough to get to the bottom of them. If you proceed by a general method, it’s not too difficult; but I had to be very careful, for propositions once accepted without rigorous proof \NFolio{II}{264}(i.e., without any proof at all) have taken such firm root in my mind that at every turn I risk using them without further examination. These little pieces will appear in the journal Mr. Crelle publishes. I’ve made a valuable acquaintance in him, and I can’t praise enough the good fortune that brought me to Berlin. I really am lucky. It’s true that few people take an interest in me, but those few are infinitely dear to me because they have shown me so much kindness. May I somehow live up to what they expect of me, for it must be hard for a benefactor to see their trouble go for nothing. I must tell you about an offer Mr. Crelle made me before I left Berlin. He was quite determined to persuade me to settle in Berlin for good, and went on at length about the advantages of such an arrangement. It was up to me whether I became editor in chief of the journal, a venture that will be financially rewarding as well. He really seemed to have his heart set on it; naturally I refused. Still, I softened the refusal by saying I’d accept (which I will) if I couldn’t find a way to make a living at home. He ended by saying he would repeat the offer whenever I wanted to accept it. I won’t deny that I was very flattered; but really, it was kind of him, wasn’t it? I simply had to promise him I would come back to Berlin before going home, and that can only do me a great deal of good. You see, he’s promised to find a publisher for my full-length memoirs, and just imagine! I’ll be paid handsomely. At first we agreed that the two of us would publish a collection of full-length papers from time to time, starting right away. But on second thought, and after consulting a bookseller we offered it to, we thought it better to wait until the journal was well under way. When I’m back in Berlin, I hope our plan will become a reality. Isn’t all this wonderful? And don’t I have reason to be pleased with my stay in Berlin? It’s true that I haven’t learned anything from other people on this trip, but I didn’t see that as the main purpose of the trip. Meeting people, that’s what I need for the future. Don’t you agree? I stayed a month in Freiberg. At Mr. Keilhau’s I met a very keen young mathematician, the brother of Mr. Naumann who was once in Norway. He’s a very pleasant man; we get along perfectly.

In your letter to Mr. Boeck you ask what I’m going to do in Leipzig and on the banks of the Rhine; but I’d really like to know what you’ll say when you find out that I’m going to Vienna and Switzerland. At first I’d planned to go straight from Berlin to Paris, happy that \NFolio{II}{265}Mr. Crelle had promised to come with me. But now Mr. Crelle can’t go, and I would have had to travel alone. The thing is, I’m the sort of person who can’t bear being alone. Alone, I grow sad, I fret, and I don’t feel much like working. So I tell myself it would be better to go to Vienna with Mr. Boeck, and I think the trip is justified: Vienna has men like Littrow, Burg, and others besides, all truly excellent mathematicians; and consider too that this is the only trip I’ll make in my life. Can it be anything but reasonable for me to want to see a little of life in the south too? I’ll be able to work fairly steadily while I’m traveling. Once I’m in Vienna, it’s almost straight from there to Paris through Switzerland. Why shouldn’t I see a little of it too? Good Lord! I too have a little taste for the beauties of nature, just like anybody else. The whole trip will mean that I get to Paris two months later, that’s all. I’ll soon make up for lost time. Don’t you think a trip like that would do me good?

\PaperStart{II-22}{2}{II. Letters to Crelle}{0}
\NFolio{II}{266}\PaperNo{XXII.}
\PaperTitle{Extracts from some letters to Crelle}
\ShortRule
\Head{1.}
\Right{Freiberg, March 14, 1826.}
If an equation of the fifth degree whose coefficients are \emph{rational numbers} is algebraically solvable, its roots can be given the following form:
\[\begin{aligned}x=c&+A.a^{\frac{1}{5}}.a_1^{\frac{2}{5}}.a_2^{\frac{4}{5}}.a_3^{\frac{3}{5}}+A_1.a_1^{\frac{1}{5}}.a_2^{\frac{2}{5}}.a_3^{\frac{4}{5}}.a^{\frac{3}{5}}\\&+A_2.a_2^{\frac{1}{5}}.a_3^{\frac{2}{5}}.a^{\frac{4}{5}}.a_1^{\frac{3}{5}}+A_3.a_3^{\frac{1}{5}}.a^{\frac{2}{5}}.a_1^{\frac{4}{5}}.a_2^{\frac{3}{5}},\end{aligned}\]
where
\[\begin{aligned}a&=m+n\sqrt{1+e^2}+\sqrt{h(1+e^2+\sqrt{1+e^2})},\\a_1&=m-n\sqrt{1+e^2}+\sqrt{h(1+e^2-\sqrt{1+e^2})},\\a_2&=m+n\sqrt{1+e^2}-\sqrt{h(1+e^2+\sqrt{1+e^2})},\\a_3&=m-n\sqrt{1+e^2}-\sqrt{h(1+e^2-\sqrt{1+e^2})}\end{aligned}\]
and
\[\begin{aligned}A&=K+K'a+K''a_2+K'''aa_2,\quad&A_1&=K+K'a_1+K''a_3+K'''a_1a_3,\\A_2&=K+K'a_2+K''a+K'''aa_2,\quad&A_3&=K+K'a_3+K''a_1+K'''a_1a_3.\end{aligned}\]
The quantities \(c\), \(h\), \(e\), \(m\), \(n\), \(K\), \(K'\), \(K''\), \(K'''\) are \emph{rational} numbers.

But the equation \(x^5+ax+b=0\) cannot be solved in this way as long as \(a\) and \(b\) are arbitrary quantities. I have found similar theorems for equations of the 7th, 11th, and 13th degrees, and so on.

\NFolio{II}{267}\Head{2.}
\Right{Paris, August 9, 1826.}
One general property of functions whose differentials are algebraic is that the sum of \emph{any} number of functions can be expressed in terms of a definite number of the same functions. Namely:
\[\varphi(x_1)+\varphi(x_2)+\varphi(x_3)+\cdots+\varphi(x_\mu)=v-[\varphi(z_1)+\varphi(z_2)+\varphi(z_3)+\cdots+\varphi(z_n)].\]
Here \(x_1\), \(x_2\), \(\ldots\), \(x_\mu\) are arbitrary quantities, \(z_1\), \(z_2\), \(\ldots\), \(z_n\) are algebraic functions of those quantities, and \(v\) is an algebraic and logarithmic function of those same quantities. The number \(n\) is definite and independent of \(\mu\). If, for example, \(\varphi\) is an elliptic function, we have, as we know, \(n=1\). If the function is not elliptic, no property of it is known as yet. I will give the following as one of the most remarkable cases:

If we denote the function
\[\int\frac{(\alpha+\beta x).dx}{\sqrt{a+a_1x+a_2x^2+a_3x^3+a_4x^4+a_5x^5+x^6}}\]
by \(\varphi x\), we have
\[\varphi(x_1)+\varphi(x_2)+\varphi(x_3)=C-[\varphi(y_1)+\varphi(y_2)],\tag{1}\]
where \(x_1\), \(x_2\), \(x_3\) are three independent variables, \(C\) is a constant, and \(y_1\), \(y_2\) are the two roots of the equation
\[y^2-\left(\frac{c_2^2+2c_1-a_4}{a_5-2c_2}-x_1-x_2-x_3\right)y+\frac{\left(\frac{c^2-a}{x_1.x_2.x_3}\right)}{a_5-2c_2}=0.\]
The quantities \(c\), \(c_1\), \(c_2\) are determined by the three linear equations:
\[\begin{aligned}c+c_1x_1+c_2x_1^2+x_1^3&=\sqrt{a+a_1x_1+a_2x_1^2+\cdots+x_1^6},\\c+c_1x_2+c_2x_2^2+x_2^3&=\sqrt{a+a_1x_2+a_2x_2^2+\cdots+x_2^6},\\c+c_1x_3+c_2x_3^2+x_3^3&=\sqrt{a+a_1x_3+a_2x_3^2+\cdots+x_3^6}.\end{aligned}\]
The whole theory of the function \(\varphi\) is contained in equation (1), for, as can be proved, the property expressed by this equation determines the function completely.

\NFolio{II}{268}\Head{3.}
\Right{Paris, December 4, 1826.}
If we draw a curve \(AMBN\) with equation
\[x=\sqrt{\cos2\varphi},\]
where
\[x=AM,\quad\varphi=MAB,\]
then the arc \(AM\) is given by the following expression:
\[s=\int\frac{dx}{\sqrt{1-x^4}},\]
and so depends on elliptic functions.

Now I have found that we can always divide the circumference \(AMBN\) geometrically (that is, with ruler and compass) into \(n\) equal parts when \(n\) is a prime number of the form \(2^m+1\), or when
\[n=2^\mu(2^m+1)(2^{m'}+1)\ldots(2^{m^{(k)}}+1),\]
with \(2^m+1\), \(2^{m'}+1\), etc. prime numbers.

As you see, this theorem is exactly the same as Gauss’s for the circle. We can divide that curve in this way, for example, into 2, 3, 5, 17, etc. equal parts. My theory of equations, combined with number theory, led me to this theorem. I have reason to believe that Gauss was led to it too.

\Head{4.}
\Right{Christiania, November 15, 1827.}
I have found the sum of the following series:
\[\sin\varphi.\frac{a}{1+a}+\sin3\varphi.\frac{a^3}{1+a^3}+\sin5\varphi.\frac{a^5}{1+a^5}+\cdots.\]
Here \(a\) and \(\varphi\) are arbitrary real quantities. The sum can be expressed by elliptic functions.

\NFolio{II}{269}\Head{5.}
\Right{Christiania, October 18, 1828.}
\Head{\emph{Theorems on equations.}}
\emph{A.} Let \(x_1\), \(x_2\), \(\ldots\), \(x_n\) be any unknown quantities and \(\varphi(x_1,x_2\ldots x_n)\) an integral function of these quantities of degree \(m\), with \(n\) any prime number. Suppose the following \(n\) equations hold between \(x_1\), \(x_2\), \(\ldots\), \(x_n\):
\[\begin{aligned}&\varphi(x_1,x_2,\ldots x_n)=0,\\&\varphi(x_2,x_3,\ldots x_n,x_1)=0,\\&\varphi(x_3,x_4,\ldots x_n,x_1,x_2)=0,\\&\Dots\\&\varphi(x_n,x_1,x_2,\ldots x_{n-1})=0.\end{aligned}\]
Then in general we can eliminate \(n-1\) quantities from them and determine any one of them, \(x\), by means of an equation of degree \(m^n\). It is clear that the left-hand side of this equation is divisible by the function \(\varphi(x,x,x,\ldots x)\), which is of degree \(m\). So we have an equation in \(x\) of degree \(m^n-m\).

With this settled, I say that this equation can be split into \(\frac{m^n-m}{n}\) equations, each of degree \(n\), with coefficients determined by an equation of degree \(\frac{m^n-m}{n}\). If we suppose the roots of this equation are known, the equations of degree \(n\) can be solved \emph{algebraically}.

For example, if we suppose \(n=2\), \(m=3\), we get an equation in \(x\) of degree \(3^2-3=6\). This equation of the sixth degree is algebraically solvable, for by the theorem we can split it into three equations of the second degree. Likewise, if we look for unequal values of \(x_1\), \(x_2\), \(x_3\) that satisfy the equations
\[x_2=\frac{a+bx_1+cx_1^2}{\alpha+\beta x_1},\quad x_3=\frac{a+bx_2+cx_2^2}{\alpha+\beta x_2},\quad x_1=\frac{a+bx_3+cx_3^2}{\alpha+\beta x_3},\]
we have an equation of the sixth degree to determine \(x_1\), \(x_2\), \(x_3\), but it can be split into two equations of the third degree, with the coefficients of these equations determined by an equation of the second degree.

\NFolio{II}{270}\emph{B.} If three roots of any irreducible equation whose degree is a prime number are related in such a way that one of these roots can be expressed rationally in terms of the other two, the equation in question is always solvable by means of radicals.

\emph{C.} If two roots of an irreducible equation whose degree is a prime number are related in such a way that one of the two roots can be expressed rationally in terms of the other, this equation is always solvable by means of radicals.

\PaperStart{II-23}{2}{II. Letter to Legendre}{0}
\NFolio{II}{271}\PaperNo{XXIII.}
\PaperTitle{Letter to Legendre}
\ShortRule
Sir. The letter you were kind enough to send me, dated October 25, gave me the greatest joy. I count among the happiest moments of my life the one when I saw my attempts earn the attention of one of the greatest mathematicians of our century. It has made me more eager than ever to pursue my studies. I will go on with them enthusiastically, but if I am fortunate enough to make any discoveries, I will give the credit to you rather than to myself, for I would certainly have done nothing without your insight to guide me.

I gratefully accept the copy of your treatise on elliptic functions that you are kind enough to offer me.

I am eager to give you the clarifications you have done me the honor of asking for. When I say that the number of different transformations corresponding to a prime number \(n\) is \(6(n+1)\), I mean that we can find \(6(n+1)\) different values for the modulus \(c'\) if we suppose that the differential equation
\[\frac{dy}{\sqrt{(1-y^2)(1-c'^2y^2)}}=\varepsilon.\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}\]
holds and use for \(y\) a rational function of the form
\[y=\frac{A_0+A_1x+A_2x^2+\cdots+A_nx^n}{B_0+B_1x+B_2x^2+\cdots+B_nx^n}.\]
\NFolio{II}{272}This is indeed what happens; but among the values of \(c'\) there are \(n+1\) that correspond to the following form of \(y\):
\[y=\frac{A_1x+A_3x^3+A_5x^5+\cdots+A_nx^n}{1+B_2x^2+B_4x^4+\cdots+B_{n-1}x^{n-1}}.\]
These are the \(n+1\) moduli Mr. Jacobi speaks of. They are indeed roots of one and the same equation of degree \(n+1\). Assuming these \(n+1\) values are known, we can easily find the other \(5(n+1)\).

Indeed, if we denote any one of the moduli by \(c'\), we have these others as well:
\[\frac{1}{c'},\quad\left(\frac{1-\sqrt{c'}}{1+\sqrt{c'}}\right)^2,\quad\left(\frac{1+\sqrt{c'}}{1-\sqrt{c'}}\right)^2,\quad\left(\frac{1-\sqrt{-c'}}{1+\sqrt{-c'}}\right)^2,\quad\left(\frac{1+\sqrt{-c'}}{1-\sqrt{-c'}}\right)^2,\]
with the following corresponding values of \(y\):
\[\begin{gathered}c'y',\quad\frac{1+\sqrt{c'}}{1-\sqrt{c'}}\cdot\frac{1\pm y'\sqrt{c'}}{1\mp y'\sqrt{c'}},\quad\frac{1-\sqrt{c'}}{1+\sqrt{c'}}\cdot\frac{1\pm y'\sqrt{c'}}{1\mp y'\sqrt{c'}},\quad\frac{1+\sqrt{-c'}}{1-\sqrt{-c'}}\cdot\frac{1\pm y'\sqrt{-c'}}{1\mp y'\sqrt{-c'}},\\\frac{1-\sqrt{-c'}}{1+\sqrt{-c'}}\cdot\frac{1\pm y'\sqrt{-c'}}{1\mp y'\sqrt{-c'}},\end{gathered}\]
as is easy to verify by substituting in the differential equation.

All \(6(n+1)\) values of the modulus \(c'\) are different from one another, except for a few particular values of \(c\). In what precedes, \(n\) is assumed to be odd and greater than one. If \(n\) is equal to two, \(c'\) still has \(6(n+1)=18\) different values. Of these 18 values, six correspond to a value of \(y\) of the form
\[y=\frac{a+bx^2}{a'+b'x^2};\]
they are
\[c'=\frac{1\pm c}{1\mp c},\quad\frac{1\pm\sqrt{1-c^2}}{1\mp\sqrt{1-c^2}},\quad\frac{c\pm\sqrt{c^2-1}}{c\mp\sqrt{c^2-1}}.\]
Four correspond to a value of \(y\) of the form \(y=\frac{ax}{1+bx^2}\), namely:
\[c'=\frac{2\sqrt{\pm c}}{1\pm c},\quad\frac{1\pm c}{2\sqrt{\pm c}},\quad y=(1\pm c)\frac{x}{1\pm cx^2}\quad\text{etc.}\]
Finally, for the other eight moduli, \(y\) has the form: \NFolio{II}{273}\[a\frac{A+Bx+Cx^2}{A-Bx+Cx^2}.\]
These eight moduli are
\[c'=\left(\frac{\sqrt{1\pm c}\pm\sqrt{\pm2\sqrt{\pm c}}}{\sqrt{1\pm c}\mp\sqrt{\pm2\sqrt{\pm c}}}\right)^2.\]

I have given a fuller account of this subject in a memoir printed in number 4 of volume III of Mr. Crelle’s journal\Fn{Vol. I, \Go{en-f-I-457}{p. 457} of this edition.}. Perhaps you have already seen it.

Elliptic functions have a certain very remarkable property that I believe is new. If for brevity we set
\[\begin{gathered}\Delta x=\pm\sqrt{(1-x^2)(1-c^2x^2)},\\\Pi x=\int\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta x},\quad\varpi x=\int\frac{dx}{\Delta x},\quad\varpi_0x=\int\frac{x^2dx}{\Delta x},\end{gathered}\]
we always have
\[\begin{gathered}\varpi x_1+\varpi x_2+\cdots+\varpi x_\mu=C,\\\varpi_0x_1+\varpi_0x_2+\cdots+\varpi_0x_\mu=C+p,\end{gathered}\]
where \(p\) is an algebraic quantity, and
\[\Pi x_1+\Pi x_2+\cdots+\Pi x_\mu=C-\frac{a}{2\Delta a}\log\left(\frac{fa+\varphi a.\Delta a}{fa-\varphi a.\Delta a}\right),\]
provided the variables \(x_1\), \(x_2\), \(\ldots\), \(x_\mu\) are related in such a way that they satisfy an equation of the form
\[(fx)^2-(\varphi x)^2(1-x^2)(1-c^2x^2)=A(x^2-x_1^2)(x^2-x_2^2)\ldots(x^2-x_\mu^2),\]
with \(fx\) and \(\varphi x\) two arbitrary integral functions of the \emph{indeterminate} \(x\), but with one \emph{even} and the other \emph{odd}. This property seems all the more remarkable to me because it holds for every transcendental function
\[\Pi x=\int\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta x},\]
if we suppose that \((\Delta x)^2\) is any integral function of \(x^2\). I have given the proof in a short memoir published in number 4 of volume III of Mr. Crelle’s journal\Fn{Vol. I, \Go{en-f-I-444}{p. 444} of this edition.}. You will see that nothing is simpler than establishing \NFolio{II}{274}this general property. It has been very useful to me in my research on elliptic functions. In fact, I have based the whole theory of these functions on it. Circumstances do not allow me to publish a work of some length that I have written recently, for I will find no one here who will have it printed at their own expense. That is why I have prepared an extract from it, which will appear in Mr. Crelle’s journal\Fn{Vol. I, \Go{en-f-I-518}{p. 518} of this edition.}. The first part, in which I deal with elliptic functions in general, is to appear in the next issue. I would be immensely interested to know what you think of my method. I have tried above all to make my research general. I do not know whether I have succeeded. The second part, which will follow the first very shortly, will deal mainly with functions with real moduli less than one. It is chiefly the inverse function of the first kind that I investigate in this second part. This function, some of whose simplest properties I proved in my research on elliptic functions, is of infinite use in the theory of elliptic functions in general. It makes the theory of transformation easier than I could have hoped. A first attempt at this is in the memoir published in No. 138 of Mr. Schumacher’s journal\Fn{Vol. I, \Go{en-f-I-403}{p. 403} of this edition.}, but at present I can make this theory much simpler.

The theory of elliptic functions has led me to consider two new functions with several remarkable properties. If we set
\[y=\lambda(x),\]
where
\[x=\int_0^y\frac{dy}{\sqrt{(1-y^2)(1-c^2y^2)}},\]
then \(\lambda(x)\) is the inverse function of the first kind. I have found that this function can be expanded as follows:
\[\lambda(x)=\frac{x+A_1x^3+A_2x^5+A_3x^7+\cdots}{1+B_2x^4+B_3x^6+B_4x^8+\cdots},\]
where the numerator and denominator are \emph{always convergent} series, whatever the values of the variable \(x\) and the modulus \(c\) may be, real or imaginary. The coefficients \(A_1\), \(A_2\), \(\ldots\), \(B_2\), \(B_3\), \(\ldots\) are integral functions of \(c^2\). If we set \NFolio{II}{275}\[\begin{aligned}\varphi x&=x+A_1x^3+A_2x^5+\cdots,\\fx&=1+B_2x^4+B_3x^6+\cdots,\end{aligned}\]
where \(\varphi x\) and \(fx\) are the two functions in question, they have the property expressed by the two equations
\[\begin{aligned}\varphi(x+y).\varphi(x-y)&=(\varphi x.fy)^2-(\varphi y.fx)^2;\\f(x+y).f(x-y)&=(fx.fy)^2-c^2(\varphi x.\varphi y)^2,\end{aligned}\]
with \(x\) and \(y\) arbitrary quantities. These functions can be represented in many ways. For example, we have
\[\begin{aligned}\varphi\left(x\frac{\varpi}{\pi}\right)&=Ae^{ax^2}\sin x(1-2\cos2x.q^2+q^4)(1-2\cos2x.q^4+q^8)(1-2\cos2x.q^6+q^{12})\ldots,\\\varphi\left(x\frac{\omega}{\pi}\right)&=A'e^{a'x^2}(e^x-e^{-x})(1-p^2e^{2x})(1-p^2e^{-2x})(1-p^4e^{2x})(1-p^4e^{-2x})\ldots,\\f\left(x\frac{\varpi}{\pi}\right)&=Be^{ax^2}(1-2\cos2x.q+q^2)(1-2\cos2x.q^3+q^6)\ldots,\\f\left(x\frac{\omega}{\pi}\right)\Sic{XII_275a}&=B'e^{a'x^2}(1-pe^{-2x})(1-pe^{2x})(1-p^3e^{-2x})(1-p^3e^{2x})\ldots,\end{aligned}\]
where \(A\), \(A'\), \(B\), \(B'\), \(a\), \(a'\) are quantities independent of \(x\), \(q=e^{-\frac{\varpi}{\omega}\pi}\Sic{XII_275b}\), \(p=e^{-\frac{\omega}{\varpi}\pi}\Sic{XII_275c}\); finally, \(\frac{\omega}{2}\) and \(\frac{\varpi}{2}\) are the \emph{complete functions} corresponding to the moduli \(b=\sqrt{1-c^2}\) and \(c\).

Besides elliptic functions, there are two other branches of analysis that I have worked on a great deal, namely, the theory of integrating algebraic differential formulas and the theory of equations. Using a particular method, I have found many new results, which are, above all, very general. I started with the following problem in the theory of integration:

“Given any number of integrals \(\int ydx\), \(\int y_1dx\), \(\int y_2dx\), etc., where \(y\), \(y_1\), \(y_2\), \(\ldots\) are arbitrary algebraic functions of \(x\), find all the possible relations among them that can be expressed by algebraic and logarithmic functions.”

I first found that any relation must have the following form:
\[A\int ydx+A_1\int y_1dx+A_2\int y_2dx+\cdots=u+B_1\log v_1+B_2\log v_2+\cdots,\]
\NFolio{II}{276}where \(A\), \(A_1\), \(A_2\), \(\ldots\), \(B_1\), \(B_2\), \(\ldots\), etc., are constants, and \(u\), \(v_1\), \(v_2\), \(\ldots\) are \emph{algebraic} functions of \(x\). This theorem makes the problem very much easier to solve; but the most important theorem is the following:

“If an integral \(\int ydx\), where \(y\) is related to \(x\) by any algebraic equation, can be expressed in any way whatever, \emph{explicitly or implicitly}, by means of algebraic and logarithmic functions, we can always suppose that
\[\int ydx=u+A_1\log v_1+A_2\log v_2+\cdots+A_m\log v_m,\]
where \(A_1\), \(A_2\), \(\ldots\) are constants, and \(u\), \(v_1\), \(v_2\), \(\ldots\), \(v_m\) are \emph{rational functions} of \(x\) and \(y\).”

For example, if \(y=\frac{r}{\sqrt{R}}\), where \(r\) and \(R\) are rational functions, then in every case where \(\int\frac{rdx}{\sqrt{R}}\) is integrable we have
\[\int\frac{rdx}{\sqrt{R}}=p\sqrt{R}+A_1\log\left(\frac{p_1+q_1\sqrt{R}}{p_1-q_1\sqrt{R}}\right)+A_2\log\left(\frac{p_2+q_2\sqrt{R}}{p_2-q_2\sqrt{R}}\right)+\cdots,\]
where \(p\), \(p_1\), \(p_2\), \(\ldots\), \(q_1\), \(q_2\), \(\ldots\) are rational functions of \(x\).

I have used this to reduce to a minimum the number of transcendental functions in the expression
\[\int\frac{rdx}{\sqrt[m]{R}},\]
where \(R\) is an integral function and \(r\) a rational function. I have also discovered general properties of these functions. Namely:

Let \(p_0\), \(p_1\), \(p_2\), \(\ldots\), \(p_{m-1}\) be arbitrary integral functions of an indeterminate quantity \(x\), and let us regard the coefficients of the powers of \(x\) in these functions as \emph{variables}. Likewise, let \(\alpha^0\), \(\alpha^1\), \(\alpha^2\), \(\ldots\), \(\alpha^{m-1}\) be the roots of the equation \(\alpha^m=1\), with \(m\) prime or not, and set
\[s_k=p_0+\alpha^kp_1R^{\frac{1}{m}}+\alpha^{2k}p_2R^{\frac{2}{m}}+\cdots+\alpha^{(m-1)k}p_{m-1}R^{\frac{m-1}{m}}.\]
With this settled, if we form the product
\[s_0s_1s_2\ldots s_{m-1}=V,\]
\(V\) is, as you see, an integral function of \(x\). Now if \(x_1\), \(x_2\), \(\ldots\), \(x_\mu\) denote the roots of the equation \(V=0\), the transcendental function \NFolio{II}{277}\[\psi x=\int\frac{dx}{(x-a)R^{\frac{n}{m}}},\]
where \(\frac{n}{m}<1\) and \(a\) is an arbitrary quantity, has the following property:
\[\begin{aligned}&\psi(x_1)+\psi(x_2)+\cdots+\psi(x_\mu)\\&=C+\frac{1}{R'^{\frac{n}{m}}}\left(\log(s_0')+\alpha^n\log(s_1')+\alpha^{2n}\log(s_2')+\cdots+\alpha^{(m-1)n}\log(s_{m-1}')\right),\end{aligned}\]
where \(C\) is a constant and
\[R',\quad s_0',\quad s_1',\ldots s_{m-1}'\]
are the values of the corresponding functions
\[R,\quad s_0,\quad s_1,\ldots s_{m-1}\]
when we simply write \(a\) in place of \(x\).

Nothing is easier than proving this theorem. I will give the proof in one of my forthcoming memoirs in Mr. Crelle’s journal. A very remarkable corollary of the preceding theorem is the following.

If we set \(\varpi(x)=\int\frac{rdx}{R^{\frac{n}{m}}}\), where \(r\) is any integral function of \(x\) whose degree is less than \(\frac{n}{m}\nu-1\), with \(\nu\) the degree of \(R\), then the function \(\varpi(x)\) is such that
\[\varpi(x_1)+\varpi(x_2)+\cdots+\varpi(x_\mu)=\text{const.}.\]

If, for example, \(m=2\), \(n=1\), \(\nu=4\), then we have \(r=1\), so
\[\varpi(x)=\int\frac{dx}{\sqrt{R}}\quad\text{and}\quad\varpi(x_1)+\varpi(x_2)+\cdots+\varpi(x_\mu)=C.\]
This is the case of elliptic functions of the first kind.

Your fine applications of elliptic functions to the integration of differential formulas have led me to consider a very general problem on this subject, namely:

Determine whether it is possible to express an integral of the form \(\int ydx\), where \(y\) is any algebraic function, by means of algebraic, logarithmic, and \emph{elliptic} functions as follows:
\[\int ydx=\text{alg. func. of }(x,\log v_1,\log v_2,\log v_3,\ldots\Pi_1z_1,\Pi_2z_2,\Pi_3z_3,\ldots),\]
\NFolio{II}{278}with \(v_1\), \(v_2\), \(v_3\), \(\ldots\), \(z_1\), \(z_2\), \(z_3\), \(\ldots\) algebraic functions of \(x\) as general as possible, and \(\Pi_1\), \(\Pi_2\), \(\Pi_3\), etc. denoting a finite number of arbitrary elliptic functions. I have taken the first step toward solving this problem by proving the following theorem:

“If it is possible to express \(\int ydx\) as just described, we can always give its expression the following form:
\[\int ydx=t+A_1\log t_1+A_2\log t_2+\cdots+B_1\Pi_1(y_1)+B_2\Pi_2(y_2)+B_3\Pi_3(y_3)+\cdots,\]
where \(t\), \(t_1\), \(t_2\), \(\ldots\), \(y_1\), \(y_2\), \(y_3\), \(\ldots\) are all \emph{rational} functions of \(x\) and \(y\)”; but with the function \(y\) still in its full generality, I was stopped there by difficulties that are beyond my powers and that I will never overcome. So I settled for a few particular cases, especially the one where \(y\) is of the form \(\frac{r}{\sqrt{R}}\), with \(r\) and \(R\) two arbitrary rational functions of \(x\). That is already very general. I found that we can put the integral \(\int\frac{rdx}{\sqrt{R}}\) in this form:
\[\begin{aligned}\int\frac{rdx}{\sqrt{R}}=p\sqrt{R}+A'\log\left(\frac{p'+\sqrt{R}}{p'-\sqrt{R}}\right)+A''\log\left(\frac{p''+\sqrt{R}}{p''-\sqrt{R}}\right)+\cdots\\\cdots+B_1\Pi_1(y_1)+B_2\Pi_2(y_2)+B_3\Pi_3(y_3)+\cdots,\end{aligned}\]
where all the quantities \(y_1\), \(y_2\), \(y_3\), \(\ldots\), \(p\), \(p'\), \(p''\), \(\ldots\) are \emph{rational} functions of the variable \(x\).

I proved this theorem in the memoir on elliptic functions that is going to be printed in Mr. Crelle’s journal\Fn{Vol. I, \Go{en-f-I-518}{p. 518} of this edition.}. It has been extremely useful to me in making the theory of transformation as general as possible. Thus I have compared not just two functions with one another, but any number of functions. This leads me to the following remarkable result:

Suppose that among any number of elliptic functions of the three kinds with moduli \(c\), \(c'\), \(c''\), \(c'''\), \(\ldots\) we have any relation of the form
\[A\Pi x+A'\Pi_1x_1+A''\Pi_2x_2+A'''\Pi_3x_3+\cdots+A^{(n)}\Pi_nx_n=v,\]
\NFolio{II}{279}where \(x_1\), \(x_2\), \(x_3\), \(\ldots\), \(x_n\) are variables related by any number of algebraic equations, and \(v\) is an algebraic and logarithmic expression. Then the moduli \(c'\), \(c''\), \(c'''\), \(\ldots\) must be such that we can satisfy the equations
\[\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=a'\frac{dx'}{\sqrt{(1-x'^2)(1-c'^2x'^2)}}=a''\frac{dx''}{\sqrt{(1-x''^2)(1-c''^2x''^2)}}=\text{etc.}\]
by taking \(x'\), \(x''\), \(x'''\), \(\ldots\) to be \emph{rational} functions of \(x\), with \(a'\), \(a''\), \(\ldots\) constants. This theorem reduces the general theory of elliptic functions to that of transforming one function into another.

Do not be annoyed with me, Sir, for having dared to present some of my discoveries to you once again. If you will allow me to write to you, I would very much like to tell you of a good many others, on elliptic and more general functions as well as on the theory of algebraic equations. I have been fortunate enough to find a sure rule for telling whether any given equation is solvable by means of \emph{radicals} or not. A corollary of my theory shows that in general it is \emph{impossible} to solve equations beyond the fourth degree.

Please accept, etc.

\Center{Christiania, November 25, 1828.}
I am very eager to see Mr. Jacobi’s work. There must be some wonderful things in it. Mr. Jacobi will certainly advance not only the theory of elliptic functions but also mathematics in general to a degree beyond anything we could have hoped for. I could not think more highly of him.

\PaperStart{II-mss}{2}{II. Survey of Abel's manuscripts}{1}
\NFolio{II}{283}\PaperTitle{Survey of the manuscripts of Abel that have been preserved}
\ShortRule
After the “Oeuvres complètes” were published, Holmboe remained the owner of the manuscripts Abel had left. In 1850 his house was ravaged by fire; it is to this accident that we must attribute the loss of a large number of manuscripts from which Holmboe drew most of his second volume. We are left with five manuscript books and a few sheets, which we will list, briefly describing their contents.

A. A folio of 202 pages, bearing the mark of a Paris shop; on the first page we find the title “\emph{Mémoires de mathématiques par N. H. Abel}” with the date “\emph{Paris, August} 9, 1826.”

\emph{Pages} 3--57 contain a draft of the memoir Abel presented to the Paris Academy of Sciences; on pp. 53 and 54 we find a piece entitled “§ 11. \emph{On the integral \(\int\frac{dx}{x-a}e^{-\int\frac{\varphi x}{fx}dx}=y\)},” which suggests that Abel briefly considered adding to his memoir an eleventh section on the interchange of parameter and argument.

\emph{Pages} 63--74 also deal with the interchange of parameter and argument; for the most part only special cases are considered. It is remarkable that on p. 63 Abel supposes that the variable of the integral passes through a succession of imaginary values: setting
\[\psi'x.\varphi x+fx.\psi x=0,\]
he considers the integral
\[\int_{t_0}^{t_1}\frac{\psi\left(\theta(t)+\sqrt{-1}.\theta_1(t)\right).\left(\theta'(t)+\sqrt{-1}.\theta_1'(t)\right)dt}{\theta(t)+\sqrt{-1}.\theta_1(t)-F(a)-\sqrt{-1}.F_1(a)},\]
with \(t_0\) and \(t_1\) real quantities.

\NFolio{II}{284}\emph{Pages} 75--79 contain a series of calculations under the title “\emph{On a particular kind of integral function arising from the expansion of the function \(\frac{1}{1-v}e^{-\frac{xv}{1-v}}\) in powers of \(v\)}.”

Setting
\[\frac{1}{1-v}e^{-\frac{xv}{1-v}}=\sum\varphi_mx.v^m,\]
Abel finds
\[\begin{aligned}\varphi_mx=1-mx+\frac{m(m-1)}{2}\frac{x^2}{2}-\frac{m(m-1)(m-2)}{2.3}\frac{x^3}{2.3}+\cdots\\ \pm m\frac{x^{m-1}}{2.3\ldots(m-1)}\mp\frac{x^m}{2.3\ldots m}.\end{aligned}\]
Multiplying both sides of the equation
\[\frac{1}{(1-v)(1-u)}e^{-\frac{xv}{1-v}-\frac{xu}{1-u}}=\sum\sum\varphi_mx.\varphi_nx.v^m.u^n\]
by \(e^{-x}dx\) and integrating from \(x=0\) to \(x=\infty\), he finds
\[\frac{1}{1-vu}=\sum\sum u^m.v^n\int_0^\infty e^{-x}\varphi_mx.\varphi_nx.dx,\]
from which he concludes that the integral
\[\int_0^\infty e^{-x}\varphi_mx.\varphi_nx.dx\]
is equal to one if \(m=n\), but is zero if \(m\gtrless n\). Setting
\[x^\mu=A_0\varphi_0x+A_1\varphi_1x+\cdots+A_\mu\varphi_\mu x,\]
he finds
\[A_m=(-1)^m.\frac{\Gamma(\mu+1)}{\Gamma(m+1)}.\frac{\Gamma(\mu+1)}{\Gamma(\mu-m+1)}.\]

\emph{Pages} 80--100 are filled with calculations on integrals whose variables pass through imaginary values; on p. 100 Abel writes the equation
\[\varphi(x+y\sqrt{-1})=p+q\sqrt{-1}\]
and deduces the following equations from it:
\[\frac{d^2p}{dx^2}=-\frac{d^2p}{dy^2};\quad\frac{d^2q}{dx^2}=-\frac{d^2q}{dy^2}.\]
These pages, together with page 63, which we mentioned above, no doubt indicate that Abel studied Cauchy's “Mémoire sur les intégrales définies prises entre des limites imaginaires.”

\emph{Pages} 102--115 deal with the solution of equations by radicals.

\emph{Pages} 117--118 contain a draft of memoir XIII of the 1st volume.

\emph{Pages} 119--121 deal with the transformation of elliptic integrals. Here is how it begins:

\NFolio{II}{285}\Head{“ON THE TRANSFORMATION OF THE INTEGRAL}
\noindent \[\int\frac{p dx}{\sqrt{\alpha_0+\alpha_1x+\alpha_2x^2+\alpha_3x^3+\alpha_4x^4}}=\int\frac{p dy}{\sqrt{(1-c^2y^2)(1-e^2y^2)}}.\]
\[y=\sqrt{\frac{r}{s}}\]
\[dy=\frac{1}{2}\sqrt{\frac{s}{r}}.\frac{s dr-r ds}{s^2}=\frac{1}{2}.\frac{s dr-r ds}{s\sqrt{rs}}\]
\[1-c^2y^2=\frac{s-c^2r}{s},\quad 1-e^2y^2=\frac{s-e^2r}{s}\]
\[\varphi(y)=(1-c^2y^2)(1-e^2y^2)=\frac{(s-c^2r)(s-e^2r)}{s^2}\]
\[\frac{dy}{\sqrt{\varphi y}}=\frac{1}{2}\frac{s dr-r ds}{\sqrt{rs(s-c^2r)(s-e^2r)}}=\frac{1}{2}\frac{A dx}{\sqrt{(1-m^2x^2)(1-n^2x^2)}}=\frac{1}{2}\frac{A dx}{\sqrt{fx}}\]
\[rs(s-c^2r)(s-e^2r)=v^2(1-m^2x^2)(1-n^2x^2)\]
\[A=\frac{s dr-r ds}{v dx}.\]
\[\begin{aligned}&r=v_0^2(1-m^2x^2),\quad s-c^2r=t_0^2\\ &\quad\quad\quad\quad\quad\quad\quad\quad\quad\quad\quad\quad v=v_0v_1t_0t_1\\ &s=v_1^2(1-n^2x^2),\quad s-e^2r=t_1^2,\end{aligned}\]
\[s dr-r ds=(c^2r+t_0^2)dr-r(c^2dr+2t_0dt_0)=t_0(t_0dr-2r dt_0),\]
\emph{so}
\[s dr-r ds=t_0t_1v_0v_1B=Bv\quad\text{\emph{where}}\quad B\text{ \emph{is an integral function}}\]

\Center{\emph{\(B\) is constant}.”}
The rest deals with the transformation of integrals of the second kind.

\emph{Pages} 124--127 deal with the convergence of series, and pages 129--133 with Abelian equations. On page 135 we find Abel's results on the division of the lemniscate written down.

Almost all the rest of the book is filled with calculations that Abel seems to have made in preparation for writing his “Recherches sur les fonctions elliptiques”; they deal chiefly with all that is needed to solve the equations treated in that memoir, especially the equation on which the division of the lemniscate depends; we find nothing there on expansions in series. While writing these pages Abel also took up other singular elliptic functions: we find mention of the integral \(\int\frac{dz}{\sqrt{1-z^3}}\), the modulus \(c=\left(\frac{1\pm i\sqrt{7}}{2}\right)^2\), and the equation \(\omega'=m\omega+n\omega\sqrt{\alpha}.i\).

In short, book A deals with precisely the things that, according to Abel's letters, occupied him during his stay in Paris. It was probably filled during the winter of 1826--1827.

\NFolio{II}{286}B. A folio of 178 pages; by comparing it in the archives with registers from the same period, we were able to establish that it was made by a Christiania bookbinder.

\emph{Pages} 3--11 contain the beginning of a memoir entitled “\emph{Développement de \((\cos x)^n\) et \((\sin x)^n\) en séries}”; the following sentence indicates its purpose:

“\emph{The object of this memoir is to find the sum of the known series:}
\[\begin{aligned}&\cos mx+m\cos(m-2)x+\frac{m(m-1)}{1.2}\cos(m-4)x+\cdots,\\ &\sin mx+m\sin(m-2)x+\frac{m(m-1)}{1.2}\sin(m-4)x+\cdots,\end{aligned}\]
\emph{without considering imaginary quantities at all; \(m\) and \(x\) are supposed to be real}.”

The method is the one used in “Recherches sur la série \(1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots\).”

\emph{Pages} 13--38. Draft of memoir XXV of the first volume.

\emph{Pages} 47--81 contain a set of notes on infinite series; we have given an extract from these notes in vol. II, memoir XVI. On pages 47--50 we find in the margin a draft of memoir XVIII of the first volume, which shows that Abel originally intended to include in it a series of theorems on the convergence of series. We believe that when he gave up this plan he meant to return to the subject later in a fuller memoir.

On \emph{pages} 85--178 Abel sketches a treatise in German on elliptic functions. Only the first twenty pages are written out in anything like complete form; their contents are roughly those of chapters I, II, and IV of the “Précis d'une théorie des fonctions elliptiques.” The rest is mostly just calculations without text. On pages 107--120 Abel considers the integral
\[\int_0^r\frac{e^{\alpha i}dr}{\sqrt{(1-e^{2\alpha i}r^2)(1-c^2e^{2\alpha i}r^2)}};\]
after separating the real and imaginary parts, he discusses them in several different cases, but we could make out no result of any importance.

From page 125 on, the subject is the function \(\lambda\theta\); in particular, on pp. 125--163 Abel gives a very full treatment of the theory of rational transformations.

Pages 164--178 deal with cases in which the modulus is transformed into itself. Abel sets
\[\begin{aligned}a\omega&=\mu\omega+\nu\omega',\\ a\omega'&=\mu'\omega'+\nu'\omega,\end{aligned}\]
with \(\omega\) and \(\omega'\) the periods and \(a\) the multiplier; from this he concludes that
\[\begin{aligned}\frac{\omega}{\omega'}&=\frac{1}{2\nu'}[\mu-\mu'+\sqrt{(\mu-\mu')^2+4\nu\nu'}],\\ a&=\frac{1}{2}[\mu+\mu'+\sqrt{(\mu-\mu')^2+4\nu\nu'}].\end{aligned}\]
Further down he takes as examples the moduli \(i(2+\sqrt{3})\), \(\sqrt{2}-1\).

\NFolio{II}{287}C. A folio of 215 pages, bearing the mark of a Christiania bookbinder; it is written in French.

\emph{Pages} 2--12 deal with the transformation of elliptic integrals of the second and third kinds. This is a continuation of the last part of book B.

\emph{Pages} 14--56 deal almost exclusively with algebraic equations. Up to page 28 the subject is the solution of equations by radicals in general. Most of the rest consists of calculations on the division into seven equal parts of the periods of the elliptic function \(\lambda\theta\) defined by the equations
\[\int\frac{dx}{\sqrt{1+2\sqrt{3}x^2+x^4}}=\theta,\quad x=\lambda\theta.\]
It is one of the functions mentioned in the last part of book B. On pages 51 and 52 we find a draft of the introduction and a table of contents for memoir XXV of the first volume. These two pages must have been written toward the end of March 1828.

\emph{Pages} 64--83 contain the piece entitled “Mémoire sur les fonctions transcendantes de la forme \(\int y dx\), où \(y\) est une fonction algébrique de \(x\),” which we printed in vol. II, \Go{en-f-II-206}{pp. 206}--216.

\emph{Pages} 88--107 are filled with calculations that seem to have been made while Abel was writing memoir XIX of the first volume, “Solution d'un problème général” etc.

\emph{Pages} 128--164 contain the “Mémoire sur la résolution algébrique des équations,” printed in the second volume.

The rest of the book contains calculations on elliptic functions, apparently made in connection with Abel's last work, especially the “Précis d'une théorie etc.” There are also some calculations on the differential equations that the periods of elliptic functions satisfy, as well as the draft of the letter to Legendre that we find in vol. II, \Go{en-f-II-271}{pp. 271}--279.

Books B and C cover the period from Abel's return to Norway in May 1827 to his final illness, which began in January 1829; the first seems to have been finished and the second begun around the beginning of 1828.

D. A quarto notebook of 136 pages, written in French. The first page bears the title “\emph{Remarques sur divers points de l'analyse par N. H. Abel, 1\textsuperscript{er} cahier}” and the date “\emph{3 Sept. 1827}.”

On \emph{pages} 5 and 6 we find the following theorem stated: Every algebraic function determined by an equation of degree \(m\) satisfies a linear differential equation of order \(m-1\). Page 66 contains a calculation in which Abel determines the form of the root of an Abelian equation whose degree is a given prime number and whose coefficients are rational numbers. The rest of the notebook is filled with calculations on \NFolio{II}{288}infinite series, Abelian equations, and integrals whose variables pass through imaginary values. It seems to have been written at the same time as book B.

E. A quarto notebook of 192 pages, written in Norwegian. It contains what seem to be extracts from mathematical treatises Abel read while he was still a pupil at the secondary school in Christiania. Most are expansions in series, but we also find other things, for example, how to solve binomial equations by means of trigonometric functions and how to solve equations of the third and fourth degrees. The notebook seems to have been finished as early as 1820.

Of the loose sheets, the most interesting are ten pieces dealing with elliptic functions and retaining Abel's first notation: \(\varphi\alpha\), \(f\alpha\), \(F\alpha\). They are octavo sheets of thin paper, or fragments of such sheets, filled with closely spaced handwriting; they seem to have been intended to go by mail. Here is what they contain:

No. 1 contains the beginning of a memoir entitled \emph{Recherches sur les fonctions elliptiques. Second mémoire.}

Nos. 2 and 3 deal with the relations that hold among the quantities \(\varphi\frac{m\omega+\mu\varpi i}{2n+1}\).

Nos. 4--8 are fragments of a theory of transformation less general than the one in “Solution d'un problème général etc.”; the two periods \(\omega\) and \(\varpi i\) are each divided by a different number.

No. 9 deals with solving the division equation for the periods.

No. 10: Abel's theorem applied to the function \(\varphi\alpha\).

We have printed nos. 1, 2, and 9 under the title “Fragmens sur les fonctions elliptiques”; no. 3 contains only the last lines of a section and the beginning of the next; no. 10 has kept the place it had in Holmboe's edition (Démonstration de quelques formules elliptiques).

Of the other sheets, we have published two, in vol. I, \Go{en-f-I-609}{p. 609}. One sheet may be a fragment of a memoir Abel presented in 1824 to the Academic Senate of the University of Christiania; in it he deals with integrating differentials of the form \(\frac{P dx}{\sqrt{\varphi x}}\) by means of algebraic, logarithmic, and exponential functions. The rest is less interesting; there are sheets whose meaning we could not guess.

\ShortRule
Of these manuscripts, notebook D belongs to Mr. Bjerknes and notebook E to Mr. Broch. The others belong to the library of the University of Christiania, which also has eleven letters from Abel to Holmboe and two from Crelle to Abel. The second of the \NFolio{II}{289}two letters Abel sent to Legendre has also been preserved; it now belongs to Mr. Weierstrass.

There are indeed a few other letters of Abel's, but apart from a letter to Hansteen they contain nothing of scientific interest.

The Royal Academy of Sciences in Berlin has the manuscripts used to print the five memoirs of Abel's that were published in the fourth volume of Crelle's Journal (vol. I, memoirs XXIV--XXVIII of this edition), and to print the extracts from Abel's letters that appear in the fifth volume. These are copies of Abel's originals; Crelle had them made and entered a large number of corrections on them, no doubt at Abel's request, since Abel was unsure of his French. These corrections are easily distinguished from the copyist's handwriting. In the notes that follow, when we have occasion to refer to these copies, we will call them simply Crelle's copies.

\PaperStart{II-notes1}{2}{II. Notes of the editors, volume I}{1}
\NFolio{II}{290}\PaperTitle{Notes to the memoirs of volume I}
\ShortRule
\emph{Memoir} I was published in Norwegian in the Magasin des Sciences naturelles, vol. I, part 1, Christiania, 1823.

\emph{Memoir} II was published in Norwegian in the Magasin des Sciences naturelles, vol. II, parts 1 and 2. Nos. 1 and 4 were omitted from Holmboe's edition, the first no doubt because Abel had since treated the same problem (vol. I, memoir IX).

\Go{en-f-I-11}{\emph{Page} 11}, line 16. In place of \(AM=s\), the Magasin reads \(KM=s\), which contradicts the equation
\[dt=-\frac{ds}{h}.\]
This inaccuracy is corrected toward the end of the section (p. 18, line 8) by the phrase “\emph{the lowest point is fixed},” which we have omitted in making the correction.

As Mr. Bertrand has pointed out (Annali di matematica pura ed applicata, series I, vol. 1), the formulas in section 2 are incorrect, since the double integral that would express \(\varphi(x+y\sqrt{-1})+\varphi(x-y\sqrt{-1})\) is obviously zero. On section 3 Mr. Bertrand makes a historical observation: the expression for the Bernoulli numbers had already been found in 1814 (Mémoires des Savants étrangers, vol. 1, p. 736, 1827), and the formula that expresses \(\sum\varphi x\) is due to Plana (Mémoires de Turin, vol. 25, 1820).

\Right{Sylow.}
\emph{Memoir} III. In 1821, before leaving secondary school, Abel thought for a moment that he had found the solution by radicals of the general equation of the fifth degree, and even tried, through Hansteen, to have a memoir on the subject presented to the Royal Society of Sciences in Copenhagen. But when he was asked for a more detailed derivation and an application to a numerical example, he himself discovered the error \NFolio{II}{291}he had made. Far from being discouraged, he set out to find this solution or prove it impossible. Memoir III was written in French, and Abel had it printed at his own expense.

\Right{Sylow.}
\emph{Memoir} IV was published in Norwegian in the Magasin des Sciences naturelles, vol. III, part 2, Christiania, 1825.

\Go{en-f-I-34}{\emph{Page} 34}, line 10. Formula (1) does not appear to be correct in general. The formulas found in the memoir therefore hold only in particular cases.

\Go{en-f-I-35}{\emph{Page} 35}, line 12. After this line Holmboe had inserted the following sentence in his edition:

“\emph{Now integrating equation} (1) \emph{gives}
\[\int\varphi x.dx=\int\int e^{vx}dx fv dv=\int e^{vx}\frac{fv}{v}dv;\]
\emph{so}
\[\sum\varphi x=\int\varphi x dx-\frac{1}{2}\varphi x+2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\int e^{vx}fv.\sin vt dv.\text{”}\]

\Go{en-f-I-39}{\emph{Page} 39}, line 6. In his edition Holmboe had added the following passage at the end of the memoir. We reproduce it because it may come from a manuscript of Abel's.

“\emph{From what precedes we can also find the value of the series}
\[\varphi a-\varphi(a+1)+\varphi(a+2)-\varphi(a+3)+\cdots.\]
\emph{Indeed, putting \(\varphi(2x)\) in place of \(\varphi x\) and \(\frac{1}{2}a\) in place of \(a\), we get}
\[\begin{aligned}&\varphi a+\varphi(a+2)+\varphi(a+4)+\cdots\\ &\quad=\frac{1}{2}\int_a^{\frac{1}{0}}\varphi x dx+\frac{1}{2}\varphi a-2\int_0^{\frac{1}{0}}\frac{dt}{e^{2\pi t}-1}\frac{\varphi(a+2t\sqrt{-1})-\varphi(a-2t\sqrt{-1})}{2\sqrt{-1}},\end{aligned}\]
\emph{so}
\[\begin{aligned}&2\varphi a+2\varphi(a+2)+2\varphi(a+4)+\cdots\\ &\quad=\int_a^{\frac{1}{0}}\varphi x dx+\varphi a-2\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-1}\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}.\end{aligned}\]
\emph{Subtracting equation} (6) \emph{from this equation and carrying out the simplifications gives:}
\[\begin{aligned}&\varphi a-\varphi(a+1)+\varphi(a+2)-\varphi(a+3)+\cdots\\ &\quad=\frac{1}{2}\varphi a-2\int_0^{\frac{1}{0}}\frac{dt}{e^{\pi t}-e^{-\pi t}}\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}.\end{aligned}\]

\emph{Take, for example, \(\varphi x=\frac{1}{x}\). We have}
\[\frac{\varphi(a+t\sqrt{-1})-\varphi(a-t\sqrt{-1})}{2\sqrt{-1}}=-\frac{t}{a^2+t^2};\]
\emph{so}
\[\frac{1}{a}-\frac{1}{a+1}+\frac{1}{a+2}-\frac{1}{a+3}+\cdots=\frac{1}{2a}+2\int_0^{\frac{1}{0}}\frac{t dt}{(a^2+t^2)(e^{\pi t}-e^{-\pi t})},\]
\NFolio{II}{292}\emph{and setting \(a=1\) gives}
\[\log 2-\frac{1}{2}=2\int_0^{\frac{1}{0}}\frac{t dt}{(1+t^2)(e^{\pi t}-e^{-\pi t})}.\text{”}\]

See also memoir II, no. 4 (vol. I, \Go{en-f-I-25}{p. 25}).

\Right{Lie.}
\emph{Memoir} V, published in Norwegian in the Mémoires de la Société Royale Norvégienne des Sciences, vol. II, Throndhjem, 1824--1827, was not printed in Holmboe's edition because, as he himself says, its results are contained in two posthumous memoirs, vol. II, \Go{en-f-II-43}{pp. 43}--54 of our edition.

\Go{en-f-I-45}{\emph{Page} 45}, line 2. The numerator \(\left(\psi\frac{\varphi'}{\varphi}+f'\right)^{(p+p'+1)}\) must be replaced by \(\left(\psi\frac{\varphi'}{\varphi}+\psi f'\right)^{(p+p'+1)}\), so that the correct value of \(\varphi(p,p')\) becomes
\[\varphi(p,p')=\frac{(p+1)\psi^{(p+p'+2)}}{2.3\ldots(p+p'+2)}+\frac{\left(\psi\frac{\varphi'}{\varphi}+\psi f'\right)^{(p+p'+1)}}{2.3\ldots(p+p'+1)}.\]
We have not corrected this error, which affects several of the formulas that follow, because we would have had to redo all the formulas in article \emph{f}, pp. 51--52.

\Right{Lie.}
Memoir VI, written in French by Abel, was translated into German by Crelle and published in Crelle's Journal, vol. I, part 1, which seems to have appeared in February or March 1826.

Memoir VII was written during Abel's stay in Germany in 1825. It was written in French, but Crelle translated it into German when he included it in the first number of his Journal. It was published in the first months of 1826.

\Go{en-f-I-67}{\emph{Page} 67}, lines 24--29. Here is the text from Crelle's Journal:

\emph{Wenn \(f(x',x'',\ldots)\) und \(\varphi(x',x'',\ldots)\) zwei ganze Functionen sind, so ist klar, dass der Quotient}
\[\frac{f(x',x'',\ldots)}{\varphi(x',x'',\ldots)}\]
\emph{ein besonderer Fall der Resultate der drei ersten Operationen ist, welche rationale Functionen geben. Man kann also eine rationale Function als das Resultat der Wiederholung dieser Operation betrachten.} \Ours{In English: “If these are two integral functions, then it is clear that their quotient is a particular case of the results of the first three operations, which give rational functions. So a rational function can be regarded as the result of repeating these operations.”}

This passage is no doubt the result of an oversight by the translator. What Abel meant seems so obvious to us that we thought we should correct the text.

\Go{en-f-I-72}{\emph{Page} 72}. The proposition at the end of § I was criticized by Hamilton (Transactions of the R. Irish Acad. Vol. XVIII, Part II, p. 248, Dublin 1839) and by Mr. Königsberger (Mathematische Annalen herausgegeben von Clebsch und Neumann, Bd. I, p. 168, Leipzig 1870). Indeed, if the algebraic function \(v\) is originally of order \(\mu\), after the transformation it will in general be of order \(\mu+1\) and degree 1. Mr. Königsberger rightly adds that this does not invalidate the conclusions that follow.

\NFolio{II}{293}\Go{en-f-I-83}{\emph{Page} 83}. Another point Hamilton finds obscure is the proof of the theorem on page 83. It must be admitted that it could have been shorter and clearer, but as for rigor, it is open to no serious objection. The only point one might call into question is the equations \(v_1+v_2=\varphi x_1\), \(v_2+v_3=\varphi x_2\), etc. To justify them, it is enough to show that there is a substitution of the five quantities that transforms \(v_1\) into \(v_2\) while replacing \(x_1\) with another letter \(x_2\). Now, if there were no such substitution, every substitution that changes \(v_1\) into \(v_2\) would have to leave \(x_1\) in its place, but it is easy to see that on this supposition the number of values of \(v_1\) would be even. The same would also be true if the function \(\varphi x_1\) were symmetric in the five quantities \(x_1,x_2\ldots x_5\).

\Go{en-f-I-87}{\emph{Page} 87}. The article from the Bulletin de Férussac that we have placed after the memoir is unsigned, but Abel said in a letter to Holmboe that he was its author (see vol. II, \Go{en-f-II-260}{p. 260}). The article was followed by a few lines from the editor, Saigey; here they are:

“\emph{Editor's note.} In a \emph{Mémoire sur l'insolubilité des équations algébriques générales d'un degré supérieur au quatrième} (\emph{Société Italienne des Sciences}, vol. 9) and in his \emph{Théorie générale des équations} (\emph{ibid.}), Ruffini, an Italian mathematician who died a few years ago, proved the proposition that is the subject of this article. A second memoir by the same author on \emph{l'insolubilité des équations algébriques générales d'un degré supérieur au quatrième, soit algébriquement, soit d'une manière transcendante} is to be found in the Mémoires de l'Instit. nat. italien, vol. I, part 2. This last memoir had been read on November 22, 1805. In the \emph{Mémoires de l'Institut imp. et roy. de Milan}, vol. 1, another author shows that the impossibility of solving the general equation of the fifth degree contradicts a proposition we cannot give here, or at least he asks for a solution to a difficulty that had not been foreseen. Mr. Cauchy reviewed Ruffini's proof and made a favorable report on it to the \emph{Academy of Sciences} a few years ago. Other mathematicians admit that they did not understand the proof, and some have made the very sound remark that, in proving too much, Ruffini may not have proved anything satisfactorily; for one cannot see how an equation of the fifth degree, for example, could fail to admit \emph{transcendental} roots, which are equivalent to infinite series of algebraic terms, since one can prove that every equation of odd degree necessarily has a root \emph{of some kind.} By means of a deeper analysis, Mr. Abel has just proved that such roots cannot exist algebraically; but he has not answered the question of the existence of transcendental roots in the negative. We commend this question to mathematicians who have made a special study of it.”

The weak point in Ruffini's reasoning is that he supposes, without proof, that the radicals involved in solving the equation can be expressed rationally in terms of the roots. This flaw in his reasoning, or rather a similar flaw, helped produce the false result Saigey mentions; there are, besides, other objections to this part of his otherwise highly meritorious work.

\Right{Sylow.}
\NFolio{II}{294}\emph{Memoirs} VIII, IX, and X, written in French, were published in German translation in the second part of the first volume of Crelle's Journal. They appear to have been published in June 1826.

The formula developed in memoir X is a special case of a formula given earlier by Cauchy in his Exercices de Mathématiques, 2nd issue, page 53, equation (36).

\Right{Lie.}
\emph{Memoir} XI, written in French, was published in German translation in Crelle's Journal, vol. I, part 2. It appears to have been published in June 1826.

\Go{en-f-I-133}{\emph{Page} 133}, lines 7--9. Here is the text from \emph{Crelle's} Journal:
\[\mu_{m+n}=a^{\pm1}\mu_{n-1}.\]
\emph{Das Zeichen \(+\) muss genommen werden, wenn \(n\) gerade ist, und das Zeichen \(-\), wenn \(n\) ungerade ist.} \Ours{In English: “The sign \(+\) must be taken when \(n\) is even, and the sign \(-\) when \(n\) is odd.”}

\Go{en-f-I-141}{\emph{Page} 141}, lines 6--7 from the bottom. Here is the text from \emph{Crelle's} Journal:

\emph{Wenn man Zähler und Nenner des Differentials mit \(x\) multiplicirt.} \Ours{In English: “When the numerator and the denominator of the differential are multiplied by \(x\).”}

\Right{Lie.}
\emph{Memoir} XII. In the Recueil des Savants Étrangers the memoir is followed by a note from Libri, which we reproduce:

“The Academy did me the honor of entrusting me with overseeing the printing of this memoir, and I applied myself to correcting the misprints as far as possible. However, as I did not have the manuscript before me when I handed in the proofs, I cannot flatter myself that I always succeeded. It seemed to me that in certain places (particularly in the consequences and numerical developments drawn from inequality 103) there were some inaccuracies in the calculations; but I did not think myself authorized to change anything in this fine work. I therefore obtained the Academy's permission to insert this note, which I cannot end without expressing once more my admiration for the illustrious mathematician of Christiania, whose untimely death science will always mourn.”

We thought it highly desirable to be able to compare the printed memoir with the original, and in 1874 Mr. Lie obtained permission from the Paris Academy of Sciences to consult Abel's manuscript. But a check of the Academy's archives established that the manuscript had not been there after the memoir was printed. As for Libri's remark, we refer the reader to the following notes.

\Go{en-f-I-153}{\emph{Pages} 153}, 154. Formulas (23) are to be interpreted as follows: The letters \(\beta_1,\beta_2,\ldots\beta_\alpha\) denote the values of \(x\) that make either of the functions \(F_0x\), \(f_2x\) vanish; the exponents \(\mu_1,\mu_2,\ldots\mu_\alpha\), \(m_1,m_2,\ldots m_\alpha\) are therefore zero or positive. Next, \(k_1,k_2,\ldots k_\alpha\) also denote numbers that are zero or positive, but we suppose that \(k_1\leqq\mu_1+m_1\), \(k_2\leqq\mu_2+m_2\), \(\ldots k_\alpha\leqq\mu_\alpha+m_\alpha\). In setting \NFolio{II}{295}\[\frac{Rx}{f_2x.F_0x}=\frac{R_1x}{\theta_1x},\]
we have thus made an arbitrary reduction of the first fraction, without supposing, however, that the second is irreducible. This last point follows from the remark on p. 160: “we can make the same supposition in all cases.”

\Go{en-f-I-156}{\emph{Pages} 156}--159. There is an error in the way the coefficients \(A_1A_2\ldots A_\nu\) are determined, and it affects a large proportion of the formulas that follow. Indeed, we find
\[\begin{gathered}A_\nu=\left[\frac{(x-\beta)^\nu R_3x}{\theta_1x}\right]_{(x=\beta)};\quad A_{\nu-1}=\left[\frac{d}{dx}\frac{(x-\beta)^\nu.R_3x}{\theta_1x}\right]_{(x=\beta)};\\ \ldots A_1=\frac{1}{\Gamma\nu}\left[\frac{d^{\nu-1}}{dx^{\nu-1}}\frac{(x-\beta)^\nu R_3x}{\theta_1x}\right]_{(x=\beta)},\end{gathered}\]
whereas Abel writes
\[A_\nu=\frac{\Gamma(\nu+1)R_3\beta}{\theta_1^{(\nu)}\beta}=p;\quad A_{\nu-1}=\frac{dp}{d\beta};\quad A_{\nu-2}=\frac{d^2p}{\Gamma3.d\beta^2};\quad\ldots A_1=\frac{d^{\nu-1}p}{\Gamma\nu.d\beta^{\nu-1}}.\]

There are two ways to interpret these formulas. First, we can regard \(\beta\) as a symbol that denotes each of the quantities \(\beta_1\beta_2\ldots\beta_\alpha\) in turn. This is the most natural interpretation, but in this case differentiation with respect to \(x\) cannot be replaced by differentiation with respect to \(\beta\) unless we take care to treat the coefficients of the function \(R_3x\) as constants even when they contain the quantities \(\beta_1,\beta_2,\ldots\beta_\alpha\). If, on the other hand, we regard \(\beta\) as a wholly indeterminate quantity that is set equal to the constants \(\beta_1,\beta_2,\ldots\beta_\alpha\) only after differentiation, this difficulty is avoided. But then we must replace \(\theta_1^{(\nu)}x\) by \(\Gamma(\nu+1)\frac{\theta_1x}{(x-\beta)^\nu}\); that is, we set
\[\begin{aligned}&\text{for}\quad\beta=\beta_1,\quad\theta_1^{(\nu)}x=\Gamma(\nu_1+1)(x-\beta_2)^{\nu_2}(x-\beta_3)^{\nu_3}\ldots(x-\beta_\alpha)^{\nu_\alpha},\\ &\text{for}\quad\beta=\beta_2,\quad\theta_1^{(\nu)}(x)=\Gamma(\nu_2+1)(x-\beta_1)^{\nu_1}(x-\beta_3)^{\nu_3}\ldots(x-\beta_\alpha)^{\nu_\alpha}\\ &\text{etc.}\end{aligned}\]

It hardly needs to be added that, under the first interpretation, the final formulas will be correct if the functions \(f_1(x,y)\) and \(\theta y\) are independent of the quantities \(\beta_1,\beta_2,\ldots\beta_\alpha\).

Abel seems to have mixed the two interpretations, for in formula (34) he replaces the letter \(\beta\) by \(x\), and in the rest of the memoir he uses \(x\) and \(\beta\) in turn.

To write the formulas correctly, it might be most convenient to represent the function \(\frac{\theta_1x}{(x-\beta)^\nu}\) by a new letter, for example by setting
\[\vartheta_ix=(x-\beta_1)^{\nu_1}(x-\beta_2)^{\nu_2}\ldots(x-\beta_{i-1})^{\nu_{i-1}}(x-\beta_{i+1})^{\nu_{i+1}}\ldots(x-\beta_\alpha)^{\nu_\alpha}.\]
Then, treating \(\beta\) as an indeterminate to be replaced after differentiation by \(\beta_1,\beta_2,\ldots\beta_\alpha\), we have \NFolio{II}{296}\[\sum\frac{R_3x}{\theta_1x.F'x}=\sum{}'\frac{1}{\Gamma\nu}\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{R_3\beta}{\vartheta\beta}\sum\frac{1}{(x-\beta)F'x}\right).\]
This gives the following formulas in place of (33) and (34):
\[dv=-\Pi\frac{R_1x}{\theta_1x.Fx}+\sum{}'\frac{1}{\Gamma\nu}\frac{d^{\nu-1}}{d\beta^{\nu-1}}\left(\frac{R_1\beta}{\vartheta\beta.F\beta}\right),\]
or
\[\begin{gathered}dv=-\Pi\frac{R_1x}{\theta_1x.Fx}+\sum{}'\frac{1}{\Gamma\nu}\frac{d^{\nu-1}}{dx^{\nu-1}}\left(\frac{R_1x}{\vartheta x.Fx}\right),\\ (x=\beta_1,\beta_2,\ldots\beta_\alpha).\end{gathered}\]
In place of equations (38) and (39) we thus have
\[\begin{gathered}\sum\frac{f_1(x,y)}{f_2x.\chi'y}\log\theta y=\varphi x,\\ \frac{F_2x}{\vartheta x}\sum\frac{f_1(x,y)}{\chi'y}\log\theta y=\varphi_1x,\\ v=C-\Pi\varphi x+\sum{}'\frac{1}{\Gamma\nu}\frac{d^{\nu-1}\varphi_1x}{dx^{\nu-1}}.\end{gathered}\]

We see no need to repeat these remarks for the more special formulas, of which there are many in the rest of the memoir.

\Go{en-f-I-161}{\emph{Page} 161}, lines 13--16. The text in the Recueil des Savants Étrangers reads:

“\emph{Now, observing that these quantities \(a,a',a'',\ldots\) are all arbitrary, it is clear that the function \(\sum\frac{f_1(x,y)}{\chi'(y)}\log\theta y\) expanded in descending powers of \(x\), we will have the following formula:}
\[R\log x=\left\{\begin{aligned}&A_0x^{\mu_0}+A_1x^{\mu_0-1}+\cdots\\ &+A_{\mu_0}+\frac{A_{\mu_0+1}}{x}+\frac{A_{\mu_0+2}}{x^2}+\cdots.”\end{aligned}\right.\]

This is obviously a slip of the pen, either Abel's or Libri's.

\Go{en-f-I-162}{\emph{Page} 162}, lines 1--6 from the bottom. This assertion can be justified by the following argument, which is the same as the one Mr. Elliot used in his memoir on Abelian integrals (Annales scientifiques de l'École Normale supérieure, 1876, pp. 404--406):

If inequalities (52) did not hold, the highest terms in the expansion of \(f_1(x,y)\) in descending powers of \(x\) would have to cancel. Let \(f_1(x,y)=\sum Ax^ry^\varrho\), and consider the terms \(Ax^ry^\varrho\) and the values of \(y\) for which the difference
\[h(Ax^ry^\varrho)-(h\chi'y-1)\]
is greatest. Let us adopt the notation Abel used in sections 5 and 7, except that we denote by \(y_i\) any one of the values
\[y^{(k^{(i-1)}+1)},\quad y^{(k^{(i-1)}+2)},\quad\ldots y^{(k^{(i)})},\]
and let \NFolio{II}{297}\[Ax^ry_i^\varrho+A_1x^{r_1}y_i^{\varrho_1}+\cdots+A_\nu x^{r_\nu}y_i^{\varrho_\nu}\tag{a}\]
be the terms in question, arranged in descending powers of \(y_i\). With this settled, the first requirement would be that the value of
\[h(x^{r_j}y_i^{\varrho_j})-(h\chi'y_i-1)\]
not increase when \(y_i\) is replaced by \(y_{i-1}\) or by \(y_{i+1}\). Now, since
\[\begin{gathered}h\chi'y_i-h\chi'y_{i+1}=(n-k_i-1)(\sigma_i-\sigma_{i+1}),\\ h\chi'y_{i-1}-h\chi'y_i=(n-k_{i-1}-1)(\sigma_{i-1}-\sigma_i),\end{gathered}\]
this gives the following limits for \(\varrho_j\):
\[\begin{gathered}\varrho_j\geqq n-k_i-1,\\ \varrho_j\leqq n-k_{i-1}-1,\end{gathered}\]
so we would have
\[\varrho-\varrho_\nu\leqq k_i-k_{i-1}=n_i\mu_i.\]
The second requirement would be that the polynomial (\emph{a}) vanish when \(y_i=a_ix^{\sigma_i}\). We would then have, first,
\[\begin{gathered}r_1=r+p_1m_i,\quad r_2=r+p_2m_i,\quad\ldots r_\nu=r+p_\nu m_i,\\ \varrho_1=\varrho-p_1\mu_i,\quad\varrho_2=\varrho-p_2\mu_i,\quad\ldots\varrho_\nu=\varrho-p_\nu\mu_i,\end{gathered}\]
where \(p_1,p_2,\ldots p_\nu\) are positive integers, and then
\[Aa_i^{p_\nu\mu_i}+A_1a_i^{(p_\nu-p_1)\mu_i}+\cdots+A_\nu=0.\]
This equation would have to be satisfied by the \(n_i\mu_i\) values of \(a_i\), which by hypothesis are all distinct, so that \(p_\nu\) would be at least \(n_i\), that is, we would have
\[\varrho-\varrho_\nu\geqq n_i\mu_i.\]
It would therefore be necessary that
\[\begin{gathered}\varrho=n-k_{i-1}-1,\\ \varrho_\nu=n-k_i-1.\end{gathered}\]
This gives
\[h(x^{r_\nu}y_i^{\varrho_\nu})-(h\chi'y_i-1)=h(x^{r_\nu}y_{i+1}^{\varrho_\nu})-(h\chi'y_{i+1}-1).\]

The function \(f_1(x,y)\) would thus also contain the \(n_{i+1}\) terms
\[A_\nu x^{r_\nu}y^{\varrho_\nu}+B_1x^{r_1'}y^{\varrho_1'}+\cdots+B_{\nu'}x^{r'_{\nu'}}y^{\varrho'_{\nu'}},\]
which cancel when \(y_{i+1}=a_{i+1}x^{\sigma_{i+1}}\), and in which \(\varrho'_{\nu'}=n-k_{i+1}-1\). Continuing this argument, we would arrive at a last group of terms
\[Cx^{r''}y^{\varrho''}+\cdots+C_{\nu''}x^{r''_{\nu''}}y^{\varrho''_{\nu''}}\]
that would have to cancel when \(y=a_\varepsilon x^{\sigma_\varepsilon}\), and in which we would have
\[\varrho''\leqq n-k_{\varepsilon-1}-1=n_\varepsilon\mu_\varepsilon-1.\]
We would then have an equation in \(a_\varepsilon\) of degree \(n_\varepsilon\mu_\varepsilon-1\) that would be satisfied by the \(n_\varepsilon\mu_\varepsilon\) different values of \(a_\varepsilon\), which is absurd.

\NFolio{II}{298}\Go{en-f-I-166}{\emph{Pages} 166}, 167. In finding the number \(\beta'\), Abel does not mention the cases where \(\frac{\mu'}{m'}+1\) is equal to or greater than \(n'\mu'\). But if we examine these cases, we see that the value found for \(\beta'\) is correct whenever the function \(f_1(x,y)\) that we are looking for actually exists. If it does not exist, the equation \(\chi y=0\) is either linear in \(x\) or of the form
\[y^2+(Ax+B)y+Cx^2+Dx+E=0.\]

\Go{en-f-I-169}{\emph{Page} 169}, lines 9, 10 from the bottom: “\emph{Then the formula in question ceases to hold}.” Abel meant that if the equation \(r=0\) has constant roots, equation (43), from which he started, ceases to hold and must be replaced by formula (40). He sets out to prove that formula (59) always holds, provided only that the function \(\frac{f_1(x,y)}{\chi'y}\) remains finite for \(x=\beta_1,\beta_2,\ldots\beta_\alpha\).

\Go{en-f-I-173}{\emph{Page} 173}, line 16. In writing the equation
\[h(q_my^m)=hq_m+mhy,\]
Abel supposes that the function \(q_m\) is not zero; the case in which one might wish to omit some of the powers of \(y\) is therefore not treated.

\Go{en-f-I-179}{\emph{Page} 179}, lines 2--4. In the Mémoires présentés par divers Savants we read: “\emph{that is, between \(n-1-k^{(m)}\) and \(n-1-k^{(m+1)}\); it is clear that the right-hand side of this equation is always positive if \(m\geqq\delta+1\), and always negative if \(m\leqq\delta-1\)}.”

These are obviously misprints or slips of the pen.

\Go{en-f-I-179}{\emph{Page} 179}, inequalities (103). Libri has pointed out some inaccuracies in the consequences drawn from inequalities (103). Indeed, it is not enough that the number \(\theta_\delta\) satisfy them; the quantity
\[(\varrho_\delta-\varrho_{\delta+1})[\theta_\delta\sigma_\delta+(1-\theta_\delta)\sigma_{\delta+1}]\]
must also be an integer, a condition that cannot always be met for given values of \(\varrho_\delta\) and \(\varrho_{\delta+1}\). But it is easy to see that by taking the largest possible values for \(\varrho_m\), namely \(\varrho_m=n-1-k^{(m-1)}\), we can set \(\theta_\delta=1\); likewise, if we take \(\varrho_m=n-k^{(m)}\), we can set \(\theta_\delta=0\).

\Head{\emph{Remarks on the numbers \(\gamma\) and \(\mu-\alpha\).}}
In determining the number \(\gamma\) in the fifth section, Abel only had to count the mutually independent integrals of the form \(\int\frac{f_1(x,y)dx}{\chi'y}\) that remain finite for an infinite value of \(x\). Thus, if the curve represented by the equation \(\chi y=0\) has no multiple point in the finite plane, if its multiple points at infinity are compatible with equations (50), that is, if the curve has only two multiple points at infinity, on the coordinate axes, and if, further, the expansions of the various values of \(y\) in descending powers of \(x\) differ in their first terms, then the number \(\gamma\) is the one Riemann later denoted by \(p\) (Journal f. d. reine u. angew. Math., vol. 54).

\NFolio{II}{299}In the seventh section, on the other hand, where he seeks the value of the number \(\mu-\alpha\), Abel had to take into account the singularities the curve might present for finite values of \(x\). He supposes, in fact, that the number of equations of condition that must be satisfied for the integral function \(r\) to be divisible by the polynomial \(F_0x\), which is independent of the parameters, is \(hF_0x-A\). In calculating \(\mu-\alpha\) he no longer expressly makes the same suppositions about the expansions of the values of \(y\); but having first found \(\mu-\alpha=\gamma-A\) (104), he adds that in certain special cases the degree of the function \(r\) can be reduced by \(A'\) units by imposing \(A'-B\) equations of condition on the parameters, and that in these cases the minimum value of \(\mu-\alpha\) will be \(\gamma-A-B\). This obviously happens when two or more values of \(y\), expanded in descending powers of \(x\), begin with the same term. We can therefore say that in equation (107)
\[\mu-\alpha=\gamma-A-B,\]
the letter \(A\) denotes the reduction in the minimum value of \(\mu-\alpha\) caused by the presence of singularities in the finite plane, while \(-B\) denotes the correction to be added to the value found for \(\gamma\) in (62) when two or more values of \(y\) do not differ in the first terms of their expansions in descending powers of \(x\).

In short, Abel completely determined the minimum value that can ordinarily be given to the number \(\mu-\alpha\) for a fundamental equation \(\chi y=0\) of a given degree whose coefficients are integral polynomials in \(x\) of given degrees; he only indicated the reduction it may undergo for special values of the coefficients of these polynomials.

But formula (62) has much wider scope: it is enough to find the value of the number \(A\) in a very broad class of cases. Indeed, if we suppose that there are no multiple points at infinity on the \(y\)-axis, the order of the curve will be \(n\) or \(n+1\). Let us suppose that it is \(n\) (the other case will give the same result by a similar argument), and hence that \(m^{(i)}\leqq\mu^{(i)}\). To find the value of \(\gamma\) in the case where there is no singularity, let us put \(\varepsilon=1\), \(m'=\mu'=1\), \(n'=n\). We then have
\[\gamma=\frac{(n-1)(n-2)}{2}.\]

We obviously get the same value if we set \(m^{(i)}=\mu^{(i)}=1\) and then replace \(n^{(i)}\) by \(n^{(i)}\mu^{(i)}\), so
\[\begin{aligned}\frac{(n-1)(n-2)}{2}=n'\mu'&\left\{\frac{n'\mu'-1}{2}+n''\mu''+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-n'\mu'+1\\ +n''\mu''&\left\{\frac{n''\mu''-1}{2}+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-n''\mu''\\ &+\Dots\\ &+n^{(\varepsilon)}\mu^{(\varepsilon)}\left\{\frac{n^{(\varepsilon)}\mu^{(\varepsilon)}-1}{2}\right\}-n^{(\varepsilon)}\mu^{(\varepsilon)},\end{aligned}\]
\NFolio{II}{300}which, in any case, is easy to verify. Thus if we denote by \(\Delta\) the reduction in the number \(\mu-\alpha\) caused by a multiple point at infinity on the \(x\)-axis, we have
\[\begin{aligned}\Delta=n'(\mu'-m')&\left\{\frac{n'\mu'-1}{2}+n''\mu''+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-\frac{n'(\mu'-1)}{2}\\ +n''(\mu''-m'')&\left\{\frac{n''\mu''-1}{2}+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-\frac{n''(\mu''-1)}{2}\\ &+\Dots\\ &+n^{(\varepsilon)}(\mu^{(\varepsilon)}-m^{(\varepsilon)})\frac{n^{(\varepsilon)}\mu^{(\varepsilon)}-1}{2}-\frac{n^{(\varepsilon)}(\mu^{(\varepsilon)}-1)}{2},\end{aligned}\]
a formula that holds whenever the various expansions of \(y\) differ in their first terms. If \(m'=\mu'=1\), the corresponding \(n'\) values of \(y\) do not belong to the point in question, but in that case the terms containing \(m',\mu',n'\) drop out. We can therefore suppose that the numbers \(m^{(i)},\mu^{(i)},n^{(i)}\) concern only the values \(y\) takes in the neighborhood of the singular point. From this, by a transformation, we deduce the analogous formula for a singular point at the origin of coordinates:
\[\begin{aligned}\Delta=n'm'&\left\{\frac{n'\mu'-1}{2}+n''\mu''+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-\frac{n'(\mu'-1)}{2}\\ +n''m''&\left\{\frac{n''\mu''-1}{2}+n'''\mu'''+\cdots+n^{(\varepsilon)}\mu^{(\varepsilon)}\right\}-\frac{n''(\mu''-1)}{2}\\ &+\Dots\\ &+n^{(\varepsilon)}m^{(\varepsilon)}\frac{n^{(\varepsilon)}\mu^{(\varepsilon)}-1}{2}-\frac{n^{(\varepsilon)}(\mu^{(\varepsilon)}-1)}{2}.\end{aligned}\tag{b}\]

Here \(\frac{m^{(i)}}{\mu^{(i)}}\) denotes the exponent of \(x\) in the first term of the expansion of a value of \(y\) in ascending powers of \(x\), and we have
\[0<\frac{m'}{\mu'}<\frac{m''}{\mu''}<\frac{m'''}{\mu'''}<\cdots<\frac{m^{(\varepsilon)}}{\mu^{(\varepsilon)}}.\]

\Go{en-f-I-183}{\emph{Pages} 183}--185. A few errors, pointed out in Libri's note, slipped into the numerical calculation of \(\theta_1,\theta_2,\theta_3\). In correcting these errors, which affect almost all the numerical values in the rest of the section, we found it necessary to omit the following sentence: “\emph{The function \(q_0\) can be of three different degrees \(\theta,\theta+1,\theta+2\)},” which came after the words “\emph{where \(\theta\) is the degree of the function \(q_{12}\)}” at the bottom of page 184. According to Abel's calculation, the degrees of all the functions \(q\) would be completely determined, with the sole exception of \(q_0\).

\Go{en-f-I-188}{\emph{Page} 188}, equation (122). Abel says that the functions \(r_1,r_2,\ldots r_\varepsilon\) must not have repeated factors. But since he says on page 200 that the value found in (172) for \(\mu-\alpha\) is the smallest possible, we must suppose he further assumes that the decomposition is such \NFolio{II}{301}that no two of these functions have a common factor. Only on this supposition does equation (172) actually give the minimum value of \(\mu-\alpha\), as is easy to see by examining the formula.

\Go{en-f-I-191}{\emph{Page} 191}, equation (141). To use the singularity of the function \(y\) at the values of \(x\) that make the polynomial \(r_m\) vanish, Abel wants to make all the terms of the function \(\theta y\) divisible by a power of \(r_m^{\frac{1}{n}}\). If we denote this power by \(r_m^{\theta_m+\frac{\alpha_m}{n}}\), then for this to happen \(q_\pi\) must be divisible by \(r_m^{\theta_m-E\frac{\pi\mu_m-\alpha_m}{n}}\). Since the exponent \(\theta_m-E\frac{\pi\mu_m-\alpha_m}{n}\) must be zero or positive, we must have
\[\theta_m\geqq E\frac{(n-1)\mu_m-\alpha_m}{n}.\]
This is the only condition to impose on the number \(\theta_m\). Equation (141) is not really necessary, although Abel used it on page 197 (line 12). Indeed, if in calculating \(\alpha\) (pages 196, 197) we replace \(\delta_{m,0}+\delta_{m,1}+\cdots+\delta_{m,n-1}\) by the equivalent value
\[n\theta_m+\alpha_m-\frac{n-1}{2}\mu_m+\frac{n-k_m}{2}\]
and eliminate the quantities \(\delta_{m,\varrho}\) [equation (168)] by means of equation (142), we find formula (171) without using the relation
\[\theta_m=\frac{n-1}{2}\mu_m-\frac{n_m-1}{2}k_m\]
that follows from (141).

\Go{en-f-I-193}{\emph{Page} 193}, equations (153), and page 197, equation (170). If we denote the smallest of the fractions \(k_{m,\pi}\) by \(\frac{\beta_m}{n}\), equation (146) shows that \(\theta y\) is divisible by \(r_m^{\theta_m+\frac{\alpha_m+\beta_m}{n}}\). So if \(n\theta_m+\alpha_m\) is to be the exponent of the greatest power of \(r_m\) that divides the polynomial \(r\), as required by equations (153), \(\beta_m\) must be zero. In other words, \(\alpha_m\) must be divisible by the greatest common factor of \(\mu_m\) and \(n\).

\Go{en-f-I-200}{\emph{Page} 200}, lines 12--15. Abel says that the value of \(\mu-\alpha\) given by formula (172) is the smallest possible. We can verify this assertion by means of formula (\emph{b}) on page 300.

Indeed, this is a case where the number \(B\) is necessarily zero and the formula we are discussing applies. To find the number \(\Delta\) for a value of \(x\) that makes the factor \(r_m\) vanish, we must set \(\varepsilon=1\), \(m'=\mu_m'\), \(\mu'=n_m\), \(n'=k_m\), which gives
\[\Delta=k_m\mu_m'\frac{k_mn_m-1}{2}-\frac{k_m(n_m-1)}{2}=\mu_m\frac{n-1}{2}-\frac{n-k_m}{2}.\]
Summing the numbers \(\Delta\) for all the values of \(x\) that make the function \(y\) vanish, we get \NFolio{II}{302}\[\begin{aligned}\sum\Delta=&\frac{n-1}{2}(\mu_1hr_1+\mu_2hr_2+\cdots+\mu_\varepsilon hr_\varepsilon)\\ &-\left(\frac{n-k_1}{2}hr_1+\frac{n-k_2}{2}hr_2+\cdots+\frac{n-k_\varepsilon}{2}hr_\varepsilon\right).\end{aligned}\]
On the other hand, by formula (139) we have
\[\gamma=\frac{n-1}{2}(\mu_1hr_1+\mu_2hr_2+\cdots+\mu_\varepsilon hr_\varepsilon)-\frac{n+n'}{2}+1.\]
So
\[\gamma-\sum\Delta=\mu-\alpha=\frac{n-k_1}{2}hr_1+\frac{n-k_2}{2}hr_2+\cdots+\frac{n-k_\varepsilon}{2}hr_\varepsilon-\frac{n+n'}{2}+1,\]
which is equation (172).

\Go{en-f-I-201}{\emph{Page} 201}, lines 11--20. Since \(h\frac{fx.\varphi x}{s_m(x)}\) is an integer, it is obvious that \(\varphi x\) is not in general of degree zero, but this does not invalidate the conclusions that follow.

\Go{en-f-I-203}{\emph{Pages} 203}--208. We have changed the \(\alpha\)'s that denote the coefficients of the polynomial \(v_0x\) in the Mémoires présentés to \(a\)'s, to distinguish them from the \(\alpha\)'s that denote the coefficients of \(\varphi x\). We have also corrected a few insignificant slips of the pen or misprints.

\Right{Sylow.}
\emph{Memoir} XIII, which is not in Holmboe's edition, was published in January 1827 in Gergonne's Annales de Mathématiques pures et appliquées, vol. XVII.

\emph{Memoir} XIV appeared in the fourth issue of Crelle's Journal, which came out in February or March 1827, as we learn from a letter of Abel's to Holmboe (see vol. II, \Go{en-f-II-262}{p. 262}). It was written in French in the winter of 1825--1826 and then translated into German by Crelle.

\Go{en-f-I-223}{\emph{Page} 223}. The proof of theorem IV has been found difficult to understand (see Journal de mathématiques pures et appliquées, published by Joseph Liouville, 1862, p. 253), but it seems to us quite rigorous. Indeed, we can take \(m\) large enough for \(p\) to be numerically less than \(\frac{1}{3}\varepsilon\). This done, if we choose \(\beta\) so that the absolute value of \(\varphi\alpha-\varphi(\alpha-\beta)\) is less than \(\frac{1}{3}\varepsilon\), that of \(f\alpha-f(\alpha-\beta)\), or of
\[\varphi\alpha-\varphi(\alpha-\beta)+\psi(\alpha)-\psi(\alpha-\beta),\]
becomes less than \(\varepsilon\), where \(\varepsilon\) denotes a given quantity, as small as we please.

It is even possible that Abel's original wording (lines 11--14 from the bottom) was as follows:

“\emph{We can therefore take \(m\) large enough that, for every value of \(\alpha\) equal to or less than \(\delta\), we have}
\[\psi\alpha=\omega.\text{”}\]

\NFolio{II}{303}\Go{en-f-I-224}{\emph{Page} 224}. The proof of theorem V has a weak point. Indeed, it is not enough that \(\psi x=\omega\); we also need \(\psi(x-\beta)=\omega\). Now the value of \(m\) that satisfies this condition may depend on \(\beta\) and may exceed any given number as \(\beta\) tends to zero. If that happens, we cannot suppose that
\[\varphi x-\varphi(x-\beta)=\omega,\]
since the form of the function \(\varphi\) depends on \(\beta\).

Nevertheless, the theorem holds provided that the general term \(v_m\delta^m\), for all values of \(x\) from \(x-x'\) to \(x+x''\), remains less than one and the same positive quantity \(M\), independent of \(m\). Indeed, in that case the absolute values of \(\psi x\) and \(\psi(x-\beta)\) are less than \(M\frac{\left(\frac{\alpha}{\delta}\right)^m}{1-\frac{\alpha}{\delta}}\). We can therefore take \(m\) large enough that
\[\psi x<\frac{1}{3}\varepsilon,\quad\psi(x-\beta)<\frac{1}{3}\varepsilon.\]
Now \(m\) is a definite number, so we can take \(\beta\) small enough that
\[\varphi(x)-\varphi(x-\beta)<\frac{1}{3}\varepsilon,\]
which gives
\[f(x)-f(x-\beta)<\varepsilon.\]

Abel later recognized that his proof was inadequate, for he returned to it in one of his manuscript notebooks; see vol. II, \Go{en-f-II-201}{p. 201}. Mr. Paul du Bois-Reymond generalized the theorem and gave it a rigorous proof (Mathematische Annalen, vol. IV, p. 135).

\Go{en-f-I-225}{\emph{Page} 225}. Theorem VI is due to Cauchy, but the new form it was given on page 226 is Abel's.

\Go{en-f-I-231}{\emph{Page} 231}, lines 2 and 3: “\emph{For by Theorem V, \(p\) and \(q\) are obviously continuous functions}.” This conclusion remains valid despite the restriction that must be placed on theorem V. Indeed, if we are to prove that \(p\) and \(q\) are continuous functions of \(k\) and \(k'\) for given values of these variables and for a given value of \(\alpha\) less than unity, let us take three positive numbers \(\varrho,r,s\) such that, disregarding signs,
\[\alpha<\varrho<1,\quad r>k,\quad s>k',\]
and replace \(\alpha,k,k'\) by \(\varrho,-r,s\), respectively. Denoting by \(\delta_\mu',\lambda_\mu'\) the values of \(\delta_\mu,\lambda_\mu\) thus obtained, we have
\[\delta_\mu'>\delta_\mu,\quad\text{and hence}\quad\lambda_\mu'>\lambda_\mu.\]

Now, since the series
\[1+\varrho\lambda_1'+\varrho^2\lambda_2'+\varrho^3\lambda_3'+\cdots\]
\NFolio{II}{304}converges, we can choose a number \(M\) greater than any term of this series, so we have, a fortiori,
\[M>\lambda_\mu\varrho^\mu\cos\theta_\mu\]
for every value of \(\mu\) and all values of \(k\) and \(k'\) numerically less than \(r\) and \(s\); with this settled, the theorem applies. The use of theorem V on pp. 236, 237 can be justified in the same way.

\Go{en-f-I-233}{\emph{Page} 233}, line 13. We have kept the formula
\[\psi(k,k'+l')=2m\pi+\psi(k,k')+\psi(0,l')\]
inserted by Holmboe.

\Go{en-f-I-239}{\emph{Page} 239}, lines 6--8 from the bottom. The text in Crelle's Journal is as follows:

“\emph{Zu dem Ende wollen wir drei Fälle unterscheiden: wenn \(k=-1\) ist, oder zwischen \(-1\) und \(-\infty\) liegt; wenn \(k\) zwischen \(0\) und \(+\infty\) liegt, und wenn \(k\) zwischen \(0\) und \(-1\) eingeschlossen ist}.” \Ours{In English: “For this purpose we will distinguish three cases: when \(k=-1\) or lies between \(-1\) and \(-\infty\); when \(k\) lies between \(0\) and \(+\infty\); and when \(k\) is enclosed between \(0\) and \(-1\).”}

This wording, which leaves it unclear which case the value \(k=0\) belongs to, must be attributed to an oversight on Abel's part, or perhaps on his translator's. We thought we should correct the text, but through a misprint that unfortunately went unnoticed when the proofs were corrected, the inserted words “equals zero or” were put in the wrong place. Read:

“\emph{For this we must distinguish three cases: when \(k\) equals \(-1\) or lies between \(-1\) and \(-\infty\); when \(k\) lies between \(0\) and \(+\infty\); and when \(k\) equals zero or lies between \(0\) and \(-1\)}.”

\Go{en-f-I-240}{\emph{Page} 240}, first line. We inserted the words “\emph{equal to or}.”

\Go{en-f-I-242}{\emph{Page} 242}, line 6 from the bottom. We inserted the words “\emph{equal to zero or}.” We did the same on page 243, line 12, where we also changed \(\sin\frac{\varphi}{2}\) to \(\cos\frac{\varphi}{2}\).

\Go{en-f-I-245}{\emph{Page} 245}, line 9. We omitted the parenthetical expression \((a=\cos\varphi,b=\sin\varphi)\) that appears in Crelle's Journal after the equation \(\sqrt{a^2+b^2}=1\).

\Go{en-f-I-247}{\emph{Page} 247}, lines 10--13. It is through an oversight, no doubt, that Abel cites theorem II to prove the convergence of series (34). He probably used theorem III; indeed, since
\[\cos m\varphi-\cos(m+1)\varphi+\cdots\pm\cos(m+n)\varphi=\frac{\cos(m-\frac{1}{2})\varphi\pm\cos(m+n+\frac{1}{2})\varphi}{2\cos\frac{1}{2}\varphi},\]
an expression whose numerical value cannot exceed that of \(\frac{1}{\cos\frac{1}{2}\varphi}\), we conclude from theorem III that the numerical value of the \(n+1\) terms
\[\frac{1}{m}\cos m\varphi-\frac{1}{m+1}\cos(m+1)\varphi+\cdots\pm\frac{1}{m+n}\cos(m+n)\varphi\]
taken together is less than that of the expression \(\frac{1}{m\cos\frac{1}{2}\varphi}\). So the first series (34) is convergent unless \(\varphi=(2\mu+1)\pi\).

\NFolio{II}{305}\Go{en-f-I-250}{\emph{Page} 250}, lines 1, 2. Here is the text from \emph{Crelle's} Journal:

“\emph{Diese Ausdrücke gelten für jeden Werth von \(x\), wenn \(m\) positiv ist. Liegt \(m\) zwischen \(-1\) und \(0\), so muss man} 1) \emph{unter den Werthen von \(x\) in den Formeln} (1), (2), (5), (6), \emph{die Werthe \(x=2\varrho\pi-\frac{\pi}{2}\) und \(x=2\varrho\pi+\frac{\pi}{2}\),} 2) \emph{in den Formeln} (3), (4), (7), (8), \emph{die Werthe \(x=2\varrho\pi\) und \(x=(2\varrho+1)\pi\) ausnehmen.} \Ours{In English: “These expressions hold for every value of \(x\) when \(m\) is positive. If \(m\) lies between \(-1\) and \(0\), then the values just named must be excepted: 1) in formulas (1), (2), (5), (6), 2) in formulas (3), (4), (7), (8).”}

“\emph{In jedem anderen Falle sind die in Rede stehenden Reihen convergent}.” \Ours{In English: “In every other case the series in question are convergent.”}

\Right{Sylow.}
\emph{Memoir} XV was published on July 5, 1827. It was probably written before Abel returned to Norway, that is, before May of the same year. It was written in French and was translated into German by Crelle.

\emph{Memoir} XVI. The first part, containing the first seven sections, was published on September 20, 1827, in the second number of the second volume of Crelle's Journal. The second part, which Abel sent to Crelle under the date of February 12, 1828, was published on May 26, 1828.

As early as 1823, Abel had considered the inverse function of the elliptic transcendental functions (see vol. II, \Go{en-f-II-254}{p. 254}). In a letter dated Vienna, April 16, 1826, he says: “\emph{When I get to Paris, which will be in July or August or thereabouts, I'll start working furiously, reading and writing. Then I'll write up my Integrals, my Theory of elliptic functions, etc.}” From his letters (vol. II, \Go{en-f-II-261}{pp. 261}, 262, 268), as well as from the manuscripts he left (vol. II, \Go{en-f-II-285}{p. 285}), we can see that during his time in Paris and Berlin late in 1826 and early in 1827, he worked on the theory of elliptic functions. As can be seen, his manuscripts also deal with the theory of transformation. Since Abel speaks several times of the division of the lemniscate in his letters of this period to Holmboe and Crelle, we can take it as certain that he did not find it until he was in Paris. Abel himself told Holmboe “that already during his stay in Paris in 1826 he had completed the most important part of what he later set out on these functions, etc.” (Magasin des Sciences Naturelles, vol. IX, Christiania, 1828--1829). In the preface to his edition of the Oeuvres d'Abel, published in 1839, Holmboe quotes Abel's words a little differently: “Abel told me that during his stay in Paris in 1826 he had already completed the essential part of the principles he later put forward on these functions, etc.” The earlier version is probably the more faithful one.

\Go{en-f-I-265}{\emph{Page} 265}, line 3 from the bottom. Later (p. 314, lines 11, 12 from the bottom) Abel speaks less definitely on the same subject. See also p. 527, line 4.

\Go{en-f-I-294}{\emph{Page} 294}, line 9. Later (see formulas 234, 236, 247, 254), Abel proves that the function \(\varphi_1\beta\) is itself an elliptic function of \(\beta\) and the new moduli \(c_1,e_1\). It even seems to us that the symbol \(\varphi_1\) was chosen to indicate the analogy between the two functions \(\varphi\beta\) and \(\varphi_1\beta\). We therefore do not believe that Abel passed through “the medium of transformations” without suspecting it (see Annales de l'École \NFolio{II}{306}Normale, 1869, p. 154, or Journal für die reine und angewandte Mathematik, vol. 80, p. 247, Correspondance mathématique entre Legendre et Jacobi).

\Go{en-f-I-306}{\emph{Page} 306}. Between formulas (92) and (93), the letters \(m\) and \(\mu\) are confused several times in Crelle's Journal and also in Holmboe's edition.

\Go{en-f-I-314}{\emph{Page} 314}, line 11 from the bottom. As we can see, Abel already speaks of singular moduli in the first part of his memoir. In the second part (§ X, p. 377) he deals with a wide class of such moduli, which he finds by means of the theory of transformation.

\Go{en-f-I-323}{\emph{Page} 323} and following. The method Abel uses to derive the expressions for the functions \(\varphi\alpha\), \(f\alpha\), and \(F\alpha\) as series and infinite products does not seem to us satisfactory in every detail.

\Go{en-f-I-333}{\emph{Page} 333}, line 2. We have inserted the passage:

\emph{By equation} (131) \emph{the right-hand side takes the following form:}
\[\begin{aligned}&\frac{(-1)^n}{2n+1}f\beta+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega}{2n+1}\right)+f\left(\beta-\frac{m\omega}{2n+1}\right)\right]\\ &\quad+\frac{(-1)^n}{2n+1}\Sum{\mu}{1}{n}\left[f\left(\beta+\frac{\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{\mu\varpi i}{2n+1}\right)\right]\\ &\quad+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega+\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{m\omega+\mu\varpi i}{2n+1}\right)\right]\\ &\quad+\frac{(-1)^n}{2n+1}\Sum{m}{1}{n}\Sum{\mu}{1}{n}(-1)^m\left[f\left(\beta+\frac{m\omega-\mu\varpi i}{2n+1}\right)+f\left(\beta-\frac{m\omega-\mu\varpi i}{2n+1}\right)\right].\end{aligned}\]

\Go{en-f-I-352}{\emph{Page} 352}, line 13 from the bottom. Abel has in mind memoir XXV, in which, however, the application to elliptic functions was not made.

\Go{en-f-I-356}{\emph{Page} 356}, line 8 from the bottom. Between the passage ending with “\emph{So, etc.}” and the next passage beginning with “\emph{All the roots},” we have, like Holmboe, omitted the following passage, which appears in \emph{Crelle's} Journal:

“\emph{With this settled, let \(\varrho\) be greater than \(\frac{\alpha^2+\beta^2-1}{4}-1(=\nu-1)\) and put}
\[\varrho=\nu+\theta.\text{”}\]

\Go{en-f-I-366}{\emph{Page} 366}, line 8. We have inserted the words “\emph{in formula} (235).”

\Go{en-f-I-372}{\emph{Page} 372}, lines 5--7. These two sentences are incorrect, or at least incorrectly phrased. The degree of the equation in question can be deduced from the expression for the order of the linear group of substitutions with two indices (see the Traité des Substitutions by Mr. C. Jordan, p. 95).

\Go{en-f-I-373}{\emph{Page} 373}, line 1. Holmboe inserted the words “\emph{\(a_\mu\) an integer}.”

\Go{en-f-I-379}{\emph{Page} 379}, line 7 from the bottom. Holmboe inserted the equation \NFolio{II}{307}\[a=\frac{\varphi^2\left(\frac{\omega}{3}\right)}{\varphi^2\left(\frac{\omega}{6}\right)}\frac{1}{e},\]
which we have kept.

\Go{en-f-I-383}{\emph{Page} 383}, lines 10--13 from the bottom. See page 426, line 8, and page 526, lines 4--5 from the bottom.

\Right{Lie.}
\emph{Memoir} XVII, written in French, was published in German translation on January 12, 1828, in Crelle's Journal, vol. II, part 4.

\Go{en-f-I-396}{\emph{Page} 396}, line 11. To prove more satisfactorily that the function \(f\) determined by equation (14) satisfies the equation of condition, let us substitute in the identity \(f\eta=f\eta\) the value \(\eta=\frac{1}{\alpha'}f\eta.\log\frac{f\eta}{\alpha}\) taken from (14). This gives
\[f\eta=f\left(\frac{f\eta.\log\frac{f\eta}{\alpha}}{\alpha'}\right).\]
Now this equation must hold identically for every value of the quantity \(f\eta\), and so also when we put
\[f\eta=\frac{fx.fy}{\alpha},\]
which gives
\[\frac{fx.fy}{\alpha}=f\left(\frac{fx.fy.\log\frac{fx.fy}{\alpha^2}}{\alpha\alpha'},\right)\]
that is, the equation of condition sought.

\Right{Lie.}
\emph{Memoir} XVIII was published on March 25, 1828, in Crelle's Journal, vol. III, part 1.

\emph{Memoir} XIX was published in June 1828.

\Go{en-f-I-404}{\emph{Page} 404}, lines 2--5. For the reduction of algebraic transformations to rational transformations, see Précis d'une théorie des fonctions elliptiques, chapter II (vol. I, pages 545--557).

\Go{en-f-I-417}{\emph{Page} 417}. We have added the factor \((-1)^n\) to the right-hand sides of formulas (47), because \(\frac{1}{c_1}\) and \(\frac{1}{e_1}\) are defined as the values of \(y\) for \(\theta=\frac{\omega}{2}\) and \(\frac{\omega'}{2}\).

\Go{en-f-I-420}{\emph{Pages} 420}, 421. In formula (56) we have restored the factor \(-\frac{1}{\varphi\delta}\), omitted by Abel; consequently the value of \(1-c_1^2y^2\) and the right-hand sides of equations (59), (60), (61) differ from the corresponding expressions in the Astr. Nachr. by constant factors.

\Go{en-f-I-421}{\emph{Page} 421}. We can suppose that \(1-e_1^2y^2\) vanishes for \(x=\lambda\frac{\omega-\beta}{2}\) only when the degree of the transformation is an oddly even number. If, for example, \(\lambda\left(\theta+\frac{\beta}{2}\right)\) or \(\lambda\left(\theta+\omega+\frac{\beta}{2}\right)\) is one of the roots, we will have \(\varphi\frac{\omega-\beta}{2}=\pm\varphi\frac{\omega}{2}\), \NFolio{II}{308}so that \(1-c_1^2y^2=0\) for \(x=\lambda\frac{\omega-\beta}{2}\). To get general formulas, we shall suppose that \(\lambda(\theta+\beta)\) belongs to a cycle of roots of order \(2^\nu\), but is not contained in any cycle of order \(2^{\nu+1}\). The roots will be represented by the expressions
\[\lambda(\theta+p\varepsilon),\quad\lambda(\theta+p\varepsilon+\alpha_q),\quad\lambda(\theta+p\varepsilon-\alpha_q),\]
where
\[\left.\begin{aligned}&p=0,1,2,\ldots2^\nu-1\\ &q=\quad1,2,\ldots m\end{aligned}\right\},\quad\lambda(\theta+2^\nu\varepsilon)=\lambda\theta.\]
The degree of the equation \(p-qy=0\) will consequently be \(2^\nu(2m+1)\). With this settled, \(1-\frac{\varphi^2\theta}{\varphi^2\left(\frac{\omega-\varepsilon}{2}\right)}\) will be a perfect square, so we can suppose that \(1-e_1^2y^2\) vanishes for \(\theta=\frac{\omega-\varepsilon}{2}\). Equations (62) will still hold, with the sole change that we will have
\[e_1=k.\varphi\frac{\omega-\varepsilon}{2}.\]
We will also have \(\varphi\left(\frac{\varepsilon}{2}\right)=0\), so that we can factor the numerator of the function \(\varphi\theta\) into linear factors using formula (56).

\Go{en-f-I-422}{\emph{Page} 422}, lines 3--6. Here is the text from the Astr. Nachr.:
\[\varphi\theta=\lambda\theta+\lambda(\theta+\omega)+\lambda(\theta+\alpha_1)+\lambda(\theta-\alpha_1)+\cdots+\lambda(\theta+\alpha_n)+\lambda(\theta-\alpha_n)\]
“\emph{where this quantity reduces to zero for any value of \(\theta\), from which one can easily see that \(\varphi\theta\) must stay the same when \(\theta+\omega\) is changed to \(\theta\), that is, when \(+\theta\) is changed to \(-\theta\)}.”

Abel later proved formula (65) by expanding the function \(\lambda\) as a product (vol. I, \Go{en-f-I-434}{pp. 434}--436).

\Go{en-f-I-423}{\emph{Page} 423}. In manuscript notebook C Abel proves formula (67) by decomposing the right-hand side of the equation
\[\frac{d\psi}{d\varphi}=a\frac{\sqrt{1-e_1^2\sin^2\psi}}{\sqrt{1-e^2\sin^2\varphi}},\]
which is a rational function of \(\sin^2\varphi\), into partial fractions and integrating with respect to \(\varphi\).

\Go{en-f-I-425}{\emph{Page} 425}. a) For the decomposition of transformations, one may consult Précis d'une théorie des fonctions elliptiques, chapter IV, § 7 (vol. I, \Go{en-f-I-589}{pp. 589}--593).

b) The solvability of the equation \(p-qy=0\) is proved in Précis d'une théorie des fonctions elliptiques, chapter IV, § 12 (vol. I, \Go{en-f-I-604}{pp. 604}--606).

To prove the proposition indicated by formulas (70), (71), we can establish the following two lemmas: 1) Whatever the transformation in question, it is always possible to choose the quantities \(\alpha_1,\alpha_2,\ldots\alpha_\nu\) so that in formulas (68) the numbers \(m_1,m_2,\ldots m_{\nu-1}\) are all zero. 2) Every rational function of the quantities \(\lambda(\theta+k_1\alpha_1+k_2\alpha_2+\cdots+k_\nu\alpha_\nu)\) that does not change when we \NFolio{II}{309}replace \(\theta\) by \(\theta+\alpha_1\), by \(\theta+\alpha_2\), \(\ldots\), and by \(\theta+\alpha_\nu\) can be expressed in the form \(p+q\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}\), where \(p\) and \(q\) are two rational functions of \(y\) (see vol. I, \Go{en-f-I-508}{p. 508}, vol. II, \Go{en-f-II-244}{p. 244}). With this settled, we can complete the proof by a procedure like the one set out in vol. I, \Go{en-f-I-496}{pp. 496}, 497. It is obviously an oversight when Abel says that the exponents \(n_1,n_2,\ldots n_\nu\) are relatively prime; the division equation of the elliptic integral gives an example to the contrary.

\Go{en-f-I-425}{\emph{Pages} 425}, 426. The theorem in article c) can be proved from equations (13), vol. I, \Go{en-f-I-432}{p. 432}, by supposing that \(c_1=c\).

Abel later spoke less definitely about the possibility of expressing the moduli in question by radicals. See vol. I, \Go{en-f-I-526}{p. 526}.

\Right{Sylow.}
\emph{Memoir} XX was published in the Astronomische Nachrichten in November 1828 under the title “\emph{Addition au mémoire sur les fonctions elliptiques, inséré dans le Nr.} 138 \emph{de ce journal}.”

\emph{Memoir} XXI was published on December 3, 1828, in Crelle's Journal, vol. III, part 4.

\Go{en-f-I-451}{\emph{Page} 451}, line 6 from the bottom. We have inserted the words “\emph{minus two}.”

\Right{Lie.}
\emph{Memoir} XXII was published in Crelle's Journal on December 3, 1828. Its title there seems to have been altered by a correction of Crelle's; here it is:

“\emph{Sur le nombre des transformations différentes qu'on peut faire subir à une fonction elliptique par la substitution d'une fonction donnée du premier degré}.”

We have kept the title from Holmboe's edition.

\Go{en-f-I-461}{\emph{Page} 461}. Equations (11) follow from formula (28) of memoir XIX (vol. I, \Go{en-f-I-413}{p. 413}) if we note that
\[\begin{aligned}&\frac{p}{v}=\frac{(-1)^n}{\delta},\quad\text{for}\quad x=\lambda\theta=\frac{1}{\sqrt{c}};\\ &\frac{p}{v}=\frac{1}{\delta\sqrt{-1}},\quad\text{for}\quad x=\lambda\theta=\frac{1}{\sqrt{c}\sqrt{-1}};\end{aligned}\]
the only difference is that on the left-hand side of the first of equations (11) we will have \(v-(-1)^n\delta p\) in place of \(v-\delta p\).

\Go{en-f-I-465}{\emph{Page} 465}. Equation (19) fails for the first value of \(\delta\), as Holmboe pointed out. Indeed, we find, for \(\alpha=\frac{\omega}{2n+1}\),
\[\delta=(2n+1)\frac{\pi}{\omega}.2\sqrt[4]{q^{2n+1}}\Prod{m}{1}{\infty}\left(\frac{1-q^{2m(2n+1)}}{1-q^{(2m-1)(2n+1)}}\right)^2,\]
and for \(\alpha=\frac{\varpi i+2\mu\omega}{2n+1}\), \NFolio{II}{310}\[\delta=(-1)^n\frac{\pi}{\omega}2\sqrt[4]{q^{\frac{1}{2n+1}}.\delta_1^\mu}\Prod{m}{1}{\infty}\left\{\frac{1-\left(q^{\frac{1}{2n+1}}.\delta_1^\mu\right)^{2m}}{1-\left(q^{\frac{1}{2n+1}}.\delta_1^\mu\right)^{2m-1}}\right\}^2.\]

\Right{Sylow.}
\emph{Memoir} XXIII was published on December 3, 1828, in Crelle's Journal, vol. III, part 4.

\emph{Memoir} XXIV was published on January 25, 1829. In several places we have restored the original text from Crelle's copy.

\emph{Memoir} XXV, dated March 29, 1828, did not appear until March 28, 1829. As far as we know, Abel first worked on this theory in Paris in the last months of 1826. In notebook A, which dates from that year, there are a few pages of notes containing everything set out in the first part of the memoir up to equation (35).

In 1827 (notebook B) he meant to write up what he had found, but he did not yet have the whole theory. In fact, in a draft of the introduction to the memoir we read the following erroneous proposition:

“\emph{If all the roots of an equation of any degree are related in such a way that all the roots can be expressed rationally in terms of one of them, then the equation is necessarily algebraically solvable}.”

But he was not long in discovering his error, for immediately after this he starts again, and this time gives a complete account of his theory that differs little from the final version up to theorem IV, except for the introduction alone. The rest is less finished, though the results are the same.

In notebook C there is a draft of the introduction to the memoir, and immediately after it a sort of table of contents. There is no doubt that the latter was written after the final version of the memoir, since it contains the theorems and even formulas with their final numbers. Besides what was printed in Crelle's Journal, it covers a sixth section and at least part of a seventh, which are mentioned there in the following terms:

“§ 6. \emph{Elliptic functions:} \(\omega=\varpi\sqrt{2n+1}=a\varpi\)\Fn{The original reads \(a\sqrt{2n+1}\); this is obviously a slip of the pen.}. (107) \emph{If \(\frac{m^2+2n+1}{2\mu+1}\) is an integer, we find \(\varphi^2(m-ai)\frac{\omega}{2\mu+1}\), etc., by means of an equation of degree \(\mu\),} \((v=0)\) (116).”

“§ 7. \emph{Formulas for the transformation of ellipt. functions:}

\Center{(134 \emph{general})}
\noindent \[F(\psi,e_1)=aF(\theta,e)\tag{142}\] \NFolio{II}{311}\[\left\{\begin{aligned}\text{\emph{où}}\quad e_1&=e^m.(\sin\theta_1.\sin\theta_3\ldots\sin\theta_{2m-1})^2\\ a&=\frac{\sin\theta_2\ldots\sin\theta_{2m-2}}{\sin\theta_1\ldots\sin\theta_{2m-1}}\end{aligned}\right.\tag{144}\]
\[\psi=\theta+\operatorname{arc\,tang}(\operatorname{tang}\theta.A_1)+\cdots+\operatorname{arc\,tang}(\operatorname{tang}\theta.A_{m-1})\tag{145}\]
\[A_\mu=\sqrt{1-e^2\sin^2\theta_{2\mu}}.\quad F(\theta_\mu,e)=\frac{\mu}{m}F\left(\frac{\pi}{2},e\right)\tag{146}\]
\[F(\psi',c_1')=aF(\theta',c);\quad c_1=\sqrt{1-e_1^2};\quad c=\sqrt{1-e^2}\tag{151}\]
\[\operatorname{tang}(45^0-\frac{1}{2}\psi')=\operatorname{tang}(45^0-\frac{1}{2}\theta')\frac{1-A_1\sin\theta'}{1+A_1\sin\theta'}\cdots\frac{1-A_{m-1}\sin\theta'}{1+A_{m-1}\sin\theta'}.\]

In the sixth section Abel thus meant to treat the problem of dividing the periods of elliptic functions in the case where \(\omega=\varpi\sqrt{2n+1}\). The formulas in section ten of the Recherches sur les fonctions elliptiques gave him the means to do so. In particular, the existence and solvability of the equation \(v=0\) follow readily from them. Indeed, supposing the number \(m\) to be even, as we may, we find for \(\varphi(m+ai)\theta\) an expression of the form \(\varphi\theta.\frac{P}{Q}\), where \(P\) and \(Q\) are two integral functions of \(\varphi^2\theta\) whose coefficients are rational in \(e\), and which we may suppose to have no common factors. For \(\varphi(2\mu+1)\theta\) we have a similar expression: \(\varphi(2\mu+1)\theta=\varphi\theta.\frac{P'}{Q'}\). Now if we put \(\varphi^2\theta=x\) and denote by \(v\) the greatest common factor of the polynomials \(P\) and \(P'\), it is easy to see that the roots of the equation \(v=0\) are the \(\mu\) quantities \(\varphi^2\frac{r(m-ai)\varpi i}{2\mu+1}\), or alternatively \(\varphi^2\frac{s(m-ai)\omega}{2\mu+1}\), where \(r\) and \(s\) take the values \(1,2,3,\ldots\mu\).

Formulas (142), (144), (145), (146) were carried over into the memoir “Solution d'un problème général etc.,” which was written after the one we are discussing, although it was printed first (see vol. I, \Go{en-f-I-422}{pp. 422}, 423). No doubt Abel intended to make other applications to elliptic functions for which the transformation formulas of the “Recherches” would not have sufficed. We can only conjecture what these later applications were to concern.

In the passages where Abel cites Gauss's Disquisitiones Arithmeticæ, we have replaced the page numbers with the article numbers to make it easier to use Gauss's collected works.

\Go{en-f-I-491}{\emph{Page} 491}. Equation (42) breaks down if \(v_1\) is zero. But since in the preceding calculation \(v_1\) can be replaced by \(v_i\) provided that \(i\) is relatively prime to \(\mu\), it is obvious that if \(\mu\) is a prime number, the procedure indicated always leads to an expression for \(x\) with only \(\mu\) different values. If, on the other hand, \(\mu\) is a composite number, the quantity \(v_i\) might be zero for all values of \(i\) relatively prime to \(\mu\). To get an expression with the desired property in this case, let
\[\begin{gathered}x=\frac{1}{\mu}\left(-A+v_a^{\frac{1}{\mu}}+v_b^{\frac{1}{\mu}}+\cdots+v_k^{\frac{1}{\mu}}\right),\\ v_a^{\frac{1}{\mu}}=x+\alpha^a\theta x+\alpha^{2a}\theta^2x+\cdots+\alpha^{(\mu-1)a}\theta^{\mu-1}x,\end{gathered}\]
\NFolio{II}{312}\[\begin{gathered} v_b^{\frac{1}{\mu}}=x+\alpha^b\theta x+\alpha^{2b}\theta^2x+\cdots+\alpha^{(\mu-1)b}\theta^{\mu-1}x, \\ \Dots \\ \alpha=\cos\frac{2\pi}{\mu}+\sqrt{-1}\sin\frac{2\pi}{\mu}. \end{gathered}\]
If we also put
\[V^{\frac{1}{\mu}}=v_a^{\frac{m}{\mu}}v_b^{\frac{n}{\mu}}\ldots v_k^{\frac{p}{\mu}},\]
it is easy to see that the numbers \(m\), \(n\), \(\ldots p\) can be chosen so that the radicals \(v_a^{\frac{1}{\mu}}\), \(v_b^{\frac{1}{\mu}}\), \(\ldots v_k^{\frac{1}{\mu}}\) can be expressed as follows:
\[v_a^{\frac{1}{\mu}}=\frac{A}{V}V^{\frac{a_1}{\mu}}, \quad v_b^{\frac{1}{\mu}}=\frac{B}{V}V^{\frac{b_1}{\mu}}, \quad \ldots v_k^{\frac{1}{\mu}}=\frac{K}{V}V^{\frac{k_1}{\mu}}.\]

\Go{en-f-I-493}{\emph{Page} 493}. \emph{Theorem} V. In the manuscript mentioned above (notebook B), Abel makes the following observation:

“\emph{When \(\mu\) is an odd number, we can even dispense with extracting the square root}.”

Indeed, we have
\[\begin{gathered} \varrho=a, \\ v_1=c+d\sqrt{-1}=(\sqrt{a})^{\mu}(\cos\delta+\sqrt{-1}\sin\delta), \end{gathered}\]
so
\[\sqrt{\varrho}=\frac{a^{\frac{\mu+1}{2}}\cos\delta}{c}=\frac{a^{\frac{\mu+1}{2}}\sin\delta}{d}.\]
In Crelle's copy this remark is made only for the equation that determines the quantity \(\cos\frac{2\pi}{2n+1}\).

At the top of \emph{page} 506, Abel seems to repeat Gauss's statement without remembering that he is dealing with a slightly different problem. He has just proved, in fact, that to determine the quantities \(\cos\frac{2k\pi}{2n+1}\) it is enough

1) to divide the whole circumference of the circle into \(n\) equal parts,

2) to divide the arc \(\delta\) into \(n\) equal parts,

3) to extract the square root of the quantity \(\varrho\).

In the Disquisitiones Arithmeticæ, art. 360, the expression “sectio circuli” means finding the quantities \(\cos\frac{2k\pi}{2n+1}\) and \(\sin\frac{2k\pi}{2n+1}\). If, however, \(n\) is an odd number, the operations indicated above suffice to determine the sines as well, and the radical \(\sqrt{\varrho}\) can also be eliminated.

\Go{en-f-I-507}{\emph{Page} 507}. Crelle's copy also contains a few lines from the beginning of the sixth section:

\NFolio{II}{313}\Head{\SecMark{II-notes1-s173}{§ 6. Application to elliptic functions.}§ 6.}
\Head{\emph{Application to elliptic functions.}}
“\emph{In the Recherches sur les fonctions elliptiques published in part II, vol. II of this Journal, I proved that the two quantities}
\[\varphi\left(\frac{\omega}{2n+1}\right), \quad \varphi\left(\frac{\varpi i}{2n+1}\right)\]
\emph{are roots of one and the same equation}
\[R=0\tag{77}\]
\emph{of degree \((2n+1)^2-1\)}.”

“\emph{The function \(\varphi\alpha=x\) is determined by the formula}
\[\int\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}=\alpha.\text{”}\tag{78}\]

This is crossed out with a pencil stroke that at the same time strikes out the note at the foot of page 507, which was not printed in the Journal. The date “\emph{Christiania, March 29, 1828}” appears to be in Crelle's hand.

At the end of the memoir we find the following note in the Journal:

“The author of this memoir will give applications to elliptic functions on another occasion. (Editor's note)”

\Right{Sylow.}
\emph{Memoir} XXVI was published on March 28, 1829, in Crelle's Journal, vol. IV, part 2. In several places the copy helped us restore the original text, corrupted by Crelle's corrections. See vol. II, \Go{en-f-II-251}{pp. 251}--253.

\emph{Memoir} XXVII was published on March 28, 1829, in Crelle's Journal, vol. IV, part 2. In the copy, the date appears to have been added by Crelle. On January 6 Abel was at Froland and was probably already ill.

\Right{Lie.}
\emph{Memoir} XXVIII. At Abel's death the “Précis d'une théorie des fonctions elliptiques” was still unfinished. The first three chapters were published on June 10, 1829, the fourth and the beginning of the fifth on July 31, 1829. We were able to add a few pages from a fragment of Abel's manuscript found in 1874. With this addition, we may suppose that we have almost the whole first part of the memoir. We found nothing in Abel's papers that seems to us to belong to the second part.

In several places we have restored the original text from Crelle's copy.

\Go{en-f-I-522}{\emph{Page} 522}, line 3 from the bottom. It is through an oversight, no doubt, that Abel says \(\lambda(\theta_1+\theta_2+\cdots+\theta_\mu)\) can be equal to infinity. Indeed, we have (see vol. II, \Go{en-f-II-194}{p. 194})
\[d\theta_1+d\theta_2+\cdots+d\theta_\mu=0.\]
Now, if we put \NFolio{II}{314}\[\begin{gathered} p=(1+c^2)x^{\frac{\mu}{2}}-2x^{\frac{\mu}{2}-2}, \\ q=2x^{\frac{\mu}{2}-2}, \end{gathered}\]
the quantities \(\lambda\theta_1\), \(\lambda\theta_2\), \(\ldots\lambda\theta_\mu\) all vanish, from which we conclude
\[\begin{gathered} \theta_1+\theta_2+\cdots+\theta_\mu=0, \\ \lambda(\theta_1+\theta_2+\cdots+\theta_\mu)=0. \end{gathered}\]
This is in no way at odds with what is said on p. 535, article B.

\Go{en-f-I-523}{\emph{Page} 523}. In the formulas in no. 6 we have corrected a few slips of the pen. These formulas follow as a corollary when we deal with the solution of the transformation equation of degree \(2\mu+1\). If we put
\[\alpha=\frac{2m\varpi+m'\omega i}{2\mu+1},\]
\[y=a\frac{x\left(1-\frac{x^2}{\lambda^2\alpha}\right)\left(1-\frac{x^2}{\lambda^22\alpha}\right)\ldots\left(1-\frac{x^2}{\lambda^2\mu\alpha}\right)}{(1-c^2x^2\lambda^2\alpha)(1-c^2x^2\lambda^22\alpha)\ldots(1-c^2x^2\lambda^2\mu\alpha)}, \tag{\(a\)}\]
we have
\[\frac{dy}{\sqrt{(1-y^2)(1-c_1^2y^2)}}=a\frac{dx}{\sqrt{(1-x^2)(1-c^2x^2)}}=ad\theta.\]

To solve equation (\(a\)), one is led to consider the function
\[\psi_r\theta=\sum\delta^{rp}\lambda(\theta+p\alpha), \quad (p=0, 1, 2, \ldots 2\mu).\]
Now, since \(\psi_r(\theta+\alpha)=\delta^{-r}\psi_r\theta\), the functions \((\psi_r\theta)^{2\mu+1}\), \((\psi_{-r}\theta)^{2\mu+1}\), and \(\psi_r\theta.\psi_{-r}\theta\) can be expressed as integral functions of \(y\) and the radical \(\sqrt{(1-y^2)(1-c_1^2y^2)}\) (see vol. II, \Go{en-f-II-244}{pp. 244}--250), and it is easy to see that we can put
\[\begin{gathered} (\psi_r\theta)^{2\mu+1}=\left(\frac{ac_1}{c}\right)^{2\mu+1}[p_r+q_r\Delta(y,c_1)], \\ (\psi_{-r}\theta)^{2\mu+1}=\left(\frac{ac_1}{c}\right)^{2\mu+1}[p_r-q_r\Delta(y,c_1)], \end{gathered}\]
\[\psi_r\theta.\psi_{-r}\theta=\left(\frac{ac_1}{c}\right)^2(y^2-f_r^2), \tag{\(b\)}\]
from which we get
\[p_r^2-q_r^2[\Delta(y,c_1)]^2=(y^2-f_r^2)^{2\mu+1}.\]

It is easy to see that \(p_r\) is odd and \(q_r\) even as functions of \(y\). We can therefore conclude that the value of the constant \(f_r\) is one of the values given by the expression
\[\lambda_1\frac{m_1\varpi_1+m_1'\omega_1i}{2\mu+1},\]
where \(\lambda_1\) denotes the elliptic function and \(2\varpi_1\), \(\omega_1i\) its periods for the modulus \(c_1\). Setting \(\theta=0\) in equation (\(b\)), we find this other expression for \(f_r\): \NFolio{II}{315}\[f_r=\pm\frac{c}{ac_1}\psi_r(0)=\pm\frac{2ic}{ac_1}\left\{\lambda\alpha.\sin\frac{2r\pi}{2\mu+1}+\lambda2\alpha.\sin\frac{4r\pi}{2\mu+1}+\cdots+\lambda\mu\alpha.\sin\frac{2\mu r\pi}{2\mu+1}\right\}. \tag{\(c\)}\]

If we put \(\alpha=\frac{\omega i}{2\mu+1}\), the constant \(f_r\) becomes real; we thus have \(f_r=\lambda_1\frac{m_1\varpi_1}{2\mu+1}\) in this case. Now equation (\(b\)) shows that one of the functions \(\psi_r\theta\), \(\psi_{-r}\theta\) vanishes for \(y=\lambda_1\frac{m_1\varpi_1}{2\mu+1}\), that is, for \(\theta=\frac{m_1\varpi}{2\mu+1}\). Further, different values of \(r\) obviously correspond to different values of \(m_1\); so for any value of \(m_1\) and a suitably chosen value of \(r\), we have
\[\lambda\frac{m_1\varpi}{2\mu+1}+\delta^r\lambda\frac{m_1\varpi+\omega i}{2\mu+1}+\delta^{2r}\lambda\frac{m_1\varpi+2\omega i}{2\mu+1}+\cdots+\delta^{2\mu r}\lambda\frac{m_1\varpi+2\mu\omega i}{2\mu+1}=0.\]
Setting \(\alpha=\frac{2\varpi}{2\mu+1}\) gives the second formula. We have generalized these results in a memoir published in the Comptes rendus de la Société des Sciences de Christiania, 1864, p. 68, whose conclusion is as follows:

If we put
\[\begin{aligned} \varpi'&=m\varpi+n\omega i, \\ \omega'&=m'\varpi+n'\omega i, \end{aligned}\]
where \(m\), \(n\), and \(2\mu+1\) have no common factor, then for any modulus we have
\[\begin{gathered} \sum\delta^{4pq(mn'-m'n)}\lambda\frac{2p\varpi'+2q\omega'}{2\mu+1}=0. \\ (p=0, 1, \ldots 2\mu). \end{gathered}\]
There is no doubt that Abel found these remarkable relations in the way indicated above; the fragments printed in vol. II, \Go{en-f-II-250}{pp. 250}, 251 show this plainly enough. The quickest way to verify them, however, is by expanding in series. Here is a verification that Mr. Kronecker was kind enough to send us in a letter dated May 25, 1876:

“By Jacobi’s Fundamenta, p. 101, formula 19, we have
\[\begin{gathered} \frac{ikK}{\pi}\sin\operatorname{am}\frac{2Kx}{\pi}=\sum\limits_{\mu}\sum\limits_{\nu}q^{\frac{1}{2}\mu\nu}(e^{\nu xi}-e^{-\nu xi}) \\ (\mu, \nu=1, 3, 5, 7\ldots),\end{gathered}\]
so
\[\begin{gathered} \frac{ikK}{\pi}\sum e^{\frac{4rs\pi i}{n}}\sin\operatorname{am}\left(\frac{4rK+2sK'i}{n}\right)=\sum\limits_{r,\mu,\nu}q^{(\mu n+2s)\frac{\nu}{2n}}e^{\frac{2r\pi i}{n}(2s+\nu)}-\sum\limits_{r,\mu,\nu}q^{(\mu n-2s)\frac{\nu}{2n}}e^{\frac{2r\pi i}{n}(2s-\nu)}. \\ (r=0, 1, \ldots n-1).\end{gathered}\]
To keep the series convergent, we must suppose here that \(s<\frac{n}{2}\) when \(s\) is positive, or that \(-s<\frac{n}{2}\) when \(s\) is negative. In the summation over \(r=0, 1, \ldots n-1\) only \NFolio{II}{316}those terms remain in which \(2s+\nu\) and \(2s-\nu\) respectively are divisible by \(n\), that is, those for which
\[2s+\nu=\lambda n \quad \text{and respectively} \quad \nu-2s=\lambda'n.\]
Here \(\lambda\) and \(\lambda'\) are \emph{positive} \(\left(\text{since } s^2<\frac{n^2}{4}\right)\), and the sum becomes
\[n\sum\limits_{\mu,\lambda}q^{(\mu n+2s)(\lambda n-2s)\frac{1}{2n}}-n\sum\limits_{\mu',\lambda'}q^{(\mu'n-2s)(\lambda'n+2s)\frac{1}{2n}}.\]
This difference is obviously zero, since we can put \(\mu'=\lambda\) and \(\lambda'=\mu\), because \(\lambda\), \(\lambda'\) likewise denote all positive odd numbers. So
\[\begin{gathered} \sum e^{\frac{4rs\pi i}{n}}\sin\operatorname{am}\left(\frac{4rK+2sK'i}{n}\right)=0 \\ (r=0, 1, \ldots n-1),\end{gathered}\]
for the values \(s=-\frac{n-1}{2}\cdots+\frac{n-1}{2}\). The other formulas follow by exchanging \(K\) and \(K'\) etc. But these too could be derived directly.” \Ours{Kronecker wrote in German.}

The formulas in no. 6, as well as formula (\(c\)), can also be deduced from a formula of Jacobi's in the Journal für die reine und angewandte Mathematik, vol. 4, p. 190, or from the formula given by Mr. Hermite in the same journal, vol. 32, p. 287.

\Go{en-f-I-526}{\emph{Pages} 526}, 527 (no. 9). Here, in the last place where he speaks of singular moduli that admit complex multiplication, Abel maintains only with some reserve the proposition he had already put forward (vol. I, \Go{en-f-I-426}{p. 426}) about the possibility of expressing them by radicals. He asserts it with certainty only when the ratio of the periods is a rational number. But in this case the elliptic integral can be transformed into another whose modulus is \(\sqrt{\frac{1}{2}}\), or, if preferred, \(\sqrt{-1}\). This is therefore only an almost immediate consequence of the theory of the division of the lemniscate. Mr. Kronecker's work, however, has fully confirmed what Abel foresaw (Monatsberichte der Königl. Preuss. Akad. der Wissenschaften, 1857, p. 455, and 1862, p. 363).

The solvability of the modular equation is an immediate consequence of the solvability of the equation for the division of the periods. Solving this latter equation for singular moduli was to be taken up in the continuation of this memoir (see vol. II, \Go{en-f-II-310}{p. 310} at the bottom and p. 313 at the top). Without going into detail on this subject, we shall explain as briefly as possible how the solution can be reduced to principles laid down by Abel. First, since every modulus can be transformed into its complement, we can define the moduli in question as those that transform into themselves \(\left(\text{by a transformation other than } y=\frac{1}{cx}\right)\). Then by the first two formulas on page 525 (we change only the signs of the letters \(n\) and \(n'\)) we have \NFolio{II}{317}\[\begin{gathered} \varepsilon.2\varpi=m.2\varpi-n\omega i, \\ \varepsilon.\omega i=m'.2\varpi-n'\omega i, \end{gathered}\]
which gives the following equations for the ratio of the periods and for the quantity \(\varepsilon\):
\[\begin{gathered} \varepsilon^2+(n'-m)\varepsilon+nm'-mn'=0, \\ n(\omega i)^2-(n'+m)(\omega i)(2\varpi)+m'.(2\varpi)^2=0. \end{gathered}\]
We see that we can confine ourselves to the following two cases:
\[\begin{gathered} m=n', \quad \varepsilon=\sqrt{-(m'n-m^2)}=\sqrt{-\alpha}, \\ m=n'+1, \quad \varepsilon=\frac{1+\sqrt{-[4m'n-4m(m-1)-1]}}{2}=\frac{1+\sqrt{-\alpha}}{2}. \end{gathered}\]
With this settled, we get the transformation by the rules of the memoir “Solution d'un problème général etc.,” by putting in formulas (68) (vol. I, \Go{en-f-I-423}{p. 423})
\[\nu=2, \quad \alpha_1=\frac{-n'2\varpi+n\omega i}{\delta}, \quad \alpha_2=\frac{-m'2\varpi+m\omega i}{\delta},\]
where \(\delta\) denotes the necessarily positive number \(m'n-mn'\). We then get a result of the form
\[\lambda(\varepsilon\theta+a)=f(\lambda\theta), \tag{\(d\)}\]
with \(f\) denoting a rational function.

Replacing \(\theta\) by \(\varpi-\theta\) in equation (\(d\)), we see that the quantity \(a\) will be of the form
\[(2r+1)\frac{\varpi}{2}-s\frac{\omega i}{2}-\varepsilon\frac{\varpi}{2}.\]
With this settled, equation (\(d\)) gives the value of \(\lambda^2(\varepsilon\theta)\) as a rational function of \(\lambda^2\theta\) and the radical \(\Delta\theta\).

Let \(\mu\) now be an odd prime number, and put
\[\theta=\frac{2p\varpi+q\omega i}{\mu}=\frac{\Pi}{\mu}.\]
The radical \(\Delta\frac{\Pi}{\mu}\) can be expressed as a rational function of \(\lambda^2\frac{\Pi}{\mu}\), so that we have \(\lambda^2\frac{\varepsilon\Pi}{\mu}\) as a rational function of \(\lambda^2\frac{\Pi}{\mu}\):
\[\lambda^2\frac{\varepsilon\Pi}{\mu}=\varphi\left(\lambda^2\frac{\Pi}{\mu}\right), \quad \text{or} \quad \lambda^2\frac{(pm+qm')2\varpi-(pn+qn')\omega i}{\mu}=\varphi\left(\lambda^2\frac{2p\varpi+q\omega i}{\mu}\right).\]
Now we can suppose that the numbers \(p\) and \(q\) are chosen so that the left-hand side of this equation differs from the \(\frac{\mu-1}{2}\) quantities \(\lambda^2\frac{\nu\Pi}{\mu}\), where \(\nu\) is an integer (the sole exception, when \(\mu\) divides all three numbers \(n\), \(n'+m\), \(m'\), is of no concern to us, since the modulus then admits a simpler transformation). With this settled, all the roots of the given equation are contained in the expression \(\lambda^2\frac{(r+s\varepsilon)\Pi}{\mu}\).

\NFolio{II}{318}Denoting rational functions by \(F\) and \(\psi\), we have
\[\lambda^2\frac{(r+s\varepsilon)\Pi}{\mu}=F\left(\lambda^2\frac{\Pi}{\mu}, \lambda^2\frac{\varepsilon\Pi}{\mu}\right)=F\left[\lambda^2\frac{\Pi}{\mu}, \varphi\left(\lambda^2\frac{\Pi}{\mu}\right)\right]=\psi\left(\lambda^2\frac{\Pi}{\mu}\right).\]
Now if we put, in the same way,
\[\lambda^2\frac{(r_1+s_1\varepsilon)\Pi}{\mu}=\psi_1\left(\lambda^2\frac{\Pi}{\mu}\right),\]
it is easy to see that
\[\psi\psi_1\left(\lambda^2\frac{\Pi}{\mu}\right)=\psi_1\psi\left(\lambda^2\frac{\Pi}{\mu}\right)=\lambda^2\frac{(r+s\varepsilon)(r_1+s_1\varepsilon)\Pi}{\mu},\]
an equality that entails the solvability of the given equation by the rules of the “Mémoire sur une classe particulière d'équations etc.,” § 4 (vol. I, \Go{en-f-I-499}{p. 499}).

When \(\mu\) is of the form \(\frac{\varrho^2+\alpha}{t}\), with \(\varrho\) and \(t\) integers, the equation for the division of the periods is reducible. Abel carried out this reduction for the modulus \(\sqrt{-1}\) in the Recherches sur les fonctions elliptiques (vol. I, \Go{en-f-I-353}{pp. 353}--355); see also vol. II, \Go{en-f-II-310}{pp. 310}, 311.

If, on the other hand, \(\mu\) is not of the form \(\frac{\varrho^2+\alpha}{t}\), all the roots can be represented by the expression \(\psi^k\left(\lambda^2\frac{\Pi}{\mu}\right)\) by taking \(r+s\varepsilon\) to be a primitive root modulo \(\mu\). Although we cannot be sure that Abel knew in general of the existence of primitive roots among the numbers of the form \(r+s\varepsilon\), at least manuscript notebook A shows him looking, as early as 1826, for the primitive root \(2+i\) in connection with dividing the lemniscate into 7 equal parts.

The last paragraph of no. 9 is rather strange. On this reading, Abel would have believed that all the roots of the modular equation were rational functions of two of them, and would have concluded from this erroneous proposition that all the transformed moduli can be expressed in terms of one of them by means of radicals. But we are more inclined to think that in writing the first of the two sentences, he momentarily confused the modular equation with the equation for the division of the periods, which has precisely the property in question; see vol. I, \Go{en-f-I-599}{pp. 599} and 600. The second proposition was confirmed by Galois's researches (Journal de Mathématiques pures et appliquées, 1846, pp. 410--412), whose results were rediscovered and proved by Messrs. Betti, Hermite, and Jordan.

\Go{en-f-I-527}{\emph{Page} 527}, no. 10. The functions \(\varphi x\), \(fx\) are no doubt the same ones Abel speaks of in his letter to Legendre (see vol. II, \Go{en-f-II-274}{pp. 274}, 275), and that Mr. Weierstrass later treated (Journal für die reine und angewandte Mathematik, vol. 52, pp. 339--380). Toward the end of manuscript notebook C there is a calculation in which Abel sets out to deduce the differential equations satisfied by the functions \(\varphi x\) and \(fx\), starting from the equations
\[\begin{gathered} \varphi(x+y)\varphi(x-y)=(\varphi x)^2(fy)^2-(\varphi y)^2(fx)^2, \\ f(x+y)f(x-y)=(fx)^2(fy)^2-c^2(\varphi x)^2(\varphi y)^2. \end{gathered}\]
\NFolio{II}{319}Differentiating the second equation twice with respect to \(x\) and setting \(x=0\), he finds
\[f''y.fy-(f'y)^2=a(fy)^2-c^2b(\varphi y)^2,\]
where consequently
\[a=f(o).f''(o); \quad b=(\varphi'o)^2.\]
He finds in the same way
\[-\varphi''y.\varphi y+(\varphi'y)^2=b(fy)^2-a(\varphi y)^2.\]

He then writes the equations
\[\begin{gathered} (f'y)^2-f''(y).fy=c^2(\varphi y)^2, \\ (\varphi'y)^2-\varphi''y.\varphi y=(fy)^2, \end{gathered}\]
either because the constants \(a\) and \(b\) were known in advance or because he supposes them to be determined in such a way that these relations hold.

He deduces in the same way the equation
\[2f^{\mathrm{IV}}y.fy-8f'''y.f'y+6(f''y)^2=-4c^2(fy)^2+8c^2(1+c^2)(\varphi y)^2,\]
using the expansions
\[\begin{gathered} \varphi x=x-\frac{1+c^2}{6}x^3+\cdots, \\ fx=1-\frac{c^2}{12}x^4+\cdots \end{gathered}\]
to determine the constants. This is about all we found on this subject in Abel's manuscripts.

\Go{en-f-I-528}{\emph{Page} 528}, no. 11. We have looked in vain in Abel's manuscripts for any indication of the method he meant to use to extend his results to imaginary moduli.

\Go{en-f-I-531}{\emph{Page} 531}. The note at the foot of the page originally contained the proof of the theorem known as “Abel's theorem” par excellence, in a version almost identical to that of memoir XXVII (vol. I, \Go{en-f-I-515}{p. 515}). It seems that Abel did not decide to make it a separate memoir until after sending his manuscript to Crelle, and that Crelle, at Abel's request, replaced the proof with a reference to memoir XXVII.

\Go{en-f-I-535}{\emph{Page} 535}, lines 6, 7 from the bottom: “\emph{It is easy to prove that this value is \(\frac{1}{cy}\), with the value of \(y\) determined by equation} (14).” Here is how Mr. Broch proves it in his Traité élémentaire des fonctions elliptiques: If we put
\[\begin{gathered} (fx)^2-(\varphi x)^2(\Delta x)^2=(x^2-x_1^2)(x^2-x_2^2)\ldots(x^2-x_{2n-1}^2)(x^2-y^2), \\ (f_1x)^2-(\varphi_1x)^2(\Delta x)^2=(x^2-x_1^2)(x^2-x_2^2)\ldots(x^2-x_{2n-1}^2)(x^2-z^2), \end{gathered}\]
supposing that the functions \(fx\) and \(\varphi_1x\) are even, and \(\varphi x\) and \(f_1x\) odd, the equations
\[fx+\varphi x\Delta x=0, \quad f_1x+\varphi_1x.\Delta x=0\]
\NFolio{II}{320}will be satisfied when any one of the quantities \(x_1\), \(x_2\), \(\ldots x_{2n-1}\) is substituted for \(x\). Eliminating \(\Delta x\) gives
\[fx.\varphi_1x-f_1x.\varphi x=0.\]
Now since the left-hand side of this equation is an even function of \(x\) of degree \(4n-2\), its roots will be \(\pm x_1\), \(\pm x_2\), \(\ldots\pm x_{2n-1}\), so we have
\[f(0).\varphi_1(0)=\frac{1}{ic}x_1^2x_2^2\ldots x_{2n-1}^2;\]
but we have
\[f(0)=-x_1x_2\ldots x_{2n-1}y, \quad \varphi_1(0)=\pm ix_1x_2\ldots x_{2n-1}z,\]
and hence
\[z=\pm\frac{1}{cy}.\]

\Go{en-f-I-537}{\emph{Page} 537}, line 11 from the bottom. In the Journal, as in Crelle's copy, we read:

“\emph{With this settled, if we take all the quantities \(x_2\), \(x_3\), \(x_4\), \(\ldots y\) equal to definite constants.}”

We believe we recover Abel's meaning by deleting the letter \(x_2\). Indeed, if we vary \(x_1\) and \(x_2\) while supposing \(x_3\), \(x_4\), \(\ldots y\) constant, \(x_2\) will be a function of \(x_1\), as will the partial derivatives of \(y\) and \(v\) with respect to \(x_1\); \(\psi'y\), on the other hand, becomes a constant.

\Go{en-f-I-548}{\emph{Page} 548}, lines 10--15. In the Journal this passage is spoiled by one of Crelle's corrections; we have restored Abel's text from the copy.

\Go{en-f-I-563}{\emph{Page} 563}, lines 12, 13. If \(\alpha\) denotes a root of the equation \(x_m=0\), then \(\frac{1}{c\alpha}\) is a root of the equation \(x_m=\frac{1}{0}\) if \(m\) is an odd number. If, on the other hand, \(m\) is an even number, \(\frac{1}{c\alpha}\) is a root of the equation \(x_m=0\).

\Go{en-f-I-568}{\emph{Page} 568}. Theorem VIII. Only the moduli that remain after applying theorem VI will necessarily satisfy the equation \(\varpi(y, c')=\varepsilon\varpi(x, c)+C\). For we must note that when theorem II or one of the theorems derived from it is used, some of the functions \(\psi_1\theta_1\), \(\psi_2\theta_2\), \(\ldots\) may well reduce to constants. This happens in particular if, for given values of \(x_1\), \(x_2\), \(\ldots x_\mu\), \(y_1\), \(y_2\), \(\ldots y_\mu\), and for one and the same value of \(t_m\), there are two values of \(\Delta_mt_m\). For in that case the terms of the expression
\[\frac{dt_m'}{\Delta t_m'}+\frac{dt_m''}{\Delta t_m''}+\cdots+\frac{dt_m^{(\delta)}}{\Delta t_m^{(\delta)}}\]
cancel in pairs, from which we conclude that in formula (75), p. 549, the quantity \(T_m\) (or \(\theta_m\), as it is called in the statement of theorem VIII) is a constant.

\Go{en-f-I-584}{\emph{Pages} 584}--587. To be able to put \(c'=\frac{1}{\alpha}\) (p. 585), \(\alpha\) must not be zero, infinite, or equal to \(\pm1\). It is easy to see that in the case under consideration, \(\alpha\) \NFolio{II}{321}cannot be zero or infinite; on the other hand, \(\alpha\) will necessarily be equal to \(\pm1\) if \(\mu\) is an even number. To get general formulas we determine the quantity \(\delta\) by the equations
\[\delta_2=e, \quad \Delta\delta_2=\Delta e.\]
If we also put
\[\vartheta(x)=\frac{x\Delta\delta+\delta\Delta x}{1-c^2\delta^2x^2},\]
we will have
\[\begin{gathered} \vartheta^{2m}x=\theta^mx; \quad \vartheta^mx=\frac{x\Delta\delta_m+\delta_m\Delta x}{1-c^2\delta_m^2x^2}, \quad \vartheta^{4\mu-m}x=\frac{x\Delta\delta_m-\delta_m\Delta x}{1-c^2\delta_m^2x^2}; \\ p-qy=-by(z-x)(z-\vartheta^2x)(z-\vartheta^4x)\ldots(z-\vartheta^{4\mu-2}x). \end{gathered}\]
If we put \(x=\vartheta(1)\) in this equation, \(p-qy\) will be a perfect square, so we may suppose that \(y\) becomes equal to \(\frac{1}{c'}\) for \(x=\vartheta(1)\).

Setting \(x=\vartheta(0)=\delta\) gives
\[x+\theta x+\cdots+\theta^{2\mu-1}x=\vartheta(0)+\vartheta^3(0)+\cdots+\vartheta^{4\mu-1}(0)=0,\]
which shows that \(q'\) vanishes for \(x=\delta\). This quantity \(\delta\) is thus precisely the one that must appear in the expression for \(q'\) at the beginning of page 587. Formulas (162) are correct in all cases; the value of \(c'\) will be \(\frac{\varphi(1)}{\varphi[\vartheta(1)]}\).

\Go{en-f-I-588}{\emph{Page} 588}. Values of \(a\), \(a'\), \(b\), \(b'\):

If we put \(\delta_2=e\), \(\Delta\delta_2=\Delta e\), we can always suppose that \(y\) becomes equal to
\[1, \quad -1, \quad \frac{1}{c'}, \quad -\frac{1}{c'}\]
for \(x\) equal to
\[0, \quad \infty, \quad \delta, \quad \frac{1}{c\delta},\]
which gives
\[\begin{gathered} a'=b'=1; \quad b=\pm c^\mu, \quad a=\mp c^\mu, \\ y=\frac{1+c^\mu\varphi x}{1-c^\mu\varphi x}, \end{gathered}\]
where \(\varphi x\) denotes the function \((x.\theta x.\theta^2x\ldots\theta^{\mu-1}x)^2\). We then have
\[\begin{gathered} c'=\frac{1-c^\mu\varphi\delta}{1+c^\mu\varphi\delta}, \quad \text{or} \quad \frac{1-c'}{1+c'}=c^\mu\delta_1^2.\delta_3^2\ldots\delta_{2\mu-1}^2; \\ \varepsilon=(1+c^\mu\varphi\delta)\frac{e_1.e_2\ldots e_{\mu-1}}{\delta_1.\delta_3\ldots\delta_{2\mu-1}}\sqrt{-1}. \end{gathered}\]

\Go{en-f-I-597}{\emph{Page} 597}. The sign of the quantity \(A\) might seem uncertain. To determine it, we take all the variables \(x_1\), \(\ldots x_{n-1}\) in formulas (13) and (13') (vol. I, \Go{en-f-I-533}{p. 533}) to be infinite, supposing \(\Delta x_i=+cx_i^2\). Arguing as Abel does on p. 535 for infinitely small values, we see that \(\Delta y=+cy^2\), that is, \(\Delta x_{2\mu+1}=cx_{2\mu+1}^2\). \NFolio{II}{322}The sign of the constant \(a\) can be determined by means of formulas (48) and (49) on p. 543. We find
\[a=(-1)^\mu c^{2\mu^2+2\mu}; \quad e_1^2e_2^2\ldots e_n^2=(-1)^\mu\frac{2\mu+1}{c^{2\mu^2+2\mu}}.\]

\Go{en-f-I-599}{\emph{Page} 599}, \emph{at the end, and page} 600. We know that \(e_m\) is a rational function of \(e\) for all odd values of \(m\). In addition, we have \(e_2=-e_{2\mu-1}\), \(e_4=-e_{2\mu-3}\), \(\ldots e_{2\mu}=-e_1\). The formula
\[e_{2m}=\frac{2e_m\Delta e_m}{1-c^2e_m^4}\]
gives
\[\Delta e_m=\frac{1}{2}\frac{e_{2m}}{e_m}(1-c^2e_m^4).\]
Consequently, \(e_{m,k}\), or \(\frac{e_m\Delta e_k'+e_k'\Delta e_m}{1-c^2e_m^2e_k'^2}\), can be expressed as a rational function of \(e\) and \(e'\).

The right-hand side of formula (196) must be preceded by the factor \((-1)^\mu\).

\Go{en-f-I-608}{\emph{Page} 608}. In the statement of theorem XIII Abel obviously supposes that there is no relation among the same elliptic functions that does not contain all the moduli \(c\), \(c_1\ldots c_m\).

\Go{en-f-I-609}{\emph{Page} 609}. The part of the memoir published in Crelle's Journal ends with the line that follows formula 211. It was accompanied by the following note from the editor:

“The editor received the memoir only up to this point. Mr. Abel died without having finished it.”

What we have added is a reproduction of two sheets in Abel's own hand, which were found with other manuscripts in 1874. The contents and the numbers of the formulas show that this is the immediate continuation of the part printed in Crelle's Journal\Fn{We have also changed the formula numbers from no. 167, p. 589, onward to correct a slip of the pen and a few omissions.}.

The text seems to be entirely finished; one of the sheets even bears a note to the typesetter.

\Go{en-f-I-613}{\emph{Page} 613}. If the degree of the function \(y\) is an even number and the degree of the numerator is greater than that of the denominator, the function \(y\) has the following form:
\[y=\frac{(1-\delta_1^2x^2)(1-\delta_2^2x^2)\ldots(1-\delta_\mu^2x^2)}{\varepsilon c'x(1-\beta_1^2x^2)(1-\beta_2^2x^2)\ldots(1-\beta_{\mu-1}^2x^2)}.\]
In this case we cannot find the value of \(\varpi_0(y, c')\) by the procedure Abel indicates, \NFolio{II}{323}but we find, either directly or by putting \(y=\frac{1}{c'y'}\), where \(y'\) is the value of \(y\) corresponding to formula (222):
\[\begin{aligned} \varepsilon c'^2\varpi_0(y, c')=2\mu c^2\varpi_0(x, c)&-2c^2\left\{\frac{1}{\delta_1^2}+\frac{1}{\delta_2^2}+\cdots+\frac{1}{\delta_\mu^2}\right\}\varpi(x, c) \\ &+2x.\Delta(x, c)\left\{-\frac{1}{2x^2}+\frac{\beta_1^2}{1-\beta_1^2x^2}+\cdots+\frac{\beta_{\mu-1}^2}{1-\beta_{\mu-1}^2x^2}\right\}. \end{aligned}\]

\Right{Sylow.}
\PaperStart{II-notes2}{2}{II. Notes of the editors, volume II}{1}
\NFolio{II}{324}\PaperTitle{Notes to the memoirs of volume II}
\ShortRule
According to Holmboe's account, memoirs I–XIII of the second volume were written before Abel's travels. They therefore date from before the awakening of his critical judgment, of which he speaks in his letters to Hansteen and Holmboe; see vol. II, \Go{en-f-II-257}{pp. 257}, 263. In these letters he emphatically disavows the less than rigorous method he used in several of these memoirs. In the notes that follow we shall mention the errors we have noticed in them only when we have to account for corrections or omissions.

The originals are all lost; for these memoirs, then, there is no source other than Holmboe's edition.

\emph{Memoir} II. Between the third and fourth lines on p. 13 we have omitted two formulas that came from an incorrect differentiation.

\emph{Memoir} V. We have omitted the last part of the memoir, about a page, in which Abel sets \(r=\alpha+\beta y+a\log(y+\gamma)\), because a mistake in the calculation spoils the whole passage from the start.

\emph{Memoirs} VIII \emph{and} IX were commented on by Jacobi (Journal für die reine und angewandte Mathematik, vol. 32). If we set \(\varepsilon=0\), the last formulas of Memoir IX lead immediately to Jacobi's equation (2). Abel's and Jacobi's investigations were later carried further by Mr. Fuchs (Journal f. d. reine und angew. Math., vol. 76) and Mr. Frobenius (vol. 78 of the same journal).

\Right{Sylow.}
\NFolio{II}{325}\emph{Memoir} XIII. \Go{en-f-II-94}{\emph{Page} 94}, lines 2 and 3. Here is the text of Holmboe's edition: “\emph{Indeed, since \(\varepsilon^{(1)}=\varepsilon^{(2)}=\varepsilon^{(3)}=0\), and since \(\varepsilon^{(4)}=\alpha\) is the only quantity whose value is not zero, it is clear} etc.”

\Go{en-f-II-105}{\emph{Page} 105}, line 11 from the bottom. After the words “\emph{break down}” we have omitted the following phrase: “\emph{and then only the equation of no.} 17 \emph{can hold}.” No. 17 is no. 16 in our edition because the numbering was corrected earlier.

\Go{en-f-II-109}{\emph{Page} 109}, line 13 from the bottom. After the words “\emph{we see that \(M\) is}” we have omitted the words “\emph{at most}.”

At line 4 from the bottom, the text of Holmboe's edition reads as follows:

“\emph{From the value of \(\frac{M}{N}\) it is easy to conclude that \(\frac{dT'}{dx}\) has the same form. Let, then}.”

\Go{en-f-II-125}{\emph{Page} 125}, line 9. We have put “\(2n+4\geqq m\)” in place of “\(2n+4>m\).”

\Go{en-f-II-138}{\emph{Page} 138}, line 4 from the bottom. We have added the term \(\frac{L^{(n)}}{x-c^{(n)}}\) to the right-hand side; consequently, on p. 139, line 1, we have put \(n+1\) in place of \(n\).

\Go{en-f-II-146}{\emph{Page} 146}, line 9 from the bottom. In Holmboe's edition the phrase “\emph{but we must note that \(A\) changes value}” is followed by the words “\emph{unless \(R'\) is constant, as in the preceding example}.”

\Go{en-f-II-176}{\emph{Pages} 176}–180. We had to correct several errors in the calculations; these corrections made it necessary, on p. 178, lines 8 and 9 from the bottom, to put the words “\emph{between the limits} 1 \emph{and} 0” in place of “\emph{between the limits \(-1\) and \(-\frac{3}{5}\)}.” We have also omitted the sentence “\emph{By differentiating the value of \(\gamma\) with respect to \(n\), we shall see that \(\frac{d\gamma}{dn}\) is always positive when \(n\) is positive},” which in Holmboe's edition comes after the value of \(\gamma\), on p. 178, line 5 from the bottom.

\Go{en-f-II-181}{\emph{Page} 181}, lines 12 and 13 from the bottom. We have corrected the approximate value of \(\alpha_1\) and changed the text of Holmboe's edition, which reads: “\emph{so the greatest value of \(\alpha_1\) is \(=1\). \(\alpha_1\) takes its least value when we set \(\alpha=1\)}.”

\Right{Sylow.}
\emph{Memoir} XIV was translated into French from a German original that is now lost. It was written, we believe, in Freiberg in March 1826. Here is why: according to Holmboe, it is the only memoir Abel wrote in German. Now we know from a letter from Abel to Holmboe that he had written a memoir in German in Freiberg that was to be printed in Crelle's Journal; but since Holmboe says in the preface to his edition that all Abel's memoirs printed in Crelle's Journal were written in French, we must suppose that the Freiberg memoir did not appear there. This agrees with a passage in a letter from Crelle to Abel \NFolio{II}{326}that suggests that not all the memoirs Abel had written for the Journal were printed in it.

\emph{Memoir} XV. The original of the first part survives; that of the second is lost. We do not know why Holmboe brought these two pieces together under one title; the surviving manuscript has none.

\emph{Memoir} XVI is an extract from a series of notes entitled \emph{Sur les séries}, which is found in notebook B and appears to have been written in the second half of 1827.

\Go{en-f-II-201}{\emph{Page} 201}, lines 9–11. Abel gives a series of rules to be applied in succession to decide whether an infinite series with positive terms is convergent or divergent. These rules, identical to those first published by Mr. Bertrand (Journal de Mathématiques, published by Liouville, vol. VII, pp. 35–54), agree in substance, as Mr. Bertrand remarks, with those given by A. De Morgan in his treatise on the differential and integral calculus, printed in London in 1839.

The theorem at the foot of p. 201 is much the same as Theorem V of Memoir XIV, vol. I. Since the text was written after that memoir was published, as the passage concerning Olivier shows, we may no doubt conclude that Abel himself felt that his earlier proof of the theorem in question was insufficient. The proof reproduced in our text can easily be completed if we grant that a finite quantity \(M\) can be specified such that the inequality
\[[\varphi_n(\beta-\omega)-A_n]\alpha_0^n<M\]
holds for every value of the integer \(n\), for every value of \(\alpha_0\) less than \(\alpha\) and greater than \(x_1\), and for every sufficiently small value of \(\omega\). Indeed, if we denote by \(\varepsilon\) an infinitesimal quantity, we can choose an integer \(\mu\) so large that the inequality
\[M\left(\frac{x_1}{\alpha_0}\right)^n<\varepsilon\]
holds for every value of \(n\) equal to or greater than \(\mu\). We can then take \(\omega_1\) so small that the inequality
\[[\varphi_n(\beta-\omega)-A_n]x_1^n<\varepsilon\]
also holds for every value of \(n\) less than \(\mu\), assuming \(\omega<\omega_1\). So the inequality
\[f(\beta-\omega)-R<\frac{k}{1-x_2}\varepsilon\]
will hold for every value of \(\omega\) less than \(\omega_1\). Mr. P. du Bois-Reymond has given a conclusive proof of a more general theorem (Mathematische Annalen, vol. IV, p. 135). Further on (p. 204, line 14), Abel applies the theorem we are discussing, supposing that the quantity \(y\) ranges over the integers and that \(\beta\) is equal to \(\infty\).

The words in square brackets on pp. 203 and 204 are our insertions.

\Right{Lie.}
\NFolio{II}{327}\emph{Memoir} XVII. These notes are taken from manuscript notebook C; from their place in it, we have reason to believe that they were written in the spring of 1828.

\Go{en-f-II-206}{\emph{Pages} 206}, 207. In reading the proof of Theorem I, it should be understood that it is assumed to be impossible to find an algebraic relation involving only some of the integrals \(r_1\), \(r_2\), \(\ldots r_\mu\); from this assumption Abel concludes (p. 207) that the equation \(y_\mu+P'=0\) is an identity in \(r_{\mu-1}\).

After the equation \(R=r_\mu+P=0\) (p. 206) we have omitted the following passage:

“\emph{Differentiating, we get:}
\[y_\mu+\left(\frac{dP}{dr_{\mu-1}}\right)y_{\mu-1}+\left(\frac{dP}{dr_{\mu-2}}\right)y_{\mu-2}+\cdots+\left(\frac{dP}{dx}\right)=0,\]
\emph{so}
\[\left(\frac{dP}{dr_{\mu-1}}\right)=S\text{”}\]

\Go{en-f-II-208}{\emph{Page} 208}. After the statement of Theorem II we have omitted the two equations
\[\begin{gathered} \int ydx=\text{rat. funct. }(x, y). \\ \int\psi(y, x)dx=\text{rat. funct. }(x, y). \end{gathered}\]

\Go{en-f-II-209}{\emph{Page} 209}. In Theorem VI we have put \(\psi_1(x, y_1)\) in place of \(\psi(x, y_1)\). The phrase “\emph{Suppose \(\ldots\) that it is impossible to have \(f(y, y_1, x)=0\)}” no doubt means that the algebraic equation defining \(y_1\) as a function of \(x\) remains irreducible after the quantity \(y\) is adjoined.

\Go{en-f-II-210}{\emph{Page} 210}. After the proof of Theorem VII the manuscript contains a few lines of the third section, entitled “§ 3. \emph{Reduction of the integrals \(\int\psi(x, y)dx\) by means of algebraic functions}.” But this beginning was abandoned. The next page contains elliptic formulas; then comes § 5, with no trace of a § 4.

After the last lines of p. 213, Abel began working on the following example:

\Center{“\emph{To find \(S_2\) in terms of \(S_1\), \(R_0\), \(R_1\), \(\ldots\)}”}
\noindent but the calculation was not completed.

In the last piece, which begins on p. 214, Abel denotes by \(E(n)\) the greatest positive or negative integer less than the quantity \(n\), by \(R(n)\) the remainder, which is therefore zero or positive, and by \(\lambda_p\) the function
\[(x-a_1)^{R\left(\frac{pk_1}{m_1}\right)}(x-a_2)^{R\left(\frac{pk_2}{m_2}\right)}\ldots(x-a_n)^{R\left(\frac{pk_n}{m_n}\right)};\]
the \(\lambda_p\) are thus the same as the \(s_m\) of the “Mémoire sur une propriété générale etc.,” no. 10 (vol. I, \Go{en-f-I-193}{p. 193}). The argument on p. 214 proves that if the integrals \(R_0\), \(R_1\), \(\ldots R_{n-2}\), \(t_1\), \(t_2\), \(\ldots t_\mu\) satisfy a relation
\[c_0R_0+\cdots+c_{n-2}R_{n-2}+\varepsilon_1t_1+\cdots+\varepsilon_\mu t_\mu=P+\alpha_1\log v_1+\cdots+\alpha_m\log v_m,\]
\NFolio{II}{328}we may suppose that the right-hand side has the form
\[r_{\nu-1}\lambda_{\nu-1}+\sum\alpha\sum\omega^{k'}\log[\sum(s_k\lambda_k\omega^{kk'})],\]
where we can obviously suppose that \(s_0\), \(s_1\), \(\ldots s_{\nu-1}\) are integral functions. This form is analogous to the form
\[r\Delta x+\sum A\log\frac{fx+\varphi x.\Delta x}{fx-\varphi x.\Delta x}\]
that Abel gave to the right-hand side in the case of elliptic functions. We can carry the argument further in exactly the same way as in the third chapter of the “Précis d'une théorie des fonctions elliptiques”; we shall thus prove that \(r_{\nu-1}=0\), and that if we suppose all but one of the coefficients \(\alpha\) to be zero, we get the relations from which all the others follow by addition.

On pp. 215, 216 Abel appears to treat the constants of the functions \(s_0\), \(s_1\), \(\ldots s_{\nu-1}\) as indeterminate quantities. The rest of these notes is too unfinished to reproduce; we must content ourselves here with indicating what they contain. Abel first sought an expression for the function \(p\); but for an error in the calculation, the result would have been that \(p\) is equal to the constant term in the expansion of \(\frac{\varphi\alpha}{F\alpha}\cdot\frac{\alpha}{\alpha-x}\) in descending powers of \(\alpha\). Further on he determined the number \(\theta\) of undetermined coefficients that can be introduced into the formula. If we put
\[\begin{gathered} \nu=m_1.m_1'=m_2.m_2'=\cdots=m_n.m_n', \\ \frac{k_1}{m_1}+\frac{k_2}{m_2}+\cdots+\frac{k_n}{m_n}=\frac{\nu'}{\nu}=\frac{\nu'''}{\nu''}, \quad \nu=\nu_1\nu'', \end{gathered}\]
with \(\nu''\) and \(\nu'''\) relatively prime, we have
\[\theta=\mu-1+\frac{\nu+\nu_1}{2}-\frac{n\nu-m_1'-m_2'-\cdots-m_n'}{2},\]
so that, if we denote by \(\theta'\) the number of parameters that depend on the others, we have
\[\theta'=\mu-\theta=\frac{1}{2}[(n-1)\nu-\nu_1-m_1'-m_2'-\cdots-m_n']+1.\]
The calculation contains some errors and leads to an incorrect value, but the correct result is noted in the margin. This value of \(\theta'\) is exactly what we deduce from formula (172), vol. I, \Go{en-f-I-198}{p. 198}, for the number \(\mu-\alpha\), when we apply that formula to the integral \(\int\frac{fx.dx}{\lambda_1}\).

Finally he notes this theorem:

“\emph{If \(\int\frac{pdx}{\lambda_1}\), where \(p\) is an integral function, is integrable by logarithms, the degree of \(\lambda_1\) must be an integer and the degree of \(p\) must be one less than that of \(\lambda_1\), and we shall have}
\[\int\frac{pdx}{\lambda_1}=A\theta(x, \lambda_1),\text{”}\]
and he sets out to treat the following example:

\NFolio{II}{329}“\emph{Find all differentials of the form \(pdx=x^{\frac{m}{n}}(1-x)^{\frac{\mu}{\nu}}dx\) that can be integrated by means of algebraic and logarithmic functions},” without, however, finishing it.

\Right{Sylow.}
\emph{Memoir} XVIII reproduces the last piece in Abel's manuscripts that deals with the theory of equations solvable by radicals. It dates from the second half of 1828 and was first printed in 1839 in Holmboe's edition.

The passage that begins on p. 234 with the words “\emph{From this we get}” and ends with formula (\(a\)) is crossed out in the manuscript and comes immediately after the third line of that page. In inserting this passage further down, we have followed Holmboe, but we have kept, here and on p. 235, the terms \(q_0\), which he had wrongly omitted. This is the only change we have made to Abel's text, apart from correcting a few errors in calculation or slips of the pen.

The first part of the introduction, as far as the statement of the problem “\emph{Find the equation of lowest degree that an algebraic function can satisfy}” (p. 221), was revised by Abel; the new, shorter version stands in the margin of the manuscript beside the first. Like Holmboe, we thought we should give preference to the first, especially because Abel states there what method should be followed in mathematical research. Still, the second version does have certain advantages over the first, and that is why we reproduce it here:

\Head{NEW THEORY OF THE ALGEBRAIC SOLUTION OF EQUATIONS.}
“The theory of equations has always been considered one of the most interesting parts of analysis. Mathematicians of the first rank have worked on it and greatly enriched it. It is above all to Lagrange's excellent work that we owe a deep knowledge of this part of mathematics. Much effort has gone into finding the algebraic solution of equations, but no one has succeeded in general for equations of degree higher than the fourth. So many fruitless efforts by the most distinguished mathematicians led people to suspect that the algebraic solution of general equations was impossible. Attempts have been made to prove it, but it seems that the impossibility of solving them has not yet been rigorously established. The author of this memoir has worked on this interesting question for a long time and believes he has answered it satisfactorily. He made a first attempt on the subject in a memoir printed in the first issue of this journal, but although the reasoning he used appears to be rigorous, it must be admitted that the method he used leaves much to be desired. I have taken up the question again, and by setting myself much more general problems I have succeeded, if I am not mistaken, in showing clearly what really makes it impossible to solve general equations.”

“If it is impossible to solve general equations, it is at least quite possible to find infinitely many particular cases that can be solved. There \NFolio{II}{330}are infinitely many of them for every degree. This has long been established, but no one has considered the problem from a general point of view. That is what I shall try to do in this memoir, by taking up the solution of this problem:

Given an equation of any degree, determine whether it can be satisfied algebraically or not.”

“The complete solution of this problem must necessarily lead to everything that concerns the algebraic solution of equations. A reasoned analysis will lead us, as we shall see, to important theorems about equations, chiefly about the form of the roots. It is the general propositions rather than the solution itself that matter most, for to ask whether a particular equation is solvable or not is a matter of pure curiosity. I have given the problem the form stated above because its solution cannot fail to lead to general results.”

“I shall first give the analysis of the problem, together with the most important results I have reached.”

“First we must define precisely what we shall mean by the algebraic solvability of an equation. When the equation is general, this means, in the generally accepted sense of the expression, that all the roots of the equation can be expressed \emph{in terms of the coefficients} by means of \emph{algebraic} operations. The roots are then algebraic functions of the coefficients, and their expression may contain any number of constant quantities, algebraic or not. But if the equation is not general, which is the case we are considering, I thought it best, for the sake of the greatest possible generality, to make the following distinctions:

“Given any number of quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\ldots\), whether indeterminate or not, we shall call a \emph{radical expression} in these quantities any quantity that can be formed from them by the following operations: Addition, Subtraction, Multiplication, Division, Extraction of roots whose exponents are prime numbers.”

“We say of an arbitrary algebraic equation that it can be \emph{satisfied} algebraically in arbitrary quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) if it is satisfied when we put a radical expression in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) in place of the unknown.”

“An algebraic equation is algebraically \emph{solvable} with respect to the quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) if all its roots can be represented by radical expressions in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\).”

“We have distinguished equations that can be satisfied algebraically from those that are algebraically solvable because, as we know, there are equations one or more of whose roots are algebraic, without our being able to say the same of all the roots.”

“With this settled, the problem we are going to investigate is the following:

Given any algebraic equation, determine whether it can be satisfied by a radical expression in the given quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\).”

“The natural way to solve this problem suggests itself. Indeed, we must substitute for the unknown the most general radical expression in \NFolio{II}{331}\(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) and then see whether the equation can be satisfied in this way. This first gives rise to the following problem:

Find the most general radical expression in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\). We must therefore make it our first task to solve this problem. We shall give the solution in a first chapter.”

“As we know, one and the same radical expression can be given infinitely many different forms. Of all these forms we shall look for the one that contains the smallest possible number of radicals and is therefore, in a sense, irreducible.”

“With this settled, the first property this expression must have is that it satisfies an algebraic equation; now, as we know, this condition is met automatically, for every radical expression in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\) can satisfy an algebraic equation whose coefficients are rational in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\). Now the same radical expression can satisfy infinitely many different equations; there are therefore two cases to consider: either the given equation is the equation of lowest degree that the radical expression can satisfy, or the expression can satisfy another equation of lower degree. So the general problem divides into these two:

1. Given any equation, determine whether one of its roots can satisfy an equation of lower degree whose coefficients are rational in \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\). If this is impossible, we shall say that the equation is irreducible with respect to the quantities \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\ldots\).

2. Determine whether an irreducible equation can be satisfied algebraically or not.”

“In this memoir we consider only the latter of these problems, since it is incomparably more important.”

“With this settled, the first problem will be this:

Find the equation of lowest degree that a radical expression can satisfy.”

Although Abel clearly intended at the outset to write a complete account of his theory of equations solvable by radicals, most of the work never went beyond a sketch. It must be admitted that the sketch contains some imprecise expressions and some rather vague notions, and that there are even a few gaps in the proofs; but these imperfections are not fundamental, and the difficulties they raise can easily be cleared up, as it is not difficult to show today.

First note that since the aim of § 2 is to determine the irreducible equation satisfied by a given algebraic expression, this section is concerned only with algebraic expressions that can be formed from the same radicals as those in the original expression, or rather from the different values those radicals can take. Let
\[\sqrt[\mu_1]{R_1}, \quad \sqrt[\mu_2]{R_2}, \quad \ldots\sqrt[\mu_n]{R_n}\]
be these radicals, arranged so that they can be evaluated numerically in the order in which they are written; “the outer radical” of an algebraic expression is the last of the \NFolio{II}{332}listed radicals that it contains. For in the most general case we must suppose that the quantity \(R_m\) contains the radicals \(\sqrt[\mu_1]{R_1}\), \(\ldots\sqrt[\mu_{m-1}]{R_{m-1}}\). The order of an expression is not exactly the number of radicals it contains, but rather the number marking the position of its outer radical. If we were to take Abel's definition literally, Theorem III would fail in many cases.

In the proof of Theorem I (p. 229) Abel says that the equation
\[z=y_1^{\frac{1}{\mu_1}}=-s_0\]
is impossible. Indeed, otherwise \(z\) would satisfy an irreducible equation whose coefficients would not contain \(\omega\) and whose degree \(k'\) would be less than \(\mu_1\). If we denote the constant term of this equation by \(a\), we should have
\[\omega^ry_1^{\frac{k'}{\mu_1}}=\pm a;\]
but if we put
\[k'k''=1+h\mu_1,\]
this would give
\[\omega^{k''r}y_1^{\frac{1}{\mu_1}}=\pm a^{k''}y_1^{-h},\]
contrary to the hypothesis.

The proofs of Theorems IV and V suppose not only that the equation \(\varphi(y, m)=0\) is irreducible, but also that the function \(\varphi(y, m)\) has no factor whose coefficients are rational functions of the radicals \(y_1^{\frac{1}{\mu_1}}\), \(y_2^{\frac{1}{\mu_2}}\ldots\), the known quantities, and \(\omega\). Otherwise the equation \(\prod\varphi(y, m)=0\) is sometimes a power of the irreducible equation, for example with the equation
\[\varphi(y, 1)=y^2+a^{\frac{1}{3}}y+a^{\frac{2}{3}}=0.\]
We shall show below that we can always carry out the operations needed to remove the radicals in such a way as to avoid the exceptional cases.

Finally, the passage that begins with the words “\emph{Adding gives}” on p. 234 and ends on p. 235 with the words “\emph{so \(p_1^\mu s\) must satisfy an equation that is at most of degree \(\mu-1\)}” is open to well-founded objections. Indeed, from the fact that \(s^{\frac{1}{\mu}}\) is expressed rationally in terms of \(s\), \(s'\), \(p_1\), \(p_1'\), \(\ldots p_{\mu-1}\), \(p'_{\mu-1}\), without \(s'\), \(p_1'\), \(\ldots p'_{\mu-1}\) being rational functions of \(s\), \(p_1\), \(\ldots p_{\mu-1}\), it does not immediately follow that the degree of the equation will be a composite number. But by putting a rational function of \(s\), \(s'\), \(p_1\), \(p_1'\ldots p_{\mu-1}\), \(p'_{\mu-1}\) in place of \(s^{\frac{1}{\mu}}\), we have in a sense simplified the expression for the root \(z_1\), and we can suppose that this simplification has been made wherever possible.

It is not difficult, in fact, to make a preliminary transformation of the given algebraic expression that allows Abel's arguments to be applied with \NFolio{II}{333}a few slight changes. Suppose the radicals in the given algebraic expression are arranged in the order in which they can be evaluated numerically, and let \(r_0^{\frac{1}{\mu_0}}\) be the first of them and \(\omega_0\) an imaginary \(\mu_0\)th root of unity. Since we must allow that the given expression may contain all \(\mu_0\) values of the radical \(r_0^{\frac{1}{\mu_0}}\), we count \(\omega_0\), \(r_0^{\frac{1}{\mu_0}}\) as its first group of irrational quantities. If any of the other radicals can be expressed as rational functions of the known quantities, \(\omega_0\), and \(r_0^{\frac{1}{\mu_0}}\), they can be eliminated; let \(r_1^{\frac{1}{\mu_1}}\) be the first of the remaining radicals and \(\omega_1\) an imaginary \(\mu_1\)th root of unity. Now the quantity \(r_1\) may contain \(\omega_0\) and \(r_0^{\frac{1}{\mu_0}}\), and so can take a number of different values, which we shall denote by \(r_1\), \(r_1'\), \(r_1''\), \(\ldots\); we must allow that the given expression may contain not only \(r_1^{\frac{1}{\mu_1}}\), but also \(r_1'^{\frac{1}{\mu_1}}\), \(r_1''^{\frac{1}{\mu_1}}\), \(\ldots\). Suppose now that all these radicals can be expressed rationally in terms of a certain number of them, \(r_1^{\frac{1}{\mu_1}}\), \(r_1'^{\frac{1}{\mu_1}}\), \(\ldots(r_1^{(\varepsilon_1-1)})^{\frac{1}{\mu_1}}\), and of \(r_0^{\frac{1}{\mu_0}}\), \(\omega_0\), and the known quantities, with the number \(\varepsilon_1\) reduced to its minimum. With this settled, the second group of irrational quantities will be:
\[\omega_1, \quad r_1^{\frac{1}{\mu_1}}, \quad r_1'^{\frac{1}{\mu_1}}, \quad \ldots(r_1^{(\varepsilon_1-1)})^{\frac{1}{\mu_1}}.\]

If these two groups of irrational quantities are not enough, we must add a third group, and so on. Here, then, is the table of irrational quantities that make up the given algebraic expression:
\[\begin{gathered} \omega_0, \quad r_0^{\frac{1}{\mu_0}}; \\ \omega_1, \quad r_1^{\frac{1}{\mu_1}}, \quad r_1'^{\frac{1}{\mu_1}}, \quad \ldots(r_1^{(\varepsilon_1-1)})^{\frac{1}{\mu_1}}; \\ \omega_2, \quad r_2^{\frac{1}{\mu_2}}, \quad r_2'^{\frac{1}{\mu_2}}, \quad \ldots(r_2^{(\varepsilon_2-1)})^{\frac{1}{\mu_2}}; \\ \Dots.\end{gathered}\]

We put the roots of unity before the radicals of the group, leaving the order of the radicals arbitrary. In special cases the given expression does not contain all these irrational quantities, but it always contains at least one radical from each group. One of the later pages of the manuscript contains a table identical to the one we have just written, with the sole difference that the \(\omega\) are not explicitly mentioned. Now they can indeed be expressed by radicals, but it is just as simple to keep them. When we speak of the values they can take, we mean the roots of the irreducible equation that defines \(\omega\) in terms of the known quantities and the irrational quantities of the preceding groups. Whatever the latter quantities may be, the values of \(\omega\) are always expressed by \NFolio{II}{334}\[\omega, \quad \omega^{\delta}, \quad \omega^{\delta^2}, \quad \ldots\omega^{\delta^{\nu-1}},\]
where \(1\), \(\delta\), \(\delta^2\), \(\ldots\delta^{\nu-1}\) are the distinct solutions of the congruence \(\delta^\nu\equiv1\pmod{\mu}\), with \(\nu\) a divisor of \(\mu-1\). To remove the \(\omega\) we obviously have a theorem analogous to Theorem IV, which can be stated as follows:

If the equation
\[f(x, \omega_i)=0,\]
whose coefficients contain, besides \(\omega_i\), the irrational quantities of the first \(i\) groups, is irreducible, then
\[\prod'f(x, \omega_i)=f(x, \omega_i).f(x, \omega_i^{\delta})f(x, \omega_i^{\delta^2})\ldots f(x, \omega_i^{\delta^{\nu'-1}})=0\]
is also an irreducible equation whose coefficients can be expressed rationally in terms of the irrational quantities of the first \(i\) groups, where \(\nu'\) is the least number for which
\[f(x, \omega_i^{\delta^{\nu'}})=f(x, \omega_i).\]

Obviously \(\nu'\) is a divisor of \(\nu\) and equal to the product of the exponents of certain radicals that serve to express \(\omega_i\) in terms of the irrational quantities of the preceding groups.

Once the given algebraic expression \(a_m\) has been prepared as we have indicated, we can remove all the irrational quantities in succession from the equation
\[y-a_m=0,\]
following the order of the table in reverse. We shall then necessarily find the irreducible equation whose coefficients are rational functions of the known quantities, for obviously we shall not meet the case in which Theorem V fails.

If we now denote the last group of irrational quantities by \(\omega\), \(S^{\frac{1}{\mu}}\), \(S_1^{\frac{1}{\mu}}\), \(\ldots S_{\varepsilon-1}^{\frac{1}{\mu}}\), the given algebraic expression has the following form:
\[\sum p_{m,m_1,\ldots m_{\varepsilon-1}}S^{\frac{m}{\mu}}S_1^{\frac{m_1}{\mu}}\ldots S_{\varepsilon-1}^{\frac{m_{\varepsilon-1}}{\mu}},\]
where \(m\), \(m_1\), \(\ldots m_{\varepsilon-1}\) take all combinations of the values \(0\), \(1\), \(2\), \(\ldots(\mu-1)\). Now, if the degree of the equation is \(\mu\), then replacing \(S_i^{\frac{1}{\mu}}\) by \(\omega S_i^{\frac{1}{\mu}}\) must give the same value as substituting \(\omega^rS^{\frac{1}{\mu}}\) for \(S^{\frac{1}{\mu}}\). We conclude that the expression must be specialized as follows:
\[\sum p_mS^{\frac{m}{\mu}}S_1^{\frac{mn_1}{\mu}}\ldots S_{\varepsilon-1}^{\frac{mn_{\varepsilon-1}}{\mu}}, \quad [m=0, 1, 2\ldots(\mu-1)],\]
or, if we write \(s\) in place of \(SS_1^{n_1}\ldots S_{\varepsilon-1}^{n_{\varepsilon-1}}\),
\[\sum p_ms^{\frac{m}{\mu}},\]
where obviously \(s^{\frac{1}{\mu}}\) cannot be expressed rationally in terms of the radicals of the preceding \NFolio{II}{335}groups. If we now apply the argument on pp. 234, 235, it is obvious that \(q_0=0\), \(t_1=t_2=\cdots=t_{\mu-1}=0\), and consequently that
\[p_1'^\mu s'=p_\nu^\mu s^\nu.\]

The last part of the memoir, from p. 236 on, consists only of brief notes. It appears that Abel, dissatisfied with what he had written, ceased to see it as the final version of the memoir he wanted to publish. Nevertheless, pp. 236–240 form a continuous argument that is not difficult to follow. On pp. 236, 237 it is proved that the quantities \(p_2\), \(p_3\ldots p_{\mu-1}\) are rational functions of \(s\) and the known quantities. In the last part of p. 236 the letter \(\nu\) denotes the number \(2.3\ldots(\mu-1)\); \(q_1\), \(q_2\), \(\ldots q_\nu\) are the values taken by \(q_1\), or by \(p_ms\), when the roots \(z_1\), \(z_2\), \(\ldots z_\mu\) are permuted in every possible way; \(s_1\), \(s_2\), \(\ldots s_\nu\) are the corresponding values of \(s\). It is easy to see that the quantities \(a_0\), \(a_1\), \(\ldots a_{\nu-1}\) can be expressed rationally in terms of the known quantities without \(\omega\). Pages 237–239 contain the study of the irreducible equation in \(s\); it is proved to belong to the class of equations treated in Memoir XXV, § 3 (vol. I, \Go{en-f-I-488}{p. 488}). On p. 238 the formulas
\[s_1^{\frac{1}{\mu}}=ps^{\frac{m^{n\beta}}{\mu}}\]
etc. must be supplemented by the remark, easy to prove, that we can set \(n=1\). Finally, the formulas on p. 240 give the result of the investigations for the case in which the degree is a prime number. The equations
\[s^{\frac{1}{\mu}}=A.a^{\frac{1}{\mu}}.a_1^{\frac{m^\alpha}{\mu}}.a_2^{\frac{m^{2\alpha}}{\mu}}\ldots a_{\nu-1}^{\frac{m^{(\nu-1)\alpha}}{\mu}}\]
etc. follow easily from those on p. 239. Indeed, if we put \(fs=p\), \(fs_1=p_1\), etc., we have
\[s^{\frac{1}{\mu}}=p_{\nu-1}.p_{\nu-2}^{m^\alpha}.p_{\nu-3}^{m^{2\alpha}}\ldots p^{m^{(\nu-1)\alpha}}.s^{\frac{m^{\nu\alpha}}{\mu}};\]
from this, by setting \(m^{\nu\alpha}-1=\mu.r\), we get
\[s^r=p_{\nu-1}^{-1}.p_{\nu-2}^{-m^\alpha}.p_{\nu-3}^{-m^{2\alpha}}\ldots p^{-m^{(\nu-1)\alpha}}.\]

If we now suppose, as we may, that \(r\) is not divisible by \(\mu\), we can put
\[r.r'=1+h\mu,\]
which gives
\[s^{\frac{1}{\mu}}=s^{-h}.(p_{\nu-1}^{-r'})^{\frac{1}{\mu}}.(p_{\nu-2}^{-r'})^{\frac{m^\alpha}{\mu}}.(p_{\nu-3}^{-r'})^{\frac{m^{2\alpha}}{\mu}}\ldots(p^{-r'})^{\frac{m^{(\nu-1)\alpha}}{\mu}}.\]
This gives the formula cited when we replace \(s^{-h}\), \(p_{\nu-1}^{-r'}\), \(p_{\nu-2}^{-r'}\), \(p_{\nu-3}^{-r'}\ldots p^{-r'}\) by \(A\), \(a\), \(a_1\), \(a_2\), \(\ldots a_{\nu-1}\). The quantity \(a\), being a rational function of \(s\), is a root of an equation of the same kind and of the same degree as the equation in \(s\); moreover, it is easy to see that the equation in \(a\) of degree \(\nu\) is irreducible. Consequently the quantity \(A\), or \(s^{-h}\), is a rational function of \(a\).

\NFolio{II}{336}The expression for \(z_1\) thus found satisfies, in its full generality, an irreducible equation of degree \(\mu\). It remained, then, to find the general form of the roots of Abelian equations with a single cycle of roots. Abel did work on this problem (see vol. II, \Go{en-f-II-266}{p. 266}, and p. 287 at the bottom), but it fell to Mr. Kronecker to solve it in full generality and so bring to their true conclusion Abel's investigations of the form of the roots of equations of prime degree solvable by radicals.

We interpret the formulas on pp. 241, 242 as follows. Abel denotes by \(\psi y=0\) an irreducible equation solvable by radicals. If, by the procedure of § 2, we go from the equation \(y-a_m=0\) up to the given equation, the next-to-last equation is denoted by \(\varphi(y, s)=0\), so that \(\prod\varphi(y, s)=\psi(y)\), with \(s\) the last radical that brings about an increase in degree, \(\mu\) its exponent, and \(s\), \(s'\), \(s''\), \(\ldots s^{(\mu-1)}\) its \(\mu\) values. The letter \(\varrho\) denotes an algebraic expression formed from \(\omega\) and the irrational quantities of the preceding groups, and chosen so that each of them can be expressed as a rational function of \(\varrho\) and the known quantities; this is a device Abel used on another occasion (see vol. I, \Go{en-f-I-546}{pp. 546}, 547). The irreducible equation in \(\varrho\), \(\varphi\varrho=0\), is of degree \(\nu\); \(\varrho\), \(\varrho_1\), \(\ldots\varrho_{\nu-1}\) are its roots; each of them can be expressed as a rational function of \(\varrho\). Next, \(\varphi(s, \varrho)=0\) is the two-term equation that defines \(s\); putting \(\varrho_i\) in place of \(\varrho\) gives the equation \(\varphi(s, \varrho_i)=0\), whose roots are \(s_i\), \(s_i'\), \(s_i''\), \(\ldots s_i^{(\mu-1)}\).

From now on the equation first denoted by \(\varphi(y, s)=0\) is called \(f(y, s, \varrho)=0\). As in the case of equations of prime degree, we may suppose that this equation does not contain the radicals \(s_1\), \(s_2\), \(\ldots s_{\nu-1}\); it is irreducible with respect to the quantities \(s\), \(\varrho\), \(\varrho_1\), \(\ldots\varrho_{\nu-1}\). Now, since
\[\psi(y)=\prod f(y, s, \varrho)=\prod f(y, s_1, \varrho_1)=\cdots=\prod f(y, s_{\nu-1}, \varrho_{\nu-1}),\]
we may suppose that all the equations
\[f(y, s, \varrho)=0, \quad f(y, s_1, \varrho_1)=0, \quad \ldots f(y, s_{\nu-1}, \varrho_{\nu-1})=0\]
have a common root; the equation containing all the roots common to these equations is denoted by
\[F(y, s, s_1, \ldots s_{\nu-1}, \varrho, \varrho_1, \ldots\varrho_{\nu-1})=0.\]

With this settled, Abel supposes that \(s_\varepsilon\), \(s_{\varepsilon+1}\), \(\ldots s_{\nu-1}\) can be expressed as rational functions of \(\varrho\), \(\varrho_1\), \(\ldots\varrho_{\nu-1}\) and of \(s\), \(s_1\), \(\ldots s_{\varepsilon-1}\), but that none of these last radicals can be expressed as a function of the others and of \(\varrho\), \(\varrho_1\), \(\ldots\varrho_{\nu-1}\). Under this condition he asserts that
\[F(y, s, s_1, \ldots s_{\nu-1}, \varrho, \varrho_1, \ldots\varrho_{\nu-1})\]
divides \(\psi y\) for all values of \(s\), \(s_1\), \(\ldots s_{\varepsilon-1}\), and that consequently the degree of \(\psi(y)\) is divisible by \(\mu^\varepsilon\).

To prove this, let \(\Phi(y, s, s_1, \ldots s_{\varepsilon-1})\) be the greatest common divisor of the \(\varepsilon\) functions \(f(y, s, \varrho)\), \(f(y, s_1, \varrho_1)\ldots f(y, s_{\varepsilon-1}, \varrho_{\varepsilon-1})\); then \(\Phi(y, s^{(\alpha)}, s_1^{(\beta)}, \ldots s_{\varepsilon-1}^{(\zeta)})\) will be the greatest common divisor of the functions \(f(y, s^{(\alpha)}, \varrho)\), \(f(y, s_1^{(\beta)}, \varrho_1)\), \(\ldots f(y, s_{\varepsilon-1}^{(\zeta)}, \varrho_{\varepsilon-1})\), from which we can easily conclude that \NFolio{II}{337}\[\prod^\varepsilon\Phi(y, s, s_1, \ldots s_{\varepsilon-1})=\psi(y).\]
It follows that the equation \(\Phi(y, s, s_1, \ldots s_{\varepsilon-1})=0\) is irreducible; for since the equation \(f(y, s, \varrho)=0\) is irreducible, \(\prod f(y, s, \varrho)\), or \(\psi y\), cannot have a root in common with an equation of lower degree whose coefficients are rational in \(\varrho\), as would necessarily happen if the equation \(\Phi(y, s, s_1, \ldots s_{\varepsilon-1})=0\) were reducible. Moreover, all the roots of this equation are shared with \(f(y, s_{\varepsilon+n}, \varrho_{\varepsilon+n})=0\), since \(s_{\varepsilon+n}\) is a rational function of \(s\), \(s_1\), \(\ldots s_{\varepsilon-1}\), \(\varrho\), \(\varrho_1\), \(\ldots\varrho_{\nu-1}\). So \(\Phi(y, s\ldots s_{\varepsilon-1})\) is identical to \(F(y, s\ldots s_{\nu-1}, \varrho\ldots\varrho_{\nu-1})\).

If we now give the radicals in the expression \(\varrho\) new values, and denote the corresponding value of \(s_i\) by \(S_i\), we have
\[\prod^\varepsilon\Phi(y, S, S_1, \ldots S_{\varepsilon-1})=\psi y,\]
from which we conclude that \(\Phi(y, S, S_1, \ldots S_{\varepsilon-1})\) has a common factor with one of the functions \(\Phi(y, s^{(\alpha)}, s_1^{(\beta)}, \ldots s_{\varepsilon-1}^{(\zeta)})\). This being so, the two functions are identical, and hence the quantity \(z\), or \(\Phi(\alpha, s, s_1, \ldots s_{\varepsilon-1})\), has only \(\mu^\varepsilon\) distinct values.

We must therefore say that the notes on pp. 241, 242 outline a rigorous proof of Proposition 2 on p. 222.

In this proof, moreover, we can get rid of the quantity \(\varrho\) from the start. Indeed, suppose that the same value of \(s^\mu\) corresponds to two different values of \(\varrho\); we shall have
\[\prod f(y, s, \varrho)=\prod f(y, s, \varrho_1), \quad \text{which gives} \quad f(y, s, \varrho_1)=f(y, \omega^is, \varrho).\]
Now let
\[c=\sum p_ms^m\]
be a coefficient of the function \(f(y, s, \varrho)\) and
\[c'=\sum p_m's^m\]
the corresponding coefficient of \(f(y, s, \varrho_1)\); we shall have
\[p_m'=\omega^{mi}p_m.\]
Now in one of these coefficients we can set one of the quantities \(p_m\) equal to unity. Then we have \(\omega^i=1\), and so in general \(p_m'=p_m\); with this settled, \(p_m\) can be expressed as a rational function of \(s^\mu\). The coefficients of \(f(y, s, \varrho)\) are thus rational functions of \(s\).

If, now, the degree of the given equation is \(\mu^\varepsilon\), the function \(\Phi(y, s, s_1, \ldots s_{\varepsilon-1})\) is of the first degree, from which it follows that \(y\) is an integral function, and even a symmetric one, of \(s\), \(s_1\), \(\ldots s_{\varepsilon-1}\). This is Proposition 4 on p. 223; obviously it holds only when the decomposition mentioned in Proposition 2 is impossible. The proof of this proposition is completed as in the case of equations of degree \(\mu\).

The citation of Lagrange on p. 223 no doubt points to the Traité de la résolution des équations numériques, Note XIII, where nos. 14–22 apply to equations whose degrees are prime numbers, and nos. 25–27 to \NFolio{II}{338}equations that decompose by virtue of Propositions 2 and 3. As for the equations now called primitive, Propositions 2 and 4 lead to an equation of degree
\[\frac{2.3\ldots(\mu^\alpha-2)}{(\mu^\alpha-\mu)(\mu^\alpha-\mu^2)\ldots(\mu^\alpha-\mu^{\alpha-1})},\]
which must have a root rational in the known quantities.

The formulas on p. 243 merely repeat those on the preceding pages.

\Right{Sylow.}
XIX. \emph{Fragments on elliptic functions.} Parts I and II are, we believe, fragments of the same memoir, which appears to date from the early part of 1828. Part III is related to the memoir entitled Théorèmes sur les fonctions elliptiques (vol. I, \Go{en-f-I-508}{p. 508}). For Part II, see also the note concerning p. 523 of the first volume (vol. II, \Go{en-f-II-314}{pp. 314}, 315).

XX–XXIII. \emph{Abel's letters.} On pp. 254, 255 we have printed the first three theorems exactly as we found them written in Abel's letter, though they appear to contain a few inaccuracies. After the fourth theorem we have omitted a passage that is unfinished in the original.

In Abel's letter to Legendre on pp. 272, 273 we have corrected a few obvious slips of the pen. On p. 275, where the value of \(f\left(x\frac{\omega}{\pi}\right)\) is obviously wrong and the values of \(q\) and \(p\) are interchanged, we did not think we should alter Abel's text.

\Right{Sylow.}
\PaperStart{II-table}{2}{II. Table of citations}{1}
\NFolio{II}{339}\PaperTitle{Table to help in finding citations}
\ShortRule
(Column \(A\) gives the volume and page numbers for each memoir in Holmboe's edition. Column \(B\) gives the corresponding numbers in Crelle's Journal (J. d. C.), Schumacher's Astronomische Nachrichten (A. N.), the Annales de Gergonne (A. d. G.), or the Mémoires présentés par divers Savants (S. E.). Column \(C\) gives the corresponding numbers in the present edition.)

\par\noindent{\footnotesize \begin{tabular}{llll} & \emph{A.} & \emph{B.} & \emph{C.} \\ Recherche des fonctions de deux quant. variables\(\ldots\) & I, 1--4. & J. d. C., I, 11--15. & I, 61--65. \\ Démonstr. de l'imposs. de la rés. algéb. des équations\(\ldots\) & I, 5--24. & J. d. C., I, 65--84. & I, 66--87. \\ Remarque sur le mém. N\textsuperscript{o} 4\(\ldots\) du Journ. de \emph{Crelle}. & I, 25--26. & J. d. C., I, 117--118. & I, 95--96. \\ Résolution d'un problème de mécanique & I, 27--30. & J. d. C., I, 153--157. & I, 97--101. \\ Démonstr. d'une express. de laquelle la form. binôme\(\ldots\) & I, 31--32. & J. d. C., I, 159--160. & I, 102--103. \\ Sur l'intégration de la form. différentielle \(\frac{\varrho dx}{\sqrt{R}}\ldots\) & I, 33--65. & J. d. C., I, 185--221. & I, 104--144. \\ Recherches sur la série \(1+\frac{m}{1}x+\frac{m(m-1)}{1.2}x^2+\cdots\) & I, 66--92. & J. d. C., I, 311--339. & I, 219--250. \\ Sur quelques intégrales définies & I, 93--102. & J. d. C., II, 22--30. & I, 251--262. \\ Sur les fonctions\(\ldots\) \(\varphi x+\varphi y=\psi(xfy+yfx)\) & I, 103--110. & J. d. C., II, 386--394. & I, 389--398. \\ Note sur un mémoire de M. \emph{L. Olivier}\(\ldots\) & I, 111--113. & J. d. C., III, 79--81. & I, 399--402. \\ Mémoire sur une classe particulière d'équations\(\ldots\) & I, 114--140. & J. d. C., IV, 131--156. & I, 478--507. \\ Recherches sur les fonctions elliptiques & I, 141--252. & J. d. C., II, 101--181. & I, 263--388. \\ & & J. d. C, III, 160--190. & \\ Solution d'un problème\(\ldots\) concernant la transf.\(\ldots\) & I, 253--274. & A. N., VI, 365--388. & I, 403--428. \\ Addition au mémoire précédent & I, 275--287. & A. N., VII, 33--44. & I, 429--443. \\ Remarques sur quelques propriétés générales\(\ldots\) & I, 288--298. & J. d. C., III, 313--323. & I, 444--456. \\ Note sur quelques formules elliptiques & I, 299--308. & J. d. C., IV, 85--93. & I, 467--477. \\ Sur le nombre des transformations différentes\(\ldots\) & I, 309--316. & J. d. C., III, 394--401. & I, 457--465. \\ Théorème général sur la transformation\(\ldots\) & I, 317. & J. d. C., III, 402. & I, 466. \\ Théorèmes sur les fonctions elliptiques & I, 318--323. & J. d. C., IV, 194--199. & I, 508--514. \\ Démonstration d'une propriété générale\(\ldots\) & I, 324--325. & J. d. C., IV, 200--201. & I, 515--517. \\ Précis d'une théorie des fonctions elliptiques & I, 326--408. & J. d. C., IV, 236--277. & I, 518--609. \\ & & 309--348. & \\ Mémoire sur une propriété générale\(\ldots\) & & S. E., VII, 176--264. & I, 145--211. \\ Recherche de la quant. qui satisfait\(\ldots\) à deux équ.\(\ldots\) & & A. d. G., XVII, & I, 212--218. \\ & & 204--213. & \\ Théorèmes et Problèmes & & J. d. C., II, 286; III, 212. & I, 618--619. \end{tabular}}\par
\NFolio{II}{340}\Head{TABLE TO HELP IN FINDING CITATIONS.}
\ShortRule
(Column \(A\) gives the volume and page numbers for each memoir in Holmboe's edition. Column \(C\) gives the corresponding numbers in the present edition).

\par\noindent{\footnotesize \begin{tabular}{lll} & \emph{A.} & \emph{C.} \\ Sur les maximums et minimums des intégrales aux différences & II, 1--8. & \\ Sur les conditions nécessaires pour que l'intégrale finie\(\ldots\) & II, 9--13. & \\ De la fonction transcendante \(\sum\frac{1}{x}\) & II, 14--29. & \\ Les fonctions transcendantes \(\sum\frac{1}{a^2}\), \(\sum\frac{1}{a^3}\ldots\) & II, 30--34. & II, 1--6. \\ Sur l'intégrale définie \(\int_0^1x^{a-1}(1-x)^{c-1}\left(l\frac{1}{x}\right)^{\alpha-1}dx\) & II, 35--40. & II, 7--13. \\ Sommation de la série \(y=\varphi(0)+\varphi(1)x+\cdots+\varphi(n)x^n\ldots\) & II, 41--44. & II, 14--18. \\ L'intégrale finie \(\sum^n\varphi x\) exprimée par une intégrale définie simple & II, 45--50. & I, 34--39. \\ Propriétés remarquables de la fonction \(y=\varphi x\ldots\) & II, 51--53. & II, 40--42. \\ Sur une propriété remarquable d'une classe très étendue de fonct. & II, 54--57. & II, 43--46. \\ Extension de la théorie précédente & II, 58--65. & II, 47--54. \\ Sur la comparaison des fonctions transcendantes & II, 66--76. & II, 55--66. \\ Sur les fonctions génératrices et leurs déterminantes & II, 77--88. & II, 67--81. \\ Sur quelques intégrales définies & II, 89--92. & II, 82--86. \\ Théorie des transcendantes elliptiques & II, 93--184. & II, 87--188. \\ Sur la résolution algébrique des équations & II, 185--209. & II, 217--243. \\ Démonstration de quelques formules elliptiques & II, 210--212. & II, 194--196. \\ Méthode générale pour trouver des fonctions\(\ldots\) & II, 213--221. & I, 1--10. \\ Solution de quelques problèmes à l'aide d'intégrales définies & II, 222--228. & I, 18--25. \\ Sur l'équation différentielle \(dy+(p+qy+ry^2)dx=0\ldots\) & II, 229--235. & II, 19--25. \\ Sur l'équation différentielle \((y+s)dy+(p+qy+ry^2)dx=0\ldots\) & II, 236--245. & II, 26--35. \\ Détermination d'une fonction & II, 246--248. & II, 36--39. \\ Note sur la fonction \(\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots\) & II, 249--252. & II, 189--193. \end{tabular}}\par
\PaperStart{II-errata}{2}{II. Errata of volume II}{1}
\begingroup\sloppy
\NFolio{II}{341}\PaperTitle{Errata of volume II}
\ShortRule
\Ours{The corrections of this list are carried out in the English text. The list itself stands in the French text.}

\par\endgroup

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{French–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{French–English glossary}
\noindent Each entry leads to a page of the print on which the term stands, in both texts. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, the word stands in parentheses.\par\smallskip
\noindent The translation keeps the words of the time where they carry a thought of their own: the integral function, the finite integral, the imaginary quantity, and above all the elliptic function, which for Abel, as for Legendre, mostly means the integral.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{French term}English equivalent\hfill
\makebox[.082\linewidth][r]{French}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4.4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{french}{\Go{fr-f-#4}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{fr-f-#4}{\PageFor{fr-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4.4pt\Rule\end{minipage}\par\penalty0}

\TermRow{1}{abscisse, ordonnée}{abscissa, ordinate}{I-11}{I, p.~11}
\TermRow{2}{avoir lieu}{to hold}{I-103}{I, p.~103. Of an equation or a theorem.}
\TermRow{3}{cela posé}{with this settled}{I-31}{I, p.~31. Abel's signal that everything is ready and the proof begins.}
\TermRow{4}{complément (d'un module)}{complement (of a modulus)}{I-467}{I, p.~467. \Go{ref-4}{[4] Cayley}, p.~182 (\emph{complementary modulus}). The moduli $c$ and $\sqrt{1-c^2}$.}
\TermRow{5}{déterminante (fonction)}{determining function}{II-67}{II, p.~67. \Go{ref-13}{[13] Widder}, ch.~II. Volume II, paper XI: if $\varphi(x,y,z\ldots)=\int e^{xu+yv+zp+\cdots}f(u,v,p\ldots)du\,dv\,dp\ldots$, then $\varphi$ is the generating function of $f$, and $f$ the determining function of $\varphi$. In the case of one variable it is the Laplace transformation of today.}
\TermRow{6}{différence finie}{finite difference}{II-37}{II, p.~37. \Go{ref-11}{[11] Boole, \emph{Differences}}, p.~4}
\TermRow{7}{différentielle complète}{exact differential}{I-258}{I, p.~258. \Go{ref-12}{[12] Boole, \emph{Equations}}, p.~112}
\TermRow{8}{diviser la lemniscate}{to divide the lemniscate}{I-314}{I, p.~314. \Go{ref-6}{[6] Greenhill}, p.~33}
\TermRow{9}{division (de l'arc, de la circonférence)}{division (of the arc, of the circle)}{II-261}{II, p.~261. \Go{ref-4}{[4] Cayley}, p.~251. The division of the elliptic functions leads from $\varphi(m\alpha)$ back to $\varphi(\alpha)$.}
\TermRow{10}{équation auxiliaire}{auxiliary equation}{II-223}{II, p.~223. \Go{ref-3}{[3] Netto}, p.~272}
\TermRow{11}{équation de condition}{equation of condition}{I-120}{I, p.~120. A condition in the form of an equation.}
\TermRow{12}{équation générale}{general equation}{I-28}{I, p.~28. \Go{ref-2}{[2] Dickson}, p.~33; \Go{ref-1}{[1] Smith}, p.~264. An equation whose coefficients are independent quantities.}
\TermRow{13}{équation irréductible}{irreducible equation}{I-86}{I, p.~86. \Go{ref-2}{[2] Dickson}, p.~46; \Go{ref-3}{[3] Netto}, p.~177}
\TermRow{14}{équation modulaire}{modular equation}{I-527}{I, p.~527. \Go{ref-4}{[4] Cayley}, p.~167. The equation between a modulus and the modulus transformed from it.}
\TermRow{15}{exprimer rationnellement}{to express rationally}{I-72}{I, p.~72. \Go{ref-3}{[3] Netto}, p.~204}
\TermRow{16}{facteur (qui rend intégrable)}{factor (that makes integrable)}{II-25}{II, p.~25. \Go{ref-12}{[12] Boole, \emph{Equations}}, p.~201 (\emph{integrating factor})}
\TermRow{17}{fonction algébrique}{algebraic function}{I-18}{I, p.~18. \Go{ref-7}{[7] Baker}, p.~32. An algebraic function is explicit where Abel speaks of the solution of equations; in the papers on integrals it is any root of an equation with rational coefficients.}
\TermRow{18}{fonction complète}{complete function}{I-431}{I, p.~431. \Go{ref-4}{[4] Cayley}, p.~136. The value of an elliptic integral of the first or second kind between the limits 0 and 1.}
\TermRow{19}{fonction continue}{continuous function}{I-97}{I, p.~97. \Go{ref-1}{[1] Smith}, p.~287}
\TermRow{20}{fonction elliptique}{elliptic function}{I-257}{I, p.~257. \Go{ref-4}{[4] Cayley}, p.~172. Legendre's word, and mostly in his sense: the integrals. What is called an elliptic function today is in Abel “the inverse function of the first kind”, $\varphi\alpha$ or $\lambda\theta$.}
\TermRow{21}{fonction entière}{integral function}{I-44}{I, p.~44. \Go{ref-3}{[3] Netto}, p.~61 (\emph{rational integral function}). A polynomial. The word has nothing to do with the entire functions of today.}
\TermRow{22}{fonction génératrice}{generating function}{II-67}{II, p.~67. \Go{ref-11}{[11] Boole, \emph{Differences}}, p.~15. See “déterminante”.}
\TermRow{23}{fonction inverse}{inverse function}{I-63}{I, p.~63. \Go{ref-5}{[5] Hancock}, p.~173}
\TermRow{24}{fonction rationnelle}{rational function}{I-28}{I, p.~28. \Go{ref-1}{[1] Smith}, p.~264}
\TermRow{25}{fonction symétrique}{symmetric function}{I-31}{I, p.~31. \Go{ref-1}{[1] Smith}, p.~264}
\TermRow{26}{fonction transcendante, transcendante}{transcendental function}{I-145}{I, p.~145. \Go{ref-5}{[5] Hancock}, p.~373}
\TermRow{27}{formule binôme, formule du binôme}{binomial formula}{II-257}{II, p.~257. \Go{ref-1}{[1] Smith}, p.~66 (\emph{binomial theorem})}
\TermRow{28}{fraction continue}{continued fraction}{I-118}{I, p.~118. \Go{ref-10}{[10] Mathews}, p.~81}
\TermRow{29}{géomètre}{mathematician}{I-28}{I, p.~28. The ordinary French word of the time for a mathematician.}
\TermRow{30}{intégrale complète}{complete integral}{I-377}{I, p.~377. \Go{ref-12}{[12] Boole, \emph{Equations}}, p.~94}
\TermRow{31}{intégrale définie}{definite integral}{I-11}{I, p.~11. \Go{ref-8}{[8] Goursat}, p.~140}
\TermRow{32}{intégrale finie}{finite integral}{I-21}{I, p.~21. \Go{ref-11}{[11] Boole, \emph{Differences}}, p.~62 (\emph{finite integration}). The inverse of the finite difference: a sum, written $\sum\varphi x$.}
\TermRow{33}{isochrone}{isochrone}{I-16}{I, p.~16. \Go{ref-1}{[1] Smith}, p.~661. The curve down which a body takes the same time from every point.}
\TermRow{34}{logarithme hyperbolique}{hyperbolic logarithm}{I-399}{I, p.~399. \Go{ref-4}{[4] Cayley}, p.~43. The natural logarithm.}
\TermRow{35}{membre (premier, second)}{left-hand side, right-hand side}{I-33}{I, p.~33}
\TermRow{36}{module (d'une fonction elliptique)}{modulus}{I-363}{I, p.~363. \Go{ref-4}{[4] Cayley}, p.~168. The quantity $c$, or $c$ and $e$, under the root.}
\TermRow{37}{module (d'une quantité imaginaire)}{modulus}{I-426}{I, p.~426. \Go{ref-9}{[9] Whittaker and Watson}, p.~8. The absolute value of a complex number.}
\TermRow{38}{moins élevé (degré)}{lower (degree)}{I-69}{I, p.~69}
\TermRow{39}{multiplication complexe}{complex multiplication}{II-316}{II, p.~316. \Go{ref-6}{[6] Greenhill}, p.~203. The editors' word, not Abel's.}
\TermRow{40}{nombres premiers entre eux}{relatively prime numbers}{I-168}{I, p.~168. \Go{ref-2}{[2] Dickson}, p.~78}
\TermRow{41}{paramètre et argument, permutation du}{interchange of parameter and argument}{II-283}{II, p.~283. \Go{ref-5}{[5] Hancock}, p.~420. The editors' words for the law that connects $\Pi(x,a)$ and $\Pi(a,x)$.}
\TermRow{42}{période, périodique}{period, periodic}{I-76}{I, p.~76. \Go{ref-5}{[5] Hancock}, p.~173 (\emph{doubly periodic})}
\TermRow{43}{permutation}{permutation}{I-75}{I, p.~75. \Go{ref-1}{[1] Smith}, p.~280}
\TermRow{44}{première, seconde, troisième espèce}{first, second, third kind}{I-264}{I, p.~264. \Go{ref-5}{[5] Hancock}, p.~187}
\TermRow{45}{quantité imaginaire}{imaginary quantity}{I-266}{I, p.~266. A complex number in the language of today.}
\TermRow{46}{racine de l'unité}{root of unity}{I-70}{I, p.~70. \Go{ref-2}{[2] Dickson}, p.~43}
\TermRow{47}{racine primitive}{primitive root}{I-310}{I, p.~310. \Go{ref-10}{[10] Mathews}, p.~19}
\TermRow{48}{réduire, réductible, réduction}{to reduce, reducible, reduction}{I-42}{I, p.~42. \Go{ref-8}{[8] Goursat}, p.~226. Of integrals.}
\TermRow{49}{règle et compas}{ruler and compass}{I-314}{I, p.~314}
\TermRow{50}{résolution algébrique}{algebraic solution}{I-265}{I, p.~265. \Go{ref-2}{[2] Dickson}, p.~78. Solving an equation by radicals.}
\TermRow{51}{résoluble algébriquement}{algebraically solvable}{I-28}{I, p.~28. \Go{ref-2}{[2] Dickson}, p.~44; \Go{ref-3}{[3] Netto}, p.~290}
\TermRow{52}{résoluble par radicaux}{solvable by radicals}{I-28}{I, p.~28. \Go{ref-2}{[2] Dickson}, p.~33}
\TermRow{53}{série convergente, divergente}{convergent, divergent series}{I-219}{I, p.~219. \Go{ref-1}{[1] Smith}, p.~288}
\TermRow{54}{suivant les puissances ascendantes, descendantes}{in ascending, descending powers}{I-154}{I, p.~154. \Go{ref-8}{[8] Goursat}, p.~93}
\TermRow{55}{transformation}{transformation}{I-363}{I, p.~363. \Go{ref-4}{[4] Cayley}, p.~167}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the notation of the print. The entries below explain the signs that recur or have gone out of use and give today's form. The links on the right open the printed page on which the sign stands.\par
\Subhead{Conventions of this edition}
\noindent A full stop between factors is a sign of multiplication: \(1.2.3\), \(\varphi x.\psi x\). The argument of a function stands without brackets: \(\varphi x\), \(f\alpha\), \(\Gamma m\). The numbers of the formulas stand on the left, as in the print. Words that the print sets in italics, names among them, are in italics in the French text; the translation keeps the italics of emphasis and sets names in roman type. The notes at the foot of the page, which have stars in the print, are numbered through each paper. A small circle marks a \Go{misprints}{misprint of the original}. Decimal fractions have a comma, in the translation as well. The spelling is that of the print (\emph{coefficiens}, \emph{différens}).\par
\Subhead{Analysis}
\KSym{I}{22}{\(\displaystyle\int_0^{\frac{1}{0}}\)}{The upper limit \(\frac{1}{0}\) is infinity.}
\KSym{I}{97}{\(\displaystyle\int_\alpha^\beta\)}{The integral from \(\alpha\) to \(\beta\). The notation was new; Abel explains it here. In other papers he writes the limits as equations beside the formula, \((x=x',\ x=x'')\).}
\KSym{I}{34}{\(\sum\varphi x,\quad\sum^n\varphi x\)}{The finite integral of \(\varphi x\), a function whose finite difference is \(\varphi x\), and the \(n\)th finite integral. For the step \(1\): \(\sum\varphi(x+1)-\sum\varphi x=\varphi x\).}
\KSym{I}{34}{\(\Delta\)}{The finite difference: \(\Delta\varphi x=\varphi(x+1)-\varphi x\) when \(\Delta x=1\). From paper XIX on the letter also stands for the root under an elliptic integral, see below.}
\KSym{I}{35}{ɔ:}{“That is”, an old sign of Danish and Norwegian print. The paper is translated from the Norwegian.}
\KSym{I}{12}{\(\Gamma m\)}{Legendre's function: \(\Gamma(m+1)=m\Gamma m\), \(\Gamma(1)=1\).}
\KSym{I}{27}{in inf.}{\emph{In infinitum}: the series goes on without end.}
\KSym{II}{200}{\(\log^m n\)}{The logarithm taken \(m\) times in succession, not a power.}
\KSym{II}{67}{\(\mathrm{fg}\,f,\quad\mathrm{D}\varphi\)}{The generating function of \(f\) and the determining function of \(\varphi\): \(\varphi(x)=\int e^{xu}f(u)\,du\) gives \(\varphi=\mathrm{fg}\,f\) and \(f=\mathrm{D}\varphi\).}
\KSym{I}{227}{\(i\)}{\(\sqrt{-1}\). In the paper on the binomial series the editors have put \(i\) in place of \(\sqrt{-1}\), as they say in a note.}
\Subhead{Algebra}
\KSym{I}{480}{\(\theta\theta x,\quad\theta^2x,\quad\theta^nx\)}{The function \(\theta\) applied twice, \(n\) times. With a function such as \(\varphi\), \(f\) or \(F\) of the elliptic papers, \(\varphi^2\alpha\) is the square \((\varphi\alpha)^2\).}
\KSym{I}{161}{\(hR\)}{The highest exponent of \(x\) in the expansion of \(R\) in descending powers of \(x\); today the degree of \(R\) at infinity.}
\KSym{I}{191}{\(EA,\quad\varepsilon A\)}{The greatest integer contained in the number \(A\), today \(\lfloor A\rfloor\), and the remainder: \(A=EA+\varepsilon A\). The posthumous papers write \(E(n)\) and \(R(n)\) (\Go{en-f-II-327}{II, p.~327}).}
\KSym{I}{154}{\(\Pi F_1x\)}{The coefficient of \(\frac{1}{x}\) in the expansion of \(F_1x\) in descending powers of \(x\): up to its sign, the residue at infinity.}
\Subhead{Elliptic functions}
\KSym{I}{264}{\(\varphi\alpha,\quad f\alpha,\quad F\alpha\)}{The inverse function \(x=\varphi\alpha\) of the integral \(\alpha=\int_0\frac{dx}{\sqrt{(1-c^2x^2)(1+e^2x^2)}}\), with \(f\alpha=\sqrt{1-c^2\varphi^2\alpha}\) and \(F\alpha=\sqrt{1+e^2\varphi^2\alpha}\). They are the \(\mathrm{sn}\), \(\mathrm{cn}\) and \(\mathrm{dn}\) of today in another scale: \(\varphi\alpha=\frac{1}{c}\,\mathrm{sn}(c\alpha)\) with the modulus \(k\) given by \(k^2=-\frac{e^2}{c^2}\).}
\KSym{I}{266}{\(\omega,\quad\varpi\)}{In the \emph{Recherches}: \(\frac{\omega}{2}\) and \(\frac{\varpi}{2}\) are the values of the integral of \(\varphi\alpha\) from \(0\) to \(\frac{1}{c}\), and of the one with \(c\) and \(e\) exchanged from \(0\) to \(\frac{1}{e}\). The function \(\varphi\alpha\) has the periods \(2\omega\), \(2\varpi i\) and \(\omega+\varpi i\) (\Go{en-f-I-271}{I, p.~271}).}
\KSym{I}{404}{\(\lambda\theta,\quad\Delta\theta\)}{In the papers from 1828 on: the inverse function \(x=\lambda\theta\) of \(\theta=\int_0\frac{dx}{\sqrt{(1-c^2x^2)(1-e^2x^2)}}\), and the root as a function of \(\theta\). In the \emph{Précis} (\Go{en-f-I-520}{I, p.~520}) one of the two quantities is \(1\), and \(\lambda\theta=\mathrm{sn}\,\theta\) for the modulus \(c\).}
\KSym{I}{518}{\(\Delta(x,c),\quad\varpi(x,c),\quad\varpi_0(x,c)\)}{\(\pm\sqrt{(1-x^2)(1-c^2x^2)}\), and the integrals of \(\frac{dx}{\Delta(x,c)}\) and \(\frac{x^2dx}{\Delta(x,c)}\): the elliptic functions of the first and the second kind.}
\KSym{I}{519}{\(\Pi(x,c,a)\)}{The elliptic function of the third kind with the modulus \(c\) and the parameter \(a\): \(\int\frac{dx}{\left(1-\frac{x^2}{a^2}\right)\Delta(x,c)}\).}
\KSym{I}{257}{\(F^1(c),\quad E^1(c)\)}{Legendre's complete functions of the first and the second kind, today \(K(c)\) and \(E(c)\). When \(c\) is the modulus, \(b\) is its complement: \(b^2=1-c^2\).}
\KSym{I}{463}{\(q\)}{\(e^{-\frac{\varpi}{\omega}\pi}\), Jacobi's \(q\).}
\KSym{II}{189}{\(\psi x\)}{In paper XIV of volume~II: \(\psi x=x+\frac{x^2}{2^2}+\frac{x^3}{3^2}+\cdots\), today the dilogarithm \(\mathrm{Li}_2(x)\).}

\clearpage\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\noindent The French text follows the print of 1881, misprints included. A small circle in the text marks a misprint or a slip and leads to this list. The translation gives the corrected reading. Where the note says ``errata of 1881'', the correction is from the editors' own lists (\Go{fr-f-I-620}{I, p.~620} and \Go{fr-f-II-341}{II, p.~341}). Capitals of titles often stand without their accents in the print (EQUATION, PRECIS, MECANIQUE); that is not listed.\par\smallskip
\noindent Three formulas of the letter to Legendre (\Go{fr-f-II-275}{II, p.~275}) are wrong in the original too, as the editors say in their notes (II, p.~338). They left them as they are, and so do both our texts.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.10\linewidth][l]{Page}\makebox[.29\linewidth][l]{Print}\makebox[.28\linewidth][l]{Read}\hfill\makebox[.31\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{M0003}{I}{15}{soit proportionel à}{soit proportionnel à}{from proportion, with nn like rationnel; the word stands only here in the two volumes}
\Mis{M0008}{I}{29}{$R$, $q$, $q_1$ et $q_{m-1}$}{$R$, $q$, $q_1$ etc. $q_{m-1}$}{all the coefficients $q$, $q_1$, $q_2\ldots q_{m-1}$ are meant; the page has “$q_2=0$ etc. $q_{m-1}=0$”}
\Mis{M0010}{I}{31}{une fonction rationnelle $y_1$, $y_2$}{une fonction rationnelle de $y_1$, $y_2$}{“de” was lost at the turn of the line; the line before has “une fonction rationnelle de $a$, $b$”}
\Mis{M0014}{I}{45}{$\psi\frac{\varphi'}{\varphi}+f'$}{$\psi\frac{\varphi'}{\varphi}+\psi f'$}{corrected by the editors, II, p. 292; by p. 44 $\psi$ multiplies $f'$ too, in all four places on the page}
\Mis{M0015}{I}{47}{$\int e^{fx}x^{p-p'-2}dx.$}{$\int e^{fx}x^{p-p'-2}dx$}{the right member goes on in the next line; formula (3), p. 46, has no full stop there}
\Mis{E050}{I}{50}{$=\alpha\int\frac{da}{\sqrt{(1-a^2)(1-\alpha a^2)}}$}{$=-\alpha\int\frac{da}{\sqrt{(1-a^2)(1-\alpha a^2)}}$}{errata of 1881}
\Mis{E050b}{I}{50}{$=\alpha\int\frac{d\psi}{\sqrt{1-\alpha\sin^2\psi}}$}{$=-\alpha\int\frac{d\psi}{\sqrt{1-\alpha\sin^2\psi}}$}{errata of 1881}
\Mis{M0019}{I}{54}{$\int\frac{da}{(a+1)\sqrt{a^2-1}}=-\sqrt{\frac{a-1}{a+1}}$}{$\int\frac{da}{(a+1)\sqrt{a^2-1}}=\sqrt{\frac{a-1}{a+1}}$}{the derivative of $\sqrt{\frac{a-1}{a+1}}$ is $+\frac{1}{(a+1)\sqrt{a^2-1}}$}
\Mis{M0022}{I}{56}{$k^{2n}=-1$}{$k^{(2n)}=-1$}{it is the coefficient of $x^{2n}$ in $\psi x=1-x^{2n}$, not a power of $k$}
\Mis{M0025}{I}{57}{$-2\int_0^1(1-x^{2n})x^{2p}dx$}{$-2\int_0^1(1-x^{2n})^mx^{2p}dx$}{the left member has the exponent $m$}
\Mis{M0029}{I}{67}{$x'$, $x''$ $x'''\ldots$}{$x'$, $x''$, $x'''\ldots$}{the comma is missing; the page has $f(x',x'',x'''\ldots)$ with both commas}
\Mis{M0030}{I}{72}{séparement}{séparément}{séparément elsewhere in the book}
\Mis{M0031}{I}{75}{entre elle les racines}{entre elles les racines}{the pronoun stands for les racines; the title of § III has “échange entre elles les quantités”}
\Mis{M0033}{I}{79}{qui ne différent que par le signe}{qui ne diffèrent que par le signe}{it is the verb différer; diffèrent in II, p. 183}
\Mis{U0034}{I}{85}{$\alpha+\beta\sqrt{s^2}=a+\beta s$}{$\alpha+\beta\sqrt{s^2}=\alpha+\beta s$}{a Latin $a$ for $\alpha$; the left member has $\alpha$}
\Mis{M0035}{I}{86}{consideré}{considéré}{considéré elsewhere in the book}
\Mis{M0039}{I}{89}{entraine}{entraîne}{entraîne elsewhere in the book}
\Mis{M0040}{I}{91}{et qui ont les $m$ valeurs}{et qui a les $m$ valeurs}{the subject is une équation du degré $m$; coefficients have no roots}
\Mis{M0044}{I}{98}{$\Gamma(a+\beta)$}{$\Gamma(\alpha+\beta)$}{a Latin $a$ for $\alpha$; with $\beta=1-n$ the next formula has $\Gamma(\alpha+1-n)$}
\Mis{M0046}{I}{101}{$\int_0^x\frac{\varphi_0a.da}{\sqrt{a-x}}$}{$\int_0^x\frac{\varphi_0a.da}{\sqrt{x-a}}$}{p. 99 has $(x-a)^{1-n}$, here with $n=\frac{1}{2}$; so in all the integrals for $\pi s$ on the page}
\Mis{M0051}{I}{103}{$\alpha(a-2\beta)\beta^{m-1}$}{$\alpha(\alpha-2\beta)\beta^{m-1}$}{a Latin $a$ for $\alpha$; the first formula of the page has $\alpha(\alpha-2\beta)$}
\Mis{M0057}{I}{119}{7}{7.}{number of the section; the other numbers of the memoir have the full stop}
\Mis{M0058}{I}{121}{$p_1^2N-q_2R_1=1$}{$p_1^2N-q^2R_1=1$}{it is equation (7), p. 107}
\Mis{M0060}{I}{124}{$\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}\frac{z_{m-1}}{z_{m-1}'},$}{$\frac{r_m+\sqrt{R}}{r_m-\sqrt{R}}\frac{z_{m-1}}{z_{m-1}'}.$}{the sentence is complete; a new paragraph follows}
\Mis{L01}{I}{136}{$\ldots+\frac{1}{2\mu+\frac{1}{2r}}$}{$\ldots+\frac{1}{2\mu}$}{the fraction for $y$ ends with $2\mu_{m-1}=2\mu$; with one term more $\varrho$ would not be an integral function}
\Mis{M0061}{I}{140}{les quantités, $\alpha$, $\beta$, $\gamma$, $\delta$, $\varepsilon$}{les quantités $\alpha$, $\beta$, $\gamma$, $\delta$}{$R=x^4+\alpha x^3+\beta x^2+\gamma x+\delta$ has only these four coefficients}
\Mis{L02}{I}{143}{$-\frac12\sqrt{a^2+8b}$, $3a+\sqrt{a^2+8b}$, and twice $a-\sqrt{a^2+8b}$}{$\mp\frac12\sqrt{a^2+8b}$, $3a\pm\sqrt{a^2+8b}$, $a\mp\sqrt{a^2+8b}$}{the double sign of the lines before is lost; the example $a=0$, $b=\frac12$ takes the lower sign}
\Mis{M0063}{I}{145}{developpé}{développé}{développé elsewhere in the book}
\Mis{M0066}{I}{149}{$a$, $a'$ $a''\ldots$}{$a$, $a'$, $a''\ldots$}{the comma is missing; the same list has it two lines below}
\Mis{D0068}{I}{154}{$\frac{1}{a-x}$}{$\frac{1}{\alpha-x}$}{errata of 1881; a Latin $a$ for $\alpha$; it is the fraction in (28), developed in powers of $\alpha$}
\Mis{M0072}{I}{161}{$a$, $a'$ $a''$, etc.}{$a$, $a'$, $a''$, etc.}{the comma is missing; the same list has it at the beginning of the paragraph}
\Mis{M0074}{I}{163}{$hy'=hy''=\cdots=hy^{(m)}$}{$hy'=hy''=\cdots=hy^{(\mu')}$}{errata of 1881; p. 164 proves it for $\mu'$ of these quantities}
\Mis{M0078}{I}{167}{$t_{n-\beta'-1}y^{(n-\beta'-1)}$}{$t_{n-\beta'-1}y^{n-\beta'-1}$}{a power of $y$; it is $f_1(x,y)$ of (58), p. 166}
\Mis{M0081}{I}{170}{ledit nombre se réduit}{ledit membre se réduit}{it is the second membre of the equation, whose terms vanish; no number has been named}
\Mis{M0082}{I}{171}{$\frac{d^k\theta y_1}{dx_1^k}=0$}{$\frac{d^{k-1}\theta y_1}{dx_1^{k-1}}=0$}{(73) replaces $k$ equal equations: $\theta y_1=0$ and the derivatives of order $1$ to $k-1$}
\Mis{M0084}{I}{175}{$+(\varphi(k^{(m-1)}+2)+\cdots$}{$+\varphi(k^{(m-1)}+2)+\cdots$}{the bracket is never closed; the same sum five lines above has none}
\Mis{L03}{I}{182}{$\theta_1$, $\theta_2$, $\theta_3$, $\theta_4$}{$\theta_1$, $\theta_2$, $\theta_3$}{each $\theta$ of (103) joins two neighbouring $\varrho$, and there are four of these}
\Mis{L04}{I}{183}{$\theta_1$, $\theta_2$, $\theta_3$, $\theta_4$}{$\theta_1$, $\theta_2$, $\theta_3$}{only three, as on p. 182}
\Mis{M0103}{I}{185}{$f(11)+11.\frac{4}{5}$}{$f(11)+11.\frac{4}{3}$}{errata of 1881; $\frac{m'}{\mu'}=\frac{4}{3}$, p. 181; only this gives the value $13\theta+85$ printed below}
\Mis{M0107}{I}{190}{$y_1$, $y_2$, $\ldots y^\mu$}{$y_1$, $y_2$, $\ldots y_\mu$}{$\mu$ is the index of the last of these quantities; $\theta y_\mu=0$ two lines above}
\Mis{U0111}{I}{192}{$\varepsilon\frac{\pi\mu_m-a_m}{n}$}{$\varepsilon\frac{\pi\mu_m-\alpha_m}{n}$}{errata of 1881; a Latin $a$ for $\alpha$; (145) has the same fraction with $\alpha_m$}
\Mis{M0110}{I}{192}{$r_1^{k_{1,\pi}}r_1^{k_{2,\pi}}r_3^{k_{3,\pi}}$}{$r_1^{k_{1,\pi}}r_2^{k_{2,\pi}}r_3^{k_{3,\pi}}$}{it is the product in (146)}
\Mis{M0113}{I}{193}{$r_2^{\frac{m\mu_2}{n}}\ldots r^{\frac{m\mu_\varepsilon}{n}}$}{$r_2^{\frac{m\mu_2}{n}}\ldots r_\varepsilon^{\frac{m\mu_\varepsilon}{n}}$}{the last factor belongs to $r_\varepsilon$, as in (155) and (156) just below}
\Mis{M0116}{I}{195}{$n\delta_{2,\pi}-n\theta_2+\varrho\mu_2-\alpha_2$}{$n\delta_{2,\varrho}-n\theta_2+\varrho\mu_2-\alpha_2$}{(165) is used with $\pi=\varrho$; the bracket before it has $\delta_{1,\varrho}$}
\Mis{M0118}{I}{200}{$a$, $a'$ $a''$, $\ldots$}{$a$, $a'$, $a''$, $\ldots$}{the comma is missing; the same list has it at the top of the page}
\Mis{XI_202}{I}{202}{$\theta x_1=\omega_1^{t_1-t}\theta_1x_1$}{$\theta x_1=\omega_1^{t-t_1}\theta_1x_1$}{$\omega_1=\omega^{-e_1}$ by (178); the same slip of sign runs through the page, to (195)}
\Mis{M0120}{I}{202}{qui, $\ldots$ auront les $\alpha$ valeurs}{qui, $\ldots$ aura les $\alpha$ valeurs}{the subject is une fonction entière de $x$}
\Mis{M0121}{I}{202}{$\theta(x,m)=\omega^{tm}\theta xR^{(t)}+\cdots$}{$\theta'(x,m)=\omega^{tm}\theta xR^{(t)}+\cdots$}{the line above announces $\theta'(x,m)$; for $m=0$ it is (192)}
\Mis{M0124}{I}{203}{$\sum\frac{f\beta}{f_2\beta}$}{$\sum\frac{f\beta}{f_2'\beta}$}{it is (200) with $\nu=1$; besides, $f_2\beta=0$}
\Mis{D0125}{I}{206}{$\sqrt{(\varepsilon_1\beta+\delta_1)(\varepsilon_0x_1+\delta_1)}$}{$\sqrt{(\varepsilon_1\beta+\delta_1)(\varepsilon_0x_1+\delta_0)}$}{$\varphi_0x=\varepsilon_0x+\delta_0$; the numerator has the same root with $\delta_0$}
\Mis{L05}{I}{207}{$z=\frac{(x_2\sqrt{\varphi x_1}\pm x_1\sqrt{\varphi x_2})^2\ldots}{\ldots}$}{$z=\frac{(x_2\sqrt{\varphi x_1}\mp x_1\sqrt{\varphi x_2})^2\ldots}{\ldots}$}{by the value of $z_1$ above, with $\omega_2=\pm1$, the sign is opposite to that of $\psi x_2$}
\Mis{M0130}{I}{210}{$\omega^m\log\theta'(x,1)+\omega^{2m}\log\theta'(x,2)$}{$\omega^{-m}\log\theta'(x,1)+\omega^{-2m}\log\theta'(x,2)$}{by (161) and (185); the formulas after it, here and on p. 211, carry the same slip of sign}
\Mis{XI_210}{I}{210}{$\omega\log(F_1x)+\omega^2\log(F_2x)$}{$\omega^2\log(F_1x)+\omega\log(F_2x)$}{by (185) with $m=1$, $\omega^{-1}=\omega^2$; so too in the bracket with $F_1\beta$, $F_2\beta$}
\Mis{XI_211}{I}{211}{$\omega^2\log(F_1x)+\omega\log(F_2x)$}{$\omega\log(F_1x)+\omega^2\log(F_2x)$}{by (185) with $m=2$, $\omega^{-2}=\omega$; so too in the bracket with $F_1\beta$, $F_2\beta$}
\Mis{L06}{I}{211}{$\sum\omega\psi x+\sum\pi\psi z$}{$\sum\omega^2\psi x+\sum\pi^2\psi z$}{this is (179) with $m=2$, so the roots of unity are squared}
\Mis{M0131}{I}{212}{En supposant quelles n'ont pas}{En supposant qu'elles n'ont pas}{que and elles, that is ces deux équations; the apostrophe is missing}
\Mis{M0133}{I}{215}{$v_0+v_1z+\cdots+z^{n-1})(z-y)$}{$(v_0+v_1z+\cdots+z^{n-1})(z-y)$}{the bracket is closed but not opened}
\Mis{U0135}{I}{216}{$\mathrm{t}_{n-1}y_{n-1}^{n-1}$}{$t_{n-1}y_{n-1}^{n-1}$}{an upright letter; the lines above have the italic $t_{n-1}$}
\Mis{M0138}{I}{226}{$t_0+t_1\alpha+t_2\alpha^2+\cdots)(t_0'+\cdots)$}{$(t_0+t_1\alpha+t_2\alpha^2+\cdots)(t_0'+\cdots)$}{the bracket is closed but not opened}
\Mis{M0141}{I}{231}{$l=k$, $2k$, $\ldots\varrho k$}{$l=k$, $2k$, $\ldots(\varrho-1)k$}{the last equation that follows is $\theta k+\theta(\varrho-1)k=a+\theta(\varrho k)$}
\Mis{M0143}{I}{237}{$-\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin 2\varphi+\cdots$}{$-(\alpha\sin\varphi-\frac{1}{2}\alpha^2\sin 2\varphi+\cdots)$}{errata of 1881; the term in $\alpha^\mu$ has the sign $(-1)^\mu$, by $\cos\theta_\mu'$ above; the brackets are missing}
\Mis{E239}{I}{239}{est égal à zéro ou compris entre $0$ et $+\infty$, et lorsque $k$ est compris entre $0$ et $-1$}{est compris entre $0$ et $+\infty$, et lorsque $k$ est égal à zéro ou compris entre $0$ et $-1$}{errata of 1881}
\Mis{L07}{I}{241}{$1+\lambda_0+\lambda_1+\lambda_2+\cdots$}{$1+\lambda_1+\lambda_2+\lambda_3+\cdots$}{there is no $\lambda_0$; the terms of (21) have the moduli $1$, $\lambda_1$, $\lambda_2$ and so on}
\Mis{M0147}{I}{245}{$\cos\left(\ldots+\frac{n}{2}\log(2+2a)\right),$}{$\cos\left(\ldots+\frac{n}{2}\log(2+2a)\right)$}{the comma stands in the middle of a sum; (29) has none at the same place}
\Mis{M0151}{I}{263}{leur belles propriétés}{leurs belles propriétés}{it goes with the plural belles propriétés}
\Mis{M0152}{I}{263}{ces fonctions à été donnée}{ces fonctions a été donnée}{it is the verb avoir}
\Mis{E265}{I}{265}{$Fa$}{$F\alpha$}{errata of 1881}
\Mis{M0155}{I}{266}{Propriétes fondamentales}{Propriétés fondamentales}{propriétés elsewhere in the book, as on p. 263}
\Mis{G266}{I}{266}{$\varphi\alpha$, $fa$, $F\alpha$}{$\varphi\alpha$, $f\alpha$, $F\alpha$}{errata of 1881}
\Mis{M0156}{I}{274}{dépuis}{depuis}{depuis elsewhere in the book}
\Mis{E277}{I}{277}{$\varphi x=\frac{i}{ec}\frac{1}{\varphi\left(x-\frac{\omega}{2}-\frac{\varpi}{2}i\right)}$}{$\varphi x=-\frac{i}{ec}\frac{1}{\varphi\left(x-\frac{\omega}{2}-\frac{\varpi}{2}i\right)}$}{errata of 1881}
\Mis{M0159}{I}{284}{$\varphi^2(2n\beta))=\theta(x^2)$}{$\varphi^2(2n\beta)=\theta(x^2)$}{one closing bracket too many; the same equation stands right three lines above}
\Mis{M0173}{I}{304}{$(C+\sqrt{C^2-D^{2n+1}})^{\frac{2n}{2n+1}}\bigr].$}{$(C+\sqrt{C^2-D^{2n+1}})^{\frac{2n}{2n+1}}\bigr],$}{the sentence goes on with “où $K_2$, $L_2$”}
\Mis{M0176}{I}{307}{$\psi\bigl[\varphi^2\frac{m\omega+\varpi i}{2n+1}\bigr)\bigr]$}{$\psi\bigl[\varphi^2\bigl(\frac{m\omega+\varpi i}{2n+1}\bigr)\bigr]$}{the bracket is closed but not opened}
\Mis{L08}{I}{311}{où $k$ est entier}{où $k_m$ est entier}{the formula just before has $k_m$}
\Mis{M0178}{I}{312}{l'équation $\theta^n-1$ peuvent}{l'équation $\theta^n-1=0$ peuvent}{the second member is missing; p. 310 has $\theta^{2n+1}-1=0$}
\Mis{M0180}{I}{313}{$v_1$ en $\theta^{-m}v_1$}{$\sqrt[n]{v_1}$ en $\theta^{-m}\sqrt[n]{v_1}$}{errata of 1881; by (111) $v_1$ does not change; the next display has $(\theta^{-m}\sqrt[n]{v_1})^k$}
\Mis{M0185}{I}{343}{$1-\frac{\alpha^2}{[m\omega+(\mu-\frac{1}{2})\varpi i]^2}$}{$1-\frac{\alpha^2}{[m\omega-(\mu-\frac{1}{2})\varpi i]^2}$}{errata of 1881; numerator of the second fraction; the first has the one with $+$, and (180) needs both}
\Mis{D0189}{I}{350}{$(\varepsilon^5-\varepsilon^{-5})r^{-10m-5}-\cdots)$}{$(\varepsilon^5-\varepsilon^{-5})r^{-10m-5}-\cdots]$}{the bracket opened after $(-1)^m$ is square}
\Mis{M0192}{I}{350}{$i\varphi\left(\alpha\frac{\varpi}{2}\right)$}{$i\varphi\left(\alpha\frac{\omega}{2}\right)$}{$\varpi$ becomes $\omega$ when $e$ and $c$ are exchanged; (206) has $\varphi\left(\alpha\frac{\omega}{2}\right)$}
\Mis{M0195}{I}{357}{au nombre de $\frac{\alpha^2+\beta^2-1}{2}$}{au nombre de $\alpha^2+\beta^2-1$}{errata of 1881; it is the degree of $T=0$ given lower on the page}
\Mis{XI_358}{I}{358}{les $2\nu$ nombres $1$, $a$, etc.}{les $2\nu$ nombres $1$, $a_1$, etc.}{the index is missing; the numbers are $1$, $a_1$, $a_2\ldots a_{2\nu-1}$}
\Mis{M0197}{I}{358}{$1,2,3,4\ldots 2\nu-1$}{$1,2,3,4\ldots 2\nu$}{there are $2\nu$ different numbers; (220) goes to $\varphi^2(2\nu\delta)$}
\Mis{M0198}{I}{359}{$\theta^{2\nu-1}.\varphi^2(\varepsilon^{2\nu-1}\delta)]^k.$}{$\theta^{2\nu-1}.\varphi^2(\varepsilon^{2\nu-1}\delta)]^k,$}{the list goes on in the next line with $A$}
\Mis{U0200}{I}{359}{$\varphi\left(\frac{m\omega}{a+\beta i}\right)$}{$\varphi\left(\frac{m\omega}{\alpha+\beta i}\right)$}{a Latin $a$ for $\alpha$; the left member has $\frac{m\omega}{\alpha+\beta i}$}
\Mis{L09}{I}{361}{Soient maintenant $1+2^n$, $1+2^{n_1}$}{Soient maintenant $1+2^{n_1}$}{$n$ belongs to the factor $2^n$; $1+2^n$ need not be prime and is not used}
\Mis{M0201}{I}{368}{du degrè $4n$}{du degré $4n$}{degré elsewhere in the book}
\Mis{L10}{I}{375}{$=a\int_1^x\frac{dx}{\sqrt{(x^2-1)(1+e^2x^2)}}$}{$=(-1)^na\int_1^x\frac{dx}{\sqrt{(x^2-1)(1+e^2x^2)}}$}{both integrals are positive, and $a$ has the sign $(-1)^n$}
\Mis{M0206}{I}{384}{inserée}{insérée}{the usual spelling; the first accent is missing}
\Mis{M0207}{I}{395}{où $e^{\alpha'x}=\left(\frac{fx}{\alpha}\right)^{fx}$}{ou $e^{\alpha'x}=\left(\frac{fx}{\alpha}\right)^{fx}$}{the formula is (14) itself in another form}
\Mis{L11}{I}{401}{$\ldots-\log(a_0+a_1+\cdots+a_{n-1})$,}{$\ldots-\log(a_0+a_1+\cdots+a_{n-1})<\frac{a_n}{a_0+a_1+\cdots+a_{n-1}}$,}{the inequality has dropped out; the next line states it in full}
\Mis{M0209}{I}{408}{aisement}{aisément}{aisément elsewhere in the book}
\Mis{M0213}{I}{416}{\emph{ex}primé}{exprimé}{the first two letters are in italics; the word is not emphasized}
\Mis{M0214}{I}{418}{demontrée}{démontrée}{“nous avons démontré” on the same page}
\Mis{E419}{I}{419}{$c_2=\frac{1}{m}\left(\frac{\sqrt{c_1}-\sqrt{\pm e_1}}{\sqrt{c_1}+\sqrt{\pm e_1}}\right)^2$}{$c_2=\frac{1}{m}\left(\frac{\sqrt{c_1}-\sqrt{\pm e_1}}{\sqrt{c_1}+\sqrt{\pm e_1}}\right)$}{errata of 1881}
\Mis{L12}{I}{422}{$F\theta=\lambda^2\theta+\lambda^2(\theta+\alpha)+\cdots$}{$F\theta=\lambda^2\theta+\lambda^2(\theta+\alpha_1)+\cdots$}{the roots of (9) are $\lambda\theta$, $\lambda(\theta+\alpha_1)$ and so on}
\Mis{M0215}{I}{425}{l'èquation}{l'équation}{équation elsewhere on the page}
\Mis{M0216}{I}{425}{$\frac{dy_1}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}}$}{$\frac{dy}{\sqrt{(1-c_1^2y^2)(1-e_1^2y^2)}}$}{the root contains $y$; there is no $y_1$ in (69)}
\Mis{M0218}{I}{426}{l'unite}{l'unité}{unité elsewhere in the book}
\Mis{M0220}{I}{438}{démande}{demande}{demande elsewhere in the book, as on p. 425}
\Mis{M0222}{I}{439}{l'intégrale algébrique est exprimé}{l'intégrale algébrique est exprimée}{it goes with the feminine l'intégrale}
\Mis{L13}{I}{441}{En prenant $n=1$}{En prenant $m=1$}{for $m=1$ the left-hand side of (57) is $\theta^{\prime}$ alone, and (57) becomes (67)}
\Mis{L14}{I}{441}{$\omega^{\prime}=\omega$, $\varpi^{\prime}=\varpi$}{$\omega_1=\omega$, $\varpi_1=\varpi$}{$\omega_1$, $\varpi_1$ belong to the modulus $c_1$ in (14) and (15)}
\Mis{M0224}{I}{444}{trancendantes}{transcendantes}{the title on the same page has TRANSCENDANTES}
\Mis{M0236}{I}{453}{Cela ce fera}{Cela se fera}{it is the verb se faire; “cela peut se faire” on p. 447}
\Mis{E458}{I}{458}{$\left(1+\frac{g+c'f}{g'+c'f'}x\right)\left(1+\frac{g-c'f}{g'-c'f'}x\right)$}{$\left(1+\frac{g+c''f}{g'+c''f'}x\right)\left(1+\frac{g-c''f}{g'-c''f'}x\right)$}{errata of 1881}
\Mis{L15}{I}{459}{où $\mu$ est moindre que $n$}{où $\mu$ est moindre que $n+1$}{$\mu$ is one of the numbers $1$, $2\ldots n$}
\Mis{L16}{I}{460}{$\lambda[\theta+(2n+1)\alpha]=\lambda\theta$}{$\lambda^2[\theta+(2n+1)\alpha]=\lambda^2\theta$}{$\lambda(\theta+\omega)=-\lambda\theta$; only the squares have this period, and only they are used}
\Mis{M0240}{I}{465}{connaitre}{connaître}{connaître almost everywhere else in the book}
\Mis{M0242}{I}{471}{connait}{connaît}{connaît almost everywhere else in the book}
\Mis{M0245}{I}{475}{reductibles}{réductibles}{réductible on the same page}
\Mis{M0247}{I}{478}{resultat}{résultat}{résultat elsewhere in the book, as on p. 493}
\Mis{U0250}{I}{479}{liées entre-elles}{liées entre elles}{“liées entre elles” without hyphen on the same page}
\Mis{M0252}{I}{487}{il etait nul}{il était nul}{était elsewhere in the book, as on p. 494}
\Mis{U0259}{I}{499}{l'équation proposée séra}{l'équation proposée sera}{sera elsewhere in the book}
\Mis{M0264}{I}{502}{$\mu=n.n_1.n_2,\ldots n_\omega$}{$\mu=n.n_1.n_2\ldots n_\omega$}{it is a product, not a list; (54), p. 496, has no comma}
\Mis{M0266}{I}{504}{toujous}{toujours}{the r is missing}
\Mis{M0268}{I}{516}{$a$, $a'$, $\alpha''$, $\ldots$}{$a$, $a'$, $a''$, $\ldots$}{an $\alpha$ for the Latin $a$; “$a$, $a'$, $a''$” three lines below}
\Mis{M0271}{I}{518}{les résultats généraux auxquelles}{les résultats généraux auxquels}{it goes with the masculine résultats}
\Mis{M0273}{I}{520}{le dégré}{le degré}{“ce degré” in the next sentence}
\Mis{M0276}{I}{526}{$\frac{1}{2}[(2\mu+1-m)\varpi'+\mu'\omega'i)$}{$\frac{1}{2}[(2\mu+1-m)\varpi'+\mu'\omega'i]$}{the bracket opened is square}
\Mis{L17}{I}{527}{$\sqrt[4]{c}=\sqrt2.e^{-\frac18\pi\sqrt{\frac mn}}\ldots$, and $\frac nm$ in the second product}{$\sqrt[4]{c}=\sqrt2.e^{-\frac18\pi\sqrt{\frac nm}}\ldots$, and $\frac mn$ in the second product}{$\frac mn$ and $\frac nm$ have changed places; as printed both products give $\sqrt[4]{b}$}
\Mis{L18}{I}{528}{$(\varphi\theta.f\theta^{\prime})^2-(\varphi\theta^{\prime}.f\theta)^2$}{$(\varphi\theta^{\prime}.f\theta)^2-(\varphi\theta.f\theta^{\prime})^2$}{$\theta=0$ shows it; the letter to Legendre (II, p. 275) has the right order}
\Mis{M0278}{I}{540}{dans les formules (15, 25).}{dans les formules (15, 25)}{the sentence goes on with the equations $x_1=x_2=\cdots=x$}
\Mis{M0280}{I}{555}{et qui ne n'aura pas}{et qui n'aura pas}{the negation stands twice}
\Mis{L19}{I}{567}{$\theta v=\frac{pdq-qdp}{dx}=\frac{pd\varphi-\varphi dp}{dx}$}{$\theta v=\frac{qdp-pdq}{dx}=\frac{\varphi dp-pd\varphi}{dx}$}{as in (122) and on p. 566; only the degree is used}
\Mis{M0285}{I}{577}{$\frac{dy}{\Delta y}=\varepsilon\frac{dx}{\Delta x}$}{$\frac{dy}{\Delta'y}=\varepsilon\frac{dx}{\Delta x}$}{the same equation has $\Delta'y$ higher on the page; $y$ has the modulus $c'$ by (146)}
\Mis{M0286}{I}{579}{$-1$, $\frac{1}{c}$ $-\frac{1}{c}$}{$-1$, $\frac{1}{c}$, $-\frac{1}{c}$}{the comma is missing; four values answer to $\alpha$, $\beta$, $\gamma$, $\delta$}
\Mis{E582a}{I}{582}{$+y(1-c^2e^2z^2)\ldots$}{$+(-1)^{\mu+1}y(1-c^2e^2z^2)\ldots$}{errata of 1881}
\Mis{E582b}{I}{582}{$\frac{(-1)^{\mu+1}c^{2\mu}e^2e_2^2\ldots e_\mu^2}{c^{\mu+\frac{1}{2}}.c'^{-\frac{1}{2}}}y$}{$\frac{c^{2\mu}e^2e_2^2\ldots e_\mu^2}{c^{\mu+\frac{1}{2}}.c'^{-\frac{1}{2}}}y$}{errata of 1881}
\Mis{E582c}{I}{582}{$\frac{(-1)^{\mu+1}}{e^2e_2^2\cdots e_\mu^2}$}{$\frac{1}{e^2e_2^2\cdots e_\mu^2}$}{errata of 1881}
\Mis{M0288}{I}{583}{zéro où l'infini}{zéro ou l'infini}{the conjunction: one of the two values}
\Mis{M0290}{I}{586}{$x=\frac{1}{\sqrt{\pm c}}$}{$x=\frac{1}{\sqrt{\mp c}}$}{errata of 1881; only this turns $1-c^2e_m^2x^2$ into $1\pm ce_m^2$}
\Mis{M0291}{I}{586}{$\frac{2\Delta e_m}{\sqrt{(\mp c)(1\pm ce_m^2)}}$}{$\frac{2\Delta e_m}{\sqrt{\mp c}(1\pm ce_m^2)}$}{errata of 1881; it is $\frac{2x\Delta e_m}{1-c^2e_m^2x^2}$ with $x=\frac{1}{\sqrt{\mp c}}$}
\Mis{E589}{I}{589}{$\frac{1\pm\sqrt{1-c^2}}{1\mp\sqrt{1-c^2}}$, $\frac{c\pm\sqrt{c^2-1}}{c\mp\sqrt{c^2-1}}$}{the same}{the errata of 1881 want the squares of these two expressions; they are mistaken, and the page is right: $\left(\frac{1-\sqrt{c^{\prime}}}{1+\sqrt{c^{\prime}}}\right)^2$ with $c^{\prime}=\frac{1-c}{1+c}$ gives them without squares}
\Mis{L20}{I}{589}{Comme on l'a vu dans le paragraphe 3}{Comme on l'a vu dans le paragraphe 4}{the roots of this form are found in § 4, formulas (136) and (137)}
\Mis{M0296}{I}{593}{$x$, $x'$ $x''\ldots x^{(\mu-1)}$}{$x$, $x'$, $x''\ldots x^{(\mu-1)}$}{the comma is missing; p. 577 has the same list with it}
\Mis{M0299}{I}{596}{$p-qy=by(z-x)(z-x')\ldots$}{$p-qy=-by(z-x)(z-x')\ldots$}{(177) has the factor $a-by$, here with $a=0$}
\Mis{M0301}{I}{612}{$\varpi_0(y,c'^2)$}{$\varpi_0(y,c')$}{the modulus is $c'$; (222), (224) and (225) have $\varpi_0(y,c')$}
\Mis{M0302}{I}{613}{Supposons maintenant $a_\mu=0$}{Supposons maintenant $a_\mu=\frac{1}{0}$}{errata of 1881; p. 612 announces the case in which $a_\mu$ is infinite}
\Mis{M0303}{I}{615}{$\int\frac{dy}{(a'-y)\Delta(y,c)}$}{$\int\frac{dy}{(a'-y)\Delta(y,c')}$}{(227) has just been multiplied by $\frac{dy}{\Delta(y,c')}$}
\Mis{M0304}{I}{615}{$\frac{\Delta(a',c')}{a'}\Pi(y,a',c')$}{$\frac{\Delta(a',c')}{a'}\Pi(y,c',a')$}{the modulus comes first, as just above and in (230); so too $\Pi(x,c,a)$ for $\Pi(x,a,c)$}
\Mis{M0307}{I}{616}{$\frac{\Delta(a'c')}{a'}\Pi(y,c',a')$}{$\frac{\Delta(a',c')}{a'}\Pi(y,c',a')$}{the comma is missing; (230) and (233) have it}
\Mis{L21}{I}{616}{$f\alpha+\varphi\alpha.\Delta(\alpha,c)=0$}{$f\alpha-\varphi\alpha.\Delta(\alpha,c)=0$}{$\Pi(x,c,\alpha)$ stands on the other side of the equation}
\Mis{M0309}{I}{617}{sont deux-à-deux égales}{sont deux-à-deux égaux}{the subject is les termes}
\Mis{M0310}{I}{619}{$\frac{dy}{\sqrt{1-x^2+x^4}}$}{$\frac{dy}{\sqrt{1-y^2+y^4}}$}{the variables are separated; the equation above has $y$ under the root of $dy$}
\Mis{M0312}{I}{621}{$\frac{1}{ee_2^2\ldots e_\mu^2}$}{$\frac{1}{e^2e_2^2\ldots e_\mu^2}$}{only the numerator is to be corrected; the expression to be replaced has $e^2$}
\Mis{M0314}{II}{2}{$\frac{1}{2.3\;4\ldots 2n}$}{$\frac{1}{2.3.4\ldots 2n}$}{the point is missing; the line above has $2.3.4\ldots(2n-1)$}
\Mis{M0317}{II}{3}{positif, négatif où zéro}{positif, négatif ou zéro}{it is the conjunction}
\Mis{M0319}{II}{4}{$dx=ay^{a-1}$}{$dx=ay^{a-1}dy$}{it follows from $x=y^a$}
\Mis{M0327}{II}{10}{$L\frac{1}{a^4}$ par $L'''a$}{$\sum\frac{1}{a^4}$ par $L'''a$}{the member before it has $\sum\frac{1}{a^3}$ par $L''a$}
\Mis{M0330}{II}{12}{$\Gamma\alpha[(L\alpha-C)^2-L'\alpha)]$}{$\Gamma\alpha[(L\alpha-C)^2-L'\alpha]$}{the round bracket is closed but not opened}
\Mis{M0332}{II}{12}{$L''\ldots L^{n-1}$}{$L''\ldots L^{(n-1)}$}{the exponent counts accents; p. 11 has $L^{(\alpha-1)}$}
\Mis{M0333}{II}{14}{ALGÉBRIQUE RATIONELLE}{ALGÉBRIQUE RATIONNELLE}{the first line of the text has rationnelle}
\Mis{M0337}{II}{23}{$\sqrt{(1-a)^24-c}$}{$\sqrt{(1-a)^2-4c}$}{it is $2c\sqrt{\left(\frac{1-a}{2c}\right)^2-\frac{1}{c}}$; so in all four exponents of the last two formulas}
\Mis{XII_023}{II}{23}{$C\pm\frac{ck}{\sqrt{(1-a)^2-4c}}x^{\mp\ldots}$}{$C\mp\frac{ck}{\sqrt{(1-a)^2-4c}}x^{\mp\ldots}$}{$\int x^{-1\mp s}dx=\mp\frac{1}{s}x^{\mp s}$, with $s=\sqrt{(1-a)^2-4c}$}
\Mis{M0341}{II}{29}{et la facteur sera}{et le facteur sera}{facteur is masculine; “et le facteur sera” lower on the page}
\Mis{M0342}{II}{29}{$\frac{1}{x+\alpha}e^{-\frac{c}{2}(x+y+a)^2}$}{$\frac{1}{x+a}e^{-\frac{c}{2}(x+y+a)^2}$}{an $\alpha$ for the Latin $a$; the factor comes from $-\int\frac{dx}{x+a}$}
\Mis{M0344}{II}{30}{$\frac{d\alpha_n}{dx}y_n$}{$\frac{d\alpha_n}{dx}y^n$}{$r=\alpha+\alpha_1y+\cdots+\alpha_ny^n$ is differentiated with respect to $x$}
\Mis{U0345}{II}{30}{$\frac{da_{n-2}}{dx}-(n-1)q\alpha_{n-1}$}{$\frac{d\alpha_{n-2}}{dx}-(n-1)q\alpha_{n-1}$}{a Latin $a$ for $\alpha$; the equation above has $\frac{d\alpha_{n-2}}{dx}$}
\Mis{M0346}{II}{32}{$e^{\frac{C+(x+a)y+\frac{1}{2}(x+a)^2}{(x+a)^2}}$}{$e^{\frac{(x+a)^2}{C+(x+a)y+\frac{1}{2}(x+a)^2}}$}{the factor is $e^{\frac{1}{\alpha+\beta y}}$; the exponent printed is $\alpha+\beta y$ itself}
\Mis{M0347}{II}{32}{$e^{\frac{a}{x^2}+\frac{y}{x}+\frac{1}{2}}$}{$e^{\frac{1}{\frac{a}{x^2}+\frac{y}{x}+\frac{1}{2}}}$}{the factor is $e^{\frac{1}{\alpha+\beta y}}$, as in the formula before it}
\Mis{M0348}{II}{35}{$ydy+\left\}\frac{q}{4\int qdx}[\ldots]+qy\right\{dx=0$}{$ydy+\left\{\frac{q}{4\int qdx}[\ldots]+qy\right\}dx=0$}{the two braces have changed places; so too in the equation with $\frac{1}{4x}$ on the page}
\Mis{D0351}{II}{40}{de mème}{de même}{même elsewhere in the book, as on p. 45}
\Mis{M0353}{II}{45}{des nombres positifs moindre que}{des nombres positifs moindres que}{it goes with the plural nombres}
\Mis{D0355}{II}{46}{$\alpha x-1+\sqrt{1-a^2}\sqrt{1-x^2}$}{$ax-1+\sqrt{1-a^2}\sqrt{1-x^2}$}{an $\alpha$ for the Latin $a$; the denominator has $ax$}
\Mis{M0358}{II}{54}{$m\varepsilon^{m-1}\frac{d\delta^m}{da}$}{$m\varepsilon^{m-1}\frac{d\delta_m}{da}$}{$\delta_m$ in the other terms of the line}
\Mis{M0360}{II}{64}{$a$, $a_1$ $a_2\ldots$}{$a$, $a_1$, $a_2\ldots$}{the comma is missing inside the list}
\Mis{M0362}{II}{70}{$(\psi v)^n(\psi v_1)^{n_1}\ldots(\psi v_\mu)^{n_\mu}$}{$(\psi v)^n(\psi_1v)^{n_1}\ldots(\psi_\mu v)^{n_\mu}$}{the functions are $\psi v$, $\psi_1v,\ldots$ of the one variable $v$; so too in (19) and after it}
\Mis{M0364}{II}{72}{déterminer $\delta_1^m$ par $\delta$}{déterminer $\delta_1^n$ par $\delta$}{what follows determines $\delta_1^n$; $m$ is the exponent of $\delta$ there}
\Mis{M0367}{II}{82}{$\frac{t_m}{\Gamma(m+1)}$}{$\frac{t^m}{\Gamma(m+1)}$}{$t=\log\cos\varphi$ has no index; the next terms have $t^{m-2}$, $t^{m-4}$}
\Mis{M0370}{II}{87}{considérer l'integrale}{considérer l'intégrale}{intégrale elsewhere on the page}
\Mis{M0372}{II}{95}{relations éntre les quantités}{relations entre les quantités}{entre three lines below}
\Mis{M0374}{II}{98}{et par l'integrale}{et par l'intégrale}{intégrale elsewhere on the page}
\Mis{M0376}{II}{103}{$\varphi(1)\int\frac{x^2dx}{\sqrt{R}}$}{$\varphi(2)\int\frac{x^2dx}{\sqrt{R}}$}{$\varphi(1)$ already stands in the term before; the third quantity is $\varphi(2)$}
\Mis{L22}{II}{104}{$+\sqrt R\left(\frac{B}{x-a}+\frac{B^{\prime}}{x-a^{\prime}}\right)$, and in the two formulas that follow from it}{$-\sqrt R\left(\frac{B}{x-a}+\frac{B^{\prime}}{x-a^{\prime}}\right)$, and the opposite signs in the two formulas}{only so do the values of $A$ and $B$ hold; no. 19 has the right sign}
\Mis{L23}{II}{105}{$+\frac{\sqrt R}{(a-a^{\prime})(a+a^{\prime}-a^{\prime\prime}-a^{\prime\prime\prime})}$}{$-\frac{\sqrt R}{(a-a^{\prime})(a+a^{\prime}-a^{\prime\prime}-a^{\prime\prime\prime})}$}{the same sign as in the formula before}
\Mis{M0379}{II}{109}{$\left(k+k'x+\cdots+\frac{L^{(\nu)}}{x-a^{(\nu)}}\right)\frac{dx}{\sqrt{R}}$}{$\left(k+k'x+\cdots+\frac{L^{(\nu)}}{x-a^{(\nu)}}\right)\frac{1}{\sqrt{R}}$}{it is the value of $\frac{dT'}{dx}$, and $dT'=S'\frac{dx}{\sqrt{R}}$ by p. 108}
\Mis{L24}{II}{115}{$G=-\frac{4\alpha\delta^2\varepsilon\ldots}{\ldots}$, $H=-\frac{\delta}{4\varepsilon}\ldots$}{$G=\frac{4\alpha\delta^2\varepsilon\ldots}{\ldots}$, $H=\frac{\delta}{4\varepsilon}\ldots$}{in the general formula the integrals have the coefficients $-L$, $-L^{\prime}$}
\Mis{E120}{II}{120}{32. On peut par la supposition}{31. On peut par la supposition}{errata of 1881}
\Mis{L25}{II}{123}{$=\frac{1}{p-p^{\prime}}.\operatorname{arc\,tang}\frac{\sqrt R}{P\sqrt{-1}}$}{$=-\frac{1}{p-p^{\prime}}.\operatorname{arc\,tang}\frac{\sqrt R}{P\sqrt{-1}}$}{follows from the value of $A$; the last formula, p. 124, has the right sign}
\Mis{M0391}{II}{133}{$f=\sqrt{\varphi a}-\frac{a'}{2}\cdot\frac{\varphi'a'}{\sqrt{\varphi a'}}$}{$f=\sqrt{\varphi a'}-\frac{a'}{2}\cdot\frac{\varphi'a'}{\sqrt{\varphi a'}}$}{the second equation gives $f=\sqrt{\varphi a'}-f'a'-f''a'^2$}
\Mis{M0392}{II}{134}{$\frac{a\varphi'.a'}{(a-a')\sqrt{\varphi a'}}$}{$\frac{a.\varphi'a'}{(a-a')\sqrt{\varphi a'}}$}{the product of $a$ and $\varphi'a'$ is meant; the first term has $a'.\varphi'a$}
\Mis{M0393}{II}{135}{$x=p'$ $p''$, $p'''$}{$x=p'$, $p''$, $p'''$}{the comma is missing in the enumeration}
\Mis{M0396}{II}{136}{$e$, $e'$ $e''$, etc.}{$e$, $e'$, $e''$, etc.}{the comma is missing in the enumeration}
\Mis{M0401}{II}{142}{$\sqrt{\alpha^1+\gamma^1y^2+\varepsilon y^4}$}{$\sqrt{\alpha'+\gamma'y^2+\varepsilon y^4}$}{new constants, marked with primes as on p. 98; a first power makes no sense}
\Mis{M0403}{II}{144}{$\frac{c^{(k)}}{.2.3\ldots k}$, $\frac{c^{(p)}}{.2.3\ldots p}$}{$\frac{c^{(k)}}{2.3\ldots k}$, $\frac{c^{(p)}}{2.3\ldots p}$}{a point too many; the other denominators on the page begin with 2}
\Mis{XII_144}{II}{144}{Les $n+2$ premières donnent}{Les $n+3$ premières donnent}{they are the equations for $f^{(n+2)}$, $f^{(n+1)}$, $\ldots$ $f'$, $f$, which are $n+3$ in number}
\Mis{M0406}{II}{146}{en faisant $\mathrm{Q}=P'Q'$}{en faisant $Q=P'Q'$}{an upright letter for the $Q$ of $Q^2R$ in the line before}
\Mis{M0407}{II}{149}{étant moindre qui celui de $P$}{étant moindre que celui de $P$}{the comparative needs que; moindre que celui de $Q$ further down the page}
\Mis{M0409}{II}{154}{$v_{kn-k+1}$}{$v_{kn+k-1}$}{$v_n$, $v_{2n+1}$, $v_{3n+2}$ are the cases $k=1$, $2$, $3$}
\Mis{M0411}{II}{156}{la methode suivante}{la méthode suivante}{the accent is missing}
\Mis{M0413}{II}{158}{$c_m=(c+q_mq_{m-1})\frac{p_m}{p}$}{$c_m=(c+q_mq_{m+1})\frac{p_m}{p}$}{p. 157 has $\frac{c_m}{p_m}=\frac{c+q_mq_{m+1}}{p}$}
\Mis{M0414}{II}{158}{$z_m^2=y_{m-1}^2y_{m-3}^2\ldots$}{$z_m=y_{m-1}^2y_{m-3}^2\ldots$}{it follows from $z_m=z_{m-2}y_{m-1}^2$, used repeatedly}
\Mis{M0416}{II}{160}{$s_n=c_n+p_nx_n$}{$s_n=c_n+p_nx$}{$s_m=c_m+p_mx$ on p. 155; the variable $x$ has no index}
\Mis{M0418}{II}{164}{$-2b(a+\sqrt{a^2+4a})x$}{$-2b(a+\sqrt{a^2+4b})x$}{$p=-2b(a\pm\sqrt{a^2+4b})$ on the same page}
\Mis{M0420}{II}{167}{$\frac{A\sqrt{b^2+c^2}}{l+k}$}{$\frac{A\sqrt{b^2+c}}{l+k}$}{errata of 1881; it is the last formula of p. 166 with $-l$ for $l$, which has $A\sqrt{b^2+c}$}
\Mis{M0422}{II}{168}{$P'=x^3+3x^2-2-\frac{\alpha}{2}$}{$P'=x^3+3x^2-2-\frac{\alpha'}{2}$}{$P'^2-Q'^2R'$ is constant only with $\alpha'$, the coefficient in $R'$; so too in $P$ below}
\Mis{M0423}{II}{176}{$+\frac{2a\sqrt{n}-(2n+n_1)}{n_1-a\sqrt{n}}F$}{$-\frac{2a\sqrt{n}-(2n+n_1)}{n_1-a\sqrt{n}}F$}{errata of 1881; the formula for $\Pi(n)$ above has the minus sign, and so has $\beta$ below}
\Mis{E176}{II}{176}{$\frac{\pm\sqrt{n}}{n_1\mp a\sqrt{n}}=\alpha$}{$\frac{\mp\sqrt{n}}{n_1\mp a\sqrt{n}}=\alpha$}{errata of 1881}
\Mis{L26}{II}{176}{$b=\pm n_1\sqrt n=f(n)\sqrt n$, $b_1=\sqrt{n_1}.f(n_1)$}{$b=\pm n_1\sqrt n=\pm f(n)\sqrt n$, $b_1=\pm\sqrt{n_1}.f(n_1)$}{$f(n)=n_1$, so the double sign stays}
\Mis{L27}{II}{176}{$C=-\frac{\alpha\pi}{2}$}{$C=\frac{\alpha\pi}{2}$}{the errata of 1881 change the sign of $\alpha$ but not of $C$}
\Mis{M0424}{II}{177}{$n_3$ $\alpha_2$, $\beta_2$}{$n_3$, $\alpha_2$, $\beta_2$}{the comma is missing in the enumeration}
\Mis{E178}{II}{178}{$\alpha_{m-1}=\frac{\sqrt{n_{m-1}}}{n_m-a_{m-1}\sqrt{n_{m-1}}}$}{$\alpha_{m-1}=\frac{-\sqrt{n_{m-1}}}{n_m-a_{m-1}\sqrt{n_{m-1}}}$}{errata of 1881}
\Mis{E180}{II}{180}{$\alpha=-\frac{1}{a+\sqrt{k}}$}{$\alpha=\frac{1}{a+\sqrt{k}}$}{errata of 1881}
\Mis{E180b}{II}{180}{$F-\frac{1}{3(a+\sqrt{k})}$}{$F+\frac{1}{3(a+\sqrt{k})}$}{errata of 1881}
\Mis{L28}{II}{183}{$\Pi(n_1)$, $n_1=\frac{[(\ldots}{\ldots}$}{$\Pi(n_{-1})$, $n_{-1}=\frac{[(\ldots}{\ldots}$}{the formula of p. 182 gives the preceding term, called $n_{-1}$ there}
\Mis{M0427}{II}{184}{est du dégre $2\nu-2$}{est du degré $2\nu-2$}{the accent stands on the wrong e}
\Mis{M0428}{II}{185}{$\frac{1}{fx}[(\mu n+\mu'n_1)x+(\mu+\mu')nn_1x^3)\varphi x$}{$\frac{1}{fx}[((\mu n+\mu'n_1)x+(\mu+\mu')nn_1x^3)\varphi x$}{the parenthesis closed before $\varphi x$ is nowhere opened}
\Mis{M0429}{II}{185}{$\mu'\sqrt{1+n_1)(c^2+n_1)}$}{$\mu'\sqrt{(1+n_1)(c^2+n_1)}$}{the opening parenthesis is missing}
\Mis{M0432}{II}{198}{par conséquent la serie}{par conséquent la série}{série elsewhere on the page}
\Mis{M0434}{II}{200}{$\frac{1}{[\log^m(n-1)^{\alpha-1}]}$}{$\frac{1}{[\log^m(n-1)]^{\alpha-1}}$}{the line before has $[\log^m(n-1)]^{\alpha-1}$, and the two terms must cancel}
\Mis{M0437}{II}{203}{$R=a^m\alpha^m\delta^{\frac{m}{n}}+\cdots$}{$R=a_m\alpha^m\delta^{\frac{m}{n}}+\cdots$}{$m$ is the index of the coefficient, as in $a_{m+1}$; so too in the next line}
\Mis{M0440}{II}{208}{$k=1$, $P=-R$}{$k=1$, $P=-R_1$}{$P=-\frac{R_1}{k}+C$ two lines above}
\Mis{M0441}{II}{208}{$(x, y_1, y_2, \ldots y_m, v_1\ldots$}{$(x, y_1, y_2, \ldots y_\mu, v_1\ldots$}{the functions $y$ are $\mu$ in number; the left side ends with $c_\mu y_\mu$}
\Mis{M0444}{II}{210}{et reduits à leurs plus simples}{et réduits à leurs plus simples}{the accent is missing}
\Mis{L29}{II}{211}{$\frac{1-\frac{k_1}{m_1}}{x-a_1}+\cdots$, $\frac{\ldots+v(A_0+A_1x+\cdots)}{\ldots}$}{$\frac{\left(1-\frac{k_1}{m_1}\right)dx}{x-a_1}+\cdots$, $\frac{\ldots+v(A_0+A_1x+\cdots)dx}{\ldots}$}{the other terms are differentials}
\Mis{M0445}{II}{212}{$\varphi x=\left(1-\frac{m_1}{k_1}\right)(x-a_2)\ldots$}{$\varphi x=\left(1-\frac{k_1}{m_1}\right)(x-a_2)\ldots$}{the factor is the exponent of $(x-a_1)^{1-\frac{k_1}{m_1}}$, which is differentiated}
\Mis{M0449}{II}{213}{$\varphi a_1=\left(1-\frac{m_1}{k_1}\right)(a_1-a_2)\ldots$}{$\varphi a_1=\left(1-\frac{k_1}{m_1}\right)(a_1-a_2)\ldots$}{the same inversion as on p. 212; so too in $\varphi a_1-mf'a_1$ below}
\Mis{M0452}{II}{214}{$\alpha_1\log v_1+a_2\log v_2+\cdots$}{$\alpha_1\log v_1+\alpha_2\log v_2+\cdots$}{a Latin $a$ for $\alpha$; $\alpha_1$ and $\alpha_m$ in the same line}
\Mis{M0453}{II}{214}{$(x-a_n)^{\frac{k_n}{m_m}}$}{$(x-a_n)^{\frac{k_n}{m_n}}$}{the factors go from 1 to $n$; $\frac{k_n}{m_n}$ on p. 210, 212 and 213}
\Mis{M0455}{II}{215}{$\frac{k_1}{m_1}+\frac{k_2}{m_2}+\cdots+\frac{k_m}{m_n}$}{$\frac{k_1}{m_1}+\frac{k_2}{m_2}+\cdots+\frac{k_n}{m_n}$}{the sum is the degree of $\lambda_1$, whose last factor is $(x-a_n)^{\frac{k_n}{m_n}}$}
\Mis{M0456}{II}{216}{$\frac{\varphi x}{Fx}=p-\sum\frac{M}{x-\beta}$}{$\frac{\varphi x}{Fx}=p+\sum\frac{M}{x-\beta}$}{p. 215 has the plus sign, and so has the right side of the same line}
\Mis{M0459}{II}{218}{sourtout lorsqu'ils ont}{surtout lorsqu'ils ont}{surtout further down the page}
\Mis{M0460}{II}{221}{dans chaque cas particulier l'equation}{dans chaque cas particulier l'équation}{équation elsewhere on the page}
\Mis{M0462}{II}{222}{une équation du dégre $\mu-1$}{une équation du degré $\mu-1$}{the accent stands on the wrong e}
\Mis{M0464}{II}{225}{il nous reste à determiner}{il nous reste à déterminer}{the accent is missing}
\Mis{M0467}{II}{231}{$f_1(y.m')$}{$f_1(y,m')$}{Théorème IV, p. 230, has $f_1(y,m')$}
\Mis{M0469}{II}{234}{$\mu p's'^{\frac{1}{\mu}}$}{$\mu p_1's'^{\frac{1}{\mu}}$}{errata of 1881; the multiplication by $1$, $\omega^{-1}$, $\ldots$ and addition leave the term with $p_1'$}
\Mis{M0471}{II}{235}{$s'^{\frac{1}{\mu}}=q^\nu.s^{\frac{\nu}{\mu}}$}{$s'^{\frac{1}{\mu}}=q_\nu.s^{\frac{\nu}{\mu}}$}{$q_\nu$ is the only coefficient left; its square beside it is $q_\nu^2$}
\Mis{L30}{II}{238}{$s^{\prime}=q_1s^{\ldots}$}{$s^{\prime}=q_1^{\mu}s^{\ldots}$}{the roots have the form $q^{\mu}s^{\ldots}$, as in the line before}
\Mis{M0476}{II}{244}{il resulte de l'équation (31)}{il résulte de l'équation (31)}{the accent is missing}
\Mis{M0478}{II}{248}{en vertu de l'equation (14)}{en vertu de l'équation (14)}{the same words higher on the page have the accent}
\Mis{M0479}{II}{248}{une quelconque des quatres valeurs}{une quelconque des quatre valeurs}{quatre takes no s}
\Mis{M0482}{II}{249}{entièrement de la manière que pour la fonction $r$}{entièrement de la même manière que pour la fonction $r$}{the word même is missing; the proof for $r$ on p. 247--248 is to be repeated}
\Mis{XII_251a}{II}{251}{$0=\varphi\left(\frac{\nu\varpi i}{2n+1}\right)+\delta^\nu\ldots$}{$0=-\varphi\left(\frac{\nu\varpi i}{2n+1}\right)+\delta^\nu\ldots$}{the line above gives this sign for $k=0$, since $\varphi$ is odd}
\Mis{XII_251b}{II}{251}{$0=\varphi\left(\frac{\nu\omega}{2n+1}\right)+\delta^\nu\ldots$}{$0=-\varphi\left(\frac{\nu\omega}{2n+1}\right)+\delta^\nu\ldots$}{it follows from the formula before by exchanging $c$ and $e$, with the same sign}
\Mis{M0484}{II}{251}{$(-1)^{\nu+1}\left\{\delta^{n\nu}\varphi\left(\frac{\nu\omega-n\varpi i}{2n+1}\right)\right.\ldots$}{$(-1)^{n+1}\left\{\delta^{n\nu}\varphi\left(\frac{\nu\omega-n\varpi i}{2n+1}\right)\right.\ldots$}{the signs alternate from term to term, and this is the $n$-th; the formula above has $(-1)^{n+1}$}
\Mis{M0486}{II}{252}{$p^2-q^2r=C^{2n+1}\ldots$}{$p^2-q^2r^2=C^{2n+1}\ldots$}{the equation of p. 251 has $p^2-q^2.r^2$}
\Mis{XII_253a}{II}{253}{$r=(1-c^2y^2)(1+e^2y^2)$}{$r^2=(1-c^2y^2)(1+e^2y^2)$}{$r=f(2n+1)\theta.F(2n+1)\theta$ by p. 251, so this is its square}
\Mis{XII_253b}{II}{253}{$=(2n+1)^2(y^2-f^2)^{2n+1}$}{$=(2n+1)^{4n+2}(y^2-f^2)^{2n+1}$}{the factor is $C^{2n+1}$ with $C=(2n+1)^2$, p. 252}
\Mis{M0496}{II}{261}{mais jusq'ici prouvée}{mais jusqu'ici prouvée}{the u is missing; jusqu'ici on p. 263}
\Mis{M0497}{II}{262}{Théorie des fonctions trancendantes}{Théorie des fonctions transcendantes}{the s is missing; transcendantes on p. 276}
\Mis{M0498}{II}{263}{par des puissances Quand il s'y en mêle}{par des puissances. Quand il s'y en mêle}{the full stop at the end of the sentence is missing}
\Mis{M0503}{II}{264}{une offre que m'a fait M. Crelle}{une offre que m'a faite M. Crelle}{the participle agrees with une offre, which stands before it}
\Mis{M0500}{II}{264}{mes mémoires developpés}{mes mémoires développés}{travaux développés four lines below}
\Mis{M0501}{II}{264}{Mais reflexion faite}{Mais réflexion faite}{the accent is missing}
\Mis{M0502}{II}{264}{N'êtes vous pas de mon avis?}{N'êtes-vous pas de mon avis?}{the hyphen of the inverted verb is missing}
\Mis{XII_267}{II}{267}{$\left(\frac{c_2^2+2c_1-a_4}{2c_2-a_5}-\ldots\right)y+\frac{\ldots}{2c_2-a_5}$}{$\left(\frac{c_2^2+2c_1-a_4}{a_5-2c_2}-\ldots\right)y+\frac{\ldots}{a_5-2c_2}$}{sum and product of the roots of $(2c_2-a_5)x^5+(c_2^2+2c_1-a_4)x^4+\cdots+c^2-a=0$}
\Mis{M0508}{II}{274}{qui suivra incessament la première}{qui suivra incessamment la première}{the second m is missing}
\Mis{XII_275a}{II}{275}{$B'e^{a'x^2}(1-pe^{-2x})(1-pe^{2x})\ldots$}{$B'e^{a'x^2}(e^x+e^{-x})(1+p^2e^{-2x})(1+p^2e^{2x})\ldots$}{the editors call it wrong, II, p. 338, and leave it; $f$ must vanish for $x=\frac{\pi}{2}i$}
\Mis{XII_275b}{II}{275}{$q=e^{-\frac{\varpi}{\omega}\pi}$}{$q=e^{-\frac{\omega}{\varpi}\pi}$}{$q$ and $p$ are exchanged; the editors say so, II, p. 338, and leave it}
\Mis{XII_275c}{II}{275}{$p=e^{-\frac{\omega}{\varpi}\pi}$}{$p=e^{-\frac{\varpi}{\omega}\pi}$}{$q$ and $p$ are exchanged; the editors say so, II, p. 338, and leave it}
\Mis{M0512}{II}{276}{$\cdots+\alpha^{(m-1)k}R^{\frac{m-1}{m}}$}{$\cdots+\alpha^{(m-1)k}p_{m-1}R^{\frac{m-1}{m}}$}{the coefficient is missing; the terms before have $p_1$ and $p_2$}
\Mis{L31}{II}{278}{… de la variable $x$”.}{… de $x$ et $y$”; mais en conservant …}{the theorem quoted ends there; what follows is Abel’s account of his own attempts}
\Mis{M0521}{II}{286}{la partie reelle de l'imaginaire}{la partie réelle de l'imaginaire}{the accent is missing}
\Mis{M0525}{II}{287}{des calculs $\ldots$ qui semblent faites}{des calculs $\ldots$ qui semblent faits}{the calculations were made, not the functions; calculs is masculine}
\Mis{U0529}{II}{288}{$\varphi\alpha$, $f\alpha$, $Fa$}{$\varphi\alpha$, $f\alpha$, $F\alpha$}{a Latin $a$ for $\alpha$; the three functions have the same argument}
\Mis{M0527}{II}{288}{moins d'interêt}{moins d'intérêt}{the first accent is missing}
\Mis{M0528}{II}{288}{des feuilles d'ont nous n'avons pu}{des feuilles dont nous n'avons pu}{the pronoun dont has no apostrophe}
\Mis{M0532}{II}{290}{Savants étrangers t 1, p. 736}{Savants étrangers t. 1, p. 736}{the full stop of the abbreviation is missing}
\Mis{XII_290}{II}{290}{l'équation générale de cinquième degré}{l'équation générale du cinquième degré}{du cinquième degré on p. 293}
\Mis{E291}{II}{291}{La formule (1) n'est pas généralement juste}{La formule (1) ne paraît pas généralement juste}{errata of 1881}
\Mis{M0535}{II}{292}{la valeur correcte de $\varphi(pp')$}{la valeur correcte de $\varphi(p,p')$}{the formula below begins $\varphi(p,p')=$}
\Mis{M0536}{II}{292}{und $\varphi(x'x'',\ldots)$ zwei}{und $\varphi(x',x'',\ldots)$ zwei}{the fraction below has $\varphi(x',x'',\ldots)$}
\Mis{M0537}{II}{292}{Bd. I, p 168}{Bd. I, p. 168}{the full stop of the abbreviation is missing}
\Mis{M0539}{II}{293}{revoquer en doute}{révoquer en doute}{the accent is missing}
\Mis{M0540}{II}{293}{quelques lignes du redacteur}{quelques lignes du rédacteur}{Note du rédacteur in the next line}
\Mis{U0541}{II}{293}{la quéstion de l'existence}{la question de l'existence}{cette question in the next line}
\Mis{M0545}{II}{294}{La formule développé dans le mémoire X}{La formule développée dans le mémoire X}{the participle agrees with la formule}
\Mis{M0548}{II}{295}{$\frac{\Gamma(\nu+1)R_3\beta}{\theta_1^\nu\beta}=p$}{$\frac{\Gamma(\nu+1)R_3\beta}{\theta_1^{(\nu)}\beta}=p$}{it is the $\nu$-th derivative of $\theta_1x$, written $\theta_1^{(\nu)}x$ in volume I}
\Mis{M0547}{II}{295}{$\theta_1^\nu(x)=\Gamma(\nu_2+1)\ldots$}{$\theta_1^{(\nu)}(x)=\Gamma(\nu_2+1)\ldots$}{it is the $\nu$-th derivative of $\theta_1x$, written $\theta_1^{(\nu)}x$ in the line above}
\Mis{XII_296}{II}{296}{$\sum\frac{1}{(x-\beta)Fx}$}{$\sum\frac{1}{(x-\beta)F'x}$}{the left side has $F'x$, and so has (31) of volume I, which this formula replaces}
\Mis{M0551}{II}{296}{$\frac{A_{\mu_0+2}}{x^2}+\cdots.$}{$\frac{A_{\mu_0+2}}{x^2}+\cdots.$”}{the quotation that begins with Or, en observant is never closed}
\Mis{M0552}{II}{296}{$\ldots y^{(k)^{(i)}}$}{$\ldots y^{(k^{(i)})}$}{the row begins with $y^{(k^{(i-1)}+1)}$}
\Mis{M0556}{II}{299}{les premiers termes de leurs développement}{les premiers termes de leurs développemens}{leurs needs the plural; développemens elsewhere on the page}
\Mis{M0557}{II}{299}{le même resultat}{le même résultat}{the accent is missing}
\Mis{M0560}{II}{300}{$\frac{n^{(\varepsilon)}(\mu^\varepsilon-1)}{2}$}{$\frac{n^{(\varepsilon)}(\mu^{(\varepsilon)}-1)}{2}$}{$\mu^{(\varepsilon)}$ everywhere else in the formula}
\Mis{M0565}{II}{302}{$\cdots+\mu_\varrho hr_\varrho)$}{$\cdots+\mu_\varepsilon hr_\varepsilon)$}{the sum goes to $r_\varepsilon$, as in the second line}
\Mis{M0569}{II}{303}{voyez t II, p. 201}{voyez t. II, p. 201}{the full stop of the abbreviation is missing}
\Mis{M0571}{II}{305}{La première partie $\ldots$ fut publié}{La première partie $\ldots$ fut publiée}{the subject is la première partie}
\Mis{M0572}{II}{305}{la seconde partie $\ldots$ fut publié}{la seconde partie $\ldots$ fut publiée}{the subject is la seconde partie}
\Mis{M0574}{II}{307}{Le mémoire XVII, redigé en français}{Le mémoire XVII, rédigé en français}{rédigé en français on p. 302 and p. 305}
\Mis{M0577}{II}{309}{remplaçe $\theta$ par $\theta+\alpha_1$}{remplace $\theta$ par $\theta+\alpha_1$}{no cedilla before e}
\Mis{M0578}{II}{309}{peut étre démontré}{peut être démontré}{an acute accent for the circumflex}
\Mis{M0582}{II}{311}{Les formules $\ldots$ lui en donnait le moyen}{Les formules $\ldots$ lui en donnaient le moyen}{the subject is les formules}
\Mis{M0586}{II}{312}{les nombres $m$, $n$, $\ldots p$ telles que}{les nombres $m$, $n$, $\ldots p$ tels que}{nombres is masculine}
\Mis{M0587}{II}{312}{$\ldots v_k=\frac{K}{V}V^{\frac{k_1}{\mu}}$}{$\ldots v_k^{\frac{1}{\mu}}=\frac{K}{V}V^{\frac{k_1}{\mu}}$}{the radicals are expressed; $v_a^{\frac{1}{\mu}}$ and $v_b^{\frac{1}{\mu}}$ in the same line}
\Mis{M0593}{II}{316}{$\nu-2s=\lambda'\nu$}{$\nu-2s=\lambda'n$}{$2s-\nu$ is to be divisible by $n$; the exponent below has $\lambda'n+2s$}
\Mis{M0594}{II}{316}{$\sum\limits_{\mu,'\lambda'}$}{$\sum\limits_{\mu',\lambda'}$}{the sum is over $\mu'$ and $\lambda'$, which stand in the exponent}
\Mis{XII_316}{II}{316}{la formule qu'a donné M. Hermite}{la formule qu'a donnée M. Hermite}{the participle agrees with la formule, which stands before it}
\Mis{M0603}{II}{318}{dans les Récherches sur les fonctions elliptiques}{dans les Recherches sur les fonctions elliptiques}{the title is Recherches, as on p. 311}
\Mis{M0604}{II}{318}{racines primitives parmis les nombres}{racines primitives parmi les nombres}{parmi has no s}
\Mis{M0605}{II}{318}{exprimer toutes les modules transformés}{exprimer tous les modules transformés}{modules is masculine}
\Mis{M0607}{II}{318}{$-c^2(\varphi x)^2\varphi(y)^2$}{$-c^2(\varphi x)^2(\varphi y)^2$}{the other squares of the two equations are written $(\varphi x)^2$, $(fy)^2$}
\Mis{XII_319}{II}{319}{$=-2c^2(fy)^2+8c^2(1+c^2)(\varphi y)^2$}{$=-4c^2(fy)^2+8c^2(1+c^2)(\varphi y)^2$}{for $y=0$ the left side is $2f^{\mathrm{IV}}(0)=-4c^2$}
\Mis{XII_320}{II}{320}{$\cdots+\frac{dt_m^\delta}{\Delta t_m^\delta}$}{$\cdots+\frac{dt_m^{(\delta)}}{\Delta t_m^{(\delta)}}$}{$\delta$ is a number of primes, not a power; (75), I, p. 549, has $t_m^{(\delta)}$}
\Mis{M0614}{II}{322}{qui ne contienne pas toutes les modules}{qui ne contienne pas tous les modules}{modules is masculine}
\Mis{M0615}{II}{323}{la valeur de $y$ qui repond à la formule}{la valeur de $y$ qui répond à la formule}{the accent is missing; répondent on p. 320}
\Mis{M0616}{II}{325}{ligne 9 en remontant Dans l'édition}{ligne 9 en remontant. Dans l'édition}{the full stop before the new sentence is missing}
\Mis{M0617}{II}{325}{la phrase $\ldots$ est suivi des mots}{la phrase $\ldots$ est suivie des mots}{the subject is la phrase}
\Mis{M0618}{II}{325}{d'après ce qui dit Holmboe}{d'après ce que dit Holmboe}{Holmboe is the subject of dit, so the pronoun is the object}
\Mis{L32}{II}{326}{entre accolades}{entre crochets}{pages 203 and 204 have square brackets}
\Mis{M0623}{II}{327}{En differentiant on en tire}{En différentiant on en tire}{the accent is missing; En différentiant on p. 325}
\Mis{M0624}{II}{327}{qui est par consequent nul ou positif}{qui est par conséquent nul ou positif}{the accent is missing}
\Mis{M0626}{II}{328}{toutes les autres se déduissent}{toutes les autres se déduisent}{one s too many; se déduisent on p. 309}
\Mis{M0627}{II}{328}{des quantités indéterminées Le reste}{des quantités indéterminées. Le reste}{the full stop before the new sentence is missing}
\Mis{M0628}{II}{328}{le resultat aurait été}{le résultat aurait été}{the accent is missing; le résultat further down the page}
\Mis{M0629}{II}{328}{et le degré $p$ moindre d'une unité}{et le degré de $p$ moindre d'une unité}{the word de is missing; le degré de $\lambda_1$ just before}
\Mis{M0630}{II}{329}{les termes $q_0$, qu'il avait supprimé à tort}{les termes $q_0$, qu'il avait supprimés à tort}{the participle agrees with les termes, which stands before it}
\Mis{M0631}{II}{330}{C'est ce que je tacherai de faire}{C'est ce que je tâcherai de faire}{the verb is tâcher}
\Mis{M0636}{II}{331}{son travail n'est $\ldots$ devenue qu'une ébauche}{son travail n'est $\ldots$ devenu qu'une ébauche}{the subject is son travail}
\Mis{M0638}{II}{332}{dont les coefficiens ne contiendrait pas $\omega$}{dont les coefficiens ne contiendraient pas $\omega$}{the subject is les coefficiens}
\Mis{M0639}{II}{332}{$k'k''=1+h\mu$}{$k'k''=1+h\mu_1$}{it serves to reduce the exponent $\frac{k'k''}{\mu_1}$ of $y_1$ to $\frac{1}{\mu_1}+h$}
\Mis{XII_332}{II}{332}{$\omega^{k''r}y_1^{\frac{1}{\mu_1}}=\pm ay_1^{-h}$}{$\omega^{k''r}y_1^{\frac{1}{\mu_1}}=\pm a^{k''}y_1^{-h}$}{the equation $\omega^ry_1^{\frac{k'}{\mu_1}}=\pm a$ is raised to the power $k''$}
\Mis{M0640}{II}{332}{de $s$, $p$, $\ldots p_{\mu-1}$}{de $s$, $p_1$, $\ldots p_{\mu-1}$}{the index is missing; the quantities are $s$, $p_1$, $\ldots p_{\mu-1}$}
\Mis{M0642}{II}{333}{contenir toutesles $\mu_0$ valeurs}{contenir toutes les $\mu_0$ valeurs}{the space between the two words is missing}
\Mis{M0643}{II}{333}{la quantité $r_1$, pouvant conténir}{la quantité $r_1$, pouvant contenir}{contenir elsewhere on the page}
\Mis{M0644}{II}{333}{est succeptible d'un certain nombre}{est susceptible d'un certain nombre}{susceptibles further down the page}
\Mis{M0645}{II}{333}{le tableau des irrationelles}{le tableau des irrationnelles}{irrationnelles elsewhere on the page}
\Mis{M0646}{II}{334}{$S_1^{\frac{m_1}{\mu}}S_{\varepsilon-1}^{\frac{m_{\varepsilon-1}}{\mu}}$}{$S_1^{\frac{m_1}{\mu}}\ldots S_{\varepsilon-1}^{\frac{m_{\varepsilon-1}}{\mu}}$}{the dots are missing; the next formula of this form has them}
\Mis{M0647}{II}{334}{$SS^{n_1}\ldots S^{n_{\varepsilon-1}}$}{$SS_1^{n_1}\ldots S_{\varepsilon-1}^{n_{\varepsilon-1}}$}{the indices are missing; the formula above has $S$, $S_1$, $\ldots S_{\varepsilon-1}$}
\Mis{M0648}{II}{335}{de ce qu'il avait écrit, à cessé d'y voir}{de ce qu'il avait écrit, a cessé d'y voir}{it is the verb a, not the preposition}
\Mis{L33}{II}{335}{$s_1^{\frac1\mu}=p_1s^{\ldots}$}{$s_1^{\frac1\mu}=ps^{\ldots}$}{quoted from p. 238, which has $p$; $p_1$ belongs to the next formula}
\Mis{M0653}{II}{336}{En suite $\varphi(s, \varrho)=0$ est l'équation}{Ensuite $\varphi(s, \varrho)=0$ est l'équation}{the adverb is one word, as on p. 327 and p. 331}
\Mis{M0651}{II}{336}{cette équation devient $\varphi(s, \varrho_i)$}{cette équation devient $\varphi(s, \varrho_i)=0$}{an equation is meant; $\varphi(s, \varrho)=0$ in the same sentence}
\Mis{M0649}{II}{336}{est designée par}{est désignée par}{the accent is missing; désignée elsewhere on the page}
\Mis{M0650}{II}{336}{$s_\varepsilon$, $s_{\varepsilon-1}$, $\ldots s_{\nu-1}$}{$s_\varepsilon$, $s_{\varepsilon+1}$, $\ldots s_{\nu-1}$}{the row rises to $s_{\nu-1}$; $s_{\varepsilon-1}$ is among the radicals that express these}
\Mis{M0655}{II}{337}{l'équation $\Phi(y, s, s_1, \ldots s_{\varepsilon-1})$ est}{l'équation $\Phi(y, s, s_1, \ldots s_{\varepsilon-1})=0$ est}{an equation is meant; three lines below it has $=0$}
\Mis{M0656}{II}{337}{Alors on a $\omega_i=1$}{Alors on a $\omega^i=1$}{$p_m'=\omega^{mi}p_m$ with $p_m=p_m'=1$ gives a power of $\omega$}
\clearpage\Drop{norwegian}{0}{Abel in Norwegian}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Abel in Norwegian}
\noindent Abel wrote to Holmboe and to Hansteen in Norwegian. The editors of 1881 gave extracts in French, and they made him more polite than he was. The letters were later printed whole, in Norwegian and in a new French translation, in the memorial volume for his hundredth birthday (\href{https://archive.org/details/nielshenrikabelm00hols}{\emph{Niels Henrik Abel. Memorial publié à l'occasion du centenaire de sa naissance}}, Kristiania 1902). Here are the places where his own words say more than the French. In both texts a raised \textsf{\textbf{\small\textcolor{Sea}{N}}} with a number leads to them. The page numbers behind the Norwegian belong to the section \emph{Texte original des lettres} of that volume. The spelling is Abel's. The English on the right is made from the Norwegian for this edition.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.12\linewidth][l]{Page}\makebox[.27\linewidth][l]{French of 1881}\makebox[.32\linewidth][l]{Abel}In English}\par\smallskip\Rule

\NRow{1}{II}{254}{Du diable si je sais comment m'en tirer.}{Gud veed hvorledes jeg skal komme ud deraf.}{5}{God knows how I am to get out of it.}
\NRow{2}{II}{256}{mais lorsque ce nombre est composé, le diable s'en mêle.}{men naar den er et sammensat Tal er Pokker løs.}{15}{but when it is a composite number, all hell breaks loose.}
\NRow{3}{II}{257}{Les séries divergentes sont en général quelque chose de bien fatal, et c'est une honte qu'on ose y fonder aucune démonstration.}{Divergente Rækker ere i det Hele noget Fandensskab, og det er en Skam at man vover at grunde nogen Demonstration derpaa.}{16}{Divergent series are, all in all, devilry, and it is a shame that anyone dares to base a proof on them.}
\NRow{4}{II}{257}{… \(n\) étant un nombre entier positif?}{Risum teneatis amici.}{16}{The editors leave these words out. They are from Horace: “Can you keep from laughing, my friends?”}
\NRow{5}{II}{259}{Legendre est d'une complaisance extrême, mais malheureusement fort vieux.}{Legendre er en overmaade forekommende Mand men ulykkeligviis steinalt.}{41}{Legendre is an exceedingly obliging man but unfortunately as old as the hills.}
\NRow{6}{II}{259}{Il en a paru 9 livraisons depuis le commencement de cette année.}{Cauchy er umaadelig catholsk og bigott. En saare forunderlig Ting for en Mathematiker.}{41}{The editors leave these two sentences out: “Cauchy is immensely Catholic and bigoted. A most curious thing in a mathematician.”}
\NRow{7}{II}{259}{Poisson est un petit monsieur; il sait se comporter avec beaucoup de dignité; M. Fourier de même. Lacroix est bien vieux.}{Poisson er en kort Mand med en pæn lille Mave. Han fører sit Legeme med Værdighed. I ligemaade Fourier. Lacroix er frygtelig skaldet og udmærket gammel.}{41}{Poisson is a short man with a nice little belly. He carries his body with dignity. Fourier likewise. Lacroix is terribly bald and remarkably old.}
\NRow{8}{II}{260}{C'est un travail bien ennuyeux}{Det er rigtig et fordømt kjedelig Arbeide}{42}{It really is damned boring work}
\NRow{9}{II}{262}{Enfin j'ai fait un grand nombre de découvertes.}{I det Hele har jeg gjort en skjændig Mængde Opdagelser.}{52}{All in all I have made a shameful number of discoveries.}
\NRow{10}{II}{262}{Alors je travaillerai comme un piocheur, mais avec plaisir s'entend.}{Da kommer jeg til at træle som en Vogngamp; men naturligviis med Fornøielse.}{52}{Then I will slave like a cart horse; but with pleasure, of course.}
\NRow{11}{II}{262}{En général le monde est un peu bête, mais pas trop malhonnête.}{Verden er i det Hele flau, men temmelig ligefrem og ærlig.}{53}{The world is on the whole a dull place, but fairly straightforward and honest.}
\NRow{12}{II}{263}{Il faut que les mathématiques pures, au sens plus propre du mot, deviennent l'étude de ma vie.}{Den rene Mathematik i sin reneste Betydning maa blive ganske mit Studium for Fremtiden.}{21}{Pure mathematics in its purest sense must be my whole study from now on.}
\clearpage\Drop{sources}{0}{References for the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References for the glossary}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{David Eugene Smith, \emph{A Source Book in Mathematics}. New York: McGraw-Hill, 1929. Three pieces of Abel stand there in English: the pamphlet of 1824 on the equation of the fifth degree (pp.~261--266), the opening of the paper on the binomial series (pp.~286--291) and the problem of mechanics (pp.~656--662).}{\Go{g-12}{12}, \Go{g-19}{19}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-27}{27}, \Go{g-33}{33}, \Go{g-43}{43}, \Go{g-53}{53}}
\GRef{2}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations}. New York: John Wiley and Sons, 1903.\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-12}{12}, \Go{g-13}{13}, \Go{g-40}{40}, \Go{g-46}{46}, \Go{g-50}{50}, \Go{g-51}{51}, \Go{g-52}{52}}
\GRef{3}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, revised by the author and translated by F.~N. Cole. Ann Arbor, 1892.\enspace\href{https://archive.org/details/theoryofsubstitu00nett}{\sffamily\footnotesize [Online]}}{\Go{g-10}{10}, \Go{g-13}{13}, \Go{g-15}{15}, \Go{g-21}{21}, \Go{g-51}{51}}
\GRef{4}{Arthur Cayley, \emph{An Elementary Treatise on Elliptic Functions}, second edition. London: George Bell and Sons, 1895.\enspace\href{https://archive.org/details/anelementarytre00caylgoog}{\sffamily\footnotesize [Online]}}{\Go{g-4}{4}, \Go{g-9}{9}, \Go{g-14}{14}, \Go{g-18}{18}, \Go{g-20}{20}, \Go{g-34}{34}, \Go{g-36}{36}, \Go{g-55}{55}}
\GRef{5}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: John Wiley and Sons, 1910.\enspace\href{https://archive.org/details/lecturestheorell00hancrich}{\sffamily\footnotesize [Online]}}{\Go{g-23}{23}, \Go{g-26}{26}, \Go{g-41}{41}, \Go{g-42}{42}, \Go{g-44}{44}}
\GRef{6}{Alfred George Greenhill, \emph{The Applications of Elliptic Functions}. London: Macmillan, 1892.}{\Go{g-8}{8}, \Go{g-39}{39}}
\GRef{7}{Henry Frederick Baker, \emph{Abel's Theorem and the Allied Theory, Including the Theory of the Theta Functions}. Cambridge: at the University Press, 1897.}{\Go{g-17}{17}}
\GRef{8}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.\enspace\href{https://archive.org/details/courseinmathemat03gouruoft}{\sffamily\footnotesize [Online]}}{\Go{g-31}{31}, \Go{g-48}{48}, \Go{g-54}{54}}
\GRef{9}{E.~T. Whittaker and G.~N. Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: at the University Press, 1920.}{\Go{g-37}{37}}
\GRef{10}{George Ballard Mathews, \emph{Theory of Numbers}, Part~I. Cambridge: Deighton, Bell and Co., 1892.\enspace\href{https://archive.org/details/theoryofnumbersp01math}{\sffamily\footnotesize [Online]}}{\Go{g-28}{28}, \Go{g-47}{47}}
\GRef{11}{George Boole, \emph{A Treatise on the Calculus of Finite Differences}, third edition, edited by J.~F. Moulton. London: Macmillan, 1880.\enspace\href{https://archive.org/details/treatiseoncalcul00booluoft}{\sffamily\footnotesize [Online]}}{\Go{g-6}{6}, \Go{g-22}{22}, \Go{g-32}{32}}
\GRef{12}{George Boole, \emph{A Treatise on Differential Equations. Supplementary Volume}. Cambridge and London: Macmillan, 1865.\enspace\href{https://archive.org/details/atreatiseondiff05boolgoog}{\sffamily\footnotesize [Online]}}{\Go{g-7}{7}, \Go{g-16}{16}, \Go{g-30}{30}}
\GRef{13}{David Vernon Widder, \emph{The Laplace Transform}. Princeton: Princeton University Press, 1941.}{\Go{g-5}{5}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This edition contains both volumes of the \emph{Œuvres complètes de Niels Henrik Abel}, nouvelle édition, which Ludwig Sylow and Sophus Lie edited at the expense of the Norwegian state (Christiania: Grøndahl \& Søn, 1881), whole, in French and in English. Volume~I has the preface of the editors and the twenty-nine papers that Abel published. Volume~II has nineteen papers that he left, his letters to Bernt Michael Holmboe, Christopher Hansteen, August Leopold Crelle and Adrien-Marie Legendre, a survey of his manuscripts, the notes of the editors on both volumes and a table of citations. The lists of errata are included, and so are the three figures, drawn after the print.\par

\Subhead{Whose French it is}
\noindent Abel wrote the papers for the Norwegian journals (volume~I, papers I, II, IV and~V) and the letters to Holmboe and Hansteen in Norwegian, and one of the papers he left (\Go{en-II-14}{volume~II, paper XIV}) in German. The editors give them in French. The papers in the first two volumes of Crelle's Journal were written in French and printed in a German translation by Crelle, except the \Go{en-I-16}{\emph{Recherches sur les fonctions elliptiques}}. The editors put them into French again. The editors describe this in their \Go{en-P}{preface}, and in their \Go{en-II-notes1}{notes} they say where they changed the text. They left out a paper of 1824 that Abel had withdrawn, and three pieces of Holmboe's edition of 1839.\par

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each piece in both languages. The letters at the head of a page open the same piece in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words. References of the editors to pages of the two volumes are links.\par

\Subhead{The French text}
\noindent The French text is an AI transcription of all 959 printed pages from photographs of the original leaves. Two AI models read every page independently of each other. The two readings were compared by program; they differed in 161 places, on 76 pages. These places, and nearly 500 more that a program or one of the readers had marked as doubtful, were decided on enlarged photographs. Letters that are easily confused in italic type (\emph{a} and~\(\alpha\), \(\omega\) and~\(\varpi\)) were also compared by shape, by program, with the same letters elsewhere in the print. The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections; the errata of 1881 are among them.
\par

\Subhead{The English text}
\noindent The English text is a new AI translation, made from the French text of this edition. The model was asked to let the reader hear Abel: the plain sentences with which he opens a paper, his questions, his quiet way of announcing great things, his anger at divergent series, and the quite different voice of the letters. The formulas were not given to the model to write. A program carried them over from the French, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the French and corrected. Titles of works stay in their own language. The editors printed the letters to Holmboe and Hansteen in French; where Abel says more in his own Norwegian, a \Go{norwegian}{table} gives his words. The \Go{glossary}{glossary} names works in English that use its terms.\par

\Subhead{Earlier translations into English}
\noindent Several pieces have been put into English before. This translation was made without them.\par\smallskip
\begingroup\small\raggedright
\noindent\hangindent=1.2em D.~E.~Smith, \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), has the pamphlet of 1824 (\Go{en-I-3}{volume~I, paper III}; translated by W.~H.~Langdon, with notes by Oystein Ore, p.~261), a part of the paper on the binomial series (\Go{en-I-14}{XIV}; Albert A.~Bennett, p.~286) and the problem of mechanics (\Go{en-I-9}{IX}; J.~D.~Tamarkin, p.~656).\par
\noindent\hangindent=1.2em M.~E.~Barnes, \emph{Studies on Elliptic Functions}, in \emph{Convergence} (Mathematical Association of America, 2007): the first part of the \emph{Recherches} (\Go{en-I-16}{XVI}).\par
\noindent\hangindent=1.2em P.~Horowitz, \emph{Abel on Analysis} (Kendrick Press, 2007): papers on elliptic and abelian functions and on series, with letters.\par
\noindent\hangindent=1.2em I.~Podlubny, R.~L.~Magin and I.~Trymorush, \emph{Niels Henrik Abel and the birth of fractional calculus}, Fractional Calculus and Applied Analysis 20 (2017), pp.~1068--1075, \href{https://arxiv.org/abs/1802.05441}{arXiv:1802.05441}: the first part of the paper of 1823 (\Go{en-I-2}{II}) and the problem of mechanics.\par
\noindent\hangindent=1.2em J.~Little, \href{https://crossworks.holycross.edu/math_fac_scholarship/25}{\emph{Memoir on a general property of a very extensive class of transcendental functions}} (College of the Holy Cross, 2025): the memoir for the Paris Academy (\Go{en-I-12}{XII}), with a commentary.\par
\endgroup

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 22 and 23~December 2026. Claude Opus 5.6 at effort low made the first reading of all pages, Claude Sonnet 5.6 at effort low the second. Nine readers, Claude Opus 5.6 at effort high, decided the doubtful places. Claude Opus 5.6 at effort max wrote the programs for the comparisons, corrected and assembled the French text, wrote the page on Abel's way of speaking that the translator received, compiled the glossary and the notation guide, drew the figures and set the reader. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Nine more readers, Claude Opus 5.6 at effort high, read the whole translation paragraph by paragraph beside the French; 113 of their corrections were made.
Claude Opus 5.6 at effort max took part in this and decided what was changed. Two helpers, Claude Opus 5.6 at effort medium, wrote the reasons in the list of misprints.\par\smallskip
\noindent The photographs are those of the copy in the library of the University of California, Berkeley, in the \href{https://archive.org/details/117742591}{Internet Archive}, taken in their original form, and for volume~II, pages 335 to 341, which are missing in that copy, those of the \href{https://urn.nb.no/URN:NBN:no-nb_digibok_2014092209006}{National Library of Norway}. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/abel}{on GitHub}.\par\smallskip
\noindent Niels Henrik Abel died in 1829, Sophus Lie in 1899 and Ludwig Sylow in 1918. The edition of 1881 is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}